\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[italian,french,german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Jacob Steiner, Collected Works, 1826–1868. Original text with an AI translation into English},
pdfsubject={Steiner's papers and books on geometry: power and similitude of circles, projective pencils and conic sections, constructions with the ruler and one circle, maximum and minimum, algebraic curves, cubic surfaces, in German, French and Italian, with a translation into English and all figures drawn anew. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Jacob Steiner},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Steiner-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Steiner}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Steiner}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\csdef{Vol@S1}{I}\csdef{Vol@S2}{II}
\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{I0}{I\enspace Vorrede}
\UnitName{or}{I1}{I, 1\enspace Einige geometrische Sätze}
\UnitName{or}{I2}{I, 2\enspace Einige geometrische Betrachtungen}
\UnitName{or}{I3}{I, 3\enspace Theilung der Ebene und des Raumes}
\UnitName{or}{I4}{I, 4\enspace Ein stereometrischer Satz von Euler}
\UnitName{or}{I5}{I, 5\enspace Sphärische Figuren}
\UnitName{or}{I6}{I, 6\enspace Eine Aufgabe aus Gergonne's Annales}
\UnitName{or}{I7}{I, 7\enspace Aufgaben und Lehrsätze (1827)}
\UnitName{or}{I8}{I, 8\enspace Geometrische Lehrsätze}
\UnitName{or}{I9}{I, 9\enspace Zwei polygonometrische Sätze}
\UnitName{or}{I10}{I, 10\enspace Eine Aufgabe über das Hyperboloïd}
\UnitName{or}{I11}{I, 11\enspace Vorgelegte Lehrsätze}
\UnitName{or}{I12}{I, 12\enspace Zu einer Aufgabe in Crelle's Journal}
\UnitName{or}{I13}{I, 13\enspace Zu einem Aufsatze in Crelle's Journal}
\UnitName{or}{I14}{I, 14\enspace Vorgelegte Aufgaben und Lehrsätze}
\UnitName{or}{I15}{I, 15\enspace Démonstration de quelques théorèmes}
\UnitName{or}{I16}{I, 16\enspace Théorèmes sur les sections coniques}
\UnitName{or}{I17}{I, 17\enspace Rayons des cercles et des sphères}
\UnitName{or}{I18}{I, 18\enspace Théorèmes à démontrer}
\UnitName{or}{I19}{I, 19\enspace Systematische Entwickelung}
\UnitName{or}{I20}{I, 20\enspace Geometrische Constructionen}
\UnitName{or}{I21}{I, 21\enspace Anmerkungen zum ersten Bande}
\UnitName{or}{II0}{II\enspace Vorrede}
\UnitName{or}{II1}{II, 1\enspace Attraction d'une couche ellipsoïdique}
\UnitName{or}{II2}{II, 2\enspace Ein Satz über die Primzahlen}
\UnitName{or}{II3}{II, 3\enspace Aufgaben und Lehrsätze (1835, a)}
\UnitName{or}{II4}{II, 4\enspace Tangente an die Lemniscate}
\UnitName{or}{II5}{II, 5\enspace Aufgaben und Lehrsätze (1835, b)}
\UnitName{or}{II6}{II, 6\enspace Aufgaben und Lehrsätze (1836)}
\UnitName{or}{II7}{II, 7\enspace Aufgaben und Lehrsätze (1837)}
\UnitName{or}{II8}{II, 8\enspace Maximum und Minimum des Bogens}
\UnitName{or}{II9}{II, 9\enspace Aufgaben und Lehrsätze (1838)}
\UnitName{or}{II10}{II, 10\enspace Die isoperimetrischen Hauptsätze}
\UnitName{or}{II11}{II, 11\enspace Der Punct der kleinsten Entfernung}
\UnitName{or}{II12}{II, 12\enspace Der Krümmungs-Schwerpunct}
\UnitName{or}{II13}{II, 13\enspace Curven von doppelter Krümmung}
\UnitName{or}{II14}{II, 14\enspace Quadriren verschiedener Curven}
\UnitName{or}{II15}{II, 15\enspace Parallele Flächen}
\UnitName{or}{II16}{II, 16\enspace Maximum und Minimum, I}
\UnitName{or}{II17}{II, 17\enspace Maximum und Minimum, II}
\UnitName{or}{II18}{II, 18\enspace Einige stereometrische Sätze}
\UnitName{or}{II19}{II, 19\enspace Eine Aufgabe über das Dreieck}
\UnitName{or}{II20}{II, 20\enspace Coniche inscritte e circoscritte}
\UnitName{or}{II21}{II, 21\enspace Krümmungshalbmesser der Kegelschnitte}
\UnitName{or}{II22}{II, 22\enspace Lehrsätze und Aufgaben (1846, a)}
\UnitName{or}{II23}{II, 23\enspace Leitstrahlen der Kegelschnitte}
\UnitName{or}{II24}{II, 24\enspace Lehrsätze und Aufgaben (1846, b)}
\UnitName{or}{II25}{II, 25\enspace Sätze über parallele Curven}
\UnitName{or}{II26}{II, 26\enspace Geometrische Lehrsätze (1846)}
\UnitName{or}{II27}{II, 27\enspace Curven zweiter und dritter Ordnung}
\UnitName{or}{II28}{II, 28\enspace Das umschriebene Viereck}
\UnitName{or}{II29}{II, 29\enspace Lösung einer geometrischen Aufgabe}
\UnitName{or}{II30}{II, 30\enspace Das grösste Product der Theile}
\UnitName{or}{II31a}{II, 31a\enspace Lehrsätze (1852)}
\UnitName{or}{II31b}{II, 31b\enspace Lehrsätze (1853)}
\UnitName{or}{II32}{II, 32\enspace Combinatorische Aufgabe}
\UnitName{or}{II33}{II, 33\enspace Aufgaben und Lehrsätze (1853, a)}
\UnitName{or}{II34}{II, 34\enspace Neue Bestimmungs-Arten}
\UnitName{or}{II35}{II, 35\enspace Doppelt berührende Kegelschnitte}
\UnitName{or}{II36}{II, 36\enspace Aufgaben und Lehrsätze (1853, b)}
\UnitName{or}{II37}{II, 37\enspace Algebraische Curven}
\UnitName{or}{II38}{II, 38\enspace Curven mit einem Mittelpuncte}
\UnitName{or}{II39}{II, 39\enspace Aufgaben zur vorstehenden Abhandlung}
\UnitName{or}{II40}{II, 40\enspace Doppeltangenten vierten Grades}
\UnitName{or}{II41}{II, 41\enspace Aufgaben und Lehrsätze (1855)}
\UnitName{or}{II42}{II, 42\enspace Algebraische Curven und Flächen}
\UnitName{or}{II43}{II, 43\enspace Eine Curve dritter Classe}
\UnitName{or}{II44}{II, 44\enspace Die Flächen dritten Grades}
\UnitName{or}{II45}{II, 45\enspace Vermischte Sätze und Aufgaben}
\UnitName{or}{II46}{II, 46\enspace Betrachtungen und Lehrsätze (1866)}
\UnitName{or}{II47}{II, 47\enspace Die Fläche durch neun Puncte}
\UnitName{or}{II48}{II, 48\enspace Zwei Flächen vierter Ordnung}
\UnitName{or}{II49}{II, 49\enspace Anmerkungen zum zweiten Bande}
\UnitName{en}{I0}{I\enspace Preface}
\UnitName{en}{I1}{I, 1\enspace Some Geometric Theorems}
\UnitName{en}{I2}{I, 2\enspace Some Geometric Considerations}
\UnitName{en}{I3}{I, 3\enspace Division of the Plane and of Space}
\UnitName{en}{I4}{I, 4\enspace A Theorem of Euler on Solids}
\UnitName{en}{I5}{I, 5\enspace Spherical Figures}
\UnitName{en}{I6}{I, 6\enspace A Problem from Gergonne's Annales}
\UnitName{en}{I7}{I, 7\enspace Problems and Theorems (1827)}
\UnitName{en}{I8}{I, 8\enspace Geometric Theorems}
\UnitName{en}{I9}{I, 9\enspace Two Theorems on Polygons}
\UnitName{en}{I10}{I, 10\enspace A Problem on the Hyperboloid}
\UnitName{en}{I11}{I, 11\enspace Theorems Proposed}
\UnitName{en}{I12}{I, 12\enspace On a Problem in Crelle's Journal}
\UnitName{en}{I13}{I, 13\enspace On a Paper in Crelle's Journal}
\UnitName{en}{I14}{I, 14\enspace Problems and Theorems Proposed}
\UnitName{en}{I15}{I, 15\enspace Proofs of Some Theorems}
\UnitName{en}{I16}{I, 16\enspace Theorems on Conic Sections}
\UnitName{en}{I17}{I, 17\enspace Radii of Circles and Spheres}
\UnitName{en}{I18}{I, 18\enspace Theorems to Be Proved}
\UnitName{en}{I19}{I, 19\enspace Systematic Development}
\UnitName{en}{I20}{I, 20\enspace Geometric Constructions}
\UnitName{en}{I21}{I, 21\enspace Notes to Volume I}
\UnitName{en}{II0}{II\enspace Preface}
\UnitName{en}{II1}{II, 1\enspace Attraction of an Ellipsoidal Shell}
\UnitName{en}{II2}{II, 2\enspace A Theorem on Prime Numbers}
\UnitName{en}{II3}{II, 3\enspace Problems and Theorems (1835, a)}
\UnitName{en}{II4}{II, 4\enspace The Tangent to the Lemniscate}
\UnitName{en}{II5}{II, 5\enspace Problems and Theorems (1835, b)}
\UnitName{en}{II6}{II, 6\enspace Problems and Theorems (1836)}
\UnitName{en}{II7}{II, 7\enspace Problems and Theorems (1837)}
\UnitName{en}{II8}{II, 8\enspace Maximum and Minimum of an Arc}
\UnitName{en}{II9}{II, 9\enspace Problems and Theorems (1838)}
\UnitName{en}{II10}{II, 10\enspace The Main Isoperimetric Theorems}
\UnitName{en}{II11}{II, 11\enspace The Point of Least Distance}
\UnitName{en}{II12}{II, 12\enspace The Center of Gravity of Curvature}
\UnitName{en}{II13}{II, 13\enspace Curves of Double Curvature}
\UnitName{en}{II14}{II, 14\enspace Quadrature of Various Curves}
\UnitName{en}{II15}{II, 15\enspace Parallel Surfaces}
\UnitName{en}{II16}{II, 16\enspace Maximum and Minimum, I}
\UnitName{en}{II17}{II, 17\enspace Maximum and Minimum, II}
\UnitName{en}{II18}{II, 18\enspace Some Theorems on Solids}
\UnitName{en}{II19}{II, 19\enspace A Problem on the Triangle}
\UnitName{en}{II20}{II, 20\enspace Inscribed and Circumscribed Conics}
\UnitName{en}{II21}{II, 21\enspace Radii of Curvature of Conic Sections}
\UnitName{en}{II22}{II, 22\enspace Theorems and Problems (1846, a)}
\UnitName{en}{II23}{II, 23\enspace Focal Radii of Conic Sections}
\UnitName{en}{II24}{II, 24\enspace Theorems and Problems (1846, b)}
\UnitName{en}{II25}{II, 25\enspace Theorems on Parallel Curves}
\UnitName{en}{II26}{II, 26\enspace Geometric Theorems (1846)}
\UnitName{en}{II27}{II, 27\enspace Curves of the Second and Third Order}
\UnitName{en}{II28}{II, 28\enspace The Circumscribed Quadrilateral}
\UnitName{en}{II29}{II, 29\enspace Solution of a Geometric Problem}
\UnitName{en}{II30}{II, 30\enspace The Greatest Product of the Parts}
\UnitName{en}{II31a}{II, 31a\enspace Theorems (1852)}
\UnitName{en}{II31b}{II, 31b\enspace Theorems (1853)}
\UnitName{en}{II32}{II, 32\enspace A Combinatorial Problem}
\UnitName{en}{II33}{II, 33\enspace Problems and Theorems (1853, a)}
\UnitName{en}{II34}{II, 34\enspace New Ways to Determine Conics}
\UnitName{en}{II35}{II, 35\enspace Conic Sections in Double Contact}
\UnitName{en}{II36}{II, 36\enspace Problems and Theorems (1853, b)}
\UnitName{en}{II37}{II, 37\enspace Algebraic Curves}
\UnitName{en}{II38}{II, 38\enspace Curves with a Center}
\UnitName{en}{II39}{II, 39\enspace Problems on the Preceding Paper}
\UnitName{en}{II40}{II, 40\enspace Bitangents of Quartics}
\UnitName{en}{II41}{II, 41\enspace Problems and Theorems (1855)}
\UnitName{en}{II42}{II, 42\enspace Algebraic Curves and Surfaces}
\UnitName{en}{II43}{II, 43\enspace A Curve of the Third Class}
\UnitName{en}{II44}{II, 44\enspace Surfaces of the Third Degree}
\UnitName{en}{II45}{II, 45\enspace Miscellaneous Theorems and Problems}
\UnitName{en}{II46}{II, 46\enspace Considerations and Theorems (1866)}
\UnitName{en}{II47}{II, 47\enspace The Surface through Nine Points}
\UnitName{en}{II48}{II, 48\enspace Two Surfaces of the Fourth Order}
\UnitName{en}{II49}{II, 49\enspace Notes to Volume II}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Jacob Steiner}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1826 to 1868}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Jacob Steiner}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Gesammelte Werke\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Collected Works\par}
\vskip 4.5mm
\noindent{\large\color{Ink}after the edition of Karl Weierstrass, two volumes, 1881 and 1882\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large Steiner learned to write at fourteen, came to geometry in Pestalozzi's school and earned his living in Berlin as a teacher. In 1826 he published his first papers; in them the power of a point, the centers of similitude of circles and Malfatti's problem in its widest form stand side by side. The book of 1832 sets out to show ``the organism by which the most different things in the world of space are joined'': lines, pencils of rays and pencils of planes are related to one another, and from what they generate come the conic sections and the ruled surfaces of the second degree. A year later he showed that the ruler and one fixed circle are enough for every construction of Euclid. The later papers find in several ways the greatest area within a given perimeter, the center of gravity of curvature, the polars and kernel curves of algebraic curves, and the twenty-seven lines on the surface of the third degree. Many theorems he only stated, for others to prove.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{German, French and Italian, with all figures drawn anew}
\ReadingChoice{en-1}{English translation}{AI translation of all papers and both books}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents: the papers year by year}\par\smallskip
\Go{en-I2}{Power and similitude of circles (1826)}\par\smallskip
\Go{en-I19}{The book of 1832}\par\smallskip
\Go{en-I20}{The ruler and one circle (1833)}\par\smallskip
\Go{en-II10}{The isoperimetric theorems (1838)}\par\smallskip
\Go{en-II44}{The surfaces of the third degree (1857)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers and books in the order of the years}
\THead
\par\addvspace{14pt}\Needspace{9\baselineskip}\noindent\Series{VOLUME I}\par\nobreak\vskip 5pt\Rule
\URow{I0}{}{Vorrede des Herausgebers}{Editor's Preface}{Weierstrass, preface to volume I, 1881}
\URow{I1}{1}{Einige geometrische Sätze}{Some Geometric Theorems}{\emph{J.~reine angew. Math.} 1 (1826), pp.~38--52}
\URow{I2}{2}{Einige geometrische Betrachtungen}{Some Geometric Considerations}{\emph{J.~reine angew. Math.} 1 (1826), pp.~161--184 and 252--288}
\URow{I3}{3}{Einige Gesetze über die Theilung der Ebene und des Raumes}{Some Laws on the Division of the Plane and of Space}{\emph{J.~reine angew. Math.} 1 (1826), pp.~349--364}
\URow{I4}{4}{Leichter Beweis eines stereometrischen Satzes von Euler, nebst einem Zusatze zu Satz X. auf Seite 12}{An Easy Proof of a Theorem of Euler in Solid Geometry, with an Addition to Proposition X on Page 12}{\emph{J.~reine angew. Math.} 1 (1826), pp.~364--367}
\URow{I5}{5}{Verwandlung und Theilung sphärischer Figuren durch Construction}{Transformation and Division of Spherical Figures by Construction}{\emph{J.~reine angew. Math.} 2 (1827), pp.~45--63}
\URow{I6}{6}{Auflösung einer geometrischen Aufgabe aus Gergonne's Annales de Mathém. t. XVII. p. 284}{Solution of a Geometrical Problem from Gergonne's Annales de Mathém., vol. XVII, p. 284}{\emph{J.~reine angew. Math.} 2 (1827), pp.~64--65}
\URow{I7}{7}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 2 (1827), pp.~96--98}
\URow{I8}{8}{Geometrische Lehrsätze}{Geometrical Theorems}{\emph{J.~reine angew. Math.} 2 (1827), pp.~190--193}
\URow{I9}{9}{Zwei polygonometrische Sätze}{Two Polygonometrical Theorems}{\emph{J.~reine angew. Math.} 2 (1827), pp.~263--267}
\URow{I10}{10}{Auflösung einer Aufgabe aus den Annalen der Mathematik von Herrn Gergonne}{Solution of a Problem from Mr. Gergonne's Annales de Mathématiques}{\emph{J.~reine angew. Math.} 2 (1827), pp.~268--275}
\URow{I11}{11}{Vorgelegte Lehrsätze}{Proposed Theorems}{\emph{J.~reine angew. Math.} 2 (1827), pp.~287--292}
\URow{I12}{12}{Bemerkungen zu einer Aufgabe in Crelle's Journal Band III. S. 197--198}{Remarks on a Problem in Crelle's Journal, vol. III, pp. 197--198}{\emph{J.~reine angew. Math.} 3 (1828), pp.~201--204}
\URow{I13}{13}{Bemerkungen zu einem Aufsatze in Crelle's Journal Band III. S. 199--200}{Remarks on a Paper in Crelle's Journal, vol. III, pp. 199--200}{\emph{J.~reine angew. Math.} 3 (1828), pp.~205--206}
\URow{I14}{14}{Vorgelegte Aufgaben und Lehrsätze}{Proposed Problems and Theorems}{\emph{J.~reine angew. Math.} 3 (1828), pp.~207--212}
\URow{I15}{15}{Démonstration de quelques théorèmes de géométrie}{Proof of Some Theorems in Geometry}{\emph{Annales de Math\'ematiques} 19 (1828), pp.~1--8}
\URow{I16}{16}{Développement d'une série de théorèmes relatifs aux sections coniques}{Development of a Series of Theorems on Conic Sections}{\emph{Annales de Math\'ematiques} 19 (1828), pp.~37--64}
\URow{I17}{17}{Recherche des relations entre les rayons des cercles qui touchent trois droites données sur un plan et entre les rayons des sphères qui touchent quatre plans donnés dans l'espace}{An Investigation of the Relations between the Radii of Circles Touching Three Given Lines in a Plane and between the Radii of Spheres Touching Four Given Planes in Space}{\emph{Annales de Math\'ematiques} 19 (1828), pp.~85--96}
\URow{I18}{18}{Théorèmes à démontrer et problèmes à résoudre}{Theorems to Prove and Problems to Solve}{\emph{Annales de Math\'ematiques} (Gergonne) 18, pp.~302--304, 339--340, 378--380, and 19, pp.~36, 96, 128 (1828)}
\URow{I19}{19}{Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander}{Systematic Development of the Dependence of Geometric Figures on One Another}{Book, Berlin: Fincke, 1832}
\URow{I20}{20}{Die geometrischen Constructionen, ausgeführt mittelst der geraden Linie und Eines festen Kreises, als Lehrgegenstand auf höheren Unterrichts-Anstalten und zur practischen Benutzung}{Geometrical Constructions Carried Out by Means of the Straight Line and One Fixed Circle, as a Subject of Instruction in Higher Schools and for Practical Use}{Book, Berlin: Dümmler, 1833}
\URow{I21}{21}{Anmerkungen zu den Abhandlungen des ersten Bandes}{Notes on the Papers in the First Volume}{Weierstrass and his helpers, 1881}
\par\addvspace{14pt}\Needspace{9\baselineskip}\noindent\Series{VOLUME II}\par\nobreak\vskip 5pt\Rule
\URow{II0}{}{Vorrede}{Preface}{Weierstrass, preface to volume II, 1882}
\URow{II1}{1}{Démonstration géométrique d'un théorème relatif à l'attraction d'une couche ellipsoïdique sur un point extérieur}{Geometrical Proof of a Theorem on the Attraction Exerted by an Ellipsoidal Shell on an Exterior Point}{\emph{J.~reine angew. Math.} 12 (1834), pp.~141--143}
\URow{II2}{2}{Ein neuer Satz über die Primzahlen}{A New Theorem on Prime Numbers}{\emph{J.~reine angew. Math.} 13 (1835), pp.~356--360}
\URow{II3}{3}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 13 (1835), pp.~361--364}
\URow{II4}{4}{Einfache Construction der Tangente an die allgemeine Lemniscate}{A Simple Construction of the Tangent to the General Lemniscate}{\emph{J.~reine angew. Math.} 14 (1835), pp.~80--82}
\URow{II5}{5}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 14 (1835), pp.~88--92}
\URow{II6}{6}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 15 (1836), pp.~373--378}
\URow{II7}{7}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 16 (1837), pp.~86--94}
\URow{II8}{8}{Maximum und Minimum des Bogens einer beliebigen Curve im Verhältniss zur zugehörigen Abscisse oder Ordinate}{Maximum and Minimum of the Arc of an Arbitrary Curve in Relation to the Corresponding Abscissa or Ordinate}{\emph{J.~reine angew. Math.} 17 (1837), pp.~83--91}
\URow{II9}{9}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 18 (1838), pp.~278--280 and 369--375}
\URow{II10}{10}{Einfache Beweise der isoperimetrischen Hauptsätze}{Simple Proofs of the Main Isoperimetric Theorems}{\emph{J.~reine angew. Math.} 18 (1838), pp.~281--296}
\URow{II11}{11}{Ueber den Punct der kleinsten Entfernung}{On the Point of Least Distance}{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1837), p.~144}
\URow{II12}{12}{Von dem Krümmungs-Schwerpuncte ebener Curven}{On the Center of Gravity of Curvature of Plane Curves}{\emph{J.~reine angew. Math.} 21 (1840), pp.~33--63 and 101--133}
\URow{II13}{13}{Ueber einige allgemeine Eigenschaften der Curven von doppelter Krümmung}{On Some General Properties of Curves of Double Curvature}{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1839), pp.~76--80}
\URow{II14}{14}{Ueber ein einfaches Princip zum Quadriren verschiedener Curven}{On a Simple Principle for the Quadrature of Various Curves}{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1840), pp.~46, 47}
\URow{II15}{15}{Ueber parallele Flächen}{On Parallel Surfaces}{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1840), pp.~114--118}
\URow{II16}{16}{Ueber Maximum und Minimum bei den Figuren in der Ebene, auf der Kugelfläche und im Raume überhaupt}{On Maximum and Minimum of Figures in the Plane, on the Sphere, and in Space in General}{Laid before the Paris Academy in 1841. German text first in these \emph{Works}, 1882; in French in \emph{J.~reine angew. Math.} 24 (1842), pp.~93--162, and in \emph{J.~Math. Pures Appl.} 6 (1841), pp.~105--170}
\URow{II17}{17}{Ueber Maximum und Minimum bei den Figuren in der Ebene, auf der Kugelfläche und im Raume überhaupt}{On Maximum and Minimum of Figures in the Plane, on the Surface of the Sphere, and in Space in General}{Laid before the Paris Academy in 1841. German text first in these \emph{Works}, 1882; in French in \emph{J.~reine angew. Math.} 24 (1842), pp.~189--250}
\URow{II18}{18}{Ueber einige stereometrische Sätze}{On Some Theorems in Solid Geometry}{\emph{J.~reine angew. Math.} 23 (1842), pp.~275--284}
\URow{II19}{19}{Elementare Lösung einer Aufgabe über das ebene und das sphärische Dreieck}{An Elementary Solution of a Problem on the Plane and the Spherical Triangle}{\emph{J.~reine angew. Math.} 28 (1844), pp.~375--379}
\URow{II20}{20}{Teoremi relativi alle coniche inscritte e circoscritte}{Theorems on Inscribed and Circumscribed Conics}{\emph{J.~reine angew. Math.} 30 (1846), pp.~97--106; \emph{Giornale arcadico di Roma} 99, pp.~147--161}
\URow{II21}{21}{Ueber eine Eigenschaft der Krümmungshalbmesser der Kegelschnitte}{On a Property of the Radii of Curvature of Conic Sections}{\emph{J.~reine angew. Math.} 30 (1846), pp.~271--272}
\URow{II22}{22}{Lehrsätze und Aufgaben}{Theorems and Problems}{\emph{J.~reine angew. Math.} 30 (1846), pp.~273--276}
\URow{II23}{23}{Ueber eine Eigenschaft der Leitstrahlen der Kegelschnitte}{On a Property of the Focal Radii of Conic Sections}{\emph{J.~reine angew. Math.} 30 (1846), pp.~337--340}
\URow{II24}{24}{Geometrische Lehrsätze und Aufgaben}{Geometrical Theorems and Problems}{\emph{J.~reine angew. Math.} 31 (1846), pp.~90--92}
\URow{II25}{25}{Ueber Lehrsätze, von welchen die bekannten Sätze über parallele Curven besondere Fälle sind}{On Theorems of Which the Familiar Theorems on Parallel Curves Are Special Cases}{\emph{J.~reine angew. Math.} 32 (1846), pp.~75--79}
\URow{II26}{26}{Geometrische Lehrsätze}{Geometrical Theorems}{\emph{J.~reine angew. Math.} 32 (1846), pp.~182--184}
\URow{II27}{27}{Sätze über Curven zweiter und dritter Ordnung}{Propositions on Curves of the Second and Third Orders}{\emph{J.~reine angew. Math.} 32 (1846), pp.~300--304}
\URow{II28}{28}{Ueber das dem Kreise umschriebene Viereck}{On the Quadrilateral Circumscribed about a Circle}{\emph{J.~reine angew. Math.} 32 (1846), pp.~305--310}
\URow{II29}{29}{Elementare Lösung einer geometrischen Aufgabe, und über einige damit in Beziehung stehende Eigenschaften der Kegelschnitte}{An Elementary Solution of a Geometrical Problem, and on Some Related Properties of Conic Sections}{\emph{J.~reine angew. Math.} 37 (1848), pp.~161--192}
\URow{II30}{30}{Ueber das grösste Product der Theile oder Summanden jeder Zahl}{On the Greatest Product of the Parts or Summands of Any Number}{\emph{J.~reine angew. Math.} 40 (1850), p.~208}
\URow{II31a}{31a}{Lehrsätze}{Theorems}{\emph{J.~reine angew. Math.} 44 (1852), pp.~275--276}
\URow{II31b}{31b}{Lehrsätze}{Theorems}{\emph{J.~reine angew. Math.} 45 (1853), pp.~177--180}
\URow{II32}{32}{Combinatorische Aufgabe}{A Combinatorial Problem}{\emph{J.~reine angew. Math.} 45 (1853), pp.~181--182}
\URow{II33}{33}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 45 (1853), pp.~183--185}
\URow{II34}{34}{Ueber einige neue Bestimmungs-Arten der Curven zweiter Ordnung nebst daraus folgenden neuen Eigenschaften derselben Curven}{On Some New Ways of Defining Curves of the Second Order, Together with New Properties of These Curves That Follow from Them}{\emph{J.~reine angew. Math.} 45 (1853), pp.~189--211}
\URow{II35}{35}{Allgemeine Betrachtung über einander doppelt berührende Kegelschnitte}{A General Consideration of Conic Sections That Touch Each Other Doubly}{\emph{J.~reine angew. Math.} 45 (1853), pp.~212--224}
\URow{II36}{36}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 45 (1853), pp.~375--380}
\URow{II37}{37}{Allgemeine Eigenschaften der algebraischen Curven}{General Properties of Algebraic Curves}{\emph{J.~reine angew. Math.} 47 (1854), pp.~1--6}
\URow{II38}{38}{Ueber solche algebraische Curven, welche einen Mittelpunct haben, und über darauf bezügliche Eigenschaften allgemeiner Curven, sowie über geradlinige Transversalen der letzteren}{On Algebraic Curves That Have a Center, on Related Properties of Curves in General, and on Straight-Line Transversals of the Latter}{\emph{J.~reine angew. Math.} 47 (1854), pp.~7--105}
\URow{II39}{39}{Aufgaben und Sätze, bezüglich auf die vorstehende Abhandlung}{Problems and Propositions Relating to the Preceding Paper}{\emph{J.~reine angew. Math.} 47 (1854), pp.~106--108}
\URow{II40}{40}{Eigenschaften der Curven vierten Grades rücksichtlich ihrer Doppeltangenten}{Properties of Curves of the Fourth Degree Concerning Their Bitangents}{\emph{J.~reine angew. Math.} 49 (1855), pp.~265--272}
\URow{II41}{41}{Aufgaben und Lehrsätze}{Problems and Theorems}{\emph{J.~reine angew. Math.} 49 (1855), pp.~273--278}
\URow{II42}{42}{Ueber algebraische Curven und Flächen}{On Algebraic Curves and Surfaces}{\emph{J.~reine angew. Math.} 49 (1855), pp.~333--348}
\URow{II43}{43}{Ueber eine besondere Curve dritter Classe (und vierten Grades)}{On a Particular Curve of the Third Class (and Fourth Degree)}{\emph{J.~reine angew. Math.} 53 (1857), pp.~231--237}
\URow{II44}{44}{Ueber die Flächen dritten Grades}{On Surfaces of the Third Degree}{\emph{J.~reine angew. Math.} 53 (1857), pp.~133--141}
\URow{II45}{45}{Vermischte Sätze und Aufgaben}{Miscellaneous Propositions and Problems}{\emph{J.~reine angew. Math.} 55 (1858), pp.~356--378}
\URow{II46}{46}{Geometrische Betrachtungen und Lehrsätze}{Geometric Considerations and Theorems}{\emph{J.~reine angew. Math.} 66 (1866), pp.~237--266}
\URow{II47}{47}{Construction der durch neun gegebene Puncte gehenden Fläche zweiten Grades}{Construction of the Surface of the Second Degree Passing Through Nine Given Points}{\emph{J.~reine angew. Math.} 68 (1868), pp.~191--192}
\URow{II48}{48}{Zwei specielle Flächen vierter Ordnung}{Two Special Surfaces of the Fourth Order}{After what he told Weierstrass, 1882}
\URow{II49}{49}{Anmerkungen und Zusätze zu den Abhandlungen des zweiten Bandes}{Notes and Additions to the Papers in the Second Volume}{Weierstrass and his helpers, 1882}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Steiner-or-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}\VolumeStart{I0}{Erster Band, 1826--1833}
\UnitStart{I0}{PREFACE}{Vorrede}
\Source{Weierstrass, preface to volume I, 1881}
\PaperTitle{\NFolio{S1}{VII}Vorrede des Herausgebers.}
Der vorliegende erste Band der gesammelten Werke \Name{Jacob Steiner}'s, deren Herausgabe ich auf Veranlassung der Akademie der Wissenschaften übernommen habe\Fn{Vgl. die Vorrede zu dem gleichzeitig erscheinenden ersten Bande von \Name{Jacobi}'s Werken.}, enthält die in den Jahren 1826--1833 veröffentlichten Arbeiten des grossen Geometers in chronologischer Aufeinanderfolge; der zweite Band wird die später erschienenen bringen.

Jede einzelne Abhandlung ist vor dem Druck einer sorgfältigen Revision unterworfen und in den Fällen, wo das Manuscript noch vorhanden war, mit demselben verglichen worden. Die dabei bemerkten Unrichtigkeiten, mochten sie nun Druck- und Schreibfehler, oder grammatikalische und stylistische Verstösse, oder auch sachliche Irrthümer sein, sind überall, wo es ohne wesentliche Aenderung des Textes geschehen konnte, ohne Beifügung einer Bemerkung beseitigt worden; der Leser findet aber in den am Schlusse des Bandes befindlichen Anmerkungen alle Stellen angegeben, die einer sachlichen Berichtigung oder einer Erläuterung zu bedürfen schienen.

Die Revision der „Systematischen Entwickelung“ und der „geometrischen Constructionen“ hat Herr Professor \Name{Schröter}, \NFolio{S1}{VIII}die der übrigen Abhandlungen dieses Bandes Herr Professor \Name{Kiepert} besorgt. Beiden Herren fühle ich mich für die Bereitwilligkeit, mit der sie diese nicht leichte Arbeit übernommen, und für die ungemeine Sorgfalt, mit der sie dieselbe durchgeführt haben, zum grössten Danke verpflichtet, den ich ihnen auch für die wesentliche Hülfe schulde, welche sie mir bei der Correctur des Druckes und bei der Herstellung der grösstentheils neu gezeichneten Figurentafeln geleistet.

\Sp{Berlin}, 28. November 1880.

\Right{\Name{Weierstrass.}}
\selectlanguage{german}\frenchspacing
\UnitStart{I1}{No. 1}{1. Einige geometrische Sätze (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~38--52}
\PaperTitle{\NFolio{S1}{3}Einige geometrische Sätze.}
\Head{\SecKey{I1-s1}1.}
In den Annalen der Mathematik von \Name{Gergonne} wird der folgende Satz bewiesen:

„Wenn die drei geraden Linien \(Aa\), \(Bb\), \(Cc\) (\Go{or-fig-I1.1}{Fig. 1}), welche die Ecken zweier in einerlei Ebene liegenden Dreiecke \(ABC\), \(abc\) paarweise verbinden, sich in einem und demselben Punct \(S\) treffen, so liegen die drei Schneidepuncte \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\), in welchen die entsprechenden Seiten \(AB\) und \(ab\), \(BC\) und \(bc\), \(CA\) und \(ca\) sich paarweise kreuzen, in einer geraden Linie.“ Und umgekehrt:

\Figs{\OneFig{I1.1}{1}}
„Liegen die Schneidepuncte \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\), in welchen die Seiten zweier in einerlei Ebene liegenden Dreiecke \(ABC\), \(abc\) sich paarweise kreuzen, in einer geraden Linie: so treffen sich die drei geraden Linien \(Aa\), \(Bb\), \(Cc\), welche die entsprechenden Eckpuncte der beiden Dreiecke paarweise verbinden, in einem und demselben Puncte \(S\).“

\Head{\SecKey{I1-s2}2.}
Es findet ein analoger Satz im Raume Statt, aus welchem sich verschiedene interessante Folgerungen ziehen lassen, nämlich folgender Satz:

„Treffen die vier geraden Linien \(Aa\), \(Bb\), \(Cc\), \(Dd\) (\Go{or-fig-I1.2}{Fig. 2}), welche die Ecken zweier beliebigen viereckigen Körper \(ABCD\), \(abcd\) paarweise verbinden, sich in einem und demselben Puncte \(S\): so liegen die vier Linien, in welchen sich die entsprechenden Seitenflächen der beiden Körper paarweise schneiden, oder die sechs Puncte \(\alpha\beta\), \(\alpha\gamma\), \(\alpha\delta\), \(\beta\gamma\), \(\beta\delta\), \(\gamma\delta\), in welchen sich die entsprechenden Kanten (\(AB\) und \(ab\), \(AC\) und \(ac\), \(AD\) und \(ad\), \(BC\) und \(bc\), \(BD\) und \(bd\), \(CD\) und \(cd\)) schneiden, in einer und derselben Ebene (\(E\)).“ Und umgekehrt:

\Figs{\OneFig{I1.2}{2}}
„Liegen die vier geraden Linien, in welchen sich die Seitenflächen irgend zweier viereckigen Körper paarweise schneiden, zusammen in einerlei Ebene (\(E\)): so treffen sich die vier geraden Linien \(Aa\), \(Bb\), \(Cc\), \(Dd\), welche \NFolio{S1}{4}die entsprechenden (d. h. die den gepaarten Seitenflächen gegenüber stehenden) Ecken der Körper paarweise verbinden, in einem und demselben Puncte \(S\).“

Denn im ersten Falle dieses Satzes folgt aus der Voraussetzung: dass die Ecken der beiden Körper paarweise mit dem Puncte \(S\) in geraden Linien liegen, unmittelbar, dass je zwei entsprechende Kanten der beiden gegebenen Körper mit dem Puncte \(S\) in einer Ebene liegen. So liegen z. B. die beiden Kanten \(AB\), \(ab\) offenbar in der Ebene \(ASB\). Daher treffen zwei solche Kanten sich in einem Puncte \(\alpha\beta\), und mithin schneiden sich die entsprechenden Kanten der beiden Körper in den sechs Puncten \(\alpha\beta\), \(\alpha\gamma\), \(\alpha\delta\), \(\beta\gamma\), \(\beta\delta\), \(\gamma\delta\). In je zwei entsprechenden Seitenflächen (z. B. \(ABC\), \(abc\)) liegen drei Paare entsprechender Kanten (\(AB\) und \(ab\), \(BC\) und \(bc\), \(CA\) und \(ca\)); daher liegen die drei Durchschnittspuncte (\(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\)) dieser drei Kantenpaare nothwendig in der Durchschnittslinie der beiden Seitenflächen, mithin in einer geraden Linie. Da es aber vier Paare entsprechender Seitenflächen giebt, so liegen von den sechs Durchschnittspuncten der sechs Paare entsprechender Kanten, vier Mal drei in einer geraden Linie, woraus folgt, dass diese sechs Puncte zusammen in einer und derselben Ebene (\(E\)) liegen.

Der Beweis für den zweiten Fall des obigen Satzes ergiebt sich hieraus von selbst. Ferner wird man bemerken, dass der Beweis des Satzes \Go{or-I1-s1}{No. 1} unmittelbar aus dem vorliegenden folgt, wenn man annimmt: die Seitenflächen \(ABC\) und \(abc\) der beiden Körper liegen in einerlei Ebene.

\Head{\SecKey{I1-s3}3.}
Da die Ebene (\(E\)), in welcher die sechs Schneidepuncte der sechs Paare entsprechender Kanten, oder die vier Durchschnittslinien der vier Paare entsprechender Seitenflächen der beiden Körper liegen, durch die Durchschnittslinie (\(\beta\gamma\delta\)) der beiden Seitenflächen \(BCD\), \(bcd\) und durch den Durchschnittspunct (\(\alpha\beta\)) der beiden Kanten \(AB\), \(ab\) bestimmt ist, so behält sie, in Bezug auf die beiden Körper, dieselbe Eigenschaft, wenn auch die übrigen Eckpuncte \(D\), \(C\), \(d\), \(c\), ohne aus den zugehörigen Ebenen \(BCD\), \(bcd\) herauszutreten, und ohne aufzuhören, paarweise mit dem Puncte \(S\) in geraden Linien (\(SdD\), \(ScC\)) zu liegen, ihre Lage beliebig ändern. Daraus folgt Nachstehendes:

„Sind irgend zwei Ebenen \(bcd\), \(BCD\) und drei beliebige Puncte \(S\), \(a\), \(A\), die in einer geraden Linie liegen, gegeben, und man zieht aus einem der drei Puncte, z. B. aus \(S\), eine willkürliche Linie \(SdD\), welche die beiden Ebenen in den Puncten \(d\) und \(D\) schneidet, und verbindet diese beiden Punkte \(d\) und \(D\) mit den beiden übrigen gegebenen Puncten \(a\), \(A\) durch die Linien \(da\), \(DA\): so ist der Ort des Durchschnittspunctes (\(\alpha\delta\)) dieser beiden Linien eine bestimmte Ebene (\(E\)), welche durch die Durchschnittslinie (\(\beta\gamma\delta\)) der beiden gegebenen Ebenen geht.“ Und umgekehrt:

\NFolio{S1}{5}„Sind drei beliebige Ebenen \(BCD\), \(bcd\) und (\(E\)), die sich in einer geraden Linie (\(\beta\gamma\delta\)) schneiden, nebst zwei beliebigen Puncten \(A\), \(a\) gegeben, und man zieht aus einem willkürlichen Puncte (\(\alpha\delta\)) der einen Ebene (\(E\)), durch die beiden gegebenen Puncte zwei Linien, welche die beiden übrigen Ebenen in den Puncten \(D\), \(d\) schneiden: so liegen diese beiden Puncte \(D\), \(d\) immer mit einem und demselben Puncte \(S\) in einer geraden Linie, und es liegt dieser Punct \(S\) zugleich mit den beiden gegebenen Puncten \(A\), \(a\) in einer geraden Linie; oder:

„Nimmt man in der Ebene (\(E\)) eine willkürliche Linie (\(\alpha\gamma\delta\)) an, legt durch dieselbe und durch die beiden gegebenen Puncte (\(A\), \(a\)) zwei Ebenen, welche die beiden übrigen gegebenen Ebenen \(BCD\), \(bcd\), in den Linien \(DC\), \(dc\) schneiden: so liegen diese beiden Durchschnittslinien in einer Ebene, und diese Ebene geht immer durch einen bestimmten Punct \(S\), welcher mit den beiden gegebenen Puncten (\(A\), \(a\)) in einer geraden Linie liegt.“

\Head{\SecKey{I1-s4}4.}
Hieraus folgt weiter, dass der obige Satz \Go{or-I1-s2}{No. 2} noch allgemeiner Statt findet, nämlich, dass er nicht blos für zwei viereckige Körper, sondern für je zwei vielseitige Pyramiden gilt; man schliesst hieraus folgenden Satz:

„Treffen die geraden Linien, welche die Eckpuncte irgend zweier \(n\) seitigen Pyramiden paarweise verbinden, in einem und demselben Puncte \(S\) zusammen, so liegen die Durchschnittslinien der entsprechenden Seitenflächen der beiden Körper, so wie auch die Durchschnittspuncte der entsprechenden Kanten, (diese Durchschnittspuncte liegen in jenen Durchschnittslinien) zusammen in einer und derselben Ebene.“ Und umgekehrt:

„Liegen die Durchschnittslinien, in welchen die Seitenflächen zweier \(n\) seitigen Pyramiden, paarweise genommen, einander schneiden, oder liegen die Durchschnittspuncte, in welchen die paarweise genommenen Kanten zweier \(n\) seitigen Pyramiden einander schneiden, zusammen in einer und derselben Ebene: so treffen sich die geraden Linien, welche die entsprechenden Ecken der beiden Körper paarweise verbinden, in einem und demselben Puncte \(S\).“

\Head{\SecKey{I1-s5}5.}
Man kann die obigen Sätze auch mit anderen Worten wie folgt ausdrücken:

„Sind \(A\), \(a\) die Scheitel zweier beliebigen gegebenen Kegel (vom \(n^{\text{ten}}\) Grade), deren Grundflächen in den Ebenen \(BCD\), \(bcd\) liegen, und liegen die beiden Grundflächen ausserdem in einem Kegel, dessen Scheitel \(S\) mit den Scheiteln \(A\), \(a\) der gegebenen Kegel in einer geraden Linie liegt: so schneiden sich die beiden gegebenen Kegel (über ihre Grundflächen hinaus verlängert, wenn es erforderlich ist) in einer ebenen Curve, deren Ebene (\(E\)) durch die Durchschnittslinie (\(\beta\gamma\delta\)) der Grundflächen der beiden gegebenen Kegel geht.“ Oder was dasselbe ist:

\NFolio{S1}{6}„Liegen die Scheitel \(S\), \(a\), \(A\) dreier Kegel (\(n^{\text{ten}}\) Grades) in einer geraden Linie \(SaA\), und schneiden irgend zwei dieser Kegel den dritten in zwei ebenen Curven: so schneiden auch diese beiden Kegel einander in einer ebenen Curve, und die Ebenen dieser drei Durchschnitts-Curven schneiden sich zusammen in einer und derselben geraden Linie.“ Und umgekehrt:

„Schneiden sich die Mantelflächen irgend zweier gegebenen Kegel (\(n^{\text{ten}}\) Grades) in einer ebenen Curve, deren Ebene zugleich durch die Durchschnittslinie der beiden Grundflächen der Kegel geht: so liegen die beiden Grundflächen der gegebenen Kegel zusammen in einem dritten Kegel, dessen Scheitel mit den Scheiteln der beiden gegebenen Kegel in einer geraden Linie liegt.“ Oder was auf dasselbe hinauskommt:

„Schneiden irgend zwei gegebene Kegel (\(A\), \(a\)) einander in einer ebenen Curve, und man nimmt in der Ebene (\(E\)) dieser Curve eine willkürliche Linie (\(\beta\gamma\delta\)) an, legt durch diese Linie zwei willkürliche Ebenen, welche die gegebenen Kegel respective in zwei ebenen Curven schneiden: so liegen diese beiden letzten Curven immer zusammen in einem Kegel, dessen Scheitel \(S\) stets in der geraden Linie (\(Aa\)) liegt, welche durch die Scheitel der beiden gegebenen Kegel geht“.

\Head{\SecKey{I1-s6}6.}
Da man einen Cylinder als einen Kegel ansehen kann, dessen Scheitel in unendlicher Entfernung liegt, so gelten die obigen Sätze in gleichem Sinne auch für Cylinder und lauten in diesem speziellen Falle wie folgt:

„Sind die Kanten dreier gegebenen Cylinder (\(n^{\text{ten}}\) Grades) mit einer Ebene parallel, und schneidet jeder von zwei derselben den dritten in einer ebenen Curve: so schneiden sich auch diese beiden Cylinder in einer ebenen Curve, und es schneiden sich die Ebenen dieser drei genannten Curven in einer und derselben geraden Linie.“ Und umgekehrt:

„Schneiden zwei beliebige Cylinder (\(n^{\text{ten}}\) Grades) einander in einer ebenen Curve, und man nimmt in der Ebene (\(E\)) dieser Curve eine willkürliche Linie (\(\beta\gamma\delta\)) an, und legt durch diese Linie zwei willkürliche Ebenen, welche die gegebenen Cylinder respective in zwei ebenen Curven schneiden: so liegen diese beiden letztgenannten Curven zusammen in einem dritten Cylinder und die Kanten desselben, nebst den Kanten der beiden gegebenen Cylinder, sind stets mit einer und derselben Ebene parallel.“

\Head{\SecKey{I1-s7}7.}
Ein anderer besonderer Fall ist derjenige, wo man die vorhin betrachteten Kegel auf den zweiten Grad beschränkt. In diesem Falle finden bei den obigen Betrachtungen noch verschiedene interessante Umstände Statt.

Zuerst kann nämlich bemerkt werden:

\NFolio{S1}{7}I. „Berührt von zwei Kegeln vom zweiten Grade jeder beide Flächen eines und desselben Flächenwinkels: so schneiden diese beiden Kegel einander in zwei ebenen Curven (zweiten Grades).“

Denn man stelle sich zwei Kegel \(A\), \(a\) und zwei Ebenen \(E\), \(e\) von denen jede jene beiden Kegel berührt, vor: so berührt z. B. die Ebene \(E\) jeden der beiden Kegel \(A\), \(a\) in einer geraden Linie; und in dem Puncte \(P\), in welchem diese beiden Linien sich schneiden, berührt sie beide Kegel zugleich: eben so berührt die andere Ebene \(e\) beide Kegel zugleich, in einem Puncte \(p\). Man denke sich ferner durch diese beiden Puncte \(P\), \(p\) und durch irgend einen Punct \(q\), welcher im Durchschnitte der beiden Kegelflächen liegt, eine Ebene \(E_1\) gelegt: so wird diese Ebene \(E_1\) von den beiden Kegelflächen \(A\), \(a\) in zwei Curven zweiten Grades \(C\), \(c\), und von den beiden Ebenen \(E\), \(e\) in zwei geraden Linien \(L\), \(l\) geschnitten, und es berührt nothwendig die Linie \(L\) beide Curven \(C\), \(c\) zugleich, in dem Puncte \(P\), so wie die Linie \(l\) dieselben zugleich in dem Punkte \(p\) berührt, und nothwendiger Weise gehen auch beide Curven \(C\), \(c\) durch den Punct \(q\). Da es aber bekanntlich unmöglich ist, dass zwei Curven vom zweiten Grade \(C\), \(c\), einander in zwei Puncten \(P\), \(p\) berühren und ausserdem noch in einem Puncte \(q\) schneiden, so folgt, dass die beiden vorausgesetzten Curven \(C\), \(c\) ein und dieselbe Curve sind, in welcher die beiden Kegelflächen \(A\), \(a\) sich scheiden\Sic{1}.

Da aber, wie sich aus der Anschauung ergiebt, der Durchschnitt der beiden Kegelflächen aus zwei Theilen besteht, so ist jeder derselben eine ebene Curve, und daher schneiden sich die beiden Kegel \(A\), \(a\) unter den vorausgesetzten Bedingungen, in zwei ebenen Curven zweiten Grades.

Aus dem vorliegenden Satze folgt unmittelbar der nachstehende:

II. „Wenn irgend zwei Kegel vom zweiten Grade einander in einer ebenen Curve \(C\) schneiden, so schneiden sie einander, im Allgemeinen, noch in einer zweiten ebenen Curve.“

Denn wenn zwei Kegel vom zweiten Grade einander in einer ebenen Curve \(C\) schneiden, so kann man im Allgemeinen durch die Linie, welche die Scheitel der Kegel verbindet, immer zwei Ebenen legen, von denen jede die genannte ebene Durchschnitts-Curve \(C\), und somit beide Kegel berührt, wodurch also die Wahrheit des gegenwärtigen Satzes unmittelbar aus dem vorigen Satze folgt. Geht aber die Linie, welche die Scheitel der Kegel verbindet, durch den von der genannten Curve \(C\) eingeschlossenen Raum, so dass keine Ebene beide Kegel zugleich berühren kann, so kann der vorliegende Satz dennoch auf ebenso einfache Weise, durch Hülfe der harmonischen Proportion, ganz allgemein bewiesen werden, welches wir im Zusammenhange mit andern ähnlichen Betrachtungen, an einem anderen Orte zeigen werden.

Hieraus folgt, dass wenn die in den Sätzen \Go{or-I1-s5}{No. 5} vorkommenden drei Kegel vom zweiten Grade sind: so schneiden sie sich, unter den dortigen \NFolio{S1}{8}Bedingungen, paarweise in sechs ebenen Curven. Um bei den weiteren Folgerungen aus diesen Sätzen der Einbildungskraft zu Hülfe zu kommen, nehme man an: \Go{or-fig-I1.3}{Fig. 3} sei der Schnitt einer Ebene mit drei Kegeln vom zweiten Grade, deren Scheitel in einer geraden Linie liegen, und welche einander in sechs ebenen Curven schneiden: nämlich \(S\), \(a\), \(A\) seien die Scheitel, und die drei Winkel \(BSE\), \(\beta a\delta\), \(\beta A\varepsilon\) seien die Durchschnitte der Ebene mit den drei Kegeln: so gehen die Ebenen der beiden Curven, in welchen die beiden Kegel \(S\) und \(a\) einander schneiden, durch die beiden Linien \(bc\) und \(de\); eben so gehen die Ebenen der beiden Curven, in welchen sich die beiden Kegel \(S\) und \(A\) schneiden, durch die beiden Linien \(BC\) und \(DE\); desgleichen gehen die Ebenen der beiden Curven, in welchen sich die Kegel \(a\) und \(A\) schneiden, durch die Linien \(\beta\gamma\) und \(\delta\varepsilon\).

\Figs{\OneFig{I1.3}{3}}
Nun schneiden sich, zufolge des obigen Satzes (\Go{or-I1-s5}{No. 5}), die drei Ebenen \(bc\), \(BC\) und \(\beta\gamma\) (d. h. die oben genannten Ebenen, welche respective durch die in der Figur verzeichneten Linien \(bc\), \(BC\) und \(\beta\gamma\) gehen) in einer Linie \(L_1\) (welche die Ebene der Figur in dem Puncte \(L_1\) schneidet); nach demselben Satze schneiden ferner auch die drei Ebenen \(bc\), \(DE\) und \(\varepsilon\delta\) einander in einer Linie \(L_2\), desgleichen die drei Ebenen \(de\), \(BC\) und \(\delta\varepsilon\) in einer geraden Linie \(L_3\), und eben so schneiden die drei Ebenen \(ed\), \(ED\) und \(\beta\gamma\) einander in einer geraden Linie \(L_4\).

Bemerkt man ferner, dass, wenn z. B. die beiden Linien \(L_1\), \(L_2\), welche in einerlei Ebene \(bc\) liegen, sich in einem Puncte \(P\) treffen, alsdann nothwendig die fünf Ebenen \(bc\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\) durch diesen nämlichen Punct \(P\) gehen, und dass daher nothwendig auch die sechste Ebene \(de\), so wie auch die beiden übrigen Linien \(L_3\), \(L_4\) durch denselben Punct \(P\) gehen: so schliesst man daraus, dass die sechs Ebenen \(bc\), \(de\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\), so wie auch die vier Linien \(L_1\), \(L_2\), \(L_3\), \(L_4\) im Allgemeinen immer in einem und demselben Puncte \(P\) zusammentreffen, und nur in dem besonderen Falle, wo dieser Punct sich ins Unendliche entfernt, mit einer und derselben geraden Linie parallel sind.

Aus allen diesem zusammengenommen zieht man folgenden Satz\Fn{In Bezug auf die Durchschnittsfigur schliesst man daraus den folgenden Satz: \NPar „Liegen die Scheitel \(S\), \(a\), \(A\) dreier geradliniger Winkel \(BSE\), \(\beta a\delta\), \(\beta A\varepsilon\), welche in einerlei Ebene liegen, in einer geraden Linie \(SaA\): so schneiden sich von den sechs Diagonalen \(bc\), \(de\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\) der drei Vierecke \(bdce\), \(BDCE\), \(\beta\delta\gamma\varepsilon\), welche jene Winkel paarweise mit einander bilden, vier Mal drei in einem Puncte, nämlich in den vier Puncten \(L_1\), \(L_2\), \(L_3\), \(L_4\).“}:

III. „Liegen die Scheitel \(S\), \(a\), \(A\) dreier gegebenen Kegel \(BSE\), \(\beta a\delta\), \(\beta A\varepsilon\) vom zweiten Grade, welche einander in ebenen Curven schneiden, in einer geraden Linie \(SaA\): so schneiden sich von den sechs Ebenen (\(bc\), \(de\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\)) der sechs Durchschnitts-Curven, vier Mal drei in einer geraden Linie (\(L_1\), \(L_2\), \(L_3\), \(L_4\)), und alle sechs Ebenen, so wie \NFolio{S1}{9}auch diese vier Linien \(L_1\), \(L_2\), \(L_3\), \(L_4\), schneiden einander, zusammen in einem und demselben Puncte \(P\) (oder sind zusammen mit einer und derselben geraden Linie parallel).“

\Head{\SecKey{I1-s8}8.}
Die in dem Vorliegenden (\Go{or-I1-s7}{No. 7}) enthaltenen Sätze über die Kegel vom zweiten Grade, sind nur spezielle Fälle von folgenden allgemeinern Sätzen über die Flächen vom zweiten Grade überhaupt, welche wir ohne Beweis hinzufügen, und welche an einem anderen Orte, durch eben so einfache geometrische Betrachtungen \Sp{bewiesen} werden sollen.

I. „Wenn zwei beliebige Flächen zweiten Grades einander in einer ebenen Curve schneiden: so schneiden sie sich im Allgemeinen noch in einer zweiten ebenen Curve.“ (II. Satz \Go{or-I1-s7}{No. 7}.)

II. „Zieht man aus einem Puncte \(S\) alle möglichen geraden Linien, welche eine gegebene Fläche vom zweiten Grade berühren, so liegen alle diese Linien in einer Kegelfläche zweiten Grades, und alle zusammen berühren die gegebene Fläche in einer ebenen Curve vom zweiten Grade.“

Oder mit andern Worten:

„Legt man an eine gegebene Fläche zweiten Grades, aus einem ausserhalb derselben beliebig angenommenen Puncte \(S\), einen Berührungskegel an dieselbe, so ist dieser Kegel vom zweiten Grade, und berührt die gegebene Fläche in einer ebenen Curve vom zweiten Grade.“

III. „Berühren zwei beliebige Flächen vom zweiten Grade einander in mehr als zwei Puncten: so berühren sie einander in einer ebenen Curve vom zweiten Grade.“

IV. „Berühren zwei beliebige Flächen vom zweiten Grade eine dritte solche Fläche in ebenen Curven: so schneiden sie sich in ebenen Curven.“

Da zwei Ebenen zusammengenommen als eine Fläche vom zweiten Grade zu betrachten sind, so ist der erste Satz \Go{or-I1-s7}{No. 7}. ein spezieller Fall des gegenwärtigen. Ein anderer spezieller Fall ist folgender:

„Jede zwei Cylinder vom zweiten Grade, welche zugleich entweder zwischen oder ausserhalb von zwei parallelen Ebenen liegen, (also elliptische oder hyperbolische Cylinder sind) und diese Ebenen berühren, schneiden einander in zwei ebenen Curven vom zweiten Grade.“

V. „Zwei beliebige ebene Curven, welche in einer und derselben Fläche zweiten Grades liegen, bestimmen zusammen zwei Kegel vom zweiten Grade, d. h., die beiden Curven liegen zugleich in zwei bestimmten Kegeln zweiten Grades.“ Oder mit anderen Worten: „Bewegt man eine Ebene, welche zwei ebene Curven berührt, die in einer und derselben Fläche zweiten Grades liegen, so dass sie die beiden Curven immerfort berührt: so geht diese Ebene immer durch einen bestimmten Punct \(S\), und dieser Punct \(S\) ist der Scheitel eines Kegels (zweiten Grades), welcher durch die beiden genannten Curven geht, und welcher stets von der Ebene berührt wird.“ Da aber die \NFolio{S1}{10}Ebene auf zwei verschiedene Arten an die beiden Curven gelegt werden kann, so liegen die beiden Curven zugleich in zwei bestimmten Kegeln.

Insbesondere folgt hieraus:

„Macht man in irgend einem gegebenen Kegel zweiten Grades zwei beliebige ebene Schnitte: so liegen die beiden Durchschnitts-Curven zugleich in einem anderen Kegel vom zweiten Grade.“

Ferner kann aus dem obigen Satze der folgende abgeleitet werden:

„Legt man durch einen willkürlichen Punct \(P\), in einer Fläche vom zweiten Grade eine Berührungsebene (\(E\)), und ferner aus demselben Punct \(P\), durch beliebige ebene Curven, welche in der Fläche liegen, Kegel: so schneidet jede Ebene, welche mit der genannten Berührungsebene (\(E\)) parallel ist, alle diese Kegel (sammt der gegebenen Fläche) in ähnlichen Curven zweiten Grades.“ Oder mit andern Worten:

„Projizirt man aus einem willkürlichen Puncte \(P\), der in einer gegebenen Fläche vom zweiten Grade liegt, beliebige ebene Curven, welche in derselben Fläche liegen, auf eine Ebene, welche mit der in dem Punct \(P\) an die Fläche gelegten Berührungsebene parallel ist: so sind die Projectionen sämmtlich ähnliche Curven vom zweiten Grade.“

VI. „Wenn von drei beliebigen gegebenen Flächen zweiten Grades, je zwei einander in ebenen Curven schneiden: so schneiden sich von den sechs Ebenen dieser sechs Durchschnitts-Curven [je zwei Flächen schneiden einander in zwei ebenen Curven (I.)], vier Mal drei in einer geraden Linie, und alle sechs Ebenen, oder diese vier geraden Linien schneiden sich zusammen in einem und demselben Puncte \(P\).“

Der Beweis dieses Satzes folgt aus (V. und \Go{or-I1-s7}{No. 7}. III.).

Aus dem vorliegenden Satze kann leicht der folgende abgeleitet werden.

VII. „Wenn in einer Ebene irgend zwei beliebige Curven zweiten Grades gegeben sind, und man legt durch jede derselben eine willkürliche Fläche zweiten Grades, jedoch so, dass die beiden Flächen einander in zwei ebenen Curven schneiden: so schneiden die Ebenen dieser beiden Durchschnitts-Curven die gegebene Ebene in zwei constanten Linien \(L\), \(l\).“

Diese beiden Linien \(L\), \(l\) haben in Bezug auf die beiden gegebenen Curven eine der merkwürdigsten Eigenschaften zweier beliebigen Kegelschnitte in einerlei Ebene. Nimmt man nämlich in einer der beiden Linien \(L\), \(l\) (z. B. \Go{or-fig-I1.4}{Fig. 4}.) einen willkürlichen Punct \(P\) an, legt aus diesem Punct an jede der beiden gegebenen Curven, zwei Tangenten, welche die Curven in den vier Puncten \(A\), \(B\) und \(a\), \(b\) berühren, verbindet ferner diese vier Puncte \(A\), \(B\), \(a\), \(b\) paarweise durch sechs gerade Linien, von denen sich \(Aa\) und \(Bb\) in einem Puncte \(S\), \(Ab\) und \(Ba\) in einem Puncte \(T\), und \(AB\) und \(ab\) in einem Puncte \(Q\) schneiden: so bleiben die Puncte \(S\) und \(T\) constant, wie auch der angenommene Punct \(P\) unter der festgesetzten Bedingung seine Lage ändert; dagegen ist der Ort des Puncts \(Q\), dieselbe \NFolio{S1}{11}gerade Linie \(L\) oder \(l\), in welcher sich der Punct \(P\) befindet. Liegt der Punct \(P\) im Durchschnitt (\(D\)) der beiden Linien \(L\), \(l\): so liegen die vier Berührungspuncte \(A_1\), \(B_1\), \(a_1\), \(b_1\), der aus demselben an beide Curven gelegten Tangenten, in einer geraden Linie, welche durch die beiden Puncte \(S\) und \(T\) geht; diese Eigenschaft kommt nur diesem Punct \(D\) zu.

\Figs{\OneFig{I1.4}{4}}
Ferner: Legt man die vier gemeinschaftlichen Tangenten an die beiden gegebenen Curven (d. h., diejenigen vier geraden Linien, von welchen jede beide Curven zugleich berührt): so schneiden sich zwei derselben in dem genannten Puncte \(S\) und die beiden übrigen in dem Puncte \(T\). Demnach kann mit Hülfe der beiden Linien \(L\), \(l\) die Aufgabe:

„An zwei gegebene, in einerlei Ebene liegende Kegelschnitte eine gemeinschaftliche Tangente zu legen,“ leicht gelöst werden, eine Aufgabe, welche meines Wissens bis jetzt noch nicht gelöst ist.

Endlich kann noch hinzugefügt werden, dass, im Fall die gegebenen Curven einander in vier Puncten \(A\), \(B\), \(C\), \(D\) schneiden, drei Systeme von zwei solchen zusammengehörigen Linien \(L\), \(l\) vorhanden sind. Nämlich jede zwei von den sechs gemeinschaftlichen Sehnen der beiden Curven, welche zusammen durch alle vier Schneidepuncte \(A\), \(B\), \(C\), \(D\) gehen (also \(AB\) und \(CD\), \(AC\) und \(BD\), \(AD\) und \(BC\)) sind ein solches Linien-Paar \(L\), \(l\).

VIII. „Der Ort des Scheitels eines geraden Kegels vom zweiten Grade, welcher eine der Grösse und Lage nach gegebene Fläche vom zweiten Grade in einer ebenen Curve berührt: ist eine ebene Curve vom zweiten Grade.“

Ist z. B. die gegebene Fläche ein Ellipsoïd: so ist der Ort des Scheitels desjenigen geraden Kegels, welcher diese Fläche in einer ebenen Curve berührt, eine Hyperbel. Diese Hyperbel hat folgende merkwürdige Beziehungen zu dem Ellipsoïd:

\(\alpha\). Die Hyperbel liegt in der Ebene (\(AC\)) der kleinsten (\(C\)) und grössten Axe (\(A\)) des Ellipsoïds; ihre Hauptaxe liegt in der grössten Axe (\(A\)) des Ellipsoïds, und ihr Mittelpunct fällt mit dem Mittelpunct des Ellipsoïds zusammen.

\(\beta\). Die Axen der Hyperbel sind der Grösse nach gleich den Excentricitäten derjenigen beiden Ellipsen, in welchen die beiden Ebenen der Axen (\(AB\)), (\(BC\)) das Ellipsoïd schneiden. Sind also \(a\), \(b\), \(c\) die halben Axen des Ellipsoïds, so ist die Gleichung der Hyperbel:
\[(a^{2}-b^{2})z^{2}-(b^{2}-c^{2})x^{2} = -(a^{2}-b^{2})(b^{2}-c^{2}),\]
wo die Coordinaten \(x\), \(z\) respective mit den Axen \(A\), \(C\) des Ellipsoïds parallel sind.

\(\gamma\). Die Hyperbel schneidet die Oberfläche des Ellipsoïds in denjenigen vier Puncten, in welchen diese Fläche von vier Ebenen berührt wird, die mit Ebenen parallel sind, welche das Ellipsoïd in Kreisen schneiden.

Eine andere sehr merkwürdige Eigenschaft dieser vier Puncte, in welchen die Hyperbel die Oberfläche des Ellipsoïds schneidet, und welche \NFolio{S1}{12}\Name{Monge} „\emph{Ombilics}“ nennt, wird von ihm bewiesen (\emph{Application de l'Analyse à la Géométrie} § XVI. \emph{p.} 121).

Ein gegebenes Ellipsoïd kann also nur von zwei geraden Cylindern (zweiten Grades) in ebenen Curven berührt werden; die Axen dieser beiden Cylinder bilden die Asymptoten der genannten Hyperbel.

IX. Bekanntlich bestimmt jeder Kreis, in der Oberfläche einer Kugel, mit deren Mittelpunct zusammen, einen geraden Kegel; und umgekehrt: jeder gerade Kegel, dessen Scheitel im Mittelpuncte einer Kugel liegt, schneidet die Fläche der Kugel in zwei Kreisen. Dieser Satz findet aber nicht bei der Kugel allein, sondern allgemeiner, wie folgt, Statt.

„Dreht man irgend eine Curve vom zweiten Grade um ihre Hauptaxe (in welcher die Brennpuncte liegen), so beschreibt sie eine Fläche zweiten Grades, welche mit der beschreibenden Curve einerlei Brennpuncte hat, und jede beliebige ebene Curve, welche in dieser Fläche liegt, bestimmt mit jedem der beiden Brennpuncte einen geraden Kegel. Umgekehrt: jeder gerade Kegel, dessen Scheitel in einem der beiden Brennpuncte liegt, schneidet die genannte Fläche in zwei ebenen Curven.“

Ist die erzeugende Curve eine Parabel, so ist einer ihrer Brennpuncte unendlich weit entfernt. Jede ebene Curve also, welche man in diesem Falle in der genannten Fläche annimmt, liegt in einem geraden Cylinder (zweiten Grades), dessen Axe mit der Drehaxe parallel ist; und umgekehrt: jeder gerade Cylinder zweiten Grades, dessen Axe mit der Drehaxe parallel ist, schneidet die genannte Fläche in einer ebenen Curve.

X. „Sind zwei Ebenen der Lage nach, und ist in der einen eine Curve vom zweiten Grade der Lage und Grösse nach gegeben: so ist der Ort des Scheitels desjenigen Kegels \(k\) vom zweiten Grade, welcher durch diese Curve geht, und dessen Schnitt mit der andern Ebene ein Kreis ist, eine ebene Curve vom zweiten Grade.“

Ist z. B. die gegebene Curve eine Ellipse, so ist der Ort des Scheitels des genannten Kegels \(k\) eine Hyperbel; und umgekehrt: ist die gegebene Curve eine Hyperbel, so ist der Ort des Scheitels des Kegels \(k\) eine Ellipse; und ist endlich die gegebene Curve eine Parabel, so ist auch der Ort des Scheitels des Kegels \(k\) eine Parabel.

Ferner ist hierbei noch Folgendes zu bemerken:

„Die Mittelpuncte \(m\), \(M \ldots\) der Kreise \(m\), \(M \ldots\) (\Go{or-fig-I1.5}{Fig. 5}), in welchen der genannte Kegel \(k\) die zweite Ebene schneidet, liegen immer in einer geraden Linie \(AD\), welche auf der Durchschnittslinie \(PD\) der beiden gegebenen Ebenen (\(ADP\), \(EDP\)) senkrecht steht; und legt man aus irgend einem Puncte \(P\) der Durchschnittslinie \(PD\), Tangenten \(Pn\), \(PN\) an die Kreise \(m\), \(M \ldots\), so sind alle diese Tangenten einander gleich, d. h.
\[Pn = PN = \ldots\text{“}\]

\Figs{\OneFig{I1.5}{5}}
\NFolio{S1}{13}„Legt man an die gegebene Curve (\(C\)) zwei Tangenten \(BB_1\), \(bb_1\), welche mit der Durchschnittslinie \(DP\) der beiden gegebenen Ebenen parallel sind: so bestimmen die beiden Berührungspuncte \(B\), \(b\) dieser Tangenten einen Durchmesser \(Bb\), welcher mit der vorhin genannten Linie \(AD\), in dem Puncte \(D\) zusammentrifft. Die genannte Curve, welche der Ort des Scheitels des Kegels \(k\) ist, liegt immer in der Ebene \(ADE\) und hat mit der gegebenen Curve (\(C\)) den Durchmesser \(Bb\) gemein.

XI. „Sind zwei Ebenen der Lage nach, und ist in der einen eine beliebige Curve (\(C\)) vom zweiten Grade, der Lage und Grösse nach gegeben: so ist der Ort des Scheitels desjenigen Kegels (\(K\)), welcher durch diese Curve geht, und dessen Schnitt mit der anderen Ebene eine gleichseitige Hyperbel ist, eine Fläche (\(F\)) vom zweiten Grade.“ Nämlich:

\(a\)) Ist die gegebene Curve \(C\) eine Ellipse: so ist die Fläche \(F\) die Oberfläche eines Ellipsoïds, welches mit der gegebenen Ellipse einerlei Mittelpunct hat.

\(b\)) Ist (\(C\)) eine Hyperbel, so ist (\(F\)) eine hyperbolische Fläche zweiten Grades, und zwar:

\(\alpha\)) Wenn die Durchschnittslinie (\(PD\)) der beiden gegebenen Ebenen nur einen (oder gar keinen) Zweig der gegebenen Hyperbel (\(C\)) schneidet: so ist die Fläche (\(F\)) eine zweitheilige hyperbolische Fläche zweiten Grades (\emph{hyperboloïde à deux nappes}).

\(\beta\)) Wenn die genannte Durchschnittslinie (\(PD\)) beide Zweige der gegebenen Hyperbel schneidet: so ist die Fläche (\(F\)) eine einfache hyperbolische Fläche zweiten Grades (\emph{hyperboloïde à une nappe}).

\(c\)) Ist (\(C\)) eine Parabel, so ist (\(F\)) eine elliptisch-parabolische Fläche zweiten Grades (\emph{paraboloïde elliptique}).

\(d\)) Sind (\(C\)) zwei sich schneidende gerade Linien (welche zusammen als eine Hyperbel betrachtet werden können): so ist (\(F\)) eine Kegelfläche zweiten Grades.

\(e\)) Sind (\(C\)) zwei parallele gerade Linien: so ist \(F\) die Fläche eines elliptischen Cylinders.

In den beiden letzteren Fällen (\(d\) und \(e\)) treten aber an die Stelle der verlangten gleichseitigen Hyperbel zwei sich rechtwinklig schneidende gerade Linien, welche als eine gleichseitige Hyperbel betrachtet werden können.

Die so eben genannten Flächen zweiten Grades sind diejenigen, welche von einer Ebene in einem Kreise geschnitten werden können; und zwar wird in jedem der obigen Fälle die Fläche (\(F\)) von einer Ebene, welche mit der zweiten gegebenen Ebene (\(ADP\)) parallel ist, in einem Kreise geschnitten.

Es kann bei dieser Gelegenheit noch bemerkt werden, dass nicht jede Fläche zweiten Grades durch eine Ebene in einem Kreise geschnitten, oder \NFolio{S1}{14}wie man sagt, durch Bewegung eines (veränderlichen) Kreises erzeugt werden kann. Ausser dem hyperbolischen und parabolischen Cylinder und dem Systeme zweier Ebenen ist hiervon die hyperbolisch-parabolische Fläche zweiten Grades (\emph{paraboloïde hyperbolique}) ausgenommen, ungeachtet \Name{Biot} in seinem Werke „\emph{Essai de Géométrie analytique}“, S. 271 diese Fläche nicht ausschliesst und ungeachtet \Name{Monge} in seinem Werke „\emph{Application de l'Analyse à la Géométrie}“ S. 45 ausdrücklich sagt, dass auch diese Fläche durch die Bewegung eines veränderlichen Kreises erzeugt werden könne. Unsere Behauptung lässt sich in Kürze, wie folgt, begründen.

Die Gleichung der genannten Fläche (für rechtwinklige Coordinaten) ist bekanntlich
\[Pz^{2}-py^{2} = -pPx. \tag{A}\]
Wird die Fläche (A) von einer beliebigen Ebene, welche durch die Gleichung
\[x = ay+bz+c \tag{B}\]
gegeben ist, geschnitten: so ist die Projection der Durchschnitts-Curve auf die Ebene der (\(yz\))
\[Pz^{2}-py^{2} = -pP(ay+bz+c), \tag{C}\]
welches, da \(z^{2}\) und \(y^{2}\) verschiedene Zeichen haben, die Gleichung der Hyperbel ist. Mithin ist auch die Durchschnitts-Curve selbst eine Hyperbel. Es ist klar, dass die Curve (C) und also auch die Durchschnitts-Curve immer eine Hyperbel ist, wenn man in der Gleichung (B) der schneidenden Ebene entweder \(y\) oder \(z\) oder \(y\) und \(z\) gleich \(0\) setzt, d. h. wenn die schneidende Ebene (B) entweder mit \(y\), oder mit \(z\), oder mit \(y\) und \(z\) parallel ist. Nimmt man dagegen an, die schneidende Ebene sei mit \(x\) parallel, so dass ihre Gleichung
\[ay+bz+c = 0 \tag{D}\]
ist, so hat man für die Projection der Durchschnitts-Curve auf die Ebene der (\(xz\))
\[Pz^{2}-p\left(-\frac{bz+c}{a}\right)^{2} = -pPx, \tag{E}\]
welches, wie man sieht, die Gleichung der Parabel ist; und mithin ist auch die Durchschnitts-Curve selbst eine Parabel.

Die Fläche (A) wird demnach von einer Ebene im Allgemeinen in einer Hyperbel (wozu auch zwei gerade Linien gehören) geschnitten, und nur in dem besondern Falle, wo die schneidende Ebene mit der Axe der \(x\) parallel ist, wird die Durchschnitts-Curve eine Parabel.

\Head{\SecKey{I1-s9}9.}
Im vierzehnten Bande (S. 280, 286) der Annalen der Mathematik von \Name{Gergonne} beweisen \Name{Querret} und \Name{Sturm} folgenden Satz:

\NFolio{S1}{15}„Wenn man aus irgend einem Puncte der Peripherie eines Kreises, welcher mit dem um ein gegebenes Dreieck beschriebenen Kreise concentrisch ist, auf die Seiten des Dreiecks Lothe fällt, so ist der Inhalt desjenigen Dreiecks, dessen Scheitel die Fusspuncte dieser Lothe sind, constant.“

Im funfzehnten Bande desselben Werks wird Seite 45 von einem Abonnenten und Seite 250 von \Name{Sturm} der Satz bewiesen:

„Fällt man aus irgend einem Puncte der Peripherie eines Kreises, welcher mit einem gegebenen regelmässigen Polygon einerlei Mittelpunct hat, Lothe auf die Seiten dieses Polygons, so ist der Inhalt desjenigen Polygons, dessen Ecken in den Fusspuncten dieser Lothe liegen, constant“; ein Satz, welchen \Name{Lhuilier} in der \emph{Bibliothèque universelle} (mars 1824 p. 169) bekannt gemacht hat.

Diese beiden Sätze sind aber nur spezielle Fälle des folgenden allgemeineren Satzes:

„Fällt man aus irgend einem, in der Ebene eines beliebigen gegebenen Polygons \(ABCDE\) (\Go{or-fig-I1.6}{Fig. 6}) liegenden Puncte \(P\), Lothe \(PA_1\), \(PB_1\), \(PC_1 \ldots\) auf die Seiten des Polygons, verbindet die Fusspuncte dieser Lothe der Reihe nach durch gerade Linien, wodurch ein in das gegebene eingeschriebenes Polygon \(A_1B_1C_1D_1E_1\) entsteht: so ist, im Fall der Inhalt dieses eingeschriebenen Polygons constant bleiben soll, der Ort des Punctes \(P\) die Peripherie eines Kreises. Der Mittelpunct dieses Kreises ist von dem Inhalte des eingeschriebenen Polygons und von der Lage des ursprünglich angenommenen Punctes \(P\) unabhängig. Er ist, wenn man Kräfte annimmt, die in parallelen Richtungen auf die Ecken des gegebenen Polygons wirken, und sich verhalten wie die Sinusse der respectiven doppelten Winkel des gegebenen Polygons, der Mittelpunct (Schwerpunct) dieser Kräfte.

\Figs{\OneFig{I1.6}{6}}
\Head{\HeadMark{I1-h107}{Beweis}Beweis.}
Man verbinde den Punct \(P\) mit den Eckpuncten des gegebenen Vielecks durch die geraden Linien \(a\), \(b\), \(c\), \(d\), \(e\), so ist z. B.
\[\left\{\begin{aligned} PA_1 &= a.\sin\alpha \text{ und } PE_1 = a.\sin(A-\alpha) \\ AA_1 &= a.\cos\alpha \text{ und } AE_1 = a.\cos(A-\alpha). \end{aligned}\right. \tag{1}\]
Bezeichnet man den Inhalt des Dreiecks \(A_1PE_1\) durch \(\triangle\) und den Inhalt des Vierecks \(AA_1PE_1\) durch \(\square\), so hat man
\[2\triangle = PA_1 \times PE_1.\sin A_1PE_1. \tag{2}\]
\[\square = \frac{AA_1 \times AE_1.\sin A}{2}+\frac{PA_1 \times PE_1}{2}.\sin A_1PE_1. \tag{3}\]
Substituirt man in diese Gleichungen die Werthe von \(PA_1\), \(PE_1\), \(AA_1\), \(AE_1\) aus (1), und bemerkt, dass
\[\sin A = \sin A_1PE_1,\]
weil die Winkel \(A\) und \(A_1PE_1\) zusammen zwei Rechte betragen, und zieht \NFolio{S1}{16}alsdann die Gleichungen (2) und (3) von einander ab, so findet man
\[\left\{\begin{aligned} \square-2\triangle &= \frac{a^{2}.\sin A}{2}[\cos\alpha\cos(A-\alpha)-\sin\alpha\sin(A-\alpha)] \\ &= \frac{a^{2}.\sin A\cos A}{2} = \frac{a^{2}.\sin 2A}{4}. \end{aligned}\right. \tag{4}\]
Eine ähnliche Gleichung findet zwischen dem Viereck \(BB_1PA_1\) und dem Dreieck \(B_1PA_1\), zwischen dem Viereck \(CC_1PB_1\) und dem zugehörigen Dreieck \(C_1PB_1\), u. s. w. Statt. Die Summe aller Vierecke ist aber gleich dem Inhalte des \Sp{gegebenen} Vielecks \(ABCDE\), und die Summe aller Dreiecke ist gleich dem Inhalte des \Sp{eingeschriebenen} Vielecks \(A_1B_1C_1D_1E_1\); bezeichnet man daher den Inhalt des gegebenen Vielecks durch \(J\) und den Inhalt des eingeschriebenen Vielecks durch \(J_1\), so hat man vermöge der Gleichung (4):
\[J-2J_1 = \frac{a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+d^{2}\sin 2D+e^{2}\sin 2E}{4}. \tag{5}\]
Soll nun der Inhalt \(J_1\) des eingeschriebenen Vielecks constant sein, so ist \(J-2J_1\) eine constante Grösse, welche \(K\) sein mag, so dass
\[a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+d^{2}\sin 2D+e^{2}\sin 2E = 4K. \tag{6}\]
In dieser Gleichung sind alle Grössen constant, bis auf \(a\), \(b\), \(c\), \(d\), \(e\), welche die Entfernungen des unbestimmten Puncts \(P\) von den gegebenen Puncten \(A\), \(B\), \(C\), \(D\), \(E\) ausdrücken. Es ist aber bekannt, dass

„wenn in einer Ebene beliebig viele Puncte \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) gegeben sind, und man nimmt in derselben Ebene einen willkürlichen Punct \(P\) an, zieht aus demselben gerade Linien \(a\), \(b\), \(c\), \(d\), \(e\), \(\ldots\) nach jenen gegebenen Puncten, multiplicirt die Quadrate dieser Linien mit beliebigen Grössen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\ldots\), und setzt die Summe dieser Producte constant: dass dann der Ort des angenommenen Puncts \(P\) die Peripherie eines Kreises ist, dessen Mittelpunct in dem gemeinschaftlichen Schwerpunct liegt, wenn man die Grössen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\ldots\) als in den gegebenen Puncten \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) parallel wirkende Kräfte betrachtet.“

Daher folgt nunmehr unmittelbar der obige allgemeine Lehrsatz. Dass die beiden im Anfange angeführten Sätze spezielle Fälle des gegenwärtigen Satzes sind, ist leicht zu sehen.

Berlin, im November 1825.

\selectlanguage{german}\frenchspacing
\UnitStart{I2}{No. 2}{2. Einige geometrische Betrachtungen (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~161--184 and 252--288}
\PaperTitle{\NFolio{S1}{19}Einige geometrische Betrachtungen.}
Die in den nachstehenden Paragraphen angefangenen Betrachtungen enthalten die Grundlage der geometrischen Untersuchung über das \Sp{Schneiden der Kreise}. Es lassen sich daraus die Auflösungen fast aller Aufgaben über das Schneiden und Berühren der Kreise entwickeln, und zwar in den meisten Fällen sehr einfach; auch wird durch sie oft zwischen mehreren Aufgaben, welche auf den ersten Anblick keine Gemeinschaft zu haben scheinen, ein gewisser Zusammenhang sichtbar. Zwei andere, eben so erfolgreiche Gegenstände, besonders in Bezug auf die Curven und Flächen zweiten Grades, auf die sogenannten Porismen und die meisten Sätze, welche man gewöhnlich durch die Theorie der Transversalen zu beweisen pflegt, sind die \Sp{harmonische Proportion} und die \Sp{perspectivische Projection}.

Vor etwa drei Jahren sah sich der Verfasser dieser Abhandlung, zufälliger Weise, zur Beschäftigung mit der Aufgabe: 1) einen Kreis zu beschreiben, welcher drei andere, gegebene Kreise berührt; 2) mit der \Name{Malfatti}'schen Aufgabe (\Go{or-I2-s14}{No. 14}); so wie 3) mit dem XV. Theorem im IV. Buch der \emph{Collect. mathem.} von \Name{Pappus}; und 4) mit verschiedenen Porismen und der rein geometrischen Betrachtung der Curven und Flächen zweiten Grades, angeregt. Den Pappischen Satz kannte er nur ohne Beweis; eben so die \Name{Malfatti}'sche Aufgabe; von der ersten (1) jedoch die \Name{Vieta}'sche geometrische Lösung.

Der Verfasser pflegt in der Regel nicht eher über eine Aufgabe oder über einen Gegenstand weiter nachzulesen, bevor er nicht selbst eine Auflösung oder Sätze darüber gefunden hat, um alsdann seine Resultate mit den schon vorhandenen zu vergleichen.

Dieses fand auch bei den eben genannten Gegenständen Statt; das Bestreben des Verfassers war, z. B. bei den Auflösungen der verschiedenen \NFolio{S1}{20}Aufgaben über Berührung der Kreise, den ihnen zum Grunde liegenden gemeinschaftlichen \Sp{Zusammenhang} zu finden.

Den Satz (\Go{or-I2-s3}{No. 3}), „dass der Ort der gleichen Tangenten zweier gegebenen Kreise eine gerade Linie sei,“ hatte der Verfasser schon bei einer frühern geometrischen Untersuchung gefunden. Die Bedeutung der \Sp{Aehnlichkeitspuncte} (\Go{or-I2-s7}{No. 7}) und der gemeinschaftlichen \Sp{Potenz} (\Go{or-I2-s11}{No. 11}) zweier Kreise, wovon schon bei \Name{Pappus} und \Name{Vieta} sich Spuren finden, lernte er durch ihre, von ihm gefundene vielseitige Anwendbarkeit erkennen. Mittelst der Anwendung dieser drei Sätze offenbarte sich ihm nun der gesuchte Zusammenhang der verschiedenen Aufgaben über Berührung der Kreise, welche er sich vorgelegt hatte, nebst einer Menge damit in Verbindung stehender Sätze.

Als nun der Verfasser seinen Gegenstand einigermassen erschöpft zu haben glaubte, sah er sich auch nach Demjenigen um, was Andere gethan. Er sah, dass die Franzosen nicht nur einen grossen Theil der von ihm gelösten Sätze und Aufgaben schon besitzen, sondern auch bei den Beweisen und Auflösungen sich fast allenthalben derselben Mittel bedient haben, wie er. In Hinsicht der Anwendung der harmonischen Proportion und der perspectivischen Projection auf eine grosse Menge geometrischer Gegenstände (besonders auf die Curven und Flächen zweiten Grades, die Porismen u. s. w.) fand er besonders bei \Name{Poncelet} (\emph{Traité des propriétés projectives des figures}\Fn{Vergl. \Name{Crelle}'s Journal Band I. S. 96.}), sowohl viele seiner Sätze, als auch denselben Gang der Betrachtung.

Für die Versicherung, dass der Verfasser Dasjenige, was die Franzosen in dieser Hinsicht gethan, vorher nicht gekannt habe, hofft er, werden nicht allein diejenigen seiner Bekannten, welche, bei täglichem Umgange mit ihm, die Entstehung und Entwickelung seiner Arbeiten beobachteten, sondern dem Sachkenner wird auch schon die umfassendere, allgemeinere Entwickelungsweise in den Untersuchungen, aus welcher nicht nur alle jene Betrachtungen, sondern auch eine grosse Menge neuer Resultate von selbst hervorgehen, ein Zeugniss ablegen. So hat er z. B. die Untersuchungen über Kreise und Kugeln auf die Weise verallgemeinert, dass die \Sp{Winkel}, unter welchen dieselben sich schneiden, betrachtet werden, so dass die \Sp{Berührung} nur als ein spezieller Fall des Schneidens anzusehen ist, nämlich der, wo der Schneidungswinkel gleich \(0\) oder gleich \(180^{0}\) ist. Und zwar löst er durch Hülfe der in den nachstehenden Paragraphen (I. II. III) entwickelten Lehrsätze nicht allein alle die verschiedenen (Apollonischen) Aufgaben über Berührung der Kreise und der geraden Linien etc., sondern noch weit mehr Aufgaben über das \Sp{Schneiden} der Kreise; wie z. B. folgende:

\NFolio{S1}{21}„Einen Kreis zu beschreiben, welcher drei der Grösse und Lage nach gegebene Kreise \(\mathrm{K}_{1}\), \(\mathrm{K}_{2}\), \(\mathrm{K}_{3}\) respective unter den gegebenen Winkeln \(\alpha_1\), \(\alpha_2\), \(\alpha_3\) schneidet.“

„Einen Kreis zu beschreiben, welcher vier, der Grösse und Lage nach gegebene Kreise unter einerlei Winkel schneidet.“ U. s. w.

Und zwar werden alle diese Aufgaben ebensowohl bei Kreisen, die in einerlei Ebene, als bei Kreisen, die in einerlei Kugelfläche liegen, gelöst. Ferner werden analoge Aufgaben bei Kugeln im Raume gelöst, als z. B.:

„Eine Kugel zu beschreiben, welche vier, der Grösse und Lage nach gegebene Kugeln \(\mathrm{K}_{1}\), \(\mathrm{K}_{2}\), \(\mathrm{K}_{3}\), \(\mathrm{K}_{4}\) respective unter den gegebenen Winkeln \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\) schneidet.“

„Eine Kugel zu beschreiben, welche fünf der Grösse und Lage nach gegebene Kugeln unter einerlei Winkel schneidet.“ U. s. w.

Nach dem frühern Plane des Verfassers sollten seine geometrischen Untersuchungen ein zusammenhängendes Werk ausmachen; allein bei der Ausarbeitung fand sich, dass es zu ausgedehnt werden würde; andererseits war es ihm bis jetzt noch nicht möglich, seinen Untersuchungen ein bestimmtes Ziel zu setzen, weil sich dieselben noch täglich erweitern und auf neue Gegenstände anwenden lassen, so dass bestimmte Schranken der freien Entwickelung des Gegenstandes nur nachtheilig sein würden. Der Verfasser wird daher erst einen Theil davon, welcher

„Das Schneiden (mit Einschluss der \Sp{Berührung}) der Kreise in der Ebene, das Schneiden der Kugeln im Raume, und das Schneiden der Kreise auf der Kugelfläche“

\noindent enthalten soll, Untersuchungen, welche schon vor zwei Jahren beendet waren, und deren Ausarbeitung zum Drucke gegenwärtig beinahe vollendet ist, in einem Bande von etwa 25 bis 30 Bogen, herausgeben, und wenn dieser erste Theil einige Theilnahme findet, die übrigen Untersuchungen nachfolgen lassen.

\ShortRule
\Head{\SecKey{I2-s1}\HeadMark{I2-h128}{§ I. Von der Potenz bei Kreisen, die in einerlei Ebene liegen. 1}§ I. Von der Potenz bei Kreisen, die in einerlei Ebene liegen.\NL 1.}
Wenn die geraden Linien \(Mm\) und \(PG\) (\Go{or-fig-I2.1}{Fig. 1}) auf einander senkrecht stehen: so ist für jeden beliebigen Punct \(P\) des Perpendikels \(PG\), wenn man die Puncte \(m\), \(M\) als gegeben betrachtet:
\[MP^{2}-mP^{2} = MG^{2}-mG^{2},\]
das heisst:

\Figs{\OneFig{I2.1}{1}}
„Der Unterschied der Quadrate der Abstände aller Puncte \(P\) der Senkrechten \(PG\) von zwei gegebenen Puncten \(M\), \(m\) ist eine unveränderliche \NFolio{S1}{22}Grösse, nämlich gleich dem Unterschiede der Quadrate der Abstände \(MG\), \(mG\) der Senkrechten \(PG\) von den gegebenen Puncten \(M\), \(m\).“ Hieraus folgt:

„Dass der geometrische Ort eines Puncts \(P\), für welchen der Unterschied der Quadrate seiner Abstände von zwei gegebenen Puncten \(M\), \(m\) gleich ist einer gegebenen Grösse \(u^{2}\), eine gerade Linie \(PG\) ist, welche auf der die gegebenen Puncte verbindenden Geraden (\(Mm\)) senkrecht steht.“

Bezeichnet man den Abstand der gegebenen Puncte \(Mm\) von einander durch \(a\): so ist
\[MG+mG = a \text{ und } MG^{2}-mG^{2} = u^{2}.\]
Daraus folgt:
\[MG = \frac{a^{2}+u^{2}}{2a} \text{ und } mG = \frac{a^{2}-u^{2}}{2a}.\]

\Head{\SecKey{I2-s2}2.}
In den Lehrbüchern der Geometrie findet man folgenden Satz bewiesen:

„Werden aus einem, in der Ebene eines Kreises \(M\), (\Go{or-fig-I2.2}{Fig. 2}) willkürlich angenommenen Puncte \(P\), gerade Linien \(PAB\), \(PCD \ldots\) gezogen, die den Kreis schneiden: so ist das Product (Rechteck) aus den Abständen des Puncts von den Durchschnittspuncten der schneidenden Linien eine beständige Grösse; d. h. es ist
\[PA \times PB = PC \times PD = \ldots\text{“}\]

\Figs{\OneFig{I2.2}{2}}
Dieses Product, für einen bestimmten Punct, in Bezug auf einen gegebenen Kreis, soll

„\Sp{Potenz des Puncts in Bezug auf den Kreis},“

\noindent oder auch umgekehrt:

„\Sp{Potenz des Kreises in Bezug auf den Punct}\Fn{Die Alten nannten den constanten Inhalt des zwischen der Hyperbel und ihren Asymptoten beschriebenen Parallelogramms, „\Sp{Potenz der Hyperbel}“.}“ heissen.

Ferner wollen wir sagen: Die Potenz eines Puncts, in Bezug auf einen Kreis, sei \Sp{äusserlich} oder \Sp{innerlich}, je nachdem der Punct ausserhalb oder innerhalb des Kreises liegt.

Liegt der Punct \(P\) ausserhalb des Kreises \(M\), (\Go{or-fig-I2.2}{Fig. 2}): so ist seine Potenz gleich dem Quadrat der, aus ihm an den Kreis gelegten, Tangente \(PT\). Die Potenz eines innerhalb des Kreises \(M\) liegenden Puncts \(Q\) (\Go{or-fig-I2.3}{Fig. 3}) ist gleich dem Quadrat der halben kleinsten Sehne \(QC\), durch den gegebenen Punct. Bezeichnet man den Halbmesser \(MT\), \(MC\) des Kreises \(M\) (\Go{or-fig-I2.2}{Fig. 2}, \Go{or-fig-I2.3}{3}) durch \(R\), so ist, vermöge der rechtwinkligen Dreiecke \(MTP\), \NFolio{S1}{23}\(MQC\), die Potenz des ausserhalb des Kreises liegenden Puncts \(P\),
\[PT^{2} = PM^{2}-R^{2},\]
und die Potenz des innerhalb des Kreises liegenden Puncts \(Q\),
\[QC^{2} = R^{2}-MQ^{2}.\]

\Figs{\OneFig{I2.3}{3}}
Hieraus folgt, dass Puncte, welche gleich weit vom Mittelpunct eines Kreises entfernt sind, in Bezug auf ihn gleiche Potenzen haben. Fällt ein Punct in die Peripherie eines Kreises, so ist seine Potenz gleich \(0\); und umgekehrt, jeder Punct, dessen Potenz in Bezug auf einen gegebenen Kreis gleich \(0\) ist, liegt in der Peripherie des Kreises.

\Head{\SecKey{I2-s3}3.}
Wenn \(M\), \(m\) (\Go{or-fig-I2.1}{Fig. 1}) die Mittelpuncte zweier Kreise \(M\), \(m\) sind, deren Radien durch \(R\), \(r\) bezeichnet werden mögen, und \(P\) ist ein Punct, welcher zu beiden Kreisen gleiche und gleichartige, d. h. in Bezug auf beide Kreise zugleich äusserliche oder zugleich innerliche, Potenzen hat, so ist entweder (\Go{or-I2-s2}{No. 2}):
\[MP^{2}-R^{2} = mP^{2}-r^{2}, \tag{a}\]
oder
\[R^{2}-MP^{2} = r^{2}-mP^{2}. \tag{b}\]
Aus Beidem folgt:
\[MP^{2}-mP^{2} = R^{2}-r^{2},\]
d. h.: „Der Unterschied der Quadrate der Abstände des Puncts \(P\) ist unter der vorausgesetzten Bedingung eine unveränderliche Grösse (\(R^{2}-r^{2}\)), nämlich gleich dem Unterschied der Quadrate der Radien der gegebenen Kreise \(M\), \(m\).“

Hieraus folgt nach \Go{or-I2-s1}{No. 1}:

„Dass der Ort eines Puncts \(P\), welcher zu zwei gegebenen Kreisen \(M\), \(m\) gleichartige und gleiche Potenz hat, eine gerade Linie \(PG\) ist, welche auf der Axe \(Mm\) der Kreise senkrecht steht.“

Wegen dieser Eigenschaft der geraden Linie \(PG\) soll dieselbe fortan:

„\Sp{Linie der gleichen Potenzen der Kreise \(M\), \(m\)}“ heissen.

Aus dem Obigen folgen noch die Zusätze, dass:

„Erstlich die gemeinschaftliche Sehne zweier Kreise, und

„Zweitens die Linie, welche zwei Kreise in einem und demselben Punct berührt, zugleich die Linie ihrer gleichen Potenzen ist.“

Da nach \Go{or-I2-s2}{No. 2} die Potenz eines ausserhalb des Kreises liegenden Puncts gleich ist dem Quadrat der Tangente aus dem Puncte an den Kreis, so folgt ferner:

„Dass der geometrische Ort eines Puncts \(P\), aus welchem die Tangenten an zwei gegebene Kreise \(M\), \(m\) einander gleich sind, eine auf der Axe \(Mm\) der Kreise senkrecht stehende gerade Linie \(PG\) ist.“

\NFolio{S1}{24}Beschreibt man mit einer der vier Tangenten aus dem Punct \(P\) an die beiden gegebenen Kreise einen Kreis \(P\), so schneidet derselbe die beiden gegebenen Kreise rechtwinklig, und es folgt ferner:

„Dass der geometrische Ort des Mittelpuncts \(P\) eines Kreises \(P\), welcher zwei gegebene Kreise \(M\), \(m\) rechtwinklig schneidet, eine gerade Linie \(PG\) ist, welche auf der Axe \(Mm\) der gegebenen Kreise senkrecht steht.“

\Head{\SecKey{I2-s4}4.}
Es seien \(M_1\), \(M_2\), \(M_3\) (\Go{or-fig-I2.4}{Fig. 4}) die Mittelpuncte dreier, der Grösse und Lage nach gegebenen Kreise \(M_1\), \(M_2\), \(M_3\). Zu je zwei der gegebenen Kreise gehört nach \Go{or-I2-s3}{No. 3} eine Linie der gleichen Potenzen. Wir wollen diese drei Linien, mittelst der den Kreisen zukommenden Zahlen, und zwar durch \(l(12)\), \(l(13)\), \(l(23)\) bezeichnen, d. h. \(l(12)\) bezeichnet die Linie der gleichen Potenzen der beiden gegebenen Kreise \(M_1\), \(M_2\), u. s. w.

\Figs{\OneFig{I2.4}{4}}
Derjenige Punct, in welchem sich z. B. die beiden Linien \(l(12)\), \(l(13)\) schneiden, und welchen wir durch \(p(123)\) bezeichnen wollen, hat, vermöge der ersten Linie \(l(12)\), zu den beiden Kreisen \(M_1\), \(M_2\), und vermöge der andern Linie \(l(13)\), zu den beiden Kreisen \(M_1\), \(M_3\) gleiche Potenzen; mithin hat er zu allen drei gegebenen Kreisen \(M_1\), \(M_2\), \(M_3\) gleiche Potenzen, und folglich geht auch die dritte Linie \(l(23)\) durch den genannten Punct \(p(123)\). Daraus folgt nachstehender Satz:

„Die drei Linien der gleichen Potenzen, welche zu drei gegebenen Kreisen, paarweise genommen, gehören, schneiden einander in einem und demselben Punct \(p(123)\).“ Wir wollen diesen Punct \(p(123)\) hinfort

„\Sp{Punct der gleichen Potenzen der drei Kreise \(M_1\), \(M_2\), \(M_3\)}“

\noindent nennen.

Liegt der Punct \(p(123)\) ausserhalb der drei gegebenen Kreise \(M_1\), \(M_2\), \(M_3\), so folgt aus \Go{or-I2-s3}{No. 3}, dass die aus ihm an die Kreise gelegten Tangenten einander gleich sind, und dass er in diesem Fall der Mittelpunct eines Kreises ist, welcher die drei gegebenen Kreise rechtwinklig schneidet.

Da nach \Go{or-I2-s3}{No. 3} die gemeinschaftliche Sehne zweier Kreise zugleich die Linie der gleichen Potenzen derselben ist, so folgt ferner:

„Dass wenn drei beliebige Kreise \(M_1\), \(M_2\), \(M_3\) (\Go{or-fig-I2.5}{Fig. 5}) einander schneiden, dass dann die drei Sehnen \(AB\), \(CD\), \(EF\), welche dieselben paarweise mit einander gemein haben, sich in einem und demselben Puncte \(p(123)\), nämlich im Puncte der gleichen Potenzen der drei Kreise schneiden.“ Und:

\Figs{\OneFig{I2.5}{5}}
„dass wenn drei beliebige Kreise einander berühren, alsdann die, in den drei Berührungspuncten an die Kreise gelegten Tangenten, in einem und demselben Punct zusammentreffen.“

Hieraus folgen ferner nachstehende Sätze:

\NFolio{S1}{25}„Werden zwei, der Grösse und Lage nach gegebene Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.6}{Fig. 6}) von irgend einem willkürlichen Kreise \(M_3\) geschnitten, so ist der geometrische Ort des Durchschnittspuncts \(P\) der beiden Sehnen \(EF\), \(CD\), welche der letztere Kreis mit jenen beiden gemein hat, eine gerade Linie, welche auf der Axe \(M_1M_2\) der gegebenen Kreise senkrecht steht.“

\Figs{\OneFig{I2.6}{6}}
Nämlich der Ort des genannten Durchschnittspuncts \(P\) ist die Linie der gleichen Potenzen \(l(12)\) der beiden gegebenen Kreise. Man sieht leicht, wie sich hieraus die Linie der gleichen Potenzen \(l(12)\) zweier gegebenen Kreise \(M_1\), \(M_2\) finden lässt. Ferner:

„Werden zwei der Lage und Grösse nach gegebene Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.7}{Fig. 7}) von irgend einem willkürlichen Kreise \(M_3\) berührt, und man legt in den beiden Berührungspuncten \(A\), \(B\) Tangenten \(AP\), \(BP\) an die Kreise: so ist der geometrische Ort des Durchschnittspuncts \(P\) der beiden Tangenten eine auf der Axe \(M_1M_2\) der gegebenen Kreise senkrecht stehende gerade Linie \(PG\), nämlich die Linie der gleichen Potenzen \(l(12)\) der beiden gegebenen Kreise \(M_1\), \(M_2\).“

\Figs{\OneFig{I2.7}{7}}
Durch Umkehrung dieses letzten Satzes folgen nachstehende Sätze:

„Legt man aus einem in der Linie der gleichen Potenzen (\(PG\)) zweier gegebenen Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.7}{Fig. 7}) willkürlich angenommenen Puncte \(P\) an jeden Kreis eine Tangente: so berühren diese Tangenten die Kreise in zwei Puncten, in welchen sie auch von einem bestimmten Kreise berührt werden können.“ Legt man also aus dem Puncte \(P\) die vier Tangenten \(PA\), \(PB\), \(PC\), \(PD\), welche die beiden gegebenen Kreise \(M_1\), \(M_2\) in den Puncten \(A\), \(B\), \(C\), \(D\) berühren: so können die Kreise \(M_1\), \(M_2\) von einem bestimmten Kreise (\(M_3\)) in den Puncten \(A\), \(B\), von einem andern Kreise in den Puncten \(C\), \(D\), von einem dritten Kreise in den Puncten \(A\), \(C\), und endlich von einem vierten Kreise in den Puncten \(B\), \(D\) berührt werden. Oder was dasselbe ist:

„Jeder Kreis \(P\) (z. B. \(ABCD\)), welcher zwei gegebene Kreise \(M_1\), \(M_2\) rechtwinklig schneidet, schneidet sie in vier solchen Puncten \(A\), \(B\), \(C\), \(D\), in welchen dieselben von vier bestimmten Kreisen berührt werden können; d. h. jeder der vier Kreise berührt die gegebenen in zwei der genannten vier Durchschnittspuncte.“

\Head{\SecKey{I2-s5}5.}
Stellt man sich alle möglichen Kreise, \(P_1\), \(P_2\), \(P_3 \ldots\) vor, von denen jeder zwei gegebene Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.8}{Fig. 8}) rechtwinklig schneidet: so folgt nach \Go{or-I2-s3}{No. 3}, dass je zwei derselben die Axe \(M_1\), \(M_2\) der letztern zur Linie der gleichen Potenzen haben, und folglich haben alle Kreise \(P_1\), \(P_2\), \(P_3 \ldots\) zusammen die Axe \(M_1M_2\) zur Linie der gleichen Potenzen. Das heisst (\Go{or-I2-s3}{No. 3}): der geometrische Ort des Mittelpunctes eines Kreises (\(M_1\), \NFolio{S1}{26}\(M_2\), \(M_3 \ldots\)), welcher alle Kreise \(P_1\), \(P_2\), \(P_3 \ldots\) rechtwinklig schneidet, ist die Axe \(M_1M_2\) der gegebenen Kreise \(M_1\), \(M_2\).

\Figs{\OneFig{I2.8}{8}}
Die beiden Gruppen von Kreisen \(P_1\), \(P_2\), \(P_3 \ldots\) und \(M_1\), \(M_2\), \(M_3 \ldots\) stehen demnach in einer solchen gegenseitigen Beziehung, dass jeder Kreis der einen Schaar, jeden Kreis der andern Schaar rechtwinklig schneidet, und dass also die Kreise der einen Schaar die Axe der anderen zur Linie der gleichen Potenzen haben.

Da die Kreise \(P_1\), \(P_2\), \(P_3 \ldots\) die Axe \(M_1\), \(M_2\), \(M_3 \ldots\) zur Linie der gleichen Potenzen haben, so folgt, dass, wenn irgend zwei derselben einander schneiden, dann alle zusammen einander in denselben zwei Puncten \(A\), \(B\) schneiden, und dass ihre gemeinschaftliche Sehne \(AB\) die genannte Axe \(M_1\), \(M_2\), \(M_3 \ldots\) ist. Wenn aber die Kreise der einen Schaar \(P_1\), \(P_2\), \(P_3 \ldots\) einander schneiden, so kann von den Kreisen der anderen Schaar \(M_1\), \(M_2\), \(M_3 \ldots\) keiner den anderen schneiden. Also:

„Alle Kreise \(P_1\), \(P_2\), \(P_3 \ldots\), von denen jeder zwei gegebene ausser oder ineinander liegende Kreise \(M_1\), \(M_2\) oder \(M_1\), \(M_3\) rechtwinklig schneidet, schneiden sich in zwei bestimmten Puncten \(A\), \(B\).“ Und:

„Von allen Kreisen \(M_1\), \(M_2\), \(M_3 \ldots\), welche zwei gegebene sich schneidende Kreise \(P_1\), \(P_2\) rechtwinklig schneiden, kann keiner den anderen schneiden.“

Da sich nach \Go{or-I2-s4}{No. 4} die Sehnen, welche der Kreis \(M_1\) mit irgend zwei Kreisen der Schaar \(P_1\), \(P_2\), \(P_3 \ldots\) gemein hat, mit der Axe \(M_1M_2\) (als Linie der gleichen Potenzen der letzteren Kreise \(P_1\), \(P_2 \ldots\)) in einem Punct schneiden: so folgt, dass sich alle Sehnen, \(DC\), \(EF \ldots\), welche der Kreis \(M_1\) mit den Kreisen \(P_1\), \(P_2\), \(P_3 \ldots\) einzeln gemein hat, in einem bestimmten Punct \(M\) der Axe \(M_1M_2\) schneiden. Aus gleichen Gründen folgt, dass sich alle Sehnen \(DC\), \(HI\), \(\ldots\), welche der Kreis \(P_1\) mit den Kreisen \(M_1\), \(M_2\), \(M_3 \ldots\), einzeln genommen, gemein hat, in einem bestimmten Punct \(P\) der Axe \(P_1P_2\) schneiden. Bemerkt man noch, dass, da die Kreise \(P_1\), \(P_2\), \(P_3 \ldots\) den Kreis \(M_1\) rechtwinklig schneiden, die nach den Durchschnittspuncten gezogenen Radien \(P_1C\), \(P_1D\), \(P_2E\), \(\ldots\) den Kreis \(M_1\) berühren, und dass eben so die Radien \(M_1C\), \(M_1D\), \(M_2H\), \(\ldots\) den Kreis \(P_1\) berühren: so folgen aus dem Obigen nachstehende bekannte Sätze:

„Legt man aus beliebigen Puncten \(M_1\), \(M_2 \ldots\) (\Go{or-fig-I2.9}{Fig. 9}) einer gegebenen geraden Linie \(M_1M_2\), welche einen gegebenen Kreis \(P_1\) schneidet, Tangenten an diesen Kreis: so gehen die Sehnen \(CD\), \(HI \ldots\), welche die Berührungspuncte der zusammengehörigen Tangenten verbinden, durch einen und denselben ausserhalb des Kreises liegenden Punct \(P\).“ Und:

\Figs{\OneFig{I2.9}{9}}
„Legt man aus beliebigen Puncten \(P_1\), \(P_2 \ldots\) (\Go{or-fig-I2.10}{Fig. 10}) einer geraden Linie \(P_1P_2\), aus jedem zwei Tangenten an einen gegebenen Kreis \(M_1\), welcher die genannte Linie nicht schneidet: so gehen die Sehnen \(CD\), \(EF \ldots\), \NFolio{S1}{27}welche die Berührungspuncte der zusammengehörigen Tangenten verbinden, durch einen bestimmten, innerhalb des Kreises liegenden Punct \(M\).“

\Figs{\OneFig{I2.10}{10}}
Und umgekehrt:

„Zieht man aus einem in der Ebene eines gegebenen Kreises (\(P_1\) \Go{or-fig-I2.9}{Fig. 9} oder \(M_1\) \Go{or-fig-I2.10}{Fig. 10}) beliebig angenommenen Punct \(P\) oder \(M\) eine willkürliche gerade Linie (\(PCD\) oder \(CMD\)), die den Kreis schneidet, und legt in den Durchschnittspuncten (\(C\), \(D\)) Tangenten an den Kreis: so ist der geometrische Ort des Durchschnittspuncts (\(M_1\) oder \(P_1\)) dieser beiden Tangenten, eine gerade Linie (\(M_1M_2 \ldots\) oder \(P_1P_2 \ldots\)), welche auf dem, durch den angenommenen Punct (\(P\) oder \(M\)) gehenden Durchmesser (\(PP_1\) oder \(MM_1\)) senkrecht steht.“

Die gegenseitige Lage und Bestimmung des angenommenen Puncts \(P\) oder \(M\) und der Ortslinie \(M_1M_2\) oder \(P_1P_2\), in Bezug auf den gegebenen Kreis (\(P_1\) oder \(M_1\)) ist leicht zu sehen. Nämlich die aus dem gegebenen Puncte \(P\), (\Go{or-fig-I2.9}{Fig. 9}), an den gegebenen Kreis \(P_1\) gelegten Tangenten \(PA\), \(PB\) berühren den Kreis nothwendig in denjenigen Puncten \(A\), \(B\), in welchen er von der Ortslinie \(M_1M_2\) geschnitten wird, u. s. w.

Bekanntlich finden diese Sätze auf ähnliche Weise bei jeder Curve zweiten Grades Statt. Auch finden analoge Sätze bei allen Flächen zweiten Grades Statt.

\Head{\SecKey{I2-s6}\HeadMark{I2-h186}{§ II. Von den Aehnlichkeitspuncten und Aehnlichkeitslinien bei Kreisen, die in einerlei Ebene liegen. 6}§ II. Von den Aehnlichkeitspuncten und Aehnlichkeitslinien bei Kreisen, die in einerlei Ebene liegen.\NL 6.}
Sind irgend drei Puncte \(M\), \(m\), \(A\), (\Go{or-fig-I2.11}{Fig. 11}), die in einer geraden Linie liegen, gegeben, und man zieht durch den Punct \(A\) eine willkürliche gerade Linie \(AnN\), und aus den Puncten \(M\), \(m\) zwei beliebige Parallelen \(MN\), \(mn\) nach jener Linie \(AnN\), so ist:
\[MN:mn = MA:mA.\]

\Figs{\OneFig{I2.11}{11}}
„Zieht man umgekehrt aus den Puncten \(M\), \(m\) irgend zwei Parallelen \(MN_1\), \(mn_1\), von der Grösse, dass
\[MN_1:mn_1 = MA:mA,\]
so liegen ihre Endpunkte \(N_1\), \(n_1\) mit dem Puncte \(A\) in einer geraden Linie.“

Aehnliches findet Statt, wenn man statt des Puncts \(A\) einen Punct \(I\) nimmt, welcher \Sp{zwischen} den beiden Puncten \(M\), \(m\) (\Go{or-fig-I2.12}{Fig. 12}) liegt; nur liegen dann die Parallelen \(MN\), \(mn\) oder \(MN_1\), \(mn_1\) auf \Sp{verschiedenen} Seiten der gegebenen geraden Linie \(MIm\).

\Figs{\OneFig{I2.12}{12}}
\Head{\SecKey{I2-s7}7.}
Beschreibt man um die gegebenen Puncte \(M\), \(m\) (\Go{or-fig-I2.11}{Fig. 11}, \Go{or-fig-I2.12}{12}), mit zwei bestimmten Halbmessern \(MN\), \(mn\) zwei Kreise \(M\), \(m\): so folgen aus \Go{or-I2-s6}{No. 6} unmittelbar nachstehende Sätze:

\NFolio{S1}{28}„In zwei beliebigen Kreisen \(M\), \(m\), (\Go{or-fig-I2.11}{Fig. 11}), liegen die Endpuncte \(N\), \(n\) zweier beliebigen parallelen Radien \(MN\), \(mn\), die sich an einerlei Seite der Axe \(Mm\) befinden, mit einem und demselben bestimmten Punct \(A\) in einer geraden Linie.“ Und:

„In zwei beliebigen Kreisen \(M\), \(m\) (\Go{or-fig-I2.12}{Fig. 12}), liegen die Endpuncte \(N\), \(n\) zweier beliebigen parallelen Radien \(MN\), \(mn\), welche sich auf entgegengesetzten Seiten der Axe befinden, mit einem und demselben bestimmten Punct \(I\) in gerader Linie.“ Ferner:

„Zieht man nach irgend einer geraden Linie \(An_1N_1\) oder \(N_1In_1\) (\Go{or-fig-I2.13}{Fig. 13}), welche durch einen jener bestimmten Puncte \(A\) oder \(I\) geht, aus den Mittelpuncten \(M\), \(m\) zwei beliebige Parallelen \(MN_1\), \(mn_1\): so verhalten sich dieselben wie die Radien der Kreise, d. h.: es ist
\[MN_1:mn_1 = MN:mn.\text{“}\]
Und umgekehrt:

\Figs{\OneFig{I2.13}{13}}
„Zieht man aus den Mittelpuncten \(M\), \(m\) der gegebenen Kreise zwei beliebige Parallelen \(MN_1\), \(mn_1\), welche sich verhalten wie die Radien der Kreise: so liegen die Endpuncte \(N_1\), \(n_1\) derselben entweder mit \(A\) oder mit \(I\) in gerader Linie, je nachdem die Parallelen auf einerlei oder auf verschiedenen Seiten der Axe \(Mm\) gezogen sind.“

Die beiden Puncte \(A\), \(I\), welche zu zwei gegebenen Kreisen \(M\), \(m\) gehören, wollen wir

„\Sp{Aehnlichkeitspuncte} der beiden Kreise \(M\), \(m\)“ nennen,

\noindent und zwar \(A\) den \Sp{äusseren} und \(I\) den \Sp{inneren} Aehnlichkeitspunct. Ferner soll jede solche gerade Linie \(An_1N_1\), \(n_1IN_1\), welche durch einen der beiden Aehnlichkeitspuncte \(A\) oder \(I\) geht:

„\Sp{Aehnlichkeitslinie} der beiden Kreise \(M\), \(m\),“

\noindent und zwar ebenfalls \Sp{äussere} oder \Sp{innere} heissen, je nachdem sie durch den äusseren oder inneren Aehnlichkeitspunct geht.

Bezeichnet man die Radien \(MN\), \(mn\) der Kreise \(M\), \(m\) durch \(R\), \(r\): so hat man nach \Go{or-I2-s6}{No. 6} für die Lage der beiden Aehnlichkeitspunkte \(A\), \(I\) folgende Gleichungen:
\[R:r = MA:mA = MI:mI.\]

Hieraus folgt, dass, wenn z. B. \(R\) gleich \(MA\), alsdann auch \(r\) gleich \(mA\) ist, und folglich die beiden Kreise einander in dem Punct \(A\) innerlich berühren; oder wenn \(R\) gleich \(MI\) ist, dass dann zugleich auch \(r\) gleich \(mI\) ist, und dass die gegebenen Kreise einander nothwendig in dem Punct \(I\) äusserlich berühren. Durch Umkehrung folgt:

„Wenn zwei beliebige Kreise \(M\), \(m\) einander äusserlich berühren: so ist der Berührungspunct zugleich ihr innerer Aehnlichkeitspunkt (\(I\)).“ Und:

„Wenn zwei beliebige Kreise (\(M\), \(m\)) einander innerlich berühren: so ist der Berührungspunct zugleich ihr äusserer Aehnlichkeitspunct (\(A\)).“

\NFolio{S1}{29}Da die Endpuncte paralleler Radien der beiden Kreise \(M\), \(m\) mit einem der beiden Aehnlichkeitspunkte \(A\) oder \(I\) in gerader Linie liegen: so folgt ferner, durch Umkehrung, dass jede gerade Linie, welche durch einen der beiden Aehnlichkeitspuncte geht und den einen Kreis schneidet, nothwendiger Weise auch den andern Kreis schneidet, und dass die nach den Durchschnittspuncten gezogenen Radien der beiden Kreise paarweise parallel sind. Berührt demnach die genannte Linie den einen Kreis, so berührt sie zugleich auch den anderen. Daher folgt ferner:

„Liegen zwei gegebene Kreise \(M\), \(m\) (\Go{or-fig-I2.14}{Fig. 14}) ausser einander: so schneiden sich die beiden äusseren gemeinschaftlichen Tangenten \(Bb\) und \(B_1b_1\) in dem äusseren Aehnlichkeitspunct \(A\), und die beiden inneren gemeinschaftlichen Tangenten \(Cc\) und \(C_1c_1\) in dem inneren Aehnlichkeitspunct \(I\).“

\Figs{\OneFig{I2.14}{14}}
Hierdurch kann man leicht an zwei gegebene Kreise eine gemeinschaftliche Tangente ziehen.

Endlich ist zu bemerken, dass, wie aus der obigen Gleichung folgt, bei zwei in einander liegenden Kreisen, die Aehnlichkeitspuncte innerhalb beider Kreise liegen.

\Head{\SecKey{I2-s8}8.}
Es seien \(M_1\), \(M_2\), \(M_3\) (\Go{or-fig-I2.15}{Fig. 15}) die Mittelpuncte dreier beliebigen, der Grösse und Lage nach gegebenen Kreise \(M_1\), \(M_2\), \(M_3\). Nach \Go{or-I2-s7}{No. 7} gehören zu je zweien dieser drei Kreise zwei Aehnlichkeitspuncte. Es seien \(A_3\) und \(I_3\), \(A_2\) und \(I_2\), \(A_1\) und \(I_1\) die Aehnlichkeitspuncte der Kreispaare \(M_1M_2\), \(M_1M_3\), \(M_2M_3\).

\Figs{\OneFig{I2.15}{15}}
Da die gerade Linie \(A_3A_2\), welche durch die Aehnlichkeitspuncte \(A_3\) und \(A_2\) geht, vermöge des ersteren, zu den Kreisen \(M_1\), \(M_2\), und vermöge des letzteren, zu den Kreisen \(M_1\), \(M_3\) eine äussere Aehnlichkeitslinie ist (\Go{or-I2-s7}{No. 7}): so ist sie folglich auch eine \Sp{äussere} Aehnlichkeitslinie zu den Kreisen \(M_2\), \(M_3\), und geht daher durch den \Sp{äusseren} Aehnlichkeitspunct \(A_1\) derselben, d. h. die drei Aehnlichkeitspuncte \(A_3\), \(A_2\), \(A_1\) liegen in einer geraden Linie. Auf ganz ähnliche Weise schliesst man, dass sowohl die drei Aehnlichkeitspunkte \(A_3\), \(I_1\), \(I_2\), als auch \(A_2\), \(I_1\), \(I_3\), so wie auch \(A_1\), \(I_2\), \(I_3\) in geraden Linien liegen. Wir finden daher folgenden Satz:

„Von den sechs Aehnlichkeitspuncten, welche zu drei beliebigen gegebenen Kreisen, paarweise genommen, gehören, liegen viermal je drei in einer geraden Linie, nämlich es liegen die drei äusseren, und jeder äussere mit den beiden nicht zugehörigen inneren Aehnlichkeitspuncten in einer geraden Linie.“

Diese genannten vier geraden Linien, von welchen jede durch drei Aehnlichkeitspuncte der gegebenen Kreise geht, und mithin zu allen drei Kreisen ähnliche Lage hat, wollen wir

„\Sp{Aehnlichkeitslinien der drei Kreise \(M_1\), \(M_2\), \(M_3\)},“ nennen, \NFolio{S1}{30}und zwar die Linie \(A_3A_2A_1\) \Sp{äussere}, und die drei Linien \(A_3I_1I_2\), \(A_2I_1I_3\), \(A_1I_2I_3\) \Sp{innere} Aehnlichkeitslinien.

Da die beiden äusseren gemeinschaftlichen Tangenten zweier ausser einander liegender Kreise, sich im äusseren, dagegen die beiden inneren gemeinschaftlichen Tangenten sich im inneren Aehnlichkeitspunct der Kreise schneiden (\Go{or-I2-s7}{No. 7}, \Go{or-fig-I2.14}{Fig. 14}): so folgt aus dem vorigen Satz unmittelbar der nachstehende:

„Legt man an je zwei von drei, der Grösse und Lage nach gegebenen, ausser einander liegenden Kreisen \(M_1\), \(M_2\), \(M_3\) (\Go{or-fig-I2.16}{Fig. 16}), die beiden Paare gemeinschaftliche Tangenten (d. h. die beiden äusseren und die beiden inneren): so liegen sowohl die drei Durchschnittspuncte (\(A_3\), \(A_2\), \(A_1\)) der drei Paare äusserer Tangenten\Fn{Diesen ersten Fall beweist M. \Name{Hirsch} im zweiten Bande, Seite 368 seiner „Sammlung geometrischer Sätze etc.“}, als auch der Durchschnittspunct jedes Paares äusserer Tangenten mit den zwei Durchschnittspuncten der beiden nicht zugehörigen Paare innerer Tangenten (d. i. \(A_3I_1I_2\), \(A_2I_1I_3\), \(A_1I_2I_3\)) in einer geraden Linie.“

\Figs{\OneFig{I2.16}{16}}
Da nach \Go{or-I2-s7}{No. 7} der Berührungspunct zweier Kreise zugleich ein Aehnlichkeitspunct derselben ist, so folgt daraus und aus dem obigen Satz ferner:

„Wenn irgend ein beliebiger Kreis \(M_3\) zwei gegebene Kreise \(M_1\), \(M_2\) berührt, so liegen die beiden Berührungspuncte mit einem der beiden Aehnlichkeitspuncte der gegebenen Kreise in einer geraden Linie.“

Denn da die Puncte, in welchen der Kreis \(M_3\) die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt, zugleich zwei von den vier Aehnlichkeitspuncten \(A_1\), \(I_1\), \(A_2\), \(I_2\) sind, welche jener Kreis mit diesen beiden gemein hat: so sind die genannten Berührungspuncte zugleich entweder
\[\begin{array}{rcccccl} \text{1)} & \text{die} & \text{beiden} & \text{Aehnlichkeitspuncte} & A_1 & \text{und} & A_2, \\ \text{oder 2)} & \text{-} & \text{-} & \text{-} & I_1 & \text{-} & I_2, \\ \text{oder 3)} & \text{-} & \text{-} & \text{-} & A_1 & \text{-} & I_2, \\ \text{oder 4)} & \text{-} & \text{-} & \text{-} & I_1 & \text{-} & A_2, \end{array}\]
und liegen folglich in den beiden ersten Fällen (1, 2) mit dem äusseren \(A_3\), und in den beiden letzten Fällen (3, 4) mit dem inneren Aehnlichkeitspunct \(I_3\) der gegebenen Kreise \(M_1\), \(M_2\) in einer geraden Linie. Man kann daher den vorliegenden Satz auch bestimmter, wie folgt, aussprechen:

„Berührt irgend ein Kreis \(M_3\) zwei der Grösse und Lage nach gegebene Kreise \(M_1\), \(M_2\) gleichartig (d. h. entweder beide innerlich (1) oder beide äusserlich (2)): so liegen die beiden Berührungspuncte mit dem \Sp{äusseren} \(A_3\), berührt er aber dieselben ungleichartig (d. h. den einen äusserlich und den anderen innerlich (3, 4)): so liegen die beiden Berührungspuncte mit dem \Sp{inneren} Aehnlichkeitspunct (\(I_3\)) der gegebenen Kreise in einer geraden Linie.“

\NFolio{S1}{31}\Head{\SecKey{I2-s9}\HeadMark{I2-h221}{§ III. Von der gemeinschaftlichen Potenz bei Kreisen, die in einerlei Ebene liegen. 9}§ III. Von der gemeinschaftlichen Potenz bei Kreisen, die in einerlei Ebene liegen.\NL 9.}
Nach § I. \Go{or-I2-s4}{No. 4} können zwei gegebene Kreise \(M_1\), \(M_2\) in denselben Puncten \(A\), \(B\), \(C\), \(D\), in welchen sie von irgend einem Kreise \(P\) rechtwinklig geschnitten werden, zugleich von vier bestimmten Kreisen berührt werden. Nämlich, schneidet z. B. der Kreis \(P\) (\Go{or-fig-I2.17}{Fig. 17}) die beiden gegebenen Kreise \(M_1\), \(M_2\) in den Puncten \(A\), \(D\), \(C\), \(B\) rechtwinklig: so können dieselben von einem bestimmten Kreise in den Puncten \(A\), \(B\), und von einem zweiten Kreise in den Puncten \(D\), \(C\) gleichartig, dagegen von einem dritten Kreise in den Puncten \(A\), \(C\), und endlich von einem vierten Kreise in den Puncten \(D\), \(B\) ungleichartig berührt werden.

\Figs{\OneFig{I2.17}{17}}
Nach § II. \Go{or-I2-s8}{No. 8} liegen aber die beiden Berührungspuncte, in welchen irgend ein Kreis zwei gegebene Kreise \(M_1\), \(M_2\) gleichartig berührt, mit dem äusseren Aehnlichkeitspunct (\(A_3\)), dagegen die Berührungspuncte, in welchen irgend ein Kreis die gegebenen ungleichartig berührt, mit dem inneren Aehnlichkeitspunct (\(I_3\)) derselben in einer geraden Linie. Folglich liegen die vier genannten Puncte \(A\), \(D\), \(C\), \(B\), in welchen irgend ein Kreis \(P\) zwei gegebene Kreise \(M_1\), \(M_2\) rechtwinklig schneidet, sowohl paarweise mit dem äusseren (\(A_3\)) als auch mit dem inneren Aehnlichkeitspunct (\(I_3\)) der letzteren Kreise in geraden Linien. Das heisst: je drei Puncte \(A_3AB\), \(A_3DC\), \(AI_3C\), \(DI_3B\) liegen in einer geraden Linie. Wir finden also den folgen den\Sic{2} Satz:

„Schneidet irgend ein Kreis \(P\) zwei gegebene Kreise \(M_1\), \(M_2\) rechtwinklig: so liegen die vier Durchschnittspuncte \(A\), \(D\), \(C\), \(B\), paarweise, sowohl mit dem äusseren Aehnlichkeitspunct (\(A_3\)) als auch mit dem inneren Aehnlichkeitspunct (\(I_3\)) der gegebenen Kreise in geraden Linien.“ Oder, was dasselbe ist:

„Legt man aus irgend einem Punct \(P\) der Linie der gleichen Potenzen (\(PG\)) zweier gegebenen Kreise \(M_1\), \(M_2\), vier Tangenten \(PA\), \(PD\), \(PC\), \(PB\) an die letzteren, verbindet die vier Berührungspuncte \(A\), \(B\), \(C\), \(D\) derselben paarweise durch sechs gerade Linien: so schneiden sich zwei dieser Linien \(BA\) und \(CD\) in einem constanten Punct \(A_3\) (dem äusseren Aehnlichkeitspunct), zwei andere \(AC\) und \(BD\) in einem constanten Punct \(I_3\) (dem inneren Aehnlichkeitspunct), dagegen ist der Ort des Durchschnittspuncts \(P_1\) des dritten Linienpaars \(DA\) und \(CB\) die genannte Linie \(PG\) selbst (§ I. \Go{or-I2-s4}{No. 4}), und endlich geht jede der beiden letzteren Linien \(DA\), \(CB\) durch einen constanten Punct (\(Q_1\), \(Q_2\)) (§ I. \Go{or-I2-s5}{No. 5})“\Fn{Dieser Satz ist ein spezieller Fall des allgemeinen Satzes Seite 10 No. VII in der vorhergehenden Abhandlung. Die gegenwärtige Linie \(PG\) entspricht der dortigen Linie \(L\), und die dortige Linie \(l\) ist im gegenwärtigen Falle unendlich entfernt.}.

\NFolio{S1}{32}\Head{\SecKey{I2-s10}10.}
Da alle möglichen Kreise \(P\), welche zwei gegebene Kreise \(M_1\), \(M_2\) rechtwinklig schneiden, die Axe \(A_3M_1I_3M_2\) der letzteren Kreise zusammen zur Linie der gleichen Potenzen haben (§ I. \Go{or-I2-s5}{No. 5}); und da ferner, wie so eben erwiesen (\Go{or-I2-s9}{No. 9}), die vier Puncte, in welchen ein solcher Kreis \(P\) die beiden gegebenen Kreise schneidet, paarweise, sowohl mit dem äusseren als mit dem inneren Aehnlichkeitspunct der letztern in geraden Linien liegen: so folgt, dass sowohl
\[A_3A \times A_3B = A_3D \times A_3C, \text{ als } I_3A \times I_3C = I_3D \times I_3B\]
constante Producte sind, wie auch der schneidende Kreis, unter der gegebenen Bedingung, seine Grösse und Lage ändern mag. Denn das erste Product ist gleich der Potenz des Puncts \(A_3\) in Bezug auf den Kreis \(P\), und das letztere Product ist gleich der Potenz des Puncts \(I_3\) in Bezug auf denselben Kreis \(P\); folglich sind beide Producte constant, weil, wie schon bemerkt, alle Kreise \(P\) die Linie \(A_3I_3\) zur Linie der gleichen Potenzen haben.

Bezieht man diese Eigenschaft auf die beiden gegebenen Kreise \(M_1\), \(M_2\), so entspringt daraus folgender Satz:

„Zieht man aus einem Aehnlichkeitspunct \(A_3\) oder \(I_3\) zweier gegebenen Kreise \(M_1\), \(M_2\) irgend eine gerade Linie \(A_3AB\) oder \(AI_3C\), welche die Kreise schneidet: so ist das Product \(A_3A \times A_3B\) oder \(AI_3 \times CI_3\) aus den Abständen des Aehnlichkeitspuncts von zwei Durchschnittspuncten \(A\) und \(B\) oder \(A\) und \(C\) der genannten Linie und der beiden Kreise, deren zugehörigen Radien \(M_1A\) und \(M_2B\) oder \(M_1A\) und \(M_2C\) nicht parallel sind, von constanter Grösse.“

Dieses constante Product wollen wir

„\Sp{gemeinschaftliche Potenz der beiden gegebenen Kreise \(M_1\), \(M_2\) in Bezug auf ihren Aehnlichkeitspunct \(A_3\) oder \(I_3\)}“

\noindent nennen.

\Head{\SecKey{I2-s11}11.}
Es ist aber die Potenz des Puncts \(A_3\) in Bezug auf den Kreis \(P\), wenn die gegebenen Kreise \(M_1\), \(M_2\) ausser einander liegen, wie in \Go{or-fig-I2.17}{Fig. 17}, gleich dem Quadrat der aus dem Punct an den Kreis \(P\) gelegten Tangente \(A_3E\), folglich ist diese Tangente, für jeden Kreis \(P\) von unveränderlicher Grösse. Beschreibt man also mit derselben um den Punct \(A_3\) einen Kreis \(A_3\), so schneidet derselbe jeden Kreis \(P\) rechtwinklig. Dagegen ist die Potenz des Puncts \(I_3\), welcher innerhalb des Kreises \(P\) liegt, gleich dem Quadrat der halben durch denselben gehenden kleinsten Sehne des Kreises \(P\) (§ I. \Go{or-I2-s2}{No. 2}), und mithin hat diese halbe Sehne für jeden Kreis \(P\) einerlei Grösse, oder, ein mit derselben um den Punct \(I_3\) beschriebener Kreis \(I_3\), wird von jedem Kreise \(P\) im Durchmesser geschnitten, d. h. die Puncte, \NFolio{S1}{33}in welchen irgend ein Kreis \(P\) den Kreis \(I_3\) schneidet, sind zugleich die Endpuncte eines Durchmessers des letzteren Kreises.

Diese beiden genannten, um die Aehnlichkeitspuncte \(A_3\) und \(I_3\) beschriebenen Kreise \(A_3\), \(I_3\), deren Radien in's Quadrat erhoben gleich sind den gemeinschaftlichen Potenzen der gegebenen Kreise \(M_1\), \(M_2\) in Bezug auf die Puncte \(A_3\), \(I_3\), sollen

„\Sp{Potenzkreise der beiden gegebenen Kreise \(M_1\), \(M_2\)}“ heissen,

\noindent und zwar der Kreis \(A_3\) der \Sp{äussere} und der Kreis \(I_3\) der \Sp{innere} Potenzkreis.

Es ist noch zu bemerken, dass im Fall die gegebenen Kreise in einander liegen (wie in \Go{or-fig-I2.7}{Fig. 7}), alsdann das Umgekehrte Statt findet, nämlich, dass in diesem Fall der \Sp{innere} Potenzkreis \(I_3\) jeden Kreis \(P\) rechtwinklig schneidet, der \Sp{äussere} Potenzkreis \(A_3\) aber von jedem Kreise \(P\) im Durchmesser geschnitten wird. Und wenn ferner die beiden gegebenen Kreise \(M_1\), \(M_2\) einander schneiden, so schneidet sowohl der äussere als der innere Potenzkreis jeden Kreis \(P\) rechtwinklig.

\Head{\SecKey{I2-s12}12.}
Da die beiden Puncte \(A\) und \(B\) oder \(D\) und \(C\), (\Go{or-fig-I2.17}{Fig. 17}), für welche nach \Go{or-I2-s10}{No. 10} das Product \(A_3A \times A_3B\) gleich \(A_3D \times A_3C\) constant ist, oder welche in Bezug auf den Aehnlichkeitspunct \(A_3\) die Potenz bestimmen, auf einerlei Seite des letzteren Puncts (\(A_3\)) liegen: so soll dieses heissen: „\Sp{die dem Aehnlichkeitspunkt \(A_3\) zugehörige Potenz sei äusserlich}; und wenn die Puncte \(A\) und \(C\) oder \(D\) und \(B\), welche in Bezug auf den Aehnlichkeitspunct \(I_3\) die gemeinschaftliche Potenz der gegebenen Kreise \(M_1\), \(M_2\) bestimmen, auf verschiedenen Seiten des Puncts \(I_3\) liegen, so wollen wir sagen: \Sp{die zum Aehnlichkeitspunct \(I_3\) gehörige gemeinschaftliche Potenz der gegebenen Kreise sei innerlich}.“

Ueberhaupt wollen wir von irgend zwei Puncten \(X\) und \(Y\), welche mit dem Punct \(A_3\) in gerader Linie und auf einerlei Seite desselben liegen, und zwar in solchen Abständen von demselben, dass das Product \(A_3X \times A_3Y\) gleich ist der zu \(A_3\) zugehörigen gemeinschaftlichen Potenz der gegebenen Kreise, sagen: „\Sp{sie seien potenzhaltend in Bezug auf den Aehnlichkeitspunct \(A_3\)}“. Eben so sollen zwei beliebige Puncte \(X\) und \(Y\), welche mit dem Punct \(I_3\) in gerader Linie, aber auf entgegengesetzten Seiten desselben liegen, und zwar in solchen Abständen von demselben, dass das Product \(I_3X \times I_3Y\) gleich ist der zugehörigen gemeinschaftlichen Potenz: „\Sp{potenzhaltende Puncte in Bezug auf den Aehnlichkeitspunct \(I_3\)},“ heissen.

Endlich wollen wir von jedem beliebigen Kreise \(K\), dessen Potenz in Bezug auf einen der beiden Aehnlichkeitspuncte \(A_3\) oder \(I_3\) gleichartig (äusserlich oder innerlich) und gleich ist der zu demselben Punct gehörigen gemeinschaftlichen Potenz der gegebenen Kreise \(M_1\), \(M_2\) sagen: „\Sp{er sei} \NFolio{S1}{34}\Sp{potenzhaltend in Bezug auf den jedesmaligen Aehnlichkeitspunct}.“

Alsdann ist klar, dass jeder Kreis, welcher durch irgend zwei \Sp{potenzhaltende} Puncte geht, ebenfalls \Sp{potenzhaltend} ist; ferner: dass jeder Kreis \(K\), welcher in Bezug auf den Aehnlichkeitspunct \(A_3\) \Sp{potenzhaltend} ist, den Potenzkreis \(A_3\) \Sp{rechtwinklig}, und dass jeder Kreis \(K\), welcher in Bezug auf den Aehnlichkeitspunct \(I_3\) \Sp{potenzhaltend} ist, den Potenzkreis \(I_3\) im \Sp{Durchmesser} schneidet.

Da nun derjenige Kreis, welcher die beiden gegebenen Kreise in den Puncten \(A\) und \(B\) (oder \(D\) und \(C\)) gleichartig berührt (\Go{or-I2-s9}{No. 9}), vermöge dieser Puncte in Bezug auf den äusseren Aehnlichkeitspunct \(A_3\) potenzhaltend ist; und da eben so derjenige Kreis, welcher die gegebenen Kreise in den Puncten \(A\) und \(C\) ungleichartig berührt, vermöge dieser Puncte in Bezug auf den inneren Aehnlichkeitspunct \(I_3\) potenzhaltend ist, so folgt nachstehender Satz:

„Jeder Kreis \(K\), welcher zwei gegebene ausser einander liegende Kreise \(M_1\), \(M_2\) gleichartig (d. i. entweder beide äusserlich oder beide einschliessend) berührt, ist in Bezug auf den äusseren Aehnlichkeitspunct \(A_3\) derselben potenzhaltend und schneidet den äusseren Potenzkreis \(A_3\) derselben rechtwinklig.“ Und:

„Jeder Kreis \(K\), welcher zwei gegebene, ausser einander liegende Kreise \(M_1\), \(M_2\) ungleichartig berührt, ist in Bezug auf den inneren Aehnlichkeitspunct \(I_3\) derselben potenzhaltend und schneidet den inneren Potenzkreis \(I_3\) derselben im Durchmesser.“

Aehnliches findet Statt, wenn die gegebenen Kreise, anstatt ausser einander, entweder in einander liegen oder einander schneiden.

\Head{\SecKey{I2-s13}13.}
Da nach \Go{or-I2-s12}{No. 12} jeder Kreis \(K\), welcher zwei gegebene Kreise \(M_1\), \(M_2\) gleichartig berührt, in Bezug auf den äusseren Aehnlichkeitspunct \(A_3\), und jeder Kreis \(K\), welcher dieselben ungleichartig berührt, in Bezug auf den inneren Aehnlichkeitspunct \(I_3\) derselben potenzhaltend ist, so folgen nachstehende Sätze:

„Alle Kreise, von denen jeder die beiden gegebenen Kreise \(M_1\), \(M_2\) gleichartig berührt, haben den äusseren Aehnlichkeitspunct \(A_3\) der letzteren Kreise gemeinschaftlich zum Punct der gleichen Potenzen.“ Und:

„Alle Kreise, von denen jeder zwei gegebene Kreise \(M_1\), \(M_2\) ungleichartig berührt, haben den inneren Aehnlichkeitspunct der letzteren gemeinschaftlich zum Punct der gleichen Potenzen.“ Oder auch:

„Wenn von irgend zwei beliebigen Kreisen \(N_1\), \(N_2\) jeder zwei gegebene Kreise \(M_1\), \(M_2\) gleichartig berührt: so geht die Linie der gleichen Potenzen des ersteren Kreispaares durch den äusseren Aehnlichkeitspunct \(A_3\) des letzteren.“ Und:

\NFolio{S1}{35}„Wenn von irgend zwei Kreisen, \(N_1\), \(N_2\), jeder zwei gegebene Kreise \(M_1\), \(M_2\) ungleichartig berührt: so geht die Linie der gleichen Potenzen des ersteren Kreispaars durch den inneren Aehnlichkeitspunct des letzteren.“ Es folgt ferner:

„Wenn jeder der beiden Kreise \(M_1\), \(M_2\) mehrere Kreise \(N_1\), \(N_2\), \(N_3 \ldots\) gleichartig berührt: so geht die Linie der gleichen Potenzen jener beiden Kreise durch den äusseren Aehnlichkeitspunct je zweier der letzteren, oder die Schaar Kreise \(N_1\), \(N_2\), \(N_3 \ldots\) haben die genannte Linie zur gemeinschaftlichen Aehnlichkeitslinie.“ Oder überhaupt:

„Alle Kreise \(N_1\), \(N_2\), \(N_3 \ldots\), von denen jeder zwei gegebene Kreise \(M_1\), \(M_2\) gleichartig berührt, haben die Linie der gleichen Potenzen \(l(12)\) der letzteren zur gemeinsamen Aehnlichkeitslinie.“ Und:

„Alle Kreise \(N_1\), \(N_2\), \(N_3 \ldots\), von denen jeder zwei gegebene Kreise \(M_1\), \(M_2\) ungleichartig berührt, haben die Linie der gleichen Potenzen der letzteren zur gemeinsamen Aehnlichkeitslinie.“

\ShortRule
\Head{\HeadMark{I2-h258}{§ IV. Verallgemeinerung und geometrische Lösung der Malfatti’schen Aufgabe}§ IV. Verallgemeinerung und geometrische Lösung der Malfatti'schen Aufgabe.}
Um die Fruchtbarkeit der in den Paragraphen (I, II, III) aufgestellten Sätze an einem dazu geeigneten Beispiele zu zeigen, fügen wir die geometrische Lösung und zugleich die Verallgemeinerung der \Name{Malfatti}'schen Aufgabe\Fn{Man sehe „Sammlung mathematischer Aufsätze von \Name{Crelle}, I. Band, S. 133“. \Name{Lehmus}, Lehrbuch der Geometrie, 2. Band, und \Name{Gergonne}, \emph{Annales de Mathématiques}, Tom I. II.}, jedoch ohne Beweis, hinzu:

\Head{\SecKey{I2-s14}\HeadMark{I2-h260}{14. Aufgabe}14.\NL Aufgabe.}
„In ein gegebenes Dreieck \(ABC\) (\Go{or-fig-I2.18}{Fig. 18}), drei Kreise \(a\), \(b\), \(c\) zu beschreiben, die einander, und jeder zwei Seiten des Dreiecks berühren, d. h., so: dass der Kreis \(a\) die Seiten \(AB\) und \(AC\), der Kreis \(b\) die Seiten \(BA\) und \(BC\), und der Kreis \(c\) die Seiten \(CA\) und \(CB\) berührt.“

\Figs{\OneFig{I2.18}{18}}
\Head{\HeadMark{I2-h262}{Auflösung}Auflösung.}
1) Man halbire die Winkel des gegebenen Dreiecks durch die drei Linien \(AM\), \(BM\), \(CM\); so treffen sich diese drei Linien bekanntlich in einem und demselben Puncte \(M\).

2) In das Dreieck \(AMB\) beschreibe man den Kreis \(c_1\), welcher die Seite \(AB\) in dem Puncte \(C_1\) berührt, und in das Dreieck \(BMC\) beschreibe man den Kreis \(a_1\).

\NFolio{S1}{36}3) Aus dem Puncte \(C_1\) lege man an den Kreis \(a_1\) die Tangente \(C_1A_2\), und beschreibe

4) in das Dreieck \(C_1A_2B\) den Kreis \(b\), so ist dieser einer der verlangten drei Kreise.

Die beiden übrigen gesuchten Kreise \(a\), \(c\) werden auf ganz ähnliche Weise gefunden. Nämlich die genannte Tangente \(C_1B_2A_2\) berührt nicht allein den Kreis \(a_1\), sondern zugleich auch den in das Dreieck \(AMC\) beschriebenen Kreis \(b_1\), so dass also der in das Dreieck \(C_1B_2A\) beschriebene Kreis \(a\) ebenfalls einer der gesuchten drei Kreise ist. Auf gleiche Weise kann ferner aus dem Puncte \(B_1\), in welchem der Kreis \(b_1\) die Seite \(AC\) berührt, eine Linie gezogen werden, welche nicht allein die beiden Kreise \(a_1\) und \(c_1\), sondern auch die beiden gesuchten Kreise \(a\) und \(c\) berührt; und eben so geht eine Linie durch den Punct \(A_1\), in welchem der Kreis \(a_1\) die Seite \(BC\) berührt, welche jeden der vier Kreise \(b_1\), \(c_1\), \(b\), \(c\) berührt.

Da die beiden Kreise \(a\) und \(b\) einander berühren, und jeder derselben die Linie \(C_1B_2A_2\) berührt: so ist leicht zu sehen, dass sie dieselbe in einem und demselben Puncte berühren. Eben so berühren die beiden Kreise \(a\) und \(c\) die durch den Punct \(B_1\) gehende genannte Linie in einem und demselben Puncte; und gleichermaassen berühren die beiden Kreise \(b\) und \(c\) die durch den Punct \(A_1\) gehende genannte Linie in einem und demselben Puncte. Daher treffen die drei genannten geraden Linien, welche durch die Puncte \(C_1\), \(B_1\), \(A_1\) gehen, in einem und demselben bestimmten Punct zusammen (§ I. \Go{or-I2-s4}{No. 4}).

Die Aufgabe lässt keinesweges blos eine Auflösung zu. Es können vielmehr die drei gesuchten Kreise auch ausserhalb des gegebenen Dreiecks liegen, und dessen verlängerte Seiten berühren, also z. B. über der Seite \(BC\) im Raume \(M_1\), oder über der Seite \(CA\) im Raume \(M_2\), oder über der Seite \(AB\) im Raume \(M_3\). Halbirt man nämlich jeden der sechs Winkel (die inneren und die äusseren) des gegebenen Dreiecks, so schneiden sich von den Theilungslinien vier Mal drei in einem und demselben Puncte. Dieses sind die vier Puncte \(M\), \(M_1\), \(M_2\), \(M_3\). Jeder dieser vier Puncte, z. B. der Punct \(M\) bildet mit den Eckpuncten des gegebenen Dreiecks \(ABC\) die drei Dreiecke \(AMB\), \(BMC\), \(CMA\). Die drei Seiten eines jeden dieser Dreiecke können von vier bestimmten Kreisen berührt werden, so dass also zu diesen drei Dreiecken zwölf bestimmte Kreise gehören, unter welchen die oben genannten drei Kreise \(a_1\), \(b_1\), \(c_1\) mit inbegriffen sind. Es scheinen, mittelst der genannten zwölf Kreise, nach Art der vorstehenden Auflösung, wenigstens acht verschiedene Auflösungen möglich zu sein. Und da ein Gleiches in Bezug auf jeden der drei übrigen Puncte \(M_1\), \(M_2\), \(M_3\) Statt findet: so lässt die Aufgabe wenigstens 32 verschiedene Auflösungen zu, welche alle der obigen Auflösung ähnlich sind.

\NFolio{S1}{37}Unter diesen 32 Auflösungen sind die speziellen Fälle, wo zwei der drei gesuchten Kreise eine Seite des gegebenen Dreiecks in einem und demselben Punct berühren, nicht mitgerechnet; sondern es giebt solcher spezieller Fälle ausserdem 48. So sind z. B. unter den 32 Auflösungen, welche im I. Bande S. 348 der Annalen der Mathematik von \Name{Gergonne}, von der obigen Aufgabe aufgezählt werden, vier und zwanzig, welche zu den hier ausgeschlossenen 48 Fällen gehören.

Die vorliegende Aufgabe kann übrigens auch als ein spezieller Fall von der folgenden, allgemeineren Aufgabe angesehen werden.

\Head{\SecKey{I2-s15}\HeadMark{I2-h272}{15. Aufgabe}15.\NL Aufgabe.}
„Drei beliebige Kreise, die in einerlei Ebene liegen, sind der Grösse und Lage nach gegeben, man soll drei andere Kreise beschreiben, die einander berühren, und von denen jeder zwei der gegebenen Kreise berührt, jedoch so, dass auch jeder der drei gegebenen Kreise zwei von den zu suchenden Kreisen berührt.“

Zum Beispiel: Wenn die drei Kreise \(M_1\), \(M_2\), \(M_3\) (\Go{or-fig-I2.19}{Fig. 19}) gegeben sind, so soll man drei Kreise \(m_1\), \(m_2\), \(m_3\) finden, welche einander in den Puncten \(b_1\), \(b_2\), \(b_3\) berühren, und von welchen zugleich der Kreis \(m_1\) die Kreise \(M_2\) und \(M_3\), der Kreis \(m_2\) die Kreise \(M_1\) und \(M_3\), und der Kreis \(m_3\) die Kreise \(M_1\) und \(M_2\) berührt.

\Figs{\OneFig{I2.19}{19}}
\Head{\HeadMark{I2-h275}{Auflösung}Auflösung.}
1) Man suche die drei \Sp{äusseren Aehnlichkeitspuncte} \(A_3\), \(A_2\), \(A_1\), welche zu den drei gegebenen Kreisen \(M_1\), \(M_2\), \(M_3\), paarweise genommen, gehören (§ II. \Go{or-I2-s7}{No. 7}), und construire die zu diesen Aehnlichkeitspuncten gehörigen Potenzkreise \(A_3\), \(A_2\), \(A_1\) (§ III. \Go{or-I2-s11}{No. 11}), deren Radien respective \(A_3C_3\), \(A_2C_2\), \(A_1C_1\) sind, und welche Kreise sich in einem bestimmten Punct \(D\) schneiden werden.

2) Hierauf beschreibe man die drei Kreise \(\mu_1\), \(\mu_2\), \(\mu_3\), von denen der erste die drei Kreise \(M_1\), \(A_2\), \(A_3\), der zweite die drei Kreise \(M_2\), \(A_3\), \(A_1\), und der dritte die drei Kreise \(M_3\), \(A_2\), \(A_1\) berührt.

3) Ferner beschreibe man einen Kreis, dessen Peripherie \(b_1B_1\beta_1\) durch den Berührungspunct \(B_1\) der Kreise \(M_1\) und \(\mu_1\) geht, und welcher die Kreise \(\mu_2\), \(\mu_3\) berührt, jedoch so, dass er den Kreis \(\mu_3\), welcher von dem kleineren (\(M_3\)) der beiden Kreise \(M_2\), \(M_3\) abhängig ist, einschliessend berührt:

4) So ist endlich derjenige Kreis \(m_2\), welchen man so beschreibt, dass er die Kreise \(M_1\), \(M_3\) und den Kreis (\(b_1B_1\beta_1\)) berührt, einer der drei gesuchten Kreise.

\NFolio{S1}{38}Die beiden übrigen gesuchten Kreise \(m_1\), \(m_3\) findet man auf ähnliche Weise. Z. B. der Kreis \(m_3\) kann aus der vorstehenden Construction unmittelbar gefunden werden, wenn man statt des Kreises \(m_2\) (4) einen Kreis \(m_3\) beschreibt, welcher die Kreise \(M_1\), \(M_2\) und den Kreis (\(b_1B_1\beta_1\)) berührt. Es ist zu bemerken, dass die beiden Kreise \(m_2\) und \(m_3\) den Hülfskreis (\(b_1B_1\beta_1\)) in einem und demselben Punct \(b_1\) berühren.

Die vielen verschiedenen Auflösungen, welche diese Aufgabe zulässt, sind in der Hauptsache der vorstehenden ähnlich; selbst wenn die gegebenen Kreise \(M_1\), \(M_2\), \(M_3\), anstatt ausser einander zu liegen, wie in \Go{or-fig-I2.19}{Fig. 19}, einander schneiden oder in einander liegen, bleiben die Auflösungen sich völlig ähnlich.

Nimmt man an, die drei gegebenen Kreise \(M_1\), \(M_2\), \(M_3\) schnitten einander, und zwar so, dass sie mehrere krummlinige Dreiecke bildeten, hält alsdann die Eckpuncte \(A\), \(B\), \(C\) eines solchen Dreiecks fest, und lässt die Kreise, durch unendliche Zunahme, in gerade Linien übergehen: so erhält man aus der vorliegenden Aufgabe und Auflösung die Aufgabe und Auflösung \Go{or-I2-s14}{No. 14}; nämlich die gegenwärtigen Potenzkreise \(A_1\), \(A_2\), \(A_3\) gehen dann in die dortigen geraden Linien \(AM\), \(BM\), \(CM\) über, u. s,\Sic{3} w., so dass in dieser Hinsicht die Aufgabe \Go{or-I2-s14}{No. 14}, wie oben gesagt, als ein spezieller Fall der gegenwärtigen Aufgabe angesehen werden kann.

Die vorstehende Aufgabe kann aber selbst wieder als ein spezieller Fall der folgenden angesehen werden.

\Head{\SecKey{I2-s16}\HeadMark{I2-h284}{16. Aufgabe}16.\NL Aufgabe.}
„Auf einer Kugelfläche sind drei beliebige Kreise \(M_1\), \(M_2\), \(M_3\) der Grösse und Lage nach gegeben; man soll auf derselben Kugelfläche drei andere Kreise \(m_3\), \(m_2\), \(m_1\) finden, welche einander berühren, und von welchen zugleich der Kreis \(m_3\) die Kreise \(M_1\) und \(M_2\), der Kreis \(m_2\) die Kreise \(M_1\) und \(M_3\), und der Kreis \(m_1\) die Kreise \(M_2\) und \(M_3\) berührt.“ Oder was dasselbe ist:

„Wenn drei beliebige gerade Kegel, welche einerlei Scheitelpunct haben, der Grösse und Lage nach gegeben sind: so soll man aus dem nämlichen Scheitel drei andere gerade Kegel beschreiben, welche einander berühren, und von denen jeder zwei der gegebenen Kegel berührt.“

Die Auflösung dieser Aufgabe ist derjenigen in (15) völlig ähnlich. Nämlich die in den Paragraphen (I, II, III), entwickelten Lehrsätze von Kreisen, die in einerlei \Sp{Ebene} liegen, finden auf ähnliche Weise bei Kreisen, die in einerlei \Sp{Kugelfläche} liegen, Statt, welches an einem anderen Orte bewiesen werden soll. Wir erwähnen z. B. nur folgenden Satz: „So wie zu zwei Kreisen, die in einerlei Ebene liegen, zwei Aehnlichkeitspuncte gehören, von denen jeder der Mittelpunct eines Potenzkreises ist: \NFolio{S1}{39}eben so gehören auch zu irgend zwei Kreisen, die in einerlei Kugelfläche liegen, zwei Aehnlichkeitspuncte (eigentlich vier, denn jeder ist doppelt vorhanden), von denen jeder der \Sp{Pol} eines bestimmten Kreises ist, welcher in gewisser Hinsicht die Stelle des Potenzkreises vertritt.“ Und, wie nun alle jene Hülfssätze von Kreisen, die in einerlei \Sp{Ebene} liegen, welche bei der Auflösung in \Go{or-I2-s15}{No. 15} erforderlich waren, auf analoge Weise bei Kreisen, die in einerlei \Sp{Kugelfläche} liegen, Statt finden: so ist auch die Auflösung der vorliegenden Aufgabe derjenigen in \Go{or-I2-s15}{No. 15} vollkommen ähnlich, so dass letztere in der gegenwärtigen enthalten ist.

Lässt man die Kugelfläche, durch unendliche Entfernung ihres Mittelpuncts, in eine \Sp{Ebene} übergehen, so geht zugleich die gegenwärtige Aufgabe in die Aufgabe \Go{or-I2-s15}{No. 15} über, in welcher Hinsicht die letztere, wie in \Go{or-I2-s15}{No. 15} gesagt, als ein spezieller Fall der ersteren angesehen werden kann.

Ein anderer spezieller Fall der vorliegenden Aufgabe ist derjenige, wo die drei gegebenen Kreise auf der Kugelfläche in grösste Kreise übergehen, d. h. nachstehende Aufgabe.

\Head{\SecKey{I2-s17}\HeadMark{I2-h290}{17. Aufgabe}17.\NL Aufgabe.}
„In ein gegebenes sphärisches Dreieck drei Kreise zu beschreiben, welche einander berühren, und von denen jeder zwei Seiten des Dreiecks berührt.“ Oder, was dasselbe ist:

„In einen gegebenen dreikantigen Körperwinkel drei gerade Kegel zu beschreiben, welche einander berühren, und von denen jeder zwei Seitenflächen des Körperwinkels berührt.“

Die Auflösung dieser speziellen Aufgabe ist derjenigen in \Go{or-I2-s14}{No. 14} ähnlich. Statt der dortigen Hülfslinien \(AM\), \(BM\), \(CM\), welche die Winkel des gegebenen Dreiecks halbiren, kommen Bogen grösster Kreise vor, welche die Winkel des gegebenen sphärischen Dreiecks halbiren, u. s. w.

Eine noch allgemeinere Aufgabe als \Go{or-I2-s16}{No. 16} ist folgende, welche in gewisser Art alle bisherigen Aufgaben als spezielle Fälle in sich schliesst.

\Head{\SecKey{I2-s18}\HeadMark{I2-h295}{18. Aufgabe}18.\NL Aufgabe.}
„Wenn auf irgend einer Oberfläche vom zweiten Grade drei beliebige ebene Curven (zweiten Grades) der Grösse und Lage nach gegeben sind: so soll man auf derselben Oberfläche drei andere ebene Curven finden, welche einander berühren, und von denen jede zwei der gegebenen Curven berührt.“

Die Auflösung dieser Aufgabe ist der Form nach den Auflösungen der bisherigen Aufgaben, besonders \Go{or-I2-s16}{No. 16} ganz ähnlich. Es finden nämlich die \NFolio{S1}{40}Hülfsmittel für die bisherigen Auflösungen, auf ähnliche Weise auch bei ebenen Curven, die in einerlei Fläche zweiten Grades liegen, Statt, welches an einem anderen Orte nachgewiesen werden soll. Z. B. zu irgend zwei ebenen Curven, die in einer solchen Fläche liegen, gehören (wie zu zwei Kreisen, die in einer Kugelfläche liegen (\Go{or-I2-s16}{No. 16})), zwei (eigentlich vier) Aehnlichkeitspuncte, und diese sind Pole zweier bestimmten ebenen Curven, (welche in derselben Fläche liegen und) welche in gewisser Art, in Bezug auf die beiden gegebenen Curven, die Stelle der Potenzkreise bei zwei Kreisen auf der Kugelfläche vertreten. Und so ist nun auch die Auflösung der vorliegenden Aufgabe derjenigen in \Go{or-I2-s16}{No. 16} oder in \Go{or-I2-s15}{No. 15} vollkommen ähnlich, so dass letztere in der gegenwärtigen enthalten ist.

\Head{\SecKey{I2-s19}19.}
Endlich ist noch zu bemerken, dass die in den Annalen der Mathematik von \Name{Gergonne}, im I. Bande S. 196 in der Note aufgestellte, dann im II. Bande S. 287 wiederholte, und endlich im X. Bande S. 298 in der Note wiederum in Erinnerung gebrachte Aufgabe:

„In einen gegebenen vierflächigen Körper vier Kugeln zu beschreiben, welche einander berühren, und von denen jede ausserdem drei Seitenflächen des gegebenen Körpers berührt,“ \Sp{mehr als bestimmt ist}, wie leicht zu sehen.

Statt dieser Aufgabe, deren Lösung nur in beschränkten speziellen Fällen möglich ist, kann man folgende Aufgabe aufstellen:

„In einen von vier ebenen Flächen begrenzten gegebenen Körper drei Kugeln zu beschreiben, welche einander berühren, und von denen jede ausserdem drei Seitenflächen des Körpers berührt.“

Diese Aufgabe ist gerade nur \Sp{bestimmt}. Sie zu lösen ist immer möglich.

\Head{\SecKey{I2-s20}\HeadMark{I2-h304}{§ V. Fortsetzung der Folgerungen aus der gemeinschaftlichen Potenz bei Kreisen, die in einerlei Ebene liegen. 20}§ V. Fortsetzung der Folgerungen aus der gemeinschaftlichen Potenz bei Kreisen, die in einerlei Ebene liegen.\NL 20.}
Wenn eine gerade Linie zwei, der Grösse und Lage nach gegebene Kreise schneidet, und durch einen der beiden Aehnlichkeitspuncte derselben geht: so sind nach \Go{or-I2-s7}{No. 7} die nach den Durchschnittspuncten gehenden Radien der Kreise paarweise parallel, und nach \Go{or-I2-s10}{No. 10} ist das Product aus den Abständen zweier solcher Durchschnittpuncte\Sic{4}, deren zugehörige Radien nicht parallel sind, von dem genannten Aehnlichkeitspunct, eine beständige Grösse, welche wir die gemeinschaftliche Potenz der Kreise in Bezug auf den Aehnlichkeitspunct genannt haben. Zum Beispiel: Zieht man aus dem äusseren Aehnlichkeitspuncte \(A\) der beiden gegebenen Kreise \NFolio{S1}{41}\(m\), \(M\) (\Go{or-fig-I2.20}{Fig. 20}) die gerade Linie \(Ab_1bBB_1\), welche die Kreise in den Puncten \(b_1\), \(b\), \(B\), \(B_1\) schneidet: so sind sowohl die Radien \(mb_1\) und \(MB\), als auch \(mb\) und \(MB_1\) parallel; und andererseits sind sowohl die Puncte \(b\) und \(B\), als auch \(b_1\) und \(B_1\), in Bezug auf den Aehnlichkeitspunct \(A\) potenzhaltend, d. h. das Product \(Ab \times AB\) gleich \(Ab_1 \times AB_1\) ist eine beständige Grösse \(a^2\), wie auch immerhin die schneidende Linie ihre Lage ändern mag.

\Figs{\OneFig{I2.20}{20}}
Es ist klar, dass einem bestimmten Punct \(b\) oder \(b_1\) nur ein einziger Punct \(B\) oder \(B_1\) so entspricht, dass beide zusammen in Bezug auf den Aehnlichkeitspunct \(A\) potenzhaltend sind, d. h., dass beide Puncte auf einerlei Seite von \(A\) liegen (im gegenwärtigen Fall), und dass das Product \(Ab \times AB\) oder \(Ab_1 \times AB_1\) einer gegebenen Grösse \(a^2\) gleich ist: so dass also jeder Punct \(B\), welcher mit irgend einem Punct \(b\), der in der Peripherie des Kreises \(m\) liegt, in Bezug auf den Aehnlichkeitspunct \(A\) potenzhaltend ist, nothwendig in der Peripherie des Kreises \(M\) liegt. Daher folgt der nachstehende Satz:

„Ist in einer Ebene ein beliebiger Punct \(A\) und ein Kreis \(m\) der Lage und Grösse nach gegeben, und zieht man aus dem Punct eine gerade Linie, welche den Kreis in den Puncten \(b\), \(b_1\) schneidet, nimmt in dieser Linie die Puncte \(B\), \(B_1\) so an, dass sie mit jenen Puncten \(b\), \(b_1\) auf einerlei Seite von \(A\) liegen, und das Product \(Ab \times AB\) gleich \(Ab_1 \times AB_1\) einer gegebenen Grösse \(a^2\) gleich ist: so ist der geometrische Ort der Puncte \(B\), \(B_1\) die Peripherie eines bestimmten Kreises \(M\), welcher mit dem gegebenen Kreise \(m\) den gegebenen Punct \(A\) zum Aehnlichkeitspunct, und in Bezug auf diesen die genannte Grösse \(a^2\) zur gemeinschaftlichen Potenz hat.“

Aehnliches findet in Bezug auf den innern Aehnlichkeitspunct \(J\)\Sic{5} (\Go{or-I2-s7}{No. 7}) zweier ausser einander liegender Kreise \(m\), \(M\), und bei zwei in einander liegenden, so wie auch bei zwei einander schneidenden Kreisen Statt.

\Head{\SecKey{I2-s21}21.}
Haben die beiden Kreispaare \(m\), \(M\) und \(m_1\), \(M_1\) (\Go{or-fig-I2.21}{Fig. 21}) denselben Punct \(A\) zum Aehnlichkeitspunct, und in Bezug auf denselben gleiche und gleichartige (\Go{or-I2-s12}{No. 12}) gemeinschaftliche Potenzen: so folgt, dass die Puncte, in welchen z. B. die Kreise \(M\), \(M_1\) einander schneiden, mit den Puncten, in welchen die Kreise \(m\), \(m_1\) einander schneiden, in Bezug auf den Aehnlichkeitspunct \(A\) potenzhaltend sind. Denn schneiden die Kreise \(M\), \(M_1\) einander in den Puncten \(B\) und \(C\): so folgt (\Go{or-I2-s20}{No. 20}), dass z. B. derjenige Punct \(b\), welcher mit dem Puncte \(B\), in Bezug auf den Aehnlichkeitspunct \(A\), potenzhaltend ist, vermöge der Voraussetzung und vermöge des Kreispaars \(m\), \(M\), in der Peripherie des Kreises \(m\), und vermöge des Kreispaars \(m_1\), \(M_1\), in der Peripherie des Kreises \(m_1\) liegt, folglich \NFolio{S1}{42}liegt er in beiden Kreisen \(m\), \(m_1\) zugleich, d. h. er ist einer ihrer Durchschnittspuncte. Daher folgt:

\Figs{\OneFig{I2.21}{21}}
„Haben zwei Kreispaare \(m\), \(M\) und \(m_1\), \(M_1\) einen und denselben Punct \(A\) zum Aehnlichkeitspunct, und in Bezug auf denselben gleiche und gleichartige gemeinschaftliche Potenzen: so liegen sowohl die Durchschnittspuncte der Kreise \(M\), \(M_1\) mit denjenigen der Kreise \(m\), \(m_1\), als auch die Durchschnittspuncte der Kreise \(M\), \(m_1\) mit denjenigen der Kreise \(m\), \(M_1\), paarweise mit dem Aehnlichkeitspunct \(A\) in geraden Linien, d. h. \(AbB\), \(AcC\), \(AdD\), \(AeE\) sind gerade Linien.“

Es ist klar, dass, wenn z. B. die Puncte \(B\), \(C\), in welchen die Kreise \(M\), \(M_1\) einander schneiden, zusammenfallen, dann nothwendig auch die beiden Durchschnittspuncte \(b\), \(c\) der Kreise \(m\), \(m_1\) zusammenfallen; woraus, als spezieller Fall des vorliegenden Satzes, der nachstehende folgt:

„Haben zwei Kreispaare \(m\), \(M\) und \(m_1\), \(M_1\) einen und denselben Punct \(A\) zum Aehnlichkeitspunct, und in Bezug auf denselben gleiche und gleichartige gemeinschaftliche Potenzen, und zwei von diesen Kreisen, die nicht ein Paar bilden (z. B. \(M\), \(M_1\)), berühren einander: so berühren auch die beiden übrigen Kreise (\(m\), \(m_1\)) einander, und die beiden Berührungspuncte liegen mit dem Aehnlichkeitspuncte \(A\) in gerader Linie und sind in Bezug auf denselben potenzhaltend.“

Nimmt man an, die beiden Kreise \(m_1\), \(M_1\) fallen in einen einzigen Kreis \(M_1\) zusammen, so folgt ferner:

„Ist die Potenz eines Kreises \(M_1\), in Bezug auf den Aehnlichkeitspunct \(A\) zweier gegebenen Kreise \(m\), \(M\), gleich und gleichartig mit der gemeinschaftlichen Potenz der letzteren Kreise, in Bezug auf denselben Punct: so berührt der Kreis \(M_1\), wenn er einen der beiden Kreise \(m\), \(M\) berührt, auch zugleich den anderen, und es liegen die beiden Berührungspuncte mit dem Punct \(A\) in gerader Linie, und sind in Bezug auf denselben potenzhaltend.“

\Head{\SecKey{I2-s22}22.}
Aus dem Vorliegenden lassen sich unter andern nachstehende merkwürdige Folgerungen ziehen.

Es seien z. B. zwei beliebige, in einander liegende Kreise \(n\), \(N\) (d. h. die Kreise \(cdDC\) und \(feEF\)\Sic{6}) (\Go{or-fig-I2.22}{Fig. 22}) gegeben, \(AG\) sei ihre Linie der gleichen Potenzen (\Go{or-I2-s3}{No. 3}), und von den beiden beliebigen Kreisen \(m\), \(M\) berühre jeder die beiden gegebenen Kreise ungleichartig: so folgt (\Go{or-I2-s13}{No. 13}), dass der äussere Aehnlichkeitspunct \(A\), der beiden Kreise \(m\), \(M\) in der Linie \(GA\) liegt, und ferner folgt (\Go{or-I2-s12}{No. 12}), dass die Potenz jedes der beiden gegebenen Kreise \(n\), \(N\), in Bezug auf den Aehnlichkeitspunct \(A\), gleich und gleichartig ist der gemeinschaftlichen Potenz der Kreise \(m\), \(M\), in Bezug auf denselben Punct. Daher folgt ferner, dass, wenn der Kreis \(m_1\) \NFolio{S1}{43}die drei Kreise \(n\), \(N\), \(m\) berührt, alsdann auch derjenige Kreis \(M_1\), --- welcher mit dem Kreise \(m_1\) den Punct \(A\) zum Aehnlichkeitspunct, und in Bezug auf denselben gleiche und gleichartige gemeinschaftliche Potenz hat, wie das Kreispaar \(m\), \(M\), --- die drei Kreise \(n\), \(N\), \(M\) berührt (\Go{or-I2-s21}{No. 21}). Es ist klar, dass ein Gleiches von einem folgenden Kreispaare \(m_2\), \(M_2\), welches sich an das Kreispaar \(m_1\), \(M_1\) anschliesst, gilt; u. s. w. Man zieht daraus folgende Sätze:

\Figs{\OneFig{I2.22}{22}}
„Beschreibt man irgend zwei beliebige Kreise \(m\), \(M\), von denen jeder zwei, der Grösse und Lage nach gegebene, in einander liegende Kreise \(n\), \(N\) ungleichartig berührt: so liegt ihr äusserer Aehnlichkeitspunct \(A\) in der Linie der gleichen Potenzen (\(GA\)) der gegebenen Kreise; und beschreibt man ferner auf gleiche Weise die Kreispaare \(m_1\), \(M_1\); \(m_2\), \(M_2\); \(m_3\), \(M_3\); \(\ldots\), welche sich an einander anschliessen, d. h., welche einander der Ordnung nach berühren: so hat jedes dieser Kreispaare denselben Punct \(A\) zum äusseren Aehnlichkeitspunct.“

Denkt man sich die Reihe Kreise \(M\), \(M_1\), \(M_2\), \(M_3\), \(\ldots\), von denen jeder die beiden gegebenen Kreise \(n\), \(N\) ungleichartig berührt, und welche einander der Reihe nach berühren, fortgesetzt, bis man wieder nach dem ersten Kreis \(M\) zurückkommt, und so weiter im Ring herum, so sind folgende verschiedene Fälle möglich: entweder kehrt die Reihe in sich selbst zurück oder nicht, d. h. 1) entweder gelangt man schon, wenn man zum ersten Mal zu dem Kreis \(M\) zurückkehrt, zu einem Kreise \(M_{\mathrm{x}}\), welcher sich dem Kreise \(M\) anschliesst, so dass der darauf folgende Kreis \(M_{\mathrm{x}+1}\) mit dem Kreise \(M\) zusammenfällt, oder man gelangt erst, wenn man zum zweiten, dritten, vierten \(\ldots\) Mal nach dem Anfangsgliede der Reihe zurückkehrt, zu einem solchen Kreise \(M_{\mathrm{x}}\), welcher sich gerade an den Kreis \(M\) anschliesst; oder 2) man gelangt nie, so lange man auch die Reihe fortsetzen mag, zu einem solchen Kreise, welcher sich dem Kreise \(M\) anschliesst, so dass der Raum, in welchem sich die Reihe befindet, für die letztere incommensurabel ist. Da nun nach dem vorstehenden Satze die Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\), respective mit den Kreisen \(M\), \(M_1\), \(M_2\), \(\ldots\), den Punct \(A\) zum äusseren Aehnlichkeitspunct haben: so folgt, dass, wenn man in der letzteren Reihe von Kreisen nach einem oder nach mehreren Umläufen, zu einem solchen Kreise \(M_{\mathrm{x}}\) gelangt, welcher sich dem Kreise \(M\) anschliesst (ihn berührt), dann auch in der ersteren Reihe, der ebensovielte Kreis \(m_{\mathrm{x}}\), sich dem Anfangsgliede (\(m\)) dieser Reihe anschliesst, und dass die Reihe \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\mathrm{x}}\) eben so viele Umläufe enthält, als die Reihe \(M\), \(M_1\), \(M_2\), \(\ldots\) \(M_{\mathrm{x}}\). Daraus schliesst man folgenden merkwürdigen Satz:

„Ist der Zwischenraum zwischen zwei, der Grösse und Lage nach gegebenen, in einander liegenden Kreisen \(n\), \(N\), für eine bestimmte Reihe Kreise \(M\), \(M_1\), \(M_2\), \(\ldots\) \(M_{\mathrm{x}}\), von denen jeder jene beiden ungleichartig berührt, \NFolio{S1}{44}und welche einander der Ordnung nach berühren, \Sp{commensurabel}, d. h., besteht die Reihe aus \(x+1\) Gliedern, welche \(u\) Umläufe bilden, und berührt der letzte Kreis \(M_{\mathrm{x}}\) wiederum den ersten \(M\): so ist derselbe Zwischenraum für jede beliebige Reihe Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\mathrm{x}}\), wo man auch das Anfangsglied \(m\) annehmen mag, commensurabel; und es besteht die letztere Reihe ebenfalls aus \(x+1\) Gliedern, welche \(u\) Umläufe bilden, wie jene erstere Reihe.“

Es folgt aus diesem Satze zugleich: „dass, wenn der genannte Zwischenraum für irgend eine bestimmte Reihe Kreise \(M\), \(M_1\), \(M_2\), \(\ldots\) incommensurabel ist, er alsdann für jede andere Reihe Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\) ebenfalls incommensurabel ist.“

Es ist noch zu bemerken, dass, im Fall die genannte Reihe in sich zurückkehrt, d. i. commensurabel ist, und \(u\) die Zahl der Umläufe derselben bezeichnet, dann die Zahl der Glieder der Reihe nicht kleiner sein kann als \(2u+1\).

Aus dem Obigen folgt ferner: „dass, wenn z. B. der Kreis \(q\) die drei Kreise \(m\), \(m_1\), \(N\) berührt, dann auch derjenige Kreis \(Q\), --- welcher mit ihm den Punct \(A\) zum äusseren Aehnlichkeitspunct, und in Bezug auf diesen, gleiche und gleichartige gemeinschaftliche Potenz hat, wie die Kreispaare \(m\), \(M\) und \(m_1\), \(M_1\), --- die drei Kreise \(M\), \(M_1\), \(N\) berührt; oder dass also umgekehrt, die beiden Kreise \(q\), \(Q\), welche man in die beiden, einander entsprechenden, Arbelen (krummlinigen Dreiecke) \(bcd\), \(BCD\) beschreibt, mit den Kreispaaren \(m\), \(M\) und \(m_1\), \(M_1\) ein und denselben Punct \(A\) zum Aehnlichkeitspunct, und in Bezug auf diesen gleiche und gleichartige gemeinschaftliche Potenz haben. Eben so haben diejenigen beiden Kreise \(o\), \(O\), welche man in die Arbelen \(bef\) und \(BEF\) beschreibt, den nämlichen Punct \(A\) zum äusseren Aehnlichkeitspunct, und in Bezug auf diesen gleiche und gleichartige gemeinschaftliche Potenz, wie jedes der genannten Kreispaare. Und beschreibt man ferner in zwei neu entstandene, einander entsprechende Arbelen, wie z. B. in den Arbelos \(bhk\), welcher zwischen den drei Kreisen \(m\), \(m_1\), \(q\) liegt, und in den entsprechenden Arbelos \(BHK\), welcher zwischen den drei Kreisen \(M\), \(M_1\), \(Q\) liegt, zwei Kreise \(r\), \(R\): so haben auch diese den nämlichen Punct \(A\) zum äusseren Aehnlichkeitspunct, u. s. w., von Geschlecht zu Geschlecht, bis in's Unendliche.“

Alle die vorstehenden Sätze finden auf ganz gleiche Weise Statt, wenn anstatt der beiden \Sp{in einander} liegenden Kreise \(n\), \(N\), zwei \Sp{ausser einander} liegende Kreise gegeben sind, wie man leicht einsehen wird.

Ferner finden bei Kreisen, die in einer und derselben Kugelfläche liegen, so wie überhaupt bei ebenen Curven, die in einer und derselben Fläche zweiten Grades liegen, ähnliche Sätze Statt. Endlich finden auch analoge Sätze bei Kugeln im Raume Statt; von welchen Allem, nebst Mehrerem, an einem anderen Ort ausführlicher gehandelt werden soll.

\NFolio{S1}{45}\Head{\SecKey{I2-s23}23.}
Da die Berührungspuncte \(d\), \(D\), in welchen der gegebene Kreis \(N\) die beiden Kreise \(m\), \(M\) berührt, mit dem äusseren Aehnlichkeitspunct \(A\) der letzteren Kreise in gerader Linie liegen (\Go{or-I2-s8}{No. 8}): so folgt, dass, wenn man in dem Puncte \(d\) an die beiden Kreise \(m\), \(N\) (\Go{or-fig-I2.23}{Fig. 23}) die Tangente \(da\) legt, welche die Linie der gleichen Potenzen \(AG\) der gegebenen Kreise \(n\), \(N\) in dem Puncte \(a\) schneidet, dann der Kreis \(m\) mit keinem anderen Kreise \(M\) oder \(\mu\), welcher die gegebenen Kreise \(n\), \(N\) ungleichartig berührt, den Punct \(a\) zum Aehnlichkeitspunct haben kann; sondern dass vielmehr der äussere Aehnlichkeitspunct, welchen der Kreis \(m\) mit irgend einem jener Kreise gemein hat, entweder über oder unter dem Punct \(a\) (in der Linie \(AG\)) liegt, je nachdem sich der letztere Kreis (\(M\) oder \(\mu\)) auf der einen oder auf der anderen Seite des Kreises \(m\) befindet. Z. B., der äussere Aehnlichkeitspunct \(A\) der Kreise \(m\), \(M\) liegt oberhalb, und der äussere Aehnlichkeitspunct \(\alpha\) der Kreise \(m\), \(\mu\) liegt unterhalb des Punctes \(a\).

\Figs{\OneFig{I2.23}{23}}
Da jede beliebige gerade Linie \(ApP\), welche durch den äusseren Aehnlichkeitspunct \(A\) der beiden Kreise \(m\), \(M\) geht, eine äussere Aehnlichkeitslinie dieser Kreise ist (\Go{or-I2-s7}{No. 7}), d. h., da die aus den Mittelpuncten \(m\), \(M\) nach jener Linie gezogenen Parallelen \(mp\), \(MP\) sich wie die Radien der Kreise \(m\), \(M\), oder, wenn man diese Radien durch \(r\), \(R\) bezeichnet, wie \(r\) zu \(R\) verhalten, so ist
\[\frac{mp}{r} = \frac{MP}{R}.\]

Eben so hat man, wenn man nach der Linie \(\alpha\pi p\), welche durch den äusseren Aehnlichkeitspunct \(\alpha\) der Kreise \(m\), \(\mu\) geht, die Parallelen \(mp\), \(\mu\pi\) zieht und den Radius des Kreises \(\mu\) durch \(\rho\) bezeichnet:
\[\frac{mp}{r} = \frac{\mu\pi}{\rho}.\]

Zieht man nun die gerade Linie \(a\pi_1pP_1\): so schneidet sie offenbar von den Linien \(\mu\pi\), \(MP\) die Stücke \(\pi\pi_1\), \(PP_1\) ab, so dass folglich der Quotient \(\frac{mp}{r}\) grösser ist, als jeder der beiden Quotienten \(\frac{\mu\pi_1}{\rho}\) und \(\frac{MP_1}{R}\). Daraus folgt, dass der Quotient des Kreises \(m\) (der dem Kreise \(m\) zugehörige Quotient) ein Grösstes (Maximum) ist. Das heisst:

„Zieht man aus irgend einem Punct \(a\) der Linie der gleichen Potenzen (\(AG\)) zweier gegebenen, in einander liegenden Kreise \(n\), \(N\), eine beliebige gerade Linie \(ap\), und ferner aus den Mittelpuncten \(m\), \(\mu\), \(M\), \(\ldots\) beliebiger Kreise \(m\), \(\mu\), \(M\), \(\ldots\), von denen jeder die gegebenen Kreise ungleichartig berührt, nach jener Linie \(ap\), in irgend einer Richtung, die Parallelen \(mp\), \(\mu\pi_1\), \(MP_1\), \(\ldots\) und dividirt diese durch die Radien \(r\), \(\rho\), \(R\), \(\ldots\) der respectiven Kreise \(m\), \(\mu\), \(M\), \(\ldots\): so ist der Quotient desjenigen Kreises \(m\) \NFolio{S1}{46}(d. h. der Quotient, welcher zu diesem Kreise gehört), welcher mit dem Kreise \(N\) zusammen von der Tangente \(ad\) in einem und demselben Puncte \(d\) berührt wird, unter allen übrigen Quotienten der grösste.“

Aus ganz gleichen Gründen ist auf der anderen Seite der Linie \(ap\): „der Quotient desjenigen Kreises \(m_1\), welcher mit dem Kreise \(N\) zusammen von der Tangente \(ad_1\) in einem und demselben Puncte \(d_1\) berührt wird, unter den Quotienten aller diesseits liegenden Kreise der grösste.“

Nimmt man die zuerst betrachtete Seite der Linie \(ap\) als positiv, und die letztere als negativ an, so ist alsdann: „der Quotient des Kreises \(m\), in Bezug auf die Linie \(ap\), der grösste positive, und der Quotient des Kreises \(m_1\) ist der grösste negative.“

In Bezug auf eine andere Linie aber, welche die gegebenen Kreise \(n\), \(N\) nicht, wie die Linie \(ap\), schneidet, ist von den Quotienten der beiden Kreise \(m\), \(m_1\), der eine unter allen übrigen der grösste, und der andere der kleinste. Nämlich: in Bezug auf irgend eine Linie \(ap_1\), welche den Winkel \(Aam\) theilt, ist der Quotient des Kreises \(m\) unter allen übrigen der kleinste, und der des Kreises \(m_1\) unter allen der grösste; dagegen ist in Bezug auf irgend eine Linie \(ap_2\), welche den Winkel \(Gam_1\) theilt, der Quotient des Kreises \(m\) unter allen übrigen der grösste, und der des Kreises \(m_1\) unter allen der kleinste.

Nach dem Bisherigen kann nun die nachstehende Aufgabe leicht und elegant gelöst werden.

\Head{\HeadMark{I2-h337}{Aufgabe}Aufgabe.}
„Wenn zwei beliebige, in einander liegende Kreise \(n\), \(N\), der Grösse und Lage nach, gegeben sind: so soll man unter allen Kreisen \(m\), \(m_1\), \(\mu\), \(M\), \(\ldots\), von denen jeder jene beiden ungleichartig berührt, denjenigen finden, dessen Quotient in Bezug auf eine gegebene gerade Linie (\(ap\) oder \(ap_1\) oder \(ap_2\)) ein Maximum oder ein Minimum ist, d. h. dass, wenn man aus den Mittelpuncten \(m\), \(m_1\), \(\mu\), \(M\), \(\ldots\) jener Kreise, nach der gegebenen geraden Linie, in irgend einer Richtung, Parallelen zieht, und diese durch die Radien der respectiven Kreise dividirt, dann von diesen Quotienten dem gesuchten Kreise der grösste oder der kleinste zugehöre.“

\Head{\HeadMark{I2-h339}{Auflösung}Auflösung.}
1) Man beschreibe einen willkürlichen Kreis \(K\), welcher die gegebenen Kreise \(n\), \(N\) in den Puncten \(b\), \(b_1\), \(B\), \(B_1\) schneidet, und ziehe die Sehnen \(bb_1\), \(BB_1\), welche derselbe mit den letzteren Kreisen gemein hat, und welche Sehnen einander in einem bestimmten Puncte \(C\) schneiden.

2) Aus dem Puncte \(C\) fälle man auf die Axe \(nN\) der gegebenen Kreise das Loth \(CGa\), welches die gegebene gerade Linie (\(ap\) oder \(ap_1\) oder \(ap_2\)) in dem Punct \(a\) schneidet, und welches Loth die Linie der gleichen Potenzen der beiden gegebenen Kreise \(n\), \(N\) ist (\Go{or-I2-s4}{No. 4}).

\NFolio{S1}{47}3) Aus dem Punct \(a\) lege man die Tangenten \(ae\), \(ae_1\), \(ad\), \(ad_1\) an die gegebenen Kreise \(n\), \(N\), welche die letzteren in den Puncten \(e\), \(e_1\), \(d\), \(d_1\) berühren, und beschreibe

4) diejenigen beiden Kreise \(m\), \(m_1\), von denen der erstere die gegebenen Kreise \(n\), \(N\) in den Puncten \(e\), \(d\), und der letztere in den Puncten \(e_1\), \(d_1\) berührt (\Go{or-I2-s1}{§ 1} \Go{or-I2-s4}{No. 4}): so leisten diese, wie aus dem Obigen folgt, der vorgelegten Aufgabe Genüge.

Beschreibt man ferner diejenigen beiden Kreise \(\nu\), \(\nu_1\), von denen der erste die gegebenen Kreise \(n\), \(N\) in den Puncten \(e_1\), \(d\), und der letztere in den Puncten \(e\), \(d_1\) berührt; so folgt aus ganz ähnlichen Gründen, dass diese Kreise der Aufgabe Genüge leisten, wenn unter allen Kreisen \(\nu\), \(\nu_1 \ldots\), welche die gegebenen \Sp{gleichartig} (anstatt ungleichartig) berühren, diejenigen verlangt werden, deren Quotienten, in Bezug auf die gegebene gerade Linie, ein Maximum oder Minimum sein sollen.

Es ist noch zu bemerken, dass Alles, was in dem Vorliegenden (\Go{or-I2-s23}{No. 23}), in Bezug auf die beiden ineinander liegenden Kreise \(n\), \(N\) gesagt wurde, auch auf ganz ähnliche Weise, in Bezug auf zwei aussereinander liegende Kreise Statt findet. Ferner finden analoge Sätze bei Kugeln im Raume Statt. Wären z. B. anstatt der Kreise \(n\), \(N\) zwei Kugeln, und anstatt der geraden Linie \(ap\) (oder \(ap_1\) oder \(ap_2\)) irgend eine Ebene gegeben, und man sollte unter allen Kugeln, welche die gegebenen beiden Kugeln berühren, diejenigen finden, deren Quotienten in Bezug auf die gegebene Ebene ein Maximum oder Minimum sind: so wäre die Auflösung der vorliegenden bei Kreisen ganz ähnlich. Nämlich die Ebenen \(bb_1\) und \(BB_1\) der Durchschnittskreise einer willkürlichen Kugel \(K\) und der gegebenen Kugeln \(n\), \(N\), schneiden einander in einer bestimmten geraden Linie \(C\), die durch diese Linie \(C\) gehende und zur Axe \(NnG\) senkrecht stehende Ebene \(CGa\) schneidet die gegebene Ebene \(pa\) in einer bestimmten Linie \(a\), und die durch diese Linie \(a\) an die gegebenen Kugeln gelegten Berührungsebenen, berühren dieselben in den nämlichen Puncten \(e\), \(e_1\), \(d\), \(d_1\), in welchen sie von den gesuchten Kugeln \(m\), \(m_1\), \(\nu\), \(\nu_1\) berührt werden.

\Head{\SecKey{I2-s24}\HeadMark{I2-h346}{§ VI. Verallgemeinerung eines von Pappus überlieferten (alten) Satzes. 24}§ VI. Verallgemeinerung eines von Pappus überlieferten (alten) Satzes.\NL 24.}
\Name{Pappus} (\emph{Collectiones mathematicae, libr.} IV. vom XII. bis zum XVIII. Theorem) beweist folgenden, wie er sagt, \Sp{alten} Satz\Fn{„\emph{Circumfertur in quibusdam libris antiqua propositio huiusmodi.}“}:

„Beschreibt man eine Reihe Kreise \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\) \(m_{\mathrm{x}}\) (\Go{or-fig-I2.24}{Fig. 24}. 25), von denen jeder die beiden gegebenen, einander in \(B\) berührenden Kreise \(M_1\), \(M_2\) berührt, und welche einander der Reihe nach (äusserlich) berühren: \NFolio{S1}{48}so bilden die Quotienten, die entstehen, wenn man die aus den Mittelpuncten \(m_1\), \(m_2\), \(m_3\), \(\ldots\) \(m_{\mathrm{x}}\) auf die Axe \(M_1M_2\) gefällten Lothe \(m_1P_1\), \(m_2P_2\), \(m_3P_3\), \(\ldots\) \(m_{\mathrm{x}}P_{\mathrm{x}}\), durch die Radien \(r_1\), \(r_2\), \(r_3\), \(\ldots\) \(r_{\mathrm{x}}\) der respectiven Kreise \(m_1\), \(m_2\), \(m_3\), \(\ldots\) \(m_{\mathrm{x}}\) dividirt, folgende arithmetische Reihe:

\Figs{\OneFig{I2.24}{24}}
a) Wenn der Mittelpunct \(m_1\) des ersten Kreises \(m_1\) der genannten Reihe in der Axe \(M_1M_2\) der gegebenen Kreise liegt, so ist (\Go{or-fig-I2.24}{Fig. 24})
\[\begin{array}{lcccccc} & \frac{m_1P_1}{r_1}, & \frac{m_2P_2}{r_2}, & \frac{m_3P_3}{r_3}, & \frac{m_4P_4}{r_4}, & \ldots & \frac{m_{\mathrm{x}}P_{\mathrm{x}}}{r_{\mathrm{x}}} \\ \text{gleich} & 0, & 2, & 4, & 6, & \ldots & (x-1).2. \end{array}\]

b) Wenn der erste Kreis \(m_1\) der genannten Reihe die Axe \(M_1M_2\) der gegebenen Kreise berührt, so ist (\Go{or-fig-I2.25}{Fig. 25}):
\[\begin{array}{lcccccc} & \frac{m_1P_1}{r_1}, & \frac{m_2P_2}{r_2}, & \frac{m_3P_3}{r_3}, & \frac{m_4P_4}{r_4}, & \ldots & \frac{m_{\mathrm{x}}P_{\mathrm{x}}}{r_{\mathrm{x}}} \\ \text{gleich} & 1, & 3, & 5, & 7, & \ldots & 2x-1.\text{“} \end{array}\]

\Figs{\OneFig{I2.25}{25}}
Oder der eigentliche Satz, aus welchem diese beiden Fälle (a, b) blosse Folgerungen sind, ist der nachstehende (\emph{Theorem} XV. \emph{libr.} IV.):

c) „Wenn zwei Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.26}{Fig. 26}), die einander in \(B\) berühren, der Grösse und Lage nach gegeben sind, und man beschreibt irgend zwei beliebige Kreise \(m_1\), \(m_2\), welche einander in \(b\) (äusserlich) berühren, und von denen jeder jene beiden Kreise berührt, fällt sodann aus den Mittelpuncten \(m_1\), \(m_2\) auf die Axe \(M_1M_2\) der gegebenen Kreise die Lothe \(m_1P_1\), \(m_2P_2\), und dividirt diese Lothe durch die Radien \(r_1\), \(r_2\) der respectiven Kreise \(m_1\), \(m_2\): so ist der dem letzteren Kreise (\(m_2\)) zugehörige Quotient um 2 grösser als der erstere, d. h. es ist
\[\frac{m_1P_1}{r_1}+2 = \frac{m_2P_2}{r_2},\]
oder, wie sich \Name{Pappus} ausdrückt: das Loth \(m_1P_1\), plus dem Durchmesser des zugehörigen Kreises \(m_1\), verhält sich zu diesem Durchmesser wie das Loth \(m_2P_2\) zum Durchmesser des zugehörigen Kreises \(m_2\), d. i.,
\[\frac{m_1P_1+2r_1}{2r_1} = \frac{m_2P_2}{2r_2}.\text{“}\]

\Figs{\OneFig{I2.26}{26}}
Bedient man sich der Hülfsmittel und Kunstausdrücke, welche in den vorhergehenden Paragraphen (I, II, III) enthalten sind: so kann der Satz, wie folgt, bewiesen werden.

A. Die gerade Linie \(AB\) (\Go{or-fig-I2.26}{Fig. 26}), welche die beiden gegebenen Kreise \(M_1\), \(M_2\) in dem Puncte \(B\) berührt, ist zugleich die Linie der gleichen Potenzen derselben. (§ I. \Go{or-I2-s3}{No. 3}.)

B. Da jeder der beiden Kreise \(M_1\), \(M_2\) die beiden Kreise \(m_1\), \(m_2\) gleichartig berührt, so folgt:

\NFolio{S1}{49}\(\alpha\)) dass die Linie \(BA\) (als Linie der gleichen Potenzen der Kreise \(M_1\), \(M_2\)) durch den äusseren Aehnlichkeitspunct der Kreise \(m_1\), \(m_2\) geht (\Go{or-I2-s13}{No. 13}), und dass daher der Punct \(A\), in welchem die Axe \(m_1m_2\) die Tangente \(BA\) schneidet, der äussere Aehnlichkeitspunct der Kreise \(m_1\), \(m_2\) ist;

\(\beta\)) dass ferner die aus den Mittelpuncten \(m_1\), \(m_2\) nach der Linie \(AB\) gezogenen Parallellinien sich verhalten wie die Radien \(r_1\), \(r_2\) der respectiven Kreise \(m_1\), \(m_2\) (\Go{or-I2-s7}{No. 7}), dass also z. B.
\[Am_2:Am_1 = r_2:r_1;\]
und, da \(AB\), \(m_2P_2\), \(m_1P_1\) zu der Axe \(BM_1M_2\) senkrecht, mithin unter sich parallel sind, dass auch
\[BP_2:BP_1 = r_2:r_1;\]

\(\gamma\)) dass endlich jeder der beiden Kreise \(M_1\), \(M_2\) in Bezug auf den äusseren Aehnlichkeitspunct \(A\) der Kreise \(m_1\), \(m_2\) potenzhaltend ist, so dass das Quadrat der Tangente \(AB\) gleich ist der gemeinschaftlichen Potenz der Kreise \(m_1\), \(m_2\) in Bezug auf ihren äusseren Aehnlichkeitspunct \(A\) (\Go{or-I2-s12}{No. 12}).

C. Da ferner auch das Quadrat der Linie \(Ab\) gleich ist der gemeinschaftlichen Potenz der Kreise \(m_1\), \(m_2\), in Bezug auf den Punct \(A\) (weil in dem Berührungspunct \(b\) zwei potenzhaltende Puncte (\Go{or-I2-s12}{No. 12}) zusammen fallen): so folgt (\(\gamma\)), dass \(AB^2\) gleich \(Ab^2\), und mithin auch \(AB\) gleich \(Ab\) ist.

D. Nach der Voraussetzung sind die Radien \(m_2C\) und \(m_1D\) der Kreise \(m_1\), \(m_2\) parallel (senkrecht zur Axe \(BM_1M_2\)), daher liegen die drei Puncte \(DbC\) in gerader Linie (\Go{or-I2-s7}{No. 7}); und da \(AB\) gleich \(Ab\) und \(m_2b\) gleich \(m_2C\) (als Radien des Kreises \(m_2\)) und auch \(AB\) und \(m_2C\) parallel sind: so liegen auch die drei Puncte \(BCb\) in gerader Linie, und mithin ist \(BCbD\) eine gerade Linie.

E. Zieht man nun noch die gerade Linie \(Bm_2E\), so hat man:
\[ED:m_2C = BP_1:BP_2 = r_1:r_2 \quad \text{(B, \(\beta\)),}\]
oder, wenn man bemerkt, dass \(m_2C\) gleich \(r_2\),
\[ED:r_2 = r_1:r_2\]
und folglich:
\[ED = r_1,\]
und da auch \(m_1D\) gleich \(r_1\),
\[m_1E = 2r_1.\]
Nun ist ferner
\[EP_1:m_2P_2 = BP_1:BP_2 = r_1:r_2 \quad \text{(B, \(\beta\)),}\]
oder da
\[EP_1 = m_1P_1+m_1E = m_1P_1+2r_1,\]
so ist:
\[m_1P_1+2r_1:m_2P_2 = r_1:r_2,\] \NFolio{S1}{50}und folglich:
\[\frac{m_1P_1}{r_1}+2 = \frac{m_2P_2}{r_2},\]
welches der obige Satz (c) ist.

[In dem Falle, wo die Kreise \(M_1\), \(M_2\) sich äusserlich berühren, kann einer der Kreise \(m_1\), \(m_2\), z. B. \(m_2\), die drei anderen auch einschliessend berühren, und dann gilt die Gleichung:
\[2-\frac{m_1P_1}{r_1} = \frac{m_2P_2}{r_2},\]
welche in ähnlicher Weise wie die vorstehende bewiesen wird.]

Denkt man sich nun eine Reihe Kreise \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\) \(m_{\mathrm{x}}\), von denen jeder die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt, und welche einander der Reihe nach (äusserlich) berühren: so hat man nach dem vorliegenden Satze:
\[\begin{aligned} \frac{m_2P_2}{r_2} &= \frac{m_1P_1}{r_1}+2, \\ \frac{m_3P_3}{r_3} &= \frac{m_2P_2}{r_2}+2 = \frac{m_1P_1}{r_1}+4, \\ \frac{m_4P_4}{r_4} &= \frac{m_3P_3}{r_3}+2 = \frac{m_1P_1}{r_1}+6, \\ &\ldots \\ \frac{m_{\mathrm{x}}P_{\mathrm{x}}}{r_{\mathrm{x}}} &= \cdots = \frac{m_1P_1}{r_1}+2(x-1). \end{aligned}\]

Oder, wenn man zur Abkürzung \(\frac{m_1P_1}{r_1}\) gleich \(q\), und
\[m_2P_2 = p_2, \quad m_3P_3 = p_3, \quad \ldots, \quad m_{\mathrm{x}}P_{\mathrm{x}} = p_{\mathrm{x}}\]
setzt, so ist:
\[\frac{p_2}{r_2} = q+2; \quad \frac{p_3}{r_3} = q+4; \quad \frac{p_4}{r_4} = q+6; \quad \ldots \quad \frac{p_{\mathrm{x}}}{r_{\mathrm{x}}} = q+2(x-1).\]

Setzt man \(q\) gleich 0, d. h., nimmt man an, der Mittelpunct \(m_1\) des ersten Kreises liege in der Axe \(M_1M_2\) der gegebenen Kreise (\Go{or-fig-I2.24}{Fig. 24}), so hat man:
\[\frac{p_2}{r_2} = 2; \quad \frac{p_3}{r_3} = 4; \quad \frac{p_4}{r_4} = 6; \quad \ldots \quad \frac{p_{\mathrm{x}}}{r_{\mathrm{x}}} = 2(x-1),\]
welches der obige spezielle Satz (a) ist.

Und setzt man \(q\) gleich 1, d. h., nimmt man an, der erste Kreis \(m_1\) berühre die Axe \(M_1M_2\) der gegebenen Kreise (\Go{or-fig-I2.25}{Fig. 25}), so hat man:
\[\frac{p_1}{r_1} = 1; \quad \frac{p_2}{r_2} = 3; \quad \frac{p_3}{r_3} = 5; \quad \frac{p_4}{r_4} = 7; \quad \ldots \quad \frac{p_{\mathrm{x}}}{r_{\mathrm{x}}} = 2x-1,\]
welches der obige spezielle Satz (b) ist.

Es ist klar, dass der Hauptsatz (c) unverändert wahr bleibt, wenn auch der Kreis \(M_2\) sich immer mehr ausdehnt, bis er zuletzt in die gerade \NFolio{S1}{51}Linie \(BA\) übergeht; und dass dieser Satz ferner auch dann noch Statt findet, wenn der Kreis \(M_2\) durch die gerade Linie \(BA\) gegangen ist, und auf der anderen Seite derselben wieder als eigentlicher Kreis zum Vorschein kommt, so dass nun die beiden Kreise \(M_1\) und \(M_2\) einander äusserlich berühren. Wen diese Ableitungen nicht befriedigen, für den bemerken wir, dass der Beweis für die abgeleiteten Fälle dem vorstehenden ganz ähnlich ist. \Name{Pappus} beweist jeden Fall besonders.

\Head{\SecKey{I2-s25}25.}
Wiewohl wir beim ersten Anblick des vorstehenden interessanten Satzes die Vermuthung hegten, dass derselbe einer grösseren Ausdehnung fähig sein müsse: so fanden wir doch nicht sogleich den Weg, auf welchem dieses Ziel leicht zu erreichen war. Das nachstehende Verfahren, durch welches wir unseren Endzweck zum Theil erreichten, ist ziemlich einfach, kann aber vielleicht, zumal da nun das Gesetz bekannt ist, noch auf einem anderen, kürzeren Wege bewiesen werden. Das Hauptresultat, welches wir gefunden haben und welches wir weiter unten beweisen werden, ist das bestimmte Gesetz zwischen den Quotienten, die entstehen, wenn man aus den Mittelpuncten \(m_1\), \(m_2\) der beiden Kreise \(m_1\), \(m_2\) (\Go{or-fig-I2.26}{Fig. 26}) auf irgend einen beliebigen Durchmesser eines der beiden gegebenen Kreise \(M_1\), \(M_2\) (anstatt auf die Axe \(BM_1M_2\) (\Go{or-I2-s24}{No. 24})) Lothe fällt, und diese durch die Radien \(r_1\), \(r_2\) der respectiven Kreise \(m_1\), \(m_2\) dividirt.

Wir bemerken hier beiläufig, dass nun noch die folgende allgemeinere Aufgabe zu lösen übrig bleibt:

„Ein Gesetz zwischen den beiden Quotienten zu finden, die dadurch entstehen, dass man aus den Mittelpuncten \(m_1\), \(m_2\) der beiden Kreise \(m_1\), \(m_2\) auf irgend eine gerade Linie \(L\) Lothe fällt, und dieselben durch die Radien \(r_1\), \(r_2\) der respectiven Kreise \(m_1\), \(m_2\) dividirt (\Go{or-I2-s24}{No. 24} c).“

\Head{\SecKey{I2-s26}26.}
Berühren sich die beiden gegebenen Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.27}{Fig. 27}) in \(B\), berührt ferner jeder der beiden Kreise \(m\), \(M\) die beiden gegebenen, liegt der Mittelpunct \(M\) des letzteren, in der Axe \(M_1M_2\), und bezeichnet man die Radien der vier Kreise \(M_1\), \(M_2\), \(M\), \(m\) respective durch \(R_1\), \(R_2\), \(R\), \(r\), so ist:
\[AC = BC-BA \text{ oder } 2R = 2R_2-2R_1,\]
oder
\[R = R_2-R_1,\]
und andererseits ist auch
\[BM = R_2+R_1.\]
Ferner ist:
\[BP:BM = r:R \quad \text{(No. 24, B, \(\beta\)),}\] \NFolio{S1}{52}oder
\[BP:R_2+R_1 = r:R_2-R_1,\]
und folglich:
\[BP = \frac{R_2+R_1}{R_2-R_1} \cdot r. \tag{1}\]

\Figs{\OneFig{I2.27}{27}}
Setzt man zur Abkürzung das aus dem Mittelpunct \(m\) auf die Axe \(M_1M_2M\) gefällte Loth \(mP\) gleich \(p\), und \(M_1P\) gleich \(U\), \(M_2P\) gleich \(u\), \(M_1m\) gleich \(L\), \(M_2m\) gleich \(l\), so findet man leicht folgende Gleichungen:
\[L = R_1+r; \quad R_2 = l+r; \quad BP = R_1+U = R_2+u. \tag{2}\]
Nun ist vermöge des rechtwinkligen Dreiecks \(M_2Pm\):
\[l^2 = p^2+u^2,\]
oder wenn man \(u\) aus (2) und (1) substituirt,
\[\begin{aligned} l^2 &= p^2+(BP-R_2)^2 \\ &= p^2+\left(\frac{R_2+R_1}{R_2-R_1} \cdot r-(l+r)\right)^2 \\ &= p^2+\left(\frac{2R_1}{R_2-R_1} \cdot r-l\right)^2, \end{aligned}\]
woraus
\[l = \frac{\frac{p^2}{r^2}+\left(\frac{2R_1}{R_2-R_1}\right)^2}{2 \cdot \frac{2R_1}{R_2-R_1}} \cdot r,\]
oder, wenn man den Quotienten \(\frac{p}{r}\) gleich \(q\) und \(\frac{R_1}{R_2-R_1}\) gleich \(\pi\) setzt,
\[l = \frac{q^2+4\pi^2}{4\pi} \cdot r \tag{3}\]
folgt. Auf gleiche Weise findet man
\[L = \frac{q^2+4(\pi+1)^2}{4(\pi+1)} \cdot r. \tag{4}\]

Aus der obigen Gleichung \(l^2 = p^2+u^2\) findet man ferner:
\[\begin{aligned} u^2 &= l^2-p^2 = (l+p)(l-p) \\ &= \left(\frac{q^2+4\pi^2}{4\pi} \cdot r+qr\right)\left(\frac{q^2+4\pi^2}{4\pi} \cdot r-qr\right) \\ &= \left(\frac{q^2-4\pi^2}{4\pi}\right)^2 \cdot r^2, \end{aligned}\]
und folglich:
\[u = \frac{q^2-4\pi^2}{4\pi} \cdot r, \tag{5}\]
und eben so:
\[U = \frac{q^2-4(\pi+1)^2}{4(\pi+1)} \cdot r. \tag{6}\]

\NFolio{S1}{53}Endlich ergeben sich aus (2) und (3) unmittelbar folgende Werthe für die Radien der beiden gegebenen Kreise \(M_1\), \(M_2\):
\[R_2 = \frac{q^2+4\pi(\pi+1)}{4\pi} \cdot r, \tag{7}\]
\[R_1 = \frac{q^2+4(\pi+1)\pi}{4(\pi+1)} \cdot r. \tag{8}\]

Man sieht aus (3) und (5), dass die beiden Linien \(l\) und \(u\) immer zu dem Radius \(r\) commensurabel sind, sobald \(p\) zu \(r\) (d. i. \(q\)) und \(R_1\) zu \(R_2-R_1\) (d. i. \(\pi\)) commensurabel ist. Bevor wir unseren Hauptgegenstand weiter verfolgen, wollen wir zuerst einige Fälle, wo die genannten Grössen respective commensurabel sind, betrachten. Z. B.

a) Nimmt man \(\pi\) gleich 1, d. i. \(R_2\) gleich \(2R_1\) an, so hat man (Gl. (3) bis (6))
\[\begin{aligned} \frac{l}{r} &= \frac{q^2+4}{4} \text{ und } \frac{L}{r} = \frac{q^2+16}{8}, \\ \frac{u}{r} &= \frac{q^2-4}{4} \text{ und } \frac{U}{r} = \frac{q^2-16}{8}. \end{aligned}\]
Bezieht man diese Ausdrücke auf eine Reihe Kreise \(m_1\), \(m_2\), \(m_3\), \(\ldots\) (\Go{or-fig-I2.28}{Fig. 28}), welche sich aneinander anschliessen, und wo der Mittelpunct \(m_1\) des ersten derselben in der Axe \(M_1M_2\) der gegebenen Kreise liegt, so hat \(q\) respective die Werthe (\Go{or-I2-s24}{No. 24}, a): 0, 2, 4, 6, 8, \(\ldots\) \(2(n-1)\), und daher hat \(\frac{l}{r}\) respective die Werthe: 1, 2, 5, 10, \(\ldots\) \((n-1)^2+1\); \(\frac{L}{r}\) die Werthe: 2, \(\frac{5}{2}\), 4, \(\frac{13}{2}\), \(\ldots\) \(\frac{(n-1)^2+4}{2}\); \(\frac{u}{r}\) die Werthe: \(-1\), 0, 3, 8, \(\ldots\) \((n-1)^2-1\); und endlich hat \(\frac{U}{r}\) respective die Werthe: \(-2\), \(-\frac{3}{2}\), 0, \(\frac{5}{2}\), \(\ldots\) \(\frac{(n-1)^2-4}{2}\); welches folgende Tabelle giebt.
\[\begin{array}{|r|r|r|r|r|r|c|c|} \hline \text{Kreise.} & m_1 & m_2 & m_3 & m_4 & m_5 & \ldots & m_{\mathrm{n}} \\ \hline p:r = q = & 0 & 2 & 4 & 6 & 8 & \ldots & 2(n-1) \\ \hline l:r = & 1 & 2 & 5 & 10 & 17 & \ldots & (n-1)^2+1 \\ \hline L:r = & 2 & \frac{5}{2} & 4 & \frac{13}{2} & 10 & \ldots & \frac{(n-1)^2+4}{2} \\ \hline u:r = & -1 & 0 & 3 & 8 & 15 & \ldots & (n-1)^2-1 \\ \hline U:r = & -2 & -\frac{3}{2} & 0 & \frac{5}{2} & 6 & \ldots & \frac{(n-1)^2-4}{2} \\ \hline \end{array}\]

\Figs{\OneFig{I2.28}{28}}
\NFolio{S1}{54}Man sieht hieraus, dass die vier Mittelpuncte \(M_1\), \(M_2\), \(m_2\), \(m_3\) ein Rechteck bestimmen, dessen Seiten \(M_2m_2\) und \(M_2M_1\) sich verhalten wie \(4:3\).

b) Nimmt man \(R_2\) gleich \(3R_1\), so ist
\[\pi = \frac{R_1}{R_2-R_1} = \frac{1}{2}\]
und
\[\begin{aligned} \frac{l}{r} &= \frac{q^2+1}{2}, \quad \frac{L}{r} = \frac{q^2+9}{6}, \\ \frac{u}{r} &= \frac{q^2-1}{2}, \quad \frac{U}{r} = \frac{q^2-9}{6}. \end{aligned}\]

Hiernach erhält man für eine Reihe Kreise \(m_1\), \(m_2\), \(m_3\), \(\ldots\) (\Go{or-fig-I2.29}{Fig. 29}), welche sich der Ordnung nach berühren, und von denen der erste \(m_1\) die Axe \(M_1M_2\) der gegebenen Kreise berührt, so dass also \(q\) respective die Werthe: 1, 3, 5, 7, \(\ldots\) \(2n-1\) hat (\Go{or-I2-s24}{No. 24}, b), folgende Tabelle:
\[\begin{array}{|r|r|r|r|r|r|c|c|} \hline \text{Kreise.} & m_1 & m_2 & m_3 & m_4 & m_5 & \ldots & m_{\mathrm{n}} \\ \hline p:r = q = & 1 & 3 & 5 & 7 & 9 & \ldots & 2n-1 \\ \hline l:r = & 1 & 5 & 13 & 25 & 41 & \ldots & \frac{(2n-1)^2+1}{2} \\ \hline L:r = & \frac{5}{3} & \frac{9}{3} & \frac{17}{3} & \frac{29}{3} & \frac{45}{3} & \ldots & \frac{(2n-1)^2+9}{6} \\ \hline u:r = & 0 & 4 & 12 & 24 & 40 & \ldots & \frac{(2n-1)^2-1}{2} \\ \hline U:r = & -\frac{4}{3} & 0 & \frac{8}{3} & \frac{20}{3} & \frac{36}{3} & \ldots & \frac{(2n-1)^2-9}{6} \\ \hline \end{array}\]

\Figs{\OneFig{I2.29}{29}}
c) Nimmt man an, der Kreis \(M_2\) gehe, durch unendliche Vergrösserung, in die gerade Linie \(AB\) (\Go{or-fig-I2.30}{Fig. 30}) (Tangente des Kreises \(M_1\)) über, so ist \(R_2\) gleich \(\infty\), mithin \(\pi\) gleich \(\frac{R_1}{\infty-R_1}\) gleich 0, und daher
\[\begin{aligned} \frac{l}{r} &= \frac{q^2}{0} = \infty, \quad \frac{L}{r} = \frac{q^2+4}{4} \\ \frac{u}{r} &= \frac{q^2}{0} = \infty, \quad \frac{U}{r} = \frac{q^2-4}{4} \\ \frac{R_2}{r} &= \frac{q^2}{0} = \infty, \quad \frac{R_1}{r} = \frac{q^2}{4} \quad \text{((7) und (8)).} \end{aligned}\]

\Figs{\OneFig{I2.30}{30}}
Für eine Reihe Kreise \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\), welche einander der Ordnung nach berühren, und von denen der erste \(m_1\) die, zu der Axe \(BC\) \NFolio{S1}{55}senkrecht stehende, gerade Linie \(CD\) ist, erhält man, da \(q\) respective die Werthe 0, 2, 4, 6, \(\ldots\) \(2(n-1)\) hat (\Go{or-I2-s24}{No. 24}, a), folgende Tabelle:
\[\begin{array}{|r|r|r|r|r|r|r|c|c|} \hline \text{Kreise.} & m_1 & m_2 & m_3 & m_4 & m_5 & m_6 & \ldots & m_{\mathrm{n}} \\ \hline p:r = q = & 0 & 2 & 4 & 6 & 8 & 10 & \ldots & 2(n-1) \\ \hline L:r = & 1 & 2 & 5 & 10 & 17 & 26 & \ldots & (n-1)^2+1 \\ \hline U:r = & -1 & 0 & 3 & 8 & 15 & 24 & \ldots & (n-1)^2-1 \\ \hline R_1:r = & 0 & 1 & 4 & 9 & 16 & 25 & \ldots & (n-1)^2 \\ \hline \end{array}\]
Wie man sieht, ist hierbei die Reihe der Werthe von \(\frac{R_1}{r}\) am auffallendsten.

\Head{\SecKey{I2-s27}27.}
Es sei \(AC\) (\Go{or-fig-I2.31}{Fig. 31}) irgend ein beliebiger Durchmesser eines der beiden gegebenen Kreise \(M_1\), \(M_2\), welche sich in \(B\) berühren, z. B. des Kreises \(M_2\). Den Winkel \(AM_2M_1\), welchen derselbe mit der Axe \(M_1M_2\) bildet, wollen wir durch \(\alpha\), und das aus dem Mittelpunct \(M_1\) auf den Durchmesser \(AC\) gefällte Loth \(M_1H\) durch \(h\) bezeichnen.

\Figs{\OneFig{I2.31}{31}}
Von den Kreisen \(m\), \(m_1\), von denen jeder die beiden gegebenen Kreise berührt, sei der letztere ganz beliebig, dagegen liege der Mittelpunct \(m\) des ersteren in dem genannten Durchmesser \(AC\). Aus den Mittelpuncten \(m\), \(m_1\) fälle man die Lothe \(mP\) gleich \(p\), \(m_1P_1\) gleich \(p_1\) auf die Axe \(M_1M_2\), und ferner aus dem Mittelpunct \(m_1\) das Loth \(m_1H_1\) gleich \(h_1\) auf den Durchmesser \(AC\). Die Radien der Kreise \(M_1\), \(M_2\), \(m\), \(m_1\) bezeichnen wir, wie oben, durch \(R_1\), \(R_2\), \(r\), \(r_1\), und setzen zur Abkürzung:
\[\frac{M_1H}{R_1} \text{ oder } \frac{h}{R_1} = Q, \text{ und } \frac{R_1}{M_1M_2} \text{ oder } \frac{R_1}{R_2-R_1} = \pi,\]
so ist
\[\sin\alpha = \frac{M_1H}{M_1M_2} = \frac{h}{R_2-R_1} = \pi.Q. \tag{1}\]
Bezeichnet man ferner die Winkel \(H_1M_2m_1\) und \(P_1M_2m_1\) durch \(\beta\) und \(\gamma\), so ist, wie bekannt:
\[\sin\beta = \sin(\alpha-\gamma) = \sin\alpha.\cos\gamma-\cos\alpha.\sin\gamma,\]
oder
\[\frac{h_1}{m_1M_2} = \frac{P_1M_2}{m_1M_2} \cdot \sin\alpha-\frac{m_1P_1}{m_1M_2} \cdot \cos\alpha,\]
und folglich:
\[h_1 = P_1M_2.\sin\alpha-m_1P_1.\cos\alpha. \tag{2}\]
Oder wenn man für \(P_1M_2\) und \(m_1P_1\) nach \Go{or-I2-s26}{No. 26}, woselbst sie durch \(u\) \NFolio{S1}{56}und \(p\) bezeichnet sind, ihre Werthe \(\frac{q_1^2-4\pi^2}{4\pi} \cdot r_1\) und \(q_1r_1\) setzt, so kommt
\[h_1 = \frac{q_1^2-4\pi^2}{4\pi} \cdot r_1.\sin\alpha-q_1r_1.\cos\alpha. \tag{3}\]
Diese Gleichung gilt für jeden beliebigen Kreis \(m_1\), welcher die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt. Für den Kreis \(m\) ist aber das Loth \(h\) gleich 0, daher hat man:
\[0 = \frac{q^2-4\pi^2}{4\pi} \cdot r.\sin\alpha-qr.\cos\alpha,\]
und mithin:
\[\cos\alpha = \frac{q^2-4\pi^2}{4\pi q} \cdot \sin\alpha, \tag{4}\]
wo
\[q = \frac{mP}{r} = \frac{p}{r}.\]

Wird dieser Werth von \(\cos\alpha\) in die Gleichung (3) substituirt, so kommt:
\[\frac{h_1}{r_1} = \left(\frac{q_1^2-4\pi^2}{4\pi}-q_1 \cdot \frac{q^2-4\pi^2}{4\pi q}\right)\sin\alpha. \tag{5}\]
Setzt man in dieser Gleichung \(\pi.Q\) statt \(\sin\alpha\) (1) und \(q+2n\) statt \(q_1\), wo \(n\) die Stelle anzeigt, welche der Kreis \(m_1\) nach dem Kreise \(m\) einnimmt, so erhält man:
\[\begin{aligned} \frac{h_1}{r_1} &= \left(\frac{(q+2n)^2-4\pi^2}{4\pi}-(q+2n)\frac{q^2-4\pi^2}{4\pi q}\right)\pi.Q \\ &= Q.n^2+Q \cdot \frac{q^2+4\pi^2}{4q} \cdot 2n. \end{aligned}\]

Bemerkt man aber, dass nach \Go{or-I2-s26}{No. 26} Gl. (3) die Linie
\[mM_2 = l = \frac{q^2+4\pi^2}{4\pi} \cdot r \text{ und } mP = p = qr,\]
also
\[\sin\alpha = \frac{mP}{mM_2} = p:l = qr:\frac{q^2+4\pi^2}{4\pi} \cdot r = \frac{4q\pi}{q^2+4\pi^2},\]
und auch
\[\sin\alpha = \pi.Q\]
nach Gl. (1), folglich
\[\pi Q = \frac{4q\pi}{q^2+4\pi^2},\]
oder
\[Q\frac{q^2+4\pi^2}{4q} = 1,\] \NFolio{S1}{57}so geht die vorliegende Gleichung in folgende über:
\[\frac{h_1}{r_1} = Qn^2+2n, \tag{6}\]
das heisst:

„Man findet den Quotienten (\(h_1:r_1\)) für irgend einen Kreis \(m_1\), welcher die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt, in Bezug auf den angenommenen Durchmesser \(AC\), aus der Stellenzahl \(n\) dieses Kreises \(m_1\), von dem Kreise \(m\) an gerechnet, und aus dem Quotienten \(\frac{M_1H}{R_1}\) gleich \(Q\) des Kreises \(M_1\), in Bezug auf denselben Durchmesser \(AC\).“

Liegt der Kreis \(m_1\) auf der anderen Seite des Kreises \(m\), wie z. B. der Kreis \(\mu_1\): so ist \(n\) als negativ zu betrachten, und man hat für diesen Fall:
\[\frac{h_1}{r_1} = Qn^2-2n. \tag{7}\]

Die beiden Formeln (6) und (7) gelten auf ganz gleiche Weise, wenn man anstatt des Durchmessers \(AC\), irgend einen beliebigen Durchmesser des Kreises \(M_1\) annimmt; nur würde sich im letzteren Falle der Quotient \(Q\) auf den Kreis \(M_2\) beziehen.

Der obige \Sp{alte} Satz (\Go{or-I2-s24}{No. 24}, c) ist ein spezieller Fall des vorliegenden Satzes (Gl. (6) und (7)); man erhält jenen, wenn man bei diesem \(Q\) gleich 0 setzt, d. h. wenn der angenommene Durchmesser \(AC\) mit der Axe \(M_1M_2\) zusammenfällt.

Bezeichnet man den Quotienten \(\frac{h_1}{r_1}\) durch \(Q_1\), und den Quotienten \(h_{\mathrm{x}}:r_{\mathrm{x}}\) eines Kreises \(m_{\mathrm{x}}\), welcher die \((x-1)^{\text{te}}\) Stelle nach dem Kreise \(m_1\) einnimmt, durch \(Q_{\mathrm{x}}\), so ist nach Gl. (6):
\[\begin{aligned} Q_1 &= Qn^2+2n, \\ Q_{\mathrm{x}} &= Q(n+x-1)^2+2(n+x-1). \end{aligned}\]
Wird aus diesen beiden Gleichungen \(n\) eliminirt, so findet man
\[Q_{\mathrm{x}} = Q(x-1)^2 \pm 2(x-1)\sqrt{1+Q.Q_1}+Q_1. \tag{8}\]

„Diese Gleichung lehrt, wie man aus dem gegebenen Quotienten \(Q_1\) eines bestimmten Kreises \(m_1\), aus dem Quotienten \(Q\) des gegebenen Kreises \(M_1\), und aus der Zahl \(x-1\), welche anzeigt, die wievielte Stelle irgend ein bestimmter Kreis \(m_{\mathrm{x}}\) nach dem Kreise \(m_1\) einnimmt, den Quotienten \(Q_{\mathrm{x}}\) des Kreises \(m_{\mathrm{x}}\), in Bezug auf den nämlichen Durchmesser \(AC\), finden kann.“

Setzt man \(x\) gleich 2, so hat man:
\[Q_2 = Q \pm 2\sqrt{1+QQ_1}+Q_1. \tag{9}\]

„Diese Formel lehrt, wie man aus dem Quotienten \(Q\) des gegebenen Kreises \(M_1\), in Bezug auf den Durchmesser \(AC\), und aus dem Quotienten \NFolio{S1}{58}\(Q_1\) irgend eines bestimmten Kreises \(m_1\), in Bezug auf denselben Durchmesser, den Quotienten \(Q_2\) desjenigen Kreises \(m_2\), in Bezug auf den nämlichen Durchmesser, findet, welcher sich dem Kreise \(m_1\) anschliesst (d. h. ihn berührt).“

Es sei z. B.
\[Q = \frac{M_1H}{M_1B} = 12 \text{ und } Q_1 = \frac{m_1H_1}{r_1} = 24,\]
so ist:
\[\begin{aligned} \frac{m_2H_2}{r_2} &= Q_2 = 12 \pm 2\sqrt{1+12.24}+24 \\ &= 70 \text{ oder } = 2. \end{aligned}\]

Zur Erläuterung der Bedeutung der gefundenen Formeln (6), (7), (8), (9), wollen wir dieselben noch auf einige bestimmte Reihen Kreise anwenden. Z. B.

a) Nimmt man an, der gegebene Kreis \(M_1\) (\Go{or-fig-I2.32}{Fig. 32}) berühre den genannten angenommenen Durchmesser \(AM_2C\), so ist \(Q\) gleich 1, und daher erhält man für eine Reihe Kreise: \(\ldots\) \(\mu_3\), \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\), d. h., für eine Reihe Kreise, welche sich zu beiden Seiten dem oben genannten Kreis \(m\) anschliessen, und welche einander der Ordnung nach berühren, folgende Quotienten (wenn man die aus den Mittelpuncten: \(\ldots\) \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(\ldots\) auf den Durchmesser \(AC\) gefällten Lothe durch die Radien \(\ldots\) \(\rho_2\), \(\rho_1\), \(r\), \(r_1\), \(r_2\), \(\ldots\) der respectiven Kreise \(\ldots\) \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(\ldots\) dividirt):
\[\begin{array}{|c|c|c|c|c|c|c|c|c|c|c|c|} \hline \text{Kreise.} & \mu_{\mathrm{n}} & \ldots & \mu_3 & \mu_2 & \mu_1 & m & m_1 & m_2 & m_3 & \ldots & m_{\mathrm{n}} \\ \hline \frac{h}{r} = & n^2-2n & \ldots & 3 & 0 & -1 & 0 & 3 & 8 & 15 & \ldots & n^2+2n \\ \hline \end{array}\]

\Figs{\OneFig{I2.32}{32}}
b) Setzt man \(Q\) gleich 2, so findet man für eine Reihe Kreise: \(\ldots\) \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(\ldots\) (\Go{or-fig-I2.33}{Fig. 33}) folgende Quotienten:
\[\begin{array}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|} \hline \text{Kreise.} & \mu_{\mathrm{n}} & \ldots & \mu_4 & \mu_3 & \mu_2 & \mu_1 & m & m_1 & m_2 & m_3 & m_4 & \ldots & m_{\mathrm{n}} \\ \hline \frac{h}{r} = & 2n^2-2n & \ldots & 24 & 12 & 4 & 0 & 0 & 4 & 12 & 24 & 40 & \ldots & 2n^2+2n \\ \hline \end{array}\]

\Figs{\OneFig{I2.33}{33}}
u. s. w.

Es kann noch bemerkt werden, dass die Sätze und Formeln, welche wir bisher in Bezug auf die beiden einander innerlich berührenden Kreise \(M_1\), \(M_2\) aufgestellt haben, auf ganz ähnliche Weise bei zwei sich äusserlich berührenden Kreisen Statt finden, und dass sie ferner auch dann noch \NFolio{S1}{59}Statt finden, wenn der eine Kreis (\(M_2\)), durch unendliche Vergrösserung, in eine gerade Linie übergeht.

\Head{\SecKey{I2-s28}28.}
Aus dem obigen \Sp{alten} Satze (\Go{or-I2-s24}{No. 24}, c) lassen sich unter anderen auch nachstehende interessante Folgerungen ziehen.

Liegen die Mittelpuncte dreier beliebigen Kreise \(M_1\), \(M_2\), \(m\) (\Go{or-fig-I2.34}{Fig. 34}), welche einander, paarweise genommen, in den drei Puncten \(B\), \(A\), \(C\) berühren, in einer geraden Linie: so ist, vermöge des \Sp{alten} Satzes, das aus dem Mittelpuncte \(m_1\) desjenigen Kreises \(m_1\), welcher jene drei Kreise berührt, auf die Axe \(M_1M_2m\) gefällte Loth \(m_1P\) gleich dem doppelten Radius \(m_1D\) des Kreises \(m_1\). Demnach ist
\[PD = Dm_1.\]

\Figs{\OneFig{I2.34}{34}}
Es ist klar, dass dasselbe Statt findet, wenn man sich, anstatt der genannten Kreise \(M_1\), \(M_2\), \(m\), \(m_1\), \Sp{Kugeln} denkt. Ferner ist leicht zu sehen, dass jede Kugel, welche die drei gegebenen Kugeln \(M_1\), \(M_2\), \(m\) berührt, wo sie sich auch befinden mag, gleich der Kugel \(m_1\) ist; und dass ferner der Ort des Mittelpuncts einer solchen Kugel, welche die drei gegebenen Kugeln \(M_1\), \(M_2\), \(m\) berührt, ein Kreis ist, dessen Radius gleich \(Pm_1\), und dass die Ebene dieses Kreises, welche wir durch \(E\) bezeichnen wollen, in dem Punct \(P\) zu der Axe \(M_1M_2m\) senkrecht steht. Denkt man sich nun eine Reihe Kugeln \(m_1\), \(m_2\), \(m_3\), \(\ldots\), welche einander der Ordnung nach berühren, und von denen jede die drei gegebenen Kugeln \(M_1\), \(M_2\), \(m\) berührt: so folgt offenbar, da \(PD\) gleich \(m_1D\), dass die genannte Ebene \(E\) mit jenen Kugeln (\(m_1\), \(m_2\), \(m_3\), \(\ldots\)) eine Durchschnittsfigur bildet, welche der \Go{or-fig-I2.35}{Fig. 35} gleich ist. Nun ist aber leicht zu sehen, dass man um einen bestimmten Kreis \(P\) (\Go{or-fig-I2.35}{Fig. 35}) gerade sechs Kreise \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(m_5\), \(m_6\), von denen jeder dem Kreise \(P\) gleich ist (\(PD\) gleich \(Dm_1\)), so herumlegen kann, dass jeder den Kreis \(P\) berührt, und dass sie einander der Reihe nach berühren. Daraus folgt nachstehender Satz:

\Figs{\OneFig{I2.35}{35}}
„Berühren irgend drei beliebige Kugeln \(M_1\), \(M_2\), \(m\) (\Go{or-fig-I2.34}{Fig. 34}), deren Mittelpuncte in einer geraden Linie liegen, einander, paarweise genommen, in den drei Puncten \(B\), \(A\), \(C\): so können in dem Raume, welcher zwischen den drei Kugelflächen liegt, sechs gleiche Kugeln \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(m_5\), \(m_6\) beschrieben werden, welche einander der Reihe nach berühren (die Kugel \(m_6\) berührt die Kugel \(m_1\)), und von denen jede die drei gegebenen Kugeln \(M_1\), \(M_2\), \(m\) berührt.“

Mittelst eines bestimmten Satzes bei Kugeln, welcher einem Satze bei Kreisen (\Go{or-I2-s22}{No. 22}) analog ist, folgt aus dem Vorliegenden leicht nachstehender sehr merkwürdiger Satz:

„\Sp{Wenn irgend drei beliebige Kugeln einander berühren und man beschreibt eine Reihe Kugeln \(m_1\), \(m_2\), \(m_3\), \(\ldots\), welche einander \NFolio{S1}{60}der Ordnung nach berühren, und von denen jede jene drei Kugeln berührt: so schliesst sich immer die sechste Kugel dieser Reihe, wo man auch immerhin die erste annehmen mag, gerade an die erste an. Und ferner liegen die Mittelpuncte dieser Reihe Kugeln immer in einer und derselben Ebene, und zwar in einer und derselben Curve zweiten Grades.}“

Zum Beispiel: „Wenn die drei gegebenen Kugeln \(M_1\), \(M_2\), \(\mu\) (\Go{or-fig-I2.34}{Fig. 34}) einander, paarweise genommen, berühren: so kann in dem Raume, welcher zwischen diesen drei Kugelflächen liegt, eine Reihe von sechs Kugeln \(\mu_1\), \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\), \(\mu_6\), wo man auch die erste Kugel, oder das Anfangsglied dieser Reihe annehmen mag, so beschrieben werden, dass sie einander der Ordnung nach berühren, und dass jede die drei gegebenen Kugeln berührt; und die Mittelpuncte dieser sechs Kugeln liegen in einer bestimmten Ellipse.“

Unter anderen hierher gehörigen speziellen Fällen erwähnen wir nur folgenden:

„Wenn drei gleiche Kugeln einander, paarweise genommen, (äusserlich) berühren: so giebt es zwei bestimmte, mit einander parallele Ebenen \(A\), \(B\), von denen jede die drei gegebenen Kugeln berührt. Und beschreibt man in dem Raum, welcher sich zwischen den drei Kugeln befindet, eine Reihe Kugeln, von denen die erste die Ebene \(A\) und die drei gegebenen Kugeln, und dann jede folgende die vorhergehende und die drei gegebenen Kugeln berührt: so wird die vierte Kugel dieser Reihe gerade die andere Ebene \(B\) berühren.“

Nämlich die beiden Ebenen \(A\), \(B\) sind als zwei unendlich grosse Kugeln zu betrachten, welche einander berühren (da sie parallel sind), und welche also, da sie ebenfalls die drei gegebenen Kugeln berühren, in der genannten Reihe Kugeln, die Stelle der fünften und sechsten Kugel vertreten.

\Head{\SecKey{I2-s29}29.}
Durch Hülfe des \Sp{alten} Satzes kann ferner auch der Radius desjenigen Kreises, welcher drei gegebene, einander berührende Kreise berührt, aus den Radien dieser Kreise leicht gefunden werden.

Es seien die drei Kreise \(M_1\), \(M_2\), \(M_3\) (\Go{or-fig-I2.36}{Fig. 36}), welche einander berühren, gegeben. Der Kreis \(m\) berühre sie äusserlich und der Kreis \(M\) einschliessend. Die Radien der fünf Kreise \(M_1\), \(M_2\), \(M_3\), \(M\), \(m\) sollen respective durch \(R_1\), \(R_2\), \(R_3\), \(R\), \(r\) bezeichnet werden.

\Figs{\OneFig{I2.36}{36}}
Fällt man aus den Mittelpuncten \(M_1\), \(m\) auf die Axe \(M_2M_3\) die Lothe \(M_1H_1\) gleich \(h_1\) und \(mn_1\) gleich \(p_1\), so ist nach (\Go{or-I2-s24}{No. 24}, c):
\[\frac{p_1}{r} = \frac{h_1}{R_1}+2,\] \NFolio{S1}{61}woraus folgt:
\[\frac{p_1}{h_1} = \frac{r}{R_1}+\frac{2r}{h_1}.\]

Da man eine ähnliche Gleichung erhält, wenn man aus den Mittelpuncten \(M_2\) und \(m\) auf die Axe \(M_1M_3\), oder aus den Mittelpuncten \(M_3\) und \(m\) auf die Axe \(M_1M_2\) Lothe fällt, so hat man zusammengenommen folgende drei Gleichungen:
\[\begin{aligned} \frac{p_1}{h_1} &= \frac{r}{R_1}+\frac{2r}{h_1}, \\ \frac{p_2}{h_2} &= \frac{r}{R_2}+\frac{2r}{h_2}, \\ \frac{p_3}{h_3} &= \frac{r}{R_3}+\frac{2r}{h_3}, \end{aligned}\]
welche addirt,
\[\frac{p_1}{h_1}+\frac{p_2}{h_2}+\frac{p_3}{h_3} = r\left(\frac{1}{R_1}+\frac{1}{R_2}+\frac{1}{R_3}+\frac{2}{h_1}+\frac{2}{h_2}+\frac{2}{h_3}\right)\]
geben. Der erste Theil dieser Gleichung ist aber nach einem bekannten Satze gleich 1; nämlich: „Wenn man die aus einem beliebigen Punct \(m\) auf die Seiten eines Dreiecks \(M_1M_2M_3\) gefällten Lothe \(p_1\), \(p_2\), \(p_3\), durch die correspondirenden Höhen \(h_1\), \(h_2\), \(h_3\) des Dreiecks dividirt: so ist die Summe der drei Quotienten allemal gleich 1.“ Die vorliegende Gleichung geht demnach in folgende über:
\[\frac{1}{r} = \frac{1}{R_1}+\frac{1}{R_2}+\frac{1}{R_3}+\frac{2}{h_1}+\frac{2}{h_2}+\frac{2}{h_3}.\]

Bemerkt man ferner, dass die Höhe eines Dreiecks durch die Seiten desselben ausgedrückt werden kann, und dass die Seiten des Dreiecks \(M_1M_2M_3\) ihrer Grösse nach \(R_1+R_2\); \(R_2+R_3\); \(R_3+R_1\) sind: so hat man z. B.
\[\begin{aligned} h_1 &= \frac{\sqrt{2(R_1+R_2+R_3).2R_1.2R_2.2R_3}}{2(R_2+R_3)} \\ &= \frac{2\sqrt{R_1R_2R_3(R_1+R_2+R_3)}}{R_2+R_3}. \end{aligned}\]
Werden diese Werthe für \(h_1\), \(h_2\), \(h_3\) in die obige Gleichung substituirt, so erhält man nach gehöriger Reduction folgende Gleichung:
\[\frac{1}{r} = \frac{1}{R_1}+\frac{1}{R_2}+\frac{1}{R_3}+2\sqrt{\frac{R_1+R_2+R_3}{R_1R_2R_3}}. \tag{1}\]
Diese Gleichung lehrt, wie man den Radius \(r\) desjenigen Kreises \(m\), welcher drei gegebene, einander äusserlich berührende Kreise \(M_1\), \(M_2\), \(M_3\), äusserlich berührt, aus den Radien \(R_1\), \(R_2\), \(R_3\) der letzteren Kreise findet.

\NFolio{S1}{62}Für den Kreis \(M\), welcher die drei gegebenen Kreise einschliessend berührt, hat man auf ähnliche Weise, wenn man die aus dem Mittelpunct \(M\) desselben auf die Axen \(M_2M_3\); \(M_3M_1\); \(M_1M_2\) gefällten Lothe \(MN_1\), \(MN_2\), \(MN_3\) durch \(P_1\), \(P_2\), \(P_3\) bezeichnet, folgende Gleichungen (Zus. z. \Go{or-I2-s24}{No. 24}, c):
\[-\frac{P_1}{R}+2 = \frac{h_1}{R_1}; \quad -\frac{P_2}{R}+2 = \frac{h_2}{R_2}; \quad -\frac{P_3}{R}+2 = \frac{h_3}{R_3},\]
oder:
\[\begin{aligned} \frac{P_1}{h_1} &= \frac{2R}{h_1}-\frac{R}{R_1}, \\ \frac{P_2}{h_2} &= \frac{2R}{h_2}-\frac{R}{R_2}, \\ \frac{P_3}{h_3} &= \frac{2R}{h_3}-\frac{R}{R_3}. \end{aligned}\]
Die Summe dieser drei Gleichungen ist:
\[\frac{P_1}{h_1}+\frac{P_2}{h_2}+\frac{P_3}{h_3} = R\left(\frac{2}{h_1}+\frac{2}{h_2}+\frac{2}{h_3}-\frac{1}{R_1}-\frac{1}{R_2}-\frac{1}{R_3}\right).\]

Bemerkt man, dass der erste Theil dieser Gleichung nach dem oben erwähnten Satze gleich 1 ist, und setzt statt der Grössen \(h_1\), \(h_2\), \(h_3\) (Höhen des Dreiecks \(M_1M_2M_3\)) ihre oben angegebenen Werthe: so erhält man, nach gehöriger Reduction, folgende Gleichung:
\[\frac{1}{R} = -\frac{1}{R_1}-\frac{1}{R_2}-\frac{1}{R_3}+2\sqrt{\frac{R_1+R_2+R_3}{R_1R_2R_3}}, \tag{2}\]
welche lehrt, wie man den Radius \(R\) desjenigen Kreises \(M\), welcher die drei gegebenen, sich berührenden Kreise \(M_1\), \(M_2\), \(M_3\) einschliessend berührt, aus den Radien \(R_1\), \(R_2\), \(R_3\) der letzteren Kreise findet.

Durch Verbindung der Gleichungen (1) und (2) erhält man z. B. folgende Gleichungen:
\[\frac{1}{r}+\frac{1}{R} = 4\sqrt{\frac{R_1+R_2+R_3}{R_1R_2R_3}} = 4\sqrt{\frac{1}{R_2R_3}+\frac{1}{R_1R_3}+\frac{1}{R_1R_2}}. \tag{\(\alpha\)}\]
\[\frac{1}{r}-\frac{1}{R} = \frac{2}{R_1}+\frac{2}{R_2}+\frac{2}{R_3}, \tag{\(\beta\)}\]
\[\frac{1}{rR} = -\frac{1}{R_1^2}-\frac{1}{R_2^2}-\frac{1}{R_3^2}+2\frac{R_1+R_2+R_3}{R_1R_2R_3}, \text{ u. s. w.} \tag{\(\gamma\)}\]

Geht einer der gegebenen Kreise, z. B. der Kreis \(M_3\), in eine gerade Linie über, so ist \(R_3\) gleich \(\infty\), und daher gehen die Gleichungen (1) und (2) in folgende über:
\[\frac{1}{r} = \frac{1}{R_1}+\frac{1}{R_2}+2\sqrt{\frac{1}{R_1R_2}}, \tag{3}\]
\[\frac{1}{R} = -\frac{1}{R_1}-\frac{1}{R_2}+2\sqrt{\frac{1}{R_1R_2}}. \tag{4}\]

\NFolio{S1}{63}„Diese Gleichungen lehren, wie der Radius (\(r\) oder \(R\)) eines Kreises (\(m\) oder \(M\)), welcher zwei sich äusserlich berührende Kreise \(M_1\), \(M_2\) und deren gemeinschaftliche Tangente berührt, aus den Radien der beiden letzteren Kreise gefunden wird.“

Nimmt man an, die drei gegebenen Kreise \(M_1\), \(M_2\), \(M_3\) seien einander gleich, so dass \(R_1\) gleich \(R_2\) gleich \(R_3\), so gehen die Gleichungen (1) und (2) in folgende über:
\[\frac{1}{r} = \frac{3+2\sqrt{3}}{R_1} \text{ oder } r = \frac{1}{3+2\sqrt{3}} \cdot R_1, \tag{5}\]
\[\frac{1}{R} = \frac{-3+2\sqrt{3}}{R_1} \text{ oder } R = \frac{1}{-3+2\sqrt{3}} \cdot R_1, \tag{6}\]
woraus folgt:
\[r.R = \frac{1}{3}R_1^2. \tag{7}\]

Ist ferner \(R_3\) gleich \(\infty\) und \(R_1\) gleich \(R_2\), so folgt aus (1):
\[\frac{1}{r} = \frac{4}{R_1} \text{ oder } \frac{R_1}{r} = 4,\]
welches mit (\Go{or-I2-s26}{No. 26}, c) übereinstimmt.

Um die Symmetrie zwischen den vier Grössen \(r\), \(R_1\), \(R_2\), \(R_3\), welche in der Gleichung (1) vorkommen, leichter übersehen zu können, setzen wir
\[\frac{1}{r} = q; \quad \frac{1}{R_1} = q_1; \quad \frac{1}{R_2} = q_2; \quad \frac{1}{R_3} = q_3,\]
so dass nach Gleichung (1):
\[q = q_1+q_2+q_3+2\sqrt{q_1q_2+q_1q_3+q_2q_3}.\]
Daraus folgt:
\[(q-q_1-q_2-q_3)^2 = 4(q_1q_2+q_1q_3+q_2q_3),\]
oder nach gehöriger Rechnung
\[q^2+q_1^2+q_2^2+q_3^2-2(qq_1+qq_2+qq_3+q_1q_2+q_1q_3+q_2q_3) = 0. \tag{8}\]

Setzt man ferner \(\frac{1}{R}\) gleich \(Q\), so findet man auf ähnliche Weise aus der Gleichung (2) die folgende:
\[Q^2+q_1^2+q_2^2+q_3^2+2(Qq_1+Qq_2+Qq_3-q_1q_2-q_1q_3-q_2q_3) = 0. \tag{9}\]

\Head{\SecKey{I2-s30}30.}
Es lassen sich noch eine grosse Menge Betrachtungen an die obigen anschliessen. Wir wollen unter anderen noch folgende hinzufügen:

A. Sind drei beliebige Kreise \(M\), \(M_1\), \(M_2\) (\Go{or-fig-I2.37}{Fig. 37}), die einander paarweise genommen in den Puncten \(B\), \(C\), \(A\) berühren, und deren Mittelpuncte in einer geraden Linie liegen, der Grösse und Lage nach gegeben: \NFolio{S1}{64}so kann, wie aus dem \Sp{alten} Satze (\Go{or-I2-s24}{No. 24}) folgt, derjenige Kreis \(\mu\), welcher jene drei Kreise berührt, leicht gefunden werden, wie folgt:

\Figs{\OneFig{I2.37}{37}}
„Man errichte aus den Mittelpuncten \(M\), \(M_1\) die beiden geraden Linien \(MG\) und \(M_1H\) senkrecht zu der Axe \(M_1M_2M\), nehme \(MG\) gleich \(AC\) gleich \(2R\), \(M_1H\) gleich \(BC\) gleich \(2R_1\), und ziehe die geraden Linien \(BG\) und \(AH\), so schneiden sich diese im Mittelpunct \(\mu\) des gesuchten Kreises \(\mu\) (\Go{or-I2-s24}{No. 24}, E).“

B. Jeder von den beliebigen Kreisen \(m\), \(m_1\), \(m_2\) berühre die beiden gegebenen Kreise \(M_1\), \(M_2\); die geraden Linien \(MD\), \(mP\), \(m_1P_1\), \(m_2P_2\) seien zu der Axe \(M_1M_2\) senkrecht, und ebenso die gerade Linie \(B_1B\), welche die gegebenen Kreise \(M_1\), \(M_2\) in \(B\) berührt; endlich sollen die Radien der Kreise \(M\), \(m\), \(m_1\), \(m_2\) respective durch \(R\), \(r\), \(r_1\), \(r_2\) bezeichnet werden.

Da die Kreise \(M\), \(m\), \(m_1\), \(m_2\) die Linie der gleichen Potenzen \(BB_1\) der beiden gegebenen Kreise \(M_3\)\Sic{7}, \(M_2\) gemeinschaftlich zur Aehnlichkeitslinie haben (\Go{or-I2-s13}{No. 13}), d. h., da die Parallelen aus den Mittelpuncten \(M\), \(m\), \(m_1\), \(m_2\) nach der Linie \(BB_1\) sich wie die Radien der respectiven Kreise \(M\), \(m\), \(m_1\), \(m_2\) verhalten, so hat man (wie \Go{or-I2-s24}{No. 24}, B, \(\beta\)):
\[\frac{BM}{R} = \frac{BP}{r} = \frac{BP_1}{r_1} = \frac{BP_2}{r_2}. \tag{a}\]

Zieht man aus \(B\) durch die Mittelpuncte \(m\), \(m_1\), \(m_2\) die geraden Linien \(BmD\), \(Bm_1D_1\), \(Bm_2D_2\), so folgt ferner, weil die geraden Linien \(MD_2\), \(PE_2\), \(P_1F_2\), \(P_2m_2\) parallel sind, dass:
\[\frac{MD_2}{R} = \frac{PE_2}{r} = \frac{P_1F_2}{r_1} = \frac{P_2m_2}{r_2}. \tag{b}\]
Eben so ist:
\[\frac{MN}{R} = \frac{Pn}{r} = \frac{P_1n_1}{r_1} = \frac{P_2n_2}{r_2}, \tag{c}\]
und mithin, wenn \(MN\) gleich \(R\), auch:
\[Pn = r; \quad P_1n_1 = r_1; \quad P_2n_2 = r_2. \tag{d}\]
Ferner ist:
\[\frac{D_1D_2}{R} = \frac{E_1E_2}{r} = \frac{m_1F_2}{r_1}. \tag{e}\]

Nimmt man an, dass die Kreise \(m_1\), \(m_2\) einander berühren, so ist \(m_1F_2\) gleich \(2r_1\) (\Go{or-I2-s24}{No. 24}, E.), folglich ist in diesem Fall:
\[m_1F_2 = 2r_1; \quad E_1E_2 = 2r; \quad D_1D_2 = 2R. \tag{f}\]
Zieht man aus \(B\) durch den Berührungspunct \(b\) der beiden Kreise \(m_1\), \(m_2\) die gerade Linie \(Bbf_2e_2d_2\), so ist ferner (\Go{or-I2-s24}{No. 24}, E.):
\[m_1f_2 = f_2F_2 = r_1; \quad E_1e_2 = e_2E_2 = r; \quad D_1d_2 = d_2D_2 = R. \tag{g}\]

\NFolio{S1}{65}Aus dem Vorliegenden folgt unter anderem Nachstehendes:

\(\alpha\)) Wenn der Quotient\Fn{Zur Abkürzung nehmen wir von nun an den Ausdruck: „Quotient eines Kreises in Bezug auf eine gerade Linie,“ in dem beschränkteren Sinne als „das aus dem Mittelpunct des Kreises auf die gerade Linie gefällte Loth, dividirt durch den Radius des Kreises.“} eines unbekannten Kreises \(m_1\) in Bezug auf die Axe \(M_1M_2\) gegeben ist, so findet man nach (b) eine gerade Linie \(BE_1D_1\), in welcher der Mittelpunct des unbekannten Kreises liegt. Ist nämlich der gegebene Quotient gleich \(q_1\), so nehme man \(MD_1\) gleich \(q_1.R\) und ziehe die Linie \(BD_1\), oder man nehme, wenn der Kreis \(m\) gegeben ist, \(PE_1\) gleich \(q_1.r\) und ziehe die Linie \(BE_1\), so liegt in dieser Linie (\(BE_1D_1\)) der Mittelpunct \(m_1\) des gesuchten Kreises \(m_1\).

\(\beta\)) Nimmt man in der Linie \(Pm\) irgend zwei Puncte \(E_1\), \(E_2\) so an, dass \(E_1E_2\) gleich \(2r\) ist, und zieht die geraden Linien \(BE_1\), \(BE_2\), so liegen in diesen beiden Linien die Mittelpuncte \(m_1\), \(m_2\) zweier bestimmten Kreise \(m_1\), \(m_2\), die sich und die beiden gegebenen Kreise \(M_1\), \(M_2\) berühren, und zwar geht die gerade Linie \(Be_2\), wenn \(e_2\) die Mitte der Linie \(E_1E_2\) ist (g), durch den Berührungspunct \(b\) jener beiden Kreise \(m_1\), \(m_2\). Ein Gleiches findet Statt, wenn man anstatt in der Linie \(Pm\) in der Linie \(MD\) zwei Puncte mit passendem Abstande von einander annimmt. Hiernach ist leicht eine Reihe Kreise \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\) zu beschreiben, welche einander der Ordnung nach berühren, und von denen jeder die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt.

C. Legt man in den Endpuncten des Durchmessers \(AB\) eines gegebenen Kreises \(M\) (\Go{or-fig-I2.38}{Fig. 38}) die Tangenten \(AD\) und \(BC\) an den Kreis, zieht durch einen willkürlichen Peripheriepunct \(E\) die beiden geraden Linien \(AEC\) und \(BED\), und legt in dem Punct \(E\) die Tangente \(FEG\) an den Kreis, so ist das Dreieck \(BEC\) bei \(E\) rechtwinklig, und die Tangenten \(GB\) und \(GE\) sind einander gleich; folglich ist auch
\[GE = GB = GC.\]
Eben so ist
\[FA = FD.\]
Das heisst:

\Figs{\OneFig{I2.38}{38}}
„Legt man an einen gegebenen Kreis \(M\) zwei parallele Tangenten \(AD\) und \(BC\), die den Kreis in \(A\) und \(B\) berühren, zieht z. B. aus dem Berührungspunct \(A\) eine beliebige gerade Linie \(AC\), welche den Kreis in \(E\) schneidet, und legt in diesem Durchschnittspuncte eine Tangente \(FEG\) an den Kreis, so halbirt diese letztere Tangente die Tangente \(BC\) in \(G\).“

Da ferner die beiden rechtwinkligen Dreiecke \(ABC\) und \(DAB\) ähnlich sind, so ist
\[AD \times BC = AB \times AB,\]
das heisst:

\NFolio{S1}{66}„Legt man in den Endpuncten eines Durchmessers \(AB\) eines gegebenen Kreises \(M\) zwei Tangenten an den Kreis, und zieht aus denselben Puncten \(A\), \(B\) durch einen beliebigen Peripheriepunct \(E\) des Kreises zwei gerade Linien \(AEC\), \(BED\), so ist das Rechteck aus den Stücken \(BC\), \(AD\), welche die letzteren beiden Linien von jenen Tangenten abschneiden, gleich dem Quadrate des Durchmessers \(AB\) des Kreises.“

Da aber, wie vorhin bemerkt worden, \(BG\) gleich \(GC\) und \(AF\) gleich \(FD\) ist, so ist, wenn man den Radius des Kreises durch \(R\) bezeichnet,
\[BG \times AF = \frac{1}{4}AB \times AB = R^2,\]
das heisst:

„Legt man an einen gegebenen Kreis \(M\) zwei parallele Tangenten \(BG\), \(AF\) und eine beliebige Tangente \(GEF\), so schneidet die letztere von den beiden ersteren zwei Stücke \(BG\), \(AF\) ab, deren Rechteck dem Quadrate des Halbmessers des Kreises gleich ist\Fn{Bei einer anderen Gelegenheit werden wir zeigen, dass die hier (C.) vom Kreise bewiesenen bekannten Sätze auf analoge Weise bei jeder anderen Curve zweiten Grades Statt finden, so dass folgende allgemeinere Sätze gelten: \NPar 1) „Legt man zwei beliebige parallele Tangenten \(AD\) und \(BC\) an irgend eine gegebene Curve zweiten Grades, welche diese Curve in den Puncten \(A\) und \(B\) berühren, zieht z. B. aus dem Punct \(A\) die gerade Linie \(AEC\), welche die Curve in \(E\) schneidet und die Tangente \(BC\) in \(C\) begrenzt, und legt in dem Puncte \(E\) eine dritte Tangente \(GEF\) an die Curve, so halbirt diese letztere Tangente die Tangente \(BC\) in \(G\).“ \NPar Hieraus ergiebt sich also, wie leicht einzusehen ist, ein sehr einfaches Verfahren, in einem gegebenen Puncte \(E\) an irgend eine Curve zweiten Grades eine Tangente zu legen, wenn nur eine der beiden Axen derselben gegeben ist. Z. B. es sei (\Go{or-fig-I2.41}{Fig. 41}) \(AB\) eine Axe irgend einer Curve zweiten Grades, und \(E\) sei irgend ein gegebener Peripheriepunct, in welchem eine Tangente an diese Curve gelegt werden soll, so errichte man im Endpuncte \(B\) die gerade Linie \(BC\) senkrecht zur Axe \(AB\), ziehe die gerade \(AE\), welche jenen Perpendikel in \(C\) trifft, und halbire den Abschnitt \(BC\) in \(G\), so ist die gerade Linie \(GE\) die gesuchte Tangente. \NPar 2) „Legt man an irgend eine gegebene Curve zweiten Grades zwei beliebige parallele Tangente\Sic{8} \(BG\), \(AF\) und eine dritte willkürliche Tangente \(GEF\), so schneidet die letztere von den beiden ersteren zwei Stücke \(BG\) und \(AF\) ab, deren Rechteck dem Quadrat desjenigen Halbmessers der Curve gleich ist, welcher mit den beiden ersteren Tangenten parallel ist.“ \NPar Aus (1) folgt ferner: \NPar 3) „Denkt man sich beliebig viele Curven zweiten Grades, von denen jede zwei gegebene Parallelen \(AD\) und \(BC\) in denselben Puncten \(A\) und \(B\) berührt, zieht aus \(A\) irgend eine Linie \(AC\), welche die Curven respective in den Puncten \(E\), \(E_1\), \(E_2\), \(\ldots\) schneidet, und legt in diesen Puncten \(E\), \(E_1\), \(E_2\), \(\ldots\) Tangenten an die Curven, so schneiden alle diese Tangenten einander in der Mitte \(G\) der Tangente \(BC\). Und umgekehrt: Legt man aus irgend einem Puncte \(G\) der Tangente \(BC\) an jene Curven Tangenten, so liegen die Berührungspuncte \(E\), \(E_1\), \(E_2\), \(\ldots\) aller dieser Tangenten mit dem Punct \(A\) zusammen in einer geraden Linie.“ \NPar Aus diesem Satze (3) folgert man leicht den nachstehenden: \NPar 4) „Denkt man sich anstatt der Curve \(M\) (\Go{or-fig-I2.38}{Fig. 38}) irgend eine beliebige Fläche zweiten Grades, anstatt der Tangente \(BC\) eine Ebene, welche jene Fläche in \(B\) berührt, und anstatt des Punctes \(G\) irgend eine in der Ebene \(BC\) liegende gerade Linie, und zieht alsdann irgend eine gerade Linie \(GEH\), welche die Linie \(G\) und den Durchmesser \(BA\) der Fläche schneidet und zugleich die Fläche in \(E\) berührt, so ist der Ort des Berührungspunctes \(E\) eine ebene Curve (zweiten Grades), und die Ebene (\(EA\)) dieser Curve geht durch den Punct \(A\) und schneidet die Ebene \(BC\) in einer bestimmten geraden Linie \(C\), welche mit der Linie \(G\) parallel ist, und welche doppelt so weit von dem Puncte \(B\) entfernt ist als die Linie \(G\).“ U. s. w. \NPar Wir bemerken nur noch, dass man auf dieselbe einfache Weise in irgend einem gegebenen Puncte \(E\) an irgend eine beliebige Fläche zweiten Grades eine Berührungsebene legen kann, sobald irgend zwei von den drei Axen der Fläche gegeben sind, wie wir solches für den analogen Fall bei Curven zweiten Grades so eben gezeigt haben.}.“

\Figs{\OneFig{I2.41}{41}}
\NFolio{S1}{67}D. Es seien die beiden Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.39}{Fig. 39}), die einander in \(B\) berühren, gegeben. Ein beliebiger Kreis \(m\) berühre die gegebenen in den Puncten \(d\), \(c\) und der Kreis \(M\), dessen Mittelpunct in der Axe \(M_1M_2\) liegt, berühre dieselben in den Puncten \(D\), \(C\), und endlich berühre die gerade Linie \(AB\) dieselben in dem Puncte \(B\). Aus dem Früheren folgt, dass die drei geraden Linien \(Mm\), \(Dd\), \(Cc\) einander in einem bestimmten Puncte \(A\) schneiden, welcher in der Linie \(BA\) (als Linie der gleichen Potenzen der gegebenen Kreise \(M_1\), \(M_2\)) liegt, und welcher der äussere Aehnlichkeitspunct der beiden Kreise \(M\), \(m\) ist (\Go{or-I2-s8}{No. 8}, \Go{or-I2-s13}{No. 13}). Ferner folgt, dass sowohl die Puncte \(D\) und \(d\) als auch \(C\) und \(c\) in Bezug auf den Aehnlichkeitspunct \(A\) potenzhaltend sind (\Go{or-I2-s21}{No. 21}), so dass also
\[Ad \times AD = Ac \times AC,\]
und dass folglich die vier Puncte \(D\), \(C\), \(c\), \(d\) in der Peripherie eines bestimmten Kreises \(\mu\) liegen.

\Figs{\OneFig{I2.39}{39}}
Legt man an den Kreis \(M_2\) in dem Puncte \(d\) die Tangente \(Gd\), so halbirt diese Tangente \(AB\) in \(G\) (C.); und aus gleichen Gründen geht die Tangente \(Gc\), welche man im Puncte \(c\) an den Kreis \(M_1\) legt, durch die Mitte \(G\) der Tangente \(AB\). Da die beiden Tangenten \(Gd\) und \(Gc\) zugleich den Kreis \(m\) berühren, so steht die gerade Linie \(Gm\) auf der Sehne \(dc\) senkrecht und halbirt sie, und da die Kreise \(m\) und \(\mu\) diese Sehne gemein haben, so liegen die drei Puncte \(G\), \(m\), \(\mu\) in einer geraden Linie.

Zieht man ferner noch die geraden Linien \(BmN\) und \(M\mu N\), so folgt, da \(BG\) gleich \(GA\), die beiden Linien \(M\mu\) und \(BA\) parallel sind, und die drei Linien \(BN\), \(G\mu\), \(AM\) einander in einem und demselben Puncte \(m\) schneiden, dass
\[M\mu = \mu N\]
ist.

Bemerkt man, dass, wenn \(R\), \(r\) die Radien der Kreise \(M\), \(m\) bezeichnen, und \(mP\) mit \(NM\) parallel, mithin senkrecht zu der Axe \(M_1M_2\) ist, dass dann (B, b):
\[\frac{NM}{R} = \frac{mP}{r} = q,\] \NFolio{S1}{68}so ist
\[NM = q.R,\]
und folglich
\[M\mu = \frac{1}{2}MN = \frac{1}{2}q.R.\]

Hiernach kann also die folgende Aufgabe sehr leicht gelöst werden.

\Head{\HeadMark{I2-h451}{Aufgabe}Aufgabe.}
„Einen Kreis \(m\) zu beschreiben, welcher zwei gegebene, einander in \(B\) berührende Kreise \(M_1\), \(M_2\) berührt, und dessen Quotient in Bezug auf die Axe \(M_1M_2\) (d. h. das Verhältniss des aus seinem Mittelpuncte \(m\) auf die Axe \(M_1M_2\) gefällten Lothes \(mP\) zu seinem Radius) gegeben ist.“

\Head{\HeadMark{I2-h453}{Auflösung}Auflösung.}
Es sei der gegebene Quotient \(\frac{mP}{r}\) gleich \(q\). Man errichte aus der Mitte \(M\) der Linie \(CD\) die zu der Axe \(M_1M_2CD\) senkrechte Linie \(M\mu_1\), nehme \(M\mu\) gleich \(\frac{1}{2}q.MD\) gleich \(\frac{1}{2}q.R\), und ziehe hierauf um den Punct \(\mu\) einen Kreis \(\mu\), welcher durch die Puncte \(D\), \(C\) geht, so schneidet derselbe die gegebenen Kreise \(M_1\), \(M_2\) ausserdem noch in denjenigen beiden Puncten \(c\), \(d\), in welchen sie von dem gesuchten Kreise \(m\) berührt werden, so dass also die geraden Linien \(M_2d\) und \(M_1c\) einander im Mittelpuncte \(m\) des gesuchten Kreises schneiden.

Ferner ergiebt sich aus dem Obigen ein sehr einfaches Verfahren, eine Reihe Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\) zu beschreiben, von denen jeder die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt, und welche einander der Ordnung nach berühren. Denn da von den Quotienten \(q\), \(q_1\), \(q_2\), \(\ldots\), welche dieser Reihe Kreise in Bezug auf die Axe \(M_1M_2\) respective zugehören, jeder folgende um zwei grösser ist als der vorhergehende (\Go{or-I2-s24}{No. 24}, c), so stehen die Mittelpuncte \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) der Kreise \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) um den Radius \(MD\) gleich \(R\) von einander ab, weil z. B.
\[M\mu = \frac{1}{2}q.R \text{ und } M\mu_1 = \frac{1}{2}q_1.R = \frac{1}{2}(q+2).R,\]
mithin
\[M\mu_1-M\mu = \mu\mu_1 = R.\]

„Um also die genannte Reihe Kreise zu construiren nehme man die Puncte \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) so an, dass
\[\mu\mu_1 = \mu_1\mu_2 = \cdots = R = MD,\]
und ziehe um diese Puncte Kreise \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\), von denen jeder durch die beiden Puncte \(D\), \(C\) geht, so schneidet der erste dieser Kreise die gegebenen Kreise \(M_1\), \(M_2\) in den Puncten \(c\), \(d\), in welchen dieselben von dem Kreise \(m\) berührt werden; der zweite Kreis \(\mu_1\) schneidet die gegebenen \NFolio{S1}{69}in den Puncten \(c_1\), \(d_1\), in welchen dieselben von dem zweiten Kreise \(m_1\) der genannten Reihe Kreise berührt werden; u. s. w.“

E. Legt man in dem Puncte \(D\) die Tangente \(DF\) an den Kreis \(M_2\), so ist leicht einzusehen, dass die Mittelpuncte \(M_2\), \(\mu\) der beiden Kreise \(M_2\), \(\mu\), welche einander in den Puncten \(D\), \(d\) schneiden, mit dem Punct \(F\), in welchem die in den Puncten \(D\), \(d\) an den Kreis \(M_2\) gelegten Tangenten \(DF\), \(dF\) einander schneiden, in einer geraden Linie \(M_2\mu F\) liegen. Eben so liegen die drei Puncte \(M_2\), \(\mu_1\), \(F_1\), so wie auch \(M_2\), \(\mu_2\), \(F_2\), u. s. w., in geraden Linien \(M_2\mu_1F_1\), \(M_2\mu_2F_2\), \(\ldots\), wenn nämlich der Kreis \(\mu_1\) den Kreis \(M_2\) in demselben Puncte \(d_1\) schneidet, in welchem derselbe von der Tangente \(F_1d_1\) berührt wird; u. s. w. Legt man ferner in den Puncten \(C\) und \(c\), \(c_1\), \(c_2\), \(\ldots\), in welchen der Kreis \(M_1\) von den Kreisen \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) geschnitten wird, Tangenten \(CE\), \(cE\), \(c_1E_1\), \(c_2E_2\), \(\ldots\) an den Kreis \(M_1\), so liegen aus gleichen Gründen sowohl die drei Puncte \(M_1\), \(E\), \(\mu\), als auch \(M_1\), \(E_1\), \(\mu_1\) u. s. w. in geraden Linien.

Nun sind die Abstände der Mittelpuncte \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\), wenn sie sich auf eine Reihe an einander sich anschliessender Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\) beziehen, einander gleich (D.), d. h., es ist
\[\mu\mu_1 = \mu_1\mu_2 = \cdots = R;\]
demnach ist auch, da die Linien \(M\mu\), \(DF\) und \(CE\) parallel sind,
\[EE_1 = E_1E_2 = E_2E_3 = \cdots \tag{a}\]
und
\[FF_1 = F_1F_2 = F_2F_3 = \cdots. \tag{b}\]
Und ferner ist
\[M_2M:M_2D = \mu\mu_1:FF_1,\]
oder wenn man die Radien der Kreise \(M_1\), \(M_2\) durch \(R_1\), \(R_2\) bezeichnet und bemerkt, dass
\[M_2D = R_2, \quad M_2M = R_1 \text{ und } \mu\mu_1 = R = MD = R_2-R_1,\]
so hat man
\[R_1:R_2 = R_2-R_1:FF_1,\]
und folglich
\[FF_1 = \frac{R_2}{R_1}(R_2-R_1). \tag{c}\]

Aus ähnlichen Gründen ist
\[EE_1 = \frac{R_1}{R_2}(R_2-R_1). \tag{d}\]

Der Sinn der Sätze (\(a\), \(b\), \(c\), \(d\)), in Worten ausgesprochen, ist folgender:

„Beschreibt man eine Reihe Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\), von denen jeder zwei gegebene, einander in \(B\) berührende Kreise \(M_1\), \(M_2\) berührt, und \NFolio{S1}{70}welche einander der Ordnung nach berühren, und legt man in den Puncten \(d\), \(d_1\), \(d_2\), \(\ldots\), in welchen dieselben den Kreis \(M_2\) berühren, Tangenten \(dF\), \(d_1F_1\), \(d_2F_2\), \(\ldots\) an den letzteren, so schneiden diese Tangenten, die in dem Endpuncte \(D\) des Durchmessers \(BD\) an denselben Kreis \(M_2\) gelegte Tangente \(DF\) so, dass die Abschnitte \(FF_1\), \(F_1F_2\), \(F_2F_3\), \(\ldots\) alle einander gleich sind, und zwar ein jeder gleich der bestimmten Grösse \(\frac{R_1}{R_2}\Sic{9}(R_2-R_1)\). Und eben so theilen die in den Puncten \(c\), \(c_1\), \(c_2\), \(\ldots\) an den Kreis \(M_1\) gelegten Tangenten \(cE\), \(c_1E_1\), \(c_2E_2\), \(\ldots\) die in dem Puncte \(C\) an denselben Kreis gelegte Tangente \(CE\) in Stücke \(EE_1\), \(E_1E_2\), \(E_2E_3\), \(\ldots\), von denen jedes der bestimmten Grösse \(\frac{R_1}{R_2}(R_2-R_1)\) gleich ist, und wobei \(c\), \(c_1\), \(c_2\), \(\ldots\) die Berührungspuncte der Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\) mit dem Kreise \(M_1\) sind.“

Aus dem Vorliegenden ergiebt sich ferner ein Verfahren, die genannte Reihe an einander sich anschliessender Kreise \(m\), \(m_1\), \(m_2\), \(\ldots\) zu construiren. Denn nimmt man in der Tangente \(DF\) die Puncte \(F\), \(F_1\), \(F_2\), \(\ldots\) so an, dass
\[FF_1 = F_1F_2 = \cdots = \frac{R_2}{R_1}(R_2-R_1),\]
und zieht um dieselben respective mit den Radien \(FD\), \(F_1D\), \(F_2D\), \(\ldots\) Kreise \(F\), \(F_1\), \(F_2\), \(\ldots\), welche den gegebenen Kreis \(M_2\) zum zweiten Mal in den Puncten \(d\), \(d_1\), \(d_2\), \(\ldots\) schneiden, so sind diese Puncte diejenigen, in welchen der Kreis \(M_2\) von den gesuchten Kreisen \(m\), \(m_1\), \(m_2\), \(\ldots\) berührt wird. U. s. w.

Da, wie oben gezeigt worden, \(M_2\mu F\) und \(M_2\mu_1F_1\) gerade Linien sind, so folgt ferner, dass
\[DF:DF_1 = M\mu:M\mu_1,\]
oder, da (D.) \(M\mu\) gleich \(\frac{1}{2}q.MD\) und \(M\mu_1\) gleich \(\frac{1}{2}q_1.MD\), so ist
\[\frac{DF}{DF_1} = \frac{q}{q_1}. \tag{e}\]

F. Legt man in den Endpuncten des Durchmessers \(AB\) eines gegebenen Kreises \(M\) (\Go{or-fig-I2.40}{Fig. 40}) Tangenten \(AD\), \(BC\) an den Kreis, und ferner aus einem beliebigen Puncte \(G\) der Tangente \(BC\) eine dritte Tangente \(GE_1\), welche den Kreis in \(E_1\) berührt, zieht aus demselben Puncte \(G\) eine beliebige Secante \(GE_2E\), welche den Kreis in den Puncten \(E_2\), \(E\) schneidet, und legt endlich in den letzteren Puncten \(E_2\), \(E\) Tangenten \(E_2F_2\), \(EF\) an den Kreis, so folgt, dass die letzteren beiden Tangenten einander in dem Puncte \(N\) auf der Linie \(BE_1\) schneiden (\Go{or-I2-s5}{No. 5}). Geht ferner durch den Punct \(N\) die Linie \(ONP\) parallel mit \(AD\) und \(BC\), so sind die Dreiecke \(BHE_2\) und \(ONE_2\) einander ähnlich, und da die Seiten \(HB\) und \(HE_2\) als Tangenten \NFolio{S1}{71}des Kreises einander gleich sind, so ist auch
\[NE_2 = NO.\]

\Figs{\OneFig{I2.40}{40}}
Eben so folgt aus der Aehnlichkeit der Dreiecke \(BCE\) und \(PNE\) und aus der Gleichheit der Seiten \(BC\) und \(CE\), dass auch
\[NE = NP;\]
folglich, da \(NE\) und \(NE_2\) als Tangenten des Kreises einander gleich sind, ist auch
\[NO = NP.\]

Wenn aber \(NO\) gleich \(NP\) ist, so folgt, da die Linien \(OP\) und \(AD\) parallel sind, wenn man die geraden Linien \(BED\), \(BE_1D_1\), \(BE_2D_2\) zieht, welche die Tangente \(AD\) in den Puncten \(D\), \(D_1\), \(D_2\) schneiden, dass auch
\[DD_1 = D_1D_2. \tag{a}\]

Und da nach (C.)
\[AF = FD, \quad AF_1 = F_1D_1 \text{ und } AF_2 = F_2D_2\]
ist, so folgt ferner, dass
\[FF_1 = F_1F_2. \tag{b}\]
Aus diesen beiden Sätzen (a, b) ergeben sich unmittelbar folgende:
\[2AD_1 = AD+AD_2, \tag{c}\]
\[2AF_1 = AF+AF_2. \tag{d}\]

Diese vier Sätze (a, b, c, d) in Worten ausgesprochen, lauten wie folgt:

„Legt man zwei parallele Tangenten \(BC\), \(AD\) an einen gegebenen Kreis \(M\), nimmt in der ersten einen beliebigen Punct \(G\) an, legt aus demselben die Tangente \(GE_1F_1\), welche den Kreis in \(E_1\) berührt, und zieht aus dem nämlichen Puncte \(G\) eine willkürliche Secante \(GE_2E\), welche den Kreis in den Puncten \(E_2\), \(E\) schneidet; zieht ferner aus dem Berührungspuncte \(B\) die geraden Linien \(BED\), \(BE_1D_1\), \(BE_2D_2\), welche die Tangente \(AD\) in den Puncten \(D\), \(D_1\), \(D_2\) schneiden, so befindet sich immer der Punct \(D_1\) in der Mitte zwischen den beiden Puncten \(D\) und \(D_2\), wie auch immerhin die Secante \(GE_2E\) von dem Puncte \(G\) aus ihre Richtung ändern mag. Und legt man ferner in den Puncten \(E\), \(E_2\) die Tangenten \(EF\), \(E_2F_2\) an den Kreis, so liegt ebenfalls der Punct \(F_1\) stets in der Mitte zwischen den Puncten \(F\) und \(F_2\), welche Lage die durch den angenommenen Punct \(G\) gehende Secante \(GE_2E\) auch haben mag. Daraus folgt, dass sowohl die Summe der beiden Abschnitte \(AD\) und \(AD_2\), als auch die Summe der beiden Abschnitte \(AF\) und \(AF_2\) constant bleibt, so lange die Secante \(GE_2E\) durch denselben Punct \(G\) geht, sonst aber ihre Richtung beliebig ändert\Fn{An einem anderen Orte werden wir nachweisen, dass alle diese Eigenschaften nicht nur dem Kreise allein, sondern auch den übrigen Kegelschnitten zukommen; dass nämlich folgende allgemeinere Sätze Statt finden: (Zur Erleichterung und um der Vorstellung zu Hülfe zu kommen, fasse man (\Go{or-fig-I2.40}{Fig. 40}) in's Auge, denke sich aber anstatt des Kreises \(M\) irgend eine Curve zweiten Grades, von welcher \(AB\) ein beliebiger Durchmesser ist.) \NPar „Legt man in den Endpuncten eines beliebigen Durchmessers \(AB\) irgend einer Curve zweiten Grades zwei Tangenten \(BC\) und \(AD\); ferner aus einem in der ersten Tangente (\(BC\)) willkürlich angenommenen Puncte \(G\) eine dritte Tangente \(GE_1F_1\), welche die Curve in \(E_1\) berührt, und die Tangente \(AD\) in \(F_1\) schneidet, zieht aus dem nämlichen Puncte \(G\) eine willkürliche Secante \(GE_2E\), welche die Curve in den Puncten \(E_2\), \(E\) schneidet; zieht ferner aus dem Berührungspuncte \(B\) der ersten Tangente \(BC\) die geraden Linien \(BE\), \(BE_1\), \(BE_2\), welche die zweite Tangente \(AD\) in den Puncten \(D\), \(D_1\), \(D_2\) schneiden, so liegt immer der Punct \(D_1\) in der Mitte zwischen den Puncten \(D\) und \(D_2\), welche Lage auch die Secante \(GE_2E\), von welcher die Puncte \(D_2\) und \(D\) abhängig sind, haben mag. Und legt man ferner in den Puncten \(E\), \(E_2\) eine vierte und fünfte Tangente \(EF\) und \(E_2F_2\) an die Curve, welche die zweite Tangente \(AD\) in den Puncten \(F\), \(F_2\) schneiden, so ist der Punct \(F_1\) stets in der Mitte zwischen den beiden Puncten \(F\) und \(F_2\), welche Lage die aus dem bestimmten Punct \(G\) gezogene Secante \(GE_2E\) auch haben mag. Daher folgt ferner: dass sowohl die Summe der beiden Abschnitte \(AD\) und \(AD_2\), als auch die Summe der beiden Abschnitte \(AF\) und \(AF_2\), constant bleibt, so lange die Secante \(GE_2E\) durch den nämlichen Punct \(G\) geht.“ \NPar Da nicht nur die Linie \(AD\), sondern auch jede andere Linie (wie z. B. \(OP\)), welche mit der Tangente \(BG\) parallel ist, von den drei Linien \(BE\), \(BE_1\), \(BE_2\) so geschnitten wird, dass, wenn \(d\), \(d_1\), \(d_2\) die respectiven Durchschnittspuncte sind, \(dd_1\) gleich \(d_1d_2\) ist, so lassen sich mit Hülfe dieser Eigenschaft und mit Bezug auf einen Satz über die Projection einer ebenen Curve, die in einer Fläche zweiten Grades liegt, welchen wir in der ersten Abhandlung S. 9 und 10 (V) mitgetheilt haben, leicht folgende interessante allgemeine Sätze über die Flächen zweiten Grades ableiten: \NPar Zum leichteren Verständniss denke man sich anstatt der Curve \(M\) (\Go{or-fig-I2.40}{Fig. 40}) irgend eine Fläche zweiten Grades; anstatt der Tangenten \(BG\), \(AD\), zwei Ebenen, welche die Fläche in den Endpuncten eines beliebigen Durchmessers \(AB\) berühren und demnach zu einander parallel sind; anstatt der willkürlichen dritten Tangenten\Sic{10} \(GE_1\) eine willkürliche Ebene, welche die Fläche in dem Puncte \(E_1\) berührt, und die Ebene \(BG\) in einer bestimmten geraden Linie \(G\) schneidet; anstatt der Secante \(GE_2E\) eine Ebene, welche durch die Linie \(G\) geht und die Fläche in einer Curve \(EE_2\) schneidet; anstatt der Tangenten \(NE\), \(NE_2\) alle möglichen Tangenten aus dem Puncte \(N\) an die Fläche \(M\), d. h. denjenigen Kegel \(N\), welcher die Fläche in der Curve \(EE_2\) berührt; und endlich anstatt der geraden Linien \(BE\), \(BE_2\) alle möglichen Linien aus \(B\) durch die Peripherie der Curve \(EE_2\), d. h. einen Kegel, dessen Scheitel \(B\) ist, und welcher durch die Curve \(EE_2\) geht und die Ebene \(AD\) in einer bestimmten Curve \(DD_2\) schneidet, so lassen sich die gedachten Sätze, wie folgt, aussprechen: \NPar „Legt man irgend zwei parallele Berührungsebenen \(BG\), \(AD\) und eine dritte beliebige Berührungsebene \(GE_1\) an irgend eine gegebene Fläche \(M\) zweiten Grades, welche die letztere respective in den Puncten \(B\), \(A\) und \(E_1\) berühren; ferner durch die Durchschnittslinie \(G\) der ersten (\(BG\)) und der dritten Berührungsebene (\(GE_1\)) eine willkürliche Ebene \(GE_2E\), welche die Fläche in einer gewissen Curve \(EE_2\) schneidet; lässt ferner aus dem Berührungspuncte \(B\) (als Scheitel) durch die Curve \(EE_2\) einen Kegel gehen, welcher die Ebene \(AD\) in einer bestimmten Curve \(DD_2\) schneidet; und lässt endlich durch die beiden Berührungspuncte \(B\), \(E_1\) die gerade Linie \(BE_1D_1\) gehen, welche die Ebene \(AD\) in dem Puncte \(D_1\) trifft, \Sp{so ist immer der Punct \(D_1\) der Mittelpunct der genannten Curve \(DD_2\)}. Noch mehr: Lässt man in der Vorstellung die Ebene \(GE_2E\) ihre Lage so verändern, dass sie sich um die gerade Linie \(G\) bewegt, so sind die verschiedenen Curven \(DD_2\), welche dadurch in der Ebene \(AD\) nach einander entstehen, alle einander ähnlich, ähnlichliegend und concentrisch, nämlich \(D_1\) ist ihr gemeinschaftlicher Mittelpunct. Auch bewegt sich dabei, wie bekannt ist, der Scheitel \(N\) des Kegels \(N\), welcher die Fläche \(M\) in der Curve \(EE_2\) berührt, in der unveränderlichen geraden Linie \(BE_1N\). Ferner folgt unmittelbar, dass also nicht allein die Ebene \(AD\), sondern auch jede andere Ebene, welche mit der Ebene \(BG\) parallel ist, die genannten Kegel, aus dem Puncte \(B\) durch die nach einander entstehenden Curven \(EE_2\), in ähnlichen und ähnlichliegenden concentrischen Curven schneidet, und dass immer die gerade Linie \(BE_1\) durch den gemeinsamen Mittelpunct dieser Curven geht.“ Ferner kann man noch folgenden besonderen Satz herausheben: \NPar „Projicirt man aus irgend einem Puncte \(B\) in irgend einer gegebenen Fläche \(M\) zweiten Grades eine beliebige ebene Curve \(EE_2\), welche in derselben Fläche liegt, auf eine Ebene (z. B. \(DD_2\)), welche mit der in dem Puncte \(B\) an die Fläche gelegten Berührungsebene \(BG\) parallel ist, so geht immer diejenige Linie \(BN\), welche den genannten Punct \(B\) mit dem Scheitel desjenigen Kegels \(N\) verbindet, welcher die Fläche in der genannten Curve \(EE_2\) berührt, durch den Mittelpunct der Projection (d. h. durch den Mittelpunct der durch die Projection entstandenen Curve).“}.“

\NFolio{S1}{72}Es ist noch zu bemerken, dass die obigen beiden Sätze (c, d) immer Statt finden, selbst wenn der eine Durchschnittspunct \(E\) der Secante \(GE_2E\) in den anderen Halbkreis, unterhalb des Durchmessers \(AB\) fällt; nur sind in diesem Falle die betreffenden Abschnitte \(AD\) und \(AF\) negativ zu nehmen, so dass man hat
\[2AD_1 = AD_2-AD, \tag{\(\gamma\)}\]
\[2AF_1 = AF_2-AF. \tag{\(\delta\)}\]

G. Aus dem Vorhergehenden (\(E\)) und (\(F\)) kann unmittelbar noch Folgendes abgeleitet werden.

Angenommen, die beiden gegebenen, einander in \(B\) berührenden Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.42}{Fig. 42}) würden von irgend zwei beliebigen Kreisen \(m\), \(m_2\) berührt, \NFolio{S1}{73}und die Linie \(BG\) berührte die gegebenen Kreise in \(B\), d. h., sei ihre Linie der gleichen Potenzen, so liegt, wie oben schon öfter erwähnt, der äussere Aehnlichkeitspunct \(G\) der Kreise \(m\), \(m_2\) in der genannten Linie \(BG\), und es liegen die Puncte \(E\), \(E_2\), in welchen der Kreis \(M_2\) die Kreise \(m\), \(m_2\) berührt, mit dem Aehnlichkeitspuncte \(G\) in gerader Linie \(GE_2E\). Nimmt man ferner an, der Kreis \(m_1\) berühre die gegebenen Kreise so, dass z. B. die Tangente \(F_1E_1G\), welche er im Berührungspunct \(E_1\) mit dem Kreise \(M_2\) gemein hat, ebenfalls durch den genannten Punct \(G\) geht; ferner berühre die gerade Linie \(AF\) den Kreis \(M_2\) im Endpuncte \(A\) des Durchmessers \(BA\), die geraden Linien \(EF\), \(E_2F_2\) berühren denselben in den genannten Puncten \(E\), \(E_2\); und endlich seien die Quotienten der Kreise \(m\), \(m_1\), \(m_2\), in Bezug auf die Axe \(M_1M_2\), d. h. die aus den Mittelpuncten \(m\), \(m_1\), \(m_2\) auf die Axe \(M_1M_2\) gefällten Lothe, dividirt durch die Radien \NFolio{S1}{74}der respectiven Kreise \(m\), \(m_1\), \(m_2\), durch \(q\), \(q_1\), \(q_2\) bezeichnet: so ist nach (E, e)
\[\frac{AF}{AF_1} = \frac{q}{q_1} \text{ und } \frac{AF_2}{AF_1} = \frac{q_2}{q_1},\]
und folglich
\[\frac{AF+AF_2}{AF_1} = \frac{q+q_2}{q_1}.\]

\Figs{\OneFig{I2.42}{42}}
Berücksichtigt man aber (F, d), wonach der erste Theil dieser Gleichung gleich 2 ist, so folgt dass
\[2 = \frac{q+q_2}{q_1},\]
oder
\[2q_1 = q+q_2.\]

Der Sinn dieser Gleichung oder dieses Satzes ist folgender:

„Nimmt man in der Linie der gleichen Potenzen \(BG\) zweier gegebenen Kreise \(M_1\), \(M_2\), welche einander in \(B\) berühren, einen beliebigen Punct \(G\) an, zieht aus diesem Puncte eine willkürliche Linie \(Gm_2m\), und beschreibt diejenigen beiden Kreise \(m\), \(m_2\), deren Mittelpuncte in dieser Linie liegen, und von denen jeder die beiden gegebenen Kreise berührt, so ist die Summe der Quotienten (\(q\), \(q_2\)) der beiden Kreise \(m\), \(m_2\) in Bezug auf die Axe \(M_1M_2\) constant, so lange die Linie \(Gm_2m\) durch denselben Punct \(G\) geht, wie sie auch übrigens ihre Lage ändern mag. Und zwar ist die genannte Summe der Quotienten gleich dem doppelten Quotienten \(2q_1\) desjenigen Kreises \(m_1\), welcher z. B. den Kreis \(M_2\) in demselben Puncte \(E_1\) berührt, in welchem dieser nämliche Kreis von der aus dem angenommenen Puncte \(G\) an ihn gelegten Tangente \(GE_1\) berührt wird.“

Es ist noch zu erinnern, dass, wenn der Kreis \(m\) unterhalb der Axe \(BM_1M_2A\) fällt, alsdann sein Quotient als negativ anzusehen ist, so dass für diesen Fall
\[2q_1 = q_2-q.\]

Endlich erwähnen wir noch des besonderen Falles, wenn die genannte Linie aus dem Puncte \(G\) durch die Mitte \(M\) der Linie \(CA\) geht. Nämlich in diesem Falle liegen in der Linie \(Gm_3M\) die Mittelpuncte \(M\), \(m_3\) zweier Kreise \(M\), \(m_3\), welche die gegebenen Kreise berühren, und deren Quotienten in Bezug auf die Axe \(M_1M_2\) respective 0, \(2q_1\) sind, so dass also der Quotient des Kreises \(m_3\) gerade doppelt so gross ist als der des Kreises \(m_1\).

\Head{\SecKey{I2-s31}31.}
In dem Vorhergehenden sind unter anderen auch die Mittel zur leichten Lösung der folgenden Aufgabe enthalten.

\NFolio{S1}{75}\Head{\HeadMark{I2-h480}{Aufgabe}Aufgabe.}
„Wenn zwei beliebige Kreise \(M_1\), \(M_2\) (\Go{or-fig-I2.43}{Fig. 43}), die einander in \(B\) berühren, und irgend ein beliebiger Durchmesser eines dieser beiden Kreise, z. B. der Durchmesser \(DE\) des Kreises \(M_2\) gegeben sind, so soll man einen Kreis \(m_1\) beschreiben, welcher die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt, und dessen Quotient in Bezug auf den gegebenen Durchmesser \(DE\) (d. h., das aus dem Mittelpuncte \(m_1\) auf den Durchmesser \(DE\) gefällte Loth \(m_1P_1\), dividirt durch den Radius des Kreises \(m_1\)) gegeben ist.“

\Figs{\OneFig{I2.43}{43}}
\Head{\HeadMark{I2-h482}{Auflösung}Auflösung.}
Der Quotient des gegebenen Kreises \(M_1\), in Bezug auf den gegebenen Durchmesser \(DE\), ist als gegeben zu betrachten, er sei gleich \(Q\); ferner sei der gegebene Quotient des gesuchten Kreises \(m_1\) gleich \(q\), so ist nach \Go{or-I2-s27}{No. 27}, Gl. (6)
\[q = Qx^2+2x,\]
wo nämlich \(x\) anzeigt, die wievielte Stelle der Kreis \(m_1\) unter den Kreisen, welche die gegebenen Kreise berühren, nach demjenigen Kreise \(m\), dessen Mittelpunct \(m\) in dem gegebenen Durchmesser \(DE\) liegt, einnimmt, d. h., wo der Quotient des Kreises \(m_1\), in Bezug auf die Axe \(M_1M_2\), um \(2x\) grösser ist als der Quotient desjenigen Kreises \(m\), welcher die beiden gegebenen Kreise \(M_1\), \(M_2\) berührt, und dessen Mittelpunct in dem gegebenen Durchmesser \(DE\) liegt, in Bezug auf die nämliche Axe \(M_1M_2\). Man findet aus dieser Gleichung
\[x = -\frac{1}{Q}\pm\sqrt{\frac{q}{Q}+\frac{1}{Q^2}}.\]

Ist nun \(\mu\) der Mittelpunct desjenigen Kreises \(\mu\), welcher durch die vier Puncte \(A\), \(C\), \(D\), \(d\) geht, d. h., welcher durch die beiden Puncte \(A\), \(C\) geht, in welchen die Axe \(M_1M_2\) die Kreise \(M_2\), \(M_1\) schneidet, und durch die beiden Puncte \(D\), \(d\), in welchen der genannte Kreis \(m\) die gegebenen Kreise \(M_2\), \(M_1\) berührt; und ist ferner \(\mu_1\) der Mittelpunct desjenigen Kreises \(\mu_1\), welcher durch die nämlichen beiden Puncte \(A\), \(C\) und durch diejenigen beiden Puncte \(D_1\), \(d_1\) geht, in welchen der gesuchte Kreis \(m_1\) die beiden gegebenen Kreise \(M_2\), \(M_1\) berührt, so ist nach \Go{or-I2-s30}{No. 30}, D.
\[\mu\mu_1 = M\mu_1-M\mu = x.MA = \left(-\frac{1}{Q}+\sqrt{\frac{q}{Q}+\frac{1}{Q^2}}\right)\times MA.\]

„Man beschreibe daher zuerst einen Kreis \(\mu\), welcher durch die drei gegebenen Puncte \(A\), \(C\) und \(D\) geht, nehme hierauf in der zu der Axe \(M_1M_2\) senkrechten Linie \(M\mu\mu_1\) den Punct \(\mu_1\) so an, dass
\[\mu\mu_1 = \left(-\frac{1}{Q}+\sqrt{\frac{q}{Q}+\frac{1}{Q^2}}\right)\times MA,\] \NFolio{S1}{76}und ziehe um diesen Punct einen Kreis \(\mu_1\), welcher durch die Puncte \(A\), \(C\) geht, so schneidet dieser Kreis \(\mu_1\) die beiden gegebenen Kreise \(M_1\), \(M_2\) ausserdem noch in den beiden Puncten \(d_1\), \(D_1\), in welchen dieselben von dem gesuchten Kreise \(m_1\) berührt werden.“

Zum Schlusse ist zu bemerken, dass alle die vorliegenden Betrachtungen und Sätze (\Go{or-I2-s30}{No. 30}, \Go{or-I2-s31}{31}) auf gleiche Weise Statt finden, wenn man anstatt der denselben zu Grunde liegenden, einander innerlich berührenden Kreise \(M_1\), \(M_2\) zwei einander äusserlich berührende Kreise annimmt.

Berlin, im März 1826.

\selectlanguage{german}\frenchspacing
\UnitStart{I3}{No. 3}{3. Theilung der Ebene und des Raumes (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~349--364}
\PaperTitle{\NFolio{S1}{79}Einige Gesetze über die Theilung der Ebene und des Raumes.}
Durch die \Name{Pestalozzi}sche Formenlehre angeregt haben zwar mehrere neuere geometrische Lehrbücher die Aufgabe gestellt: „zu bestimmen, wie viele Theile der Ebene, vermittelst einer gegebenen Anzahl gerader Linien und Kreise ganz begrenzt, zu Figuren abgeschlossen werden können.“ Sie haben dieselbe aber keineswegs so behandelt, dass durch ihre Lösung die ihrer Bestimmung zu Grunde liegenden allgemeinen Gesetze gehörig erörtert worden wären. Noch weniger ist es aber, soviel dem Verfasser dieser Abhandlung bekannt, bisher gelungen, nach Analogie jener Aufgabe, die Bildung der \Sp{Körper} mittelst beliebig gegebener Ebenen und Kugelflächen durch allgemein umfassende Gesetze zu bestimmen. Ohne diesem Gegenstande hier ein besonderes Interesse beilegen zu wollen, soll für jetzt nur darauf aufmerksam gemacht werden, dass die von jedem Geometer gestellte Frage: „wie viele ebene Flächen zur Bildung dieses oder jenes Körpers nöthig seien“: sich auch umkehren lasse, wonach die Frage so zu stellen ist: „wie viele Körper lassen sich durch eine bestimmte Anzahl von Ebenen auf einmal bilden.“ Nun drängt sich, z. B. bei der nicht zu vermeidenden Erklärung: „dass zur Bildung eines Körpers mindestens vier Ebenen nöthig sind“, die Betrachtung auf: „dass vier Ebenen in jeder beliebigen Zusammenstellung niemals mehr als \Sp{einen} Körper bilden können“, und es ist daher auffallend, dass man, von dieser Nothwendigkeit geleitet, nicht auf die Frage gekommen ist: „wie viele Körper können durch 4, 5, 6, 7, \(\ldots\) u. s. w. Ebenen auf einmal begrenzt werden?“

In dieser Abhandlung sollen daher, --- nachdem zuvor die allgemeinen Gesetze über die Theilung der Ebene mittelst jeder beliebten Anzahl gerader Linien und Kreise ihrem Entstehen und Zusammenhange nach entwickelt worden --- „die allgemeinen Gesetze zur Bestimmung der durch jede beliebte Zusammenstellung von Ebenen und Kugelflächen entstandenen Anzahl von Theilen des Raumes entwickelt werden“, wobei sich dann zunächst \NFolio{S1}{80}die Bestimmung für die Anzahl der \Sp{ebenen}, und im Nachfolgenden für die Anzahl der \Sp{körperlichen}, ganz begrenzten Theile von selbst ergeben wird.

Diese für sich verständlichen Sätze sind aus einem, vom Verfasser bereits entworfenen Lehrgebäude der Geometrie, in welchem die Stereometrie um ein Grosses erweitert, und nach einer von der bisherigen ganz abweichenden Methode abgehandelt wird, entnommen. Es versteht sich also von selbst, dass sie im Lehrgebäude durch die Menge ihrer Beziehungen in ihrem nothwendigen Zusammenhange erscheinen.

\Head{\SecKey{I3-s1}\HeadMark{I3-h491}{§ I. Einige Gesetze über die Theilung der Ebene mittelst gerader Linien und Kreise. 1}§ I.\NL Einige Gesetze über die Theilung der Ebene mittelst gerader Linien und Kreise.\NL 1.}
Es ist klar, dass eine gerade Linie\Fn{Unter einer geraden Linie oder Ebene wird hier immer eine unendliche gerade Linie oder Ebene verstanden.} durch \(n\) beliebige in ihr liegende Puncte in \(n+1\) Theile\Fn{So wie hier werden auch in der Folge, wenn von Theilen der Ebene oder des Raumes die Rede ist, nur die einzelnen einfachen, nicht aber die zusammengesetzten Theile, welche aus zwei oder mehreren einzelnen Theilen bestehen, verstanden.} getheilt wird, von denen \(n-1\) Theile endlich oder begrenzt, die beiden übrigen aber unendlich oder unbegrenzt sind; und dass ferner die Kreislinie durch \(n\) beliebige in ihr liegende Puncte in \(n\) Theile getheilt wird.

\Head{\SecKey{I3-s2}2.}
Die Ebene wird durch eine in ihr liegende gerade Linie in zwei Theile getheilt; durch eine zweite Gerade, welche die erste schneidet, wird die Zahl der Theile der Ebene um 2 vermehrt; durch eine dritte Gerade, welche die beiden ersten in zwei Puncten schneidet, um 3; durch eine vierte Gerade, welche die drei ersten in drei Puncten schneidet, um 4 u. s. w.: nämlich jede folgende Gerade vermehrt die Zahl der Theile der Ebene um eben so viel, als die Zahl der Theile beträgt, in welche sie durch die vorhandenen Geraden getheilt wird; \Sp{daher wird die Ebene durch \(n\) beliebige, in ihr liegende Geraden, höchstens in:}
\[2+2+3+4+5+\cdots+(n-1)+n = 1+\frac{n(n+1)}{2} = 1+n+\frac{n(n-1)}{1.2} \tag{1}\]
\Sp{Theile getheilt.}

Will man nur die Zahl der ganz begrenzten Theile der Ebene wissen, so ist zu bemerken, dass erst durch die dritte Gerade ein solcher Theil entsteht, dass hierauf die vierte Gerade die Zahl solcher Theile um 2, die fünfte Gerade um 3, u. s. w. vermehrt: nämlich, dass jede folgende Gerade die Zahl der ganz begrenzten Theile der Ebene um eben so viel \NFolio{S1}{81}vermehrt, als durch die vorhergehenden Geraden in ihr begrenzte Theile (\Go{or-I3-s1}{No. 1}) gebildet werden, \Sp{und dass demnach durch \(n\) beliebige Geraden höchstens}
\[\left\{\begin{aligned} &0+0+1+2+3+4+\cdots+(n-3)+(n-2) \\ =&\frac{(n-1)(n-2)}{2} = 1-n+\frac{n(n-1)}{1.2} \end{aligned}\right. \tag{2}\]
\Sp{Theile der Ebene ganz begrenzt werden können.}

Zieht man den Ausdruck (2) von (1) ab, so bleibt die Zahl der \Sp{unbegrenzten} Theile der Ebene, nämlich
\[2n \tag{3}\]
übrig. Oder sucht man umgekehrt zuerst die Zahl der unbegrenzten Theile, welche man dadurch findet, dass man bemerkt, dass jede Linie dieselbe um 2 vermehrt, mithin ihre Zahl nothwendig \(2n\) ist, so findet man nachher die Zahl der ganz begrenzten Theile (2), wenn man \(2n\) von (1) abzieht.

\Head{\SecKey{I3-s3}3.}
Durch \(a\) gerade Parallelen wird die Ebene in \(1+a\) Theile getheilt; durch eine zweite Abtheilung von \(b\) geraden Parallelen, welche jene schneiden, wird die Zahl der Theile der Ebene um \(b(1+a)\) vermehrt; durch eine dritte Abtheilung von \(c\) geraden Parallelen, welche die beiden ersten Abtheilungen so schneiden, dass nirgend drei Linien in einem und demselben Puncte zusammentreffen, wird die Zahl der Theile der Ebene um \(c(1+a+b)\) vergrössert. Verbindet man ferner mit den vorhandenen Linien unter ähnlichen Bedingungen eine vierte Abtheilung von \(d\) geraden Parallelen, so nimmt die Zahl der Theile um \(d(1+a+b+c)\) zu, indem nämlich jede der \(d\) Linien von den vorhandenen \(a\), \(b\), \(c\) Linien in \(1+a+b+c\) Theile getheilt wird (\Go{or-I3-s1}{No. 1}), und daher eben so viele Theile der Ebene theilt, mithin die Zahl derselben ebenfalls um \(1+a+b+c\) vermehrt, u. s. w. Es folgt hieraus:

„\Sp{Dass durch \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) gerade Parallelen, von denen jede Abtheilung eine besondere Richtung hat, die Ebene höchstens in}
\[\left\{\begin{aligned} &1+a \\ &+b(1+a) \\ &+c(1+a+b) \\ &+d(1+a+b+c) \\ &\ldots \\ &+z(1+a+b+c+d+\cdots+y) \\ =&1 \\ &+a+b+c+d+\cdots+y+z \\ &+ab+ac+\cdots+bc+bd+\cdots+yz \end{aligned}\right. \tag{4}\]
\Sp{Theile getheilt werden könne.}“ Bezeichnet man die Summe (Unionen) \NFolio{S1}{82}der Grössen \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) durch \(U\), und die Summe ihrer Producte zu zweien (Amben) durch \(A\), so lässt sich die Formel (4) einfacher durch
\[1+U+A \tag{5}\]
darstellen.

Dass die Zahl der unbegrenzten Theile der Ebene im gegenwärtigen Falle ebenfalls doppelt so gross als die Anzahl aller vorhandenen Linien ist, ergiebt sich aus derselben Bemerkung wie vorhin (\Go{or-I3-s2}{No. 2}), wonach nämlich die Zahl solcher Theile durch jede Linie um 2 vermehrt wird. Oder denkt man sich einen Kreis, welcher alle vorhandenen Linien schneidet, und zwar dergestalt, dass die Durchschnittspuncte, welche die Linien unter einander bilden, alle innerhalb des Kreises fallen, so wird die Peripherie dieses Kreises in eben so viele Theile getheilt als die Ebene unbegrenzte Theile hat. Da nun der Kreis von jeder Linie in 2 Puncten geschnitten wird, so wird er in zweimal so viele Theile getheilt als Linien vorhanden sind (\Go{or-I3-s1}{No. 1}), also in \(2U\) Theile, \Sp{und folglich ist die Zahl der unbegrenzten Theile der Ebene} gleich
\[2U. \tag{6}\]

Nun erhält man die Zahl der ganz begrenzten Theile der Ebene, indem man die Zahl der unbegrenzten (6) von der Zahl aller Theile (5) abzieht. Also werden durch die genannte Linien-Verbindung höchstens
\[1-U+A \tag{7}\]
\Sp{Theile der Ebene ganz begrenzt.} Dieser Ausdruck (7) kann auch auf gleiche Weise direct gefunden werden wie (5), oder wie (2) in \Go{or-I3-s2}{No. 2}.

\Head{\SecKey{I3-s4}4.}
Nimmt man an, dass bei der Linien-Verbindung (\Go{or-I3-s3}{No. 3}) die \(a\) Linien der ersten Abtheilung anstatt parallel ungleichlaufend seien, so theilen sie die Ebene in
\[1+\frac{a(a+1)}{1.2} \quad \text{(Gl. 1),}\]
statt in \(1+a\) Theile, mithin in
\[\frac{a(a-1)}{1.2}\]
Theile mehr als wenn sie parallel sind; auf die übrigen Abtheilungen aber hat diese Veränderung keinen Einfluss. Also folgt:

„\Sp{Dass die Ebene durch \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) gerade Parallelen nach verschiedenen Richtungen und durch \(a\) ungleichlaufende Geraden höchstens in}
\[1+U+A+\frac{a(a-1)}{1.2} \tag{8}\]
\Sp{Theile getheilt wird, unter welchen sich}
\[2U \tag{9}\] \NFolio{S1}{83}\Sp{unbegrenzte, und mithin}
\[1-U+A+\frac{a(a-1)}{1.2} \tag{10}\]
\Sp{ganz begrenzte Theile befinden}, wo \(U\) und \(A\), eben so wie in (\Go{or-I3-s3}{No. 3}), die Unionen und Amben der Grössen \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) bedeuten.“

\Head{\SecKey{I3-s5}5.}
Ein Kreis theilt die Ebene in 2 Theile; ein zweiter Kreis, welcher den ersten schneidet, vermehrt die Zahl der Theile der Ebene um 2; ein dritter Kreis, welcher die beiden ersten in 4 Puncten schneidet, vermehrt diese Zahl um 4, u. s. w.; nämlich jeder folgende Kreis vermehrt die Zahl der Theile der Ebene um eben so viel, als er die vorhandenen Kreise in Puncten schneiden kann, also um zweimal die Zahl der vorhergehenden Kreise. Es folgt also:

„\Sp{Dass \(\mathfrak{n}\) beliebige Kreise die Ebene höchstens in}
\[2+2+4+6+8+\cdots+2(\mathfrak{n}-1) = 2+\mathfrak{n}(\mathfrak{n}-1) \tag{11}\]
\Sp{Theile theilen können, von welchen}
\[1+\mathfrak{n}(\mathfrak{n}-1) \tag{12}\]
\Sp{ganz begrenzt sind, und nur \emph{ein} Theil unbegrenzt ist.}“

\Head{\SecKey{I3-s6}6.}
Die Ebene wird durch irgend eine Zahl \(\mathfrak{a}\) von Parallelkreisen in \(1+\mathfrak{a}\) Theile getheilt; durch eine zweite Abtheilung von \(\mathfrak{b}\) Parallelkreisen, welche jene schneiden, wird die Zahl der Theile der Ebene um \(1-\mathfrak{a}+2\mathfrak{ab}\) (nämlich durch den ersten derselben um \(1+\mathfrak{a}\) und durch jeden folgenden um \(2\mathfrak{a}\)) vermehrt; durch eine dritte Abtheilung von \(\mathfrak{c}\) Parallelkreisen, welche die ersten schneiden, wird die genannte Zahl um \(2\mathfrak{c}(\mathfrak{a}+\mathfrak{b})\), durch eine vierte Abtheilung von \(\mathfrak{d}\) Parallelkreisen um \(2\mathfrak{d}(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})\) u. s. w. vermehrt; nämlich jeder Kreis einer neuen Abtheilung vermehrt die Zahl der Theile der Ebene gerade um eben so viel als die Anzahl der Theile angiebt, in welche er von den schon vorhandenen Kreisen getheilt wird. (Hiervon ist nur der erste Kreis der zweiten Abtheilung ausgenommen.)

„\Sp{Demzufolge wird die Ebene durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) Parallelkreise, von denen jede Abtheilung ihren besonderen Mittelpunct hat, höchstens in}
\[\left\{\begin{aligned} &1+\mathfrak{a} \\ &+1-\mathfrak{a}+2\mathfrak{ab} \\ &+2\mathfrak{c}(\mathfrak{a}+\mathfrak{b}) \\ &+2\mathfrak{d}(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}) \\ &+\cdots \\ &+2\mathfrak{z}(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\mathfrak{d}+\cdots+\mathfrak{y}) \\ =&2+2\mathfrak{A} \end{aligned}\right. \tag{13}\] \NFolio{S1}{84}\Sp{Theile getheilt, von welchen}
\[1+2\mathfrak{A} \tag{14}\]
\Sp{ganz begrenzt sind, und nur einer unbegrenzt ist, und wo durch \(\mathfrak{A}\) die Summe der Amben, d. h. die Summe aller Producte bezeichnet ist, die entstehen, wenn man je zwei von den Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) mit einander multiplicirt.}

\Head{\SecKey{I3-s7}7.}
Sind die \(\mathfrak{a}\) Kreise der ersten Abtheilung nicht parallel, so wird die Zahl der Theile der Ebene dadurch höchstens um eben so viel vermehrt, als die Zahl der Durchschnitte dieser \(\mathfrak{a}\) Kreise beträgt, also um \(\mathfrak{a}(\mathfrak{a}-1)\), \Sp{und folglich wird die Ebene durch \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) Parallelkreise und durch \(\mathfrak{a}\) beliebige Kreise höchstens in}
\[2+2\mathfrak{A}+\mathfrak{a}(\mathfrak{a}-1) \tag{15}\]
\Sp{Theile getheilt, wovon}
\[1+2\mathfrak{A}+\mathfrak{a}(\mathfrak{a}-1) \tag{16}\]
\Sp{Theile ganz begrenzt sind.}

\Head{\SecKey{I3-s8}8.}
Nach \Go{or-I3-s3}{No. 3}, (5) wird die Ebene durch \(a\), \(b\), \(c\), \(\ldots\) \(y\), \(z\) gerade Parallelen in \(1+U+A\) Theile getheilt. Werden nun alle diese Geraden von \(\mathfrak{a}\) Parallelkreisen geschnitten, so nimmt die Zahl der Theile der Ebene um
\[2\mathfrak{a}(a+b+c+\cdots+z) = 2\mathfrak{a}U\]
zu, durch eine zweite Abtheilung von \(\mathfrak{b}\) Parallelkreisen wächst diese Zahl um \(2\mathfrak{b}(U+\mathfrak{a})\), durch eine dritte Abtheilung von \(\mathfrak{c}\) Parallelkreisen um \(2\mathfrak{c}(U+\mathfrak{a}+\mathfrak{b})\), u. s. w., nämlich jeder Kreis einer neuen Abtheilung vermehrt die Zahl der Theile der Ebene um eben so viel als die Zahl der Puncte beträgt, in welchen er alle vorhandenen Kreise und Geraden schneidet. Es folgt hieraus:

„\Sp{Dass die Ebene durch \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) gerade Parallelen und durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) Parallelkreise höchstens in}
\[\left\{\begin{aligned} &1+U+A+2\mathfrak{a}U \\ &+2\mathfrak{b}(U+\mathfrak{a}) \\ &+2\mathfrak{c}(U+\mathfrak{a}+\mathfrak{b}) \\ &+2\mathfrak{d}(U+\mathfrak{a}+\mathfrak{b}+\mathfrak{c}) \\ &+\cdots \\ &+2\mathfrak{z}(U+\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots+\mathfrak{y}) \\ =&1+U+A+2U\mathfrak{U}+2\mathfrak{A} \end{aligned}\right. \tag{17}\]
\Sp{Theile getheilt wird, wovon nach} \Go{or-I3-s3}{No. 3}, (6)
\[2U \tag{18}\] \NFolio{S1}{85}\Sp{unbegrenzt, und folglich}
\[1-U+A+2U\mathfrak{U}+2\mathfrak{A} \tag{19}\]
\Sp{ganz begrenzt sind, und wobei \(U\) und \(A\) die Unionen und Amben der Zahlen \(a\), \(b\), \(c\), \(\ldots\) \(z\), und \(\mathfrak{U}\) und \(\mathfrak{A}\) die Unionen und Amben der Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) bedeuten.}“

\Head{\SecKey{I3-s9}9.}
Sind in der oben beschriebenen Verbindung von Geraden und Kreisen (\Go{or-I3-s8}{No. 8}) sowohl die \(a\) Geraden als die \(\mathfrak{a}\) Kreise, jede unter sich, nicht parallel, so wird die Zahl der Theile der Ebene dadurch um eben so viel vergrössert als die Zahl der Durchschnittspuncte beträgt, in welchen sowohl die Linien \(a\) als die Kreise \(\mathfrak{a}\) einander schneiden, also wird jene Zahl höchstens um \(\frac{a(a-1)}{1.2}+\mathfrak{a}(\mathfrak{a}-1)\) vermehrt, und daher folgt:

„\Sp{Dass \(b\), \(c\), \(d\), \(\ldots\) \(z\) gerade Parallelen und \(a\) beliebige Geraden, ferner \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) Parallelkreise und \(\mathfrak{a}\) beliebige Kreise zusammen die Ebene höchstens in}
\[1+U+A+2U\mathfrak{U}+2\mathfrak{A}+\frac{a(a-1)}{1.2}+\mathfrak{a}(\mathfrak{a}-1) \tag{20}\]
\Sp{Theile theilen können, von welchen}
\[2U \tag{21}\]
\Sp{unvollkommen, und dagegen}
\[1-U+A+2U\mathfrak{U}+2\mathfrak{A}+\frac{a(a-1)}{1.2}+\mathfrak{a}(\mathfrak{a}-1) \tag{22}\]
\Sp{ganz begrenzt sind.}“

\Head{\SecKey{I3-s10}10.}
Setzt man in der vorliegenden Verbindung von Geraden und Kreisen, sowohl
\[b = c = d = \cdots = z = 0,\]
als auch
\[\mathfrak{b} = \mathfrak{c} = \mathfrak{d} = \cdots = \mathfrak{z} = 0,\]
so findet man:

„\Sp{Dass durch \(a\) beliebige Geraden und \(\mathfrak{a}\) beliebige Kreise die Ebene höchstens in}
\[1+a+2a\mathfrak{a}+\frac{a(a-1)}{1.2}+\mathfrak{a}(\mathfrak{a}-1) \tag{23}\]
\Sp{Theile getheilt wird, von welchen}
\[2a \tag{24}\] \NFolio{S1}{86}\Sp{nur unvollkommen, dagegen}
\[1-a+2a\mathfrak{a}+\frac{a(a-1)}{1.2}+\mathfrak{a}(\mathfrak{a}-1) \tag{25}\]
\Sp{ganz begrenzt sind.}“

\Head{\SecKey{I3-s11}11.}
Es ist leicht einzusehen, dass die Ausdrücke (11), (13) und (15) eben sowohl für die Kugelfläche, als für die Ebene gelten, nämlich:

„\Sp{Dass die Kugelfläche durch \(\mathfrak{n}\) beliebige in ihr liegende Kreise höchstens in}
\[2+\mathfrak{n}(\mathfrak{n}-1) \tag{26}\]
\Sp{Theile getheilt werden kann;}“ und ferner:

„\Sp{Dass die Kugelfläche durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{z}\) Parallelkreise höchstens in}
\[2+2\mathfrak{A} \tag{27}\]
\Sp{und durch \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{z}\) Parallelkreise und \(\mathfrak{a}\) beliebige Kreise höchstens in}
\[2+2\mathfrak{A}+\mathfrak{a}(\mathfrak{a}-1) \tag{28}\]
\Sp{Theile getheilt werden kann.}“

\Head{\SecKey{I3-s12}\HeadMark{I3-h526}{§ II. Einige Gesetze über die Theilung des Raumes mittelst Ebenen und Kugelflächen. 12}§ II.\NL Einige Gesetze über die Theilung des Raumes mittelst Ebenen und Kugelflächen.\NL 12.}
Der Raum wird durch \(a\) Parallelebenen in \(1+a\) Theile getheilt; durch eine zweite Abtheilung von \(b\) Parallelebenen, welche die ersteren durchschneiden, nimmt die Zahl der Raumtheile um \(b(1+a)\) zu, durch eine dritte Abtheilung von \(c\) Parallelebenen, welche die beiden ersten Abtheilungen schneiden, nimmt jene Zahl höchstens um \(c(1+a+b+ab)\) zu, nämlich durch jede der \(c\) Ebenen wird die Zahl der Raumtheile gerade um eben so viel vergrössert als die Zahl der Theile beträgt, in welche diese Ebene durch die vorhandenen Ebenen getheilt wird. Nun wird jede der \(c\) Ebenen durch die \(a\) und \(b\) Ebenen nach \Go{or-I3-s3}{No. 3}, (5) in \(1+a+b+ab\) Theile getheilt, und mithin wird durch sie die Zahl der Raumtheile um eben so viel vergrössert. Aus gleichen Gründen steigt die Zahl der Raumtheile durch eine vierte Abtheilung von \(d\) Parallelebenen, welche die vorhandenen Ebenen auf gehörige Weise schneiden, um \(d(1+a+b+c+ab+ac+bc)\), u. s. w. Daraus folgt:

„\Sp{Dass der Raum durch \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) Parallelebenen, von denen jede Abtheilung eine eigenthümliche Richtung hat,} \NFolio{S1}{87}\Sp{höchstens in}
\[\left\{\begin{aligned} &1+a \\ &+b(1+a) \\ &+c(1+a+b+ab) \\ &+d(1+a+b+c+ab+ac+bc) \\ &+\cdots \\ &+z(1+a+b+\cdots+y+ab+ac+\cdots+ay+bc+\cdots+xy) \\ =&1+U+A+T \end{aligned}\right. \tag{29}\]
\Sp{Theile getheilt werden kann,}“ wo durch \(U\), \(A\) und \(T\) die Unionen, Amben und Ternen der Zahlen \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\), d. h. die Summe der Zahlen, die Summe aller Producte zu zweien, und die Summe aller Producte zu dreien, ohne Wiederholung, bedeuten.

Um nun zu finden, wie viele von diesen Theilen nur unvollkommen, und wie viele ganz begrenzt sind, stelle man sich eine Kugelfläche vor, welche alle ganz begrenzten Raumtheile einschliesst. Diese Kugelfläche wird durch die vorhandenen Ebenen gerade in eben so viele Theile getheilt als es unbegrenzte Raumtheile giebt; es theilen aber die Ebenen die Kugelfläche nach (27) in \(2+2A\) Theile (wo \(A\) die Amben der Zahlen \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(z\) vorstellt), \Sp{also ist auch die Zahl der unvollkommen begrenzten Raumtheile gleich}
\[2+2A, \tag{30}\]
\Sp{und folglich die Zahl der ganz begrenzten, oder der Körper} (indem man (30) von (29) abzieht) gleich
\[-1+U-A+T. \tag{31}\]

Die beiden Ausdrücke (30) und (31) können übrigens auch auf ähnliche Weise gefunden werden wie die Formel (29).

\Head{\SecKey{I3-s13}13.}
Nimmt man an, jede der genannten Abtheilungen (\Go{or-I3-s12}{No. 12}) bestehe nur aus \Sp{einer} Ebene, und die Anzahl der Abtheilungen sei gleich \(n\), d. h., nimmt man an, es sei
\[a = b = c = \cdots = z = 1,\]
und zugleich
\[a+b+c+\cdots+z = n,\]
so ist offenbar
\[U = n, \quad A = \frac{n(n-1)}{1.2} \text{ und } T = \frac{n(n-1)(n-2)}{1.2.3}.\]
Also folgt (29):

„\Sp{Dass \(n\) beliebige Ebenen den Raum höchstens in}
\[1+n+\frac{n(n-1)}{1.2}+\frac{n(n-1)(n-2)}{1.2.3} \tag{32}\] \NFolio{S1}{88}\Sp{Theile theilen können, von welchen} (30)
\[2+n(n-1) \tag{33}\]
\Sp{unvollkommen und} (31)
\[-1+n-\frac{n(n-1)}{1.2}+\frac{n(n-1)(n-2)}{1.2.3} = \frac{(n-1)(n-2)(n-3)}{1.2.3} \tag{34}\]
\Sp{ganz begrenzt sind.}“

Wie man sieht, zeigt die letzte Formel (34) ganz richtig an, dass nicht weniger als 4 Ebenen einen Körper begrenzen, und dass dieselben \Sp{nur einen} Körper begrenzen können. Ferner lehrt sie uns, dass 5 Ebenen auf einmal 4, 6 Ebenen auf einmal 10, 7 Ebenen 20, und z. B. 100 Ebenen auf einmal 156849 Körper begrenzen können, \Sp{und zwar findet solches allemal Statt, wenn von den Ebenen nicht drei mit einer und derselben Linie parallel sind, und auch nicht vier Ebenen durch einen und denselben Punct gehen.}

\Head{\SecKey{I3-s14}14.}
Nimmt man an, dass nur einige Abtheilungen eine einzige Ebene enthalten, z. B. dass
\[q = r = s = \cdots = z = 1 \text{ und } q+r+s+\cdots+z = m\]
sei, und bezeichnet die Unionen, Amben und Ternen der Zahlen \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(p\), welche die Anzahl Ebenen der übrigen Abtheilungen bezeichnen, durch \(U_1\), \(A_1\) und \(T_1\), so ist
\[\begin{gathered} U = U_1+m; \quad A = A_1+mU_1+\frac{m(m-1)}{1.2}; \\ T = T_1+mA_1+\frac{m(m-1)}{1.2}U_1+\frac{m(m-1)(m-2)}{1.2.3}, \end{gathered}\]
woraus folgt:

„\Sp{Dass durch \(a\), \(b\), \(c\), \(\ldots\) Parallelebenen, von denen jede Abtheilung eine besondere Richtung hat, und durch \(m\) beliebige Ebenen der Raum höchstens in}
\[\left\{\begin{aligned} &1+U_1+A_1+T_1+\frac{m(m+1)}{1.2}U_1+mA_1 \\ &+m+\frac{m(m-1)}{1.2}+\frac{m(m-1)(m-2)}{1.2.3} \end{aligned}\right. \tag{35}\]
\Sp{Theile getheilt wird, von denen}
\[2+2A_1+2mU_1+m(m-1) \tag{36}\] \NFolio{S1}{89}\Sp{nur zum Theil, dagegen aber}
\[\left\{\begin{aligned} &-1+U_1-A_1+T_1+\frac{m(m-3)}{1.2}U_1+mA_1 \\ &+m-\frac{m(m-1)}{1.2}+\frac{m(m-1)(m-2)}{1.2.3} \end{aligned}\right. \tag{37}\]
\Sp{ganz begrenzt sind.}“

\Head{\SecKey{I3-s15}15.}
Werden die verschiedenen Abtheilungen von \(a\), \(b\), \(c\), \(\ldots\) \(z\) Parallelebenen (\Go{or-I3-s12}{No. 12}) von \(\mathfrak{a}\) Parallelkugelflächen (concentrischen Kugelflächen) durchschnitten, so steigt dadurch die Anzahl der Raumtheile um \(\mathfrak{a}(2+2A)\), nämlich durch jede Kugelfläche gerade um eben so viel als die Anzahl der Theile beträgt, in welche sie von den vorhandenen Ebenen getheilt wird, also durch jede um \(2+2A\) (\Go{or-I3-s12}{No. 12}); durch eine zweite Abtheilung von \(\mathfrak{b}\) Parallelkugelflächen, welche sowohl die vorhandenen Ebenen als auch die \(\mathfrak{a}\) Kugelflächen durchschneiden, nimmt die Zahl der Raumtheile um \(\mathfrak{b}(2+2A+2\mathfrak{a}U)\) zu, weil nämlich jede der \(\mathfrak{b}\) Kugelflächen durch die vorhandenen Ebenen und Kugelflächen nach (27) in \(2+2A+2\mathfrak{a}U\) Theile getheilt wird, und sie mithin die Zahl der Raumtheile um eben so viel vermehrt. Aus gleichen Gründen folgt, dass durch eine dritte Abtheilung von \(\mathfrak{c}\) Parallelkugelflächen, welche alle vorhandenen Ebenen und Kugelflächen schneiden, die Zahl der Raumtheile höchstens um \(\mathfrak{c}[2+2A+2(\mathfrak{a}+\mathfrak{b})U+2\mathfrak{ab}]\), desgleichen durch eine vierte Abtheilung von \(\mathfrak{d}\) Parallelkugelflächen, um
\[\mathfrak{d}[2+2A+2(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})U+2\mathfrak{ab}+2\mathfrak{ac}+2\mathfrak{bc}], \text{ u. s. w.}\]
vermehrt wird. Daraus folgt (\Go{or-I3-s12}{No. 12}):

„\Sp{Dass der Raum durch \(a\), \(b\), \(c\), \(\ldots\) \(z\) Parallelebenen, verbunden mit \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{z}\) Parallelkugelflächen, höchstens in}
\[\left\{\begin{aligned} &1+U+A+T \\ &+\mathfrak{a}(2+2A) \\ &+\mathfrak{b}(2+2A+2\mathfrak{a}U) \\ &+\mathfrak{c}[2+2A+2(\mathfrak{a}+\mathfrak{b})U+2\mathfrak{ab}] \\ &+\mathfrak{d}[2+2A+2(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})U+2\mathfrak{ab}+2\mathfrak{ac}+2\mathfrak{bc}] \\ &+\cdots \\ &+\mathfrak{z}[2+2A+2(\mathfrak{a}+\mathfrak{b}+\cdots+\mathfrak{y})U+2\mathfrak{ab}+2\mathfrak{ac}+\cdots+2\mathfrak{xy}] \\ =&1+U+A+T+2\mathfrak{U}A+2\mathfrak{A}U+2\mathfrak{U}+2\mathfrak{T} \end{aligned}\right. \tag{38}\]
\Sp{Theile getheilt wird, von welchen} (\Go{or-I3-s12}{No. 12})
\[2+2A \tag{39}\] \NFolio{S1}{90}\Sp{nur zum Theil, dagegen die übrigen}
\[-1+U-A+T+2\mathfrak{U}A+2\mathfrak{A}U+2\mathfrak{U}+2\mathfrak{T} \tag{40}\]
\Sp{ganz begrenzt sind.}“ \(U\), \(A\), \(T\) bedeuten dabei die Unionen, Amben und Ternen der Zahlen \(a\), \(b\), \(c\), \(\ldots\) \(z\) und \(\mathfrak{U}\), \(\mathfrak{A}\), \(\mathfrak{T}\) die Unionen, Amben und Ternen der Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{z}\).

\Head{\SecKey{I3-s16}16.}
Aus den allgemeinen Ausdrücken (\Go{or-I3-s15}{No. 15}) lassen sich folgende specielle ableiten:

Setzt man
\[a = b = c = \cdots = z = 1 \text{ und } a+b+c+\cdots+z = n,\]
desgleichen
\[\mathfrak{a} = \mathfrak{b} = \mathfrak{c} = \cdots = \mathfrak{z} = 1 \text{ und } \mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots+\mathfrak{z} = \mathfrak{n},\]
so ist
\[\begin{gathered} U = n; \quad A = \frac{n(n-1)}{1.2}; \quad T = \frac{n(n-1)(n-2)}{1.2.3}, \\ \mathfrak{U} = \mathfrak{n}; \quad \mathfrak{A} = \frac{\mathfrak{n}(\mathfrak{n}-1)}{1.2}; \quad \mathfrak{T} = \frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1.2.3}, \end{gathered}\]
und es folgt (38):

„\Sp{Dass \(n\) beliebige Ebenen, verbunden mit \(n\Sic{11}\) beliebigen Kugelflächen, den Raum höchstens in}
\[\left\{\begin{aligned} &1+n+\frac{n(n-1)}{1.2}+\frac{n(n-1)(n-2)}{1.2.3} \\ &+\mathfrak{n}n(n-1)+n\mathfrak{n}(\mathfrak{n}-1)+2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1.2.3} \end{aligned}\right. \tag{41}\]
\Sp{Theile theilen, von welchen}
\[2+n(n-1) \tag{42}\]
\Sp{nur zum Theil, und}
\[\left\{\begin{aligned} &-1+n-\frac{n(n-1)}{1.2}+\frac{n(n-1)(n-2)}{1.2.3} \\ &+\mathfrak{n}n(n-1)+n\mathfrak{n}(\mathfrak{n}-1)+2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1.2.3} \end{aligned}\right. \tag{43}\]
\Sp{ganz begrenzt sind.}“

\Head{\SecKey{I3-s17}17.}
Reduciren sich die Ebenen und Kugelflächen nur von einigen Abtheilungen auf eine einzige Ebene oder Kugelfläche, z. B. so, dass
\[q = r = s = \cdots = z = 1 \text{ und } q+r+s+\cdots+z = m,\] \NFolio{S1}{91}desgleichen
\[\mathfrak{q} = \mathfrak{r} = \mathfrak{s} = \cdots = \mathfrak{z} = 1 \text{ und } \mathfrak{q}+\mathfrak{r}+\mathfrak{s}+\cdots+\mathfrak{z} = \mathfrak{m},\]
so ist, wenn man die Unionen, Amben und Ternen der (übrigen) Zahlen \(a\), \(b\), \(c\), \(\ldots\) \(p\) durch \(U_1\), \(A_1\) und \(T_1\), und der Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) durch \(\mathfrak{U}_1\), \(\mathfrak{A}_1\) und \(\mathfrak{T}_1\) bezeichnet,
\[\begin{aligned} &U = U_1+m; \quad A = A_1+mU_1+\frac{m(m-1)}{1.2}; \\ &T = T_1+mA_1+\frac{m(m-1)}{1.2}U_1+\frac{m(m-1)(m-2)}{1.2.3}; \\ &\mathfrak{U} = \mathfrak{U}_1+\mathfrak{m}; \quad \mathfrak{A} = \mathfrak{A}_1+\mathfrak{m}\mathfrak{U}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1.2}; \\ &\mathfrak{T} = \mathfrak{T}_1+\mathfrak{m}\mathfrak{A}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1.2}\mathfrak{U}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1.2.3}. \end{aligned}\]
Substituirt man diese Werthe in die Formeln (\Go{or-I3-s15}{No. 15}), so folgt:

„\Sp{Dass der Raum durch \(a\), \(b\), \(c\), \(\ldots\) \(p\) Parallelebenen und \(m\) beliebige Ebenen, verbunden mit \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) Parallelkugelflächen und \(\mathfrak{m}\) beliebigen Kugelflächen, höchstens in}
\[\left\{\begin{aligned} &1+U_1+A_1+T_1+2\mathfrak{U}_1A_1+2\mathfrak{A}_1U_1+2\mathfrak{U}_1+2\mathfrak{T}_1 \\ &+\left(\frac{m(m+1)}{1.2}+\mathfrak{m}(\mathfrak{m}-1)+2m\mathfrak{m}\right)U_1+(m+2\mathfrak{m})A_1 \\ &+2(m+\mathfrak{m})\mathfrak{U}_1U_1+(m+\mathfrak{m})(m+\mathfrak{m}-1)\mathfrak{U}_1+2(m+\mathfrak{m})\mathfrak{A}_1 \\ &+m+\frac{m(m-1)}{1.2}+\frac{m(m-1)(m-2)}{1.2.3} \\ &+2\mathfrak{m}+m\mathfrak{m}(m+\mathfrak{m}-2)+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1.2.3} \end{aligned}\right. \tag{44}\]
\Sp{Theile getheilt werden kann, von welchen}
\[2+2A_1+2mU_1+m(m-1) \tag{45}\]
\Sp{nur zum Theil, und}
\[\left\{\begin{aligned} &-1+U_1-A_1+T_1+2\mathfrak{U}_1A_1+2\mathfrak{A}_1U_1+2\mathfrak{U}_1+2\mathfrak{T}_1 \\ &+\left(\frac{m(m-3)}{1.2}+\mathfrak{m}(\mathfrak{m}-1)+2m\mathfrak{m}\right)U_1+(m+2\mathfrak{m})A_1 \\ &+2(m+\mathfrak{m})\mathfrak{U}_1U_1+(m+\mathfrak{m})(m+\mathfrak{m}-1)\mathfrak{U}_1+2(m+\mathfrak{m})\mathfrak{A}_1 \\ &+m-\frac{m(m-1)}{1.2}+\frac{m(m-1)(m-2)}{1.2.3} \\ &+m\mathfrak{m}(m+\mathfrak{m}-2)+2\mathfrak{m}+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1.2.3} \end{aligned}\right. \tag{46}\]
\Sp{ganz begrenzt sind.}“

\NFolio{S1}{92}Oder bezeichnet man die Unionen, Amben und Ternen der Zahlen \(a\), \(b\), \(c\), \(\ldots\) \(p\) und der Zahl \(m\) durch \(U_2\), \(A_2\), \(T_2\), desgleichen der Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) und der Zahl \(\mathfrak{m}\) durch \(\mathfrak{U}_2\), \(\mathfrak{A}_2\), \(\mathfrak{T}_2\), so ist
\[\begin{gathered} U = U_2; \quad A = A_2+\frac{m(m-1)}{1.2}; \quad T = T_2+\frac{m(m-1)}{1.2}U_2-2\frac{(m-1)m(m+1)}{1.2.3}; \\ \mathfrak{U} = \mathfrak{U}_2; \quad \mathfrak{A} = \mathfrak{A}_2+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1.2}; \quad \mathfrak{T} = \mathfrak{T}_2+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1.2}\mathfrak{U}_2-2\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1.2.3}; \end{gathered}\]
und es verwandeln sich also die Ausdrücke (44), (45) und (46) in folgende:
\[\left\{\begin{aligned} &1+U_2+A_2+T_2+2\mathfrak{U}_2A_2+2\mathfrak{A}_2U_2+2\mathfrak{U}_2+2\mathfrak{T}_2 \\ &+\left(\frac{m(m-1)}{1.2}+\mathfrak{m}(\mathfrak{m}-1)\right)U_2+(m(m-1)+\mathfrak{m}(\mathfrak{m}-1))\mathfrak{U}_2 \\ &+\frac{m(m-1)}{1.2}-2\frac{(m-1)m(m+1)}{1.2.3}-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1.2.3}; \end{aligned}\right. \tag{47}\]
\[2+2A_2+m(m-1); \tag{48}\]
\[\left\{\begin{aligned} &-1+U_2-A_2+T_2+2\mathfrak{U}_2A_2+2\mathfrak{A}_2U_2+2\mathfrak{U}_2+\mathfrak{T}_2\Sic{12} \\ &+\left(\frac{m(m-1)}{1.2}+\mathfrak{m}(\mathfrak{m}-1)\right)U_2+(m(m-1)+\mathfrak{m}(\mathfrak{m}-1))\mathfrak{U}_2 \\ &-\frac{m(m-1)}{1.2}-2\frac{(m-1)m(m+1)}{1.2.3}-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1.2.3}. \end{aligned}\right. \tag{49}\]

\Head{\SecKey{I3-s18}18.}
Lässt man bei der Verbindung von Ebenen und Kugelflächen (\Go{or-I3-s15}{No. 15}) nach und nach alle Ebenen bis auf eine einzige weg, so reducirt sich die Formel (38) auf
\[1+1+2\mathfrak{A}+2\mathfrak{U}+2\mathfrak{T}.\]

Da nun die zurückbehaltene Ebene durch die vorhandenen Kugelflächen in \(2+2\mathfrak{A}\) Theile getheilt wird (13), so wird durch ihr Verschwinden die Zahl der Raumtheile ebenfalls um \(2+2\mathfrak{A}\) verringert. Daraus folgt:

„\Sp{Dass der Raum durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{z}\) Parallelkugelflächen, von denen jede Abtheilung einen eigenthümlichen Mittelpunct hat, höchstens in}
\[2\mathfrak{U}+2\mathfrak{T} \tag{50}\]
\Sp{Theile getheilt wird, von welchen, wie sich unmittelbar aus der Anschauung ergiebt, nur \emph{einer} unendlich, und mithin}
\[-1+2\mathfrak{U}+2\mathfrak{T} \tag{51}\]
\Sp{Theile ganz begrenzt sind.}“

\NFolio{S1}{93}\Head{\SecKey{I3-s19}19.}
Setzt man
\[\mathfrak{a} = \mathfrak{b} = \mathfrak{c} = \cdots = \mathfrak{z} = 1,\]
und zugleich
\[\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots+\mathfrak{z} = \mathfrak{n},\]
so ist
\[\mathfrak{U} = \mathfrak{n} \text{ und } \mathfrak{T} = \frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1.2.3},\]
und es folgt (\Go{or-I3-s18}{No. 18}):

„\Sp{Dass \(\mathfrak{n}\) beliebige Kugelflächen den Raum höchstens in}
\[2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1.2.3} \tag{52}\]
\Sp{Theile theilen können, von welchen}
\[-1+2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1.2.3} \tag{53}\]
\Sp{ganz begrenzt sind.}“

\Head{\SecKey{I3-s20}20.}
Reduciren sich nur einige Abtheilungen auf eine einzige Kugelfläche, z. B. so, dass
\[\mathfrak{q} = \mathfrak{r} = \mathfrak{s} = \cdots = \mathfrak{z} = 1,\]
und zugleich
\[\mathfrak{q}+\mathfrak{r}+\mathfrak{s}+\cdots+\mathfrak{z} = \mathfrak{m},\]
so ist, wenn man die Unionen, Amben und Ternen der Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) durch \(\mathfrak{U}_1\), \(\mathfrak{A}_1\) und \(\mathfrak{T}_1\) bezeichnet,
\[\mathfrak{U} = \mathfrak{U}_1+\mathfrak{m}; \quad \mathfrak{T} = \mathfrak{T}_1+\mathfrak{m}\mathfrak{A}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1.2}\mathfrak{U}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1.2.3},\]
und daraus folgt (\Go{or-I3-s18}{No. 18}):

„\Sp{Dass der Raum durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) Parallelkugelflächen, verbunden mit \(\mathfrak{m}\) beliebigen Kugelflächen, höchstens in}
\[2\mathfrak{U}_1+2\mathfrak{T}_1+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_1+2\mathfrak{m}\mathfrak{A}_1+2\mathfrak{m}+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1.2.3} \tag{54}\]
\Sp{Theile getheilt werden kann, von welchen}
\[-1+2\mathfrak{U}_1+2\mathfrak{T}_1+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_1+2\mathfrak{m}\mathfrak{A}_1+2\mathfrak{m}+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1.2.3} \tag{55}\]
\Sp{ganz begrenzt sind.}“

\NFolio{S1}{94}Oder bezeichnet man die Unionen und Ternen der Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) und \(\mathfrak{m}\) durch \(\mathfrak{U}_2\) und \(\mathfrak{T}_2\), so ist
\[\mathfrak{U} = \mathfrak{U}_2 \text{ und } \mathfrak{T} = \mathfrak{T}_2+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1.2}\mathfrak{U}_2-2\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1.2.3},\]
wodurch man, anstatt der Formeln (54) und (55), die beiden folgenden erhält:
\[2\mathfrak{U}_2+2\mathfrak{T}_2+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_2-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1.2.3}, \tag{56}\]
\[-1+2\mathfrak{U}_2+2\mathfrak{T}_2+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_2-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1.2.3}. \tag{57}\]

\selectlanguage{german}\frenchspacing
\UnitStart{I4}{No. 4}{4. Ein stereometrischer Satz von Euler (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~364--367}
\PaperTitle{\NFolio{S1}{97}Leichter Beweis eines stereometrischen Satzes von Euler, nebst einem Zusatze zu Satz X. auf Seite 12.}
Bekanntlich hat \Name{Euler} zuerst den für die Theorie der Polyëder wichtigen und fruchtbaren Satz aufgestellt und bewiesen:

„\Sp{Dass bei jedem von ebenen Flächen begrenzten Körper die Anzahl der Ecken \(E\) und die Anzahl der Seitenflächen \(F\) zusammen immer um 2 grösser sind als die Anzahl der Kanten \(K\), also dass}
\[E+F = K+2\]
\Sp{ist.}“

Später hat \Name{Legendre}, mit Hülfe des Satzes vom Inhalte sphärischer Vielecke, einen einfacheren Beweis des \Name{Euler}schen Satzes gegeben, welchen auch z. B. \Name{M. Hirsch} in seine Sammlung geometrischer Aufgaben aufgenommen hat. Dieser Beweis, obschon sehr sinnreich, befriedigte den Verfasser dieses Aufsatzes bei dem geometrischen Werke, an welchem er arbeitet, deshalb nicht, weil er ihn, seinen Zwecken gemäss, nicht unter die ersten Betrachtungen über die von ebenen Flächen begrenzten Körper aufnehmen konnte. Er vermuthete, dass ein so einfaches Gesetz sich auch durch eine einfachere Betrachtung müsse beweisen lassen, und seine Vermuthung bestätigte sich, da er nicht allein selbst einen befriedigenden Beweis fand, sondern auch später erfuhr\Fn{\Name{Crelle's} Journal, Bd. I. Seite 228.}, dass schon \Name{Cauchy} (\emph{XVI. Cahier} des Journals der \emph{École Polytechnique}) zwei höchst einfache und elementare Beweise desselben Satzes gegeben habe, desgleichen dass Professor \Name{Rothe}, in dem \Name{Kastner}schen Archiv der gesammten Naturlehre, Band IV, ebenfalls einen Beweis des nämlichen Satzes mitgetheilt habe, den er für neu hält, der es aber eigentlich nicht ist, sondern, der Hauptsache nach, auf denselben Gründen beruht wie der \Name{Cauchy}sche, nur dass ihm die Kürze \NFolio{S1}{98}und Einfachheit desselben mangelt. Endlich fand der Verfasser, dass \Name{Gergonne} in einem Auszuge aus einer Abhandlung von \Name{Lhuilier} einen eigenthümlichen Beweis des Satzes gegeben hat, der mit dem hier folgenden, vom Verfasser herrührenden, im Wesentlichen übereinkommt. Dieser Beweis wird hier mitgetheilt, weil er seiner Einfachheit wegen allgemein bekannt zu sein verdient.

Es sei im Raume irgend ein von ebenen Flächen begrenzter Körper gegeben. Aus irgend einem Puncte, der ausserhalb desselben, und mit keiner seiner Seitenflächen in einerlei Ebene liegt, projicire man die Oberfläche des Körpers auf irgend eine beliebige Ebene, so entsteht in dieser Ebene ein Netz, wie z. B. \Go{or-fig-I4.1}{Fig. 1}, welches eben so viele Vielecke derselben Gattung, eben so viele gerade Linien und eben so viele Puncte (\(A\), \(B\), \(C\), \(\ldots\) \(a\), \(b\), \(c\), \(\ldots\) \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\)) hat, als der Körper respective Seitenflächen, Kanten und Ecken.

\Figs{\OneFig{I4.1}{1}}
Bezeichnet man nun, wie oben, durch \(F\), \(K\) und \(E\) respective die Seitenflächen, Kanten und Ecken des Körpers, so lässt sich die Summe der Winkel \(\Sigma\) aller Vielecke des Netzes zusammen auf folgende zwei Arten ausdrücken:

\Sp{Erstlich.} Wenn man erwägt, dass jede Linie der Figur Seite zweier Vielecke ist, und dass die Summe der Winkel jedes Vielecks so oft mal \(2\mathrm{R}\) (2 Rechte) beträgt als es Seiten hat, weniger \(4\mathrm{R}\), mithin die Winkelsumme aller Vielecke zusammen so oft mal \(4\mathrm{R}\) ausmacht als in der Figur Linien vorhanden sind, weniger so oft mal \(4\mathrm{R}\) als Vielecke da sind, so folgt, dass
\[\Sigma = K.4\mathrm{R}-F.4\mathrm{R}. \tag{1}\]

\Sp{Zweitens.} Wenn man erwägt, dass die Winkel an den Grenzpuncten \(A\), \(B\), \(C\), \(D\), \(\ldots\), welche zusammen zwei mal die Winkel des Grenzvielecks \(ABCD\ldots\) ausmachen, so oft mal \(4\mathrm{R}\) betragen als Grenzpuncte sind, weniger \(8\mathrm{R}\), und dass ferner um jeden im Innern der Figur liegenden Punct \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) die Winkelsumme gerade \(4\mathrm{R}\) beträgt, also alle zu summirenden Winkel zusammen so oft mal \(4\mathrm{R}\) betragen als Puncte \(A\), \(B\), \(C\), \(\ldots\) \(a\), \(b\), \(c\), \(\ldots\) \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) vorhanden sind, weniger \(8\mathrm{R}\), so ist
\[\Sigma = E.4\mathrm{R}-8\mathrm{R}. \tag{2}\]

Aus (1) und (2) folgt, dass
\[K.4\mathrm{R}-F.4\mathrm{R} = E.4\mathrm{R}-8\mathrm{R},\]
oder
\[K-F = E-2,\]
oder
\[K+2 = E+F,\]
welches der \Name{Euler}sche Satz ist.

\NFolio{S1}{99}Da jedes einzelne Vieleck des Netzes von einer Seitenfläche des Körpers, die ein Vieleck derselben Gattung ist, herrührt, so ist die Winkelsumme aller Vielecke des Netzes gleich der Winkelsumme aller Seitenflächen des Körpers, und daher folgt auch aus (2):

„\Sp{Dass die Winkelsumme aller Seitenflächen eines Körpers zusammengenommen so oft mal \(4\mathrm{R}\) beträgt als der Körper Ecken hat, weniger \(8\mathrm{R}\).}“

Dieser Satz ist, wie man sieht, auf merkwürdige Weise mit dem über die Winkelsumme des Vielecks in der Ebene analog.

Eine grosse Menge merkwürdiger Folgerungen aus dem obigen Satze nebst anderen polyëdrischen Sätzen findet man in zwei Abhandlungen von \Name{Euler}, in den \emph{Novi Commentarii acad. scient. Petrop. Tom. IV. p.} 109 und 140; in den Elementen der Geometrie von \Name{Legendre} (S. 380 und 409 der \Name{Crelle}schen Uebersetzung); im zweiten Theil der Sammlung geometrischer Aufgaben von \Name{M. Hirsch} (S. 89--100); in den \emph{Annales de Mathématiques} von \Name{Gergonne}, \emph{Tom. III. p.} 169, \emph{Tom. IX. p.} 321, und \emph{Tom. XV. p.} 157.~---

\ShortRule
Ich schliesse diesen Aufsatz mit der nachträglichen Bemerkung, dass sich aus dem Satze X. auf Seite 12 leicht der folgende herleiten lasse:

„Wenn in einer Ebene eine Ellipse der Grösse und Lage nach gegeben ist, und die Glastafel in beliebiger veränderlicher Lage auf der Ebene senkrecht steht, so ist der Ort des Auges, von dem aus die Ellipse als Kreis auf der Glastafel erscheint, eine Fläche vierten Grades. Sind \(a\), \(b\) die Halbaxen der Ellipse, und wählt man die gegebene Ebene nebst den beiden, auf ihr senkrecht stehenden und durch die Axen der Ellipse gehenden Ebenen zu Coordinaten-Ebenen, so ist die Gleichung dieser interessanten Fläche
\[a^2b^2z^2(a^2y^2+b^2x^2)-(a^4y^2+b^4x^2)(a^2y^2+b^2x^2) = -a^2b^2(a^4y^2+b^4x^2).\text{“} \tag{A}\]

Wird \(a\) gleich \(b\) gesetzt, d. h., ist anstatt der Ellipse ein Kreis, dessen Radius gleich \(a\), gegeben, so reducirt sich die Fläche auf den zweiten Grad, nämlich auf
\[z^2-y^2-x^2 = -a^2, \tag{B}\]
d. h. \Sp{auf diejenige Fläche zweiten Grades, die von einer gleichseitigen Hyperbel, welche sich um ihre zweite Axe herumbewegt, beschrieben wird.}

Es folgt daher umgekehrt der nachstehende Satz:

„Wird eine gleichseitige Hyperbel um ihre zweite Axe herumbewegt, so beschreibt sie eine einfache hyperbolische Fläche zweiten Grades, und die Scheitel der ersten Axe beschreiben einen in dieser Fläche liegenden \NFolio{S1}{100}Kreis. Jeder beliebige Kegel nun, dessen Scheitel in der Fläche liegt, und welcher durch den Kreis geht, ist so beschaffen, dass die Ebenen der diesem Kreise antiparallelen Kreisschnitte mit der genannten Drehaxe parallel sind, und dass also die Ebenen irgend zweier antiparallelen Kreisschnitte dieses Kegels zu einander senkrecht sind.“

Wenn oben statt der Ellipse eine Hyperbel, deren Halbaxen ebenfalls \(a\), \(b\) sein sollen, gegeben ist, so erhält man anstatt der Fläche (A) die folgende:
\[a^2b^2z^2(b^2x^2-a^2y^2)+(b^4x^2+a^4y^2)(b^2x^2-a^2y^2) = a^2b^2(b^4x^2+a^4y^2). \tag{C}\]

Jede der beiden Flächen (A) und (C) hat die Eigenschaft, dass sie durch Bewegung einer veränderlichen Curve zweiten Grades erzeugt wird, nämlich jede Ebene, welche durch die \(z\) Axe geht, schneidet die Fläche in einer solchen Curve.

\selectlanguage{german}\frenchspacing
\UnitStart{I5}{No. 5}{5. Sphärische Figuren (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~45--63}
\PaperTitle{\NFolio{S1}{103}Verwandlung und Theilung sphärischer Figuren durch Construction.}
\Head{\SecKey{I5-s1}1.}
In den Elementen der Geometrie (Anmerk. X.) beweist \Name{Legendre} den merkwürdigen Satz:

„dass die Scheitel aller sphärischen Dreiecke über derselben Grundlinie und von gleichem Flächeninhalte in einem bestimmten kleinen Kreise liegen“,

\noindent ein Satz, welchen \Name{Lexell} zuerst gefunden hat (\emph{Nova acta Petropolitana}, V. Band, I. Theil).

Die künstlichen Ausdrücke, welche für den Radius des genannten Kreises und zur Bestimmung der Lage seines Mittelpunctes gefunden werden, sind nicht geeignet, die eigentliche Lage des Kreises leicht erkennen zu lassen, noch weniger, denselben danach leicht construiren zu können. Da aber auf diesen Satz mancherlei Untersuchungen gegründet werden können, wie z. B. die Verwandlung und Theilung der sphärischen Figuren, so war eine genauere Bestimmung desselben, so wie ein einfacherer Beweis, sehr wünschenswerth. In der That findet sich, dass der genannte Ortskreis, ohne dass man nöthig habe, irgend welche Rechnung zu Hülfe zu nehmen, unmittelbar construirt werden kann, und dass auch der Satz selbst durch eine ganz elementare Betrachtung sich beweisen lässt.

In dem Folgenden soll daher der \Name{Lexell}sche Satz dahin vervollständigt werden:

„dass der Ort der Scheitel aller sphärischen Dreiecke über derselben Grundlinie und von gleichem Flächeninhalt ein bestimmter kleiner Kreis ist, \Sp{welcher durch die beiden Gegenpuncte der Endpuncte der Grundlinie geht.}“

Hiernach ist alsdann der Ortskreis leicht zu construiren, und dadurch wird man in den Stand gesetzt, durch Hülfe dieses Satzes eine Reihe von Aufgaben über Verwandlung und Theilung der sphärischen Figuren zu \NFolio{S1}{104}lösen, welche denen bei geradlinigen Figuren in der Ebene analog sind, d. h., man kann alsdann durch blosse Construction jedes beliebige sphärische Polygon successive in ein Dreieck oder Zweieck, oder auch in ein sphärisches Quadrat verwandeln, desgleichen jedes gegebene sphärische Dreieck (oder Polygon) von einem gegebenen Puncte aus in zwei gleiche Theile, oder nach sonstigen Bedingungen, theilen.

\Head{\SecKey{I5-s2}2.}
Jeder Kreis auf der Kugelfläche, dessen Ebene durch den Mittelpunct der Kugel geht, heisse ein \Sp{Hauptkreis}, jeder andere dagegen \Sp{Sphärenkreis} oder auch schlechthin \Sp{Kreis}. Der Bogen eines Hauptkreises aus dem Pol eines Sphärenkreises bis an irgend einen Punct der Peripherie des letzteren heisse sphärischer Radius desselben. Ein durch 2, 3, 4, \(\ldots\) Hauptkreis-Bogen begrenzter Theil der Kugelfläche heisse sphärisches Zweieck, Dreieck, Viereck, \(\ldots\), wie gewöhnlich. Ein Hauptkreis, der einen anderen Kreis berührt, heisse sphärische Tangente an letzteren.

Die Sätze: „dass die sphärischen Tangenten eines Sphärenkreises auf dem zugehörigen sphärischen Radius senkrecht stehen;“ --- „dass der Durchschnittspunct zweier sphärischen Tangenten, die denselben Kreis berühren, gleich weit von beiden Berührungspuncten entfernt ist;“ --- „und dass im gleichschenkligen sphärischen Dreieck die Winkel an der Grundlinie einander gleich sind, und umgekehrt;“ sind leicht zu beweisen und aus der Elementargeometrie bekannt.

\Head{\SecKey{I5-s3}3.}
In einen beliebigen Sphärenkreis, dessen Pol \(M\) ist (\Go{or-fig-I5.1}{Fig. 1}), sei ein sphärisches Viereck \(ABCD\) eingeschrieben. Nach den Ecken des Vierecks ziehe man die sphärischen Radien \(MA\), \(MB\), \(MC\), \(MD\), welche, da sie einander gleich sind, mit den Seiten des Vierecks vier gleichschenklige Dreiecke \(AMB\), \(BMC\) \(\ldots\) bilden, in denen die Winkel an den Grundlinien einander gleich sind (\Go{or-I5-s2}{No. 2}), so dass
\[\alpha = \beta; \quad \gamma_1 = \beta_1; \quad \gamma = \delta; \quad \alpha_1 = \delta_1;\]
und folglich
\[\alpha+\alpha_1+\gamma+\gamma_1 = \beta+\beta_1+\delta+\delta_1;\]
oder
\[A+C = B+D;\]
das heisst: „\Sp{bei jedem sphärischen Viereck im Kreise sind die Summen der zwei Paare gegenüber liegender Winkel einander gleich}“\Fn{Dieser Satz ist nur ein specieller Fall von dem allgemeineren Satze: „\Sp{Bei jedem sphärischen \(2n\)Eck im Kreise ist, wenn man die Winkel der Ordnung nach numerirt, die Summe der Winkel mit geraden Nummern gleich} \Sp{der Summe der übrigen,}“ welcher sich auf gleiche Weise beweisen lässt. Es steht ihm ein anderer Satz: „\Sp{Bei jedem sphärischen \(2n\)Eck um den Kreis ist die Summe der Seiten mit geraden Nummern gleich der Summe der übrigen,}“ gegenüber, welcher eben so leicht zu beweisen ist.}.

\Figs{\OneFig{I5.1}{1}}
\NFolio{S1}{105}\Head{\SecKey{I5-s4}4.}
Zieht man in dem sphärischen Viereck \(ABCD\) (\Go{or-fig-I5.2}{Fig. 2}) im Kreise die sphärische Diagonale \(AC\), so hat man zufolge des vorliegenden Satzes
\[a+c-B = D-\alpha-\gamma.\]
Ebenso hat man
\[a_1+c_1-B_1 = D-\alpha-\gamma,\]
und mithin
\[a+c-B = a_1+c_1-B_1;\]
das heisst: „\Sp{Bei allen sphärischen Dreiecken \(ABC\), \(AB_1C\), \(\ldots\), welche über der nämlichen sphärischen Sehne \(AC\) und auf der nämlichen Seite in einen Sphärenkreis beschrieben werden, ist der Unterschied zwischen dem Winkel (\(B\), \(B_1\), \(\ldots\)) an der Spitze und der Summe der Winkel (\(a+c\), \(a_1+c_1\), \(\ldots\)) an der Grundlinie constant.}“ Und umgekehrt:

\Figs{\OneFig{I5.2}{2}}
„\Sp{Der Ort der Scheitel (\(B\), \(B_1\), \(\ldots\)) aller sphärischen Dreiecke \(ABC\), \(AB_1C\), \(\ldots\) über der nämlichen Grundlinie \(AC\), bei welchen der Unterschied zwischen dem Winkel an der Spitze und der Summe der Winkel an der Grundlinie gleich ist einer gegebenen Grösse, ist ein bestimmter Sphärenkreis, welcher durch die Endpuncte \(A\), \(C\) der Grundlinie geht.}“

Nimmt man an, die Grundlinie \(AC\) gehe durch den Pol \(M\) des Kreises, so folgt, vermöge der gleichschenkligen Dreiecke \(AMB\) und \(BMC\), dass
\[B = a+c,\]
d. h.

„Bei jedem in einen Sphärenkreis beschriebenen sphärischen Dreiecke, das den sphärischen Durchmesser des Kreises zur Grundlinie hat, ist der Winkel an der Spitze gleich der Summe der Winkel an der Grundlinie;“ und umgekehrt: „der Ort der Scheitel aller sphärischen Dreiecke über der nämlichen Grundlinie, bei welchen der Winkel an der Spitze gleich ist der Summe der Winkel an der Grundlinie, ist die Peripherie des Sphärenkreises, welcher die Grundlinie zum sphärischen Durchmesser hat.“

\Head{\SecKey{I5-s5}5.}
Es sei \(ABC\) (\Go{or-fig-I5.3}{Fig. 3}) ein beliebiges sphärisches Dreieck. \(A_1\), \(B_1\) sollen die Gegenpuncte von \(A\), \(B\), also die Bogen \(ACA_1\), \(BCB_1\) halbe Hauptkreise sein, so finden zwischen den Winkeln der beiden sphärischen Dreiecke \NFolio{S1}{106}\(ACB\) und \(A_1CB_1\) folgende Beziehungen Statt:
\[c = c_1; \quad \alpha = a_1; \quad \beta = b_1,\]
und da
\[a+\alpha = b+\beta = 2\mathrm{R} \text{ (2 Rechte),}\]
so ist auch
\[a+a_1 = b+b_1 = 2\mathrm{R},\]
und folglich
\[a+b+c = c_1-(a_1+b_1)+4\mathrm{R},\]
d. h. „bleibt die Summe \(a+b+c\) constant, so bleibt auch der Unterschied \(c_1-(a_1+b_1)\) constant.“

\Figs{\OneFig{I5.3}{3}}
Nun folgt aus dem bekannten Satze, wonach der Flächeninhalt eines sphärischen Dreiecks aus der Summe seiner drei Winkel gefunden wird, dass für alle sphärischen Dreiecke \(ABC\) über derselben Grundlinie \(AB\) und von gleichem Flächeninhalt die Summe der drei Winkel (\(a+b+c\)) constant bleibt. Daher bleibt auch in den zugehörigen Dreiecken \(A_1CB_1\) der Unterschied \(c_1-(a_1+b_1)\), d. h. der Unterschied zwischen dem Winkel (\(c_1\)) an der Spitze und der Summe (\(a_1+b_1\)) der Winkel an der Grundlinie, constant, folglich ist der Ort des Scheitels \(C\) die Peripherie eines Sphärenkreises, der durch die Puncte \(A_1\), \(B_1\) geht (\Go{or-I5-s4}{No. 4}). Daraus folgt der nachstehende merkwürdige und fruchtbare Satz:

„\Sp{Der Ort der Scheitel aller sphärischen Dreiecke \(ABC\) über derselben Grundlinie \(AB\) und von gleichem Flächeninhalt ist die Peripherie eines bestimmten Sphärenkreises, der durch die Gegenpuncte \(A_1\), \(B_1\) der Endpuncte \(A\), \(B\) der gemeinschaftlichen Grundlinie geht.}“

\Head{\SecKey{I5-s6}6.}
Bleibt also die Grundlinie \(AB\) des sphärischen Dreiecks \(ABC\) unverändert, bewegt sich aber sein Scheitel \(C\) in der Peripherie des Kreises \(A_1CB_1\), so bleibt sein Flächeninhalt constant. Nähert sich der Scheitel \(C\) einem der beiden Puncte \(A_1\), \(B_1\), z. B. dem Puncte \(B_1\), bis er endlich mit ihm zusammenfällt, so fällt der Bogen \(AC\) mit \(AB_1\) zusammen, und da \(CB_1\) gleich Null wird, so geht \(BC\) in den halben Hauptkreis \(BDB_1\) über, welcher den Kreis \(A_1CB_1\) in \(B_1\) berührt. \Sp{Daher folgt, dass der Flächeninhalt des Dreiecks \(ABC\) gleich ist dem Flächeninhalt des Zweiecks \(BAB_1DB\) oder \(ABA_1EA\), dessen eine Seite \(BDB_1\) oder \(AEA_1\) den Ortskreis \(A_1CB_1\) in \(B_1\) oder \(A_1\) berührt.}

Es kann noch bemerkt werden, dass, wenn die Grundlinie \(AB\) und der Flächeninhalt des sphärischen Dreiecks \(ABC\) gegeben sind, dann eigentlich zwei Ortskreise für den Scheitel \(C\) Statt finden, indem man sich das Dreieck auf zwei verschiedenen Seiten der Grundlinie denken \NFolio{S1}{107}kann; beide Ortskreise sind aber nothwendiger Weise einander gleich, schneiden einander in den Puncten \(A_1\), \(B_1\), ihre Ebene\Sic{13} bilden mit der Ebene des Hauptkreises \(ABA_1B_1\) gleiche Winkel, und die Gerade, welche ihre Pole verbindet, steht auf der letzteren Ebene senkrecht. In dem besonderen Falle, wo die Summe der Winkel des Dreiecks gleich vier Rechten ist, d. h. wo
\[a+b+c = 4\mathrm{R},\]
ist \(c_1\) gleich \(a_1+b_1\) (\Go{or-I5-s5}{No. 5}), und daher ist \(A_1B_1\) ein sphärischer Durchmesser für jeden der beiden genannten Ortskreise (\Go{or-I5-s4}{No. 4}); folglich fallen beide Ortskreise in einen einzigen zusammen, dessen Ebene zu der Ebene des Hauptkreises \(ABA_1B_1\) senkrecht ist.

\Head{\SecKey{I5-s7}7.}
Es sei \(P\) (\Go{or-fig-I5.4}{Fig. 4}) der Pol des Hauptkreises \(ABA_1B_1\), und \(EPF\) derjenige Hauptkreis, welcher die Puncte \(B\), \(B_1\) zu Polen hat. Man ziehe aus \(B_1\) durch den Pol \(M\) des Ortskreises \(A_1CB_1\) den Quadranten \(B_1MG\), und beschreibe mit ihm aus dem Pole \(G\) den Hauptkreis \(B_1DB\), so hat, da dieser Hauptkreis den Kreis \(A_1CB_1\) in \(B_1\) berührt, weil \(GMB_1\) zu \(DB_1\) senkrecht ist (\Go{or-I5-s2}{No. 2}), das Zweieck \(BDB_1AB\) mit dem Dreieck \(ABC\) gleichen Flächeninhalt. Nun ist der Bogen \(DE\) das directe Maass für den Flächeninhalt des Zweiecks \(BAB_1DB\), und da die Quadranten \(PE\) und \(GD\) einander gleich sind, also auch \(DE\) gleich \(PG\) ist, so ist auch der Bogen \(PG\) ein directes Maass für den Flächeninhalt des Zweiecks \(BAB_1DB\) oder des Dreiecks \(ABC\); d. h. in demselben Verhältniss, in welchem sich der Flächeninhalt des Dreiecks ändert, ändert sich auch der ihm zugehörige Bogen, und umgekehrt, so dass also einem Dreieck von doppeltem Flächeninhalt ein zweimal so grosser Bogen entspricht. Stehen also z. B. über derselben Grundlinie \(AB\) zwei Dreiecke \(ABC\) und \(ABC_1\), deren Flächeninhalte sich verhalten wie \(n:m\), und entsprechen ihnen respective die Puncte \(G\), \(G_1\), so ist auch
\[PG:PG_1 = n:m,\]
und umgekehrt.

\Figs{\OneFig{I5.4}{4}}
Kann man also den Bogen \(PG\) in \(G_1\) so theilen, dass \(PG:PG_1\) irgend einem gegebenen Verhältnisse \(n:m\) gleich ist, so kann man auch ein Dreieck \(ABC_1\) finden, welches mit dem gegebenen Dreieck \(ABC\) einerlei Grundlinie und in Hinsicht des Flächeninhalts das nämliche gegebene Verhältniss hat.

\Head{\SecKey{I5-s8}8.}
Aus dem Bisherigen ergeben sich unter anderen zunächst die Lösungen folgender Aufgaben:

\NFolio{S1}{108}I. \Sp{Aufgabe.} „Ueber der Grundlinie \(AB\) eines gegebenen sphärischen Dreiecks \(ABC\) ein gleichschenkliges Dreieck zu errichten, welches mit jenem gleichen Flächeninhalt hat.“

Man lege durch den Scheitel \(C\) des gegebenen Dreiecks und durch die Gegenpuncte \(A_1\), \(B_1\) der Endpuncte seiner Grundlinie den Ortskreis \(A_1CB_1\) und errichte aus der Mitte der Grundlinie zu dieser einen sphärischen Perpendikel, so ist der Durchschnittspunct dieses Perpendikels und jenes Ortskreises, zufolge des Obigen, der Scheitel des zu construirenden gleichschenkligen Dreiecks.

II. \Sp{Aufgabe.} „Ueber der Grundlinie \(AB\) eines gegebenen sphärischen Dreiecks \(ABC\) ein anderes Dreieck zu errichten, welches mit ihm gleichen Flächeninhalt und entweder (Fall 1) an der Grundlinie einen rechten oder irgend einen gegebenen Winkel \(\alpha\), oder (Fall 2) eine gegebene Seite hat.“

Auflösung und Beweis sind leicht zu finden. Für den Fall (2) ist die Auflösung nicht immer möglich.

III. \Sp{Aufgabe.} „Ein sphärisches Dreieck zu finden, welches mit einem gegebenen sphärischen Dreieck \(ABC\) dieselbe Grundlinie \(AB\) und gleichen Flächeninhalt hat, und dessen Spitze in einem gegebenen Hauptkreise \(K\) liegt.“

Man construire den Ortskreis \(A_1CB_1\), so schneidet dieser den gegebenen Hauptkreis \(K\) in denjenigen zwei Puncten, in welchen allein die Spitze des zu construirenden Dreiecks liegen kann; schneidet er ihn nicht, so ist die Auflösung der Aufgabe unmöglich.

IV. \Sp{Aufgabe.} „Ein gegebenes sphärisches Dreieck \(ABC\) in ein Zweieck zu verwandeln, d. h., ein Zweieck zu finden, welches mit dem Dreieck gleichen Flächeninhalt hat.“

Man suche den Pol \(M\) des Ortskreises \(A_1CB_1\) (\Go{or-fig-I5.4}{Fig. 4}), ziehe den sphärischen Radius \(MB_1\) und errichte \(B_1DB\) senkrecht zu \(MB_1\), so ist \(BDB_1AB\) das verlangte Zweieck (\Go{or-I5-s7}{No. 7}).

V. \Sp{Aufgabe.} „Ein sphärisches Dreieck zu construiren, dessen Grundlinie gegeben ist, und welches mit einem gegebenen sphärischen Dreieck \(ABC\) einen Winkel gemein und mit ihm gleichen Flächeninhalt hat.“

Es sei \(AD\) (\Go{or-fig-I5.5}{Fig. 5}) die gegebene Grundlinie des zu construirenden Dreiecks, und \(A\) sei der beiden Dreiecken angehörige Winkel. Man ziehe den Hauptkreis \(CD\), und construire nach (III) das Dreieck \(CDE\), welches mit dem gegebenen Dreieck \(CDB\) gleichen Flächeninhalt und die Grundlinie \(CD\) gemein hat, und dessen Scheitel \(E\) in dem gegebenen Hauptkreise \(AC\) liegt, so ist \(ADE\) das gesuchte Dreieck. Denn ist
\[\triangle CDB = \triangle CDE,\]
so ist auch
\[\triangle CFE = \triangle DFB,\] \NFolio{S1}{109}und folglich auch
\[\triangle ABC = \triangle ADE.\]

\Figs{\OneFig{I5.5}{5}}
VI. \Sp{Aufgabe.} „Ein sphärisches Dreieck zu construiren, welches mit einem gegebenen sphärischen Dreieck \(ABC\) gleichen Flächeninhalt hat, und von dessen Seiten zwei der Grösse nach gegeben sind.“

Diese Aufgabe lässt sich sowohl durch wiederholte Anwendung von (II, 2) lösen, als auch mittelst (V) auf (II, 2) zurückführen. Uebersteigt der genannte Flächeninhalt eine bestimmte Grenze, so ist die Lösung der Aufgabe unmöglich.

VII. \Sp{Aufgabe.} „Ein sphärisches Dreieck zu construiren, welches mit einem gegebenen sphärischen Dreieck \(ABC\) gleichen Flächeninhalt hat, und von welchem eine Seite und ein Winkel der Grösse nach gegeben sind.“

Diese Aufgabe lässt sich, wie die vorige, durch Hülfe von (II, 1) und (V) lösen.

VIII. \Sp{Aufgabe.} „Ein gegebenes sphärisches Viereck in ein sphärisches Dreieck zu verwandeln, d. h. ein Dreieck zu construiren, welches mit dem Viereck eine Seite und einen Winkel gemein, und mit ihm gleichen Flächeninhalt hat.“

Es sei \(ABCD\) (\Go{or-fig-I5.6}{Fig. 6}) das gegebene Viereck. Man ziehe eine sphärische Diagonale \(DB\) und verlängere an dem einen Endpuncte derselben eine Seite des Vierecks, z. B. in \(B\) die Seite \(AB\) nach \(E\) hin, und construire sodann nach (III) das Dreieck \(DBE\), welches mit dem Dreieck \(DBC\) über derselben Grundlinie \(DB\) steht und gleichen Flächeninhalt hat, und dessen Scheitel \(E\) in der Verlängerung der Seite \(AB\) liegt; so ist \(AED\) das gesuchte Dreieck, welches mit dem Viereck \(ABCD\) gleichen Flächeninhalt, und den Winkel \(A\) und die Seite \(AD\) gemein hat.

\Figs{\OneFig{I5.6}{6}}
IX. \Sp{Aufgabe.} „Irgend ein gegebenes sphärisches Vieleck in ein anderes zu verwandeln, welches eine Seite weniger hat.“

Diese Aufgabe wird auf ganz ähnliche Weise gelöst wie die vorige.

Hieraus folgt:

„\Sp{Dass man durch blosse Construction jedes gegebene sphärische Vieleck in ein sphärisches Vieleck irgend einer Gattung mit einer kleineren Anzahl Seiten, folglich jedes gegebene sphärische Vieleck in ein Dreieck oder Zweieck verwandeln kann.}“

\Head{\SecKey{I5-s9}9.}
Ferner ergeben sich aus den obigen Betrachtungen die Lösungen folgender Aufgaben.

I. \Sp{Aufgabe.} „Ein gegebenes sphärisches Dreieck durch einen Hauptkreis aus einem seiner Winkel in zwei gleiche Theile zu theilen.“

Es sei \(ABC\) (\Go{or-fig-I5.7}{Fig. 7}) das gegebene Dreieck. Man construire den Ortskreis \(A_1CB_1\), dessen Pol \(M\) ist. Aus dem Pol \(B\) ziehe man den Hauptkreis \(EPGF\). Ferner ziehe man den Hauptkreis \(DPMD_1\) so, dass er \NFolio{S1}{110}zu der Grundlinie \(AB\) senkrecht ist und sie in \(D\) halbirt; alsdann ist \(P\) der Pol des Hauptkreises \(ABA_1B_1\). Endlich ziehe man den Quadranten \(B_1MG\), halbire \(PG\) in \(G_1\), ziehe den Quadranten \(G_1M_1B_1\), welcher den Hauptkreis \(DPMD_1\) in \(M_1\) schneidet, und ziehe aus dem Pole \(M_1\) mit dem sphärischen Radius \(M_1B_1\) den Sphärenkreis \(B_1baA_1\), so ist, zufolge (\Go{or-I5-s7}{No. 7}), sowohl das sphärische Dreieck \(ABa\), als auch \(ABb\), halb so gross als das gegebene Dreieck \(ABC\), und folglich leistet jeder der beiden Hauptkreise \(Aa\) und \(Bb\) der vorgelegten Aufgabe Genüge.

\Figs{\OneFig{I5.7}{7}}
Es sei \(Cc\) der dritte Hauptkreis, welcher das gegebene Dreieck \(ABC\), der Aufgabe gemäss, halbirt, und \(C_1\) sei der Gegenpunct des Scheitels \(C\), so liegen also, vermöge der vorstehenden Auflösung, sowohl die vier Puncte \(A_1\), \(B_1\), \(b\), \(a\), als auch \(B_1\), \(C_1\), \(c\), \(b\), so wie auch \(C_1\), \(A_1\), \(a\), \(c\) in einem Kreise. Da die Ebenen dieser drei Kreise einander im Allgemeinen in einem Puncte \(O\) schneiden, so treffen auch die drei Geraden \(A_1a\), \(B_1b\), \(C_1c\), in welchen die nämlichen Ebenen einander schneiden, in demselben Puncte \(O\) zusammen, und folglich schneiden die Ebenen der drei Hauptkreise \(AaA_1\), \(BbB_1\), \(CcC_1\) einander in einem und demselben Durchmesser \(SQO\) der Kugel, welcher durch den Punct \(O\) geht, so dass folglich die drei Hauptkreise \(Aa\), \(Bb\), \(Cc\) einander in einem und demselben Puncte \(Q\) schneiden. Daraus folgt der nachstehende merkwürdige Satz:

„\Sp{Die drei Hauptkreise (\(Aa\), \(Bb\), \(Cc\)), von denen jeder durch einen Winkel eines gegebenen sphärischen Dreiecks (\(ABC\)) geht und die Fläche desselben halbirt, treffen einander in einem und demselben bestimmten Puncte \(Q\).}“

Durch irgend zwei der drei Hauptkreise ist demnach der dritte unmittelbar gegeben.

Der vorstehende Satz findet bekanntlich auf analoge Weise beim geradlinigen Dreieck statt, bei welchem der Punct (\(Q\)), in welchem die drei Halbirungslinien einander schneiden, zugleich die Eigenschaft hat, dass er der Schwerpunct der Fläche des Dreiecks ist.

II. \Sp{Aufgabe.} „Ein gegebenes sphärisches Dreieck von einem beliebigen Puncte aus, der in einer seiner Seiten liegt, durch einen Hauptkreis in zwei gleiche Theile zu theilen.“

Es sei \(ABC\) (\Go{or-fig-I5.8}{Fig. 8}) das gegebene Dreieck und \(D\) der gegebene Punct. Man theile das Dreieck aus einem Winkel, z. B. aus \(A\), durch den Hauptkreis \(Aa\) in zwei gleiche Theile (I) und verwandle nach (\Go{or-I5-s8}{No. 8}, III) das sphärische Dreieck \(ADa\) in \(DaE\), so theilt der Hauptkreis \(DE\) das gegebene Dreieck in zwei gleiche Theile.

\Figs{\OneFig{I5.8}{8}}
III. \Sp{Aufgabe.} „Ein gegebenes sphärisches Viereck durch einen Hauptkreis aus einem seiner Winkel in zwei gleiche Theile zu theilen.“

Es sei \(ABCD\) (\Go{or-fig-I5.9}{Fig. 9}) das gegebene Viereck. Dasselbe soll z. B. aus dem Winkel \(A\) durch einen Hauptkreis in zwei gleiche Theile getheilt \NFolio{S1}{111}werden. Man verlängere die Seite \(BC\) nach \(E\) hin, mache, nach (\Go{or-I5-s8}{No. 8}, III), das Dreieck \(ACE\) gleichflächig mit \(ACD\) und theile das Dreieck \(AEB\) durch den Hauptkreis \(AF\) in zwei gleiche Theile (I), so ist auch \(\triangle AFB\) gleich Viereck \(AFCD\), folglich leistet der Hauptkreis \(AF\) der Aufgabe Genüge. Hätte man statt der Seite \(BC\) die Seite \(DC\) nach \(E_1\) hin verlängert, \(\triangle ACE_1\) gleich \(\triangle ACB\) gemacht und durch den Hauptkreis \(AF_1\) das Dreieck \(ADE_1\) halbirt, so müsste man alsdann noch das Dreieck \(ACF_1\) in \(ACF\) verwandeln, um den Hauptkreis \(AF\) zu finden, welcher die Forderung der vorgelegten Aufgabe erfüllt.

\Figs{\OneFig{I5.9}{9}}
Hat man erst einen Hauptkreis \(AF\) gefunden, so lassen sich daraus, mit Hülfe von (\Go{or-I5-s8}{No. 8}, III), die drei übrigen Hauptkreise, welche aus den drei übrigen Winkeln \(B\), \(C\), \(D\) das Viereck halbiren, leicht finden.

IV. \Sp{Aufgabe.} „Ein gegebenes sphärisches Viereck durch einen Hauptkreis, welcher durch einen in einer Seite desselben gegebenen Punct geht, in zwei gleiche Theile zu theilen.“

Es sei \(ABCD\) (\Go{or-fig-I5.10}{Fig. 10}) das gegebene Viereck und \(E\) der gegebene Punct. Man theile z. B. aus dem Winkel \(A\) durch den Hauptkreis \(AF\) das Viereck in zwei gleiche Theile (III) und verwandle hierauf das Dreieck \(EFA\) in \(EFG\), so theilt der Hauptkreis \(EG\) das gegebene Viereck in zwei gleiche Theile.

\Figs{\OneFig{I5.10}{10}}
V. \Sp{Aufgabe.} „Ein gegebenes sphärisches Vieleck durch einen Hauptkreis aus einem seiner Winkel in zwei gleiche Theile zu theilen.“

Es sei z. B. das Fünfeck \(ABCDE\) (\Go{or-fig-I5.11}{Fig. 11}) gegeben, welches aus dem Winkel \(A\) durch einen Hauptkreis \(AH\) in zwei gleiche Theile getheilt werden soll.

\Figs{\OneFig{I5.11}{11}}
Man verwandle das gegebene Fünfeck in das Viereck \(AFDE\), theile dieses Viereck durch den Hauptkreis \(AG\) in zwei gleiche Theile (III) und verwandle das Dreieck \(ADG\) in \(ADH\) (\Go{or-I5-s8}{No. 8}, III), so theilt der Hauptkreis \(AH\) das gegebene Fünfeck in zwei gleiche Theile.

Hat das gegebene Vieleck mehr als fünf Seiten, so verfährt man auf ähnliche Weise.

VI. \Sp{Aufgabe.} „Ein gegebenes sphärisches Vieleck aus einem Puncte, der in einer seiner Seiten gegeben ist, durch einen Hauptkreis in zwei gleiche Theile zu theilen.“

Diese Aufgabe wird mit Hülfe von (V) gerade so wie die Aufgabe IV mit Hülfe von (III) gelöst.

VII. \Sp{Aufgabe.} „Ein gegebenes sphärisches Dreieck (Fall 1) von einem seiner Winkel aus, oder (Fall 2) von einem in einer seiner Seiten gegebenen Puncte aus durch Hauptkreise in 4, 8, 16, \(\ldots\) gleiche Theile zu theilen.“

Der Fall (1) erfordert nur eine wiederholte Anwendung der Aufgabe (I). Der Fall (2) dagegen erfordert die Anwendung von (I) und (III). Soll z. B. das Dreieck \(ABC\) (\Go{or-fig-I5.8}{Fig. 8}) aus dem Puncte \(D\) in vier gleiche Theile getheilt \NFolio{S1}{112}werden, so theile man dasselbe zuerst durch den Hauptkreis \(DE\) in zwei gleiche Theile, und hierauf theile man sowohl das Dreieck \(DEC\), als auch das Viereck \(DEBA\) von \(D\) aus in zwei gleiche Theile (I und III), so hat man die Forderung der Aufgabe erfüllt.

Auf dieselbe Weise kann das Viereck u. s. w. getheilt werden.

Da man einen gegebenen Winkel oder einen gegebenen Kreisbogen durch Construction nicht in drei gleiche Theile theilen kann, so kann auch das sphärische Dreieck durch blosse Construction nicht in drei gleiche Theile getheilt werden (\Go{or-I5-s7}{No. 7}) und (I). Wohl aber kann umgekehrt ein gegebenes sphärisches Dreieck, nur durch Construction, beliebig vervielfacht werden (\Go{or-I5-s7}{No. 7}).

VIII. \Sp{Aufgabe.} „Von einem gegebenen sphärischen Dreieck ein Stück abzuschneiden, welches mit einem anderen gegebenen sphärischen Dreieck gleichen Flächeninhalt hat.“

Es soll z. B. von dem Dreieck \(ABC\) (\Go{or-fig-I5.12}{Fig. 12}) ein Stück abgeschnitten werden, welches mit dem Dreieck \(ADE\) gleichen Flächeninhalt hat. Man verlängere \(AE\) nach \(F\) hin und verwandle das Dreieck \(BED\) in \(BEF\) (\Go{or-I5-s8}{No. 8}, III), desgleichen das Dreieck \(ABF\) in \(ABG\), so ist dieses Dreieck \(ABG\) das verlangte abzuschneidende Stück (vergl. \Go{or-I5-s8}{No. 8}, VII).

\Figs{\OneFig{I5.12}{12}}
Auf ähnliche Weise kann man von einem gegebenen sphärischen Vieleck ein Stück abschneiden, welches einen gegebenen Flächeninhalt hat.

\Head{\SecKey{I5-s10}10.}
Um ein sphärisches Dreieck, oder überhaupt ein sphärisches Vieleck, von einem in der Kugelfläche beliebig liegenden Puncte aus in zwei gleiche Theile theilen zu können, sind einige Hülfssätze nothwendig, die wir an einem anderen Orte im Zusammenhange vortragen und beweisen werden, und die wir deshalb hier nur kurz andeuten wollen. Zum leichteren Verständnisse aber wollen wir erst die analogen Betrachtungen bei geradlinigen Figuren in der Ebene vorangehen lassen, weil zwischen beiden Betrachtungen eine auffallende Uebereinstimmung Statt findet.

\Head{\SecKey{I5-s11}11.}
I. Haben zwei geradlinige Dreiecke \(ABC\) und \(ADE\) (\Go{or-fig-I5.13}{Fig. 13}) einen gemeinschaftlichen Winkel \(A\) und gleichen Flächeninhalt, so ist bekanntlich
\[AB.AC = AD.AE.\]

\Figs{\OneFig{I5.13}{13}}
Ist das eine Dreieck gleichschenklig, z. B. ist \(AD\) gleich \(AE\), so ist alsdann
\[AB.AC = AD^2 = AE^2.\]

Nimmt man \(AB_1\) gleich \(AB\) und zieht irgend einen Kreis \(M\), der durch die Puncte \(B_1\) und \(C\) geht, so ist die Potenz dieses Kreises (vergl. \NFolio{S1}{113}Seite 22), in Bezug auf den Punct \(A\) gleich \(AB_1\times AC\) gleich \(AD^2\); dieselbe Potenz ist aber auch gleich dem Quadrate der aus \(A\) an den Kreis gelegten Tangente \(AT\), d. i. gleich \(AT^2\), folglich ist
\[AT = AD = AE.\]

II. Es ist ferner bekannt, dass die Grundlinien \(BC\), \(DE\), \(\ldots\) aller Dreiecke \(ABC\), \(ADE\), \(\ldots\), welche einen gemeinschaftlichen Winkel \(A\) und gleichen Flächeninhalt haben, von einer bestimmten Hyperbel, welche die Schenkel \(AD\), \(AC\) des Winkels \(A\) zu Asymptoten hat, berührt werden, und zwar wird jede Grundlinie in ihrer Mitte berührt. Die Hauptaxe der Hyperbel halbirt demnach den Winkel \(A\), und der eine ihrer Scheitel liegt in der Mitte \(G\) der Grundlinie \(DE\) des gleichschenkligen Dreiecks \(ADE\). Daher folgt ferner, dass der mit dem Radius \(AD\) gleich \(AE\) gleich \(AT\) aus dem Mittelpunct \(A\) beschriebene Kreis \(DFET\) die Axe \(AG\) im Brennpuncte \(F\) der Hyperbel schneidet. Wenn also das Dreieck \(ABC\) gegeben ist, so kann man durch Hülfe des Kreises \(M\) leicht den Scheitel \(G\) und den Brennpunct \(F\) derjenigen Hyperbel finden, welche die Grundlinie \(BC\) berührt und die Seiten \(AB\), \(AC\) zu Asymptoten hat.

\Head{\SecKey{I5-s12}12.}
Auf die angegebenen Eigenschaften (\Go{or-I5-s11}{No. 11}) gründen sich unter anderen die Auflösungen folgender Aufgaben.

I. \Sp{Aufgabe.} „Ein gleichschenkliges Dreieck zu construiren, welches mit einem gegebenen Dreieck gleichen Flächeninhalt und den Winkel an der Spitze gemein hat.“

Die Auflösung dieser Aufgabe ergiebt sich sehr leicht aus (\Go{or-I5-s11}{No. 11}, I).

II. \Sp{Aufgabe.} „Ein Dreieck zu construiren, welches mit einem gegebenen Dreieck gleichen Flächeninhalt und den Winkel an der Spitze gemein hat, und dessen Grundlinie durch einen gegebenen Punct geht.“ Oder, was dasselbe ist:

„Aus einem gegebenen Puncte eine Gerade so zu ziehen, dass sie mit zwei gegebenen Geraden, welche mit dem Puncte in einer Ebene liegen, ein Dreieck bilde, dessen Flächeninhalt gegeben ist.“

Es sei \(ABC\) (\Go{or-fig-I5.14}{Fig. 14}) das gegebene Dreieck und \(P\) der gegebene Punct.

\Figs{\OneFig{I5.14}{14}}
Nach (\Go{or-I5-s11}{No. 11}, II) folgt, dass die Aufgabe einerlei ist mit folgender:

„Aus einem gegebenen Puncte \(P\) an eine Hyperbel, deren Asymptoten \(AC\), \(AB\) nebst einer Tangente \(BC\) gegeben sind, eine Tangente zu legen.“

\NFolio{S1}{114}Die Aufgabe wird demnach, wie folgt, gelöst.

Man mache \(AB_1\) gleich \(AB\), lege durch die Puncte \(B_1\), \(C\) einen beliebigen Kreis \(B_1TC\), an diesen aus \(A\) die Tangente \(AT\) und beschreibe mit dieser aus \(A\) den Kreis \(TEFDF_1\), welcher die Hauptaxe \(F_1F\) der Hyperbel in ihren Brennpuncten \(F\), \(F_1\) schneidet, und dessen Sehne \(DE\) derselben Axe in ihrem Scheitel \(G\) begegnet. Mit der Hauptaxe \(G_1G\) gleich \(2AG\) beschreibe man aus \(F_1\) den Kreis \(QQ_1Q_2\), und aus \(P\) den Kreis \(FQQ_1\), verbinde den Durchschnitt \(Q\) beider Kreise mit dem Brennpuncte \(F\) und fälle auf diese Gerade \(QF\) aus \(P\) das Perpendikel \(PO\), so ist dieses Perpendikel die gesuchte Tangente und leistet folglich der obigen Aufgabe Genüge, d. h., sie schneidet ein Dreieck \(HIA\) ab, welches mit dem gegebenen Dreieck \(ABC\) gleichen Flächeninhalt hat. Ebenso ist das aus \(P\) auf die Gerade \(FQ_1\) gefällte Perpendikel \(PO_1H_1I_1\) eine Tangente an die Hyperbel und schneidet ein Dreieck \(AH_1I_1\) ab, welches mit dem gegebenen Dreieck \(ABC\) gleichen Flächeninhalt hat.

III. \Sp{Aufgabe.} „Wenn in einer Ebene ein Dreieck und irgend ein Punct gegeben sind, so soll man aus diesem Puncte eine Gerade so ziehen, dass sie die Fläche des Dreiecks in zwei gleiche Theile theilt.“

Man ziehe aus den Winkeln nach den Mitten der gegenüber liegenden Seiten des gegebenen Dreiecks \(ABC\) (\Go{or-fig-I5.15}{Fig. 15}) die Geraden \(AA_1\), \(BB_1\), \(CC_1\), von denen bekanntlich jede das Dreieck halbirt, und die einander in einem und demselben Puncte \(S\) schneiden und die Ebene in 6 unendliche Winkelräume theilen. Befindet sich nun der gegebene Punct z. B. in dem Winkelraum \(ASC_1\), wie \(P\), so ziehe man die Gerade \(PDE\) so, dass das Dreieck \(DEB\) mit dem Dreieck \(BCC_1\) gleichen Flächeninhalt hat (II), so hat man der vorgelegten Aufgabe Genüge gethan.

\Figs{\OneFig{I5.15}{15}}
Liegt der gegebene Punct \(P\) ausserhalb des gegebenen Dreiecks, so lässt die Aufgabe \Sp{nur eine} Auflösung zu; liegt er aber innerhalb desselben, so sind \Sp{eine}, \Sp{zwei} und höchstens \Sp{drei} Auflösungen möglich. Denn aus (\Go{or-I5-s11}{No. 11}, II) folgt, dass von allen möglichen Geraden, welche das Dreieck halbiren, jede eine von drei bestimmten Hyperbeln berührt, welche die Seiten des Dreiecks zu Asymptoten haben.

IV. \Sp{Aufgabe.} „Aus einem in der Ebene eines gegebenen Dreiecks willkürlich angenommenen Puncte eine Gerade so zu ziehen, dass sie die Fläche des Dreiecks nach einem gegebenen Verhältnisse theilt.“

Diese Aufgabe wird auf ähnliche Weise wie die vorige auf (II) zurückgeführt.

V. \Sp{Aufgabe.} „Wenn in einer Ebene ein Viereck und irgend ein Punct gegeben sind, so soll man aus dem Puncte eine Gerade so ziehen, dass sie das Viereck (Fall 1) halbirt, oder (Fall 2) nach irgend einem gegebenen \NFolio{S1}{115}Verhältnisse theilt, oder (Fall 3) von demselben ein Stück von gegebener Grösse abschneidet.“

Es sei \(ABCD\) (\Go{or-fig-I5.16}{Fig. 16}) das gegebene Viereck und \(P\) der gegebene Punct. Für den Fall (1) halbire man das Viereck durch die Gerade \(CC_1\) aus dessen Winkel \(C\) und ziehe hierauf die Gerade \(PFG\) so, dass das Dreieck \(FGE\) mit dem Dreieck \(C_1CE\) gleichen Flächeninhalt hat (II), so genügt sie der Aufgabe. Hätte man das Viereck durch die Gerade \(AA_1\) (statt \(CC_1\)) in zwei gleiche Theile getheilt, so müsste man zuerst durch die Gerade \(PIH\) ein Dreieck \(IDH\) abschneiden, welches mit \(ADA_1\) gleichen Flächeninhalt hätte, und dann noch das Dreieck \(PCH\) in das Dreieck \(PCG\) verwandeln, wozu man \(HG\) mit \(PC\) parallel ziehen müsste.

\Figs{\OneFig{I5.16}{16}}
Es ist demnach nicht gleich bequem, von welchem Winkel aus man das Viereck zuerst theilt. Um dieser Schwierigkeit auszuweichen, und um zum voraus entscheiden zu können, welchen zwei Seiten des Vierecks die zu ziehende Theilungslinie (\(PG\)) begegnen werde, ziehe man zuerst aus den Winkeln des Vierecks die vier Geraden \(AA_1\), \(BB_1\), \(CC_1\), \(DD_1\), von denen jede dasselbe in zwei gleiche Theile theilt, so lässt sich alsdann auf ähnliche Weise wie bei Aufgabe III erkennen, welche der vier Theilungen man zu wählen habe, und welchen zwei Seiten die Theilungslinie \(PG\) begegnen werde.

Bei den Fällen (2) und (3) verfährt man auf ähnliche Weise.

Diese Art von Aufgaben lässt sich auch auf die Vielecke ausdehnen, wobei sich die Lösung auf ähnliche Weise ergiebt.

\Head{\SecKey{I5-s13}13.}
Die Betrachtungen (\Go{or-I5-s11}{No. 11} und \Go{or-I5-s12}{12}) über geradlinige Figuren in der Ebene finden nun, wie schon oben (\Go{or-I5-s10}{No. 10}) bemerkt worden, auf analoge Weise bei den sphärischen Figuren statt, nämlich wie folgt:

I. Haben zwei sphärische Dreiecke \(ABC\), \(ADE\) gleichen Flächeninhalt und einen Winkel \(A\) gemein, so ist bekanntlich (\emph{Legendre, élémens de géom.} Note X)
\[\operatorname{tg}\frac{1}{2}AB.\operatorname{tg}\frac{1}{2}AC = \operatorname{tg}\frac{1}{2}AD.\operatorname{tg}\frac{1}{2}AE.\]

Ist das eine Dreieck gleichschenklig, z. B. ist \(AD\) gleich \(AE\), so ist
\[\operatorname{tg}\frac{1}{2}AB.\operatorname{tg}\frac{1}{2}AC = (\operatorname{tg}\frac{1}{2}AD)^2 = (\operatorname{tg}\frac{1}{2}AE)^2.\]

Nimmt man \(AB_1\) gleich \(AB\) (\Go{or-fig-I5.13}{Fig. 13}, wo man sich unter jeder Geraden einen Hauptkreis der Kugel denken muss), legt durch die Puncte \(B\Sic{14}\) und \(C\) irgend einen Sphärenkreis \(M\) und an diesen aus \(A\) die Tangente \(AT\), so ist --- da der Satz von der Potenz bei Kreisen in der \NFolio{S1}{116}Ebene (\Go{or-I5-s11}{No. 11}, I) auf ähnliche Weise bei Kreisen auf der Kugelfläche gilt, nämlich, dass für alle, aus demselben Puncte \(A\) durch den Kreis \(M\) gezogenen sphärischen Secanten \(AB_1C\), das Product \(\operatorname{tg}\frac{1}{2}AB_1.\operatorname{tg}\frac{1}{2}AC\) constant bleibt\Fn{Ebenso findet die Eigenschaft zweier Kreise in der Ebene, welche wir ihre \Sp{gemeinschaftliche Potenz} genannt haben (Seite 32), auf analoge Weise bei zwei Kreisen auf der Kugel statt.}, welches wir an einem anderen Orte beweisen werden, und was übrigens leicht zu beweisen ist ---
\[\operatorname{tg}\frac{1}{2}AB_1.\operatorname{tg}\frac{1}{2}AC = (\operatorname{tg}\frac{1}{2}AT)^2 = (\operatorname{tg}\frac{1}{2}AD)^2,\]
und folglich
\[AT = AD = AE,\]
das heisst: „die sphärische Tangente \(AT\) aus dem Winkel \(A\) an den Kreis \(M\) ist gleich der Seite \(AD\) oder \(AE\) des gleichschenkligen Dreiecks \(ADE\), welches mit dem Dreieck \(ABC\) gleichen Flächeninhalt hat.“

II. Ferner werden wir an einem anderen Orte beweisen, dass die Grundlinien \(BC\), \(DE\), \(\ldots\) (\Go{or-fig-I5.17}{Fig. 17}) aller sphärischen Dreiecke \(ABC\), \(ADE\), \(\ldots\), welche gleichen Flächeninhalt und einen Winkel \(A\) gemein haben, von einem sphärischen Kegelschnitt (der Durchschnittscurve der Kugelfläche mit der Fläche eines Kegels zweiten Grades, dessen Scheitel im Mittelpuncte der Kugel liegt) berührt werden, und zwar, dass jede Grundlinie in ihrer Mitte berührt wird; dass ferner die Hauptaxe \(AG\) des sphärischen Kegelschnitts den gemeinschaftlichen Winkel \(A\) halbirt, und einer der Scheitel in der Mitte \(G\) der Grundlinie \(DE\) des gleichschenkligen Dreiecks \(ADE\) liegt; dass der mit der Seite \(AD\) dieses Dreiecks aus \(A\) beschriebene Sphärenkreis \(DFEF_1\) der Axe in den Brennpuncten \(F\), \(F_1\) des Kegelschnitts begegnet; dass, wenn \(f\) der Gegenpunct von \(F_1\), mithin \(A_1f\) gleich \(AF\) ist, der Kegelschnitt in Bezug auf die beiden Brennpuncte \(F\), \(F_1\) hyperbolische, dagegen in Bezug auf die beiden Brennpuncte \(F\), \(f\) elliptische Eigenschaften hat, d. h., dass für jeden Peripheriepunct \(I\) des Kegelschnitts sowohl der Unterschied der beiden Bogen \(IF_1-IF\), als auch die Summe der beiden Bogen \(IF+If\) constant ist, nämlich ersterer gleich \(2AG\) gleich \(GG_1\), und letztere gleich \(Gg\); dass endlich die Tangente \(BIC\) den Winkel \(FIF_1\) der Leitstrahlen halbirt, und dass überhaupt das Verfahren, an einen sphärischen Kegelschnitt eine Tangente zu legen, demjenigen bei den \Sp{ebenen} Kegelschnitten ganz und gar analog ist.

\Figs{\OneFig{I5.17}{17}}
Die beiden Hauptkreise \(ACA_1\) und \(ABA_1\) kann man wegen der Uebereinstimmung ihrer hier angegebenen, auf den sphärischen Kegelschnitt sich beziehenden Eigenschaft mit der analogen Eigenschaft, welche die \NFolio{S1}{117}Asymptoten einer Hyperbel besitzen (\Go{or-I5-s11}{No. 11}, II), \Sp{sphärische Asymptoten des sphärischen Kegelschnitts} nennen\Fn{Wir fügen hier kurz noch folgende Resultate hinzu, die mit den obigen Sätzen im Zusammenhange sind, aber ausser dem Zwecke dieser Abhandlung liegen. \NPar I. „Die Polarfigur eines sphärischen Kegelschnitts ist ebenfalls ein sphärischer Kegelschnitt, d. h., zieht man in einem Peripheriepunct \(I\) des gegebenen sphärischen Kegelschnitts die sphärische Normale \(IK\) und nimmt \(IK\) gleich einem Quadranten, so ist der Ort des Punctes \(K\) ebenfalls die Peripherie eines bestimmten Kegelschnitts, und zwar ist \(IK\) zugleich auch die sphärische Normale auf denselben im Puncte \(K\). Ferner haben die beiden sphärischen Kegelschnitte folgende Beziehungen zu einander: Wenn sie beide als sphärische Ellipsen angesehen werden, so haben sie denselben Mittelpunct \(S\), ihre sphärischen Axen liegen in denselben Hauptkreisen \(ASA_1\), \(LSL_1\), und zwar liegt die kleine Axe der einen sphärischen Ellipse mit der grossen Axe der anderen im gleichen Hauptkreise, und die Summe zweier solcher zusammen gehöriger Axen ist einem halben Hauptkreise gleich; und endlich sind die Brennpuncte des einen sphärischen Kegelschnitts die Pole der Asymptoten des anderen.“ \NPar Aus diesem Satze folgt, mit anderen Worten ausgesprochen, der folgende: \NPar II. „Fällt man aus einem beliebigen Puncte \(K_1\) Lothe auf die Ebenen, welche einen gegebenen Kegel \(K\) zweiten Grades berühren, so liegen alle Lothe zusammen in einer anderen Kegelfläche \(K_1\) desselben Grades. Sind \(2a\) und \(2b\) der grösste und kleinste Winkel am Scheitel des Kegels \(K\) (die Axen-Winkel), und \(2a_1\), \(2b_1\) dasselbe für den Kegel \(K_1\), so ist \[2a+2b_1 = 2a_1+2b = 2\mathrm{R},\] und sowohl die beiden Axen-Winkel \(2a\), \(2b_1\) als \(2b\), \(2a_1\) liegen in einer und derselben Ebene. Werden diese beiden Axen-Ebenen zu Coordinaten-Ebenen genommen, so ist die Gleichung des Kegels \(K\), wenn dessen Scheitel \(K\) der Anfangspunct ist, \[y^2\operatorname{tg}^2a+x^2\operatorname{tg}^2b = z^2\operatorname{tg}^2a\operatorname{tg}^2b,\] und die Gleichung des Kegels \(K_1\), wenn dessen Scheitel \(K_1\) zum Anfangspunct genommen wird, ist \[\frac{y^2}{\operatorname{tg}^2a}+\frac{x^2}{\operatorname{tg}^2b} = \frac{z^2}{\operatorname{tg}^2a\operatorname{tg}^2b}.\text{“}\] \NPar Aus dem bekannten Satze (\emph{Correspondance sur l'école polytechnique Tom. I. p.} 179): „dass der Ort der Durchschnittslinie zweier Ebenen, die zu einander senkrecht sind und die durch die Schenkel eines fixen Winkels gehen, eine Kegelfläche zweiten Grades ist, die den fixen Winkel zum kleinen Axen-Winkel hat;“ oder mit anderen Worten: „dass der Ort der Scheitel aller sphärischen Dreiecke über derselben Grundlinie, deren Winkel am Scheitel rechte sind, ein sphärischer Kegelschnitt ist, welcher die Grundlinie zur kleinen elliptischen Axe hat“, folgt nach (I) folgender Satz: \NPar III. „Dass alle Quadranten, wie z. B. \(BC\) (\Go{or-fig-I5.17}{Fig. 17}), die man zwischen zwei gegebenen und fixen halben Hauptkreisen \(ABA_1\), \(ACA_1\) ziehen kann, zusammen von einem bestimmten sphärischen Kegelschnitt \(GIhgH\) berührt werden;“ oder mit anderen Worten: „dass alle mögliche Ebenen, von denen jede durch einen gegebenen Punct \(K\) in der Durchschnittslinie zweier gegebenen fixen Ebenen geht und diese so schneidet, dass die beiden Durchschnittslinien einen rechten Winkel bilden, zusammen einen bestimmten Kegel \(K\) zweiten Grades berühren, dessen Scheitel in dem genannten Puncte \(K\) liegt, und welcher zugleich auch die beiden fixen Ebenen berührt.“}.

\NFolio{S1}{118}\Head{\SecKey{I5-s14}14.}
Aus diesen angedeuteten Sätzen und Eigenschaften (\Go{or-I5-s13}{No. 13}) ergeben sich die Auflösungen vieler sphärischen Aufgaben, z. B. der folgenden:

I. \Sp{Aufgabe}. „Ein gegebenes sphärisches Dreieck in ein gleichschenkliges zu verwandeln, welches mit ihm den Winkel an der Spitze gemein hat.“

Die Auflösung ergiebt sich aus (\Go{or-I5-s13}{No. 13}, I).

II. \Sp{Aufgabe}. „Ein gegebenes sphärisches Dreieck in ein anderes zu verwandeln, welches mit ihm den Winkel an der Spitze gemein hat, und dessen Grundlinie durch einen gegebenen Punct geht.“

Die Auflösung dieser Aufgabe gründet sich auf (\Go{or-I5-s13}{No. 13}, II) und ist ganz und gar analog mit derjenigen in (\Go{or-I5-s12}{No. 12}, II), so dass letztere für die gegenwärtige Aufgabe wörtlich übertragen werden kann.

III. \Sp{Aufgabe}. „Ein gegebenes sphärisches Dreieck durch einen Hauptkreis, der von einem auf der Kugel gegebenen Puncte ausgeht, in zwei gleiche Theile zu theilen.“

Die Auflösung dieser Aufgabe ist ganz und gar analog mit derjenigen in (\Go{or-I5-s12}{No. 12}, III), nur dass beim sphärischen Dreieck die Hauptkreise, welche dasselbe von seinen Winkeln aus halbiren, nicht durch die Mitten der gegenüberliegenden Seiten gehen wie beim geradlinigen Dreieck, sondern nach (\Go{or-I5-s9}{No. 9}, I) construirt werden müssen.

IV. \Sp{Aufgabe}. „Von einem gegebenen sphärischen Dreieck durch einen Hauptkreis, der durch einen gegebenen Punct geht, ein Stück abzuschneiden, welches mit einem anderen gegebenen sphärischen Dreieck gleichen Flächeninhalt hat.“

Diese Aufgabe lässt sich vermöge (\Go{or-I5-s8}{No. 8}, VII) auf (II) zurückführen.

V. \Sp{Aufgabe}. „Ein gegebenes sphärisches Viereck durch einen Hauptkreis, der durch einen gegebenen Punct geht, in zwei gleiche Theile zu theilen.“

Die Auflösung dieser Aufgabe ist ganz und gar analog mit derjenigen in (\Go{or-I5-s12}{No. 12}, V).

U. s. w.

\Head{\SecKey{I5-s15}15.}
Es mögen hier noch folgende zwei Aufgaben nebst einigen Bemerkungen, die mit (\Go{or-I5-s13}{No. 13}) in Beziehung stehen, ihren Platz finden.

„\Sp{Wenn auf der Kugel zwei Hauptkreise \(ABA_1\), \(ACA_1\)} (\Go{or-fig-I5.17}{Fig. 17}) \Sp{und irgend ein Punct \(I\) gegeben sind, so soll man denjenigen} \NFolio{S1}{119}\Sp{Bogen \(BIC\) finden, erstens, für welchen \(IB\) gleich \(IC\), oder zweitens, für welchen das sphärische Dreieck \(ABC\) ein Minimum oder das sphärische Dreieck \(A_1BC\) ein Maximum ist.}“

Ein und derselbe Bogen erfüllt zugleich die Forderungen beider Aufgaben. Angenommen, es sei Bogen \(AI<A_1I\). Man nehme \(IN\) gleich \(IA\), mache Winkel \(INC\) gleich \(IAB\) und ziehe aus dem Durchschnitt \(C\) der Bogen \(NC\) und \(AC\) den Bogen \(CIB\), so genügt dieser beiden Aufgaben zugleich. Denn die beiden sphärischen Dreiecke \(AIB\) und \(NIC\) sind vermöge der gleichen Seiten \(AI\) und \(NI\) und der daran liegenden gleichen Winkel congruent, und daher ist \(IB\) gleich \(IC\). Dass ferner jedes andere Dreieck, wie z. B. \(AB_1C_1\), grösser ist als das sphärische Dreieck \(ABC\), folgt eben so leicht. Denn die beiden sphärischen Dreiecke \(IBB_1\) und \(ICC_2\) sind vermöge der gleichen Seiten \(IB\) und \(IC\) und der daran liegenden gleichen Winkel congruent. Nun aber ist offenbar das sphärische Dreieck \(ICC_1>ICC_2\), also auch das sphärische Dreieck \(ICC_1>IBB_1\), und folglich auch das sphärische \(\triangle AB_1C_1>\triangle ABC\).

Bemerkt man ferner, dass der gefundene Bogen \(BC\) nach (\Go{or-I5-s13}{No. 13}, II) in seiner Mitte \(I\) von einem bestimmten sphärischen Kegelschnitt berührt wird, welcher die gegebenen Hauptkreise \(ABA_1\) und \(ACA_1\) zu Asymptoten hat, so folgt: „Dass die vorliegende Auflösung zugleich lehrt, wie man durch Construction in einem gegebenen Puncte \(I\) an einen sphärischen Kegelschnitt eine Tangente \(BC\) legen kann, wenn nur die beiden Asymptoten desselben gegeben sind.“ „Dass sofort ferner auch die den Kegelschnitt im Scheitel \(G\) berührende Tangente \(DE\), mithin auch dieser Scheitel selbst, so wie endlich auch die Brennpuncte \(F\), \(F_1\) oder \(f\) durch blosse Construction zu finden sind (\Go{or-I5-s13}{No. 13}).“ U. s. w. Dieses alles findet bekanntlich auf analoge Weise bei der Hyperbel in Hinsicht ihrer Asymptoten statt.

Zum Schlusse kann noch bemerkt werden, dass sich aus dem Obigen der nachstehende bekannte Satz (\Name{Legendre}, VII. Buch, 26. Satz):

„dass nämlich von allen sphärischen Dreiecken mit zwei gegebenen Seiten dasjenige das grösste sei, in welchem der Winkel zwischen den gegebenen Seiten so gross ist als die Summe der beiden übrigen Winkel,“

\noindent sehr leicht beweisen lasse. Denn es seien \(AB\) und \(AC\) (\Go{or-fig-I5.3}{Fig. 3}) die gegebenen Seiten. Man nehme \(AB\) als fixe Grundlinie an, beschreibe mit \(AC\) aus \(A\) einen Kreis \(A\) und denke sich ferner durch die Gegenpuncte \(A_1\), \(B_1\) der Endpuncte der Grundlinie den Kreis \(M\) gelegt, der den Kreis \(A\) in \(C\) berührt, so ist, wie aus dem Obigen leicht folgt, das Dreieck \(ABC\) das grösstmögliche mit den gegebenen Seiten \(AB\) und \(AC\). Da ferner der Berührungspunct \(C\) mit den Polen der beiden genannten Kreise \(A\), \(M\) in einem Hauptkreise liegt, so fällt also im gegenwärtigen Falle der Pol \NFolio{S1}{120}\(M\) in den Hauptkreis \(ACA_1\), und daher hat man (\Go{or-I5-s4}{No. 4})
\[b_1=a_1+c_1=a_1+c,\]
und da
\[a+a_1=b+b_1,\]
so folgt
\[a=b+c,\]
w. z. b. w.

Berlin, im März 1827.

\selectlanguage{german}\frenchspacing
\UnitStart{I6}{No. 6}{6. Eine Aufgabe aus Gergonne’s Annales (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~64--65}
\PaperTitle{\NFolio{S1}{123}Auflösung einer geometrischen Aufgabe aus Gergonne's Annales de Mathém. t. XVII. p. 284.}
\Sp{Aufgabe}. „Quelle est l'ellipse la plus approchante du cercle que l'on puisse circonscrire à un quadrilatère donné?“

\Sp{Auflösung}. 1. Durch vier in einer Ebene liegende Puncte können nur dann Ellipsen gelegt werden, wenn jeder derselben ausserhalb des Dreiecks liegt, welches durch die drei übrigen bestimmt wird.

2. Alle Kegelschnitte, welche durch die nämlichen vier Puncte gehen, haben zusammen ein System conjugirter Durchmesser, welche mit einander parallel sind.

3. Von allen Paaren conjugirter Durchmesser einer Ellipse bilden die beiden \Sp{gleichen} unter sich den \Sp{kleinsten} Winkel, und

4. Die Ellipse kommt dem Kreise um so näher, je mehr sich das Verhältniss ihrer Axen der Einheit, oder je mehr sich der Winkel ihrer gleichen conjugirten Durchmesser dem rechten Winkel nähert, weil nämlich, wenn \(\alpha\) der von den genannten Durchmessern eingeschlossene Winkel und \(a\), \(b\) die Axen der Ellipse sind,
\[\frac{b}{a}=\operatorname{tg}\frac{1}{2}\alpha.\]

5. Daraus folgt, „\Sp{dass die gesuchte Ellipse diejenige ist, deren gleiche conjugirte Durchmesser zu dem System der parallelen Durchmesser} (2) \Sp{gehören.}“ Denn bei jeder anderen Ellipse, bei welcher die beiden conjugirten Durchmesser, die zu dem Parallelsystem gehören, nicht gleich sind, bilden die beiden gleichen conjugirten Durchmesser einen kleineren Winkel als jene (3), und folglich weicht die Ellipse mehr vom Kreise ab (4) als die genannte.

Wir fügen bei dieser Gelegenheit zu dem hier angeführten bekannten Satze über die parallelen conjugirten Durchmesser noch folgende Zusätze hinzu:

\NFolio{S1}{124}Alle Kegelschnitte, welche durch vier gegebene Puncte gehen, haben ein System conjugirter Durchmesser, die parallel sind, und ihre Mittelpuncte liegen in der Peripherie eines anderen bestimmten Kegelschnitts \(K\). Dieses ist bekannt.

Da nun, wenn die vier Puncte die in (1) angegebene Lage haben, unter der Schaar Kegelschnitte, welche durch dieselben gehen, sich immer zwei Parabeln befinden, und da ferner bei der Parabel von irgend zwei conjugirten Durchmessern immer der eine mit der Axe parallel ist, so folgt, dass die Axen der beiden genannten Parabeln mit den, zu dem Parallelsystem gehörigen conjugirten Durchmessern parallel sind; und da der Mittelpunct der Parabel unendlich weit entfernt ist, so folgt ferner, dass der genannte Kegelschnitt \(K\) nothwendig eine Hyperbel ist, deren Asymptoten mit den Axen der beiden Parabeln parallel sein müssen. Daher folgt:

„\Sp{Dass alle Kegelschnitte, die durch vier gegebene Puncte gehen, welche die in} (1) \Sp{angegebene Lage haben, ein System conjugirter Durchmesser haben, die parallel sind, und dass ihre Mittelpuncte in einer bestimmten Hyperbel liegen, deren Asymptoten ebenfalls mit jenen conjugirten Durchmessern parallel sind.}“

Berlin, im Mai 1827.

\selectlanguage{german}\frenchspacing
\UnitStart{I7}{No. 7}{7. Aufgaben und Lehrsätze (1827) (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~96--98}
\PaperTitle{\NFolio{S1}{127}Aufgaben und Lehrsätze,}
\Center{erstere aufzulösen, letztere zu beweisen.}
\SecKey{I7-s1}1. \Sp{Aufgabe}. Wenn in einer Ebene drei beliebige Kreise einander in einem Puncte schneiden, so soll man durch denselben eine Gerade so ziehen, dass, wenn \(A\), \(B\), \(C\) ihre übrigen Durchschnitte mit den Kreisen sind, die Abschnitte \(AB\), \(BC\) der Geraden ein gegebenes Verhältniss zu einander haben.

\SecKey{I7-s2}2. \Sp{Aufgabe}. Wenn im Raume vier beliebige Kugeln einander in einem Puncte schneiden, so soll man durch denselben eine Gerade so ziehen, dass, wenn \(A\), \(B\), \(C\), \(D\) die Puncte sind, in welchen sie den Kugelflächen ausserdem begegnet, ihre Abschnitte \(AB\), \(BC\), \(CD\) gegebene Verhältnisse zu einander haben.

\SecKey{I7-s3}3. \Sp{Aufgabe}. Wenn ein gegebenes (irreguläres) Vieleck (\(n\) Eck) so beschaffen ist, dass sowohl in als um dasselbe ein Kreis beschrieben werden kann, so soll man zwischen den Radien (\(r\), \(R\)) der beiden Kreise und dem Abstande (\(a\)) ihrer Mittelpuncte von einander eine Gleichung finden. Für das Dreieck ist diese zuerst von \Name{Euler} gefundene Gleichung bekanntlich
\[a^{2}=R^{2}-2rR.\]

\SecKey{I7-s4}4. \Sp{Aufgabe}. Wenn in einer Ebene zwei beliebige in einander liegende Kreise solche Lage zu einander haben, dass man zwischen denselben eine Reihe von \(n\) Kreisen so beschreiben kann, dass jeder jene beiden Kreise, und dass sie einander der Reihe nach berühren, so soll man zwischen den Radien jener beiden Kreise und dem Abstande ihrer Mittelpuncte von einander eine Gleichung finden. (Man sehe S. 43.)

\SecKey{I7-s5}\NFolio{S1}{128}5. \Sp{Aufgabe}. Jeder beliebige Punct in der Ebene eines gegebenen geradlinigen Dreiecks kann einer der Brennpuncte eines Kegelschnitts sein, der alle drei Seiten des Dreiecks berührt. Man soll nun untersuchen, welche Lage der Punct in Beziehung auf das Dreieck haben müsse, damit der Kegelschnitt entweder Parabel, oder Ellipse, oder Hyperbel sei?

\SecKey{I7-s6}6. \Sp{Aufgabe}. Fällt man aus irgend einem Puncte \(P\) der Peripherie des um ein gegebenes Dreieck beschriebenen Kreises Lothe auf die Seiten des Dreiecks, so liegen bekanntlich die Fusspuncte dieser drei Lothe allemal in irgend einer Geraden \(G\). Man soll nun denjenigen Punct \(P\) finden, für welchen die ihm zugehörige Gerade \(G\) mit einer gegebenen Geraden parallel ist.

\SecKey{I7-s7}7. \Sp{Lehrsatz}. Halbirt man in einem Viereck im Kreise sowohl die Winkel zwischen den Diagonalen als auch die Winkel, welche die gegenüberliegenden Seiten einschliessen, \Sp{so sind von den 6 Geraden, welche diese Winkel halbiren, drei und drei parallel.}

\SecKey{I7-s8}8. \Sp{Lehrsatz}. Vier beliebige Geraden in einer Ebene bilden, zu drei und drei genommen, vier Dreiecke. In jedem dieser Dreiecke schneiden die drei Lothe aus den Spitzen auf die gegenüberliegenden Seiten einander in einem Puncte, \Sp{und diese vier Puncte liegen allemal in einer Geraden.}

\SecKey{I7-s9}9. \Sp{Lehrsatz}. Vier beliebige Puncte in der Peripherie eines gegebenen Kreises bestimmen, zu dreien genommen, vier Dreiecke. Die vier Puncte, in welchen die Lothe aus den Spitzen dieser vier Dreiecke auf die gegenüberliegenden Seiten einander schneiden, \Sp{liegen allemal in der Peripherie eines Kreises, welcher dem gegebenen Kreise gleich ist.}

\SecKey{I7-s10}10. \Sp{Lehrsatz}. Fällt man aus den Ecken eines beliebigen (irregulären) Tetraëders auf die gegenüberliegenden Seitenebenen Lothe, so schneiden diese vier Lothe einander im Allgemeinen \Sp{nicht}. Schneiden sich aber, in einem besonderen Falle, irgend zwei derselben, so schneiden alle vier einander in einem und demselben Puncte. Im Allgemeinen aber haben die genannten vier Lothe die merkwürdige Eigenschaft, dass jede Gerade, welche durch irgend drei derselben geht, auch das vierte schneidet, d. h., dass durch jeden beliebigen Punct, den man in einem der vier Lothe annimmt, allemal eine Gerade so gelegt werden kann, dass sie die drei übrigen Lothe schneidet.

\SecKey{I7-s11}11. \Sp{Lehrsatz}. Vier der Grösse und Lage nach gegebene Kugeln können im Allgemeinen von 16 bestimmten Kugeln berührt werden; gehen sie aber durch unendliche Vergrösserung in vier Ebenen über, die \NFolio{S1}{129}ein Tetraëder (beliebige dreiseitige Pyramide) bilden, so bleiben von jenen 16 Kugeln, im Allgemeinen, nur noch 8 übrig, d. h., es giebt im Allgemeinen 8 Kugeln, von denen jede die vier Seitenflächen eines gegebenen Tetraëders berührt. Von diesen 8 Kugeln ist \(a\)) eine dem Tetraëder eingeschrieben; \(b\)) von vier anderen berührt jede die Aussenseite einer Seitenfläche und die Verlängerungen der drei übrigen; und \(c\)) jede der drei übrigen Kugeln berührt alle Seitenflächen in ihrer Verlängerung und zwar zwei Seitenflächen auf ihrer Aussenseite.

Bezeichnet man nun den Radius der Kugel (\(a\)) durch \(R\), die Radien der Kugeln (\(b\)), nach der Ordnung ihrer Grösse, durch \(R_1\), \(R_2\), \(R_3\), \(R_4\), wo nämlich der letzte der grösste ist, und die Radien der Kugeln (\(c\)), nach der Ordnung ihrer Grösse, durch \(R_5\), \(R_6\), \(R_7\), so hat man zwischen diesen Radien unter anderen folgende merkwürdige Relationen:
\[\frac{1}{R}=\frac{1}{R_4}+\frac{1}{R_3}+\frac{1}{R_5}=\frac{1}{R_4}+\frac{1}{R_2}+\frac{1}{R_6}=\frac{1}{R_4}+\frac{1}{R_1}\pm\frac{1}{R_7},\tag{I}\]
\[\frac{1}{R}-\frac{1}{R_1}-\frac{1}{R_2}-\frac{1}{R_3}+\frac{1}{R_4}+\frac{1}{R_5}+\frac{1}{R_6}\pm\frac{1}{R_7}=0,\tag{II}\]
\[\frac{1}{R_1^{2}}+\frac{1}{R_2^{2}}+\frac{1}{R_3^{2}}+\frac{1}{R_4^{2}}=\frac{1}{R^{2}}+\frac{1}{R_5^{2}}+\frac{1}{R_6^{2}}+\frac{1}{R_7^{2}},\quad\text{u. s. w.}\tag{III}\]

Sind von den Seitenflächen des Tetraëders drei zu einander senkrecht, so hat man z. B. auch noch folgende Gleichungen:
\[\frac{1}{R_4-R}=\frac{1}{R_1+R_7}\Sic{15}+\frac{1}{R_2+R_6}+\frac{1}{R_3+R_5},\tag{IV}\]
\[\frac{1}{RR_4}=\frac{1}{R_1R_7}\Sic{16}+\frac{1}{R_2R_6}+\frac{1}{R_3R_5}.\tag{V}\]

\SecKey{I7-s12}12. \Sp{Lehrsatz}. Beschreibt man in einen beliebigen dreikantigen Körperwinkel eine Reihe Kugeln, von denen jede die drei Seitenflächen desselben berührt, und die einander der Ordnung nach berühren, so bilden die Radien dieser Kugeln, ihrer Grösse nach, eine geometrische Progression. Sind z. B. \(a\), \(b\), \(c\) die Winkel, welche die Kanten des Körperwinkels mit einander bilden, und setzt man die Radien zweier nach einander folgender Kugeln \(R_1\) und \(R_2\), und zur Abkürzung
\[a+b+c=2s,\]
so ist der Exponent der genannten Progression
\[\frac{R_2}{R_1}=\left\{\begin{aligned}&\sqrt{\frac{\sin(s-a)\sin(s-b)(s-c)}{\sin s}}\Sic{17}\\+&\sqrt{1+\frac{\sin(s-a)(s-b)(s-c)}{\sin s}}\Sic{18}\end{aligned}\right\}^{2}.\tag{I}\]

\NFolio{S1}{130}Oder sind \(A\), \(B\), \(C\) die drei Flächenwinkel des Körperwinkels, und setzt man zur Abkürzung
\[A+B+C=2S,\]
so ist
\[\frac{R_2}{R_1}=\left\{\begin{aligned}&\sqrt{\frac{-\cos S\cos(S-A)\cos(S-B)(S-C)}{4\cos^{2}\frac{1}{2}A\cos^{2}\frac{1}{2}B\cos^{2}\frac{1}{2}C}}\Sic{19}\\+&\sqrt{1+\frac{-\cos S\cos(S-A)\cos(S-B)\cos(S-C)}{4\cos^{2}\frac{1}{2}A\cos^{2}\frac{1}{2}B\cos^{2}\frac{1}{2}C}}\end{aligned}\right\}^{2}.\tag{II}\]

\selectlanguage{german}\frenchspacing
\UnitStart{I8}{No. 8}{8. Geometrische Lehrsätze (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~190--193}
\PaperTitle{\NFolio{S1}{133}Geometrische Lehrsätze.}
\SecKey{I8-s1}1. \Sp{Lehrsatz}. Wenn auf einer Kugelfläche drei beliebige Kreise gegeben sind, so giebt es im Allgemeinen 8 Puncte von der Art, dass aus jedem von ihnen die \Sp{stereographischen} Projectionen der drei Kreise einander gleich sind.

\SecKey{I8-s2}2. \Sp{Lehrsatz}. Wenn in einer Ebene vier beliebige Kreise gegeben sind, so kann im Allgemeinen eine Kugel so gelegt werden, dass, wenn man die vier Kreise nach der \Sp{stereographischen} Projection auf dieselbe projicirt, alle Projectionen einander gleich sind.

\SecKey{I8-s3}3. \Sp{Lehrsatz}. Des \Name{Pappus} „alter“ Satz (S. 47) findet auf analoge Weise auf der Kugelfläche Statt, nämlich, wenn \(M\), \(M_1\) (\Go{or-fig-I8.1}{Fig. 1}) zwei beliebige Sphärenkreise sind, die einander in \(B\) berühren, und man beschreibt irgend zwei andere Kreise \(m\), \(m_1\), von denen jeder jene beiden berührt, und die einander berühren, so ist, wenn man aus den Polen \(m\), \(m_1\) auf den Hauptkreis \(BMM_1\), der durch die Pole \(M\), \(M_1\) geht, sphärische Lothe \(p\), \(p_1\) fällt und die sphärischen Radien der Kreise \(m\), \(m_1\) durch \(r\), \(r_1\) bezeichnet, allemal
\[\frac{\sin p_1}{\sin r_1}=\frac{\sin p}{\sin r}+2.\]

\Figs{\OneFig{I8.1}{1}}
\SecKey{I8-s4}4. \Sp{Lehrsatz}. Wenn irgend ein sphärisches Dreieck \(ABC\) (\Go{or-fig-I8.2}{Fig. 2}) gegeben ist, und man zieht aus seinen Winkeln durch irgend einen Punct \(P\) Hauptkreise (grösste Kreise) \(APA_1\), \(BPB_1\), \(CPC_1\), welche die gegenüberliegenden Seiten in den Puncten \(A_1\), \(B_1\), \(C_1\) treffen, so hat man, wenn \(M\) der Pol und \(R\) der Radius des um das gegebene Dreieck beschriebenen Kreises ist,
\[\frac{\sin PA_1}{\sin AA_1}+\frac{\sin PB_1}{\sin BB_1}+\frac{\sin PC_1}{\sin CC_1}=\frac{\cos MP}{\cos R}.\]
Soll daher die Summe der drei Quotienten zur Linken constant bleiben, so ist der Ort des Punctes \(P\) die Peripherie eines Kreises, der mit dem genannten umschriebenen Kreise parallel ist.

\Figs{\OneFig{I8.2}{2}}
\SecKey{I8-s5}\NFolio{S1}{134}5. \Sp{Lehrsatz}. Die Leitlinien aller Parabeln, von denen jede die drei Seiten eines Dreiecks berührt, schneiden einander in einem und demselben Puncte, und zwar in dem nämlichen Puncte, in welchem die aus den Winkeln des Dreiecks auf die gegenüber liegenden Seiten gefällten Lothe einander schneiden.

\SecKey{I8-s6}6. \Sp{Lehrsatz}. Berührt irgend eine Parabel die drei Seiten eines gleichseitigen Dreiecks, so treffen die drei Geraden aus den Ecken des Dreiecks nach den Berührungspuncten der gegenüber liegenden Seiten einander im Brennpuncte der Parabel.

\SecKey{I8-s7}7. \Sp{Lehrsatz}. Berührt von zwei beliebigen Kegelschnitten jeder die drei Seiten eines gegebenen Dreiecks, so liegen die sechs Berührungspuncte immer in irgend einem dritten Kegelschnitt.

\SecKey{I8-s8}8. \Sp{Lehrsatz}. \(a\)) Berührt irgend eine Fläche zweiten Grades die sechs Kanten einer dreiseitigen Pyramide, oder ihre Verlängerungen, so schneiden die drei Geraden, welche durch die Berührungspuncte der gegenüberliegenden Kanten gehen, einander allemal in einem Puncte; und umgekehrt.

\(b\)) Berührt von zwei beliebigen Flächen zweiten Grades jede die sechs Kanten einer dreiseitigen Pyramide, oder ihre Verlängerungen, so liegen die zwölf Berührungspuncte allemal in irgend einer dritten Fläche desselben Grades.

\SecKey{I8-s9}9. \Sp{Lehrsatz}. Jeder beliebige Punct in der Ebene eines gegebenen Dreiecks \(ABC\) (\Go{or-fig-I8.3}{Fig. 3}) kann einer der Brennpuncte eines Kegelschnitts sein, welcher die drei Seiten des Dreiecks, oder ihre Verlängerungen, berührt, und zwar ist der Kegelschnitt entweder \(a\)) eine Parabel, oder \(b\)) eine Ellipse, oder \(c\)) eine Hyperbel, je nachdem der genannte Punct entweder \(a\)) in der Peripherie des um das Dreieck beschriebenen Kreises, oder \(b\)) in einem der vier Räume \(E\), \(E_1\), \(E_2\), \(E_3\), oder \(c\)) in einem der sechs Räume \(H_1\), \(H_2\), \(H_3\), \(h_1\), \(h_2\), \(h_3\) liegt. (Siehe S. 128, Aufg. 5.)

\Figs{\OneFig{I8.3}{3}}
Wenn im Falle (\(c\)) der gegebene Brennpunct z. B. in dem Raume \(h_1\) liegt, so liegt der andere Brennpunct in dem entsprechenden Raume \(H_1\); u. s. w.

\SecKey{I8-s10}10. \Sp{Lehrsatz}. 1) Wenn in einer Ebene zwei gerade Linien \(G\) (\Go{or-fig-I8.4}{Fig. 4}) einander schneiden, so giebt es zwei andere Geraden \(G_1\), die ihre Winkel halbiren.

\Figs{\OneFig{I8.4}{4}}
2) Sind drei Geraden \(G\) (\Go{or-fig-I8.5}{Fig. 5}) gegeben, so wird jede derselben von den zwei Geraden \(G_1\), welche (nach 1) zu den beiden übrigen gehören, in zwei Puncten geschnitten. Zusammen giebt es also sechs solcher Durchschnittspuncte, und von diesen sechs Puncten liegen vier Mal drei in einer Geraden \(G_2\).

\Figs{\OneFig{I8.5}{5}}
\NFolio{S1}{135}3) Sind vier Geraden \(G\) gegeben, so wird jede derselben von den vier Geraden \(G_2\), welche zu den drei übrigen gehören (2), in vier Puncten geschnitten. Solcher Puncte hat man also zusammen sechzehn, und von diesen sechzehn Puncten liegen acht Mal vier in einer Geraden \(G_3\).

4) Sind fünf Geraden \(G\) gegeben, so wird jede derselben von den acht Geraden \(G_3\), welche zu den vier übrigen gehören (3), in acht Puncten geschnitten; das sind zusammen vierzig Puncte, und von diesen vierzig Puncten liegen sechzehn Mal fünf in einer Geraden; u. s. w. Ueberhaupt bei \(n\) gegebenen Geraden \(G\) wird jede von den \(2^{n-2}\) Geraden \(G_{n-2}\), welche zu den \(n-1\) übrigen gehören, in \(2^{n-2}\) Puncten geschnitten, welches zusammen \(n.2^{n-2}\) Puncte ausmacht, und von diesen Puncten liegen \(2^{n-1}\) Mal \(n\) in einer Geraden \(G_{n-1}\).

Dieser Satz ist nur ein specieller Fall von einem weit allgemeineren Satze.

\SecKey{I8-s11}11. \Sp{Lehrsatz}. Wenn in einer Ebene zwei beliebige Kreise \(K\), \(K_1\) (\Go{or-fig-I8.6}{Fig. 6}) gegeben sind, so giebt es eine Schaar unzählig vieler anderer Kreise \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\), von denen jeder jene beiden auf die nämliche Art berührt, und die Mittelpuncte dieser Schaar Kreise liegen in irgend einem Kegelschnitt. Dreht man jeden Kreis der genannten Schaar um einen seiner Durchmesser, so erhält man eine Schaar Kugeln \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\), und dann giebt es eine zweite Kugelschaar \(M\), \(M_1\), \(M_2\), \(M_3\), \(\ldots\), von denen jede alle Kugeln der ersten Schaar berührt, und deren Mittelpuncte ebenfalls in einem Kegelschnitte liegen; und zwar steht die Ebene des letzteren Kegelschnitts auf der gegebenen Ebene senkrecht, und schneidet sie in der Geraden \(KK_1\); auch haben die beiden Kegelschnitte solche Beziehung zu einander, dass die Brennpuncte eines jeden derselben mit den Hauptscheiteln des anderen zusammenfallen, dass daher nothwendig entweder beide Kegelschnitte congruente Parabeln sind, oder dass der eine eine Ellipse und der andere eine Hyperbel ist.

\Figs{\OneFig{I8.6}{6}}
Nimmt man nun unter der ersten Kugelschaar eine Reihe Kugeln \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\) an, welche einander der Ordnung nach berühren, so findet, wie auf S. 43 bewiesen wurde, wenn die Reihe commensurabel ist, d. h., nach einem oder nach mehreren Umläufen in sich zurückkehrt, dasselbe allemal Statt, an welcher beliebigen Stelle man auch das erste Glied \(m\) der Reihe annehmen mag.

Es findet nun das merkwürdige Gesetz Statt: „\Sp{dass, wenn in der ersten Kugelschaar eine commensurable Reihe \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\) möglich ist, allemal auch in der zweiten Kugelschaar eine commensurable Reihe \(M\), \(M_1\), \(M_2\), \(M_3\), \(\ldots\) vorhanden ist}“, und zwar sind beide Reihen dem folgenden höchst sonderbaren gemeinschaftlichen Gesetz unterworfen:

\NFolio{S1}{136}„\Sp{Bezeichnet man die Zahl der Umläufe der ersten Reihe durch \(u\) und die Zahl ihrer Glieder (Kugeln) durch \(n\), ferner die Zahl der Umläufe und Glieder der zweiten Reihe durch \(U\) und \(N\), so ist allemal}
\[\frac{u}{n}+\frac{U}{N}=\frac{1}{2}.\text{“}\]
Dies ist einer der merkwürdigsten geometrischen Sätze.

Ein specieller Fall dieses Satzes steht auf S. 59, wo nämlich
\[u=1,\quad n=3,\quad U=1\text{ und }N=6\]
ist.

\selectlanguage{german}\frenchspacing
\UnitStart{I9}{No. 9}{9. Zwei polygonometrische Sätze (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~263--267}
\PaperTitle{\NFolio{S1}{139}Zwei polygonometrische Sätze.}
\textbf{I. Lehrsatz.} „\Sp{Zieht man aus einem in der Ebene eines gegebenen Vielecks beliebig angenommenen Puncte \(P\) nach den Seiten des Vielecks Gerade, die respective mit gegebenen Geraden parallel sind, so ist, wenn der Flächeninhalt desjenigen Vielecks, dessen Scheitel in den Fusspuncten jener Geraden liegen, (und welches somit dem gegebenen Vieleck eingeschrieben ist), constant bleiben soll, der Ort des Punctes \(P\) die Peripherie eines bestimmten Kegelschnitts. Die Form dieses Kegelschnitts und die Lage seines Mittelpunctes bleiben unverändert, wenn auch der Inhalt des eingeschriebenen Vielecks kleiner oder grösser angenommen wird, d. h. durch Veränderung dieses Inhalts entstehen ähnliche, ähnlichliegende und concentrische Kegelschnitte.}“

\Sp{Beweis}. Es sei z. B. das Vieleck \(ABCDE\) (\Go{or-fig-I9.1}{Fig. 1}) gegeben. Aus einem beliebigen Puncte \(P\) ziehe man in den gegebenen Richtungen nach den Seiten des Vielecks die Geraden \(PA_1\), \(PB_1\), \(PC_1\), \(\ldots\) oder \(a_1\), \(b_1\), \(c_1\), \(\ldots\), deren Fusspuncte ein dem gegebenen eingeschriebenes Vieleck \(A_1B_1C_1D_1E_1\) bestimmen.

\Figs{\OneFig{I9.1}{1}}
Da z. B. der Inhalt des Dreiecks \(C_1PD_1\) gleich \(\frac{1}{2}c_1d_1\sin\alpha\), so hat man, wenn man den Inhalt des Vielecks \(A_1B_1C_1D_1E_1\) durch \(I_1\) bezeichnet,
\[2I_1=c_1d_1\sin\alpha+d_1e_1\sin\beta+e_1a_1\sin\gamma+a_1b_1\sin\delta+b_1c_1\sin\varepsilon.\tag{1}\]

Es seien nun ferner \(x\), \(y\) die Coordinaten des Punctes \(P\), in Bezug auf beliebige, zu einander senkrechte Coordinaten-Axen \(OY\), \(OX\), und \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\), \(\varepsilon_1\) seien die Winkel, welche die Geraden \(a_1\), \(b_1\), \(\ldots\) mit den respectiven Seiten des gegebenen Vielecks einschliessen, so wie \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\ldots\) die Winkel, welche die Abscissen-Axe \(OX\) mit den nämlichen Seiten bildet, und endlich seien \(a\), \(b\), \(c\), \(d\), \(e\) die aus dem Anfangspuncte \(O\) auf die \NFolio{S1}{140}nämlichen Seiten gefällten Lothe, so hat man bekanntlich
\[\left\{\begin{aligned}a_1&=\frac{\cos\alpha_2}{\sin\alpha_1}\cdot y-\frac{\sin\alpha_2}{\sin\alpha_1}\cdot x+\frac{a}{\sin\alpha_1},\\b_1&=\frac{\cos\beta_2}{\sin\beta_1}\cdot y-\frac{\sin\beta_2}{\sin\beta_1}\cdot x+\frac{b}{\sin\beta_1},\\c_1&=\frac{\cos\gamma_2}{\sin\gamma_1}\cdot y-\frac{\sin\gamma_2}{\sin\gamma_1}\cdot x+\frac{c}{\sin\gamma_1},\\&\ldots\end{aligned}\right.\tag{2}\]

Werden diese Werthe in (1) substituirt, so kommt
\[\left\{\begin{aligned}2I_1=&y^{2}\left(\frac{\cos\gamma_2\cos\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\frac{\cos\delta_2\cos\varepsilon_2}{\sin\delta_1\sin\varepsilon_1}\cdot\sin\beta+\cdots+\frac{\cos\beta_2\cos\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\+&x^{2}\left(\frac{\sin\gamma_2\sin\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\frac{\sin\delta_2\sin\varepsilon_2}{\sin\delta_1\sin\varepsilon_1}\cdot\sin\beta+\cdots+\frac{\sin\beta_2\sin\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\-&xy\left(\frac{\sin(\gamma_2+\delta_2)}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\frac{\sin(\delta_2+\varepsilon_2)}{\sin\delta_1\sin\varepsilon_1}\cdot\sin\beta+\cdots+\frac{\sin(\beta_2+\gamma_2)}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\+&y\left(\frac{d\cos\gamma_2+c\cos\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\cdots+\frac{c\cos\beta_2+b\cos\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\-&x\left(\frac{d\sin\gamma_2+c\sin\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\cdots+\frac{c\sin\beta_2+b\sin\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\+&\frac{cd\sin\alpha}{\sin\gamma_1\sin\delta_1}+\frac{de\sin\beta}{\sin\delta_1\sin\varepsilon_1}+\frac{ea\sin\gamma}{\sin\varepsilon_1\sin\alpha_1}+\frac{ab\sin\delta}{\sin\alpha_1\sin\beta_1}+\frac{bc\sin\varepsilon}{\sin\beta_1\sin\gamma_1},\end{aligned}\right.\tag{3}\]
oder in einfacheren Zeichen
\[Ay^{2}+Bx^{2}+Cxy+Dy+Ex+F=0.\tag{4}\]

Diese Gleichung giebt den Ort des Punctes \(P\), wenn man \(I_1\) als constant annimmt. \Sp{Sie enthält, wie man sieht, eine Curve der zweiten Ordnung, wie im Lehrsatze behauptet wird.}

Da die Form dieser Curve (d. i. das Verhältniss ihrer Axen) und die Lage ihres Mittelpunctes durch die Coefficienten \(A\), \(B\), \(C\), \(D\), \(E\) allein bestimmt werden, und von dem constanten Gliede \(F\) unabhängig sind, und da dieses Glied allein die Grösse \(I_1\) enthält, so folgt, \Sp{dass die verschiedenen Curven, die entstehen, wenn man der Grösse \(I_1\) nach und nach verschiedene Werthe giebt, alle einander ähnlich, ähnlichliegend und concentrisch sind.}

Soll die Curve ein Kreis sein, so müssen sowohl die Coefficienten \(A\) und \(B\) einander gleich, als auch der Coefficient \(C\) gleich Null sein. Daher folgt: \Sp{Wenn die Richtungen, nach welchen die genannten Geraden \(a_1\), \(b_1\), \(c_1\), \(\ldots\) aus dem Puncte \(P\) gezogen werden, alle bis auf zwei gegeben sind, so können diese beiden Richtungen immer so angenommen werden, dass alsdann die Ortscurve ein Kreis} \NFolio{S1}{141}\Sp{wird.}“ Denn diese beiden Richtungen werden durch die beiden Gleichungen
\[A=B\text{ und }C=0\]
gerade bestimmt.

Sind die Geraden \(a_1\), \(b_1\), \(c_1\), \(\ldots\) alle zu den respectiven Seiten des gegebenen Vielecks senkrecht, so ist die Curve allemal ein Kreis, was den folgenden speciellen Lehrsatz giebt.

\textbf{II. Lehrsatz.} „\Sp{Fällt man aus einem in der Ebene eines gegebenen Vielecks beliebig angenommenen Puncte \(P\) Lothe auf die Seiten desselben, so ist, wenn der Flächeninhalt des Vielecks, dessen Scheitel in den Fusspuncten der Lothe liegen, constant bleiben soll, der Ort des Punctes \(P\) die Peripherie eines bestimmten Kreises. Der Mittelpunct dieses Kreises ist ein bestimmter fixer Punct, d. h. er bleibt derselbe, wenn auch der Inhalt des eingeschriebenen Vielecks kleiner oder grösser angenommen wird; er ist nämlich der Mittelpunct} (Schwerpunct) \Sp{von Kräften, die in parallelen Richtungen auf die Ecken des gegebenen Vielecks wirken, und sich verhalten wie die Sinus der respectiven doppelten Winkel des Vielecks.}“

\Sp{Erster Beweis}. Vermöge der neuen Bedingung sind z. B. in dem Viereck \(AC_1PD_1\) die Winkel bei \(C_1\) und \(D_1\) rechte, daher ist auch \(A+\alpha\) gleich zwei Rechten, und daher folgt, dass
\[\left\{\begin{aligned}\sin\alpha&=\sin A,\\\sin\beta&=\sin B,\\\sin\gamma&=\sin C,\\&\ldots\end{aligned}\right.\tag{5}\]
Und ferner ist vermöge der neuen Bedingung
\[\sin\alpha_1=\sin\beta_1=\sin\gamma_1=\cdots=1.\tag{6}\]
Durch die Gleichungen (5) und (6) reducirt sich die obige Gleichung (3) auf folgende:
\[\left\{\begin{aligned}2I_1=&y^{2}(\cos\gamma_2\cos\delta_2\sin A+\cos\delta_2\cos\varepsilon_2\sin B+\cdots+\cos\beta_2\cos\gamma_2\sin E)\\+&x^{2}(\sin\gamma_2\sin\delta_2\sin A+\sin\delta_2\sin\varepsilon_2\sin B+\cdots+\sin\beta_2\sin\gamma_2\sin E)\\-&xy[\sin(\gamma_2+\delta_2)\sin A+\sin(\delta_2+\varepsilon_2)\sin B+\cdots+\sin(\beta_2+\gamma_2)\sin E]\\+&y[(d\cos\gamma_2+c\cos\delta_2)\sin A+\cdots+(c\cos\beta_2+b\cos\gamma_2)\sin E]\\-&x[(d\sin\gamma_2+c\sin\delta_2)\sin A+\cdots+(c\sin\beta_2+b\sin\gamma_2)\sin E]\\+&cd\sin A+de\sin B+ea\sin C+ab\sin D+bc\sin E,\end{aligned}\right.\tag{7}\]
oder
\[A_1y^{2}+B_1x^{2}+C_1xy+D_1y+E_1x+F_1=0.\tag{8}\]

\NFolio{S1}{142}Nun ist nach dem, was oben bemerkt worden, darzuthun, dass sowohl die Coefficienten \(A_1\) und \(B_1\) einander gleich sind, als auch dass der Coefficient \(C_1\) gleich Null, also dass sowohl
\[\begin{aligned}&\cos\gamma_2\cos\delta_2\sin A+\cos\delta_2\cos\varepsilon_2\sin B+\cdots+\cos\beta_2\cos\gamma_2\sin E\\=&\sin\gamma_2\sin\delta_2\sin A+\sin\delta_2\sin\varepsilon_2\sin B+\cdots+\sin\beta_2\sin\gamma_2\sin E,\end{aligned}\]
oder
\[\cos(\gamma_2+\delta_2)\sin A+\cos(\delta_2+\varepsilon_2)\sin B+\cdots+\cos(\beta_2+\gamma_2)\sin E=0,\tag{I}\]
als auch
\[\sin(\gamma_2+\delta_2)\sin A+\sin(\delta_2+\varepsilon_2)\sin B+\cdots+\sin(\beta_2+\gamma_2)\sin E=0\tag{II}\]
ist.

Diese beiden Bedingungsgleichungen finden aber auch in der That statt. Denn, wenn man bemerkt, dass z. B., da \(\alpha_3=\gamma_2-\delta_2\),
\[\sin A=\sin\alpha_3=\sin(\gamma_2-\delta_2),\]
so gehen die Ausdrücke (I) und (II) in folgende über:
\[\begin{gathered}\cos(\gamma_2+\delta_2)\sin(\gamma_2-\delta_2)+\cos(\delta_2+\varepsilon_2)\sin(\delta_2-\varepsilon_2)+\cdots+\cos(\beta_2+\gamma_2)\sin(\beta_2-\gamma_2),\\\sin(\gamma_2+\delta_2)\sin(\gamma_2-\delta_2)+\sin(\delta_2+\varepsilon_2)\sin(\delta_2-\varepsilon_2)+\cdots+\sin(\beta_2+\gamma_2)\sin(\beta_2-\gamma_2).\end{gathered}\]

Und wird ferner bemerkt, dass nach bekannten trigonometrischen Formeln
\[\cos(m+n)\sin(m-n)=\frac{1}{2}\sin 2m-\frac{1}{2}\sin 2n\]
und
\[\sin(m+n)\sin(m-n)=\sin^{2}m-\sin^{2}n,\]
so verwandeln sich die vorstehenden Ausdrücke in folgende:
\[\begin{gathered}\frac{1}{2}(\sin 2\gamma_2-\sin 2\delta_2)+\frac{1}{2}(\sin 2\delta_2-\sin 2\varepsilon_2)+\cdots+\frac{1}{2}(\sin 2\beta_2-\sin 2\gamma_2),\\(\sin^{2}\gamma_2-\sin^{2}\delta_2)+(\sin^{2}\delta_2-\sin^{2}\varepsilon_2)+\cdots+(\sin^{2}\beta_2-\sin^{2}\gamma_2),\end{gathered}\]
von denen, wie in die Augen fällt, jeder gleich Null ist, indem alle Glieder derselben einander aufheben. \Sp{Folglich ist, wie im Lehrsatze behauptet wird, der Ort des Punctes \(P\) die Peripherie eines Kreises, wenn \(I_1\) constant gesetzt wird.}

Dass der Mittelpunct dieses Kreises der im Lehrsatze angegebene Schwerpunct sei, soll durch den folgenden Beweis dargethan werden.

\Sp{Zweiter Beweis}. Bezeichnet man den Flächeninhalt der Dreiecke \(A_1DB_1\) und \(A_1PB_1\) durch \(\triangle\) und \(\triangle_1\), so hat man
\[\triangle=\frac{1}{2}DA_1.DB_1.\sin D\text{ und }\triangle_1=\frac{1}{2}a_1b_1\sin D,\]
oder wenn man bemerkt, dass
\[\begin{aligned}DA_1&=PD.\cos\nu\text{ und }&DB_1&=PD.\cos\mu,\\a_1&=PD.\sin\nu\text{ und }&b_1&=PD.\sin\mu,\end{aligned}\]
so hat man
\[\triangle=\frac{1}{2}PD^{2}.\cos\nu\cos\mu\sin D,\text{ und }\triangle_1=\frac{1}{2}PD^{2}.\sin\nu\sin\mu\sin D,\] \NFolio{S1}{143}und daher
\[\begin{aligned}\triangle-\triangle_1&=\frac{1}{2}PD^{2}(\cos\nu\cos\mu-\sin\nu\sin\mu)\sin D\\&=\frac{1}{2}PD^{2}.\cos D\sin D=\frac{1}{4}PD^{2}.\sin 2D.\end{aligned}\]

Da man auf gleiche Weise eine ähnliche Gleichung zwischen den Flächeninhalten der zusammengehörigen Dreiecke \(B_1EC_1\) und \(B_1PC_1\), desgleichen zwischen den Dreiecken \(C_1AD_1\) und \(C_1PD_1\), u. s. w. findet, so hat man, wenn die Flächeninhalte der Vielecke \(ABCDE\) und \(A_1B_1C_1D_1E_1\) durch \(I\) und \(I_1\) bezeichnet werden,
\[I-2I_1=\frac{1}{4}(PA^{2}.\sin 2A+PB^{2}.\sin 2B+PC^{2}.\sin 2C+PD^{2}.\sin 2D+PE^{2}.\sin 2E).\]

Soll nun der Flächeninhalt (\(I_1\)) des eingeschriebenen Vielecks constant bleiben, so ist auch \(I-2I_1\) constant, so dass also in diesem Falle die Summe der Producte, die entstehen, wenn man die Quadrate der Abstände des Punctes \(P\) von den Ecken des gegebenen Vielecks \(ABCDE\) mit den Sinus der respectiven doppelten Winkel dieses Vielecks multiplicirt, gleich einer constanten Grösse, nämlich gleich \(4(I-2I_1)\) ist, woher denn, nach einem bekannten Satze (\Name{M. Hirsch}, Sammlung geom. Aufg. Bd. II. S. 339) unmittelbar die Richtigkeit des obigen Lehrsatzes folgt.

Der letztere Beweis ist, einige Abkürzungen ausgenommen, derselbe, welchen wir zuerst S. 15 und 16 mitgetheilt haben.

\selectlanguage{german}\frenchspacing
\UnitStart{I10}{No. 10}{10. Eine Aufgabe über das Hyperboloïd (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~268--275}
\PaperTitle{\NFolio{S1}{147}Auflösung einer Aufgabe aus den Annalen der Mathematik von Herrn Gergonne.}
\Head{I.}
Im XVII. Bande der \emph{Annales de Mathématiques} von Herrn \Name{Gergonne} befindet sich S. 83 folgende Aufgabe:

„\Sp{Construire rigoureusement la droite qui coupe à la fois quatre droites données dans l'espace, non comprises deux à deux dans un même plan.}“

Die nachfolgende Auflösung dieser Aufgabe erfordert einige Hülfssätze und Betrachtungen, die hier theils entwickelt, theils nur angedeutet werden sollen.

\Head{II.}
Folgende Sätze sind leicht einzusehen:

1) Durch jeden gegebenen Punct ist eine einzige Gerade möglich, welche mit einer der Lage nach gegebenen Geraden parallel ist.

2) Alle Geraden, welche eine gegebene Gerade \(A\) schneiden und mit einer anderen gegebenen Geraden \(B\) parallel sind, liegen zusammen in einer Ebene, welche mit der letzteren Geraden parallel ist; oder durch eine gegebene Gerade \(A\) ist allemal eine \Sp{einzige} Ebene möglich, welche mit einer anderen gegebenen Geraden \(B\) parallel ist, vorausgesetzt, dass die beiden Geraden \(A\), \(B\) nicht parallel sind.

3) Sind im Raume irgend zwei Gerade \(A\), \(B\) gegeben, so ist durch jede derselben eine Ebene möglich, welche mit der anderen parallel ist (2), und beide Ebenen sind daher mit einander parallel.

4) Sind im Raume irgend zwei Gerade und ein Punct gegeben, so ist durch den Punct allemal \Sp{eine} und \Sp{nur eine} Ebene möglich, welche mit jeder der beiden Geraden parallel ist.

\NFolio{S1}{148}\Head{III.}
„Sind im Raume irgend zwei Gerade \(A\), \(B\) und irgend ein Punct \(P\) gegeben, so kann durch den Punct allemal eine einzige dritte Gerade gelegt werden, welche entweder 1) jene beiden Geraden schneidet, oder, bei einer besonderen Lage des Punctes \(P\), 2) die eine schneidet und mit der anderen parallel ist.“ Denn man denke sich durch den Punct \(P\) und durch jede der beiden Geraden insbesondere eine Ebene gelegt, so muss jede dritte Gerade, welche durch den Punct gehen und beide gegebene Geraden schneiden soll, in diesen beiden Ebenen zugleich liegen, daher giebt es nur eine einzige solche Gerade, nämlich die Durchschnittslinie beider Ebenen. Liegt der gegebene Punct \(P\) entweder in derjenigen Ebene, welche durch \(A\) geht und mit \(B\) parallel ist, oder in derjenigen, welche durch \(B\) geht und mit \(A\) parallel ist (II, 3), so findet der Fall (2) des Satzes Statt, d. h. die dritte Gerade schneidet nur die eine gegebene Gerade und ist mit der anderen parallel.

\Head{IV.}
„Sind im Raume irgend drei Gerade \(A\), \(B\), \(C\) gegeben, so giebt es allemal \Sp{eine} und \Sp{nur eine} vierte Gerade \(C_1\), welche zwei derselben, z. B. \(A\), \(B\), schneidet und mit der dritten \(C\) parallel ist.“ Denn man denke sich durch \(A\) eine Ebene, welche mit \(C\) parallel ist, und ebenso durch \(B\) eine Ebene, welche mit \(C\) parallel ist, so ist die Durchschnittslinie beider Ebenen die einzig mögliche Gerade \(C_1\), welche die Geraden \(A\), \(B\) schneidet und mit der Geraden \(C\) parallel ist (II, 2). Man erhält daher die Gerade \(C_1\), wenn man z. B. durch \(A\) eine Ebene legt, welche mit \(C\) parallel ist, und alsdann durch den Punct \(b\), in welchem sie \(B\) schneidet, eine Gerade \(C_1\) mit \(C\) parallel zieht.

\Head{V.}
„Sind im Raume irgend drei Gerade \(A\), \(B\), \(C\) gegeben, (von denen keine zwei in einer Ebene liegen), so kann eine vierte Gerade \(A_1\) so bewegt werden, dass sie stets alle drei schneidet, und dass sie nach und nach durch jeden beliebigen Punct geht, welchen man in einer derselben annimmt.“ Denn durch jeden beliebigen Punct \(c\), welchen man z. B. in der Geraden \(C\) annimmt, kann nach (III) eine Gerade \(A_1\) gelegt werden, welche die Geraden \(A\), \(B\), und mithin alle drei Geraden \(A\), \(B\), \(C\) schneidet. Und lässt man nun in der Vorstellung den Punct \(c\) in der Geraden \(C\) sich fortbewegen, so wird auch die Gerade \(A_1\) sich bewegen, so dass sie nach und nach längs der ganzen Geraden \(C\) fortgleitet.

Oder um irgend eine Gerade \(A_1\) zu erhalten, welche die drei gegebenen Geraden \(A\), \(B\), \(C\) schneidet, lege man z. B. durch \(C\) eine beliebige \NFolio{S1}{149}Ebene, so wird diese die Geraden \(A\), \(B\) in irgend zwei Puncten \(a\), \(b\) schneiden, und die Gerade \(ab\) wird alsdann der Forderung genügen, d. h. sie hat die Eigenschaft der verlangten Geraden \(A_1\), indem sie nothwendiger Weise auch die Gerade \(C\) schneiden wird, weil sie mit ihr in der genannten Ebene liegt. „Lässt man daher in der Vorstellung diese Ebene sich um die Gerade \(C\) herumbewegen, so wird die Gerade \(ab\) oder \(A_1\) sich so bewegen, dass sie fortwährend alle drei gegebene Geraden \(A\), \(B\), \(C\) schneidet, und dass die Durchschnittspuncte \(a\), \(b\), \(c\), in welchen sie die letzteren schneidet, längs diesen sich continuirlich fortbewegen.“

\Head{VI.}
Mit anderen Worten folgt daher: „dass die drei gegebenen Geraden \(A\), \(B\), \(C\) von einer unzähligen Schaar anderer Geraden \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\) geschnitten werden können, und dass von dieser Schaar keine zwei, so nahe sie auch immerhin auf einander folgen mögen, einander schneiden können, weil sie sonst, und folglich auch jene 3 Geraden mit ihnen, in einer Ebene liegen müssten.“

Fixirt man irgend drei Gerade aus der genannten Schaar, z. B. die drei Geraden \(A_1\), \(B_1\), \(C_1\), und nimmt sie als drei gegebene Geraden an, so folgt also, dass dieselben nicht allein von den drei Geraden \(A\), \(B\), \(C\), sondern vielmehr von einer zweiten Schaar unzähliger Geraden \(A\), \(B\), \(C\), \(D\), \(\ldots\) geschnitten werden können.

Es liegen aber bekanntlich die beiden Schaaren von Geraden zusammen in einer Fläche der zweiten Ordnung, nämlich im einfachen Hyperboloïd\Fn{Band I. Seite 340 von \Name{Crelle}'s Journal.}; und ferner schneiden nicht nur die drei Geraden \(A\), \(B\), \(C\) alle Geraden der Schaar \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\), sondern jede Gerade der einen Schaar schneidet jede Gerade der anderen Schaar, so dass also auch z. B. die Gerade \(D\) nothwendig die Gerade \(D_1\) schneidet oder mit ihr parallel ist\Fn{Seite 342 ebendaselbst.}. Das heisst:

„Wenn im Raume drei beliebige Geraden \(A\), \(B\), \(C\) von irgend drei anderen Geraden \(A_1\), \(B_1\), \(C_1\) geschnitten werden, so beschreibt diejenige Gerade, welche sich durch die drei ersteren fortbewegt (V), die nämliche Fläche zweiter Ordnung als diejenige Gerade, welche sich durch die drei letzteren bewegt, und diese Fläche ist das einfache Hyperboloïd.“ Und ferner: „Von den beiden Schaaren Gerader, die in einer solchen Fläche liegen, können von denen, welche zu der nämlichen Schaar gehören, keine zwei einander schneiden; dagegen aber schneidet jede Gerade der einen Schaar jede Gerade der anderen Schaar, ausgenommen eine einzige, mit welcher sie parallel ist.“

\NFolio{S1}{150}\Head{VII.}
Bewegt sich nämlich die Gerade \(A_1\) durch die drei Geraden \(A\), \(B\), \(C\), so wird sie irgend einmal eine solche Lage haben, dass sie mit \(A\) parallel ist, nämlich in demjenigen besonderen Falle, wo ihr Durchschnittspunct mit \(A\) unendlich weit entfernt ist, eine Lage von \(A_1\), welche nach (IV) gefunden wird. Daher folgt:

„\Sp{Dass mit jeder Geraden aus einer der beiden genannten Schaaren eine Gerade aus der anderen Schaar parallel ist.}“

Es seien die Geraden \(A\) und \(A_1\) parallel, so schneidet alsdann \(A_1\) jede der übrigen Geraden \(B\), \(C\), \(D\), \(\ldots\) der ersten Schaar (VI), und die Ebenen durch \(A_1\) und \(B\), \(A_1\) und \(C\), \(A_1\) und \(D\) u. s. w. sind alsdann sämmtlich mit \(A\) parallel. Da aber durch jede der Geraden \(B\), \(C\), \(D\), \(\ldots\) insbesondere nur \Sp{eine} mit \(A\) parallele Ebene möglich ist (II, 2), so folgt also umgekehrt:

„\Sp{Dass alle Ebenen, welche man durch beliebige Geraden \(B\), \(C\), \(D\), \(\ldots\), die in einem einfachen Hyperboloïd liegen, und die zu der nämlichen Schaar gehören, mit einer Geraden \(A\), die zu derselben Schaar gehört, parallel legt, einander in einer Geraden \(A_1\) schneiden, welche zu der zweiten Schaar gehört, und welche mit jener abgesonderten Geraden \(A\) der ersten Schaar parallel ist.}“

Ueberhaupt geht jede Ebene, welche durch irgend eine Gerade aus einer der beiden Schaaren geht, nothwendiger Weise auch durch eine Gerade der anderen Schaar. Denn geht z. B. eine Ebene durch \(A\), so wird sie die Geraden \(B\), \(C\) in irgend zwei Puncten \(b\), \(c\) schneiden; alsdann schneidet die Gerade \(bc\) alle drei Geraden \(A\), \(B\), \(C\) (V), gehört also zu der zweiten Schaar und liegt in der genannten Ebene. Also: „Jede Ebene, welche das einfache Hyperboloïd in einer Geraden schneidet, schneidet dasselbe noch in einer zweiten Geraden, und beide Geraden gehören nothwendiger Weise verschiedenen Schaaren an\Fn{Wir fügen hier beiläufig folgende Bemerkungen hinzu: \NPar 1. Legt man durch \(A\) eine Ebene parallel mit \(B\), durch \(B\) eine Ebene parallel mit \(C\) und durch \(C\) eine Ebene parallel mit \(A\), und nimmt diese drei Ebenen als Coordinaten-Ebenen an, so ist die Gleichung des genannten Hyperboloïds \(H\) \[(x-a)(y-b)(z-c)=xyz,\] welche, wenn \[a=2\alpha,\quad b=2\beta,\quad c=2\gamma\] gesetzt wird, auf die Form \[(x-\alpha)(y-\beta)(z-\gamma)=(x+\alpha)(y+\beta)(z+\gamma)\] gebracht werden kann, in welcher Gestalt sie die Gleichung der genannten Fläche ist, wenn ihr Mittelpunct der Anfangspunct der Coordinaten ist, und diese letzteren mit irgend drei Geraden \(A\), \(B\), \(C\), welche in der Fläche liegen und der nämlichen Schaar Geraden angehören, parallel sind. Aus dieser Gleichung leitet man leicht die von \Name{Binet} gegebene Gleichung ab (\Name{Crelle's} Journal Band I. S. 347). \NPar 2. Wählt man die Axen des Hyperboloïds zu Coordinaten-Axen, so ist seine Gleichung bekanntlich \[b^{2}c^{2}x^{2}-a^{2}c^{2}y^{2}-a^{2}b^{2}z^{2}=-a^{2}b^{2}c^{2}.\tag{\(\alpha\)}\] Bezieht sich folgende Gleichung \[b^{2}c^{2}x^{2}-a^{2}c^{2}y^{2}-a^{2}b^{2}z^{2}=0\tag{\(\beta\)}\] auf das nämliche Coordinaten-System, so ist letztere die Gleichung eines Kegels (zweiter Ordnung), welcher mit jener Fläche (\(\alpha\)) einerlei Mittelpunct hat und ihr \Sp{Asymptoten-Kegel} ist. \NPar Legt man nun eine Ebene so, dass sie den Kegel (\(\beta\)) in irgend einer Kante, welche \(K\) heissen mag, berührt, so findet man, dass diese Ebene allemal die Fläche (\(\alpha\)) in irgend zwei Geraden, z. B. in \(A\), \(A_1\) schneidet, welche unter sich und mit der genannten Kante \(K\) parallel sind, und dass letztere in der Mitte zwischen jenen beiden Geraden liegt. Folglich ist jede Gerade, welche sich in der Fläche (\(\alpha\)) befindet, mit irgend einer Kante des Kegels (\(\beta\)) parallel, und umgekehrt. Demnach folgen nachstehende Sätze: \NPar I. „Alle Geraden, welche in der Fläche eines einfachen Hyperboloïds liegen, sind mit den Kanten eines bestimmten Kegels zweiter Ordnung parallel, d. h. zieht man durch einen beliebigen Punct \(P\) mit jeder Geraden, welche in der Fläche eines gegebenen einfachen Hyperboloïds liegt, eine Parallele, so liegen alle diese Parallelen zusammen in einer bestimmten Kegelfläche zweiter Ordnung.“ Oder: \NPar II. „Sind im Raume irgend drei Gerade \(A\), \(B\), \(C\) gegeben, und eine vierte Gerade \(A_1\), welche dieselben schneidet, bewegt sich auf jede mögliche Weise, ohne jedoch einen Augenblick aufzuhören, jene drei zu schneiden, so ist sie stets mit irgend einer Kante eines bestimmten Kegels parallel; oder bewegt sich eine andere Gerade \(a_1\), welche fortwährend durch irgend einen fixen Punct \(P\) geht, so, dass sie stets mit der Geraden \(A_1\) parallel ist, so beschreibt sie eine bestimmte Kegelfläche zweiter Ordnung, welche den Punct \(P\) zum Mittelpuncte (Scheitel) hat.“ \NPar III. „Sind im Raume irgend zwei Gerade \(A\), \(B\) nebst einem beliebigen Kegel \(P\) zweiter Ordnung gegeben, so liegen alle möglichen Geraden \(A_1\), \(B_1\), \(C_1\), \(\ldots\), von denen jede jene beiden Geraden schneidet, und mit irgend einer Kante des Kegels \(P\) parallel ist, zusammen in einem bestimmten einfachen Hyperboloïd; oder bewegt sich eine Gerade \(A_1\) so, dass sie stets mit irgend einer Kante des Kegels \(P\) parallel ist, und fortwährend die beiden Geraden \(A\), \(B\) schneidet, so beschreibt sie ein einfaches Hyperboloïd.“ \NPar IV. „Sind irgend zwei Kegelschnitte \(A\), \(B\), welche in irgend einer Fläche zweiter Ordnung liegen, nebst einem beliebigen Kegel \(P\) derselben Ordnung gegeben, und bewegt sich eine Gerade \(A_1\) so, dass sie stets mit irgend einer Kante des Kegels \(P\) parallel ist und fortwährend durch die Peripherien der beiden Kegelschnitte \(A\), \(B\) geht, so beschreibt sie ein einfaches Hyperboloïd.“ \NPar Ist der genannte Kegel ein gerader Kegel, so ist das Hyperboloïd dasjenige, welches durch Umdrehung erzeugt werden kann; und tritt an die Stelle des Kegels \Sp{eine} oder \Sp{zwei} Ebenen, so wird das genannte einfache Hyperboloïd durch das \Sp{hyperbolische Paraboloïd} vertreten.}.“

\NFolio{S1}{151}\Head{\HeadMark{I10-h810}{VIII}VIII.}
Durch irgend drei im Raume gegebene Gerade \(A\), \(B\), \(C\), welche nicht mit einer Ebene parallel sind, ist demnach allemal ein einfaches Hyperboloïd \Sp{bestimmt}, d. h. es giebt allemal \Sp{eine} und \Sp{nur eine} solche Fläche, in welcher die drei Geraden liegen. Der Mittelpunct dieser Fläche wird, \NFolio{S1}{152}wie sich leicht beweisen lässt, und wie z. B. \Name{Hachette} im ersten Bande von \Name{Crelle}'s Journal bewiesen hat, auf folgende Weise gefunden:

1) „Man suche diejenigen drei Geraden \(A_1\), \(B_1\), \(C_1\), welche respective mit den gegebenen Geraden \(A\), \(B\), \(C\) parallel sind und respective die beiden übrigen \(B\) und \(C\), \(A\) und \(C\), \(A\) und \(B\) schneiden (IV), und lege alsdann durch je zwei Parallelen, also durch \(A\) und \(A_1\), \(B\) und \(B_1\), \(C\) und \(C_1\) eine Ebene, so ist der Durchschnittspunct dieser drei Ebenen der gesuchte Mittelpunct.“

Oder man erhält daher diesen Mittelpunct am einfachsten, wie folgt:

2) „Durch eine der drei gegebenen Geraden, z. B. durch \(A\), lege man eine Ebene parallel mit \(B\), welche die \(C\) in irgend einem Puncte \(c\) schneiden wird; ferner lege man durch \(A\) eine Ebene parallel mit \(C\), welche die \(B\) in irgend einem Puncte \(b\) schneiden wird, so ist alsdann die Mitte \(M\) derjenigen Geraden \(bc\), welche die beiden genannten Puncte verbindet, der verlangte Mittelpunct.“

\Head{IX.}
Nach diesen vorläufigen Betrachtungen wollen wir uns nun zu der obigen Aufgabe (I) wenden. Sie verlangt nämlich:

„\Sp{Diejenige Gerade in aller Strenge zu construiren, welche vier gegebene Geraden, von denen keine zwei in einer Ebene liegen, sämmtlich schneidet.}“

Die vier gegebenen Geraden sollen \(A\), \(B\), \(C\), \(D\) heissen.

Werden zunächst nur die drei Geraden \(A\), \(B\), \(C\) berücksichtigt, so liegen diese in einem bestimmten einfachen Hyperboloïd (VIII), welches \(H\) heissen mag, und es giebt eine Schaar von Geraden \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\), von welchen jede jene drei Geraden schneidet und in der Fläche \(H\) liegt (VI). Die gesuchte Gerade befindet sich daher nothwendiger Weise in dieser Schaar, nämlich sie ist diejenige, welche durch einen derjenigen Puncte geht, in welchen die vierte gegebene Gerade \(D\) das Hyperboloïd \(H\) schneidet. Kennt man demnach einen solchen Durchschnittspunct, so ist auch die gesuchte Gerade als gefunden zu betrachten, weil durch irgend einen Punct der Fläche \(H\) nur \Sp{eine einzige} zu der Schaar \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\) gehörige Gerade möglich ist. Daher giebt es so viele Geraden, welche der Aufgabe Genüge leisten, als es Puncte giebt, in welchen die Gerade \(D\) und das Hyperboloïd \(H\) einander schneiden, mithin im Allgemeinen \Sp{zwei}.

\Head{X.}
Die Durchschnittspuncte der Geraden \(D\) mit der Fläche \(H\) und hernach die gesuchte Gerade findet man nunmehr auf folgende Weise:

\NFolio{S1}{153}1) Man suche nach (VIII) den Mittelpunct des genannten Hyperboloïds \(H\), in welchem nämlich die drei Geraden \(A\), \(B\), \(C\) liegen; er heisse \(M\) (\Go{or-fig-I10.1}{Fig. 1}).

\Figs{\OneFig{I10.1}{1}}
2) Durch die Gerade \(A\) lege man eine Ebene \(E\) parallel mit \(D\), welche die Geraden \(B\), \(C\) in irgend zwei Puncten \(b\), \(c\) und das Hyperboloïd in den beiden Geraden \(A\) und \(bc\) schneiden wird (VII). Der Durchschnittspunct der beiden Geraden \(A\), \(bc\) heisse \(a\).

3) Durch die Gerade \(D\) lege man eine Ebene \(E_1\) parallel mit \(A\), welche nämlich die Ebene der Figur ist, so sind die zwei Ebenen \(E\), \(E_1\) mit einander parallel (II, 3); sie schneiden folglich das Hyperboloïd \(H\) in ähnlichen und ähnlich liegenden Kegelschnitten, deren Mittelpuncte \(a\), \(m\) mit dem Mittelpuncte \(M\) dieser Fläche in einer Geraden liegen. Nun besteht der Schnitt der Ebene \(E\) aus den beiden Geraden \(A\), \(bc\), welche als eine Hyperbel anzusehen sind, deren Mittelpunct \(a\) ist. Daher wird auch der Schnitt der anderen Ebene \(E_1\) eine Hyperbel \(h\) sein, deren Asymptoten \(md\), \(md_1\) mit den Geraden \(A\), \(bc\) parallel sind, und deren Mittelpunct \(m\) mit den Puncten \(a\), \(M\) in einer Geraden liegt.

4) Legt man daher durch den Punct \(M\) zwei Ebenen, die eine durch die Gerade \(A\) und die andere durch die Gerade \(bc\), so schneiden dieselben die Ebene \(E_1\) in den Asymptoten \(md\), \(md_1\) der genannten Hyperbel \(h\). Sind ferner \(b_1\), \(c_1\) die Durchschnittspuncte der Ebene \(E_1\) und der Geraden \(B\), \(C\), so liegen dieselben nothwendiger Weise in der Peripherie der genannten Hyperbel \(h\). Demnach kennt man die Asymptoten \(md\), \(md_1\) und zwei Puncte \(b_1\), \(c_1\) der genannten Hyperbel \(h\), und es handelt sich nunmehr darum, diejenigen beiden Puncte \(\alpha\), \(\beta\) zu finden, in welchen dieselbe von der Geraden \(D\) geschnitten wird.

5) Zieht man zu diesem Endzweck, z. B. durch den Punct \(b_1\) die Gerade \(pq\) parallel mit \(D\), d. i. mit \(dd_1\), so ist nach einer bekannten Eigenschaft der Hyperbel
\[pb_1.b_1q=d\alpha.\alpha d_1=d\beta.\beta d_1.\]
Um hiernach die gesuchten Puncte \(\alpha\), \(\beta\) zu finden, beschreibe man um \(dd_1\) als Durchmesser den Kreis \(\mu\), d. i. \(dp_1q_1d_1\), trage in diesen die Sehne \(p_1q_1\) gleich \(pq\) ein und nehme \(p_1b_2\) gleich \(pb_1\), so ist vermöge der Potenz des Kreises
\[p_1b_2.b_2q_1=\delta b_2.b_2\delta_1.\]
Man nehme daher ferner
\[\mu\alpha=\mu\beta=\mu b_2,\]
so sind \(\alpha\), \(\beta\) die beiden gesuchten Puncte, in welchen die Gerade \(D\) die Hyperbel \(h\) und folglich auch das Hyperboloïd \(H\) schneidet.

\NFolio{S1}{154}6) Legt man nun endlich durch jeden der beiden Puncte \(\alpha\), \(\beta\) eine Gerade \(A_1\), \(B_1\), welche z. B. die beiden Geraden \(A\), \(B\) schneidet (III), so wird jede derselben nothwendiger Weise auch die Gerade \(C\) schneiden, und somit der vorgelegten Aufgabe Genüge thun.

Wäre die Gerade \(dd_1\) kleiner als \(pq\), so müsste man in (5) um den Durchmesser \(pq\), anstatt \(dd_1\), einen Kreis beschreiben, und alsdann fände man durch eine ähnliche Construction die beiden gesuchten Puncte \(\alpha\), \(\beta\).

\selectlanguage{german}\frenchspacing
\UnitStart{I11}{No. 11}{11. Vorgelegte Lehrsätze (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~287--292}
\PaperTitle{\NFolio{S1}{157}Vorgelegte Lehrsätze.}
\SecKey{I11-s1}1. \Sp{Lehrsatz}. „\Sp{Sind irgend zwei in einer Ebene liegende Dreiecke so beschaffen, dass, wenn aus den Ecken des einen auf die Seiten des anderen, in irgend einer Ordnung genommen, Lothe gefällt werden, diese drei Lothe einander in irgend einem Puncte treffen, so treffen auch diejenigen drei Lothe, welche in entsprechender Ordnung aus den Ecken des zweiten Dreiecks auf die Seiten des ersteren gefällt werden, einander allemal in irgend einem Puncte.}“ Oder:

I) „Fällt man aus einem willkürlichen Puncte \(D\) (\Go{or-fig-I11.1}{Fig. 1}) in der Ebene eines Dreiecks \(ABC\) auf die Seiten des letzteren Lothe \(Da\), \(Db\), \(Dc\), nimmt in diesen Lothen drei beliebige Puncte \(a\), \(b\), \(c\) als Ecken eines anderen Dreiecks \(abc\) an, und fällt auf dessen Seiten aus den Ecken des gegebenen Dreiecks, in gehöriger Ordnung genommen, Lothe \(Ad\), \(Bd\), \(Cd\), so treffen diese einander allemal in irgend einem Puncte \(d\).“ Und ferner:

\Figs{\OneFig{I11.1}{1}}
II) „Nimmt man ähnlicherweise ein drittes Dreieck \(a_1b_1c_1\) an, dessen Ecken in den nämlichen drei ersteren Lothen liegen, so wird demselben auf gleiche Weise ein Punct \(d_1\) entsprechen (I), und es liegen alsdann die drei Durchschnittspuncte der drei Paare entsprechender Seiten des zweiten und dritten Dreiecks, d. h. die Durchschnittspuncte \(\alpha\), \(\beta\), \(\gamma\) der Seitenpaare \(bc\) und \(b_1c_1\), \(ca\) und \(c_1a_1\), \(ab\) und \(a_1b_1\), allemal in irgend einer Geraden \(\alpha\beta\gamma\); und

III) diese Gerade \(\alpha\beta\gamma\) ist allemal zu derjenigen Geraden \(dd_1\), welche durch die beiden genannten Puncte \(d\), \(d_1\) geht, senkrecht.“

\SecKey{I11-s2}2. \Sp{Lehrsatz}. „\Sp{Haben irgend zwei sphärische Dreiecke, die in einerlei Kugelfläche liegen, solche gegenseitige Lage, dass,} \NFolio{S1}{158}\Sp{wenn man aus den Ecken des einen auf die Seiten des anderen, in irgend einer Ordnung genommen, Lothe fällt, diese Lothe einander in einem Puncte treffen, so treffen allemal auch diejenigen drei Lothe, welche man in entsprechender Ordnung aus den Ecken des zweiten Dreiecks auf die Seiten des ersteren fällt, einander in irgend einem Puncte.}“ Oder:

I) „Fällt man aus einem willkürlichen Puncte \(D\) der Kugelfläche auf die Seiten \(BC\), \(CA\), \(AB\) eines gegebenen sphärischen Dreiecks \(ABC\) sphärische Lothe \(Da\), \(Db\), \(Dc\), nimmt in diesen Lothen drei beliebige Puncte \(a\), \(b\), \(c\) als Ecken eines zweiten sphärischen Dreiecks \(abc\) an und fällt auf dessen Seiten \(bc\), \(ca\), \(ab\) aus den Ecken des ersteren Dreiecks, in gehöriger Ordnung genommen, sphärische Lothe \(Ad\), \(Bd\), \(Cd\), so treffen diese einander allemal in irgend einem Puncte \(d\).“ Und ferner:

II) „Einem dritten sphärischen Dreieck \(a_1b_1c_1\), dessen Ecken in den nämlichen drei ersteren Lothen \(Daa_1\), \(Dbb_1\), \(Dcc_1\) angenommen werden, wird ähnlicherweise ein Punct \(d_1\) entsprechen, und die drei Durchschnittspuncte \(\alpha\), \(\beta\), \(\gamma\) der drei einander entsprechenden Seiten-Paare, nämlich der Seiten-Paare \(bc\) und \(b_1c_1\), \(ca\) und \(c_1a_1\), \(ab\) und \(a_1b_1\) des zweiten und dritten Dreiecks liegen alsdann allemal in irgend einem Hauptkreise \(\alpha\beta\gamma\); und

III) dieser Hauptkreis \(\alpha\beta\gamma\) steht allemal auf demjenigen Hauptkreise \(dd_1\), welcher durch die beiden genannten Puncte \(d\), \(d_1\) geht, senkrecht.“

\SecKey{I11-s3}3. \Sp{Lehrsatz}. „\Sp{Haben irgend zwei} (irreguläre) \Sp{Tetraëder solche gegenseitige Lage, dass, wenn aus den Ecken des einen auf die Seitenebenen des anderen, in irgend einer Ordnung genommen, Lothe gefällt werden, diese vier Lothe einander in einem Puncte treffen, so treffen allemal auch diejenigen vier Lothe, welche man in entsprechender Ordnung aus den Ecken des zweiten Tetraëders auf die Seitenebenen des ersteren fällt, einander in irgend einem Puncte.}“ Oder:

I) „Fällt man aus einem willkürlich angenommenen Puncte \(E\) auf die Seitenebenen \(BCD\), \(CDA\), \(DAB\), \(ABC\) eines gegebenen Tetraëders \(ABCD\) Lothe \(Ea\), \(Eb\), \(Ec\), \(Ed\), nimmt in diesen Lothen vier beliebige Puncte \(a\), \(b\), \(c\), \(d\) als Ecken eines zweiten Tetraëders \(abcd\) an, und fällt auf dessen Seitenebenen \(bcd\), \(cda\), \(dab\), \(abc\) aus den Ecken \(A\), \(B\), \(C\), \(D\) des ersteren Tetraëders Lothe \(Ae\), \(Be\), \(Ce\), \(De\), so treffen diese einander allemal in irgend einem Puncte \(e\).“ Und ferner:

II) „Nimmt man in den vier ersteren Lothen ähnlicherweise vier andere Puncte \(a_1\), \(b_1\), \(c_1\), \(d_1\) als Ecken eines dritten Tetraëders an, so \NFolio{S1}{159}wird diesem in gleicher Beziehung ein Punct \(e_1\) entsprechen; und es liegen alsdann die vier Durchschnittslinien \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der vier Paare einander entsprechender Seitenebenen des zweiten und dritten Tetraëders, nämlich die Durchschnittslinien der vier Paare Seitenebenen \(bcd\) und \(b_1c_1d_1\), \(cda\) und \(c_1d_1a_1\), \(dab\) und \(d_1a_1b_1\), \(abc\) und \(a_1b_1c_1\), allemal in irgend einer Ebene \(\alpha\beta\gamma\delta\)\Fn{Siehe S. 3, \Go{or-I11-s2}{No. 2}.}; und

III) diese Ebene \(\alpha\beta\gamma\delta\) steht allemal auf derjenigen Geraden \(ee_1\), welche durch die beiden genannten Puncte \(e\), \(e_1\) geht, senkrecht.“

\SecKey{I11-s4}4. \Sp{Lehrsatz}. „Es sei irgend ein unregelmässiges Vieleck so beschaffen, dass sowohl ein Kreis \Sp{in}, als ein anderer Kreis \Sp{um} dasselbe beschrieben werden kann. Werden die Radien der Kreise durch \(r\), \(R\) und der Abstand ihrer Mittelpuncte von einander durch \(a\) bezeichnet, so hat man

I) für ein Dreieck (siehe 3. Aufgabe, S. 127),
\[R^{2}-a^{2}=2rR,\]

II) für ein Viereck
\[(R^{2}-a^{2})^{2}=2r^{2}(R^{2}+a^{2}),\tag{1}\]
oder
\[(R+r+a)(R+r-a)(R-r+a)(R-r-a)=r^{4},\tag{2}\]

III) für ein Fünfeck
\[r(R-a)=(R+a)\sqrt{(R-r+a)(R-r-a)}+(R+a)\sqrt{(R-r-a)2R},\]

IV) für ein Sechseck
\[3(R^{2}-a^{2})^{4}=4r^{2}(R^{2}+a^{2})(R^{2}-a^{2})^{2}+16r^{4}a^{2}R^{2},\]

V) für ein Achteck
\[\begin{gathered}8r^{2}[(R^{2}-a^{2})^{2}-r^{2}(R^{2}+a^{2})]\{(R^{2}+a^{2})[(R^{2}-a^{2})^{4}+4r^{4}a^{2}R^{2}]-8r^{2}a^{2}R^{2}(R^{2}-a^{2})^{2}\}\\=[(R^{2}-a^{2})^{4}-4r^{4}a^{2}R^{2}]^{2}.\text{“}\end{gathered}\]

\SecKey{I11-s5}5. \Sp{Lehrsatz}. Wenn irgend ein sphärisches Viereck so beschaffen ist, dass sowohl ein Kreis \Sp{in}, als ein anderer Kreis \Sp{um} dasselbe beschrieben werden kann, so hat man, wenn die sphärischen Radien der beiden Kreise durch \(r\), \(R\) und der sphärische Abstand ihrer Pole von einander durch \(a\) bezeichnet werden, folgende Gleichung:
\[[\cos^{2}(r+a)-\cos^{2}R][\cos^{2}(r-a)-\cos^{2}R]=\sin^{4}r\cos^{4}R,\tag{1}\]
oder
\[\sin(R+r+a)\sin(R+r-a)\sin(R-r+a)\sin(R-r-a)=\sin^{4}r\cos^{4}R.\tag{2}\]

\SecKey{I11-s6}\NFolio{S1}{160}6. \Sp{Lehrsatz}. Man stelle sich im Raume eine Ebene \(AB\) (\Go{or-fig-I11.2}{Fig. 2}) und irgend eine Kugel \(m\) vor. Der Radius dieser Kugel soll durch \(r\) und das Loth \(mA\) aus ihrem Mittelpuncte auf die Ebene durch \(h\) bezeichnet werden. Ferner sei \(m_1\) irgend eine Kugel, welche die Ebene und jene Kugel äusserlich berührt, so sind alsdann unendlich viele Kugeln denkbar, welche die Ebene und die beiden Kugeln \(m\), \(m_1\) zugleich berühren, wie z. B. die Kugeln \(\mu\), \(\mu_1\). Man denke sich nun eine Reihe solcher Kugeln \(\mu_1\), \(\mu_2\), \(\mu_3\ldots\mu_x\), welche einander der Ordnung nach berühren, und deren Anfangsglied \(\mu_1\) an beliebiger Stelle angenommen ist, so ist es möglich, dass, wenn diese Reihe im Ring herum fortgesetzt wird, bis man zu dem Anfangsgliede \(\mu_1\) zurückkommt, die letzte Kugel nicht nur die vorletzte, sondern zugleich auch die erste \(\mu_1\) berührt; und zwar hängt dieses Eintreffen lediglich von dem Verhältniss der beiden Grössen \(r\), \(h\) zu einander und durchaus nicht von der Grösse und Lage der Kugel \(m_1\) noch von der Lage des Anfangsgliedes \(\mu_1\) der Reihe ab. Nämlich die erste Kugel \(\mu_1\) der genannten Reihe wird allemal von
\[\begin{array}{rclcccl}\text{I)}&\text{der}&\text{dritten}&\mu_3&\text{berührt,}&\text{wenn}&h=5r,\\\text{II)}&\text{-}&\text{vierten}&\mu_4&\text{-}&\text{-}&h=3r,\\\text{III)}&\text{-}&\text{fünften}&\mu_5&\text{-}&\text{-}&h^{2}-4hr-16r^{2}=0,\\\text{IV)}&\text{-}&\text{sechsten}&\mu_6&\text{-}&\text{-}&h=r,\\\text{V)}&\text{-}&\text{achten}&\mu_8&\text{-}&\text{-}&h^{2}-6hr+r^{2}=0,\end{array}\]

\Figs{\OneFig{I11.2}{2}}
\Center{u. s. w.}
\SecKey{I11-s7}7. \Sp{Lehrsatz}. „Wenn von irgend vier Kugeln je zwei einander äusserlich berühren, so giebt es allemal zwei bestimmte andere Kugeln \(m\), \(M\), von denen jede jene vier berührt, und zwar berührt entweder \(\alpha\)) jede dieselben äusserlich, oder \(\beta\)) die eine berührt dieselben äusserlich und die andere einschliessend. Werden die Radien dieser beiden Kugeln \(m\), \(M\) durch \(r\), \(R\), und der Abstand ihrer Mittelpuncte von einander durch \(a\) bezeichnet, so hat man allemal
\[a^{2}=R^{2}+r^{2}+10rR,\tag{\(\alpha\)}\]
oder
\[a^{2}=R^{2}+r^{2}-10rR.\text{“}\tag{\(\beta\)}\]

\SecKey{I11-s8}8. \Sp{Lehrsatz}. „Sind \(r\), \(R\) die Radien und \(a\) der Abstand der Mittelpuncte zweier in einander liegender Kugeln \(m\), \(M\), und findet zwischen jenen drei Grössen die Gleichung
\[a^{2}=R^{2}+r^{2}-6rR\]
Statt, so lassen sich in dem Raume zwischen den beiden Kugelflächen auf willkürliche Weise 6 andere Kugeln so beschreiben, dass jede 4 der übrigen und zugleich jene beiden Kugeln \(m\), \(M\) berührt: d. h. denkt man \NFolio{S1}{161}sich an irgend einer Stelle in dem genannten Zwischenraum eine Kugel \(\mu\Sic{20}\), welche die Kugeln \(m\), \(M\) berührt, so lassen sich um dieselbe herum auf willkürliche Weise vier andere Kugeln \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\) legen, die einander der Ordnung nach berühren, und von denen jede die drei ersteren Kugeln \(m\), \(M\), \(\mu_1\) berührt, und alsdann ist allemal noch eine andere Kugel \(\mu_6\) möglich, welche die sechs Kugeln \(m\), \(M\), \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\) berührt.“

\SecKey{I11-s9}9. \Sp{Lehrsatz}. „Ist auf einer Kugelfläche eine beliebige Anzahl willkürlich liegender Puncte \(A\), \(B\), \(C\), \(\ldots\) gegeben, und soll auf derselben ein anderer Punct \(P\) so bestimmt werden, dass, wenn man die Cosinus der Hauptkreisbogen \(AP\), \(BP\), \(CP\), \(\ldots\), welche diesen Punct mit jenen Puncten verbinden, respective mit gegebenen Zahlen \(a\), \(b\), \(c\), \(\ldots\) multiplicirt, die Summe dieser Producte einer gegebenen Grösse \(K\) gleich sei, also dass
\[a\cos AP+b\cos BP+c\cos CP+\cdots=K\]
sei, so ist der Ort des Punctes \(P\) allemal die Peripherie irgend eines Kreises. Wird die Grösse \(K\) \Sp{kleiner} oder \Sp{grösser} angenommen, während die Puncte \(A\), \(B\), \(C\), \(\ldots\) fix und die Zahlen \(a\), \(b\), \(c\), \(\ldots\) constant bleiben, so bleibt auch der Pol des Ortskreises unveränderlich, d. h. die verschiedenen Ortskreise, die dadurch entstehen, sind alsdann alle mit einander parallel.“

\SecKey{I11-s10}10. \Sp{Lehrsatz}. „Ist im Raume irgend eine Anzahl \(n\) beliebiger Puncte gegeben, und ordnet man dieselben auf willkürliche Weise, zieht sodann aus dem ersten nach dem zweiten die Gerade \(A\); aus der Mitte der Geraden \(A\) nach dem dritten Puncte die Gerade \(B\); aus dem Puncte, welcher von der Geraden \(B\), von ihrem Anfange an gerechnet, das erste Drittel abschneidet, nach dem vierten Puncte die Gerade \(C\); aus dem Puncte, welcher von \(C\) das erste Viertel abschneidet, nach dem fünften Puncte die Gerade \(D\); aus dem Puncte, welcher von \(D\) das erste Fünftel abschneidet, nach dem sechsten Puncte die Gerade \(E\) u. s. w.; multiplicirt hierauf die Quadrate der genannten Geraden nach der Ordnung mit den Brüchen
\[\frac{1}{2},\quad\frac{2}{3},\quad\frac{3}{4},\quad\frac{4}{5},\quad\frac{5}{6},\quad\ldots\quad\frac{n-1}{n},\]
so hat die Summe aller dieser Producte, nämlich die Summe
\[\frac{1}{2}A^{2}+\frac{2}{3}B^{2}+\frac{3}{4}C^{2}+\frac{4}{5}D^{2}+\frac{5}{6}E^{2}+\cdots+\frac{n-1}{n}Z^{2}\]
allemal einerlei Grösse, in welcher beliebigen Ordnung man auch die gegebenen Puncte auf einander folgen lässt.“

\SecKey{I11-s11}11. \Sp{Lehrsatz}. „Sind \(a\), \(b\), \(c\), \(d\) die Seiten und \(e\), \(f\) die Diagonalen eines sphärischen Vierecks, und ist \(g\) derjenige Hauptkreisbogen, welcher die Mitten der beiden Diagonalen verbindet, so ist allemal
\[\cos a+\cos b+\cos c+\cos d=4\cos\frac{1}{2}e\cos\frac{1}{2}f\cos g.\text{“}\]

\NFolio{S1}{162}(Beim geradlinigen Viereck hat man bekanntlich die entsprechende Gleichung
\[a^{2}+b^{2}+c^{2}+d^{2}=e^{2}+f^{2}+4g^{2}.)\]

\SecKey{I11-s12}12. \Sp{Lehrsatz}. „Sind im Raume irgend zwei fixe Gerade gegeben, und lässt man zwei Ebenen, welche zu einander senkrecht sind, sich so bewegen, dass jede fortwährend durch eine jener Geraden geht, so beschreibt die Durchschnittslinie der beiden Ebenen ein \Sp{einfaches Hyperboloïd}, in welchem zugleich auch jene beiden Geraden liegen, \Sp{und welches von jeder Ebene, die zu einer dieser Geraden senkrecht ist, in einem Kreise geschnitten wird.}“

\selectlanguage{german}\frenchspacing
\UnitStart{I12}{No. 12}{12. Zu einer Aufgabe in Crelle’s Journal (1828)}
\Source{\emph{J.~reine angew. Math.} 3 (1828), pp.~201--204}
\PaperTitle{\NFolio{S1}{165}Bemerkungen zu einer Aufgabe in Crelle's Journal Band III. S. 197--198.}
Herr \Name{Clausen} behandelt in \Name{Crelle}'s Journal Band III. S. 197--198 folgende Aufgabe:

1) „In einem Dreieck \(ABC\) (\Go{or-fig-I12.1}{Fig. 1}) sei
\[AF=k.AB,\quad BD=k.BC,\quad CE=k.CA,\]
man soll den Inhalt der verschiedenen, durch die Durchschnitte der Linien \(AD\), \(BE\), \(CF\) entstandenen Dreiecke (und Vierecke) finden“.

\Figs{\OneFig{I12.1}{1}}
Diese Aufgabe gehört zu einer Abtheilung von Elementar-Aufgaben, welche die \Name{Pestalozzi}'sche Schule wegen mancherlei pädagogischer Vorzüge sehr in Betracht zog, und die besonders der Director der Gewerbschule zu Berlin, Herr \Name{Kloeden}, sehr ausgebildet hat und bei seinem Unterricht mit dem besten Erfolg ausübt. Nach dieser Elementarübung wird die obige Aufgabe ohne Hülfe trigonometrischer Functionen gelöst; auch kann sie allgemeiner gestellt werden, so dass die obige nur als ein einzelner Fall erscheint, nämlich wie folgt:

2) „Es seien die Seiten des gegebenen Dreiecks \(ABC\) (\Go{or-fig-I12.1}{Fig. 1}) auf irgend eine Weise getheilt, z. B. so, dass
\[AF=\alpha.AB;\quad BD=\beta.BC;\quad CE=\gamma.CA,\]
man soll den Flächeninhalt eines jeden der sieben Stücke angeben, in welche das Dreieck durch die drei Geraden \(AD\), \(BE\), \(CF\) getheilt wird.“

Ist die Gerade \(EG\) mit \(AB\) parallel, so ist
\[CE:CA=EG:AF,\]
also
\[EG=\gamma.AF=\gamma\frac{\alpha}{1-\alpha}BF,\]
und da aus denselben Gründen
\[EG:BF=EH:HB,\]
so ist eben so
\[EH=\gamma\frac{\alpha}{1-\alpha}HB,\] \NFolio{S1}{166}und daher
\[EB = EH+HB = \left(1+\gamma\frac{\alpha}{1-\alpha}\right)HB = \frac{1-\alpha+\alpha\gamma}{1-\alpha}HB,\]
folglich
\[\frac{EH}{EB} = \frac{\alpha\gamma}{1-\alpha+\alpha\gamma},\]
und da die Dreiecke \(c\) und \(CEB\) sich wie ihre Grundlinien \(EH\), \(EB\) verhalten, so ist
\[c = \frac{\alpha\gamma}{1-\alpha+\alpha\gamma}CEB.\]

Wird nun der Inhalt des gegebenen Dreiecks durch \(\triangle\) dargestellt, so ist
\[CEB = \gamma.\triangle,\]
daher wird
\[c = \frac{\alpha\gamma^{2}}{1-\alpha+\alpha\gamma}\triangle, \tag{1}\]
und vermöge der Analogie hat man eben so
\[b = \frac{\gamma\beta^{2}}{1-\gamma+\gamma\beta}\triangle, \tag{2}\]
\[a = \frac{\beta\alpha^{2}}{1-\beta+\beta\alpha}\triangle. \tag{3}\]

Da z. B. das Viereck
\[d = AFC-c-a,\]
so hat man ferner, (weil \(AFC\) gleich \(\alpha\triangle\)),
\[d = \alpha\left(1-\frac{\gamma^{2}}{1-\alpha+\alpha\gamma}-\frac{\beta\alpha}{1-\beta+\beta\alpha}\right)\triangle, \tag{4}\]
desgleichen
\[e = \beta\left(1-\frac{\alpha^{2}}{1-\beta+\beta\alpha}-\frac{\gamma\beta}{1-\gamma+\gamma\beta}\right)\triangle, \tag{5}\]
\[f = \gamma\left(1-\frac{\beta^{2}}{1-\gamma+\gamma\beta}-\frac{\alpha\gamma}{1-\alpha+\alpha\gamma}\right)\triangle. \tag{6}\]

Endlich ist das Dreieck
\[g = \triangle-AFC-BDA-CEB+a+b+c,\]
daher wird
\[\left\{\begin{aligned} g &= \left(1-\alpha-\beta-\gamma+\frac{\beta\alpha^{2}}{1-\beta+\beta\alpha}+\frac{\gamma\beta^{2}}{1-\gamma+\gamma\beta}+\frac{\alpha\gamma^{2}}{1-\alpha+\alpha\gamma}\right)\triangle \\ &= \left(1-\frac{(1-\alpha)\gamma}{1-\alpha+\alpha\gamma}-\frac{(1-\beta)\alpha}{1-\beta+\alpha\beta}-\frac{(1-\gamma)\beta}{1-\gamma+\beta\gamma}\right)\triangle. \end{aligned}\right. \tag{7}\]

Schneiden die drei Geraden \(AD\), \(BE\), \(CF\) einander in einem Puncte, so ist \(g = 0\), und für diesen Fall hat man also die Bedingungsgleichung
\[\frac{(1-\alpha)\gamma}{1-\alpha+\alpha\gamma}+\frac{(1-\beta)\alpha}{1-\beta+\alpha\beta}+\frac{(1-\gamma)\beta}{1-\gamma+\beta\gamma} = 1, \tag{8}\] \NFolio{S1}{167}oder auch
\[\alpha\beta\gamma = (1-\alpha)(1-\beta)(1-\gamma). \tag{9}\]

3) Der angeführte Satz entspringt aus dem vorstehenden, wenn man
\[\alpha = \beta = \gamma\]
setzt. Für diesen besonderen Fall hat man
\[a = b = c = \frac{\alpha^{3}}{1-\alpha+\alpha^{2}}\triangle \quad ((1), (2), (3)), \tag{10}\]
\[d = e = f = \frac{\alpha(1-\alpha-\alpha^{2})}{1-\alpha+\alpha^{2}}\triangle \quad ((4), (5), (6)), \tag{11}\]
\[\left\{\begin{aligned} g &= \left(1-3\alpha+3\frac{\alpha^{3}}{1-\alpha+\alpha^{2}}\right)\triangle \quad (7) \\ &= \frac{1-4\alpha+4\alpha^{2}}{1-\alpha+\alpha^{2}}\triangle. \end{aligned}\right. \tag{12}\]

\ShortRule
4) Neulich wurden im XVIII. Bande der \emph{Annales de Mathématiques} des Herrn \Name{Gergonne} einige Aufgaben untersucht, welche den vorstehenden ähnlich sind, sich eben so leicht lösen lassen, und aus denen ich die vorzüglichsten Resultate hierher setzen will.

Wenn man nämlich im Innern eines Dreiecks mit dessen Seiten drei Geraden parallel zieht\Fn{Zöge man drei Geraden, statt parallel mit den Seiten, so, dass sie die Seiten in irgend gegebenen Verhältnissen schnitten, so würde dieser Fall den gegenwärtigen und den obigen als besondere Fälle in sich enthalten und nach Art des letzteren leicht gelöst werden können.}, so dass die Fläche desselben in sieben Stücke getheilt wird, nämlich in ein dem gegebenen ähnliches und ähnlich liegendes Dreieck \(\triangle\), in drei Parallelogramme \(a\), \(b\), \(c\) und in drei, diesen respective gegenüberliegende Paralleltrapeze \(\alpha\), \(\beta\), \(\gamma\), so findet Herr \Name{Vallès} folgende Gleichungen:
\[\left\{\begin{aligned} a &= 2(\sqrt{\triangle+\beta}-\sqrt{\triangle})(\sqrt{\triangle+\gamma}-\sqrt{\triangle}), \\ b &= 2(\sqrt{\triangle+\gamma}-\sqrt{\triangle})(\sqrt{\triangle+\alpha}-\sqrt{\triangle}), \\ c &= 2(\sqrt{\triangle+\alpha}-\sqrt{\triangle})(\sqrt{\triangle+\beta}-\sqrt{\triangle}), \end{aligned}\right. \tag{1}\]
\[\left\{\begin{aligned} 2a\alpha &= bc+2\sqrt{2abc\triangle}, \\ 2b\beta &= ca+2\sqrt{2abc\triangle}, \\ 2c\gamma &= ab+2\sqrt{2abc\triangle}, \end{aligned}\right. \tag{2}\]
\[4(\sqrt{\triangle+\alpha}-\sqrt{\triangle})(\sqrt{\triangle+\beta}-\sqrt{\triangle})(\sqrt{\triangle+\gamma}-\sqrt{\triangle}) = \sqrt{2abc}, \tag{3}\]
\[a(\sqrt{\triangle+\alpha}-\sqrt{\triangle}) = b(\sqrt{\triangle+\beta}-\sqrt{\triangle}) = c(\sqrt{\triangle+\gamma}-\sqrt{\triangle}\Sic{21}, \tag{4}\]
\[2a\alpha-bc = 2b\beta-ca = 2c\gamma-ab. \tag{5}\]

\NFolio{S1}{168}Setzt man \(\triangle\) gleich \(0\), d. h. nimmt man an, die drei Geraden schneiden einander in einem Puncte, so hat man z. B.
\[a^{2} = 4\beta\gamma; \quad b^{2} = 4\gamma\alpha; \quad c^{2} = 4\alpha\beta, \tag{6}\]
\[abc = 8\alpha\beta\gamma. \tag{7}\]

Wenn man ähnlicher Weise im Innern einer dreiseitigen Pyramide mit deren Seitenflächen vier Ebenen parallel legt, so dass die Pyramide in 14\Sic{22} Theile getheilt wird, nämlich 1) in eine der gegebenen ähnliche und ähnlich liegende Pyramide \(p\); 2) in vier Parallelepipeden \(a\), \(b\), \(c\), \(d\); 3) in vier den letzteren respective gegenüberliegende, mit ihren Grundflächen parallel abgestumpfte dreiseitige Pyramiden \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); und endlich 4) in sechs abgestumpfte Parallelepipeden, welche rücksichtlich ihrer Lage zwischen den Parallelepipeden (2) durch \([ab]\), \([ac]\), \([ad]\), \([bc]\), \([bd]\), \([cd]\) bezeichnet werden sollen; so hat man
\[\left\{\begin{aligned} & a = 6(\sqrt[3]{p+\beta}-\sqrt[3]{p})(\sqrt[3]{p+\gamma}-\sqrt[3]{p})(\sqrt[3]{p+\delta}-\sqrt[3]{p}), \\ & \text{für } b, c, d \text{ analog.} \end{aligned}\right. \tag{I}\]
\[\left\{\begin{aligned} & [ab] = 3(\sqrt[3]{p+\gamma}-\sqrt[3]{p})(\sqrt[3]{p+\delta}-\sqrt[3]{p})(\sqrt[3]{p+\gamma}+\sqrt[3]{p+\delta}), \\ & \text{für } [ac], [ad], \ldots \text{ analog.} \end{aligned}\right. \tag{II}\]
\[\left\{\begin{aligned} & 12a^{2}\alpha = 2bcd+6\sqrt[3]{6a^{2}b^{2}c^{2}d^{2}p}+6a\sqrt[3]{36abcdp^{2}}, \\ & \text{für } \beta, \gamma, \delta \text{ analog. Danach findet man } \alpha, \beta, \gamma, \delta. \end{aligned}\right. \tag{III}\]
\[\left\{\begin{aligned} & 2ab[cd] = cd(a+b)+2\sqrt[3]{6a^{2}b^{2}c^{2}d^{2}p}, \\ & \text{für } [ab], [ac], \ldots \text{ analog.} \end{aligned}\right. \tag{IV}\]
\[\left\{\begin{aligned} & 36(\sqrt[3]{p+\alpha}-\sqrt[3]{p})(\sqrt[3]{p+\beta}-\sqrt[3]{p})(\sqrt[3]{p+\gamma}-\sqrt[3]{p})(\sqrt[3]{p+\delta}-\sqrt[3]{p}) \\ & \quad = \sqrt[3]{36abcd}. \end{aligned}\right. \tag{V}\]
\[\left\{\begin{aligned} & a(\sqrt[3]{p+\alpha}-\sqrt[3]{p}) = b(\sqrt[3]{p+\beta}-\sqrt[3]{p}) = c(\sqrt[3]{p+\gamma}-\sqrt[3]{p}) \\ & \quad = d(\sqrt[3]{p+\delta}-\sqrt[3]{p}). \end{aligned}\right. \tag{VI}\]
\[ab[cd]+cd[ab] = ac[bd]+bd[ac] = ad[bc]+bc[ad]. \tag{VII}\]

Setzt man \(p\) gleich \(0\), d. h. nimmt man an, die vier genannten Ebenen schneiden einander in einem Puncte, wodurch sich \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) in Pyramiden verwandeln, die der gegebenen ähnlich sind, so hat man z. B.
\[a^{3} = 216\beta\gamma\delta; \quad b^{3} = 216\alpha\gamma\delta; \quad c^{3} = 216\alpha\beta\delta; \quad d^{3} = 216\alpha\beta\gamma. \tag{VIII}\]
\[[ab] = 3(\sqrt[3]{\gamma}+\sqrt[3]{\delta})\sqrt[3]{\gamma\delta}, \quad \text{für die übrigen analog.} \tag{IX}\]
\[abcd = 1296\alpha\beta\gamma\delta. \tag{X}\]
\[6a^{2}\alpha = bcd; \quad 6b^{2}\beta = acd; \quad \text{etc.} \tag{XI}\]
\[a^{3}\alpha = b^{3}\beta = c^{3}\gamma = d^{3}\delta. \tag{XII}\]

\selectlanguage{german}\frenchspacing
\UnitStart{I13}{No. 13}{13. Zu einem Aufsatze in Crelle’s Journal (1828)}
\Source{\emph{J.~reine angew. Math.} 3 (1828), pp.~205--206}
\PaperTitle{\NFolio{S1}{171}Bemerkungen zu einem Aufsatze in Crelle's Journal Band III. S. 199--200.}
Ein Ungenannter hat in \Name{Crelle}'s Journal Band III. S. 199--200 folgenden Satz bewiesen:

„\Sp{Alle Flächen der zweiten Ordnung, welche durch sieben Eckpuncte eines von sechs Ebenen begrenzten achteckigen Körpers} (\emph{Hexaëdre-Octogone}) \Sp{gehen, gehen auch durch den achten Eckpunct dieses Körpers.}“

Aus diesem Satze schliesst man folgenden analogen Satz, nämlich:

„\Sp{Dass jede Fläche zweiter Ordnung, welche sieben Seitenflächen eines von acht Ebenen begrenzten sechseckigen Körpers berührt, auch zugleich die achte Seitenfläche berühre.}“

Denn nach einer gewissen Regel, welche die französischen Geometer „\emph{théorie des polaires réciproques}“ nennen, (von der ich an einem anderen Orte handeln werde), und nach welcher die Dualität solcher Sätze erschlossen wird, folgt auch dieser Satz unmittelbar aus jenem. Der gegenwärtige kann aber auch ausserdem, wie folgt, aus jenem hergeleitet werden.

In jeder Ecke des genannten Körpers stossen vier Seitenflächen zusammen. Die in irgend einer Ecke zusammenstossenden Seitenflächen sollen der Ordnung nach durch \(A_1\), \(A_2\), \(A_3\), \(A_4\), und die ihnen gegenüberliegenden Seitenflächen durch \(A_5\), \(A_6\), \(A_7\), \(A_8\) bezeichnet werden. Die Ecken des Körpers lassen sich dadurch, mit Rücksicht auf die Seitenflächen, die darin zusammenstossen, durch \(E(1234)\), \(E(1278)\), \(E(2358)\), \(E(3465)\), \(E(4176)\), \(E(5678)\) bezeichnen. Endlich sollen die Puncte, in welchen irgend eine Fläche \(F\) zweiter Ordnung z. B. die sieben Seitenflächen \(A_1\), \(A_2\), \(A_3\), \(A_4\), \(A_5\), \(A_6\), \(A_7\) berührt, \(p_1\), \(p_2\), \(p_3\), \(p_4\), \(p_5\), \(p_6\), \(p_7\) heissen.

Man weiss, dass die Berührungspuncte aller Ebenen, welche durch einen und denselben Punct gehen und eine Fläche zweiter Ordnung berühren, auf die Peripherie eines Kegelschnitts beschränkt sind, und dass \NFolio{S1}{172}umgekehrt alle Ebenen, deren Berührungspuncte mit einer Fläche zweiter Ordnung auf einen Kegelschnitt beschränkt sind, einander in einem und demselben Puncte schneiden.

Daher folgt also, dass vermöge der Ecken \(E(1234)\), \(E(3465)\), \(E(4176)\), sowohl die vier Puncte \(p_1\), \(p_2\), \(p_3\), \(p_4\), als \(p_3\), \(p_4\), \(p_6\), \(p_5\), als \(p_4\), \(p_1\), \(p_7\), \(p_6\) in einer Ebene (in einem ebenen Schnitt der Fläche \(F\)) liegen; und daher giebt es nach dem oben erwähnten Satze noch einen bestimmten achten Punct \(p_8\), welcher ebenfalls in der Fläche \(F\) liegt, und zwar so, dass er sowohl mit den drei Puncten \(p_1\), \(p_2\), \(p_7\), als \(p_2\), \(p_3\), \(p_5\), als \(p_5\), \(p_6\), \(p_7\) in einem ebenen Schnitt der Fläche liegt. Aus dem Letzteren folgt ferner nach dem vorstehenden Hülfssatze, dass die in \(p_8\) an die Fläche \(F\) gelegte Berührungsebene sowohl durch den Durchschnittspunct der drei Ebenen \(A_1\), \(A_2\), \(A_7\), als \(A_2\), \(A_3\), \(A_5\), als \(A_5\), \(A_6\), \(A_7\) gehen muss, d. h. dass sie durch die Ecken \(E(1278)\), \(E(2358)\), \(E(5678)\) gehen muss, folglich fällt sie mit der Seitenfläche \(A_8\) zusammen, und folglich wird auch diese Seitenfläche \(A_8\) von der Fläche \(F\) berührt, w. z. b. w.

Ich erwähne bei dieser Gelegenheit noch folgender zwei interessanten Sätze, welche Herr \Name{Bobillier} im XVII. Bande der mathematischen Annalen des Herrn \Name{Gergonne} durch eine sehr einfache und geschickt geführte Rechnung bewiesen hat, nämlich:

I. „\Sp{Die Mittelpuncte aller Flächen zweiter Ordnung, welche sieben gegebene Ebenen berühren, liegen in einer bestimmten Ebene.}“

II. „\Sp{Die Mittelpuncte aller Flächen zweiter Ordnung, welche acht gegebene Ebenen berühren, liegen in einer bestimmten Geraden.}“

In einer späteren Abhandlung desselben Verfassers (Bd. XVIII. S. 253) fliessen diese Sätze als sehr specielle Fälle aus allgemeineren Sätzen über algebraische Flächen aller Ordnungen. Den Untersuchungen des Herrn \Name{Bobillier} geht ein Mémoire von Herrn \Name{Gergonne}, betitelt: „\emph{Recherches sur quelques lois générales qui régissent les lignes et surfaces algébriques de tous les ordres}“ voran (Bd. XVII. S. 214 und 229). Diese Arbeiten sind ihrer Allgemeinheit und Einfachheit wegen in Beziehung auf geschickte analytische Behandlung geometrischer Gegenstände von grossem Interesse, und verdienen deshalb besondere Berücksichtigung.

\selectlanguage{german}\frenchspacing
\UnitStart{I14}{No. 14}{14. Vorgelegte Aufgaben und Lehrsätze (1828)}
\Source{\emph{J.~reine angew. Math.} 3 (1828), pp.~207--212}
\PaperTitle{\NFolio{S1}{175}Vorgelegte Aufgaben und Lehrsätze.}
\SecKey{I14-s1}1. \Sp{Lehrsatz.} Setzt man zur Abkürzung
\[z(z+1)(z+2)\ldots(z+r-1) = z^{r|1},\]
so hat man für die Summe gleich hoher Potenzen der natürlichen Zahlen folgende Ausdrücke\Fn{Der Herr Professor \Name{Schweins} giebt in seiner Analysis \Sp{elf} verschiedene Summirungsweisen dieser Reihe; auch die vorliegende Summirungsweise gewinnt man nach der daselbst von dem genialen Verfasser angewandten sehr allgemeinen Summirungsmethode.}:
\[\left\{\begin{aligned} & \quad 1^{2n+1}+2^{2n+1}+3^{2n+1}+\cdots+x^{2n+1} = {}^{1}\Sigma x^{2n+1} \\ & = \frac{1}{2n+2}(x-n)^{2n+2|1}+\frac{1}{2n}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n|1} \\ & +\frac{1}{2n-2}[1^{2}.1^{2}+1^{2}.2^{2}+1^{2}.3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n-2|1} \\ & +\frac{1}{2n-4}[1^{2}.1^{2}.1^{2}+1^{2}.1^{2}.2^{2}+\cdots+(n-2)^{2}(n-2)^{2}(n-2)^{2}](x-n+3)^{2n-4|1} \\ & + \cdots \\ & +\frac{1}{4}[(1^{2})^{n-1}+(1^{2})^{n-2}.(2^{2})^{1}+(1^{2})^{n-3}(2^{2})^{2}+\cdots+(2^{2})^{n-1}](x-1)^{4|1}+\frac{1}{2}(1^{2})^{n}x^{2|1}; \end{aligned}\right. \tag{I}\]
und
\[\left\{\begin{aligned} & \quad 1^{2n+2}+2^{2n+2}+3^{2n+2}+\cdots+x^{2n+2} = {}^{1}\Sigma x^{2n+2} \\ & = \frac{2x+1}{2}\left\{\frac{1}{2n+3}(x-n)^{2n+2|1}+\frac{1}{2n+1}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n|1}\right. \\ & \quad +\frac{1}{2n-1}[1^{2}.1^{2}+1^{2}.2^{2}+1^{2}.3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n-2|1} \\ & \quad + \cdots \\ & \quad +\frac{1}{5}[(1^{2})^{n-1}+(1^{2})^{n-2}(2^{2})^{1}+(1^{2})^{n-3}(2^{2})^{2}+\cdots+(2^{2})^{n-1}](x-1)^{4|1} \\ & \quad \left.+\frac{1}{3}(1^{2})^{n}(x)^{2|1}\right\}. \end{aligned}\right. \tag{II}\]

\NFolio{S1}{176}Leitet man von den gegebenen Reihen (I) und (II) neue Summenreihen ab, so hat man für die Summe der \(r^{\text{ten}}\) abgeleiteten Reihe:
\[\left\{\begin{aligned} & \quad {}^{r}\Sigma x^{2n+1} \\ & = \frac{1}{(2n+2)^{r|1}}(x-n)^{2n+r+1|1}+\frac{1}{(2n)^{r|1}}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n+r-1|1} \\ & +\frac{1}{(2n-2)^{r|1}}[1^{2}.1^{2}+1^{2}.2^{2}+1^{2}.3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n+r-3|1} \\ & + \cdots \\ & +\frac{1}{(4)^{r|1}}[(1^{2})^{n-1}+(1^{2})^{n-2}.(2^{2})^{1}+\cdots+(2^{2})^{n-1}](x-1)^{r+3|1}+\frac{1}{(2)^{r|1}}(1^{2})^{n}x^{r+1|1}; \end{aligned}\right. \tag{III}\]
und
\[\left\{\begin{aligned} & \quad {}^{r}\Sigma x^{2n+2} \\ & = \frac{2x+r}{2}\left\{\frac{1}{(2n+3)^{r|1}}(x-n)^{2n+r+1|1}+\frac{1}{(2n+1)^{r|1}}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n+r-1|1}\right. \\ & +\frac{1}{(2n-1)^{r|1}}[1^{2}.1^{2}+1^{2}.2^{2}+1^{2}.3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n+r-3|1} \\ & + \cdots \\ & \left.+\frac{1}{(5)^{r|1}}[(1^{2})^{n-1}+(1^{2})^{n-2}.(2^{2})^{1}+\cdots+(2^{2})^{n-1}](x-1)^{r+3|1}+\frac{1}{(3)^{r|1}}(1^{2})^{n}x^{r+1|1}\right\}. \end{aligned}\right. \tag{IV}\]

Die Grössen \(n\), \(r\) sind als ganze positive Zahlen vorausgesetzt.

\SecKey{I14-s2}2. \Sp{Lehrsatz.} „Zieht man in einem gegebenen Kreise Sehnen, die sämmtlich parallel sind, beschreibt über jeder, als Durchmesser genommen, einen Kreis, so wird jeder von diesen Kreisen, (wozu auch der gegebene gehört), von einer bestimmten Ellipse eingeschlossen und in zwei Puncten berührt. Die Ellipse hat den mit den genannten Sehnen parallelen Durchmesser \(AB\) des gegebenen Kreises zur kleinen Axe, deren Quadrat gerade die Hälfte des Quadrats der grossen Axe ist. Diejenigen Kreise jedoch, deren Durchmesser kleiner sind als \(AB\sqrt{\frac{1}{2}}\), liegen innerhalb der Ellipse, ohne von ihr berührt zu werden.“

\SecKey{I14-s3}3. \Sp{Lehrsatz.} „Zieht man irgend eine Gerade \(AB\), welche ein Paar gegenüber liegender Kanten einer gegebenen dreiseitigen Pyramide schneidet, und legt durch irgend einen Punct \(P\) dieser Geraden \(AB\) zwei andere Geraden \(CD\), \(EF\), welche respective die beiden übrigen gegenüber stehenden Kantenpaare schneiden, so geht die Ebene der letzteren Geraden \(CD\), \(EF\) beständig durch eine bestimmte Gerade \(A_1B_1\), welche ebenfalls das erste Kantenpaar schneidet, der Punct \(P\) mag sich in der fixen Geraden \(AB\) bewegen, wie man will“; und ferner: „Legt man durch \(AB\) irgend eine Ebene, deren Durchschnittspuncte mit dem zweiten und dritten Kantenpaar \(C_1\), \(D_1\) und \(E_1\), \(F_1\) heissen mögen, so fällt der Durchschnittspunct der Geraden \(C_1D_1\), \(E_1F_1\) beständig in die Gerade \(A_1B_1\), die Ebene mag sich um die fixe Gerade \(AB\) drehen, wie man will.“

\SecKey{I14-s4}\NFolio{S1}{177}4. \Sp{Lehrsatz.} „Nimmt man in der Peripherie eines Kegelschnitts irgend sechs beliebige Puncte \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) (\Go{or-fig-I14.1}{Fig. 1}) an, so können sie auf drei Arten als drei und drei einander gegenüberliegend betrachtet werden, nämlich \(A\), \(B\), \(C\) und \(F\), \(E\), \(D\); \(B\), \(C\), \(D\) und \(A\), \(F\), \(E\); \(C\), \(D\), \(E\) und \(B\), \(A\), \(F\). In jedem Falle bestimmen sie, paarweise genommen, wie sie einander gegenüber liegen, drei Vierecke, z. B. im ersten Falle \(ABEF\), \(ACDF\), \(BCDE\). Die Durchschnittspuncte (\(G\), \(H\), \(I\)) der Diagonalen dieser drei Vierecke liegen in einer Geraden (\(GHI\)), und die auf diese Weise entstehenden drei Geraden \(GHI\), \(KLM\), \(NOP\) schneiden einander in einem einzigen Puncte \(Q\).“

\Figs{\OneFig{I14.1}{1}}
Dieser Satz ist nur ein Theil eines umfassenderen Satzes.

\SecKey{I14-s5}5. \Sp{Lehrsatz.} Zieht man in einem convexen Vieleck alle möglichen Diagonalen und verlängert alle Seiten, so dass alle diese Geraden wo möglich einander paarweise schneiden, so entstehen im Allgemeinen innerhalb des Vielecks gerade halb so viele Durchschnittspuncte als ausserhalb. Z. B. beim 20Eck innerhalb 4845 und ausserhalb 9690.

\SecKey{I14-s6}6. \Sp{Lehrsatz.} Bekanntlich können die Seiten eines Dreiecks oder ihre Verlängerungen von vier Kreisen berührt werden. Ist das Dreieck ein rechtwinkliges, so ist der Radius des Kreises über der Hypotenuse so gross als die Summe der Radien der drei übrigen Kreise; und ferner: bei dem bekannten Pythagoräischen Dreieck, dessen Seiten, durch irgend eine Längeneinheit gemessen, 3, 4, 5 sind, sind die Radien jener Kreise, durch die nämliche Einheit gemessen, 1, 2, 3, 6.

\SecKey{I14-s7}7. \Sp{Lehrsatz.} Sind \(A\), \(B\), \(C\) diejenigen drei Kreise, von denen jeder eine Seite eines gegebenen Dreiecks und die Verlängerungen der beiden übrigen (Seiten) berührt, und beschreibt man drei andere Kreise \(a\), \(b\), \(c\) so, dass jeder zwei der drei ersteren äusserlich und den dritten innerlich (einschliessend) berührt, so schneiden die drei letzteren einander in einem bestimmten Puncte \(P\), und die Geraden, welche diesen Punct mit den Mittelpuncten der drei ersteren Kreise verbinden, sind respective zu den Seiten des Dreiecks senkrecht.

\SecKey{I14-s8}8. \Sp{Lehrsatz.} Sind \(A\), \(B\), \(C\), \(D\) diejenigen vier Kugeln, von denen jede eine Seitenfläche einer gegebenen dreiseitigen Pyramide und die Verlängerungen der drei übrigen berührt, und beschreibt man vier andere Kugeln \(a\), \(b\), \(c\), \(d\) so, dass jede drei der vier ersteren äusserlich und die vierte innerlich berührt, so schneiden die vier letzteren einander in einem bestimmten Puncte \(P\), und die Geraden, welche diesen Punct mit den Mittelpuncten der vier ersteren Kugeln (\(A\), \(B\), \(C\), \(D\)) verbinden, sind respective zu den Seitenflächen der Pyramide senkrecht.

Dieser und der vorige Satz sind nur Theile von umfassenderen Sätzen.

\SecKey{I14-s9}\NFolio{S1}{178}9. \Sp{Lehrsatz.} Es seien \(M_2\), \(M_1\) (\Go{or-fig-I14.2}{Fig. 2}) irgend zwei Kreise mit den Durchmessern \(AB\), \(CD\); \(EF\) sei ihre Linie der gleichen Potenzen (siehe S. 23), und \(M\) sei die Mitte ihrer grössten Entfernung \(AD\) von einander; beschreibt man irgend einen Kreis \(M\), d. h. \(GHI\) oder \(G_1H_1I_1\) und hierauf zwei andere Kreise \(m_2\), \(m_1\) so, dass beide zugleich innerhalb oder ausserhalb des Kreises \(M\) liegen und ihn berühren, und dass sie überdies die Gerade \(EF\) und respective die gegebenen Kreise \(M_2\), \(M_1\) berühren, so sind die zwei Kreise \(m_2\), \(m_1\) allemal einander gleich\Fn{\Name{Archimedes} hat denjenigen besonderen Fall dieses Satzes bewiesen, wo die gegebenen Kreise \(M_2\), \(M_1\) einander in (\(B\), \(C\)) berühren, und wo \(AD\) als Durchmesser des Kreises \(M\) angenommen wird. Ein arabischer Scholiast \Name{Alkauhi} hat den Archimedischen Satz so weit verallgemeinert, dass er die erste Einschränkung aufhob (siehe \Name{Archimedes} Werke, übersetzt von \Name{Nizze}, S. 256, Wahlsatz 5). In dem letzteren Falle findet folgende besondere Eigenschaft statt: „Ist \(K\) (\Go{or-fig-I14.3}{Fig. 3}) der äussere Aehnlichkeitspunct der gegebenen Kreise \(M_2\), \(M_1\), so berührt sowohl der Kreis \(m\), dessen Durchmesser \(MK\) ist, als derjenige Kreis \(M(G_1H_1I_1)\), welcher die äussere gemeinschaftliche Tangente \(KN_1N_2\) der gegebenen Kreise berührt, die beiden Kreise \(m_2\), \(m_1\).“}.

\Figs{\OneFig{I14.2}{2}\FigGap \OneFig{I14.3}{3}}
\SecKey{I14-s10}10. \Sp{Lehrsatz.} Drei unendliche Geraden, die ein Dreieck \(ABC\) einschliessen, theilen die Ebene, in der sie liegen, in \Sp{sieben} Theile, nämlich in die Fläche \(E\) des Dreiecks, in drei Winkelräume \(E_1\), \(E_2\), \(E_3\), und in drei über den Seiten des Dreiecks liegende Räume \(H_1\), \(H_2\), \(H_3\). Zieht man aus den Ecken des Dreiecks durch irgend einen Punct \(P\) drei Gerade \(APA_2\), \(BPB_2\), \(CPC_2\), die den gegenüber liegenden Seiten in \(A_2\), \(B_2\), \(C_2\) begegnen, so liegen diese drei Puncte \(A_2\), \(B_2\), \(C_2\) mit den Mitten \(A_1\), \(B_1\), \(C_1\) der Seiten allemal in irgend einem Kegelschnitt, und zwar in einer Ellipse, Hyperbel, oder Parabel, je nachdem der Punct \(P\) in einem der vier Räume \(E\), \(E_1\), \(E_2\), \(E_3\), in einem der drei Räume \(H_1\), \(H_2\), \(H_3\), oder unendlich entfernt liegt. In diesem letzteren Falle sind die Geraden \(AA_2\), \(BB_2\), \(CC_2\) parallel.

Dieser Satz ist ein besonderer Fall eines allgemeineren Satzes. Auch giebt es einen diesem entgegengesetzten Satz.

\SecKey{I14-s11}11. \Sp{Lehrsatz.} Berühren die Seiten irgend eines Dreiecks eine gegebene Parabel, so schneiden die drei Geraden, welche die Berührungspuncte mit den gegenüberliegenden Ecken verbinden, einander in irgend einem Puncte \(P\). Die Schwerpuncte aller Dreiecke, denen ein und derselbe Punct \(P\) in dieser Beziehung zugehört, liegen in einer bestimmten Geraden, und die um die Dreiecke beschriebenen Ellipsen, welche die respectiven Schwerpuncte zu Mittelpuncten haben, sind ähnlich, ähnlich liegend und schneiden einander im Puncte \(P\).“

\SecKey{I14-s12}12. \Sp{Lehrsatz.} Beschreibt man um ein gegebenes Dreieck \(ABC\) (\Go{or-fig-I14.4}{Fig. 4}) irgend einen Kegelschnitt, zieht aus den Ecken des ersteren durch \NFolio{S1}{179}irgend einen Peripheriepunct \(D\) des letzteren die Geraden \(ADA_1\), \(BDB_1\), \(CDC_1\), die den gegenüber liegenden Seiten in \(A_1\), \(B_1\), \(C_1\) begegnen, so liegen die drei Puncte \(\alpha\), \(\beta\), \(\gamma\), in welchen die entsprechenden Seiten der beiden Dreiecke \(ABC\), \(A_1B_1C_1\) einander schneiden, allemal in irgend einer Geraden, \Sp{und diese Gerade \(\alpha\beta\gamma\) geht beständig durch einen bestimmten fixen Punct \(Q\)}; zieht man ferner aus den Ecken des gegebenen Dreiecks \(ABC\) durch die Mitten \(a\), \(b\), \(c\) der Seiten des Dreiecks \(A_1B_1C_1\) die Geraden \(Aa\), \(Bb\), \(Cc\), so treffen diese einander allemal in irgend einem Puncte \(P\), \Sp{und der Ort dieses Punctes ist eine bestimmte Gerade.}

\Figs{\OneFig{I14.4}{4}}
\SecKey{I14-s13}13. \Sp{Lehrsatz.} Beschreibt man irgend einen Kegelschnitt \(DEF\) (\Go{or-fig-I14.5}{Fig. 5}), welcher die Seiten eines gegebenen Dreiecks berührt, legt an denselben irgend eine Tangente \(A_1B_1C_1\), welche die Seiten des Dreiecks in \(A_1\), \(B_1\), \(C_1\) schneidet, und zieht die Geraden \(AA_1\), \(BB_1\), \(CC_1\), wodurch das Dreieck \(\alpha\beta\gamma\) entsteht, so schneiden die drei Geraden \(A\alpha\), \(B\beta\), \(C\gamma\) einander allemal in irgend einem Puncte \(Q\), \Sp{und der Ort dieses Puncts ist eine bestimmte Gerade}; zieht man ferner aus den Ecken des Dreiecks \(\alpha\beta\gamma\) durch die Mitten \(a\), \(b\), \(c\) der Seiten des gegebenen Dreiecks \(ABC\) die Geraden \(\alpha a\), \(\beta b\), \(\gamma c\), so treffen diese einander in irgend einem Puncte \(P\), und der Ort dieses Punctes ist ein bestimmter Kegelschnitt, welcher durch die drei Berührungspuncte \(D\), \(E\), \(F\) geht.

\Figs{\OneFig{I14.5}{5}}
\SecKey{I14-s14}14. \Sp{Lehrsatz.} Schneidet man die drei Diagonalen \(AB\), \(CD\), \(EF\) eines gegebenen vollständigen Vierecks, gebildet durch die vier Geraden \(AE\), \(AF\), \(ED\), \(CF\) (\Go{or-fig-I14.6}{Fig. 6}), mit irgend einer Geraden \(ace\) (oder \(bdf\)) in den Puncten \(a\), \(c\), \(e\) (oder \(b\), \(d\), \(f\)), und bestimmt hierauf in jeder Diagonale den \Sp{entsprechenden} harmonischen Punct \(b\), \(d\), \(f\) (oder \(a\), \(c\), \(e\)), d. h. so, dass z. B.
\[Aa:aB = Ab:Bb,\]
so liegen diese drei neuen Puncte allemal in irgend einer Geraden \(bdf\) (oder \(ace\)). Dreht sich die schneidende Gerade \(ace\) um irgend einen Punct \(P\), so bewegt sich die zugehörige (harmonische) Gerade \(bdf\) so, dass sie beständig irgend einen bestimmten Kegelschnitt berührt, der zugleich von den drei Diagonalen \(AB\), \(CD\), \(EF\) berührt wird; und auch umgekehrt.

\Figs{\OneFig{I14.6}{6}}
\SecKey{I14-s15}15. \Sp{Lehrsatz.} Ein vollständiges Viereck von vier Puncten \(A\), \(B\), \(C\), \(D\) (\Go{or-fig-I14.7}{Fig. 7}) hat drei Paare einander gegenüber liegender Seiten (oder Diagonalen) \(AB\) und \(CD\), \(AC\) und \(DB\), \(AD\) und \(CB\), die einander respective in den Puncten \(a\), \(b\), \(c\) schneiden. Zieht man aus irgend einem Puncte \(p\) nach jenen Puncten \(a\), \(b\), \(c\) die Geraden \(pa\), \(pb\), \(pc\) und bestimmt hierauf bei jedem Puncte (\(a\), \(b\), \(c\)) die entsprechende vierte harmonische Gerade \(aq\), \(bq\), \(cq\), d. h. eine solche Gerade, dass die durch denselben Punct gehenden vier Geraden (z. B. \(aA\), \(ap\), \(aD\), \(aq\)) ein harmonisches \NFolio{S1}{180}System bilden, (dass sie jede Gerade, welche sie schneiden, harmonisch theilen), so treffen diese drei Geraden \(aq\), \(bq\), \(cq\) einander allemal in irgend einem Puncte \(q\). Bewegt sich der Punct \(p\) in irgend einer Geraden, so beschreibt der Punct \(q\) irgend einen Kegelschnitt, der allemal durch die drei Puncte \(a\), \(b\), \(c\) geht; und auch umgekehrt.

\Figs{\OneFig{I14.7}{7}}
\SecKey{I14-s16}16. \Sp{Aufgabe.} Zwischen den Radien von fünf Kugeln, von denen je zwei einander berühren, eine Relation zu finden. (Siehe S. 61, 62.)

\SecKey{I14-s17}17. \Sp{Aufgabe.} Wenn vier gegebene Puncte in einer Ebene so liegen, dass alle Kegelschnitte, welche durch diese vier Puncte hindurch gehen, Hyperbeln sind, [wie z. B. die Puncte \(A\), \(E\), \(F\), \(B\) (\Go{or-fig-I14.6}{Fig. 6})], so soll unter allen diesen Hyperbeln diejenige gefunden werden, welche am meisten von der gleichseitigen abweicht.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{I15}{No. 15}{15. Démonstration de quelques théorèmes (1828)}
\Source{\emph{Annales de Math\'ematiques} 19 (1828), pp.~1--8}
\PaperTitle{\NFolio{S1}{183}Démonstration de quelques théorèmes de géométrie.}
\Head{\SecKey{I15-s1}§ 1.}
1. Il est généralement connu que, si par un quelconque \(P\) des points du plan d'un triangle \(ABC\) et par ses sommets on mène trois droites \(AP\), \(BP\), \(CP\), rencontrant respectivement en \(A'\), \(B'\), \(C'\) les directions des côtés \(BC\), \(CA\), \(AB\) de ce triangle, on aura l'équation
\[AB'.BC'.CA' = BA'.CB'.AC';\]
et que, réciproquement, si trois points \(A'\), \(B'\), \(C'\) sont tellement situés sur les directions des côtés d'un triangle \(ABC\), que cette équation ait lieu, les droites \(AA'\), \(BB'\), \(CC'\) concourront en un même point \(P\), pourvu toutefois (Annales, tom. XVII, pag. 144) que ceux de ces points qui seront situés sur les côtés même du triangle, et non sur leurs prolongemens, soient en nombre impair. On sait que dans le cas contraire les trois points \(A'\), \(B'\), \(C'\) appartiendraient à une même droite.

\SecKey{I15-s2}2. Par les trois points \(A'\), \(B'\), \(C'\) soit décrit un cercle coupant de nouveau en \(A''\), \(B''\), \(C''\) les directions des côtés \(BC\), \(CA\), \(AB\); par la propriété des cordes ou des sécantes, issues d'un même point, on aura
\[\begin{aligned} AB'.AB'' &= AC'.AC'', \\ BC'.BC'' &= BA'.BA'', \\ CA'.CA'' &= CB'.CB'', \end{aligned}\]
équations qui, multipliées membre à membre, donneront, en réduisant au moyen de la précédente (1),
\[AB''.BC''.CA'' = BA''.CB''.AC'';\]
ce qui prouve (1), que les droites \(AA''\), \(BB''\), \(CC''\) concourent aussi en un même point \(P'\).

\SecKey{I15-s3}3. Parce que cette propriété est de nature projective, elle aura lieu également, lorsqu'on substituera au cercle une ligne quelconque du second \NFolio{S1}{184}ordre. En invoquant ensuite la théorie des polaires réciproques, on obtiendra les deux théorèmes que voici:

\begin{Facing}
\Sp{Théorème.} Les trois sommets d'un triangle étant \(A\), \(B\), \(C\), et \(P\) étant un point quelconque de son plan, si \(A'\), \(B'\), \(C'\) sont les points où les directions des côtés \(BC\), \(CA\), \(AB\) sont respectivement rencontrées par les droites \(AP\), \(BP\), \(CP\), et que par ces trois points \(A'\), \(B'\), \(C'\) on fasse passer une ligne du second ordre, coupant de nouveau les mêmes côtés respectivement en \(A''\), \(B''\), \(C''\), les droites \(AA''\), \(BB''\), \(CC''\) concourront aussi toutes trois en un même point \(P'\)\FnM{or1}.

Et réciproquement, deux points \(P\), \(P'\) étant pris arbitrairement sur le plan d'un triangle dont les sommets sont \(A\), \(B\), \(C\), si l'on mène les droites \(AP\) et \(AP'\), \(BP\) et \(BP'\), \(CP\) et \(CP'\), rencontrant respectivement les directions des côtés \(BC\), \(CA\), \(AB\) en \(A'\) et \(A''\), \(B'\) et \(B''\), \(C'\) et \(C''\), ces six points appartiendront à une même ligne du second ordre.

\Across
\Sp{Théorème.} Les trois côtés d'un triangle étant \(A\), \(B\), \(C\), et \(P\) étant une droite tracée arbitrairement sur son plan, si \(A'\), \(B'\), \(C'\) sont les droites qui joignent respectivement les sommets \(BC\), \(CA\), \(AB\) aux points \(AP\), \(BP\), \(CP\), et qu'on décrive une ligne quelconque du second ordre, touchant les trois droites \(A'\), \(B'\), \(C'\); en menant à cette courbe, par les mêmes sommets, les tangentes \(A''\), \(B''\), \(C''\), les points \(AA''\), \(BB''\), \(CC''\) appartiendront aussi tous trois à une même droite \(P'\).

Et réciproquement, deux droites \(P\), \(P'\) étant tracées arbitrairement sur le plan d'un triangle dont les côtés sont \(A\), \(B\), \(C\), si l'on joint respectivement les points \(AP\) et \(AP'\), \(BP\) et \(BP'\), \(CP\) et \(CP'\) aux sommets \(BC\), \(CA\), \(AB\) par les droites \(A'\) et \(A''\), \(B'\) et \(B''\), \(C'\) et \(C''\), ces six droites seront tangentes à une même ligne du second ordre.

\end{Facing}\FnT{or1}{En remplaçant la ligne du second ordre par le système de deux droites, on obtiendrait quelques porismes déjà connus.}

\SecKey{I15-s4}4. On sait que, lorsqu'une ligne du second ordre touche les trois côtés d'un triangle, les droites qui joignent les points de contact aux sommets respectivement opposés se coupent toutes trois au même point; et que, réciproquement, trois droites menées par les sommets d'un triangle, de manière à se couper au même point, rencontrent les côtés respectivement opposés en des points où ils peuvent être touchés par une même ligne du second ordre. De là (3) et par la théorie des polaires réciproques on pourra conclure ces deux théorèmes:

\begin{Facing}
\Sp{Théorème.} Les six points de contact des trois côtés d'un triangle avec deux lignes quelconques du \NFolio{S1}{185}second ordre qui lui sont inscrites, appartiennent à une troisième ligne du second ordre.

\Across
\Sp{Théorème.} Les six tangentes menées par les trois sommets d'un triangle à deux lignes quelconques \NFolioR{S1}{185}du second ordre qui lui sont circonscrites touchent une troisième ligne du second ordre.

\end{Facing}

\Head{§ 2.}
\SecKey{I15-s5}5. Des précédens théorèmes on en déduit aisément d'autres analogues, relatifs aux surfaces du second ordre comparées au tétraèdre.

Soit \(ABCD\) un tétraèdre quelconque. Par un point quelconque \(P\) de l'espace et par chacune de ses arêtes concevons des plans coupant les arêtes respectivement opposées. Soient \(a\), \(b\), \(c\) les points où les arêtes \(BC\), \(CA\), \(AB\) sont respectivement coupées par les plans \(APD\), \(BPD\), \(CPD\), et soient \(\alpha\), \(\beta\), \(\gamma\) les points où les arêtes opposées \(AD\), \(BD\), \(CD\) sont respectivement coupées par les plans \(BPC\), \(CPA\), \(APB\), nos six plans se couperont deux à deux suivant les trois droites \(a\alpha\), \(b\beta\), \(c\gamma\); il est visible, en outre,
\[\text{que les droites } \left\{\begin{array}{lll} B\gamma, & C\beta, & Da \\ C\alpha, & A\gamma, & Db \\ A\beta, & B\alpha, & Dc \\ Aa, & Bb, & Cc \end{array}\right\} \text{ se couperont en un même point } \left\{\begin{array}{l} A' \\ B' \\ C' \\ D' \end{array}\right\};\]
et que les droites \(AA'\), \(BB'\), \(CC'\), \(DD'\) se couperont toutes quatre au point \(P\).

Il est aisé de voir que, réciproquement, six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) étant pris respectivement sur les arêtes \(BC\), \(CA\), \(AB\), \(AD\), \(BD\), \(CD\) d'un tétraèdre \(ABCD\), de telle sorte
\[\text{que les droites } \left\{\begin{array}{lll} B\gamma, & C\beta, & Da \\ C\alpha, & A\gamma, & Db \\ A\beta, & B\alpha, & Dc \\ Aa, & Bb, & Cc \end{array}\right\} \text{ se coupent en un même point } \left\{\begin{array}{l} A' \\ B' \\ C' \\ D' \end{array}\right\},\]
les droites \(AA'\), \(BB'\), \(CC'\), \(DD'\) se couperont aussi toutes quatre en un même point \(P\), par lequel passeront aussi les trois droites \(a\alpha\), \(b\beta\), \(c\gamma\).

Ainsi, lorsque six points sont tellement situés sur les directions des arêtes d'un tétraèdre, que les droites menées dans chaque face par les points qui y sont situés et par les sommets de cette face qui leur sont respectivement opposés se coupent toutes trois en un même point, les droites qui joignent deux à deux les points situés sur les directions des arêtes respectivement opposées se coupent aussi toutes trois en un même point et réciproquement.

Il est à remarquer que les six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) sont tellement liés entre eux, que trois quelconques de ces six points, choisis de manière \NFolio{S1}{186}à ne pas appartenir à une même face, déterminent le point \(P\) et par suite les trois autres, ainsi que les droites \(a\alpha\), \(b\beta\), \(c\gamma\).

\SecKey{I15-s6}6. Par les six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) concevons une surface quelconque du second ordre, coupant de nouveau les mêmes arêtes du tétraèdre en \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\); les intersections de cette surface avec les plans des faces du tétraèdre seront des lignes du second ordre coupant les côtés de ces faces en trois points, tels que les droites qui les joindront aux sommets respectivement opposés se couperont en un même point; donc (2\Sic{23}) les droites qui joindront dans la même face les trois autres intersections aux mêmes sommets se couperont aussi en un même point; et par conséquent (5) les points \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) jouiront des propriétés que nous venons de voir appartenir aux points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\); de sorte que les droites \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) concourront toutes trois en un même point \(P'\); de là et par la théorie des polaires réciproques on conclura ces deux théorèmes:

\begin{Facing}
\Sp{Théorème.} Si une surface quelconque du second ordre est tellement située par rapport à un tétraèdre, qu'elle coupe ses arêtes en six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), tels que les droites \(a\alpha\), \(b\beta\), \(c\gamma\) qui joignent les points d'intersection qui répondent aux arêtes respectivement opposées concourent toutes trois en un même point \(P\), elle coupera de nouveau ces mêmes arêtes en six autres points \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\), tels que les droites \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) qui joindront les points d'intersection situés sur les arêtes respectivement opposées concourront aussi toutes trois en un même point \(P'\)\FnM{or2}.

\Across
\Sp{Théorème.} Si une surface quelconque du second ordre est tellement située par rapport à un tétraèdre, que six plans tangens \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) à cette surface, conduits par les arêtes du tétraèdre, soient tels que les intersections \(a\alpha\), \(b\beta\), \(c\gamma\) des plans tangens, issus des arêtes respectivement opposées, soient toutes trois dans un même plan \(P\), les six autres plans tangens \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\), menés à cette surface par ces mêmes arêtes, seront tels que les intersections \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) des plans tangens, issus des arêtes respectivement opposées, seront aussi toutes trois situées dans un même plan \(P'\).

\end{Facing}\FnT{or2}{En remplaçant la surface du second ordre par le système de deux plans, on obtiendra des porismes analogues à ceux que nous avons signalés dans la précédente note.}

\begin{Facing}
Et réciproquement, un point \(P\) étant situé d'une manière quelconque dans l'espace, si l'on conduit par ce point et par les arêtes \NFolio{S1}{187}d'un tétraèdre des plans, coupant respectivement leurs opposées, on obtiendra ainsi sur ces arêtes six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), tels que les droites \(a\alpha\), \(b\beta\), \(c\gamma\) qui joindront les points, situés sur les arêtes opposées, concourront toutes trois au point \(P\); et si pour un autre point \(P'\), également quelconque, on détermine sur les mêmes arêtes six nouveaux points \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\), tels que les droites \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) qui joindront les points situés sur les arêtes opposées concourent aussi toutes trois en ce même point \(P'\), les douze points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) seront tous situés sur une même surface du second ordre.

\Across
Et réciproquement, un plan \(P\) étant situé d'une manière quelconque dans l'espace, si par chacune des arêtes d'un tétraèdre et par le point \NFolioR{S1}{187}où ce plan \(P\) coupe son opposée, on conduit un plan, on obtiendra ainsi six plans \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), tels que les droites \(a\alpha\), \(b\beta\), \(c\gamma\), suivant lesquelles se couperont ceux qui passeront par les arêtes opposées, seront toutes trois situées dans le plan \(P\); et si pour un autre plan \(P'\), également quelconque, on conduit par les mêmes arêtes six nouveaux plans \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\), tels que les droites \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\), suivant lesquelles se couperont ceux qui seront issus des arêtes opposées, soient aussi situées toutes trois dans ce même plan \(P'\), les douze plans \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) seront tous tangens à une même surface du second ordre.

\end{Facing}

\SecKey{I15-s7}7. Si l'on conçoit une surface quelconque du second ordre qui touche les six arêtes d'un tétraèdre donné, ses intersections avec les plans des faces de ce tétraèdre seront des lignes du second ordre touchant les trois côtés de ces faces; et si dans ces mêmes faces on mène des droites des trois sommets aux points de contact des côtés respectivement opposés, ces droites (4) se couperont en un même point; d'où il suit (5) que les droites qui joindront deux à deux les points de contact, situés sur les arêtes opposées, se couperont toutes trois en un même point.

Il est aisé de voir que, réciproquement, six points étant pris respectivement sur les arêtes d'un tétraèdre, de telle sorte que les droites qui joindront deux à deux ceux qui seront situés sur les arêtes opposées concourent toutes trois en un même point, on pourra toujours concevoir une surface du second ordre qui touche les arêtes du tétraèdre en ces six points.

De là et ensuite par la théorie des polaires réciproques on pourra conclure (5) et (6) les deux théorèmes suivans:

\begin{Facing}
\Sp{Théorème.} Si deux surfaces du second ordre touchent l'une et l'autre les six arêtes d'un tétraèdre, les douze points de contact, situés deux à deux sur ces arêtes, appartiendront \NFolio{S1}{188}à une troisième surface du second ordre\FnM{or3}.

\Across
\Sp{Théorème.} Si deux surfaces du second ordre touchent l'une et l'autre les six arêtes d'un tétraèdre, les douze plans tangens à ces surfaces, conduits deux à deux par \NFolioR{S1}{188}ces arêtes, toucheront une troisième surface du second ordre\FnAgain{}.

\end{Facing}\FnT{or3}{Voici deux autres théorèmes qui, s'ils sont vrais, comme ils paraissent l'être, formeront un complément fort naturel de cette théorie; nous en abandonnons l'examen à la sagacité de M. \Name{Steiner}. \NoteCols{\NPar \Sp{Théorème.} Si trois surfaces du second ordre sont inscrites dans un même tétraèdre, les douze points où elles toucheront ses faces appartiendront à une quatrième surface du second ordre.}{\NPar \Sp{Théorème.} Si trois surfaces du second ordre sont circonscrites dans\Sic{24} un même tétraèdre, leurs douze plans tangens par ses sommets toucheront une quatrième surface du second ordre.} \NPar Ces sortes de théorèmes présentent beaucoup d'intérêt, comme pouvant acheminer à découvrir, soit la relation entre dix points d'une surface du second ordre, soit la relation entre dix plans tangens à une telle surface; problème dont la solution ne pourrait que faire beaucoup d'honneur au géomètre à qui la science en serait redevable. \Right{\Name{J. D. Gergonne.}}}

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{I16}{No. 16}{16. Théorèmes sur les sections coniques (1828)}
\Source{\emph{Annales de Math\'ematiques} 19 (1828), pp.~37--64}
\PaperTitle{\NFolio{S1}{191}Développement d'une série de théorèmes relatifs aux sections coniques.}
\Head{\SecKey{I16-s1}1.}
Si d'un point quelconque \(P\) du plan d'un triangle \(ABC\) (\Go{or-fig-I16.1}{fig. 1}) on abaisse sur les directions de ses côtés \(BC\), \(CA\), \(AB\), respectivement, les perpendiculaires \(PA'\), \(PB'\), \(PC'\), et qu'on joigne le même point à ses sommets par des droites, on aura
\[\begin{aligned} \overline{BA'}^{2}-\overline{CA'}^{2} &= \overline{BP}^{2}-\overline{CP}^{2}, \\ \overline{CB'}^{2}-\overline{AB'}^{2} &= \overline{CP}^{2}-\overline{AP}^{2}, \\ \overline{AC'}^{2}-\overline{BC'}^{2} &= \overline{AP}^{2}-\overline{BP}^{2}; \end{aligned}\]
d'où, en ajoutant, réduisant et transposant,
\[\overline{AB'}^{2}+\overline{BC'}^{2}+\overline{CA'}^{2} = \overline{BA'}^{2}+\overline{CB'}^{2}+\overline{AC'}^{2};\]\Fn{Pour un triangle sphérique on aurait \[\cos AB'.\cos BC'.\cos CA' = \cos BA'.\cos CB'.\cos AC';\] d'où on déduirait des conséquences analogues.}

\noindent telle est donc la condition nécessaire et suffisante, pour que des perpendiculaires, élevées aux trois côtés \(BC\), \(CA\), \(AB\) d'un triangle \(ABC\) respectivement en \(A'\), \(B'\), \(C'\), concourent toutes trois en un même point \(P\).

\Figs{\OneFig{I16.1}{1}}
Il en résulte immédiatement 1\(^{\text{o}}\). que les perpendiculaires, élevées aux côtés d'un triangle par leurs milieux, concourent toutes trois en un même point; 2\(^{\text{o}}\). que les perpendiculaires, abaissées sur les directions de ces mêmes côtés des sommets respectivement opposés, concourent aussi toutes trois en un même point.

\Head{\SecKey{I16-s2}2.}
Par les pieds \(A'\), \(B'\), \(C'\) des trois perpendiculaires concevons un cercle dont \(O\) soit le centre, lequel coupera de nouveau les mêmes côtés \NFolio{S1}{192}du triangle aux points \(A''\), \(B''\), \(C''\). Par les points \(P\) et \(O\) soit conduite une droite, et soit prolongée cette droite au-delà du point \(O\) d'une quantité \(OP'\) égal\Sic{25} à \(OP\). Parce que les perpendiculaires qu'on abaisserait du point \(O\) sur les directions des trois côtés du triangle tomberaient sur les milieux des cordes interceptées \(A'A''\), \(B'B''\), \(C'C''\), il s'ensuit que les perpendiculaires élevées, à ces mêmes côtés par les points \(A''\), \(B''\), \(C''\) doivent concourir toutes trois au point \(P'\). On a donc ce théorème:

\Sp{Si d'un point quelconque \(P\) du plan d'un triangle \(ABC\) on abaisse sur les directions des côtés \(BA\Sic{26}\), \(CA\), \(AB\) de ce triangle les perpendiculaires \(PA'\), \(PB'\), \(PC'\), et si par les pieds \(A'\), \(B'\), \(C'\) de ces perpendiculaires on fait passer une circonférence dont \(O\) soit le centre et qui coupe de nouveau les directions de ces mêmes côtés en \(A''\), \(B''\), \(C''\), les perpendiculaires, élevées respectivement à ces mêmes côtés par ces trois derniers points, se couperont toutes trois en un même point \(P'\), tel que le point \(O\) sera le milieu de la droite \(PP'\).}

\Head{\SecKey{I16-s3}3.}
Soient menées les droites \(B'C'\), \(C'A'\), \(A'B'\) ainsi que \(B''C''\). Les angles \(AB'C'\) et \(AC''B''\) qui, ayant leurs sommets à la circonférence, s'appuient sur le même arc \(B''C'\) sont égaux; mais à cause des quadrilatères \(B'PC'A\), \(C''P'B''A\) inscriptibles au cercle, ces angles sont respectivement égaux aux angles \(APC'\), \(AP'B''\); donc ces derniers sont aussi égaux entre eux. D'un autre côté, les angles \(B'PC'\), \(B''P'C''\), supplémens d'un même angle \(A\), sont égaux entre eux; donc par soustraction, les angles \(APB'\) et \(AP'C''\) sont aussi égaux; et il en doit être de même de leur\Sic{27} complémens \(PAB'\) et \(P'AC''\); mais à cause du quadrilatère inscriptible au cercle, à \(PAB'\) on peut substituer son égal \(PC'B'\); donc ce dernier est égal à \(P'AC''\); puis donc que les côtés \(C'P\) et \(AC''\) de ces deux angles sont perpendiculaires l'un à l'autre, leurs côtés \(C'B'\) et \(AP'\) seront aussi perpendiculaires l'un à l'autre, et il devra en être de même des droites \(C'A'\), \(A'B'\), comparées respectivement aux droites \(P'B\), \(P'C\).

Soit \(a\) le milieu de la corde \(B'C'\), la droite \(Oa\) devra être perpendiculaire à \(B'C'\), et, par suite, parallèle à \(P'A\). Pour les mêmes raisons, si \(b\) et \(c\) sont les milieux respectifs de \(C'A'\) et \(A'B'\), les droites \(Ob\) et \(Oc\) seront respectivement perpendiculaires à celles-là. On a donc ce théorème:

\Sp{Si d'un point quelconque \(P\) du plan d'un triangle \(ABC\) on abaisse sur les directions de ses côtés \(BC\), \(CA\), \(AB\) les perpendiculaires \(PA'\), \(PB'\), \(PC'\), et si des sommets du triangle on abaisse, respectivement sur les directions des côtés \(B'C'\), \(C'A'\), \(A'B'\) du triangle \(A'B'C'\), d'autres perpendiculaires, ces trois} \NFolio{S1}{193}\Sp{dernières concourront en un même point \(P'\)}\Fn{Ce théorème n'est qu'un cas particulier d'un autre que nous avons proposé de démontrer, sous le n\(^{\text{o}}\) 1 (pag. 157), où on trouvera aussi ses analogues sous les n\(^{\text{os}}\) 2 et 3.}. \Sp{En outre, si l'on abaisse de ce dernier point sur les directions des mêmes côtés du triangle \(ABC\) des perpendiculaires \(P'A''\), \(P'B''\), \(P'C''\), les six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) appartiendront à une même circonférence ayant son centre \(O\) au milieu de la droite \(PP'\).}

De là on déduira facilement la solution de ce problème:

\Sp{Des droites \(PA\), \(PB\), \(PC\) étant menées d'un point quelconque \(P\) du plan d'un triangle \(ABC\) à ses trois sommets, inscrire à ce triangle un autre triangle \(A'B'C'\) dont les trois côtés \(B'C'\), \(C'A'\), \(A'B'\) soient respectivement perpendiculaires à ces droites?}

\Head{\SecKey{I16-s4}4.}
Nous venons de faire voir que les angles \(PAC\) et \(P'AB\) sont égaux; or, comme les circonstances sont les mêmes relativement aux trois sommets du triangle \(ABC\), on doit avoir
\[\begin{aligned} \operatorname{ang} PAC &= \operatorname{ang} P'AB, \\ \operatorname{ang} PBA &= \operatorname{ang} P'BC, \\ \operatorname{ang} PCB &= \operatorname{ang} P'CA, \end{aligned}\]
d'où résulte ce théorème:

\Sp{Par un point quelconque \(P\) du plan d'un triangle \(ABC\) soient menées à ses sommets des droites \(PA\), \(PB\), \(PC\); si par les mêmes sommets on mène trois nouvelles droites, faisant respectivement, avec les côtés \(AB\), \(BC\), \(CA\) des angles égaux aux angles \(PAC\), \(PBA\), \(PCB\), ces trois dernières droites concourront en un même point \(P'\); et si des points \(P\), \(P'\) on abaisse sur les directions des côtés \(BC\), \(CA\), \(AB\) du triangle les perpendiculaires \(PA'\), \(PB'\), \(PC'\), \(P'A''\), \(P'B''\), \(P'C''\), leurs pieds \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) appartiendront tous six à une même circonférence, ayant son centre \(O\) au milieu de la droite \(PP'\).}

\Head{\SecKey{I16-s5}5.}
Soit prolongée la perpendiculaire \(PA'\) au-delà de \(A'\) d'une quantité \(A'Q\) égale à \(A'P\), et soient menées \(QP'\), coupant \(BC\) en \(M\), \(OA'\) qui sera parallèle à \(P'Q\) et d'une longueur moitié moindre, et enfin \(PM\); d'après cette construction on aura
\[MP = MQ,\]
et, par suite,
\[MP+MP' = P'Q = 2OA';\] \NFolio{S1}{194}en outre les angles \(P'MB\), \(PMC\), tous deux égaux à l'angle \(QMC\), seront conséquemment égaux entre eux. Il résulte de tout cela que les points \(P\), \(P'\) sont les deux foyers d'une ellipse tangente en \(M\) au côté \(BC\), laquelle a son centre en \(O\) et son grand axe égal au diamètre du cercle dont le point \(O\) est le centre; d'où il résulte qu'elle touche ce cercle aux deux extrémités de son grand axe; et, comme ce que nous venons de prouver, relativement au côté \(BC\) du triangle, se prouverait également des deux autres, on a les théorèmes suivants:

1\(^{\text{o}}\). \Sp{Chacun des points de l'intérieur d'un triangle peut être considéré comme l'un des foyers d'une ellipse inscrite dans ce triangle;}

2\(^{\text{o}}\). \Sp{Les pieds des perpendiculaires, abaissées des deux foyers d'une ellipse sur ses tangentes, sont tous situés sur une même circonférence, ayant le grand axe de cette ellipse pour diamètre;}

3\(^{\text{o}}\). \Sp{Un angle étant arbitrairement circonscrit à une ellipse, les droites, menées de ses deux foyers au sommet de cet angle, font des angles respectivement égaux avec ses deux côtés.}

En conséquence de cette dernière propriété et de l'égalité des angles \(B'PC'\), \(B''P'C''\), les triangles rectangles \(P'C''A\), \(P'B''A\) sont respectivement semblables aux triangles rectangles \(PB'A\), \(PC'A\), ce qui donne
\[\begin{aligned} P'B'':PC' &= AP':AP \\ PB':P'C'' &= AP:AP' \end{aligned}\]
et, par suite,
\[PB'.P'B'' = PC'.P'C'',\]
c'est-à-dire,

4\(^{\text{o}}\). \Sp{Le rectangle des perpendiculaires, abaissées des deux foyers d'une ellipse sur une quelconque de ses tangentes est constant, et conséquemment égal au carré du demi-petit axe de l'ellipse.}

\Head{\SecKey{I16-s6}6.}
Entre divers cas particuliers nous signalerons seulement le suivant:

Supposons que le point \(P\) (\Go{or-fig-I16.2}{fig. 2}) soit le centre du cercle circonscrit au triangle \(ABC\), les pieds \(A'\), \(B'\), \(C'\) des perpendiculaires \(PA'\), \(PB'\), \(PC'\), abaissées de ce point sur les directions des côtés \(BC\), \(CA\), \(AB\), en seront respectivement les milieux, et par conséquent, les droites \(B'C'\), \(C'A'\), \(A'B'\) seront respectivement parallèles aux côtés \(BC\), \(CA\), \(AB\); et comme, par exemple, la droite \(AP'\) est (3) perpendiculaire à \(B'C'\), elle sera aussi perpendiculaire à \(BC\), et, par conséquent, le point \(P'\) sera le point de concours des perpendiculaires, abaissées des sommets du triangle \(ABC\) sur les directions des côtés respectivement opposés. On a donc ce théorème:

\Figs{\OneFig{I16.2}{2}}
\NFolio{S1}{195}\Sp{Les milieux \(A'\), \(B'\), \(C'\) des côtés d'un triangle \(ABC\) et les pieds \(A''\), \(B''\), \(C''\) des perpendiculaires, abaissées de ses sommets sur les directions de ces mêmes côtés, sont six points, situés sur la circonférence d'un même cercle dont le centre \(O\) est au milieu de la droite \(PP'\) qui joint le centre \(P\) du cercle, circonscrit au triangle \(ABC\), avec le point \(P'\) de concours des perpendiculaires, abaissées de ses sommets sur les directions des côtés opposés. Ces deux points \(P\), \(P'\) sont les foyers d'une ellipse, inscrite dans le triangle \(ABC\), laquelle est concentrique avec le cercle circonscrit au triangle \(A'B'C'\) et a son grand axe égal au diamètre de ce cercle, ou, ce qui revient au même (puisque les côtés du triangle \(A'B'C'\) sont moitié de ceux du triangle \(ABC\)), égal au rayon du cercle circonscrit au triangle \(ABC\). En outre, les trois rayons \(PA\), \(PB\), \(PC\) seront respectivement perpendiculaires aux côtés \(B''C''\), \(C''A''\), \(A''B''\) du triangle \(A''B''C''\); enfin ces rayons seront tellement dirigés que les angles \(PAB\), \(PBC\), \(PCA\) sont respectivement égaux aux angles \(P'AC\), \(P'BA\), \(P'CB\), ou \(A''AC\), \(B''BA\), \(C''CB\).}

Sur la droite \(PP'\) il existe un quatrième point \(G\) (\Name{Carnot}), intersection des droites \(AA'\), \(BB'\), \(CC'\) qui joignent les sommets du triangle \(ABC\) aux milieux des côtés respectivement opposés, et les quatre points \(P\), \(G\), \(O\), \(P'\) sont situés harmoniquement, c'est-à-dire, de telle sorte qu'on a
\[GO:GP = P'O:P'P,\]
ce qui revient à
\[1:2 = 3:6.\]
En outre les points \(P'\), \(G\) sont les centres de similitude des deux cercles qui ont leurs centres en \(O\) et \(P\); donc le cercle qui a son centre en \(O\) passe par les milieux des droites \(P'A\), \(P'B\), \(P'C\); et les points \(A''\), \(B''\), \(C''\) sont les milieux respectifs des droites \(P'A'''\), \(P'B'''\), \(P'C'''\), prolongemens des droites \(P'A''\), \(P'B''\), \(P'C''\) jusqu'à la rencontre de la circonférence qui a son centre en \(P\)\Fn{De là, en particulier, on conclura facilement ce théorème: \NPar \Sp{Si sur la circonférence du cercle qui a son centre en \(P\) on prend arbitrairement quatre points \(A\), \(B\), \(C\), \(D\), ces quatre points seront, trois à trois, les sommets de quatre triangles inscrits, auxquels correspondront quatre points \(P'\), quatre points \(O\) et quatre points \(G\). Or, les quatre points de chaque sorte appartiendront à une même circonférence dont le rayon sera pour les quatre points \(P'\) égal à celui du cercle donné, moitié de ce rayon pour les quatre points \(O\) et son tiers seulement pour les quatre points \(G\). En outre, les centres de ces trois nouveaux cercles seront avec le point \(P\) harmoniquement situés sur une même droite, comme le sont les quatre points \(P'\), \(O\), \(G\), \(P\); de sorte que le centre \(P\) sera le centre de similitude commun de ces trois nouveaux cercles.}}.

\NFolio{S1}{196}Le cercle qui a son centre en \(O\) jouit, en particulier, de cette propriété bien digne de remarque: \Sp{il touche chacun des quatre cercles, inscrits et ex-inscrits au triangle \(ABC\); c'est-à-dire, chacun des quatre cercles qui peuvent toucher à la fois les trois côtés de ce triangle.}

\Head{\SecKey{I16-s7}7.}
Comme les propriétés de l'ellipse démontrées ci-dessus (5) ont lieu d'une manière analogue pour toutes les autres coniques, ce qui se prouve par des considérations semblables, on peut établir ce théorème plus général:

\Sp{Chaque point, pris à volonté dans le plan d'un triangle donné, est le foyer d'une conique inscrite ou ex-inscrite à ce triangle, conique, de laquelle on peut par une construction facile déterminer l'autre foyer, le centre et le premier axe.}

Proposons nous d'abord de découvrir, quelle relation il peut y avoir entre la nature de la conique et la situation, par rapport au triangle, du point, pris arbitrairement pour foyer.

\Head{\SecKey{I16-s8}8.}
Soit \(ABC\) (\Go{or-fig-I16.3}{fig. 3}) le triangle donné, et soit \(P\) un point pris arbitrairement dans son plan pour foyer d'une conique, touchant à la fois les trois côtés de ce triangle.

\Figs{\OneFig{I16.3}{3}}
De ce point \(P\) soient menées les droites \(PA\), \(PB\) aux deux sommets \(A\), \(B\) de ce triangle. Pour déterminer l'autre foyer \(P'\) de la courbe, il faudra (5) conduire par les points \(A\), \(B\) deux droites \(AP'\), \(BP'\), formant respectivement avec \(CA\), \(CB\) ou leurs prolongemens des angles égaux à \(PAB\), \(PBA\), et le point \(P'\) de concours de ces deux droites sera le second foyer cherché. Afin donc que la courbe soit une parabole, il faudra que ce second foyer soit infiniment distant du premier, ou, ce qui revient au même, il faudra que les deux droites \(AP'\), \(BP'\) soient parallèles; et réciproquemment\Sic{28}, toutes les fois que ces deux droites seront parallèles, la courbe sera une parabole.

Si alors on conçoit par le sommet \(C\) une parallèle à ces deux droites, cette parallèle divisera l'angle \(ACB\) en deux parties respectivement égales aux angles que forment \(AP\) et \(BP\) avec les prolongemens de \(CA\) et \(CB\); donc la somme de ces deux derniers angles est égale à l'angle \(C\); donc aussi la somme des deux angles \(PAB\) et \(PBA\), respectivement égaux à ces deux-là, doit aussi être égale à l'angle \(ACB\); mais l'angle \(APB\) est supplément de la somme des deux angles \(PAB\) et \(PBA\); donc il doit être aussi supplément de l'angle \(ACB\); d'où il suit que les quatre points \(A\), \(B\), \(C\), \(P\) appartiennent à une même circonférence; on a donc ce théorème:

\NFolio{S1}{197}\Sp{Toutes les paraboles, touchant à la fois les trois côtés d'un même triangle, ont leurs foyers sur la circonférence du cercle circonscrit, et réciproquement, tout point de la circonférence du cercle circonscrit à un triangle est le foyer d'une parabole, touchée à la fois par les trois côtés de ce triangle.}

D'après ce qui a été démontré ci-dessus (5, \(2^{0}\).), les pieds des perpendiculaires abaissées du foyer d'une parabole sur ses tangentes sont tous situés sur la tangente au sommet de la courbe, et conséquemment en ligne droite; en combinant donc cette proposition avec celle qui vient d'être démontrée, on parviendra à ce théorème connu\Fn{Voy. Annales, tom. IV, pag. 251. \Right{\Name{J. D. Gergonne.}}}:

\Sp{Les pieds des perpendiculaires, abaissées sur les directions des trois côtés d'un triangle de l'un quelconque des points de la circonférence du cercle circonscrit, appartiennent tous trois à une même droite.}

Il ne sera pas difficile de parvenir par les mêmes considérations à ce théorème plus général:

\Sp{Si de l'un quelconque des points de la circonférence du cercle circonscrit à un triangle on conduit sur les directions de ses côtés des obliques, faisant, dans le même sens, avec ces mêmes côtés des angles égaux quelconques, les pieds de ces obliques appartiendront tous trois à une même droite. En outre, toutes les droites qu'on obtiendra, en variant l'angle des obliques, envelopperont une parabole qui aura pour foyer le point de départ de ces obliques.}

\Head{\SecKey{I16-s9}9.}
Revenons au problème que nous nous étions proposé (7). Observons d'abord que le plan de la figure se trouve partagé tant par les trois côtés du triangle \(ABC\), considérés comme des droites indéfinies, que par la circonférence du cercle, en \Sp{dix} régions dont quatre finies et six indéfinies. Les quatre finies sont le triangle lui-même que nous désignerons par \(T\), et les trois segmens que nous désignerons respectivement par \(S_a\), \(S_b\), \(S_c\). Les six indéfinies sont les régions opposées aux sommets des trois angles du triangle que nous désignerons respectivement par \(A'\), \(B'\), \(C'\), et trois autres terminées chacune par un arc de cercle et par les prolongemens de deux côtés du triangle. Nous désignerons ces dernières par \(T_a\), \(T_b\), \(T_c\).

En supposant les deux droites \(AP'\), \(BP'\) parallèles, nous avions l'angle \(ACB\) égal à la somme des deux angles \(PAB\) et \(PBA\); mais, si la somme de ces deux angles croît de manière à devenir plus grande que l'angle \(ACB\), les droites \(AP'\), \(BP'\) convergeront en un point \(P'\), situé dans la \NFolio{S1}{198}région \(T_c\), et le point \(P\) passera aussi dans cette même région; de sorte que \Sp{la conique ne pourra être qu'une ellipse.}

Si au contraire la somme des angles \(PAB\) et \(PBA\) diminue, le point \(P\) passera dans la région ou segment \(S_c\), tandis que le point \(P'\) passera dans la région \(C'\); d'où il est aisé de conclure que \Sp{la conique ne pourra être qu'une hyperbole.}

Donc (8) on a le théorème suivant:

\Sp{Tout point \(P\), pris arbitrairement dans le plan d'un triangle \(ABC\), est le foyer d'une conique, touchant à la fois les trois côtés de ce triangle; or,}

1\(^{\text{o}}\). \Sp{cette conique sera une} \emph{parabole}, \Sp{si le point \(P\) est sur la circonférence du cercle circonscrit au triangle;}

2\(^{\text{o}}\). \Sp{ce sera une} \emph{ellipse}, \Sp{si le point \(P\) est intérieur au triangle, ou bien si, étant extérieur au cercle, il se trouve situé dans l'espace terminé par un quelconque des côtés de ce triangle et les prolongemens des deux autres;}

3\(^{\text{o}}\). \Sp{enfin la courbe sera une} \emph{hyperbole}, \Sp{si le point \(P\) est à la fois intérieur au cercle et extérieur au triangle, ou bien s'il se trouve situé dans la région opposée au sommet de l'un des angles\Sic{29} triangle}\Fn{C'est le théorème 9 que nous avions proposé à démontrer à la pag. 134.}.

Et réciproquement,

\Sp{Une conique touchant à la fois les trois côtés d'un triangle \(ABC\),}

1\(^{\text{o}}\). \Sp{si cette conique est une} \emph{parabole}, \Sp{son foyer sera situé sur la circonférence du cercle circonscrit;}

2\(^{\text{o}}\). \Sp{si cette conique est une} \emph{ellipse}, \Sp{ou bien elle aura ses deux foyers intérieurs au triangle, ou bien ils seront tous deux extérieurs au cercle et situés dans l'espace, circonscrit par l'un des côtés de ce triangle et les prolongemens des deux autres;}

3\(^{\text{o}}\). \Sp{enfin, si cette conique est une} \emph{hyperbole}, \Sp{un de ses foyers sera compris dans l'un des trois segmens du cercle circonscrit extérieur au triangle, tandis que l'autre se trouvera situé dans l'\Sic{30}opposé au sommet de l'angle respectivement opposé de ce triangle.}

Ce que nous avons dit ci-dessus (5, 3\(^{\text{o}}\).) permet de préciser mieux encore la situation relative des deux foyers dans le cas de l'ellipse et dans celui de l'hyperbole; il en résulte, en effet, que deux tangentes, étant menées d'un même point à la courbe, et étant menées les deux droites qui divisent en deux parties égales les quatre angles, formés par ces deux tangentes, les deux foyers se trouveront toujours situés d'un même côté de l'une de ces droites et de différens côtés de l'autre.

\NFolio{S1}{199}\Head{\SecKey{I16-s10}10.}
Nous avons déjà remarqué (p. 184) que, si par un point \(P\), pris arbitrairement dans le plan d'un triangle \(ABC\), et par chacun de ses sommets on mène trois droites \(AP\), \(BP\), \(CP\), rencontrant les directions des côtés respectivement opposés en \(A'\), \(B'\), \(C'\), il existe toujours une conique qui touche les trois côtés du triangle en ces trois points. Examinons présentement, \Sp{quelle doit être la situation du point \(P\) sur le plan du triangle, pour que la courbe soit une parabole, une ellipse ou une hyperbole.} Commençons par le cas de la parabole dont la discussion n'offre aucune difficulté.

Soit \(P\) (\Go{or-fig-I16.4}{fig. 4}) le foyer d'une parabole, et soit \(AB\) une tangente quelconque à la courbe dont le point de contact soit en \(C'\). Sur la droite \(PC'\) soit pris un point \(C\) quelconque par lequel soit menée la droite \(CDP'\), parallèle à l'axe de la parabole, coupant la tangente \(AB\) en \(D\); alors les droites \(CC'P\) et \(CDP'\) couperont la tangente \(AB\) sous le même angle; de telle sorte que le triangle \(DCC'\) sera isocèle.

\Figs{\OneFig{I16.4}{4}}
Par le point \(C\) soient menées à la courbe deux nouvelles tangentes \(CA\), \(CB\), lesquelles (8) formeront respectivement des angles égaux avec les droites \(CP\), \(CP'\), d'où on conclura que le triangle \(ACB\) est isocèle. Donc:

\Sp{Si une parabole touche les trois côtés d'un triangle isocèle, la droite menée par le sommet de ce triangle et par le point de contact de sa base passera constamment par le foyer de la courbe.}

De ce théorème on conclut, sur-le-champ, le suivant:

\Sp{Si une parabole touche les trois côtés d'un triangle équilatéral, les droites qui joindront les points de contact des côtés du triangle avec les sommets respectivement opposés concourront toutes trois au foyer de la courbe}; et, par conséquent (8):

\Sp{Si une parabole touche les trois côtés d'un triangle équilatéral, les droites menées par les sommets et par les points de contact des côtés respectivement opposés se coupent toutes trois en un même point, et le lieu de ce point est la circonférence du cercle circonscrit.}

Soit donc \(ABC\) (\Go{or-fig-I16.4}{fig. 4}) un triangle équilatéral, et soient menées par ses sommets et par un point quelconque \(P\) de la circonférence du cercle circonscrit les droites \(AP\), \(BP\), \(CP\), rencontrant en \(A'\), \(B'\), \(C'\) les directions des côtés respectivement opposés, la conique qui touchera les trois côtés du triangle en \(A'\), \(B'\), \(C'\) sera donc une parabole dont le point \(P\) sera le foyer, et les droites \(AA''\), \(BB''\), \(CC''\), menées par les sommets du triangle et par les milieux \(A''\), \(B''\), \(C''\) des cordes de contact \(B'C'\), \(C'A'\), \(A'B'\), que l'on sait être parallèles à l'axe, seront ainsi parallèles entre elles.

\NFolio{S1}{200}Supposons présentement que le point \(P\) se déplace sur la droite \(CP\), et que, par exemple, il passe en \(p\) dans l'intérieur du cercle; les points de contact \(A'\), \(B'\) passeront respectivement en \(a'\), \(b'\), les cordes de contact \(C'A'\), \(C'B'\) deviendront \(C'a'\), \(C'b'\) dont les milieux seront en \(b''\) et \(a''\), et les droites \(Aa''\), \(Bb''\) se rencontreront nécessairement dans l'angle \(A'CB'\), ce qui s'aperçoit aisément, si l'on considère le parallélisme de \(AA''\) et \(BB''\), de \(A''a''\) et \(B'b'\) et de \(B''b''\) et \(A'a'\); le point de concours \(k\) de ces deux droites sera le centre de la conique, d'où il est aisé de voir que \Sp{cette courbe ne saurait être alors qu'une ellipse.} Si, au contraire, on suppose que le point \(P\) sort du cercle, les deux mêmes droites \(Aa''\), \(Bb''\) iront concourir dans l'espace opposé au sommet de l'angle \(A'CB'\); d'où on conclura qu'alors \Sp{la courbe ne saurait être qu'une hyperbole.} Donc:

\Sp{Si par un point quelconque \(P\) du plan d'un triangle équilatéral \(ABC\) et par ses sommets on mène les droites \(AP\), \(BP\), \(CP\), rencontrant les directions des côtés respectivement opposés en \(A'\), \(B'\), \(C'\), la conique, touchant les côtés du triangle en ces trois points, sera une ellipse, une hyperbole ou une parabole, suivant que le point \(P\) sera intérieur au cercle circonscrit, extérieur à ce cercle ou sur la circonférence, et} \emph{vice versa}.

Ce théorème est susceptible de généralisation et d'applications diverses qui vont présentement nous occuper.

\Head{\SecKey{I16-s11}11.}
Par une projection parallèle sur un plan quelconque, la figure dont les propriétés viennent de nous occuper se modifie comme il suit:

1\(^{\text{o}}\). Le triangle équilatéral \(ABC\) devient un triangle d'espèce quelconque;

2\(^{\text{o}}\). Le cercle circonscrit devient la plus petite ellipse circonscrite au nouveau triangle, c'est-à-dire, celle dont le centre coïncide avec son centre de gravité, point de concours des droites qui joignent ses sommets aux milieux des côtés respectivement opposés.

3\(^{\text{o}}\). Les coniques, touchant les trois côtés du triangle, changent de forme, mais conservent leur caractère, c'est-à-dire, qu'elles demeurent ellipses, hyperboles ou paraboles, comme dans la figure projetée.

Réciproquement, tout triangle donné quelconque peut être considéré comme une projection parallèle d'un certain triangle équilatéral. En conséquence le théorème démontré (10) pourra être généralisé comme il suit:

\Sp{Si par un point quelconque \(P\) du plan d'un triangle quelconque \(ABC\) et par ses sommets on mène des droites \(AP\), \(BP\), \(CP\), rencontrant les directions des côtés respectivement opposés en \(A'\), \(B'\), \(C'\), la conique qui touchera les trois côtés du triangle en ces trois points sera une ellipse, une hyperbole ou} \NFolio{S1}{201}\Sp{une parabole, suivant que le point \(P\) sera intérieur à la plus petite ellipse circonscrite au triangle \(ABC\), extérieur à cette ellipse ou sur son périmètre même, et} \emph{vice versa}.

\Head{\SecKey{I16-s12}12.}
De ce théorème on en déduit un autre encore plus général:

Par une projection centrale ou perspective sur un plan quelconque la figure dont il vient d'être question se modifie comme il suit:

1\(^{\text{o}}\). Le triangle donné devient un triangle quelconque \(ABC\) (\Go{or-fig-I16.5}{fig. 5}); la plus petite ellipse circonscrite devient une conique quelconque \(S\), circonscrite au nouveau triangle; les tangentes à l'ellipse par les sommets du triangle, lesquelles sont parallèles aux côtés respectivement opposés, deviennent des tangentes à la conique \(S\) par les sommets du nouveau triangle, lesquelles rencontrent les directions des côtés respectivement opposés de ce triangle en trois points \(A'\), \(B'\), \(C'\), appartenant à une même droite, laquelle forme avec les côtés du triangle \(ABC\) un quadrilatère complet dont ces trois tangentes sont les diagonales.

\Figs{\OneFig{I16.5}{5}}
2\(^{\text{o}}\). Toutes les paraboles, touchant les trois côtés du triangle donné, deviennent des coniques inscrites à ce quadrilatère complet;

3\(^{\text{o}}\). Les droites \(Aa\), \(Bb\), \(Cc\), joignant les sommets \(A\), \(B\), \(C\) du triangle inscrit aux sommets respectivement opposés \(a\), \(b\), \(c\) du triangle circonscrit, formé par les tangentes aux sommets du premier, diagonales du quadrilatère complet, se coupent toutes trois en un même point \(S\), pôle de la droite \(A'B'C'\) relativement à la conique circonscrite au triangle \(ABC\); enfin les polaires de ce point \(S\), relatives aux coniques inscrites au quadrilatère complet, enveloppent cette même conique circonscrite au triangle \(ABC\). Donc:

1\(^{\text{o}}\). \Sp{Etant donné un quadrilatère complet, ses côtés pris trois à trois forment quatre triangles, et on peut inscrire dans ce quadrilatère un\Sic{31} infinité de coniques différentes;}

2\(^{\text{o}}\). \Sp{les droites \(A\alpha\), \(B\beta\), \(C\gamma\), menées par les points de contact de l'une de ces coniques avec les côtés de l'un \(ABC\) de ces quatre triangles et par les sommets respectivement opposés, se coupent toutes trois en un même point \(D\), et le lieu de ce point \(D\) est une certaine conique circonscrite à ce triangle \(ACB\), et en même temps inscrite dans le triangle \(abc\), formé par les trois diagonales du quadrilatère complet, de telle sorte qu'elle touche les côtés de ce dernier triangle aux sommets du premier \(ABC\);}

3\(^{\text{o}}\). \Sp{les droites \(Aa\), \(Bb\), \(Cc\) qui joignent les sommets respectivement opposés de ces deux triangles se coupent toutes trois en un même point \(S\), pôle du quatrième côté \(A'B'C'\) du quadrilatère complet, et les polaires de ce point, relatives aux coniques inscrites dans le quadrilatère complet, enveloppent la conique} \NFolio{S1}{202}\Sp{circonscrite au triangle \(ABC\); en outre, les trois points \(\alpha'\), \(\beta'\), \(\gamma'\), où se coupent les côtés correspondans des deux triangles \(ABC\), \(\alpha\beta\gamma\), appartiennent à une même droite, laquelle passe constamment par le point \(S\);}

4\(^{\text{o}}\). \Sp{enfin les coniques, à la fois circonscrites aux quatre triangles formés par les côtés du quadrilatère complet, pris trois à trois, et inscrites dans le triangle formé par ses diagonales, se touchent deux à deux aux six sommets \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) de ce quadrilatère complet, et elles sont touchées en ces mêmes points de contact par ses trois diagonales.}

\Head{\SecKey{I16-s13}13.}
Et réciproquement,

\Sp{Si à un triangle donné quelconque \(ABC\) on circonscrit une conique quelconque, et qu'ensuite par un point \(D\), pris arbitrairement sur le périmètre de cette conique, et par chacun des sommets du triangle on mène trois droites \(AD\), \(BD\), \(CD\), rencontrant les côtés respectivement opposés en trois point\Sic{32} \(\alpha\), \(\beta\), \(\gamma\) où ces côtés sont touchés par une deuxième conique, cette conique et toutes les autres, déterminées par une semblable construction, seront touchées par une même droite \(A'B'C'\), déterminée par les intersections respectives des directions des côtés du triangle \(ABC\) avec les tangentes menées à la première conique par ses sommets respectivement opposés.}

\Head{\SecKey{I16-s14}14.}
Supposons que le triangle \(ABC\), le point \(D\) et la conique inscrite, touchant ses côtés en \(\alpha\), \(\beta\), \(\gamma\) restant fixe\Sic{33}, la conique passant par les quatre points \(A\), \(B\), \(C\), \(D\) varie de toutes les manières possibles, la droite \(A'B'C'\) roulera alors (13) sur la conique invariable, d'où résulte le théorème suivant:

1\(^{\text{o}}\). \Sp{Etant donné un quadrilatère quelconque \(ABCD\), on peut lui circonscrire une infinité de coniques différentes, lesquelles seront aussi circonscrites à chacun des quatre triangles, formés par les sommets du quadrilatère, pris trois à trois;}

2\(^{\text{o}}\). \Sp{les tangentes \(AA'\), \(BB'\), \(CC'\), menées à une quelconque de ces coniques par les sommets de l'un quelconque \(ABC\) des quatre triangles, ont leurs intersections \(A'\), \(B'\), \(C'\) avec les directions des côtés respectivement opposés de ce même triangle situées sur une même droite, et l'enveloppe de cette droite est une certaine conique passant par les trois points \(\alpha\), \(\beta\), \(\gamma\) d'intersection des trois systèmes de deux droites, joignant deux à deux les quatre sommets du quadrilatère \(ABCD\) et touchant en ces trois points les côtés du triangle \(ABC\);}

\NFolio{S1}{203}\(3^{0}\). \Sp{les points \(\alpha'\), \(\beta'\), \(\gamma'\) d'intersection des côtés correspondans des deux triangles \(ABC\), \(\alpha\beta\gamma\) appartiennent tous trois à une même droite \(\alpha'\beta'\gamma'\), polaire du quatrième sommet \(D\), relativement à la conique passant par les trois points \(\alpha\), \(\beta\), \(\gamma\); en outre, les pôles de cette droite, relativement à toutes les coniques qui peuvent être circonscrites à ce même quadrilatère, sont sur le périmètre de la conique enveloppe de la droite \(A'B'C'\);}

\(4^{0}\). \Sp{enfin, les coniques, à la fois inscrites dans les quatre triangles, formés par les sommets du quadrilatère \(ABCD\), pris trois à trois, et circonscrites au triangle \(\alpha\beta\gamma\), se touchent deux à deux aux trois points \(\alpha\), \(\beta\), \(\gamma\), de telle sorte que chacun de ces points est le point de contact de deux différentes paires de coniques, et en même temps ces coniqes\Sic{34} sont touchées deux à deux à leur point de contact par les six droites qui joignent deux à deux les quatre sommets du quadrilatère donné \(ABCD\).}

Par la théorie des \Sp{polaires réciproques} on aurait pu déduire ce théorème de celui que nous avons précédemment démontré (12).

\Head{\SecKey{I16-s15}15.}
Du théorème précédemment démontré (6) on peut par la considération des projections en déduire un grand nombre d'autres. En remarquant, par exemple, que les perpendiculaires, abaissées d'un point quelconque de la circonférence du cercle circonscrit au triangle \(ABC\) (\Go{or-fig-I16.2}{fig. 2}) sur les directions des côtés de ce triangle, sont respectivement parallèles aux trois hauteurs \(AA''\), \(BB''\), \(CC''\), ainsi qu'aux trois perpendiculaires \(PA'\), \(PB'\), \(PC'\), abaissées du centre de ce cercle sur ces mêmes côtés, on en conclura les théorèmes suivans:

I. \Sp{Une conique quelconque étant circonscrite à un triangle donné \(ABC\), et étant menées par son centre \(P\) et par les milieux \(A'\), \(B'\), \(C'\) des côtés du triangle les droites \(PA'\), \(PB'\), \(PC'\), les droites \(AA''\), \(BB''\), \(CC''\), menées par les sommets du même triangle parallèlement à celles-là, se couperont toutes trois en un même point \(P'\); les six points \(A'\), \(B'\), \(C'\); \(A''\), \(B''\), \(C''\) appartiendront à une seconde conique semblable à la première et semblablement située (homothétique); le point \(P'\), les deux centres \(P\), \(O\) et le centre de gravité \(G\) du triangle donné appartiendront à une même droite et seront situés harmoniquement, de telle sorte qu'on aura}
\[OG:GP:OP':PP' = 1:2:3:6;\]
\Sp{en outre} (8), \Sp{si de l'un quelconque \(D\) des points de la conique circonscrite au triangle \(ABC\) on abaisse sur les directions de ses côtés des obliques respectivement parallèles aux droites \(PA'\), \(PB'\), \(PC'\) leurs pieds seront situés sur une même droite.}

\NFolio{S1}{204}Et réciproquement,

II. \Sp{Si par l'un quelconque \(P'\) des points du plan d'un triangle donné \(ABC\) et par ses sommets on mène des droites \(AP'\), \(BP'\), \(CP'\), il y aura une infinité de points \(D\), tels qu'en menant de l'un de ces points sur les côtés du triangle des obliques respectivement parallèles à ces droites, leurs pieds appartiendront tous trois à une même droite; et tous ces points \(D\) seront situés sur une même conique, circonscrite au triangle donné; le centre \(P\) de cette conique sera le point de concours des droites conduites par les milieux \(A'\), \(B'\), \(C'\) des côtés du triangle, parallèlement aux droites \(AP'\), \(BP'\), \(CP'\); etc.}

Comme le point \(P'\) de concours des trois hauteurs du triangle \(ABC\) peut être situé ou dans l'intérieur de ce triangle, ou dans l'une des trois régions \(\alpha\), \(\beta\), \(\gamma\), il s'ensuit que

III. \Sp{Les deux coniques semblables et semblablement situées dont les centres sont \(P\) et \(O\) sont 1\(^{\text{o}}\) des ellipses, si le point \(P'\) est situé dans l'intérieur du triangle \(ABC\), ou dans l'une des trois régions \(\alpha\), \(\beta\), \(\gamma\); 2\(^{\text{o}}\) des hyperboles, si ce point \(P'\) est situé dans l'une des trois régions \(\alpha'\), \(\beta'\), \(\gamma'\); 3\(^{\text{o}}\) des paraboles, si ce point est infiniment distant du triangle \(ABC\). En outre, les points \(P\) et \(P'\) sont des points homologues des deux triangles \(ABC\) et \(A'B'C'\).}

Dans le cas de la parabole où le point \(P'\) est à l'infini, les droites \(AA''\), \(BB''\), \(CC''\) sont parallèles, d'où il suit que

IV. \Sp{Si par les sommets d'un triangle donné \(ABC\) on mène dans une direction arbitraire trois parallèles \(AA''\), \(BB''\), \(CC''\) rencontrant les directions des côtés opposés en \(A''\), \(B''\), \(C''\), ces points et les milieux \(A'\), \(B'\), \(C'\) des mêmes côtés appartiendront tous à une même parabole.} Et réciproquement, \Sp{si par les milieux \(A'\), \(B'\), \(C'\) des côtés d'un triangle donné \(ABC\) on fait passer une parabole quelconque, coupant de nouveau ces mêmes côtés en \(A''\), \(B''\), \(C''\), les droites \(AA''\), \(BB''\), \(CC''\) seront nécessairement parallèles.}

\Head{\SecKey{I16-s16}16.}
A l'aide de la projection centrale des précédens théorèmes (15) on déduira les suivans:

I. \Sp{Une conique quelconque étant circonscrite à un triangle donné \(ABC\)} (\Go{or-fig-I16.6}{fig. 6}), \Sp{et étant menées par un point \(G\) quelconque et par les sommets du triangle des droites \(AG\), \(BG\), \(CG\), coupant les directions des côtés opposés en \(A'\), \(B'\), \(C'\), et étant menées de plus les droites \(B'C'\alpha\), \(C'A'\beta\), \(A'B'\gamma\), coupant les directions des côtés correspondans du triangle donné en \(\alpha\), \(\beta\), \(\gamma\), situés sur} \NFolio{S1}{205}\Sp{une même droite \(\alpha\beta\gamma\); enfin \(P\) étant le pôle de cette droite, et étant menées les droites \(PA'\alpha'\), \(PB'\beta'\), \(PC'\gamma'\), coupant respectivement la droite \(\alpha\beta\gamma\) en \(\alpha'\), \(\beta'\), \(\gamma'\); les droites \(AA''\alpha'\), \(BB''\beta'\), \(CC''\gamma'\), coupant les côtés du triangle donné en \(A''\), \(B''\), \(C''\), concourront toutes trois en un même point \(P'\); les six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) appartiendront à une seconde conique; la droite \(\alpha\beta\gamma\) sera une sécante commune à cette seconde conique et à la première; les pôles \(P\), \(O\) de cette droite par rapport aux deux coniques et les deux points \(G\) et \(P'\) appartiendront à une même droite \(PGOP'\), sur laquelle ils seront harmoniquement situés; en outre, si par l'un quelconque \(D\) des points du périmètre de la conique, circonscrite au triangle donné, et par chacun des points \(\alpha'\), \(\beta'\), \(\gamma'\) on mène des droites, leurs points d'intersection avec les côtés correspondans du triangle donné appartiendront tous trois à une même droite.}

\Figs{\OneFig{I16.6}{6}}
Et réciproquement,

II. \Sp{Par un point quelconque \(G\) du plan d'un triangle donné \(ABC\) et par chacun de ses sommets soient menées les droites \(AGA'\), \(BGB'\), \(CGC'\), coupant respectivement en \(A'\), \(B'\), \(C'\) les directions des côtés opposés; et soient ensuite menées les droites \(B'C'\alpha\), \(C'A'\beta\), \(A'B'\gamma\), coupant les directions de ces mêmes côtés en \(\alpha\), \(\beta\), \(\gamma\), points qui appartiendront tous trois à une même droite \(\alpha\beta\gamma\); si par un autre point quelconque \(P\) on mène les droites \(PA'\alpha'\), \(PB'\beta'\), \(PC'\gamma'\), lesquelles coupent la droite \(\alpha\beta\gamma\) en \(\alpha'\), \(\beta'\), \(\gamma'\), les droites \(A\alpha'\), \(B\beta'\), \(C\gamma'\) concourront en un même point \(P'\). Or, si des points \(\alpha'\), \(\beta'\), \(\gamma'\) on abaisse des obliques sur les directions des côtés opposés du triangle donné, de manière qu'elles se coupent en un même point \(D\), et que leurs pieds appartiennent à une même droite, le lieu de ce point \(D\) sera une certaine conique, circonscrite au triangle donné; le point \(P\) sera le pôle de la droite \(\alpha\beta\gamma\) relativement à cette conique, etc.}

Ou, en d'autres termes:

\Sp{Si par un point quelconque \(P'\) du plan d'un triangle donné \(ABC\) et par ses sommets on mène des droites \(AP'\), \(BP'\), \(CP'\), et qu'ensuite on mène arbitrairement une droite \(\alpha'\beta'\gamma'\), coupant respectivement celles-là en \(\alpha'\), \(\beta'\), \(\gamma'\), il\Sic{35} aura alors une infinité de points \(D\), tels que les droites \(D\alpha'\), \(D\beta'\), \(D\gamma'\) coupent les côtés correspondans du triangle donné en trois points, appartenant à une même droite, et le lieu de ces points \(D\) sera une certaine conique circonscrite au triangle donné etc.}

III. \Sp{Les deux points \(P\), \(P'\)} (1) \Sp{sont des points homologues par rapport aux triangles \(ABC\), \(A'B'C'\); quand l'un d'eux tombe} \NFolio{S1}{206}\Sp{sur la droite \(\alpha\beta\gamma\), l'autre coïncide avec lui, et alors la conique qui passe par les six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) touche cette droite \(\alpha\beta\gamma\) en ce point \(P\) ou \(P'\).}

Et réciproquement,

\Sp{si une conique passe par trois points donnés \(A'\), \(B'\), \(C'\) et touche une droite donnée \(\alpha\beta\gamma\) en un certain point \(Q\), elle coupera les directions des côtés du triangle \(ABC\), déterminé par les droites \(A'\alpha\), \(B'\beta\), \(C'\gamma\), en trois points \(A''\), \(B''\), \(C''\), lesquels seront situés sur les droites \(AQ\), \(BQ\), \(CQ\), et} \emph{vice versa}, \Sp{etc.}

C'est là une propriété commune à toutes les coniques qui passent par les trois mêmes points donnés \(A'\), \(B'\), \(C'\) et touchent la même droite \(\alpha\beta\gamma\).

\Head{\SecKey{I16-s17}17.}
Les précédens théorèmes ont leurs \Sp{polaires réciproques}; tel est, par exemple, le suivant:

\Sp{Soit menée une droite quelconque, coupant les côtés d'un triangle donné \(ABC\) en \(\alpha\), \(\beta\), \(\gamma\); et par un points\Sic{36} quelconque \(D\) du plan de ce triangle soient menées les droites \(D\alpha\), \(D\beta\), \(D\gamma\), alors on peut abaisser des sommets du triangle donné sur les droites respectivement opposées des obliques \(A\alpha'\), \(B\beta'\), \(C\gamma'\), telles qu'elles se coupent en un même point \(E\), et que leurs pieds \(\alpha'\), \(\beta'\), \(\gamma'\), appartiennent à une même droite; cette droite enveloppera une certaine conique inscrite dans le triangle donné; etc.}

\Head{\SecKey{I16-s18}18.}
Soit circonscrite une conique quelconque à un triangle donné \(ABC\) (\Go{or-fig-I16.7}{fig. 7}). Par les sommets de ce triangle et par un point quelconque \(P'\) de son plan soient menées les droites \(AP'A''\alpha\), \(BP'B''\beta\), \(CP'C''\gamma\), coupant respectivement les directions des côtés opposés du triangle en \(A''\), \(B''\), \(C''\) et la courbe en \(\alpha\), \(\beta\), \(\gamma\). Si par un point quelconque \(D\) du périmètre de cette conique on mène les droites \(D\alpha\), \(D\beta\), \(D\gamma\), coupant les côtés opposés du triangle donné en \(\alpha'\), \(\beta'\), \(\gamma'\), ces trois points seront toujours situés sur une même droite \(\alpha'\beta'\gamma'\), passant par le point \(P'\); car, à cause de l'hexagone inscrit \(D\beta BCA\alpha D\), par exemple, les trois points \(\alpha'\), \(\beta'\), \(P'\) appartiendront à une même droite (\Name{Pascal}).

\Figs{\OneFig{I16.7}{7}}
Lorsque le point \(D\) se meut sur le périmètre de la courbe, la droite \(\alpha'\beta'\gamma'\) tourne sur son point \(P'\), et \emph{vice versa}.

\Head{\SecKey{I16-s19}19.}
Supposons que la conique soit un cercle, et que les droites \(A\alpha\), \(B\beta\), \(C\gamma\) soient respectivement perpendiculaires aux côtés du triangle donné, alors le point \(D\) sera le foyer d'une parabole inscrite à ce triangle, et l'on aura (6)
\[P'A'' = A''\alpha, \quad P'B'' = B''\beta, \quad P'C'' = C''\gamma.\] \NFolio{S1}{207}Soit menée la droite \(DE\), parallèle à \(\gamma P'\); elle sera perpendiculaire à la tangente \(AB\); et, en supposant qu'elle coupe \(\alpha'\beta'\gamma'\) en \(E\) et \(AB\) en \(F\), on aura
\[DF = FE, \text{ car } \gamma C'' = C''P';\]
d'où il suit que le point \(E\) est situé sur la directrice de la parabole, et que par conséquent la droite \(\alpha'\beta'\gamma'\) est elle-même cette directrice; donc:

\Sp{Les directrices de toutes les paraboles inscrites dans un même triangle donné \(ABC\) se coupent toutes en un même point \(P'\), intersection des trois hauteurs de ce triangle; et}

\Sp{Les intersections des trois hauteurs de tous les triangles circonscrits à une même parabole sont toutes situées sur la directrice de cette courbe}\Fn{C'est le théorème 5, proposé à démontrer à la pag. 134.}.

En remarquant que quatre droites données sur un plan peuvent être touchées par une même parabole, on conclura de là la démonstration du théorème suivant:

\Sp{Dans les quatre triangles que forment trois à trois quatre droites tracées sur un même plan les points de concours de trois hauteurs appartiennent tous quatre à une même droite}\Fn{C'est le théorème 8 à la pag. 128.}.

\Head{\SecKey{I16-s20}20.}
En observant que les pieds \(F\), \(\ldots\) des perpendiculaires abaissées du foyer \(D\) sur les directions des côtés du triangle \(ABC\) appartiennent à une même droite, parallèle à la directrice \(\alpha'\beta'\gamma'\), cette circonstance fournit un moyen très-simple de résoudre par projection le problème suivant:

\Sp{Une conique quelconque étant circonscrite à un triangle donné \(ABC\), si d'un point quelconque \(D\) du périmètre de la courbe on abaisse sur les côtés du triangle des obliques respectivement parallèles aux diamètres qui passent par les milieux de ces côtés, leurs pieds \(F\), \(\ldots\) appartiendront à une même droite. Cela posé, quelle doit être la situation du point \(D\) sur la courbe, pour que cette droite soit parallèle à une droite donnée?}

Si, en effet, on mène les droites \(A\alpha\), \(B\beta\), \(C\gamma\) respectivement parallèles aux diamètres dont il s'agit, et qu'ensuite par le point de concours \(P'\) de ces trois droites on mène la droite \(\alpha'\beta'\gamma'\), parallèle à la droite donnée, les droites \(\alpha\alpha'\), \(\beta\beta'\), \(\gamma\gamma'\) se couperont au point cherché \(D\).

\Head{\SecKey{I16-s21}21.}
De ce qui précède il suit encore, comme cas particulier, que

\Sp{Les centres de tous les triangles équilatéraux, circonscrits à une même parabole, sont situés sur la directrice de cette parabole, et}

\NFolio{S1}{208}\Sp{Les directrices de toutes les paraboles, inscrites dans un même triangle équilatéral donné, passent toutes par le centre de ce triangle.}

De là on conclura (5 et 11) par la projection parallèle que

\Sp{Un triangle quelconque \(ABC\) étant circonscrit à une parabole donnée, et \(Q\) étant le point de concours des droites qui joignent ses sommets aux points de contact des côtés respectivement opposés; si l'on imagine tous les triangles, pour lesquels ce point \(Q\) est le même, les centres de gravité de tous ces triangles appartiendront à une même droite, polaire du point \(Q\); les plus petites ellipses circonscrites à ces mêmes triangles seront semblables et semblablement situées, et se couperont toutes en ce même point \(Q\).}

Et réciproquement,

\Sp{A chaque parabole, inscrite dans un même triangle donné \(ABC\), correspond un point \(Q\) de concours des droites, menées des sommets aux points de contact des côtés opposés; et les polaires de tous les points \(Q\), relatives aux paraboles correspondantes se coupent toutes en un même point \(G\), centre de gravité de ce triangle.}

\Head{\SecKey{I16-s22}22.}
Si par les points \(A''\), \(B''\), \(C''\), milieux respectifs des droites \(P'\alpha\), \(P'\beta\), \(P'\gamma\) (\Go{or-fig-I16.7}{fig. 7}), on mène des droites respectivement parallèles à \(D\alpha\), \(D\beta\), \(D\gamma\), elles passeront par les milieux respectifs des droites \(P'\alpha'\), \(P'\beta'\), \(P'\gamma'\), et concourront en un même point \(D'\), situé sur la conique qui passerait par les six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) (6); de sorte que les trois points \(D\), \(D'\), \(P'\) seront en ligne droite. De là résulte ce théorème, dû à M. \Name{Lamé}:

\Sp{Quatre points \(A\), \(B\), \(C\), \(P'\), donnés sur un même plan, déterminent trois systèmes de deux droites \(AP'\) et \(BC\), \(BP'\) et \(CA\), \(CP'\) et \(AB\), qui se coupent respectivement en \(A''\), \(B''\), \(C''\). Si l'on coupe ces systèmes par une droite quelconque \(\alpha'\beta'\gamma'P'\), conduite par \(P'\), et si par les points \(A''\), \(B''\), \(C''\) et par les milieux des segmens de cette droite on mène les droites \(A''D'\), \(B''D'\), \(C''D'\), ces droites concourront en un même point \(D'\), et le lieu de ce point sera une conique, passant par les points \(A''\), \(B''\), \(C''\) et par les milieux des droites \(BC\), \(CA\), \(AB\), \(AP'\), \(BP'\), \(CP'\), etc.}

\Head{\SecKey{I16-s23}23.}
Revenons de nouveau au cas où la conique circonscrite au triangle donné \(ABC\) est un cercle. Dans ce cas le point \(D\) est le foyer et la droite \(\alpha'\beta'\gamma'P'\) la directrice d'une parabole inscrite au triangle; et conséquemment la polaire du point \(P'\), relative à la parabole, passe par le \NFolio{S1}{209}point \(D\), et est perpendiculaire à la droite \(P'D\); cette polaire enveloppera donc une certaine conique dont \(P'\) sera le foyer, et dont l'axe principal coïncidera (5) avec le diamètre \(PP'\) du cercle circonscrit au triangle. Donc:

\Sp{Les polaires du point de concours \(P'\) des trois hauteurs d'un triangle donné \(ABC\), relatives à toutes les paraboles inscrites à ce triangle, enveloppent une certaine conique dont le point \(P'\) est le foyer, dont l'axe principal passe par le centre du cercle circonscrit au triangle donné, et qui est inscrite dans le triangle formé par les parallèles, menées aux côtés du triangle donné par les sommets de ce triangle.}

Ou plus généralement par les projections:

\Sp{Les polaires d'un point quelconque \(P'\) du plan d'un triangle donné \(ABC\), relatives à toutes les paraboles inscrites dans ce triangle, enveloppent une conique inscrite dans le triangle, formé par des parallèles aux trois côtés du triangle donné, conduites par les sommets de ce triangle.}

\Head{\SecKey{I16-s24}24.}
Il résulte encore de là par la projection centrale (12):

\Sp{Les polaires d'un point quelconque du plan d'un quadrilatère complet, relatives à toutes les coniques inscrites dans ce quadrilatère, enveloppent une nouvelle conique, touchant les trois diagonales du même quadrilatère.}

\Head{\SecKey{I16-s25}25.}
Lorsque le point \(P'\) passe à l'infini, ses polaires deviennent des diamètres dont les conjugués, concourant en ce point \(P'\), sont alors parallèles, et, comme les premiers sont tangens à une certaine conique (24), ils seront parallèles deux à deux; d'où l'on conclut que

\Sp{Entre les coniques inscrites dans un même quadrilatère donné on n'en saurait trouver trois ayant un système de diamètres conjugués parallèles; mais si l'on trace arbitrairement pour l'une de ces coniques un système de diamètres conjugués, il existera une autre conique inscrite dont deux diamètres conjugués seront parallèles à ceux-là.} Donc:

\Sp{Si l'on propose d'inscrire à un quadrilatère une conique dont deux diamètres conjugués soient parallèles à deux droites données, le problème n'aura que deux solutions au plus.}

\Head{\SecKey{I16-s26}26.}
On sait que les centres de toutes les coniques \(C\), \(C'\), \(C''\), \(\ldots\), inscrites dans un même quadrilatère complet donné, sont situés sur la droite \(D\) qui joint les milieux de ses trois diagonales. Les conjugués \(\Delta\), \(\Delta'\), \(\Delta''\), \(\ldots\) de ce diamètre commun \(D\) touchent une certaine conique \(S\) (25), \NFolio{S1}{210}d'où il suit qu'en général entre les diamètres \(\Delta\), \(\Delta'\), \(\Delta''\), \(\ldots\) il doit y en avoir deux parallèles à une droite arbitraire \(L\). Et réciproquement, entre les conjugués des diamètres, parallèles à une droite donnée \(L\), il s'en trouve généralement deux qui coïncident avec la droite \(D\); d'où l'on conclut que cette droite touche la conique \(S\). Donc:

\Sp{Dans les coniques, inscrites dans un même quadrilatère donné, les conjugués des diamètres, parallèles à une même droite enveloppent une même conique, et} \emph{toutes les coniques enveloppées qui résultent des diverses directions de cette droite, sont inscrites dans le quadrilatère complet, formé par le lieu des centres des coniques de la première série et par les trois diagonales du quadrilatère complet donné.}

\Head{\SecKey{I16-s27}27.}
Les diamètres parallèles se coupent en un même point à l'infini, et lorsqu'on varie leur direction commune, tous les points de concours appartiennent à une même droite également à l'infini. Les pôles de cette droite par rapport aux mêmes coniques en sont les centres, situés sur la droite qui joint les milieux des trois diagonales du quadrilatère complet donné. De là, par les projections centrales, on conclura les théorèmes suivans:

\(1^{0}\). \Sp{Les pôles d'une droite quelconque, relatifs à toutes les coniques inscrites dans un même quadrilatère complet donné, sont situés sur une même droite;} \(2^{0}\). \Sp{les polaires de l'un quelconque des points de cette droite enveloppent une certaine conique, et} \emph{toutes les coniques enveloppées qu'on obtient, en variant la situation de ce point sur cette droite, sont inscrites dans le quadrilatère dont les côtés seront cette même droite et les trois diagonales du quadrilatère complet donné;} \(3^{0}\). \Sp{si la polaire tourne sur l'un des points de sa direction, la droite des pôles enveloppera une nouvelle conique, etc.}

\Head{\SecKey{I16-s28}28.}
Ces divers théorèmes ont leurs \Sp{polaires réciproques}; tels\Sic{37} est, par exemple, le suivant:

\(1^{0}\). \Sp{Les polaires d'un point quelconque, relatives à toutes les coniques circonscrites à un même quadrilatère donné, concourent toutes en un même point;} \(2^{0}\). \Sp{les pôles d'une droite quelconque, passant par ce point, sont situés sur une certaine conique, et} \emph{toutes les coniques de cette sorte que l'on obtient, en variant la direction de la droite conduite par ce point, sont circonscrites au quadrilatère dont les sommets sont ce même point, et les trois points où concourent les systèmes de droites qui joignent deux à deux les quatre sommets du quadrilatère donné;} \(3^{0}\). \Sp{si le pôle décrit une droite, le point de concours des polaires décrira une nouvelle conique, etc.}

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{I17}{No. 17}{17. Rayons des cercles et des sphères (1828)}
\Source{\emph{Annales de Math\'ematiques} 19 (1828), pp.~85--96}
\PaperTitle{\NFolio{S1}{213}Recherche des relations entre les rayons des cercles qui touchent trois droites données sur un plan et entre les rayons des sphères qui touchent quatre plans donnés dans l'espace.}
1\Sic{38}. Soient \(a\), \(b\), \(c\) les trois côtés d'un triangle; ces côtés, considérés comme des droites indéfinies, divisent le plan du triangle en \Sp{sept} régions dont une seule finie qui est le triangle lui-même. Trois des six autres sont terminées chacune par un côté du triangle et les prolongemens des deux autres au-delà des extrémités de celui là. Quant aux trois dernières ce sont des angles respectivement opposés à ceux du triangle.

Comme trois conditions sont nécessaires pour déterminer un cercle, ce n'est que dans les quatre premières régions que l'on peut se proposer d'inscrire des cercles. L'un de ces cercles sera intérieur au triangle; c'est proprement le cercle \Sp{inscrit} dont nous désignerons le rayon par \(r\); les trois autres seront ce que M. \Name{Lhuilier} a appelé les cercles \Sp{ex-inscrits}, nous désignerons respectivement leurs rayons par \(\alpha\), \(\beta\), \(\gamma\), suivant les côtés du triangle, sur lesquels il\Sic{39} s'appuyeront. On démontre aisément que ces quatre cercles sont touchés à la fois par celui que l'on fait passer par les milieux des côtés du triangle.

Soit \(T\) l'aire du triangle; en considérant les triangles qui ayant\Sic{40} pour bases les trois côtés \(a\), \(b\), \(c\) du triangle donné et pour sommets les centres des quatre cercles, on a
\[\left\{\begin{aligned} 2T &= r(a+b+c), \\ 2T &= \alpha(b+c-a), \\ 2T &= \beta(c+a-b), \\ 2T &= \gamma(a+b-c). \end{aligned}\right. \tag{1}\]
En prenant la somme des produits respectifs de ces équations par \(-\alpha\beta\gamma\), \(+\beta\gamma r\), \(+\gamma\alpha r\), \(+\alpha\beta r\), il vient, en divisant par \(2T\),
\[\alpha\beta\gamma = r(\beta\gamma+\gamma\alpha+\alpha\beta),\] \NFolio{S1}{214}ou bien
\[\frac{1}{r} = \frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}; \tag{2}\]
c'est-à-dire, \Sp{l'inverse du rayon du cercle inscrit à un triangle est égal à la somme des inverses des rayons des trois cercles ex-inscrits au même triangle}\Fn{Il y a plusieurs mois que ce théorème nous a été adressé avec plusieurs autres par M. \Name{Bobillier} dans une note que le défaut d'espace nous a empêché jusqu'ici de publier. \Right{\Name{J. D. Gergonne.}}}.

Ou, en d'autres termes, \Sp{le parallélipipède rectangle, construit sur les rayons des trois cercles ex-inscrits, est équivalent à la somme des trois parallélipipèdes rectangles, construits sur ses\Sic{41} mêmes rayons, pris deux à deux, et sur le rayon du cercle inscrit.}

Au moyen de la relation (2) le rayon de chacun des quatre cercles se trouve déterminé par les rayons des trois autres.

Si le triangle est équilatéral, on a
\[\alpha = \beta = \gamma = 3r = h,\]
\(h\) étant la hauteur du triangle.

II. En observant que
\[16T^{2} = (a+b+c)(b+c-a)(c+a-b)(a+b-c),\]
le produit des équations (1) donne, en réduisant
\[T^{2} = \alpha\beta\gamma r, \tag{3}\]
d'où
\[T = \sqrt{\alpha\beta\gamma r};\]
c'est-à-dire, \Sp{l'aire d'un triangle est égal\Sic{42} à la racine carrée du produit des rayons des quatre cercles qui touchent à la fois ses trois côtés.} Théorème, publié pour la première fois par \Name{Mahieu}, et postérieurement par M. \Name{Lhuilier}. (Annales, tom. I, pag. 150)\Fn{Ce théorème fait aussi partie de la note de M. \Name{Bobillier}. \Right{\Name{J. D. Gergonne.}}}.

Pour le triangle sphérique on aurait
\[\sin\frac{1}{2}T = \frac{\sqrt{\operatorname{tang}\alpha\operatorname{tang}\beta\operatorname{tang}\gamma\operatorname{tang}r}}{2\cos\frac{1}{2}a\cos\frac{1}{2}b\cos\frac{1}{2}c}.\]
Si de l'équation (3) on élimine tour à tour les quatre rayons au moyen de la relation (2) on trouvera
\[\left\{\begin{aligned} T^{2} &= \frac{\alpha^{2}\beta^{2}\gamma^{2}}{\beta\gamma+\gamma\alpha+\alpha\beta} = r^{2}\frac{\beta^{2}\gamma^{2}}{\beta\gamma-r(\beta+\gamma)} \\ &= r^{2}\frac{\gamma^{2}\alpha^{2}}{\gamma\alpha-r(\gamma+\alpha)} = r^{2}\frac{\alpha^{2}\beta^{2}}{\alpha\beta-r(\alpha+\beta)}. \end{aligned}\right. \tag{4}\] \NFolio{S1}{215}Des équations (1) on tire (3)
\[\left\{\begin{aligned} a &= \frac{\alpha-r}{\alpha r}T = (\alpha-r)\sqrt{\frac{\beta\gamma}{\alpha r}}, \\ b &= \frac{\beta-r}{\beta r}T = (\beta-r)\sqrt{\frac{\gamma\alpha}{\beta r}}, \\ c &= \frac{\gamma-r}{\gamma r}T = (\gamma-r)\sqrt{\frac{\alpha\beta}{\gamma r}}; \end{aligned}\right. \tag{5}\]
d'où
\[\frac{a\alpha}{\alpha-r} = \frac{b\beta}{\beta-r} = \frac{c\gamma}{\gamma-r} = \frac{T}{r}; \tag{6}\]
et par suite (3)
\[abc = \frac{(\alpha-r)(\beta-r)(\gamma-r)}{r^{2}}T. \tag{7}\]
Soit \(R\) le rayon du cercle circonscrit; on sait que
\[R = \frac{abc}{4T};\]
donc (7)
\[R = \frac{(\alpha-r)(\beta-r)(\gamma-r)}{4r^{2}}. \tag{8}\]
En éliminant \(r\) de cette valeur au moyen de la relation (2) on trouvera
\[R = \frac{(\beta+\gamma)(\gamma+\alpha)(\alpha+\beta)}{4(\beta\gamma+\gamma\alpha+\alpha\beta)} \tag{9}\]\Fn{D'après les équations (5) on peut écrire \[abc = T^{3}\left(\frac{1}{r}-\frac{1}{\alpha}\right)\left(\frac{1}{r}-\frac{1}{\beta}\right)\left(\frac{1}{r}-\frac{1}{\gamma}\right),\] ou bien, en développant et ordonnant, \[abc = T^{3}\left\{\frac{1}{r^{3}}-\left(\frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}\right)\frac{1}{r^{2}}+\left(\frac{1}{\beta\gamma}+\frac{1}{\gamma\alpha}+\frac{1}{\alpha\beta}\right)\frac{1}{r}-\frac{1}{\alpha\beta\gamma}\right\}.\] Au moyen de la relation (2) les deux premiers termes de ce développement disparaissent, et l'on a simplement \[abc = T\left(\frac{T^{2}}{\beta\gamma r}+\frac{T^{2}}{\gamma\alpha r}+\frac{T^{2}}{\alpha\beta r}-\frac{T^{2}}{\alpha\beta\gamma}\right),\] ou bien (3) \[abc = T(\alpha+\beta+\gamma-r),\] d'où enfin \[R = \frac{1}{4}(\alpha+\beta+\gamma-r);\] c'est-à-dire, \Sp{le rayon du cercle circonscrit à un triangle est le quart de l'excès de la somme des rayons des trois cercles ex-inscrits à ce triangle sur le rayon du cercle inscrit.} Cet élégant théorème appartient à M. \Name{Bobillier}. \Right{\Name{J. D. Gergonne.}}}. \NFolio{S1}{216}Si de la même valeur on élimine successivement \(\alpha\), \(\beta\), \(\gamma\) au moyen de la même relation, on trouvera
\[\left\{\begin{aligned} R &= \frac{(\beta-r)(\gamma-r)(\beta+\gamma)}{4(\beta\gamma-\beta r-\gamma r)} \\ &= \frac{(\gamma-r)(\alpha-r)(\gamma+\alpha)}{4(\gamma\alpha-\gamma r-\alpha r)} \\ &= \frac{(\alpha-r)(\beta-r)(\alpha+\beta)}{4(\alpha\beta-\alpha r-\beta r)}. \end{aligned}\right. \tag{10}\]

III. Si le triangle est supposé rectangle, en désignant par \(c\) l'hypoténuse, on aura
\[2T = ab,\]
au moyen de quoi les équations (1) deviendront
\[\left\{\begin{aligned} \alpha &= \frac{ab}{b+c-a}, \\ \beta &= \frac{ab}{c+a-b}, \\ \gamma &= \frac{ab}{a+b-c}, \\ r &= \frac{ab}{a+b+c}. \end{aligned}\right. \tag{11}\]
En divisant chacune des trois premières par la dernière, il viendra, en chassant les dénominateurs,
\[r(a+b+c) = \alpha(b+c-a) = \beta(c+a-b) = \gamma(a+b-c),\]
d'où on tirera aisément
\[\frac{\beta(\alpha-r)}{a} = \frac{\alpha(\beta-r)}{b} = \frac{r(\alpha+\beta)}{c}. \tag{12}\]
Ainsi (11), si les trois côtés du triangle rectangle sont commensurables, les rayons des quatre cercles le seront aussi, et réciproquement (12).

Si, par exemple, il s'agit du triangle de \Name{Pythagore}, pour lequel on a
\[a = 3, \quad b = 4, \quad c = 5,\]
on aura
\[\alpha = 2, \quad \beta = 3, \quad \gamma = 6, \quad r = 1.\]
L'équation
\[a^{2}+b^{2} = c^{2}\]
donne
\[2ab = (a+b)^{2}-c^{2},\]
ou bien
\[2ab = (a+b+c)(a+b-c);\]
mais les deux dernières équations (11) donnent
\[\gamma r = \frac{a^{2}b^{2}}{(a+b+c)(a+b-c)};\] \NFolio{S1}{217}donc
\[\gamma r = \frac{ab}{2} = T;\]
équation qui, comparée à l'équation (3), donne
\[\alpha\beta = \gamma r = T; \tag{13}\]
c'est-à-dire, \Sp{dans tout triangle rectangle le rectangle des rayons des cercles ex-inscrits qui répondent aux deux côtés de l'angle droit est équivalent au rectangle des rayons du cercle inscrit et du cercle ex-inscrit qui répond à l'hypoténuse, et l'un et l'autre sont équivalens à l'aire du triangle.}

IV. Soient \(a\), \(b\), \(c\), \(d\) les quatre faces d'un tétraèdre dans leur ordre de grandeur, de la plus grande à la plus petite; ces faces, considérées comme des plans indéfinis, diviseront l'espace en \Sp{quinze} régions dont \Sp{une} seule finie qui sera le tétraèdre lui-même. \Sp{Quatre} des quatorze restantes seront terminées chacune par une des faces du tétraèdre et par les prolongemens des plans des trois autres au delà de celle-là. Il y en aura \Sp{six} dont chacune sera terminée par les prolongemens des plans des quatre faces au-delà d'une même arête. Enfin, les quatre dernières seront des angles trièdres, opposés à ceux du tétraèdre.

Comme quatre conditions sont nécessaires pour déterminer une sphère, ce n'est que dans les onze premières régions qu'on peut se proposer d'inscrire des sphères. Mais il est aisé de voir qu'il ne saurait y en exister à la fois dans les six régions sur les arêtes, opposées deux à deux, et que l'existence d'une sphère, dans l'une d'elles, entraîne l'impossibilité d'en inscrire une dans la région qui lui est opposée. Il ne saurait donc y avoir plus de huit sphères, une inscrite et sept ex-inscrites qui touchent à la fois les quatre faces d'un tétraèdre, considérées comme des plans indéfinis; et ces dernières se divisent en deux classes, savoir: quatre sphères ex-inscrites aux faces, et les trois autres ex-inscrites aux arêtes.

Soit \(r\) le rayon de la sphère inscrite; soient \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) les rayons des quatre sphères respectivement ex-inscrites sur les faces \(a\), \(b\), \(c\), \(d\); soient \(\alpha'\), \(\beta'\), \(\gamma'\) les rayons des sphères ex-inscrites respectivement sur les arêtes \(ad\) ou \(bc\), \(bd\) ou \(ca\), \(cd\) ou \(ab\); soit enfin \(T\) le volume du tétraèdre.

En considérant les tétraèdres, ayant leur sommet commun aux centres de ces différentes sphères et pour bases les faces du tétraèdre \(T\), on trouvera aisément
\[3T = r(a+b+c+d), \tag{1}\]
\[3T = \alpha(b+c+d-a), \tag{2}\]
\[3T = \beta(c+d+a-b), \tag{3}\]
\[3T = \gamma(d+a+b-c), \tag{4}\]
\NFolio{S1}{218}\[3T = \delta(a+b+c-d), \tag{5}\]
\[3T = \pm\alpha'(b+c-a-d), \tag{6}\]
\[3T = \pm\beta'(c+a-b-d), \tag{7}\]
\[3T = \pm\gamma'(a+b-c-d); \tag{8}\]
les signes des seconds membres des trois dernières équations devant être pris de manière que ces seconds membres soient positifs.

Des équations (2), (3), (4), (5) on tire aisément
\[\left\{\begin{aligned} a &= \frac{3T}{4}\left(\frac{1}{\beta}+\frac{1}{\gamma}+\frac{1}{\delta}-\frac{1}{\alpha}\right), \\ b &= \frac{3T}{4}\left(\frac{1}{\gamma}+\frac{1}{\delta}+\frac{1}{\alpha}-\frac{1}{\beta}\right), \\ c &= \frac{3T}{4}\left(\frac{1}{\delta}+\frac{1}{\alpha}+\frac{1}{\beta}-\frac{1}{\gamma}\right), \\ d &= \frac{3T}{4}\left(\frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}-\frac{1}{\delta}\right). \end{aligned}\right. \tag{9}\]
En substituant ces valeurs dans l'équation (1), il viendra
\[\frac{2}{r} = \frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}+\frac{1}{\delta}; \tag{10}\]
c'est-à-dire, \Sp{la somme des inverses des rayons des sphères ex-inscrites sur les faces d'un tétraèdre est double de l'inverse du rayon de la sphère qui lui est inscrite.}

Les mêmes valeurs (9), substituées dans les équations (6), (7), (8), donnent
\[\left\{\begin{aligned} \pm\frac{2}{\alpha'} &= \frac{1}{\alpha}+\frac{1}{\delta}-\frac{1}{\beta}-\frac{1}{\gamma}, \\ \pm\frac{2}{\beta'} &= \frac{1}{\beta}+\frac{1}{\delta}-\frac{1}{\gamma}-\frac{1}{\alpha}, \\ \pm\frac{2}{\gamma'} &= \frac{1}{\gamma}+\frac{1}{\delta}-\frac{1}{\alpha}-\frac{1}{\beta}; \end{aligned}\right. \tag{11}\]
c'est-à-dire, \Sp{la somme des inverses des rayons des sphères ex-inscrites sur deux des faces d'un tétraèdre, moins la somme des inverses des rayons des sphères ex-inscrites sur ses deux autres faces, est double de l'inverse du rayon de la sphère ex-inscrite sur l'arête des deux premières ou sur l'arête des deux dernières faces.}

On voit donc que les rayons de nos huit sphères sont liés les uns aux autres par quatre relations, au moyen desquelles quatre d'entre eux sont déterminés par les quatre autres.

\NFolio{S1}{219}En ajoutant tour à tour chacune des équations (11) à l'équations\Sic{43} (10), et en les en retranchant, on aura
\[\left\{\begin{aligned} \frac{1}{\alpha}+\frac{1}{\delta} &= \frac{1}{r}\pm\frac{1}{\alpha'}, \\ \frac{1}{\beta}+\frac{1}{\delta} &= \frac{1}{r}\pm\frac{1}{\beta'}, \\ \frac{1}{\gamma}+\frac{1}{\delta} &= \frac{1}{r}\pm\frac{1}{\gamma'}; \end{aligned}\right. \tag{12}\]
\[\left\{\begin{aligned} \frac{1}{\beta}+\frac{1}{\gamma} &= \frac{1}{r}\mp\frac{1}{\alpha'}, \\ \frac{1}{\gamma}+\frac{1}{\alpha} &= \frac{1}{r}\mp\frac{1}{\beta'}, \\ \frac{1}{\alpha}+\frac{1}{\beta} &= \frac{1}{r}\mp\frac{1}{\gamma'}, \end{aligned}\right. \tag{13}\]
c'est-à-dire, \Sp{la somme des inverses des rayons des sphères ex-inscrites sur deux faces d'un tétraèdre, est égal\Sic{44} à la somme ou à la différence des inverses des rayons de la sphère inscrite et de la sphère ex-inscrite sur l'arête de ces deux faces ou sur son opposée.}

Si le tétraèdre est régulier, on a
\[\begin{gathered} \alpha = \beta = \gamma = \delta = 2r, \\ \alpha' = \beta' = \gamma' = \infty; \end{gathered}\]
d'où résulte ce théorème:

\Sp{Si dans un angle trièdre régulier dont les trois angles plans sont les deux tiers d'un angle droit on inscrit une suite de sphères, de manière que chacune d'elles touche celle qui la précède immédiatement, les rayons de ces sphères formeront une progression géométrique dont la raison sera deux.}

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{I18}{No. 18}{18. Théorèmes à démontrer (1828)}
\Source{\emph{Annales de Math\'ematiques} (Gergonne) 18, pp.~302--304, 339--340, 378--380, and 19, pp.~36, 96, 128 (1828)}
\PaperTitle{\NFolio{S1}{223}Théorèmes à démontrer et problèmes à résoudre.}
\Head{\HeadMark{I18-h1118}{Théorèmes sur le quadrilatère complet}Théorèmes sur le quadrilatère complet.}
Quatre droites \(A\), \(B\), \(C\), \(D\) se coupant deux à deux en six points, et se trouvant conséquemment comprises dans un même plan.

\(1^{0}\). Ces quatre droites, prises trois à trois, forment quatre triangles, tels que les cercles circonscrits passent tous quatre par un même point \(P\).

\(2^{0}\). Les centres \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) de ces quatre cercles se trouvent avec le point \(P\) sur la circonférence d'un cinquième cercle.

\(3^{0}\). Les pieds des perpendiculaires abaissées, du point \(P\) sur les directions de \(A\), \(B\), \(C\), \(D\), appartiennent tous quatre à une même droite \(R\), et cette propriété appartient exclusivement au point \(P\).

\(4^{0}\). Les points de concours des perpendiculaires abaissées, des sommets sur les directions des côtés opposés dans les quatre triangles (\(1^{0}\).), appartiennent à une même droite \(R'\).

\(5^{0}\). Les droites \(R\) et \(R'\) sont parallèles, et la droite \(R\) passe par le milieu de la perpendiculaire, abaissée du point \(P\) sur \(R'\).

\(6^{0}\). Les milieux des diagonales du quadrilatère complet, formé par les quatre droites \(A\), \(B\), \(C\), \(D\), appartiennent tous trois à une même droite \(R''\) (\Name{Newton}).

\(7^{0}\). La droite \(R''\) est perpendiculaire commune aux deux droites \(R\), \(R'\).

\(8^{0}\). Pour chacun des quatre triangles (\(1^{0}\).) il y a un cercle inscrit et trois cercles ex-inscrits, ce qui fait en tout \Sp{seize} cercles, dont les centres sont quatre à quatre sur une circonférence, de manière à donner naissance à \Sp{huit} nouveaux cercles.

\(9^{0}\). Ces huit nouveaux cercles se partagent en deux groupes tels que chacun des quatre cercles de l'un de ces groupes coupe orthogonalement tous les cercles de l'autre groupe; on en conclut que les centres des \NFolio{S1}{224}cercles des deux groupes sont sur deux droites perpendiculaires l'une à l'autre.

\(10^{0}\). Enfin ces deux dernières droites se coupent au point \(P\), mentionné ci-dessus.

\ShortRule
\Head{\HeadMark{I18-h1131}{Autres théorèmes de géométrie}Autres théorèmes de géométrie.}
\(1^{0}\). Si l'on décrit trois cercles \(A\), \(B\), \(C\), de manière que chacun d'eux touche un des côtés d'un triangle et les prolongemens des deux autres, et si l'on décrit ensuite trois autres cercles \(A'\), \(B'\), \(C'\), de manière que chacun d'eux touche deux des trois premiers extérieurement et le troisième intérieurement, ces trois derniers se couperont en un même point \(P\), et les droites qui joindront ce point \(P\) aux centres des trois premiers seront respectivement perpendiculaires aux trois côtés du triangle.

\(2^{0}\). Si l'on décrit quatre sphères \(A\), \(B\), \(C\), \(D\), de manière que chacune d'elles touche une des faces d'un tétraèdre et les prolongemens des trois autres, et si l'on décrit ensuite quatre autres sphères \(A'\), \(B'\), \(C'\), \(D'\), de manière que chacune d'elles touche trois des quatre premières extérieurement et la quatrième intérieurement, ces quatre dernières se couperont en un même point \(P\), et les droites qui joindront ce point \(P\) aux centres des quatre premières seront respectivement perpendiculaires aux quatre faces du tétraèdre.

\ShortRule
\Head{\HeadMark{I18-h1135}{Théorèmes sur l’Hexagrammum mysticum}Théorèmes sur l'Hexagrammum mysticum.}
Six points, pris arbitrairement sur le périmètre d'une conique quelconque, sont les sommets de \Sp{soixante} hexagones inscrits et les points de contact de \Sp{soixante} hexagones circonscrits (\Name{Carnot}, Géométrie de position), lesquels jouissent des propriétés suivantes:

\begin{Facing}
\(1^{0}\). Dans chacun des hexagones inscrits les points de concours des directions des côtés opposés appartiennent tous trois à une même droite \(D\) (\Name{Pascal}), de sorte qu'on obtient ainsi soixante droites \(D\);

\Across
\(1^{0}\). Dans chacun des hexagones circonscrits, les droites qui joignent les sommets opposés concourent toutes trois en un même point \(P\) (\Name{Brianchon}), de sorte qu'on obtient ainsi soixante points \(P\).

\end{Facing}

\begin{Facing}
\(2^{0}\). Ces soixante droites \(D\) concourent, trois à trois, en un même point \(p\), de sorte qu'on obtient ainsi vingt points \(p\);

\Across
\(2^{0}\). Ces soixante points \(P\) appartiennent, trois à trois, à une même droite \(d\), de sorte qu'on obtient ainsi vingt droites \(d\);

\end{Facing}

\begin{Facing}
\NFolio{S1}{225}\(3^{0}\). Ces vingt points \(p\) appartiennent, quatre à quatre, à une même droite \(\delta\), de sorte qu'on obtient ainsi cinq droites \(\delta\);

\Across
\NFolioR{S1}{225}\(3^{0}\). Ces vingt droites \(d\) concourent, quatre à quatre, en un même point \(\varpi\), de sorte qu'on obtient ainsi cinq points \(\varpi\);

\end{Facing}

\begin{Facing}
\(4^{0}\). Ces cinq droites \(\delta\) concourent en un même point \(\varpi'\);

\Across
\(4^{0}\). Ces cinq points \(\varpi\) appartiennent à une même droite \(\delta'\);

\end{Facing}

\(5^{0}\). Les soixante points \(P\) sont les pôles respectifs des soixante droites \(D\);

\(6^{0}\). Les vingt points \(p\) sont les pôles respectifs des vingt droites \(d\);

\(7^{0}\). Les cinq points \(\varpi\) sont les pôles respectifs des cinq droites \(\delta\);

\(8^{0}\). Enfin, le point \(\varpi'\) est le pôle de la droite \(\delta'\).

\ShortRule
\Head{\HeadMark{I18-h1150}{Théorèmes de géométrie}Théorèmes de géométrie.}
I. Soient deux cercles \(C\), \(c\), non concentriques, donnés sur un même plan, et que, pour fixer les idées, nous supposons d'abord intérieurs l'un à l'autre.

Soient tracés une suite de cercles \(O_{1}\), \(O_{2}\), \(O_{3}\), \(O_{4}\), \(\ldots\), le premier assujetti seulement à être inscrit dans l'espace que laissent entre eux les deux cercles \(C\), \(c\) et chacun des autres assujetti non seulement à être inscrit dans cet espace, mais encore à toucher celui qui le précède immédiatement dans la série.

En poursuivant la construction de cette série de cercles, ou bien elle se prolongera indéfiniment, en donnant sans cesse des cercles différens de ceux qui auront déjà été tracés, ou bien au contraire, après avoir fait \(n\) fois le tour de l'espace compris entre les deux cercles donnés \(C\), \(c\), on parviendra à un dernier cercle \(O_{m}\) qui se trouvera tangent au premier \(O_{1}\), de sorte que la série se terminera à ce dernier cercle.

On propose d'abord de démontrer que cette circonstance est indépendante de la situation du premier cercle \(O_{1}\) de la série, et qu'elle ne dépend uniquement que des grandeur et situation respectives des deux cercles donnés \(C\), \(c\); c'est-à-dire, que suivant les grandeur et situation de ces deux cercles, la série sera finie ou illimitée, quel que soit le cercle \(O_{1}\).

On propose en outre de démontrer que, quand la série est limitée, en représentant respectivement par \(R\), \(r\) les rayons des deux cercles \(C\), \(c\), et par \(d\) la distance entre leurs centres, on doit avoir cette équation remarquable
\[(R-r)^{2}-4rR\operatorname{tang}^{2}\frac{n}{m}\pi = d^{2}.\] \NFolio{S1}{226}Si les deux cercles donnés sont hors l'un de l'autre, l'équation sera
\[(R+r)^{2}+4rR\operatorname{tang}^{2}\frac{n}{m}\pi = d^{2}\]\Fn{Voici un théorème beaucoup plus simple qui doit également être vrai. Soient deux cercles \(C\), \(c\), non concentriques, tracés dans un même plan et que, pour fixer les idées, nous supposons intérieurs l'un à l'autre. \NPar Soient \(A_{1}\), \(A_{2}\), \(A_{3}\), \(A_{4}\), \(\ldots\) une suite de cordes de \(C\) tangentes à \(c\), la première étant arbitraire et chacune des suivantes étant assujettie à avoir une extrémité commune avec celle qui la précède immédiatement. \NPar Ou bien le nombre de ces cordes sera illimité, ou bien, après avoir fait \(n\) fois le tour de l'espace, compris entre les deux cercles \(C\), \(c\), on parviendra à une dernière corde \(A_{m}\) qui se terminera au point de départ de la première \(A_{1}\), de sorte que les \(m\) cordes formeront un polygone étoilé, inscrit dans \(C\) et circonscrit à \(c\). \NPar Il s'agirait d'abord de prouver que ces circonstances ne dépendent aucunement de la situation de la première corde \(A_{1}\), mais uniquement des rayons \(R\), \(r\) des deux cercles et de la distance \(d\) entre leurs centres. Il s'agirait en outre d'assigner dans le dernier cas le rapport qui doit exister entre les grandeurs \(m\), \(n\), \(R\), \(r\), \(d\). \NPar Il a déjà été établi (Annales, tom. I, pag. 149, tom. III, pag. 346 et tom. XIV, pag. 54) que, dans le cas de \(m = 3\) et \(n = 1\), cette relation est \[R^{2}\mp 2rR = d^{2}.\] On peut aussi se proposer le même théorème pour deux cercles tracés sur la surface d'une sphère, et il a été démontré (Annales, tom. XIV, pag. 59) que, dans le cas de \(m = 3\) et \(n = 1\), on doit avoir \[\{\sin(R+r)+\sin(R-r)\}\{3\sin(R\mp r)-\sin(R\pm r)\} = 4\sin^{2}d.\] \Right{\Name{J. D. Gergonne.}}}.

\noindent Les mêmes choses ont lieu pour des cercles tracés sur la surface d'une sphère; l'équation est alors
\[\cos(R\mp r)\pm 2\sin r\sin R\operatorname{tang}^{2}\frac{n}{m}\pi = \cos d.\]

II. Soient deux sphères \(S\), \(s\), non concentriques, que, pour fixer les idées, nous supposons d'abord intérieures l'une à l'autre; et soit inscrite arbitrairement une troisième sphère \(\Sigma\) dans l'intervalle qui les sépare.

Soit ensuite décrite une suite de sphères \(O_{1}\), \(O_{2}\), \(O_{3}\), \(O_{4}\), \(\ldots\) dont la première \(O_{1}\) soit simplement assujettie à toucher à la fois les trois sphères \(S\), \(s\), \(\Sigma\); tandis que chacune des autres sera assujettie non seulement à toucher ces trois mêmes sphères, mais encore à toucher celle qui la précède immédiatement dans la série.

Ou bien la série de ces sphères se prolongera indéfiniment, ou bien, après \(n\) révolutions autour de la sphère \(s\), on rencontrera une dernière sphère \(O_{m}\), touchant la première \(O_{1}\), et il s'agirait d'abord de prouver que ces circonstances ne dépendent aucunement ni de la situation arbritraire\Sic{45} de la sphère \(\Sigma\), ni de la situation également arbitraire de la première sphère \(O_{1}\) de la série; mais uniquement des rayons \(R\), \(r\) des deux sphères données \(S\) et \(s\), et de la distance \(d\) entre leurs centres.

\NFolio{S1}{227}Il s'agirait de prouver, en outre, qu'on aura, dans le dernier cas,
\[(R\pm r)^{2}\mp 16r\Sic{46}\sin^{2}\frac{n}{m}\pi = d^{2};\]
les signes inférieurs répondant au cas où les sphères données \(S\), \(s\) sont extérieures l'une à l'autre.

\ShortRule
\Head{\HeadMark{I18-h1162}{Problème de situation}Problème de situation.}
Le nombre des faces d'un polyèdre étant donné, on peut demander, de quelle nature peuvent être ces faces. On trouve pour les cas les plus simples les résultats que voici:
\[\text{Corps}\left\{\begin{array}{r|c|c|c|c} & & \multicolumn{3}{c}{\text{Nombre des Faces.}} \\ & \text{Nombre des cas.} & \text{Triangul.} & \text{Quadrang.} & \text{Pentag.} \\ \hline \text{Tétraèdre} & 1 & 4 & \text{---} & \text{---} \\ \hline \text{Pentaèdres} & 1 & 4 & 1 & \text{---} \\ & 2 & 2 & 3 & \text{---} \\ \hline \text{Hexaèdres} & 1 & 6 & \text{---} & \text{---} \\ & 2 & 5 & \text{---} & 1 \\ & 3 & 4 & 2 & \text{---} \\ & 4 & 3 & 2 & 1 \\ & 5 & 2 & 4 & \text{---} \\ & 6 & 2 & 2 & 2 \\ & 7 & \text{---} & 6 & \text{---} \end{array}\right.\]
Quelle est la loi générale?

\ShortRule
\Head{\HeadMark{I18-h1165}{Problème de géométrie}Problème de géométrie.}
Si dans un angle trièdre donné quelconque on inscrit une suite de sphères, de telle sorte que chacune d'elles touche celle qui la précède immédiatement, quelle loi suivront les rayons des sphères ainsi inscrites?

\ShortRule
\NFolio{S1}{228}\Head{\HeadMark{I18-h1168}{Théorèmes de géométrie}Théorèmes de géométrie.}
\begin{Facing}
Soient sur un même plan six points dont trois sur une droite et trois sur une autre. Si l'on joint, deux à deux, les points d'une série à ceux de l'autre série par \Sp{neuf} droites, ces droites se couperont, deux à deux en \Sp{dix-huit} nouveaux points, distribués, trois à trois, sur \Sp{six} droites qui concourront elles-mêmes, trois à trois, en \Sp{deux} nouveaux points.

\Across
Soient sur un même plan six droites dont trois concourant en un point et trois en un autre. Les droites d'une série auront avec celles de l'autre série \Sp{neuf} points d'intersection; ces points détermineront, deux à deux, \Sp{dix-huit} nouvelles droites, concourant, trois à trois, en \Sp{six} points qui seront eux-mêmes, trois à trois, sur \Sp{deux} nouvelles droites.

\end{Facing}

\selectlanguage{german}\frenchspacing
\UnitStart{I19}{No. 19}{19. Systematische Entwickelung (1832)}
\Source{Book, Berlin: Fincke, 1832}
\PaperTitle{\NFolio{S1}{229}Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander,}
\Center{mit Berücksichtigung der Arbeiten alter und neuer Geometer über Porismen, Projections-Methoden, Geometrie der Lage, Transversalen, Dualität und Reciprocität, etc.}
\Right{„En observant ce que les résultats particuliers avaient de commun entre eux, on est successivement parvenu à des résultats fort étendus, et les sciences mathématiques sont à la fois devenues plus générales et plus simples.“}
\Right{\Name{Laplace}, Leçons à l'Ecole normale.}
\Center{Erster Theil.}
\Center{Hierzu Taf. XXVI--XXXVII \Go{or-fig-I19.1}{Fig. 1}--\Go{or-fig-I19.57}{57}.}
\noindent \NFolio{S1}{230}Dieses (unvollendet gebliebene) Werk ist i. J. 1832 (zu Berlin bei Fincke) erschienen.

\NFolio{S1}{231}\Center{Seiner Excellenz}
\Center{dem}
\Center{Herrn Geheimen Staatsminister}
\Center{Freiherrn von Humboldt}
\Center{widmet diese Schrift}
\Center{als ein Zeichen}
\Center{seiner innigsten}
\Center{Verehrung und Dankbarkeit}
\NFolio{S1}{233}\Head{\HeadMark{I19-h1185}{Vorrede}Vorrede.}
Das vorliegende Werk enthält die Endresultate mehrjähriger Forschungen nach solchen räumlichen Fundamentaleigenschaften, die den Keim aller Sätze, Porismen und Aufgaben der Geometrie, womit uns die ältere und neuere Zeit so freigebig beschenkt hat, in sich enthalten. Für dieses Heer von auseinander gerissenen Eigenthümlichkeiten musste sich ein leitender Faden und eine gemeinsame Wurzel auffinden lassen, von wo aus eine umfassende und klare Uebersicht der Sätze gewonnen, ein freierer Blick in das Besondere eines jeden und seiner Stellung zu den übrigen geworfen werden kann. Wenn Jemand alle bis jetzt bekannt gewordenen Sätze und Aufgaben nach den bisher üblichen Vorschriften zu beweisen und zu lösen sich vornehmen wollte, so wäre dazu viel Zeit und Mühe erforderlich, und am Ende hätte man doch nur eine Sammlung von auseinander liegenden, wenn auch sehr scharfsinnigen, Kunststücken, aber kein organisch zusammenhängendes Ganze zu Stande gebracht. Gegenwärtige Schrift hat es versucht, den Organismus aufzudecken, durch welchen die verschiedenartigsten Erscheinungen in der Raumwelt mit einander verbunden sind. Es giebt eine geringe Zahl von ganz einfachen Fundamentalbeziehungen, worin sich der Schematismus ausspricht, nach welchem sich die übrige Masse von Sätzen folgerecht und ohne alle Schwierigkeit entwickelt. Durch gehörige Aneignung der wenigen Grundbeziehungen macht man sich zum Herrn des ganzen Gegenstandes; es tritt Ordnung in das Chaos ein, und man sieht, wie alle Theile naturgemäss in einander greifen, in schönster Ordnung sich in Reihen stellen, und verwandte zu wohlbegrenzten Gruppen sich vereinigen. Man gelangt auf diese Weise gleichsam in den Besitz der Elemente, von welchen die Natur ausgeht, um mit möglichster Sparsamkeit und auf die einfachste Weise den Figuren unzählig viele Eigenschaften verleihen zu können. Hierbei macht weder die synthetische noch die analytische Methode den Kern der Sache aus, der darin besteht, dass die Abhängigkeit der Gestalten von einander und \NFolio{S1}{234}die Art und Weise aufgedeckt wird, wie ihre Eigenschaften von den einfacheren Figuren zu den zusammengesetzteren sich fortpflanzen. Dieser Zusammenhang und Uebergang ist die eigentliche Quelle aller übrigen vereinzelten Aussagen der Geometrie. Eigenschaften der Figuren (wie z. B. die conjugirten Durchmesser der Kegelschnitte, sechs Puncte oder Strahlen, welche Involution bilden, das mystische Sechseck und Sechsseit, u. s. w.), von deren Vorhandensein man sich sonst durch künstliche Beweise überzeugen musste, und die, wenn sie gefunden waren, als etwas Wunderbares dastanden, zeigen sich nun als nothwendige Folgen der unscheinbarsten Eigenschaften der aufgefundenen Grundelemente, und jene sind a priori durch diese gesetzt.

Wenn nun wirklich in diesem Werke gleichsam der Gang, den die Natur befolgt, aufgedeckt wird, so werden alle hier synthetisch entwickelten Resultate sich natürlicher Weise auch durch analytische Hülfsmittel auffinden lassen, was meines Erachtens durchaus nichts \Sp{Ueberraschendes} in sich tragen kann. Der Analyst, der dieses ausführt, hat nicht mehr als seine Pflicht gethan, wenn er jeden Fortschritt der Wissenschaft benutzt und sich denselben so zur Lehre dienen lässt, dass seine Methode darnach vervollständigt wird. Auch ist es recht eigentlich seine Sache, jene Resultate zu verallgemeinern, und ich sollte meinen, dass seine Arbeit nicht an ihrem Werthe verlieren würde, wenn er es unterliesse, gegen seinen Wegweiser sich vornehm zu \Sp{geberden}.

Der Streit, welcher sich vor nicht langer Zeit zwischen den zwei, in Rücksicht auf die Geometrie verdienstvollsten, französischen Mathematikern über den Vorzug des \Sp{Princips der Dualität} und der \emph{Théorie des polaires réciproques} entspann\Fn{\emph{Bulletin universel}, août 1827, pag. 109, und \emph{Annales de Mathématiques}, tom. XVIII, pag. 125.}, wird, wie ich glaube, durch die vorliegende Entwickelung unzweideutig entschieden, so dass ich es nicht für nöthig halte, hier darauf weiter einzugehen. Die Dualität tritt mit den Grundgebilden zugleich hervor, jene Theorie hingegen kommt erst später als Resultat bestimmter Verbindungen der Grundgebilde zum Vorschein. Wenn aber auch das \Name{Gergonne}'sche Princip sich in dieser Hinsicht als das primitivere, der Quelle näher liegende, bewährt, so hat doch \Name{Poncelet} ein gleich grosses Verdienst, so viel zur Entwickelung und Förderung der synthetischen Geometrie beigetragen zu haben, dass diese fortan nicht mehr mit jener Geringschätzung behandelt werden darf, welche man ihr in neuerer Zeit gar zu oft und gar zu leichtfertig zu Theil werden liess. Uebrigens tritt die genannte Theorie durch die gegenwärtige Entwickelung in vollständigerer und allgemeinerer Gestalt hervor, als es in ihrer früheren Darstellungsweise geschehen konnte, wobei indessen nicht zu übersehen ist, \NFolio{S1}{235}dass der scharfsinnige \Name{Moebius} zuerst eine freiere Auffassung dieser Theorie ans Licht gefördert hat (Barycentrischer Calcül).

Das ganze Werk wird seiner äusseren Eintheilung nach aus fünf Theilen und zugleich aus fünf Abschnitten bestehen, von denen der erste „\Sp{projectivische Gerade, ebene Strahlbüschel und Ebenenbüschel;}“ der zweite „\Sp{projectivische Ebenen und Strahlbüschel} (im Raume);“ der dritte „\Sp{projectivische Räume;}“ der vierte „\Sp{Correlations-Systeme und Netze} (mit Einschluss der \Sp{Involutions-Systeme und Netze});“ und der fünfte „\Sp{ausführliche und umfassende Behandlung der Curven und Flächen zweiten Grades, durch Construction und gestützt auf projectivische Eigenschaften,}“ enthält. Ausserdem werden noch zwei Theile mit diesem Werke in Verbindung gebracht, wovon der eine „\Sp{über Puncte und Axen der mittleren Entfernung} (mit Einschluss der mittleren harmonischen Entfernung), \Sp{über Transversalen, etc.}“ handeln wird, und worauf vorhergegangene projectivische Eigenschaften angewandt werden, der andere Theil hingegen der Elementargeometrie gewidmet ist, und der Hauptsache nach „\Sp{eine systematische Entwickelung der Aufgaben und Sätze über das Schneiden und Berühren der Kreise in der Ebene und auf der Kugelfläche, und der Kugeln}“ enthalten wird. Dieser letztere Theil sollte schon früher im Druck erscheinen und war bereits im J. 1826 bis auf einen Anhang, welcher verschiedene Anwendungen der stereographischen Projection enthalten sollte, ausgearbeitet, was auch schon anderweitig angegeben worden (\Sp{Journal f. Mathem.} Bd. I, S. 163)\Fn{\Go{or-f-S1-21}{S. 21} dieser Ausgabe.}; allein da mehrere darin enthaltene Betrachtungen nur besondere Fälle von solchen sind, welche in den erstgenannten fünf Theilen vorkommen, und wiederum einige über Kreise und Kugeln selbstständig entwickelte Sätze sich unmittelbar auf bestimmte Systeme von Curven und Flächen zweiten Grades übertragen lassen, wie solches in jenen fünf Theilen nachgewiesen wird, so ist es zweckmässiger, ihn erst nach diesen folgen zu lassen.

Die Hauptresultate, welche in diesem Werk entwickelt werden, habe ich schon vor mehreren Jahren gefunden (und zwar die letzten vor der Mitte des Jahres 1828), in einer Epoche, wo mir als Privatlehrer mehr Zeit und Musse zu Gebote stand als seither, wo nicht selten drückende Amtsgeschäfte die Ausarbeitung verzögerten. Dass mittlerweile Einiges davon ins Publicum gekommen ist (wie z. B. namentlich ein Theil der Resultate in \Go{or-I19-s59}{§ 59} dieses Bandes), ist leicht erklärlich, da ich kein Geheimniss daraus machte. Diese \Sp{Theilnahme} war mir ein Beweis, dass meine Untersuchungen Beifall finden, sie erregt jetzt in mir die Hoffnung, dass nun auch die vollständige Mittheilung derselben nicht unberücksichtigt \NFolio{S1}{236}bleiben werde, denn es ist nicht unwahrscheinlich, dass durch gehörige Verschmelzung von Resultaten und Ideen des Einen mit Methoden des Anderen noch mehr als \Sp{eine neue Entdeckung} sich machen lassen werde.

Da frühere Arbeiten von mir, welche ich in einzelnen Abhandlungen im \Sp{Journal für Mathematik} und in den \emph{Annales de Mathématiques} bekannt gemacht habe, den Beifall von unparteiischen Sachkennern sich erworben haben\Fn{Siehe \emph{Annales de Mathém.} tom. XVII, (\Go{or-I19-s7}{No. 7}, \Go{or-I19-s10}{10}), XVIII u. XIX; \emph{Bulletin des sciences mathématiques}, tom. VII, VIII, IX, X u. XI, 1827--1829; Allgemeine \Sp{Literatur-Zeitung}, 1831; --- \Sp{Mathemat. Wörterb.} Thl. 5 u. 6; u. s. w. Auch sind viele Resultate daraus schon in Lehrbücher und andere Werke aufgenommen worden, so wie auch eine Abhandlung und mehrere einzelne meiner Sätze von \Name{Gergonne}, dem Herausgeber der genannten \Sp{Annalen}, ins Französische übersetzt worden sind.}, so glaube ich wohl mit einiger Zuversicht die Hoffnung hegen zu dürfen, dass nun auch der gegenwärtigen Arbeit, welche nach derselben Methode, aber in einer allgemeineren, umfassenderen Anlage begonnen ist, eine nicht minder günstige Aufnahme zu Theil werden wird. Hierzu füge ich den Wunsch, dass der geneigte Beurtheiler die von mir unterlassene Auseinandersetzung des Verhältnisses meiner Arbeit zu den älteren und neueren Arbeiten Anderer über denselben Gegenstand ergänzen möge. Alle wichtigeren, schon von Anderen aufgestellten Sätze habe ich, so weit mein Wissen reichte, ihren Urhebern einzeln zugeschrieben.

Berlin, im September 1832.

\Right{Steiner.}
\NFolio{S1}{237}\Head{\HeadMark{I19-h1194}{Einleitende Begriffe}Einleitende Begriffe.}
\SecKey{I19-s1}1. Die in der Geometrie erforderlichen Grundvorstellungen sind: der \Sp{Raum}, die \Sp{Ebene}, die \Sp{Gerade} (gerade Linie) und der \Sp{Punct}. Zum Behufe der in dem vorliegenden Werke durchzuführenden Betrachtungen ist es erforderlich, einerseits diese Elemente in Ansehung der Art und Weise, wie sie einander untergeordnet sind, d. h., wie die einen die anderen in sich enthalten, und andererseits bestimmte Zusammenstellungen derselben auf folgende Weise scharf aufzufassen und als \Sp{Grundgebilde} festzuhalten:

I. \Sp{Die Gerade.} In der Geraden ist eine unzählige Menge unmittelbar auf einander folgender Puncte denkbar, die sich, von irgend einem derselben ausgehend, nach zwei entgegengesetzten Seiten hin ins Unendliche erstrecken.

II. \Sp{Der ebene Strahlbüschel.} Durch jeden Punct in einer Ebene sind unzählige Gerade möglich; die Gesammtheit aller solcher Geraden soll „\Sp{ebener Strahlbüschel}“, oder „\Sp{Strahlbüschel in der Ebene}“ heissen, nämlich die Geraden sollen, in Ansehung dieser Zusammenstellung, „\Sp{Strahlen}“ heissen, und der Punct, in welchem sich die Strahlen schneiden, soll „\Sp{Mittelpunct}“ des Strahlbüschels genannt werden.

III. \Sp{Der Ebenenbüschel.} Durch jede Gerade sind unendlich viele Ebenen denkbar; alle solche Ebenen zusammengefasst sollen „\Sp{Ebenenbüschel}“, und die Gerade, in welcher sich die Ebenen schneiden, soll „\Sp{Axe}“ des Ebenenbüschels heissen.

IV. \Sp{Die Ebene.} In der Ebene sind zahllose Gerade und Puncte, oder ebene Strahlbüschel enthalten. (Jeder Punct der Ebene ist Mittelpunct eines in ihr liegenden Strahlbüschels.)

V. \Sp{Der Strahlbüschel im Raume.} Durch jeden Punct im Raume sind nach allen möglichen Richtungen unzählige Gerade oder Strahlen denkbar; alle solche Strahlen insgesammt sollen „\Sp{Strahlbüschel im Raume}“, oder schlechthin „\Sp{Strahlbüschel}“, und der Punct, in welchem \NFolio{S1}{238}sich die Strahlen schneiden, soll „\Sp{Mittelpunct}“ des Strahlbüschels heissen. Ein solcher Strahlbüschel enthält nicht nur unendlich viele Strahlen, sondern er umfasst auch zahllose ebene Strahlbüschel (II.) und Ebenenbüschel (III.) als untergeordnete Gebilde oder Elemente; denn es giebt endlos viele Ebenen, die durch dessen Mittelpunct gehen, und alle Strahlen, die in eine solche Ebene fallen, bilden einen ebenen Strahlbüschel, und alle solche Ebenen, die durch einen und denselben Strahl gehen, bilden einen Ebenenbüschel; von solchen ebenen Strahlbüscheln und Ebenenbüscheln soll aber gesagt werden, sie liegen im Strahlbüschel im Raume.

Die Betrachtung der vorstehenden fünf Raumgebilde, nämlich das Beziehen derselben aufeinander bei verschiedenartigen Verbindungen und Zusammenstellungen, macht den Gegenstand der ersten fünf Theile des vorliegenden Werkes aus. Das Ergebniss wird zeigen, \Sp{dass diese Gebilde in der That die eigentliche Grundlage der synthetischen Geometrie sind.}

Die Fundamentalbeziehungen, auf welchen alle Untersuchungen beruhen, sind folgende.

Es werden aufeinander bezogen:

a) \Sp{Gerade und ebene Strahlbüschel.} Zuerst werden eine Gerade und ein ebener Strahlbüschel so aufeinander bezogen, dass ihre Elemente gepaart sind, d. h., dass jedem Punct der Geraden ein bestimmter Strahl des Strahlbüschels entspricht. Sodann werden sowohl Gerade unter sich, als ebene Strahlbüschel unter sich ähnlicherweise aufeinander bezogen.

b) \Sp{Ebenenbüschel und sowohl Gerade als ebene Strahlbüschel.} Ein Ebenenbüschel und eine Gerade oder ein ebener Strahlbüschel werden so aufeinander bezogen, dass ihre Elemente gepaart sind, d. h., dass jeder Ebene des Ebenenbüschels ein bestimmter Punct der Geraden, oder ein bestimmter Strahl des Strahlbüschels entspricht. Aehnlicherweise werden Ebenenbüschel unter sich aufeinander bezogen.

c) \Sp{Ebenen und Strahlbüschel (im Raume).} Zuerst werden eine Ebene und ein Strahlbüschel so aufeinander bezogen, dass ihre Elemente sich wie, folgt, entsprechen:

jedem Punct in der Ebene \(\ldots\) ein Strahl im Strahlbüschel,

jeder Geraden in der Ebene \(\ldots\) eine Ebene im Strahlbüschel.

\noindent Sodann geschieht die Beziehung auch so, dass ihre Elemente einander in anderer Ordnung entsprechen. Aehnlicherweise werden sowohl Ebenen unter sich, als Strahlbüschel unter sich aufeinander bezogen.

d) \Sp{Räume unter sich.} Zuerst werden zwei Räume (d. h. der ganze oder absolute Raum doppelt gedacht, so dass beide Räume einander \NFolio{S1}{239}durchdringen) so auf einander bezogen, dass jedem Element des einen Raumes ein bestimmtes, gleichartiges Element des anderen Raumes entspricht; und weiter werden sie so auf einander bezogen, dass auch ungleichartige Elemente einander entsprechen.

So wie die Grundgebilde ihrer Natur nach einander entgegengesetzt sind, nämlich:

\(\alpha\)) die Gerade \(\ldots\) dem ebenen Strahlbüschel,

\(\beta\)) die Gerade \(\ldots\) dem Ebenenbüschel,

\(\gamma\)) der ebene Strahlbüschel \(\ldots\) dem Ebenenbüschel,

\(\delta\)) die Ebene \(\ldots\) dem Strahlbüschel

\noindent und sich solchergestalt auf einander beziehen lassen, dass ihre Elemente einander paarweise entsprechen, ebenso stehen auch im Allgemeinen ihre Eigenschaften, ihre Verbindungen (zu Figuren) und die aus diesen hervorgehenden Sätze einander auf bestimmte Weise entgegen, d. h., kommen der einen Art von Gebilden gewisse Eigenschaften oder Sätze zu, so finden bei der jedesmaligen entgegengesetzten Art von Gebilden ebenfalls bestimmte, jenen entsprechende, aber ihnen entgegengesetzte Eigenschaften und Sätze statt. Das Wesen dieser Dualität von Eigenschaften und Sätzen ist also durch die Grundgebilde selbst, d. h. durch die umfassende Vorstellung der Raumelemente, nothwendig bedingt. Damit die Begründung dieser Dualität auf naturgemässe, klare Weise hervortrete und sich als wahr bewähren möge, soll die Betrachtung, so viel es sich thun lässt, so geführt werden, dass die einander entgegenstehenden Gebilde immer zugleich untersucht, ihre entsprechenden Eigenschaften und Sätze zugleich entwickelt und neben einander gestellt werden.

Der Hauptinhalt, oder das Wesentliche der gesammten Resultate, die durch dieses Werk erzielt und erreicht werden, besteht, wie es sich schon aus der vorstehenden Uebersicht ohngefähr entnehmen lässt: „\Sp{In Untersuchungen über die Abhängigkeit der Gestalten (Figuren) von einander.}“

\NFolio{S1}{240}\Head{\HeadMark{I19-h1218}{Erster Abschnitt. Betrachtung der Geraden, der ebenen Strahlbüschel und der Ebenenbüschel in Hinsicht ihrer projectivischen Beziehungen unter einander}Erster Abschnitt.\NL Betrachtung der Geraden, der ebenen Strahlbüschel und der Ebenenbüschel in Hinsicht ihrer projectivischen Beziehungen unter einander.}
\ShortRule
\Head{\HeadMark{I19-h1220}{Erstes Kapitel. Von projectivischen Geraden und ebenen Strahlbüscheln in der Ebene}Erstes Kapitel.\NL Von projectivischen Geraden und ebenen Strahlbüscheln in der Ebene.}
\ShortRule
\Head{\HeadMark{I19-h1222}{Eine Gerade und ein ebener Strahlbüschel}Eine Gerade und ein ebener Strahlbüschel.}
\SecKey{I19-s2}2. Befinden sich ein ebener Strahlbüschel \(\mathfrak{B}\) (\Go{or-fig-I19.1}{Fig. 1}) und irgend eine Gerade \(\mathrm{A}\), die nicht durch dessen Mittelpunct geht, in einer Ebene, so haben sie folgende Beziehung zu einander:

\Figs{\OneFig{I19.1}{1}}
Durch jeden Punct \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) der Geraden geht ein Strahl \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) des Strahlbüschels, und umgekehrt, jeder Strahl des letzteren begegnet der Geraden in irgend einem Puncte. Um die Aufeinanderfolge der Strahlen sowohl als der Puncte richtig aufzufassen, lasse man in der Vorstellung einen Strahl sich bewegen, so dass er nach und nach in die Lage eines jeden der übrigen gelangt, so wird der ihm zugehörige Punct gleichzeitig die Gerade durchlaufen und nach und nach die Stelle eines jeden der übrigen Puncte einnehmen. Man lasse z. B. den Strahl \(\mathrm{p}\), vom Mittelpuncte \(\mathfrak{B}\) aus betrachtet, sich rechts herum bewegen, so dass er nach einander in die Lage von \(\mathrm{d}\), \(\mathrm{a}\), \(\mathrm{f}\), \(\mathrm{q}\), \(\mathrm{h}\), \(\mathrm{c}\), \(\mathrm{b}\) kommt, so wird der Punct \(\mathfrak{p}\) die Gerade so durchlaufen, dass er nacheinander in die Stellen \(\mathfrak{d}\), \(\mathfrak{a}\), \(\mathfrak{f}\), \(\mathfrak{q}\), \(\mathfrak{h}\), \(\mathfrak{c}\), \(\mathfrak{b}\) gelangt und folglich sich stets nach \Sp{einer und derselben Richtung} hin bewegt. Nur in der einzigen besonderen Lage des Strahles, wo er nämlich mit der Geraden \(\mathrm{A}\) parallel ist, welches etwa bei \(\mathrm{q}\) der Fall sein mag, findet kein wirkliches Schneiden desselben mit der Geraden statt; da aber sowohl \Sp{vor} als \Sp{nach} dieser Lage stets ein wirkliches Schneiden stattfindet, und zwar, da der unmittelbar vorhergehende Durchschnitt in der grösstmöglichen Ferne auf der Seite über \(\mathfrak{h}\Sic{47}\) hinaus, und der unmittelbar nachfolgende \NFolio{S1}{241}Durchschnitt in der grösstmöglichen Ferne auf der anderen Seite über \(\mathfrak{f}\Sic{48}\) hinaus liegt, so soll in der Folge der Uebereinstimmung wegen gesagt werden, der Strahl \(\mathrm{q}\) sei nach dem \Sp{unendlich entfernten Puncte} der Geraden \(\mathrm{A}\) gerichtet, und es soll dieser unendlich entfernte Punct, wenngleich derselbe in der Figur nicht wirklich anzutreffen ist, durch \(\mathfrak{q}\) bezeichnet werden. Demnach hätte die Gerade \(\mathrm{A}\) nur \Sp{einen} unendlich entfernten Punct \(\mathfrak{q}\), und man kann sich denselben sowohl nach der einen Seite (über \(\mathfrak{h}\) hinaus) als nach der anderen (über \(\mathfrak{f}\) hinaus) hin liegend vorstellen\Fn{Dass in einer Geraden nur \Sp{ein einziger} unendlich entfernter Punct gedacht werden darf, wird in der Folge durch viele unbestreitbare Thatsachen bestätiget werden. Dahin gehören z. B. die Asymptoten der Hyperbel. Eine Gerade kann bekanntlich die Hyperbel nur in \Sp{einem} Puncte berühren. Nun wird aber allgemein die Asymptote als Tangente angesehen, deren Berührungspunct unendlich entfernt ist; da aber zwei Arme der Hyperbel nach entgegengesetzten Seiten hin sich der Asymptote in's Unendliche fort gleichmässig nähern, so muss folglich ihr Berührungspunct sowohl nach der einen als nach der anderen Seite hin unendlich entfernt liegen, und folglich ist in der Asymptote nur ein einziger unendlich entfernter Punct anzunehmen.}. Auch folgt hiernach, dass umgekehrt ein Strahl, der nach dem unendlich entfernten Puncte der Geraden \(\mathrm{A}\) gerichtet ist, nothwendiger Weise mit ihr parallel sein muss.

Von den Puncten in der Geraden \(\mathrm{A}\) zeichnet sich demnach einer vor allen übrigen auf eine eigenthümliche und bestimmte Weise aus, nämlich der unendlich entfernte Punct \(\mathfrak{q}\). Die besondere Eigenschaft dieses Punctes gewährt in der Folge öfter grosse Vortheile, wenn man ihn anstatt irgend eines der übrigen Puncte zu Hülfe nimmt. Der ihm zugehörige Strahl \(\mathrm{q}\), der nämlich mit der Geraden \(\mathrm{A}\) parallel ist, soll von nun an „\Sp{Parallelstrahl}“ heissen. Dieser Strahl gewährt ähnliche Vortheile, wie jener Punct, nach welchem er gerichtet ist.

Hat man auf obige Weise einen ebenen Strahlbüschel \(\mathfrak{B}\) und eine Gerade \(\mathrm{A}\) dergestalt auf einander bezogen, dass ihre Elemente paarweise zusammengehören, nämlich dass die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) in der Geraden \(\mathrm{A}\) den Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) im Strahlbüschel \(\mathfrak{B}\) entsprechen, so kann man diese Beziehung festhalten, während man die Gebilde (\(\mathrm{A}\), \(\mathfrak{B}\)) selbst auf irgend eine Weise ihre ursprüngliche Lage ändern lässt, d. h., man kann dieselben in eine solche Lage gebracht denken, wie etwa in (\Go{or-fig-I19.2}{Fig. 2}), wo zwar nicht mehr die Strahlen des Strahlbüschels durch die ihnen entsprechenden Puncte der Geraden gehen, aber wo sowohl jene Strahlen für sich, als diese Puncte für sich ihre gegenseitige Lage nicht geändert haben. Jede solche veränderte Lage der Gebilde, wo nämlich die Strahlen des Strahlbüschels \(\mathfrak{B}\) nicht mehr durch die ihnen ursprünglich zugehörigen Puncte der Geraden \(\mathrm{A}\) gehen, soll fortan „\Sp{schiefe Lage}“ heissen, wogegen die ursprüngliche Lage „\Sp{perspectivisch}“ genannt werden soll. Ferner sollen \NFolio{S1}{242}die Gebilde \(\mathrm{A}\), \(\mathfrak{B}\), wenn sie auf die angegebene Weise aufeinander bezogen sind, dass nämlich ihre Elemente (Puncte und Strahlen) nach der Ordnung, in der sie einander paarweise entsprechen, bestimmt und festgehalten sind, „\Sp{projectivisch}“ heissen. Wenn übrigens in der Folge gesagt wird, zwei Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) seien \Sp{perspectivisch}, so will dies so viel sagen, als die Gebilde seien \Sp{projectivisch} und befinden sich in \Sp{perspectivischer} Lage.

\Figs{\OneFig{I19.2}{2}}
Die soeben festgestellten Benennungen, die leicht unpassend scheinen dürften, werden durch ihre Uebereinstimmung mit anderen Benennungen, welche ganz sachgemäss sind, und weiter unten festgesetzt werden, gerechtfertigt.

\SecKey{I19-s3}3. Befinden sich ein ebener Strahlbüschel \(\mathfrak{B}\) und eine Gerade \(\mathrm{A}\), die projectivisch sind, in perspectivischer Lage, so ist mit jedem Strahl des Strahlbüschels der ihm entsprechende Punct in der Geraden, und umgekehrt mit dem letzteren der erstere unmittelbar gegeben. Anders verhält es sich, wenn sich die Gebilde in schiefer Lage befinden. Hier wird man nur, wenn mehrere entsprechende Elementenpaare gegeben sind, durch dieselben mittelst bestimmter Gesetze (Relationen) zu jedem anderen Element des einen Gebildes das entsprechende Element des anderen Gebildes finden, oder die Gebilde in ihre ursprüngliche perspectivische Lage zurückbringen können. Diese Gesetze sollen nun zunächst gesucht werden.

Die Puncte in der Geraden \(\mathrm{A}\) sind unter sich durch ihre Abstände von einander, und die Strahlen des Strahlbüschels \(\mathfrak{B}\) sind unter sich durch die zwischen ihnen liegenden Winkel bestimmt. Daher müssen sich die genannten Gesetze auf diese Abstände und Winkel beziehen. Die einfachste Bestimmung eines Winkels besteht aber darin, dass man zwischen seinen Schenkeln ein rechtwinkliges Dreieck annimmt und das Verhältniss zweier Seiten desselben festhält. Dieses führt daher zu folgenden Betrachtungen:

Es sei \(\mathrm{p}\) (\Go{or-fig-I19.1}{Fig. 1}) derjenige Strahl, der auf der Geraden \(\mathrm{A}\) senkrecht ist. Aus einem beliebigen Puncte \(\alpha\) des Strahles \(\mathrm{a}\) und aus \(\mathfrak{a}\) seien auf den Strahl \(\mathrm{d}\) die Lothe \(\alpha\delta\), \(\mathfrak{ad}_{1}\) herabgelassen, dann sind einerseits die rechtwinkligen Dreiecke \(\mathfrak{Bpd}\) und \(\mathfrak{ad}_{1}\mathfrak{d}\), und andererseits die rechtwinkligen Dreiecke \(\mathfrak{Bad}_{1}\) und \(\mathfrak{B}\alpha\delta\) ähnlich, so dass
\[\frac{\mathfrak{Bp}}{\mathfrak{Bd}} = \frac{\mathfrak{ad}_{1}}{\mathfrak{ad}} \text{ und } \frac{\mathfrak{ad}_{1}}{\mathfrak{Ba}} = \frac{\alpha\delta}{\mathfrak{B}\alpha},\]
woraus durch Verbindung folgt:
\[\mathfrak{Bp}.\mathfrak{ad} = \mathfrak{Ba}.\mathfrak{Bd}\cdot\frac{\alpha\delta}{\mathfrak{B}\alpha}. \tag{1}\]

Durch das Verhältniss \(\alpha\delta:\mathfrak{B}\alpha\) wird der Winkel zwischen den Strahlen \(\mathrm{a}\), \(\mathrm{d}\) bestimmt oder gemessen, und zwar ist dieses Verhältniss von der Lage des angenommenen Punctes \(\alpha\) unabhängig, d. h., es bleibt unverändert, wo man auch diesen Punct in dem Strahle \(\mathrm{a}\) annehmen mag. Ein \NFolio{S1}{243}solches winkelmessendes Verhältniss nennt man gewöhnlich \Sp{Sinus}, so dass, wenn man den genannten Winkel durch (\(\mathrm{ad}\)) bezeichnet, das in Rede stehende Verhältniss durch \(\sin(\mathrm{ad})\) vorgestellt wird. Diese Bezeichnung kann hier beibehalten werden, ohne dass dadurch die Art der Betrachtung (die Methode) aufhört synthetisch zu sein, weil durch dieselbe nur ein gewisses, durch zwei Gerade (\(\alpha\delta\), \(\alpha\mathfrak{B}\)) darstellbares, den gedachten Winkel bestimmendes Verhältniss angedeutet wird. Die Gleichung (1) verwandelt sich dadurch in folgende:
\[\mathfrak{Bp}.\mathfrak{ad} = \mathfrak{Ba}.\mathfrak{Bd}.\sin(\mathrm{ad}), \tag{2}\]
oder
\[\frac{\mathfrak{ad}}{\sin(\mathrm{ad})} = \frac{\mathfrak{Ba}.\mathfrak{Bd}}{\mathfrak{Bp}}. \tag{3}\]

„\Sp{Dieser Ausdruck (3) zeigt die Beziehung, die zwischen einem Winkel (\(\mathrm{ad}\)) des Strahlbüschels \(\mathfrak{B}\) und dem ihm entsprechenden Abschnitt \(\mathfrak{ad}\) der Geraden \(\mathrm{A}\) stattfindet.}“

Dieselbe Beziehung lässt sich, wie es der Gegensatz erfordert, andererseits auf entsprechende Weise durch
\[\frac{\mathfrak{ad}}{\sin(\mathrm{ad})} = \frac{\mathfrak{Bp}}{\sin(\mathrm{Aa}).\sin(\mathrm{Ad})} \tag{4}\]
ausdrücken, wovon man sich leicht überzeugen wird\Fn{Diese Beziehung (3, 4) wird sich in der Folge noch öfter als sehr fruchtbar bewähren.}.

\SecKey{I19-s4}4. Da man auf gleiche Weise zwischen jedem Winkel des Strahlbüschels \(\mathfrak{B}\) und dem ihm entsprechenden Abschnitte der Geraden \(\mathrm{A}\) einen ähnlichen Ausdruck findet wie der eben gefundene (\Go{or-I19-s3}{§ 3}, \Go{or-I19-s3}{3}), so hat man für vier beliebige Elementenpaare, etwa für \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) nachstehende sechs Ausdrücke:
\[\begin{array}{llll} \text{(1)} & \frac{\mathfrak{ad}}{\sin(\mathrm{ad})} = \frac{\mathfrak{Ba}.\mathfrak{Bd}}{\mathfrak{Bp}}, & \text{(4)} & \frac{\mathfrak{bc}}{\sin(\mathrm{bc})} = \frac{\mathfrak{Bb}.\mathfrak{Bc}}{\mathfrak{Bp}}, \\ \text{(2)} & \frac{\mathfrak{ac}}{\sin(\mathrm{ac})} = \frac{\mathfrak{Ba}.\mathfrak{Bc}}{\mathfrak{Bp}}, & \text{(5)} & \frac{\mathfrak{bd}}{\sin(\mathrm{bd})} = \frac{\mathfrak{Bb}.\mathfrak{Bd}}{\mathfrak{Bp}}, \\ \text{(3)} & \frac{\mathfrak{ab}}{\sin(\mathrm{ab})} = \frac{\mathfrak{Ba}.\mathfrak{Bb}}{\mathfrak{Bp}}, & \text{(6)} & \frac{\mathfrak{cd}}{\sin(\mathrm{cd})} = \frac{\mathfrak{Bc}.\mathfrak{Bd}}{\mathfrak{Bp}}. \end{array}\]

Vier von diesen Ausdrücken, nämlich (1), (2), (4), (5), lassen sich, wie leicht zu sehen, so verbinden, dass man hat:
\[\frac{\mathfrak{ad}}{\sin(\mathrm{ad})}:\frac{\mathfrak{bd}}{\sin(\mathrm{bd})} = \frac{\mathfrak{ac}}{\sin(\mathrm{ac})}:\frac{\mathfrak{bc}}{\sin(\mathrm{bc})}, \tag{7}\] \NFolio{S1}{244}oder
\[\frac{\mathfrak{ad}}{\mathfrak{bd}}:\frac{\mathfrak{ac}}{\mathfrak{bc}} = \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}. \tag{I}\]

Dieser Ausdruck ist, wie man sieht, nicht mehr von der Lage der Gebilde \(\mathfrak{B}\), \(\mathrm{A}\) abhängig, da in ihm nicht mehr die begrenzten Theile \(\mathfrak{Ba}\), \(\mathfrak{Bb}\), \(\ldots\) der Strahlen vorkommen, er gilt demnach sowohl für die \Sp{schiefe} als \Sp{perspectivische} Lage der Gebilde, und folglich enthält er das oben (\Go{or-I19-s3}{§ 3}) verlangte Gesetz. Nämlich er zeigt:

„\Sp{Dass bei irgend vier entsprechenden Elementenpaaren \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) ein gewisses Doppelverhältniss \(\left[\frac{\mathfrak{ad}}{\mathfrak{bd}}:\frac{\mathfrak{ac}}{\mathfrak{bc}}\right]\), gebildet aus vier Abschnitten der Geraden \(\mathrm{A}\), gleich ist dem Doppelverhältniss \(\left[\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}\right]\), welches auf entsprechende Weise aus den Sinus derjenigen Winkel des Strahlbüschels \(\mathfrak{B}\), die jenen Abschnitten entsprechen, gebildet ist.}“

Die Art, wie die Doppelverhältnisse zusammengesetzt sind, ist leicht zu sehen. Nämlich das Doppelverhältniss links ist aus den vier Abständen zweier Puncte (\(\mathfrak{a}\), \(\mathfrak{b}\)) von den beiden übrigen (\(\mathfrak{c}\), \(\mathfrak{d}\)) gebildet, und zwar so, dass das Verhältniss \(\left(\frac{\mathfrak{ad}}{\mathfrak{bd}}\right)\) der Abstände der zwei ersteren Puncte von einem der letzteren (\(\mathfrak{d}\)) durch das Verhältniss \(\left(\frac{\mathfrak{ac}}{\mathfrak{bc}}\right)\) ihrer Abstände von dem anderen (\(\mathfrak{c}\)), in gleicher Ordnung genommen, gemessen wird. Das Doppelverhältniss rechts ist auf entsprechende Weise zusammengesetzt.

Es ist gleichgültig, welches der beiden Punctepaare oder Strahlenpaare man als das erste annimmt, denn die Glieder des obigen Ausdrucks (I) lassen sich, ohne dass dadurch die Gleichung gestört wird, wie folgt, umstellen:
\[\frac{\mathfrak{ad}}{\mathfrak{ac}}:\frac{\mathfrak{bd}}{\mathfrak{bc}} = \frac{\sin(\mathrm{ad})}{\sin(\mathrm{ac})}:\frac{\sin(\mathrm{bd})}{\sin(\mathrm{bc})},\]
wo nun, im Vergleich mit vorhin, \(\mathfrak{c}\) und \(\mathfrak{d}\) das erste und \(\mathfrak{a}\) und \(\mathfrak{b}\) das zweite Punctepaar ist, und wo Aehnliches von den beiden Strahlenpaaren gilt.

Die vier Puncte, so wie die vier Strahlen aber lassen sich auf drei wesentlich verschiedene Arten einander paarweise entgegenstellen, nämlich:
\[\begin{array}{lccccccl} \alpha) & \text{die} & \text{Puncte} & \mathfrak{a}, \mathfrak{b} & \text{den} & \text{Puncten} & \mathfrak{c}, \mathfrak{d}; & \alpha) \text{ die Strahlen } \mathrm{a}, \mathrm{b} \text{ den Strahlen } \mathrm{c}, \mathrm{d}; \\ \beta) & \text{-} & \text{-} & \mathfrak{a}, \mathfrak{c} & \text{-} & \text{-} & \mathfrak{b}, \mathfrak{d}; & \beta) \text{ - - } \mathrm{a}, \mathrm{c} \text{ - - } \mathrm{b}, \mathrm{d}; \\ \gamma) & \text{-} & \text{-} & \mathfrak{a}, \mathfrak{d} & \text{-} & \text{-} & \mathfrak{b}, \mathfrak{c}; & \gamma) \text{ - - } \mathrm{a}, \mathrm{d} \text{ - - } \mathrm{b}, \mathrm{c}. \end{array}\]

Da man für jede dieser drei Zusammenstellungen auf gleiche Weise einen ähnlichen Ausdruck findet wie den obigen (I), so hat man statt des \NFolio{S1}{245}letzteren zugleich folgende drei Ausdrücke:
\[\left\{\begin{aligned} \text{(8)}\quad \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} &= \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}, \\ \text{(9)}\quad \frac{\mathfrak{ab}}{\mathfrak{cb}}:\frac{\mathfrak{ad}}{\mathfrak{cd}} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{cd})}, \\ \text{(10)}\quad \frac{\mathfrak{ab}}{\mathfrak{db}}:\frac{\mathfrak{ac}}{\mathfrak{dc}} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{db})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{dc})}. \end{aligned}\right. \tag{II}\]

Je zwei Puncte oder Strahlen, die bei einer von diesen drei Zusammenstellungen als ein Paar zusammengefasst werden, sollen fortan „\Sp{zugeordnete}“ Puncte oder Strahlen heissen.

In Hinsicht der gegenseitigen Lage der zwei zugeordneten Punctepaare oder Strahlenpaare sind zwei merklich verschiedene Fälle zu unterscheiden, nämlich:

a) entweder folgen die Puncte oder Strahlen jedes Paares unmittelbar nach einander, wie z. B. in den beiden Zusammenordnungen (\(\beta\)) und (\(\gamma\)); oder

b) die Puncte oder Strahlen der beiden Paare folgen abwechselnd aufeinander, wie z. B. in der Zusammenordnung (\(\alpha\)).

Diese Fälle sind immer für die vier Puncte und für die ihnen entsprechenden vier Strahlen \Sp{übereinstimmend}, d. h., befinden sich erstere im Falle (a), so sind es auch letztere, und befinden sich erstere im Falle (b), so sind es auch die letzteren; und auch umgekehrt.

\SecKey{I19-s5}5. Aus dem allgemeinen Gesetze (\Go{or-I19-s4}{§ 4}) über vier beliebige Elementenpaare der projectivischen Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) lassen sich unmittelbar nachstehende Folgerungen ziehen:

Hält man bei der perspectivischen Lage der Gebilde (\Go{or-fig-I19.1}{Fig. 1}) die vier Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) in der Geraden \(\mathrm{A}\) fest, während man den Mittelpunct \(\mathfrak{B}\) des Strahlbüschels \(\mathfrak{B}\) sich beliebig in der Ebene herum bewegen lässt, sowohl auf der einen als auf der anderen Seite der Geraden \(\mathrm{A}\), so ändern sich zwar die Winkel, welche die vier Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) mit einander einschliessen, in jedem Augenblicke, aber die aus den Sinus dieser Winkel zusammengesetzten Doppelverhältnisse in den obigen Ausdrücken (\Go{or-I19-s4}{§ 4}, II) behalten unveränderliche Werthe, nämlich diese Werthe sind stets den Werthen der entsprechenden Doppelverhältnisse (links) gleich, welche aus den Abständen der vier festen Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) von einander zusammengesetzt sind. --- Werden umgekehrt die vier Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) des Strahlbüschels \(\mathfrak{B}\) in bestimmter Lage festgehalten, während die Gerade \(\mathrm{A}\) ihre Lage auf alle mögliche Weise ändert, so ändern sich zwar mit der Lage der Geraden auch zugleich ihre Abschnitte zwischen den jedesmaligen vier Durchschnittspuncten \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\), aber die aus diesen Abschnitten zusammengesetzten Doppelverhältnisse (\Go{or-I19-s4}{§ 4}, II) behalten stets dieselben Werthe, weil \NFolio{S1}{246}sie nämlich stets den Werthen der entsprechenden Doppelverhältnisse rechts gleich sind. Es folgt daraus der nachstehende Doppelsatz:

\begin{Facing}
„\Sp{Bei allen Strahlbüscheln, von welchen vier Strahlen durch die nämlichen vier bestimmten Puncte (\(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) einer Geraden \(\mathrm{A}\) gehen, haben die drei Doppelverhältnisse, die sich aus den Sinus der von den jedesmaligen vier Strahlen eingeschlossenen Winkel zusammensetzen lassen, einerlei Werthe;}“ nämlich diese Werthe sind jedesmal den Werthen der drei Doppelverhältnisse gleich, welche aus den Abständen der vier festen Puncte von einander zusammengesetzt sind.

\Across
„\Sp{Bei allen Geraden, welche die nämlichen vier bestimmten Strahlen (\(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\)) eines Strahlbüschels \(\mathfrak{B}\) schneiden, haben die drei Doppelverhältnisse, die sich aus den Abständen der jedesmaligen vier Durchschnittspuncte (\(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) von einander zusammensetzen lassen, einerlei Werthe;}“ nämlich diese Werthe sind jedesmal den Werthen der drei Doppelverhältnisse gleich, welche aus den Sinus der von den vier festen Strahlen eingeschlossenen Winkel zusammengesetzt sind.

\end{Facing}

Den Satz rechts hat ein französischer Mathematiker, \Name{Brianchon}, zuerst bekannt gemacht, in einer schätzbaren Abhandlung über die Linien der zweiten Ordnung (\emph{Mémoire sur les lignes du second ordre}, p. 7, Paris 1817).

\SecKey{I19-s6}6. Ferner folgt aus dem obigen Gesetz (\Go{or-I19-s4}{§ 4}) unmittelbar:

\(\alpha\)) „\Sp{Dass das ganze System der einander entsprechenden Elementenpaare zweier projectivischen Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) bestimmt sei, sobald irgend drei Paare gegeben sind, d. h., wenn irgend drei Elementenpaare gegeben sind, so kann mittelst derselben zu jedem gegebenen vierten Element des einen Gebildes das entsprechende Element des anderen Gebildes gefunden werden, und die Gebilde lassen sich dadurch, wenn sie sich in schiefer Lage befinden, in die ursprüngliche oder perspectivische Lage zurückbringen.}“

Diese Behauptung mag, wie folgt, noch näher erörtert werden.

I. Es seien z. B. die drei Elementenpaare \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) (\Go{or-fig-I19.2}{Fig. 2}) gegeben, so kann daraus zu jedem beliebig gegebenen vierten Strahl \(\mathrm{d}\) des Strahlbüschels \(\mathfrak{B}\) der entsprechende Punct \(\mathfrak{d}\) in der Geraden \(\mathrm{A}\), oder umgekehrt, zu diesem, wenn er gegeben ist, kann jener gefunden werden. Denn vermöge eines jeden der drei Ausdrücke (\Go{or-I19-s4}{§ 4}, II), z. B. vermöge des Ausdruckes
\[\frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}\]
ist im ersten Falle der Werth des Verhältnisses \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\), und im anderen \NFolio{S1}{247}Falle der Werth des Verhältnisses \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}\) durch die jedesmaligen übrigen drei Verhältnisse gegeben.

Nun kann, wenn das Verhältniss \(\mathfrak{ad}:\mathfrak{bd}\) gegeben ist und die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) fest sind, der gesuchte Punct \(\mathfrak{d}\) offenbar nur an zwei Stellen dieser Bedingung genügen, und zwar sind diese in Bezug auf die zwei festen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) dadurch unterschieden, dass der Punct \(\mathfrak{d}\) das eine Mal \Sp{zwischen} denselben und das andere Mal \Sp{jenseits} derselben liegt. Von diesen zwei Lagen kann aber dem Puncte \(\mathfrak{d}\) jedesmal nur eine zukommen, und zwar wird durch die gegenseitige Lage der vier gegebenen Strahlen entschieden, welche von beiden es sei, denn je nachdem die einander zugeordneten Strahlenpaare \(\mathrm{a}\) und \(\mathrm{b}\), \(\mathrm{c}\) und \(\mathrm{d}\) \Sp{nacheinander} oder \Sp{abwechselnd} sich folgen, findet auch bei den Punctepaaren \(\mathfrak{a}\) und \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{d}\) \Sp{Folge} oder \Sp{Abwechslung} statt (\Go{or-I19-s4}{§ 4}), wodurch dann jedesmal entschieden werden kann, welche der zwei genannten Lagen dem Puncte \(\mathfrak{d}\) zukomme.

Ebenso kann, wenn der Punct \(\mathfrak{d}\) gegeben und dagegen der Strahl \(\mathrm{d}\) gesucht wird, der letztere dem gegebenen Verhältnisse \(\sin(\mathrm{ad}):\sin(\mathrm{bd})\) nur in zwei verschiedenen Lagen genügen, und durch die gegenseitige Lage der vier gegebenen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) wird entschieden, in welcher von beiden Lagen allein er dem gegebenen Puncte \(\mathfrak{d}\) entsprechen kann.

Späterhin werden sich sehr bequeme Mittel darbieten (\Go{or-I19-s24}{§ 24}, IV), um das jedesmalige gesuchte Element schnell und sicher zu finden\Fn{Sollte über die zwiefache Lage des jedesmaligen gesuchten Elementes bloss aus den in Zahlen gegebenen Werthen der Verhältnisse \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\), \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}\) entschieden werden, ohne Ansicht der Figur, so müsste man bei der Zusammensetzung der Verhältnisse in dem obigen Ausdrucke die Verschiedenheit der Lage der Elemente gegen einander durch die Zeichen \(+\) und \(-\) bemerklich machen; so würde alsdann das Vorzeichen der Verhältnisse \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\), \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}\) über das Zweifelhafte der Lage des gesuchten Elementes entscheiden.}.

II. Ferner wird die obige Behauptung (\(\alpha\)) durch folgende Betrachtung erwiesen, die zugleich Anleitung giebt, die Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) aus der \Sp{schiefen} (\Go{or-fig-I19.2}{Fig. 2}) in die \Sp{perspectivische} Lage (\Go{or-fig-I19.1}{Fig. 1}) zurückzubringen.

Sind nämlich \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) (\Go{or-fig-I19.5}{Fig. 5}) die drei gegebenen Puncte in der Geraden \(\mathrm{A}\), und betrachtet man von den drei gegebenen Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) vorerst nur zwei, etwa \(\mathrm{a}\), \(\mathrm{b}\), so ist, wenn diese durch die festen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) gehen und einen bestimmten Winkel (\(\mathrm{ab}\)) einschliessen sollen, der Ort des Scheitels \(\mathfrak{B}\) dieses Winkels auf zwei bestimmte gleiche Kreislinien \(\mathfrak{aBb}\), \(\mathfrak{aB}_{1}\mathfrak{b}\) beschränkt, die beide durch die zwei festen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) gehen. Eben so ist, wenn man die zwei Strahlen \(\mathrm{a}\), \(\mathrm{c}\) allein unter der Bedingung betrachtet, dass sie durch die festen Puncte \(\mathfrak{a}\), \(\mathfrak{c}\) gehen und einen gegebenen Winkel (\(\mathrm{ac}\)) einschliessen sollen, der Ort des Scheitels \(\mathfrak{B}\) dieses Winkels \NFolio{S1}{248}auf zwei bestimmte gleiche Kreislinien \(\mathfrak{aBc}\), \(\mathfrak{aB}_{1}\mathfrak{c}\) beschränkt, die durch die Puncte \(\mathfrak{a}\), \(\mathfrak{c}\) gehen. Daher lassen sich die Scheitel der beiden gegebenen Winkel (\(\mathrm{ab}\)), (\(\mathrm{ac}\)), wenn ihre Schenkel \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) durch die festen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) gehen sollen, nur in denjenigen beiden Puncten \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) vereinigen, in welchen sich die auf einerlei Seite der Geraden \(\mathrm{A}\) liegenden Ortskreise einander (ausser in \(\mathfrak{a}\)) zum zweiten Male schneiden.

\Figs{\OneFig{I19.5}{5}}
Dadurch ist offenbar die Richtigkeit der obigen Behauptung (\(\alpha\)) dargethan. Denn befänden sich die beiden Gebilde \(\mathfrak{B}\), \(\mathrm{A}\) in beliebiger schiefer Lage, wie etwa in (\Go{or-fig-I19.2}{Fig. 2}), so folgt aus dieser Betrachtung, dass sie, sobald drei entsprechende Elementepaare \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) gegeben sind, nicht auf wesentlich verschiedene Arten in perspectivische Lage gebracht werden können, d. h. in solche Lage gebracht werden können, wo die drei gegebenen Strahlen durch die ihnen entsprechenden drei Puncte gehen. Nämlich wird z. B. die Lage der Geraden \(\mathrm{A}\) als fest angenommen, etwa in (\Go{or-fig-I19.5}{Fig. 5}), so kann wohl der Strahlbüschel auf beiden Seiten derselben entweder in die Lage von \(\mathfrak{B}\) oder in die Lage von \(\mathfrak{B}_{1}\) gebracht werden, aber offenbar wird in beiden Fällen jeder beliebige vierte Strahl \(\mathrm{d}\) des Strahlbüschels mit dem nämlichen Puncte \(\mathfrak{d}\) der Geraden \(\mathrm{A}\) zusammentreffen. Oder wird der Strahlbüschel \(\mathfrak{B}\) in irgend einer Lage als fest angenommen, etwa in (\Go{or-fig-I19.6}{Fig. 6}), so kann wohl die Gerade entweder in die Lage von \(\mathrm{A}\) oder in die Lage von \(\mathrm{A}_{1}\) gebracht werden, und zwar so, dass \(\mathrm{A}\) und \(\mathrm{A}_{1}\) parallel sind, und wo der Mittelpunct \(\mathfrak{B}\) des Strahlbüschels in der Mitte zwischen ihnen liegt, aber offenbar wird in beiden Fällen jeder beliebige vierte Punct \(\mathfrak{d}\) der Geraden mit dem nämlichen Strahl \(\mathrm{d}\) des Strahlbüschels \(\mathfrak{B}\) zusammentreffen.

\Figs{\OneFig{I19.6}{6}}
Aus der vorstehenden Betrachtung, so wie auch aus der obigen (I), folgt ferner zugleich:

\(\beta\)) „\Sp{Dass man bei zwei beliebig liegenden Gebilden \(\mathfrak{B}\), \(\mathrm{A}\) ganz nach Willkür drei Paar Elemente \(\mathrm{a}\) und \(\mathfrak{a}\), \(\mathrm{b}\) und \(\mathfrak{b}\), \(\mathrm{c}\) und \(\mathfrak{c}\) auswählen und sodann festsetzen könne, die Gebilde sollen projectivisch und diese Elementenpaare sollen entsprechende Elementenpaare sein.}“

Endlich folgt noch durch Umkehrung der nachstehende Satz:

\(\gamma\)) „\Sp{Sind die Elemente \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) zweier Gebilde \(\mathfrak{B}\) und \(\mathrm{A}\) der Reihe nach solchergestalt gepaart, dass je vier Elementenpaare dem obigen Gesetze} (\Go{or-I19-s4}{§ 4}, II) \Sp{genügen, wobei nothwendiger Weise die jedesmaligen vier Elemente des einen Gebildes mit denen des anderen Gebildes übereinstimmende gegenseitige Lage haben müssen, so sind die Gebilde in Beziehung auf alle jene Elementenpaare projectivisch.}“

\SecKey{I19-s7}7. In Ansehung der obigen Ausdrücke (\Go{or-I19-s4}{§ 4}, II), die das Gesetz darstellen, welchem bei zwei projectivischen Gebilden \(\mathrm{A}\), \(\mathfrak{B}\) im Allgemeinen \NFolio{S1}{249}je vier entsprechende Elementenpaare \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) unterworfen sind, können verschiedene besondere Fälle eintreten, die nämlich von eigenthümlicher Lage der jedesmaligen vier Elemente herrühren, von denen einige interessant genug sind, um hier näher erörtert zu werden.

Es können nämlich \Sp{erstens} solche Fälle eintreten, wo die in den genannten Ausdrücken enthaltenen Doppelverhältnisse vereinfacht werden, und zwar dadurch, dass in einem solchen Doppelverhältniss zwei Glieder gleich werden und gegen einander gehoben werden können, oder dass das Doppelverhältniss (wenn es sich auf die vier Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) bezieht), auf sonstige Art auf ein einfaches Verhältniss gebracht wird. Dahin gehören z. B. folgende Fälle:

\begin{Facing}
Wenn von den vier Puncten in der Geraden \(\mathrm{A}\) entweder a) einer in der Mitte zwischen zwei anderen liegt, oder b) wenn einer der unendlich entfernte Punct der Geraden ist.

\Across
Wenn von den vier Strahlen des Strahlbüschels \(\mathfrak{B}\) entweder \(\alpha\)) einer mit zwei anderen gleiche Winkel einschliesst, oder \(\beta\)) wenn zwei Strahlen zu einander rechtwinklig sind.

\end{Facing}

I. Denn wenn a) etwa der Punct \(\mathfrak{d}\) (\Go{or-fig-I19.1}{Fig. 1}) in der Mitte zwischen \(\mathfrak{a}\) und \(\mathfrak{b}\) liegt, so ist das Verhältniss \(\frac{\mathfrak{ad}}{\mathfrak{bd}} = 1\), und daher vereinfacht sich in diesem Falle in dem obigen Ausdrucke (\Go{or-I19-s4}{§ 4}, II, 8) das Doppelverhältniss links wie folgt:
\[\mathfrak{ac}:\mathfrak{bc} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}. \tag{1}\]

Wenn ferner b) unter den vier Puncten sich der unendlich entfernte Punct \(\mathfrak{q}\) (\Go{or-I19-s2}{§ 2}) der Geraden \(\mathrm{A}\) befindet, wenn etwa die vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{q}\) gegeben sind, dann sind offenbar die Abstände des letzteren von den drei übrigen, nämlich \(\mathfrak{aq}\), \(\mathfrak{bq}\), \(\mathfrak{cq}\), als einander \Sp{gleich} zu achten, da sie sämmtlich unendlich gross, und nur durch die Abschnitte \(\mathfrak{ab}\), \(\mathfrak{ac}\), \(\mathfrak{bc}\) von einander unterschieden sind, so dass also jedes der drei Verhältnisse \(\frac{\mathfrak{aq}}{\mathfrak{bq}}\), \(\frac{\mathfrak{aq}}{\mathfrak{cq}}\), \(\frac{\mathfrak{bq}}{\mathfrak{cq}}\) schlechthin \(= 1\) ist, und dass folglich in diesem Falle die genannten Doppelverhältnisse (\Go{or-I19-s4}{§ 4}, II), wenn man darin \(\mathfrak{q}\) an die Stelle von \(\mathfrak{d}\) setzt, sich, wie, folgt vereinfachen:
\[\left\{\begin{aligned} \mathfrak{ac}:\mathfrak{bc} &= \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{aq})}{\sin(\mathrm{bq})}, \\ \mathfrak{ab}:\mathfrak{cb} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})}:\frac{\sin(\mathrm{aq})}{\sin(\mathrm{cq})}, \\ \mathfrak{ab}:\mathfrak{ac} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{qb})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{qc})}. \end{aligned}\right. \tag{2}\]

\NFolio{S1}{250}Durch jeden dieser letzteren drei Ausdrücke wird, wie man sieht, der Parallelstrahl \(\mathrm{q}\) bestimmt, sobald irgend drei entsprechende Elementenpaare \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) gegeben sind.

Wenn andererseits \(\alpha\)) etwa der Strahl \(\mathrm{d}\) in der Mitte zwischen \(\mathrm{a}\) und \(\mathrm{b}\) liegt, so ist das Verhältniss \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = 1\), und daher hat man für den Fall, wo \(\mathrm{c}\) und \(\mathrm{d}\) zugeordnete Strahlen sind (\Go{or-I19-s4}{§ 4}, \Go{or-I19-s8}{8}),
\[\frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \sin(\mathrm{ac}):\sin(\mathrm{bc}). \tag{3}\]

Wenn ferner (\(\beta\)) zwei Strahlen, etwa \(\mathrm{a}\) und \(\mathrm{b}\), zu einander senkrecht sind, so ist
\[\sin(\mathrm{bc}) = \cos(\mathrm{ac}), \text{ und } \sin(\mathrm{bd}) = \cos(\mathrm{ad}),\]
oder
\[\sin(\mathrm{ac}) = \cos(\mathrm{bc}), \text{ und } \sin(\mathrm{ad}) = \cos(\mathrm{bd}),\]
und daher hat man, wenn \(\mathrm{a}\) und \(\mathrm{b}\) als zugeordnet angenommen werden (\Go{or-I19-s4}{§ 4}, \Go{or-I19-s8}{8}):
\[\left\{\begin{aligned} & \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \operatorname{tg}(\mathrm{ac}):\operatorname{tg}(\mathrm{ad}), \\ & \text{oder} \\ & \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \operatorname{tg}(\mathrm{bd}):\operatorname{tg}(\mathrm{bc}). \end{aligned}\right. \tag{4}\]

II. Die vorstehenden Fälle geben, wie man bemerken wird, ein bequemes Mittel an die Hand, um den Werth eines gegebenen Doppelverhältnisses, sei dasselbe von vier Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), oder von vier Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) abhängig, durch ein einfaches Verhältniss darzustellen; oder auch umgekehrt, um beliebige Systeme von vier Puncten oder von vier Strahlen zu finden, denen ein Doppelverhältniss zukommt, dessen Werth durch ein einfaches Verhältniss gegeben ist.

Denn soll z. B. der Werth eines von den vier Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), oder von den vier Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) (\Go{or-fig-I19.3}{Fig. 3}) abhängigen Doppelverhältnisses durch ein einfaches Verhältniss dargestellt werden, so kann dies, zufolge des Doppelsatzes in (\Go{or-I19-s5}{§ 5}), wie folgt, geschehen. Da nämlich einerseits die genannten vier Strahlen alle Geraden unter einerlei Doppelverhältniss schneiden, so ist also nur nöthig eine Gerade \(\mathrm{A}_{1}\) so zu ziehen, dass sie entweder

\Figs{\OneFig{I19.3}{3}}
a) die vier Strahlen so schneidet, dass von den vier Durchschnittspuncten irgend einer in der Mitte zwischen zwei anderen liegt (I, a); dieser Bedingung kann die Gerade \(\mathrm{A}_{1}\) offenbar in 12 verschiedenen Richtungen genügen, weil nämlich der Durchschnitt jedes Strahls in der Mitte zwischen je zwei der drei übrigen Durchschnitte liegen kann, mithin giebt es 12 Systeme von parallelen Geraden, welche alle jene Bedingung erfüllen; oder

b) mit irgend einem der vier Strahlen parallel ist (I, b); dieser Bedingung kann also die Gerade \(\mathrm{A}_{1}\) in vier verschiedenen Richtungen genügen, \NFolio{S1}{251}oder es giebt vier Systeme von parallelen Geraden, welche alle diese Bedingung erfüllen; z. B. es sei die Gerade \(\mathrm{A}_{1}\) etwa mit dem Strahle \(\mathrm{c}\) parallel, so werden also die Verhältnisse
\[\frac{\mathfrak{b}_{1}\mathfrak{d}_{1}}{\mathfrak{a}_{1}\mathfrak{d}_{1}}, \quad \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{a}_{1}\mathfrak{d}_{1}}, \quad \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{d}_{1}\mathfrak{b}_{1}}\]
nach der Reihe mit den Doppelverhältnissen in den obigen Ausdrücken (\Go{or-I19-s4}{§ 4}, II) gleiche Werthe haben.

Und da andererseits jeden vier Strahlen eines Strahlbüschels, welche durch die vier festen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) gehen, Doppelverhältnisse von einerlei Werthe zugehören, so ist, um der obigen Forderung zu genügen, nur nöthig, den Mittelpunct eines Strahlbüschels \(\mathfrak{B}_{1}\) so anzunehmen, dass entweder

\(\alpha\)) von den vier Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), welche durch jene festen Puncte gehen, irgend einer in der Mitte zwischen zwei anderen liegt (I, \(\alpha\)); unter dieser Bedingung ist der Ort des Mittelpuncts \(\mathfrak{B}_{1}\) im Ganzen auf 12 bestimmte Kreise beschränkt, deren Mittelpuncte sämmtlich in der festen Geraden \(\mathrm{A}\) liegen, was nachher (\Go{or-I19-s8}{§ 8}, III) bewiesen wird; oder

\(\beta\)) dass von den vier Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\) irgend zwei zu einander senkrecht sind (I, \(\beta\)); vermöge dieser Bedingung ist der Ort des Mittelpuncts \(\mathfrak{B}_{1}\) offenbar auf diejenigen 6 Kreise beschränkt, welche die Abstände der vier festen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) von einander, also die Strecken \(\mathfrak{ab}\), \(\mathfrak{ac}\), \(\mathfrak{ad}\), \(\mathfrak{bc}\), \(\mathfrak{bd}\) und \(\mathfrak{cd}\), zu Durchmessern haben.

\Head{\HeadMark{I19-h1282}{Harmonische Elemente}Harmonische Elemente.}
\SecKey{I19-s8}8. Es kann \Sp{zweitens} der besondere Fall eintreten, wo in den vorhin erwähnten Ausdrücken (\Go{or-I19-s7}{§ 7}) der Werth eines Doppelverhältnisses \(= 1\) wird.

I. Von den drei Ausdrücken (\Go{or-I19-s4}{§ 4}, II) gestattet jedesmal nur einer die Annahme, dass der Werth der darin enthaltenen Doppelverhältnisse \(= 1\) werden könne, z. B. wenn sie sich auf (\Go{or-fig-I19.1}{Fig. 1}) beziehen, so gestattet nur der Ausdruck (\Go{or-I19-s4}{§ 4}, \Go{or-I19-s8}{8}), in welchem die abwechselnden Puncte, so wie die abwechselnden Strahlen einander zugeordnet sind (\Go{or-I19-s4}{§ 4}, b), diese Annahme; dass die beiden übrigen Ausdrücke diese Annahme nicht erlauben, fällt beim blossen Anblick der Figur in die Augen. Wird in der That bei jenem ersteren Ausdrucke eines der beiden Doppelverhältnisse \(= 1\) angenommen, so ist nothwendiger Weise auch das andere \(= 1\), so dass man hat:
\[\frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = 1, \tag{1}\]
und daher zugleich

\begin{Facing}
\noindent \ColDisp{\frac{\mathfrak{ac}}{\mathfrak{bc}} = \frac{\mathfrak{ad}}{\mathfrak{bd}},}{(2)}

\Across
\noindent \ColDisp{\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})} = \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})},}{(2)}

\end{Facing}

\noindent \NFolio{S1}{252}oder

\begin{Facing}
\noindent \ColDisp{\frac{\mathfrak{ca}}{\mathfrak{da}} = \frac{\mathfrak{cb}}{\mathfrak{db}},}{(3)}

\Across
\noindent \ColDisp{\frac{\sin(\mathrm{ca})}{\sin(\mathrm{da})} = \frac{\sin(\mathrm{cb})}{\sin(\mathrm{db})},}{(3)}

\end{Facing}

\noindent woraus man sieht, wie die gegenseitige Lage der beiderseitigen vier Elemente in diesem Falle beschaffen ist, nämlich:

\begin{Facing}
„In diesem Falle liegen die vier Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) so, dass die Abstände zweier zugeordneten (\(\mathfrak{a}\), \(\mathfrak{b}\), oder \(\mathfrak{d}\), \(\mathfrak{c}\)) von den zwei anderen gleiches Verhältniss zu einander haben (proportional sind), d. h., dass das Verhältniss der Abstände eines Punctes von zwei zugeordneten Puncten gleich ist dem in ähnlicher Beziehung genommenen Verhältniss der Abstände des ihm zugeordneten (vierten) Punctes von jenen zwei Puncten.“

\Across
„In diesem Falle liegen die vier Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) so, dass die Sinus der Winkel, welche zwei zugeordnete (\(\mathrm{a}\), \(\mathrm{b}\), oder \(\mathrm{d}\), \(\mathrm{c}\)) mit den zwei anderen einschliessen, gleiches Verhältniss zu einander haben, d. h., dass das Verhältniss der Sinus der Winkel, welche ein Strahl mit zwei zugeordneten Strahlen einschliesst, gleich ist dem in ähnlicher Beziehung genommenen Verhältniss der Sinus der Winkel, welche der vierte Strahl mit jenen zweien einschliesst.“

\end{Facing}

Unter diesen Bedingungen heissen die vier Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) „\Sp{vier harmonische Puncte}“, und die vier Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) „\Sp{vier harmonische Strahlen}“.\Fn{\Name{Lahire} nennt in seinem \emph{Traité des sections coniques} vier solche Strahlen „\emph{harmonicales}“, und \Name{Brianchon} nennt sie in seiner oben erwähnten Schrift „\emph{faisceau harmonique}“.} Ferner sollen in diesem Falle je zwei zugeordnete Puncte (\(\mathfrak{a}\) und \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{d}\)) oder Strahlen (\(\mathrm{a}\) und \(\mathrm{b}\), \(\mathrm{c}\) und \(\mathrm{d}\)) fortan „\Sp{zugeordnete harmonische Puncte} oder \Sp{Strahlen}“ genannt werden.

Dass die neben einander stehenden Gleichungen (2) zugleich statt finden, kann hiernach mit Worten, wie folgt, ausgesprochen werden:

\(\alpha\)) „\Sp{Wenn bei zwei projectivischen Gebilden \(\mathrm{A}\), \(\mathfrak{B}\) irgend vier Elemente des einen Gebildes harmonisch sind, so sind auch die ihnen entsprechenden vier Elemente des anderen Gebildes harmonisch.}“

Dieser Satz lässt nicht nur eine einfache Umkehrung zu, sondern es findet in dieser Hinsicht Folgendes statt:

Da nämlich die Lage von vier harmonischen Elementen so beschaffen ist, dass durch je drei derselben, wofern angegeben ist, welche zwei davon einander zugeordnet sein sollen, offenbar das vierte unzweideutig bestimmt ist, z. B. wenn \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) oder \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) gegeben, und zwar \(\mathfrak{a}\) und \(\mathfrak{b}\), oder \(\mathrm{a}\) und \(\mathrm{b}\) einander zugeordnet sind, so ist \(\mathfrak{d}\) oder \(\mathrm{d}\) genau bestimmt (\Go{or-I19-s6}{§ 6}, I); und da ferner die projectivische Beziehung zweier Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) durch irgend drei entsprechende Elementenpaare, die nach Willkür angenommen \NFolio{S1}{253}werden dürfen, bestimmt ist (\Go{or-I19-s6}{§ 6}, \(\beta\)), so werden also die Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) in Ansehung der beiderseitigen harmonischen Elemente \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) nicht nur auf eine Art, wenn etwa die gleichnamigen Elemente einander entsprechen, projectivisch sein können, sondern vielmehr in allen Fällen, wo irgend zwei zugeordnete harmonische Elemente des einen Gebildes irgend zwei zugeordneten harmonischen Elementen des anderen Gebildes entsprechend angenommen werden, also in 8 Fällen, weil nämlich unter dieser Bedingung die vier Strahlen den vier Puncten \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) in folgenden 8 verschiedenen Rangordnungen entsprechen können:
\[\begin{array}{llll} \mathrm{adbc} & \mathrm{bdac} & \mathrm{dacb} & \mathrm{cadb} \\ \mathrm{acbd} & \mathrm{bcad} & \mathrm{dbca} & \mathrm{cbda}. \end{array}\]

Demnach hat man den nachstehenden Satz:

\(\beta\)) „\Sp{Sind in jedem von zwei Gebilden \(\mathrm{A}\), \(\mathfrak{B}\) irgend vier harmonische Elemente gegeben, und man lässt diese Elemente, nach irgend einer Ordnung genommen, einander paarweise entsprechen, jedoch so, dass irgend zwei zugeordneten harmonischen Elementen des einen Gebildes auch zwei zugeordnete harmonische Elemente des anderen Gebildes entsprechen, welches auf acht verschiedene Arten stattfinden kann, so sind die Gebilde in Ansehung der jedesmaligen vier Elementenpaare projectivisch.}“

II. Statt der obigen allgemeinen Sätze in (\Go{or-I19-s5}{§ 5}) hat man im gegenwärtigen Falle, wo die jedesmaligen vier Elemente harmonisch sind, folgende Sätze (I, \(\alpha\)):

\begin{Facing}
„\Sp{Jede vier Strahlen, die von irgend einem Mittelpunct aus durch vier feste harmonische Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) gehen, sind harmonisch.}“ Oder:

„\Sp{Vier harmonische Puncte bestimmen mit jedem anderen Puncte vier harmonische Strahlen}“\FnM{or4}.

\Across
„\Sp{Jede vier Puncte, in welchen irgend eine Gerade von vier festen harmonischen Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) geschnitten wird, sind harmonisch.}“ Oder:

„\Sp{Vier harmonische Strahlen schneiden jede Gerade in vier harmonischen Puncten}“\FnAgain{}.

\end{Facing}\FnT{or4}{Das Wesentliche der obigen Sätze hat \Name{Carnot} in seinem \emph{Essai sur la théorie des transversales} zuerst gegeben. Einen Theil davon haben schon die Griechen gekannt (\Name{Pappus}, Collect. Mathem. libr. VII. Propos. CXLV).}

III. In Betracht der gegenseitigen Lage, welche vier harmonische Elemente unter sich haben können, finden folgende Umstände statt:

Wenn vier harmonische Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\), von denen \(\mathfrak{a}\) und \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{d}\) einander zugeordnet sind, nach der Ordnung, wie (\Go{or-fig-I19.3}{Fig. 3}) sie vorstellt, auf einander folgen, muss nothwendig \(\mathfrak{d}\) näher bei \(\mathfrak{b}\) als bei \(\mathfrak{a}\) liegen (I, 2), \NFolio{S1}{254}weil dies offenbar für \(\mathfrak{c}\) der Fall ist; und umgekehrt, wenn \(\mathfrak{d}\) näher bei \(\mathfrak{b}\) als bei \(\mathfrak{a}\) ist, so muss \(\mathfrak{c}\) nothwendig allemal jenseits \(\mathfrak{b}\) liegen; oder wäre \(\mathfrak{d}\) näher bei \(\mathfrak{a}\) als bei \(\mathfrak{b}\), so müsste nothwendiger Weise \(\mathfrak{c}\) diesseits \(\mathfrak{a}\) liegen. Ebenso ist für die gegenwärtige Aufeinanderfolge der Puncte erforderlich, dass \(\mathfrak{b}\) näher bei \(\mathfrak{d}\) als bei \(\mathfrak{c}\) liegt. Da das Verhältniss
\[\begin{aligned} \frac{\mathfrak{ac}}{\mathfrak{bc}} &= \frac{\mathfrak{ab}+\mathfrak{bc}}{\mathfrak{bc}} \\ &= 1+\frac{\mathfrak{ab}}{\mathfrak{bc}}, \end{aligned}\]
so sieht man, dass, wenn man die zugeordneten harmonischen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) festhält, während man in Gedanken \(\mathfrak{c}\) von \(\mathfrak{b}\) fortrücken lässt, der Werth dieses Verhältnisses alsdann immer mehr der 1 sich nähert, je weiter \(\mathfrak{c}\) sich von \(\mathfrak{b}\) entfernt, und dass daher \(\mathfrak{d}\) sich gleichzeitig immermehr der Mitte \(\mathfrak{m}\) des festen Abstandes \(\mathfrak{ab}\) nähert, weil das Verhältniss \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\) stets jenem Verhältniss gleich sein muss. Lässt man endlich den unendlich entfernten Punct \(\mathfrak{q}\) der Geraden \(\mathrm{A}\) an die Stelle von \(\mathfrak{c}\) treten, so wird das genannte Verhältniss \(1+\frac{\mathfrak{ab}}{\mathfrak{bq}}\), da \(\mathfrak{bq}\) unendlich gross ist, schlechthin \(=1\), und dann muss nothwendiger Weise \(\mathfrak{d}\) sich in der genannten Mitte \(\mathfrak{m}\) befinden. Denkt man sich ferner die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) fest und lässt jetzt \(\mathfrak{c}\) mehr und mehr dem Puncte \(\mathfrak{b}\) sich nähern, so nähert sich offenbar auch \(\mathfrak{d}\) dem Puncte \(\mathfrak{b}\), und wenn endlich \(\mathfrak{c}\) sich mit \(\mathfrak{b}\) vereinigt, so vereinigt sich zugleich \(\mathfrak{d}\) mit ihnen beiden. Gleicherweise können sich \(\mathfrak{c}\) und \(\mathfrak{d}\) immer mehr dem anderen festen Puncte \(\mathfrak{a}\) nähern, bis sie sich endlich gleichzeitig mit ihm vereinigen.

Andererseits folgt, dass, wenn der Strahl \(\mathrm{d}\) mit den zugeordneten harmonischen Strahlen \(\mathrm{a}\), \(\mathrm{b}\) gleiche Winkel einschliesst, so dass das Verhältniss
\[\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = 1,\]
dann auch
\[\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})} = 1\]
ist, (I, 2), und daher auch \(\mathrm{c}\) mit \(\mathrm{a}\) und \(\mathrm{b}\) gleiche Winkel einschliessen muss, und dass dann folglich \(\mathrm{d}\) und \(\mathrm{c}\) in diesem Falle zu einander rechtwinklig sind (weil sie die Winkel zwischen \(\mathrm{a}\) und \(\mathrm{b}\) hälften). Ferner folgt hier ähnlicherweise wie vorhin bei den vier harmonischen Puncten, dass, wenn \(\mathrm{a}\) und \(\mathrm{b}\) fest sind, während \(\mathrm{c}\) sich dem Strahl \(\mathrm{b}\) nähert, bis er endlich mit ihm zusammenfällt, dann gleichzeitig auch \(\mathrm{d}\) sich mit ihnen beiden vereinigt, und dass ebenso \(\mathrm{c}\) und \(\mathrm{d}\) sich gleichzeitig mit dem anderen festen Strahle \(\mathrm{a}\) vereinigen können.

Aus dieser Betrachtung fliessen folgende Sätze:

\begin{Facing}
\NFolio{S1}{255}\(\alpha\)) „\Sp{Zu irgend zwei festen Puncten \(\mathfrak{a}\), \(\mathfrak{b}\) einer Geraden \(\mathrm{A}\) giebt es unzählige Paare zugeordneter harmonischer Puncte \(\mathfrak{d}\), \(\mathfrak{c}\), und namentlich bilden der in der Mitte zwischen \(\mathfrak{a}\) und \(\mathfrak{b}\) liegende Punct \(\mathfrak{m}\) und der unendlich entfernte Punct \(\mathfrak{q}\) der Geraden \(\mathrm{A}\) ein solches Paar; und ferner ist in jedem der beiden Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) selbst ein solches Paar vereinigt.}“

\Across
\NFolioR{S1}{255}\(\alpha\)) „\Sp{Zu irgend zwei festen Strahlen \(\mathrm{a}\), \(\mathrm{b}\) eines Strahlbüschels \(\mathfrak{B}\) giebt es unzählige Paare zugeordneter harmonischer Strahlen \(\mathrm{d}\), \(\mathrm{c}\), und namentlich sind die zwei Strahlen, welche die von jenen Stralen\Sic{49} eingeschlossenen Winkel hälften, mithin zu einander senkrecht sind, ein solches Paar; und ferner ist mit jedem der Strahlen \(\mathrm{a}\), \(\mathrm{b}\) ein solches Paar vereinigt.}“

\end{Facing}

\begin{Facing}
\(\beta\)) „\Sp{Zu irgend einem festen Punct \(\mathfrak{m}\) einer Geraden \(\mathrm{A}\) und zu dem unendlich entfernten Puncte \(\mathfrak{q}\) derselben giebt es unzählige zugeordnete harmonische Punctepaare, wie etwa \(\mathfrak{a}\), \(\mathfrak{b}\), und zwar sind je zwei solche Puncte gleich weit von jenem festen Puncte \(\mathfrak{m}\) entfernt, und umgekehrt, je zwei Puncte, welche gleich weit von jenem festen Puncte entfernt sind, sind ein solches Paar.}“

\Across
\(\beta\)) „\Sp{Zu irgend zwei zu einander senkrechten und festen Strahlen, etwa \(\mathrm{c}\), \(\mathrm{d}\), eines ebenen Strahlbüschels \(\mathfrak{B}\) giebt es unzählige zugeordnete harmonische Strahlenpaare, wie etwa \(\mathrm{a}\), \(\mathrm{b}\), und zwar sind je zwei solche Strahlen gleich weit von jedem der zwei festen Strahlen entfernt, und umgekehrt, je zwei Strahlen, deren Winkel von jenen zwei festen Strahlen gehälftet werden, sind ein solches Paar.}“

\end{Facing}

\begin{Facing}
\(\gamma\)) „\Sp{Liegt von vier harmonischen Puncten einer in der Mitte zwischen zwei einander zugeordneten, so ist sein zugeordneter unendlich entfernt, und umgekehrt, ist von den vier Puncten einer unendlich entfernt, so liegt sein zugeordneter in der Mitte zwischen den zwei übrigen Puncten.}“

\Across
\(\gamma\)) „\Sp{Schliesst von vier harmonischen Strahlen einer mit zwei einander zugeordneten gleiche Winkel ein, so thut sein zugeordneter ein Gleiches, und umgekehrt, sind zwei zugeordnete Strahlen zu einander senkrecht, so hälften sie die von den beiden anderen Strahlen eingeschlossenen Winkel.}“

\end{Facing}

Die letzten Sätze (\(\gamma\)), welche eigentlich schon in (\(\alpha\)) und (\(\beta\)) enthalten sind, sind deshalb nochmals deutlicher ausgesprochen worden, weil sie sich auf die einfachsten Fälle von vier harmonischen Elementen beziehen; Fälle, die öfter vorkommen und unter gewissen Umständen, wie leicht zu erachten, Bequemlichkeit und Vortheile gewähren. Solche einfache Fälle \NFolio{S1}{256}lassen sich, wenn beliebige vier harmonische Elemente gegeben sind, zufolge der obigen Sätze (II), wie folgt, darstellen (vergl. \Go{or-I19-s7}{§ 7}, II).

Sind irgend vier feste harmonische Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) gegeben, und sollen vier Strahlen \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) eines Strahlbüschels \(\mathfrak{B}_{1}\) durch dieselben gelegt werden, welche sich in dem genannten einfachen Falle befinden, d. h., von welchen zwei zugeordnete zu einander senkrecht sind, oder was auf dasselbe hinausläuft (\(\gamma\)), von denen einer mit zwei zugeordneten gleiche Winkel einschliesst, so ist unter diesen Bedingungen offenbar der Ort des Mittelpuncts \(\mathfrak{B}_{1}\) des Strahlbüschels auf zwei bestimmte Kreise beschränkt, deren Durchmesser die Abstände \(\mathfrak{ab}\), \(\mathfrak{cd}\) der zugeordneten festen harmonischen Puncte sind, und zwar ist der Mittelpunct \(\mathfrak{B}_{1}\) auf den ersten oder auf den letzten Kreis beschränkt, je nachdem die Strahlen \(\mathrm{a}_{1}\) und \(\mathrm{b}_{1}\), oder \(\mathrm{c}_{1}\) und \(\mathrm{d}_{1}\) zu einander senkrecht sind, oder mit den jedesmaligen anderen Strahlen gleiche Winkel einschliessen.~---

Sind andererseits irgend vier feste harmonische Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) gegeben, und soll man sie durch eine Gerade \(\mathrm{A}_{1}\) in vier Puncten schneiden, welche den genannten einfachen Fall darstellen, so kann die Gerade \(\mathrm{A}_{1}\) dieser Bedingung offenbar in vier verschiedenen Richtungen genügen; denn ist sie mit einem der vier festen Strahlen parallel, also einer ihrer Durchschnitte unendlich entfernt, so liegt dessen zugeordneter in der Mitte zwischen den zwei übrigen; und umgekehrt, liegt ein Durchschnitt in der Mitte zwischen zwei einander zugeordneten, so ist sein zugeordneter unendlich entfernt (\(\gamma\)) und mithin die Gerade \(\mathrm{A}_{1}\) dem entsprechenden Strahle parallel. Aus dieser Betrachtung zieht man folgende Sätze:

\begin{Facing}
\(\delta\)) „\Sp{Wenn durch beliebige vier feste harmonische Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) vier solche Strahlen eines Strahlbüschels \(\mathfrak{B}_{1}\) gehen sollen, von denen das eine Paar zugeordneter die von dem anderen Paar eingeschlossenen Winkel hälften} (\(\gamma\)), \Sp{so ist der Ort des Mittelpunctes \(\mathfrak{B}_{1}\) des Strahlbüschels auf zwei bestimmte Kreise beschränkt, welche die Abstände \(\mathfrak{ab}\), \(\mathfrak{cd}\) der sich zugeordneten festen Puncte von einander zu Durchmessern haben}“\FnM{or5}.

\Across
\(\delta\)) „\Sp{Wenn von beliebigen vier festen harmonischen Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\), eine Gerade \(\mathrm{A}_{1}\) in vier solchen Puncten geschnitten werden soll, dass von zwei zugeordneten Puncten der eine unendlich entfernt und der andere in der Mitte zwischen den zwei übrigen Puncten liegt, so muss die Gerade \(\mathrm{A}_{1}\) mit irgend einem der vier festen Strahlen parallel sein, und umgekehrt, ist sie mit einem der letzteren parallel, so finden allemal jene Bedingungen statt.}“

\end{Facing}\FnT{or5}{Aus diesem Satze lassen sich unmittelbar noch eine Reihe anderer Sätze herleiten, als z. B. nachfolgende: \NPar „\Sp{Wenn die Endpuncte \(\mathfrak{a}\), \(\mathfrak{b}\) der Grundlinie eines Dreiecks \(\mathfrak{aBb}\)} (\Go{or-fig-I19.4}{Fig. 4}) \Sp{fest sind, und wenn die Gerade \(\mathrm{d}\) oder \(\mathrm{c}\), welche den Winkel an der Spitze oder dessen Nebenwinkel hälftet, stets durch einen dritten festen Punct \(\mathfrak{d}\) oder \(\mathfrak{c}\) der Grundlinie geht, so ist der Ort der Spitze \(\mathfrak{B}\) des Dreiecks ein bestimmter Kreis, welcher den Abstand \(\mathfrak{dc}\) des dritten festen Punctes \(\mathfrak{d}\) oder \(\mathfrak{c}\) von demjenigen Puncte \(\mathfrak{c}\) oder \(\mathfrak{d}\), der in Bezug auf die zwei genannten Endpuncte \(\mathfrak{a}\), \(\mathfrak{b}\) sein zugeordneter harmonischer Punct ist, zum Durchmesser hat.}“ \NPar In diesem Falle, wo die Strahlen \(\mathrm{d}\), \(\mathrm{c}\) die von den Strahlen \(\mathrm{a}\), \(\mathrm{b}\) eingeschlossenen Winkel hälften, hat man bekanntlich \[\frac{\mathfrak{Ba}}{\mathfrak{Bb}} = \frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\mathfrak{ac}}{\mathfrak{bc}},\] und umgekehrt, wenn diese Verhältnisse gleich sind, so findet jene Voraussetzung statt. Daher folgt ferner der nachstehende bekannte Satz: \NPar „\Sp{Wenn die Endpuncte \(\mathfrak{a}\), \(\mathfrak{b}\) der Grundlinie eines Dreiecks \(\mathfrak{aBb}\) fest sind, und wenn das Verhältniss \(\mathfrak{Ba}:\mathfrak{Bb}\) der beiden übrigen Seiten gegeben ist, so ist der Ort der Spitze \(\mathfrak{B}\) des Dreiecks ein Kreis, dessen Mittelpunct in der genannten Grundlinie liegt, und zwar sind die Endpuncte dieser Grundlinie zu den Endpuncten (\(\mathfrak{d}\), \(\mathfrak{c}\)) des in ihr liegenden Durchmessers des Kreises zugeordnete harmonische Puncte; und ferner: die zwei Geraden (\(\mathrm{d}\), \(\mathrm{c}\)), welche die Winkel an der Spitze des Dreiecks hälften, gehen stets durch zwei feste Puncte, nämlich durch die Endpuncte (\(\mathfrak{d}\), \(\mathfrak{c}\)) des genannten Durchmessers.}“ Und umgekehrt: \NPar „\Sp{Nimmt man in einem Durchmesser \(\mathfrak{cd}\) eines Kreises irgend zwei Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) an, die in Bezug auf dessen Endpuncte \(\mathfrak{c}\), \(\mathfrak{d}\) zugeordnete harmonische Puncte sind, so haben je zwei Gerade \(\mathfrak{aB}\), \(\mathfrak{bB}\), welche dieselben mit irgend einem Puncte \(\mathfrak{B}\) des Kreises verbinden, einerlei Verhältniss, und zwar verhalten sie sich allemal wie die Abstände der angenommenen Puncte von dem einen oder dem anderen Endpuncte des Durchmessers, also wie \(\mathfrak{ad}:\mathfrak{bd}\), oder wie \(\mathfrak{ac}:\mathfrak{bc}\); und ferner: die zwei Geraden \(\mathfrak{Bd}\), \(\mathfrak{Bc}\), welche den jedesmaligen Punct \(\mathfrak{B}\) im Kreise mit den Endpuncten des genannten Durchmessers verbinden, hälften die von jenen ersten zwei Geraden eingeschlossenen Winkel.}“ \NPar Es liessen sich hier leicht noch mancherlei Folgerungen über harmonische Puncte und harmonische Gerade in Beziehung auf den Kreis anschliessen, allein da sich dieselben Eigenschaften in der Folge für alle Kegelschnitte zugleich beweisen lassen, so ist es zweckmässig, sie bis dahin zu verschieben.}

\Figs{\OneFig{I19.4}{4}}
\NFolio{S1}{257}Durch den letzteren Satz links ist die Richtigkeit der obigen Behauptung (\Go{or-I19-s7}{§ 7}, II, \(\alpha\)) dargethan.

Wenn man also durch die Spitze eines beliebigen Dreiecks zwei Strahlen zieht, wovon der eine durch die Mitte der Grundlinie geht, und der andere mit der Grundlinie parallel ist, so sind dieselben zugeordnete harmonische Strahlen zu den zwei (anderen) Seiten des Dreiecks.

IV. Das gemeinschaftliche Gesetz, dem alle Punctepaare (\(\mathfrak{d}\), \(\mathfrak{c}\)) oder Strahlenpaare (\(\mathrm{d}\), \(\mathrm{c}\)) unterworfen sind, welche in Bezug auf zwei feste Puncte \NFolio{S1}{258}\(\mathfrak{a}\), \(\mathfrak{b}\) oder Strahlen \(\mathrm{a}\), \(\mathrm{b}\) (\Go{or-fig-I19.1}{Fig. 1}) zugeordnete harmonische Puncte oder Strahlen sind, lässt sich folgendermassen genauer bestimmen:

Aus den obigen Ausdrücken (I, 2)
\[\frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\mathfrak{ac}}{\mathfrak{bc}}; \quad \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})},\]
durch welche die harmonische Lage der jedesmaligen vier Elemente bedingt wird, folgt unmittelbar, wenn nämlich der Punct \(\mathfrak{m}\) in der Mitte zwischen \(\mathfrak{a}\) und \(\mathfrak{b}\), und der Strahl \(\mathrm{h}\) in der Mitte zwischen \(\mathrm{a}\) und \(\mathrm{b}\) liegt:
\[\begin{gathered} \frac{\mathfrak{am}+\mathfrak{md}}{\mathfrak{bm}-\mathfrak{md}} = \frac{\mathfrak{am}+\mathfrak{mc}}{\mathfrak{mc}-\mathfrak{bm}}, \\ \frac{\sin(\mathrm{ah}+\mathrm{hd})}{\sin(\mathrm{bh}-\mathrm{hd})} = \frac{\sin(\mathrm{ah}+\mathrm{hc})}{\sin(\mathrm{ch}-\mathrm{bh})}, \end{gathered}\]
und daraus folgt ferner durch bekannte Veränderungen:
\[\begin{gathered} \mathfrak{md}.\mathfrak{mc} = \mathfrak{ma}^{2} = \mathfrak{mb}^{2}, \\ \operatorname{tg}(\mathrm{hd}).\operatorname{tg}(\mathrm{hc}) = \operatorname{tg}^{2}(\mathrm{ah}) = \operatorname{tg}^{2}(\mathrm{bh}), \end{gathered}\]
das heisst:

\begin{Facing}
„\Sp{Bei irgend vier harmonischen Puncten \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) ist das Rechteck (\(\mathfrak{md}.\mathfrak{mc}\)) unter den Abständen zweier zugeordneten Puncte (\(\mathfrak{d}\), \(\mathfrak{c}\)) von demjenigen Puncte (\(\mathfrak{m}\)), welcher in der Mitte zwischen den zwei übrigen Puncten (\(\mathfrak{a}\), \(\mathfrak{b}\)) liegt, gleich dem Quadrat des halben Abstandes (\(\mathfrak{ma}\), \(\mathfrak{mb}\)) der letzteren Puncte von einander.}“

\Across
„\Sp{Bei vier harmonischen Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) ist das Product \(\operatorname{tg}(\mathrm{hd}).\operatorname{tg}(\mathrm{hc})\) der Tangenten der Winkel, welche zwei zugeordnete Strahlen (\(\mathrm{d}\), \(\mathrm{c}\)) mit dem Strahle (\(\mathrm{h}\)) einschliessen, der in der Mitte zwischen den zwei übrigen Strahlen (\(\mathrm{a}\), \(\mathrm{b}\)) liegt, gleich der zweiten Potenz der Tangente des halben Winkels ((\(\mathrm{ha}\)), (\(\mathrm{hb}\))), welchen die letzten Strahlen einschliessen.}“

\end{Facing}

\Center{Oder:}
\begin{Facing}
„\Sp{Für alle Punctepaare, die in Bezug auf zwei feste Puncte (\(\mathfrak{a}\), \(\mathfrak{b}\)) zugeordnete harmonische Puncte sind, ist 1) das Rechteck unter ihren Abständen von demjenigen Puncte \(\mathfrak{m}\), welcher in der Mitte zwischen den festen Puncten liegt, von beständiger Grösse, und zwar gleich dem Quadrat des halben Abstandes} \NFolio{S1}{259}\Sp{der festen Puncte von einander; und 2) je zwei solche Puncte liegen jedesmal auf einerlei Seite des genannten Punctes \(\mathfrak{m}\); und umgekehrt: jede zwei Puncte, welche diesen beiden Bedingungen zugleich genügen, sind zugeordnete harmonische Puncte in Bezug auf die genannten zwei festen Puncte.}“

\Across
„\Sp{Für alle Strahlenpaare, die in Bezug auf zwei feste Strahlen (\(\mathrm{a}\), \(\mathrm{b}\)) zugeordnete harmonische Strahlen sind, ist 1) das Product der Tangenten der Winkel, die sie mit dem Strahle \(\mathrm{h}\) einschliessen, der in der Mitte zwischen den festen Strahlen liegt, von beständiger Grösse, und zwar gleich der zweiten} \NFolioR{S1}{259}\Sp{Potenz der Tangente des halben Winkels, welchen die festen Strahlen einschliessen; und 2) beide Strahlen liegen jedesmal auf einerlei Seite des genannten Strahles \(\mathrm{h}\); und umgekehrt: jede zwei Strahlen, welche diesen beiden Bedingungen zugleich genügen, sind zugeordnete harmonische Strahlen in Bezug auf die genannten zwei festen Strahlen.}“

\end{Facing}

\Head{\HeadMark{I19-h1329}{Zwei und mehrere Gerade, und zwei und mehrere ebene Strahlbüschel}Zwei und mehrere Gerade, und zwei und mehrere ebene Strahlbüschel.}
\SecKey{I19-s9}9. Der Gegenstand der bisherigen Betrachtung betraf bloss die zwei Gebilde \(\mathfrak{B}\), \(\mathrm{A}\), nämlich einen ebenen Strahlbüschel \(\mathfrak{B}\) und eine Gerade \(\mathrm{A}\), die sich in solcher Beziehung entgegengesetzt waren, dass ihre Elemente einander auf bestimmte Weise entsprachen und dadurch einem bestimmten Gesetze unterworfen waren, wobei die Gebilde \Sp{projectivisch} genannt wurden. Die weitere Betrachtung wird sich nun auf die Untersuchung der gegenseitigen Beziehung ausdehnen, welche einerseits zwischen zwei Geraden, die mit demselben Strahlbüschel projectivisch sind, und andererseits zwischen zwei Strahlbüscheln, die mit derselben Geraden projectivisch sind, und welche ferner zwischen mehreren Gebilden, Geraden und Strahlbüscheln, die unter einander projectivisch sind, stattfinden.

I. Sind zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{or-fig-I19.8}{Fig. 8}) mit einem und demselben Strahlbüschel \(\mathfrak{B}\) \Sp{projectivisch}, so dass also bestimmte Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) in der Geraden \(\mathrm{A}\) und bestimmte Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), \(\ldots\) in der Geraden \(\mathrm{A}_{1}\) auf bestimmte Weise (\Go{or-I19-s2}{§ 2}) unter einem bestimmten Gesetze (\Go{or-I19-s4}{§ 4}) den Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}\) entsprechen, so sollen je zwei Puncte \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\) u. s. w. der Geraden, welche demselben Strahl des Strahlbüschels entsprechen, ebenfalls „\Sp{entsprechende Puncte}“ heissen, und die Geraden sollen in Bezug auf das ganze System ihrer entsprechenden Punctepaare fortan „\Sp{projectivisch}“ genannt werden. Und wenn die projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) solche besondere Lage haben, dass beide zugleich mit dem Strahlbüschel \(\mathfrak{B}\) perspectivisch sind (\Go{or-I19-s2}{§ 2}), dass nämlich jeder Strahl des Strahlbüschels durch die ihm entsprechenden Puncte beider Geraden geht, (wie etwa in \Go{or-fig-I19.7}{Fig. 7}), dann sollen die Geraden ebenfalls „\Sp{perspectivisch}“ genannt werden, und dann heisst der Punct \(\mathfrak{B}\) „\Sp{Projectionspunct}“. Jede andere Lage der Geraden, die nicht \Sp{perspectivisch} \NFolio{S1}{260}ist, soll „\Sp{schiefe Lage}“ heissen. Ferner sollen sowohl bei der \Sp{schiefen}, als bei der \Sp{perspectivischen} Lage der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) die Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) oder diejenigen Geraden \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), \(\ldots\), die durch entsprechende Puncte gehen, „\Sp{Projectionsstrahlen}“ genannt werden. Bei der perspectivischen Lage der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{or-fig-I19.7}{Fig. 7}) gehen also alle Projectionsstrahlen durch einen bestimmten Punct, durch den Projectionspunct \(\mathfrak{B}\), und bilden den genannten Strahlbüschel \(\mathfrak{B}\), bei der schiefen Lage dagegen (\Go{or-fig-I19.9}{Fig. 9}) treffen sie nicht in einem Puncte zusammen, sondern sie sind einem anderen sehr merkwürdigen Gesetze unterworfen, welches im dritten Kapitel näher untersucht werden wird.

\Figs{\OneFig{I19.8}{8}\FigGap \OneFig{I19.7}{7}\FigGap \OneFig{I19.9}{9}}
Bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) ist ferner die Eigenthümlichkeit der Parallelstrahlen in Erwähnung zu bringen. Befinden sich z. B. die Geraden mit dem Strahlbüschel \(\mathfrak{B}\), und also auch unter sich, in perspectivischer Lage (\Go{or-fig-I19.7}{Fig. 7}), und sind \(\mathrm{q}\), \(\mathrm{r}\) diejenigen Strahlen, die mit den Geraden parallel sind, also die \Sp{Parallelstrahlen} (\Go{or-I19-s2}{§ 2}), so entspricht mithin der Punct \(\mathfrak{q}_{1}\) in der Geraden \(\mathrm{A}_{1}\) dem unendlich entfernten Puncte \(\mathfrak{q}\) der Geraden \(\mathrm{A}\), und es entspricht der Punct \(\mathfrak{r}\) in der Geraden \(\mathrm{A}\) dem unendlich entfernten Puncte \(\mathfrak{r}_{1}\) der Geraden \(\mathrm{A}_{1}\). Die zwei Puncte \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) sollen fortan „\Sp{die Durchschnitte der Parallelstrahlen}“ genannt werden. Es ist klar, dass, wenn auch die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in schiefe Lage gebracht werden (\Go{or-fig-I19.9}{Fig. 9}), dann die Projectionsstrahlen \(\mathrm{q}\), \(\mathrm{r}\) oder \(\mathfrak{q}_{1}\mathfrak{q}\), \(\mathfrak{rr}_{1}\) immerhin mit ihnen parallel bleiben (\Go{or-I19-s2}{§ 2}), weshalb letztere alsdann immer noch \Sp{Parallelstrahlen} heissen sollen.

Endlich ist noch zu bemerken, dass, wenn die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) perspectivisch sind (\Go{or-fig-I19.7}{Fig. 7}), dann in ihrem Durchschnittspuncte (\(\mathfrak{ee}_{1}\)) zwei entsprechende Puncte \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) vereinigt sind, indem nämlich der Projectionsstrahl \(\mathrm{e}\) offenbar beide Geraden zugleich in jenem Puncte schneidet.

II. Sind zwei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{or-fig-I19.11}{Fig. 11}) mit einer und derselben Geraden \(\mathrm{A}\) \Sp{projectivisch}, so dass also bestimmte Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}\), und bestimmte Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}_{1}\) der Reihe nach bestimmten Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) der Geraden \(\mathrm{A}\) auf die oben (\Go{or-I19-s2}{§ 2}) festgesetzte Weise entsprechen, so sollen die Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), u. s. w. der Strahlbüschel, welche demselben Puncte der Geraden \(\mathrm{A}\) entsprechen, ebenfalls „\Sp{entsprechende Strahlen}“ heissen, und die Strahlbüschel selbst sollen in Beziehung auf das ganze System ihrer entsprechenden Strahlenpaare fortan „\Sp{projectivisch}“ genannt werden. Und wenn zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) solche besondere Lage haben, dass beide zugleich mit der Geraden \(\mathrm{A}\) \Sp{perspectivisch} sind, dass nämlich in jedem Punct der Geraden die zwei ihm entsprechenden Strahlen einander schneiden, (wie etwa in \Go{or-fig-I19.10}{Fig. 10} oder auch in \Go{or-fig-I19.5}{Fig. 5}), dann sollen die Strahlbüschel ebenfalls \NFolio{S1}{261}„\Sp{perspectivisch}“ heissen, und dann soll die Gerade \(\mathrm{A}\) ihr „\Sp{perspectivischer Durchschnitt}“ genannt werden. Jede andere Lage der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), in der diese nicht \Sp{perspectivisch} sind, soll „\Sp{schiefe Lage}“ heissen.

\Figs{\OneFig{I19.11}{11}\FigGap \OneFig{I19.10}{10}}
Bei zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) giebt es im Allgemeinen unter der unzähligen Menge entsprechender Strahlenpaare zwei bestimmte Paare, die sich vor allen übrigen auf eigenthümliche Weise auszeichnen, nämlich dadurch, dass sowohl die zwei Strahlen des einen als die des anderen Strahlbüschels zu einander \Sp{rechtwinklig} sind. Befinden sich z. B. die Strahlbüschel in perspectivischer Lage (\Go{or-fig-I19.10}{Fig. 10}), so ist im Allgemeinen nur ein einziger Kreis unter den Bedingungen möglich, dass er durch die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) beider Strahlbüschel gehe, und dass sein Mittelpunct \(\mathfrak{m}\) in dem perspectivischen Durchschnitt \(\mathrm{A}\) liege. Sind \(\mathfrak{s}\), \(\mathfrak{t}\) die Durchschnitte dieses Kreises \(\mathfrak{m}\) und der Geraden \(\mathrm{A}\), so besitzen offenbar die zwei Strahlenpaare \(\mathrm{s}\) und \(\mathrm{s}_{1}\), \(\mathrm{t}\) und \(\mathrm{t}_{1}\), die jenen zwei Puncten entsprechen, die vorerwähnte Eigenthümlichkeit, da nämlich sowohl \(\mathrm{s}\) und \(\mathrm{t}\), als \(\mathrm{s}_{1}\) und \(\mathrm{t}_{1}\) rechte Winkel (\(\mathfrak{sBt}\), \(\mathfrak{sB}_{1}\mathfrak{t}\), Winkel im Halbkreise) einschliessen, und es folgt ferner, dass diesen zwei Strahlenpaaren \Sp{nur allein} die genannte Eigenthümlichkeit zukomme. Da diese Eigenschaft nicht von der Lage der Strahlbüschel abhängig ist, so findet das Nämliche statt, wenn sich die letzteren in schiefer Lage befinden (\Go{or-fig-I19.11}{Fig. 11}). Die zwei Strahlenpaare \(\mathrm{s}\), \(\mathrm{t}\) und \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\), sollen fortan „\Sp{die Schenkel der entsprechenden rechten Winkel}“ heissen.

Noch mag bemerkt werden, dass, wenn zwei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) perspectivisch sind (\Go{or-fig-I19.10}{Fig. 10}), dann allemal zwei entsprechende Strahlen \(\mathrm{e}\), \(\mathrm{e}_{1}\) aufeinander fallen, nämlich dieser vereinigte oder gemeinschaftliche Strahl (\(\mathrm{ee}_{1}\)) ist derjenige, welcher durch die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) der Strahlbüschel geht.

\SecKey{I19-s10}10. Bei projectivischen Geraden und bei projectivischen Strahlbüscheln kann zunächst nach den Gesetzen gefragt werden, welchen ihre entsprechenden Elementenpaare unterworfen sind.

Da zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), zufolge der obigen Erklärung (\Go{or-I19-s9}{§ 9}, I), mit einem und demselben Strahlbüschel \(\mathfrak{B}\) projectivisch sind, so folgt (vermöge \Go{or-I19-s4}{§ 4} oder \Go{or-I19-s6}{§ 6}) sogleich, dass zwischen irgend vier entsprechenden Punctepaaren beider Geraden ein bestimmtes Gesetz stattfinden müsse. Denn sind \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) irgend vier Strahlen des Strahlbüschels \(\mathfrak{B}\), und sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\) die ihnen entsprechenden Puncte in den Geraden \(\mathrm{A}\) und \(\mathrm{A}_{1}\), so sind gewisse, von jenen Strahlen abhängige Doppelverhältnisse sowohl gleich bestimmten Doppelverhältnissen, die von den vier ersteren Puncten, als auch gleich bestimmten Doppelverhältnissen, die von den vier letzteren Puncten abhängen, folglich müssen auch die letzteren Doppelverhältnisse gleich jenen sein, die sich auf die vier ersteren \NFolio{S1}{262}Puncte beziehen, und folglich hat man (\Go{or-I19-s4}{§ 4}, II):
\[\left\{\begin{aligned} (1)\quad \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} &= \frac{\mathfrak{a}_{1}\mathfrak{c}_{1}}{\mathfrak{b}_{1}\mathfrak{c}_{1}}:\frac{\mathfrak{a}_{1}\mathfrak{d}_{1}}{\mathfrak{b}_{1}\mathfrak{d}_{1}}, \\ (2)\quad \frac{\mathfrak{ab}}{\mathfrak{cb}}:\frac{\mathfrak{ad}}{\mathfrak{cd}} &= \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{c}_{1}\mathfrak{b}_{1}}:\frac{\mathfrak{a}_{1}\mathfrak{d}_{1}}{\mathfrak{c}_{1}\mathfrak{d}_{1}}, \\ (3)\quad \frac{\mathfrak{ab}}{\mathfrak{db}}:\frac{\mathfrak{ac}}{\mathfrak{dc}} &= \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{d}_{1}\mathfrak{b}_{1}}:\frac{\mathfrak{a}_{1}\mathfrak{c}_{1}}{\mathfrak{d}_{1}\mathfrak{c}_{1}}. \end{aligned}\right. \tag{I}\]

Da andererseits zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) mit einer und derselben Geraden \(\mathrm{A}\) projectivisch sind, so folgt ähnlicher Weise wie vorhin, dass zwischen je vier entsprechenden Strahlenpaaren \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\) beider Strahlbüschel ein bestimmtes Gesetz statt finden müsse, nämlich dass folgende von diesen Strahlen abhängige Doppelverhältnisse gleich sind (\Go{or-I19-s4}{§ 4}, II):
\[\left\{\begin{aligned} (4)\quad \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} &= \frac{\sin(\mathrm{a}_{1}\mathrm{c}_{1})}{\sin(\mathrm{b}_{1}\mathrm{c}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{d}_{1})}{\sin(\mathrm{b}_{1}\mathrm{d}_{1})}, \\ (5)\quad \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{cd})} &= \frac{\sin(\mathrm{a}_{1}\mathrm{b}_{1})}{\sin(\mathrm{c}_{1}\mathrm{b}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{d}_{1})}{\sin(\mathrm{c}_{1}\mathrm{d}_{1})}, \\ (6)\quad \frac{\sin(\mathrm{ab})}{\sin(\mathrm{db})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{dc})} &= \frac{\sin(\mathrm{a}_{1}\mathrm{b}_{1})}{\sin(\mathrm{d}_{1}\mathrm{b}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{c}_{1})}{\sin(\mathrm{d}_{1}\mathrm{c}_{1})}. \end{aligned}\right. \tag{II}\]

Diese Gesetze (I, II) lassen sich, wie folgt, mit Worten aussprechen:

\begin{Facing}
\(\alpha\)) „\Sp{Bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) haben jede vier entsprechende Punctepaare \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) und \(\mathfrak{d}_{1}\) solche gemeinschaftliche Beziehung zu einander, dass die drei Doppelverhältnisse, die aus den gegenseitigen Abständen der vier Puncte in der einen Geraden zusammengesetzt sind, gleich sind den drei Doppelverhältnissen, die sich aus den gegenseitigen Abständen der vier Puncte in der anderen Geraden zusammensetzen lassen.}“

\Across
\(\alpha\)) „\Sp{Bei zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) haben jede vier entsprechende Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\mathrm{d}\) und \(\mathrm{d}_{1}\) solche gemeinschaftliche Beziehung zu einander, dass die drei Doppelverhältnisse, die aus den Sinussen der Winkel zwischen den vier Strahlen des einen Strahlbüschels zusammengesetzt sind, gleich sind den drei Doppelverhältnissen, die sich aus den Sinussen der Winkel zwischen den vier Strahlen des anderen Strahlbüschels zusammensetzen lassen.}“

\end{Facing}

Es ist wesentlich, zu bemerken, dass bei den drei Ausdrücken (I) die vier Puncte in der einen Geraden auf entsprechende Weise einander zugeordnet sind (\Go{or-I19-s4}{§ 4}) wie die vier Puncte in der anderen Geraden, und dass \NFolio{S1}{263}ferner die gegenseitige Lage der einander zugeordneten Punctepaare ebenfalls in beiden Geraden übereinstimmend ist, nämlich in dem Ausdrucke (1) (bezogen auf \Go{or-fig-I19.7}{Fig. 7} oder \Go{or-fig-I19.8}{8}) folgen die zugeordneten Punctepaare (\(\mathfrak{a}\) und \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{d}\); \(\mathfrak{a}_{1}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) und \(\mathfrak{d}_{1}\)) sowohl in der einen als in der anderen Geraden \Sp{abwechselnd auf einander} (\Go{or-I19-s4}{§ 4}, \Go{or-I19-s6}{6}\Sic{50}), und in den Ausdrücken (2, 3) folgen die zugeordneten Punctepaare (\(\mathfrak{a}\) und \(\mathfrak{c}\), \(\mathfrak{b}\) und \(\mathfrak{d}\); \(\mathfrak{a}_{1}\) und \(\mathfrak{c}_{1}\), \(\mathfrak{b}_{1}\) und \(\mathfrak{d}_{1}\); oder \(\mathfrak{a}\) und \(\mathfrak{d}\), \(\mathfrak{b}\) und \(\mathfrak{c}\); \(\mathfrak{a}_{1}\) und \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\) und \(\mathfrak{c}_{1}\)) sowohl in der einen als in der anderen Geraden \Sp{nach einander} (\Go{or-I19-s4}{§ 4}, a). Dass diese Uebereinstimmung der gegenseitigen Lage der zugeordneten Punctepaare in beiden Geraden immer stattfinde, folgt daraus, dass zwischen jeder Geraden und dem Strahlbüschel \(\mathfrak{B}\), mit welchem beide projectivisch sind, eine ähnliche Uebereinstimmung obwaltet (Ende \Go{or-I19-s4}{§ 4}), wodurch denn jene nothwendiger Weise bedingt wird.

Ganz ebenso wird man andererseits in den Ausdrücken (II), in Hinsicht der Zusammenordnung und der gegenseitigen Lage der zugeordneten Strahlenpaare in den zwei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), eine gleiche Uebereinstimmung wahrnehmen.

Vermöge dieser Uebereinstimmung und vermöge der obigen Ausdrücke (I, II) selbst folgt also, dass, wenn von den 8 Elementen, auf die sich einer dieser Ausdrücke bezieht, irgend 7 gegeben sind, dann das achte Element dadurch ganz unzweideutig bestimmt sei. Denn sind z. B. die 7 Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\); \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) gegeben, so ist der Werth des Verhältnisses \(\mathfrak{a}_{1}\mathfrak{d}_{1}:\mathfrak{b}_{1}\mathfrak{d}_{1}\) durch die drei übrigen Verhältnisse eines der drei Ausdrücke (I) gegeben, nun könnte aber der gesuchte Punct \(\mathfrak{d}_{1}\) diesem Werthe in zwei verschiedenen Lagen genügen, und zwar so, dass er das eine Mal \Sp{zwischen} und das andere Mal \Sp{jenseits} der festen Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) läge, allein da die gegenseitige Lage der vier Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\) mit der der vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) übereinstimmend sein muss, so wird dadurch entschieden, welche von den zwei Lagen dem Puncte \(\mathfrak{d}_{1}\) \Sp{nur allein} zukommen könne. Auf ganz ähnliche Weise folgt, dass wenn andererseits von den 8 Strahlen, auf welche sich die Ausdrücke (II) beziehen, irgend 7 gegeben sind, dann der achte genau bestimmt sei (vergl. \Go{or-I19-s6}{§ 6}). Also folgen nachstehende Sätze:

\begin{Facing}
\(\beta\)) „\Sp{Das ganze System der entsprechenden Punctepaare in zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) ist bestimmt, wenn irgend drei Paare gegeben sind, d. h., sobald drei solche Paare gegeben sind, etwa \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), so ist zu jedem beliebigen vierten Punct (\(\mathfrak{d}\)) in der einen Geraden (\(\mathrm{A}\)) der ihm} \NFolio{S1}{264}\Sp{entsprechende Punct (\(\mathfrak{d}_{1}\)) in der anderen Geraden vermöge der Ausdrücke (I) genau bestimmt.}“

\Across
\(\beta\)) „\Sp{Das ganze System der entsprechenden Strahlenpaare in zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) ist bestimmt, wenn irgend drei Paare gegeben sind, d. h., sobald drei solche Paare gegeben sind, etwa \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), so ist zu jedem beliebigen vierten Strahl (\(\mathrm{d}\)) des einen Strahlbüschels (\(\mathfrak{B}\))} \NFolioR{S1}{264}\Sp{der ihm entsprechende Strahl (\(\mathrm{d}_{1}\)) des anderen Strahlbüschels vermöge der Ausdrücke (II) genau bestimmt.}“

\end{Facing}

\Center{Und zwar folgt (vergl. \Go{or-I19-s6}{§ 6}, \(\beta\)):}
\begin{Facing}
\(\gamma\)) „\Sp{Dass man in zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) ganz nach Willkür drei Punctepaare, etwa \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\) auswählen und sodann festsetzen könne, die Geraden sollen projectivisch und diese drei Punctepaare sollen entsprechende Punctepaare sein.}“

\Across
\(\gamma\)) „\Sp{Dass man in zwei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) ganz nach Willkür drei Strahlenpaare, etwa \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), auswählen und sodann festsetzen könne, die Strahlbüschel sollen projectivisch und diese drei Strahlenpaare sollen entsprechende Strahlenpaare sein.}“

\end{Facing}

\Center{Und ferner folgt durch Umkehrung:}
\begin{Facing}
\(\delta\)) „\Sp{Sind die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), \(\ldots\) in zwei Geraden \(\mathrm{A}\) und \(\mathrm{A}_{1}\) der Reihe nach dergestalt gepaart, dass zwischen je vier Punctepaaren die obigen Bedingungen stattfinden, nämlich dass sie dem Gesetze (I) genügen, und dass die gegenseitige Lage der vier Puncte in der einen Geraden mit der der vier Puncte in der anderen Geraden übereinstimmend ist, so sind die Geraden in Beziehung auf alle jene Punctepaare projectivisch.}“

\Across
\(\delta\)) „\Sp{Sind die Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) zweier Strahlbüschel \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) der Reihe nach dergestalt gepaart, dass zwischen je vier Strahlenpaaren die obigen Bedingungen statt finden, nämlich dass sie dem Gesetze (II) genügen, und dass die gegenseitige Lage der vier Strahlen des einen Strahlbüschels mit der der vier Strahlen des anderen Strahlbüschels übereinstimmend ist, so sind die Geraden\Sic{51} in Beziehung auf alle jene Strahlenpaare projectivisch.}“

\end{Facing}

\SecKey{I19-s11}11. Bevor die besonderen Fälle der so eben aufgestellten Sätze (\Go{or-I19-s10}{§ 10}) untersucht werden, sollen diese nebst einigen früheren Sätzen erst kurz wiederholt, und noch einige erweiternde Folgerungen daraus gezogen werden, die sodann zusammen die Fundamentalsätze über projectivische Gerade und ebene Strahlbüschel ausmachen und deshalb bei späteren Betrachtungen häufig Anwendung finden.

I. Die Sätze (\Go{or-I19-s4}{§ 4} und \Go{or-I19-s6}{§ 6}) und die vorhin aus ihnen gefolgerten Sätze (\Go{or-I19-s10}{§ 10}) lassen sich, wie folgt, kurz zusammenfassen:

\NFolio{S1}{265}\(\alpha\)) „\Sp{Bei zwei projectivischen Gebilden --- seien es eine Gerade und ein ebener Strahlbüschel, oder zwei Gerade, oder zwei ebene Strahlbüschel --- sind die Doppelverhältnisse, welche durch irgend vier Elemente des einen Gebildes bestimmt werden, gleich den Doppelverhältnissen, welche durch die vier entsprechenden Elemente des anderen Gebildes bestimmt werden; ferner ist die gegenseitige Lage der vier Elemente des einen Gebildes übereinstimmend mit der der vier Elemente des anderen Gebildes.}“

\(\beta\)) „\Sp{Daher ist das ganze System der entsprechenden Elementenpaare zweier projectivischen Gebilde bestimmt, wenn irgend drei solcher Paare gegeben sind.}“

\(\gamma\)) „\Sp{Und zwar können solche drei Paare ganz nach Willkür angenommen werden.}“ Und umgekehrt (\(\alpha\)):

\(\delta\)) „\Sp{Sind die Elemente zweier Gebilde dergestalt gepaart, dass die durch irgend vier Elemente des einen Gebildes bestimmten Doppelverhältnisse gleich sind den durch die vier entsprechenden Elemente des anderen Gebildes bestimmten Doppelverhältnissen, wobei nothwendiger Weise die jedesmaligen beiderseitigen vier Elemente übereinstimmende gegenseitige Lage haben müssen, so sind die Gebilde in Beziehung auf alle jene Elementenpaare projectivisch.}“

II. Aus den vorstehenden Sätzen folgt unmittelbar der nachstehende umfassende Satz:

\(\alpha\)) „\Sp{Sind zwei Gebilde --- Gerade oder ebene Strahlbüschel --- mit einem dritten projectivisch, so sind sie es auch unter sich.}“

Dieser Satz umfasst nämlich nachstehende sechs Fälle, wovon die zwei ersten schon oben (\Go{or-I19-s9}{§ 9}) als Erklärung projectivischer Geraden und projectivischer Strahlbüschel gegeben wurden:

\begin{Facing}
\(\beta\)) „\Sp{Sind zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) mit einem und demselben Strahlbüschel \(\mathfrak{B}\) projectivisch, so sind sie es auch unter sich.}“

\Across
\(\beta\)) „\Sp{Sind zwei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) mit einer und derselben Geraden \(\mathrm{A}\) projectivisch, so sind sie es auch unter sich.}“

\end{Facing}

\begin{Facing}
\(\gamma\)) „\Sp{Sind eine Gerade \(\mathrm{A}\) und ein Strahlbüschel \(\mathfrak{B}\) mit einer und derselben Geraden \(\mathrm{A}_{1}\) projectivisch, so sind sie es auch unter sich.}“

\Across
\(\gamma\)) „\Sp{Sind ein Strahlbüschel \(\mathfrak{B}\) und eine Gerade \(\mathrm{A}\) mit einem und demselben Strahlbüschel \(\mathfrak{B}_{1}\) projectivisch, so sind sie es auch unter sich.}“

\end{Facing}

\begin{Facing}
\(\delta\)) „\Sp{Sind zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) mit einer dritten Geraden \(\mathrm{A}_{2}\) projectivisch, so sind sie es auch unter sich.}“

\Across
\(\delta\)) „\Sp{Sind zwei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) mit einem dritten Strahlbüschel \(\mathfrak{B}_{2}\) projectivisch, so sind sie es auch unter sich.}“

\end{Facing}

\NFolio{S1}{266}III. Durch Wiederholung und Zusammensetzung der vorstehenden Sätze (II) gelangt man unmittelbar zu dem nachfolgenden ausgedehnteren Satze:

„\Sp{Ist bei irgend einer Anzahl von \(\mathrm{n}\) Gebilden --- Gerade und ebene Strahlbüschel --- in irgend einer bestimmten Ordnung genommen, der Reihe nach jedes Gebilde mit dem darauf folgenden projectivisch, so ist jedes mit jedem, also namentlich auch das erste mit dem letzten, projectivisch.}“

\SecKey{I19-s12}12. Was nun die vorhin erwähnten besonderen Fälle anbetrifft (\Go{or-I19-s11}{§ 11}), so sind davon zwei Arten zu unterscheiden, nämlich entweder sind bei beliebigen Gebilden solche \Sp{Elementenpaare} zu betrachten, für welche die Ausdrücke (\Go{or-I19-s10}{§ 10}, I, II) wesentlich vereinfacht werden, oder es sind solche \Sp{Gebilde} zu betrachten, bei denen für je vier entsprechende Elementenpaare jene Ausdrücke vereinfacht werden.

Die besonderen Fälle der ersten Art entstehen dadurch, dass durch die Eigenthümlichkeit der Elementenpaare entweder einzelne Verhältnisse in den genannten Ausdrücken gleich 1, oder dass der Werth eines Doppelverhältnisses gleich 1 wird. Die wichtigsten Fälle der Art sind folgende:

I. Nimmt man bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) anstatt der Punctepaare \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) und \(\mathfrak{d}_{1}\) die zwei Punctepaare \(\mathfrak{q}\) und \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) und \(\mathfrak{r}_{1}\), die den Parallelstrahlen zugehören, wo nämlich \(\mathfrak{q}\), \(\mathfrak{r}_{1}\) die unendlich entfernten Puncte der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), und wo \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) die sogenannten \Sp{Durchschnitte der Parallelstrahlen} sind (\Go{or-I19-s9}{§ 9}, I), so werden die Ausdrücke (\Go{or-I19-s10}{§ 10}, I) (zufolge \Go{or-I19-s7}{§ 7}, I), wie folgt, vereinfacht:
\[1:\frac{\mathfrak{ar}}{\mathfrak{br}} = \frac{\mathfrak{a}_{1}\mathfrak{q}_{1}}{\mathfrak{b}_{1}\mathfrak{q}_{1}}:1 \tag{1}\]
\[\mathfrak{ab}:\mathfrak{ar} = \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{q}_{1}\mathfrak{b}_{1}}:1 \tag{2}\]
\[\frac{\mathfrak{ab}}{\mathfrak{rb}}:1 = \mathfrak{a}_{1}\mathfrak{b}_{1}:\mathfrak{a}_{1}\mathfrak{q}_{1}. \tag{3}\]

Aus dem ersteren Ausdrucke (1), der bei späteren Betrachtungen durch zweckmässige Anwendung zu merkwürdigen Folgerungen führt, folgt:
\[\mathfrak{br}:\mathfrak{ar} = \mathfrak{a}_{1}\mathfrak{q}_{1}:\mathfrak{b}_{1}\mathfrak{q}_{1}, \tag{\(\alpha\)}\]
oder
\[\mathfrak{ar}.\mathfrak{a}_{1}\mathfrak{q}_{1} = \mathfrak{br}.\mathfrak{b}_{1}\mathfrak{q}_{1}. \tag{\(\beta\)}\]

Nimmt man andererseits bei zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) anstatt der Strahlenpaare \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\mathrm{d}\) und \(\mathrm{d}_{1}\) die zwei rechtwinkligen entsprechenden Strahlenpaare \(\mathrm{s}\) und \(\mathrm{s}_{1}\), \(\mathrm{t}\) und \(\mathrm{t}_{1}\), d. h. die Schenkel der entsprechenden rechten Winkel, wo nämlich sowohl \(\mathrm{s}\) und \(\mathrm{t}\), als \(\mathrm{s}_{1}\) und \(\mathrm{t}_{1}\) zu einander rechtwinklig sind (\Go{or-I19-s9}{§ 9}, II), so werden die Ausdrücke (\Go{or-I19-s10}{§ 10}, II) ebenfalls vereinfacht, und namentlich wird aus dem ersteren derselben \NFolio{S1}{267}(welcher wichtiger ist, als die beiden übrigen), wenn man bemerkt, dass \(\sin(90^{0}\pm\mathrm{x}) = \cos\mathrm{x}\), also z. B. \(\sin(\mathrm{at}) = \cos(\mathrm{as})\)
\[\frac{\sin(\mathrm{as})}{\sin(\mathrm{bs})}:\frac{\cos(\mathrm{as})}{\cos(\mathrm{bs})} = \frac{\cos(\mathrm{a}_{1}\mathrm{t}_{1})}{\cos(\mathrm{b}_{1}\mathrm{t}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{t}_{1})}{\sin(\mathrm{b}_{1}\mathrm{t}_{1})}, \tag{4}\]
oder
\[\operatorname{tg}(\mathrm{as}):\operatorname{tg}(\mathrm{bs}) = \operatorname{tg}(\mathrm{b}_{1}\mathrm{t}_{1}):\operatorname{tg}(\mathrm{a}_{1}\mathrm{t}_{1}) \tag{\(\gamma\)}\]
und
\[\operatorname{tg}(\mathrm{as}).\operatorname{tg}(\mathrm{a}_{1}\mathrm{t}_{1}) = \operatorname{tg}(\mathrm{bs}).\operatorname{tg}(\mathrm{b}_{1}\mathrm{t}_{1}). \tag{\(\delta\)}\]
Eben so hat man
\[\operatorname{tg}(\mathrm{at}):\operatorname{tg}(\mathrm{bt}) = \operatorname{tg}(\mathrm{b}_{1}\mathrm{s}_{1}):\operatorname{tg}(\mathrm{a}_{1}\mathrm{s}_{1}), \tag{\(\gamma_{1}\)}\]
und
\[\operatorname{tg}(\mathrm{at}).\operatorname{tg}(\mathrm{a}_{1}\mathrm{s}_{1}) = \operatorname{tg}(\mathrm{bt}).\operatorname{tg}(\mathrm{b}_{1}\mathrm{s}_{1}). \tag{\(\delta_{1}\)}\]

Die Ausdrücke (\(\beta\), \(\delta\), \(\delta_{1}\)) enthalten, mit Worten ausgesprochen, nachfolgende merkwürdigen Sätze:

\begin{Facing}
„\Sp{Bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) ist das Rechteck (\(\mathfrak{ar}.\mathfrak{a}_{1}\mathfrak{q}_{1}\)) unter den Abständen irgend zweier entsprechenden Puncte (\(\mathfrak{a}\), \(\mathfrak{a}_{1}\); oder \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\ldots\)) von den Durchschnitten (\(\mathfrak{r}\), \(\mathfrak{q}_{1}\)) der Parallelstrahlen unveränderlich, d. h., für alle Punctepaare hat dieses Rechteck einerlei Inhalt.}“

\Across
„\Sp{Bei zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) ist das Product aus den Tangenten der Winkel, welche irgend zwei entsprechende Strahlen mit den ungleichnamigen Schenkeln (\(\mathrm{s}\), \(\mathrm{t}_{1}\), oder \(\mathrm{s}_{1}\), \(\mathrm{t}\)) der entsprechenden rechten Winkel einschliessen, von unveränderlichem Werthe.}“

\end{Facing}

Wenn also bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) die Durchschnitte (\(\mathfrak{r}\), \(\mathfrak{q}_{1}\)) der Parallelstrahlen und ausserdem irgend ein Paar entsprechender Puncte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) gegeben sind, so sind die Ausdrücke (\(\alpha\), \(\beta\)), durch welche zu irgend einem Puncte der einen Geraden, etwa zu dem Puncte \(\mathfrak{b}\) in der Geraden \(\mathrm{A}\), der entsprechende Punct \(\mathfrak{b}_{1}\) in der anderen Geraden \(\mathrm{A}_{1}\) bestimmt wird, sehr einfach und bequem. Nebstdem nämlich, dass durch die genannten Ausdrücke über die Grösse des Abstandes (\(\mathfrak{b}_{1}\mathfrak{q}_{1}\)) des Punctes \(\mathfrak{b}_{1}\) von dem Durchschnitte \(\mathfrak{q}_{1}\) des Parallelstrahles entschieden wird, wird durch die Uebereinstimmung der gegenseitigen Lage der Puncte in beiden Geraden die Lage des Punctes \(\mathfrak{b}_{1}\) genau bestimmt, denn je nachdem die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) auf \Sp{einerlei} oder auf \Sp{verschiedenen} Seiten des Punctes \(\mathfrak{r}\) liegen, befinden sich übereinstimmend die Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) auf \Sp{einerlei} oder auf \Sp{entgegengesetzten} Seiten des Punctes \(\mathfrak{q}_{1}\) (\Go{or-I19-s10}{§ 10}). Wie leicht zu sehen, findet andererseits bei den zwei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in Rücksicht der Ausdrücke (\(\gamma\), \(\delta\)) Aehnliches statt.

\NFolio{S1}{268}Es ist ferner leicht zu sehen, dass umgekehrt, wenn in zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) irgend drei entsprechende Punctepaare \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) gegeben sind, dann durch dieselben die Durchschnitte \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) der Parallelstrahlen bestimmt und mittelst der Ausdrücke (1, 2, 3) oder (\Go{or-I19-s10}{§ 10}, I) zu finden sind; und dass eben so, wenn in zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) irgend drei entsprechende Strahlenpaare \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) gegeben sind, dann die Schenkel (\(\mathrm{s}\), \(\mathrm{t}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\)) der entsprechenden rechten Winkel (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)) vermöge der Ausdrücke (\Go{or-I19-s10}{§ 10}, II) bestimmt und zu finden sind.

II. Von den Ausdrücken (I, II, \Go{or-I19-s10}{§ 10}), (auf \Go{or-fig-I19.7}{Fig. 7}, \Go{or-fig-I19.8}{8} und \Go{or-fig-I19.10}{10}, \Go{or-fig-I19.11}{11} bezogen), gestatten vermöge der gegenseitigen Lage der Elemente nur zwei, nämlich nur die Ausdrücke (1, 4, \Go{or-I19-s10}{§ 10}) den besonderen Fall, dass der Werth der darin enthaltenen Doppelverhältnisse gleich 1 wird, und da alsdann die beiderseitigen vier Elemente, auf die sich der jedesmalige Ausdruck bezieht, zugleich harmonisch sind (\Go{or-I19-s8}{§ 8}, I, \(\alpha\)), so folgt also (was zum Theil schon in \Go{or-I19-s8}{§ 8}, II ausgesprochen):

\begin{Facing}
„\Sp{Dass bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) irgend vier harmonischen Puncten in der einen Geraden auch vier harmonische Puncte in der anderen Geraden entsprechen.}“

\Across
„\Sp{Dass bei zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) irgend vier harmonischen Strahlen in dem einen Büschel auch vier harmonische Strahlen in dem anderen Büschel entsprechen.}“

\end{Facing}

\Center{Und umgekehrt (\Go{or-I19-s8}{§ 8}, I, \(\beta\)):}
\begin{Facing}
„\Sp{Sind in jeder von zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) irgend vier harmonische Puncte \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) gegeben, so kann man auf acht verschiedene Arten festsetzen, die Geraden sollen projectivisch und jene Puncte sollen entsprechende Punctepaare sein, und zwar ist dazu nur erforderlich, dass in jedem Falle irgend zwei zugeordnete harmonische Puncte der einen Geraden auch zwei zugeordneten harmonischen Puncten der anderen Geraden entsprechen.}“

\Across
„\Sp{Sind in jedem von zwei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) irgend vier harmonische Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) und \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) gegeben, so kann man auf acht verschiedene Arten festsetzen, die Strahlbüschel sollen projectivisch und jene Strahlen sollen entsprechende Strahlenpaare sein, und zwar ist dazu nur erforderlich, dass in jedem Falle irgend zwei zugeordnete harmonische Strahlen des einen Strahlbüschels auch zwei zugeordneten harmonischen Strahlen des anderen Strahlbüschels entsprechen.}“

\end{Facing}

\SecKey{I19-s13}\NFolio{S1}{269}13. Die besonderen Fälle der zweiten Art (\Go{or-I19-s12}{§ 12}) bestehen darin, dass bei den projectivischen \Sp{Geraden} \(\mathrm{A}\), \(\mathrm{A}_{1}\) entweder je zwei entsprechende Abschnitte gleiches Verhältniss zu einander haben, oder einander gleich sind, und dass bei den projectivischen \Sp{Strahlbüscheln} \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) je zwei entsprechende Winkel einander gleich sind. Von der Möglichkeit dieser Fälle kann man sich leicht überzeugen, wenn man die Gebilde in perspectivischer Lage betrachtet, nämlich wie folgt.

I. a) Bei zwei perspectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) können die besonderen Umstände eintreten, dass entweder \(\alpha\)) der Projectionspunct \(\mathfrak{B}\) (\Go{or-I19-s9}{§ 9}) unendlich entfernt liegt, so dass die Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) sämmtlich parallel sind (wie z. B. in \Go{or-fig-I19.12}{Fig. 12}), oder \(\beta\)) die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) können parallel sein, und der Projectionspunct \(\mathfrak{B}\) entweder 1) zwischen denselben (wie in \Go{or-fig-I19.6}{Fig. 6}), oder 2) jenseits derselben liegen (wie in \Go{or-fig-I19.13}{Fig. 13}). In jedem dieser Fälle findet offenbar die besondere Eigenschaft statt: „\Sp{Dass je zwei entsprechende Abschnitte der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) einerlei Verhältniss haben,}“ so dass man also, statt des obigen Gesetzes (\Go{or-I19-s10}{§ 10}, I) in diesem Falle z. B. hat:
\[\frac{\mathfrak{ab}}{\mathfrak{a}_{1}\mathfrak{b}_{1}} = \frac{\mathfrak{ac}}{\mathfrak{a}_{1}\mathfrak{c}_{1}} = \frac{\mathfrak{ad}}{\mathfrak{a}_{1}\mathfrak{d}_{1}} = \frac{\mathfrak{bc}}{\mathfrak{b}_{1}\mathfrak{c}_{1}} = \text{ u. s. w.} \tag{1}\]

\Figs{\OneFig{I19.12}{12}\FigGap \OneFig{I19.13}{13}}
Zwei Gerade, denen diese besondere Eigenschaft zukommt, sollen fortan projectivisch „\Sp{ähnlich}“ heissen.

Aus dem Vorstehenden folgt unmittelbar:

„\Sp{Dass das ganze System der entsprechenden Punctepaare zweier projectivisch ähnlicher Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) bestimmt sei, wenn irgend zwei solche Paare gegeben sind.}“ Und

„\Sp{Dass man nach Willkür zwei solche Paare annehmen und sodann festsetzen könne, die Geraden sollen projectivisch ähnlich und jene Paare sollen entsprechende Punctepaare sein.}“

Ferner folgt mit Rücksicht auf das Gesetz (\Go{or-I19-s10}{§ 10}, I):

„\Sp{Dass zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) allemal ähnlich sind, sobald irgend drei Paar entsprechende Abschnitte, welche durch drei Paar entsprechende Puncte, etwa \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), bestimmt werden, gleiches Verhältniss haben, d. h., wenn}
\[\mathfrak{ab}:\mathfrak{a}_{1}\mathfrak{b}_{1} = \mathfrak{ac}:\mathfrak{a}_{1}\mathfrak{c}_{1} = \mathfrak{bc}:\mathfrak{b}_{1}\mathfrak{c}_{1}\]
ist.“ Und:

„\Sp{Dass zwei projectivische Gerade ähnlich sind und perspectivisch liegen, sobald irgend drei Projectionsstrahlen, etwa \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) parallel sind.}“

Noch bleibt ein Umstand zu bemerken, der bei späteren Betrachtungen interessante Folgen nach sich zieht, nämlich dass bei \Sp{projectivisch ähnlichen} Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) jedem \Sp{endlich} entfernten Puncte der einen Geraden ein eben solcher Punct in der anderen Geraden entspricht. Denn in \Go{or-fig-I19.12}{Fig. 12} \NFolio{S1}{270}findet offenbar gar kein Parallelstrahl \(\mathrm{q}\) statt (\Go{or-I19-s9}{§ 9}, I), und in \Go{or-fig-I19.6}{Fig. 6} und \Go{or-fig-I19.13}{13} haben beide Geraden einen gemeinschaftlichen Parallelstrahl \(\mathrm{q}\). Daher folgt also nothwendiger Weise:

„\Sp{Dass bei zwei projectivisch ähnlichen Geraden ihre zwei unendlich entfernten Puncte (\(\mathfrak{q}\), \(\mathfrak{q}_{1}\)) entsprechende Puncte sind.}“ Und umgekehrt:

„\Sp{Wenn bei zwei projectivischen Geraden ihre unendlich entfernten Puncte entsprechende Puncte sind, so sind die Geraden ähnlich.}“

b) Wenn ferner bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) entweder \(\alpha\)) die Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) \(\ldots\) parallel (\Go{or-fig-I19.12}{Fig. 12}) und beide Gerade mit ihnen \Sp{gleiche Winkel} einschliessen (so dass \(\mathfrak{daa}_{1} = \mathfrak{d}_{1}\mathfrak{a}_{1}\mathfrak{a}\)), oder \(\beta\)) wenn die Geraden parallel und der Projectionspunct \(\mathfrak{B}\) in der Mitte zwischen ihnen liegt (\Go{or-fig-I19.6}{Fig. 6}), oder endlich \(\gamma\)) wenn sowohl die Geraden als die Projectionsstrahlen unter sich parallel sind (\Go{or-fig-I19.14}{Fig. 14}), dann findet offenbar die besondere Eigenschaft statt: „\Sp{Dass je zwei entsprechende Abschnitte der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) einander gleich sind,}“ so dass man statt des vorigen Gesetzes (a, 1) in diesem Falle hat:
\[\mathfrak{ab} = \mathfrak{a}_{1}\mathfrak{b}_{1}, \quad \mathfrak{ac} = \mathfrak{a}_{1}\mathfrak{c}_{1}, \quad \mathfrak{bc} = \mathfrak{b}_{1}\mathfrak{c}_{1} \quad \text{u. s. w.} \tag{2}\]

\Figs{\OneFig{I19.14}{14}}
In dem gegenwärtigen Falle sollen deshalb die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectivisch „\Sp{gleich}“ (congruent) heissen.

Dieser Betrachtung zufolge ist also „\Sp{bei zwei projectivisch gleichen Geraden das ganze System der entsprechenden Punctepaare bestimmt, sobald ein einziges Paar gegeben ist.}“

Auch folgt, wie leicht zu sehen, „\Sp{dass zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) allemal gleich sind, sobald irgend drei Paar entsprechende Abschnitte derselben, welche durch drei entsprechende Punctepaare, etwa \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) bestimmt werden, einander gleich sind, d. h., wenn}
\[\mathfrak{ab} = \mathfrak{a}_{1}\mathfrak{b}_{1}, \quad \mathfrak{ac} = \mathfrak{a}_{1}\mathfrak{c}_{1}, \text{ und } \mathfrak{bc} = \mathfrak{b}_{1}\mathfrak{c}_{1}\]
\Sp{ist.}“

Endlich folgt (a): „\Sp{Dass bei zwei projectivisch gleichen Geraden ihre unendlich entfernten Puncte entsprechende Puncte sind.}“

II. Zwei \Sp{perspectivische} Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) können insbesondere so sein, dass entweder \(\alpha\)) ihr perspectivischer Durchschnitt \(\mathrm{A}\) (\Go{or-I19-s9}{§ 9}, II) zu ihrem gemeinschaftlichen Strahle (\(\mathrm{ee}_{1}\)) rechtwinklig und von den Mittelpuncten \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) der Strahlbüschel gleich weit entfernt ist (wie etwa \Go{or-fig-I19.5}{Fig. 5}), so dass je zwei entsprechende Strahlen gleiche Stücke von einander abschneiden, nämlich \(\mathfrak{Ba} = \mathfrak{B}_{1}\mathfrak{a}\), \(\mathfrak{Bb} = \mathfrak{B}_{1}\mathfrak{b}\); u. s. w., oder \(\beta\)) dass je zwei entsprechende Strahlen parallel sind, welches nämlich dann eintreten würde, wenn man in Gedanken die \Go{or-fig-I19.10}{Figur 10} sich so verändern liesse, dass, während die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) der Strahlbüschel fest blieben, deren perspectivischer \NFolio{S1}{271}Durchschnitt \(\mathrm{A}\) sich ins Unendliche entfernte, wodurch \Go{or-fig-I19.15}{Fig. 15} entstände. In jedem dieser zwei Fälle findet offenbar die besondere Eigenthümlichkeit statt:

\Figs{\OneFig{I19.15}{15}}
„\Sp{Dass je zwei entsprechende Winkel der beiden Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) einander gleich sind;}“ so dass man also statt des obigen Gesetzes (\Go{or-I19-s10}{§ 10}, II) nur die einfache Beziehung hat:
\[(\mathrm{ab}) = (\mathrm{a}_{1}\mathrm{b}_{1}), \quad (\mathrm{ac}) = (\mathrm{a}_{1}\mathrm{c}_{1}), \quad (\mathrm{bc}) = \mathrm{b}_{1}\Sic{52}\mathrm{c}_{1}) \quad \text{u. s. w.} \tag{3}\]

Zwei Strahlbüschel, denen diese besondere Eigenschaft zukommt, sollen projectivisch „\Sp{gleich}“ heissen.

Es folgt aus dieser Eigenschaft unmittelbar: „\Sp{Dass das ganze System der entsprechenden Strahlenpaare zweier projectivisch gleicher Strahlbüschel bestimmt sei, sobald ein einziges solches Paar, etwa \(\mathrm{a}\), \(\mathrm{a}_{1}\), gegeben ist.}“ Jedoch sind dabei in Hinsicht der Aufeinanderfolge der Strahlen oder der Lage der Strahlbüschel zwei Fälle zu unterscheiden. Nämlich man kann die Strahlen der Reihe nach in beiden Strahlbüscheln entweder in \Sp{gleicher} oder in \Sp{umgekehrter} Ordnung aufeinanderfolgend annehmen; d. h., man kann annehmen, die Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) und \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) folgen sich, von den Mittelpuncten der Strahlbüschel aus betrachtet, entweder 1) in beiden Strahlbüscheln \Sp{rechtsherum}, oder in beiden \Sp{linksherum} (wie z. B. \Go{or-fig-I19.15}{Fig. 15}) oder 2) in dem einen Strahlbüschel \Sp{rechtsherum} und in dem anderen \Sp{linksherum} (wie z. B. \Go{or-fig-I19.5}{Fig. 5}). Das Gesagte findet statt, die Strahlbüschel mögen sich in perspectivischer oder schiefer Lage befinden. Im Falle (1) sollen die Strahlbüschel „\Sp{gleichliegend}“ und im Falle (2) sollen sie „\Sp{ungleichliegend}“ heissen. Wird der eine Strahlbüschel in Gedanken umgewandt, und wiederum zu dem anderen in dieselbe Ebene gelegt, so wird die Ordnungsfolge seiner Strahlen offenbar entgegengesetzt, so dass, wenn die Strahlbüschel vorher \Sp{gleichliegend} waren, sie jetzt \Sp{ungleichliegend} sind, und auch umgekehrt. Dieser Unterschied der Lage zweier projectivisch gleicher Strahlbüschel giebt sich weiter unten bei der Erzeugung der Kegelschnitte auf sehr auffallende Weise kund.

Es folgt ferner: „\Sp{Dass zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) allemal gleich sind, sobald irgend drei Paar entsprechende Winkel derselben, welche durch drei entsprechende Strahlenpaare bestimmt werden, gleich sind.}“ Und:

„\Sp{Dass daher zwei projectivische Strahlbüschel gleich sind und perspectivisch liegen, sobald irgend drei entsprechende Strahlenpaare parallel sind.}“

Endlich mag noch bemerkt werden, dass es bei zwei projectivisch gleichen Strahlbüscheln nicht nur ein Paar entsprechender rechter Winkel giebt (\Go{or-I19-s9}{§ 9}, II), sondern dass vielmehr jedem rechten Winkel des einen Strahlbüschels auch ein eben solcher im anderen entspricht.

\NFolio{S1}{272}\Head{\HeadMark{I19-h1411}{Von der gegenseitigen Lage der Gebilde und den durch sie bedingten Sätzen und Aufgaben}Von der gegenseitigen Lage der Gebilde und den durch sie bedingten Sätzen und Aufgaben.}
\SecKey{I19-s14}14. Nachdem die allgemeinen und besonderen Gesetze, die zwischen den entsprechenden Elementenpaaren zweier projectivischer Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und zweier projectivischer Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) stattfinden, untersucht worden, sind nunmehr die Eigenschaften, welche von der gegenseitigen Lage der Gebilde herrühren, genau zu betrachten, und zwar sollen zunächst die Merkmale aufgesucht werden, woran man erkennt, ob zwei solche Gebilde sich in \Sp{perspectivischer} oder in \Sp{schiefer} Lage befinden.

Da bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), wenn sie perspectivisch liegen, zwei entsprechende Puncte (\(\mathfrak{e}\), \(\mathfrak{e}_{1}\)) in ihrem Durchschnitte vereinigt sind (\Go{or-I19-s9}{§ 9}, I), und da das ganze System ihrer entsprechenden Punctepaare bestimmt ist, sobald irgend drei Paare gegeben sind (\Go{or-I19-s10}{§ 10}, \(\beta\)), so folgt nothwendiger Weise, dass sie sich allemal in perspectivischer Lage befinden werden, wenn entweder irgend zwei entsprechende Puncte in ihrem Durchschnitte vereinigt sind, oder wenn irgend drei Projectionsstrahlen in einem Puncte zusammentreffen.

Sind z. B. die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{or-fig-I19.8}{Fig. 8}) in Ansehung der Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) projectivisch, und man denkt sich dieselben in solche Lage gebracht, dass irgend zwei entsprechende Puncte, etwa \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), zusammenfallen (\Go{or-fig-I19.7}{Fig. 7}), so müssen alle Projectionsstrahlen \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), \(\ldots\) durch einen und denselben Punct gehen. Denn fände dieses nicht statt, so könnte man den Punct \(\mathfrak{B}\), in welchem irgend zwei Strahlen, etwa \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), sich begegnen, als Mittelpunct eines Strahlbüschels \(\mathfrak{B}\) annehmen, und dann würde letzterer die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectivisch schneiden (\Go{or-I19-s9}{§ 9}, I), und zwar wären \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\) drei entsprechende Punctepaare; da aber durch drei Paar entsprechender Puncte das ganze System der entsprechenden Punctepaare bestimmt ist (\Go{or-I19-s10}{§ 10}, \(\beta\)), so muss das neue System von entsprechenden Punctepaaren mit dem gegebenen völlig übereinstimmen, und folglich muss jeder Strahl \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}\) durch zwei \Sp{gegebene} entsprechende Puncte \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) und \(\mathfrak{d}_{1}\), \(\ldots\) oder umgekehrt, jeder Strahl \(\mathfrak{cc}_{1}\), \(\mathfrak{dd}_{1}\), \(\ldots\), der ein Paar \Sp{gegebene} entsprechende Puncte \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) und \(\mathfrak{d}_{1}\), \(\ldots\) verbindet, muss durch den Punct \(\mathfrak{B}\) gehen. Denkt man sich ferner die gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{or-fig-I19.8}{Fig. 8}) in solche Lage gebracht, dass irgend drei Projectionsstrahlen, etwa \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), einander in einem Puncte \(\mathfrak{B}\) treffen (\Go{or-fig-I19.7}{Fig. 7}), so müssen alle übrigen Projectionsstrahlen \(\mathfrak{dd}_{1}\), \(\ldots\) durch diesen nämlichen Punct gehen. Denn nimmt man in der That den Punct \(\mathfrak{B}\) als Mittelpunct eines Strahlbüschels an, so schneidet derselbe die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectivisch, und zwar so, dass \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\) drei entsprechende Punctepaare \NFolio{S1}{273}sind, allein da diese Punctepaare auch zu dem gegebenen System von entsprechenden Punctepaaren gehören, so sind die Geraden in beiden Fällen für die nämlichen Punctepaare projectivisch, und folglich geht jeder Strahl \(\mathrm{d}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}\) durch zwei \Sp{gegebene} entsprechende Puncte \(\mathfrak{d}\) und \(\mathfrak{d}_{1}\), \(\ldots\) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), oder umgekehrt, jeder Projectionsstrahl der Geraden geht durch jenen Punct \(\mathfrak{B}\), und folglich liegen die Geraden perspectivisch.

Da andererseits bei zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), wenn sie perspectivisch liegen, zwei entsprechende Strahlen (\(\mathrm{e}\), \(\mathrm{e}_{1}\)) zusammenfallen (\Go{or-I19-s9}{§ 9}, II), und da das ganze System ihrer entsprechenden Strahlenpaare bestimmt ist, sobald irgend drei Paare gegeben sind (\Go{or-I19-s10}{§ 10}, \(\beta\)), so ist klar, dass sie sich allemal in perspectivischer Lage befinden werden, wenn entweder irgend zwei entsprechende Strahlen auf einander fallen, oder wenn die Durchschnitte von irgend drei entsprechenden Strahlenpaaren in einer und derselben Geraden liegen. Sind z. B. die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{or-fig-I19.11}{Fig. 11}) in Ansehung des Systems von entsprechenden Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) projectivisch, und man denkt sich dieselben in solche Lage versetzt, dass irgend zwei entsprechende Strahlen, etwa \(\mathrm{e}\) und \(\mathrm{e}_{1}\), auf einander fallen (\Go{or-fig-I19.10}{Fig. 10}), so müssen jede zwei entsprechende Strahlen \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\ldots\) sich auf einer und derselben Geraden \(\mathrm{A}\) schneiden. Denn legt man durch zwei solche Durchschnitte, etwa durch die Durchschnitte \(\mathfrak{a}\), \(\mathfrak{b}\) der Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\) eine Gerade \(\mathrm{A}\), so würden, wenn man für einen Augenblick um die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) statt der gegebenen Strahlbüschel sich andere denken wollte, welche die Gerade \(\mathrm{A}\) zum perspectivischen Durchschnitt (\Go{or-I19-s9}{§ 9}, II) hätten, dieselben von den gegebenen nicht verschieden sein können, weil sie mit ihnen die drei entsprechenden Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{e}\) und \(\mathrm{e}_{1}\), wodurch das ganze System der entsprechenden Strahlenpaare bestimmt wird, gemein hätten, folglich schneiden sich je zwei entsprechende Strahlenpaare \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\mathrm{d}\) und \(\mathrm{d}_{1}\), \(\ldots\) der gegebenen Strahlbüschel auf der nämlichen Geraden \(\mathrm{A}\), und folglich liegen die Strahlbüschel perspectivisch. Wird ferner angenommen, die gegebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{or-fig-I19.11}{Fig. 11}) seien in solche Lage versetzt, dass irgend drei entsprechende Strahlenpaare, etwa \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), sich auf einer Geraden \(\mathrm{A}\) schneiden (\Go{or-fig-I19.10}{Fig. 10}), so würden, eben so wie vorhin, wenn man sich um die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) ausser den gegebenen Strahlbüscheln noch andere denken wollte, welche die Gerade \(\mathrm{A}\) zum perspectivischen Durchschnitt hätten, dieselben nicht von den gegebenen verschieden sein können, weil sie mit ihnen die genannten drei entsprechenden Strahlenpaare gemein hätten, folglich müssen die gegebenen Strahlbüschel perspectivisch liegen und die Gerade \(\mathrm{A}\) zum perspectivischen Durchschnitt haben.

Demnach hat man nachstehende Sätze:

\begin{Facing}
\NFolio{S1}{274}„\Sp{Zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) befinden sich allemal in perspectivischer Lage, wenn entweder \(\alpha\)) irgend zwei entsprechende Puncte in ihrem Durchschnitte vereinigt sind; oder \(\beta\)) wenn irgend drei Projectionsstrahlen in einem Puncte zusammentreffen.}“ Und umgekehrt: „\Sp{Wenn von diesen zwei Umständen (\(\alpha\) oder \(\beta\)) der eine oder der andere entschieden nicht stattfindet, so befinden sich die Geraden allemal in schiefer Lage.}“

\Across
\NFolioR{S1}{274}„\Sp{Zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) befinden sich allemal in perspectivischer Lage, wenn entweder \(\alpha\)) irgend zwei entsprechende Strahlen auf einander fallen, oder \(\beta\)) wenn irgend drei entsprechende Strahlenpaare sich auf einer Geraden schneiden.}“ Und umgekehrt: „\Sp{Wenn von diesen zwei Umständen (\(\alpha\) oder \(\beta\)) der eine oder der andere entschieden nicht stattfindet, so befinden sich die Strahlbüschel allemal in schiefer Lage.}“

\end{Facing}

Demnach können zwei projectivische Gerade, oder zwei projectivische Strahlbüschel auf unzählig viele verschiedene Arten in perspectivische Lage gebracht werden, indem man jede zwei entsprechende Puncte \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\), \(\ldots\) oder Strahlen \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\ldots\) vereinigen kann.

Insbesondere ist hierüber Folgendes zu bemerken.

I. Für projectivisch ähnliche (oder gleiche) Gerade folgen aus dem obigen Satze nachstehende besondere Sätze:

„\Sp{Zwei projectivisch ähnliche Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) liegen allemal perspectivisch, wenn irgend zwei entsprechende Puncte (\(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), oder \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\ldots\), oder \(\mathfrak{q}\) und \(\mathfrak{q}_{1}\)) in ihrem gegenseitigen Durchschnitte vereinigt sind, und zwar: a) wenn zwei endlich entfernte entsprechende Puncte vereinigt sind, wie z. B. \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\)} (\Go{or-fig-I19.12}{Fig. 12}), \Sp{so sind die Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) sämmtlich parallel, so dass der Projectionspunct \(\mathfrak{B}\) unendlich entfernt liegt; und b) wenn die unendlich entfernten, einander entsprechenden} (\Go{or-I19-s13}{§ 13}, I) \Sp{Puncte \(\mathfrak{q}\), \(\mathfrak{q}_{1}\) der Geraden vereinigt sind, d. h., wenn die Geraden parallel sind, dann treffen alle Projectionsstrahlen in einem endlich entfernten Puncte \(\mathfrak{B}\) zusammen, der entweder zwischen} (\Go{or-fig-I19.6}{Fig. 6}), \Sp{oder jenseits} (\Go{or-fig-I19.13}{Fig. 13}) \Sp{der Geraden liegt.} (Sind die Geraden \Sp{gleich}, so liegt der Projectionspunct \(\mathfrak{B}\) im ersten Falle in der Mitte zwischen ihnen (\Go{or-fig-I19.6}{Fig. 6}), und im anderen Falle liegt er unendlich entfernt (\Go{or-fig-I19.14}{Fig. 14}).)“

Und ferner folgt:

„\Sp{Findet sich, dass bei zwei projectivischen Geraden irgend drei Projectionsstrahlen parallel sind, so schliesst man daraus,} \NFolio{S1}{275}\Sp{dass die Geraden ähnlich (oder gleich) sind, und dass sie perspectivisch liegen} (\Go{or-I19-s13}{§ 13}, I, a).“

II. Für Strahlbüschel folgt insbesondere:

„\Sp{Dass zwei projectivisch gleiche Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) allemal perspectivisch liegen, wenn irgend zwei entsprechende Strahlen (\(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\ldots\)) auf einander fallen, und zwar dass, a) wenn sie gleichliegend sind} (\Go{or-I19-s13}{§ 13}, II), \Sp{je zwei entsprechende Strahlen unter sich parallel, mithin ihr perspectivischer Durchschnitt \(\mathrm{A}\) unendlich entfernt ist; oder b) wenn sie ungleichliegend sind, ihr perspectivischer Durchschnitt \(\mathrm{A}\) auf ihrem gemeinschaftlichen Strahle \(\mathfrak{BB}_{1}\) rechtwinklig steht und ihn hälftet} (\Go{or-fig-I19.5}{Fig. 5}).“

Und ferner:

„\Sp{Findet sich, dass bei zwei projectivischen Strahlbüscheln irgend drei Paare entsprechender Strahlen parallel sind, so folgt daraus, dass die Strahlbüschel gleich, gleichliegend und perspectivisch sind} (\Go{or-I19-s13}{§ 13}, II).“

\SecKey{I19-s15}15. Ueber die perspectivische Lage zweier projectivischen Geraden oder zweier projectivischen Strahlbüschel ist noch Folgendes zu bemerken:

Da sich zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) allemal in perspectivischer Lage befinden, sobald in ihrem Durchschnitte irgend zwei entsprechende Puncte vereinigt sind (\Go{or-I19-s14}{§ 14}), so hat der von ihnen eingeschlossene Winkel auf diese Eigenschaft keinen Einfluss. Hält man die eine Gerade, etwa \(\mathrm{A}\) (\Go{or-fig-I19.7}{Fig. 7}), fest, während man die andere \(\mathrm{A}_{1}\) um ihren gemeinschaftlichen Durchschnitt (\(\mathfrak{ee}_{1}\)) herumbewegt, so jedoch, dass die nämlichen zwei entsprechenden Puncte \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\) stets vereinigt bleiben, so werden also die Geraden keinen Augenblick aufhören perspectivisch zu sein, allein ihr Projectionspunct \(\mathfrak{B}\) wird offenbar gleichzeitig mit \(\mathrm{A}_{1}\) seinen Ort ändern, und es entsteht daher die Frage, \Sp{in welcher Linie er sich bewegen werde?}

Vermöge der Parallelstrahlen \(\mathrm{q}\), \(\mathrm{r}\) ist diese Frage leicht zu beantworten. Denn da dieselben stets den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) parallel bleiben, und da ihre Durchschnitte \(\mathfrak{q}_{1}\), \(\mathfrak{r}\), der Voraussetzung gemäss, ihre Abstände von dem Durchschnitte (\(\mathfrak{ee}_{1}\)) der Geraden nicht ändern, so dass die Abschnitte \(\mathfrak{q}_{1}\mathfrak{e}_{1}\), \(\mathfrak{re}\) der Grösse nach unveränderlich sind, so bleiben auch die beiden übrigen Seiten \(\mathfrak{rB}\), \(\mathfrak{q}_{1}\mathfrak{B}\) des Parallelogramms \(\mathfrak{Br}(\mathfrak{ee}_{1})\mathfrak{q}_{1}\) der Grösse nach unveränderlich, und da endlich der Punct \(\mathfrak{r}\), als in \(\mathrm{A}\) liegend, fest bleibt, \Sp{so muss sich der Projectionspunct \(\mathfrak{B}\) in derjenigen Kreislinie bewegen, welche \(\mathfrak{rB}\) zum Halbmesser und \(\mathfrak{r}\) zum Mittelpunct hat.}

Da zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in einer Ebene sich allemal in perspectivischer Lage befinden, sobald irgend zwei entsprechende Strahlen auf einander fallen (\Go{or-I19-s14}{§ 14}), so hat der Abstand (\(\mathfrak{BB}_{1}\)) ihrer Mittelpuncte \NFolio{S1}{276}von einander auf diese Eigenschaft keinen Einfluss. Hält man den einen Strahlbüschel, etwa \(\mathfrak{B}\) (\Go{or-fig-I19.10}{Fig. 10}), fest, während man den anderen \(\mathfrak{B}_{1}\) ihm näher oder ferner rücken lässt, so jedoch, dass stets die nämlichen zwei entsprechenden Strahlen \(\mathrm{e}\) und \(\mathrm{e}_{1}\) vereinigt bleiben, so werden also die Strahlbüschel fortwährend perspectivisch sein, allein ihr perspectivischer Durchschnitt \(\mathrm{A}\) muss offenbar gleichzeitig mit dem Strahlbüschel \(\mathfrak{B}_{1}\) seinen Ort ändern, und es entsteht daher die Frage, \Sp{was das Eigenthümliche seiner Bewegung sei?}

Diese Frage ist mittelst der Parallelstrahlen \(\mathrm{q}\), \(\mathrm{q}_{1}\) leicht zu beantworten. Denn da der Strahlbüschel \(\mathfrak{B}_{1}\), der Voraussetzung gemäss, sich ohne Drehung bewegt, so bewegt sich jeder Strahl desselben \Sp{sich selbst} parallel, folglich bleiben die entsprechenden Strahlen \(\mathrm{q}\), \(\mathrm{q}_{1}\) stets parallel, sie sind folglich beständig die Parallelstrahlen, und folglich \Sp{muss sich auch der perspectivische Durchschnitt \(\mathrm{A}\) sich selbst parallel bewegen}, nämlich er muss stets dem festen Strahle \(\mathrm{q}\) parallel sein.

Demnach hat man nachstehende Sätze:

\begin{Facing}
„\Sp{Wenn von zwei perspectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) die eine fest bleibt, während die andere sich um ihren gemeinschaftlichen Durchschnitt dreht, ohne zu gleiten, so dass stets dieselben zwei entsprechenden Puncte vereinigt bleiben, so bewegt sich der Projectionspunct \(\mathfrak{B}\) in einer bestimmten Kreislinie, welche einen der beiden Durchschnitte (\(\mathfrak{q}_{1}\Sic{53}\mathfrak{r}\)) der Parallelstrahlen, nämlich denjenigen der in der festen Geraden liegt, zum Mittelpunct hat.}“

\Across
„\Sp{Wenn von zwei perspectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) der eine fest bleibt, während der andere sich so bewegt, dass stets dieselben zwei entsprechenden Strahlen vereinigt bleiben, also ohne sich zu drehen, so bewegt sich der perspectivische Durchschnitt \(\mathrm{A}\) sich selbst parallel, und zwar durch die ganze Ebene fort, d. h. er gelangt nach und nach in die Lage von jeder Geraden, welche mit der anfänglichen Geraden \(\mathrm{A}\) parallel ist.}“

\end{Facing}

Es ist hierbei noch Folgendes zu bemerken:

I. Bringt man, während die Gerade \(\mathrm{A}\) immerhin fest bleibt, die Gerade \(\mathrm{A}_{1}\) in andere Lage, so dass nach einander immer andere entsprechende Puncte in dem Durchschnitte der Geraden vereinigt werden, so erhält man andere Ortskreise, aber alle diese Ortskreise haben den Punct \(\mathfrak{r}\) zum gemeinschaftlichen Mittelpunct.

Ist der Projectionspunct \(\mathfrak{B}\) in irgend einer bestimmten Lage gegeben, so kann die Gerade \(\mathrm{A}_{1}\) nur zwei verschiedene Lagen haben (\Go{or-I19-s6}{§ 6}, II), wie z. B. in \Go{or-fig-I19.16}{Fig. 16}, wo \(\mathrm{A}_{1}'\) die zweite Lage vorstellt. Die entsprechenden \NFolio{S1}{277}Punctepaare \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), \(\mathfrak{f}\) und \(\mathfrak{f}_{1}\), die in beiden Fällen in dem Durchschnitte der Geraden vereinigt werden, sind so, dass \(\mathfrak{re} = \mathfrak{rf}\) und (in \(\mathrm{A}_{1}\)) \(\mathfrak{q}_{1}\mathfrak{e}_{1} = \mathfrak{q}_{1}\mathfrak{f}_{1}\), weil nämlich \(\mathfrak{B}\) in der Mitte zwischen \(\mathrm{A}_{1}\) und \(\mathrm{A}_{1}'\) liegt (\Go{or-I19-s6}{§ 6}, II). Daher folgt ferner: „\Sp{Dass jeder aus dem Mittelpunct \(\mathfrak{r}\) beschriebene Kreis \(\mathfrak{lBk}\) als Ortskreis angenommen werden könne, und dass für denselben zwei verschiedene entsprechende Punctepaare (\(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), oder \(\mathfrak{f}\) und \(\mathfrak{f}_{1}\)) in dem Durchschnitte der Geraden sich vereinigen lassen, und zwar sind diese Puncte jedesmal so, dass die Durchschnitte (\(\mathfrak{r}\), \(\mathfrak{q}_{1}\)) der Parallelstrahlen in der Mitte zwischen denselben liegen.}“

\Figs{\OneFig{I19.16}{16}}
Noch sind zwei entsprechende Punctepaare zu erwähnen, die sich von allen übrigen auf eigenthümliche Weise unterscheiden. Nach (\Go{or-I19-s12}{§ 12}, I) ist nämlich das Rechteck unter den Abständen irgend zweier entsprechenden Puncte von den Durchschnitten der Parallelstrahlen constant. Nun giebt es zwei solche Punctepaare, bei welchen das genannte Rechteck ein Quadrat wird. Denn man denke sich ein Quadrat, dessen Inhalt dem constanten Inhalte aller Rechtecke gleich ist, und dessen Seite auf der Geraden \(\mathrm{A}\) durch jeden der zwei Abschnitte \(\mathfrak{rg}\), \(\mathfrak{rh}\) dargestellt sei, so müssen nothwendiger Weise auch \(\mathfrak{q}_{1}\mathfrak{g}_{1}\), \(\mathfrak{q}_{1}\mathfrak{h}_{1}\) Seiten desselben Quadrates, und also
\[\mathfrak{rg} = \mathfrak{q}_{1}\mathfrak{g}_{1} = \mathfrak{rh} = \mathfrak{q}_{1}\mathfrak{h}_{1}\]
sein. Werden die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) so gelegt, dass eins dieser Punctepaare \(\mathfrak{g}\) und \(\mathfrak{g}_{1}\), \(\mathfrak{h}\) und \(\mathfrak{h}_{1}\) sich in ihrem Durchschnitte befindet, wenn z. B. die Puncte \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\) (\Go{or-fig-I19.7}{Fig. 7}) eines dieser Paare vertreten, so ist das Parallelogramm \(\mathfrak{Br}(\mathfrak{ee}_{1})\mathfrak{q}_{1}\) eine \Sp{Raute}, und der Strahl \(\mathrm{e}\) hälftet den von den Geraden eingeschlossenen Winkel. Und auch umgekehrt.

II. Bringt man, während der Strahlbüschel \(\mathfrak{B}\) fest bleibt, den Strahlbüschel \(\mathfrak{B}_{1}\) so in andere Lage, dass nach einander immer andere entsprechende Strahlen auf einander fallen, so erhält der perspectivische Durchschnitt \(\mathrm{A}\) offenbar andere Richtung, und zwar wird er jede mögliche Richtung in der Ebene erhalten können. Denn wird der perspectivische Durchschnitt \(\mathrm{A}\) in irgend einer bestimmten Lage angenommen (wie etwa in \Go{or-fig-I19.10}{Fig. 10}), so kann der Strahlbüschel \(\mathfrak{B}_{1}\) zufolge (\Go{or-I19-s6}{§ 6}, II) auf zwei verschiedene Arten so gelegt werden, dass er mit ihm und mit dem festen Strahlbüschel \(\mathfrak{B}\) \Sp{perspectivisch} ist, und zwar werden das eine Mal zwei entsprechende Strahlen \(\mathrm{e}\), \(\mathrm{e}_{1}\), wie in der Figur, und das andere Mal irgend zwei andere entsprechende Strahlen, etwa \(\mathrm{f}\), \(\mathrm{f}_{1}\), auf einander fallen. Stellt \(\mathfrak{B}_{1}'\) die zweite Lage des Mittelpunctes \(\mathfrak{B}_{1}\) dar, so steht \(\mathrm{A}\) auf dem Abschnitte \(\mathfrak{B}_{1}\mathfrak{B}_{1}'\) rechtwinklig und hälftet ihn (\Go{or-I19-s14}{§ 14}, II), daher liegt \(\mathfrak{B}_{1}'\) ebenfalls in der Kreislinie \(\mathfrak{tBB}_{1}\mathfrak{s}\), die \(\mathfrak{m}\) zum Mittelpuncte hat, und daher werden die von den Strahlen \(\mathrm{e}\) und \(\mathrm{f}\) eingeschlossenen Winkel durch die Strahlen \(\mathrm{s}\) und \(\mathrm{t}\) gehälftet; und eben so werden im Strahlbüschel \(\mathfrak{B}_{1}\) die von den Strahlen \(\mathrm{e}_{1}\) und \(\mathrm{f}_{1}\) eingeschlossenen Winkel durch die Strahlen \(\mathrm{s}_{1}\) \NFolio{S1}{278}und \(\mathrm{t}_{1}\) gehälftet. Daher folgt: „\Sp{Dass es für jede gegebene Richtung des perspectivischen Durchschnittes (\(\mathrm{A}\)) zwei entsprechende Strahlenpaare (\(\mathrm{e}\) und \(\mathrm{e}_{1}\), oder \(\mathrm{f}\) und \(\mathrm{f}_{1}\)) giebt, wovon das eine oder das andere auf einander fallen kann; und zwar liegen diese Strahlen so, dass die von ihnen eingeschlossenen Winkel durch die Schenkel (\(\mathrm{s}\), \(\mathrm{t}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\)) der entsprechenden rechten Winkel gehälftet werden.}“

Aehnlicherweise, wie vorhin (I), sind hier noch zwei entsprechende Strahlenpaare zu erwähnen, denen ein eigenthümliches Merkmal zukommt. Da nämlich das Product aus den Tangenten der Winkel, welche irgend zwei entsprechende Strahlen mit den ungleichnamigen Schenkeln der entsprechenden rechten Winkel einschliessen, für alle Strahlenpaare einerlei Werth hat (\Go{or-I19-s12}{§ 12}, I), so wird, wenn die eine Tangente die Quadratwurzel aus diesem Werthe ist, nothwendiger Weise die andere Tangente ihr gleich sein, und alsdann werden auch die zugehörigen Winkel einander gleich sein. Es sei z. B. (\(\mathrm{gt}\)) (\Go{or-fig-I19.17}{Fig. 17}) ein solcher Winkel, so wird er dem Winkel (\(\mathrm{g}_{1}\mathrm{s}_{1}\)) gleich sein, und wenn er auf der anderen Seite an \(\mathrm{t}\) liegt, d. h., wenn \((\mathrm{ht}) = (\mathrm{gt})\), so ist auch \((\mathrm{h}_{1}\mathrm{s}_{1}) = (\mathrm{ht})\), mithin
\[(\mathrm{gt}) = (\mathrm{g}_{1}\mathrm{s}_{1}) = (\mathrm{ht}) = (\mathrm{h}_{1}\mathrm{s}_{1}).\]
Dann ist auch zugleich
\[(\mathrm{gs}) = (\mathrm{g}_{1}\mathrm{t}_{1}) = (\mathrm{hs}) = (\mathrm{h}_{1}\mathrm{t}_{1}).\]
Vermöge dieser Eigenschaft der entsprechenden Strahlenpaare \(\mathrm{g}\) und \(\mathrm{g}_{1}\), \(\mathrm{h}\) und \(\mathrm{h}_{1}\) folgt, dass, wenn die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) so gelegt werden, dass die zwei Strahlen eines dieser zwei Strahlenpaare auf einander fallen, der perspectivische Durchschnitt \(\mathrm{A}\) mit den vereinigten Strahlen (also mit \(\mathfrak{BB}_{1}\)) parallel wird. Und auch umgekehrt.

\Figs{\OneFig{I19.17}{17}}
\SecKey{I19-s16}16. Bevor die Eigenschaften, die von der schiefen Lage projectivischer Geraden und projectivischer Strahlbüschel herrühren, untersucht werden, sollen erst besondere Fälle, wobei weder das Merkmal der \Sp{perspectivischen} noch der \Sp{schiefen} Lage klar hervortritt, betrachtet werden, nämlich diejenigen Fälle, wo zwei projectivische Gerade auf einander gelegt, und wo die Mittelpuncte zweier projectivischen Strahlbüschel vereinigt werden. Diese Fälle sind von grosser Wichtigkeit und werden in einem späteren Hefte (im vierten) einer Reihe der interessantesten Resultate zur Grundlage dienen. In dem Vorhergehenden (\Go{or-I19-s15}{§ 15}) ist der ganze Spielraum in Hinsicht der \Sp{perspectivischen} Lage zweier Geraden und zweier Strahlbüschel gezeigt worden, nur die genannten Grenzfälle sind dabei unberücksichtigt geblieben.

Zunächst entsteht die Frage:

\begin{Facing}
„\Sp{Ob bei zwei beliebig aufeinander gelegten projectivischen \NFolio{S1}{279}Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) entsprechende Puncte zusammenfallen, und wieviel Paare zusammenfallen?}“

\Across
„\Sp{Ob bei zwei beliebig aufeinander gelegten projectivischen \NFolioR{S1}{279}Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) entsprechende Strahlen zusammenfallen, und wieviel Paare zusammenfallen?}“

\end{Facing}

Es lässt sich zum Voraus behaupten, dass weder bei den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), noch bei den Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) \Sp{drei} Paar entsprechende Elemente zusammenfallen können, weil durch drei solche Paare alle übrigen bestimmt sind (\Go{or-I19-s11}{§ 11}, \(\beta\)), und folglich die Gebilde nothwendiger Weise \Sp{gleich} sein müssten (\Go{or-I19-s13}{§ 13}, I, b), so dass alsdann je zwei entsprechende Elemente zusammenfielen. Also können im Allgemeinen nicht mehr als \Sp{zwei} Paar entsprechende Elemente zusammenfallen. Diese Behauptung bestätigt sich auf folgende Weise, wenn man von der perspectivischen Lage der Gebilde ausgeht und sie in die hier zu untersuchenden Grenzfälle übergehen lässt.

I. Wird die Gerade \(\mathrm{A}_{1}\) (\Go{or-fig-I19.16}{Fig. 16}) unter den oben angegebenen Bedingungen (\Go{or-I19-s15}{§ 15}) so lange um den Durchschnitt (\(\mathfrak{ee}_{1}\)) bewegt, bis sie auf die feste Gerade \(\mathrm{A}\) fällt, welches, wie man sieht, auf zwei Arten geschehen kann, entweder so, dass \(\mathfrak{e}_{1}\mathfrak{k}_{1}\) auf \(\mathfrak{ek}\), oder dass \(\mathfrak{e}_{1}\mathfrak{l}_{1}\) auf \(\mathfrak{el}\) fällt, so werden ausser den schon vereinigten entsprechenden Puncten \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) in jedem Falle nur ein einziges Paar entsprechende Puncte zusammen fallen, und zwar, wenn \(\mathfrak{k}\) und \(\mathfrak{l}\) die Puncte sind, in welchen der Ortskreis von \(\mathfrak{B}\) die Gerade \(\mathrm{A}\) schneidet, so werden im ersten Falle nur die entsprechenden Puncte \(\mathfrak{k}\), \(\mathfrak{k}_{1}\) und im anderen Falle nur die entsprechenden Puncte \(\mathfrak{l}\), \(\mathfrak{l}_{1}\) zusammenfallen, weil offenbar nur je einer von den zwei Strahlen \(\mathrm{k}\), \(\mathrm{l}\) mit den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) ein gleichschenkliges Dreieck, dessen gleiche Seiten in diesen Geraden liegen, bilden kann. Der Projectionspunct \(\mathfrak{B}\) fällt also das eine Mal mit \(\mathfrak{k}\) und \(\mathfrak{k}_{1}\), das andere Mal mit \(\mathfrak{l}\) und \(\mathfrak{l}_{1}\) zusammen. Daher folgt:

„\Sp{Wenn zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) auf einander liegen, und zwei Paar entsprechende Puncte (\(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), \(\mathfrak{k}\) und \(\mathfrak{k}_{1}\), oder \(\mathfrak{l}\) und \(\mathfrak{l}_{1}\)) vereinigt sind, so sind sie als perspectivisch anzusehen, und zwar ist das eine Punctepaar} (welches man will) \Sp{als Durchschnitt der Geraden und das andere als Projectionspunct (\(\mathfrak{B}\)) anzusehen.}“

Wird andererseits der Strahlbüschel \(\mathfrak{B}_{1}\) unter den oben angegebenen Bedingungen (\Go{or-I19-s15}{§ 15}) so lange bewegt, bis sein Mittelpunct mit dem Mittelpuncte des festen Strahlbüschels \(\mathfrak{B}\) sich vereinigt, so wird ausser den schon anfänglich vereinigten entsprechenden Strahlen \(\mathrm{e}\), \(\mathrm{e}_{1}\) nur ein einziges Paar entsprechender Strahlen auf einander fallen, nämlich, wie leicht zu sehen, nur die Parallelstrahlen \(\mathrm{q}\), \(\mathrm{q}_{1}\), und zwar vereinigt sich gleichzeitig auch der perspectivische Durchschnitt \(\mathrm{A}\) mit diesem Strahlenpaare. Daher folgt:

\NFolio{S1}{280}„\Sp{Wenn die Mittelpuncte zweier projectivischen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) vereinigt sind, und zwei Paar entsprechende Strahlen (\(\mathrm{e}\) und \(\mathrm{e}_{1}\), \(\mathrm{q}\) und \(\mathrm{q}_{1}\)) auf einander liegen, so sind sie als perspectivisch anzusehen, und zwar ist das eine Strahlenpaar} (gleichviel welches) \Sp{als der perspectivische Durchschnitt (\(\mathrm{A}\)) zu betrachten.}“

II. Um die vorgelegte Aufgabe nach ihrem ganzen Umfange zu lösen, mag folgende Betrachtung dienen, die alle Umstände klar vor Augen stellt.

Bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) findet in Hinsicht der Aufeinanderfolge ihrer entsprechenden Puncte folgende Beziehung statt:

Befinden sich die Geraden in perspectivischer Lage (wie etwa in \Go{or-fig-I19.16}{Fig. 16}), und lässt man in der Vorstellung einen Projectionsstrahl sich um den Projectionspunct \(\mathfrak{B}\) bewegen, fängt man z. B. mit der Lage von \(\mathrm{h}\) an und bewegt ihn \Sp{linksherum}, so dass er nach einander in die Lage von \(\mathrm{k}\), \(\mathrm{q}\), \(\mathrm{l}\), \(\mathrm{g}\), \(\mathrm{r}\), \(\mathrm{f}\), \(\mathrm{h}\) gelangt, so sieht man, dass von den zugehörigen entsprechenden Puncten \(\mathfrak{h}\), \(\mathfrak{h}_{1}\) der eine in der Geraden \(\mathrm{A}\) sich von \(\mathfrak{h}\) über \(\mathfrak{k}\) hinaus nach dem unendlich entfernten Puncte \(\mathfrak{q}\) bewegt, von da auf der entgegengesetzten Seite über \(\mathfrak{l}\), \(\mathfrak{g}\), \(\mathfrak{e}\) bis \(\mathfrak{r}\) rückt und von da über \(\mathfrak{f}\) endlich nach \(\mathfrak{h}\) zurückkehrt --- während der andere in der Geraden \(\mathrm{A}_{1}\) sich von \(\mathfrak{h}_{1}\) über \(\mathfrak{k}_{1}\) bis \(\mathfrak{q}_{1}\) bewegt, von da über \(\mathfrak{l}_{1}\), \(\mathfrak{g}_{1}\), \(\mathfrak{e}_{1}\) hinaus nach dem unendlich entfernten Puncte \(\mathfrak{r}_{1}\) fortrückt und von da auf der entgegengesetzten Seite über \(\mathfrak{f}_{1}\) endlich nach \(\mathfrak{h}_{1}\) zurückkehrt. Sowohl der eine als der andere Punct bewegt sich demnach stets nach der nämlichen Richtung hin; würde sich der erstere nach der umgekehrten Richtung bewegen, so würde der andere ein Gleiches thun.

Werden nun die Geraden beliebig auf einander gelegt, so können dabei nur folgende zwei wesentlich verschiedene Fälle stattfinden, nämlich die Geraden sind in Hinsicht der Aufeinanderfolge der entsprechenden Puncte, oder in Hinsicht der Richtungen, nach welchen sich, wie man eben gesehen hat, die Puncte bewegen, entweder:

a) \Sp{gleichliegend}, d. h. ihre entsprechenden Puncte folgen einander nach einerlei Richtung hin, so dass, wenn ein Punct in der Geraden \(\mathrm{A}\) sich von rechts nach links bewegt, dann sein entsprechender in der Geraden \(\mathrm{A}_{1}\) sich ebenfalls von rechts nach links bewegt, (wie z. B. in \Go{or-fig-I19.19}{Fig. 19}), oder:

\Figs{\OneFig{I19.19}{19}}
b) \Sp{ungleichliegend}, d. h. ihre entsprechenden Puncte folgen einander nach entgegengesetzten Richtungen hin, so dass, wenn ein Punct in \(\mathrm{A}\) sich von rechts nach links bewegt, dann sein entsprechender in \(\mathrm{A}_{1}\) sich von links nach rechts bewegt, (wie z. B. in \Go{or-fig-I19.18}{Fig. 18}).

\Figs{\OneFig{I19.18}{18}}
Da jede von den Geraden durch die Puncte \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) (Durchschnitte der Parallelstrahlen (\Go{or-I19-s9}{§ 9}, I)), deren entsprechende \(\mathfrak{r}_{1}\), \(\mathfrak{q}\) unendlich entfernt sind, in zwei unendliche Theile getheilt wird, welche einander paarweise entsprechen \NFolio{S1}{281}(nämlich sowohl die Theile \(\mathfrak{rhk}\ldots\mathfrak{q}\) und \(\mathfrak{q}_{1}\mathfrak{k}_{1}\mathfrak{h}_{1}\ldots\mathfrak{r}_{1}\), als \(\mathfrak{rgl}\ldots\mathfrak{q}\) und \(\mathfrak{q}_{1}\mathfrak{l}_{1}\mathfrak{g}_{1}\ldots\mathfrak{r}_{1}\) entsprechen einander und enthalten entsprechende Puncte, so dass jedem Punct in dem einen Theile ein Punct im anderen Theile entspricht), so ist klar, dass im Falle (b) längs der Strecke \(\mathfrak{rq}_{1}\) keine entsprechenden Puncte zusammentreffen können, weil, wenn die mit \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) vereinigten Puncte etwa \(\mathfrak{n}_{1}\), \(\mathfrak{m}\) heissen, offenbar die den Puncten von \(\mathfrak{r}\) bis \(\mathfrak{m}\) entsprechenden Puncte jenseits \(\mathfrak{m}_{1}\) liegen, und eben so die den Puncten von \(\mathfrak{q}_{1}\) bis \(\mathfrak{n}_{1}\) entsprechenden Puncte sämmtlich jenseits \(\mathfrak{n}\) liegen. Daher können nur in den Strecken von \(\mathfrak{r}\) bis \(\mathfrak{n}\) und von \(\mathfrak{q}_{1}\) bis \(\mathfrak{m}_{1}\) entsprechende Puncte zusammenfallen. Dass in der That in jeder dieser Strecken allemal \Sp{ein}, und \Sp{nur ein} Paar entsprechender Puncte sich trifft, ist leicht zu sehen, denn, während z. B. ein Punct in \(\mathrm{A}\) von \(\mathfrak{r}\) über \(\mathfrak{h}\), \(\mathfrak{k}\ldots\) hinaus bis ins Unendliche fortrückt, kommt sein entsprechender in \(\mathrm{A}_{1}\) von da her über \(\mathfrak{h}_{1}\), \(\mathfrak{k}_{1}\ldots\) nach \(\mathfrak{q}_{1}\), so dass nothwendiger Weise beide Puncte irgendwo, etwa in (\(\mathfrak{kk}_{1}\)), sich begegnen müssen. Oder dasselbe ist auch eine leichte Folge des obigen Ausdruckes (\Go{or-I19-s12}{§ 12}, I, \(\beta\)), wonach das Rechteck unter den Abständen zweier entsprechenden Puncte von den Puncten \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) einen beständigen Inhalt hat. Denn bestimmt man in beiden Strecken zwei Puncte, etwa \(\mathfrak{e}\), \(\mathfrak{k}\), so, dass die Rechtecke \(\mathfrak{re}.\mathfrak{q}_{1}\mathfrak{e}\) und \(\mathfrak{rk}.\mathfrak{q}_{1}\mathfrak{k}\) den genannten constanten Inhalt haben, welches allemal, aber nur auf eine Art, möglich ist, so sind nothwendiger Weise \(\mathfrak{e}\) und \(\mathfrak{k}\) diejenigen beiden Puncte, welche allein sich mit ihren entsprechenden \(\mathfrak{e}_{1}\) und \(\mathfrak{k}_{1}\) vereinigen.

Im anderen Falle (a) sieht man, dass weder in dem Theile \(\mathfrak{rhk}\ldots\mathfrak{q}\) noch in dem Theile \(\mathfrak{q}_{1}\mathfrak{k}_{1}\mathfrak{h}_{1}\ldots\mathfrak{r}_{1}\) entsprechende Puncte sich vereinigen können, weil eben diese zwei Theile entsprechend sind und entsprechende Puncte enthalten. Dagegen sind \(\mathfrak{rm}\) und \(\mathfrak{q}_{1}\mathfrak{n}_{1}\) Abschnitte entsprechender Theile, so dass also von \(\mathfrak{r}\) bis \(\mathfrak{q}_{1}\) möglicher Weise entsprechende Puncte sich treffen können. Diese Möglichkeit hängt davon ab, ob die Strecke \(\mathfrak{rq}_{1}\) so getheilt werden kann, dass das Rechteck unter den Abschnitten einen bestimmten gegebenen Inhalt habe, nämlich wenn \(\mathfrak{g}\) und \(\mathfrak{g}_{1}\), \(\mathfrak{h}\) und \(\mathfrak{h}_{1}\) die ihnen oben (\Go{or-I19-s15}{§ 15}, I) beigelegte Eigenschaft haben, wonach \(\mathfrak{rg} = \mathfrak{q}_{1}\mathfrak{g}_{1} = \mathfrak{rh} = \mathfrak{q}_{1}\mathfrak{h}_{1}\), so ist der genannte Inhalt \(= \mathfrak{rg}^{2} = \mathfrak{q}_{1}\mathfrak{g}_{1}^{2}\) u. s. w. Wenn demnach die Strecke \(\mathfrak{rq}_{1}\) grösser ist als \(\mathfrak{rg}+\mathfrak{q}_{1}\mathfrak{g}_{1}\), oder \(\mathfrak{rh}+\mathfrak{q}_{1}\mathfrak{h}_{1}\), so treffen \Sp{allemal zwei} Paar entsprechender Puncte zusammen, wie vorhin; ist die Strecke \(\mathfrak{rq}_{1}\) gerade gleich \(\mathfrak{rg}+\mathfrak{q}_{1}\mathfrak{g}_{1}\), oder gleich \(\mathfrak{rh}+\mathfrak{q}_{1}\mathfrak{h}_{1}\), so trifft \Sp{nur ein} Paar entsprechender Puncte zusammen, und zwar entweder die entsprechenden Puncte \(\mathfrak{g}\) und \(\mathfrak{g}_{1}\), oder \(\mathfrak{h}\) und \(\mathfrak{h}_{1}\); und wenn endlich die Strecke \(\mathfrak{rq}_{1}\) kleiner ist als \(\mathfrak{rg}+\mathfrak{q}_{1}\mathfrak{g}_{1}\), oder \(2\mathfrak{rg}\), welches z. B. in \Go{or-fig-I19.18}{Fig. 18}\Sic{54} der Fall ist, so ist gar kein Zusammentreffen von entsprechenden Puncten möglich. Also kann, wenn die Gerade \(\mathrm{A}\) fest bleibt, die Gerade \(\mathrm{A}_{1}\) um eine Strecke \(= 4\mathfrak{rg}\) hin und her bewegt werden, ohne dass entsprechende Puncte zusammentreffen, nämlich die Grenzen dieses Spielraums gestatten, dass sie \NFolio{S1}{282}sich nach links bewegen darf, bis \(\mathfrak{g}\) und \(\mathfrak{g}_{1}\), und nach rechts, bis \(\mathfrak{h}\) und \(\mathfrak{h}_{1}\) zusammentreffen; in jeder dieser Grenzen trifft ein einziges Paar entsprechender Puncte zusammen, nämlich die eben genannten; werden aber diese Grenzen überschritten, so treffen immer zwei Paare zusammen.

Andererseits findet man bei zwei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) durch eine ähnliche Betrachtung ganz entsprechende Resultate. Werden die Strahlbüschel concentrisch gelegt, so können in Hinsicht der Aufeinanderfolge der entsprechenden Strahlen folgende zwei wesentlich verschiedene Fälle stattfinden, nämlich die Strahlbüschel sind entweder:

\(\alpha\)) \Sp{gleichliegend}, d. h., ihre entsprechenden Strahlen folgen einander nach \Sp{einerlei Ordnung}, so dass, wenn man einen Strahl \(\mathrm{h}\) des Strahlbüschels \(\mathfrak{B}\) sich \Sp{rechtsherum} bewegen lässt (vom Mittelpunct \(\mathfrak{B}\) aus betrachtet), dann sein entsprechender \(\mathrm{h}_{1}\) im Strahlbüschel \(\mathfrak{B}_{1}\) sich ebenfalls \Sp{rechtsherum} bewegt (\Go{or-I19-s13}{§ 13}, II), (wie z. B. in \Go{or-fig-I19.20}{Fig. 20}); oder:

\Figs{\OneFig{I19.20}{20}}
\(\beta\)) \Sp{ungleichliegend}, d. h., ihre entsprechenden Strahlen folgen in ungleicher oder \Sp{verkehrter Ordnung} auf einander, so dass, wenn Strahlen in dem einen Strahlbüschel \Sp{rechtsherum} sich folgen, dann ihre entsprechenden im anderen Strahlbüschel \Sp{linksherum} nach einander folgen, (wie z. B. in \Go{or-fig-I19.21}{Fig. 21})\Fn{Befinden sich die Strahlbüschel in perspectivischer Lage, so sind sie \Sp{gleichliegend} oder \Sp{ungleichliegend}, je nachdem ihre Mittelpuncte auf \Sp{einerlei} (\Go{or-fig-I19.17}{Fig. 17}) oder auf \Sp{entgegengesetzten} (\Go{or-fig-I19.5}{Fig. 5}) Seiten des perspectivischen Durchschnittes \(\mathrm{A}\) liegen; und auch umgekehrt.}.

\Figs{\OneFig{I19.21}{21}}
Vermöge der entsprechenden rechten Winkel (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)) (\Go{or-I19-s9}{§ 9}, II), und durch Hülfe der obigen Ausdrücke (\Go{or-I19-s12}{§ 12}, \(\gamma\), \(\delta\)) und mit Rücksicht auf die besondere Eigenschaft der Strahlen \(\mathrm{g}\), \(\mathrm{g}_{1}\), \(\mathrm{h}\), \(\mathrm{h}_{1}\) (\Go{or-I19-s15}{§ 15}, II) kann man auf ähnliche Art, wie vorhin bei den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), auch für die gegenwärtigen Fälle finden, dass im Falle (\(\alpha\)) entweder 1) \Sp{zwei}, oder 2) \Sp{ein}, oder 3) \Sp{gar kein} Paar entsprechender Strahlen auf einander fallen, und dass dagegen im Falle (\(\beta\)) allemal \Sp{zwei} Paar entsprechender Strahlen auf einander fallen. Oder diese Resultate können auch aus den vorigen, wie folgt, hergeleitet werden. Schneidet man die concentrischen Strahlbüschel (\Go{or-fig-I19.20}{Fig. 20} oder \Go{or-fig-I19.21}{Fig. 21}) mit irgend einer Geraden, so kann man diese als zwei vereinigte Gerade (\(\mathrm{AA}_{1}\)) ansehen, wovon jede einen der beiden Strahlbüschel schneidet, und die also in Ansehung der Punctepaare, in welchen sie von entsprechenden Strahlen geschnitten werden, zufolge des Satzes (\Go{or-I19-s11}{§ 11}, III) projectivisch sind, und zwar ist die Lage der Geraden und der Strahlbüschel allemal \Sp{übereinstimmend}, d. h., die Geraden (\(\mathrm{AA}_{1}\)) sind bei \Go{or-fig-I19.20}{Fig. 20} \Sp{gleichliegend} und bei \Go{or-fig-I19.21}{Fig. 21} \Sp{ungleichliegend}, und da nun, wenn in den Geraden entsprechende Puncte zusammentreffen, nothwendiger Weise auch die zugehörigen Strahlen der \NFolio{S1}{283}Strahlbüschel auf einander fallen, und auch umgekehrt, so folgen also daraus, wie gesagt, die genannten Resultate.

Also folgen aus dieser Betrachtung zusammengenommen nachstehende Sätze:

\begin{Facing}
„\Sp{Werden zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) beliebig auf einander gelegt, so vereinigen sich im Allgemeinen zwei Paar entsprechender Puncte, nämlich: a) Wenn die Geraden gleichliegend sind, so giebt es einen bestimmten Spielraum, innerhalb dessen keine entsprechenden Puncte sich treffen, an beiden Grenzen dieses Raumes vereinigt sich nur ein Paar (\(\mathfrak{g}\) und \(\mathfrak{g}_{1}\) oder \(\mathfrak{h}\) und \(\mathfrak{h}_{1}\)), und über diese Grenzen hinaus vereinigen sich allemal zwei Paar entsprechender Puncte; und b) wenn die Geraden ungleichliegend sind, so treffen allemal zwei Paar entsprechender Puncte zusammen.}“

\Across
„\Sp{Wenn zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) beliebig concentrisch gelegt werden, so fallen im Allgemeinen zwei Paar entsprechender Strahlen auf einander, nämlich: a) Wenn die Strahlbüschel gleichliegend sind, so giebt es einen bestimmten Spielraum, innerhalb dessen keine entsprechenden Strahlen sich treffen, an beiden Grenzen dieses Raumes vereinigt sich nur ein Paar (\(\mathrm{g}\) und \(\mathrm{g}_{1}\), oder \(\mathrm{h}\) und \(\mathrm{h}_{1}\)), und über diese Grenzen hinaus vereinigen sich allemal zwei Paar entsprechender Strahlen; und b) wenn die Strahlbüschel ungleichliegend sind, so fallen allemal zwei Paar entsprechender Strahlen auf einander.}“

\end{Facing}

III. Für ähnliche oder gleiche projectivische Gerade, und für gleiche projectivische Strahlbüschel werden die vorstehenden Sätze (II) insbesondere wie folgt beschränkt:

„\Sp{Werden zwei projectivisch ähnliche Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) beliebig auf einander gelegt, gleichliegend oder ungleichliegend, so vereinigen sich allemal zwei Paar entsprechender Puncte, wovon das eine Paar natürlich die unendlich entfernten Puncte sind} (\Go{or-I19-s13}{§ 13}, I, a).“

\begin{Facing}
„\Sp{Werden zwei projectivisch gleiche Gerade gleichliegend auf einander gelegt, so trifft sich entweder nur ein Paar entsprechende Puncte, nämlich die unendlich entfernten, oder es treffen sich je zwei entsprechende Puncte.}“

\Across
„\Sp{Werden zwei projectivisch gleiche Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gleichliegend concentrisch gelegt, so fallen entweder gar keine entsprechenden Strahlen auf einander, oder es fallen je zwei entsprechende Strahlen auf einander.}“

\end{Facing}

\begin{Facing}
\NFolio{S1}{284}„\Sp{Werden zwei projectivisch gleiche Gerade ungleichliegend auf einander gelegt, so treffen sich allemal zwei Paar entsprechender Puncte, wovon das eine Paar natürlich die unendlich entfernten Puncte sind} (\Go{or-I19-s13}{§ 13}, I, b).“

\Across
\NFolioR{S1}{284}„\Sp{Werden zwei projectivisch gleiche Strahlbüschel ungleichliegend auf einander gelegt, so fallen allemal zwei Paar entsprechender Strahlen auf einander, nämlich die Schenkel zweier entsprechenden rechten Winkel} (\Go{or-I19-s13}{§ 13}, II).“

\end{Facing}

IV. Aus den obigen Sätzen (II) folgert man leicht den nachstehenden Satz:

„\Sp{Wenn zwei projectivische Gebilde \(\mathrm{A}\), \(\mathfrak{B}\), d. h. eine Gerade und ein ebener Strahlbüschel, sich in schiefer Lage befinden} (\Go{or-fig-I19.2}{Fig. 2}), \Sp{so treffen im Allgemeinen zwei Paar entsprechender Elemente zusammen, d. h. es gehen zwei Strahlen des Strahlbüschels durch die ihnen entsprechenden Puncte der Geraden; nämlich wenn die Gebilde ungleichliegend sind, so findet dieses allemal statt; wenn sie dagegen gleichliegend sind, so treffen entweder 1) zwei, oder 2) nur ein, oder 3) gar kein Paar entsprechender Elemente zusammen.}“

\SecKey{I19-s17}17. An die vorhin gefundenen Resultate (\Go{or-I19-s16}{§ 16}) schliessen sich nachstehende Aufgaben an, für welche eine zweckmässige Lösung um so wünschenswerther ist, da in der Folge verschiedene andere Aufgaben sich auf dieselben zurückbringen lassen.

\begin{Facing}
„\Sp{Bei zwei auf einander liegenden projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) die vereinigten entsprechenden Puncte zu finden.}“

\Across
„\Sp{Bei zwei concentrischen projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) die vereinigten entsprechenden Strahlen zu finden.}“

\end{Facing}

\Sp{Auflösung.} I. Die bisher entwickelten Eigenschaften geben zur Lösung der Aufgaben folgende Mittel an die Hand:

a) Damit die projectivische Beziehung der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) bestimmt sei, müssen wenigstens drei entsprechende Punctepaare gegeben sein (\Go{or-I19-s10}{§ 10}, \(\beta\)). Es seien etwa \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) (\Go{or-fig-I19.22}{Fig. 22}) gegeben. Man suche zuvörderst die Durchschnitte \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) der Parallelstrahlen, und zwar dadurch, dass man die Geraden perspectivisch legt, nämlich sie so legt, dass sie einander schneiden, und dass eins der drei entsprechenden Punctepaare, etwa \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\), in ihrem Durchschnitte vereinigt sind; d. h., man zieht durch \(\mathfrak{c}\) eine beliebige dritte Gerade \(\mathrm{A}^{1}\), nimmt darin, ausser dem mit \(\mathfrak{c}\) vereinigten Puncte \(\mathfrak{c}^{1}\), die Puncte \(\mathfrak{a}^{1}\), \(\mathfrak{b}^{1}\) so, dass \(\mathfrak{a}^{1}\mathfrak{c}^{1} = \mathfrak{a}_{1}\mathfrak{c}_{1}\), \(\mathfrak{b}^{1}\mathfrak{c}^{1} = \mathfrak{b}_{1}\mathfrak{c}_{1}\), \(\mathfrak{a}^{1}\mathfrak{b}^{1} = \mathfrak{a}_{1}\mathfrak{b}_{1}\), und zieht ferner die Strahlen \(\mathfrak{aa}^{1}\), \(\mathfrak{bb}^{1}\), die sich in \(\mathfrak{B}\) begegnen, und durch diesen Punct \(\mathfrak{B}\) zieht man endlich die Parallelstrahlen \NFolio{S1}{285}\(\mathrm{r}\), \(\mathrm{q}\), so ist \(\mathfrak{r}\) der eine, und wenn \(\mathfrak{q}_{1}\mathfrak{a}_{1} = \mathfrak{q}^{1}\mathfrak{a}^{1}\), und zwar gleichliegend, genommen wird, so ist \(\mathfrak{q}_{1}\) der andere gesuchte Punct. Sind die Puncte \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) gefunden, so ist zur Lösung der Aufgabe nur noch nöthig, in den vereinigten Geraden (\(\mathrm{AA}_{1}\)) zwei Puncte \(\mathfrak{e}\), \(\mathfrak{k}\) zu finden, für welche die Rechtecke \(\mathfrak{er}.\mathfrak{eq}_{1}\) und \(\mathfrak{kr}.\mathfrak{kq}_{1}\) gegebenen Inhalt, nämlich mit dem gegebenen Rechteck \(\mathfrak{ar}.\mathfrak{a}_{1}\mathfrak{q}_{1}\) gleichen Inhalt haben, welches eine bekannte elementare Aufgabe ist; denn alsdann sind \(\mathfrak{e}\), \(\mathfrak{k}\) diejenigen Puncte, die sich mit ihren entsprechenden \(\mathfrak{e}_{1}\), \(\mathfrak{k}_{1}\) vereinigen. Nur hat man in Hinsicht der Lage der Puncte \(\mathfrak{e}\), \(\mathfrak{k}\) ausserdem die oben (\Go{or-I19-s16}{§ 16}, II) auseinandergesetzten Umstände genau zu berücksichtigen.

\Figs{\OneFig{I19.22}{22}}
b) Auf ganz ähnliche Weise kann man bei den Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) verfahren. Nämlich durch Hülfe eines Strahlbüschels \(\mathfrak{B}^{1}\), welches \(\mathfrak{B}_{1}\) gleich ist und mit \(\mathfrak{B}\) perspectivisch liegt, sucht man zuerst die entsprechenden rechten Winkel (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)), u. s. w. Oder man kann diese Aufgabe auf die erste (a) bringen, und zwar dadurch, dass man die vereinigten Strahlbüschel (\(\mathfrak{BB}_{1}\)) durch irgend eine Gerade schneidet, und diese als zwei vereinigte Gerade (\(\mathrm{AA}_{1}\)) betrachtet, eben so, wie schon vorhin (\Go{or-I19-s16}{§ 16}, II) geschehen ist.

II. Eine andere, viel einfachere Auflösung, deren Richtigkeit jedoch erst später (\Go{or-I19-s46}{§ 46}, III) bewiesen wird, ist folgende:

a) Man ziehe irgend eine Kreislinie \(\alpha\varkappa\mathfrak{B}\) (\Go{or-fig-I19.23}{Fig. 23}) und ziehe aus einem beliebigen Puncte \(\mathfrak{B}\) derselben durch die drei in den vereinigten Geraden (\(\mathrm{AA}_{1}\)) gegebenen Punctepaare \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) die Geraden \(\mathfrak{Ba}\), \(\mathfrak{Bb}\), \(\ldots\), welche die Kreislinie zum zweiten Male in den Puncten \(\alpha\), \(\beta\), \(\gamma\) und \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\) schneiden, verbinde von diesen Puncten das eine Paar gleichnamige, etwa \(\alpha\), \(\alpha_{1}\), wechselseitig mit den beiden anderen Paaren, nämlich so: man ziehe die Geraden \(\alpha\beta_{1}\), \(\alpha_{1}\beta\), die sich in \(\beta_{2}\), und die Geraden \(\alpha\gamma_{1}\), \(\alpha_{1}\gamma\), die sich in \(\gamma_{2}\) schneiden; ziehe sofort die Gerade \(\beta_{2}\gamma_{2}\), welche die Kreislinie in den Puncten \(\varepsilon\), \(\varkappa\) schneidet, und durch diese Puncte ziehe man endlich aus \(\mathfrak{B}\) die Geraden \(\mathfrak{B}\varepsilon\), \(\mathfrak{B}\varkappa\), so werden diese der Geraden (\(\mathrm{AA}_{1}\)) in den gesuchten vereinigten entsprechenden Punctepaaren \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), \(\mathfrak{k}\) und \(\mathfrak{k}_{1}\) begegnen. Sind die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) gleichliegend, so wird die Gerade \(\beta_{2}\gamma_{2}\) den Kreis entweder 1) \Sp{schneiden}, oder 2) \Sp{berühren}, oder 3) \Sp{gar nicht treffen}, je nachdem 1) \Sp{zwei}, oder 2) \Sp{ein}, oder 3) \Sp{gar kein} Paar entsprechender Puncte zusammentreffen (\Go{or-I19-s16}{§ 16}).

\Figs{\OneFig{I19.23}{23}}
Sobald also irgend ein Kreis (oder überhaupt ein Kegelschnitt), der mit den auf einander gelegten Geraden (\(\mathrm{AA}_{1}\)) in einer Ebene liegt, gegeben ist, so kann die Aufgabe mittelst des \Sp{Lineals allein} gelöst werden. Diese Auflösung wurde hier nicht nur deshalb mitgetheilt, weil sie an und für sich sehr bemerkenswerth ist, sondern weil sie in der Folge noch bei vielen anderen Aufgaben Anwendung findet, und zwar so, dass man dadurch \NFolio{S1}{286}zu Auflösungen gelangt, die vor den bisher bekannten grossen Vorzug verdienen.

b) Auch die andere Aufgabe kann auf ganz entsprechende Weise gelöst werden, d. h., statt eines Punctes \(\mathfrak{B}\) in der Kreislinie wird irgend eine Tangente an derselben angenommen u. s. w. Das Ausführlichere dieser Auflösung wird hier übergangen. Uebrigens ist es einfacher, die Aufgabe eben so, wie vorhin (I), auf die erste zu bringen und nach vorstehender Vorschrift (a) zu lösen. Oder wenn der Hülfskreis nicht in bestimmter Lage gegeben ist, sondern wenn es gestattet ist, ihn beliebig zu ziehen, so kann man ihn so ziehen, dass er durch den gemeinschaftlichen Mittelpunct der Strahlbüschel geht, wie etwa, wenn in dem vorerwähnten Puncte \(\mathfrak{B}\) beide Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) vereinigt wären, so würde man alsdann mittelst der entsprechenden Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) die vereinigten entsprechenden Strahlen \(\mathrm{e}\) und \(\mathrm{e}_{1}\), \(\mathrm{k}\) und \(\mathrm{k}_{1}\) durch das vorige Verfahren (a) finden können, wie leicht zu sehen.

\SecKey{I19-s18}18. Die wichtigsten Eigenschaften, welche bei der schiefen Lage zweier projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und zweier projectivischen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) statthaben, nämlich das Gesetz, welchem bei den Geraden die Projectionsstrahlen und bei den Strahlbüscheln die Durchschnitte der entsprechenden Strahlen unterworfen sind, können hier noch nicht in ihrem ganzen Umfange erforscht werden; sie sind daher zum Theil dem dritten Kapitel vorbehalten.

Vorläufig sollen nur folgende Sätze und Aufgaben, die sich leicht auf vorangegangene Sätze und Aufgaben bringen lassen, aufgestellt werden:

\begin{Facing}
„\Sp{Wenn zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) sich in schiefer Lage befinden, so gehen durch irgend einen Punct \(\mathfrak{B}\) im Allgemeinen und höchstens nur zwei Projectionsstrahlen; also können auch nur höchstens zwei und zwei Projectionsstrahlen parallel sein.}“

\Across
„\Sp{Wenn zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) sich in schiefer Lage befinden, so liegen auf irgend einer Geraden \(\mathrm{A}\) im Allgemeinen und höchstens nur zwei Durchschnitte entsprechender Strahlen; also können auch nur höchstens zwei Paar entsprechender Strahlen parallel sein.}“

\end{Facing}

\begin{Facing}
Denn denkt man sich um den genannten Punct \(\mathfrak{B}\) zwei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die mit den gegebenen Geraden perspectivisch sind, so müssen dieselben unter sich projectivisch sein (\Go{or-I19-s11}{§ 11}), und ihre zwei Paar vereinigte entsprechende Strahlen (\Go{or-I19-s16}{§ 16}, II) müssen offenbar die \NFolio{S1}{287}zwei genannten Projectionsstrahlen der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) sein.

\Across
Denn denkt man sich zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die in der genannten Geraden \(\mathrm{A}\) auf einander liegen, und die mit den gegebenen Strahlbüscheln perspectivisch sind, so müssen dieselben unter sich projectivisch sein (\Go{or-I19-s11}{§ 11}), und ihre zwei Paar vereinigte entsprechende Puncte \NFolioR{S1}{287}(\Go{or-I19-s16}{§ 16}, II), müssen offenbar Durchschnitte entsprechender Strahlen der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) sein.

\end{Facing}

Werden nun die Aufgaben gestellt:

\begin{Facing}
„\Sp{Bei zwei schiefliegenden projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) die (zwei) Projectionsstrahlen zu finden, die durch irgend einen gegebenen Punct \(\mathfrak{B}\) gehen;}“

\Across
„\Sp{Bei zwei schiefliegenden projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) diejenigen Durchschnitte entsprechender Strahlen zu finden, die in einer gegebenen Geraden \(\mathrm{A}\) liegen;}“

\end{Facing}

\noindent so ist zufolge des vorstehenden Satzes klar, wie sie nach (\Go{or-I19-s17}{§ 17}) leicht zu lösen sind.

Welchen Spielraum der Punct \(\mathfrak{B}\) hat, wenn die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) gegeben sind, damit entweder \Sp{zwei}, oder \Sp{ein}, oder \Sp{gar kein} Projectionsstrahl durch denselben geht, und welchen Spielraum die Gerade \(\mathrm{A}\) hat, wenn die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gegeben sind, damit entweder \Sp{zwei}, oder \Sp{ein}, oder \Sp{gar kein} Durchschnitt von entsprechenden Strahlen in ihr liegt, wird, wie schon erwähnt, durch weitere Entwickelungen im dritten Kapitel klar hervortreten.

Durch eine bald folgende Betrachtung wird gezeigt werden, wie bei der schiefen Lage der beiden Paar Gebilde \(\mathrm{A}\) und \(\mathrm{A}_{1}\), \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\), durch ein sehr einfaches Verfahren, nämlich mittelst des Lineals allein, \Sp{schief projicirt} werden kann, d. h., wie beliebige entsprechende Elemente gefunden werden können.

\Head{\HeadMark{I19-h1497}{Sätze und Porismen, die aus Zusammenstellung der Gebilde entspringen}Sätze und Porismen, die aus Zusammenstellung der Gebilde entspringen.}
\SecKey{I19-s19}19. Nachdem die Eigenschaften und die Fundamentalsätze über projectivische Gerade und Strahlbüschel aufgefunden sind, dürfte es wohl für Viele wünschenswerth sein, an einigen Beispielen zu sehen, wie sehr umfassend diese Sätze sind, d. h., wie sie die eigentliche Grundlage vieler anderen Sätze sind, die unmittelbar aus ihnen hervorgehen, wie durch sie manche anscheinend schwere Aufgaben leicht zu lösen sind, und wie endlich durch sie besonders die eigentliche Bedeutung verschiedener Porismen verständlich hervortritt.

Zu diesem Endzweck sollen zur Erleichterung folgende Erklärungen festgestellt werden:

Seit \Name{Carnot} zuerst auf die Vollständigkeit oder auf das Umfassende der Figuren aufmerksam gemacht, braucht man häufig den Ausdruck „\Sp{vollständiges Viereck}“ (\emph{quadrilatère complet}). Man hat aber dabei zwei wesentlich verschiedene Figuren gar nicht von einander unterschieden, was doch bei \NFolio{S1}{288}genauer und vollständiger Betrachtung durchaus nicht ausser Acht gelassen werden darf und kann. Nämlich man hat genau zu unterscheiden a) „\Sp{vollständiges Vierseit}“ und b) „\Sp{vollständiges Viereck}“, und zwar unterscheiden sie sich wie folgt:

\begin{Facing}
„\Sp{Vollständiges Vierseit}“ heissen jede vier Gerade \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\) (\Go{or-fig-I19.24}{Fig. 24}) zusammengefasst; die sechs Durchschnitte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{f}\) der Seiten heissen \Sp{Ecken} desselben; es hat also drei Paar einander gegenüberliegender Ecken, nämlich \(\mathfrak{a}\) und \(\mathfrak{f}\), \(\mathfrak{b}\) und \(\mathfrak{e}\), \(\mathfrak{c}\) und \(\mathfrak{d}\), und somit hat es drei Diagonalen \(\mathfrak{af}\), \(\mathfrak{be}\), \(\mathfrak{cd}\); und endlich umfasst es drei \Sp{einfache Vierseite} nämlich \(\mathfrak{abfea}\), \(\mathfrak{acfda}\), \(\mathfrak{bcedb}\).

\Across
„\Sp{Vollständiges Viereck}“ heissen jede vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) (\Go{or-fig-I19.25}{Fig. 25}) zusammengefasst; die sechs Geraden, welche durch die Puncte bestimmt werden, heissen Seiten desselben; es hat also drei Paar einander gegenüberliegende Seiten, nämlich \(\mathfrak{ab}\) und \(\mathfrak{cd}\), \(\mathfrak{ac}\) und \(\mathfrak{bd}\), \(\mathfrak{ad}\) und \(\mathfrak{bc}\), und somit drei Durchschnitte \(\mathfrak{e}\), \(\mathfrak{f}\), \(\mathfrak{g}\) gegenüberliegender Seiten; und endlich umfasst es drei \Sp{einfache Vierecke}, nämlich \(\mathfrak{abcda}\), \(\mathfrak{acdba}\), \(\mathfrak{acdba}\Sic{55}\).

\end{Facing}

\Figs{\OneFig{I19.24}{24}\FigGap \OneFig{I19.25}{25}}
Ein \Sp{einfaches Viereck} ist auch zugleich ein \Sp{einfaches Vierseit}, so dass also derselben Figur der eine oder der andere von diesen zwei Namen beigelegt werden kann. Dasselbe gilt vom einfachen Fünfeck und Fünfseit, u. s. w. Ein \Sp{vollständiges Fünfeck} aber, so wie ein \Sp{vollständiges Fünfseit} besteht aus 12 einfachen \Sp{Fünfecken} oder \Sp{Fünfseiten}; und sowohl das vollständige \Sp{Sechseck}, als \Sp{Sechsseit} besteht, wie ich schon bei einer anderen Gelegenheit (\emph{Annales de mathem.} p. M. \Name{J. D. Gergonne} Tom. XVIII)\Fn{\Go{or-f-S1-224}{Seite 224} dieser Ausgabe.} angegeben habe, aus 60 einfachen \Sp{Sechsecken} oder \Sp{Sechsseiten}. Nämlich, wenn man die obigen Erklärungen weiter ausdehnt, so lauten sie im Allgemeinen, und wie \Name{Carnot} zum Theil schon angegeben hat, wie folgt:

\begin{Facing}
„\Sp{Vollständiges \(\mathrm{n}\)-Seit} heissen jede \(\mathrm{n}\) Gerade in einer Ebene zusammengefasst; die \(\frac{\mathrm{n}(\mathrm{n}-1)}{2}\) Durchschnitte der Seiten (Geraden) heissen \Sp{Ecken} desselben; es besteht aus
\ColDisp{\frac{1.2.3.4\ldots(\mathrm{n}-1)}{2}}{}
einfachen \(\mathrm{n}\)-\Sp{Seiten} oder \(\mathrm{n}\)-\Sp{Ecken}.“

\Across
„\Sp{Vollständiges \(\mathrm{n}\)-Eck} heissen jede \(\mathrm{n}\) Puncte in einer Ebene zusammengefasst; die \(\frac{\mathrm{n}(\mathrm{n}-1)}{2}\) Geraden, die durch die Ecken (Puncte) bestimmt werden, heissen \Sp{Seiten} desselben; es besteht aus
\ColDisp{\frac{1.2.3.4\ldots(\mathrm{n}-1)}{2}}{}
einfachen \(\mathrm{n}\)-\Sp{Ecken} oder \(\mathrm{n}\)-\Sp{Seiten}.“

\end{Facing}

Ein einfaches \(\mathrm{n}\)-Eck entsteht nämlich, wenn man \(\mathrm{n}\) Puncte, nach irgend einer Ordnung genommen, in einem Zuge durch \(\mathrm{n}\)-maliges Absetzen verbindet, \NFolio{S1}{289}so jedoch, dass man bei jedem Puncte einmal anhält und zuletzt wieder in den Anfangspunct zurückkehrt. Danach wird man sich leicht von der Richtigkeit der in den vorstehenden Erklärungen angegebenen Zahlen überzeugen können (s. \Go{or-I19-s25}{§ 25}, Note).

\SecKey{I19-s20}20. Es sei \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) (\Go{or-fig-I19.26}{Fig. 26}) ein beliebiges vollständiges Vierseit, dessen drei Diagonalen \(\mathfrak{AB}\), \(\mathfrak{ab}_{1}\), \(\mathfrak{a}_{1}\mathfrak{b}\) (\Go{or-I19-s19}{§ 19}) sich in \(\mathfrak{C}\), \(\mathfrak{D}\), \(\mathfrak{E}\) schneiden. Man denke sich zu den drei Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) den vierten, dem \(\mathrm{c}\) zugeordneten, harmonischen Strahl \(\mathrm{d}\) und eben so zu den drei Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) den dem \(\mathrm{c}_{1}\) zugeordneten, vierten harmonischen Strahl \(\mathrm{d}_{1}\), so müssen, zufolge früherer Sätze, beide Strahlen \(\mathrm{d}\) und \(\mathrm{d}_{1}\) die Gerade \(\mathfrak{ab}_{1}\mathfrak{C}\) in demjenigen Puncte \(\mathfrak{D}\) schneiden, der zu den drei Durchschnitten \(\mathfrak{a}\), \(\mathfrak{b}_{1}\), \(\mathfrak{C}\) der vierte, dem \(\mathfrak{C}\) zugeordnete harmonische Punct ist; und ebenso müssen beide Strahlen \(\mathrm{d}\), \(\mathrm{d}_{1}\) durch denjenigen Punct \(\mathfrak{D}\) der Geraden \(\mathfrak{a}_{1}\mathfrak{bE}\) gehen, der zu den drei Puncten \(\mathfrak{a}_{1}\), \(\mathfrak{b}\), \(\mathfrak{E}\) der vierte, und zwar dem \(\mathfrak{E}\) zugeordnete, harmonische Punct ist; da aber beide Strahlen \(\mathrm{d}\), \(\mathrm{d}_{1}\) nur einen einzigen Punct \(\mathfrak{D}\) gemein haben können, so muss dieser zugleich der Durchschnitt der beiden Geraden \(\mathfrak{ab}_{1}\mathfrak{C}\), \(\mathfrak{a}_{1}\mathfrak{bE}\) sein, und folglich schneiden die Diagonalen einander so, dass die zwei Durchschnitte \(\mathfrak{D}\), \(\mathfrak{C}\) und \(\mathfrak{D}\), \(\mathfrak{E}\) in den Diagonalen \(\mathfrak{ab}_{1}\) und \(\mathfrak{a}_{1}\mathfrak{b}\) zu den zugehörigen Ecken \(\mathfrak{a}\), \(\mathfrak{b}_{1}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) zugeordnete harmonische Puncte sind. Auf gleiche Weise folgt, dass auch \(\mathfrak{C}\), \(\mathfrak{E}\) zu den Ecken \(\mathfrak{A}\), \(\mathfrak{B}\) zugeordnete harmonische Puncte sind; oder dieses folgt auch daraus, dass vermöge der harmonischen Strahlen \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) die Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{B}\), und vermöge dieser die Strahlen \(\mathfrak{Da}_{1}\), \(\mathfrak{Dd}_{1}\), \(\mathfrak{Db}_{1}\), \(\mathfrak{DB}\), und vermöge dieser endlich die Puncte \(\mathfrak{E}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{A}\) harmonisch sind.

\Figs{\OneFig{I19.26}{26}}
Da die vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) ein beliebiges vollständiges Viereck darstellen, dessen gegenüberliegende Seitenpaare sich in \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{D}\) schneiden, und wo diese Durchschnitte durch die Strahlen \(\mathrm{c}\) (oder \(\mathrm{c}_{1}\)), \(\mathrm{d}\), \(\mathrm{d}_{1}\) verbunden sind, so ist durch die vorstehende Betrachtung auch zugleich dargethan, dass bei einem solchen Viereck die Strahlen, welche die Durchschnitte der gegenüberliegenden Seiten verbinden, zu den letzteren zugeordnete harmonische Strahlen sind, dass nämlich die Strahlen \(\mathrm{d}\), \(\mathrm{c}\) zu den Seiten \(\mathrm{a}\), \(\mathrm{b}\) (oder \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\)), die Strahlen \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\) zu den Seiten \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), und die Strahlen \(\mathrm{d}\), \(\mathrm{d}_{1}\) zu den Seiten \(\mathfrak{ab}_{1}\), \(\mathfrak{a}_{1}\mathfrak{b}\) zugeordnete harmonische Strahlen sind.

Aus dieser Betrachtung folgt nachstehende Reihe von Sätzen und Aufgaben:

\begin{Facing}
I. „\Sp{Im vollständigen Vierseit sind die Puncte, in welchen die drei Diagonalen einander schneiden, zu den zugehörigen Ecken zugeordnete harmonische Puncte.}“

\Across
I. „\Sp{Im vollständigen Viereck sind die Strahlen, welche die Durchschnitte der gegenüberliegenden Seitenpaare verbinden, zu den letzteren zugeordnete harmonische Strahlen.}“

\end{Facing}

\NFolio{S1}{290}Der Satz links wurde vornehmlich durch \Name{Carnot} allgemeiner bekannt, ungeachtet man denselben schon in \emph{Pappus Collect. Mathem. lib.} VII findet.

\begin{Facing}
II. „\Sp{Zu drei gegebenen Puncten den vierten harmonischen Punct zu finden, jedoch nur mittelst des Lineals allein.}“

Sind etwa \(\mathfrak{a}\), \(\mathfrak{b}_{1}\), \(\mathfrak{C}\) gegeben und man will den dem \(\mathfrak{C}\) zugeordneten, vierten harmonischen Punct \(\mathfrak{D}\) finden, so ziehe man durch \(\mathfrak{C}\) irgend eine Gerade \(\mathfrak{AB}\), nehme darin zwei willkürliche Puncte \(\mathfrak{A}\), \(\mathfrak{B}\), verbinde diese mit den zwei übrigen gegebenen Puncten durch Gerade \(\mathfrak{Aa}\), \(\mathfrak{Ab}_{1}\), \(\mathfrak{Ba}\), \(\mathfrak{Bb}_{1}\), die sich in \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) schneiden, so wird die Gerade \(\mathfrak{a}_{1}\mathfrak{b}\) durch den gesuchten Punct \(\mathfrak{D}\) gehen.

\Across
II. „\Sp{Zu drei gegebenen Strahlen den vierten harmonischen Strahl zu finden, jedoch nur mittelst des Lineals allein.}“

Sind etwa \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) gegeben und man will den dem \(\mathrm{c}\) zugeordneten, vierten harmonischen Strahl \(\mathrm{d}\) finden, so nehme man in \(\mathrm{c}\) irgend einen Punct \(\mathfrak{B}\), ziehe durch diesen willkürlich zwei Gerade \(\mathfrak{Ba}\), \(\mathfrak{Ba}_{1}\), die den Strahlen \(\mathrm{a}\), \(\mathrm{b}\) in den Puncten \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{b}\), \(\mathfrak{b}_{1}\) begegnen, verbinde diese durch die Geraden \(\mathfrak{ab}_{1}\), \(\mathfrak{ba}_{1}\), die sich in dem Puncte \(\mathfrak{D}\) schneiden, so wird die Gerade \(\mathfrak{AD}\) der verlangte Strahl sein.

\end{Facing}

Die Aufgabe links wurde zuerst von \Name{De Lahire} (\emph{Sectiones conicae} 1685) auf diese nämliche Art gelöst.

\begin{Facing}
III. „\Sp{Wenn drei Gerade und ein Punct gegeben sind, so soll, mittelst des Lineals allein, durch den Punct eine Gerade so gezogen werden, dass er und die drei Durchschnitte, welche sie mit den drei Geraden macht, vier harmonische Puncte sind.}“

Sind etwa \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{b}\) und \(\mathfrak{D}\) gegeben, so ziehe man z. B. die Gerade \(\mathfrak{DB}\) oder \(\mathrm{d}_{1}\), suche zu den drei Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{d}_{1}\) den vierten, dem \(\mathrm{d}_{1}\) zugeordneten, harmonischen Strahl \(\mathrm{c}_{1}\) (II), der der dritten Geraden \(\mathrm{b}\) in \(\mathfrak{A}\) begegnet, so wird die Gerade \(\mathfrak{AD}\) der Aufgabe genügen, d. h., die vier Puncte \(\mathfrak{d}\), \(\mathfrak{D}\), \(\mathfrak{d}_{1}\), \(\mathfrak{A}\) sind harmonisch. Zwei andere Gerade, welche ebenfalls der Aufgabe genügen, findet man auf ähnliche Weise.

\Across
III. „\Sp{Wenn drei Puncte und eine Gerade gegeben sind, so soll, mittelst des Lineals allein, in der Geraden ein Punct gefunden werden, dass sie und die drei Geraden, welche er mit den drei Puncten bestimmt, vier harmonische Strahlen sind.}“

Sind etwa \(\mathfrak{a}\), \(\mathfrak{D}\), \(\mathfrak{B}\) und \(\mathrm{b}\) gegeben, so ziehe man z. B. die Gerade \(\mathfrak{aB}\), suche zu den drei Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{B}\) den vierten, dem \(\mathfrak{B}\) zugeordneten, harmonischen Punct \(\mathfrak{d}\) (II), ziehe die Gerade \(\mathfrak{dD}\), so wird diese der gegebenen Geraden \(\mathrm{b}\) in einem Puncte \(\mathfrak{A}\) begegnen, welcher der Aufgabe genügt, so dass \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) harmonisch sind. Zwei andere Puncte, die auch der Aufgabe genügen, findet man auf ähnliche Weise.

\end{Facing}

\NFolio{S1}{291}Wird \(\mathfrak{A}\) als Projectionspunct der Geraden \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) angesehen, so dass \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) und \(\mathfrak{a}_{1}\), \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) entsprechende Puncte sind, und wird \(\mathfrak{CD}\) als perspectivischer Durchschnitt der Strahlbüschel \(\mathfrak{A}\), \(\mathfrak{B}\) angenommen, so dass \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) und \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) entsprechende Strahlen sind, so folgt ferner:

\begin{Facing}
IV. „\Sp{Wenn man bei zwei perspectivischen Geraden \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) je zwei entsprechende Punctepaare wechselseitig (\(\mathfrak{a}\), \(\mathfrak{a}_{1}\) mit \(\mathfrak{b}\), \(\mathfrak{b}_{1}\) oder mit \(\mathfrak{d}\), \(\mathfrak{d}_{1}\), u. s. w.) durch Gerade (\(\mathfrak{ab}_{1}\) und \(\mathfrak{ba}_{1}\), \(\mathfrak{ad}_{1}\) und \(\mathfrak{da}_{1}\), \(\ldots\)) verbindet, so liegen die Durchschnitte \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), \(\ldots\) aller dieser Paare von Geraden in einer bestimmten Geraden \(\mathrm{d}_{1}\), die nämlich zu den perspectivischen Geraden \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) und zu dem durch ihren Durchschnitt \(\mathfrak{B}\) gehenden Projectionsstrahle \(\mathrm{c}\) oder \(\mathrm{c}_{1}\) der vierte, dem \(\mathrm{c}_{1}\) zugeordnete, harmonische Strahl ist.}“

\Across
IV. „\Sp{Wenn man bei zwei perspectivischen Strahlbüscheln \(\mathfrak{A}\), \(\mathfrak{B}\) je zwei entsprechende Strahlenpaare sich wechselseitig schneiden lässt (\(\mathrm{a}\), \(\mathrm{a}_{1}\) mit \(\mathrm{b}\), \(\mathrm{b}_{1}\) oder mit \(\mathrm{d}\), \(\mathrm{d}_{1}\), u. s. w.), und die Durchschnitte (\(\mathfrak{a}_{1}\) und \(\mathfrak{b}\), \(\mathfrak{e}\) und \(\mathfrak{d}\), \(\ldots\)) durch Gerade (\(\mathfrak{a}_{1}\mathfrak{b}\), \(\mathfrak{ed}\), \(\ldots\)) verbindet, so gehen diese alle durch einen bestimmten Punct \(\mathfrak{E}\), der nämlich zu den Mittelpuncten \(\mathfrak{A}\), \(\mathfrak{B}\) der Strahlbüschel und zu demjenigen Puncte \(\mathfrak{C}\), in welchem ihr gemeinschaftlicher Strahl (\(\mathrm{cc}_{1}\)) vom perspectivischen Durchschnitte \(\mathfrak{DC}\) getroffen wird, der vierte, dem \(\mathfrak{C}\) zugeordnete, harmonische Punct ist.}“

\end{Facing}

Der Satz links ist (mit anderen Worten ausgesprochen) allgemein bekannt. Es ist leicht zu sehen, wie vermöge dieser Sätze die folgenden Aufgaben:

\begin{Facing}
V. „\Sp{Durch einen gegebenen Punct \(\mathfrak{D}\) eine Gerade \(\mathfrak{DD}_{1}\) zu ziehen, welche durch den Durchschnitt \(\mathfrak{B}\) zweier gegebenen Geraden \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) geht, im Falle dieser Durchschnitt unzugänglich ist.}“

\Across
V. „\Sp{In einer gegebenen Geraden \(\mathfrak{DE}\) denjenigen Punct \(\mathfrak{E}\) zu finden, welcher mit zwei gegebenen Puncten \(\mathfrak{A}\), \(\mathfrak{B}\) in einer Geraden liegt, im Falle diese Gerade nicht gezogen werden kann.}“

\end{Facing}

\noindent wovon die eine, links, ebenfalls allgemein bekannt ist, mittelst des Lineals allein zu lösen sind.

Weiter unten wird man finden, dass die Sätze (IV) nur besondere Fälle von allgemeineren Sätzen sind, die nämlich stattfinden, wenn die projectivischen Gebilde \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) und \(\mathfrak{A}\), \(\mathfrak{B}\) sich in schiefer Lage befinden.

\NFolio{S1}{292}Es liessen sich hier noch eine Menge Folgerungen ziehen, die namentlich das Dreieck, die Theorie der Transversalen, u. s. w. betreffen, bei denen ich mich aber nicht aufhalten kann.

\SecKey{I19-s21}21. Sind drei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) (\Go{or-fig-I19.27}{Fig. 27}) unter einander projectivisch, nämlich in Ansehung der Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\); \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\); \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\ldots\), und liegen sie so, dass sie einander in einem Puncte schneiden, und dass in demselben drei entsprechende Puncte \(\mathfrak{e}\), \(\mathfrak{e}_{1}\), \(\mathfrak{e}_{2}\) vereinigt sind, und dass mithin je zwei Gerade perspectivisch liegen, so müssen nothwendiger Weise die drei Projectionspuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) in einer Geraden liegen. Denn sind \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) die Projectionspuncte der Geraden \(\mathrm{A}\) und \(\mathrm{A}_{1}\), \(\mathrm{A}\) und \(\mathrm{A}_{2}\), so ist die Gerade \(\mathfrak{BB}_{1}\) ein Projectionsstrahl sowohl von \(\mathrm{A}\) und \(\mathrm{A}_{1}\), als von \(\mathrm{A}\) und \(\mathrm{A}_{2}\), so dass also der Punct \(\mathfrak{d}\), in welchem sie \(\mathrm{A}\) begegnet, den Puncten \(\mathfrak{d}_{1}\), \(\mathfrak{d}_{2}\), in welchen sie \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneidet, entspricht, und dass sie folglich auch ein Projectionsstrahl von \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\) ist und durch ihren Projectionspunct \(\mathfrak{B}_{2}\) geht.

\Figs{\OneFig{I19.27}{27}}
Wird umgekehrt angenommen, drei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) seien unter einander projectivisch und so gelegen, dass drei entsprechende Strahlen \(\mathrm{d}\), \(\mathrm{d}_{1}\), \(\mathrm{d}_{2}\) vereinigt sind, dass mithin je zwei Strahlbüschel perspectivisch liegen, so folgt auf ähnliche Weise, wie vorhin, dass die drei perspectivischen Durchschnitte \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) einander in einem Puncte (\(\mathfrak{ee}_{1}\mathfrak{e}_{2}\)) treffen. Also hat man folgende Sätze:

\begin{Facing}
I. „\Sp{Sind drei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) unter einander projectivisch und liegen sie so, dass sie sich in einem Puncte schneiden, und dass in demselben drei entsprechende Puncte vereinigt, und mithin je zwei Gerade perspectivisch sind, so liegen die drei Projectionspuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) in einer Geraden.}“

\Across
I. „\Sp{Sind drei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) unter einander projectivisch und liegen sie so, dass drei entsprechende Strahlen auf einander fallen, also ihre Mittelpuncte in einer Geraden liegen, und mithin je zwei Strahlbüschel perspectivisch sind, so treffen sich die drei perspectivischen Durchschnitte \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) in einem Punct.}“

\end{Facing}

Aus diesen Sätzen folgen unmittelbar nachstehende bekannte Sätze:

\begin{Facing}
II. „\Sp{Treffen die drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), welche die Ecken irgend zweier Dreiecke \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{bb}_{1}\mathfrak{b}_{2}\), in bestimmter Ordnung genommen, paarweise verbinden, in einem Puncte zusammen, so liegen die drei Puncte} \NFolio{S1}{293}\Sp{\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), in welchen die gegenüberliegenden Seiten, in gleicher Ordnung paarweise genommen, einander schneiden, in einer Geraden.}“ Denn man kann festsetzen, die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\) sollen in Ansehung der gleichnamigen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{e}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{e}_{1}\) und \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{e}_{2}\) projectivisch sein (\Go{or-I19-s10}{§ 10}, \(\gamma\)).

\Across
II. „\Sp{Liegen die drei Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), in welchen die Seiten irgend zweier Dreiecke \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{bb}_{1}\mathfrak{b}_{2}\), in bestimmter Ordnung paarweise genommen, sich schneiden, in einer Geraden, so treffen die drei Geraden \(\mathrm{A}\),} \NFolioR{S1}{293}\Sp{\(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), welche die gegenüberliegenden Ecken, in gleicher Ordnung paarweise genommen, verbinden, allemal in einem Puncte zusammen.}“ Denn man kann festsetzen, die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) und \(\mathfrak{B}_{2}\) sollen in Ansehung der gleichnamigen Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{d}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{d}_{1}\) und \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{d}_{2}\) projectivisch sein (\Go{or-I19-s10}{§ 10}, \(\gamma\)).

\end{Facing}

Es folgt ferner:

\begin{Facing}
III. „\Sp{Bewegen sich die Ecken eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) in drei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), die durch einen Punct \(\mathfrak{e}\) gehen, und drehen sich zwei Seiten desselben, etwa \(\mathfrak{aa}_{1}\), \(\mathfrak{aa}_{2}\), um feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), so geht auch die dritte Seite \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) beständig durch einen dritten festen Punct \(\mathfrak{B}_{2}\), der mit jenen beiden in einer Geraden liegt.}“

\Across
III. „\Sp{Drehen sich die Seiten eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) um drei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), die in einer Geraden \(\mathrm{d}\) liegen, und bewegen sich zwei Ecken desselben, etwa \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), in festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), so bewegt sich auch die dritte Ecke \(\mathfrak{a}_{2}\) in einer dritten festen Geraden \(\mathrm{A}_{2}\), die sich mit jenen beiden in einem Puncte schneidet.}“

\end{Facing}

Bei den obigen Sätzen (I) ist der besondere Fall möglich, dass einerseits (links) die drei Projectionspuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), und andererseits die drei perspectivischen Durchschnitte \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) zusammenfallen; dieses leitet daher auf nachstehende Aufgaben:

\begin{Facing}
IV. „\Sp{Drei gegebene Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), die unter einander projectivisch sind, so in perspectivische Lage zu bringen, dass sie sich in einem Puncte \(\mathfrak{e}\) schneiden und einen gemeinschaftlichen Projectionspunct \(\mathfrak{B}\) haben.}“

\Across
IV. „\Sp{Drei gegebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), die unter einander projectivisch sind, so in perspectivische Lage zu bringen, dass ihre Mittelpuncte in einer Geraden liegen, und dass sie einen gemeinschaftlichen perspectivischen Durchschnitt \(\mathrm{A}\) haben.}“

\end{Facing}

Die \Sp{Auflösungen} dieser Aufgaben sollen den Liebhabern vorläufig zur Uebung überlassen bleiben: sie lassen sich leicht auf frühere Sätze gründen (\Go{or-I19-s15}{§ 15}); später sollen sie mitgetheilt werden. Ich will hier nur angeben, dass die erste Aufgabe (links) im Allgemeinen unendlich viele Auflösungen zulässt, wobei sich verschiedene drei entsprechende Puncte der Geraden in deren gemeinschaftlichem Durchschnitte vereinigen lassen. \NFolio{S1}{294}Giebt es auch entsprechende Puncte, bei deren Vereinigung keine Auflösung stattfindet? und welchen Spielraum haben sie? --- Was findet insbesondere statt, wenn die Geraden ähnlich sind? --- Die andere Aufgabe dagegen lässt im Allgemeinen der Hauptsache nach nur zwei Auflösungen zu.

\SecKey{I19-s22}22. Durch Wiederholung oder Zusammensetzung eines obigen Satzes (\Go{or-I19-s21}{§ 21}) gelangt man unmittelbar zu einem berühmten Porisma, welches \Name{Pappus} in der Vorrede zum VII. Buch der \emph{Collectiones Mathematicae} mittheilt, und welches wegen seines Scheins von Allgemeinheit leicht für schwerer und umfassender gehalten wird, als es in der That ist, nämlich zu dem folgenden Porisma:

I. „\Sp{Wenn in einer Ebene \(\mathrm{n}\) beliebig gezogene gerade Linien einander irgendwie durchschneiden, und man hält die \(\mathrm{n}-1\) Durchschnittspuncte fest, die einer von ihnen, gleichviel welcher, angehören, während man alle übrigen beziehlich um diese Puncte bewegt, und während \(\mathrm{n}-2\) von ihren gegenseitigen Durchschnitten, wovon keine drei denselben drei Geraden, keine vier denselben vier Geraden, u. s. w. angehören, gezwungen sind, auf einer gleichen Anzahl gegebener Geraden, als Leitlinien genommen, zu bleiben, so werden alle übrigen Durchschnitte der bewegten Geraden, deren Anzahl eine Triangularzahl ist, einzeln andere Gerade beschreiben, die mit jenen Leitlinien zugleich der Lage nach gegeben sein werden.}“

In neuerer Zeit hat \Name{Robert Simson} zuerst diesen Satz bewiesen. Mittelst der oben festgesetzten Erklärungen (\Go{or-I19-s19}{§ 19}) kann der vorstehende Satz nebst seinem entsprechenden Satze, wie folgt, ausgesprochen werden:

\begin{Facing}
II. „\Sp{Bewegen sich die Ecken eines veränderlichen vollständigen \(\mathrm{n}\)-Ecks in \(\mathrm{n}\) festen Geraden, die durch einen Punct gehen, und drehen sich \(\mathrm{n}-1\) Seiten desselben, die irgend einem der einfachen \(\mathrm{n}\)-Ecke angehören, aus welchen das vollständige besteht, um ebenso viele feste Puncte, so drehen sich auch die übrigen Seiten, an Zahl}
\ColDisp{\frac{(\mathrm{n}-1)(\mathrm{n}-2)}{1.2},}{}
\Sp{um andere feste Puncte, die also mit jenen festen Puncten zugleich gegeben sind.}“

\Across
II. „\Sp{Drehen sich die Seiten eines vollständigen veränderlichen \(\mathrm{n}\)-Seits um \(\mathrm{n}\) feste Puncte, die in einer Geraden liegen, und bewegen sich \(\mathrm{n}-1\) Ecken desselben, die irgend einem der einfachen \(\mathrm{n}\)-Seite angehören, aus denen das vollständige besteht, in ebenso vielen festen Geraden, so bewegen sich auch die übrigen Ecken, an Zahl}
\ColDisp{\frac{(\mathrm{n}-1)(\mathrm{n}-2)}{1.2},}{}
\Sp{in anderen festen Geraden, die also mit jenen festen Geraden zugleich gegeben sind.}“

\end{Facing}

\NFolio{S1}{295}In der That sind diese zwei Sätze, wie schon erwähnt worden, nichts anderes als eine zusammenhängende Wiederholung der obigen einfachen Sätze (\Go{or-I19-s21}{§ 21}, I). Oder noch leichter können sie aus folgenden Sätzen, deren Richtigkeit von selbst erhellt, zusammengesetzt werden. Nämlich:

\begin{Facing}
III. „\Sp{Wenn bei drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), die einander in einem Puncte schneiden, zwei mit der dritten projectivisch sind und mit ihr perspectivisch liegen, so sind sie auch unter sich projectivisch und liegen perspectivisch.}“

\Across
III. „\Sp{Wenn von drei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), deren Mittelpuncte in einer Geraden liegen, zwei mit dem dritten projectivisch sind und mit ihm perspectivisch liegen, so sind sie auch unter sich projectivisch und liegen perspectivisch.}“

\end{Facing}

Daraus folgt durch Zusammensetzung unmittelbar:

\begin{Facing}
IV. „\Sp{Wenn von \(\mathrm{n}\) Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), die durch einen und denselben Punct gehen, der Reihe nach jede mit der darauf folgenden projectivisch ist und mit ihr perspectivisch liegt, dann sind alle unter einander projectivisch und liegen perspectivisch.}“

\Across
IV. „\Sp{Wenn von \(\mathrm{n}\) Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\), deren Mittelpuncte in einer Geraden liegen, der Reihe nach jeder mit dem darauf folgenden projectivisch ist und mit ihm perspectivisch liegt, dann sind alle unter einander projectivisch und liegen perspectivisch.}“

\end{Facing}

In diesen Sätzen sind die obigen (II) enthalten. Denn wenn z. B., nach dem Satze II links, die Ecken eines vollständigen Vierecks \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) (\Go{or-fig-I19.28}{Fig. 28}) sich in den festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) bewegen, während sich etwa die drei Seiten \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\) des einfachen Vierecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\mathfrak{a}\) um die drei festen Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) drehen, so sind offenbar \(\mathrm{A}\) und \(\mathrm{A}_{1}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\), \(\mathrm{A}_{2}\) und \(\mathrm{A}_{3}\), in Ansehung der Puncte \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{1}\) und \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\) und \(\mathfrak{a}_{3}\), projectivisch und liegen perspectivisch, nämlich \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) sind ihre Projectionspuncte; daher sind zufolge vorstehenden Satzes auch \(\mathrm{A}\) und \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{3}\), \(\mathrm{A}\) und \(\mathrm{A}_{3}\), in Ansehung der Puncte \(\mathfrak{a}\) und \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{1}\) und \(\mathfrak{a}_{3}\), \(\mathfrak{a}\) und \(\mathfrak{a}_{3}\), projectivisch und liegen perspectivisch, so dass folglich auch die drei übrigen Seiten \(\mathfrak{aa}_{2}\), \(\mathfrak{a}_{1}\mathfrak{a}_{3}\), \(\mathfrak{aa}_{3}\) des vollständigen Vierecks sich um feste Puncte \(\mathfrak{B}_{4}\), \(\mathfrak{B}_{5}\), \(\mathfrak{B}_{3}\) drehen, nämlich um die Projectionspuncte der letztgenannten Paare von Geraden. Ueberdies folgt auch noch (\Go{or-I19-s21}{§ 21}, I), dass von den sechs Puncten \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\), \(\mathfrak{B}_{4}\), \(\mathfrak{B}_{5}\) viermal drei in einer Geraden liegen, dass sie also die Ecken eines vollständigen Vierseits sind,

\Figs{\OneFig{I19.28}{28}}
\NFolio{S1}{296}Wenn andererseits z. B. die Seiten eines vollständigen Vierseits \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\mathrm{a}_{3}\) (\Go{or-fig-I19.29}{Fig. 29}) sich um feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) drehen, die in einer Geraden liegen, während sich etwa die drei Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) des Vierecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\mathfrak{a}\) in den drei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) bewegen, so sind offenbar die Strahlbüschel \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{1}\) und \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{2}\) und \(\mathfrak{B}_{3}\), in Ansehung der entsprechenden Strahlen \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{a}_{1}\) und \(\mathrm{a}_{2}\), \(\mathrm{a}_{2}\) und \(\mathrm{a}_{3}\), projectivisch und liegen perspectivisch, nämlich \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) sind ihre perspectivischen Durchschnitte; daher sind auch die Strahlbüschel \(\mathfrak{B}\) und \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) und \(\mathfrak{B}_{3}\), \(\mathfrak{B}\) und \(\mathfrak{B}_{3}\), in Ansehung der Strahlen \(\mathrm{a}\) und \(\mathrm{a}_{2}\), \(\mathrm{a}_{1}\) und \(\mathrm{a}_{3}\), \(\mathrm{a}\) und \(\mathrm{a}_{3}\), projectivisch und liegen perspectivisch (IV), so dass folglich auch die drei übrigen Ecken \(\mathfrak{a}_{4}\), \(\mathfrak{a}_{5}\), \(\mathfrak{a}_{3}\) des vollständigen Vierseits sich in bestimmten festen Geraden \(\mathrm{A}_{4}\), \(\mathrm{A}_{5}\), \(\mathrm{A}_{3}\) bewegen, nämlich in den perspectivischen Durchschnitten der letztgenannten Strahlbüschelpaare. Ueberdies folgt noch (\Go{or-I19-s21}{§ 21}, I), dass die 6 Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{5}\) die 6 Seiten eines vollständigen Vierecks \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sind.

\Figs{\OneFig{I19.29}{29}}
Ganz ebenso, wie bei diesen Beispielen, lassen sich die Sätze bei jeder anderen Figur nachweisen. Verschiedene besondere Fälle der obigen Sätze (II oder IV) --- die einerseits (links) dadurch entstehen, dass von den festen Geraden einige auf einander fallen, oder dass die festen Puncte in einer Geraden liegen, und dass diese durch den gemeinschaftlichen Durchschnitt der festen Geraden geht, u. s. w. und andererseits dadurch, dass die festen Puncte theilweise vereinigt werden, oder dass die festen Geraden durch einen Punct gehen, und dass dieser mit den festen Puncten in einer Geraden liegt, u. s. w. --- werden hier übergangen. Uebrigens sind die obigen Sätze selbst nur besondere Fälle von allgemeineren und umfassenderen Sätzen, die in den zwei nächstfolgenden Kapiteln bewiesen werden.

\SecKey{I19-s23}23. Schneiden sich drei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) (\Go{or-fig-I19.30}{Fig. 30}), die unter einander projectivisch sind, in drei Puncten, und liegen je zwei derselben perspectivisch, so dass also in jedem Durchschnitte zwei entsprechende Puncte vereinigt sind, nämlich \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), \(\mathfrak{k}\) und \(\mathfrak{k}_{2}\), \(\mathfrak{l}_{1}\) und \(\mathfrak{l}_{2}\), und sind \(\mathfrak{e}_{2}\), \(\mathfrak{k}_{1}\), \(\mathfrak{l}\) die den vereinigten Puncten entsprechenden dritten Puncte, so sind in jedem der drei Strahlen \(\mathfrak{ee}_{1}\mathfrak{e}_{2}\), \(\mathfrak{kk}_{2}\mathfrak{k}_{1}\), \(\mathfrak{l}_{1}\mathfrak{l}_{2}\mathfrak{l}\) zwei Projectionsstrahlen vereinigt, nämlich \(\mathfrak{ee}_{2}\) und \(\mathfrak{e}_{1}\mathfrak{e}_{2}\), \(\mathfrak{kk}_{1}\) und \(\mathfrak{k}_{2}\mathfrak{k}_{1}\), \(\mathfrak{l}_{1}\mathfrak{l}\) und \(\mathfrak{l}_{2}\mathfrak{l}\), und daher müssen ihre gegenseitigen Durchschnitte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) die Projectionspuncte der Geradenpaare \(\mathrm{A}\) und \(\mathrm{A}_{1}\), \(\mathrm{A}\) und \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\) sein. Da auf ähnliche Weise, wenn man, statt von den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), von den Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) ausgeht, auch das Umgekehrte sich darthun lässt, so folgen also nachstehende Sätze.

\Figs{\OneFig{I19.30}{30}}
\begin{Facing}
I. „\Sp{Wenn die Seiten \(\mathrm{A}\), \(\mathrm{A}_{1}\) \(\mathrm{A}_{2}\) eines Dreiecks \(\mathfrak{ekl}_{1}\) unter einander projectivisch sind,} \NFolio{S1}{297}\Sp{und wenn je zwei perspectivisch liegen, so sind ihre Projectionspuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) die Ecken eines anderen jenem umschriebenen Dreiecks.}“

\Across
I. „\Sp{Wenn die Ecken eines Dreiecks \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) die Mittelpuncte projectivischer Strahlbüschel \NFolioR{S1}{297}sind, wovon je zwei perspectivisch liegen, so bilden ihre perspectivischen Durchschnitte \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) ein Dreieck \(\mathfrak{ekl}_{1}\), welches jenem eingeschrieben ist.}“

\end{Facing}

Sind \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) irgend drei entsprechende Puncte, so ist das Dreieck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) dem Dreiseit \(\mathrm{AA}_{1}\mathrm{A}_{2}\) \Sp{eingeschrieben} und zugleich dem Dreiecke \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) umschrieben; und da zur Bestimmung der projectivischen Beziehung der drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) oder der drei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) dreimal drei entsprechende Puncte \(\mathfrak{e}\), \(\mathfrak{e}_{1}\), \(\mathfrak{e}_{2}\); \(\mathfrak{k}\), \(\mathfrak{k}_{1}\), \(\mathfrak{k}_{2}\); \(\mathfrak{l}\), \(\mathfrak{l}_{1}\), \(\mathfrak{l}_{2}\) oder Strahlen \(\mathrm{e}\), \(\mathrm{e}_{1}\), \(\mathrm{e}_{2}\); \(\mathrm{k}\), \(\mathrm{k}_{1}\), \(\mathrm{k}_{2}\); \(\mathrm{l}\), \(\mathrm{l}_{1}\), \(\mathrm{l}_{2}\) willkürlich angenommen werden können, so folgen ferner unmittelbar nachstehende Sätze:

II. „\Sp{Wenn einem beliebigen Dreieck \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) irgend ein zweites \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) umschrieben ist, so giebt es unzählig viele andere Dreiecke \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), (\(\mathfrak{bb}_{1}\mathfrak{b}_{2}\), \(\mathfrak{cc}_{1}\mathfrak{c}_{2}\), \(\ldots\)), von denen jedes dem ersten eingeschrieben und zugleich dem zweiten umschrieben ist.}“ Nämlich:

\begin{Facing}
„\Sp{Beschreibt man irgend ein Dreieck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), dessen Ecken, in bestimmter Ordnung genommen, in den Seiten jenes ersten Dreiecks liegen, und von dessen Seiten zwei durch zwei Ecken des zweiten gehen, so geht allemal auch die dritte Seite desselben durch die dritte Ecke des zweiten.}“

\Across
„\Sp{Beschreibt man irgend ein Dreieck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), dessen Seiten, in bestimmter Ordnung genommen, durch die Ecken jenes zweiten Dreiecks gehen, und von dessen Ecken zwei in zwei Seiten des ersten liegen, so liegt allemal auch die dritte Ecke desselben in der dritten Seite des ersten.}“

\end{Facing}

Oder mit anderen Worten:

\begin{Facing}
„\Sp{Ist einem Dreieck \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) ein zweites \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) umschrieben, und bewegen sich die Ecken eines dritten Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) in den Seiten des ersten, während zwei Seiten, in bestimmter Ordnung genommen, sich um zwei Ecken des zweiten drehen, so dreht sich auch die dritte Seite desselben um die dritte Ecke des zweiten.}“

\Across
„\Sp{Ist einem Dreieck \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) ein zweites \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) eingeschrieben, und drehen sich die Seiten eines dritten Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) um die Ecken des ersten, während zwei Ecken, in bestimmter Ordnung genommen, sich in zwei Seiten des zweiten bewegen, so bewegt sich auch die dritte Ecke desselben in der dritten Seite des zweiten.}“

\end{Facing}

\begin{Facing}
III. „\Sp{Wenn von den Ecken eines Sechsecks \(\mathfrak{B}_{1}\mathfrak{BB}_{2}\mathfrak{a}_{1}\mathfrak{eaB}_{1}\)} \NFolio{S1}{298}\Sp{zweimal drei, die nicht auf einander folgen, in einer Geraden liegen, wie etwa \(\mathfrak{a}\), \(\mathfrak{B}\), \(\mathfrak{a}_{1}\) und \(\mathfrak{B}_{1}\), \(\mathfrak{e}\), \(\mathfrak{B}_{2}\) in \(\mathfrak{aa}_{1}\) und \(\mathfrak{B}_{1}\mathfrak{B}_{2}\), so liegen auch die drei Durchschnitte \(\mathfrak{l}_{1}\), \(\mathfrak{k}\), \(\mathfrak{a}_{2}\) der einander gegenüberliegenden Seiten in einer Geraden.}“

\Across
III. „\Sp{Wenn von den Seiten eines Sechsecks \(\mathfrak{B}_{1}\mathfrak{Ba}_{1}\mathfrak{eka}_{2}\mathfrak{B}_{1}\)} \NFolioR{S1}{298}\Sp{zweimal drei, die nicht auf einander folgen, durch einen Punct gehen, wie etwa \(\mathfrak{B}_{1}\mathfrak{B}\), \(\mathfrak{a}_{1}\mathfrak{e}\), \(\mathfrak{ka}_{2}\) und \(\mathfrak{Ba}_{1}\), \(\mathfrak{ek}\), \(\mathfrak{a}_{2}\mathfrak{B}_{1}\) durch \(\mathfrak{l}_{1}\) und \(\mathfrak{a}\), so treffen sich auch die drei Geraden \(\mathfrak{B}_{1}\mathfrak{e}\), \(\mathfrak{Bk}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) durch die gegenüberliegenden Ecken einander in einem Puncte \(\mathfrak{B}_{2}\).}“

\end{Facing}

Von diesen zwei bekannten Sätzen (III) ist der eine (links) das XIII. Lemma zu den Porismen des \Name{Euklides}, welche \Name{Pappus} im VII. Buche mittheilt. Im Anhange sollen diese Sätze umfassender gegeben werden.

Die obigen Verbindungen von drei projectivischen Geraden oder Strahlbüscheln, nebst weiteren Verbindungen der Art, würden leicht zu vielen anderen Sätzen führen, wenn der Raum gestattete, sie hier weiter zu verfolgen.

\SecKey{I19-s24}24. Es sollen hier noch drei projectivische Gerade und drei projectivische Strahlbüschel so verbunden werden, dass von den jedesmaligen drei Gebilden zwei unter sich \Sp{schief}, aber jedes mit dem dritten \Sp{perspectivisch} liegt.

Befinden sich von den drei beliebigen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) (\Go{or-fig-I19.31}{Fig. 31}), die unter einander projectivisch sind, zwei, etwa \(\mathrm{A}\), \(\mathrm{A}_{1}\), in \Sp{schiefer}, dagegen jede derselben mit der dritten \(\mathrm{A}_{2}\) in \Sp{perspectivischer} Lage, so dass also im Durchschnitte der ersteren irgend zwei, einander nicht entsprechende Puncte, etwa \(\mathfrak{e}\), \(\mathfrak{d}_{1}\), dagegen in den Durchschnitten, die sie mit der letzteren \(\mathrm{A}_{2}\) bilden, zwei entsprechende Punctepaare, etwa \(\mathfrak{k}\) und \(\mathfrak{k}_{2}\), \(\mathfrak{l}_{1}\) und \(\mathfrak{l}_{2}\), vereinigt sind, und sind ferner \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) die Projectionspuncte von \(\mathrm{A}\) und \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\), so werden offenbar in der Geraden \(\mathfrak{B}_{1}\mathfrak{B}_{2}\) irgend drei entsprechende Projectionsstrahlen, etwa \(\mathrm{b}\), \(\mathrm{b}_{1}\), \(\mathrm{b}_{2}\), auf einander fallen, und in jeder der zwei Geraden \(\mathfrak{B}_{1}\mathfrak{l}_{1}\mathfrak{l}_{2}\), \(\mathfrak{B}_{2}\mathfrak{kk}_{2}\) werden zwei entsprechende Strahlen, nämlich \(\mathfrak{k}_{2}\mathfrak{k}_{1}\) und \(\mathfrak{kk}_{1}\), \(\mathfrak{l}_{2}\mathfrak{l}\) und \(\mathfrak{l}_{1}\mathfrak{l}\), vereinigt sein.

\Figs{\OneFig{I19.31}{31}}
a) Werden umgekehrt in irgend einem Projectionsstrahl, etwa in \(\mathrm{b}\), zweier gegebenen projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), die in schiefer Lage sich befinden, zwei beliebige Puncte \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) als Mittelpuncte zweier Strahlbüschel angenommen, wovon der erstere auf \(\mathrm{A}\) und der andere auf \(\mathrm{A}_{1}\) bezogen wird, und die mithin in Ansehung der Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) und \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{d}_{2}\), \(\ldots\) projectivisch sind (\Go{or-I19-s11}{§ 11}, III), so werden sie, da in dem Strahle \(\mathrm{b}\) zwei entsprechende Strahlen \(\mathrm{b}_{1}\), \(\mathrm{b}_{2}\) vereinigt sind, perspectivisch liegen (\Go{or-I19-s14}{§ 14}), und ihr perspectivischer Durchschnitt \(\mathrm{A}_{2}\) wird offenbar mit jeder der zwei gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectivisch sein und perspectivisch liegen, nämlich \(\mathrm{A}\) und \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\) werden \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) zum Projectionspunct haben.

b) Werden die Puncte \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) insbesondere in zwei entsprechenden Puncten \(\mathfrak{b}_{1}\), \(\mathfrak{b}\) der gegebenen Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}\) angenommen, nämlich \(\mathfrak{B}_{1}\) in \NFolio{S1}{299}\(\mathfrak{b}_{1}\) und \(\mathfrak{B}_{2}\) in \(\mathfrak{b}\), wie in \Go{or-fig-I19.33}{Fig. 33}, so fallen die Strahlen \(\mathrm{e}_{1}\), \(\mathrm{d}_{2}\) mit den Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}\) zusammen, so dass also die Durchschnitte \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{1}\)\Sic{56} der entsprechenden Strahlen \(\mathrm{e}_{1}\) und \(\mathrm{e}_{2}\), \(\mathrm{d}_{1}\) und \(\mathrm{d}_{2}\) in \(\mathfrak{e}_{1}\), \(\mathfrak{d}\) liegen, und dass folglich in diesem Falle der perspectivische Durchschnitt \(\mathrm{A}_{2}\) der Strahlbüschel die gegebenen Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}\) in denjenigen Puncten schneidet, die den in ihrem Durchschnitte vereinigten Puncten \(\mathfrak{e}\), \(\mathfrak{d}_{1}\) entsprechen. Da die Gerade \(\mathrm{A}_{2}\) durch die zwei Puncte \(\mathfrak{e}_{1}\), \(\mathfrak{d}\) oder \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{2}\) bestimmt ist, so bleibt also der perspectivische Durchschnitt (\(\mathrm{A}_{2}\)) derselbe, man mag die Mittelpuncte \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) der Strahlbüschel in irgend zwei entsprechenden Puncten der gegebenen Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}\), also in \(\mathfrak{b}_{1}\) und \(\mathfrak{b}\), oder in \(\mathfrak{a}_{1}\) und \(\mathfrak{a}\), oder in \(\mathfrak{c}_{1}\) und \(\mathfrak{c}\), u. s. w., annehmen, wie man will; so dass also die Durchschnitte \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{2}\), \(\ldots\) der Geradenpaare \(\mathfrak{ab}_{1}\) und \(\mathfrak{a}_{1}\mathfrak{b}\), \(\mathfrak{bc}_{1}\) und \(\mathfrak{b}_{1}\mathfrak{c}\), \(\mathfrak{ac}_{1}\) und \(\mathfrak{a}_{1}\mathfrak{c}\), \(\ldots\), die bei zwei schief liegenden projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) je zwei Paar entsprechender Puncte wechselseitig verbinden, in einer und derselben Geraden \(\mathrm{A}_{2}\) liegen.

\Figs{\OneFig{I19.33}{33}}
Wenn andererseits von drei beliebigen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) (\Go{or-fig-I19.32}{Fig. 32}), die unter einander projectivisch sind, sich zwei, etwa \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), in \Sp{schiefer}, dagegen jeder derselben mit dem dritten \(\mathfrak{B}_{2}\) in perspectivischer Lage befinden, so dass also in der Axe \(\mathfrak{BB}_{1}\) der ersteren zwei einander nicht entsprechende Strahlen, etwa \(\mathrm{e}\), \(\mathrm{d}_{1}\), dagegen in jeder der zwei Axen \(\mathfrak{BB}_{2}\), \(\mathfrak{B}_{1}\mathfrak{B}_{2}\) zwei entsprechende Strahlen, etwa \(\mathrm{k}\) und \(\mathrm{k}_{2}\), \(\mathrm{l}_{1}\) und \(\mathrm{l}_{2}\) vereinigt sind, und sind ferner \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) die perspectivischen Durchschnitte der Strahlbüschel \(\mathfrak{B}\) und \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) und \(\mathfrak{B}_{2}\), so müssen offenbar im Durchschnitte der Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) die Durchschnitte von irgend drei entsprechenden Strahlen, etwa die Durchschnitte \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\) der Strahlen \(\mathrm{b}\), \(\mathrm{b}_{1}\), \(\mathrm{b}_{2}\), und ferner müssen in jedem der beiden Puncte, wo die zwei Paar vereinigten entsprechenden Strahlen \(\mathrm{kk}_{2}\), \(\mathrm{l}_{1}\mathrm{l}_{2}\) ihrem entsprechenden dritten Strahl \(\mathrm{k}_{1}\), \(\mathrm{l}\) begegnen, zwei entsprechende Puncte \(\mathfrak{k}\) und \(\mathfrak{k}_{2}\), \(\mathfrak{l}\) und \(\mathfrak{l}_{1}\) vereinigt sein. Und umgekehrt:

\Figs{\OneFig{I19.32}{32}}
\(\alpha\)) Sind irgend zwei projectivische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in schiefer Lage gegeben, und man zieht durch den Durchschnitt irgend zweier entsprechenden Strahlen, z. B. durch den Durchschnitt \(\mathfrak{b}\) der Strahlen \(\mathrm{b}\), \(\mathrm{b}_{1}\), zwei beliebige Gerade \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), so werden letztere in Ansehung der Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), \(\ldots\) und \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{d}_{2}\), \(\ldots\), in welchen sie die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) schneiden, projectivisch sein (\Go{or-I19-s11}{§ 11}, III), und, da in dem Puncte \(\mathfrak{b}\) zwei entsprechende Puncte \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\) derselben vereinigt sind, so werden sie perspectivisch liegen (\Go{or-I19-s14}{§ 14}), und ferner wird offenbar der Strahlbüschel \(\mathfrak{B}_{2}\), welcher durch ihre Projectionsstrahlen \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{d}_{2}\), \(\ldots\) gebildet wird, mit jedem der zwei gegebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) projectivisch sein und perspectivisch liegen, nämlich \(\mathfrak{B}\) und \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) und \(\mathfrak{B}_{2}\) werden die Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) zum perspectivischen Durchschnitt haben.

\(\beta\)) Werden die Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) insbesondere so gelegt, dass sie mit \NFolio{S1}{300}den Strahlen \(\mathrm{b}_{1}\), \(\mathrm{b}\) zusammenfallen, wie in \Go{or-fig-I19.34}{Fig. 34}, so vereinigen sich, wie man sieht, die Puncte \(\mathfrak{e}_{1}\), \(\mathfrak{d}_{2}\) mit den Mittelpuncten \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)\Sic{57} der gegebenen Strahlbüschel, so dass also in diesem Falle statt der entsprechenden Strahlen \(\mathrm{k}\) und \(\mathrm{k}_{2}\), \(\mathrm{l}_{1}\) und \(\mathrm{l}_{2}\) die entsprechenden Strahlen \(\mathrm{d}\) und \(\mathrm{d}_{2}\), \(\mathrm{e}_{1}\) und \(\mathrm{e}_{2}\) auf einander fallen, und dass folglich in diesem Falle der Projectionspunct \(\mathfrak{B}_{2}\) der Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) der Durchschnitt derjenigen zwei Strahlen \(\mathrm{d}\), \(\mathrm{e}_{1}\) ist, deren entsprechende \(\mathrm{d}_{1}\), \(\mathrm{e}\) in der Axe \(\mathfrak{BB}_{1}\) der gegebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) vereinigt sind. Da der Punct \(\mathfrak{B}_{2}\) vermöge der Strahlen \(\mathrm{d}\), \(\mathrm{e}_{1}\) bestimmt ist, so bleibt also der Projectionspunct der Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) der nämliche, man mag diese mit irgend zwei entsprechenden Strahlen der gegebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) zusammenfallen lassen, wie man will, also mit \(\mathrm{b}\) und \(\mathrm{b}_{1}\), oder mit \(\mathrm{a}\) und \(\mathrm{a}_{1}\), oder mit \(\mathrm{c}\) und \(\mathrm{c}_{1}\), u. s. w., so dass folglich die Geraden \(\mathrm{a}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{f}_{2}\), \(\ldots\), die durch die Punctepaare \(\mathfrak{a}_{1}\) und \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{1}\) und \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{1}\) und \(\mathfrak{f}_{2}\), \(\ldots\) gehen, in welchen bei zwei schief liegenden projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) je zwei entsprechende Strahlenpaare einander wechselseitig schneiden, in einem und demselben Puncte \(\mathfrak{B}_{2}\) zusammentreffen.

\Figs{\OneFig{I19.34}{34}}
In den vorstehenden Betrachtungen sind die Beweise und Auflösungen der nachfolgenden Sätze und Aufgaben enthalten:

\begin{Facing}
I. „\Sp{Bei jedem Sechseck \(\mathfrak{B}_{1}\mathfrak{B}_{2}\mathfrak{kaa}_{1}\mathfrak{l}_{1}\mathfrak{B}_{1}\)} (\Go{or-fig-I19.31}{Fig. 31}), \Sp{welches zwei schief liegende projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) und irgend vier Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{l}\), \(\mathrm{k}\) derselben zu Seiten hat (a), treffen die drei Diagonalen \(\mathfrak{B}_{1}\mathfrak{a}\), \(\mathfrak{B}_{2}\mathfrak{a}_{1}\), \(\mathfrak{kl}_{1}\), welche die gegenüberliegenden Ecken verbinden, in irgend einem Puncte \(\mathfrak{a}_{2}\) zusammen.}“

\Across
I. „\Sp{Bei jedem Sechseck \(\mathfrak{BaB}_{1}\mathfrak{lbkB}\)} (\Go{or-fig-I19.32}{Fig. 32}), \Sp{welches die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) zweier schief liegenden Strahlbüschel und irgend vier Durchschnitte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{l}\), \(\mathfrak{k}\) entsprechender Strahlen zu Ecken hat (\(\alpha\)), liegen die drei Durchschnitte \(\mathfrak{a}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{a}_{2}\) der drei Paar gegenüberliegenden Seiten in irgend einer Geraden \(\mathrm{a}_{2}\).}“

\end{Facing}

\begin{Facing}
II. „\Sp{Bei zwei schief liegenden projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\)} (\Go{or-fig-I19.33}{Fig. 33}) \Sp{liegen die Durchschnitte \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{2}\), \(\ldots\) der verschiedenen Paare von Geraden} (\(\mathfrak{ab}_{1}\) und \(\mathfrak{ba}_{1}\), \(\mathfrak{bc}_{1}\) und \(\mathfrak{cb}_{1}\), \(\mathfrak{ac}_{1}\) und \(\mathfrak{ca}_{1}\), \(\ldots\)), \Sp{welche je zwei Paar entsprechender Puncte wechselseitig verbinden, in einer bestimmten Geraden \(\mathrm{A}_{2}\), die nämlich den gegebenen Geraden} \NFolio{S1}{301}\Sp{\(\mathrm{A}\), \(\mathrm{A}_{1}\) in denjenigen zwei Puncten \(\mathfrak{d}\), \(\mathfrak{e}_{1}\) begegnet, deren entsprechende \(\mathfrak{d}_{1}\), \(\mathfrak{e}\) in ihrem Durchschnitte vereinigt sind (b).}“

\Across
II. „\Sp{Bei zwei schief liegenden projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)} (\Go{or-fig-I19.34}{Fig. 34}) \Sp{treffen die Geraden \(\mathrm{a}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{f}_{2}\), \(\ldots\) durch die verschiedenen Punctepaare} (\(\mathfrak{a}_{1}\) und \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{1}\) und \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{1}\) und \(\mathfrak{f}_{2}\), \(\ldots\)), \Sp{in welchen je zwei Paar entsprechender Strahlen sich wechselseitig schneiden, in einem bestimmten Puncte \(\mathfrak{B}_{2}\) zusammen, der nämlich mit den Mittelpuncten \NFolioR{S1}{301}\(\mathfrak{B}\), \(\mathfrak{B}_{1}\) der Strahlbüschel durch diejenigen zwei Strahlen \(\mathrm{d}\), \(\mathrm{e}_{1}\) verbunden ist, deren entsprechende \(\mathrm{d}_{1}\), \(\mathrm{e}\) in ihrer Axe vereinigt sind (\(\beta\)).}“

\end{Facing}

Die Sätze (I) lassen sich auch umkehren. Die Sätze (II) enthalten die obigen Sätze (\Go{or-I19-s20}{§ 20}, IV) als besondere Fälle und, wie leicht zu sehen, den obigen Satz des \Name{Pappus} nebst dessen entsprechenden (\Go{or-I19-s23}{§ 23}, III) als Theile in sich.

\begin{Facing}
III. „\Sp{Zwei der Lage nach und projectivisch gegebene Gerade mittelst des Lineals allein schief auf einander zu projiciren;}“ d. h.: a) „\Sp{Wenn bei zwei in schiefer Lage gegebenen projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) eine zur Bestimmung ihrer projectivischen Beziehung hinreichende Zahl entsprechender Punctepaare, also drei Paare, gegeben sind, so sollen mittelst des Lineals allein andere entsprechende Punctepaare gefunden werden, oder so soll zu jedem beliebigen Punct in der einen Geraden der entsprechende in der anderen Geraden, und namentlich sollen b) diejenigen zwei Puncte (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\)), deren entsprechende im Durchschnitte der Geraden vereinigt sind, c) die Durchschnitte der Parallelstrahlen, und endlich d) derjenige Projectionsstrahl, welcher einem der drei gegebenen Projectionsstrahlen in irgend einem gegebenen Puncte begegnet, gefunden werden.}“

\Across
III. „\Sp{Zwei der Lage nach und projectivisch gegebene Strahlbüschel mittelst des Lineals allein schief auf einander zu projiciren;}“ d. h.: \(\alpha\)) „\Sp{Wenn bei zwei in schiefer Lage gegebenen projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) eine zur Bestimmung ihrer projectivischen Beziehung hinreichende Zahl entsprechender Strahlenpaare, also drei Paare, gegeben sind, so sollen mittelst des Lineals allein andere entsprechende Strahlenpaare gefunden werden, oder so soll zu jedem beliebigen Strahl des einen Strahlbüschels der entsprechende im anderen Strahlbüschel, und namentlich sollen \(\beta\)) diejenigen zwei Strahlen (\(\mathrm{d}\), \(\mathrm{e}_{1}\)), deren entsprechende in der Axe \(\mathfrak{BB}_{1}\) der Strahlbüschel vereinigt sind, und ferner \(\gamma\)) derjenige Durchschnitt irgend zweier entsprechenden Strahlen, welcher in irgend einer Geraden liegt, die durch den Durchschnitt eines der drei gegebenen entsprechenden Strahlenpaare geht, gefunden werden.}“

\end{Facing}

\NFolio{S1}{302}\Sp{Auflösung}. 1) Sind \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{or-fig-I19.31}{Fig. 31}) die gegebenen Geraden, und sind \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\) die drei Paar gegebenen entsprechenden Puncte, so nehme man in einem der drei Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), etwa in \(\mathrm{b}\), zwei beliebige Puncte \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), ziehe aus ihnen die Strahlenpaare \(\mathfrak{B}_{1}\mathfrak{a}\) und \(\mathfrak{B}_{2}\mathfrak{a}_{1}\), \(\mathfrak{B}_{1}\mathfrak{c}\) und \(\mathfrak{B}_{2}\mathfrak{c}_{1}\), die sich in den Puncten \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\) schneiden, und ziehe durch diese Puncte die Gerade \(\mathrm{A}_{2}\). Soll nun a) zu irgend einem Puncte \(\mathfrak{x}\) in der Geraden \(\mathrm{A}\) der entsprechende Punct \(\mathfrak{x}_{1}\) in der Geraden \(\mathrm{A}_{1}\) gefunden werden, so ziehe man den Strahl \(\mathfrak{B}_{1}\mathfrak{x}\), der die Gerade \(\mathrm{A}_{2}\) in einem Puncte \(\mathfrak{x}_{2}\) schneiden wird, und ziehe sodann aus \(\mathfrak{B}_{2}\) durch \(\mathfrak{x}_{2}\) einen Strahl \(\mathfrak{B}_{2}\mathfrak{x}_{2}\mathfrak{x}_{1}\), so wird dieser der Geraden \(\mathrm{A}_{1}\) in dem gesuchten Puncte \(\mathfrak{x}_{1}\) begegnen. b) Zieht man also die Strahlen \(\mathfrak{B}_{1}\mathfrak{e}\), \(\mathfrak{B}_{2}\mathfrak{d}_{1}\), und sodann durch die Puncte \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{2}\), in welchen sie die Gerade \(\mathrm{A}_{2}\) schneiden, die Strahlen \(\mathfrak{B}_{2}\mathfrak{e}_{2}\mathfrak{e}_{1}\), \(\mathfrak{B}_{1}\mathfrak{d}_{2}\mathfrak{d}\), so müssen diese den gegebenen Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}\) in denjenigen Puncten \(\mathfrak{e}_{1}\), \(\mathfrak{d}\) begegnen, welche den in ihrem Durchschnitte vereinigten Puncten \(\mathfrak{e}\), \(\mathfrak{d}_{1}\) entsprechen. c) Und zieht man ferner durch \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) die Strahlen \(\mathrm{q}\), \(\mathrm{r}\) den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) parallel, und sodann durch die Puncte \(\mathfrak{q}_{2}\), \(\mathfrak{r}_{2}\) die Strahlen \(\mathfrak{B}_{2}\mathfrak{q}_{2}\mathfrak{q}_{1}\), \(\mathfrak{B}_{1}\mathfrak{r}_{2}\mathfrak{r}\), so werden diese den Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}\) in den Durchschnitten \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) der Parallelstrahlen, d. h. in denjenigen Puncten begegnen, deren entsprechende \(\mathfrak{q}\), \(\mathfrak{r}_{1}\) unendlich entfernt sind. d) Zieht man endlich durch die Puncte \(\mathfrak{k}\), \(\mathfrak{l}_{1}\), in welchen die gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) von der Geraden \(\mathrm{A}_{2}\) geschnitten werden, die Strahlen \(\mathfrak{B}_{2}\mathfrak{k}\), \(\mathfrak{B}_{1}\mathfrak{l}_{1}\), so sind diese diejenigen Projectionsstrahlen \(\mathrm{k}\), \(\mathrm{l}\) (der gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\)), welche dem gegebenen Projectionsstrahle \(\mathrm{b}\) in den beliebig angenommenen Puncten \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) begegnen. 2) Nimmt man die Puncte \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) in den entsprechenden Puncten \(\mathfrak{b}\), \(\mathfrak{b}_{1}\) an, (wie in \Go{or-fig-I19.33}{Fig. 33}), so wird, wie man sieht, die Auflösung für die Forderung (b) sehr vereinfacht, indem alsdann die Gerade \(\mathrm{A}_{2}\) selbst durch die gesuchten Puncte \(\mathfrak{e}_{1}\), \(\mathfrak{d}\) geht.

1) Sind andererseits \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{or-fig-I19.32}{Fig. 32}) die gegebenen Strahlbüschel, und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) die drei gegebenen entsprechenden Strahlenpaare, so ziehe man durch den Durchschnitt des einen Paares, etwa durch \(\mathfrak{b}\), zwei beliebige Gerade \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), die den übrigen gegebenen Strahlen in den Puncten \(\mathfrak{a}_{1}\), \(\mathfrak{c}_{1}\); \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\) begegnen, und verbinde diese Puncte paarweise durch die Strahlen \(\mathrm{a}_{2}\), \(\mathrm{c}_{2}\), die sich in irgend einem Puncte \(\mathfrak{B}_{2}\) schneiden werden. Soll nun \(\alpha\)) zu irgend einem Strahl \(\mathrm{x}\) des Strahlbüschels \(\mathfrak{B}\) der entsprechende Strahl \(\mathrm{x}_{1}\) im anderen Strahlbüschel \(\mathfrak{B}_{1}\) gefunden werden, so verbinde man den Punct \(\mathfrak{x}_{1}\), in welchem \(\mathrm{x}\) der Geraden \(\mathrm{A}_{1}\) begegnet, mit dem Puncte \(\mathfrak{B}_{2}\) durch einen Strahl \(\mathrm{x}_{2}\), der die Gerade \(\mathrm{A}_{2}\) in einem Puncte \(\mathfrak{x}_{2}\) schneiden wird, so wird alsdann \(\mathfrak{B}_{1}\mathfrak{x}_{2}\) der gesuchte Strahl \(\mathrm{x}_{1}\) sein. \(\beta\)) Zieht man also die Axe \(\mathfrak{BB}_{1}\), verbindet die Durchschnitte \(\mathfrak{e}_{1}\), \(\mathfrak{d}_{2}\) mit \(\mathfrak{B}_{2}\) durch die Strahlen \(\mathrm{e}_{2}\), \(\mathrm{d}_{2}\), die den Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) in \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{1}\) begegnen, und zieht sodann die Strahlen \(\mathfrak{B}_{1}\mathfrak{e}_{2}\), \(\mathfrak{Bd}_{1}\), oder \(\mathrm{e}_{1}\), \(\mathrm{d}\), so sind diese diejenigen Strahlen, deren entsprechende \(\mathrm{e}\), \(\mathrm{d}_{1}\) in der Axe \(\mathfrak{BB}_{1}\) vereinigt \NFolio{S1}{303}sind. \(\gamma\)) Zieht man endlich aus \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) durch \(\mathfrak{B}_{2}\) die Strahlen \(\mathrm{k}\), \(\mathrm{l}_{1}\), die den Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) in den Puncten \(\mathfrak{k}\), \(\mathfrak{l}\) begegnen, so sind diese diejenigen Durchschnitte entsprechender Strahlen (\(\mathrm{k}\) und \(\mathrm{k}_{1}\), \(\mathrm{l}\) und \(\mathrm{l}_{1}\) der gegebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)), welche in den durch den Durchschnitt \(\mathfrak{b}\) des gegebenen Strahlenpaares \(\mathrm{b}\), \(\mathrm{b}_{1}\) beliebig gezogenen Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) liegen. 2) Für die Forderung (\(\beta\)) wird die Auflösung vereinfacht, wenn man die entsprechenden Strahlen \(\mathrm{b}\), \(\mathrm{b}_{1}\) selbst statt der Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) nimmt, (wie in \Go{or-fig-I19.34}{Fig. 34}), indem alsdann die gesuchten Strahlen \(\mathrm{d}\), \(\mathrm{e}_{1}\) durch den Punct \(\mathfrak{B}_{2}\) gehen.

IV. „\Sp{Wenn bei zwei schiefliegenden projectivischen Gebilden \(\mathfrak{B}\), \(\mathrm{A}\)} (d. h. einem Strahlbüschel \(\mathfrak{B}\) und einer Geraden \(\mathrm{A}\), siehe \Go{or-I19-s6}{§ 6}, I) \Sp{drei entsprechende Elementenpaare gegeben sind, so soll man mittelst des Lineals allein zu irgend einem Element des einen Gebildes das entsprechende Element des anderen Gebildes finden.}“

Diese Aufgabe kann leicht auf eine der vorigen Aufgaben (III) gebracht werden. Denn schneidet man den Strahlbüschel \(\mathfrak{B}\) durch irgend eine Gerade \(\mathrm{A}_{1}\), so ist diese mit der gegebenen Geraden \(\mathrm{A}\) projectivisch, und die Aufgabe ist alsdann auf die obige (III links) gebracht. Oder man beziehe irgend einen Strahlbüschel \(\mathfrak{B}_{1}\) auf die gegebene Gerade \(\mathrm{A}\), so wird derselbe mit dem Strahlbüschel \(\mathfrak{B}\) projectivisch sein, und die Aufgabe ist alsdann auf die obige (III rechts) gebracht.

\SecKey{I19-s25}25. Aus den vorigen Betrachtungen (\Go{or-I19-s24}{§ 24}) sind nur diejenigen Sätze und Aufgaben herausgehoben worden, die für spätere Untersuchungen unumgänglich erforderlich sind. Es hätten noch mehr Sätze und Aufgaben an dieselben angeschlossen werden können. Ferner würden andere Verbindungen der betrachteten projectivischen Gebilde noch viele interessante Resultate liefern, wenn nicht dieses Kapitel schon eine zu grosse Ausdehnung erlangt hätte.

Zum Schlusse dieses Kapitels soll nur noch die folgende bekannte Aufgabe gelöst werden.

„\Sp{Wenn in einer Ebene zwei beliebige gleichnamige Vielecke gegeben sind, ein drittes zu beschreiben, welches dem einen umschrieben und dem anderen eingeschrieben ist.}“ Oder: „\Sp{Ein Vieleck zu beschreiben, dessen Seiten der Reihe nach durch gegebene Puncte gehen, und dessen Ecken der Reihe nach in gegebenen Geraden liegen.}“

\Sp{Auflösung}. Diese anscheinend schwere Aufgabe wird leicht auf die obige (\Go{or-I19-s17}{§ 17}) gebracht, so dass sie, sobald in der Ebene irgend ein Kreis gegeben ist, sofort mittelst des Lineals gelöst werden kann; nämlich wie folgt:

Es seien z. B. irgend vier Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{or-fig-I19.35}{Fig. 35}) und irgend vier Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) gegeben, so soll also ein Viereck beschrieben \NFolio{S1}{304}werden, dessen Ecken, in bestimmter Ordnung genommen, in jenen Geraden liegen, und dessen Seiten, nach bestimmter Ordnung, durch jene Puncte gehen.

\Figs{\OneFig{I19.35}{35}}
Werden die Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) nach der Reihe als Projectionspuncte der Geradenpaare \(\mathrm{A}\) und \(\mathrm{A}_{1}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\), \(\mathrm{A}_{2}\) und \(\mathrm{A}_{3}\), \(\mathrm{A}_{3}\) und \(\mathrm{A}_{4}\) angenommen, wo nämlich \(\mathrm{A}_{4}\) eine mit \(\mathrm{A}\) vereinigte fünfte Gerade ist, so sind alsdann alle Geraden unter einander projectivisch, also auch \(\mathrm{A}\) und \(\mathrm{A}_{4}\) (\Go{or-I19-s11}{§ 11}, III), und zwar so, dass zu irgend einem Puncte \(\mathfrak{a}\) in der ersten Geraden \(\mathrm{A}\) bloss durch Ziehen der Strahlen \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\mathrm{a}_{3}\) die entsprechenden Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\), \(\mathfrak{a}_{4}\) in den übrigen Geraden nach der Reihe gefunden werden. Nun verlangt die Aufgabe offenbar nichts anderes, als man solle den ersten Punct \(\mathfrak{a}\) so annehmen, dass der letzte \(\mathfrak{a}_{4}\) mit ihm zusammentreffe. Es fallen aber bei zwei auf einander gelegten projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{4}\) im Allgemeinen nur höchstens zwei Paar entsprechende Puncte aufeinander (\Go{or-I19-s16}{§ 16}, II), \Sp{folglich sind im Allgemeinen auch nur zwei Vierecke möglich, die der Aufgabe genügen}. Somit ist also die Aufgabe auf die obige (\Go{or-I19-s17}{§ 17}) gebracht, weil hiernach die genannten Vierecke gefunden sind, sobald man die vereinigten entsprechenden Punctepaare (\(\mathfrak{e}\) und \(\mathfrak{e}_{4}\), \(\mathfrak{k}\) und \(\mathfrak{k}_{4}\)) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{4}\) kennt. Um diese Punctepaare finden zu können, ist aber nur nöthig, zu irgend drei beliebigen Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) in der Geraden \(\mathrm{A}\) die entsprechenden Puncte \(\mathfrak{a}_{4}\), \(\mathfrak{b}_{4}\), \(\mathfrak{c}_{4}\) in der Geraden \(\mathrm{A}_{4}\) nach der vorhin angegebenen Art zu suchen.

Man könnte die Aufgabe auch so lösen, dass man statt der fünften Geraden \(\mathrm{A}_{4}\) ein fünftes, etwa mit \(\mathfrak{B}\) concentrisches, Strahlbüschel \(\mathfrak{B}_{4}\) zu Hülfe nähme; indessen wäre die Auflösung nicht so bequem, wie die vorstehende.

Es ist klar, dass die Auflösung sich ganz ähnlich bleibt, das zu beschreibende Vieleck mag so viele Seiten haben, als man will, und dass die Aufgabe im Allgemeinen nur zwei Auflösungen zulässt. Wenn aber die Rangordnung der gegebenen Puncte (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\)) und Geraden (\(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\)) nicht festgesetzt ist, dann ist die Zahl der Auflösungen viel grösser, und vermehrt sich mit der Seitenzahl des Vielecks; so z. B. würden bei dem vorhin betrachteten Fall, wo die zu beschreibende Figur nur ein Viereck war, 144 Auflösungen stattfinden\Fn{Es wurde schon oben (\Go{or-I19-s19}{§ 19}) erwähnt, dass durch \(\mathrm{n}\) Puncte in einer Ebene \(3.4.5\ldots(\mathrm{n}-1)\) verschiedene einfache \(\mathrm{n}\)-Ecke bestimmt werden. Man überzeugt sich davon, wie folgt: Die Puncte lassen sich offenbar so oft in anderer Ordnung verbinden, als \(\mathrm{n}\) Elemente sich versetzen lassen, also \(1.2.3\ldots\mathrm{n}\) Mal. Allein je zwei Verbindungen, die einander gerade entgegengesetzt sind, d. h., wo die Rangordnung der Puncte gerade umgekehrt ist, sind offenbar nicht \Sp{zwei verschiedene}, sondern nur ein und dasselbe \(\mathrm{n}\)-Eck (z. B. bei fünf Puncten ist \(\mathrm{ABCDE}\) und \(\mathrm{EDCBA}\) ein und dasselbe Fünfeck); daher ist auch die Zahl der verschiedenen \(\mathrm{n}\)-Ecke nur halb so gross als die Zahl der genannten Versetzungen. Ausserdem kann ein einfaches \(\mathrm{n}\)-Eck bei jeder seiner Ecken beginnen (z. B. bei fünf Puncten sind \(\mathrm{ABCDE}\) und \(\mathrm{BCDEA}\) und \(\mathrm{CDEAB}\) u. s. w. immer ein und dasselbe Fünfeck), daher ist die Zahl der wirklich von einander verschiedenen \(\mathrm{n}\)-Ecke nur: \[\frac{1.2.3\ldots\mathrm{n}}{2.\mathrm{n}} = 3.4.5\ldots(\mathrm{n}-1).\] \NPar Wenn nun, in Beziehung auf die oben stehende Aufgabe, die Seiten eines (einfachen) \(\mathrm{n}\)-Ecks durch \(\mathrm{n}\) gegebene Puncte \(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-1}\) gehen sollen, so sind dabei offenbar ebenfalls \(3.4.5\ldots(\mathrm{n}-1)\) verschiedene Rangordnungen möglich. Nun bleibt bei jedem von diesen \(3.4.5\ldots(\mathrm{n}-1)\) verschiedenen \(\mathrm{n}\)-Ecken noch die Rangordnung frei, nach welcher die Ecken desselben in den gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) liegen. Die Zahl dieser Ordnungen ist aber offenbar der Versetzungszahl für \(\mathrm{n}\) Elemente (etwa für \(\mathrm{n}\) Personen \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) \(\ldots\) auf \(\mathrm{n}\) Plätzen \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\)) gleich, also \(= 1.2.3\ldots\mathrm{n}\). Da endlich, zufolge der oben stehenden Auflösung, für eine bestimmte Rangordnung der Puncte \(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\) und der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) im Allgemeinen zwei Auflösungen stattfinden, so ist folglich, wenn die Rangordnung weder der gegebenen Puncte \(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-1}\), noch der gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) festgesetzt ist, die Zahl aller Auflösungen im Allgemeinen: \[3.4.5\ldots\mathrm{n}-1\Sic{58} \times 1.2.3.4\ldots\mathrm{n} \times 2 = 1^{2}.2^{2}.3^{2}.4^{2}\ldots(\mathrm{n}-1)^{2}.\mathrm{n}.\]}.

\NFolio{S1}{305}Die Aufgabe umfasst eine grosse Menge besonderer Fälle, deren Besonderheit z. B. darin besteht, dass die gegebenen Puncte theilweise in Geraden liegen, oder die gegebenen Geraden theilweise durch dieselben Puncte gehen, oder dass die gegebenen Puncte oder Geraden theilweise auf einander fallen; u. s. w. Die Auflösung aller dieser Fälle ist leicht aus der vorstehenden Auflösung zu entnehmen.

Die obige Aufgabe wurde zuerst von den Mathematikern \Name{Servois}, \Name{Gergonne} und \Name{L'huilier} im II. Bande der \emph{Annales de Mathématiques} gelöst. Die vorstehende Auflösung ist vermöge des Umstandes: „\Sp{dass sie nur im Ziehen gerader Linien zwischen gegebenen Punctepaaren besteht, sobald in der Ebene irgend ein Kreis gegeben ist,}“ unter allen mir bekannten Auflösungen die einfachste und leichteste.

\ShortRule
\Head{\HeadMark{I19-h1603}{Zweites Kapitel. Von projectivischen Geraden, ebenen Strahlbüscheln und Ebenenbüscheln im Raume}Zweites Kapitel.\NL Von projectivischen Geraden, ebenen Strahlbüscheln und Ebenenbüscheln im Raume.}
\ShortRule
\Head{\HeadMark{I19-h1605}{Ein Ebenenbüschel, verbunden mit Geraden und ebenen Strahlbüscheln}Ein Ebenenbüschel, verbunden mit Geraden und ebenen Strahlbüscheln.}
\SecKey{I19-s26}26. In dem vorhergehenden Kapitel war der Ort der Gebilde, die betrachtet wurden, ausdrücklich auf eine Ebene beschränkt. Es bleibt demnach noch übrig, diese Gebilde, nämlich projectivische \Sp{Gerade} und \NFolio{S1}{306}ebene \Sp{Strahlbüschel}, in solcher Lage zu untersuchen, wo sie nicht mehr in einer und derselben Ebene liegen. Zu diesem Ende ist es zweckmässig und, wie sich zeigen wird, der Natur der Sache angemessen, das dritte Gebilde, nämlich den \Sp{Ebenenbüschel} (\Go{or-I19-s1}{§ 1}, III), mit jenen zugleich zu betrachten.

Bei den folgenden Betrachtungen lassen sich die Gebilde und ihre verschiedenen Verbindungen, weil sie nicht mehr in einer Ebene liegen, nicht leicht durch Zeichnungen (Figuren) vorstellig machen; dieses ist aber auch nicht nöthig, weil durch zweckmässige Benennungen das Festhalten der Zusammenstellungen der zu betrachtenden Gebilde erleichtert wird. Ueberhaupt sind stereometrische Betrachtungen, meiner Meinung nach, nur dann richtig aufgefasst, wenn sie rein, ohne alle Versinnlichungsmittel, nur durch die innere Vorstellungskraft angeschaut werden. Wenigstens ist dieses für die synthetische Betrachtungsweise erforderlich, und vorzugsweise für denjenigen, der darin erfinderisch zu Werke gehen will; denn nur auf diesem Wege kann er seinen Gegenstand selbst gewähren lassen, kann er den ganzen Umfang der Eigenschaften einer Figuren-Verbindung in allen ihren einzelnen Fällen und nach allen ihren Grenzen hin leicht und richtig durchschauen, und alle diese Fälle zusammen als ein in einander fliessendes oder aus sich selber heraustretendes Ganzes erkennen. Wenn auch im Anfange diese freie Vorstellung einige Mühe macht, so wird man doch bald eine gewisse Fertigkeit darin erlangen und sich dann für die überstandene Anstrengung hinlänglich entschädigt finden. Wer bemüht wäre, durch andere Mittel diese Anstrengung zu umgehen, der dürfte nicht wohl thun, indem er das Vorstellungsvermögen, statt gesund, kräftig und lebensthätig zu machen, dasselbe vielmehr in dunkler, schwerfälliger Auffassung erhalten würde.

Da die folgenden Betrachtungen mit denen im vorigen Kapitel grosse Uebereinstimmung haben, ja da sie grossentheils durch die letzteren vorbereitet sind, oder sich auf dieselben stützen, so werde ich mich dabei kürzer fassen dürfen und nur nöthig haben, die Entwickelung so weit zu verfolgen, bis sie auf frühere Betrachtungen gebracht, oder bis die weitere Untersuchung durch ein mit dem früheren ganz übereinstimmendes Verfahren zu Ende geführt werden kann.

\SecKey{I19-s27}27. Nach der oben (\Go{or-I19-s1}{§ 1}, III) gegebenen Erklärung besteht ein \Sp{Ebenenbüschel} aus der unzähligen Menge von Ebenen, welche durch eine und dieselbe Gerade, \Sp{Axe} genannt, gehen. Die Axe eines solchen beliebigen Ebenenbüschels soll durch \(\mathfrak{A}\) bezeichnet werden, und wenn von den Ebenen desselben einzelne namhaft gemacht werden sollen, so mögen sie \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) heissen.

I. Denkt man sich im Raume irgend einen Ebenenbüschel \(\mathfrak{A}\) und irgend eine Gerade \(\mathrm{A}\) und bezieht beide auf einander, so findet man:

\NFolio{S1}{307}1) Dass im Allgemeinen durch jeden Punct der Geraden \(\mathrm{A}\) eine Ebene des Ebenenbüschels \(\mathfrak{A}\) geht. Jeder Punct und die durch ihn gehende Ebene sollen \Sp{entsprechend} heissen, und zwar sollen die den Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) entsprechenden Ebenen nach der Reihe durch \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) bezeichnet werden. Nur eine Ebene ist mit der Geraden \(\mathrm{A}\) parallel, oder geht nach ihrem unendlich entfernten Puncte; sie heisse die \Sp{Parallelebene} (\Go{or-I19-s2}{§ 2}).

2) Insbesondere kann die Gerade \(\mathrm{A}\) in eine solche Lage übergehen, dass sie die Axe \(\mathfrak{A}\) des Ebenenbüschels schneidet, dann liegt sie in einer Ebene des letzteren und schneidet alle übrigen Ebenen in einem und demselben Puncte, der nämlich der Durchschnitt der Geraden \(\mathrm{A}\) und \(\mathfrak{A}\) ist. Darunter ist auch der besondere Fall mitbegriffen, wo die Gerade \(\mathrm{A}\) der Axe \(\mathfrak{A}\) parallel, d. h. nach ihrem unendlich entfernten Puncte gerichtet ist.

II. Denkt man sich mit dem Ebenenbüschel \(\mathfrak{A}\) zugleich irgend eine andere Ebene \(\mathrm{B}\), so finden zwischen ihnen folgende Beziehungen statt:

1) Ihr gegenseitiger Durchschnitt ist ein ebener Strahlbüschel, d. h. die Durchschnittslinien, in welchen alle Ebenen des Ebenenbüschels \(\mathfrak{A}\) die besondere Ebene \(\mathrm{B}\) schneiden, bilden zusammen einen Strahlbüschel \(\mathfrak{B}\) in dieser Ebene, dessen Mittelpunct \(\mathfrak{B}\) der Durchschnitt der Ebene \(\mathrm{B}\) und der Axe \(\mathfrak{A}\) ist. Die Strahlen, oder die Durchschnittslinien, durch welche die einzelnen Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) gehen, sollen nach der Reihe durch \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) bezeichnet werden, und jeder Strahl und die durch ihn gehende Ebene sollen \Sp{entsprechend} heissen.

2) Die Ebene \(\mathrm{B}\) kann insbesondere ihre Lage so verändern, dass sie der Axe \(\mathfrak{A}\) parallel wird; dann entfernt sich der Mittelpunct des ebenen Strahlbüschels \(\mathfrak{B}\) ins Unendliche, und alle Strahlen desselben werden parallel, nämlich der Axe \(\mathfrak{A}\) parallel. Nähert sich in diesem Falle ferner die Ebene \(\mathrm{B}\) der ihr parallelen Axe \(\mathfrak{A}\), bis sie endlich diese in sich aufnimmt, so wird sie mit irgend einer Ebene des Ebenenbüschels \(\mathfrak{A}\) zusammenfallen und mit allen übrigen Ebenen die Axe \(\mathfrak{A}\) zum gemeinschaftlichen Dnrchschnitt\Sic{59} haben, so dass also der Strahlbüschel \(\mathfrak{B}\) sich auf diese Axe reducirt.

3) Endlich kann die Ebene \(\mathrm{B}\) auch eine solche besondere Lage haben, dass sie zu der Axe \(\mathfrak{A}\) senkrecht ist; dann werden durch die Winkel im Strahlbüschel \(\mathfrak{B}\) die Flächenwinkel im Ebenenbüschel \(\mathfrak{A}\) dargestellt, d. h. der Winkel, welchen irgend zwei Strahlen des ersteren einschliessen, ist dem Flächenwinkel der ihnen entsprechenden Ebenen gleich, so dass also z. B. Winkel
\[(\mathrm{ab}) = (\alpha\beta), \quad (\mathrm{ac}) = (\alpha\gamma), \quad (\mathrm{bc}) = (\beta\gamma), \quad \ldots,\] \NFolio{S1}{308}wenn nämlich der Winkel, den zwei Ebenen, etwa \(\alpha\), \(\beta\) einschliessen, durch (\(\alpha\beta\)) bezeichnet wird.

III. Hat man auf die vorstehende Art eine Gerade \(\mathrm{A}\) (I) oder einen ebenen Strahlbüschel \(\mathfrak{B}\) (II) auf einen Ebenenbüschel \(\mathfrak{A}\) bezogen, so sollen die jedesmaligen zwei Gebilde \(\mathrm{A}\) und \(\mathfrak{A}\), oder \(\mathfrak{B}\) und \(\mathfrak{A}\) „\Sp{projectivisch}“ heissen, nämlich in Ansehung der entsprechenden Elementenpaare \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\), \(\mathfrak{c}\) und \(\gamma\), \(\ldots\), oder \(\mathrm{a}\) und \(\alpha\), \(\mathrm{b}\) und \(\beta\), \(\mathrm{c}\) und \(\gamma\), \(\ldots\) Befinden sich die Gebilde in solcher Lage, dass die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) oder die Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) in den ihnen entsprechenden Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) liegen, wie bei vorstehenden Betrachtungen, so soll gesagt werden, sie seien oder sie liegen „\Sp{perspectivisch}“, und wenn dieses nicht der Fall ist, so soll ihre Lage „\Sp{schief}“ heissen.

IV. Der Ebenenbüschel \(\mathfrak{A}\) kann sich insbesondere so verändern, dass seine Axe \(\mathfrak{A}\) sich ins Unendliche entfernt, so dass alle Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) desselben unter sich parallel werden. Daher kann man umgekehrt irgend ein System von Parallelebenen als einen Ebenenbüschel betrachten, dessen Axe unendlich entfernt ist. Bei einem solchen Ebenenbüschel wird irgend eine schneidende Ebene \(\mathrm{B}\) einen ebenen Strahlbüschel hervorbringen (II), dessen Strahlen ebenfalls parallel sind.

\SecKey{I19-s28}28. Die Geraden und die ebenen Strahlbüschel, welche mit einem und demselben Ebenenbüschel \(\mathfrak{A}\) perspectivisch sind (\Go{or-I19-s27}{§ 27}), haben unter einander folgende Beziehungen:

Je zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in demselben Ebenenbüschel \(\mathfrak{A}\) liegen, d. h., die entstehen, wenn letzterer von irgend zwei Ebenen \(\mathrm{B}\), \(\mathrm{B}_{1}\) geschnitten wird, sind in Betracht der Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\ldots\), die beziehlich in den Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) des Ebenenbüschels \(\mathfrak{A}\) liegen, projectivisch, und zwar kann man sagen, sie liegen perspectivisch. Denn wird die Durchschnittslinie der beiden Ebenen \(\mathrm{B}\), \(\mathrm{B}_{1}\) durch \(\mathrm{A}\) bezeichnet, so werden, wie sich aus der Anschauung ergiebt, alle Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\ldots\) der Strahlbüschel \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) sich auf der Geraden \(\mathrm{A}\) schneiden, und heissen diese Durchschnittspuncte, wie gehörig, \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), so sind einerseits \(\mathfrak{B}\) und \(\mathrm{A}\) in Ansehung der Elemente \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), und andererseits \(\mathfrak{B}_{1}\) und \(\mathrm{A}\) in Ansehung der Elemente \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) projectivisch (\Go{or-I19-s2}{§ 2}), folglich sind auch \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) in Hinsicht der Elemente \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) projectivisch, und zwar, da die Durchschnitte der entsprechenden Strahlen auf einer Geraden, nämlich auf \(\mathrm{A}\), liegen, so soll ihre Lage, obgleich sie sich nicht in \Sp{einer} Ebene befinden, \Sp{perspectivisch} heissen, und jene Gerade \(\mathrm{A}\) soll ihr \Sp{perspectivischer Durchschnitt} und die Axe \(\mathfrak{A}\) des Ebenenbüschels ihre \Sp{Projectionsaxe} genannt werden. Wird also von zwei projectivischen ebenen Strahlbüscheln, die in einer Ebene perspectivisch liegen, (wie etwa \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) \Go{or-fig-I19.10}{Fig. 10}) der \NFolio{S1}{309}eine um den perspectivischen Durchschnitt \(\mathrm{A}\) herumbewegt, so bleiben die Strahlbüschel fortwährend perspectivisch, und liegen, sobald sie sich nicht mehr in einer Ebene befinden, in einem Ebenenbüschel \(\mathfrak{A}\), welcher durch sie bestimmt wird.

Wenn insbesondere die Ebenen \(\mathrm{B}\), \(\mathrm{B}_{1}\) der Axe \(\mathfrak{A}\) des Ebenenbüschels in einem und demselben Puncte begegnen, so dass also die ebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) concentrisch sind, so geht auch der perspectivische Durchschnitt \(\mathrm{A}\) durch ihren gemeinschaftlichen Mittelpunct, und zwar sind in ihm (in \(\mathrm{A}\)) zwei entsprechende Strahlen vereinigt. Und also auch umgekehrt: Werden zwei projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) beliebig concentrisch gelegt, ohne dass sie in \Sp{einer} Ebene liegen, aber so, dass zwei entsprechende Strahlen zusammenfallen, so sind sie perspectivisch, nämlich sie liegen in einem und demselben Ebenenbüschel \(\mathfrak{A}\), der durch sie bestimmt wird, und der gemeinschaftliche Strahl ist als ihr perspectivischer Durchschnitt anzusehen.

Nun folgt ferner, dass irgend ein ebener Strahlbüschel \(\mathfrak{B}\) und irgend eine Gerade \(\mathrm{A}\) (die nicht in der Ebene \(\mathrm{B}\) liegt), die in demselben Ebenenbüschel \(\mathfrak{A}\) liegen, in Ansehung der Elemente \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) projectivisch sind. Denn denkt man sich irgend eine Ebene \(\mathrm{B}_{1}\) durch \(\mathrm{A}\), so bringt sie (im Ebenenbüschel \(\mathfrak{A}\)) einen ebenen Strahlbüschel \(\mathfrak{B}_{1}\) hervor, der, wie man sieht, mit \(\mathrm{A}\) in Ansehung der Elemente \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) projectivisch ist, und da er, zufolge vorstehender Betrachtung, auch mit \(\mathfrak{B}\) projectivisch ist, so sind folglich auch \(\mathfrak{B}\) und \(\mathrm{A}\) projectivisch (\Go{or-I19-s11}{§ 11}, II), wie behauptet worden.

Daher sind ferner je zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die in demselben Ebenenbüschel \(\mathfrak{A}\) liegen, in Ansehung der entsprechenden Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) projectivisch. Denn sie sind beide mit dem ebenen Strahlbüschel \(\mathfrak{B}\), mithin auch unter sich projectivisch. Schneiden die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) einander, so sind sie perspectivisch, nämlich ihr Projectionspunct liegt in der Axe des Ebenenbüschels \(\mathfrak{A}\), er ist der Durchschnitt dieser Axe und der Ebene, in welcher alsdann die Geraden liegen.

Das Ergebniss der vorstehenden Betrachtungen besteht also in folgenden Eigenschaften:

I. „\Sp{Je zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einem und demselben Ebenenbüschel \(\mathfrak{A}\) liegen, sind perspectivisch, und zwar ist der Durchschnitt ihrer Ebenen ihr perspectivischer Durchschnitt.}“ Und umgekehrt: „\Sp{Haben zwei projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) einen perspectivischen Durchschnitt \(\mathrm{A}\),} d. h., \Sp{sind sie perspectivisch, so liegen sie in einem Ebenenbüschel \(\mathfrak{A}\), der durch sie bestimmt wird, oder insbesondere in einer Ebene; wird nämlich der eine um \(\mathrm{A}\) herumbewegt, so bleiben sie stets in irgend einem Ebenenbüschel, und fallen endlich die Ebenen} \NFolio{S1}{310}\Sp{beider Strahlbüschel auf einander, so vereinigen sich alle Ebenen des Ebenenbüschels mit ihnen.}“ „\Sp{Liegen die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) im Ebenenbüschel \(\mathfrak{A}\) insbesondere concentrisch, so sind im perspectivischen Durchschnitt \(\mathrm{A}\), der dann durch den gemeinschaftlichen Mittelpunct geht, zwei entsprechende Strahlen vereinigt, und umgekehrt, sind bei zwei projectivischen ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die nicht in einerlei Ebene liegen, die Mittelpuncte und zwei entsprechende Strahlen vereinigt, so liegen sie in einem Ebenenbüschel \(\mathfrak{A}\), dessen Axe \(\mathfrak{A}\) natürlicherweise durch den gemeinsamen Mittelpunct geht, und der gemeinschaftliche Strahl ist als perspectivischer Durchschnitt der Strahlbüschel anzusehen.}“

II. „\Sp{Jede Gerade \(\mathrm{A}\) und jeder ebene Strahlbüschel \(\mathfrak{B}\), die in einem und demselben Ebenenbüschel \(\mathfrak{A}\) liegen, sind projectivisch.}“

III. „\Sp{Je zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die in einem und demselben Ebenenbüschel \(\mathfrak{A}\) liegen, sind projectivisch, und wenn sie sich schneiden, so sind sie perspectivisch, und ihr Projectionspunct liegt in der Axe \(\mathfrak{A}\) des Ebenenbüschels.}“

In Hinsicht ähnlicher Geraden und in Hinsicht gleicher ebener Strahlbüschel finden insbesondere folgende Eigenschaften statt:

IV. „\Sp{Alle Geraden, die in demselben Ebenenbüschel \(\mathfrak{A}\) liegen und mit einer und derselben Ebene desselben parallel gehen, sind projectivisch ähnlich.}“ Und umgekehrt: „\Sp{Alle Geraden, die in demselben Ebenenbüschel liegen und ähnlich sind, sind mit einer und derselben Ebene desselben parallel.}“ Denn da jede Ebene des Ebenenbüschels durch entsprechende Puncte der Geraden geht, so werden, da die Geraden mit derselben Ebene parallel sind, ihre unendlich entfernten Puncte sich entsprechen (\Go{or-I19-s27}{§ 27}, I), und daher folgt ihre Aehnlichkeit (\Go{or-I19-s13}{§ 13}, I, a). Wenn insbesondere der Ebenenbüschel \(\mathfrak{A}\) aus Parallelebenen besteht, wenn seine Axe unendlich entfernt ist (\Go{or-I19-s27}{§ 27}, IV), so sind alle Geraden, die in einem solchen Ebenenbüschel liegen, \Sp{projectivisch ähnlich}, und diejenigen Geraden, die unter gleichen Winkeln zu den Ebenen geneigt sind, sind \Sp{projectivisch gleich}.

V. „\Sp{Ebene Strahlbüschel, die in demselben Ebenenbüschel liegen, sind projectivisch gleich, wenn entweder}

1) \Sp{ihre Ebenen parallel sind, oder}

2) \Sp{wenn diejenige Ebene, welche den durch die Ebenen der Strahlbüschel gebildeten Flächenwinkel hälftet, zu der Axe \(\mathfrak{A}\) des Ebenenbüschels senkrecht ist;}

\noindent \Sp{und auch umgekehrt.}“ Die Wahrheit dieses Satzes ist leicht zu erweisen, nämlich im ersten Falle (1) sind offenbar je zwei entsprechende \NFolio{S1}{311}Strahlen der Strahlbüschel parallel, und folglich je zwei entsprechende Winkel gleich, u. s. w.

\SecKey{I19-s29}29. Da die Flächenwinkel des Ebenenbüschels \(\mathfrak{A}\) durch irgend einen ebenen Strahlbüschel \(\mathfrak{B}_{1}\), dessen Ebene zu der Axe \(\mathfrak{A}\) desselben senkrecht ist, dargestellt werden (\Go{or-I19-s27}{§ 27}, II, 3), und da dieser Strahlbüschel \(\mathfrak{B}_{1}\) mit jedem anderen Strahlbüschel \(\mathfrak{B}\), oder mit jeder Geraden \(\mathrm{A}\), die in dem Ebenenbüschel \(\mathfrak{A}\) liegt, projectivisch ist (\Go{or-I19-s28}{§ 28}), so hat man zwischen irgend viermal drei entsprechenden Elementen der drei projectivischen Gebilde \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathrm{A}\), etwa zwischen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\); \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) folgende Bedingungen (\Go{or-I19-s4}{§ 4} und \Go{or-I19-s10}{§ 10}):
\[\left\{\begin{aligned} \frac{\sin(\alpha\gamma)}{\sin(\beta\gamma)} : \frac{\sin(\alpha\delta)}{\sin(\beta\delta)} &= \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})} : \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = \frac{\mathfrak{ac}}{\mathfrak{bc}} : \frac{\mathfrak{ad}}{\mathfrak{bd}}, \\ \frac{\sin(\alpha\beta)}{\sin(\gamma\beta)} : \frac{\sin(\alpha\delta)}{\sin(\gamma\delta)} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})} : \frac{\sin(\mathrm{ad})}{\sin(\mathrm{cd})} = \frac{\mathfrak{ab}}{\mathfrak{cb}} : \frac{\mathfrak{ad}}{\mathfrak{cd}}, \\ \frac{\sin(\alpha\beta)}{\sin(\delta\beta)} : \frac{\sin(\alpha\gamma)}{\sin(\delta\gamma)} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{db})} : \frac{\sin(\mathrm{ac})}{\sin(\mathrm{dc})} = \frac{\mathfrak{ab}}{\mathfrak{db}} : \frac{\mathfrak{ac}}{\mathfrak{dc}}. \end{aligned}\right. \tag*{I.}\]
Und umgekehrt:

II. „\Sp{Sind die Elemente zweier Gebilde \(\mathfrak{A}\) und \(\mathfrak{B}\), oder \(\mathfrak{A}\) und \(\mathrm{A}\), so einander entsprechend angenommen, dass zwischen je vier Elementenpaaren (bei gleicher Aufeinanderfolge der Elemente in den jedesmaligen zwei Gebilden (\Go{or-I19-s6}{§ 6}, \(\gamma\) oder \Go{or-I19-s10}{§ 10})\Sic{60} gleiche Doppelverhältnisse stattfinden, wie die vorstehenden, so sind die Gebilde projectivisch.}“

Daher folgt ferner:

III. „\Sp{Das ganze System der entsprechenden Elementenpaare zweier projectivischen Gebilde \(\mathfrak{A}\) und \(\mathfrak{B}\), oder \(\mathfrak{A}\) und \(\mathrm{A}\) ist bestimmt, sobald drei Paare gegeben sind} (\Go{or-I19-s6}{§ 6}, \(\alpha\)); \Sp{und, um eine projectivische Beziehung zwischen den Gebilden zu bestimmen, dürfen drei entsprechende Elementenpaare beliebig gewählt werden} (\Go{or-I19-s6}{§ 6}, \(\beta\)).“

Sollen, wenn bei \(\mathfrak{A}\) und \(\mathfrak{B}\), oder bei \(\mathfrak{A}\) und \(\mathrm{A}\) drei Paar entsprechender Elemente gegeben sind, andere entsprechende Elemente gefunden werden, so ist die Aufgabe leicht auf die obige (\Go{or-I19-s6}{§ 6} oder \Go{or-I19-s24}{§ 24}, III) zurückzuführen. Denn welche gegenseitige Lage die Gebilde auch haben mögen, so darf man nur einen ebenen Strahlbüschel \(\mathfrak{B}_{1}\) oder eine Gerade \(\mathrm{A}_{1}\) annehmen, die mit dem Ebenenbüschel \(\mathfrak{A}\) perspectivisch sind, und kann sofort zwischen \(\mathfrak{B}_{1}\) oder \(\mathrm{A}_{1}\) und den gegebenen Gebilden \(\mathfrak{B}\) oder \(\mathrm{A}\) die entsprechende Aufgabe lösen.

IV. „\Sp{Liegen zwei projectivische Gebilde \(\mathfrak{A}\) und \(\mathfrak{B}\), oder \(\mathfrak{A}\) und \(\mathrm{A}\) so, dass irgend drei Paar entsprechender Elemente zusammentreffen,} d. h., \Sp{dass drei Strahlen von \(\mathfrak{B}\), oder drei Puncte} \NFolio{S1}{312}\Sp{von \(\mathrm{A}\) in den ihnen entsprechenden drei Ebenen von \(\mathfrak{A}\) liegen, so liegen die jedesmaligen zwei Gebilde perspectivisch} (\Go{or-I19-s27}{§ 27}), \Sp{so dass je zwei entsprechende Elemente zusammentreffen.}“

\begin{Facing}
V. „\Sp{Befinden sich zwei projectivische Gebilde \(\mathfrak{A}\) und \(\mathrm{A}\) in beliebiger schiefer Lage, so treffen entweder zwei, oder ein, oder kein Paar entsprechender Elemente derselben zusammen, nämlich gerade so, wie bei den Gebilden \(\mathfrak{B}\) und \(\mathrm{A}\)} (\Go{or-I19-s16}{§ 16}, IV), \Sp{oder wie bei zwei auf einander gelegten projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\)} (\Go{or-I19-s16}{§ 16}, II).“ Denn denkt man sich mit der gegebenen Geraden \(\mathrm{A}\) eine andere Gerade \(\mathrm{A}_{1}\) vereinigt, die mit dem Ebenenbüschel \(\mathfrak{A}\) perspectivisch ist, so sind \(\mathrm{A}\) und \(\mathrm{A}_{1}\) projectivisch, woraus sofort die Richtigkeit der Aussage folgt. Die vereinigten entsprechenden Elementenpaare der Gebilde \(\mathfrak{A}\), \(\mathrm{A}\) werden demzufolge nach \Go{or-I19-s17}{§ 17} gefunden.

\Across
V. „\Sp{Befinden sich zwei projectivische Gebilde \(\mathfrak{A}\) und \(\mathfrak{B}\) in schiefer Lage, und liegt der Mittelpunct \(\mathfrak{B}\) in der Axe \(\mathfrak{A}\), so fallen entweder zwei, oder ein, oder kein Paar entsprechender Elemente derselben auf einander, nämlich gerade so, wie bei zwei projectivischen ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einer Ebene concentrisch liegen} (\Go{or-I19-s16}{§ 16}, II).“ Denn denkt man sich in der Ebene des gegebenen Strahlbüschels \(\mathfrak{B}\) einen anderen \(\mathfrak{B}_{1}\), welcher mit ihm concentrisch und mit \(\mathfrak{A}\) perspectivisch ist, so sind \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) projectivisch, woraus sofort die genannten Eigenschaften folgen. Die vereinigten entsprechenden Elementenpaare der Gebilde \(\mathfrak{A}\), \(\mathfrak{B}\) werden demzufolge nach \Go{or-I19-s17}{§ 17} gefunden.

\end{Facing}

Mit Rücksicht auf \Go{or-I19-s8}{§ 8} und \Go{or-I19-s12}{§ 12}, II folgt insbesondere ferner (\Go{or-I19-s28}{§ 28}, I, II, III):

VI. „\Sp{Schneiden irgend vier Ebenen des Ebenenbüschels \(\mathfrak{A}\), etwa die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), entweder irgend eine Gerade \(\mathrm{A}\) in vier harmonischen Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), oder irgend eine Ebene \(\mathrm{B}\) in vier harmonischen Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), so schneiden sie auch jede andere Gerade \(\mathrm{A}_{1}\) in vier harmonischen Puncten \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), und jede andere Ebene \(\mathrm{B}_{1}\) in vier harmonischen Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\).}“

Unter diesen Umständen sollen die vier Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) „\Sp{harmonische Ebenen}“ heissen, und zwar sollen auf dieselbe Weise, wie bei harmonischen Puncten und harmonischen Strahlen (\Go{or-I19-s8}{§ 8}, I), je zwei nicht nach einander folgende Ebenen „\Sp{zugeordnete harmonische Ebenen}“ heissen. Alsdann lassen sich fast alle Eigenschaften, die daselbst (\Go{or-I19-s8}{§ 8}) von vier harmonischen Strahlen entwickelt wurden, wörtlich auf vier harmonische Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) übertragen. Ferner sind die letzten Sätze in \Go{or-I19-s12}{§ 12}, II zu übertragen, nämlich wie folgt:

\NFolio{S1}{313}VII. „\Sp{Sind in einem Ebenenbüschel \(\mathfrak{A}\) vier harmonische Ebenen, und in einer Geraden \(\mathrm{A}\) vier harmonische Puncte, oder in einem ebenen Strahlbüschel \(\mathfrak{B}\) vier harmonische Strahlen gegegeben\Sic{61}, so sind die Gebilde \(\mathfrak{A}\) und \(\mathrm{A}\), oder \(\mathfrak{A}\) und \(\mathfrak{B}\) in Ansehung der gegebenen Elemente auf acht verschiedene Arten projectivisch, nämlich man kann jedes Paar zugeordneter harmonischer Elemente des einen Gebildes, sowohl dem einen als dem anderen Paar zugeordneter harmonischer Elemente des anderen Gebildes entsprechend annehmen.}“

Es folgt weiter:

\begin{Facing}
VIII. „\Sp{Werden drei Ebenen (\(\alpha\), \(\beta\), \(\gamma\)) eines Ebenenbüschels \(\mathfrak{A}\) durch irgend eine Gerade \(\mathrm{A}\) oder durch irgend eine Ebene \(\mathrm{B}\) geschnitten, so ist der Ort desjenigen Punctes \(\mathfrak{d}\) oder Strahles \(\mathrm{d}\), der zu den drei Durchschnittspuncten (\(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) oder Durchschnittsstrahlen (\(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\)) der vierte harmonische Punct oder Strahl ist, eine bestimmte vierte Ebene \(\delta\) des Ebenenbüschels \(\mathfrak{A}\), nämlich die vierte harmonische Ebene zu den drei gegebenen Ebenen.}“

\Across
VIII. „\Sp{Gehen durch drei gegebene Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) einer Geraden \(\mathrm{A}\) drei Ebenen (\(\alpha\), \(\beta\), \(\gamma\)) eines Ebenenbüschels \(\mathfrak{A}\) oder drei Strahlen (\(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\)) eines ebenen Strahlbüschels \(\mathfrak{B}\), so geht die zu den drei Ebenen gehörige vierte harmonische Ebene \(\delta\), oder der zu den drei Strahlen gehörige vierte harmonische Strahl \(\mathrm{d}\) durch einen bestimmten vierten Punct \(\mathfrak{d}\) der Geraden \(\mathrm{A}\), nämlich durch den vierten harmonischen Punct zu den drei gegebenen Puncten.}“

\end{Facing}

Aus diesen letzteren Sätzen, verbunden mit \Go{or-I19-s20}{§ 20}, IV, folgt ferner:

\begin{Facing}
IX. „\Sp{Sind \(\alpha\), \(\beta\), \(\gamma\) irgend drei Ebenen eines Ebenenbüschels \(\mathfrak{A}\), und nimmt man in der einen, etwa in \(\beta\), irgend einen Punct \(\mathfrak{b}\) an, zieht aus ihm zwei beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die den zwei übrigen Ebenen \(\alpha\), \(\gamma\) in den Punctepaaren \(\mathfrak{a}\) und \(\mathfrak{c}\), \(\mathfrak{a}_{1}\) und \(\mathfrak{c}_{1}\) begegnen werden, und verbindet diese Punctepaare wechselseitig durch Gerade (\(\mathfrak{ac}_{1}\), \(\mathfrak{ca}_{1}\)), so ist der Ort des Durchschnitts \(\mathfrak{d}\) der letzteren eine bestimmte} \NFolio{S1}{314}\Sp{vierte Ebene \(\delta\) des Ebenenbüschels, die nämlich zu jenen drei Ebenen die vierte, und zwar der \(\beta\) zugeordnete, harmonische Ebene ist.}“

\Across
IX. „\Sp{Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) irgend drei Puncte einer Geraden \(\mathrm{A}\), und legt man durch den einen, etwa durch \(\mathfrak{b}\), irgend eine Ebene \(\beta\), nimmt in dieser zwei beliebige Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) an, die mit den zwei übrigen Puncten \(\mathfrak{a}\), \(\mathfrak{c}\) die Ebenenpaare \(\alpha\) und \(\gamma\), \(\alpha_{1}\) und \(\gamma_{1}\) bestimmen, und legt durch die zwei Durchschnittslinien, in denen diese Ebenenpaare sich wechselseitig (\(\alpha\gamma_{1}\), \(\gamma\alpha_{1}\)) schneiden, eine Ebene, so geht diese stets durch einen} \NFolioR{S1}{314}\Sp{bestimmten vierten Punct \(\mathfrak{d}\) der Geraden \(\mathrm{A}\), der zu \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) der vierte, und zwar dem \(\mathfrak{b}\) zugeordnete, harmonische Punct ist.}“

\end{Facing}

Aus diesen Sätzen folgert man nach \Name{Carnot} weiter:

\begin{Facing}
X. „\Sp{Haben irgend zwei dreiseitige Pyramiden \(\mathfrak{baa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{bcc}_{1}\mathfrak{c}_{2}\), einen gemeinschaftlichen Körperwinkel \(\mathfrak{b}\), so finden zwischen ihren übrigen Elementen folgende Umstände statt: heissen die Ebenen, in denen die Grundflächen \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{cc}_{1}\mathfrak{c}_{2}\) liegen, \(\alpha\), \(\gamma\), heisst der durch diese bestimmte Ebenenbüschel \(\mathfrak{A}\), und die durch die Spitze \(\mathfrak{b}\) gehende Ebene des letzteren \(\beta\), so werden die Durchschnittspuncte der Diagonalen der drei Vierecke \(\mathfrak{aa}_{1}\mathfrak{cc}_{1}\), \(\mathfrak{aa}_{2}\mathfrak{cc}_{2}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\mathfrak{c}_{1}\mathfrak{c}_{2}\), die sich in den Seitenebenen des Körperwinkels \(\mathfrak{b}\) befinden, in einer vierten Ebene \(\delta\) des Ebenenbüschels \(\mathfrak{A}\) liegen, und zwar sind \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) vier harmonische Ebenen, und es sind \(\alpha\) und \(\gamma\), \(\beta\) und \(\delta\) einander zugeordnet.}“

\Across
X. „\Sp{Haben irgend zwei dreiseitige Pyramiden \(\beta\alpha\alpha_{1}\alpha_{2}\), \(\beta\gamma\gamma_{1}\gamma_{2}\) eine gemeinschaftliche Grundfläche \(\beta\), so finden zwischen ihren übrigen Elementen folgende Umstände statt: heissen die Spitzen der Pyramiden \(\mathfrak{a}\), \(\mathfrak{c}\), heisst die durch diese Spitzen gehende Gerade \(\mathrm{A}\), und der Punct, in welchem diese der Ebene der Grundfläche \(\beta\) begegnet \(\mathfrak{b}\), so gehen die drei Ebenen, welche in den drei vierflächigen Körperwinkeln \(\alpha\alpha_{1}\gamma\gamma_{1}\), \(\alpha\alpha_{2}\gamma\gamma_{2}\), \(\alpha_{1}\alpha_{2}\gamma_{1}\gamma_{2}\) durch diejenigen gegenüberstehenden Kanten gelegt werden, in denen die ungleichnamigen Ebenen (\(\alpha\), \(\gamma_{1}\), und \(\alpha_{1}\), \(\gamma\); \(\alpha\), \(\gamma_{2}\) und \(\alpha_{2}\), \(\gamma\); \(\alpha_{1}\), \(\gamma_{2}\) und \(\alpha_{2}\), \(\gamma_{1}\)) sich schneiden, durch einen vierten Punct \(\mathfrak{d}\) der Geraden \(\mathrm{A}\), und zwar sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) vier harmonische Puncte.}“

\end{Facing}

Weitere Folgerungen, deren hier noch viele möglich sind, werden gegenwärtig übergangen; im zweiten Hefte werden einige davon, bei Gelegenheit zweckmässiger Anwendung, nachgeholt werden.

\Head{\HeadMark{I19-h1656}{Ebenenbüschel unter sich}Ebenenbüschel unter sich.}
\SecKey{I19-s30}30. Bisher befand sich unter den Gebilden, die betrachtet wurden, nur ein einziger Ebenenbüschel, nun aber sollen mehrere zugleich berücksichtigt werden, und zwar sollen sie, auf ähnliche Weise, wie früher die anderen Gebilde, auf einander bezogen und die aus dieser Beziehung entspringenden Eigenschaften untersucht werden.

\NFolio{S1}{315}Zwei Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), die entweder mit einer und derselben Geraden \(\mathrm{A}\), oder mit einem und demselben ebenen Strahlbüschel \(\mathfrak{B}\) projectivisch sind (\Go{or-I19-s27}{§ 27}, III), sollen auch unter sich „\Sp{projectivisch}“ heissen.

Zufolge dieser Erklärung, mit Bezug auf die obigen Sätze (\Go{or-I19-s29}{§ 29}), finden zwischen den entsprechenden Elementen projectivischer Ebenenbüschel nachstehende Gesetze statt:

I. Je vier entsprechende Elementenpaare zweier projectivischer Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), etwa die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) und \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\delta_{1}\), erfüllen folgende Bedingungen (\Go{or-I19-s29}{§ 29}, I):
\[\begin{aligned} \frac{\sin(\alpha\gamma)}{\sin(\beta\gamma)} : \frac{\sin(\alpha\delta)}{\sin(\beta\delta)} &= \frac{\sin(\alpha_{1}\gamma_{1})}{\sin(\beta_{1}\gamma_{1})} : \frac{\sin(\alpha_{1}\delta_{1})}{\sin(\beta_{1}\delta_{1})}, \\ \frac{\sin(\alpha\beta)}{\sin(\gamma\beta)} : \frac{\sin(\alpha\delta)}{\sin(\gamma\delta)} &= \frac{\sin(\alpha_{1}\beta_{1})}{\sin(\gamma_{1}\beta_{1})} : \frac{\sin(\alpha_{1}\delta_{1})}{\sin(\gamma_{1}\delta_{1})}, \\ \frac{\sin(\alpha\beta)}{\sin(\delta\beta)} : \frac{\sin(\alpha\gamma)}{\sin(\delta\gamma)} &= \frac{\sin(\alpha_{1}\beta_{1})}{\sin(\delta_{1}\beta_{1})} : \frac{\sin(\alpha_{1}\gamma_{1})}{\sin(\delta_{1}\gamma_{1})}. \end{aligned}\]

II. Und umgekehrt:

„\Sp{Sind die Ebenen zweier Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) so einander entsprechend angenommen, dass zwischen je vier Paaren gleiche Doppelverhältnisse stattfinden, wie die vorstehenden, wobei die Aufeinanderfolge der Ebenen in beiden Ebenenbüscheln nothwendiger Weise übereinstimmend sein muss} (\Go{or-I19-s10}{§ 10}), \Sp{so sind die Ebenenbüschel projectivisch.}“

III. Ferner folgt:

„\Sp{Das ganze System der entsprechenden Ebenenpaare zweier projectivischer Ebenenbüschel ist bestimmt, wenn irgend drei Paare gegeben sind} (\Go{or-I19-s29}{§ 29}, III); \Sp{und will man zwei Ebenenbüschel auf einander projectivisch beziehen, so können drei Paar entsprechender Ebenen beliebig angenommen werden.}“

IV. „\Sp{Bei zwei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) entsprechen vier harmonischen Ebenen des einen auch vier harmonische Ebenen des anderen Ebenenbüschels} (\Go{or-I19-s29}{§ 29}, IV).“

V. Es folgt weiter (\Go{or-I19-s11}{§ 11}, II):

„\Sp{Wenn von mehreren Gebilden --- Gerade, ebene Strahlbüschel und Ebenenbüschel ---, in irgend einer Ordnung genommen, der Reihe nach jedes mit dem darauf folgenden projectivisch ist, so ist jedes mit jedem projectivisch.}“

VI. Da man die Flächenwinkel zweier projectivischen Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) durch zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) darstellen kann (\Go{or-I19-s27}{§ 27}, II, 3), und da letztere unter sich projectivisch (V) sind, weil sie es mit jenen, und jene unter sich es sind, so folgt ferner (\Go{or-I19-s9}{§ 9}, II):

\NFolio{S1}{316}„\Sp{In zwei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) befinden sich im Allgemeinen nur zwei entsprechende rechte Flächenwinkel (\(\sigma\tau\)), (\(\sigma_{1}\tau_{1}\)).}“

Diese Ebenenpaare \(\sigma\) und \(\sigma_{1}\), \(\tau\) und \(\tau_{1}\) haben ferner die nachstehende Eigenthümlichkeit (\Go{or-I19-s12}{§ 12}, I):
\[\operatorname{tg}(\alpha\sigma).\operatorname{tg}(\alpha_{1}\tau_{1}) = \operatorname{tg}(\beta\sigma).\operatorname{tg}(\beta_{1}\tau_{1})\]
und
\[\operatorname{tg}(\alpha\tau).\operatorname{tg}(\alpha_{1}\sigma_{1}) = \operatorname{tg}(\beta\tau).\operatorname{tg}(\beta_{1}\sigma_{1});\]
das heisst: „\Sp{Bei zwei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) ist das Product aus den Tangenten der Winkel, welche irgend zwei entsprechende Ebenen (\(\alpha\) und \(\alpha_{1}\), oder \(\beta\) und \(\beta_{1}\)) mit den ungleichnamigen Seitenflächen (mit \(\sigma\) und \(\tau_{1}\), oder \(\sigma_{1}\) und \(\tau\)) der entsprechenden rechten Flächenwinkel einschliessen, von unveränderlichem Werth.}“

\SecKey{I19-s31}31. In Hinsicht der gegenseitigen Lage zweier projectivischen Ebenenbüschel finden ähnliche Fälle und Umstände statt, wie bei den früher betrachteten Gebilden, nämlich folgende:

I. Zwei projectivische Ebenenbüschel sollen, oder ihre Lage soll „\Sp{perspectivisch}“ heissen, wenn die Durchschnittslinien der entsprechenden Ebenenpaare einen ebenen Strahlbüschel bilden. Um sich von der Möglichkeit dieser Lage zu überzeugen, denke man sich einen beliebigen ebenen Strahlbüschel \(\mathfrak{B}\), lege durch dessen Mittelpunct \(\mathfrak{B}\) irgend zwei Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) (die nicht in der Ebene \(\mathfrak{B}\Sic{62}\) liegen), so sind die Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), in Ansehung der Ebenenpaare, welche durch denselben Strahl des Strahlbüschels \(\mathfrak{B}\) gehen, projectivisch (\Go{or-I19-s30}{§ 30}), und der Erklärung gemäss liegen sie \Sp{perspectivisch}.

Ferner soll der Strahlbüschel \(\mathfrak{B}\), oder dessen Ebene \(\mathrm{B}\), der „\Sp{perspectivische Durchschnitt}“ der Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) heissen. Insbesondere kann der Strahlbüschel \(\mathfrak{B}\) aus einem System von Parallelstrahlen bestehen, und dann sind auch die Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) denselben, also auch der Ebene \(\mathrm{B}\), parallel.

Als ein wesentlicher Umstand bei der perspectivischen Lage ist noch der zu bemerken, dass offenbar zwei entsprechende Ebenen, etwa \(\varepsilon\), \(\varepsilon_{1}\), auf einander fallen (\Go{or-I19-s9}{§ 9}, II), nämlich in derjenigen Ebene, in welcher die beiden Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) der Ebenenbüschel liegen. Dieser Umstand dient umgekehrt als Merkmal oder als Bedingung für die perspectivische Lage der beiden Ebenenbüschel; nämlich man erkennt diese Lage vornehmlich an folgenden zwei Merkmalen:

„\Sp{Zwei projectivische Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) liegen allemal perspectivisch, wenn entweder:}

1) \Sp{irgend zwei entsprechende Ebenen \(\varepsilon\), \(\varepsilon_{1}\) auf einander fallen, oder wenn}

\NFolio{S1}{317}2) \Sp{die drei Durchschnittslinien von irgend drei entsprechenden Ebenenpaaren in einer und derselben Ebene liegen.}“

Die Richtigkeit dieser Aussagen ist durch Hülfe früherer Sätze leicht zu erweisen. Denn im ersten Falle (1) liegen die Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in der den Ebenenbüscheln gemeinschaftlichen Ebene \(\varepsilon\varepsilon_{1}\), und müssen folglich einander in irgend einem Puncte \(\mathfrak{B}\) schneiden, oder insbesondere parallel sein. Daher muss ferner der Durchschnitt je zweier entsprechenden Ebenen durch den Punct \(\mathfrak{B}\) gehen, weil offenbar beide Ebenen durch denselben gehen. Legt man nun durch zwei solche Durchschnitte, etwa durch \(\mathrm{a}\), \(\mathrm{b}\), d. h. durch die Durchschnitte der entsprechenden Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), eine Ebene \(\mathrm{B}\), so wird diese der Ebene \(\varepsilon\varepsilon_{1}\) in einem bestimmten Strahl \(\mathrm{ee}_{1}\) begegnen und die Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in zwei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) schneiden, welche projectivisch sind, und zwar, da sie die drei Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{ee}_{1}\), als sich selbst entsprechende Strahlen, gemein haben, projectivisch gleich sind und sich decken, so dass folglich alle übrigen Durchschnitte entsprechender Ebenenpaare in der genannten Ebene \(\mathrm{B}\) liegen. Sind insbesondere die Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) parallel, so ist auch die Ebene \(\mathrm{B}\) mit ihnen parallel. Im anderen Falle (2) muss die Ebene, in welcher die drei Durchschnittslinien liegen, die Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in zwei ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) schneiden, die projectivisch gleich sind und sich decken, weil sie die drei genannten Strahlen gemein haben und durch dieselben bestimmt werden, woraus denn folgt, dass die Durchschnittslinie von je zwei entsprechenden Ebenen in jene Ebene \(\mathrm{BB}_{1}\) fallen muss.

Sind insbesondere die Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) gleich, d. h., sind je zwei entsprechende Flächenwinkel derselben einander gleich, so giebt sich diese Eigenschaft bei der perspectivischen Lage der Gebilde durch folgende Umstände kund, nämlich entweder:

a) hälftet der perspectivische Durchschnitt \(\mathrm{B}\) den von den Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) eingeschlossenen Winkel und steht auf dessen Ebene senkrecht, oder

b) ist der perspectivische Durchschnitt \(\mathrm{B}\) unendlich weit entfernt, so dass je zwei entsprechende Ebenen der Ebenenbüschel parallel sind,

\noindent und umgekehrt, durch jeden dieser Umstände ist die Gleichheit der Ebenenbüschel bedingt. Sind im ersten Falle (a) insbesondere die Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) parallel, so liegen sie auf entgegengesetzten Seiten des perspectivischen Durchschnitts \(\mathrm{B}\) und sind gleich weit von ihm entfernt.

II. Ist die Lage der Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) nicht perspectivisch (I), so soll sie „\Sp{schief}“ heissen. Zwei projectivische Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) befinden sich allemal in \Sp{schiefer} Lage, wenn entweder (I):

1) ihre Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) nicht in einer Ebene liegen, oder

2) wenn drei Durchschnittslinien von irgend drei entsprechenden Ebenenpaaren nicht in einer Ebene liegen, oder

\NFolio{S1}{318}3) wenn ihre Axen in einer Ebene liegen, in der aber nicht zwei entsprechende Ebenen (\(\varepsilon\), \(\varepsilon_{1}\)) vereinigt sind.

Im Allgemeinen sind bei der schiefen Lage zweier projectivischen Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) folgende zwei Hauptfälle zu unterscheiden, nämlich entweder liegen ihre Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\)

a) in einer Ebene, oder

b) nicht in einer Ebene.

Im Falle (a) müssen nothwendiger Weise die Axen sich in einem Puncte schneiden, der \(\mathfrak{D}\) heissen mag, und da jede Ebene durch denselben geht, so geht folglich auch die Durchschnittslinie von je zwei entsprechenden Ebenen durch denselben. Insbesondere können die Axen sammt den genannten Durchschnittslinien parallel sein.

Im Falle (b) gehen die Durchschnittslinien der entsprechenden Ebenenpaare nicht mehr durch einen und denselben Punct, wohl aber schneidet jede die beiden Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), und alle sind einem gemeinsamen Gesetze unterworfen, welches im dritten Kapitel näher untersucht werden soll.

Die Aufgabe: „\Sp{Wenn bei zwei schiefliegenden projectivischen Ebenenbüscheln drei Paar entsprechender Ebenen gegeben sind, andere entsprechende Ebenenpaare zu finden, oder mit anderen Worten, die Ebenenbüschel schief auf einander zu projiciren,}“ ist in beiden Fällen (a, b) leicht zu lösen, nämlich dadurch, dass man Gerade oder ebene Strahlbüschel zu Hülfe nimmt und sofort auf ähnliche Weise verfährt, wie in \Go{or-I19-s24}{§ 24}, III. Im Falle (b) bedarf man nur einer einzigen Geraden als Hülfslinie, die nämlich drei Durchschnittslinien von irgend drei entsprechenden Ebenenpaaren schneidet (\Go{or-I19-s51}{§ 51}).

Ferner ist die Aufgabe: „\Sp{Zwei schiefliegende projectivische Ebenenbüschel in perspectivische Lage zu bringen;}“ zufolge der mit der perspectivischen Lage verbundenen Umstände (I) leicht zu lösen.

III. Zwei projectivische Ebenenbüschel können endlich auch so liegen, dass man ihre Lage sowohl für \Sp{perspectivisch} als \Sp{schief} halten kann, wenn nämlich ihre Axen zusammenfallen (vergl. \Go{or-I19-s16}{§ 16}). In diesem Falle finden ganz ähnliche Umstände statt, wie bei zwei auf einander gelegten projectivischen Geraden, oder bei zwei in einer Ebene liegenden concentrischen projectivischen ebenen Strahlbüscheln (\Go{or-I19-s16}{§ 16}, III); denn schneidet man z. B. die gegebenen Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) mit irgend einer Ebene, so entstehen zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), welche die angegebenen Bedingungen erfüllen. Daher werden bei den Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) im Allgemeinen zwei Paar entsprechende Ebenen auf einander fallen, u. s. w. Und daher wird man diese vereinigten entsprechenden Ebenenpaare nach \Go{or-I19-s17}{§ 17} leicht finden.

\NFolio{S1}{319}\Head{\HeadMark{I19-h1695}{Sätze und Porismen durch Zusammenstellung projectivischer Gebilde}Sätze und Porismen durch Zusammenstellung projectivischer Gebilde.}
\SecKey{I19-s32}32. Durch die bisherigen Betrachtungen sind die Fundamentalsätze über projectivische Gerade, ebene Strahlbüschel und Ebenenbüschel im Raume entwickelt worden. Die weitere Betrachtung könnte sich nun mit verschiedenen Verbindungen und Zusammenstellungen der genannten Gebilde beschäftigen, wobei die gefundenen Sätze durch Wiederholung und Verbindung zu zusammengesetzteren Sätzen führen würden, auf ähnliche Weise, wie im ersten Kapitel von \Go{or-I19-s19}{§ 19} bis zu Ende. Allein ich werde mich hier nur auf einige wenige Verbindungen beschränken und am Schlusse in zwei Anmerkungen zwei Reihen von leicht auszuführenden Betrachtungen kurz andeuten.

Den obigen, in \Go{or-I19-s22}{§ 22} aufgestellten Sätzen entsprechen hier folgende, von deren Richtigkeit man sich mittelst vorhergehender erwiesener Eigenschaften leicht überzeugen wird.

\begin{Facing}
I. „\Sp{Wenn von \(\mathrm{n}\) Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), die durch denselben Punct gehen (aber sonst beliebig liegen), der Reihe nach jede mit der darauf folgenden projectivisch ist und mit ihr perspectivisch liegt, so sind je zwei projectivisch und liegen perspectivisch.}“

\Across
I. „\Sp{Wenn von \(\mathrm{n}\) Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\), deren Axen in derselben Ebene liegen, der Reihe nach jeder mit dem darauf folgenden projectivisch ist und mit ihm perspectivisch liegt, so sind je zwei projectivisch und liegen perspectivisch.}“

\end{Facing}

\begin{Facing}
II. „\Sp{Wenn drei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) durch denselben Punct gehen, und wenn darin drei entsprechende Puncte (\(\mathfrak{e}\), \(\mathfrak{e}_{1}\), \(\mathfrak{e}_{2}\)) vereinigt sind, so dass je zwei Gerade perspectivisch liegen, so liegen die drei Projectionspuncte (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\)), die ihnen, paarweise genommen, zugehören, in einer Geraden \(\mathfrak{A}\), oder so sind sie mit einem bestimmten Ebenenbüschel \(\mathfrak{A}\) perspectivisch} (\Go{or-I19-s27}{§ 27}, III), d. h. \Sp{die Ebenen \(\alpha\), \(\beta\), \(\ldots\), welche durch je drei entsprechende Puncte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\); \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\); \(\ldots\) der Geraden bestimmt} \NFolio{S1}{320}\Sp{werden, bilden einen Ebenenbüschel \(\mathfrak{A}\).}“

III. „\Sp{Wenn vier projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) sich in einem Puncte schneiden, und wenn alle unter einander perspectivisch sind, so liegen von den ihnen zugehörigen sechs Projectionspuncten viermal drei in einer Geraden, und folglich liegen alle sechs in einer Ebene, und folglich liegen vier entsprechende Puncte, etwa \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\), \(\mathfrak{b}_{3}\), in dieser Ebene.}“

\Across
II. „\Sp{Wenn die Axen dreier projectivischen Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\) in einer Ebene liegen, und wenn in dieser drei entsprechende Ebenen (\(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\)) vereinigt sind, so dass je zwei Ebenenbüschel perspectivisch liegen, so schneiden sich die drei perspectivischen Durchschnitte (\(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\)), die ihnen zugehören, in einer Geraden \(\mathrm{A}\), oder so sind sie zugleich mit einer bestimmten Geraden \(\mathrm{A}\) perspectivisch} (\Go{or-I19-s27}{§ 27}, III), d. h. \Sp{die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\), in welchen je drei entsprechende Ebenen \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\); \(\beta\), \(\beta_{1}\), \(\beta_{2}\); \(\ldots\) der Ebenenbüschel \NFolioR{S1}{320}sich schneiden, liegen in einer Geraden \(\mathrm{A}\).}“

III. „\Sp{Wenn vier projectivische Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\mathfrak{A}_{3}\), deren Axen in einer Ebene liegen, unter einander perspectivisch sind, so schneiden sich von den ihnen zugehörigen sechs perspectivischen Durchschnitten viermal drei in einer Geraden, und folglich schneiden sich alle sechs in einem Puncte, und folglich schneiden sich vier entsprechende Ebenen, etwa \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\beta_{3}\), in diesem Puncte.}“

\end{Facing}

\begin{Facing}
IV. „\Sp{Bewegen sich \(\mathrm{n}\) Puncte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) nach der Reihe in \(\mathrm{n}\) beliebigen festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), die durch denselben Punct gehen, und drehen sich die \(\mathrm{n}-1\) Geraden (\(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\)), welche durch die Punctepaare \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\) gehen, nach der Reihe um \(\mathrm{n}-1\) feste Puncte (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-2}\)), so dreht sich die Gerade durch je zwei jener Puncte (\(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) \(\ldots\)) um einen festen Punct.}“

\Across
IV. „\Sp{Drehen sich \(\mathrm{n}\) Ebenen \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\) nach der Reihe um \(\mathrm{n}\) beliebige feste Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\), die in einer Ebene liegen, und bewegen sich die \(\mathrm{n}-1\) Durchschnittslinien (\(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\)) der Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\alpha_{1}\) und \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-2}\) und \(\alpha_{\mathrm{n}-1}\), nach der Reihe in \(\mathrm{n}-1\) festen Ebenen (\(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-2}\)), so bewegt sich die Durchschnittslinie von je zwei jener Ebenen (\(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\)) in einer festen Ebene.}“

\end{Facing}

Das obige Porisma des \Name{Pappus} (\Go{or-I19-s22}{§ 22}) ist als besonderer Fall in dem vorstehenden Satze (IV links) enthalten, nämlich es enthält die Einschränkung, dass die gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) in einer Ebene liegen.

Es möge hier als Beispiel noch folgende Aufgabe Platz finden, welche die obige (\Go{or-I19-s25}{§ 25}) als besonderen Fall in sich schliesst:

V. „\Sp{Wenn im Raume irgend \(\mathrm{n}\) Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) gegeben sind, die ein schiefes \(\mathrm{n}\)-Eck (oder \(\mathrm{n}\)-Seit) bilden} (d. h. \Sp{jede schneidet die darauf folgende und die letzte die erste), und wenn in jeder Ebene, die durch zwei auf einander folgende Gerade bestimmt wird, irgend ein Punct gegeben ist, also im Ganzen \(\mathrm{n}\) Puncte (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\)), so soll ein anderes (schiefes) \(\mathrm{n}\)-Eck beschrieben werden, dessen Seiten nach der Reihe durch diese} \NFolio{S1}{321}\Sp{Puncte gehen, und dessen Ecken nach der Reihe in jenen Geraden liegen.}

Die Auflösung dieser Aufgabe ist der obigen (\Go{or-I19-s25}{§ 25}) ähnlich, so dass jeder sie ohne Schwierigkeit wird ausführen können. Ich will nur bemerken, dass die gegenwärtige Aufgabe im Allgemeinen zwei Auflösungen zulässt, weil die Rangordnung der gegebenen Elemente nicht verwechselt werden kann. Diese Beschränkung der Zahl der Auflösungen wird aufgehoben, wenn die Aufgabe in folgender Gestalt gegeben wird:

„\Sp{Sind \(\mathrm{n}\) beliebige Ebenen \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\mathrm{n}-1}\) und in jeder irgend ein Punct, also \(\mathrm{n}\) Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\), gegeben, so sollen \(\mathrm{n}\) andere Ebenen \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\) so gelegt werden, dass sie nach der Reihe durch die Seiten des durch jene Puncte bestimmten \(\mathrm{n}\)-Ecks gehen, und dass die \(\mathrm{n}\) Durchschnittslinien der aufeinander folgenden Ebenen in jenen gegebenen Ebenen liegen.}“

\ShortRule
\Head{\HeadMark{I19-h1712}{Erste Anmerkung. Von projectivischen Gebilden, die in einem Strahlbüschel im Raume liegen}Erste Anmerkung.\NL Von projectivischen Gebilden, die in einem Strahlbüschel im Raume liegen.}
\SecKey{I19-s33}33. Zum Schlusse dieses Kapitels ist noch eine besondere Zusammenstellung von projectivischen Gebilden, und zwar von ebenen Strahlbüscheln und Ebenenbüscheln näher ins Auge zu fassen, nämlich diejenige Zusammenstellung, bei welcher die genannten Gebilde sämmtlich zu einem Strahlbüschel im Raume gehören (\Go{or-I19-s1}{§ 1}, V), d. h., bei dieser Zusammenstellung haben alle ebenen Strahlbüschel einen und denselben Mittelpunct und die Axen aller Ebenenbüschel gehen durch diesen nämlichen Punct, welcher Mittelpunct des Strahlbüschels im Raume heisst und durch \(\mathfrak{D}\) bezeichnet werden soll.

Unter diesen Umständen finden offenbar zwischen projectivischen ebenen Strahlbüscheln und Ebenenbüscheln, die in demselben Strahlbüschel \(\mathfrak{D}\) liegen, durchweg ähnliche Beziehungen statt, wie zwischen projectivischen Geraden und ebenen Strahlbüscheln, die in derselben Ebene liegen und von denen das erste Kapitel handelt. Denn wird der Strahlbüschel \(\mathfrak{D}\) durch irgend eine Ebene, die \(\mathrm{E}\) heissen mag, geschnitten, so wird jeder Ebenenbüschel in einem ebenen Strahlbüschel, jeder ebene Strahlbüschel in einer Geraden, und jeder Strahl in einem Punct geschnitten; nun können alle diese durch den Durchschnitt erzeugten Gebilde in der Ebene \(\mathrm{E}\) als perspectivisch mit den ihnen zugehörigen Gebilden im Strahlbüschel \(\mathfrak{D}\) angesehen werden (\Go{or-I19-s27}{§ 27}, III), und alsdann werden, wenn irgend zwei Gebilde in der Ebene \(\mathrm{E}\) projectivisch sind, auch die ihnen entsprechenden Gebilde im Strahlbüschel \(\mathfrak{D}\) projectivisch sein (\Go{or-I19-s30}{§ 30}, IV\Sic{63}), und auch umgekehrt; \NFolio{S1}{322}daher werden fast alle Gesetze, Eigenschaften, Lehrsätze, Porismen, Aufgaben u. s. w., die bei projectivischen Gebilden in der Ebene \(\mathrm{E}\) stattfinden, auch auf ähnliche Weise bei den ihnen entsprechenden Gebilden im Strahlbüschel \(\mathfrak{D}\) statthaben, so dass nur einzelne besondere Eigenschaften und Umstände hierbei eine Ausnahme machen.

Demnach würden alle Untersuchungen, die im ersten Kapitel über Gebilde in der Ebene \(\mathrm{E}\) durchgeführt worden, auf entsprechende Weise bei den Gebilden im Strahlbüschel \(\mathfrak{D}\) auszuführen sein; da aber diese Untersuchung im Grunde genommen nichts wesentlich Neues enthielte, weil sie, wie wir eben gesehen, unmittelbar aus der Untersuchung in der Ebene \(\mathrm{E}\) abgeleitet, oder auf dieselbe zurückgeführt werden kann, so werde ich mich hier nicht länger damit aufhalten, indem es durchaus nicht schwierig ist, bei jedem vorkommenden Falle nach den bereits gegebenen Andeutungen sich zurecht zu finden. Ich will nur noch erinnern, dass die Figuren in der Ebene \(\mathrm{E}\) mit den ihnen entsprechenden Figuren im Strahlbüschel \(\mathfrak{D}\) auf gewisse Weise übereinstimmen, d. h., einem Vieleck in \(\mathrm{E}\) entspricht ein gleichnamiger Körperwinkel in \(\mathfrak{D}\), z. B. dem Dreieck entspricht ein dreikantiger oder dreiflächiger Körperwinkel, dem Viereck entspricht ein vierkantiger Körperwinkel, u. s. w., und dem Kreise entspricht ein Kegel (zweiten Grades).

Als ein zweckmässiges Beispiel zur Erläuterung des Gesagten mag folgende Aufgabe dienen:

„\Sp{Wenn zwei projectivische ebene Strahlbüschel \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) in einem Strahlbüschel \(\mathfrak{D}\) perspectivisch liegen, so dass zwei entsprechende Strahlen \(\mathrm{e}_{1}\), \(\mathrm{e}_{2}\) vereinigt sind} (\Go{or-I19-s28}{§ 28}), \Sp{und man denkt sich den einen Strahlbüschel fest, während der andere sich um den gemeinschaftlichen Strahl herumbewegt, so ist die Frage, welche Fläche durch die Projectionsaxe \(\mathfrak{A}\)} (d. h. Axe des Ebenenbüschels, in welchem beide Strahlbüschel \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) liegen (\Go{or-I19-s28}{§ 28})) \Sp{beschrieben werde.}“

Man denke sich eine Ebene \(\mathrm{E}\), welche zu dem gemeinschaftlichen Strahle \(\mathrm{e}_{1}\mathrm{e}_{2}\) senkrecht ist, so wird sie die ebenen Strahlbüschel \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) in zwei Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneiden, die unter sich perspectivisch sind, (wie etwa \Go{or-fig-I19.7}{Fig. 7} sie darstellt, wenn man in derselben \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) statt \(\mathrm{A}\), \(\mathrm{A}_{1}\) schreibt) und der Punct \(\mathfrak{B}\), in welchem sie die Projectionsaxe \(\mathfrak{A}\) schneidet, ist der Projectionspunct der Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\). Wird nun der eine Strahlbüschel, etwa \(\mathfrak{B}_{2}\), auf die angegebene Art bewegt, so wird sich die zugehörige Gerade \(\mathrm{A}_{2}\) in der Ebene \(\mathrm{E}\) um den gemeinschaftlichen Durchschnittspunct \(\mathfrak{e}_{1}\mathfrak{e}_{2}\) der Geraden drehen, und der Projectionspunct \(\mathfrak{B}\) wird sich in einer bestimmten Kreislinie bewegen, deren Mittelpunct \(\mathfrak{r}\) ist (\Go{or-I19-s15}{§ 15}); daher wird die Projectionsaxe \(\mathfrak{A}\) eine Kegelfläche \(\mathfrak{D}\) zweiten Grades beschreiben, die durch jenen Kreis geht, und zwar ist dieser Kegel ein schiefer, weil das \NFolio{S1}{323}aus dem Scheitel \(\mathfrak{D}\) auf die Ebene \(\mathrm{E}\) des Kreises gefällte Loth \(\mathrm{e}_{1}\mathrm{e}_{2}\) nicht den Mittelpunct (\(\mathfrak{r}\)) des Kreises trifft. „\Sp{Also beschreibt die Projectionsaxe \(\mathfrak{A}\) eine schiefe Kegelfläche die von jeder Ebene, welche zu dem gemeinschaftlichen Strahle \(\mathrm{e}_{1}\mathrm{e}_{2}\) der Strahlbüschel \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) senkrecht ist, in einem Kreise geschnitten wird.}“

\Head{\HeadMark{I19-h1719}{Zweite Anmerkung. Von projectivischen Gebilden auf der Kugelfläche}Zweite Anmerkung.\NL Von projectivischen Gebilden auf der Kugelfläche.}
\SecKey{I19-s34}34. Denkt man sich eine Kugelfläche \(\mathrm{K}\), die den Mittelpunct \(\mathfrak{D}\) des vorhin zu Grunde gelegten Strahlbüschels im Raume (\Go{or-I19-s33}{§ 33}) zum Mittelpunct hat, so wird dieselbe von den Gebilden, die im Strahlbüschel \(\mathfrak{D}\) liegen, wie folgt, geschnitten: von jedem Strahl (\(\mathrm{a}\), \(\mathrm{b}\), \(\ldots\)) in einem \Sp{Punct} (\(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\)); von jedem ebenen Strahlbüschel \(\mathfrak{B}\) in einem \Sp{Hauptkreise} (grössten Kreise) \(\mathrm{H}\), dessen Puncte den Strahlen, und dessen Abschnitte (Bogen) den Winkeln des Strahlbüschels entsprechen; von einem Ebenenbüschel \(\mathfrak{A}\) in einem \Sp{sphärischen Strahlbüschel} \(\mathfrak{B}\), d. h. in einer unzähligen Menge von Hauptkreisen, die den Ebenen des Ebenenbüschels, und deren Winkel den Winkeln der letzteren entsprechen, und die alle durch denselben Punct \(\mathfrak{B}\) (Durchschnittspunct der Axe \(\mathfrak{A}\)) gehen, welcher \Sp{Mittelpunct} des sphärischen Strahlbüschels heissen soll. Werden nun irgend zwei Gebilde (\(\mathrm{H}\) und \(\mathfrak{B}\), oder \(\mathrm{H}\) und \(\mathrm{H}_{1}\), oder \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\)) auf der Kugelfläche \(\mathrm{K}\), wenn ihre entsprechenden Gebilde (\(\mathfrak{B}\) und \(\mathfrak{A}\), oder \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\), oder \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\)) im Strahlbüschel \(\mathfrak{D}\) projectivisch sind, ebenfalls \Sp{projectivisch} genannt, so folgt mit dieser Erklärung zugleich, dass die wesentlichsten projectivischen Beziehungen, welche zwischen den Gebilden im Strahlbüschel \(\mathfrak{D}\) (oder zwischen den Gebilden in der Ebene \(\mathrm{E}\) (\Go{or-I19-s33}{§ 33})) stattfinden, auch zwischen den Gebilden auf der Kugelfläche \(\mathrm{K}\) statthaben müssen.

Wie man hieraus sieht, sind also die Betrachtungen auf der Kugelfläche \(\mathrm{K}\) durchaus nichts eigenthümlich Neues, sondern sie sind nur als eine besondere Beschränkung der Betrachtungen im Strahlbüschel \(\mathfrak{D}\) anzusehen. Ueberhaupt haben Untersuchungen auf der Kugelfläche selten die Wichtigkeit, die man ihnen, vermöge einer oberflächlichen Ansicht, beizulegen geneigt ist. Denn oft lassen sich dieselben aus entsprechenden Untersuchungen im Strahlbüschel \(\mathfrak{D}\) oder in der Ebene \(\mathrm{E}\) ableiten, und viele derselben liessen sich dann auch auf ähnliche Weise auf andere krumme Flächen übertragen. Ueber die Art und Weise, wie im Allgemeinen Operationen (Constructionen) auf der Kugelfläche ausgeführt werden können, werde ich später handeln. Man kann nämlich die Kugelfläche allein als Operationsfeld annehmen, oder man kann die entsprechenden Operationen im Strahlbüschel \(\mathfrak{D}\), oder in irgend einer Ebene \(\mathrm{E}\) ausführen, und sodann auf die Kugelfläche \(\mathrm{K}\) übertragen. Finge man mit der Construction \NFolio{S1}{324}auf der Kugelfläche \(\mathrm{K}\) an, so liessen sich umgekehrt die gefundenen Resultate auf den Strahlbüschel \(\mathfrak{D}\) oder auf die Ebene \(\mathrm{E}\) übertragen, welches aber nicht der zweckmässigste Gang sein möchte.

Ueber die Betrachtung projectivischer Gebilde auf der Kugelfläche will ich nur noch bemerken, dass nur wenige von den Eigenschaften, die im ersten Kapitel an projectivischen Gebilden in der Ebene nachgewiesen worden, nicht auch auf entsprechende Weise bei jenen sich vorfinden; zu solcher Ausnahme gehören z. B. der Parallelismus der Geraden, und ihre unendlich entfernten Puncte. Dagegen sind die Eigenschaften, welche auf die projectivische Beziehung gegründet sind, auf ähnliche Weise vorhanden, wie in der Ebene \(\mathrm{E}\) oder wie im Strahlbüschel \(\mathfrak{D}\). Denn da offenbar die Abschnitte (Bogen) eines Hauptkreises \(\mathrm{H}\) gerade das Maass der ihnen entsprechenden (gegenüber stehenden) Winkel des zugehörigen ebenen Strahlbüschels \(\mathfrak{B}\) sind, und da die Winkel, welche die Strahlen eines sphärischen Strahlbüschels \(\mathfrak{B}\) mit einander bilden, offenbar die nämlichen sind, welche die ihnen entsprechenden Ebenen im zugehörigen Ebenenbüschel \(\mathfrak{A}\) einschliessen, so muss folglich auch bei projectivischen Gebilden auf der Kugelfläche Gleichheit der Verhältnisse stattfinden, wenn dazu bei Hauptkreisen die Sinus der Bogen, und bei Strahlbüscheln (\(\mathfrak{B}\)) die Sinus der von den Strahlen eingeschlossenen Winkel genommen werden. Daher folgt z. B.: „\Sp{dass es 1) bei zwei projectivischen Hauptkreisen \(\mathrm{H}\), \(\mathrm{H}_{1}\) zwei entsprechende Abschnitte (Bogen) giebt, die Quadranten sind; 2) dass es bei zwei projectivischen sphärischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) zwei entsprechende rechte Winkel giebt; und 3) dass es bei einem Hauptkreise \(\mathrm{H}\) und einem Strahlbüschel \(\mathfrak{B}\), die projectivisch sind, einen Quadranten und einen rechten Winkel giebt, die sich entsprechen; und dass in Bezug auf diese eigenthümlichen Elemente dasselbe Gesetz stattfindet, wie bei projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in der Ebene} (\Go{or-I19-s12}{§ 12}, I, \(\delta\), \(\delta_{1}\)), \Sp{oder wie bei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\)} (\Go{or-I19-s30}{§ 30}, V\Sic{64})“. Ferner ist bei projectivischen sphärischen Gebilden \Sp{perspectivische} und \Sp{schiefe} Lage zu unterscheiden; bei der ersteren haben zwei Hauptkreise einen \Sp{Projectionspunct}, und zwei Strahlbüschel haben einen \Sp{perspectivischen Durchschnitt}. Aus dem obigen Beispiel (\Go{or-I19-s33}{§ 33}) folgt hier der nachstehende Satz: „\Sp{Wenn zwei projectivische Hauptkreise \(\mathrm{H}\), \(\mathrm{H}_{1}\) perspectivisch liegen, und wenn der eine fest bleibt, während der andere sich um ihren gemeinschaftlichen Durchschnittspunct herumbewegt, so bewegt sich der Projectionspunct in einem sphärischen Kegelschnitt} (d. i. der Durchschnitt eines Kegels zweiten Grades, dessen Scheitel im Mittelpunct der Kugel liegt, mit der Kugelfläche).“ --- Werden zwei gleichartige projectivische sphärische Gebilde (\(\mathrm{H}\) und \(\mathrm{H}_{1}\), oder \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\)) auf einander gelegt, so finden dabei \NFolio{S1}{325}ähnliche Umstände statt, wie bei den entsprechenden Betrachtungen in \Go{or-I19-s16}{§ 16} und \Go{or-I19-s31}{§ 31}, III; ferner kann dabei eine entsprechende Aufgabe gestellt und auf ähnliche einfache Weise (mittelst eines Kreises oder irgend eines sphärischen Kegelschnittes) gelöst werden, wie in \Go{or-I19-s17}{§ 17}, welche sodann eine eben so fruchtbare Anwendung findet, wie die letztere bei den ihr nachfolgenden Betrachtungen u. s. w.

\ShortRule
\Head{\HeadMark{I19-h1724}{Drittes Kapitel. Erzeugung der Linien und der geradlinigen Flächen zweiter Ordnung durch projectivische Gebilde}Drittes Kapitel.\NL Erzeugung der Linien und der geradlinigen Flächen zweiter Ordnung durch projectivische Gebilde.}
\SecKey{I19-s35}35. Bei der obigen Untersuchung projectivischer Gebilde wurde bei der schiefen Lage derselben die nähere Erforschung der Gesetze, welchen bei zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) die Projectionsstrahlen (\Go{or-I19-s9}{§ 9}, I), bei zwei ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) die Durchschnitte der entsprechenden Strahlenpaare, oder die durch entsprechende Strahlenpaare bestimmten Ebenen (wenn \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) im Strahlbüschel \(\mathfrak{D}\) liegen (\Go{or-I19-s33}{§ 33})), und bei zwei Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) die Durchschnittslinien der entsprechenden Ebenenpaare (\Go{or-I19-s31}{§ 31}) unterworfen sind, absichtlich vermieden. Diese Untersuchung soll jetzt nachgeholt werden. Sie führt, wie man sehen wird, zu den interessantesten und fruchtbarsten Eigenschaften der Linien zweiter Ordnung, oder der sogenannten Kegelschnitte, aus denen sich fast alle anderen Eigenschaften der letzteren in einem umfassenden Zusammenhange auf eine überraschend einfache und anschauliche Weise entwickeln lassen; nämlich sie zeigt die nothwendige Entstehung der Kegelschnitte aus den geometrischen Grundgebilden, und zwar zeigt sie dadurch zugleich eine sehr merkwürdige doppelte Erzeugung derselben durch projectivische Gebilde. Ebenso zeigt sie eine doppelte Erzeugung der geradlinigen Flächen zweiten Gerades\Sic{65}, d. h. aller derjenigen Flächen zweiten Gerades\Sic{66}, in welchen gerade Linien liegen (d. i. Kegel, Cylinder, einfaches Hyperboloid, hyperbolisches Paraboloid, Ebenenpaar).

Wenn man bedenkt, mit welchem Scharfsinne die Mathematiker in älterer und neuerer Zeit die Kegelschnitte erforscht, und welche fast zahllose Menge von Eigenschaften sie an denselben entdeckt haben, so ist es in der That auffallend, dass die vorgenannten Eigenschaften so lange verborgen bleiben konnten, da doch aus ihnen, wie sich zeigen wird, fast alle bekannten Eigenschaften (nebst vielen neuen), wie aus einem Gusse hervorgehen, ja da sie gleichsam die innere Natur der Kegelschnitte vor unseren Augen aufschliessen. Denn, wenn auch Eigenschaften bekannt \NFolio{S1}{326}sind, die den genannten nahe liegen, so finden sich doch meines Wissens letztere nirgends bestimmt ausgesprochen, in keinem Falle aber wurde ihre Wichtigkeit erkannt, die sie durch die gegenwärtige Entwickelung, wo sie zu Fundamentalsätzen erhoben werden, erhalten; übrigens bin ich auch nicht einmal durch jene auf diese geführt worden.

Da der hier vorgesteckte Zweck die Betrachtung projectivischer Gebilde ist, so dürfen die Kegelschnitte hier noch nicht so ausführlich untersucht werden, als es mittelst der erwähnten Eigenschaften leicht geschehen könnte; sondern ich werde mich bloss auf einige wenige Entwickelungen beschränken, die entweder aus dem Gange der Betrachtung jener Gebilde nothwendig hervorgehen, oder die zur Erforschung derselben in der Folge dienlich sind. Später, nach vollendeter Durchführung der Untersuchung projectivischer Gebilde sollen alsdann die Kegelschnitte einer umfassenden Untersuchung unterworfen werden, die sich auf ihre vorerwähnte Erzeugung durch projectivische Gebilde gründen wird, wobei letztere sodann nur als untergeordnete Hülfsmittel dienen, und wodurch die vorstehenden Behauptungen sollen gerechtfertigt werden.

\Head{\HeadMark{I19-h1728}{Gegenseitiger Durchschnitt der Ebene und der Kegelfläche}Gegenseitiger Durchschnitt der Ebene und der Kegelfläche.}
\SecKey{I19-s36}36. Zunächst soll hier eine kurze Betrachtung der eigentlichen Kegelschnitte, wie sich dieselben beim Kegel der unmittelbaren Anschauung darbieten, vorangeschickt und dabei vornehmlich auf einige Umstände, die für die synthetische Untersuchung derselben sehr wesentlich sind, aufmerksam gemacht werden. Nur muss ich bemerken, dass diese Betrachtung, genau genommen, dem zweiten Abschnitte (folgendes Heft) angehört, woselbst sie in einem umfassenderen Zusammenhange ausgeführt werden wird.

Denkt man alle diejenigen Strahlen \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) eines Strahlbüschels \(\mathfrak{D}\), welche durch irgend eine Kreislinie \(\mathrm{K}\) gehen, wie etwa in \Go{or-fig-I19.36}{Fig. 36}, wo das Papier die Ebene \(\mathrm{E}\) des Kreises vorstellen und der Punct \(\mathfrak{D}\) über derselben liegen soll (\Go{or-I19-s34}{§ 34}), so heisst die Fläche, welche von diesen Strahlen erfüllt wird, \Sp{Kegelfläche}, und zwar heisst sie, weil sie, so wie der Kreis, von irgend einer Geraden höchstens nur in zwei Puncten geschnitten werden kann, zufolge dieses Umstandes, \Sp{Kegelfläche vom zweiten Grade}. Wenn man sich die Strahlen (oder Kanten) nicht durch den Kreis \(\mathrm{K}\) und durch den Punct \(\mathfrak{D}\) begrenzt, sondern vielmehr unbegrenzt vorstellt, so sieht man, dass die Kegelfläche aus zwei gleichen Theilen \(\mathrm{M}\), \(\mathrm{M}_{1}\) besteht, die mit ihren Spitzen in dem Puncte \(\mathfrak{D}\) zusammenstossen, so dass dieser „\Sp{Mittelpunct}“ des Kegels oder der Kegelfläche genannt wird (\Name{Biot}). Ferner nennt man jede Ebene, welche durch den Mittelpunct \(\mathfrak{D}\) und durch irgend eine Tangente \(\mathrm{A}\) des Kreises geht, \Sp{Berührungsebene} \NFolio{S1}{327}(berührende Ebene), weil nämlich nur ein einziger Strahl der Kegelfläche in ihr liegt, nämlich nur derjenige, welcher durch den Berührungspunct \(\mathfrak{B}\) der genannten Tangente geht. Nun nennt man ferner die Durchschnittsfigur, welche irgend eine Ebene mit der Kegelfläche bildet, d. h. die Gesammtheit aller Puncte, die sie mit ihr gemein hat, \Sp{Kegelschnitt}. Das Gemeinschaftliche und das Besondere oder Eigenthümliche der gesammten Schnitte eines Kegels lässt sich bequem auffassen und übersehen, wenn vorerst die Schnitte derjenigen Ebenen, welche durch den Mittelpunct \(\mathfrak{D}\) gehen, untersucht werden. Eine solche Ebene kann sich auf drei wesentlich verschiedene Arten zum Kegel verhalten, nämlich wie folgt:

\Figs{\OneFig{I19.36}{36}}
a) \Sp{kein} Strahl der Kegelfläche liegt in der Ebene, sondern alle werden von ihr im Puncte \(\mathfrak{D}\) geschnitten; dahin gehört also jede Ebene, die den Kreis \(\mathrm{K}\) weder schneidet noch berührt. In Bezug auf jede solche Ebene liegen die beiden Theile \(\mathrm{M}\), \(\mathrm{M}_{1}\) des Kegels auf entgegengesetzten Seiten.

b) \Sp{ein} Strahl der Kegelfläche liegt in der Ebene und alle übrigen schneidet sie im Puncte \(\mathfrak{D}\); dahin gehören alle sogenannten Berührungsebenen des Kegels d. h. jede Ebene, welche durch eine Tangente des Kreises \(\mathrm{K}\) gelegt wird. In Bezug auf jede solche Ebene liegen die Theile \(\mathrm{M}\), \(\mathrm{M}_{1}\) des Kegels auf abwechselnden Seiten.

c) \Sp{zwei} Strahlen der Kegelfläche liegen in der Ebene und alle übrigen werden von ihr im Puncte \(\mathfrak{D}\) geschnitten; dahin gehört jede Ebene, die den Kreis \(\mathrm{K}\) schneidet. Jede solche Ebene spaltet jeden Theil \(\mathrm{M}\), \(\mathrm{M}_{1}\) des Kegels in zwei Abschnitte, so dass auf jeder Seite der Ebene zwei Abschnitte liegen, in denen zusammen alle Strahlen vorkommen, die von der Ebene geschnitten werden.

Da nun jede andere Ebene im Raume, die nicht durch den Mittelpunct \(\mathfrak{D}\) geht, nothwendiger Weise mit irgend einer unter den vorstehenden drei Abtheilungen begriffenen Ebene parallel ist, so wird sie, ebenso wie die letztere, die Strahlen der Kegelfläche entweder \Sp{alle} schneiden, oder nur \Sp{einen}, oder nur \Sp{zwei} derselben \Sp{nicht} in der That schneiden, sondern nach ihren unendlich entfernten Puncten gerichtet sein, d. h. mit ihnen parallel sein; diese besonderen Strahlen sind nämlich diejenigen, welche in jener durch den Mittelpunct \(\mathfrak{D}\) gehenden Parallelebene liegen. Daher giebt es folgende drei Klassen von Kegelschnitten:

I. Jede Ebene, welche mit irgend einer unter der obigen Abtheilung (a) begriffenen Ebene parallel ist, schneidet alle Strahlen der Kegelfläche in endlicher Entfernung, und zwar schneidet sie nur einen der beiden Theile \(\mathrm{M}\), \(\mathrm{M}_{1}\) der Kegelfläche, so dass also der Durchschnitt, wie er sich der unmittelbaren Anschauung darstellt, eine geschlossene krumme Linie ist (durch die ein Theil der Ebene ganz begrenzt wird). Ein solcher Schnitt, oder eine solche \NFolio{S1}{328}Linie heisst \Sp{Ellipse}. Die Geraden, in welchen die schneidende Ebene die Berührungsebenen des Kegels schneidet, sind sämmtlich \Sp{Tangenten} der Ellipse, so dass also letztere in jedem ihrer Puncte von einer bestimmten Geraden berührt wird. Unter dieser Klasse von Kegelschnitten befinden sich insbesondere auch Kreise, wie z. B. der Kreis \(\mathrm{K}\), von welchem die Betrachtung ausging; ferner gehören dahin, als Grenzfälle, die Schnitte der Ebenen (a), wobei nämlich die Ellipsen sich auf den einzigen Punct \(\mathfrak{D}\) reduciren.

II. Jede Ebene, die mit irgend einer unter (b) begriffenen Ebene parallel ist, schneidet nur einen der beiden Theile \(\mathrm{M}\), \(\mathrm{M}_{1}\) der Kegelfläche, und zwar trifft sie alle Strahlen in endlicher Entfernung bis auf denjenigen, in welchem ihre Parallelebene den Kegel berührt, und nach dessen unendlich entferntem Puncte sie gerichtet ist, so dass also der Schnitt, wie man in der Vorstellung sieht, eine gebogene krumme Linie ist, deren beide Arme sich nach derselben Seite hin ins Unendliche erstrecken, nämlich nach demselben \Sp{unendlich entfernten Puncte} hinstreben, nach welchem jener besondere Strahl gerichtet ist. Ein solcher Schnitt heisst \Sp{Parabel}. Die Durchschnittslinien der schneidenden Ebene und der Berührungsebenen des Kegels sind \Sp{Tangenten} der Parabel, so dass also letztere in jedem ihrer Puncte von einer bestimmten Geraden berührt wird; jene Berührungsebene aber, welche der schneidenden parallel ist, ist nach einer \Sp{unendlich entfernten Tangente} gerichtet, die nämlich dem unendlich entfernten Puncte der Parabel zugehört.

Die Schnitte der unter (b) begriffenen Ebenen gehören als Grenzfälle hierher, nämlich bei ihnen reduciren sich die Parabeln auf die einzelnen Strahlen der Kegelfläche.

III. Jede Ebene, welche mit irgend einer unter der Abtheilung (c) begriffenen Ebene parallel ist, schneidet die mit ihr auf einerlei Seite liegenden zwei Abschnitte der Kegelfläche, und zwar schneidet sie alle Strahlen der letzteren in endlicher Entfernung, ausgenommen diejenigen zwei, welche in der Parallelebene liegen, und nach deren unendlich entfernten Puncten sie gerichtet ist, so dass also der Schnitt, wie man sieht, aus zwei gebogenen Linien besteht, wovon beide Arme einer jeden sich ins Unendliche erstrecken, und zwar so, dass die jedesmaligen zwei einander schief gegenüber liegenden Arme beider Linien nach entgegengesetzten Richtungen aber nach demselben \Sp{unendlich entfernten Puncte} hinstreben, nach welchem nämlich einer von jenen zwei besonderen Strahlen gerichtet ist; beide Linien hängen demnach durch diese unendlich entfernten Puncte zusammen, so dass sie nur eine \NFolio{S1}{329}einzige Linie ausmachen. Eine solche Linie heisst \Sp{Hyperbel}. Jede Berührungsebene des Kegels erzeugt eine \Sp{Tangente} der Hyperbel, so dass also die letztere in jedem ihrer Puncte von einer bestimmten Geraden berührt wird; diejenigen zwei Ebenen, welche den Kegel in den genannten zwei besonderen Strahlen berühren, erzeugen diejenigen Tangenten, die den unendlich entfernten Puncten der Hyperbel zugehören, diese Tangenten selbst befinden sich in \Sp{endlicher} Entfernung, vermöge ihrer besonderen Eigenschaft heissen sie \Sp{Asymptoten} der Hyperbel.

Die Schnitte der unter (c) enthaltenen Ebenen gehören als Grenzfälle hierher, nämlich die Hyperbel reducirt sich dabei auf zwei Gerade, auf zwei Strahlen der Kegelfläche.

Dieses (I, II, III) sind die drei Arten von Kegelschnitten; für die synthetische Betrachtung derselben sind die Umstände: „\Sp{dass die Ellipse keinen, die Parabel einen und die Hyperbel zwei unendlich entfernte Puncte, und dass nur die Parabel eine unendlich entfernte Tangente hat,}“ \Sp{als einfache unterscheidende Merkmale wohl zu berücksichtigen.}

Nach der obigen Anmerkung (\Go{or-I19-s33}{§ 33}) folgt nun, dass, wenn Eigenschaften irgend eines Kegelschnittes aus projectivischen Gebilden entspringen, dieselben alsdann auch auf entsprechende Weise bei der Kegelfläche und also auch bei jedem anderen Kegelschnitt statthaben müssen, so dass, wenn z. B. ein Kegelschnitt durch projectivische Gebilde erzeugt werden kann, dann auch die Kegelfläche und jeder andere Kegelschnitt aus projectivischen Gebilden entspringen muss, und auch umgekehrt. Daher kann man zur Erforschung solcher Eigenschaften in vielen Fällen sich nur an den Kreis, den bekanntesten und einfachsten Kegelschnitt (ausser den erwähnten Grenzfällen) halten, welcher leicht zu behandeln ist, wie z. B. in der folgenden Betrachtung geschehen soll.

\Head{\HeadMark{I19-h1742}{Erzeugung der Kegelschnitte und der Kegelfläche durch projectivische Gebilde}Erzeugung der Kegelschnitte und der Kegelfläche durch projectivische Gebilde.}
\SecKey{I19-s37}37. Aus der Elementargeometrie bekannte Eigenschaften des Kreises zeigen fast unmittelbar die Erzeugung desselben durch projectivische Gebilde, nämlich wie folgt:

Werden aus irgend zwei Puncten \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) einer Kreislinie \(\mathfrak{M}\) (\Go{or-fig-I19.37}{Fig. 37}) nach allen übrigen Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) derselben Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\); \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) gezogen, so bilden diese unter sich gleiche Winkel, die paarweise über denselben Bogen stehen, nämlich es ist Winkel
\[(\mathrm{ab}) = (\mathrm{a}_{1}\mathrm{b}_{1}), \quad (\mathrm{ac}) = (\mathrm{a}_{1}\mathrm{c}_{1}), \quad (\mathrm{bc}) = (\mathrm{b}_{1}\mathrm{c}_{1}), \quad \ldots,\]
folglich sind die dadurch entstehenden Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), in Ansehung \NFolio{S1}{330}der Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\ldots\), \Sp{projectivisch gleich} (\Go{or-I19-s13}{§ 13}, II). Denkt man sich etwa den Punct \(\mathfrak{a}\) beweglich und lässt ihn dem Puncte \(\mathfrak{B}\) näher rücken, bis er endlich mit ihm zusammentrifft, wie \(\mathfrak{e}\), so wird nothwendiger Weise der eine zugehörige Strahl \(\mathrm{e}\) den Kreis berühren; eben so wird für den Punct \(\mathfrak{d}\), der mit \(\mathfrak{B}_{1}\) zusammenfällt, der eine zugehörige Strahl \(\mathrm{d}_{1}\) den Kreis berühren, so dass also die den vereinigten Strahlen \(\mathrm{e}_{1}\), \(\mathrm{d}\) entsprechenden Strahlen \(\mathrm{e}\), \(\mathrm{d}_{1}\) den Kreis in \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) berühren\Fn{Dieses stimmt auch damit überein, dass die Winkel, welche die entsprechenden Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\ldots\) an den Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) unter sich bilden, alle gleich sind, und zwar gleich den Winkeln, welche die Sehne \(\mathfrak{ed}\) mit den Tangenten in ihren Endpuncten bildet.}. Die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) befinden sich demnach in \Sp{schiefer Lage} (\Go{or-I19-s14}{§ 14}) und zwar sind sie, wie man sieht, \Sp{gleichliegend}\Fn{Dieser Umstand ist wesentlich, denn wenn die nämlichen Strahlbüschel sich in schiefer Lage befinden und \Sp{ungleichliegend} sind, so erzeugen sie statt des Kreises, wie oben, die gleichseitige Hyperbel, wie man zu seiner Zeit sehen wird.} (\Go{or-I19-s13}{§ 13}, II).

\Figs{\OneFig{I19.37}{37}}
Sind andererseits \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{or-fig-I19.38}{Fig. 38}) irgend zwei Tangenten eines Kreises \(\mathfrak{M}\), und sind \(\mathrm{q}\), \(\mathrm{r}\) die ihnen parallelen Tangenten desselben, von denen sie wechselseitig in den Puncten \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) getroffen werden, so wird, wie leicht zu sehen, die Gerade \(\mathfrak{rq}_{1}\) durch den Mittelpunct \(\mathfrak{M}\) des Kreises gehälftet, so dass \(\mathfrak{Mr} = \mathfrak{Mq}_{1}\) ist, und es ist der Abschnitt \(\mathfrak{rd} = \mathfrak{dq}_{1}\) und der Winkel \(\alpha = \alpha_{1}\). Ist ferner \(\mathrm{a}\) eine beliebige andere Tangente, die jene ersteren \(\mathrm{A}\), \(\mathrm{A}_{1}\) in den Puncten \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) schneidet, so bleibt, wenn man diese mit dem Mittelpunct \(\mathfrak{M}\) des Kreises durch die Geraden \(\mathfrak{Ma}\), \(\mathfrak{Ma}_{1}\) verbindet, der Winkel \(\mathfrak{aMa}_{1}\) von unveränderlicher Grösse, wie auch die Tangente \(\mathrm{a}\) ihre Lage ändern mag, nämlich er (oder sein Nebenwinkel bei solchen Tangenten wie \(\mathrm{b}\)) ist beständig \(= \alpha = \alpha_{1}\)\Fn{Denn vermöge des Dreiecks \(\mathfrak{aMa}_{1}\) ist \(\beta + \gamma + \alpha_{2} = 2\mathrm{R}\), und vermöge des Vierecks \(\mathfrak{arq}_{1}\mathfrak{a}_{1}\) ist \(2\beta + 2\gamma + \alpha + \alpha_{1} = 4\mathrm{R}\), folglich ist \(2\alpha_{2} = \alpha + \alpha_{1}\), und da \(\alpha = \alpha_{1}\), so ist \(\alpha_{2} = \alpha = \alpha_{1}\).}, und ausserdem sind die Winkel \(\beta = \beta\) und \(\gamma = \gamma\), daher sind die Dreiecke \(\mathfrak{aMa}_{1}\), \(\mathfrak{arM}\), \(\mathfrak{Mq}_{1}\mathfrak{a}_{1}\), wegen der Gleichheit ihrer Winkel, ähnlich, so dass man vermöge der zwei letzteren hat
\[\mathfrak{ar}:\mathfrak{rM} = \mathfrak{Mq}_{1}:\mathfrak{q}_{1}\mathfrak{a}_{1},\]
oder
\[\mathfrak{ar}.\mathfrak{a}_{1}\mathfrak{q}_{1} = \mathfrak{Mr}.\mathfrak{Mq}_{1} = \mathfrak{Mr}^{2} = \mathfrak{Mq}_{1}^{2},\]
das heisst: das Rechteck \(\mathfrak{ar}.\mathfrak{a}_{1}\mathfrak{q}_{1}\) unter den Abständen der Puncte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), in welchen irgend eine Tangente \(\mathrm{a}\) die beiden festen Tangenten \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneidet, von den Durchschnitten \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) der parallelen Tangenten \(\mathrm{r}\), \(\mathrm{q}\) hat eine beständige Grösse\Fn{\Name{Brianchon} hat diesen Satz für alle Kegelschnitte bewiesen (\emph{Memoire sur les lignes du second ordre}, XXVIII. p. 27); späterhin (\Go{or-I19-s40}{§ 40}, I) folgt derselbe unmittelbar.}, nämlich gleich dem Quadrate über \(\mathfrak{Mr}\) oder \(\mathfrak{Mq}_{1}\). Daraus erkennt man die projectivische Beziehung der Tangenten \NFolio{S1}{331}\(\mathrm{A}\), \(\mathrm{A}_{1}\), in Ansehung der Punctepaare \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\ldots\), in welchen sie von den übrigen Tangenten \(\mathrm{a}\), \(\mathrm{b}\), \(\ldots\) geschnitten werden (\Go{or-I19-s12}{§ 12}, I), so dass also die letzteren die Projectionsstrahlen sind, und dass insbesondere \(\mathrm{r}\), \(\mathrm{q}\), was schon durch ihre Bezeichnung angedeutet ist (\Go{or-I19-s9}{§ 9}, I), die Parallelstrahlen sind. Lässt man in der Vorstellung die Tangente \(\mathrm{a}\) sich so bewegen, dass der Punct \(\mathfrak{a}\) sich dem Durchschnittspuncte \(\mathfrak{d}\) der festen Tangenten \(\mathrm{A}\), \(\mathrm{A}_{1}\) nähert, so wird gleichzeitig sein entsprechender Punct \(\mathfrak{a}_{1}\) dem Berührungspuncte \(\mathfrak{d}_{1}\) der Tangente \(\mathrm{A}_{1}\) näher rücken, und zwar dergestalt, dass, wenn sich \(\mathfrak{a}\) mit \(\mathfrak{d}\) vereinigt, dann auch \(\mathfrak{a}_{1}\) mit \(\mathfrak{d}_{1}\) zusammenfällt. Ebenso folgt, dass der dem Berührungspuncte \(\mathfrak{e}\) der Tangente \(\mathrm{A}\) entsprechende Punct \(\mathfrak{e}_{1}\) im gegenseitigen Durchschnitte der Tangenten \(\mathrm{A}\), \(\mathrm{A}_{1}\) liegt\Fn{Dieser Umstand kann auch daraus bewiesen werden, dass man, wenn man sich die Gerade \(\mathfrak{Md}\) denkt, dann vermöge der rechtwinkligen, einander ähnlichen Dreiecke \(\mathfrak{rMd}\), \(\mathfrak{reM}\) hat \(\mathfrak{re}.\mathfrak{rd} = \mathfrak{rM}.\mathfrak{rM}\), und da \(\mathfrak{rd} = \mathfrak{q}_{1}\mathfrak{e}_{1}\), also auch \(\mathfrak{re}.\mathfrak{q}_{1}\mathfrak{e}_{1} = \mathfrak{rM}.\mathfrak{rM}\), woraus man sieht, dass \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) die obige Bedingung zweier entsprechenden Puncte erfüllen.}.

\Figs{\OneFig{I19.38}{38}}
Aus den beiden vorstehenden Untersuchungen folgen also nachstehende Sätze:

\begin{Facing}
„\Sp{Irgend zwei Tangenten (\(\mathrm{A}\), \(\mathrm{A}_{1}\)) eines Kreises sind in Ansehung der entsprechenden Punctepaare, in welchen sie von den übrigen Tangenten geschnitten werden, projectivisch, und zwar entsprechen den in ihrem Durchschnitte vereinigten Puncten \(\mathfrak{d}\), \(\mathfrak{e}_{1}\) ihre wechselseitigen Berührungspuncte \(\mathfrak{d}_{1}\), \(\mathfrak{e}\).}“

\Across
„\Sp{Irgend zwei Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) eines Kreises sind die Mittelpuncte zweier projectivischen Strahlbüschel, deren entsprechende Strahlen sich in den übrigen Puncten der Kreislinie schneiden, und zwar entsprechen den vereinigten Strahlen \(\mathrm{d}\), \(\mathrm{e}_{1}\) die wechselseitigen Tangenten \(\mathrm{d}_{1}\), \(\mathrm{e}\) in jenen Puncten \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).}“

\end{Facing}

\SecKey{I19-s38}38. Wie bereits oben bemerkt worden (\Go{or-I19-s36}{§ 36}, Ende), folgen nun aus den eben aufgestellten Sätzen vom Kreise (\Go{or-I19-s37}{§ 37}) unmittelbar entsprechende Sätze vom Kegel zweiten Grades und dessen übrigen Schnitten. Denn, wenn die Tangenten des Kreises \(\mathrm{K}\) (\Go{or-fig-I19.36}{Fig. 36}) projectivisch sind, so sind auch die ihnen zugehörigen ebenen Strahlbüschel im Strahlbüschel \(\mathfrak{D}\), deren Ebenen den dem Kreise zugehörigen Kegel \(\mathfrak{D}\) berühren, unter sich projectivisch (\Go{or-I19-s33}{§ 33}), und wenn die Strahlbüschel im Kreise projectivisch sind, so sind auch die ihnen zugehörigen Ebenenbüschel im Kegel unter sich projectivisch, so dass also unmittelbar nachstehende Sätze folgen:

\begin{Facing}
I. „\Sp{In irgend zwei Berührungsebenen eines Kegels zweiten Grades befinden sich zwei} \NFolio{S1}{332}\Sp{projectivische ebene Strahlbüschel, deren entsprechende Strahlenpaare nämlich in den übrigen Berührungsebenen liegen, und insbesondere entsprechen den im Durchschnitte jener Ebenen vereinigten Strahlen (\(\mathrm{d}\), \(\mathrm{e}_{1}\)) diejenigen Strahlen (\(\mathrm{d}_{1}\), \(\mathrm{e}\)), in welchen dieselben den Kegel berühren.}“

\Across
I. „\Sp{Irgend zwei Strahlen einer Kegelfläche zweiten Grades sind die Axen zweier projectivischen \NFolioR{S1}{332}Ebenenbüschel, deren entsprechende Ebenenpaare sich in den übrigen Strahlen schneiden, und insbesondere entsprechen den in der Ebene jener Strahlen vereinigten Ebenen (\(\delta\), \(\varepsilon_{1}\)) diejenigen Ebenen (\(\delta_{1}\), \(\varepsilon\)), welche den Kegel in denselben berühren.}“

\end{Facing}

\Center{Und umgekehrt:}
\begin{Facing}
II. „\Sp{Jede zwei schiefliegende projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die sich in demselben Strahlbüschel \(\mathfrak{D}\) befinden, erzeugen einen Kegel zweiten Grades, der ihre Ebenen berührt,} d. h., \Sp{die durch die entsprechenden Strahlenpaare bestimmten Ebenen, nebst den Ebenen der Strahlbüschel, sind die gesammten Berührungsebenen eines bestimmten Kegels zweiten Grades, und zwar berührt er die Ebenen der Strahlbüschel in denjenigen Strahlen (\(\mathrm{d}_{1}\), \(\mathrm{e}\)), deren entsprechende (\(\mathrm{d}\), \(\mathrm{e}_{1}\)) im Durchschnitte derselben vereinigt sind.}“

\Across
II. „\Sp{Jede zwei schiefliegende projectivische Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), die sich in demselben Strahlbüschel \(\mathfrak{D}\) befinden, erzeugen einen Kegel zweiten Grades, der durch ihre Axen geht,} d. h., \Sp{die Durchschnittslinien der entsprechenden Ebenenpaare, nebst den Axen der Ebenenbüschel, sind die gesammten Strahlen eines bestimmten Kegels zweiten Grades, und zwar wird er in jenen Axen (\(\mathfrak{A}\), \(\mathfrak{A}_{1}\)) von denjenigen Ebenen (\(\delta_{1}\), \(\varepsilon\)) berührt, deren entsprechende in der durch dieselben bestimmten Ebene vereinigt sind.}“

\end{Facing}

Da nun zwei projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in irgend zwei Berührungsebenen des Kegels liegen, von einer beliebigen Ebene \(\mathrm{E}\) in zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) geschnitten werden, und da zwei im Kegel liegende projectivische Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) von jener Ebene \(\mathrm{E}\) in zwei projectivischen ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) geschnitten werden (\Go{or-I19-s33}{§ 33}), so folgen also weiter, wie oben erwähnt worden, für alle Kegelschnitte nachstehende merkwürdige Sätze:

\begin{Facing}
III. „\Sp{Jede zwei Tangenten \(\mathrm{A}\), \(\mathrm{A}_{1}\) eines Kegelschnittes sind in Ansehung der Punctepaare, in welchen sie von den übrigen} \NFolio{S1}{333}\Sp{Tangenten geschnitten werden, projectivisch, und zwar entsprechen den in ihrem Durchschnitte vereinigten Puncten (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\)) ihre wechselseitigen Berührungspuncte (\(\mathfrak{d}_{1}\), \(\mathfrak{e}\)).}“

\Across
III „\Sp{Jede zwei Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) eines Kegelschnittes sind die Mittelpuncte zweier projectivischen ebenen Strahlbüschel, \NFolioR{S1}{333}deren entsprechende Strahlen sich in den übrigen Puncten desselben schneiden, und zwar entsprechen den vereinigten Strahlen (\(\mathrm{d}\), \(\mathrm{e}_{1}\)) die Tangenten (\(\mathrm{d}_{1}\), \(\mathrm{e}\)) in den gegenseitigen Mittelpuncten (\(\mathfrak{B}_{1}\), \(\mathfrak{B}\)).}“

\end{Facing}

\Center{Und umgekehrt:}
\begin{Facing}
IV. „\Sp{Jede zwei in einer Ebene schiefliegende projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) erzeugen einen Kegelschnitt, der sie beberührt\Sic{67},} d. h., \Sp{sie und alle ihre Projectionsstrahlen sind die gesammten Tangenten eines bestimmten Kegelschnittes, und zwar berührt dieser die Geraden in denjenigen Puncten (\(\mathfrak{e}\), \(\mathfrak{d}_{1}\)), deren entsprechende (\(\mathfrak{e}_{1}\), \(\mathfrak{d}\)) in ihrem Durchschnitte vereinigt sind.}“

\Across
IV. „\Sp{Jede zwei in einer Ebene schiefliegende projectivische (ebene) Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) erzeugen einen Kegelschnitt, der durch ihre Mittelpuncte geht,} d. h., \Sp{diese und die Durchschnitte der entsprechenden Strahlenpaare sind die gesammten Puncte eines bestimmten Kegelschnittes, und zwar wird dieser in jenen Mittelpuncten von denjenigen Strahlen (\(\mathrm{e}\), \(\mathrm{d}_{1}\)) berührt, deren entsprechende (\(\mathrm{e}_{1}\), \(\mathrm{d}\)) vereinigt sind.}“

\end{Facing}

Es darf kaum erwähnt werden, dass zufolge der obigen zweiten Anmerkung (\Go{or-I19-s34}{§ 34}), bei projectivischen Gebilden auf der Kugelfläche entsprechende Sätze stattfinden.

\SecKey{I19-s39}39. Die soeben aufgestellten neuen Sätze über den Kegel zweiten Grades und dessen Schnitte (\Go{or-I19-s38}{§ 38}) sind für die Untersuchung dieser Figuren wichtiger als alle bisher bekannten Sätze über dieselben, denn sie sind die eigentlichen wahren Fundamentalsätze, weil sie nämlich so umfassend sind, dass fast alle übrigen Eigenschaften jener Figuren auf die leichteste und klarste Weise aus ihnen folgen, und weil auch die Methode, nach der sie daraus hergeleitet werden, jede bisherige Betrachtungsweise an Einfachheit und Bequemlichkeit übertrifft. Wiewohl ich mir vorbehalte, die genannten Figuren erst späterhin ausführlich zu untersuchen, so kann ich doch nicht umhin, hier schon einige der nächsten Folgerungen aus jener Hauptquelle zu ziehen, die zur Bestätigung der eben ausgesprochenen Behauptung als eine kleine Probe dienen mögen.

Was nämlich den weiteren Fortgang der gegenwärtigen Betrachtung betrifft, so soll nun zunächst noch auf einige besondere Umstände und Grenzfälle der erwähnten Sätze aufmerksam gemacht werden; und sodann \NFolio{S1}{334}sollen einige wesentliche Eigenschaften der Kegelschnitte (sowie des Kegels), die zum Behufe späterer Untersuchungen über projectivische Gebilde dienen, sowie auch einige Porismen aus denselben in kurzen Andeutungen entwickelt werden. Nachgehends soll zum eigentlichen Hauptgegenstande zurückgekehrt, und zwar die Erzeugnisse projectivischer Gebilde, die im Raume beliebig liegen, untersucht werden.

\Head{\HeadMark{I19-h1764}{Besondere Fälle}Besondere Fälle.}
\SecKey{I19-s40}40. Bei den obigen Sätzen (\Go{or-I19-s38}{§ 38}, II und IV) ist zuvörderst noch anzugeben, welche verschiedene Gestalten die erzeugten Figuren haben können; woran zu erkennen, zu welcher Klasse (\Go{or-I19-s36}{§ 36}) der durch zwei projectivische Gebilde erzeugte Kegelschnitt gehöre, und ob durch dieselben zwei Gebilde, je nachdem sie anders liegen, ein Kegelschnitt anderer Art erzeugt werde? Für einige Fälle folgt die Antwort auf diese Fragen unmittelbar aus vorangegangenen Sätzen, für die übrigen wird sie später folgen. Folgendes lässt sich nämlich in Beziehung auf diese Fragen unmittelbar angeben.

I. Da zwei projectivisch ähnliche Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) einen unendlich entfernten Projectionsstrahl haben, und umgekehrt dieselben ähnlich sind, wenn ihre unendlich entfernten Puncte sich entsprechen, oder wenn sie einen unendlich entfernten Projectionsstrahl haben (\Go{or-I19-s13}{§ 13}, I), und da von den Kegelschnitten nur die Parabel eine unendlich entfernte Tangente hat (\Go{or-I19-s36}{§ 36}, II), so folgt also (\Go{or-I19-s38}{§ 38}, IV):

„\Sp{Dass zwei in einer Ebene schiefliegende projectivisch ähnliche Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) eine Parabel erzeugen.}“ Und umgekehrt:

„\Sp{Dass je zwei Tangenten einer Parabel von allen übrigen Tangenten derselben projectivisch ähnlich geschnitten werden.}“

Der letztere Satz ist, mit anderen Worten ausgesprochen, allgemein bekannt. Da bei zwei projectivisch ähnlichen Geraden keine Parallelstrahlen stattfinden (\Go{or-I19-s13}{§ 13}, I), so folgt ferner: „\Sp{Dass von den nicht unendlich entfernten Tangenten einer Parabel keine zwei parallel sein können.}“ (Die unendlich entfernte Tangente kann als mit jeder anderen parallel angesehen werden.)

Zwei beliebige projectivische Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), die nicht ähnlich sind, können also \Sp{nie} eine Parabel erzeugen, wohl aber können die nämlichen zwei Geraden sowohl Ellipsen als Hyperbeln erzeugen, je nachdem die in ihrem Durchschnitte vereinigten Puncte (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\)) beschaffen sind, welcher Umstand später in Erwägung gezogen werden soll. Der Winkel, den die Geraden unter sich bilden, hat demnach auf die Art des Kegelschnittes keinen Einfluss, sondern nur auf dessen besondere Gestalt, so z. B. giebt es ein System von Punctepaaren, die so beschaffen sind, \NFolio{S1}{335}dass, wenn eins derselben im Durchschnitte der Geraden vereinigt ist, alsdann die letzteren unter einem bestimmten Winkel einen Kreis erzeugen. Werden insbesondere die Durchschnitte \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) der Parallelstrahlen, d. h. die Puncte, deren entsprechende \(\mathfrak{r}_{1}\), \(\mathfrak{q}\) unendlich entfernt sind, im Durchschnitte der Geraden vereinigt, so ist der Kegelschnitt offenbar eine Hyperbel und die Geraden sind die Asymptoten derselben (\Go{or-I19-s36}{§ 36}, III und \Go{or-I19-s38}{§ 38}, IV); daher folgen unmittelbar die bekannten Eigenschaften der Hyperbel: „\Sp{Dass das Rechteck unter den Abschnitten \(\mathfrak{ra}\), \(\mathfrak{q}_{1}\mathfrak{a}_{1}\), oder \(\mathfrak{rb}\), \(\mathfrak{q}_{1}\mathfrak{b}_{1}\), \(\ldots\), welche eine beliebige Tangente \(\mathrm{a}\), oder \(\mathrm{b}\), \(\ldots\) von den Asymptoten (\(\mathrm{A}\), \(\mathrm{A}_{1}\)) abschneidet, eine beständige Grösse hat} (\Go{or-I19-s12}{§ 12});“ „\Sp{dass daher auch der Inhalt des Dreiecks \(\mathfrak{raa}_{1}\), welches die Tangente mit den Asymptoten einschliesst, constant ist,}“ und andere Eigenschaften mehr, die später vollständig aufgezählt werden sollen.

Da die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) im gegenwärtigen Falle (wo sie nicht ähnlich sind) Parallelstrahlen \(\mathrm{r}\), \(\mathrm{q}\) haben, so folgt also:

„\Sp{Dass sowohl bei der Ellipse als bei der Hyperbel die Tangenten paarweise parallel sind}“\Fn{Diese Eigenschaft folgt auch leicht aus der obigen Betrachtung des Kegels (\Go{or-I19-s36}{§ 36}), wie man im zweiten Abschnitte sehen wird.}.

Hierbei folgt auch unmittelbar der oben (\Go{or-I19-s37}{§ 37}) in der Note erwähnte Satz von \Name{Brianchon}, in Bezug auf die Durchschnitte \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) der Parallelstrahlen, wie leicht zu sehen.

Beobachtet man die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), während sie allmälig aus der schiefen in die perspectivische Lage übergehen, so sieht man, dass der Kegelschnitt zuletzt in diejenige Gerade (\(\mathrm{ee}_{1}\)) übergeht, welche den entstehenden Projectionspunct \(\mathfrak{B}\) mit dem Durchschnitte (\(\mathfrak{ee}_{1}\)) der Geraden verbindet, und zwar geht die Ellipse in das durch die Puncte (\(\mathfrak{ee}_{1}\)), \(\mathfrak{B}\) begrenzte Stück, die Hyperbel in die beiden übrigen (unendlichen) Stücke, und die Parabel, bei welcher der Projectionspunct \(\mathfrak{B}\) sich ins Unendliche entfernt (\Go{or-I19-s13}{§ 13}, I), in die eine Hälfte der durch den Punct (\(\mathfrak{ee}_{1}\)) getheilten Geraden (\(\mathrm{ee}_{1}\)) über.

II. So wie bei zwei projectivischen ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einer Ebene concentrisch liegen, entweder \Sp{zwei}, oder \Sp{nur ein}, oder \Sp{gar kein} Paar entsprechende Strahlen sich vereinigen (\Go{or-I19-s16}{§ 16}, II), gleichermassen werden, wenn die Strahlbüschel beliebig liegen, entweder \Sp{zwei}, oder \Sp{nur ein}, oder \Sp{gar kein} Paar entsprechende Strahlen parallel sein; denn lässt man, von jener Lage ausgehend, den einen Strahlbüschel sich so bewegen, dass sich jeder Strahl sich selbst parallel bewegt, so hat man die letztere Lage, und die zuvor vereinigten entsprechenden Strahlenpaare werden sodann parallel sein. Sind aber zwei entsprechende Strahlen parallel, so zeigt dies an, dass der erzeugte Kegelschnitt einen unendlich \NFolio{S1}{336}entfernten Punct habe, nach welchem sie gerichtet sind, daher können dieselben zwei Strahlbüschel im Allgemeinen Kegelschnitte von allen drei Arten erzeugen, je nachdem sie gegen einander gerichtet sind (\Go{or-I19-s36}{§ 36} und \Go{or-I19-s16}{§ 16}, II), und zwar, wie folgt:

a) „\Sp{Zwei gleichliegende projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) können Ellipsen, Parabeln, oder Hyperbeln erzeugen, je nachdem sie gegen einander gerichtet sind, nämlich innerhalb eines bestimmten Spielraumes erzeugen sie nur Ellipsen, an den beiden Grenzen desselben, also in zwei bestimmten Richtungen, wo die Strahlen \(\mathrm{g}\), \(\mathrm{g}_{1}\), oder \(\mathrm{h}\), \(\mathrm{h}_{1}\) parallel sind} (\Go{or-I19-s16}{§ 16}, II), \Sp{erzeugen sie Parabeln, und jenseits dieser Grenzen erzeugen sie nur Hyperbeln.}“ Und

b) „\Sp{Sind die Strahlbüschel ungleichliegend, so erzeugen sie nur Hyperbeln.}“

Da, im Falle die Strahlbüschel eine Hyperbel erzeugen, die zwei Paar paralleler entsprechender Strahlen nothwendiger Weise den Asymptoten parallel sein müssen, weil sie mit diesen nach denselben unendlich entfernten Puncten gerichtet sind, und da die Hyperbel \Sp{gleichseitig} heisst, wenn die Asymptoten zu einander rechtwinklig sind, so folgt also: „\Sp{Dass die Strahlbüschel in beiden vorstehenden Fällen} (a, b) \Sp{eine gleichseitige Hyperbel erzeugen, wenn man sie so gegen einander richtet, dass die Schenkel} (\(\mathrm{s}\) und \(\mathrm{s}_{1}\), \(\mathrm{t}\) und \(\mathrm{t}_{1}\)) \Sp{der entsprechenden rechten Winkel} (\Go{or-I19-s9}{§ 9}, II) \Sp{parallel sind.}“

Sind insbesondere die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) \Sp{gleich}, so erzeugen sie im Falle (a) einen Kreis (\Go{or-I19-s37}{§ 37}) und im Falle (b) eine gleichseitige Hyperbel.

Lässt man die beliebigen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) allmälig in perspectivische Lage übergehen, nämlich dadurch, dass zwei parallele entsprechende Strahlen auf einander fallen, welches also nur von der hyperbolischen und parabolischen Lage aus geschehen kann, so sieht man, dass der Kegelschnitt zuletzt in zwei bestimmte Gerade übergeht, wovon die eine der entstehende perspectivische Durchschnitt \(\mathrm{A}\), und die andere der gemeinschaftliche (durch beide Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gehende) Strahl \(\mathfrak{BB}_{1}\) ist. Bei der parabolischen Lage werden diese zwei Geraden parallel.

Lässt man die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in concentrische Lage übergehen, so geht die Hyperbel in \Sp{zwei} und die Parabel in \Sp{eine Gerade} über, nämlich in diejenigen Geraden, in welchen entsprechende Strahlen zusammenfallen, dagegen zieht sich die Ellipse in den gemeinschaftlichen Mittelpunct (\(\mathfrak{BB}_{1}\)) der Strahlbüschel zusammen.

III. Beim Kegel im Allgemeinen finden keine so wesentlich verschiedene Klassen statt, wie bei seinen Schnitten (\Go{or-I19-s36}{§ 36}), wohl aber bei einem besonderen Falle desselben, er kann nämlich, wie folgt, in Grenzfälle übergehen und besondere Gestalt erhalten.

\NFolio{S1}{337}Der von zwei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) oder ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) erzeugte Kegel (\Go{or-I19-s38}{§ 38}, II) ändert nothwendiger Weise seine Gestalt, je nachdem die Gebilde so oder anders gegen einander gerichtet sind, er kann runder oder platter werden, und wenn insbesondere die Gebilde in perspectivische Lage kommen, so geht der Kegel in folgende Grenzfälle über: bei den Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in \Sp{zwei Ebenen}, wovon die eine der perspectivische Durchschnitt \(\mathfrak{B}\) (\Go{or-I19-s31}{§ 31}) derselben und die andere die durch beide Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) gehende Ebene (\(\varepsilon\varepsilon_{1}\)) ist (in welcher letzteren zwei entsprechende Elemente \(\varepsilon\), \(\varepsilon_{1}\) vereinigt sind), und bei den Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in diejenige \Sp{Ebene}, welche durch die Projectionsaxe \(\mathrm{A}\) derselben und durch die Durchschnittslinie (\(\mathrm{ee}_{1}\)) der Ebenen \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) geht.

Lässt man die nämlichen zwei Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) ihre Lage allmälig so ändern, bis ihre Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) parallel sind, so müssen nothwendiger Weise alle Strahlen des Kegels mit denselben parallel werden, so dass sich sein Mittelpunct \(\mathfrak{D}\) ins Unendliche entfernt. In diesem besonderen Falle heisst die erzeugte Figur nicht mehr Kegel, sondern „\Sp{Cylinder}“, und zwar \Sp{Cylinder zweiten Grades}. Bei dieser besonderen Lage der Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) können, ebenso wie bei zwei projectivischen ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in einer Ebene (II), entweder \Sp{zwei} oder \Sp{nur ein} oder \Sp{gar kein} Paar entsprechende Ebenen parallel sein (\Go{or-I19-s31}{§ 31}, III), und daher kann die Cylinderfläche entweder \Sp{zwei} oder \Sp{nur einen} oder \Sp{gar keinen} unendlich entfernten Strahl haben, wodurch sich drei Klassen von Cylindern von einander unterscheiden, die nach der Reihe \Sp{hyperbolische}, \Sp{parabolische} und \Sp{elliptische} Cylinder heissen. Die Bedingungen, unter welchen die Ebenenbüschel den einen oder den anderen dieser drei Cylinder erzeugen, sind den obigen, unter welchen die ebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) den einen oder anderen der drei Kegelschnitte erzeugen (II), ganz ähnlich. Dies gilt auch von dem besonderen Falle, wenn die Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) \Sp{gleich} sind, in welchem Falle sie nämlich entweder den sogenannten \Sp{geraden}, oder den \Sp{gleichseitig} hyperbolischen Cylinder erzeugen.

Wird der Cylinder von irgend einer Ebene \(\mathrm{E}\) geschnitten, so werden die ihn erzeugenden Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in zwei ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) geschnitten, die sich nothwendiger Weise in Hinsicht paralleler entsprechender Strahlen in gleichem Falle befinden, als die Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in Hinsicht paralleler entsprechender Ebenen (weil parallele Ebenen von jeder anderen Ebene in parallelen Geraden geschnitten werden), daher kann die Ebene \(\mathrm{E}\) den ersten Cylinder nur in einer \Sp{Hyperbel}, den zweiten nur in einer \Sp{Parabel} und den dritten nur in einer \Sp{Ellipse} schneiden (II). Wird die schneidende Ebene \(\mathrm{E}\) den Strahlen der Cylinderfläche oder den Axen \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) parallel, so geht der Schnitt in zwei solche Strahlen \NFolio{S1}{338}über, daher folgt: „\Sp{dass zwei parallele Gerade als Grenzfall sowohl von der Hyperbel, als auch von der Parabel, oder von der Ellipse anzusehen sind.}“

Andererseits kann der Cylinder nur durch solche besondere ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) erzeugt werden, die aus parallelen Strahlen bestehen. Es findet bei ihnen Aehnliches statt, wie oben bei den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) (I).

Der von zwei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), oder von zwei projectivischen ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (deren Strahlen parallel sind) erzeugte Cylinder geht, wenn die Gebilde in perspectivische Lage gelangen, im ersten Falle in \Sp{zwei} und im anderen Falle in \Sp{eine} Ebene über, auf dieselbe Weise wie oben der Kegel.

\Head{\HeadMark{I19-h1788}{Einige Eigenschaften der Kegelschnitte}Einige Eigenschaften der Kegelschnitte.}
\SecKey{I19-s41}41. Wie bereits oben erwähnt (\Go{or-I19-s39}{§ 39}), sollen nun einige bemerkenswerthe Sätze über die Kegelschnitte aus den obigen Fundamentalsätzen (\Go{or-I19-s38}{§ 38}, III, IV) in gedrängter Kürze entwickelt werden.

I. Da die projectivische Beziehung zweier Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) bestimmt ist, sobald irgend drei Paar entsprechende Puncte oder irgend drei Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) gegeben sind, und da ebenso die projectivische Beziehung zweier Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) durch drei entsprechende Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), oder durch deren Durchschnitte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), bestimmt ist (\Go{or-I19-s10}{§ 10}, \(\beta\)), so folgen unmittelbar nachstehende Sätze (\Go{or-I19-s38}{§ 38}, IV):

\begin{Facing}
„\Sp{Durch irgend fünf Tangenten} (\(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\)) \Sp{ist ein Kegelschnitt bestimmt, d. h. fünf beliebige Gerade in einer Ebene können allemal von einem, aber nur von einem einzigen Kegelschnitt berührt werden.}“

\Across
„\Sp{Durch irgend fünf Puncte} (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) \Sp{in einer Ebene ist ein Kegelschnitt bestimmt, d. h. fünf beliebige Puncte in einer Ebene liegen allemal in einem, aber nur in einem einzigen Kegelschnitt.}“

\end{Facing}

Diese Sätze finden immer statt, die gegebenen fünf Elemente mögen eine gegenseitige Lage haben, welche man will, wenn nämlich auch die Grenzfälle, in welche der Kegelschnitt übergehen kann (\Go{or-I19-s40}{§ 40}, I, II), gestattet werden; nur in dem einzigen Falle, wo von den fünf gegebenen Geraden sich vier in einem Puncte schneiden, oder von den fünf gegebenen Puncten vier in einer Geraden liegen, ist der Kegelschnitt nicht vollkommen bestimmt. Wie bei jedem vorgelegten Falle die Gestalt oder Art des Kegelschnittes leicht zu erforschen ist, wird später gezeigt.

II. Aus \Go{or-I19-s24}{§ 24}, III sieht man, wie, wenn irgend fünf Tangenten oder irgend fünf Puncte eines Kegelschnittes gegeben sind, alsdann beliebige \NFolio{S1}{339}andere Tangenten oder beliebige andere Puncte desselben mittelst des Lineals allein zu finden sind.

III. Nach \Go{or-I19-s18}{§ 18} folgt:

\begin{Facing}
1. „\Sp{dass durch irgend einen Punct in der Ebene eines Kegelschnittes im Allgemeinen und höchstens nur zwei Tangenten des letzteren gehen. Nämlich es gehen zwei oder nur eine oder gar keine Tangente durch den genannten Punct, je nachdem derselbe ausserhalb, oder in oder innerhalb des Kegelschnittes liegt.}“

\Across
1. „\Sp{dass irgend eine Gerade in der Ebene eines Kegelschnittes den letzteren im Allgemeinen und höchstens nur in zwei Puncten schneidet. Nämlich die genannte Gerade kann den Kegelschnitt entweder in zwei Puncten schneiden oder nur in einem Punct treffen, d. h. ihn berühren, oder ihm gar nicht begegnen.}“

\end{Facing}

Diese Eigenschaft der Kegelschnitte bewirkt, dass dieselben „\Sp{Linien der zweiten Klasse}“\Fn{\Name{Gergonne} nennt eine Curve, an welche von irgend einem Puncte aus höchstens \(\mathrm{n}\) Tangenten gehen, eine Curve der \(\mathrm{n}^{\text{ten}}\) Klasse.} und „\Sp{Linien der zweiten Ordnung}“ genannt werden. Dieselben Eigenschaften lassen sich auch, mittelst des Kegels (\Go{or-I19-s36}{§ 36}), vom Kreise herleiten.

Es folgt ferner (\Go{or-I19-s18}{§ 18}):

\begin{Facing}
2. „\Sp{dass und wie man, wenn fünf Tangenten eines Kegelschnittes gegeben sind, ohne dass er selbst gezeichnet vorliegt, die durch irgend einen Punct gehenden Tangenten desselben bloss durch Hülfe des Lineals ziehen könne, sobald in derselben Ebene irgend ein Kreis (oder sonstiger Kegelschnitt) gegeben ist.}“

\Across
2. \Sp{dass und wie man, wenn fünf Puncte eines Kegelschnittes gegeben sind, ohne dass er selbst gezeichnet vorliegt, die in irgend einer Geraden liegenden Puncte desselben bloss durch Hülfe des Lineals finden könne, sobald in derselben Ebene irgend ein Kreis (oder sonstiger Kegelschnitt) gegeben ist.}“

\end{Facing}

\SecKey{I19-s42}42. I. Da durch fünf Elemente ein Kegelschnitt bestimmt ist (\Go{or-I19-s41}{§ 41}, I), so müssen zwischen sechs Elementen desselben nothwendiger Weise bestimmte Beziehungen stattfinden; diese Beziehungen sind zum Theil in \Go{or-I19-s24}{§ 24}, I enthalten und lassen sich hier, wie folgt, übertragen (\Go{or-I19-s38}{§ 38}, IV):

\begin{Facing}
1. „\Sp{Bei jedem einem Kegelschnitte umschriebenen Sechsseit (d. h. dessen Seiten Tangenten des Kegelschnittes sind) treffen die drei Hauptdiagonalen, \NFolio{S1}{340}welche nämlich die gegenüberstehenden Ecken verbinden, in irgend einem Puncte zusammen.}“

\Across
1. „\Sp{Bei jedem einem Kegelschnitte eingeschriebenen Sechseck (d. h. dessen Ecken im Kegelschnitte liegen) liegen die drei Durchschnittspuncte} \NFolioR{S1}{340}\Sp{der einander gegenüberstehenden Seitenpaare allemal in irgend einer Geraden.}“

\end{Facing}

\Center{Und umgekehrt:}
\begin{Facing}
2. „\Sp{Treffen die drei Hauptdiagonalen eines Sechsseits in irgend einem Puncte zusammen, so werden seine Seiten von irgend einem bestimmten Kegelschnitte berührt.}“

\Across
2. „\Sp{Liegen die drei Durchschnitte der gegenüberstehenden Seitenpaare eines Sechsecks in irgend einer Geraden, so liegen seine Ecken in irgend einem Kegelschnitte.}“

\end{Facing}

Den Satz rechts (1) hat \Name{Pascal}\Fn{In seinem \emph{Essai sur les Coniques.}} und den links \Name{Brianchon}\Fn{Im XIII. Heft des \emph{Journal de l'Ecole Polytechnique.}} zuerst bekannt gemacht. \Name{Pascal} nannte das betreffende Sechseck „\emph{Hexagrammum mysticum.}“ In einer Abhandlung, die verloren gegangen ist, soll er eine vollständige Behandlung der Kegelschnitte auf seinen Satz gegründet haben. Später wurde der \Name{Pascal}sche Satz vornehmlich von \Name{Mac-Laurin}, \Name{Robert Simson} und \Name{Carnot} bewiesen, und auch \Name{Schwab} theilt denselben, im Anhange zu \emph{Euklides Data}, insbesondere vom Kreise mit. Seit \Name{Brianchon} seinen Satz entdeckt hat, erkannte man besonders die Wichtigkeit der beiden Sätze für die Betrachtung der Kegelschnitte, und deshalb wurden sie in neuerer Zeit so häufig und verschiedenartig bewiesen, wie nur selten geometrischen Sätzen gleiche Aufmerksamkeit zu Theil ward. Namentlich haben sich damit die französischen Mathematiker \Name{Gergonne}, \Name{Poncelet}, \Name{Chasles}, \Name{Sturm}, \Name{Bobillier} u. a. m., der belgische \Name{Dandelin} und die deutschen \Name{Moebius} und \Name{Plücker} beschäftigt. Die gegenwärtige Ableitung der Sätze beleuchtet sie von einer neuen Seite, sie zeigt, dass dieselben nicht die eigentliche Grundlage für die Untersuchung der Kegelschnitte sind, sondern dass sie vielmehr, mit vielen anderen Eigenschaften zugleich, aus einer umfassenderen Quelle, nämlich aus der Beziehung projectivischer Gebilde, sehr leicht und klar hervorgehen. Eine wesentliche Vervollständigung der beiden Sätze habe ich zuerst bekannt gemacht im XVIII. Bande der \emph{Annales de Mathématiques}\Fn{Cf. \Go{or-f-S1-224}{S. 224} dieser Ausgabe.}; dieselbe soll auch hier weiter unten (im Anhange) wiederum zum Beweise vorgelegt werden.

Die früheren Sätze (\Go{or-I19-s23}{§ 23}, III) sind als Grenzfälle der vorstehenden anzusehen, wie man leicht bemerken wird (\Go{or-I19-s40}{§ 40}).

Die oben stehenden Sätze (1, 2) können auch auf eine andere Art aufgefasst und ausgesprochen werden, und zwar so, dass statt des jedesmaligen Sechsecks zwei Dreiecke betrachtet werden, welche durch dieselben \NFolio{S1}{341}sechs Elemente bestimmt sind, nämlich statt des umschriebenen Sechsecks diejenigen zwei Dreiecke, wovon das eine die erste, dritte und fünfte, und das andere die zweite, vierte und sechste Ecke des Sechsecks zu Ecken hat, und statt des eingeschriebenen Sechsecks diejenigen zwei Dreiecke, von denen das eine die erste, dritte und fünfte, und das andere die zweite, vierte und sechste Seite desselben zu Seiten hat. In dieser Hinsicht lauten die Sätze, wie folgt:

\begin{Facing}
3. „\Sp{Treffen die drei Geraden, welche die Ecken zweier in einer Ebene liegenden Dreiecke, in irgend einer Ordnung paarweise genommen, verbinden, in irgend einem Puncte zusammen, so werden die übrigen sechs Geraden, welche die Ecken des einen Dreiecks mit denen des anderen verbinden, allemal von irgend einem Kegelschnitte berührt.}“ \Sp{Und auch umgekehrt.}

\Across
3. „\Sp{Liegen die drei Puncte, in welchen die Seiten zweier in einer Ebene liegenden Dreiseite, in irgend einer Ordnung paarweise genommen, sich schneiden, in irgend einer Geraden, so liegen die übrigen sechs Puncte, in welchen die Seiten des einen Dreiseits die des anderen schneiden, allemal in irgend einem Kegelschnitte.}“ \Sp{Und auch umgekehrt.}

\end{Facing}

II. Vermöge der Schlussbemerkungen in den Sätzen (\Go{or-I19-s38}{§ 38}, IV) folgt, dass, wie bei der obigen Aufgabe (\Go{or-I19-s24}{§ 24}, III, b, \(\beta\)) bei zwei schiefliegenden projectivischen Gebilden (\(\mathrm{A}\), \(\mathrm{A}_{1}\) oder \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)) die den vereinigten Elementen (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\) oder \(\mathrm{d}\), \(\mathrm{e}_{1}\)) entsprechenden Elemente (\(\mathfrak{d}_{1}\), \(\mathfrak{e}\) oder \(\mathrm{d}_{1}\), \(\mathrm{e}\)) gefunden worden, durch dasselbe Verfahren auch:

\begin{Facing}
„\Sp{wenn fünf beliebige Tangenten eines Kegelschnittes gegeben sind, die Berührungspuncte derselben nur mit Hülfe des Lineals gefunden werden können.}“

\Across
„\Sp{wenn fünf beliebige Puncte eines Kegelschnittes gegeben sind, die Tangenten in denselben nur mit Hülfe des Lineals gefunden werden können.}“

\end{Facing}

Es sind darin zugleich die nachstehenden bekannten Sätze enthalten:

\begin{Facing}
„\Sp{Bei jedem einem Kegelschnitte umschriebenen Fünfeck treffen die Diagonalen, welche irgend zwei Eckenpaare verbinden, und die Gerade, welche die jedesmalige fünfte Ecke mit dem Berührungspuncte der gegenüberstehenden Seite verbindet,} \NFolio{S1}{342}\Sp{einander in irgend einem Puncte.}“

\Across
„\Sp{Bei jedem einem Kegelschnitte eingeschriebenen Fünfecke liegen die Durchschnittspuncte irgend zweier Seitenpaare und der Durchschnittspunct, welchen die jedesmalige fünfte Seite mit der Tangente in der gegenüberstehenden Ecke bildet,} \NFolioR{S1}{342}\Sp{allemal in irgend einer Geraden.}“

\end{Facing}

III. Die Sätze in \Go{or-I19-s24}{§ 24}, II lassen sich hier, mit anderen Worten, wie folgt, wiederholen (\Go{or-I19-s38}{§ 38}, IV):

\begin{Facing}
1. „\Sp{Bei allen einem Kegelschnitte umschriebenen Vierseiten, bei welchen ein Paar gegenüberstehende Seiten in irgend zwei festen Tangenten desselben sich befinden, liegt der Durchschnittspunct der Geraden, welche durch die gegenüberstehenden Ecken gehen (Diagonalen), in einer und derselben bestimmten Geraden, die nämlich durch die Berührungspuncte jener zwei festen Tangenten geht.}“

\Across
1. „\Sp{Bei allen einem Kegelschnitte eingeschriebenen Vierecken, bei welchen das eine Paar gegenüberstehende Ecken in irgend zwei festen Puncten desselben sich befinden, geht die Gerade, welche die Durchschnittspuncte der gegenüberstehenden Seiten verbindet, durch einen und denselben bestimmten Punct, der nämlich in den zu jenen festen Puncten gehörigen Tangenten liegt (ihr Durchschnittspunct ist).}“

\end{Facing}

Diese allgemein bekannten Sätze werden kürzer, wie folgt, ausgesprochen:

\begin{Facing}
2. „\Sp{Bei jedem einem Kegelschnitte umschriebenen Vierseit gehen die beiden Diagonalen und die Gerade, welche die Berührungspuncte zweier gegenüberstehender Seiten verbindet, durch einen und denselben Punct.}“

\Across
2. „\Sp{Bei jedem einem Kegelschnitte eingeschriebenen Vierecke liegen die Durchschnittspuncte der gegenüberstehenden Seiten und der Durchschnitt der Tangenten in zwei gegenüberstehenden Ecken in einer Geraden.}“

\end{Facing}

Oder für das vollständige Vierseit, welches durch irgend vier Tangenten eines Kegelschnittes gebildet wird, und für das vollständige Viereck, welches durch irgend vier Puncte eines Kegelschnittes bestimmt wird, da jedes drei einfache Vierecke (oder Vierseite) enthält (\Go{or-I19-s19}{§ 19}), folgen daraus unmittelbar nachstehende Eigenschaften:

3. „\Sp{Werden irgend vier Tangenten eines Kegelschnittes als ein vollständiges Vierseit und ihre vier Berührungspuncte als ein vollständiges Viereck angesehen, sind etwa \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\)} (\Go{or-fig-I19.39}{Fig. 39}) \Sp{die vier Tangenten und \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) die vier Berührungspuncte, so findet zwischen denselben folgende Beziehung statt:}

\Figs{\OneFig{I19.39}{39}}
\begin{Facing}
\Sp{Die drei Diagonalen \(\mathfrak{bg}\), \(\mathfrak{cf}\), \(\mathfrak{de}\) des vollständigen Vierseits} \NFolio{S1}{343}\Sp{fallen mit den drei Geraden \(\mathfrak{xy}\), \(\mathfrak{xz}\), \(\mathfrak{yz}\), welche die Durchschnitte \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) der gegenüberstehenden Seiten des vollständigen Vierecks verbinden, zusammen.}“

\Across
\Sp{Die drei Durchschnitte \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) der gegenüberstehenden Seiten \NFolioR{S1}{343}des vollständigen Vierecks fallen mit den drei Durchschnitten \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) der Diagonalen des vollständigen Vierseits zusammen.}“

\end{Facing}

Zufolge dieses Satzes kann man also, wie man sieht, sehr leicht mittelst des Lineals:

\begin{Facing}
4. „\Sp{wenn irgend vier Tangenten \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) eines Kegelschnittes und der Berührungspunct einer derselben, etwa \(\mathfrak{a}\), gegeben sind, die Berührungspuncte \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) der drei übrigen Tangenten finden.}“ Denn durch die vier Tangenten sind die Puncte \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) gegeben, durch diese und durch \(\mathfrak{a}\) werden die Strahlen \(\mathrm{d}\), \(\mathrm{c}\), \(\mathrm{b}\) bestimmt, welche durch die gesuchten Puncte \(\mathfrak{a}_{3}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{1}\) gehen.

\Across
4. „\Sp{wenn irgend vier Puncte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) eines Kegelschnittes und die Tangente in einem derselben, etwa \(\mathrm{A}\), gegeben sind, die Tangenten \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) in den drei übrigen Puncten finden.}“ Denn durch die vier Puncte sind die Geraden \(\mathfrak{xy}\), \(\mathfrak{xz}\), \(\mathfrak{yz}\) bestimmt, durch diese und durch \(\mathrm{A}\) sind die Puncte \(\mathfrak{d}\), \(\mathfrak{c}\), \(\mathfrak{b}\) gegeben, welche in den gesuchten Tangenten \(\mathrm{A}_{3}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) liegen.

\end{Facing}

IV. Die Sätze in II und III, nebst vielen anderen Sätzen, kann man, wie es einige französische Mathematiker gethan haben, dadurch aus den Sätzen in I ableiten, dass man von den jedesmaligen sechs Elementen des Kegelschnittes allmälig ein oder zwei Paar u. s. w. sich vereinigen lässt. Auf diese Weise folgen z. B., wenn man in I, 3 die beiden Dreiecke (sowohl links als rechts) sich allmälig so verändern lässt, dass die Seiten des einen zuletzt den Kegelschnitt berühren, wobei dann nothwendiger Weise die Ecken des anderen in die Berührungspuncte der Seiten des ersteren zu liegen kommen, unmittelbar nachstehende bekannte Sätze:

\begin{Facing}
1. „\Sp{Bei jedem einem Kegelschnitte umschriebenen Dreiseit treffen die drei Geraden, welche die Ecken mit den Berührungspuncten der gegenüberstehenden Seiten verbinden, in irgend einem Puncte zusammen.}“

\Across
1. „\Sp{Bei jedem einem Kegelschnitte eingeschriebenen Dreiecke liegen die drei Puncte, in welchen die Seiten von den Tangenten in den gegenüberstehenden Ecken geschnitten werden, in irgend einer Geraden.}“

\end{Facing}

\Center{Und umgekehrt:}
\begin{Facing}
2. „\Sp{Zieht man aus den Ecken eines Dreiecks durch irgend einen Punct drei Gerade, \NFolio{S1}{344}so begegnen diese den gegenüberstehenden Seiten in drei solchen Puncten, in welchen sie von irgend einem bestimmten Kegelschnitte berührt werden.}“

\Across
2. „\Sp{Schneidet man die Seiten eines Dreiecks durch irgend eine Gerade, so sind} \NFolioR{S1}{344}\Sp{die drei Geraden, welche die Durchschnitte mit den gegenüberstehenden Ecken verbinden, Tangenten irgend eines bestimmten, dem Dreiecke umschriebenen Kegelschnittes.}“

\end{Facing}

Man sieht, wie man vermöge dieser Sätze sehr leicht:

\begin{Facing}
3. „\Sp{wenn irgend drei Tangenten eines Kegelschnittes und die Berührungspuncte zweier derselben gegeben sind, den Berührungspunct der dritten finden kann.}“

\Across
3. „\Sp{wenn irgend drei Puncte eines Kegelschnittes und die Tangenten in zweien derselben gegeben sind, die Tangente im dritten finden kann.}“

\end{Facing}

Die vorstehenden Sätze sind vieler Folgerungen fähig, die aber gegenwärtig nicht ausgeführt werden dürfen; später soll ein Theil davon entwickelt werden. Eine grosse Reihe von Sätzen, mit denen sie in Beziehung stehen, habe ich im ersten und zweiten Hefte des XIX. Bandes der \emph{Annales de Mathématiques} bekannt gemacht\Fn{Cf. S. 189---210 dieser Ausgabe.}.

\SecKey{I19-s43}43. I. Andere Beziehungen zwischen sechs gleichnamigen Elementen eines Kegelschnittes (\Go{or-I19-s42}{§ 42}, I) gründen sich auf die Gleichheit der Doppelverhältnisse bei projectivischen Gebilden und lauten, wie folgt (\Go{or-I19-s10}{§ 10}, \(\alpha\) und \Go{or-I19-s38}{§ 38}, III):

\begin{Facing}
1. „\Sp{Bei irgend sechs Tangenten eines Kegelschnittes werden je zwei von den jedesmaligen vier übrigen so geschnitten, dass die Doppelverhältnisse aus den Abschnitten gleich sind.}“ Oder

„\Sp{Irgend vier feste Tangenten eines Kegelschnittes schneiden alle übrigen Tangenten desselben nach einem und demselben Doppelverhältnisse.}“

\Across
1. „\Sp{Bei irgend sechs Puncten eines Kegelschnittes bestimmen je zwei mit den vier übrigen solche Strahlen, dass die Doppelverhältnisse der Sinusse der dazwischen liegenden Winkel gleich sind.}“ Oder

„\Sp{Irgend vier feste Puncte eines Kegelschnittes bestimmen mit jedem anderen Puncte desselben vier Strahlen, denen ein und dasselbe Doppelverhältniss zukommt.}“

\end{Facing}

\Center{Und umgekehrt:}
\begin{Facing}
2. „\Sp{Alle möglichen Geraden, welche von irgend vier festen Geraden nach einem und demselben Doppelverhältniss \NFolio{S1}{345}geschnitten werden, sind, sammt den vier festen Geraden, Tangenten irgend eines bestimmten Kegelschnittes.}“

\Across
2. „\Sp{Alle möglichen Puncte, welche mit irgend vier festen Puncten vier solche Strahlen bestimmen, denen ein gegebenes \NFolioR{S1}{345}Doppelverhältniss zukommt, liegen in irgend einem, durch die vier festen Puncte gehenden Kegelschnitt.}“

\end{Facing}

Die Sätze links sind, unter anderer Form abgefasst, bekannt.

Die vielen Folgerungen, die sich aus den vorstehenden Sätzen ziehen lassen, müssen hier übergangen werden; nur der nachstehende besondere Fall soll gegenwärtig in Betracht gezogen werden.

II. Wenn bei den vorigen Sätzen die erwähnten Doppelverhältnisse den besonderen Werth \(=1\) haben, so dass also die jedesmaligen betreffenden vier Elemente harmonisch sind (\Go{or-I19-s12}{§ 12}, II), so lauten die Sätze insbesondere, wie folgt:

\begin{Facing}
1. „\Sp{Schneiden vier Tangenten eines Kegelschnittes irgend eine fünfte harmonisch, so schneiden sie auch jede andere Tangente desselben ebenso.}“

\Across
1. „\Sp{Bestimmen vier Puncte eines Kegelschnittes mit irgend einem fünften harmonische Strahlen, so thun sie mit jedem anderen Puncte desselben ein Gleiches.}“

\end{Facing}

\Center{Und umgekehrt:}
\begin{Facing}
2. „\Sp{Alle Geraden, welche von irgend vier festen Geraden harmonisch geschnitten werden, berühren einen bestimmten Kegelschnitt, welcher auch von jenen festen Geraden berührt wird.}“

\Across
2. „\Sp{Alle Puncte, welche mit irgend vier festen Puncten vier harmonische Strahlen bestimmen, liegen in einem bestimmten Kegelschnitt, der durch jene festen Puncte geht.}“

\end{Facing}

Die vier festen Tangenten sollen in Bezug auf den betreffenden Kegelschnitt „\Sp{vier harmonische Tangenten}“, und umgekehrt soll der Kegelschnitt in Bezug auf das durch jene gebildete Vierseit „\Sp{der eingeschriebene harmonische Kegelschnitt}“ genannt werden. Eben so sollen andererseits die vier festen Puncte in Bezug auf den zugehörigen Kegelschnitt „\Sp{vier harmonische Puncte,}“ und umgekehrt der Kegelschnitt in Bezug auf das durch die Puncte bestimmte Viereck „\Sp{der umschriebene harmonische Kegelschnitt}“ heissen. Um diese Eigenschaften vollständig aufzuklären, müssen hier noch folgende Betrachtungen hinzugefügt werden.

Sind \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{or-fig-I19.40}{Fig. 40}) irgend vier harmonische Tangenten eines Kegelschnittes, und ist \(\mathrm{A}_{4}\) eine beliebige fünfte Tangente desselben, so sind also die vier Puncte \(\mathfrak{h}\), \(\mathfrak{i}\), \(\mathfrak{k}\), \(\mathfrak{l}\), in welchen sie von jenen geschnitten wird, harmonisch. Nun sind z. B. \(\mathrm{A}\) und \(\mathrm{A}_{4}\) in Ansehung der Puncte, in welchen sie von den übrigen Tangenten geschnitten werden, projectivisch, \NFolio{S1}{346}und zwar entspricht dem Puncte \(\mathfrak{h}\) in \(\mathrm{A}_{4}\) der Berührungspunct \(\mathfrak{a}\) in \(\mathrm{A}\) (\Go{or-I19-s38}{§ 38}, III), so dass also den vier Puncten \(\mathfrak{h}\), \(\mathfrak{i}\), \(\mathfrak{k}\), \(\mathfrak{l}\) in \(\mathrm{A}_{4}\) die vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) in \(\mathrm{A}\) entsprechen; folglich sind auch die vier letzteren Puncte harmonisch. Gleiches folgt für die drei übrigen Tangenten \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\). Wenn aber sowohl \(\mathfrak{c}\), \(\mathfrak{b}\), \(\mathfrak{a}\), \(\mathfrak{d}\) als \(\mathfrak{c}\), \(\mathfrak{e}\), \(\mathfrak{a}_{2}\), \(\mathfrak{g}\) harmonisch sind, so müssen die drei Geraden \(\mathfrak{be}\), \(\mathfrak{aa}_{2}\), \(\mathfrak{dg}\) einander in einem und demselben Puncte \(\mathfrak{f}\) treffen (\Go{or-I19-s12}{§ 12} und \Go{or-I19-s14}{§ 14}). Aus gleichen Gründen liegen die Berührungspuncte \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{3}\) der sich zugeordneten harmonischen Tangenten \(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) mit dem Durchschnitte \(\mathfrak{c}\) der beiden übrigen \(\mathrm{A}\), \(\mathrm{A}_{2}\) in einer Geraden \(\mathfrak{ca}_{1}\mathfrak{a}_{3}\).

\Figs{\OneFig{I19.40}{40}}
Sind andererseits \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) (\Go{or-fig-I19.41}{Fig. 41}) irgend vier harmonische Puncte in einem Kegelschnitte, und ist \(\mathfrak{B}_{4}\) ein beliebiger fünfter Punct desselben, so sind also die vier Strahlen \(\mathrm{h}\), \(\mathrm{i}\), \(\mathrm{k}\), \(\mathrm{l}\) harmonisch, und da die Strahlbüschel \(\mathfrak{B}_{4}\) und \(\mathfrak{B}\) in Ansehung der Strahlen \(\mathrm{h}\), \(\mathrm{i}\), \(\mathrm{k}\), \(\mathrm{l}\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), wo nämlich \(\mathrm{a}\) die Tangente im Mittelpuncte \(\mathfrak{B}\) ist, projectivisch sind (\Go{or-I19-s38}{§ 38}, III), so sind folglich auch die vier Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) harmonisch. Gleiches findet für die drei übrigen Puncte \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) statt. Wenn aber sowohl \(\mathrm{c}\), \(\mathrm{b}\), \(\mathrm{a}\), \(\mathrm{d}\) als \(\mathrm{c}\), \(\mathrm{e}\), \(\mathrm{a}_{2}\), \(\mathrm{g}\) harmonisch sind, so müssen die drei Puncte \(\mathfrak{B}_{1}\), \(\mathfrak{c}\), \(\mathfrak{B}_{3}\) in einer Geraden liegen (\Go{or-I19-s12}{§ 12} und \Go{or-I19-s14}{14}). Aus ähnlichen Gründen müssen die Tangenten \(\mathrm{a}_{1}\), \(\mathrm{a}_{3}\) in den zwei sich zugeordneten harmonischen Puncten \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{3}\) mit der durch die zwei übrigen (zugeordneten) Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{2}\) bestimmten Geraden \(\mathrm{c}\) in einem Puncte \(\mathfrak{f}\) zusammentreffen.

\Figs{\OneFig{I19.41}{41}}
Aus dieser Betrachtung fliesst Folgendes:

\begin{Facing}
3. „\Sp{Irgend vier harmonische Tangenten eines Kegelschnittes haben solche Beziehung zu einander, dass \(\alpha\)) der Berührungspunct einer jeden zu den drei Puncten, in welchen sie von den drei übrigen geschnitten wird, der vierte harmonische Punct ist, und zwar demjenigen zugeordnet, in welchem die jedesmalige Tangente von der ihr zugeordneten geschnitten wird; und dass \(\beta\)) die Berührungspuncte je zweier zugeordneten Tangenten und der Durchschnitt der zwei übrigen Tangenten in einer Geraden liegen.}“ Und umgekehrt: \(\gamma\)) „\Sp{Erfüllen vier} \NFolio{S1}{347}\Sp{Tangenten eines Kegelschnittes eine der zwei Bedingungen} (\(\alpha\)), (\(\beta\)), \Sp{so sind sie harmonisch.}“ Daher folgt weiter (\(\gamma\) rechts): \(\delta\)) „\Sp{dass vier harmonische Tangenten eines Kegelschnittes diesen in vier harmonischen Puncten berühren.}“

\Across
3. „\Sp{Irgend vier harmonische Puncte eines Kegelschnittes haben solche Beziehung zu einander, dass \(\alpha\)) die Tangente in jedem zu den drei Strahlen, welche er mit den drei übrigen bestimmt, der vierte harmonische Strahl ist, und zwar demjenigen zugeordnet, welcher durch den, dem jedesmaligen Puncte zugeordneten Punct geht; und dass \(\beta\)) die Tangenten in je zwei zugeordneten Puncten und die Gerade, welche die zwei übrigen Puncte verbindet, durch einen Punct gehen.}“ Und umgekehrt: \(\gamma\)) „\Sp{Erfüllen vier Puncte eines Kegelschnittes} \NFolioR{S1}{347}\Sp{eine der zwei Bedingungen} (\(\alpha\)), (\(\beta\)), \Sp{so sind sie harmonisch.}“ Daher folgt weiter (\(\gamma\) links): \(\delta\)) „\Sp{dass vier Tangenten eines Kegelschnittes, die ihn in vier harmonischen Puncten berühren, ebenfalls harmonisch sind.}“

\end{Facing}

Mittelst dieser Eigenschaften lassen sich nachstehende Aufgaben sehr leicht lösen:

\begin{Facing}
4. „\Sp{Die einem gegebenen Vierseit eingeschriebenen drei harmonischen Kegelschnitte zu finden, d. h. die Puncte anzugeben, in welchen sie die gegebenen Geraden berühren.}“

\Across
4. „\Sp{Die einem gegebenen Viereck umschriebenen drei harmonischen Kegelschnitte zu finden, d. h. die Tangenten anzugeben, von welchen sie in den gegebenen Puncten berührt werden.}“

\end{Facing}

Da nämlich die Seiten des gegebenen Vierseits, etwa \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{or-fig-I19.42}{Fig. 42}), auf drei verschiedene Arten einander zugeordnet werden können (\Go{or-I19-s4}{§ 4}), nämlich entweder a) \(\mathrm{A}\) und \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) und \(\mathrm{A}_{3}\), oder b) \(\mathrm{A}\) und \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{3}\), oder c) \(\mathrm{A}\) und \(\mathrm{A}_{3}\), \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\), so giebt es auch drei eingeschriebene harmonische Kegelschnitte, deren Berührungspuncte unmittelbar, wie folgt, gefunden werden. Sind \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) die Durchschnitte der drei Diagonalen des Vierseits, so müssen, im Falle (a) die Berührungspuncte \(\mathfrak{i}\), \(\mathfrak{i}_{1}\) einerseits mit \(\mathfrak{g}\) (3, \(\beta\)), und andererseits mit \(\mathfrak{z}\) (\Go{or-I19-s42}{§ 42}, III) in einer Geraden liegen, folglich müssen sie in der Geraden \(\mathfrak{gz}\) liegen. Ebenso sind die zwei übrigen Berührungspuncte \(\mathfrak{i}_{2}\), \(\mathfrak{i}_{3}\) durch die Gerade \(\mathfrak{bz}\) gegeben. Aus gleichen Gründen sind im Falle (b) die beiden Paar Berührungspuncte \(\mathfrak{a}\) und \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{1}\) und \(\mathfrak{a}_{3}\) mittelst der Geraden \(\mathfrak{fy}\), \(\mathfrak{cy}\) gegeben; und ebenso werden im Falle (c) die gesuchten zwei Paar Berührungspuncte \(\mathfrak{h}\) und \(\mathfrak{h}_{3}\), \(\mathfrak{h}_{1}\) und \(\mathfrak{h}_{2}\) bloss durch Ziehen der Geraden \(\mathfrak{ez}\), \(\mathfrak{dz}\)\Sic{68} gefunden. --- Andererseits, d. h. bei der Aufgabe rechts, werden die gesuchten Tangenten durch ein entsprechendes Verfahren gefunden, was Jeder leicht wird ausführen können.

\Figs{\OneFig{I19.42}{42}}
\begin{Facing}
5. „\Sp{Zu irgend drei gegebenen Tangenten eines Kegelschnittes die vierte harmonische zu finden.}“

\Across
5. „\Sp{Zu irgend drei gegebenen Puncten eines Kegelschnittes den vierten harmonischen zu finden.}“

\end{Facing}

Es darf kaum erinnert werden, dass die Auflösung dieser Aufgaben unmittelbar aus (3, \(\beta\)) folgt. Jeder Aufgabe kommen, vermöge der verschiedenen Zuordnungen, drei Auflösungen zu.

\NFolio{S1}{348}So wie zu zwei festen Puncten \(\mathfrak{h}\), \(\mathfrak{k}\) in einer Geraden \(\mathrm{A}_{4}\) (\Go{or-fig-I19.40}{Fig. 40}) unzählige Paare von zugeordneten harmonischen Puncten \(\mathfrak{i}\), \(\mathfrak{l}\) möglich sind (\Go{or-I19-s8}{§ 8}, III), ebenso sind also auch zu irgend zwei festen Tangenten \(\mathrm{A}\), \(\mathrm{A}_{2}\) eines Kegelschnittes unzählige Paare von zugeordneten harmonischen Tangenten \(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) möglich, und es muss (zufolge 3, \(\beta\)) der Durchschnitt \(\mathfrak{f}\) eines jeden der letzteren Paare in der Geraden \(\mathfrak{aa}_{2}\) liegen, welche durch die Berührungspuncte jenes festen Tangentenpaares geht, und die verschiedenen Paare Berührungspuncte derselben müssen in Geraden \(\mathfrak{a}_{1}\mathfrak{a}_{3}\), \(\ldots\) liegen, welche sämmtlich durch den Durchschnitt \(\mathfrak{c}\) der festen Tangenten gehen. Andererseits folgt Entsprechendes. Daher folgen weiter nachstehende Sätze:

\begin{Facing}
6. „\Sp{In Bezug auf irgend zwei Tangenten \(\mathrm{A}\), \(\mathrm{A}_{2}\) eines Kegelschnittes giebt es unzählige zugeordnete harmonische Tangentenpaare, nämlich jede zwei Tangenten} (\(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\)), \Sp{deren Durchschnitt} (\(\mathfrak{f}\)) \Sp{in derjenigen Geraden \(\mathfrak{aa}_{2}\) liegt, welche durch die Berührungspuncte jener zwei geht, sind ein solches Paar.}“

\Across
6. „\Sp{In Bezug auf irgend zwei Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{2}\) eines Kegelschnittes giebt es unzählige zugeordnete harmonische Punctepaare, nämlich jede zwei Puncte} (\(\mathfrak{B}_{1}\), \(\mathfrak{B}_{3}\)), \Sp{die in einer Geraden} (\(\mathrm{f}\)) \Sp{liegen, welche durch den Durchschnitt der Tangenten in jenen Puncten geht, sind ein solches Paar.}“

\end{Facing}

Diese Sätze gestatten verschiedene Umkehrungen, wovon einige, als Theile umfassenderer Sätze, im nächsten Paragraph folgen\Fn{Auch enthalten sie besondere Fälle, die später, bei Untersuchung der conjugirten Durchmesser der Kegelschnitte, in Betracht kommen, nämlich man wird finden, dass die Scheitel irgend zweier conjugirten Durchmesser eines Kegelschnittes vier harmonische Puncte, und die ihnen zugehörigen Tangenten vier harmonische Tangenten desselben sind.}.

\Head{\HeadMark{I19-h1875}{Harmonische Pole und Gerade in Bezug auf einen Kegelschnitt}Harmonische Pole und Gerade in Bezug auf einen Kegelschnitt.}
\SecKey{I19-s44}44. Aus vorhergehenden Sätzen folgt leicht eine merkwürdige Eigenschaft der Kegelschnitte, die für mancherlei Untersuchungen sehr fruchtbar und in neuerer Zeit, seit \Name{Monge} sie in Anregung gebracht, mit gutem Erfolge benutzt worden ist. Das Wesentlichste davon soll hier kurz angedeutet werden.

Es seien \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{or-fig-I19.43}{Fig. 43}) irgend vier Tangenten eines Kegelschnittes und \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) ihre Berührungspuncte, so kommen dem Vierseit \(\mathrm{AA}_{1}\mathrm{A}_{2}\mathrm{A}_{3}\) und dem Viereck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\), ausser den in \Go{or-I19-s42}{§ 42}, III, 3 angegebenen Beziehungen, auch noch die in \Go{or-I19-s20}{§ 20}, I ausgesprochenen Eigenschaften zu, wonach unter anderen z. B. die vier Strahlen \(\mathfrak{za}\), \(\mathfrak{zy}\), \(\mathfrak{za}_{3}\), \(\mathfrak{zx}\) harmonisch sind. Diese Strahlen werden also jede Gerade harmonisch \NFolio{S1}{349}schneiden (\Go{or-I19-s8}{§ 8}, II), so dass sowohl die vier Puncte \(\mathfrak{a}\), \(\mathfrak{r}\), \(\mathfrak{a}_{3}\), \(\mathfrak{x}\), als \(\mathfrak{a}\), \(\mathfrak{y}\), \(\mathfrak{a}_{2}\), \(\mathfrak{u}\), als \(\mathfrak{a}_{1}\), \(\mathfrak{y}\), \(\mathfrak{a}_{3}\), \(\mathfrak{v}\), als \(\mathfrak{a}_{1}\), \(\mathfrak{s}\), \(\mathfrak{a}_{2}\), \(\mathfrak{x}\) harmonisch sind. Vermöge dieser Puncte sind ferner sowohl die vier Strahlen \(\mathfrak{fa}_{1}\), \(\mathfrak{fy}\), \(\mathfrak{fa}_{3}\), \(\mathfrak{fv}\), als \(\mathfrak{ea}_{1}\), \(\mathfrak{es}\), \(\mathfrak{ea}_{2}\), \(\mathfrak{ex}\) harmonisch. Da zu den drei Puncten \(\mathfrak{a}\), \(\mathfrak{a}_{2}\), \(\mathfrak{u}\) nur ein einziger, dem \(\mathfrak{u}\) zugeordneter, vierter harmonischer Punct \(\mathfrak{y}\) möglich ist, so muss also, wenn der Kegelschnitt nebst den Tangenten \(\mathrm{A}\), \(\mathrm{A}_{2}\) und der Geraden \(\mathfrak{cu}\) fest bleiben, die Berührungssehne \(\mathfrak{a}_{1}\mathfrak{a}_{3}\) der Tangenten \(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) stets durch denselben festen Punct \(\mathfrak{y}\) gehen, wo man auch den Durchschnitt \(\mathfrak{f}\) der Tangenten auf der festen Geraden \(\mathfrak{cu}\) annehmen mag; aus ähnlichen Gründen muss, wenn der Kegelschnitt nebst den Tangenten \(\mathrm{A}\), \(\mathrm{A}_{3}\) und der Geraden \(\mathfrak{dr}\) fest bleiben, die Gerade \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), welche die Berührungspuncte der Tangenten \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) verbindet, immerhin durch den festen Punct \(\mathfrak{x}\) gehen, wo man auch den Durchschnitt \(\mathfrak{e}\) dieser Tangenten längs der festen Geraden \(\mathfrak{dr}\) hinrücken mag. Wird noch bemerkt, dass (zufolge \Go{or-I19-s43}{§ 43}, II, 3, \(\beta\)) die Gerade \(\mathfrak{de}\) durch die Berührungspuncte \(\mathfrak{p}\), \(\mathfrak{q}\) der sich in \(\mathfrak{x}\) schneidenden Tangenten \(\mathfrak{xp}\), \(\mathfrak{xq}\) geht (dies würde auch folgen, wenn man die drei Puncte \(\mathfrak{e}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) allmälig mit \(\mathfrak{p}\) oder \(\mathfrak{q}\) zusammenfallen liesse), so folgen zusammengenommen nachstehende Sätze:

\Figs{\OneFig{I19.43}{43}}
\begin{Facing}
I. „\Sp{Dreht sich eine Gerade} (\(\mathfrak{a}_{1}\mathfrak{a}_{3}\) oder \(\mathfrak{a}_{1}\mathfrak{a}_{2}\)), \Sp{die einen Kegelschnitt schneidet, um irgend einen (in ihr liegenden) festen Punct} (\(\mathfrak{y}\) oder \(\mathfrak{x}\)), \(\alpha\)) \Sp{so ist der Ort desjenigen Punctes} (\(\mathfrak{v}\) oder \(\mathfrak{s}\)), \Sp{welcher zu den zwei Durchschnittspuncten} (\(\mathfrak{a}_{1}\), \(\mathfrak{a}_{3}\) oder \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\)) \Sp{und dem festen Puncte der vierte, und zwar dem letzteren zugeordnete, harmonische Punct ist, eine bestimmte Gerade} (\(\mathrm{y}\) oder \(\mathrm{x}\)); \Sp{und} \(\beta\)) \Sp{in dieser Geraden bewegt sich zugleich der Durchschnitt} (\(\mathfrak{f}\) oder \(\mathfrak{e}\)) \Sp{derjenigen zwei Tangenten} (\(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) oder \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\)), \Sp{durch deren Berührungspuncte jene bewegliche schneidende Gerade geht.}“

\Across
I. „\Sp{Bewegt sich ein Punct} (\(\mathfrak{f}\) oder \(\mathfrak{e}\)) \Sp{in einer festen Geraden} (\(\mathrm{y}\) oder \(\mathrm{x}\)) \Sp{in der Ebene eines Kegelschnittes,} \(\alpha\)) \Sp{so geht diejenige Gerade} (\(\mathrm{v}\) oder \(\mathrm{s}\)), \Sp{welche zu den zwei durch den Punct gehenden Tangenten} (\(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) oder \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\)) \Sp{und der festen Geraden die vierte, der letzteren zugeordnete, harmonische Gerade} (Strahl) \Sp{ist, durch einen bestimmten Punct} (\(\mathfrak{y}\) oder \(\mathfrak{x}\)); \Sp{und} \(\beta\)) \Sp{um diesen Punct dreht sich zugleich diejenige Gerade} (\(\mathfrak{a}_{1}\mathfrak{a}_{3}\) oder \(\mathfrak{a}_{1}\mathfrak{a}_{2}\)), \Sp{welche durch die Berührungspuncte} (\(\mathfrak{a}_{1}\), \(\mathfrak{a}_{3}\) oder \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\)) \Sp{der jedesmaligen zwei Tangenten geht.}“

\end{Facing}

Vermöge dieser merkwürdigen gegenseitigen Beziehung des Punctes \(\mathfrak{y}\) oder \(\mathfrak{x}\) und der Geraden \(\mathrm{y}\) oder \(\mathrm{x}\) im Verhältniss zum Kegelschnitt (\(\alpha\)) soll in der Folge die Gerade „\Sp{die Harmonische des Punctes}“, und \NFolio{S1}{350}der Punct „\Sp{der harmonische Pol der Geraden}“ in Bezug auf den Kegelschnitt heissen\Fn{Die französischen Mathematiker nennen sie gewöhnlich schlechthin \Sp{Polaire} und \Sp{Pôle}.}. Man sieht, dass, je nachdem der Punct \Sp{innerhalb}, wie \(\mathfrak{y}\), oder \Sp{ausserhalb}, wie \(\mathfrak{x}\), des Kegelschnittes liegt, seine Harmonische dem Kegelschnitt \Sp{gar nicht begegnet}, wie \(\mathrm{y}\), oder ihn \Sp{schneidet}, wie \(\mathrm{x}\), und zwar ihn in den Berührungspuncten \(\mathfrak{p}\), \(\mathfrak{q}\) der durch den Punct \(\mathfrak{x}\) gehenden Tangenten schneidet, wie bereits oben bemerkt worden; so dass also „\Sp{der Durchschnitt irgend zweier Tangenten eines Kegelschnittes der harmonische Pol der durch die Berührungspuncte gehenden Geraden ist;}“ dass also z. B. \(\mathrm{e}\) die Harmonische des Punctes \(\mathfrak{e}\), \(\mathrm{f}\) die Harmonische des Punctes \(\mathfrak{f}\), \(\mathrm{c}\) die Harmonische des Punctes \(\mathfrak{c}\), u. s. w. ist. Demnach geht die Harmonische jedes Punctes (\(\mathfrak{f}\), \(\mathfrak{c}\), \(\mathfrak{x}\), \(\ldots\)) der Geraden \(\mathrm{y}\) durch den harmonischen Pol der letzteren. Gleiches findet auch bei der Geraden \(\mathrm{x}\) statt, nämlich nicht nur die Harmonischen der ausserhalb des Kegelschnittes liegenden Puncte \(\mathfrak{e}\), \(\mathfrak{d}\), \(\ldots\), sondern auch die der innerhalb liegenden, wie etwa \(\mathfrak{s}\), gehen durch den Pol \(\mathfrak{x}\), denn da die vier Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{s}\), \(\mathfrak{a}_{2}\), \(\mathfrak{x}\) harmonisch sind, so liegt \(\mathfrak{x}\) in der Harmonischen \(\mathrm{s}\) des Punctes \(\mathfrak{s}\). Daher folgt (was zum Theil, mit anderen Worten ausgesprochen, im vorstehenden Satze (I, \(\beta\)) enthalten ist):

\begin{Facing}
II. „\Sp{Die harmonischen Pole aller Geraden, die durch irgend einen Punct} (\(\mathfrak{y}\) oder \(\mathfrak{x}\)) \Sp{gehen, in Bezug auf einen Kegelschnitt, liegen in einer bestimmten Geraden} (\(\mathrm{y}\) oder \(\mathrm{x}\)), \Sp{nämlich in der Harmonischen jenes Punctes.}“

\Across
II. „\Sp{Die Harmonischen aller Puncte, die in irgend einer Geraden} (\(\mathrm{y}\) oder \(\mathrm{x}\)) \Sp{liegen, in Bezug auf einen Kegelschnitt, gehen durch einen bestimmten Punct} (\(\mathfrak{y}\) oder \(\mathfrak{x}\)), \Sp{nämlich durch den harmonischen Pol jener Geraden.}“

\end{Facing}

\Center{Oder kürzer:}
\begin{Facing}
„\Sp{Geht eine Gerade durch irgend einen Punct, so geht die Harmonische des letzteren durch ihren harmonischen Pol.}“

\Across
„\Sp{Liegt ein Punct in irgend einer Geraden, so liegt der Pol der letzteren in seiner Harmonischen.}“

\end{Facing}

Man wird bemerken, dass Beides im Grunde nur ein und derselbe Satz ist. In der Folge sollen irgend zwei solche Gerade, von denen jede durch den harmonischen Pol der anderen geht, „\Sp{zwei zugeordnete harmonische Gerade}“ oder schlechthin „\Sp{zwei zugeordnete Harmonische,}“ und ähnlicher Weise sollen ihre Pole „\Sp{zwei zugeordnete harmonische Pole}“ heissen. Es sind also sowohl \(\mathrm{y}\) und \(\mathrm{x}\), als \(\mathrm{x}\) und \(\mathrm{z}\), als \(\mathrm{z}\) und \(\mathrm{y}\), u. s. w. zwei zugeordnete Harmonische, und sowohl \(\mathfrak{x}\) und \(\mathfrak{y}\), \NFolio{S1}{351}\(\mathfrak{x}\) und \(\mathfrak{z}\), \(\mathfrak{y}\) und \(\mathfrak{z}\), u. s. w. zwei zugeordnete harmonische Pole. Ferner sollen je drei Gerade, von denen jede durch die harmonischen Pole der zwei übrigen geht, wie z. B. \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) oder \(\mathrm{x}\), \(\mathrm{e}\), \(\mathrm{s}\), „\Sp{drei zugeordnete Harmonische}“, und ebenso je drei Puncte, von denen jeder der Durchschnitt der Harmonischen der zwei übrigen ist, wie z. B. \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) oder \(\mathfrak{x}\), \(\mathfrak{e}\), \(\mathfrak{s}\), „\Sp{drei zugeordnete harmonische Pole}“ genannt werden. Die Durchschnitte dreier zugeordneten Harmonischen sind, wie man sieht, zugleich drei zugeordnete harmonische Pole, und auch umgekehrt.

Da die drei Geraden \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\), sowie die drei Puncte \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) sowohl durch das vollständige Vierseit \(\mathrm{AA}_{1}\mathrm{A}_{2}\mathrm{A}_{3}\), als durch das vollständige Viereck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\) bestimmt werden, so folgen unmittelbar nachstehende Sätze:

\begin{Facing}
III. „\Sp{Alle einem vollständigen Vierseit \(\mathrm{AA}_{1}\mathrm{A}_{2}\mathrm{A}_{3}\) eingeschriebenen Kegelschnitte haben gemeinschaftlich drei zugeordnete Harmonische und drei zugeordnete harmonische Pole, nämlich die drei Diagonalen \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) des Vierseits und ihre Durchschnitte \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\).}

\Across
III. „\Sp{Alle einem (vollständigen) Viereck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\) umschriebenen Kegelschnitte haben gemeinschaftlich drei zugeordnete harmonische Pole und drei zugeordnete Harmonische, nämlich die drei Durchschnitte der gegenüberstehenden Seiten und die durch sie bestimmten Geraden.}“

\end{Facing}

Nach dem festgestellten Plane darf diese fruchtbare Betrachtung gegenwärtig nicht weiter entwickelt werden; nur folgende Aufgaben, die mittelst des Lineals sehr leicht zu lösen sind, mögen hier noch Platz finden:

\begin{Facing}
IV. „\Sp{Die Harmonische irgend eines gegebenen Punctes in Bezug auf einen gegebenen Kegelschnitt zu finden.}“

\Across
IV. „\Sp{Den harmonischen Pol einer gegebenen Geraden in Bezug auf einen gegebenen Kegelschnitt zu finden.}“

\end{Facing}

Es sei etwa \(\mathfrak{x}\) oder \(\mathfrak{y}\) der gegebene Punct (links). Man ziehe durch denselben irgend zwei den Kegelschnitt schneidende Geraden \(\mathrm{d}\), \(\mathrm{e}\) oder \(\mathrm{c}\), \(\mathrm{f}\), verbinde die jedesmaligen vier Durchschnitte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) paarweise durch zwei Paar Geraden \(\mathrm{b}\) und \(\mathrm{g}\), \(\mathrm{c}\) und \(\mathrm{f}\), oder \(\mathrm{b}\) und \(\mathrm{g}\), \(\mathrm{d}\) und \(\mathrm{e}\), so liegen die Durchschnitte \(\mathfrak{z}\), \(\mathfrak{y}\) oder \(\mathfrak{z}\), \(\mathfrak{x}\) dieser Geradenpaare, zufolge der oben angegebenen Beziehungen, in der gesuchten Harmonischen \(\mathrm{x}\) oder \(\mathrm{y}\), welche also gefunden ist. Auf diese Weise suche man, um die Aufgabe rechts zu lösen, zu irgend zwei Puncten der gegebenen Geraden die Harmonischen, so ist der Durchschnitt der letzteren der verlangte Pol (II).

V. „\Sp{An einen} (gezeichnet vorliegenden) \Sp{Kegelschnitt mittelst des Lineals Tangenten zu ziehen, die durch einen, ausserhalb desselben liegenden, gegebenen Punct \(\mathfrak{x}\) gehen.}

\NFolio{S1}{352}Man suche, nach (IV) links, die Harmonische \(\mathrm{x}\) des gegebenen Punctes \(\mathfrak{x}\) und verbinde die Puncte \(\mathfrak{p}\), \(\mathfrak{q}\), in welchen sie dem Kegelschnitte begegnet, mit dem gegebenen Puncte durch Gerade, so sind diese die verlangten Tangenten (zufolge der oben stehenden Betrachtung).

\SecKey{I19-s45}45. Die vorhin (\Go{or-I19-s44}{§ 44}) entwickelten Sätze über harmonische Gerade und Pole sind die Fundamentalsätze von einer sehr fruchtbaren geometrischen Untersuchung, die in der neuesten Zeit von französischen Mathematikern mit grossem Erfolge angewandt und ausgebildet worden. Ich muss mir vorbehalten, später auf diesen Gegenstand zurückzukommen (im vierten Abschnitte), wo alsdann nicht allein grosse Reihen von Sätzen und merkwürdigen Eigenschaften entwickelt werden, sondern auch das eigentliche Wesen des Gegenstandes gründlicher und umfassender enthüllt werden wird. Denn in der That wird sich zeigen, dass weder das Vorstehende (was hier nur beiläufig entwickelt wurde), noch die Art und Weise, wie der Gegenstand bisher von Anderen behandelt worden, über die innere Natur und die eigentliche Bedeutung dieser Eigenschaften gehörige Auskunft giebt, sondern dass vielmehr dieser Gegenstand, wie er bisher aufgefasst und erkannt worden, nur ein Theil eines umfassenderen Ganzen ist, wovon der andere Theil, der mit jenem in sehr naher Beziehung steht, unter anderer Gestalt längst allgemein bekannt war, und dass endlich die gemeinschaftliche Urquelle beider Theile \Sp{aus einer eigenthümlichen Verbindung projectivischer Gebilde entspringt}\Fn{Dadurch wird unter anderen auch die merkwürdige Eigenschaft von sechs Puncten in einer Geraden, die von \Name{Désargues} „\Sp{Involution}“ genannt wurde, und mit der sich nach ihm verschiedene Mathematiker beschäftigt haben, auf eine sehr einfache und befriedigende Weise aufgeklärt werden.}.

Um hier nur an einem Beispiele die fruchtbare Anwendung der im Vorhergehenden aufgestellten Eigenschaften der harmonischen Geraden und Pole zu zeigen, soll ein von \Name{Brianchon} gefundener merkwürdiger Satz über Kegelschnitte\Fn{\emph{Cahier} X. \emph{du Journal de l'Ecole Polytechnique.}} durch dieselben bewiesen werden. Der Satz wird durch folgende Aufgabe herbeigeführt:

\begin{Facing}
„\Sp{Wenn in einer Ebene sich irgend zwei Kegelschnitte \(\mathrm{K}\), \(\mathrm{K}_{1}\) befinden, welchem Gesetz sind dann die den Tangenten des einen \(\mathrm{K}_{1}\), in Beziehung auf den anderen \(\mathrm{K}\), entsprechenden harmonischen Pole unterworfen?}“\FnM{or6}

\Across
„\Sp{Wenn in einer Ebene sich irgend zwei Kegelschnitte \(\mathrm{K}\), \(\mathrm{K}_{1}\) befinden, welchem Gesetz sind dann die den Puncten des einen \(\mathrm{K}_{1}\), in Beziehung auf den anderen \(\mathrm{K}\), entsprechenden Harmonischen unterworfen?}“\FnAgain{}

\end{Facing}\FnT{or6}{Wenn in der Ebene eines Kegelschnittes mehrere Gerade oder Puncte angenommen werden, die in Ansehung ihrer gegenseitigen Lage irgend einem bestimmten Gesetze unterworfen sind, so kann gefragt werden, welchem Gesetze die ihnen in Bezug auf den Kegelschnitt entsprechenden harmonischen Pole oder Geraden unterworfen seien. Und eine ähnliche Frage kann aufgeworfen werden, in Bezug auf eine Fläche zweiten Grades im Raume. Die aus diesen Fragen entspringende Untersuchung haben die französischen Mathematiker „\emph{\Sp{Théorie des polaires réciproques}}“ genannt. Das allgemeine Gesetz, welches dieser Untersuchung zu Grunde liegt, hat auch \Name{Moebius} (Barycentrischer Calcül, § 287) auf sehr geschickte Weise bewiesen.}

\NFolio{S1}{353}Es seien \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\mathrm{f}\) irgend sechs Tangenten des Kegelschnittes \(\mathrm{K}_{1}\), und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{f}\) die ihnen entsprechenden harmonischen Pole. Das Sechsseit \(\mathrm{abcdef}\) hat die Eigenschaft, dass die drei Diagonalen, welche die gegenüberstehenden Ecken verbinden, einander in irgend einem Puncte treffen (\Go{or-I19-s42}{§ 42}, I, 1), daher müssen die drei Durchschnitte der gegenüberstehenden Seiten des Sechsecks \(\mathfrak{abcdef}\) in einer Geraden liegen, weil sie die harmonischen Pole jener Diagonalen sind (\Go{or-I19-s44}{§ 44}, II); folglich muss das Sechseck \(\mathfrak{abcdef}\) irgend einem Kegelschnitte \(\mathrm{K}_{2}\) eingeschrieben sein (\Go{or-I19-s42}{§ 42}, I, 2); und da dieser Kegelschnitt durch irgend fünf Puncte, etwa durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\), bestimmt ist (\Go{or-I19-s41}{§ 41}, I), so ist er folglich der Ort der harmonischen Pole der Tangenten des Kegelschnittes \(\mathrm{K}_{1}\), weil jede beliebige andere Tangente statt jener sechsten \(\mathrm{f}\) genommen werden kann. Lässt man die bewegliche Tangente \(\mathrm{f}\) allmälig mit einer der festen, etwa mit \(\mathrm{a}\), zusammenfallen, so wird sich der Durchschnitt beider Tangenten mit dem Berührungspuncte \(\mathfrak{a}_{1}\) der festen Tangente \(\mathrm{a}\) vereinigen, und dann müssen auch ihre Pole \(\mathfrak{f}\), \(\mathfrak{a}\) sich vereinigen, und also die Secante \(\mathfrak{af}\) des Kegelschnittes \(\mathrm{K}_{2}\) in die Tangente \(\mathrm{a}_{1}\) im Puncte \(\mathfrak{a}\) übergehen, und zwar muss diese Tangente \(\mathrm{a}_{1}\) die Harmonische jenes Berührungspunctes \(\mathfrak{a}_{1}\) sein. Also folgen nachstehende Sätze:

„\Sp{Wenn in einer Ebene sich irgend zwei Kegelschnitte \(\mathrm{K}\), \(\mathrm{K}_{1}\) befinden, so liegen die den Tangenten \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) des zweiten \(\mathrm{K}_{1}\), in Beziehung auf den ersten \(\mathrm{K}\), entsprechenden harmonischen Pole \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) in irgend einem bestimmten dritten Kegelschnitt \(\mathrm{K}_{2}\), und es berühren die den Puncten \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) des zweiten \(\mathrm{K}_{1}\) entsprechenden Harmonischen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) einen und denselben dritten Kegelschnitt \(\mathrm{K}_{2}\), und zwar dergestalt, dass jeder Tangente \(\mathrm{a}\) und ihrem Berührungspuncte \(\mathfrak{a}_{1}\) des zweiten Kegelschnittes \(\mathrm{K}_{1}\) ein bestimmter Punct \(\mathfrak{a}\) und dessen zugehörige Tangente \(\mathrm{a}_{1}\) im dritten Kegelschnitt \(\mathrm{K}_{2}\) entspricht.}“

Wofern der zweite Kegelschnitt \(\mathrm{K}_{1}\) nicht (oder wenigstens nicht ganz) von dem ersten \(\mathrm{K}\) eingeschlossen wird, folgt aus diesem Satze vermöge \Go{or-I19-s44}{§ 44}, unmittelbar der anfangs erwähnte Satz des \Name{Brianchon}, nämlich:

„\Sp{Bewegen sich zwei veränderliche Tangenten eines Kegelschnittes \(\mathrm{K}\) so:}

\begin{Facing}
\noindent \NFolio{S1}{354}\Sp{dass die Gerade durch ihre Berührungspuncte stets irgend einen zweiten Kegelschnitt \(\mathrm{K}_{1}\) berührt, so durchläuft ihr Durchschnitt irgend einen dritten Kegelschnitt \(\mathrm{K}_{2}\)}“\FnM{or7}.

\Across
\noindent \NFolioR{S1}{354}\Sp{dass ihr Durchschnitt irgend einen zweiten Kegelschnitt \(\mathrm{K}_{1}\) durchläuft, so berührt die Gerade durch ihre Berührungspuncte stets irgend einen dritten Kegelschnitt \(\mathrm{K}_{2}\)}“\FnAgain{}.

\end{Facing}\FnT{or7}{Mittelst dieser Sätze kann von folgenden zwei Aufgaben: \NoteCols{\NPar „\Sp{Die gemeinschaftlichen Tangenten zweier gegebenen Kegelschnitte zu finden}“}{\NPar „\Sp{Die gemeinschaftlichen Puncte zweier gegebenen Kegelschnitte zu finden}“} jede auf die andere zurückgeführt werden.}

\Head{\HeadMark{I19-h1906}{Zusammengesetztere Sätze und Porismen}Zusammengesetztere Sätze und Porismen.}
\SecKey{I19-s46}46. Durch Zusammenstellung oder Verbindung projectivischer Gebilde (Gerade und ebene Strahlbüschel) gelangt man, mit Berücksichtigung der Erzeugung der Kegelschnitte durch sie (\Go{or-I19-s38}{§ 38}, III, IV), zu zahlreichen merkwürdigen Sätzen und Porismen, wovon, gemäss der obigen Feststellung (\Go{or-I19-s39}{§ 39}), beispielsweise hier einige entwickelt werden sollen.

I. Sind in einer Ebene irgend zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{or-fig-I19.45}{Fig. 45}) perspectivisch, und ist \(\mathfrak{B}_{2}\) ihr Projectionspunct, und sind sie ferner mit irgend zwei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) perspectivisch, nämlich \(\mathrm{A}\) mit \(\mathfrak{B}\), und \(\mathrm{A}_{1}\) mit \(\mathfrak{B}_{1}\), so sind diese Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) unter sich projectivisch (\Go{or-I19-s11}{§ 11}, III), und erzeugen folglich (\Go{or-I19-s38}{§ 38}, IV) einen Kegelschnitt, d. h. die Durchschnitte \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\ldots\) ihrer entsprechenden Strahlen, also insbesondere auch der Durchschnitt \(\mathfrak{ee}_{1}\) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), weil in ihm zwei entsprechende Strahlen \(\mathrm{e}\), \(\mathrm{e}_{1}\) sich treffen, liegen in irgend einem Kegelschnitt, der fortan durch \([\mathfrak{BB}_{1}]\) bezeichnet werden soll. --- Sind andererseits \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{or-fig-I19.44}{Fig. 44}) irgend zwei perspectivische Strahlbüschel; ist \(\mathrm{A}_{2}\) ihr perspectivischer Durchschnitt, und sind sie ferner mit irgend zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) perspectivisch, so sind diese unter sich projectivisch und erzeugen also irgend einen Kegelschnitt \([\mathrm{AA}_{1}]\). Hieraus gehen unmittelbar folgende bekannte Sätze hervor:

\Figs{\OneFig{I19.45}{45}\FigGap \OneFig{I19.44}{44}}
\begin{Facing}
„\Sp{Bewegen sich die Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\)} (\Go{or-fig-I19.44}{Fig. 44}) \Sp{in drei beliebigen festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), und gehen zwei Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\) desselben stets durch irgend zwei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), so berührt die dritte Seite \(\mathrm{a}_{2}\) beständig irgend einen bestimmten \NFolio{S1}{355}Kegelschnitt \([\mathrm{AA}_{1}]\), der nämlich auch die beiden ersteren Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) nebst der Geraden \(\mathrm{ee}_{1}\) durch die festen Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) zu Tangenten hat.}“

\Across
„\Sp{Drehen sich die Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\)} (\Go{or-fig-I19.45}{Fig. 45}) \Sp{um drei beliebige feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), und bewegen sich zwei Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) desselben in irgend zwei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), so durchläuft die dritte Ecke \(\mathfrak{a}_{2}\) irgend einen bestimmten Kegelschnitt \NFolioR{S1}{355}\([\mathfrak{BB}_{1}]\), in welchem nämlich auch die beiden ersten Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) nebst dem Durchschnitte \(\mathfrak{ee}_{1}\) der festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) liegen.}“

\end{Facing}

\Center{Und umgekehrt:}
\begin{Facing}
„\Sp{Bewegt sich eine Seite \(\mathrm{a}_{2}\) eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) als Tangente eines festen Kegelschnittes \([\mathrm{AA}_{1}]\), und drehen sich die zwei übrigen Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\) um irgend zwei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in einer Tangente desselben, und bewegen sich die diesen Seiten gegenüberliegenden Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) des Dreiecks in irgend zwei anderen festen Tangenten \(\mathrm{A}\), \(\mathrm{A}_{1}\) des Kegelschnittes, so durchläuft die dritte Ecke \(\mathfrak{a}_{2}\) irgend eine bestimmte Gerade \(\mathrm{A}_{2}\).}“ Ebenso kann jede der zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), sowie jeder der zwei Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) als Folge der jedesmaligen fünf übrigen Gebilde gesetzt werden.

\Across
„\Sp{Bewegt sich eine Ecke \(\mathfrak{a}_{2}\) eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) in irgend einem festen Kegelschnitte \([\mathfrak{BB}_{1}]\), während die zwei übrigen Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) irgend zwei feste Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), deren Durchschnitt \(\mathfrak{ee}_{1}\) im Kegelschnitt liegt, durchlaufen, und drehen sich die diesen Ecken gegenüberliegenden Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\) um irgend zwei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) des Kegelschnittes, so geht die dritte Seite \(\mathrm{a}_{2}\) stets durch irgend einen bestimmten Punct \(\mathfrak{B}_{2}\).}“ Ebenso kann jeder der zwei Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), sowie jede der zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) als Folge der jedesmaligen fünf übrigen Gebilde gesetzt werden.

\end{Facing}

II. Sind irgend vier Gebilde \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{or-fig-I19.46}{Fig. 46}) unter einander projectivisch, und zwar liegen sowohl \(\mathrm{A}\) und \(\mathfrak{B}\), als \(\mathrm{A}_{1}\) und \(\mathfrak{B}_{1}\) perspectivisch, dagegen sowohl \(\mathrm{A}\) und \(\mathrm{A}_{1}\), als \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) schief, so dass also die zwei letzteren Paare irgend zwei Kegelschnitte \([\mathrm{AA}_{1}]\), \([\mathfrak{BB}_{1}]\) erzeugen, so folgen in Ansehung der entsprechenden Elemente, wie etwa \(\mathfrak{a}\), \(\mathfrak{a}_{1}\); \(\mathrm{a}\), \(\mathrm{a}_{1}\) und der durch diese erzeugten \(\mathrm{a}_{2}\), \(\mathfrak{a}_{2}\), unmittelbar nachstehende Sätze:

\Figs{\OneFig{I19.46}{46}}
\begin{Facing}
1. „\Sp{Drehen sich zwei Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\) eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) um irgend zwei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) eines festen Kegelschnittes \([\mathfrak{BB}_{1}]\), während die ihnen gegenüberliegenden Ecken \(\mathfrak{a}_{1}\), \(\mathfrak{a}\) in irgend zwei festen Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}\) sich bewegen \NFolio{S1}{356}und die dritte Ecke \(\mathfrak{a}_{2}\) den Kegelschnitt durchläuft, so bewegt sich die dritte Seite \(\mathrm{a}_{2}\) als Tangente irgend eines bestimmten Kegelschnittes \([\mathrm{AA}_{1}]\), der nämlich auch jene zwei festen Geraden berührt.}“

\Across
1. „\Sp{Bewegen sich zwei Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) in irgend zwei festen Tangenten \(\mathrm{A}\), \(\mathrm{A}_{1}\) eines festen Kegelschnittes \([\mathrm{AA}_{1}]\), während die ihnen gegenüberliegenden Seiten \(\mathrm{a}_{1}\), \(\mathrm{a}\) sich um irgend zwei feste Puncte \(\mathfrak{B}_{1}\), \(\mathfrak{B}\) drehen \NFolioR{S1}{356}und die dritte Seite \(\mathrm{a}_{2}\) stets den Kegelschnitt berührt, so durchläuft die dritte Ecke \(\mathfrak{a}_{2}\) irgend einen anderen bestimmten Kegelschnitt \([\mathfrak{BB}_{1}]\), der nämlich allemal durch jene zwei festen Puncte geht.}“

\end{Facing}

Die Abfassung der übrigen Sätze, wo nämlich, statt wie hier auf die Kegelschnitte \([\mathfrak{BB}_{1}]\), \([\mathrm{AA}_{1}]\), umgekehrt auf eins der Gebilde \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) geschlossen wird, überlasse ich dem Leser.

Die beiden Kegelschnitte \([\mathrm{AA}_{1}]\), \([\mathfrak{BB}_{1}]\) haben eine eigenthümliche Beziehung zu einander, die sich, so lange \([\mathrm{AA}_{1}]\) ganz oder zum Theil innerhalb \([\mathfrak{BB}_{1}]\) liegt, durch folgende merkwürdige Eigenschaft kundgiebt. Gelangt nämlich der bewegte Punct \(\mathfrak{a}_{2}\) in die Durchschnitte \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{d}_{2}\), \(\mathfrak{e}_{2}\) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und des Kegelschnittes \([\mathfrak{BB}_{1}]\), so vereinigen sich offenbar sowohl die Strahlen \(\mathrm{b}_{1}\) und \(\mathrm{b}_{2}\), als \(\mathrm{c}_{1}\) und \(\mathrm{c}_{2}\), als \(\mathrm{d}\) und \(\mathrm{d}_{1}\Sic{69}\), als \(\mathrm{e}\) und \(\mathrm{e}_{1}\Sic{70}\), so dass also jedes der zwei Dreiecke \(\mathfrak{b}_{2}\mathfrak{c}_{2}\mathfrak{B}_{1}\), \(\mathfrak{d}_{2}\mathfrak{e}_{2}\mathfrak{B}\) dem Kegelschnitte \([\mathfrak{BB}_{1}]\) eingeschrieben und dem Kegelschnitte \([\mathrm{AA}_{1}]\) umschrieben ist. Da durch diese zwei Dreiecke und durch den einen oder den anderen der beiden Kegelschnitte die oben angegebenen projectivischen Beziehungen der Gebilde \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) bestimmt sind, wie man leicht bemerken wird, so folgen also nachstehende bekannte Sätze:

\begin{Facing}
2. „\Sp{Sind zwei Dreiecke \(\mathfrak{b}_{2}\mathfrak{c}_{2}\mathfrak{B}_{1}\), \(\mathfrak{d}_{2}\mathfrak{e}_{2}\mathfrak{B}\) einem Kegelschnitte \([\mathfrak{BB}_{1}]\) eingeschrieben, so sind sie zugleich irgend einem anderen Kegelschnitte \([\mathrm{AA}_{1}]\) umschrieben.}“

\Across
2. „\Sp{Sind zwei Dreiecke \(\mathfrak{b}_{2}\mathfrak{c}_{2}\mathfrak{B}_{1}\), \(\mathfrak{d}_{2}\mathfrak{e}_{2}\mathfrak{B}\) einem Kegelschnitte \([\mathrm{AA}_{1}]\) umschrieben, so sind sie zugleich irgend einem anderen Kegelschnitte \([\mathfrak{BB}_{1}]\) eingeschrieben.}“

\end{Facing}

Und ferner folgt:

3. „\Sp{Haben zwei Kegelschnitte \([\mathrm{AA}_{1}]\), \([\mathfrak{BB}_{1}]\) solche Lage, dass irgend ein Dreieck dem einen umschrieben und zugleich dem anderen eingeschrieben werden kann, so lassen sich unzählige andere Dreiecke unter denselben Bedingungen beschreiben} (nämlich jeder Punct des Kegelschnittes \([\mathfrak{BB}_{1}]\), der nicht innerhalb des Kegelschnittes \([\mathrm{AA}_{1}]\) liegt, kann Ecke eines solchen Dreiecks sein).“

III. \Sp{Beweis der Auflösung} in \Go{or-I19-s17}{§ 17}, II. Das bei dieser Auflösung, die sich auf eine der fruchtbarsten Aufgaben bezieht, angewandte sehr bequeme Verfahren, gründet sich auf folgende Verbindung. Haben nämlich die vier Gebilde \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), ausser den vorhin angegebenen \NFolio{S1}{357}projectivischen Beziehungen, noch solche besondere Lage zu einander, dass \(\mathrm{A}\) und \(\mathrm{A}_{1}\) auf einander und \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) concentrisch liegen, wie in \Go{or-fig-I19.23}{Fig. 23}, und geht irgend ein Kegelschnitt durch den gemeinschaftlichen Mittelpunct (\(\mathfrak{BB}_{1}\)) der Strahlbüschel, welcher die Strahlen der letzteren in \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\); \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) schneidet, so werden, wenn man etwa \(\alpha\) und \(\alpha_{1}\) als Mittelpuncte zweier Strahlbüschel \(\alpha\), \(\alpha_{1}\) annimmt, sowohl die Strahlbüschel \(\alpha\) und \(\mathfrak{B}_{1}\) in Ansehung der Strahlen \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\ldots\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\), als die Strahlbüschel \(\alpha_{1}\) und \(\mathfrak{B}\) in Ansehung der Strahlen \(\mathrm{a}_{3}\), \(\mathrm{b}_{3}\), \(\mathrm{c}_{3}\), \(\ldots\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) projectivisch sein (\Go{or-I19-s38}{§ 38}, III), daher sind auch die Strahlbüschel \(\alpha\) und \(\alpha_{1}\) in Ansehung der Strahlen \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\ldots\) und \(\mathrm{a}_{3}\), \(\mathrm{b}_{3}\), \(\mathrm{c}_{3}\), \(\ldots\) projectivisch (\Go{or-I19-s11}{§ 11}, III), und zwar, da zwei entsprechende Strahlen \(\mathrm{a}_{2}\), \(\mathrm{a}_{3}\) vereinigt sind, liegen sie perspectivisch, so dass also die Gerade \(\beta_{2}\gamma_{2}\) oder \(\mathrm{A}_{2}\) ihr perspectivischer Durchschnitt ist. Durch jeden Punct der Geraden \(\mathrm{A}_{2}\) sind demnach irgend zwei entsprechende Strahlen der Strahlbüschel \(\alpha\), \(\alpha_{1}\) bestimmt, wie z. B. durch \(\beta_{2}\) die Strahlen \(\mathrm{b}_{2}\), \(\mathrm{b}_{3}\), und durch die Puncte \(\beta_{1}\), \(\beta\), in welchen diese Strahlen dem Kegelschnitte begegnen, sind wiederum zwei entsprechende Strahlen \(\mathrm{b}_{1}\), \(\mathrm{b}\) der Strahlbüschel \(\mathfrak{B}_{1}\), \(\mathfrak{B}\) bestimmt; daher ist klar, dass die auf diese Art von den Puncten \(\varepsilon\), \(\varkappa\), in welchen die Gerade \(\mathrm{A}_{2}\) vom Kegelschnitte getroffen wird, abhängigen entsprechenden Strahlenpaare \(\mathrm{e}\) und \(\mathrm{e}_{1}\), \(\mathrm{k}\) und \(\mathrm{k}_{1}\) der Strahlbüschel \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) nothwendiger Weise auf einander fallen müssen, und dass daher auch in den Puncten, in welchen diese Strahlen den auf einander liegenden Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) begegnen, entsprechende Punctepaare \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), \(\mathfrak{k}\) und \(\mathfrak{k}_{1}\) der letzteren vereinigt sind, was bei der obigen Auflösung angenommen wurde.

Wenn man anstatt des Kegelschnittes, der durch den gemeinschaftlichen Mittelpunct (\(\mathfrak{BB}_{1}\)) der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) geht, einen anderen Kegelschnitt zu Hülfe nähme, der die auf einander liegenden Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) berührte, so würde man den Beweis für die entgegengesetzte Auflösung erhalten, welcher oben (\Go{or-I19-s17}{§ 17}, II, b) Erwähnung geschah. Die Ausführung wird dem Leser überlassen.

IV. Wird ausser den oben (II) vorausgesetzten Beziehungen der vier Gebilde \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), dass sie nämlich unter einander projectivisch seien, und sowohl \(\mathrm{A}\) und \(\mathfrak{B}\), als \(\mathrm{A}_{1}\) und \(\mathfrak{B}_{1}\) perspectivisch liegen, nun noch angenommen, es sollen entweder die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) gleich sein, auf einander liegen und gleichliegend sein, wie etwa in \Go{or-fig-I19.48}{Fig. 48}, oder es sollen die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gleich sein, concentrisch liegen und gleichliegend sein, wie etwa in \Go{or-fig-I19.47}{Fig. 47}, so folgen unmittelbar nachstehende bekannte Sätze:

\Figs{\OneFig{I19.48}{48}\FigGap \OneFig{I19.47}{47}}
\begin{Facing}
„\Sp{Bleibt der Winkel (\(\mathrm{aa}_{1}\)) an der Spitze eines veränderlichen Dreiseits \(\mathrm{aa}_{1}\mathrm{a}_{2}\)} (\Go{or-fig-I19.47}{Fig. 47}) \NFolio{S1}{358}\Sp{der Grösse nach beständig, aber dreht er sich um seinen festen Scheitelpunct (\(\mathfrak{BB}_{1}\)), während die zwei übrigen Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) des Dreiecks irgend zwei feste Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) durchlaufen, so bewegt sich die Grundlinie \(\mathrm{a}_{2}\) als Tangente irgend eines bestimmten Kegelschnittes \([\mathrm{AA}_{1}]\), der auch die zwei festen Geraden berührt.}“ Ist sowohl der Winkel (\(\mathrm{dd}_{1}\)) als (\(\mathrm{ee}_{1}\)) dem beständigen Winkel (\(\mathrm{aa}_{1}\)) gleich, so sind \(\mathfrak{d}\), \(\mathfrak{e}_{1}\) diejenigen Puncte, in welchen die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) vom Kegelschnitte berührt werden (\Go{or-I19-s38}{§ 38}, IV). Später wird sich zeigen, dass der Punct (\(\mathfrak{BB}_{1}\)) allemal Brennpunct des Kegelschnittes ist\FnM{or8}.

\Across
„\Sp{Bleibt die Grundlinie \(\mathfrak{aa}_{1}\) eines veränderlichen Dreiecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\)} (\Go{or-fig-I19.48}{Fig. 48}) \Sp{der Grösse nach} \NFolioR{S1}{358}\Sp{beständig, aber bewegt sie sich in irgend einer festen Geraden (\(\mathrm{AA}_{1}\)), während die zwei übrigen Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\) sich um zwei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) drehen, so durchläuft die Spitze \(\mathfrak{a}_{2}\) des Dreiecks einen bestimmten Kegelschnitt \([\mathfrak{BB}_{1}]\), der namentlich durch die zwei festen Puncte geht.}“ Ist sowohl \(\mathfrak{dd}_{1}\) als \(\mathfrak{ee}_{1}\) gleich der beständigen Grundlinie \(\mathfrak{aa}_{1}\), so sind \(\mathrm{d}\), \(\mathrm{e}_{1}\) die den Puncten \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) zugehörigen Tangenten des Kegelschnittes (\Go{or-I19-s38}{§ 38}, IV). Da die unendlich entfernten Puncte der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) einander entsprechen (\Go{or-I19-s16}{§ 16}, III), so muss nothwendig (\(\mathrm{AA}_{1}\)) Asymptote des Kegelschnittes, und folglich muss dieser eine Hyperbel sein; u. s. w.

\end{Facing}\FnT{or8}{Lässt man die eine Gerade, etwa \(\mathrm{A}_{1}\), sich entfernen, bis sie zuletzt in unendlicher Ferne gedacht wird, so sieht man, dass alsdann die Strahlen \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) parallel werden, und mithin der Winkel (\(\mathrm{aa}_{2}\)) auch beständig wird, wenn (\(\mathrm{aa}_{1}\)) es ist; da aber in diesem Falle der Kegelschnitt \([\mathrm{AA}_{1}]\), vermöge der unendlich entfernten Tangente \(\mathrm{A}_{1}\), eine Parabel sein muss (\Go{or-I19-s36}{§ 36}), so fliesst daraus der folgende bekannte Satz: „\Sp{Bewegt sich der Scheitel \(\mathfrak{a}\) eines beständigen Winkels (\(\mathrm{aa}_{2}\)) in einer festen Geraden \(\mathrm{A}\), während der eine seiner Schenkel \(\mathrm{a}\) sich um einen festen Punct (\(\mathfrak{BB}_{1}\)) dreht, so bewegt sich der andere Schenkel \(\mathrm{a}_{2}\) als Tangente einer bestimmten Parabel, welche auch jene feste Gerade berührt} (und den festen Punct zum Brennpunct hat).“ --- Andererseits (rechts) entsteht ebenfalls ein eigenthümlicher besonderer Fall, wenn man den einen Punct, etwa \(\mathfrak{B}_{1}\), sich in's Unendliche entfernen lässt. Auch können hier die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) ähnlich angenommen werden, wodurch der obige Satz wesentlich verändert wird.}

V. Sind vier Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) unter einander projectivisch, und sind sowohl \(\mathrm{A}\) und \(\mathrm{A}_{2}\), als \(\mathrm{A}_{1}\) und \(\mathrm{A}_{3}\) gleich, und liegen sowohl die ersteren, als die letzteren auf einander und sind gleichliegend (wie etwa in \Go{or-fig-I19.49}{Fig. 49}), und befinden sich \(\mathrm{A}\) und \(\mathrm{A}_{1}\) in perspectivischer, dagegen sowohl \(\mathrm{A}\) und \(\mathrm{A}_{3}\), als \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\), als \(\mathrm{A}_{2}\) und \(\mathrm{A}_{3}\) in schiefer Lage, wonach also jene einen Projectionspunct \(\mathfrak{B}\) haben und die letzteren drei Kegelschnitte \([\mathrm{AA}_{3}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \([\mathrm{A}_{2}\mathrm{A}_{3}]\) erzeugen; --- und sind andererseits von vier projectivischen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) (\Go{or-fig-I19.50}{Fig. 50}) sowohl \(\mathfrak{B}\) und \(\mathfrak{B}_{2}\), als \(\mathfrak{B}_{1}\) und \(\mathfrak{B}_{3}\) gleich, concentrisch und gleichliegend, und befinden \NFolio{S1}{359}sich \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) in perspectivischer, dagegen sowohl \(\mathfrak{B}\) und \(\mathfrak{B}_{3}\), als \(\mathfrak{B}_{1}\) und \(\mathfrak{B}_{2}\), als \(\mathfrak{B}_{2}\) und \(\mathfrak{B}_{3}\) in schiefer Lage, wonach also jene einen perspectivischen Durchschnitt \(\mathrm{A}\) haben, und die letzteren drei Kegelschnitte erzeugen müssen, so ergeben sich aus dieser Zusammenstellung unmittelbar folgende zum Theil bekannte Sätze:

\Figs{\OneFig{I19.49}{49}\FigGap \OneFig{I19.50}{50}}
\begin{Facing}
„\Sp{Bleiben zwei gegenüberstehende Seiten \(\mathfrak{aa}_{2}\), \(\mathfrak{a}_{1}\mathfrak{a}_{3}\) eines veränderlichen vollständigen Vierecks \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\)} (\Go{or-fig-I19.49}{Fig. 49}) \Sp{der Grösse nach beständig, aber bewegen sie sich in irgend zwei festen Geraden (\(\mathrm{AA}_{2}\)), (\(\mathrm{A}_{1}\mathrm{A}_{3}\)), während eine dritte Seite \(\mathfrak{aa}_{1}\) sich um irgend einen festen Punct \(\mathfrak{B}\) dreht, so bewegen sich die drei übrigen Seiten \(\mathfrak{aa}_{3}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\) als Tangenten dreier Kegelschnitte \([\mathrm{AA}_{3}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \([\mathrm{A}_{2}\mathrm{A}_{3}]\), wovon jeder jene zwei festen Geraden berührt.}“\FnM{or9}

\Across
„\Sp{Bleiben zwei gegenüberstehende Winkel (\(\mathrm{aa}_{3}\Sic{71}\)), (\(\mathrm{a}_{1}\mathrm{a}_{3}\)) eines veränderlichen vollständigen Vierseits \(\mathrm{aa}_{1}\mathrm{a}_{2}\mathrm{a}_{3}\)} (\Go{or-fig-I19.50}{Fig. 50}) \Sp{der Grösse nach beständig, aber drehen sie sich um ihre festen Scheitelpuncte (\(\mathfrak{BB}_{2}\)), (\(\mathfrak{B}_{1}\mathfrak{B}_{3}\)), während eine dritte Ecke (\(\mathrm{aa}_{1}\)) sich in irgend einer festen Geraden \(\mathrm{A}\) bewegt, so durchlaufen die drei übrigen Ecken (\(\mathrm{aa}_{3}\)), (\(\mathrm{a}_{1}\mathrm{a}_{2}\)), (\(\mathrm{a}_{2}\mathrm{a}_{3}\)) irgend drei Kegelschnitte \([\mathfrak{BB}_{3}]\), \([\mathfrak{B}_{1}\mathfrak{B}_{2}]\), \([\mathfrak{B}_{2}\mathfrak{B}_{3}]\), wovon jeder durch jene zwei festen Puncte geht.}“\FnAgain{}

\end{Facing}\FnT{or9}{Den Satz rechts (wenn nämlich nur der Kegelschnitt \([\mathfrak{B}_{2}\mathfrak{B}_{3}]\) berücksichtigt wird) hat \Name{Newton} zur Erzeugung oder Beschreibung der Kegelschnitte angewandt (\emph{Princip. phil. nat. math.}), und \Name{Mac-Laurin} benutzte ihn in seiner organischen Geometrie. \NPar Die obigen Sätze sind übrigens, wie man bemerken wird, nur besondere Fälle von denjenigen Sätzen, die stattfinden, wenn einerseits \(\mathrm{A}\) und \(\mathrm{A}_{1}\), und andererseits \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) nicht perspectivisch, sondern schief liegen, wo alsdann die Seite \(\mathfrak{aa}_{1}\) sich als Tangente eines die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) berührenden Kegelschnittes bewegen, und anderseits die Ecke (\(\mathrm{aa}_{1}\)) einen durch die Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gehenden Kegelschnitt durchlaufen muss.}

\SecKey{I19-s47}47. Von der grossen Menge von Verbindungen projectivischer Geraden und ebener Strahlbüschel soll hier nur noch folgende Verbindung Platz finden, welche zu solchen zusammengesetzten Sätzen (oder Porismen) und Aufgaben führt, die nach der Art, wie man dergleichen Sätze und Aufgaben bei der bisher gewöhnlichen Darstellungsweise zu würdigen pflegt, leicht für bedeutender und schwieriger gehalten werden dürften, als sie es nach Maassgabe der gegenwärtigen Entwickelung in der That sind.

Es seien in einer Ebene \(\mathrm{n}\) beliebige projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) gegeben, wovon je zwei sich in schiefer Lage befinden (mithin je zwei einen Kegelschnitt erzeugen), so erzeugen sie im Ganzen \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) Kegelschnitte, und zwar wird durch je eine Reihe entsprechender Puncte, wie etwa durch \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\), ein vollständiges \(\mathrm{n}\)-Eck bestimmt, von dessen \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) Seiten (\Go{or-I19-s19}{§ 19}) jede \Sp{einen} von jenen Kegelschnitten \NFolio{S1}{360}berührt. Durch \(\mathrm{n}-1\) der genannten Kegelschnitte, die zusammen von allen Geraden abhängen, etwa durch die Kegelschnitte \([\mathrm{AA}_{1}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \([\mathrm{A}_{2}\mathrm{A}_{3}]\), \(\ldots\) \([\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}]\), d. h. durch die \(\mathrm{n}-1\) Kegelschnitte, welche, wenn man die Geraden in eine Reihe geordnet hat, von den unmittelbar auf einander folgenden Geraden abhängen, ist offenbar umgekehrt die projectivische Beziehung der Geraden, und sind somit auch alle übrigen Kegelschnitte bestimmt. --- Da andererseits Entsprechendes stattfindet, so folgen also nachstehende umfassende Sätze:

\begin{Facing}
I. „\Sp{Wenn in einer Ebene sich \(\mathrm{n}\) beliebige feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) befinden, von denen, der Reihe nach genommen, je zwei unmittelbar auf einander folgende von irgend einem beliebigen festen Kegelschnitte berührt werden, so dass also im Ganzen \(\mathrm{n}-1\) Kegelschnitte \([\mathrm{AA}_{1}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \(\ldots\) \([\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}]\) vorhanden sind, und wenn ein veränderliches vollständiges \(\mathrm{n}\)-Eck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\ldots\mathfrak{a}_{\mathrm{n}-1}\) sich so bewegt, dass seine Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) der Reihe nach jene festen Geraden durchlaufen, während diejenigen \(\mathrm{n}-1\) Seiten desselben, welche die nach der Ordnung unmittelbar auf einander folgenden Ecken verbinden, also die Seiten \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\) sich beziehlich als Tangenten um jene festen Kegelschnitte herumbewegen, so bewegen sich die \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) übrigen Seiten als Tangenten um eben so viele Kegelschnitte, von denen jeder insbesondere diejenigen zwei festen Geraden berührt, welche von den Endpuncten der zugehörigen Seite durchlaufen werden.}“

\Across
I. „\Sp{Wenn in einer Ebene sich \(\mathrm{n}\) beliebige feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\) befinden, von denen, der Reihe nach genommen, je zwei unmittelbar auf einander folgende in irgend einem beliebigen festen Kegelschnitte liegen, so dass also im Ganzen \(\mathrm{n}-1\) Kegelschnitte \([\mathfrak{BB}_{1}]\), \([\mathfrak{B}_{1}\mathfrak{B}_{2}]\), \(\ldots\) \([\mathfrak{B}_{\mathrm{n}-2}\mathfrak{B}_{\mathrm{n}-1}]\) vorhanden sind, und wenn ein veränderliches vollständiges \(\mathrm{n}\)-Seit \(\mathrm{aa}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\) sich so bewegt, dass seine Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\) der Reihe nach sich um jene festen Puncte drehen, während diejenigen \(\mathrm{n}-1\) Ecken desselben, in welchen sich die nach der Ordnung unmittelbar auf einander folgenden Seiten schneiden, also die Ecken \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\mathrm{a}_{2}\mathrm{a}_{3}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\mathrm{a}_{\mathrm{n}-1}\) nach der Ordnung beziehlich jene festen Kegelschnitte durchlaufen, so durchlaufen die \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) übrigen Ecken des \(\mathrm{n}\)-Seits eben so viele verschiedene Kegelschnitte, von welchen jeder insbesondere durch diejenigen zwei festen Puncte geht, um welche sich die zwei Seiten, die sich in der zugehörigen Ecke schneiden, drehen.}“

\end{Facing}

\NFolio{S1}{361}Zu der grossen Menge besonderer Fälle, welche in den vorstehenden Sätzen enthalten sind, und die namentlich dadurch entstehen, dass man den Gebilden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) oder \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) eigenthümliche Lage zukommen lässt, oder sie als gleich, oder die ersteren als ähnlich annimmt, u. s. w., gehören z. B. auch folgende, wo nämlich angenommen wird, von den Gebilden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), oder \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\) befinden sich, nach der Reihe, je zwei unmittelbar auf einander folgende in perspectivischer Lage. In diesem Falle vereinfachen sich die obigen Sätze auf folgende bekannte Sätze:

\begin{Facing}
II. „\Sp{Durchlaufen die Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) eines veränderlichen vollständigen \(\mathrm{n}\)-Ecks nach der Reihe \(\mathrm{n}\) beliebige feste Gerade\Sic{72} \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), die in einer Ebene liegen, während \(\mathrm{n}-1\) Seiten desselben, die irgend einem einfachen \(\mathrm{n}\)-Eck angehören, aus welchen das vollständige besteht, etwa die Seiten \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\), sich um eben so viele beliebige feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\Sic{73}\) drehen, so bewegen sich die \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) übrigen Seiten, einzeln genommen, als Tangenten um eben so viele Kegelschnitte, von denen jeder diejenigen zwei festen Geraden berührt, welche die zwei Ecken, die in der zugehörigen Seite liegen, durchlaufen.}“ Auf die genannten \(\mathrm{n}-1\) Seiten \(\mathfrak{aa}_{1}\), \(\mathfrak{aa}_{2}\Sic{74}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\) könnte man ferner den nebenstehenden Satz anwenden, wodurch der diesseitige Satz noch ausgedehnter würde.

\Across
II. „\Sp{Drehen sich die Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\) eines veränderlichen vollständigen \(\mathrm{n}\)-Seits nach der Reihe um \(\mathrm{n}\) beliebige feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\), die in einer Ebene liegen, während \(\mathrm{n}-1\) Ecken desselben, die irgend einem einfachen \(\mathrm{n}\)-Eck angehören, aus welchen das vollständige besteht, etwa die Ecken \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\mathrm{a}_{\mathrm{n}-1}\), eben so viele beliebige feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\) durchlaufen, so durchlaufen die \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) übrigen Ecken, einzeln genommen, eine gleiche Anzahl bestimmter Kegelschnitte, von denen nämlich jeder durch diejenigen zwei festen Puncte geht, um welche sich die zwei Seiten, die sich in der zugehörigen Ecke schneiden, drehen.}“ Auf die genannten \(\mathrm{n}-1\) Ecken \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\mathrm{a}_{\mathrm{n}-1}\) könnte man ferner den nebenstehenden Satz anwenden, wodurch der diesseitige Satz noch vollständiger würde.

\end{Facing}

Der Satz links wurde zuerst von \Name{Braikenridge} bewiesen\Fn{Exercitatio geometrica de descriptione linearum curvarum.}; um die Erfindung eines Theiles dieses Satzes stritt er sich mit \Name{Mac-Laurin} (Phil. Trans.).

\NFolio{S1}{362}Dass und inwiefern die obigen Sätze (\Go{or-I19-s22}{§ 22}, II) wiederum besondere Fälle der vorstehenden Sätze sind, wird man leicht wahrnehmen.

Die folgenden zwei Aufgaben sind auf ähnliche Weise umfassend, wie die oben stehenden Sätze (I).:

\begin{Facing}
III. „\Sp{Werden von den Seiten \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) eines beliebigen \(\mathrm{n}\)-Ecks je zwei unmittelbar auf einander folgende von irgend einem Kegelschnitte berührt, welches im Ganzen \(\mathrm{n}\) Kegelschnitte \([\mathrm{AA}_{1}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \(\ldots\) \([\mathrm{A}_{\mathrm{n}-1}\mathrm{A}]\) sind, so soll ein anderes \(\mathrm{n}\)-Eck beschrieben werden, dessen Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\), nach der Reihe, in den Seiten jenes \(\mathrm{n}\)-Ecks liegen, und dessen Seiten \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\mathfrak{a}\), nach der Reihe, jene Kegelschnitte berühren.}“

\Across
III. „\Sp{Liegen von den Ecken \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\) eines beliebigen \(\mathrm{n}\)-Ecks je zwei unmittelbar auf einander folgende in irgend einem Kegeschnitte\Sic{75}, welches im Ganzen \(\mathrm{n}\) Kegelschnitte \([\mathfrak{BB}_{1}]\), \([\mathfrak{B}_{1}\mathfrak{B}_{2}]\), \(\ldots\) \([\mathfrak{B}_{\mathrm{n}-1}\mathfrak{B}]\) sind, so soll ein anderes \(\mathrm{n}\)-Eck beschrieben werden, dessen Seiten \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\), nach der Reihe, durch die Ecken jenes \(\mathrm{n}\)-Ecks gehen, und dessen Ecken \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\mathrm{a}\), nach der Reihe, in jenen Kegelschnitten liegen.}“

\end{Facing}

Die Mittel, durch welche die vorliegenden Aufgaben leicht gelöst werden, sind in dem Bisherigen enthalten und bereits mehrfach angewandt, so dass ich die Auflösung dem Leser zur Selbstübung überlassen darf. Die frühere Aufgabe in \Go{or-I19-s25}{§ 25} ist übrigens ein besonderer Fall von jeder der zwei vorstehenden Aufgaben.

\Head{\HeadMark{I19-h1944}{Anmerkung}Anmerkung.}
\SecKey{I19-s48}48. Es ist fast überflüssig, nochmals zu erinnern, dass die von \Go{or-I19-s41}{§ 41} an bis hierher durchgeführten Betrachtungen, denen projectivische Gebilde (Gerade und ebene Strahlbüschel) in der Ebene zur Grundlage dienten, auf entsprechende Weise bei projectivischen Gebilden (ebene Strahlbüschel und Ebenenbüschel) im Strahlbüschel im Raume statthaben, ja dass die Resultate jener Betrachtungen, sogleich auf die letzteren Gebilde übertragen werden können, wenn man nämlich, wie bereits oben angegeben worden (\Go{or-I19-s33}{§ 33} und Ende \Go{or-I19-s36}{§ 36}), überall: \Sp{Strahl}, ebener \Sp{Strahlbüschel}, \Sp{Ebenenbüschel}, \(\mathrm{n}\)-kantiger \Sp{Körperwinkel}, \(\mathrm{n}\)-seitiger \Sp{Körperwinkel}, \Sp{Kegel} (zweiten Grades) beziehlich statt: \Sp{Punct}, \Sp{Gerade}, ebener \Sp{Strahlbüschel}, \Sp{\(\mathrm{n}\)-Eck}, \Sp{\(\mathrm{n}\)-Seit}, \Sp{Kegelschnitt} setzt. --- Ebenso finden die Betrachtungen auf entsprechende Weise auf der Kugelfläche statt, und es lassen sich die genannten Resultate ähnlicherweise auf dieselbe übertragen (\Go{or-I19-s34}{§ 34} und \Go{or-I19-s38}{§ 38}).

\NFolio{S1}{363}\Head{\HeadMark{I19-h1946}{Erzeugnisse projectivischer Gebilde im Raume}Erzeugnisse projectivischer Gebilde im Raume.}
\SecKey{I19-s49}49. Es ist nun noch zu untersuchen (\Go{or-I19-s39}{§ 39}), was für Figuren durch die entsprechenden Elementenpaare irgend zweier projectivischen Gebilde, die sich weder in derselben Ebene, noch in demselben Strahlbüschel, sondern beliebig im Raume befinden, erzeugt werden. Die drei Arten von Gebilden, Gerade, ebene Strahlbüschel und Ebenenbüschel, geben in dieser Hinsicht, wenn sie paarweise genommen werden, folgende sechs Fälle:

1) eine Gerade \(\mathrm{A}\) und ein Ebenenbüschel \(\mathfrak{A}\),

2) zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\),

3) ein Ebenenbüschel \(\mathfrak{A}\) und ein ebener Strahlbüschel \(\mathfrak{B}\),

4) ein ebener Strahlbüschel \(\mathfrak{B}\) und eine Gerade \(\mathrm{A}\),

5) zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) und

6) zwei Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\).

Von diesen sechs Fällen sind der fünfte und sechste ungleich wichtiger und folgenreicher, als die vier übrigen; letztere sollen daher zuerst beseitigt werden.

I. Liegen zwei projectivische Gebilde, eine Gerade \(\mathrm{A}\) und ein Ebenenbüschel \(\mathfrak{A}\), beliebig im Raume, d. h. befinden sie sich in schiefer Lage, so findet kein unmittelbares Erzeugniss durch ihre entsprechenden Elementenpaare statt. Ein mittelbares Erzeugniss wird unten im Anhange gegeben (\Go{or-I19-s60}{§ 60}, \Go{or-I19-s26}{26}).

II. Liegen zwei projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) beliebig im Raume, so geben sie ebenfalls kein unmittelbares Erzeugniss, wohl aber findet bei ihnen der folgende Umstand statt:

„\Sp{Legt man von irgend einem beliebig angenommenen Puncte \(\mathfrak{D}\) aus Gerade, welche die entsprechenden Strahlenpaare \(\mathrm{a}\) und \(\mathrm{a}_{1}\), \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\ldots\), der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) schneiden, so liegen alle diese Geraden in einer Kegelfläche} \(\mathfrak{D}^{(2)}\) zweiten Grades.“

Dieser Satz gründet sich auf den früheren (\Go{or-I19-s38}{§ 38}, II, rechts). Denn denkt man sich zwei Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), deren Axen durch den Punct \(\mathfrak{D}\) gehen, und welche mit den gegebenen ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) perspectivisch sind, so werden dieselben unter sich projectivisch sein, und mithin werden die Durchschnitte der entsprechenden Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), \(\gamma\) und \(\gamma_{1}\), \(\ldots\), zufolge des angeführten Satzes, in einer Kegelfläche \(\mathfrak{D}^{(2)}\) liegen, und da diese Durchschnitte offenbar die genannten, durch den Punct \(\mathfrak{D}\) gelegten Geraden sind, so folgt daraus die Richtigkeit des vorstehenden Satzes.

III. Liegen zwei projectivische Gebilde \(\mathfrak{A}\), \(\mathfrak{B}\) --- ein Ebenenbüschel und ein ebener Strahlbüschel --- beliebig im Raume, „\Sp{so liegen offenbar die Puncte, in welchen die entsprechenden Elementenpaare \(\alpha\) und \(\mathrm{a}\), \(\beta\) und \(\mathrm{b}\), \(\gamma\) und \(\mathrm{c}\), \(\ldots\) sich schneiden, in irgend einem} \NFolio{S1}{364}\Sp{Kegelschnitt.}“ Denn die Ebene des Strahlbüschels \(\mathfrak{B}\) schneidet den Ebenenbüschel \(\mathfrak{A}\) in einem ebenen Strahlbüschel \(\mathfrak{B}_{1}\), welcher mit dem Strahlbüschel \(\mathfrak{B}\) projectivisch ist und mit ihm den genannten Kegelschnitt erzeugt.

IV. Liegen zwei projectivische Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) --- eine Gerade und ein ebener Strahlbüschel --- beliebig im Raume, so wird durch je zwei entsprechende Elemente derselben eine Ebene bestimmt, d. h. durch jeden Punct \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) der Geraden \(\mathrm{A}\) und durch den ihm entsprechenden Strahl \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}\) geht eine bestimmte Ebene, und es frägt sich, welchem Gesetz diese Ebenen insgesammt unterworfen seien? Diese Frage kann leicht durch frühere Sätze beantwortet werden, z. B. wie folgt.

Denkt man sich einen Strahlbüschel \(\mathfrak{B}_{1}\), welcher mit dem gegebenen \(\mathfrak{B}\) concentrisch und mit der Geraden \(\mathrm{A}\) perspectivisch ist, so wird also derselbe mit \(\mathfrak{B}\) projectivisch sein, und die Ebenen, welche durch die entsprechenden Strahlenpaare der beiden Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gehen, werden offenbar die vorgenannten, zu untersuchenden Ebenen sein. Nun werden alle diese Ebenen, zufolge \Go{or-I19-s38}{§ 38}, II, von einem Kegel zweiten Grades berührt, und zwar findet dabei der besondere Umstand statt, dass die Ebenen der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) vom Kegel in denjenigen zwei Strahlen berührt werden, deren entsprechende in ihrem Durchschnitte vereinigt sind. Daher werden auch die Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) vom Kegel in denjenigen Elementen berührt, deren entsprechende in ihrem gegenseitigen Durchschnitte zusammentreffen, d. h. trifft die Gerade \(\mathrm{A}\) den Strahl \(\mathrm{d}\) des Strahlbüschels \(\mathfrak{B}\), und wird sie von demselben im Puncte \(\mathfrak{e}\) getroffen, so wird sie vom Kegel im Puncte \(\mathfrak{d}\) und die Ebene des Strahlbüschels wird von demselben im Strahle \(\mathrm{e}\) berührt. Demgemäss folgt der nachstehende Satz:

„\Sp{Befinden sich eine Gerade \(\mathrm{A}\) und ein ebener Strahlbüschel \(\mathfrak{B}\), die projectivisch sind, im Raume in beliebiger Lage, so berühren die Ebenen, welche durch ihre entsprechenden Elementenpaare bestimmt werden, irgend eine Kegelfläche zweiten Grades, deren Mittelpunct (Scheitel) mit dem Mittelpunct \(\mathfrak{B}\) des Strahlbüschels zusammenfällt, und welche die Gerade \(\mathrm{A}\) und die Ebene des Strahlbüschels \(\mathfrak{B}\) in denjenigen Elementen \(\mathfrak{d}\), \(\mathrm{e}\) berührt, deren entsprechende \(\mathrm{d}\), \(\mathfrak{e}\) (im gegenseitigen Durchschnitte der Gebilde) sich treffen.}“

Bei diesem Satze können folgende zwei besondere Fälle eintreten. 1) Die Gerade \(\mathrm{A}\) kann den Mittelpunct des Strahlbüschels \(\mathfrak{B}\) treffen, dann reducirt sich der genannte Kegel auf die Gerade \(\mathrm{A}\), d. h. in diesem Falle bilden die genannten berührenden Ebenen ein Ebenenbüschel, dessen Axe \(\mathrm{A}\) ist. 2) Der Strahlbüschel \(\mathfrak{B}\) kann aus einem System paralleler Strahlen bestehen; dann tritt an die Stelle des Kegels ein Cylinder.

\SecKey{I19-s50}\NFolio{S1}{365}50. Von den obigen sechs Fällen sind nun noch die zwei wichtigsten zu untersuchen (\Go{or-I19-s49}{§ 49}, \Go{or-I19-s5}{5}, \Go{or-I19-s6}{6}), nämlich es ist noch zu untersuchen, welchen Gesetzen bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), die im Raume beliebig liegen, die sämmtlichen Projectionsstrahlen, und bei zwei projectivischen, im Raume beliebig liegenden Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) die Durchschnittslinien der entsprechenden Ebenenpaare unterworfen sind, d. h. welche Figuren durch sie erzeugt werden, und welche bemerkenswerthe Umstände dabei stattfinden. Nach der Art, wie vorhin die vier übrigen Fälle betrachtet wurden, lassen sich über die gegenwärtigen Fälle vorläufig folgende Eigenschaften angeben.

Befinden sich zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) in beliebiger Lage im Raume, so wird jeder beliebige Punct \(\mathfrak{D}\) mit allen ihren Projectionsstrahlen ein System von Ebenen bestimmen, welche die gesammten Berührungsebenen eines Kegels \(\mathfrak{D}^{(2)}\) zweiten Grades sind. Denn denkt man sich zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), deren Mittelpuncte in \(\mathfrak{D}\) liegen, und welche mit den gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) perspectivisch sind, so sind dieselben unter sich projectivisch (\Go{or-I19-s11}{§ 11}, III) und erzeugen (zufolge \Go{or-I19-s38}{§ 38}, II) den genannten Kegel, weil offenbar die Ebenen, welche durch die entsprechenden Strahlenpaare der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gehen, dieselben sind, wie diejenigen, welche durch den Punct \(\mathfrak{D}\) und durch die entsprechenden Punctepaare (oder die Projectionsstrahlen) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) bestimmt werden, woher denn die Richtigkeit der eben ausgesprochenen Behauptung erhellt.

Befinden sich andererseits zwei projectivische Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in beliebiger schiefer Lage im Raume, so wird irgend eine Ebene \(\mathrm{E}\) die gesammten Durchschnittslinien ihrer entsprechenden Ebenenpaare in einem Kegelschnitte schneiden, d. h. die Puncte, in welchen die Ebene allen jenen Durchschnittslinien begegnet, bilden irgend einen Kegelschnitt. Denn die Ebene \(\mathrm{E}\) schneidet die gegebenen Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in zwei ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), welche projectivisch sind (weil \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\) es sind), und welche also (zufolge \Go{or-I19-s38}{§ 38}, IV) einen Kegelschnitt erzeugen, der offenbar der vorgenannte Kegelschnitt ist.

Demnach folgt also zuvörderst:

\begin{Facing}
„\Sp{Wenn zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume beliebig liegen, so sind die Ebenen, welche irgend ein beliebig angenommener Punct \(\mathfrak{D}\) mit allen ihren Projectionsstrahlen bestimmt, die gesammten Berührungsebenen eines Kegels zweiten Grades, welcher jenen Punct zum Mittelpunct hat.}“

\Across
„\Sp{Wenn zwei projectivische Ebenenbüschel \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) im Raume beliebig liegen, so wird die Figur (Fläche), welche durch die gesammten Durchschnittslinien ihrer entsprechenden Ebenenpaare bestimmt wird, von jeder beliebigen Ebene \(\mathrm{E}\) in irgend einem Kegelschnitte geschnitten.}“

\end{Facing}

\SecKey{I19-s51}\NFolio{S1}{366}51. Um die begonnene Untersuchung (\Go{or-I19-s50}{§ 50}) nach ihrem ganzen Umfange durchzuführen, diene folgende Betrachtung, durch welche der Gegenstand vollständig und klar dargestellt wird.

I. Sind zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) mit einem und demselben Ebenenbüschel \(\mathrm{A}_{2}\) (welcher zur Zweckmässigkeit für die gegenwärtige Betrachtung durch \(\mathrm{A}_{2}\), statt durch \(\mathfrak{A}_{2}\), wie bisher, bezeichnet werden soll) perspectivisch (\Go{or-I19-s28}{§ 28}, III), so sind sie unter sich projectivisch, und wenn sie einander nicht schneiden, so wird man ihre Lage als eine beliebige schiefe Lage im Raume ansehen können. Da die entsprechenden Punctepaare \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\) u. s. w. der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in den Ebenen \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\) u. s. w. des Ebenenbüschels \(\mathrm{A}_{2}\) liegen, so müssen auch ihre Projectionsstrahlen \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\) u. s. w., oder \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) in diesen Ebenen liegen; daher schneiden alle Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) die Axe \(\mathrm{A}_{2}\), so dass also dieselben ein System von Geraden bilden, wovon jede die drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneidet. --- Sind andererseits zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) mit einer und derselben Geraden \(\mathrm{A}_{2}\) perspectivisch, also unter sich projectivisch, und liegen ihre Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) nicht in einer Ebene, so dass also ihre Lage als beliebig schief angesehen werden kann, so begegnen die Durchschnittslinien je zweier entsprechender Ebenen derselben, d. h. die Durchschnittslinien der Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), \(\gamma\) und \(\gamma_{1}\), u. s. w. offenbar jeder der drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\).

II. Geht man umgekehrt von der Forderung aus, es sollen, wenn im Raume irgend drei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), wovon keine zwei in einer Ebene liegen, gegeben sind, andere Gerade \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) gefunden werden, welche jene drei schneiden, so wird man nach dem, was man soeben (I) gesehen hat, auf folgende zwei Arten der Aufgabe ihrem ganzen Umfange nach genügen:

\emph{a}) Durch eine der drei gegebenen Geraden, etwa durch \(\mathrm{A}_{2}\), denke man sich eine beliebige Ebene \(\alpha_{2}\), so wird diese die zwei übrigen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in zwei Puncten \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) schneiden, durch welche eine Gerade \(\mathfrak{aa}_{1}\) oder \(\mathrm{a}\) bestimmt wird, die offenbar der Forderung genügt. Lässt man nun in der Vorstellung die Ebene \(\alpha_{2}\) sich um \(\mathrm{A}_{2}\) herumbewegen, so sieht man die Gerade \(\mathrm{a}\) längs der drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) fortgleiten, und zwar so, dass sie nothwendiger Weise nach und nach in die Lage jeder anderen Geraden \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) gelangt, die der Aufgabe genügt. Zugleich folgt daraus, dass durch jeden Punct jeder der zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) \Sp{eine}, aber \Sp{nur eine einzige} schneidende Gerade geht. Denn da die Ebene \(\alpha_{2}\) durch ihre Bewegung ein Ebenenbüschel \(\mathrm{A}_{2}\) beschreibt, so sind die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), in Ansehung der entsprechenden Punctepaare \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), u. s. w., in welchen sie nach einander von jener bewegten Ebene geschnitten werden, projectivisch (\Go{or-I19-s28}{§ 28}, III), d. h. sie werden von den gesammten Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\), welche die drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) \NFolio{S1}{367}schneiden, projectivisch geschnitten, so dass diese Schaar Gerader ihre Projectionsstrahlen sind. Diejenigen zwei schneidenden Geraden oder Projectionsstrahlen \(\mathrm{q}\), \(\mathrm{r}\), welche nach den unendlich entfernten Puncten \(\mathfrak{q}\), \(\mathfrak{r}_{1}\) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) gerichtet sind, also die Parallelstrahlen (\Go{or-I19-s9}{§ 9}), erhält man, wenn die bewegte Ebene \(\alpha_{2}\) in die Lage kommt, wo sie mit \(\mathrm{A}\) oder \(\mathrm{A}_{1}\) parallel ist; ist sie nämlich mit \(\mathrm{A}\) parallel, so wird sie die andere Gerade \(\mathrm{A}_{1}\) im Puncte \(\mathfrak{q}_{1}\) schneiden, und ist sie mit \(\mathrm{A}_{1}\) parallel, so wird sie der \(\mathrm{A}\) im Puncte \(\mathfrak{r}\) begegnen, und alsdann sind die Strahlen, welche man durch diese Puncte \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) parallel zieht, die genannten Parallelstrahlen \(\mathrm{q}\), \(\mathrm{r}\). Hierdurch ist auch zugleich die Aufgabe gelöst: „\Sp{Diejenige Gerade} (\(\mathrm{q}\) oder \(\mathrm{r}\)) \Sp{zu finden, welche irgend zwei} (im Raume) \Sp{gegebene Gerade} (\(\mathrm{A}_{2}\) und \(\mathrm{A}_{1}\), oder \(\mathrm{A}_{2}\) und \(\mathrm{A}\)) \Sp{schneidet und mit irgend einer gegebenen dritten Geraden} (\(\mathrm{A}\) oder \(\mathrm{A}_{1}\)) \Sp{parallel ist.}“

Gleich wie die zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) von der Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) projectivisch geschnitten werden, eben so werden auch die zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{2}\), oder \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), und also alle drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) von denselben projectivisch geschnitten.

\emph{b}) In einer der drei gegebenen Geraden, etwa in \(\mathrm{A}_{2}\), nehme man einen beliebigen Punct \(\mathfrak{a}_{2}\) an, und denke sich durch diesen und durch die zwei übrigen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) zwei Ebenen \(\alpha\), \(\alpha_{1}\), so wird die Durchschnittslinie \(\mathrm{a}\) der letzteren offenbar der obigen Forderung genügen, d. h. sie wird die drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneiden. Lässt man nun in der Vorstellung den Punct \(\mathfrak{a}_{2}\) sich in der Geraden \(\mathrm{A}_{2}\) fortbewegen, so wird die genannte Durchschnittslinie \(\mathrm{a}\) längs der drei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) fortgleiten, und zwar so, dass sie nach und nach in die Lage jeder anderen Geraden \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) gelangt, die der Aufgabe genügt. Durch jeden Punct der Geraden \(\mathrm{A}_{2}\) geht demnach \Sp{eine}, und \Sp{nur eine} Gerade, welche die drei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneidet. Während der Punct \(\mathfrak{a}_{2}\) die Gerade \(\mathrm{A}_{2}\) durchläuft, drehen sich die genannten Ebenen \(\alpha\), \(\alpha_{1}\) um die Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) und beschreiben also zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), die unter sich projectivisch sind, weil beide mit der Geraden \(\mathrm{A}_{2}\) perspectivisch sind, und deren entsprechenden Ebenen \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), \(\gamma\) und \(\gamma_{1}\), u. s. w. jene Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) zu Durchschnittslinien haben. Im Falle, wo der unendlich entfernte Punct der Geraden \(\mathrm{A}_{2}\) an die Stelle des bewegten Punctes \(\mathfrak{a}_{2}\) tritt, werden offenbar die zugehörigen Ebenen (\(\alpha\), \(\alpha_{1}\)) der Geraden \(\mathrm{A}_{2}\) parallel, und folglich wird auch ihre Durchschnittslinie dieser Geraden parallel, so dass man also daraus ein zweites Verfahren entnehmen kann, um die vorhin (a) angeführte besondere Aufgabe: „\Sp{eine Gerade zu finden, welche irgend zwei gegebene Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneidet und mit irgend einer gegebenen dritten Geraden \(\mathrm{A}_{2}\) parallel ist,}“ zu lösen; legt man nämlich durch \(\mathrm{A}\), \(\mathrm{A}_{1}\) diejenigen zwei \NFolio{S1}{368}Ebenen, welche der \(\mathrm{A}_{2}\) parallel sind, so ist ihre Durchschnittslinie die verlangte Gerade.

Ebenso wie die genannte Schaar schneidender Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) die Durchschnittslinien der entsprechenden Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), u. s. w. zweier projectivischen Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) sind, sind sie es auch sowohl von zwei projectivischen Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{2}\), als \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) und mithin von drei projectivischen Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\).

III. Irgend drei beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) im Raume, wovon keine zwei in einer Ebene liegen, können also (II) von einer unzähligen Schaar anderer Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) geschnitten werden, und zwar finden dabei die Umstände statt, dass je zwei von jenen drei Geraden durch die Schaar Gerader projectivisch geschnitten werden, und dass sie andererseits die Axen zweier projectivischen Ebenenbüschel sind, deren entsprechende Ebenen die Schaar von Geraden zu Durchschnittslinien haben. Da die Lage von zwei solchen projectivischen Geraden oder Ebenenbüscheln, wie etwa \(\mathrm{A}\) und \(\mathrm{A}_{1}\), als eine beliebige schiefe Lage angesehen werden kann, so ist zu vermuthen, dass auch umgekehrt die Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) irgend zweier schiefliegender projectivischer Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), oder die Durchschnittslinien \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) der entsprechenden Ebenenpaare irgend zweier schiefliegenden projectivischen Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) allemal von vielen anderen Geraden, wie etwa \(\mathrm{A}_{2}\), geschnitten werden können. Diese Vermuthung wird, wie folgt, als wahr erwiesen:

\emph{a}) Befinden sich zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) in beliebiger schiefer Lage im Raume, und man legt irgend eine Gerade \(\mathrm{A}_{2}\) so, dass sie irgend drei Projectionsstrahlen derselben schneidet, etwa die Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) (II), so werden, wenn man sich für einen Augenblick die Schaar Gerader denkt, welche die drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneiden, die beiden gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) von denselben projectivisch geschnitten (II), da nun die drei Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) sowohl zu dem einen als zu dem anderen System von Projectionsstrahlen der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) gehören, und da die projectivische Beziehung der letzteren durch drei Projectionsstrahlen bestimmt ist, so sind folglich die ursprünglichen Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und die genannte Schaar Gerader, welche die drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneiden, eine und dieselbe Schaar von Geraden, und folglich schneidet jede Gerade \(\mathrm{A}_{2}\), welche irgend drei Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) der gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) begegnet, auch alle übrigen Projectionsstrahlen \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\) derselben.

\emph{b}) Befinden sich zwei projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in beliebiger schiefer Lage, und legt man irgend eine Gerade \(\mathrm{A}_{2}\), welche irgend drei Durchschnittslinien von entsprechenden Ebenenpaaren schneidet, etwa die Durchschnittslinien \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) der Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), \(\gamma\) und \(\gamma_{1}\), so wird dieselbe nothwendiger Weise auch allen übrigen Durchschnittslinien \NFolio{S1}{369}entsprechender Ebenen begegnen; denn wollte man sich um die nämlichen Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) zwei andere Ebenenbüschel denken, die unter sich projectivisch und zwar beide zugleich mit jener Geraden \(\mathrm{A}_{2}\) perspectivisch wären, so dass je zwei entsprechende Ebenen derselben durch den nämlichen Punct der Geraden \(\mathrm{A}_{2}\) gingen, so würden dieselben nicht von den gegebenen Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{1}\) verschieden sein können, weil sie mit diesen die genannten drei entsprechenden Ebenenpaare gemein hätten, durch welche eben die projectivische Beziehung bestimmt ist.

Aus beiden vorstehenden Betrachtungen (a, b) folgt also:

\begin{Facing}
1) „\Sp{Die Projectionsstrahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) zweier projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), die sich in beliebiger schiefer Lage im Raume befinden, können von unzähligen Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) geschnitten werden, und zwar schneidet jede der letzteren alle jene Projectionsstrahlen, sobald sie irgend drei derselben begegnet.}“

\Across
1) „\Sp{Die Durchschnittslinien \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) der entsprechenden Ebenen zweier schiefliegenden projectivischen Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) können von unzähligen Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) geschnitten werden, und zwar schneidet jede der letzteren alle jene Durchschnittslinien, sobald sie irgend drei derselben begegnet.}“

\end{Facing}

2) „\Sp{Demnach haben die Projectionsstrahlen zweier schiefliegenden projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume und die Durchschnittslinien der entsprechenden Ebenen zweier schiefliegenden projectivischen Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) gleiche Eigenschaft, nämlich sie sind eine Schaar von Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\), welche von einer anderen Schaar von unzähligen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) geschnitten werden, und zwar sind} (zufolge II):

\begin{Facing}
\noindent \Sp{je zwei Gerade, die zu der einen oder zu der anderen Schaar gehören, unter sich projectivisch, und die jedesmalige andere Schaar Gerader sind ihre Projectionsstrahlen.}“

\Across
\noindent \Sp{je zwei Gerade, die zu der einen oder zu der anderen Schaar gehören, die Axen projectivischer Ebenenbüschel, deren entsprechende Ebenen die andere Schaar zu Durchschnittslinien haben.}“

\end{Facing}

\Center{Oder (II):}
\begin{Facing}
3) „\Sp{Wenn im Raume irgend drei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), wovon keine zwei in einer Ebene liegen, gegeben sind, so giebt es in denselben unzählige Mal drei solche Puncte, die in einer} \NFolio{S1}{370}\Sp{Geraden liegen, so dass also dieselben von einer unzähligen Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) geschnitten werden können, und diese letzteren können hinwieder von einer anderen Schaar Gerader geschnitten werden, zu welchen auch jene drei Geraden gehören;} oder:

\Across
3) „\Sp{Wenn im Raume irgend drei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), von deren Axen keine zwei in einer Ebene liegen, gegeben sind, so giebt es in denselben unzählige Mal drei solche Ebenen, \NFolioR{S1}{370}die sich in einer Geraden schneiden, welche den drei Axen begegnet, so dass also diese von einer Schaar Gerader geschnitten werden, welche ebenfalls von einer anderen Schaar Gerader geschnitten werden, zu welcher jene drei Axen gehören;} oder:

\end{Facing}

„\Sp{Wenn im Raume irgend drei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) irgend drei andere Gerade \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) schneiden, so schneiden alle Geraden \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\), welche den drei ersten begegnen, alle Geraden \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\), welche den drei letzten begegnen}\Fn{Diese Eigenschaft wird hier mittelst der projectivischen Beziehungen unstreitig viel einfacher bewiesen, als es z. B. bei dem Beweise der Fall ist, welchen \Name{Hachette} im \Sp{Journal für Mathematik}, Bd. I. S. 342 mittheilt.}; \Sp{und es haben die zwei Schaaren Gerader \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\) solche Beziehung zu einander:}

\begin{Facing}
\noindent \Sp{dass je zwei Gerade, die der nämlichen Schaar angehören, unter sich projectivisch sind und zwar die andere Schaar Gerader zu Projectionsstrahlen haben.}“

\Across
\noindent \Sp{dass je zwei Gerade aus einer Schaar die Axen projectivischer Ebenenbüschel sind, deren entsprechende Ebenen die andere Schaar zu Durchschnittslinien haben.}“

\end{Facing}

IV. Zwei solche zusammengehörige Schaaren von Geraden, die einander gegenseitig schneiden, erfüllen eine windschiefe, krumme Fläche zweiter Ordnung, nämlich das „\Sp{einfache Hyperboloïd}“ (\emph{hyperboloïde à une nappe}). Man kann daher, den vorstehenden Sätzen gemäss, auch sagen:

\begin{Facing}
1) „\Sp{Irgend zwei im Raume beliebig schiefliegende projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) erzeugen ein einfaches Hyperboloïd, d. h. sie und alle ihre Projectionsstrahlen, nebst der Schaar Gerader, welche die letzteren schneiden, liegen in einem einfachen Hyperboloïd.}“

\Across
1) „\Sp{Irgend zwei im Raume beliebig schiefliegende projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) erzeugen ein einfaches Hyperboloïd, d. h. die Durchschnittslinien ihrer entsprechenden Ebenen, nebst der Schaar Gerader, welche dieselben schneiden, liegen in einem einfachen Hyperboloïd.}“

\end{Facing}

Wenn in der Folge das einfache Hyperboloïd als durch zwei projectivische Gerade oder Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) erzeugt angesehen werden soll, so mag es durch \([\mathrm{AA}_{1}]\) bezeichnet werden.

\NFolio{S1}{371}Aus dem Obigen folgen ferner unmittelbar nachstehende Eigenschaften des einfachen Hyperboloïds:

2) „\Sp{Das einfache Hyperboloïd kann auf zwei Arten durch Bewegung einer Geraden \(\mathrm{a}\) oder \(\mathrm{A}\), welche sich längs drei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) oder \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) fortbewegt, erzeugt werden} (III, 3); \Sp{oder es enthält zwei Schaaren von Geraden (oder zwei Systeme von Strahlen), welche einander schneiden, und welche die vorhin} (III, 3) \Sp{angegebene Beziehung zu einander haben, nämlich:}

\begin{Facing}
\Sp{dass die Geraden jeder Schaar unter sich projectivisch sind, und zwar die andere Schaar Gerader zu Projectionsstrahlen haben.}“

\Across
\Sp{dass die Geraden jeder Schaar Axen projectivischer Ebenenbüschel sind, deren entsprechende Ebenen die andere Schaar Gerader zu Durchschnittslinien haben.}“

\end{Facing}

Da hiernach jede Gerade aus der einen oder aus der anderen Schaar Axe eines Ebenenbüschels ist, dessen Ebenen durch die jedesmalige andere Schaar Gerader gehen, so folgt also von selbst die bekannte Eigenschaft:

3) „\Sp{Jede Ebene, welche das einfache Hyperboloïd in irgend einer Geraden schneidet, schneidet dasselbe allemal noch in irgend einer anderen Geraden, und diese zwei Geraden gehören nicht zu einerlei Schaar.}“

Jede solche Ebene, in der zwei Strahlen des Hyperboloïds liegen, heisst „\Sp{Berührungsebene}“ des Hyperboloïds, und der Punct, in welchem sich die zwei in ihr liegenden Strahlen schneiden, heisst ihr „\Sp{Berührungspunct.}“ Mit Rücksicht auf diese Bemerkung lassen sich jetzt die obigen Sätze (\Go{or-I19-s50}{§ 50}), wie folgt, aussprechen:

\begin{Facing}
4) „\Sp{Alle Berührungsebenen eines Hyperboloïds, die durch irgend einen bestimmten Punct \(\mathfrak{D}\) gehen, umhüllen einen Kegel zweiten Grades.}“

\Across
4) „\Sp{Der gegenseitige Durchschnitt eines einfachen Hyperboloïds und irgend einer beliebigen Ebene \(\mathrm{E}\) ist irgend ein Kegelschnitt.}“

\end{Facing}

Da je zwei Gerade aus einer Schaar projectivisch sind und die andere Schaar zu Projectionsstrahlen haben (2), und da sie im Allgemeinen, wenn sie nämlich nicht ähnlich sind, Parallelstrahlen haben (\Go{or-I19-s9}{§ 9}, I), so müssen also irgend zwei Gerade aus der anderen Schaar mit ihnen parallel sein, und daher folgt weiter:

5) „\Sp{Die zwei Schaaren Gerader eines einfachen Hyperboloïds sind paarweise parallel, d. h. mit jeder beliebigen Geraden aus der einen Schaar ist eine bestimmte Gerade aus der anderen Schaar parallel.}“

Später, im dritten Band, wird durch weitere Entwickelung zu dem letzten Satze noch folgende Eigenschaft hinzugefügt werden:

\NFolio{S1}{372}6) „\Sp{Alle Ebenen, welche sich durch die verschiedenen Paare paralleler Geraden} (5) \Sp{eines einfachen Hyperboloïds legen lassen, schneiden einander in einem und demselben Puncte, nämlich im Mittelpuncte des Hyperboloïds, und alle berühren einen bestimmten Kegel zweiten Grades, welcher Asymptoten-Kegel des Hyperboloïds genannt wird.}“

Angenommen es seien etwa \(\mathrm{a}\) und \(\mathrm{A}\) zwei parallele Gerade, so werden, wenn man sich den Ebenenbüschel \(\mathrm{A}\) denkt, dessen Ebenen \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) sämmtlich der Geraden \(\mathrm{a}\) parallel sein, und da dieselben durch die Schaar Gerader \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) gehen, zu welcher auch \(\mathrm{a}\) gehört (3), so folgt also durch Umkehrung der nachstehende Satz:

7) „\Sp{Legt man durch eine Schaar Gerader eines einfachen Hyperboloïds Ebenen, welche sämmtlich mit irgend einer zu dieser Schaar gehörigen Geraden (\(\mathrm{a}\)) parallel sind, so schneiden sich alle diese Ebenen in einer und derselben Geraden (\(\mathrm{A}\)), welche der anderen Schaar angehört, und welche jener besonderen Geraden (\(\mathrm{a}\)) parallel ist.}“

Von den Geraden, die in einem einfachen Hyperboloïd liegen, ist noch folgende merkwürdige Eigenschaft, die sich auf ihre Richtung bezieht, anzugeben. Betrachtet man das Hyperboloïd als durch zwei Ebenenbüschel, etwa durch die Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) erzeugt, und denkt sich einen dritten Ebenenbüschel \(\mathfrak{A}\), der dem \(\mathrm{A}\) gleich ist, und der so liegt, dass die entsprechenden Ebenen (und also auch die Axen) der Ebenenbüschel \(\mathrm{A}\), \(\mathfrak{A}\) parallel sind, und dass sich die Axen der Ebenenbüschel \(\mathfrak{A}\), \(\mathrm{A}_{1}\) schneiden, so werden also auch die zwei letzten Ebenenbüschel projectivisch sein und einen Kegel \([\mathfrak{A}\mathrm{A}_{1}]\) zweiten Grades erzeugen (\Go{or-I19-s38}{§ 38}, II). Da die entsprechenden Ebenen der Ebenenbüschel \(\mathrm{A}\), \(\mathfrak{A}\) parallel sind, und mithin von den entsprechenden Ebenen des Ebenenbüschels \(\mathrm{A}_{1}\) in parallelen Geraden geschnitten werden, so folgt also, dass die Strahlen des Hyperboloïds \([\mathrm{AA}_{1}]\) mit den Strahlen des Kegels \([\mathfrak{A}\mathrm{A}_{1}]\) parallel sind, d. h. es folgt daraus der nachstehende interessante Satz:

8) „\Sp{Alle Strahlen (Geraden) eines einfachen Hyperboloïds sind mit den Strahlen irgend eines bestimmten Kegels zweiten Grades parallel, so dass, wenn man durch irgend einen beliebigen Punct Strahlen sich denkt, welche den Strahlen des Hyperboloïds parallel sind, dieselben eine bestimmte Kegelfläche zweiten Grades erfüllen}“\Fn{Die Strahlen des Hyperboloïds sind namentlich mit denen seines Asymptoten-Kegels (6) parallel, und zwar liegt jeder Strahl des letzteren in der Mitte zwischen denjenigen beiden Strahlen des Hyperboloïds, mit welchen er parallel ist und mit denen er in einer Ebene liegt. Diese Eigenschaft nebst den obigen (3, 5, 6, 7, 8 und 9, b) habe ich schon bei einer früheren Gelegenheit, im \Sp{Journ. f. Mathem.} Bd. II. S. 268, mitgetheilt. (Cf. S. 145 dieser Ausgabe.)}.

\NFolio{S1}{373}Aus dem letzten Satze und aus den obigen Sätzen (2, 4 rechts) folgt weiter:

9) „Das einfache Hyperboloïd wird, ausser den obigen Fällen (1, 2), unter anderen auch durch folgende Angaben bestimmt und auf die dabei bemerkte Art erzeugt; nämlich:

a) „wenn irgend zwei Gerade, die zu einer Schaar gehören, und irgend ein ebener Schnitt (4 rechts) desselben gegeben sind, d. h. wenn im Raume irgend ein Kegelschnitt \(\mathrm{K}\) und irgend zwei ihn schneidende Gerade, etwa \(\mathrm{A}\), \(\mathrm{A}_{1}\), wovon aber keine in seiner Ebene liegt, und die auch nicht zusammen in einer Ebene liegen, gegeben sind; denn wird alsdann eine dritte Gerade \(\mathrm{a}\) so bewegt, dass sie stets die drei gegebenen festen Elemente \(\mathrm{K}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneidet, so beschreibt sie die genannte Fläche; oder wird alsdann durch jeden Punct des Kegelschnittes \(\mathrm{K}\) eine Gerade gelegt, welche die zwei gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneidet (II), so sind alle jene Geraden die eine Schaar, und die zwei gegebenen Geraden gehören zu der anderen Schaar Gerader der genannten Fläche;“

b) „wenn irgend zwei Gerade, die zu einer Schaar gehören, und irgend ein Kegel, mit dessen Strahlen beide Schaaren Gerader parallel sind, gegeben sind; d. h. wenn irgend ein Kegel \(\mathrm{K}\) zweiten Grades und irgend zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), welche mit zwei Strahlen des Kegels parallel sind, aber nicht in einer Ebene liegen, gegeben sind; denn alsdann beschreibt eine dritte Gerade, die sich so bewegt, dass sie stets die zwei gegebenen festen Geraden schneidet und beständig irgend einem Strahl des Kegels parallel läuft, die genannte Fläche; oder wird alsdann mit jedem Strahl des Kegels eine Gerade parallel gelegt, welche die zwei gegebenen Geraden schneidet (II), so sind alle solche Geraden die eine Schaar, und die zwei gegebenen Geraden gehören zu der anderen Schaar Gerader der genannten Fläche;“

c) „wenn irgend zwei zu derselben Schaar gehörige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) und die Richtungen irgend dreier anderen Geraden gegeben sind; denn da diese Richtungen dreien Geraden sowohl von der einen als der anderen Schaar angehören (5), so sind also (zufolge II) diejenigen drei Geraden zu finden, welche die gegebenen zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneiden, d. h. welche nicht mit diesen aus gleicher Schaar sind, wo sodann der obige Fall (2) eintritt; (auch kann der gegenwärtige Fall auf den vorhergehenden (b) zurückgeführt werden).“

Endlich folgt noch, wie leicht zu sehen:

10) „\Sp{Das einfache Hyperboloïd ist der Form oder Gattung nach bestimmt, sobald irgend fünf Strahlen desselben der Richtung \NFolio{S1}{374}nach gegeben sind, d. h. es sind alsdann die Richtungen aller übrigen Strahlen, also der Asymptotenkegel, genau bestimmt.}“

\SecKey{I19-s52}52. In besonderen Fällen, wo die betrachteten projectivischen Gebilde entweder ähnlich sind, oder eigenthümliche Lage zu einander haben, erhält auch die durch sie erzeugte Fläche, welche vorhin im Allgemeinen das einfache Hyperboloïd war (\Go{or-I19-s51}{§ 51}, IV), besondere Gestalt, oder geht in Grenzfälle über, die zu verschiedenen, theils bekannten, interessanten Sätzen führen.

I. Angenommen es seien irgend zwei Gerade, die einander \Sp{nicht} schneiden, aus einer der zwei Schaaren von Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) und \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) (\Go{or-I19-s51}{§ 51}, IV), etwa die zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \Sp{projectivisch ähnlich}, so müssen ihre unendlich entfernten Puncte einander entsprechen (\Go{or-I19-s13}{§ 13}, I), und also muss einer ihrer Projectionsstrahlen, d. h. eine Gerade der anderen Schaar (\(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\)), unendlich entfernt sein, und daher folgt weiter, dass nicht nur jene zwei Geraden, sondern dass je zwei Gerade der ersten Schaar \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \Sp{projectivisch ähnlich} sind, weil sie denselben unendlich entfernten Projectionsstrahl haben. Denkt man sich den Ebenenbüschel, welcher irgend eine Gerade der ersten Schaar, etwa die Gerade \(\mathrm{A}_{2}\), zur Axe hat, so werden dessen Ebenen \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) durch die zweite Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) gehen (\Go{or-I19-s51}{§ 51}, IV), und es wird diejenige Ebene, welche nach der vorerwähnten unendlich entfernten Geraden gerichtet ist, nothwendiger Weise den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) parallel sein, weil sie nach ihren unendlich entfernten Puncten gerichtet ist, und folglich vereinigt diese Ebene die Richtungen der drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) in sich; da ein Gleiches stattfindet, wenn anstatt der Geraden \(\mathrm{A}_{2}\) irgend eine der übrigen Geraden \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) angenommen wird, und da durch die Richtungen der zwei ersten Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) alle Richtungen einer Ebene bestimmt sind, so müssen folglich die Richtungen aller Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) einer einzigen Ebene angehören, d. h. die Geraden dieser Schaar müssen sämmtlich einer Ebene parallel sein, und zwar kann durch jede Gerade eine solche Ebene gelegt werden, mit welcher alle parallel sind, und welche also alle Richtungen der Geraden enthält; alle solche Ebenen sind folglich unter sich parallel, sie bilden einen Ebenenbüschel, der aus einem System Parallelebenen besteht und dessen Axe die genannte unendlich entfernte Gerade der zweiten Schaar ist. Zur leichteren Festhaltung mag diese unendlich entfernte Gerade durch \(\mathrm{e}\) bezeichnet werden, dann heissen die Parallelebenen, nach der Reihe, in der sie durch die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) gehen, \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\). Diese Parallelebenen werden, da sie durch die erste Schaar Gerader \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) gehen, die andere Schaar längs derselben schneiden, und zwar werden sie dieselben \Sp{projectivisch ähnlich} schneiden, weil Parallelebenen alle Geraden, \NFolio{S1}{375}denen sie begegnen, in gleichem Verhältniss theilen, und folglich wird auch die zweite Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) von der ersten \Sp{projectivisch ähnlich} geschnitten, daher müssen ihr auch dieselben Eigenschaften zukommen, wie der ersten, nämlich es muss einer ihrer Projectionsstrahlen, d. h. eine Gerade der ersten Schaar, die \(\mathrm{A}_{\mathrm{n}}\) heissen mag, unendlich entfernt sein, ferner müssen ihre Geraden sämmtlich einer Ebene parallel sein, so dass durch jede von ihnen eine Ebene geht, mit welcher sie alle parallel sind, und dass alle diese Ebenen, die nach der Reihe \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\delta_{\mathrm{n}}\), \(\ldots\) heissen, unter sich parallel sind, und einen Ebenenbüschel bilden, dessen Axe die genannte unendlich entfernte Gerade \(\mathrm{A}_{\mathrm{n}}\) der ersten Schaar ist.

Man stelle sich nun wiederum den vorhin erwähnten Ebenenbüschel \(\mathrm{A}_{2}\), dessen Ebenen \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) durch die zweite Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) gehen, vor, und achte auf den ebenen Strahlbüschel, in welchem er von einer der Parallelebenen \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\), etwa von der Ebene \(\alpha_{\mathrm{n}}\), geschnitten wird, ein Strahlbüschel, welcher ebenfalls \(\alpha_{\mathrm{n}}\) heissen soll, so werden offenbar die Strahlen \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) dieses Strahlbüschels den Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) der zweiten Schaar parallel sein (weil, wenn z. B. eine Gerade \(\mathrm{a}\) einer Ebene \(\alpha_{\mathrm{n}}\) parallel ist, dann jede durch \(\mathrm{a}\) gehende Ebene \(\alpha_{2}\) die Ebene \(\alpha_{\mathrm{n}}\) in einem Strahl \(\mathrm{a}_{\mathrm{n}}\) schneidet, der mit \(\mathrm{a}\) parallel ist), woraus also folgt, dass diese Schaar Gerader genau alle Richtungen eines ebenen Strahlbüschels \(\alpha_{\mathrm{n}}\), oder genau alle Richtungen einer Ebene \(\alpha_{\mathrm{n}}\), enthält. Aus gleichen Gründen muss auch die erste Schaar Gerader \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) alle Richtungen eines ebenen Strahlbüschels, oder einer Ebene, nämlich der durch sie gehenden Parallelebenen \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), umfassen. Da der Ebenenbüschel \(\mathrm{A}_{2}\) einerseits mit dem ebenen Strahlbüschel \(\alpha_{\mathrm{n}}\) in Ansehung der Elemente \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) und \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\), und andererseits mit der Geraden \(\mathrm{A}\) in Ansehung der Elemente \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) (wo nämlich \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) die Puncte sind, in welchen die Gerade \(\mathrm{A}\) zugleich von der zweiten Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) geschnitten wird) perspectivisch ist, so sind folglich der ebene Strahlbüschel \(\alpha_{\mathrm{n}}\) und die Gerade \(\mathrm{A}\) in Ansehung der Elemente \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) projectivisch, und da ferner die Gerade \(\mathrm{A}\) mit allen übrigen Geraden der ersten Schaar \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) projectivisch ist, so folgt also, dass die zweite Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) den Strahlen \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) eines ebenen Strahlbüschels \(\alpha_{\mathrm{n}}\) parallel ist, welcher mit den Geraden der ersten Schaar \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) projectivisch ist. Desgleichen ist die erste Schaar Gerader \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) den Strahlen eines ebenen Strahlbüschels parallel, welcher mit der zweiten Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) projectivisch ist, und welcher, z. B. in der Ebene \(\varepsilon\) dargestellt, \(\varepsilon\) heissen soll. Da, wie vorhin bemerkt worden, die zwei Schaaren Gerader \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) mit zwei Ebenen \(\varepsilon\), \(\alpha_{\mathrm{n}}\) (oder vielmehr mit \NFolio{S1}{376}zwei Systemen Parallelebenen \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\)) parallel sind, und zwar genau alle Richtungen derselben erschöpfen, wogegen sie früher beim allgemeinen Falle mit den Strahlen eines Kegels zweiten Grades (des Asymptotenkegels) parallel waren (\Go{or-I19-s51}{§ 51}, IV, 8), so folgt also, dass dieser Kegel im gegenwärtigen Falle sich in jene zwei Ebenen aufgelöst hat und somit in einen Grenzfall übergegangen ist. Jene Ebenen haben ferner die Eigenschaft, dass, da jede durch eine endlich entfernte und durch eine unendlich entfernte Gerade geht, und da der Durchschnitt zweier solchen Geraden nothwendiger Weise unendlich entfernt sein muss, ihre Berührungspuncte (\Go{or-I19-s51}{§ 51}, IV) mit der krummen Fläche (welche durch die zwei Schaaren Gerader erfüllt wird) unendlich entfernt sind, woher denn jede solche Ebene „\Sp{Asymptotenebene}“ genannt werden kann, so dass also im gegenwärtigen Falle der Fläche zwei Systeme Asymptotenebenen \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\) zukommen.

Die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) der einen Schaar sind projectivisch ähnlich, und zwar in Ansehung der Puncte, in welchen sie von den Asymptotenebenen \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\) geschnitten werden (weil diese Ebenen durch die zweite Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) gehen), daher werden je zwei derselben, welche unter gleichen Winkeln zu diesen Ebenen geneigt sind, offenbar \Sp{projectivisch gleich} sein, und dass sie in der That paarweise projectivisch gleich sind, und dass ein Gleiches bei der zweiten Schaar Gerader \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) stattfindet, kann leicht gezeigt werden. Denn man denke sich zwei Asymptotenebenen, etwa \(\varepsilon\) und \(\alpha_{\mathrm{n}}\), nenne ihre Durchschnittslinie \(\mathrm{X}\), und denke sich in der letzten Ebene \(\alpha_{\mathrm{n}}\) den ebenen Strahlbüschel \(\alpha_{\mathrm{n}}\), dessen Strahlen \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) den Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) parallel sind, so wird irgend ein bestimmter Strahl zu der Durchschnittslinie \(\mathrm{X}\) senkrecht sein, und sodann werden von den übrigen Strahlen immer zwei und zwei sowohl mit jenem Strahl, als mit der Durchschnittslinie \(\mathrm{X}\) gleiche Winkel bilden, und daher nothwendiger Weise zu der ersten Ebene \(\varepsilon\) unter gleichen Winkeln geneigt sein, woraus dann weiter folgt, dass auch die ihnen parallelen Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) paarweise mit der Ebene \(\varepsilon\) gleiche Neigungswinkel bilden, und folglich paarweise projectivisch gleich sind. Diejenige Gerade aber, welche dem besonderen Strahle, der zu der Durchschnittslinie \(\mathrm{X}\) senkrecht ist, parallel ist, kann mit keiner anderen projectivisch gleich sein; angenommen es sei dies die Gerade \(\mathrm{a}\), durch welche die Asymptotenebene \(\alpha_{\mathrm{n}}\) geht, so wird also \(\mathrm{a}\) auf \(\mathrm{X}\) senkrecht stehen; aus gleichen Gründen muss unter den Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) der ersten Schaar sich eine bestimmte befinden, die mit keiner anderen projectivisch gleich ist; angenommen es sei die Gerade \(\mathrm{A}\), durch welche die Asymptotenebene \(\varepsilon\) geht, so wird also auch \(\mathrm{A}\) zu \(\mathrm{X}\) senkrecht sein; demnach muss denn auch die durch die zwei Geraden \(\mathrm{a}\), \(\mathrm{A}\) gehende Berührungsebene (\(\mathrm{aA}\)) auf der Durchschnittslinie \(\mathrm{X}\), und folglich auf beiden Systemen Asymptotenebenen \NFolio{S1}{377}\(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\) zugleich senkrecht stehen; unter diesen Umständen wird \(\mathrm{X}\) „\Sp{Axe}“, und der Durchschnittspunct der Geraden \(\mathrm{a}\), \(\mathrm{A}\), oder der Berührungspunct der Ebene (\(\mathrm{aA}\)), welcher \(\mathfrak{A}\) heissen mag, wird „\Sp{Scheitel}“ der krummen Fläche genannt.

Wird die krumme Fläche von irgend einer beliebigen Ebene \(\mathrm{E}\) geschnitten, so muss der Schnitt offenbar im Allgemeinen eine Hyperbel sein, denn da die Fläche zwei unendlich entfernte Gerade hat, muss er zwei unendlich entfernte Puncte haben, nach denen nämlich die zwei Durchschnittslinien, in welchen die Asymptotenebenen \(\varepsilon\), \(\alpha_{\mathrm{n}}\) von der Ebene \(\mathrm{E}\) geschnitten werden, gerichtet sind, er muss folglich eine Hyperbel sein, deren Asymptoten diesen Durchschnittslinien parallel sind; in dem besonderen Falle aber, wo diese Durchschnittslinien der Axe \(\mathrm{X}\) parallel sind (wo nämlich die schneidende Ebene \(\mathrm{E}\) der Axe \(\mathrm{X}\), oder der Durchschnittslinie irgend zweier Asymptotenebenen parallel ist), und wo sie also nach einem \Sp{einzigen} unendlich entfernten Puncte gerichtet sind, geht die genannte Hyperbel in eine Parabel über; den Asymptoten der genannten Hyperbel sind ferner auch irgend zwei Gerade aus den zwei Schaaren Gerader \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) parallel, nämlich jedesmal diejenigen zwei, welche jenen Durchschnittslinien parallel sind, in welchen die Asymptotenebenen \(\varepsilon\), \(\alpha_{\mathrm{n}}\) von der Ebene \(\mathrm{E}\) geschnitten werden.

Je zwei Gerade aus einer der zwei Schaaren \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\), wie z. B. die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), sind Axen zweier projectivischen Ebenenbüschel, deren entsprechende Ebenen die jedesmalige andere Schaar zu Durchschnittslinien haben (\Go{or-I19-s51}{§ 51}, III), diejenigen zwei entsprechenden Ebenen aber, welche die unendlich entfernte Gerade \(\mathrm{e}\) der anderen Schaar zur Durchschnittslinie haben, also die Ebenen \(\varepsilon\), \(\varepsilon_{1}\), müssen nothwendiger Weise parallel sein, und da dies die einzige Eigenthümlichkeit ist, wodurch sich in diesem Falle die zwei Ebenenbüschel auszeichnen, so ist klar, dass umgekehrt, wenn irgend zwei projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) sich in solcher schiefen Lage befinden, wo irgend zwei entsprechende Ebenen parallel sind, alsdann alle oben angegebenen Umstände und Eigenschaften stattfinden müssen.

Unter diesen besonderen Umständen heisst die krumme Fläche nicht mehr einfaches Hyperboloïd, sondern „\Sp{hyperbolisches Paraboloïd}“. Aus der obigen Betrachtung folgen nachstehende Eigenschaften und Erzeugungsarten des hyperbolischen Paraboloïds:

1) „\Sp{Das hyperbolische Paraboloïd hat unter anderen folgende wesentliche Eigenschaften: a) es enthält zwei Schaaren Gerader \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\), die einander projectivisch ähnlich schneiden; auch sind die Geraden jeder Schaar paarweise projectivisch gleich, so dass jede Gerade einer bestimmten anderen Geraden projectivisch gleich ist; zwei Gerade} \NFolio{S1}{378}\Sp{\(\mathrm{A}\), \(\mathrm{a}\), aus jeder Schaar eine, machen hierin eine Ausnahme, d. h. sie haben nicht ihres Gleichen; b) zwei andere Gerade \(\mathrm{A}_{\mathrm{n}}\), \(\mathrm{e}\), aus jeder Schaar eine, sind unendlich entfernt; c) durch jede Schaar von Geraden geht ein System Parallelebenen, welche nach der unendlich entfernten Geraden der anderen Schaar gerichtet, und welche daher Asymptotenebenen sind, so dass es also zwei Systeme paralleler Asymptotenebenen \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\) hat; d) die Geraden jeder Schaar sind den Asymptotenebenen, welche durch die andere\Sic{76} Schaar gehen, parallel, und sie umfassen genau alle Richtungen dieser Ebenen, so dass die Strahlen eines Strahlbüschels in einer dieser Ebenen genau die Richtungen aller jener Geraden darstellen, d. h. jeder Strahl ist einer bestimmten Geraden parallel, und auch umgekehrt; e) jeder solche Strahlbüschel, dessen Strahlen mit den Geraden der einen Schaar parallel sind, ist mit den Geraden der anderen Schaar projectivisch (wobei nämlich jeder Punct, in welchem eine dieser Geraden von einer von jenen Geraden geschnitten wird, demjenigen Strahl des Strahlbüschels entspricht, welcher der letzteren Geraden parallel ist); f) je zwei projectivisch gleiche Gerade (a) aus der einen Schaar sind zu den Asymptotenebenen, welche durch die andere Schaar gehen, unter gleichen Winkeln geneigt, und auch umgekehrt; g) jene zwei besonderen Geraden \(\mathrm{A}\), \(\mathrm{a}\), die mit keiner anderen projectivisch gleich sind, sind der Richtung nach zu den Durchschnittslinien der zwei Systeme Asymptotenebenen rechtwinklig, so dass also ihre Ebene (\(\mathrm{aA}\)) zu allen Asymptotenebenen und zu deren Durchschnittslinien rechtwinklig ist; ihr Durchschnittspunct \(\mathfrak{A}\) heisst Scheitel, und die Durchschnittslinie \(\mathrm{X}\) der durch sie gehenden Asymptotenebenen \(\varepsilon\), \(\alpha_{\mathrm{n}}\) heisst Axe, ihre Ebene (\(\mathrm{aA}\)), die Berührungsebene im Scheitel, ist die einzige Berührungsebene, die auf der Axe \(\mathrm{X}\) rechtwinklig steht; h) endlich wird das Paraboloïd von einer beliebigen Ebene \(\mathrm{E}\) im Allgemeinen in einer Hyperbel geschnitten, deren Asymptoten den Durchschnittslinien, in welchen dieselbe die zwei Systeme Asymptotenebenen schneidet, und daher auch irgend zwei Geraden, die zu den zwei Schaaren Gerader (a) gehören, parallel sind, und nur in dem besonderen Falle, wo die schneidende Ebene \(\mathrm{E}\) der Axe \(\mathrm{X}\) parallel ist, wird es in einer Parabel geschnitten}“\Fn{Das sogenannte schiefe Viereck, welches \Name{M. Hirsch} im zweiten Bande S. 238 seiner \Sp{Sammlung geometrischer Aufgaben} betrachtet, ist, wie man bemerken wird, ein begrenzter Theil eines hyperbolischen Paraboloïds, und die daselbst bewiesenen Eigenschaften folgen unmittelbar aus den hier oben stehenden.}.

\NFolio{S1}{379}2) „\Sp{Das hyperbolische Paraboloïd ist unter anderen in folgenden Fällen bestimmt und wird auf die dabei bemerkten Arten erzeugt:}

a) \Sp{durch irgend zwei projectivisch ähnliche oder gleiche Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die im Raume beliebig schief liegen; nämlich die Geraden gehören zu der einen Schaar, und ihre Projectionsstrahlen sind die sämmtlichen Geraden der anderen Schaar;}

b) \Sp{durch zwei beliebige projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), die im Raume schief liegen, aber so, dass irgend zwei entsprechende Ebenen parallel sind; nämlich die Axen der Ebenenbüschel gehören zu der einen Schaar, und die Durchschnittslinien ihrer entsprechenden Ebenen sind die Geraden der anderen Schaar;}

c) \Sp{durch zwei projectivische Ebenenbüschel, wovon der eine aus einem System Parallelebenen besteht, also eine unendlich entfernte Axe (\(\mathrm{A}_{\mathrm{n}}\) oder \(\mathrm{e}\)) hat, während die Axe des anderen jene Ebenen schneidet; nämlich ihre Axen gehören zu der einen Schaar, und die Durchschnittslinien ihrer entsprechenden Ebenen sind die Geraden der anderen Schaar, und die Parallelebenen sind das eine System Asymptotenebenen;}

d) \Sp{durch irgend drei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), die mit irgend einer Ebene \(\varepsilon\) parallel sind, aber wovon keine zwei in einer Ebene liegen; nämlich die Ebene \(\varepsilon\) ist eine Asymptotenebene, und die Geraden gehören zu der einen Schaar, und alle sie schneidenden Geraden sind die Geraden der anderen Schaar, oder eine Gerade \(\mathrm{a}\), die sich so bewegt, dass sie stets jene drei schneidet, beschreibt die andere Schaar Gerader und somit die vorgenannte Fläche;}

e) \Sp{durch irgend zwei beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume und durch eine beliebige sie schneidende Ebene \(\alpha_{\mathrm{n}}\), welche als Asymptotenebene angenommen wird; nämlich die Geraden gehören zu der einen Schaar, und alle Geraden, welche dieselben schneiden und mit der Ebene \(\alpha_{\mathrm{n}}\) parallel sind, sind die Geraden der anderen Schaar, oder eine Gerade \(\mathrm{a}\), die sich so bewegt, dass sie stets jene zwei schneidet und beständig mit der Ebene parallel ist, beschreibt die genannte Fläche;}

f) \Sp{durch irgend eine Gerade \(\mathrm{A}\) und irgend einen ebenen Strahlbüschel \(\alpha_{\mathrm{n}}\), die projectivisch sind und so liegen, dass jene nicht mit der Ebene des letzteren parallel ist;} \NFolio{S1}{380}\Sp{nämlich die Ebene des Strahlbüschels ist eine Asymptotenebene, und die Gerade gehört zu der einen Schaar, und diejenigen Geraden, die sie schneiden, und wovon jede demjenigen Strahl des Strahlbüschels parallel ist, welcher ihrem Durchschnittspuncte entspricht, sind die Geraden der anderen Schaar, oder eine Gerade \(\mathrm{a}\), die sich so bewegt, dass sie stets jene Gerade \(\mathrm{A}\) schneidet, und in jedem Augenblick dem ihrem Durchschnittspunct entsprechenden Strahl des Strahlbüschels parallel ist, beschreibt die genannte Fläche}“\Fn{Bei dem Grenzfalle, wo die gegebene Gerade \(\mathrm{A}\) der Ebene des Strahlbüschels \(\alpha_{\mathrm{n}}\) parallel wird (sie in einem unendlich entfernten Puncte schneidet), tritt an die Stelle der genannten krummen Fläche die Parabel, d. h. die auf die angegebene Art bestimmten Geraden (zweite Schaar Gerader), nebst der gegebenen Geraden \(\mathrm{A}\), sind die gesammten Tangenten einer Parabel, deren Ebene mit der Ebene des Strahlbüschels parallel ist.}.

Die Zahl dieser Fälle lässt sich leicht vermehren, z. B. dadurch, dass auch die Hyperbel und Parabel (1, h) als bestimmende Elemente angenommen werden\Fn{Das synthetische Hauptmerkmal, wodurch sich die gegenwärtige Fläche vom einfachen Hyperboloïd unterscheidet, besteht nämlich darin, dass sie zwei unendlich entfernte Gerade enthält; sobald daher aus irgend welchen Gründen folgt, dass die erzeugte krumme Fläche eine (oder zwei) unendlich entfernte Gerade hat, so ist daraus zu schliessen, dass sie nicht mehr das allgemeine einfache Hyperboloïd, sondern die oben genannte Fläche ist.}.

II. Vom hyperbolischen Paraboloïd findet ein besonderer Fall statt, der sich zum allgemeinen Falle ähnlich verhält, wie die gleichseitige Hyperbel zur beliebigen, nämlich derjenige Fall, wo die zwei Systeme Asymptotenebenen zu einander \Sp{rechtwinklig} sind. Haben \(\mathrm{A}\), \(\mathrm{a}\) die ihnen bei der obigen Betrachtung (I) beigelegte Eigenschaft, dass sie zu der Durchschnittslinie \(\mathrm{X}\) der Asymptotenebenen \(\varepsilon\), \(\alpha_{\mathrm{n}}\) rechtwinklig sind, so wird also im erwähnten besonderen Falle sowohl \(\mathrm{A}\) zu der Ebene \(\alpha_{\mathrm{n}}\), als \(\mathrm{a}\) zu der Ebene \(\varepsilon\) senkrecht sein, und daher wird \(\mathrm{A}\) zu allen Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\), und \(\mathrm{a}\) zu allen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) \Sp{senkrecht} sein, weil diese Schaaren Gerader jenen Ebenen \(\alpha_{\mathrm{n}}\), \(\varepsilon\) parallel sind. Wird die krumme Fläche unter diesen Umständen „\Sp{gleichseitiges hyperbolisches Paraboloïd}“ genannt, so folgen also für sie nachstehende besondere Eigenschaften und Erzeugungsarten (I, 1):

1) „\Sp{Beim gleichseitigen hyperbolischen Paraboloïd sind a) die zwei Systeme Asymptotenebenen zu einander rechtwinklig; b) eine bestimmte Gerade aus jeder Schaar Gerader ist zu allen Geraden der anderen Schaar (und zu den durch} \NFolio{S1}{381}\Sp{diese gehenden Asymptotenebenen) rechtwinklig.}“ Und umgekehrt:

2) „\Sp{Wenn bei einem hyperbolischen Paraboloïd eine Gerade aus der einen Schaar zu irgend zwei Geraden der anderen Schaar, oder zu einer Asymptotenebene, rechtwinklig ist, so ist es ein gleichseitiges.}“

3) „\Sp{Das gleichseitige hyperbolische Paraboloïd wird bestimmt und erzeugt:}

a) \Sp{durch irgend zwei projectivisch ähnliche Gerade, sobald sie im Raume in solche schiefe Lage gebracht werden, dass beide zu irgend einem und demselben Projectionsstrahl rechtwinklig sind;}

b) \Sp{durch irgend zwei projectivische Ebenenbüschel, sobald sie in solche schiefe Lage gebracht werden, dass von den zwei entsprechenden Ebenenpaaren, welche die entsprechenden rechten Winkel einschliessen} (\Go{or-I19-s30}{§ 30}, VI), \Sp{das eine oder andere Paar parallel ist; nämlich die Durchschnittslinie des anderen Paares ist alsdann eine der genannten Geraden \(\mathrm{A}\), \(\mathrm{a}\);}

c) \Sp{durch zwei projectivische Ebenenbüschel, wovon der eine aus Parallelebenen besteht, auf welchen die Axe des anderen senkrecht steht; nämlich diese Axe ist alsdann eine der genannten Geraden \(\mathrm{A}\), \(\mathrm{a}\);}

d) 1) \Sp{durch irgend drei Gerade \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), wovon keine zwei in einer Ebene liegen, aber die irgend eine vierte Gerade \(\mathrm{a}\) rechtwinklig schneiden; oder: 2) durch irgend zwei Gerade, die nicht in einer Ebene liegen, wenn sie als Gerade derselben Schaar angesehen werden, und zwar die eine als eine der genannten besonderen Geraden \(\mathrm{A}\), \(\mathrm{a}\); nämlich eine dritte Gerade, die sich so bewegt, dass sie stets jene zwei gegebenen festen Geraden schneidet, und zwar zu der einen stets rechtwinklig ist, beschreibt die genannte Fläche;}

e) \Sp{durch irgend zwei Gerade, die nicht in einer Ebene liegen, und irgend eine Ebene, welche durch eine solche dritte Gerade geht, die der Richtung nach zu jenen zwei Geraden rechtwinklig ist} (sie kann diese auch schneiden), \Sp{wenn jene zwei Geraden als einer Schaar angehörend und die Ebene als Asymptotenebene angesehen wird; nämlich alsdann wird eine Gerade, die sich so bewegt, dass sie stets jene zwei festen Geraden schneidet und beständig jener festen Ebene parallel bleibt, die genannte \NFolio{S1}{382}Fläche beschreiben} (die Asymptotenebene kann übrigens auch unter folgenden Bedingungen gegeben werden: als Ebene, welche auf irgend einer anderen, die den beiden Geraden parallel ist, rechtwinklig steht; oder welche solche Lage hat, dass die Ebenen der Neigungswinkel, welche die zwei Geraden mit ihr bilden, parallel sind);

f) \Sp{durch eine Gerade (\(\mathrm{A}\)) und einen ebenen Strahlbüschel (\(\alpha_{\mathrm{n}}\)), die projectivisch sind, wovon erstere auf der Ebene des letzteren senkrecht steht, und wenn die Gerade als der einen Schaar Gerader angehörend und die Strahlen des Strahlbüschels als der anderen Schaar Gerader parallel angenommen werden; nämlich alsdann wird eine Gerade, die sich so bewegt, dass sie stets die gegebene feste Gerade schneidet und in jedem Augenblick demjenigen Strahl des Strahlbüschels parallel ist, welcher ihrem Durchschnittspunct (in Ansehung der projectivischen Beziehung) entspricht, die oben genannte Fläche beschreiben.}“

\SecKey{I19-s53}53. Andere besondere Fälle (\Go{or-I19-s52}{§ 52}), wobei in Hinsicht der Erzeugungsart, der Gestalt und der Eigenschaften der durch projectivische Gebilde erzeugten krummen Flächen eigenthümliche Umstände stattfinden, sind folgende:

I. Zunächst mögen einige Eigenschaften, deren Richtigkeit sich aus den ersten Elementen der Geometrie ergiebt, vorangeschickt werden. Wenn man nämlich in einer Ebene zwei beliebige Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) betrachtet, so findet man, dass auf jedem Strahl des einen ein bestimmter Strahl des anderen rechtwinklig steht; angenommen es seien die Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}\) nach der Reihe zu den Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}_{1}\) rechtwinklig. Die Durchschnittspuncte der zu einander rechtwinkligen Strahlenpaare liegen in einer Kreislinie, welche die Gerade \(\mathfrak{BB}_{1}\), die die Mittelpuncte der Strahlbüschel verbindet, zum Durchmesser hat. Daher sind die Strahlbüschel in Ansehung der zu einander rechtwinkligen Strahlenpaare projectivisch (\Go{or-I19-s38}{§ 38}, III). Also:

„\Sp{Irgend zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einer Ebene liegen, sind in Ansehung der zu einander rechtwinkligen Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) und \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) projectivisch, und erzeugen einen Kreis, in welchem ihre Mittelpuncte die Endpuncte eines Durchmessers sind}“\Fn{Die bekannte Umkehrung dieses Satzes heisst: \NPar „\Sp{Bewegt sich ein rechter Winkel (\(\mathrm{aa}_{1}\)) in einer Ebene so, dass seine Schenkel \(\mathrm{a}\), \(\mathrm{a}_{1}\) stets durch irgend zwei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gehen, so} \Sp{durchläuft sein Scheitel (\(\mathrm{aa}_{1}\)) eine Kreislinie, welche den Abstand der festen Puncte von einander zum Durchmesser hat.}“ \NPar Dieser und der obige Satz sind übrigens nur besondere Fälle von denjenigen Sätzen, die man unter den gleichen Bedingungen erhält, wenn, anstatt des rechten Winkels, irgend ein anderer bestimmter Winkel angenommen wird.}.

\NFolio{S1}{383}Mittelst dieses einfachen Satzes lässt sich nun leicht zeigen, dass bei zwei ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einem Strahlbüschel \(\mathfrak{D}\) liegen, und bei zwei Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{1}\), die im Raume oder in einem Strahlbüschel \(\mathfrak{D}\) beliebig liegen, ähnliche Sätze stattfinden, aus denen sich mehrere merkwürdige Folgerungen ziehen lassen.

II. Man denke sich zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), deren Axen beliebige gegenseitige Lage haben (nur nicht der Richtung nach zu einander rechtwinklig sind), so wird auf jeder Ebene des einen Ebenenbüschels irgend eine bestimmte Ebene des anderen rechtwinklig sein, so dass also ihre Ebenen paarweise zu einander rechtwinklig sind. Angenommen es seien die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) des Ebenenbüschels \(\mathrm{A}\) nach der Reihe zu den Ebenen \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\delta_{1}\), \(\ldots\) des Ebenenbüschels \(\mathrm{A}_{1}\) rechtwinklig, und die Durchschnittslinien der zu einander rechtwinkligen Ebenenpaare heissen nach der Reihe \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{d}_{2}\), \(\ldots\). Man denke sich ferner irgend eine Ebene \(\mathrm{E}\), welche zu der Axe des einen Ebenenbüschels, etwa zu \(\mathrm{A}\), rechtwinklig ist, so wird dieselbe die Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in zwei ebenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) schneiden, deren Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) nämlich in den Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\), und deren Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\), \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) in den Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) liegen (\Go{or-I19-s27}{§ 27}, II), und es wird die Ebene \(\mathrm{E}\) zu allen Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) rechtwinklig sein, weil sie es zu der Axe \(\mathrm{A}\) ist. Sodann ist klar, dass, da z. B. die Ebenen \(\mathrm{E}\), \(\alpha_{1}\) beide zu der Ebene \(\alpha\) rechtwinklig sind, auch ihre Durchschnittslinie \(\mathrm{a}_{1}\) zu derselben rechtwinklig ist, und dass diese somit auch zu der Geraden \(\mathrm{a}\) senkrecht ist, weil letztere in der Ebene \(\alpha\) liegt; und da aus gleichen Gründen folgt, dass je zwei gleichnamige Strahlen der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), also \(\mathrm{b}\) und \(\mathrm{b}_{1}\), \(\mathrm{c}\) und \(\mathrm{c}_{1}\), \(\mathrm{d}\) und \(\mathrm{d}_{1}\), u. s. w. zu einander rechtwinklig sind, so geht also daraus hervor: a) dass die Durchschnittspuncte aller dieser Strahlenpaare in einer Kreislinie liegen, welche die Gerade \(\mathfrak{BB}_{1}\), die die Mittelpuncte der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) verbindet, zum Durchmesser hat (I); woraus denn weiter folgt: b) dass die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), in Ansehung jener Strahlenpaare, projectivisch sind, und c) dass also auch die Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in Ansehung ihrer zu einander rechtwinkligen Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), \(\gamma\) und \(\gamma_{1}\), u. s. w. projectivisch sind (weil sie mit jenen Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) perspectivisch sind), und dass sie daher d) im Allgemeinen ein besonderes, einfaches Hyperboloïd (\Go{or-I19-s51}{§ 51}, IV, 1), oder e) wenn ihre Axen einander schneiden, einen besonderen Kegel zweiten Grades (\Go{or-I19-s38}{§ 38}, II) erzeugen, welches oder welcher von der Ebene \(\mathrm{E}\) in dem genannten \NFolio{S1}{384}Kreise (a) geschnitten wird, dessen Durchmesser \(\mathfrak{BB}_{1}\) zu der Axe \(\mathrm{A}\) senkrecht ist (weil diese zu \(\mathrm{E}\) es ist), so dass also f) dieser Durchmesser \(\mathfrak{BB}_{1}\) ein gleichseitiges hyperbolisches Paraboloïd beschreibt (\Go{or-I19-s52}{§ 52}, II, 3, d, 2), wenn die Ebene \(\mathrm{E}\) sich selbst parallel fortbewegt wird. Endlich folgt noch, g) dass der Ebenenbüschel \(\mathrm{A}\) und der ebene Strahlbüschel \(\mathfrak{B}_{1}\) in Ansehung ihrer zu einander senkrechten Elementenpaare \(\alpha\) und \(\mathrm{a}_{1}\), \(\beta\) und \(\mathrm{b}_{1}\), \(\gamma\) und \(\mathrm{c}_{1}\), u. s. w. projectivisch sind, weil beide es mit dem ebenen Strahlbüschel \(\mathfrak{B}\) sind; oder man kann offenbar umgekehrt behaupten, dass, wenn man aus irgend einem Punct \(\mathfrak{B}_{1}\) Lothe \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) auf die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) eines beliebigen Ebenenbüschels \(\mathrm{A}\) fällt, alsdann alle Lothe einen ebenen Strahlbüschel \(\mathfrak{B}_{1}\) bilden, dessen Ebene \(\mathrm{E}\) (oder \(\mathfrak{B}_{1}\)) zu der Axe \(\mathrm{A}\) des Ebenenbüschels senkrecht ist, und der mit diesem Ebenenbüschel, in Ansehung ihrer zu einander rechtwinkligen Elementenpaare, projectivisch ist, und zwar dergestalt, dass je zwei entsprechende Winkel, wie etwa (\(\mathrm{ab}\)\Sic{77}) und (\(\alpha\beta\)), d. h. der Winkel irgend zweier Strahlen \(\mathrm{a}\), \(\mathrm{b}\)\Sic{78} und der Winkel ihrer entsprechenden Ebenen \(\alpha\), \(\beta\), gleich sind oder zusammen zwei Rechte betragen.

Es ist ferner Folgendes zu bemerken:

h) Fällt man aus einem beliebigen Puncte \(\mathfrak{D}\) Lothe \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\); \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) auf die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\); \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) der Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), so bilden dieselben zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die beziehlich mit den Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectivisch sind (g), sie sind folglich auch unter sich projectivisch, und zwar dergestalt, dass je zwei entsprechende Strahlen, wie etwa \(\mathrm{a}\) und \(\mathrm{a}_{1}\), zu einander rechtwinklig sind, weil diese nämlich Lothe auf Ebenen \(\alpha\) und \(\alpha_{1}\) sind, welche auf einander senkrecht stehen (g); also werden die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) im Allgemeinen einen Kegel zweiten Grades erzeugen. (Dasselbe folgt auch dadurch, dass, im Falle die Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) sich schneiden (e), man annimmt, die oben genannte Ebene \(\mathrm{E}\) gehe durch ihren Durchschnittspunct, welcher \(\mathfrak{D}\) heissen mag, stehe auf der Axe \(\mathrm{A}\) senkrecht und schneide den anderen Ebenenbüschel \(\mathrm{A}_{1}\) in einem Strahlbüschel \(\mathfrak{B}_{1}\), so dass also die Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) des letzteren immerhin, wie bei der obigen Betrachtung, zu den Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) des Ebenenbüschels \(\mathrm{A}\) senkrecht sind, und dass man sich ferner durch den Punct \(\mathfrak{D}\) eine beliebige andere Ebene denkt, die den Ebenenbüschel \(\mathrm{A}\) in einem ebenen Strahlbüschel \(\mathfrak{B}\) schneidet, so werden alsdann die Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) des letzteren zu den Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) des Strahlbüschels \(\mathfrak{B}_{1}\) rechtwinklig sein, und es werden beide Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), in Ansehung ihrer zu einander rechtwinkligen Strahlenpaare, projectivisch sein, weil sie es mit den Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{1}\) sind (\Go{or-I19-s30}{§ 30}, V), und folglich werden sie einen Kegel zweiten Grades erzeugen.) i) Werden die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (h) durch zwei beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) geschnitten, so werden diese, in Ansehung der Puncte \(\mathfrak{a}\), \NFolio{S1}{385}\(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\); \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\), in welchen sie von den Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\); \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) der Strahlbüschel getroffen werden, projectivisch sein (weil letztere unter sich es sind), so dass also je zwei entsprechende Puncte derselben, wie etwa \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), von dem Puncte \(\mathfrak{D}\) aus unter einem rechten Winkel (\(\mathrm{aa}_{1}\)) gesehen werden, und so dass, im Falle die Geraden nicht in einer Ebenen\Sic{79} liegen, sie ein einfaches Hyperboloïd (\Go{or-I19-s51}{§ 51}, IV, 1), und im Falle, wo sie in einer Ebene liegen, einen Kegelschnitt erzeugen.

Aus dieser Betrachtung fliesst nachstehende Reihe von Sätzen:

1) „\Sp{Zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), deren Axen nicht in einer Ebene liegen, sind in Ansehung ihrer zu einander rechtwinkligen Ebenenpaare \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), \(\gamma\) und \(\gamma_{1}\), u. s. w. projectivisch (c) und erzeugen also ein besonderes einfaches Hyperboloïd, welches von jeder Ebene, die zu der Axe des einen oder anderen Ebenenbüschels senkrecht ist, in einem Kreise geschnitten wird, von welchem die Endpuncte eines Durchmessers in jenen Axen liegen, und wo alle solche Durchmesser, bei dem einen oder anderen System von Kreisen, in einem gleichseitigen hyperbolischen Paraboloïd liegen.}“ Oder:

2) „\Sp{Drehen sich die Seitenflächen \(\alpha\), \(\alpha_{1}\) eines rechten Flächenwinkels (\(\alpha\alpha_{1}\)) um irgend zwei feste Gerade (Axen) \(\mathrm{A}\), \(\mathrm{A}_{1}\), die nicht in einer Ebene liegen, so beschreibt die Kante \(\mathrm{a}_{2}\) desselben ein besonderes einfaches Hyperboloïd, welches durch die zwei festen Geraden geht und ausserdem die Eigenschaft hat, dass es von jeder Ebene \(\mathrm{E}\), die zu der einen oder anderen Geraden senkrecht ist, in einem Kreise geschnitten wird, dass die Endpuncte eines Durchmessers dieses Kreises in jenen Geraden liegen, und dass alle solche Durchmesser des einen oder anderen Systems von Kreisen, für sich genommen, in einem gleichseitigen hyperbolischen Paraboloïd liegen}“\Fn{Den ersten Theil dieses Satzes hat \Name{Binet} zuerst bewiesen, im zweiten Bande S. 71 der \emph{Correspondance sur l'Ecole impériale Polytechnique.} Als ich im Journal für Mathematik II. Bd. den Satz zum beweisen\Sic{80} vorlegte, sind durch ein Versehen einige Eigenschaften weggelassen worden. (Cf. \Go{or-f-S1-162}{S. 162} dieser Ausgabe.)}.

\begin{Facing}
3) „\Sp{Zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einem Strahlbüschel \(\mathfrak{D}\) liegen (h), sind in Ansehung ihrer zu einander rechtwinkligen Strahlenpaare projectivisch, und erzeugen also einen besonderen Kegel zweiten Grades, dessen Mittelpunct \NFolio{S1}{386}in \(\mathfrak{D}\) liegt, und der die Ebenen der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in denjenigen Strahlen berührt, welche zu ihrer Durchschnittslinie senkrecht sind, in der offenbar die ihnen entsprechenden Strahlen vereinigt sein müssen} (\Go{or-I19-s38}{§ 38}, II).“

\Across
3) „\Sp{Zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), die in einem Strahlbüschel \(\mathfrak{D}\) liegen, sind in Ansehung ihrer zu einander rechtwinkligen Ebenenpaare projectivisch, und erzeugen also einen besonderen Kegel zweiten Grades, dessen Mittelpunct in \(\mathfrak{D}\)} \NFolioR{S1}{386}\Sp{liegt, und welcher von jeder Ebene \(\mathrm{E}\), die zu der Axe des einen oder anderen Ebenenbüschels senkrecht ist, in einem Kreise geschnitten wird, von welchem die Endpuncte eines Durchmessers jedesmal in jenen zwei Axen liegen.}“

\end{Facing}

\Center{Oder:}
\begin{Facing}
4) „\Sp{Dreht sich ein rechter Winkel (\(\mathrm{aa}_{1}\)) so um seinen festen Scheitelpunct \(\mathfrak{D}\), der in der Durchschnittslinie irgend zweier festen Ebenen \(B\), \(B_{1}\) liegt, dass sich seine Schenkel \(\mathrm{a}\), \(\mathrm{a}_{1}\) stets in diesen Ebenen befinden, so berührt seine Ebene beständig einen bestimmten besonderen Kegel zweiten Grades, dessen Mittelpunct jener feste Scheitel \(\mathfrak{D}\) ist, und welcher die zwei festen Ebenen in denjenigen Geraden berührt, die zu ihrer gegenseitigen Durchschnittslinie senkrecht sind.}“

\Across
4) „\Sp{Bewegt sich ein rechter Flächenwinkel (\(\alpha\alpha_{1}\)) so, dass seine Ebenen \(\alpha\), \(\alpha_{1}\) stets durch irgend zwei feste, sich in einem Puncte \(\mathfrak{D}\) schneidende Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) gehen, so beschreibt seine Kante einen bestimmten besonderen Kegel zweiten Grades, dessen Mittelpunct jener Durchschnittspunct \(\mathfrak{D}\) ist, und welcher von jeder Ebene \(\mathrm{E}\), die zu der einen oder anderen jener festen Geraden senkrecht ist, in einem Kreise geschnitten wird, von welchem die Endpuncte eines Durchmessers in diesen Geraden liegen}“\FnM{or10}.

\end{Facing}\FnT{or10}{Diesen Satz scheint \Name{Hachette} zuerst bewiesen zu haben, \emph{Correspondance sur l'Ecole Polytechnique} tom. I, p. 179.}

Oder die letzteren Sätze (3) und (4) lassen sich, zufolge \Go{or-I19-s34}{§ 34} und \Go{or-I19-s48}{§ 48}, wie folgt, in sphärische Sätze übertragen:

\begin{Facing}
5) „\Sp{Irgend zwei Hauptkreise \(\mathrm{H}\), \(\mathrm{H}_{1}\) einer Kugelfläche sind in Ansehung ihrer Punctepaare, die um einen Quadranten von einander entfernt sind, projectivisch, und erzeugen also einen besonderen sphärischen Kegelschnitt, der jene Hauptkreise in denjenigen Puncten berührt, welche um einen Quadranten von ihren} \NFolio{S1}{387}\Sp{gegenseitigen Durchschnittspuncten abstehen.}“

\Across
5) „\Sp{Irgend zwei Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) auf einer Kugelfläche sind in Ansehung ihrer zu einander rechtwinkligen Strahlenpaare projectivisch, und erzeugen also einen besonderen sphärischen Kegelschnitt, der durch die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) der Strahlbüschel geht, und dessen Tangenten in diesen Puncten zu dem} \NFolioR{S1}{387}\Sp{durch diese gehenden Hauptkreise \(\mathfrak{BB}_{1}\) rechtwinklig sind.}“

\end{Facing}

\Center{Oder:}
\begin{Facing}
6) „\Sp{Bewegt sich ein Quadrant \(\mathfrak{aa}_{1}\) auf einer Kugelfläche so, dass seine Endpuncte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) stets in irgend zwei festen Hauptkreisen \(\mathrm{H}\), \(\mathrm{H}_{1}\) liegen, so berührt er beständig einen bestimmten sphärischen Kegelschnitt, der auch die festen Hauptkreise berührt, und zwar in denjenigen Puncten, welche in der Mitte zwischen ihren gegenseitigen Durchschnittspuncten liegen.}“ Oder: „\Sp{Ist der Winkel an der Spitze eines sphärischen Dreiecks der Grösse und Lage nach gegeben, und ist die Grundlinie desselben ein Quadrant, so berührt diese in allen ihren verschiedenen Lagen stets einen bestimmten sphärischen Kegelschnitt, der die Schenkel des festen Winkels in denjenigen Puncten berührt, welche vom Scheitel des Winkels um den Quadranten entfernt sind.}“

\Across
6) „\Sp{Bewegt sich ein sphärischer rechter Winkel (\(\mathrm{aa}_{1}\)) so, dass seine Schenkel \(\mathrm{a}\), \(\mathrm{a}_{1}\) stets durch irgend zwei feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gehen, so durchläuft sein Scheitelpunct (\(\mathrm{aa}_{1}\)) einen bestimmten sphärischen Kegelschnitt, der durch die festen Puncte geht, und dessen Tangenten in diesen Puncten auf dem durch dieselben gehenden Hauptkreise senkrecht sind.}“ Oder: „\Sp{Ist die Grundlinie eines sphärischen Dreiecks der Grösse und Lage nach gegeben, und ist der Winkel an der Spitze desselben ein rechter, so ist der Ort dieser Spitze ein bestimmter sphärischer Kegelschnitt, welcher durch die Endpuncte der festen Grundlinie geht, und dessen Tangenten in diesen Puncten zu der Grundlinie senkrecht sind.}“

\end{Facing}

Es folgt weiter (i):

7) „\Sp{Irgend zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume sind in Ansehung ihrer Punctepaare, welche von irgend einem beliebigen Puncte \(\mathfrak{D}\) aus unter rechten Winkeln gesehen werden, d. h. nach welchen von diesem Puncte aus Strahlenpaare gehen, die zu einander rechtwinklig sind, projectivisch, so dass die Schaar Gerader, welche jene Punctepaare verbinden, in einem einfachen Hyperboloïd liegen, und dass die Ebenen aller jener rechten Winkel einen Kegel zweiten Grades berühren, dessen Mittelpunct in dem genannten Puncte \(\mathfrak{D}\) liegt} (\Go{or-I19-s50}{§ 50}).“ Oder:

8) „\Sp{Bewegt sich ein rechter Winkel (\(\mathrm{aa}_{1}\)) so um seinen Scheitel, der in irgend einem festen Puncte \(\mathfrak{D}\) liegt, dass seine} \NFolio{S1}{388}\Sp{Schenkel \(\mathrm{a}\), \(\mathrm{a}_{1}\) stets irgend zwei feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die nicht in einer Ebene liegen, schneiden, so beschreibt die Gerade, welche durch die jedesmaligen beiden Durchschnittspuncte geht, ein einfaches Hyperboloïd, in welchem auch die zwei festen Geraden liegen, und so berührt die Ebene des bewegten Winkels stets einen bestimmten Kegel zweiten Grades, dessen Mittelpunct jener feste Punct \(\mathfrak{D}\) ist, und welcher auch von den zwei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) berührt wird}“\Fn{\Name{Poncelet} hat diesen Satz zuerst bekannt gemacht, in einem Memoire, welches er der Akademie der Wissenschaften zu Paris vorlegte. Er folgerte ihn aus dem obigen Satze von \Name{Binet} (2). Die Sätze 7) und 8) sind nämlich, auch zufolge der gegenwärtigen Entwickelung, als Gegensätze der Sätze 1) und 2) anzusehen, und hätten als solche neben diese gestellt werden können. So liessen sich z. B. die Sätze 2) und 8), einander entgegengesetzt, wie folgt, aussprechen: \NoteCols{\NPar „\Sp{Bewegt sich ein rechtwinkliger dreiflächiger Körperwinkel \(\alpha\alpha_{1}E\) so, dass die Hypotenusen-Fläche \(E\) stets in einer festen Ebene \(E\) bleibt, während die zwei übrigen Seitenflächen \(\alpha\), \(\alpha_{1}\) sich um irgend zwei feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) drehen, so beschreibt die Kante \(\mathrm{a}_{2}\) des rechten Winkels (\(\alpha\alpha_{1}\)) ein einfaches Hyperboloïd, in welchem auch die zwei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) liegen, und so durchläuft der Scheitel des Körperwinkels einen bestimmten Kegelschnitt, nämlich den gegenseitigen Durchschnitt der festen Ebene \(E\) und des Hyperboloïds.}“}{\NPar „\Sp{Bewegt sich ein veränderliches rechtwinkliges Dreieck \(\mathfrak{aa}_{1}\mathfrak{D}\) so, dass der Scheitel \(\mathfrak{D}\) des rechten Winkels stets in einem festen Puncte \(\mathfrak{D}\) bleibt, während die zwei übrigen Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) sich längs irgend zwei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) fortbewegen, so beschreibt die Hypotenuse \(\mathfrak{aa}_{1}\) ein einfaches Hyperboloïd, in welchem auch die zwei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) liegen, und so bewegt sich die Ebene des Dreiecks als Berührungsebene eines bestimmten Kegels zweiten Grades, nämlich des Berührungskegels aus dem Puncte \(\mathfrak{D}\) an das Hyperboloïd.}“}}.

9) „\Sp{Wenn bei den beiden letzten Sätzen} (7 und 8) \Sp{alle Bedingungen dieselben bleiben, nur dass die gegebenen festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in einer Ebene \(\mathrm{E}\) liegen sollen, so bleiben auch die Folgerungen die nämlichen, ausser dass alsdann an die Stelle des einfachen Hyperboloïds irgend ein Kegelschnitt tritt, der durch die Geraden erzeugt wird, also in ihrer Ebene liegt, und durch welchen der genannte Kegel \(\mathfrak{D}\) geht.}“ „\Sp{Und wenn ferner insbesondere der feste Punct \(\mathfrak{D}\) so liegt, dass der Strahl, welcher ihn mit dem Durchschnittspuncte der festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) verbindet, zu den beiden letzteren senkrecht ist, so ist alsdann der genannte Kegelschnitt eine Hyperbel, welche die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) zu Asymptoten hat.}“ Die Richtigkeit des letzten Falles folgt, wie man leicht bemerken wird, daraus, dass die unendlich \NFolio{S1}{389}entfernten Puncte der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) offenbar den in ihrem gegenseitigen Durchschnitte vereinigten Puncten entsprechen (\Go{or-I19-s40}{§ 40}, I). Auch kann dieser Fall dadurch aus dem obigen Satze (4, links) gefolgert werden, dass man die dort genannten Ebenen \(B\), \(B_{1}\) durch eine solche dritte Ebene \(\mathrm{E}\) schneidet, welche zu ihrer Durchschnittslinie senkrecht ist, und welche mithin mit denjenigen beiden Strahlen, in welchen jene Ebenen von dem daselbst genannten Kegel \(\mathfrak{D}\) berührt werden, parallel ist (\Go{or-I19-s36}{§ 36}, III).

10) „\Sp{Steht die Axe eines Ebenenbüschels \(\mathrm{A}\) auf der Ebene eines ebenen Strahlbüschels \(\mathfrak{B}_{1}\) senkrecht, so sind beide Gebilde in Ansehung ihrer zu einander rechtwinkligen Elementenpaare projectivisch (g) und erzeugen einen Kreis, welcher in der Ebene des Strahlbüschels liegt und den Abstand des Punctes \(\mathfrak{B}\), in welchem jene Axe \(\mathrm{A}\) diese Ebene trifft, vom Mittelpuncte \(\mathfrak{B}_{1}\) des Strahlbüschels zum Durchmesser hat.}“

Da durch drei Paar entsprechende Elemente die projectivische Beziehung zweier Gebilde bestimmt ist, so folgen aus den obigen Sätzen (1, 3, 5, 7 und 10), durch Umkehrung, die nachstehenden:

11) a) „\Sp{Sobald bei zwei projectivischen Gebilden --- seien es 1) zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), deren Axen in einer Ebene liegen mögen (3) oder nicht (1); oder 2) zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einer Ebene \(\mathrm{E}\) (I) oder in einem Strahlbüschel \(\mathfrak{D}\) (3) liegen; oder 3) zwei sphärische Hauptkreise \(\mathrm{H}\), \(\mathrm{H}_{1}\) (5); oder 4) zwei sphärische Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (5); oder endlich 5) ein Ebenenbüschel \(\mathrm{A}\) und ein ebener Strahlbüschel \(\mathfrak{B}_{1}\) (10) --- irgend drei entsprechende Elementenpaare zu einander rechtwinklig sind, so sind je zwei der übrigen entsprechenden Elemente ebenfalls zu einander rechtwinklig;}“ und: b) „\Sp{Sobald bei zwei projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) (7) irgend drei Paar entsprechende Puncte von irgend einem Puncte \(\mathfrak{D}\) aus unter rechten Winkeln gesehen werden, so findet für jedes der übrigen Paare entsprechender Puncte ein Gleiches statt.}“

Und daraus folgt weiter:

12) a) „\Sp{Bei zwei beliebig liegenden projectivischen Gebilden --- von der Art, wie sie so eben genannt worden (11, a), ausgenommen der fünfte Fall --- sind im Allgemeinen und höchstens nur zwei Paar entsprechende Elemente zu einander rechtwinklig, nämlich es sind entweder zwei, oder nur ein, oder gar kein Paar zu einander rechtwinklig, eben so, wie bei zwei projectivischen Gebilden, wenn sie in oder auf einander liegen, entsprechende Elementenpaare zusammenfallen;}“ und: b) „\Sp{Bei zwei beliebig liegenden projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) werden von irgend einem beliebigen Puncte aus gleicherweise entweder \NFolio{S1}{390}zwei oder nur ein, oder gar kein Paar entsprechende Puncte unter rechten Winkeln gesehen.}“ Und zwar sind die erwähnten Elementenpaare, wie folgt, leicht zu finden. Sind z. B. zwei beliebig liegende projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) gegeben, so denke man sich einen solchen dritten Ebenenbüschel \(\mathrm{A}_{2}\), der mit \(\mathrm{A}_{1}\) einerlei Axe hat, und der mit \(\mathrm{A}\) in Ansehung ihrer zu einander rechtwinkligen Ebenenpaare projectivisch ist (1), so sind alsdann auch \(\mathrm{A}_{1}\) und \(\mathrm{A}_{2}\) projectivisch, und so viele entsprechende Elementenpaare der letzteren zusammenfallen, eben so viele entsprechende Elementenpaare von \(\mathrm{A}\), \(\mathrm{A}_{1}\) müssen offenbar zu einander rechtwinklig sein; die vereinigten entsprechenden Elementenpaare von \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) werden aber nach \Go{or-I19-s31}{§ 31}, III gefunden. Bei den übrigen Paaren von Gebilden ist die Lösung ähnlich.

Die obigen Sätze (2, 4 und 6) können unter anderen in folgende Grenzfälle übergehen:

13) „\Sp{Wenn nämlich in (2) und in (4) die gegebenen festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) zu einander rechtwinklig sind (bei (2) der Richtung nach), so treten offenbar an die Stelle sowohl des einfachen Hyperboloïds (2), als des Kegels (4) zwei Ebenen, wovon jede durch eine der beiden festen Geraden geht und zu der jedesmaligen anderen senkrecht ist, und die daher auch zu einander senkrecht sind; d. h. sollen die Seitenflächen \(\alpha\), \(\alpha_{1}\) eines rechten Flächenwinkels (\(\alpha\alpha_{1}\)) durch jene zwei zu einander rechtwinkligen festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) gehen, so ist der Ort seiner Kante \(\mathrm{a}_{2}\) auf die zwei genannten Ebenen beschränkt. Und wenn (in 4 links) die gegebenen festen Ebenen \(B\), \(B_{1}\) zu einander rechtwinklig sind, so reducirt sich der daselbst genannte Kegel auf diejenigen Geraden, in welchen er zuvor jene Ebenen berührte, oder vielmehr geht die Kegelfläche in die Fläche des durch diese Geraden eingeschlossenen Winkels über; denn alsdann ist jede von diesen zwei genannten Geraden zu allen Geraden in der anderen Ebene senkrecht. Aehnliches folgt für die sphärischen Sätze (6).}“

14) „\Sp{Zwei gegebene projectivische Gebilde, nämlich entweder \(\alpha\)) zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), oder \(\beta\)) zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), so zu legen, dass ihre entsprechenden Elementenpaare zu einander rechtwinklig sind; und ferner: \(\gamma\)) wenn zwei projectivische Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) in beliebiger schiefer Lage im Raume gegeben sind, denjenigen Punct \(\mathfrak{D}\) zu finden, von welchem aus ihre entsprechenden Punctepaare unter rechten Winkeln gesehen werden.}“

\Sp{Auflösung.} \(\alpha\)) Man halte den einen Ebenenbüschel, etwa \(\mathrm{A}\), in seiner gegebenen Lage fest und fälle aus einem beliebigen Puncte \(\mathfrak{B}_{1}\) \NFolio{S1}{391}Lothe auf seine Ebenen, so dass ein ebener Strahlbüschel \(\mathfrak{B}_{1}\) entsteht, welcher mit dem Ebenenbüschel \(\mathrm{A}\) (10), und mithin auch mit dem Ebenenbüschel \(\mathrm{A}_{1}\), projectivisch ist. Sodann kommt es nur darauf an, den Ebenenbüschel \(\mathrm{A}_{1}\) so zu legen, dass er mit dem festen Strahlbüschel \(\mathfrak{B}_{1}\) perspectivisch ist. Man suche zu diesem Endzweck die Schenkel \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) und Seitenflächen \(\sigma_{1}\), \(\tau_{1}\) der entsprechenden rechten Winkel der beiden Gebilde \(\mathfrak{B}_{1}\), \(\mathrm{A}_{1}\) (\Go{or-I19-s30}{§ 30}, VI). Da die Strahlen \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\), der Voraussetzung gemäss, fest sind, so ist der Ort der Kante \(\mathrm{A}_{1}\) des rechten Flächenwinkels (\(\sigma_{1}\tau_{1}\)), wenn seine Flächen durch jene Strahlen gehen sollen, auf diejenigen zwei Ebenen \(\mathrm{S}\), \(\mathrm{T}\) beschränkt, welche durch \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) gehen und beziehlich zu \(\mathrm{t}_{1}\), \(\mathrm{s}_{1}\) senkrecht sind (13). Sind ferner \(\alpha_{1}\), \(\beta_{1}\) irgend zwei andere zu einander rechtwinklige Ebenen des Ebenenbüschels \(\mathrm{A}_{1}\), und sind \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) die ihnen entsprechenden Strahlen im Strahlbüschel \(\mathfrak{B}_{1}\), so ist der Ort der Kante \(\mathrm{A}_{1}\) des rechten Flächenwinkels (\(\alpha_{1}\beta_{1}\)), wenn seine Flächen durch jene Strahlen gehen sollen, auf eine besondere Kegelfläche \(\mathrm{K}\) zweiten Grades beschränkt (4), welche durch die Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) geht, und die daher nothwendiger Weise von der einen oder anderen der vorigen Ortsebenen \(\mathrm{S}\), \(\mathrm{T}\) in irgend zwei Strahlen \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) geschnitten wird, in denen allein die Kanten der zwei genannten Flächenwinkel (\(\sigma_{1}\tau_{1}\)), (\(\alpha_{1}\beta_{1}\)) zusammentreffen können, und in denen folglich allein die Axe \(\mathrm{A}_{1}\) liegen kann, um der Aufgabe zu genügen, d. h. damit der Ebenenbüschel \(\mathrm{A}_{1}\) mit dem festen Strahlbüschel \(\mathfrak{B}_{1}\) perspectivisch sei. Um die genannten Strahlen \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) in der That zu finden, kann man danach z. B., wie folgt, verfahren. Es stelle (\Go{or-fig-I19.51}{Fig. 51}) das Papier die Ebene des Strahlbüschels \(\mathfrak{B}_{1}\) vor, wo man sich also die Ebenen \(\mathrm{S}\), \(\mathrm{T}\) durch die Strahlen \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) und senkrecht auf jener Ebene zu denken hat. Da die genannten zwei rechtwinkligen Ebenenpaare \(\sigma_{1}\) und \(\tau_{1}\), \(\alpha_{1}\) und \(\beta_{1}\) des Ebenenbüschels \(\mathrm{A}_{1}\) nothwendiger Weise abwechselnd auf einander folgen, etwa in der Ordnung \(\sigma_{1}\), \(\alpha_{1}\), \(\tau_{1}\), \(\beta_{1}\), so müssen auch die ihnen entsprechenden Strahlenpaare \(\mathrm{s}_{1}\) und \(\mathrm{t}_{1}\), \(\mathrm{a}_{1}\) und \(\mathrm{b}_{1}\) im Strahlbüschel \(\mathfrak{B}_{1}\) abwechselnd auf einander folgen, und zwar nach der Ordnung \(\mathrm{s}_{1}\), \(\mathrm{a}_{1}\), \(\mathrm{t}_{1}\), \(\mathrm{b}_{1}\) (\Go{or-I19-s29}{§ 29}, II). Da ferner der genannte Kegel \(\mathrm{K}\) von jeder Ebene \(\mathrm{E}\), welche zu einem der zwei Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) senkrecht ist, in einem Kreise geschnitten wird, wovon die Endpuncte eines Durchmessers in diesen Strahlen liegen (4 rechts), so ist also jede Gerade \(\mathfrak{ab}\), die man zwischen diesen Strahlen und z. B. auf \(\mathrm{a}_{1}\) senkrecht zieht, ein solcher Durchmesser, der nothwendiger Weise jedesmal einen der zwei anderen Strahlen \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\), hier \(\mathrm{t}_{1}\), schneiden muss; über diesem Durchmesser beschreibe man sofort in der zugehörigen Ebene \(\mathrm{E}\), welche die Ebene \(\mathrm{T}\) in einer Geraden \(\mathfrak{a}_{1}'\mathfrak{a}_{1}''\) schneidet, den genannten Kreis, so wird dieser jener Geraden \(\mathfrak{a}_{1}'\mathfrak{a}_{1}''\) in zwei Puncten \(\mathfrak{a}_{1}'\), \(\mathfrak{a}_{1}''\) begegnen, durch welche die verlangten Strahlen \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) gehen. (Man könnte übrigens auch über demselben Durchmesser in der Ebene der Figur einen Kreis beschreiben, und \NFolio{S1}{392}hier die Länge der Abschnitte \(\mathfrak{a}_{1}'\mathfrak{t}\), \(\mathfrak{a}_{1}''\mathfrak{t}\), so wie die Winkel, welche die Strahlen \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) mit dem Strahle \(\mathrm{t}_{1}\) einschliessen, oder mit einem Wort, die Dreiecke \(\mathfrak{a}_{1}'\mathfrak{tB}_{1}\), \(\mathfrak{a}_{1}''\mathfrak{tB}_{1}\) finden, wie leicht zu sehen ist). Hat man auf vorstehende Weise zwei bestimmte Lagen \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) für die Axe \(\mathrm{A}_{1}\) gefunden, so kennt man zugleich alle möglichen Lagen derselben, indem sie aus jenen dadurch, und nur dadurch, in andere, ihr zukommende, Lagen übergehen kann, dass sie mit sich selbst parallel fortbewegt wird. Es ist daher, wenn die Lage der Axe \(\mathrm{A}\) irgendwo fest angenommen wird, die Lage, oder der Ort der Axe \(\mathrm{A}_{1}\) nicht beschränkt, sondern nur ihre Richtung, und zwar ist diese auf \Sp{nur zwei} bestimmte Richtungen \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) beschränkt. Die Axe \(\mathrm{A}_{1}\) kann daher auch in solche Lage gebracht werden, wo sie jene andere Axe schneidet, und wo alsdann die Strahlbüschel\Sic{81} \(\mathrm{A}\), \(\mathrm{A}_{1}\) den mehrerwähnten besonderen Kegel erzeugen. --- Wenn insbesondere die gegebenen Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) gleich sind, so fallen, wie leicht zu sehen, die zwei Strahlen \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) in einen einzigen zusammen, welcher zu der Ebene des Strahlbüschels \(\mathfrak{B}_{1}\) senkrecht ist, so dass alsdann die Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) der Ebenenbüschel parallel werden, und wo alsdann letztere den sogenannten geraden Cylinder erzeugen.

\Figs{\OneFig{I19.51}{51}}
\(\beta\)) Aus den obigen Sätzen (3 und 4, links) folgt zuvörderst, dass, um die gegebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in die verlangte Lage zu bringen, von den Schenkeln ihrer entsprechenden rechten Winkel (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)) (\Go{or-I19-s9}{§ 9}, II) zwei ungleichnamige, also entweder \(\mathrm{s}\) und \(\mathrm{t}_{1}\), oder \(\mathrm{t}\) und \(\mathrm{s}_{1}\), vereinigt werden müssen. Ist dieses geschehen, und zwar so, dass zugleich die Mittelpuncte der Strahlbüschel zusammenfallen (in \(\mathfrak{D}\)), so ist sofort nur noch nöthig, den letzteren solche Lage zu geben, d. h. ihre Ebenen so gegen einander zu neigen, dass irgend ein Paar andere entsprechende Strahlen derselben, etwa \(\mathrm{a}\) und \(\mathrm{a}_{1}\), zu einander rechtwinklig sind, denn alsdann sind drei Paar entsprechende Strahlen \(\mathrm{s}\) und \(\mathrm{s}_{1}\), \(\mathrm{t}\) und \(\mathrm{t}_{1}\), \(\mathrm{a}\) und \(\mathrm{a}_{1}\) zu einander rechtwinklig, und folglich die Aufgabe gelöst (11). Allein bei genauer Untersuchung dieses Verfahrens gewahrt man bald, dass von jenen ungleichnamigen Strahlenpaaren nicht \Sp{jedes}, sondern nur \Sp{eins} von beiden, vereinigt werden darf, und zwar verhält es sich damit, wie folgt:

Von den zwei Winkelsummen \((\mathrm{as})+(\mathrm{a}_{1}\mathrm{t}_{1})\) und \((\mathrm{at})+(\mathrm{a}_{1}\mathrm{s}_{1})\) ist nämlich im Allgemeinen die eine \Sp{grösser} und die andere \Sp{kleiner} als ein rechter Winkel, weil beide Summen zusammen zwei Rechte betragen; diejenige Summe nun, welche grösser ist, enthält jedesmal die zwei Strahlen, welche allein vereinigt werden dürfen. Durch die wirkliche Auflösung wird dies, wie folgt, klar dargethan. Es sei z. B. die Summe \((\mathrm{at})+(\mathrm{a}_{1}\mathrm{s}_{1})>\mathrm{R}\), so lege man die Strahlbüschel so, dass sowohl ihre Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), als auch die Strahlen \(\mathrm{t}\) und \(\mathrm{s}_{1}\) vereinigt sind. Wird sodann die Lage des einen Strahlbüschels, etwa die des \(\mathfrak{B}\), als fest angenommen (\Go{or-fig-I19.52}{Fig. 52}), so kann der andere \(\mathfrak{B}_{1}\) seine Lage nur noch dadurch ändern, dass er sich \NFolio{S1}{393}um den gemeinschaftlichen festen Strahl \(\mathrm{t}(\mathrm{s}_{1})\) herumbewegt, wobei der Strahl \(\mathrm{a}_{1}\) offenbar einen (geraden) Kegel zweiten Grades beschreibt; es soll aber diejenige Lage dieses Strahles gefunden werden, wo er zu seinem entsprechenden Strahle \(\mathrm{a}\) rechtwinklig ist, für diesen Fall muss er also auch in der Ebene \(\mathrm{E}\) liegen, welche im Puncte \(\mathfrak{B}\) auf dem Strahle \(\mathrm{a}\) senkrecht steht, und die also durch den zu \(\mathrm{a}\) rechtwinkligen Strahl \(\mathrm{e}\) geht, folglich können nur diejenigen zwei Strahlen \(\mathrm{a}_{1}'\), \(\mathrm{a}_{1}''\), in welchen diese Ebene \(\mathrm{E}\) jenen Kegel schneidet, die gesuchte Lage des Strahles \(\mathrm{a}_{1}\) darstellen, wodurch sofort auch die Lage des Strahlbüschels \(\mathfrak{B}_{1}\), in der dieser allein der Aufgabe genügt, bestimmt ist. Wie die Strahlen \(\mathrm{a}_{1}'\), \(\mathrm{a}_{1}''\) in der That zu construiren sind, ist nach diesen Angaben leicht zu sehen. Auch sieht man jetzt, warum die Auflösung unmöglich wird, wenn \((\mathrm{at})+(\mathrm{a}_{1}\mathrm{s}_{1})<\mathrm{R}\) ist, weil nämlich alsdann Winkel \((\mathrm{a}_{1}\mathrm{s}_{1})<(\mathrm{et})\), so dass folglich die Ebene \(\mathrm{E}\) den durch \(\mathrm{a}_{1}\) beschriebenen Kegel nicht in zwei Strahlen schneiden kann. --- Wenn insbesondere die Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gleich sind, so berührt die Ebene \(\mathrm{E}\) den genannten Kegel, weil dann Winkel \((\mathrm{et})=(\mathrm{a}_{1}\mathrm{s}_{1})\), so dass beide Strahlen \(\mathrm{a}_{1}'\), \(\mathrm{a}_{1}''\) mit \(\mathrm{e}\) zusammenfallen, und alsdann auch die Ebenen der Strahlbüschel auf einander fallen. In diesem Falle können aber die Strahlbüschel auch in solcher Lage der Aufgabe genügen, in der sie anfangs oben (I) betrachtet worden, wo sie alsdann einen Kreis erzeugen. --- Käme es darauf an, die Strahlbüschel so zu legen, dass ihre entsprechenden Strahlen bloss der Richtung nach zu einander rechtwinklig wären, wenn z. B. ihre Mittelpuncte in fester Lage gegeben wären u. s. w., so dürfte man nur ebenso verfahren, wie vorhin, und sodann den Strahlbüschel \(\mathfrak{B}_{1}\) so legen, dass er mit sich selbst parallel wäre und ausserdem jenen übrigen gegebenen Bedingungen genügte.

\Figs{\OneFig{I19.52}{52}}
\(\gamma\)) Man beschreibe über irgend drei Projectionsstrahlen der gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), etwa über \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), als Durchmesser genommen, Kugelflächen, welche sich im Allgemeinen in irgend zwei Puncten \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) schneiden werden, von denen offenbar jeder der Aufgabe genügt (11, b). Wenn sich die drei Kugelflächen nicht in zwei Puncten schneiden oder wenigstens in einem Puncte berühren, so ist die Lösung der Aufgabe für die gegebene Lage der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) unmöglich, sie kann aber, wofern eine Aenderung dieser Lage gestattet wird, leicht möglich gemacht werden.

Es ist hierbei noch zu bemerken, dass jede der zwei obigen Auflösungen (\(\alpha\)), (\(\beta\)) auch auf die andere zurückgeführt werden kann (h), und dass ferner auch die ihnen entsprechenden sphärischen Aufgaben sich auf ähnliche Weise lösen lassen.

Durch die erste Auflösung (\(\alpha\)) ist auch zugleich die folgende (zu \Go{or-I19-s30}{§ 30} nachträgliche) Aufgabe gelöst:

\NFolio{S1}{394}15) „\Sp{Zwei projectivische Gebilde \(\mathrm{A}_{1}\), \(\mathfrak{B}_{1}\), nämlich einen Ebenenbüschel und einen ebenen Strahlbüschel, die in beliebig schiefer Lage gegeben sind, in perspectivische Lage zu bringen.}“

Wie die genannte Auflösung zeigt, kommen dieser Aufgabe im Allgemeinen zwei Auflösungen zu, d. h. wird die Lage des einen Gebildes als fest angenommen, so kann das andere in zwei verschiedenen Lagen der Aufgabe genügen.

In Bezug auf die oben betrachteten besonderen Erzeugnisse projectivischer Gebilde, deren entsprechende Elemente zu einander rechtwinklig sind, ist endlich noch zu bemerken, dass sie bei gewissen Untersuchungen (im Raume und auf der Kugelfläche) ähnliche Hülfe leisten, wie man sie vom Kreise, vermöge seiner (in I) angegebenen Eigenschaft, allgemein zu benutzen gewohnt ist, was z. B. schon bei der vorstehenden Auflösung (\(\beta\)) zu sehen ist. Deshalb mag in Hinsicht des besonderen, einfachen Hyperboloïds (1, 2) und des besonderen Kegels zweiten Grades (3, 4, rechts) hier noch insbesondere erinnert werden: „\Sp{dass diese Figuren, vor den übrigen ihrer Art, daran zu erkennen sind, dass jeder Kreisschnitt in ihnen zu einem ihrer Strahlen senkrecht ist, und dass sie daher unter anderem, wie folgt, bestimmt und erzeugt werden} (\Go{or-I19-s51}{§ 51}, IV, 9):

16) „\Sp{Das genannte besondere, einfache Hyperboloïd wird bestimmt und erzeugt:}

a) \Sp{wenn irgend ein Kreis \(\mathrm{K}\) und zwei ihn schneidende Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), wovon die eine \(\mathrm{A}\) senkrecht und die andere \(\mathrm{A}_{1}\) beliebig schief auf seiner Ebene steht, und welche Geraden sich nicht schneiden, gegeben sind; nämlich bewegt sich alsdann eine dritte Gerade \(\mathrm{a}\) so, dass sie stets die drei gegebenen festen Elemente \(\mathrm{K}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneidet, so beschreibt sie die genannte Fläche;} oder:

b) \Sp{wenn irgend zwei feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die nicht in einer Ebene liegen, gegeben sind, und ein veränderlicher Kreis \(\mathrm{K}\) sich so bewegt, dass seine Ebene stets zu der einen Geraden senkrecht ist, und dass stets die Endpuncte eines Durchmessers desselben in den zwei festen Geraden liegen, so beschreibt er die genannte Fläche.}“ Und:

17. „\Sp{Wenn irgend ein Kreis \(\mathrm{K}\) und irgend eine ihn schneidende und auf seiner Ebene senkrecht stehende Gerade \(\mathrm{A}\) gegeben sind, so wird durch jeden Punct \(\mathfrak{D}\) in der Geraden und durch den Kreis der genannte besondere Kegel erzeugt, d. h. so ist der Kegel, welcher durch den Kreis geht und jenen Punct \(\mathfrak{D}\) zum Mittelpunct hat, ein solcher besonderer Kegel.}“

\NFolio{S1}{395}III. An die vorstehende Reihe von Sätzen hätten fast unmittelbar noch mehrere andere Sätze angeschlossen werden können, wovon ich einige im Anhange aufstellen werde. Hier soll nur noch ein eigenthümlicher Fall (I), der mit einer Einschränkung schon in der vorigen Betrachtung (II, h) vorkam, Platz finden.

Fällt man nämlich aus einem beliebigen Puncte \(\mathfrak{D}\) Lothe auf die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) irgend zweier beliebig schief liegenden projectivischen Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), so bilden dieselben zwei ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), welche beziehlich mit den Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{1}\) (II, g), und folglich auch unter sich, projectivisch sind, und welche somit im Allgemeinen einen Kegel zweiten Grades erzeugen, dessen Mittelpunct \(\mathfrak{D}\) ist. Ferner folgt, dass die Ebene irgend zweier entsprechenden Strahlen (Lothe) der Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), wie z. B. die Ebene (\(\mathrm{aa}_{1}\)) der Strahlen \(\mathrm{a}\), \(\mathrm{a}_{1}\), zu der Durchschnittslinie \(\mathrm{a}_{2}\) der diesen Strahlen entsprechenden Ebenen \(\alpha\), \(\alpha_{1}\) der Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) senkrecht ist. Wird endlich noch erinnert, dass die Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), da sie sich in schiefer Lage befinden, im Allgemeinen entweder ein einfaches Hyperboloïd oder einen Kegel zweiten Grades erzeugen, so folgen also nachstehende Sätze:

1) „\Sp{Alle Ebenen (\(\mathrm{aa}_{1}\)), welche durch einen beliebigen festen Punct \(\mathfrak{D}\) gehen, und wovon jede zu irgend einem Strahle (\(\mathrm{a}_{2}\)) eines einfachen Hyperboloïds [\(\mathrm{AA}_{1}\)] senkrecht ist, umhüllen irgend einen Kegel \(\mathfrak{D}^{(2)}\) zweiten Grades.}“

\begin{Facing}
2) „\Sp{Fällt man aus irgend einem Puncte \(\mathfrak{D}_{1}\) (Durchschnitt der Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\)) Lothe auf die Berührungsebenen eines gegebenen Kegels \(\mathfrak{D}^{(2)}\) zweiten Grades, so liegen sie in einer anderen Kegelfläche [\(\mathrm{AA}_{1}\)] von demselben Grade}“\FnM{or11}.

\Across
2) „\Sp{Legt man durch irgend einen Punct \(\mathfrak{D}\) Ebenen, welche auf den Strahlen eines gegebenen Kegels [\(\mathrm{AA}_{1}\)] zweiten Grades rechtwinklig stehen, so umhüllen und berühren sie irgend einen anderen Kegel \(\mathfrak{D}^{(2)}\) von demselben Grade}“\FnAgain{}.

\end{Facing}\FnT{or11}{Diesen Satz, nebst einigen mit ihm zusammenhängenden Eigenschaften, habe ich zuerst bei einer Gelegenheit im \Sp{Journ. f. Mathem.} Bd. II. Heft III. ausgesprochen. (Cf. S. 145 dieser Ausgabe.)}

\Head{\HeadMark{I19-h2097}{Zusammengesetztere Sätze und Aufgaben}Zusammengesetztere Sätze und Aufgaben.}
\SecKey{I19-s54}54. Die in den vorhergehenden Paragraphen (\Go{or-I19-s50}{§ 50}--\Go{or-I19-s53}{53}) entwickelten Eigenschaften beliebig schief liegender projectivischer Gebilde und deren Erzeugnisse führen, durch Wiederholung und Verbindung, zu zusammengesetzteren Sätzen, und zwar sind sie sehr dazu geeignet, eine Menge von Aufgaben leicht zu lösen, viele Sätze einfach zu beweisen, den inneren Zusammenhang von Porismen klar darzustellen, so wie endlich auch die \NFolio{S1}{396}Abhängigkeit gewisser Systeme ungleichartiger Figuren von einander zu begründen, und die Gesetze für die Uebertragung der Eigenschaften des einen Systems auf das andere nachzuweisen. Einige passende Beispiele werden hinreichend sein, um dieses alles in's Klare zu setzen. Ich muss jedoch bemerken, dass man hier auf ähnliche Weise wie früher (\Go{or-I19-s19}{§ 19}--\Go{or-I19-s25}{25}), (\Go{or-I19-s41}{§ 41}--\Go{or-I19-s43}{43}) und (\Go{or-I19-s46}{§ 46}) zu Werke gehen könnte, nämlich durch stufenweise Verbindung der Gebilde und mit genauer Oeconomie, alle verschiedenen Reihenfolgen von Sätzen und Aufgaben zu entwickeln. Mehrere hierhin gehörige Sätze und Aufgaben werde ich im Anhange zur Selbstübung aufstellen.

\SecKey{I19-s55}55. Zum Behufe einiger nachfolgenden Sätze und Aufgaben, sowie zur Erleichterung für alle späteren ähnlichen Betrachtungen, sollen hier vorerst einige Erklärungen festgestellt werden, welche als Ergänzung oder als Erweiterung sich an die obigen Erklärungen (\Go{or-I19-s19}{§ 19}) anschliessen, und welche eigentlich schon früher (\Go{or-I19-s32}{§ 32} oder \Go{or-I19-s33}{§ 33}) ihre Stelle hätten finden können. Aehnlicherweise nämlich, wie in \Go{or-I19-s19}{§ 19} die Figuren in der Ebene erklärt und in ihrer Vollständigkeit aufgefasst worden sind, sollen hier Figuren im Allgemeinen, mögen sie in einer Ebene \(\mathrm{E}\), oder in einem Strahlbüschel \(\mathfrak{D}\), oder im Raume überhaupt liegen, erklärt und aufgefasst werden, und zwar wie folgt:

\begin{Facing}
Irgend \(\mathrm{n}\) Ebenen, die als zusammengehörend in's Auge gefasst werden, sollen fortan „\Sp{vollständiges \(\mathrm{n}\)-Flach}“ heissen, nämlich die Ebenen sollen seine \Sp{Flächen} und die Geraden, in denen sie sich paarweise schneiden, sollen seine \Sp{Kanten} genannt werden; es hat also im Ganzen \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) Kanten. Ferner sollen die \(\mathrm{n}\) Ebenen, wenn sie in irgend einer bestimmten Aufeinanderfolge aufgefasst werden, wobei nämlich die erste als auf die letzte (\(\mathrm{n}^{\text{te}}\)) folgend angesehen wird, „\Sp{einfaches \(\mathrm{n}\)-Flach}“ heissen, und zwar sollen nur allein die Geraden, in denen sich die unmittelbar auf einander folgenden Ebenen schneiden, \Sp{Kanten} desselben genannt werden; das vollständige \(\mathrm{n}\)-Flach umfasst also \(3.4.5\ldots(\mathrm{n}-1)\) einfache \(\mathrm{n}\)-Flache \NFolio{S1}{397}(\Go{or-I19-s25}{§ 25}, Note). Endlich soll das vollständige \(\mathrm{n}\)-Flach, sowie jedes einfache \(\mathrm{n}\)-Flach, „\Sp{im Strahlbüschel}“ oder „\Sp{im Raume}“ heissen, je nachdem seine \(\mathrm{n}\) Flächen sämmtlich durch einen und denselben Punct \(\mathfrak{D}\) gehen oder nicht. Wenn übrigens in der Folge die unvollständigen Benennungen: „\Sp{\(\mathrm{n}\)-Flach}“, „\Sp{\(\mathrm{n}\)-Flach im Raume}“ gebraucht werden, so soll darunter beziehlich: „\Sp{einfaches \(\mathrm{n}\)-Flach im Strahlbüschel}“, „\Sp{einfaches \(\mathrm{n}\)-Flach im Raume}“ verstanden werden.

\Across
Irgend \(\mathrm{n}\) Puncte, die als zusammengehörend in's Auge gefasst werden, sollen fortan „\Sp{vollständiges \(\mathrm{n}\)-Eck}“ heissen, nämlich die Puncte sollen seine \Sp{Ecken} und die Geraden, in denen sie paarweise liegen, sollen seine \Sp{Seiten} genannt werden; es hat also im Ganzen \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) Seiten. Ferner sollen die \(\mathrm{n}\) Puncte, wenn sie in irgend einer bestimmten Aufeinanderfolge aufgefasst werden, wobei nämlich der erste als auf den letzten (\(\mathrm{n}^{\text{ten}}\)) folgend angesehen wird, „\Sp{einfaches \(\mathrm{n}\)-Eck}“ heissen, und zwar sollen nur allein die Geraden, in denen die unmittelbar auf einander folgenden Puncte paarweise liegen, \Sp{Seiten} desselben genannt werden; das vollständige \(\mathrm{n}\)-Eck umfasst also \(3.4.5\ldots(\mathrm{n}-1)\) einfache \(\mathrm{n}\)-Ecke (\Go{or-I19-s25}{§ 25}, Note). Endlich soll das vollständige \NFolioR{S1}{397}\(\mathrm{n}\)-Eck, sowie jedes einfache \(\mathrm{n}\)-Eck „\Sp{in der Ebene}“ oder „\Sp{im Raume}“ heissen, je nachdem seine \(\mathrm{n}\) Ecken sämmtlich in einer und derselben Ebene \(\mathrm{E}\) liegen oder nicht. Wenn übrigens in der Folge die unvollständigen Benennungen: „\Sp{\(\mathrm{n}\)-Eck}“, „\Sp{\(\mathrm{n}\)-Eck im Raume}“ gebraucht werden, so soll darunter beziehlich: „\Sp{einfaches \(\mathrm{n}\)-Eck in der Ebene}“, „\Sp{einfaches \(\mathrm{n}\)-Eck im Raume}“ verstanden werden.

\end{Facing}

Auch ist zu bemerken, dass ein „\Sp{einfaches \(\mathrm{n}\)-Flach im Raume}“ zugleich als „\Sp{einfaches \(\mathrm{n}\)-Eck im Raume}“ oder als „\Sp{einfaches \(\mathrm{n}\)-Kant oder \(\mathrm{n}\)-Seit im Raume}“ aufgefasst werden kann, so dass also derselben Figur jeder von diesen vier Namen beigelegt werden kann, je nachdem es den Umständen angemessen ist; und zwar sind diese Namen einander dergestalt paarweise zugeordnet, dass man z. B., wie oben geschehen, sagt: das einfache \(\mathrm{n}\)-Flach im Raume habe \(\mathrm{n}\) Kanten, und das einfache \(\mathrm{n}\)-Eck im Raume habe \(\mathrm{n}\) Seiten, und auch umgekehrt; d. h. es sind die Namen \Sp{Fläche} und \Sp{Kante}, so wie \Sp{Ecke} und \Sp{Seite} einander zugeordnet.

Ferner ist über \(\mathrm{n}\)-Seit und \(\mathrm{n}\)-Kant noch Folgendes zu bemerken:

\begin{Facing}
\Sp{Irgend} \(\mathrm{n}\) Gerade in einer Ebene \(\mathrm{E}\), zusammengefasst, heissen „\Sp{vollständiges \(\mathrm{n}\)-Seit in der Ebene}“ (\Go{or-I19-s19}{§ 19}).

\Across
Irgend \(\mathrm{n}\) Strahlen in einem Strahlbüschel \(\mathfrak{D}\), zusammengefasst, sollen „\Sp{vollständiges \(\mathrm{n}\)-Kant im Strahlbüschel}“ heissen.

\end{Facing}

Das vollständige \(\mathrm{n}\)-Kant steht also dem vollständigen \(\mathrm{n}\)-Flach im Strahlbüschel \(\mathfrak{D}\) ähnlicherweise entgegen, wie das vollständige \(\mathrm{n}\)-Eck dem vollständigen \(\mathrm{n}\)-Seit in der Ebene \(\mathrm{E}\) (\Go{or-I19-s19}{§ 19}); denn wird der Strahlbüschel \(\mathfrak{D}\) der Ebene \(\mathrm{E}\) entgegengestellt, so entspricht das genannte \(\mathrm{n}\)-Kant dem \(\mathrm{n}\)-Eck und das \(\mathrm{n}\)-Flach dem \(\mathrm{n}\)-Seit (\Go{or-I19-s33}{§ 33}).

Es giebt nur \Sp{einfache} \(\mathrm{n}\)-Seite und \(\mathrm{n}\)-Kante im Raume, aber keine \Sp{vollständigen}, es sei denn, dass man irgend \(\mathrm{n}\) Gerade im Raume (wovon keine zwei in einer Ebene liegen) so nennen wolle; allein da zwischen solchen Geraden keine unmittelbare Verbindung stattfindet, so möchte diese Benennung unpassend sein.

\SecKey{I19-s56}56. Zu den oben erwähnten Beispielen (\Go{or-I19-s54}{§ 54}) gehören nun zunächst die folgenden ausgedehnten Sätze (Porismen) und Aufgaben:

\begin{Facing}
\NFolio{S1}{398}1) „\Sp{Wenn im Raume \(\mathrm{n}\) beliebige Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) (wo \(\mathrm{n}\) irgend eine ganze Zahl bedeutet) und desgleichen \(\mathrm{n}-1\) andere beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\) gegeben sind, wovon weder bei jenen, noch bei diesen zwei in einer Ebene liegen, und wenn \(\mathrm{n}\) Ebenen \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\), die der Reihe nach durch jene ersten \(\mathrm{n}\) Geraden gehen, sich so bewegen, dass die Durchschnittslinien der nach der Reihe unmittelbar auf einander folgenden Ebenenpaare, also die \(\mathrm{n}-1\) Durchschnittslinien \(\alpha\alpha_{1}\), \(\alpha_{1}\alpha_{2}\), \(\alpha_{2}\alpha_{3}\), \(\ldots\) \(\alpha_{\mathrm{n}-2}\alpha_{\mathrm{n}-1}\), nach der Ordnung beziehlich jene anderen \(\mathrm{n}-1\) festen Geraden schneiden, so beschreibt nicht allein jede dieser Durchschnittslinien, sondern so beschreibt jede der \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) Durchschnittslinien, in welchen die \(\mathrm{n}\) Ebenen im Ganzen einander paarweise schneiden, ein einfaches Hyperboloïd, in welchem auch die zwei festen Geraden liegen, um die sich die jedesmaligen zwei Ebenen drehen.}“

\Across
\NFolioR{S1}{398}1) „\Sp{Wenn im Raume \(\mathrm{n}\) beliebige Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) (wo \(\mathrm{n}\) irgend eine ganze Zahl bedeutet) und desgleichen \(\mathrm{n}-1\) andere beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\) gegeben sind, wovon weder bei jenen, noch bei diesen, zwei in einer Ebene liegen, und wenn \(\mathrm{n}\) Puncte \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\), die der Reihe nach in jenen ersten \(\mathrm{n}\) Geraden liegen, sich so bewegen, dass die Geraden, welche durch die unmittelbar auf einander folgenden Punctepaare gehen, also die \(\mathrm{n}-1\) Geraden \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\), nach der Ordnung beziehlich jene \(\mathrm{n}-1\) anderen festen Geraden schneiden, so beschreibt nicht allein jede dieser schneidenden Geraden, sondern so beschreibt jede der \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) Geraden, in welchen die \(\mathrm{n}\) Puncte, paarweise genommen, liegen, ein einfaches Hyperboloïd, welches auch durch diejenigen zwei festen Geraden geht, in welchen sich die jedesmaligen zwei Puncte bewegen.}“

\end{Facing}

Die Richtigkeit dieser Sätze folgt ohne Schwierigkeit aus den obigen Fundamentalsätzen (\Go{or-I19-s51}{§ 51}, IV). Auch ist leicht zu sehen, dass und wie diese Sätze in gewissem Sinne die früheren Sätze (\Go{or-I19-s47}{§ 47}, I und II) als besondere Fälle umfassen, und dass ihr Beweis dem der letzteren ähnlich ist. Ausserdem umfassen sie sehr viele andere besondere Fälle, als z. B. die nachstehenden:

\begingroup\small
\begin{Facing}
2) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Kant \(\mathfrak{AA}_{1}\mathfrak{A}_{2}\ldots\mathfrak{A}_{\mathrm{n}-1}\) und irgend \(\mathrm{n}-1\) Kegelflächen} \NFolio{S1}{399}\Sp{\(2^{\text{ten}}\) Grades [\(\mathfrak{AA}_{1}\)], [\(\mathfrak{A}_{1}\mathfrak{A}_{2}\)], \(\ldots\) [\(\mathfrak{A}_{\mathrm{n}-2}\mathfrak{A}_{\mathrm{n}-1}\)], welche nach der Reihe den \(\mathrm{n}-1\) ersten Kantenwinkeln (\(\mathfrak{AA}_{1}\)), (\(\mathfrak{A}_{1}\mathfrak{A}_{2}\)), \(\ldots\) (\(\mathfrak{A}_{\mathrm{n}-2}\mathfrak{A}_{\mathrm{n}-1}\)) des \(\mathrm{n}\)-Kants umschrieben sind}\FnM{or12}, \Sp{gegeben sind, und wenn ein veränderliches einfaches \(\mathrm{n}\)-Flach \(\alpha\alpha_{1}\alpha_{2}\ldots\alpha_{\mathrm{n}-1}\) sich so bewegt, dass seine Flächen \(\alpha\), \(\alpha_{1}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\) nach der Reihe sich um die Kanten \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) jenes \(\mathrm{n}\)-Kants drehen, während seine \(\mathrm{n}-1\) ersten Kanten \(\alpha\alpha_{1}\), \(\alpha_{1}\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-2}\alpha_{\mathrm{n}-1}\) nach der Ordnung sich als Strahlen in jenen Kegelflächen bewegen, so bewegt sich auch seine \(\mathrm{n}^{\text{te}}\) Kante \(\alpha_{\mathrm{n}-1}\alpha\) in einer bestimmten \(\mathrm{n}^{\text{ten}}\) Kegelfläche \(2^{\text{ten}}\) Grades [\(\mathfrak{A}_{\mathrm{n}-1}\mathfrak{A}\)], welche dem \(\mathrm{n}^{\text{ten}}\) Kantenwinkel (\(\mathfrak{A}_{\mathrm{n}-1}\mathfrak{A}\)) des gegebenen \(\mathrm{n}\)-Kants umschrieben ist, und so beschreibt jede der übrigen \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) Kanten des durch das genannte einfache \(\mathrm{n}\)-Flach \(\alpha\alpha_{1}\ldots\alpha_{\mathrm{n}-1}\) bestimmten vollständigen \(\mathrm{n}\)-Flachs ein einfaches Hyperboloïd, welches durch diejenigen zwei Kanten des gegebenen \(\mathrm{n}\)-Kants geht, um welche sich die zwei Flächen, denen die jedesmalige beschreibende Kante angehört, drehen.}“

\Across
2) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Seit \(\mathrm{AA}_{1}\mathrm{A}_{2}\ldots\mathrm{A}_{\mathrm{n}-1}\) und irgend \(\mathrm{n}-1\) Kegelschnitte} \NFolioR{S1}{399}\Sp{[\(\mathrm{AA}_{1}\)], [\(\mathrm{A}_{1}\mathrm{A}_{2}\)], \(\ldots\) [\(\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}\)], welche nach der Reihe den \(\mathrm{n}-1\) ersten Winkeln (\(\mathrm{AA}_{1}\)), (\(\mathrm{A}_{1}\mathrm{A}_{2}\)), \(\ldots\) (\(\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}\)) des \(\mathrm{n}\)-Seits eingeschrieben sind}\FnM{or13}, \Sp{gegeben sind, und wenn ein veränderliches einfaches \(\mathrm{n}\)-Eck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\ldots\mathfrak{a}_{\mathrm{n}-1}\) sich so bewegt, dass seine Ecken \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) nach der Reihe die Seiten \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) jenes \(\mathrm{n}\)-Seits durchlaufen, während seine \(\mathrm{n}-1\) ersten Seiten \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\) nach der Ordnung sich als Tangenten um jene Kegelschnitte herumbewegen, so bewegt sich auch seine \(\mathrm{n}^{\text{te}}\) Seite \(\mathfrak{a}_{\mathrm{n}-1}\mathfrak{a}\) als Tangente um einen bestimmten \(\mathrm{n}^{\text{ten}}\) Kegelschnitt [\(\mathrm{A}_{\mathrm{n}-1}\mathrm{A}\)], welcher dem \(\mathrm{n}^{\text{ten}}\) Winkel (\(\mathrm{A}_{\mathrm{n}-1}\mathrm{A}\)) des gegebenen \(\mathrm{n}\)-Seits eingeschrieben ist, und so beschreibt jede der \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) übrigen Seiten des vollständigen \(\mathrm{n}\)-Ecks, welches durch das genannte einfache \(\mathrm{n}\)-Eck \(\mathfrak{aa}_{1}\ldots\mathfrak{a}_{\mathrm{n}-1}\) bestimmt wird, ein einfaches Hyperboloïd, in welchem auch diejenigen zwei Seiten des gegebenen \(\mathrm{n}\)-Seits liegen, längs denen sich die zwei Ecken, welche die jedesmalige beschreibende Seite bestimmen, bewegen.}“

\end{Facing}\FnT{or12}{d. h. die Kegelfläche geht durch die jedesmaligen zwei Kanten, und ihr Mittelpunct liegt also in ihrem Durchschnittspunct.}\FnT{or13}{d. h. der Kegelschnitt berührt die zwei Schenkel des Winkels und liegt also mit ihnen in einer und derselben Ebene.}

\endgroup
\begin{Facing}
3) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Kant \(\mathfrak{AA}_{1}\ldots\mathfrak{A}_{\mathrm{n}-1}\) und irgend \(\mathrm{n}-1\) Ebenen \(\mathfrak{B}\),} \NFolio{S1}{400}\Sp{\(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-2}\), welche durch die \(\mathrm{n}-1\) ersten Ecken \(\mathfrak{AA}_{1}\), \(\mathfrak{A}_{1}\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-2}\mathfrak{A}_{\mathrm{n}-1}\) des \(\mathrm{n}\)-Kants gehen, gegeben sind, und wenn ein veränderliches einfaches \(\mathrm{n}\)-Flach \(\alpha\alpha_{1}\ldots\alpha_{\mathrm{n}-1}\) sich so bewegt, dass seine Flächen nach der Reihe sich um die Kanten jenes \(\mathrm{n}\)-Kants drehen, während seine \(\mathrm{n}-1\) ersten Kanten nach der Ordnung sich in jenen festen Ebenen bewegen, so beschreibt seine letzte Kante eine bestimmte Kegelfläche zweiten Grades, welche dem letzten Winkel des gegebenen \(\mathrm{n}\)-Kants umschrieben ist, und so beschreibt jede der übrigen \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) Kanten des durch das genannte einfache \(\mathrm{n}\)-Flach bestimmten vollständigen \(\mathrm{n}\)-Flachs \(\alpha\alpha_{1}\ldots\alpha_{\mathrm{n}-1}\) ein einfaches Hyperboloïd, welches durch diejenigen zwei Kanten des gegebenen \(\mathrm{n}\)-Kants geht, längs denen sich die jedesmalige beschreibende Kante bewegt.}“

\Across
3) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Seit \(\mathrm{AA}_{1}\ldots\mathrm{A}_{\mathrm{n}-1}\) und irgend \(\mathrm{n}-1\) Puncte \(\mathrm{B}\),} \NFolioR{S1}{400}\Sp{\(\mathrm{B}_{1}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-2}\), welche in den \(\mathrm{n}-1\) ersten Flächen (Winkel-Ebenen) \(\mathrm{AA}_{1}\), \(\mathrm{A}_{1}\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}\) des \(\mathrm{n}\)-Seits liegen, gegeben sind, und wenn ein veränderliches einfaches \(\mathrm{n}\)-Eck \(\mathfrak{aa}_{1}\ldots\mathfrak{a}_{\mathrm{n}-1}\) sich so bewegt, dass seine Ecken nach der Reihe die Seiten jenes \(\mathrm{n}\)-Seits durchlaufen, während seine \(\mathrm{n}-1\) ersten Seiten nach der Ordnung sich um jene festen Puncte drehen, so bewegt sich seine letzte Seite als Tangente um einen bestimmten Kegelschnitt, welcher dem letzten Winkel des gegebenen \(\mathrm{n}\)-Seits eingeschrieben ist, und so beschreibt jede der übrigen \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) Seiten des durch das genannte einfache \(\mathrm{n}\)-Eck bestimmten vollständigen \(\mathrm{n}\)-Ecks \(\mathfrak{aa}_{1}\ldots\mathfrak{a}_{\mathrm{n}-1}\) ein einfaches Hyperboloïd, welches durch diejenigen zwei Seiten des gegebenen \(\mathrm{n}\)-Seits geht, längs denen sich die jedesmalige beschreibende Seite bewegt.}“

\end{Facing}

\begin{Facing}
4) „\Sp{Wenn im Raume \(\mathrm{n}\) beliebige Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\), und eben so viele andere beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), wobei weder von diesen noch von jenen zwei in einer Ebene liegen, gegeben sind, so soll ein \(\mathrm{n}\)-Flach (im Raume) so beschrieben werden, dass seine Ebenen der Reihe nach durch die ersten \(\mathrm{n}\) Geraden gehen, und seine Kanten der Ordnung nach die letzten \(\mathrm{n}\) Geraden schneiden.}“

\Across
4) „\Sp{Wenn im Raume \(\mathrm{n}\) beliebige Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\), und eben so viele andere beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), wobei weder von diesen noch von jenen zwei in einer Ebene liegen, gegeben sind, so soll ein \(\mathrm{n}\)-Eck (im Raume) so beschrieben werden, dass seine Ecken der Reihe nach in den ersten \(\mathrm{n}\) Geraden liegen, und seine Seiten der Ordnung nach die anderen \(\mathrm{n}\) Geraden schneiden.}“

\end{Facing}

\NFolio{S1}{401}Aehnlicherweise, wie die obigen Sätze (I\Sic{82}) andere Sätze, umfassen auch die vorliegenden Aufgaben (4) in gewisser Hinsicht die früheren Aufgaben (\Go{or-I19-s25}{§ 25} und \Go{or-I19-s47}{§ 47}, III) als besondere Fälle in sich, und ihre Lösung ergiebt sich aus denselben projectivischen Eigenschaften, auf welchen die Lösung der letzteren beruht. Nimmt man nämlich, um z. B. die Aufgabe 4, rechts zu lösen, in der ersten Geraden \(\mathfrak{A}\) irgend einen Punct \(\mathfrak{a}\) an, legt durch diesen einen Strahl \(\mathrm{a}\), welcher die zwei Geraden \(\mathrm{A}\), \(\mathfrak{A}_{1}\) schneidet (\Go{or-I19-s51}{§ 51}, II), so erhält man in der letzteren einen bestimmten Punct \(\mathfrak{a}_{1}\) (den Durchschnittspunct); durch diesen wird weiter ein Strahl \(\mathrm{a}_{1}\) gelegt, welcher die zwei folgenden Geraden \(\mathrm{A}_{1}\), \(\mathfrak{A}_{2}\) schneidet, wodurch man in der letzteren \(\mathfrak{A}_{2}\) einen Punct \(\mathfrak{a}_{2}\) findet, und so fährt man fort, bis man endlich durch einen bestimmten Punct \(\mathfrak{a}_{\mathrm{n}-1}\) in der Geraden \(\mathfrak{A}_{\mathrm{n}-1}\) einen Strahl \(\mathrm{a}_{\mathrm{n}-1}\) legt, welcher die zwei Geraden \(\mathrm{A}_{\mathrm{n}-1}\), \(\mathfrak{A}\) schneidet, wodurch man in der letzteren \(\mathfrak{A}\) einen zweiten Punct erhält, welcher \(\mathfrak{a}_{\mathrm{n}}\) heissen und als schiefe (oder gebrochene) Projection des ersten \(\mathfrak{a}\) angesehen werden mag. Ebenso sucht man zu irgend zwei anderen beliebigen Puncten \(\mathfrak{b}\), \(\mathfrak{c}\) der Geraden \(\mathfrak{A}\) zwei ihnen entsprechende Puncte \(\mathfrak{b}_{\mathrm{n}}\), \(\mathfrak{c}_{\mathrm{n}}\) in derselben, sieht sodann die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{\mathrm{n}}\), \(\mathfrak{b}_{\mathrm{n}}\), \(\mathfrak{c}_{\mathrm{n}}\) als entsprechende Puncte zweier auf einander liegenden projectivischen Geraden \(\mathfrak{A}\), \(\mathfrak{A}_{\mathrm{n}}\) an und sucht (\Go{or-I19-s17}{§ 17}) die vereinigten entsprechenden Punctepaare der letzteren, wodurch sofort die vorgelegte Aufgabe als gelöst zu betrachten ist. Die andere Aufgabe (links) ist dadurch offenbar zugleich gelöst. Wenn die Rangordnung der gegebenen Geraden, jede Abtheilung für sich genommen, nach Belieben gewählt werden darf, so ist die Zahl der Auflösungen, welche jede der vorgelegten Aufgaben im Allgemeinen zulässt, offenbar dieselbe, wie bei der obigen Aufgabe (\Go{or-I19-s25}{§ 25}, Note).

Den obigen Sätzen (2) und (3) entsprechen nachstehende Aufgaben:

\begin{Facing}
5) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Kant und irgend \(\mathrm{n}\) Kegelflächen zweiten Grades, welche den \(\mathrm{n}\) Winkeln desselben umschrieben sind, gegeben sind, so soll ein \(\mathrm{n}\)-Flach so beschrieben werden, dass seine Flächen nach der Reihe durch die Kanten jenes \(\mathrm{n}\)-Kants gehen, und seine Kanten nach der Ordnung in jenen Kegelflächen liegen.}“

\Across
5) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Seit und irgend \(\mathrm{n}\) Kegelschnitte, welche den Winkeln desselben eingeschrieben sind, gegeben sind, so soll ein \(\mathrm{n}\)-Eck so beschrieben werden, dass seine Ecken nach der Reihe in den Seiten jenes \(\mathrm{n}\)-Seits liegen, und seine Seiten nach der Ordnung jene Kegelschnitte berühren.}“

\end{Facing}

\begin{Facing}
6) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Kant und irgend \(\mathrm{n}\) Ebenen, welche nach der} \NFolio{S1}{402}\Sp{Reihe durch seine \(\mathrm{n}\) Ecken gehen, gegeben sind, so soll ein \(\mathrm{n}\)-Flach so beschrieben werden, dass seine Flächen nach der Reihe durch die Kanten jenes \(\mathrm{n}\)-Kants gehen, und seine Kanten nach der Ordnung in jenen Ebenen liegen.}“

\Across
6) „\Sp{Wenn im Raume ein beliebiges \(\mathrm{n}\)-Seit und irgend \(\mathrm{n}\) Puncte, welche nach der Reihe} \NFolioR{S1}{402}\Sp{in seinen Winkel-Ebenen liegen, gegeben sind, so soll ein \(\mathrm{n}\)-Eck so beschrieben werden, dass seine Ecken nach der Reihe in den Seiten jenes \(\mathrm{n}\)-Seits liegen, und seine Seiten nach der Ordnung durch jene Puncte gehen.}“

\end{Facing}

Die Lösung dieser Aufgaben (5 und 6) beruht auf denselben Eigenschaften, wie die der obigen Aufgabe (4), von welcher sie in gewissem Sinne besondere Fälle sind. Die zwei letzten Aufgaben (6) sind im Grunde genommen eine und dieselbe, auch wurde die eine davon schon früher (\Go{or-I19-s32}{§ 32}, Ende) mit anderen Worten ausgesprochen.

\SecKey{I19-s57}57. Ein sehr specieller Fall der vorhergehenden Hauptaufgabe (\Go{or-I19-s56}{§ 56}, \Go{or-I19-s4}{4}) ist in neuerer Zeit in einigen mathematischen Zeitschriften unter verschiedenen Gesichtspuncten aufgefasst und gelöst worden; dieser Fall kann hier unter allen seinen verschiedenen Aussagen nebst einigen Folgerungen mittelst projectivischer Eigenschaften auffallend leicht gelöst und klar dargestellt werden. Die erste Aussage dieses Falles, wenn man ihn nämlich aus der obigen Aufgabe ableitet, und zwar dadurch, dass daselbst die Zahl der gegebenen festen Geraden bei jeder Abtheilung auf \Sp{nur zwei} beschränkt wird, lautet, wie folgt:

\begin{Facing}
1) „\Sp{In irgend vier gegebenen Geraden \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\), wovon keine zwei in einer Ebene liegen, vier Puncte zu finden, in jeder einen, welche in einer Geraden liegen.}“

\Across
1) „\Sp{Durch irgend vier gegebene Gerade \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\), wovon keine zwei in einer Ebene liegen, vier Ebenen zu legen, durch jede eine, welche sich in einer Geraden schneiden.}“

\end{Facing}

Oder diese beiden Aufgaben lassen sich in folgende bekannte Aufgabe zusammenfassen:

2) „\Sp{Diejenigen Geraden zu finden, welche irgend vier gegebene Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), wovon keine zwei in einer Ebene liegen, schneiden.}“

\Sp{Auflösung.} Die obige Auflösung (\Go{or-I19-s56}{§ 56}, \Go{or-I19-s4}{4}) vereinfacht sich für den gegenwärtigen Fall, wie folgt: Durch eine der gegebenen vier Geraden, etwa durch \(\mathrm{A}\), lege man irgend drei Ebenen \(\alpha\), \(\beta\), \(\gamma\), welche die drei übrigen Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) beziehlich in den Puncten \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\); \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\), \(\mathfrak{b}_{3}\); \(\mathfrak{c}_{1}\), \(\mathfrak{c}_{2}\), \(\mathfrak{c}_{3}\) schneiden, wobei das Bild (\Go{or-fig-I19.53}{Fig. 53}) der Vorstellung behülflich sein mag, ziehe sodann die Strahlenpaare \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) und \(\mathfrak{a}_{2}\mathfrak{a}_{3}\), \(\mathfrak{b}_{1}\mathfrak{b}_{2}\) und \(\mathfrak{b}_{2}\mathfrak{b}_{3}\), \(\mathfrak{c}_{1}\mathfrak{c}_{2}\) und \(\mathfrak{c}_{2}\mathfrak{c}_{3}\), welche der Geraden \(\mathrm{A}\) in den Punctepaaren \(\mathfrak{a}\) und \(\mathfrak{a}_{4}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{4}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{4}\) begegnen, sehe diese als entsprechende Punctepaare \NFolio{S1}{403}zweier auf einander liegenden projectivischen Geraden \(\mathrm{A}\) und \(\mathrm{A}_{4}\) an, und suche sofort deren vereinigte entsprechende Puncte (\Go{or-I19-s17}{§ 17}), so kann endlich durch jeden dieser Puncte (und nur durch diese) eine Gerade gelegt werden, die der Aufgabe genügt, nämlich die Gerade, welche alsdann durch den einen oder anderen dieser Puncte so gelegt wird, dass sie irgend zwei der drei Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) schneidet, trifft auch die jedesmalige dritte und schneidet somit alle vier gegebenen Geraden. Es giebt demnach im Allgemeinen \Sp{zwei} Gerade, die der Aufgabe genügen; es kann aber auch \Sp{nur eine}, oder \Sp{gar keine} geben (\Go{or-I19-s16}{§ 16}, II).

\Figs{\OneFig{I19.53}{53}}
Die Richtigkeit dieser Auflösung fällt in die Augen. Nämlich vermöge der Strahlen \(\mathfrak{aa}_{2}\), \(\mathfrak{bb}_{2}\), \(\mathfrak{cc}_{2}\), \(\ldots\), welche durch die Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) des Ebenenbüschels \(\mathrm{A}\) bestimmt werden, und welche die drei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) schneiden, sind die Geraden \(\mathrm{A}\) und \(\mathrm{A}_{2}\) in Ansehung der Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) und \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\ldots\) projectivisch, und aus gleichen Gründen sind die Geraden \(\mathrm{A}_{2}\) und \(\mathrm{A}_{4}\) in Ansehung der Puncte \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\ldots\) und \(\mathfrak{a}_{4}\), \(\mathfrak{b}_{4}\), \(\mathfrak{c}_{4}\), \(\ldots\) projectivisch, folglich sind auch die Geraden \(\mathrm{A}\) und \(\mathrm{A}_{4}\) in Ansehung der Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) und \(\mathfrak{a}_{4}\), \(\mathfrak{b}_{4}\), \(\mathfrak{c}_{4}\), \(\ldots\) projectivisch, und es müssen bei ihren vereinigten entsprechenden Puncten nothwendigerweise auch die zugehörigen Strahlen auf einander fallen, die sodann jene Geraden sind, welche der Aufgabe genügen.

Die vorstehende Aufgabe (2) wurde von \Name{Gergonne} im XVII. Bd. S. 83 seiner \emph{Annales de Mathématiques} zur Lösung aufgestellt, und zwar mit der Forderung, dass die gesuchten Geraden in aller Strenge construirt werden sollen (construire rigoureusement la droite qui etc.), weil er vermuthlich die Constructionen bei den damals bekannten Auflösungen, welche mittelst Coordinaten oder durch Projection (Géométrie descriptive) ausgeführt waren, ungenügend fand. Ich habe darauf im Bd. II. S. 268 des \Sp{Journals für Mathematik}\Fn{Cf. S. 145 dieser Ausgabe.} eine Auflösung dieser Aufgabe bekannt gemacht, und fast gleichzeitig erschien auch in den genannten \emph{Annales} Bd. XVIII. S. 182 eine Auflösung derselben von \Name{Bobilier\Sic{83}} und \Name{Garbinsky}. Diese zwei Auflösungen stimmen jedoch in Einigem mit denen überein, welche \Name{Petit} und \Name{Brianchon} schon früher (im Bd. I. S. 434 der \emph{Corresp. sur l'Ecole Polyt.}) gegeben hatten, die mir aber erst später zu Gesichte kamen. Im erwähnten Journal Bd. V. S. 174 erschien ferner eine dritte Auflösung, die indessen vor den früheren wenig Vorzüge zu haben scheint, nur dass sie durch Hülfe der Coordinaten geführt ist. Die vorstehende Auflösung ist unstreitig unter allen hier genannten bei weitem die einfachste und bequemste und dürfte als solche wohl der \Name{Gergonne}'schen Forderung Genüge leisten.

Eine andere Aussage der obigen Aufgabe, unter welcher sie von \Name{Brianchon} und \Name{Petit} a. a. O. gelöst worden, ist folgende:

\NFolio{S1}{404}3) „\Sp{Die gegenseitigen Durchschnittspuncte eines gegebenen einfachen Hyperboloïds und einer gegebenen Geraden zu finden.}“

Werden irgend drei Gerade des Hyperboloïds, die zu einer Schaar gehören, als die vorgenannten (2) drei Geraden \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), und wird die gegebene Gerade, als die vorige Gerade \(\mathrm{A}\) angesehen, so sind alsdann die vereinigten entsprechenden Puncte der Geraden \(\mathrm{A}\), \(\mathrm{A}_{4}\) die hier zu findenden Durchschnittspuncte.

Dieselbe Aufgabe kann ferner auch in nachstehende Aussage eingekleidet werden:

4) „\Sp{Wenn irgend zwei einfache Hyperboloïde \(\mathrm{H}\), \(\mathrm{H}_{1}\) und irgend zwei Gerade \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), die in beiden Hyperboloïden, aber nicht in einer Ebene liegen, gegeben sind, so sollen die übrigen Geraden gefunden werden, welche die Hyperboloïde gemein haben.}“

Da die zwei gegebenen Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) nicht in einer Ebene liegen, so gehören sie in jedem Hyperboloïd zu einer Schaar Gerader (\Go{or-I19-s51}{§ 51}, IV); wird aus jeder dieser zwei Schaaren irgend eine dritte Gerade angenommen, und werden diese zwei neuen Geraden als die obigen (2) Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) angesehen, so werden offenbar diejenigen Geraden, welche die vier Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) schneiden, der gegenwärtigen Aufgabe genügen, so dass also die Hyperboloïde, ausser den gegebenen Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), im Allgemeinen noch zwei andere Gerade, etwa \(\mathrm{e}\), \(\mathrm{k}\) (\Go{or-I19-s17}{§ 17}), gemein haben, welche die ersten zwei schneiden, und also nicht mit ihnen aus einer Schaar sind. Dass die Hyperboloïde \(\mathrm{H}\), \(\mathrm{H}_{1}\) nicht mehr als zwei Gerade von jeder Schaar gemein haben können, ist einleuchtend, weil jedes von ihnen durch drei zu einer Schaar gehörige Gerade bestimmt wird (\Go{or-I19-s51}{§ 51}, IV). Hierdurch ist also zugleich der nachstehende Satz erwiesen.

5) „\Sp{Wenn zwei einfache Hyperboloïde irgend zwei Gerade \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), die nicht in einer Ebene liegen, gemein haben, so schneiden sie einander ausserdem im Allgemeinen in noch zwei anderen Geraden \(\mathrm{e}\), \(\mathrm{k}\), welche mit jenen zweien, in Bezug auf jedes Hyperboloïd, nicht aus einer Schaar sind; sie können aber auch einander ausserdem entweder \(\alpha\)) in (längs) einer anderen Geraden (\(\mathrm{ek}\)), die mit jenen zweien nicht aus einer Schaar ist, berühren, oder \(\beta\)) gar nicht treffen (2, Auflösung).}“

Im letzten Falle (\(\beta\)) kann man sagen, die Hyperboloïde schneiden einander ausserdem in zwei imaginären Geraden. Der zweite Fall (\(\alpha\)) giebt durch Umkehrung den folgenden besonderen Satz.

6) „\Sp{Wenn zwei einfache Hyperboloïde einander in einer Geraden (\(\mathrm{ek}\)) berühren, so schneiden sie einander nebstdem im Allgemeinen in zwei Geraden \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), welche in jedem Hyperboloïd zu einer Schaar gehören; oder sie können sich auch in} \NFolio{S1}{405}\Sp{einer zweiten Geraden (\(\mathrm{A}_{2}\mathrm{A}_{3}\)), die mit jener (\(\mathrm{ek}\)) in jedem Hyperboloïd nicht zu einer Schaar gehört, berühren, oder sich gar nicht weiter begegnen.}“

\SecKey{I19-s58}58. Der erfinderische \Name{Moebius} hat zuerst den Satz bekannt gemacht und bewiesen\Fn{Im \Sp{Journal für Mathematik} Bd. III. S. 273.}:

„\Sp{Dass es nämlich solche Paare (irregulärer) Tetraëder geben könne, wovon jedes dem anderen (um- oder) eingeschrieben ist, d. h. wovon die Ecken eines jeden in den Flächen des anderen, oder in deren Ebenen, liegen.}“

Die vorhergehenden Untersuchungen gewähren nicht nur eine anschauliche leichte Darstellung der Richtigkeit dieses Satzes, sondern sie gestatten auch eine deutliche Einsicht in den Spielraum seiner Möglichkeit unter gewissen gegebenen Bedingungen. Zu diesem Endzweck möge folgende Aufgabe aufgestellt und mit einigen Andeutungen über ihre Lösung begleitet werden.

„\Sp{Wenn ein beliebiges Tetraëder \(\mathrm{T}\) gegeben ist, ein anderes \(\tau\) zu beschreiben, dessen Ecken in den Flächen des ersten, oder in deren Ebenen, liegen, und dessen Flächen, oder deren Ebenen, durch die Ecken des ersten gehen, und zwar wenn zwei Ecken des zweiten Tetraëders \(\tau\) gegeben sind.}“

Ueber diese Aufgabe kann zuvörderst Folgendes bemerkt werden:

Es seien \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\) die Ecken des ersten Tetraëders \(\mathrm{T}\), und \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) die des zweiten \(\tau\). Man nehme an, die Ecken des zweiten sollen nach folgender Ordnung in den Flächen des ersten, oder in deren Ebenen, liegen:
\[\alpha\mathrm{BCD},\quad \beta\mathrm{ACD},\quad \gamma\mathrm{ABD},\quad \delta\mathrm{ABC},\tag*{I.}\]
wo z. B. \(\alpha\mathrm{BCD}\) heisst: die Ecke \(\alpha\) liege in der Ebene der Fläche \(\mathrm{BCD}\). Nach dieser Annahme bleibt nun noch die Rangordnung frei, nach welcher die Flächenebenen des zweiten Tetraëders \(\tau\) durch die Ecken des ersten \(\mathrm{T}\) gehen sollen; diese gestattet, nach der blossen Combination der Buchstaben, 24 verschiedene Fälle (\Go{or-I19-s25}{§ 25}, Note). Diese 24 Fälle sind in Hinsicht der Zahl der Auflösungen, die sie zulassen, wesentlich von einander unterschieden, und zerfallen in dieser Beziehung in drei Abtheilungen, wovon z. B. zur ersten Abtheilung folgende vier Fälle gehören:
\[\left\{\begin{array}{l} \begin{array}{lllll} 1. & \mathrm{A}\beta\gamma\delta, & \mathrm{B}\alpha\gamma\delta, & \mathrm{C}\alpha\beta\delta, & \mathrm{D}\alpha\beta\gamma \end{array}\quad (\mathrm{a}) \\ \left.\begin{array}{lllll} 2. & \mathrm{A}\alpha\beta\gamma, & \mathrm{B}\alpha\beta\delta, & \mathrm{C}\alpha\gamma\delta, & \mathrm{D}\beta\gamma\delta \\ 3. & \mathrm{A}\alpha\beta\delta, & \mathrm{B}\alpha\beta\gamma, & \mathrm{C}\beta\gamma\delta, & \mathrm{D}\alpha\gamma\delta \\ 4. & \mathrm{A}\alpha\gamma\delta, & \mathrm{B}\beta\gamma\delta, & \mathrm{C}\alpha\beta\gamma, & \mathrm{D}\alpha\beta\delta \end{array}\right\}\quad (\mathrm{b}) \end{array}\right.\tag*{II.}\]
welche, wie durch die Unterabtheilungen (a), (b) angedeutet wird, im \NFolio{S1}{406}Wesentlichen nur zweierlei Art sind. In jedem dieser vier Fälle kommen der vorgelegten Aufgabe unendlich viele Auflösungen zu (dagegen \Sp{scheint} bei den übrigen Fällen theils nur eine einzige, theils gar keine Auflösung möglich zu sein).

Als Beispiel soll nun der vorstehende Fall (1) hier näher betrachtet werden.

Es sei \(\mathrm{ABCD}\) (\Go{or-fig-I19.54}{Fig. 54}) das gegebene Tetraëder \(\mathrm{T}\), und etwa \(\alpha\), \(\gamma\) die zwei gegebenen Ecken des zweiten, zu beschreibenden Tetraëders \(\tau\). Da durch die drei gegebenen Puncte \(\mathrm{B}\), \(\alpha\), \(\gamma\) die Ebene \(\mathrm{B}\alpha\gamma\delta\) bestimmt ist, in welcher die Ecke \(\delta\) liegt (II, 1), und da letztere auch in der Flächenebene \(\mathrm{ABC}\) liegen muss (I), so ist ihr Ort auf die Durchschnittslinie \(\mathrm{B}\mathfrak{b}\) dieser zwei Ebenen beschränkt. Ebenso muss die andere, zu suchende Ecke \(\beta\) einerseits in der Ebene \(\mathrm{D}\alpha\gamma\) und andererseits in der Ebene \(\mathrm{ACD}\) liegen, so dass ihr Ort auf die Durchschnittslinie \(\mathrm{D}\mathfrak{d}\) dieser zwei Ebenen beschränkt ist. Da nun ferner von den zu findenden zwei Flächenebenen \(\mathrm{A}\beta\gamma\delta\), \(\mathrm{C}\alpha\beta\delta\) (II, 1) jede durch die zwei Ecken \(\beta\), \(\delta\) geht, so dass die Kante \(\beta\delta\) in ihrer Durchschnittslinie liegt, so kommt es folglich nur darauf an, durch die zwei gegebenen Geraden \(\mathrm{A}\gamma\), \(\mathrm{C}\alpha\) zwei Ebenen so zu legen, dass ihre Durchschnittslinie die zwei gegebenen Geraden \(\mathrm{B}\mathfrak{b}\), \(\mathrm{D}\mathfrak{d}\) schneidet, oder, was eben so viel ist, eine Gerade zu finden, welche die vier Geraden \(\mathrm{A}\gamma\mathfrak{a}\), \(\mathrm{B}\mathfrak{b}\), \(\mathrm{C}\alpha\mathfrak{c}\), \(\mathrm{D}\mathfrak{d}\) schneidet. Wird aber bemerkt, dass diese vier Geraden bereits von den drei Geraden \(\mathrm{AC}\), \(\mathrm{BD}\), \(\alpha\gamma\) geschnitten werden, so folgt, dass es von unendlich vielen Geraden geschehen kann, zu welchen diese drei gehören (\Go{or-I19-s51}{§ 51}), und zwar folgt, dass jede Gerade, welche irgend drei derselben schneidet, auch jedesmal der vierten begegnet. Daher sind auch unzählige Tetraëder \(\tau\) möglich, welche der vorgelegten Aufgabe genügen, und zwar dergestalt, dass z. B. jeder Punct in der Geraden \(\mathrm{B}\mathfrak{b}\) als die zu suchende Ecke \(\delta\) angenommen werden kann, wodurch sodann die andere Ecke \(\beta\) bestimmt und (nach \Go{or-I19-s51}{§ 51}, II) leicht zu finden ist (und zwar bei der hier zu Grunde gelegten Figur „\Sp{bloss durch Ziehen dreier Geraden zwischen gegebenen Puncten}“ gefunden wird). Oder es folgt daher, dass der Kante \(\beta\delta\) des zu beschreibenden Tetraëders, für alle ihre verschiedenen Lagen, in welchen sie der Aufgabe genügen kann, ein Spielraum frei steht, in welchem sie ein einfaches Hyperboloïd beschreibt (\Go{or-I19-s51}{§ 51}, IV), und dass dabei die zwei Ecken \(\beta\), \(\delta\) die ihnen zukommenden Ortslinien \(\mathrm{D}\mathfrak{d}\), \(\mathrm{B}\mathfrak{b}\) projectivisch theilen.

\Figs{\OneFig{I19.54}{54}}
Aus dieser Auflösung ergiebt sich somit zugleich der folgende Satz.

„\Sp{Wenn ein beliebiges Tetraëder \(\mathrm{T}\) und irgend zwei Puncte \(\alpha\), \(\gamma\), welche in zwei Flächenebenen desselben liegen, gegeben sind, so giebt es unzählige andere Tetraëder \(\tau\), welche jenem nach der obigen Art (II, 1) zugleich um- und eingeschrieben sind, und wovon jedes jene zwei Puncte zu Eckpuncten hat:} \NFolio{S1}{407}\Sp{der Ort ihrer übrigen Eckpuncte \(\beta\), \(\delta\) ist auf zwei bestimmte Gerade \(\mathrm{D}\mathfrak{d}\), \(\mathrm{B}\mathfrak{b}\) beschränkt, und zwar dergestalt, dass diese Geraden in Ansehung der zusammengehörigen Punctepaare projectivisch sind, und dass folglich der Ort der diese Eckpuncte verbindenden Kante \(\beta\delta\) ein einfaches Hyperboloïd ist.}“

Es mag noch bemerkt werden, dass bei den drei übrigen Fällen (II, b) ähnliche Auflösungen stattfinden, wie die vorstehende, und dass aus ihnen gleiche Resultate folgen\Fn{Es wäre wohl zu wünschen, dass sich Jemand die Mühe gäbe, die obige Aufgabe vollständig zu erörtern, d. h. das Eigenthümliche aller möglichen Fälle derselben in's Klare brächte und die dabei stattfindenden Umstände erforschte. Die vorstehende Auflösung zeigt, wie diesem Gegenstande durch projectivische Eigenschaften beizukommen sei. Bei meiner flüchtigen Untersuchung fand ich unter anderen noch: „\Sp{Dass, wenn zwei Tetraëder \(\mathrm{T}\), \(\tau\) nach einer der obigen drei Arten (II, b) einander umschrieben sind, sie alsdann ausserdem solche gegenseitige Beziehung haben, dass jedes Paar gegenüberliegender Kanten des einen Tetraëders mit einem bestimmten Paar gegenüberliegender Kanten des anderen in einem einfachen Hyperboloïd liegt}“ u. s. w. Bei der Lösung der übrigen 20 Fälle der obigen Aufgabe (die ausser den 4 erwähnten (II) anscheinend stattfinden können) dürfte die frühere Aufgabe (\Go{or-I19-s57}{§ 57}, \Go{or-I19-s2}{2}) behülflich sein. Werden solche Auflösungen, wo das zu beschreibende Tetraëder \(\tau\) in einen Grenzfall, d. i. in eine Gerade übergeht, mit gezählt, so möchten wohl bei jedem der 20 Fälle zwei Auflösungen stattfinden; so vertrat z. B. beim oben betrachteten Falle (II, 1) jede der drei Geraden \(\mathrm{AC}\), \(\mathrm{BD}\), \(\alpha\gamma\) einen solchen Grenzfall. \NPar Bei der obigen Aufgabe könnten ferner auch anstatt der zwei Eckpuncte \(\alpha\), \(\gamma\) entweder zwei Flächenebenen oder eine Flächenebene und eine Ecke des zu beschreibenden Tetraëders als gegeben angenommen werden. Uebrigens sind alle diese Aufgaben nur die einfachsten Fälle von anderen ausgedehnteren Aufgaben, die sich ähnlicherweise durch projectivische Eigenschaften lösen lassen, wie jene in \Go{or-I19-s56}{§ 56}.}.

\ShortRule
\Head{\HeadMark{I19-h2154}{Allgemeine Anmerkung. Ueber Abhängigkeit einiger Systeme verschiedenartiger Figuren von einander}Allgemeine Anmerkung.\NL Ueber Abhängigkeit einiger Systeme verschiedenartiger Figuren von einander.}
\SecKey{I19-s59}59. Das einfache Hyperboloïd giebt, vermöge der ihm zukommenden Eigenschaften und namentlich vermöge seiner doppelten Erzeugung durch projectivische Gebilde, ein Mittel an die Hand, die gegenseitige Abhängigkeit gewisser Systeme verschiedenartiger Figuren von einander klar darzuthun, die Uebertragung der Eigenschaften jedes Systems auf alle übrigen leicht zu bewerkstelligen, und zugleich auch jedes System in jedes andere zu verwandeln. Dieser Gegenstand gehört eigentlich dem zweiten Abschnitte an (weil dieser das Aufeinanderbeziehen der Ebenen und der Strahlbüschel im Raume enthalten wird), wo er (so wie im vierten und fünften Abschnitte) \NFolio{S1}{408}seine vollständige Erörterung finden wird; wegen seiner nahen Verwandtschaft mit dem eben Abgehandelten glaubte ich jedoch, ihn schon hier kurz berühren zu müssen.

I. Bei den vorhergehenden Untersuchungen wurde eine Gerade \(\mathrm{A}\) im Raume auf doppelte Weise, d. h. in Hinsicht zweier Gebilde betrachtet, nämlich entweder als eigentliche Gerade \(\mathrm{A}\) (d. i. als eine unendliche Menge Puncte enthaltend), oder als Ebenenbüschel \(\mathrm{A}\) (d. i. als Axe des Ebenenbüschels). In dieser doppelten Hinsicht steht daher eine Gerade \(\mathrm{A}\) mit allen Puncten und allen Ebenen im Raume in folgender Beziehung:

\begin{Facing}
\Center{Als Ebenenbüschel \(\mathrm{A}\)}
„\Sp{Jeder Punct liegt in irgend einer seiner Ebenen;}“

\Across
\Center{Als Gerade \(\mathrm{A}\)}
„\Sp{Jede Ebene geht durch irgend einen ihrer Puncte;}“

\end{Facing}

\Center{Oder:}
\begin{Facing}
„\Sp{Sie (die Axe \(\mathrm{A}\)) bestimmt mit jedem Punct (der nicht in ihr liegt) eine Ebene.}“

\Across
„\Sp{Sie bestimmt mit jeder Ebene (in der sie nicht liegt) einen Punct.}“

\end{Facing}

Werden nach dieser zweifachen Hinsicht zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume zugleich betrachtet, und zwar mit Beziehung aufeinander, so sind dabei folgende wesentliche Umstände zu bemerken:

\begin{Facing}
„\Sp{Jede Ebene des einen Ebenenbüschels schneidet den anderen Ebenenbüschel in einem ebenen Strahlbüschel; die gesammten Strahlen aller dieser Strahlbüschel, oder die gesammten Strahlen, in welchen die Ebenen beider Ebenenbüschel einander paarweise schneiden, erfüllen einfach den ganzen Raum, d. h. durch jeden Punct des Raumes (der nicht in einer der zwei Axen liegt) geht irgend einer von diesen Strahlen, aber nur ein einziger; so dass also jede beliebige Ebene sich mit irgend zwei Ebenen der zwei Ebenenbüschel in einem solchen Strahle schneidet.}“

\Across
„\Sp{Jeder Punct der einen Geraden bestimmt mit den Puncten der anderen Geraden einen ebenen Strahlbüschel; die gesammten Strahlen aller dieser Strahlbüschel, oder die gesammten Strahlen, welche die Puncte beider Geraden, paarweise genommen, mit einander bestimmen, erfüllen einfach den ganzen Raum, und zwar liegt in jeder Ebene (die durch keine der zwei Geraden geht) irgend einer von diesen Strahlen, aber nur ein einziger; so dass also jeder beliebige Punct mit irgend zwei Puncten der zwei Geraden in einem solchen Strahle liegt.}“

\end{Facing}

Von diesen Strahlen, welche auf die eben angegebene Weise durch zwei Ebenenbüschel oder durch zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume bestimmt \NFolio{S1}{409}werden, weiss man nun aus früheren Untersuchungen (\Go{or-I19-s51}{§ 51}), dass jedesmal die Schaar derjenigen unter ihnen, die irgend einer beliebigen dritten Geraden \(\mathrm{A}_{2}\) begegnen, einem einfachen Hyperboloïd angehört, und dass einerseits die Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in Ansehung der Ebenenpaare, welche die Strahlen dieser Schaar zu Durchschnittslinien haben, und andererseits die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in Ansehung der Punctepaare, in welchen sie von den Strahlen dieser Schaar getroffen werden, projectivisch sind, u. s. w. Mit Rücksicht auf alle diese Umstände lassen sich nachstehende interessante Betrachtungen leicht bewerkstelligen.

II. Bringt man mit den zwei Doppelgebilden \(\mathrm{A}\), \(\mathrm{A}_{1}\) irgend zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\) in Verbindung, so können die letzteren, mittelst der durch die ersteren bestimmten Strahlen (I), auf eigenthümliche Weise auf einander bezogen werden. Um bei dieser Untersuchung der Vorstellung zu Hülfe zu kommen, stelle (etwa in \Go{or-fig-I19.55}{Fig. 55}) das Papier die Ebene \(\varepsilon\) dar, wo nämlich alle \Sp{nicht punctirten} Linien in dieser Ebene liegen. Es sei die Gerade \(\mathrm{ee}_{1}\) die Durchschnittslinie der Ebenen \(\varepsilon\), \(\varepsilon_{1}\), und \(\mathfrak{r}\) und \(\mathfrak{s}\), \(\mathfrak{z}_{1}\) und \(\mathfrak{y}_{1}\) seien die Puncte, in welchen die Geraden oder Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) von den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) getroffen werden, so dass also
\[\mathfrak{rs}=\mathrm{x}\text{ und }\mathfrak{z}_{1}\mathfrak{y}_{1}=\mathrm{t}_{1}\]
diejenigen zwei Strahlen des genannten, durch die Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) bestimmten Strahlsystems (I) sind, welche in den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) liegen. Ferner seien \(\mathfrak{t}\), \(\mathfrak{x}_{1}\) die Puncte, in welchen die Strahlen \(\mathrm{t}_{1}\), \(\mathrm{x}\) den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) begegnen, und welche mit den vorgenannten Puncten die Geraden
\[\begin{array}{ll} \mathfrak{tr}=\mathrm{y}, & \mathfrak{x}_{1}\mathfrak{z}_{1}=\mathrm{s}_{1} \\ \mathfrak{ts}=\mathrm{z}, & \mathfrak{x}_{1}\mathfrak{y}_{1}=\mathrm{r}_{1} \end{array}\]
bestimmen. Hat man alle diese Elemente genau fixirt, so lassen sich weiter folgende Eigenschaften angeben:

\Figs{\OneFig{I19.55}{55}}
1) Die zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\) werden mittelst des genannten Strahlsystems dergestalt auf einander bezogen, dass im Allgemeinen jedem Punct der einen Ebene ein bestimmter Punct in der anderen Ebene entspricht, d. h. durch jeden beliebigen Punct \(\mathfrak{a}\) in \(\varepsilon\) geht ein einziger bestimmter Strahl \(\mathrm{a}\), der die Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneidet in \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), und der die \(\varepsilon_{1}\) in irgend einem bestimmten Puncte \(\mathfrak{a}_{1}\) trifft, welcher der „\Sp{entsprechende}“ jenes Punctes, oder dessen „\Sp{schiefe Projection}“, heissen soll. Von dieser bestimmten Beziehung machen nur folgende Puncte eine wesentliche Ausnahme.

Da nämlich allen Puncten \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{x}\), \(\ldots\) der Ebene \(\varepsilon\), welche in dem vorhin erwähnten Strahle \(\mathrm{x}\) liegen, offenbar dieser Strahl gemeinschaftlich zugehört, so wird folglich der einzige Punct \(\mathfrak{x}_{1}\), in welchem derselbe die Ebene \(\varepsilon_{1}\) trifft, allen jenen Puncten zugleich entsprechen. Und da ferner alle Strahlen, welche von dem Puncte \(\mathfrak{y}_{1}\) der Ebene \(\varepsilon_{1}\) ausgehen, in der Ebene \NFolio{S1}{410}\(\mathfrak{y}_{1}\mathrm{A}\) liegen und in dieser einen ebenen Strahlbüschel \(\mathfrak{y}_{1}\) bilden (I), so werden sie nothwendiger Weise die Ebene \(\varepsilon\) längs der Geraden \(\mathrm{y}\), d. h. längs der Durchschnittslinie der Ebenen \(\mathfrak{y}_{1}\mathrm{A}\) und \(\varepsilon\), treffen, so dass folglich allen Puncten \(\mathfrak{r}\), \(\mathfrak{t}\), \(\mathfrak{y}\), \(\ldots\) dieser Geraden \(\mathrm{y}\) in \(\varepsilon\) der einzige Punct \(\mathfrak{y}_{1}\) in \(\varepsilon_{1}\) entspricht. Ebenso haben alle Puncte \(\mathfrak{s}\), \(\mathfrak{t}\), \(\mathfrak{z}\), \(\ldots\) der Geraden \(\mathrm{z}\) in \(\varepsilon\) den Punct \(\mathfrak{z}_{1}\) zu ihrem gemeinschaftlich entsprechenden Puncte in \(\varepsilon_{1}\). Aus gleichen Gründen entsprechen ähnlicherweise den sämmtlichen Puncten der drei Geraden \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) in der Ebene \(\varepsilon_{1}\) die drei einzelnen Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) in der Ebene \(\varepsilon\). Diese besondere Eigenschaft der Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) und \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) hat auf die nachfolgenden Resultate grossen Einfluss, so dass die meisten sich mehr oder weniger auf dieselben beziehen, daher mögen die Dreiecke \(\mathfrak{rst}\), \(\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}\) unter dem Namen „\Sp{Hauptdreiecke}“ der Ebenen \(\varepsilon\), \(\varepsilon_{1}\) festgehalten werden. Die Hauptdreiecke haben nach den eben bemerkten Eigenschaften solche gegenseitige Beziehung, dass die sämmtlichen Puncte der Seiten (\(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) oder \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\)) eines jeden den einzelnen Eckpuncten (\(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) oder \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\)) des anderen entsprechen.

Endlich mag auch noch bemerkt werden, dass jeder Punct in der Durchschnittslinie \(\mathrm{ee}_{1}\) der Ebenen \(\varepsilon\), \(\varepsilon_{1}\) sich selbst entspricht, oder mit seinem entsprechenden vereinigt ist, weil offenbar der einem solchen Puncte zugehörige Projectionsstrahl beide Ebenen in demselben zugleich trifft.

Wie zu irgend einem gegebenen Punct in der einen Ebene der entsprechende in der anderen Ebene gefunden wird, ist leicht zu sehen, nämlich, wenn etwa \(\mathfrak{a}\) in \(\varepsilon\) der gegebene Punct ist, so wird der zugehörige Projectionsstrahl \(\mathrm{a}\) offenbar dadurch gefunden, dass man die Ebenen \(\mathfrak{a}\mathrm{A}\), \(\mathfrak{a}\mathrm{A}_{1}\) legt, deren Durchschnittslinie er sein muss (I), und sodann wird dieser Strahl \(\mathrm{a}\) der Ebene \(\varepsilon_{1}\) in dem gesuchten entsprechenden Puncte \(\mathfrak{a}_{1}\) begegnen. Der Punct \(\mathfrak{a}_{1}\) kann daher auch bloss durch Ziehen zweier Paar Gerader in den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) gefunden werden; denn zieht man aus dem gegebenen Punct \(\mathfrak{a}\) durch den Punct \(\mathfrak{r}\) die Gerade \(\mathfrak{arp}\), welche die Durchschnittslinie \(\mathrm{ee}_{1}\) in dem Puncte \(\mathfrak{pp}_{1}\) trifft, und zieht sodann in \(\varepsilon_{1}\) die Gerade \(\mathfrak{z}_{1}\mathfrak{p}_{1}\), so muss in dieser der gesuchte Punct \(\mathfrak{a}_{1}\) liegen; und da ähnlicherweise durch die Gerade \(\mathfrak{asq}\) in \(\varepsilon\) eine Gerade \(\mathfrak{y}_{1}\mathfrak{q}_{1}\) in \(\varepsilon_{1}\) bestimmt wird, in welcher ebenfalls der Punct \(\mathfrak{a}_{1}\) liegen muss, so ist der letztere der Durchschnittspunct der zwei Geraden \(\mathfrak{z}_{1}\mathfrak{p}_{1}\), \(\mathfrak{y}_{1}\mathfrak{q}_{1}\).

2) Es ist nun weiter anzugeben, welche Beziehung irgend zwei entsprechende Figuren in den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) zu einander haben, und nach welchen Gesetzen ihre Eigenschaften von einander abhängen; und zwar entsteht zunächst die Frage, welche Figur einer Geraden, und sodann, welche Figur irgend einer bestimmten krummen Linie entspreche? Die Antworten hierauf ergeben sich aus dem Vorhergehenden fast unmittelbar, nämlich wie folgt:

\NFolio{S1}{411}a) Einer beliebigen Geraden in einer der zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\), z. B. der Geraden \(\mathrm{l}\) in \(\varepsilon\), entspricht offenbar in der anderen Ebene \(\varepsilon_{1}\) irgend ein Kegelschnitt [\(\mathrm{l}_{1}\)]; denn alle Projectionsstrahlen, welche jene Gerade treffen oder ihre sämmtlichen Puncte auf die Ebene \(\varepsilon_{1}\) projiciren, liegen in einem einfachen Hyperboloïd (I), welches die Ebene \(\varepsilon_{1}\) in dem genannten Kegelschnitte schneidet (\Go{or-I19-s51}{§ 51}, IV, 4). Da die Gerade \(\mathrm{l}\) die Seiten \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) des Hauptdreiecks in den Puncten \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) schneidet, so geht folglich, vermöge dieser Puncte, der Kegelschnitt [\(\mathrm{l}_{1}\)] durch die drei Puncte \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) (1), so dass er also dem Hauptdreieck \(\mathfrak{x}_{1}\mathfrak{y}_{1}\mathfrak{z}_{1}\) umschrieben ist. Ferner geht der Kegelschnitt auch durch den nämlichen Punct \(\mathfrak{ee}_{1}\), in welchem die Gerade \(\mathrm{l}\) der Durchschnittslinie \(\mathrm{ee}_{1}\) begegnet (1). Natürlicherweise muss auch umgekehrt jedem beliebigen, dem Hauptdreieck \(\mathfrak{x}_{1}\mathfrak{y}_{1}\mathfrak{z}_{1}\) umschriebenen Kegelschnitt [\(\mathrm{l}_{1}\)] irgend eine Gerade \(\mathrm{l}\) in \(\varepsilon\) entsprechen; dieses folgt auch in der That daraus, dass alle Projectionsstrahlen eines solchen Kegelschnitts (d. h. alle Strahlen, die durch seine sämmtlichen Puncte gehen), (zufolge \Go{or-I19-s51}{§ 51}, IV, 9, a), ebenfalls in einem einfachen Hyperboloïd liegen, und da dasselbe von der Ebene \(\varepsilon\) offenbar in dem Strahle \(\mathrm{x}\) (der dem Puncte \(\mathfrak{x}_{1}\) zugehört) geschnitten wird, so muss es von ihr noch in irgend einer anderen Geraden \(\mathrm{l}\) geschnitten werden (\Go{or-I19-s51}{§ 51}, IV, 3), welche dem gegebenen Kegelschnitte [\(\mathrm{l}_{1}\)] entspricht.

Es ist klar, dass alles, was hier von der Ebene \(\varepsilon_{1}\) gesagt worden, auch umgekehrt in entsprechendem Sinne von der Ebene \(\varepsilon\) gilt.

In dem, was über die Gerade \(\mathrm{l}\) gesagt worden, findet nur dann eine wesentliche Ausnahme oder ein besonderer Fall statt, wenn diese Gerade durch einen der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht; nämlich alsdann entspricht ihr in der Ebene \(\varepsilon_{1}\) ebenfalls eine Gerade \(\mathrm{l}_{1}\), welche beziehlich durch einen der drei Puncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) geht. Denn geht z. B. die Gerade \(\mathrm{l}\) durch den Punct \(\mathfrak{r}\), wie etwa \(\mathfrak{arp}\), so liegen offenbar alle ihr (oder ihren sämmtlichen Puncten) zugehörigen Projectionsstrahlen in der Ebene \(\mathrm{lA}\) oder \(\mathfrak{p}\mathrm{A}\), und daher muss ihr nothwendigerweise diejenige Gerade \(\mathrm{l}_{1}\) entsprechen, in welcher jene Ebene die Ebene \(\varepsilon_{1}\) schneidet, und welche also durch den Punct \(\mathfrak{z}_{1}\) geht (also die Gerade \(\mathfrak{p}_{1}\mathfrak{a}_{1}\mathfrak{z}_{1}\)); und zwar müssen die Geraden \(\mathrm{l}\), \(\mathrm{l}_{1}\) perspectivisch sein, und namentlich den Punct, in welchem die Axe \(\mathrm{A}_{1}\) von jener Ebene \(\mathrm{lA}\) getroffen wird, zum Projectionspunct haben (I) und einander in der Durchschnittslinie \(\mathrm{ee}_{1}\) schneiden (im Puncte \(\mathfrak{pp}_{1}\)). Aehnliches findet statt, wenn die Gerade \(\mathrm{l}\) durch den Punct \(\mathfrak{s}\) geht. Geht sie aber durch den Punct \(\mathfrak{t}\), so liegt sie zwar nicht mehr mit der Geraden \(\mathrm{l}_{1}\), die dann durch den Punct \(\mathfrak{x}_{1}\) geht, in einer Ebene, sondern in diesem Falle liegen sie in einem einfachen Hyperboloïd, welches die Ebene \(\varepsilon\) in den Geraden \(\mathrm{l}\) und \(\mathrm{x}\), und die Ebene \(\varepsilon_{1}\) in den Geraden \(\mathrm{l}_{1}\) und \(\mathrm{t}_{1}\) schneidet; denn da die Gerade \(\mathrm{l}\) durch den Punct \(\mathfrak{t}\) geht, so ist allemal \(\mathrm{t}_{1}\) ein Projectionsstrahl derselben, und dann muss die Ebene \(\varepsilon_{1}\) das genannte Hyperboloïd \NFolio{S1}{412}noch in einer anderen Geraden \(\mathrm{l}_{1}\) schneiden, welche nothwendigerweise durch den Punct \(\mathfrak{x}_{1}\) geht, weil \(\mathrm{x}\) jedesmal Projectionsstrahl der Geraden \(\mathrm{l}\) ist\Fn{Gehen die Geraden \(\mathrm{l}\), \(\mathrm{l}_{1}\) durch die Puncte \(\mathfrak{r}\) und \(\mathfrak{z}_{1}\), oder \(\mathfrak{s}\) und \(\mathfrak{y}_{1}\), so sind sie in \Sp{zwei} bestimmten Lagen \Sp{projectivisch ähnlich}, gehen sie aber durch die Puncte \(\mathfrak{t}\) und \(\mathfrak{x}_{1}\), so findet dieses nur in \Sp{einer} Lage statt.}.

Es giebt demnach in den zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\) drei Paar Strahlbüschel, nämlich \(\mathfrak{r}\) und \(\mathfrak{z}_{1}\), \(\mathfrak{s}\) und \(\mathfrak{y}_{1}\), \(\mathfrak{t}\) und \(\mathfrak{x}_{1}\), deren Strahlen, als Gerade \(\mathrm{l}\) und \(\mathrm{l}_{1}\) betrachtet, einander paarweise entsprechen, und welche, wie leicht zu sehen, in Ansehung dieser Strahlenpaare projectivisch sind, und zwar liegen sowohl \(\mathfrak{r}\) und \(\mathfrak{z}_{1}\), als \(\mathfrak{s}\) und \(\mathfrak{y}_{1}\) perspectivisch, weil sie die Durchschnitte der Ebenen \(\varepsilon\), \(\varepsilon_{1}\) und der Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) sind, oder weil ihre entsprechenden Strahlen (wie \(\mathfrak{rp}\), \(\mathfrak{z}_{1}\mathfrak{p}_{1}\)) sich in der Geraden \(\mathrm{ee}_{1}\) schneiden.

Demnach hat man fürs erste das folgende Gesetz:

„\Sp{Den gesammten Geraden in einer der zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\), ausgenommen die Strahlen der drei Strahlbüschel (\(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\)) oder (\(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\)), deren Mittelpuncte die Spitzen des Hauptdreiecks sind, entsprechen in der anderen Ebene die gesammten Kegelschnitte, welche dem Hauptdreieck umschrieben werden können, und auch umgekehrt.}“ Und ferner: „\Sp{Die Geraden, welche Strahlen der genannten Strahlbüschel sind, entsprechen einander paarweise, nämlich es entsprechen sich die Strahlen der Strahlbüschel \(\mathfrak{r}\) und \(\mathfrak{z}_{1}\), \(\mathfrak{s}\) und \(\mathfrak{y}_{1}\), \(\mathfrak{t}\) und \(\mathfrak{x}_{1}\), und es sind diese Strahlbüschel in Ansehung ihrer entsprechenden Strahlenpaare projectivisch}, und zwar sind die zwei ersten Strahlbüschelpaare perspectivisch, so dass jedes Paar die Durchschnittslinie \(\mathrm{ee}_{1}\) zum perspectivischen Durchschnitt hat, wogegen vom dritten Paar (\(\mathfrak{t}\) und \(\mathfrak{x}_{1}\)) zwei entsprechende Strahlen in dieser Linie vereinigt sind; auch sind ferner je zwei entsprechende Strahlen von \(\mathfrak{r}\) und \(\mathfrak{z}_{1}\) oder \(\mathfrak{s}\) und \(\mathfrak{y}_{1}\) perspectivisch, und ihr Projectionspunct liegt in der Axe \(\mathrm{A}_{1}\) oder \(\mathrm{A}\); dagegen erzeugen je zwei entsprechende Strahlen von \(\mathfrak{t}\) und \(\mathfrak{x}_{1}\), ein einfaches Hyperboloïd, und die Hyperboloïde dieser Schaar haben die vier Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{x}\), \(\mathrm{t}_{1}\) gemein.“

b) Ein eigenthümlicher Fall, der zwar, wie man sehen wird, schon in dem vorstehenden Gesetz mit inbegriffen ist, verdient wegen seines Einflusses auf spätere Resultate hier noch näher erörtert zu werden. Es kann nämlich gefragt werden, welches in jeder der zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\) der Ort derjenigen Puncte sei, deren entsprechende in der anderen Ebene unendlich entfernt liegen? Diese Frage lässt sich folgendermassen leicht beantworten:

Alle Projectionsstrahlen, welche nach den unendlich entfernten Puncten einer der zwei Ebenen, z. B. der Ebene \(\varepsilon\), gerichtet sind, sind nothwendigerweise mit ihr parallel, und liegen folglich in einem \Sp{hyperbolischen} \NFolio{S1}{413}\Sp{Paraboloïd} (\Go{or-I19-s52}{§ 52}, I, 2, e), welches von der Ebene \(\varepsilon_{1}\) in einem Kegelschnitt, und zwar im Allgemeinen in einer Hyperbel geschnitten wird. Dieser Kegelschnitt, der durch [\(\mathrm{Q}_{1}\)] bezeichnet werden mag, geht offenbar durch die drei Puncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\), weil durch jeden dieser Puncte ein der Ebene \(\varepsilon\) paralleler Projectionsstrahl geht (denn auch der Strahl \(\mathrm{x}\), welcher durch den Punct \(\mathfrak{x}_{1}\) geht, ist als dieser Ebene parallel anzusehen). Auch folgt, dass eine Asymptote des Kegelschnitts [\(\mathrm{Q}_{1}\)], oder im Fall er eine Parabel ist, dass seine Axe der Durchschnittslinie \(\mathrm{ee}_{1}\) parallel sei, weil nämlich \(\varepsilon\) eine Asymptotenebene des Paraboloïds ist (\Go{or-I19-s52}{§ 52}). (Aus gleichen Gründen folgt, dass die andere Asymptotenebene\Sic{84} derjenigen Geraden parallel ist, in welcher die Ebene \(\varepsilon_{1}\) von derjenigen Ebene geschnitten wird, die durch \(\mathrm{A}\) oder \(\mathrm{A}_{1}\) geht und mit \(\mathrm{A}_{1}\) oder \(\mathrm{A}\) parallel ist.)

Da nun aber jedem, dem Hauptdreieck \(\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}\) in \(\varepsilon_{1}\) umschriebenen Kegelschnitt irgend eine Gerade in \(\varepsilon\) entspricht (a), so sind demnach alle unendlich entfernten Puncte der Ebene \(\varepsilon\) als in einer Geraden \(\mathrm{Q}\) liegend anzusehen\Fn{Dieses ist in der Perspectivlehre ein bekannter alter Satz; im zweiten Abschnitt wird er einfacher und klarer dargestellt werden.}, welcher nämlich jener Kegelschnitt [\(\mathrm{Q}_{1}\)] entspricht. Aehnlicherweise muss den unendlich entfernten Puncten der Ebene \(\varepsilon_{1}\), oder ihrer unendlich entfernten Geraden, welche \(\mathrm{R}_{1}\) heissen mag, ein \Sp{bestimmter} Kegelschnitt [\(\mathrm{R}\)] in \(\varepsilon\) entsprechen, welcher dem Hauptdreieck \(\mathfrak{rst}\) umschrieben ist, u. s. w. Wenn insbesondere einer der zwei Kegelschnitte [\(\mathrm{R}\)], [\(\mathrm{Q}_{1}\)] eine Parabel ist, so ist es der andere ebenfalls, was leicht nachzuweisen ist; u. s. w.

Also folgt:

„\Sp{Den unendlich entfernten Puncten jeder der beiden Ebenen \(\varepsilon\), \(\varepsilon_{1}\) entspricht ein bestimmter Kegelschnitt [\(\mathrm{Q}_{1}\)] oder [\(\mathrm{R}\)] in der anderen Ebene, welcher dem Hauptdreieck umschrieben ist, so dass also jene Puncte als in einer Geraden \(\mathrm{Q}\) oder \(\mathrm{R}_{1}\) liegend angesehen werden müssen; von jedem der zwei Kegelschnitte, die im Allgemeinen Hyperbeln sind}\Fn{Die unendlich entfernten Puncte dieser Hyperbeln entsprechen einander.}, \Sp{ist eine Asymptote der Durchschnittslinie \(\mathrm{ee}_{1}\) parallel; ist einer derselben eine Parabel, so ist es auch der andere, und dann sind ihre Axen der Linie \(\mathrm{ee}_{1}\) parallel.}“

c) Ueber die vorstehenden Resultate (a, b) sind noch folgende nähere Umstände anzugeben: Wenn nämlich der Geraden \(\mathrm{l}\), wie sie in \Go{or-fig-I19.55}{Fig. 55} gezeichnet vorliegt, der Kegelschnitt [\(\mathrm{l}_{1}\)] entspricht, so wird jedem Kegelschnitt der sie berührt und zugleich dem Hauptdreieck \(\mathfrak{rst}\) umschrieben ist, z. B. dem Kegelschnitt, der sie in \(\mathfrak{a}\) berührt und der durch [\(\mathrm{T}\)] bezeichnet werden mag, eine solche Gerade \(\mathrm{T}_{1}\) in \(\varepsilon_{1}\) entsprechen, welche den Kegelschnitt [\(\mathrm{l}_{1}\)] in demjenigen Puncte \(\mathfrak{a}_{1}\) berührt, der jenem erstgenannten \NFolio{S1}{414}Puncte \(\mathfrak{a}\) entspricht; denn da \(\mathrm{l}\) und \([\mathrm{T}]\) nur den einzigen Punct \(\mathfrak{a}\) gemein haben, und da jedem Punct in \(\varepsilon\) im Allgemeinen nur ein einziger Punct in \(\varepsilon_{1}\) entspricht, so können folglich auch \([\mathrm{l}_{1}]\) und \(\mathrm{T}_{1}\) nicht mehr als einen Punct gemein haben.

Da ferner die Strahlen \(\mathfrak{ra}\) und \(\mathfrak{z}_{1}\mathfrak{a}_{1}\) einander entsprechen, und da den Puncten der Geraden \(\mathfrak{ts} = \mathrm{z}\) einer und derselbe Punct \(\mathfrak{z}_{1}\) entspricht, so sieht man, dass, wenn der Strahl \(\mathfrak{ra}\) sich um \(\mathfrak{r}\) dreht, bis \(\mathfrak{a}\) in den Strahl \(\mathfrak{ts}\) gelangt, dann der Punct \(\mathfrak{a}_{1}\) sich nach \(\mathfrak{z}_{1}\) bewegen wird, bis er sich zuletzt mit ihm vereinigt, so dass alsdann dieser Strahl den Kegelschnitt \([\mathrm{l}_{1}]\) in \(\mathfrak{z}_{1}\) berührt. Ebenso wird die Tangente, welche den Kegelschnitt \([\mathrm{l}_{1}]\) in \(\mathfrak{y}_{1}\) berührt, durch den Strahl bestimmt und gefunden, welcher von \(\mathfrak{s}\) nach dem Schnittpunct der Geraden \(\mathrm{l}\) und \(\mathfrak{rt}\) hingeht. Und ebenso ist die Tangente im Puncte \(\mathfrak{x}_{1}\) derjenige Strahl, welcher dem Strahle \(\mathfrak{tx}\) entspricht. Also:

„\Sp{Wenn in den zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\) irgend eine Gerade und der ihr entsprechende Kegelschnitt, z. B. die Gerade \(\mathrm{l}\) in \(\varepsilon\) und der Kegelschnitt \([\mathrm{l}_{1}]\) in \(\varepsilon_{1}\), gegeben sind, so entspricht jeder beliebigen Tangente \(\mathrm{T}_{1}\) des Kegelschnitts ein bestimmter Kegelschnitt \([\mathrm{T}]\) in der anderen Ebene, welcher jene Gerade \(\mathrm{l}\) berührt, und zwar in demjenigen Puncte \(\mathfrak{a}\), der dem Berührungspunct \(\mathfrak{a}_{1}\) jener Tangente entspricht; denjenigen Tangenten aber, welche den gegebenen Kegelschnitt in den Hauptpuncten \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) berühren, entsprechen die Geraden durch \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), die in der anderen Ebene die Ecken des Hauptdreiecks mit denjenigen Puncten verbinden, in welchen die gegenüber liegenden Seiten \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) von der gegebenen Geraden \(\mathrm{l}\) geschnitten werden.}“

Für den vorerwähnten (b) Kegelschnitt \([\mathrm{Q}_{1}]\) findet man hiernach seine Tangente im Puncte \(\mathfrak{y}_{1}\), wenn man den Strahl durch \(\mathfrak{s}\) der Seite \(\mathrm{y}\) parallel zieht, weil nämlich in diesem Falle die ihm entsprechende Gerade \(\mathrm{l}\) (oder \(\mathrm{Q}\)), und mithin auch der Punct in \(\mathrm{y}\), unendlich entfernt ist. Ebenso wird dessen Tangente am Puncte \(\mathfrak{z}_{1}\) und ähnlicherweise wird dessen Tangente am Puncte \(\mathfrak{x}_{1}\) gefunden; oder die letztere kann auch mittelst der zwei erstern gefunden werden (\Go{or-I19-s42}{§ 42}, IV, 1). Gleiches folgt für den Kegelschnitt \([\mathrm{R}]\).

Zufolge des vorstehenden Satzes und mit Rücksicht auf \Go{or-I19-s36}{§ 36}, Ende und (b) kann man nun auch leicht erkennen, von welcher Art der Kegelschnitt sei, welcher irgend einer Geraden in einer der zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\) entspricht, nämlich:

„\Sp{Der Kegelschnitt, welcher z. B. der Geraden \(\mathrm{l}\) entspricht, ist eine Hyperbel, oder eine Parabel, oder eine Ellipse, je nachdem die Gerade \(\mathrm{l}\) den Kegelschnitt \([\mathrm{R}]\) schneidet, oder berührt, oder gar nicht trifft.}“

\NFolio{S1}{415}d) Mittelst der bisherigen Resultate lassen sich nun weiter leicht die Haupteigenschaften derjenigen Figur angeben, welche irgend einer gegebenen krummen Linie entspricht. Denn angenommen es sei \(\mathrm{C}\) eine beliebige Curve \(\mathrm{n}^{\text{ten}}\) Grades in der Ebene \(\varepsilon\), und \(\mathrm{C}_{1}\) sei die ihr entsprechende in der Ebene \(\varepsilon_{1}\), so wird, da \(\mathrm{C}\) von jedem dem Hauptdreieck \(\mathfrak{rst}\) umschriebenen Kegelschnitt \([\mathfrak{rst}]\) im Allgemeinen und \Sp{höchstens} in \(2\mathrm{n}\) Puncten geschnitten werden kann, und da allen diesen Kegelschnitten die gesammten Geraden in der Ebene \(\varepsilon_{1}\) entsprechen (a), die Curve \(\mathrm{C}_{1}\) von jeder dieser Geraden im Allgemeinen und \Sp{höchstens} ebenfalls in \(2\mathrm{n}\) Puncten geschnitten, und folglich wird diese Curve im Allgemeinen vom Grade \(2\mathrm{n}\) sein.

Da ferner die Curve \(\mathrm{C}\) jede der drei Seiten \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) des Hauptdreiecks im Allgemeinen in \(\mathrm{n}\) Puncten schneidet, so muss die Curve \(\mathrm{C}_{1}\) die drei Hauptpuncte \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) zu sogenannten \Sp{singulären} Puncten haben, nämlich jeder derselben ist in Bezug auf sie ein \Sp{\(\mathrm{n}\)-facher} Punct (1). Die \(\mathrm{n}\) Tangenten der Curve \(\mathrm{C}_{1}\) in jedem der drei Puncten\Sic{85} \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) sind vermöge der Durchschnittspuncte, in welchen die Seiten \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) von der Curve \(\mathrm{C}\) geschnitten werden, sehr leicht zu finden, denn ist etwa \(\mathfrak{y}\) ein solcher Durchschnittspunct, so ist der dem Strahle \(\mathfrak{syb}\) entsprechende Strahl \(\mathfrak{y}_{1}\mathfrak{b}_{1}\) eine Tangente der Curve \(\mathrm{C}_{1}\) im Puncte \(\mathfrak{y}_{1}\) (c). Berührt die Curve \(\mathrm{C}\) eine der drei Geraden \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\), so entspricht dem Berührungspunct ein \Sp{Rückkehrpunct} in der Curve \(\mathrm{C}_{1}\), und zwar, so oft eine jener Geraden von \(\mathrm{C}\) berührt wird, so viele Rückkehrpuncte der \(\mathrm{C}_{1}\) sind in dem der jedesmaligen Geraden entsprechenden Puncte \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) vereinigt. Die einem Rückkehrpunct zugehörige Tangente ist, ebenso wie vorhin, leicht zu finden, sobald nämlich der ihm entsprechende Berührungspunct gegeben ist. (Sind unter den genannten Rückkehrpuncten auch die \Sp{Wendungs-} oder \Sp{Beugungspuncte} mit inbegriffen?)

Der Grad der Curve \(\mathrm{C}_{1}\) wird nothwendigerweise um 1 oder 2 oder 3 Einheiten erniedrigt, wenn die ihr entsprechende gegebene Curve \(\mathrm{C}\) durch 1 oder 2 oder alle 3 Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht (d. h. durch jeden nur \Sp{einmal} geht), weil nämlich unter diesen Umständen jeder der genannten Kegelschnitte \([\mathfrak{rst}]\) die Curve \(\mathrm{C}\), ausser jenen Puncten, nur in \(2\mathrm{n}-1\), oder \(2\mathrm{n}-2\), oder \(2\mathrm{n}-3\) Puncten schneiden kann.

Wenn insbesondere die gegebene Curve \(\mathrm{C}\) nur vom zweiten Grad, also ein Kegelschnitt ist, so ist demnach die ihr entsprechende Curve \(\mathrm{C}_{1}\) im Allgemeinen vom vierten Grad und hat die drei Hauptpuncte \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) zu Doppelpuncten\Fn{Berührt der gegebene Kegelschnitt \(\mathrm{C}\) alle drei Seiten \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) des Hauptdreiecks \(\mathfrak{rst}\), so ist \(\mathrm{C}_{1}\), zufolge des Obigen, eine solche Curve vierten Grades, welche die drei Hauptpuncte \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) zu Rückkehrpuncten hat; und weiter folgt (mit Rücksicht auf 42, IV, 1, links), \Sp{dass die drei Tangenten in den drei Rückkehrpuncten der Curve \(\mathrm{C}_{1}\) einander allemal in irgend einem Puncte treffen.} --- Findet dieses letztere bei jeder beliebigen Curve vierten Grades, welche drei Rückkehrpuncte hat, statt? Oder: entsprechen den gesammten Kegelschnitten, welche dem Hauptdreiseit \(\mathrm{xyz}\) eingeschrieben werden können, auch die gesammten Curven vierten Grades, welche die drei Puncte \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) zu Rückkehrpuncten haben?}. Oder wenn man die besonderen Fälle mit zusammenfasst, \NFolio{S1}{416}so kann man sagen: „es sei \(\mathrm{C}_{1}\) entweder vom \Sp{vierten}, oder \Sp{dritten}, oder \Sp{zweiten}, oder \Sp{ersten} Grade, je nachdem der gegebene Kegelschnitt \(\mathrm{C}\) entweder durch \Sp{keinen} der Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), oder durch \Sp{einen}, oder durch \Sp{zwei}, oder durch alle \Sp{drei} geht.“ Der dritte Fall, wo nämlich \(\mathrm{C}_{1}\) vom zweiten Grade, und also auch ein Kegelschnitt ist, folgt auch aus \Go{or-I19-s51}{§ 51}, IV, 9, wonach, wenn z. B. der gegebene Kegelschnitt \(\mathrm{C}\) durch die Puncte \(\mathfrak{r}\), \(\mathfrak{s}\) geht, dann seine sämmtlichen Projectionsstrahlen in einem einfachen Hyperboloïd liegen, welches von der anderen Ebene \(\varepsilon_{1}\) in einem Kegelschnitt \(\mathrm{C}_{1}\) geschnitten wird, der nothwendigerweise durch die Puncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) geht. Dasselbe folgt übrigens auch aus der Eigenschaft, dass die Strahlbüschel \(\mathfrak{r}\) und \(\mathfrak{z}_{1}\), \(\mathfrak{s}\) und \(\mathfrak{y}_{1}\), \(\mathfrak{t}\) und \(\mathfrak{x}_{1}\) projectivisch sind (a). Denn geht der Kegelschnitt \(\mathrm{C}\) etwa durch die Puncte \(\mathfrak{s}\), \(\mathfrak{t}\), so erhalten die Strahlbüschel \(\mathfrak{s}\), \(\mathfrak{t}\) durch ihn eine projectivische Beziehung (\Go{or-I19-s38}{§ 38}, III), da sie aber, wie schon bemerkt worden, beziehlich mit den Strahlbüscheln \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) projectivisch sind, so sind folglich auch die letzteren unter sich projectivisch und erzeugen einen Kegelschnitt \(\mathrm{C}_{1}\), welcher durch ihre Mittelpuncte \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) geht, und welcher offenbar dem Kegelschnitt \(\mathrm{C}\) entspricht. Also:

„\Sp{Jedem Kegelschnitt \(\mathrm{C}\) in der Ebene \(\varepsilon\), welcher durch irgend zwei der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht (aber nur durch zwei), entspricht in der anderen Ebene \(\varepsilon_{1}\) ebenfalls ein Kegelschnitt \(\mathrm{C}_{1}\), welcher durch die jedesmaligen zwei entsprechenden Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) geht; und auch umgekehrt.}“

3) Die vorstehenden Resultate (2) sind die Fundamentalsätze über die Abhängigkeit der Figuren in den zwei Ebenen \(\varepsilon\), \(\varepsilon_{1}\) von einander. Es lassen sich aus ihnen unmittelbar eine grosse Reihe weiterer Folgerungen entwickeln, die zu einigen interessanten Sätzen führen. Nach der Art, wie die Figuren in den zwei Ebenen von einander abhängen, ist nämlich klar, dass gewisse Eigenschaften und Sätze, welche Figuren oder Gebilden in der einen Ebene zukommen, also die meisten Eigenschaften, Sätze, Aufgaben etc., die im ersten und gegenwärtigen dritten Kapitel über projectivische Gebilde und sonstige Figuren in der Ebene aufgestellt oder betrachtet worden sind, auch auf irgend eine analoge Weise in der anderen Ebene (wenn auch bei ganz verschiedenartigen Figuren) stattfinden müssen. Einige Beispiele werden hinreichen, dies zu erläutern.

Den Figuren und Gebilden, ihren Eigenschaften und den ihnen zukommenden Sätzen und Aufgaben in der Ebene \(\varepsilon\) entsprechen folgender \NFolio{S1}{417}Gestalt die Figuren und Gebilde, deren Eigenschaften, Sätze und Aufgaben in der Ebene \(\varepsilon_{1}\):

\Center{In der Ebene \(\varepsilon\) \(\ldots\) entsprechen \(\ldots\) in der Ebene \(\varepsilon_{1}\)}
\Head{A.}
\begin{Facing}
1) \Sp{Einem bestimmten Puncte \(\mathfrak{a}\):}

\Across
1) \Sp{Ein bestimmter Punct \(\mathfrak{a}_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{Den einzelnen Eckpuncten \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) des Hauptdreiecks:}

\Across
2) \Sp{Sämmtliche Puncte der Seiten \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) des Hauptdreiecks.}

\end{Facing}

\begin{Facing}
3) \Sp{Den drei Strahlbüscheln \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
3) \Sp{Die drei Strahlbüschel \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{Einer Geraden \(\mathrm{l}\), welche durch keinen der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht:}

\Across
4) \Sp{Ein Kegelschnitt \([\mathrm{l}_{1}]\), der durch die drei Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) geht.}

\end{Facing}

\begin{Facing}
5) \Sp{Vier harmonischen Puncten der Geraden \(\mathrm{l}\)} (vermöge 3):

\Across
5) \Sp{Vier harmonische Puncte des Kegelschnittes \([\mathrm{l}_{1}]\)} (\Go{or-I19-s43}{§ 43}, II).

\end{Facing}

\begin{Facing}
6) \Sp{Irgend zwei Puncten \(\mathfrak{a}\), \(\mathfrak{c}\); der durch dieselben bestimmten Geraden \(\mathrm{l}\); und dem durch dieselben und durch die Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) bestimmten Kegelschnitt \([\mathrm{T}]\):}

\Across
6) \Sp{Zwei bestimmte Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{c}_{1}\); der durch sie und durch die Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) gehende Kegelschnitt \([\mathrm{l}_{1}]\); und die durch \(\mathfrak{a}_{1}\mathfrak{c}_{1}\) bestimmte Gerade \(\mathrm{T}_{1}\).}

\end{Facing}

\begin{Facing}
7) \Sp{Irgend einem Strahlbüschel \(\mathfrak{B}\), d. h. der Schaar Gerader die durch irgend einen Punct \(\mathfrak{B}\) gehen:}

\Across
7) \Sp{Eine Schaar Kegelschnitte \([\mathfrak{B}_{1}]\), die durch die Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) und durch einen bestimmten vierten Punct \(\mathfrak{B}_{1}\) gehen.}

\end{Facing}

\begin{Facing}
8) \Sp{Da sich unter den Strahlen dieses Strahlbüschels \(\mathfrak{B}\) im Allgemeinen und höchstens zwei befinden, welche den oben} (2, c) \Sp{genannten Kegelschnitt \([\mathrm{R}]\) berühren:}

\Across
8) \Sp{So befinden sich unter der Schaar Kegelschnitte \([\mathfrak{B}_{1}]\), welche durch vier gegebene Puncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\), \(\mathfrak{B}_{1}\) gehen, im Allgemeinen und höchstens zwei Parabeln.}

\end{Facing}

\begin{Facing}
9) \Sp{Irgend vier harmonischen Strahlen des Strahlbüschels \(\mathfrak{B}\), also vier harmonischen Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\):}

\Across
9) \Sp{Vier harmonische Kegelschnitte \([\mathrm{a}_{1}]\), \([\mathrm{b}_{1}]\), \([\mathrm{c}_{1}]\), \([\mathrm{d}_{1}]\) der Schaar Kegelschnitte \([\mathfrak{B}_{1}]\).}

\end{Facing}

\begin{Facing}
\Sp{Diese vier Geraden schneiden jede andere Gerade \(\mathrm{l}\) in vier harmonischen Puncten} (\Go{or-I19-s8}{§ 8}, II):

\Across
\Sp{Diese vier Kegelschnitte schneiden jeden Kegelschnitt \([\mathrm{l}_{1}]\) in vier harmonischen Puncten;}

\end{Facing}

\begin{Facing}
\NFolio{S1}{418}\Sp{Und jeden Kegelschnitt \([\mathrm{T}]\), der durch ihren Mittelpunct \(\mathfrak{B}\) geht, ebenfalls in vier harmonischen Puncten:}

\Across
\NFolioR{S1}{418}\Sp{Und jede Gerade \(\mathrm{T}\)\Sic{86}, die durch ihren vierten Durchschnittspunct \(\mathfrak{B}_{1}\) geht, auch in vier harmonischen Puncten.}

\end{Facing}

\begin{Facing}
10) \Sp{Liegt der Mittelpunct \(\mathfrak{B}\) des Strahlbüschels insbesondere in einer der drei Seiten \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) des Hauptdreiecks, etwa in \(\mathfrak{y}\) in der Seite \(\mathrm{y}\):}

\Across
10) \Sp{So vereinigt sich der vierte Punct \(\mathfrak{B}_{1}\) mit dem Hauptpunct \(\mathfrak{y}_{1}\) und die Schaar Kegelschnitte \([\mathfrak{B}_{1}]\) hat im Puncte \(\mathfrak{y}_{1}\) eine gemeinschaftliche Tangente \(\mathfrak{y}_{1}\mathfrak{B}_{1}\).}

\end{Facing}

\begin{Facing}
11) \Sp{Den projectivischen Beziehungen der Geraden und Strahlbüschel, den Eigenschaften des vollständigen Vierecks und Vierseits und überhaupt den meisten Sätzen, Aufgaben und Porismen, welche im ersten Kapitel untersucht worden:}

\Center{U. s. w.}
\Across
11) \Sp{Analoge Beziehungen, Eigenschaften, Sätze, Aufgaben und Porismen bei Kegelschnitten \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\), d. h. bei Kegelschnitten, welche durch die drei Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) gehen.}

\Center{U. s. w.}
\end{Facing}

\Head{B.}
\begin{Facing}
1) \Sp{Einem Kegelschnitt \([\mathrm{T}]\); der Schaar Gerader \(\mathrm{g}\), die ihn berühren, und ihren Berührungspuncten:}

\Across
1) \Sp{Eine Gerade \(\mathrm{T}_{1}\); die Schaar Kegelschnitte \([\mathrm{g}_{1}]\), die sie berühren, und ihre Berührungspuncte.}

\end{Facing}

\begin{Facing}
2) \Sp{Da sich unter dieser Schaar Gerader \(\mathrm{g}\) im Allgemeinen und höchstens vier befinden, welche den Kegelschnitt \([\mathrm{R}]\) berühren, d. h. gemeinschaftliche Tangenten der Kegelschnitte \([\mathrm{T}]\), \([\mathrm{R}]\) sind:}

\Across
2) \Sp{So befinden sich unter der Schaar Kegelschnitte \([\mathrm{g}_{1}]\), die durch drei Puncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) gehen und eine Gerade \(\mathrm{T}\)\Sic{87} berühren, im Allgemeinen und höchstens vier Parabeln.}

\end{Facing}

\begin{Facing}
3) \Sp{Irgend vier von diesen berührenden Geraden \(\mathrm{g}\), die harmonisch sind} (\Go{or-I19-s43}{§ 43}, II):

\Across
3) \Sp{Vier von diesen berührenden Kegelschnitten \([\mathrm{g}_{1}]\), die harmonisch sind;}

\end{Facing}

\begin{Facing}
\Sp{Sie schneiden jede der übrigen zur Schaar \(\mathrm{g}\) gehörige Gerade in vier harmonischen Puncten:}

\Across
\Sp{Sie schneiden jeden der übrigen zur Schaar \([\mathrm{g}_{1}]\) gehörigen Kegelschnitte in vier harmonischen Puncten;}

\end{Facing}

\begin{Facing}
\Sp{Und ihre Berührungspuncte sind vier harmonische Puncte des Kegelschnittes \([\mathrm{T}]\):}

\Across
\Sp{Und ihre Berührungspuncte sind vier harmonische Puncte der Geraden \(\mathrm{T}\)\Sic{88}} (1).

\end{Facing}

\begin{Facing}
\NFolio{S1}{419}4) \Sp{Da irgend zwei Kegelschnitte \([\mathrm{M}]\), \([\mathrm{N}]\) von vier bestimmten Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) berührt werden:}

\Across
\NFolioR{S1}{419}4) \Sp{So giebt es vier Kegelschnitte \([\mathrm{a}_{1}]\), \([\mathrm{b}_{1}]\), \([\mathrm{c}_{1}]\), \([\mathrm{d}_{1}]\), wovon jeder irgend zwei gegebene Gerade \(\mathrm{M}\), \(\mathrm{N}\)\Sic{89} berührt.}

\end{Facing}

\begin{Facing}
5) \Sp{Den zahlreichen Sätzen und Aufgaben, die oben von \Go{or-I19-s42}{§ 42} bis \Go{or-I19-s48}{§ 48} aufgestellt sind, und welche sich auf einen Kegelschnitt \([\mathrm{T}]\) und auf dessen Secanten und Tangenten sowie auf beliebige andere Gerade beziehen, z. B. den Sätzen über die dem Kegelschnitt \([\mathrm{T}]\) um- und eingeschriebenen Sechsecke, Fünfecke, Vierecke und Dreiecke, über harmonische Pole und Polaren, u. s. w.:}

\Across
5) \Sp{Analoge Sätze und Aufgaben, die sich sämmtlich auf die Gerade \(\mathrm{T}\)\Sic{90} und auf die sie schneidenden und berührenden Kegelschnitte \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\), sowie auf andere bestimmte Kegelschnitte \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\) beziehen.}

\end{Facing}

\Head{C.}
\begin{Facing}
1) \Sp{Einem Kegelschnitt der durch irgend zwei der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht, etwa einem Kegelschnitt \([\mathfrak{rs}]\), der durch \(\mathfrak{r}\), \(\mathfrak{s}\) geht; den sämmtlichen Geraden \(\mathrm{g}\) die ihn beberühren\Sic{91}, und ihren Berührungspuncten:}

\Across
1) \Sp{Ein Kegelschnitt der durch die entsprechenden zwei Hauptpuncte geht, also ein Kegelschnitt \([\mathfrak{z}_{1}\mathfrak{y}_{1}]\); die sämmtlichen Kegelschnitte \([\mathrm{g}_{1}]\) die ihn berühren, und ihre Berührungspuncte.}

\end{Facing}

\begin{Facing}
\Sp{Da von der Schaar Gerader \(\mathrm{g}\) im Allgemeinen und höchstens vier den Kegelschnitt \([\mathrm{R}]\) berühren:}

\Across
\Sp{So befinden sich unter der Schaar Kegelschnitte \([\mathrm{g}_{1}]\) im Allgemeinen und höchstens vier Parabeln.}

\end{Facing}

\begin{Facing}
2) \Sp{Den vorerwähnten Sätzen und Aufgaben} (B, 3 und 5).

\Across
2) \Sp{Analoge Sätze und Aufgaben.}

\end{Facing}

\begin{Facing}
3) \Sp{Der Schaar Kegelschnitte, welche durch die vier Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{z}\), \(\mathfrak{y}\)} (\Go{or-fig-I19.55}{Fig. 55}) \Sp{gehen:}

\Across
3) \Sp{Die Schaar Kegelschnitte, welche in den Puncten \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) zwei gemeinschaftliche Tangenten haben.}

\end{Facing}

\begin{Facing}
4) \Sp{Der Schaar Kegelschnitte, die durch zwei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\) und durch einen beliebigen Punct \(\mathfrak{p}\) gehen und irgend eine Gerade \(\mathrm{l}\) berühren:}

\Across
4) \Sp{Die Schaar Kegelschnitte, welche durch die drei entsprechenden Puncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{p}_{1}\) gehen und einen bestimmten Kegelschnitt \([\mathrm{l}_{1}]\) berühren.}

\end{Facing}

\begin{Facing}
\NFolio{S1}{420}\Sp{Oder der Schaar Kegelschnitte, welche durch \(\mathfrak{r}\), \(\mathfrak{s}\) gehen und die Gerade \(\mathrm{l}\) in einem gegebenen Puncte \(\mathfrak{a}\) berühren:}

\Across
\NFolioR{S1}{420}\Sp{Die Schaar Kegelschnitte, welche durch \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) gehen und einen Kegelschnitt \([\mathrm{l}_{1}]\) in einem Puncte \(\mathfrak{a}_{1}\) berühren.}

\end{Facing}

\begin{Facing}
\Sp{Oder der Schaar Kegelschnitte, welche durch \(\mathfrak{r}\), \(\mathfrak{s}\) gehen und irgend zwei gegebene Gerade \(\mathrm{M}\), \(\mathrm{N}\) berühren:}

\Across
\Sp{Die Schaar Kegelschnitte, welche durch \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) gehen und zwei bestimmte Kegelschnitte \([\mathrm{M}_{1}]\), \([\mathrm{N}_{1}]\) berühren.}

\end{Facing}

\begin{Facing}
\Sp{Oder der Schaar Kegelschnitte, welche durch \(\mathfrak{r}\), \(\mathfrak{s}\) gehen und den Kegelschnitt \([\mathrm{R}]\) in irgend einem Punct \(\mathfrak{q}\) berühren:}

\Across
\Sp{Eine Schaar Parabeln, welche durch \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) gehen, und deren Axen parallel nach einem unendlich entfernten Punct \(\mathfrak{q}_{1}\) gerichtet sind.}

\end{Facing}

\Center{U. s. w.}
\begin{Facing}
5) \Sp{Da irgend zwei Kegelschnitte \([\mathfrak{rs}]\) im Allgemeinen von vier bestimmten Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) berührt werden:}

\Across
5) \Sp{So werden irgend zwei Kegelschnitte \([\mathfrak{z}_{1}\mathfrak{y}_{1}]\) von vier bestimmten Kegelschnitten \([\mathrm{a}_{1}]\), \([\mathrm{b}_{1}]\), \([\mathrm{c}_{1}]\), \([\mathrm{d}_{1}]\) berührt.}

\end{Facing}

\Center{U. s. w.}
\Head{D.}
\begin{Facing}
1) \Sp{Einem beliebigen Kegelschnitt \(\mathrm{C}\); den ihn berührenden Geraden \(\mathrm{g}\); ihren Berührungspuncten:}

\Across
1) \Sp{Eine bestimmte Curve vierten Grades; die sie berührenden Kegelschnitte \([\mathrm{g}_{1}]\); ihre Berührungspuncte.}

\end{Facing}

\begin{Facing}
2) \Sp{Den Sätzen und Aufgaben von \Go{or-I19-s42}{§ 42} bis \Go{or-I19-s48}{§ 48}, namentlich den Porismen in \Go{or-I19-s47}{§ 47}:}

\Across
2) \Sp{Analoge Sätze, Aufgaben und Porismen.}

\end{Facing}

Hiernach sieht man, dass, wie schon erwähnt, die meisten Resultate, welche bei früheren Betrachtungen entwickelt worden, und welche sich auf Figuren in der Ebene beziehen, und zwar vorzugsweise das Netzgewebeartige derselben betreffen, sich nach den vorstehenden Schematen auf mehrfache Weise travestiren lassen; nämlich diejenigen Sätze, Aufgaben etc., wobei bloss Puncte und Gerade (Vielecke, Vielseite, projectivische Gerade und ebene Strahlbüschel etc.) vorkommen, nach (A); kommt ausser diesen Elementen noch ein einzelner Kegelschnitt oder eine gewisse Schaar Kegelschnitte vor, nach (B, C und D); und kommen in den Sätzen etc., ausser jenen Elementen, beliebige Kegelschnitte vor, nach (D). Auch lassen sich die neuen Resultate wiederum auf dieselbe Weise umwandeln u. s. w. Wollte man jedoch diese Umwandlungen weiter wiederholen, so würden sie in's Langweilige führen, sie würden nichts wesentlich Neues enthalten, mithin weniger wichtig sein, als die einfachen Elementarsätze, von welchen \NFolio{S1}{421}sie hergeleitet, und von welchen sie im Grunde nur als Carricaturen erschienen.

Die obigen Sätze (rechts), welche meist nur angedeutet sind, wird man leicht vollständig aussprechen können\Fn{Es bedeutet nämlich bei den obigen Sätzen (was übrigens auch schon aus dem ganzen Zusammenhang zu schliessen ist), z. B. das Zeichen \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\): ein oder mehrere Kegelschnitte, welche durch die drei Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) gehen; \([\mathfrak{z}_{1}\mathfrak{y}_{1}]\): ein oder mehrere Kegelschnitte, welche durch die zwei Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) gehen; \([\mathrm{N}_{1}]\) oder \([\mathrm{a}_{1}]\) oder \([\mathrm{g}_{1}]\): ein Kegelschnitt, welcher durch die drei Hauptpuncte \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) geht und einer bestimmten Geraden \(\mathrm{N}\) oder \(\mathrm{a}\) oder \(\mathrm{g}\) in \(\varepsilon\) entspricht; u. s. w. Aehnliches gilt von \(\varepsilon_{1}\).}. Uebrigens führt der Gang der Betrachtung projectivischer Ebenen und Strahlbüschel noch von einer anderen Seite \Sp{nothwendigerweise} auf dieselben zurück, wo sie alsdann theils umfassender, theils mehr in's Einzelne und Besondere eingehend dargestellt werden sollen.

III. Der vorhergehenden Betrachtung (II) steht, wie es der in diesem Werk überall beobachtete Gegensatz erheischt, die folgende Betrachtung zur Seite, von welcher ich aber nur sehr kurz einige wesentliche Hauptmomente andeuten werde.

1) Bringt man nämlich mit den Doppelgebilden \(\mathrm{A}\), \(\mathrm{A}_{1}\) (I) irgend zwei Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) in Verbindung, so lassen sich diese, mittelst des den ersteren zugehörigen Strahlsystems entsprechenderweise auf einander beziehen, wie vorhin die Ebenen \(\varepsilon\), \(\varepsilon_{1}\). Denn durch jeden Strahl des Strahlsystems \([\mathrm{AA}_{1}]\) geht im Allgemeinen eine Ebene sowohl des einen als des anderen Strahlbüschels \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), z. B. durch einen bestimmten Strahl \(\mathrm{a}\) wird eine bestimmte Ebene \(\alpha\) in \(\mathfrak{D}\) und eine bestimmte Ebene \(\alpha_{1}\) in \(\mathfrak{D}_{1}\) gehen; je zwei solche Ebenen sollen „\Sp{entsprechende Ebenen}“ (oder jede soll die „\Sp{schiefe Projection}“ der anderen) heissen. Jeder Ebene in einem der zwei Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) entspricht demnach irgend eine bestimmte Ebene im anderen Strahlbüschel, und von diesem allgemeinen Gesetz finden, wie man sogleich sehen wird, nur wenige Ausnahmen statt.

Zuvörderst mögen für gewisse Elemente besondere Bezeichnungen und Benennungen festgesetzt werden. Nämlich es sollen die zwei Ebenen in \(\mathfrak{D}\), welche durch die Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) gehen, durch \(\rho\), \(\sigma\) und ihre Durchschnittslinie durch \(\mathrm{x}\), und andererseits sollen die zwei Ebenen in \(\mathfrak{D}_{1}\), welche durch \(\mathrm{A}\), \(\mathrm{A}_{1}\) gehen, durch \(\zeta_{1}\), \(\eta_{1}\) und ihre Durchschnittslinie durch \(\mathrm{t}_{1}\) bezeichnet werden; \(\mathrm{x}\) und \(\mathrm{t}_{1}\) sind also diejenigen Strahlen der Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), welche beide Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneiden, und folglich zugleich dem Strahlsystem \([\mathrm{AA}_{1}]\) angehören. Ferner soll diejenige Ebene in \(\mathfrak{D}\), welche durch den Strahl \(\mathrm{t}_{1}\) in \(\mathfrak{D}_{1}\) geht, durch \(\tau\), und die Durchschnittslinien, welche sie mit den Ebenen \(\rho\), \(\sigma\) bildet, sollen durch \(\mathrm{y}\), \(\mathrm{z}\), und andererseits soll diejenige Ebene in \(\mathfrak{D}_{1}\), welche durch den Strahl \(\mathrm{x}\) in \(\mathfrak{D}\) geht, durch \(\xi_{1}\) und ihre Durchschnittslinien \NFolio{S1}{422}mit den Ebenen \(\zeta_{1}\), \(\eta_{1}\) sollen durch \(\mathrm{s}_{1}\), \(\mathrm{r}_{1}\) bezeichnet werden. Die Ebenen \(\rho\), \(\sigma\), \(\tau\) und \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) sollen fortan die „\Sp{Hauptebenen}“, die Strahlen \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) und \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) die „\Sp{Hauptstrahlen}“, oder die Dreiflache \(\rho\sigma\tau\) und \(\zeta_{1}\eta_{1}\xi_{1}\) sollen die „\Sp{Hauptdreiflache}“ der Strahlbüschel \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\) heissen. Auch mögen die Ebenenpaare \(\rho\) und \(\zeta_{1}\), \(\sigma\) und \(\eta_{1}\), \(\tau\) und \(\xi_{1}\) \Sp{entsprechende} Hauptebenen, und die Strahlenpaare \(\mathrm{z}\) und \(\mathrm{r}_{1}\), \(\mathrm{y}\) und \(\mathrm{s}_{1}\), \(\mathrm{x}\) und \(\mathrm{t}_{1}\) \Sp{entsprechende} Hauptstrahlen genannt werden. Endlich soll derjenige Strahl, welchen beide Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) gemein haben (die Gerade durch ihre Mittelpuncte \(\mathfrak{D}\), \(\mathfrak{D}_{1}\)), durch \(\mathrm{ee}_{1}\) bezeichnet werden. Sodann lassen sich die vorgenannten Ausnahmen folgender Gestalt angeben (vergl. II, 1):

„\Sp{Die sämmtlichen Ebenen der Ebenenbüschel \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) und \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) haben beziehlich die einzelnen Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) und \(\rho\), \(\sigma\), \(\tau\) zu entsprechenden Ebenen; und ferner: jede Ebene des Ebenenbüschels \(\mathrm{ee}_{1}\) entspricht sich selbst, oder es sind in ihr zwei entsprechende Ebenen vereinigt.}“

Mittelst der Hauptebenen \(\rho\), \(\sigma\), \(\tau\) und \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) lässt sich zu jeder gegebenen Ebene des einen oder anderen Strahlbüschels \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) die ihr entsprechende Ebene finden (ähnlicherweise wie oben entsprechende Puncte (II, 1)).

2) Es entsteht nun weiter die Frage, wenn in einem der zwei Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) irgend ein bestimmtes System von Ebenen gegeben ist, welchem Gesetz dann die ihnen entsprechenden Ebenen im anderen Strahlbüschel unterworfen seien? Die Antwort hierauf ergiebt sich sehr leicht:

a) Man denke sich zunächst irgend einen Ebenenbüschel \(\mathrm{l}\) im Strahlbüschel \(\mathfrak{D}\), so werden dessen Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) durch solche Strahlen \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) des Strahlsystems \([\mathrm{AA}_{1}]\) gehen, welche in einem einfachen Hyperboloïd liegen ((I) oder (\Go{or-I19-s51}{§ 51})), und daher werden die ihnen entsprechenden Ebenen \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) in \(\mathfrak{D}_{1}\) irgend eine bestimmte Kegelfläche zweiten Grades \([\mathrm{l}_{1}]\) umhüllen (\Go{or-I19-s51}{§ 51}, IV, 4), welche nothwendigerweise dem Hauptdreiflach \(\zeta_{1}\eta_{1}\xi_{1}\) eingeschrieben ist, weil durch jeden der drei Hauptstrahlen \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) (in \(\mathfrak{D}\)) eine Ebene des Ebenenbüschels \(\mathrm{l}\) geht, und weil diesen Ebenen jene Ebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) entsprechen (1); (auch berührt die Kegelfläche \([\mathrm{l}_{1}]\) diejenige Ebene \(\mathrm{l}(\mathrm{ee}_{1})\), welche durch die Axe \(\mathrm{l}\) und durch den Strahl \(\mathrm{ee}_{1}\) geht, weil dieselbe sich selbst entspricht (1)). Also:

„\Sp{Den gesammten Ebenen irgend eines Ebenenbüschels in einem der zwei Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), wie etwa den Ebenen des Ebenenbüschels \(\mathrm{l}\) in \(\mathfrak{D}\), entsprechen im anderen Strahlbüschel \(\mathfrak{D}_{1}\) die gesammten Berührungsebenen irgend einer bestimmten Kegelfläche zweiten Grades \([\mathrm{l}_{1}]\), und zwar befinden sich unter den letzteren allemal die drei Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\).}“ Oder: „\Sp{Jedem Strahl in einem der zwei Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), wie etwa} \NFolio{S1}{423}\Sp{dem Strahl \(\mathrm{l}\) in \(\mathfrak{D}\), entspricht im anderen Strahlbüschel \(\mathfrak{D}_{1}\) irgend eine bestimmte Kegelfläche zweiten Grades \([\mathrm{l}_{1}]\), welche dem Hauptdreiflach \(\zeta_{1}\eta_{1}\xi_{1}\) eingeschrieben ist, und auch umgekehrt; so dass also den gesammten Strahlen des einen Strahlbüschels, die gesammten Kegelflächen zweiten Grades entsprechen, welche im anderen Strahlbüschel dem Hauptdreiflach eingeschrieben sind.}“

Bei diesem allgemeinen Gesetz finden folgende Ausnahmen statt: Liegt die Axe des genannten Ebenenbüschels \(\mathrm{l}\) in einer der drei Hauptebenen \(\rho\), \(\sigma\), \(\tau\), so entspricht ihm in \(\mathfrak{D}_{1}\) ebenfalls ein Ebenenbüschel \(\mathrm{l}_{1}\), dessen Axe beziehlich in einer der drei Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) liegt; (die Ebenenbüschel \(\mathrm{l}\), \(\mathrm{l}_{1}\) sind projectivisch, liegen ihre Axen in \(\rho\) und \(\zeta_{1}\), oder in \(\sigma\) und \(\eta_{1}\), so sind sie perspectivisch, liegen dieselben aber in \(\tau\) und \(\xi_{1}\), so erzeugen jene ein einfaches Hyperboloïd, welches allemal durch die vier Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{x}\), \(\mathrm{t}_{1}\) geht; alle möglichen zusammengehörigen Axen \(\mathrm{l}\) und \(\mathrm{l}_{1}\) erzeugen drei Paar projectivische ebene Strahlbüschel \(\rho\) und \(\zeta_{1}\), \(\sigma\) und \(\eta_{1}\), \(\tau\) und \(\xi_{1}\) (in \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\)), wovon die zwei ersten Paare perspectivisch sind, nämlich sie haben \(\mathrm{A}\), \(\mathrm{A}_{1}\) zu perspectivischen Durchschnitten und jedes hat den Strahl \(\mathrm{ee}_{1}\) zur Projectionsaxe u. s. w.).

b) Denkt man sich nun weiter ein System von Ebenen in \(\mathfrak{D}\), welche irgend eine Kegelfläche \(\mathrm{K}\) vom \(\mathrm{n}^{\text{ten}}\) Grade umhüllen, und frägt, was für eine Kegelfläche \(\mathrm{K}_{1}\) die ihnen entsprechenden Ebenen in \(\mathfrak{D}_{1}\) berühren, so ergiebt sich die Antwort ebenfalls sehr leicht. Denn da irgend eine Kegelfläche zweiten Grades \([\mathrm{T}]\), welche dem Hauptdreiflach \(\rho\sigma\tau\) eingeschrieben ist, mit der gegebenen Kegelfläche in\Sic{92} \(\mathrm{K}\) im Allgemeinen und höchstens \(2\mathrm{n}(\mathrm{n}-1)\) gemeinschaftliche Berührungsebenen hat, so gehen durch einen bestimmten Strahl \(\mathrm{T}_{1}\) (der jener Kegelfläche \([\mathrm{T}]\) entspricht (a)), in \(\mathfrak{D}_{1}\) eben so viele Ebenen, welche die Kegelfläche \(\mathrm{K}_{1}\) berühren, und folglich ist die letztere im Allgemeinen von der \(2\mathrm{n}(\mathrm{n}-1)^{\text{ten}}\) Classe (\Go{or-I19-s41}{§ 41}, III, Note). Da ferner durch jeden der drei Hauptstrahlen \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) in \(\mathfrak{D}\) im Allgemeinen \(\mathrm{n}(\mathrm{n}-1)\) Ebenen gehen, welche die gegebene Kegelfläche \(\mathrm{K}\) berühren, so muss die Kegelfläche \(\mathrm{K}_{1}\) jede der drei Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) im Allgemeinen \(\mathrm{n}(\mathrm{n}-1)\) mal berühren; u. s. w.\Fn{Ist z. B. die gegebene Kegelfläche \(\mathrm{K}\) vom zweiten Grade, und geht sie durch die drei Hauptstrahlen \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\), so ist die ihr entsprechende Kegelfläche \(\mathrm{K}_{1}\) von der vierten Classe und hat drei \Sp{Wendungsstrahlen}, in welchen sie von den drei Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) berührt wird, und welche in einer Ebene liegen; u. s. w. (vgl. oben II, 2, d, Note).}

Ist die gegebene Kegelfläche \(\mathrm{K}\) insbesondere nur vom zweiten Grade, so ist die ihr entsprechende Kegelfläche \(\mathrm{K}_{1}\) im Allgemeinen von der vierten Classe und berührt jede der drei Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) doppelt; oder es ist in diesem Falle die Fläche \(\mathrm{K}_{1}\) entweder von der vierten, dritten, \NFolio{S1}{424}zweiten oder ersten Classe, je nachdem jene Fläche \(\mathrm{K}\) entweder \Sp{keine}, \Sp{eine}, \Sp{zwei} oder alle \Sp{drei} Hauptebenen \(\rho\), \(\sigma\), \(\tau\) berührt. Also:

„\Sp{Jeder Kegelfläche zweiten Grades \(\mathrm{K}\) in \(\mathfrak{D}\), welche irgend zwei der drei Hauptebenen \(\rho\), \(\sigma\), \(\tau\) berührt, entspricht in \(\mathfrak{D}_{1}\) ebenfalls eine Kegelfläche zweiten Grades \(\mathrm{K}_{1}\), welche die zwei entsprechenden} (1) \Sp{Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) berührt; und auch umgekehrt.}“

3) Mittelst der vorstehenden Fundamentalsätze (1 und 2) über die gegenseitige Beziehung der zwei Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) lassen sich nun ähnlicherweise, wie oben (II, 3) bei den Ebenen \(\varepsilon\), \(\varepsilon_{1}\), die daselbst angezeigten Reihen von Eigenschaften, Sätzen, Aufgaben, u. s. w. [wenn diese zuerst, (vermöge \Go{or-I19-s33}{§ 33} und \Go{or-I19-s48}{§ 48}) auf einen der zwei Strahlbüschel übertragen werden], auf eine neue Art travestiren; ich begnüge mich aber damit, hier darauf aufmerksam gemacht zu haben; im Nächstfolgenden (IV) sollen einige dahin gehörige Beispiele wenn auch unter abgeänderter Gestalt herausgehoben werden.

IV. Die Resultate, welche durch die zwei vorhergehenden Betrachtungen über die zwei Paar Gebilde \(\varepsilon\) und \(\varepsilon_{1}\), \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\) entwickelt worden, lassen sich (zufolge \Go{or-I19-s33}{§ 33}) unmittelbar von jedem Paar dieser Gebilde auf das andere übertragen, d. h. die von den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) aufgefundenen Eigenschaften (II) lassen sich auf die Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), und die von diesen angedeuteten Eigenschaften (III) lassen sich unmittelbar auf jene übersetzen.

1) Nämlich werden z. B. die Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), nachdem sie nach obiger Art (III) mittelst des Strahlsystems \([\mathrm{AA}_{1}]\) auf einander bezogen, durch zwei beliebige neue Ebenen \(\varepsilon\), \(\varepsilon_{1}\) geschnitten, so müssen in diesen entsprechende Hauptelemente entstehen, wie sie jenen zukommen, d. h. es entstehen in den Ebenen \(\varepsilon\) und \(\varepsilon_{1}\) zwei \Sp{Hauptdreiseite} \(\mathrm{rst}\) und \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\), deren Seiten \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) und \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) \Sp{Hauptgerade}, und deren Eckpuncte (nach der Ordnung, in der sie den Seiten gegenüber stehen) \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\) und \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\) \Sp{Hauptpuncte} sind, und diese Hauptelemente werden beziehlich durch die Hauptdreiflache \(\rho\sigma\tau\) und \(\zeta_{1}\eta_{1}\xi_{1}\), Hauptebenen \(\rho\), \(\sigma\), \(\tau\) und \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\), und Hauptstrahlen \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) und \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) der Strahlbüschel \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\) (III, 1) bewirkt; ferner wird z. B. eine Kegelfläche zweiten Grades, welche einem der zwei \Sp{Hauptdreiflache} eingeschrieben ist, in der zugehörigen Ebene einen Kegelschnitt erzeugen, welcher dem \Sp{Hauptdreiseit} eingeschrieben ist, u. s. w., so dass also zwischen den zwei schneidenden Ebenen \(\varepsilon\), \(\varepsilon_{1}\) folgende Beziehung stattfindet:

\Center{\Sp{Den Elementen und Gebilden}}
\Center{\Sp{in der Ebene \(\varepsilon\)} \(\ldots\) entsprechen \(\ldots\) \Sp{in der Ebene \(\varepsilon_{1}\):}}
\Head{A.}
\begin{Facing}
1) \Sp{Irgend einem Strahl \(\mathrm{a}\)} (Gerade):

\Across
1) \Sp{Ein bestimmter Strahl \(\mathrm{a}_{1}\).}

\end{Facing}

\begin{Facing}
\NFolio{S1}{425}2) \Sp{Dem unendlich entfernten Strahl \(\mathrm{Q}\)} (II, 2, b):

\Across
\NFolioR{S1}{425}2) \Sp{Ein bestimmter endlich entfernter Strahl \(\mathrm{Q}_{1}\).}

\end{Facing}

\begin{Facing}
3) \Sp{Einem gewissen besonderen Strahl \(\mathrm{R}\):}

\Across
3) \Sp{Der unendlich entfernte Strahl \(\mathrm{R}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{Den einzelnen Seiten \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) des Hauptdreiseits} (als Strahlen angesehen):

\Across
4) \Sp{Die gesammten Strahlen der Strahlbüschel \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\).}

\end{Facing}

\begin{Facing}
5) \Sp{Den gesammten Strahlen der Strahlbüschel \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\):}

\Across
5) \Sp{Die einzelnen (Haupt-) Strahlen \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\).}

\end{Facing}

\begin{Facing}
6) \Sp{Den drei Hauptgeraden \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\)} (als Gebilde angesehen):

\Across
6) \Sp{Die drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\).}

\end{Facing}

\begin{Facing}
7) \Sp{Irgend einem Strahlbüschel \(\mathfrak{B}\), d. h. irgend einem Puncte \(\mathfrak{B}\) und den gesammten durch ihn gehenden Strahlen:}

\Across
7) \Sp{Ein bestimmter Kegelschnitt \([\mathfrak{B}_{1}]\), der dem Hauptdreiseit \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) eingeschrieben ist, und dessen sämmtliche Tangenten} (III, 2, a);

\end{Facing}

\Center{oder schlechthin:}
\begin{Facing}
\Sp{Irgend einem Puncte \(\mathfrak{B}\), welcher nicht in einer der drei Hauptgeraden \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) liegt:}

\Across
\Sp{Ein bestimmter Kegelschnitt \([\mathfrak{B}_{1}]\), welcher dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben ist;}

\end{Facing}

\Center{und also:}
\begin{Facing}
\Sp{Den gesammten Puncten, welche nicht in den drei Hauptgeraden \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) liegen:}

\Across
\Sp{Die gesammten Kegelschnitte \([\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}]\), welche dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben sind;}

\end{Facing}

\begin{Facing}
\Sp{Den Puncten in den drei Hauptgeraden \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\)}\FnM{or14}:

\Across
\Sp{Die Puncte in den drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\)}\FnAgain{}.

\end{Facing}\FnT{or14}{Und zwar sind die Geraden \(\mathrm{r}\) und \(\mathrm{z}_{1}\), \(\mathrm{s}\) und \(\mathrm{y}_{1}\), \(\mathrm{t}\) und \(\mathrm{x}_{1}\), in Ansehung der entsprechenden Punctepaare, projectivisch.}

\begin{Facing}
8) \Sp{Irgend einer Geraden \(\mathrm{g}\), d. h. der Schaar Puncte, die in irgend einer Geraden \(\mathrm{g}\) liegen:}

\Across
8) \Sp{Eine Schaar Kegelschnitte \([\mathrm{g}_{1}]\), d. h. alle Kegelschnitte, welche die drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) und eine bestimmte vierte Gerade \(\mathrm{g}_{1}\) berühren.}

\end{Facing}

\begin{Facing}
9) \Sp{Jener besonderen} (3) \Sp{Geraden \(\mathrm{R}\):}

\Across
9) \Sp{Die Schaar Parabeln \([\mathrm{R}_{1}]\), d. h. alle Parabeln, welche dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben werden können.}

\end{Facing}

\begin{Facing}
10) \Sp{Da die Gerade \(\mathrm{g}\)} (8) \Sp{der besonderen Geraden \(\mathrm{R}\) nur} \NFolio{S1}{426}\Sp{in einem einzigen Punct begegnet:}

\Across
10) \Sp{So befindet sich unter der Schaar Kegelschnitte \([\mathrm{g}_{1}]\),} \NFolioR{S1}{426}\Sp{(welche vier Gerade \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), \(\mathrm{g}_{1}\) berühren) nur eine einzige Parabel.}

\end{Facing}

\begin{Facing}
11) \Sp{Geht die Gerade \(\mathrm{g}\) durch einen der drei Hauptpuncte \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\)} (5):

\Center{U. s. w.}
\Across
11) \Sp{So vereinigt sich die Gerade \(\mathrm{g}_{1}\) mit einer der drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), die dann von der Schaar Kegelschnitte \([\mathrm{g}_{1}]\) in einem bestimmten Punct berührt wird.} U. s. w.

\end{Facing}

\Head{B.}
\begin{Facing}
1) \Sp{Irgend zwei Strahlen \(\mathrm{a}\), \(\mathrm{b}\);}

\Across
1) \Sp{Zwei bestimmte Strahlen \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{dem durch sie bestimmten Punct \(\mathfrak{B}\), d. h. ihrem Durchschnittspunct;}

\Across
\Sp{der durch sie und durch die Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) bestimmte Kegelschnitt \([\mathfrak{B}_{1}]\);}

\end{Facing}

\begin{Facing}
\Sp{und dem durch sie und durch die Hauptgeraden \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) bestimmten Kegelschnitt \([\mathfrak{T}]\):}

\Across
\Sp{der durch sie bestimmte Punct, d. h. ihr Durchschnittspunct \(\mathfrak{T}_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{Irgend einem Kegelschnitt \([\mathfrak{T}]\) (der dem Hauptdreiseit \(\mathrm{rst}\) eingeschrieben ist);}

\Across
2) \Sp{Ein bestimmter Punct \(\mathfrak{T}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{irgend einem Punct \(\mathfrak{P}\) in dessen Umfang:}

\Across
\Sp{ein bestimmter Kegelschnitt \([\mathfrak{P}_{1}]\), der durch ihn geht (und dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben ist);}

\end{Facing}

\begin{Facing}
\Sp{und dem ihn in diesem Puncte berührenden Strahl \(\mathrm{a}\):}

\Across
\Sp{der in ihm von diesem Kegelschnitte berührte Strahl \(\mathrm{a}_{1}\).}

\end{Facing}

\begin{Facing}
3) \Sp{Irgend einem Kegelschnitt \([\mathfrak{T}]\);}

\Across
3) \Sp{Ein bestimmter Punct \(\mathfrak{T}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{der Schaar Puncte \(\mathfrak{P}\), die in seinem Umfange liegen:}

\Across
\Sp{die Schaar Kegelschnitte \([\mathfrak{P}_{1}]\), die durch ihn gehen;}

\end{Facing}

\begin{Facing}
\Sp{und den gesammten Strahlen, die ihn berühren:}

\Across
\Sp{die gesammten Strahlen des Strahlbüschels \(\mathfrak{T}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{Da von der Schaar Puncte \(\mathfrak{P}\), die in dem Kegelschnitte \([\mathfrak{T}]\) liegen} (3), \Sp{im Allgemeinen und höchstens zwei in die besondere Gerade \(\mathfrak{R}\)\Sic{93} fallen:}

\Across
4) \Sp{So sind unter der Schaar Kegelschnitte \([\mathfrak{P}_{1}]\), (welche drei Gerade \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) berühren und durch einen Punct \(\mathfrak{T}_{1}\) gehen), im Allgemeinen und höchstens zwei Parabeln.}

\end{Facing}

\begin{Facing}
\NFolio{S1}{427}5) \Sp{Da irgend zwei Kegelschnitte \([\mathfrak{M}]\), \([\mathfrak{N}]\) (die dem Dreiseit \(\mathrm{rst}\) eingeschrieben sind) einander im Allgemeinen und höchstens in vier Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) schneiden:}

\Center{U. s. w.}
\Across
\NFolioR{S1}{427}5) \Sp{So giebt es im Allgemeinen und höchstens vier Kegelschnitte \([\mathfrak{a}_{1}]\), \([\mathfrak{b}_{1}]\), \([\mathfrak{c}_{1}]\), \([\mathfrak{d}_{1}]\), welche durch zwei bestimmte Puncte \(\mathfrak{M}_{1}\), \(\mathfrak{N}_{1}\) gehen (und drei Gerade \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) berühren).}

\Center{U. s. w.}
\end{Facing}

\Head{C.}
\begin{Facing}
1) \Sp{Irgend einem Kegelschnitt, der irgend zwei der drei Hauptgeraden \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) berührt, z. B. irgend einem Kegelschnitt \([\mathrm{rs}]\), der \(\mathrm{r}\), \(\mathrm{s}\) berührt; der Schaar Puncte \(\mathfrak{P}\), die in seinem Umfange liegen; (und der Schaar Strahlen \(\mathrm{a}\), die ihn berühren):}

\Across
1) \Sp{Ein bestimmter Kegelschnitt, der die entsprechenden zwei Hauptgeraden (\(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\)) berührt, also z. B. ein bestimmter Kegelschnitt \([\mathrm{z}_{1}\mathrm{y}_{1}]\); die Schaar Kegelschnitte \([\mathfrak{P}_{1}]\), die ihn berühren; (und die Schaar Strahlen \(\mathrm{a}_{1}\), die ihn (und diese Kegelschnitte) berühren).}

\end{Facing}

\begin{Facing}
2) \Sp{Da von der Schaar Puncte \(\mathfrak{P}\)} (1) \Sp{des Kegelschnittes \([\mathrm{rs}]\) im Allgemeinen und höchstens zwei in der besonderen Geraden \(\mathrm{R}\) liegen:}

\Across
2) \Sp{So sind unter der Schaar Kegelschnitte \([\mathfrak{P}_{1}]\), (die einen Kegelschnitt \([\mathrm{z}_{1}\mathrm{y}_{1}]\), zwei Tangenten \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\) desselben und eine dritte Gerade \(\mathrm{x}_{1}\) berühren), im Allgemeinen zwei Parabeln.}

\end{Facing}

\begin{Facing}
3) \Sp{Da irgend zwei Kegelschnitte \([\mathrm{rs}]\) einander im Allgemeinen in vier Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) schneiden:}

\Center{U. s. w.}
\Across
3) \Sp{So können irgend zwei Kegelschnitte \([\mathrm{z}_{1}\mathrm{y}_{1}]\) im Allgemeinen von vier bestimmten Kegelschnitten \([\mathfrak{a}_{1}]\), \([\mathfrak{b}_{1}]\), \([\mathfrak{c}_{1}]\), \([\mathfrak{d}_{1}]\) berührt werden.} U. s. w.

\end{Facing}

\Head{D.}
\begin{Facing}
1) \Sp{Irgend einer beliebigen Curve \(\mathrm{C}\) des \(\mathrm{n}^{\text{ten}}\) Grades:}

\Across
1) \Sp{Eine bestimmte Curve \(\mathrm{C}_{1}\) der \(2\mathrm{n}(\mathrm{n}-1)^{\text{ten}}\) Classe} (III, 2, b).

\end{Facing}

\begin{Facing}
\Sp{Da durch jeden der drei Hauptpuncte \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\) im Allgemeinen \(\mathrm{n}(\mathrm{n}-1)\) Strahlen gehen, welche die gegebene Curve \(\mathrm{C}\) berühren:}

\Across
\Sp{So muss jede der drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) im Allgemeinen \(\mathrm{n}(\mathrm{n}-1)\) mal von der genannten Curve \(\mathrm{C}_{1}\) berührt werden.}

\end{Facing}

\Center{U. s. w.}
\begin{Facing}
\NFolio{S1}{428}2) \Sp{Irgend einem beliebigen Kegelschnitt \(\mathrm{C}\), der keine der drei Hauptgeraden \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) berührt,}

\Across
\NFolioR{S1}{428}2) \Sp{Eine bestimmte Curve \(\mathrm{C}_{1}\) vierter Classe, die jede der drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) doppelt berührt;}

\end{Facing}

\begin{Facing}
\Sp{der Schaar Puncte \(\mathfrak{P}\), die in seinem Umfange liegen, und der Schaar Strahlen \(\mathrm{a}\), die ihn in diesen Puncten berühren:}

\Across
\Sp{die Schaar Kegelschnitte \([\mathfrak{P}_{1}]\), die sie berühren, und die Schaar Tangenten \(\mathrm{a}_{1}\), die sie mit diesen (in den Berührungspuncten) gemein hat.}

\end{Facing}

\begin{Facing}
3) \Sp{Irgend einem beliebigen Kegelschnitt \(\mathrm{C}\), welcher durch jeden der drei Hauptpuncte \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\) geht:}

\Center{U. s. w.}
\Across
3) \Sp{Eine solche Curve \(\mathrm{C}_{1}\) vierter Classe, die drei singuläre Puncte hat, in denen sie von den drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) berührt wird, und die in einer Geraden liegen.}

\Center{U. s. w.}
\end{Facing}

Hiernach sieht man, wie die gegenseitige Beziehung der Ebenen \(\varepsilon\), \(\varepsilon_{1}\), (oder der Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\)), mit der gegenseitigen Beziehung der neuen\Sic{94} Ebenen \(\varepsilon\), \(\varepsilon_{1}\) (II) einerseits \Sp{übereinstimmt}, und andererseits sich von dieser \Sp{unterscheidet}; nämlich sie stimmt dem Umfange nach ganz mit der letzteren überein, so dass alle jene Eigenschaften, Sätze, Aufgaben etc., von welchen oben (II, 3) Erwähnung geschah, sich eben so vielfältig durch sie umwandeln lassen, und dass überhaupt alle daselbst gemachten Bemerkungen auch auf sie Anwendung finden; dagegen aber unterscheidet sie sich von der anderen durch die Art der entsprechenden Elemente, und zwar dergestalt, dass wenn z. B. irgend ein Satz über Figuren in den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) gegeben ist, dann der entsprechende Satz in den neuen Ebenen \(\varepsilon\), \(\varepsilon_{1}\) (oder in den Strahlbüscheln \(\mathfrak{D}\), \(\mathfrak{D}_{1}\)) unmittelbar daraus abgeleitet werden kann, wenn man hier überall: \Sp{Gerade}, \Sp{Punct}, \Sp{Hauptdreiseit}, \Sp{eingeschriebener Kegelschnitt}, u. s. w. (oder bei \(\mathfrak{D}\), \(\mathfrak{D}_{1}\): \Sp{Ebene}, \Sp{Strahl}, \Sp{Hauptdreiflach}, \Sp{eingeschriebene Kegelfläche} etc.) setzt, wo dort, respective: \Sp{Punct}, \Sp{Gerade}, \Sp{Hauptdreieck}, \Sp{umschriebener Kegelschnitt}, u. s. w. steht; und auch umgekehrt. Das Zugleichstattfinden der einander entsprechenden Eigenschaften und Sätze in den verschiedenartigen und verschiedenartig auf einander bezogenen Gebilde-Paaren \(\varepsilon\) und \(\varepsilon_{1}\), \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\), ist eine nothwendige und natürliche Folge davon, dass die beiderseitigen Beziehungen durch das Strahlsystem \([\mathrm{AA}_{1}]\) bewirkt worden. Aus denselben Gründen findet übrigens auch sogar eine Abhängigkeit zwischen den Eigenschaften irgend zweier ungleichartigen Gebilde statt, was, wie folgt, gezeigt werden kann.

2) Man kann nämlich auch zwei ungleichartige Gebilde, z. B. die Ebene \(\varepsilon\) und den Strahlbüschel \(\mathfrak{D}_{1}\), mittelst des Strahlsystems \([\mathrm{AA}_{1}]\) auf \NFolio{S1}{429}einander beziehen. Werden zu diesem Endzweck die Puncte, in welchen \(\varepsilon\) von den Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) getroffen wird, wie oben (II), durch \(\mathfrak{r}\), \(\mathfrak{s}\), der durch sie gehende Strahl durch \(\mathrm{x}\), und werden andererseits die Ebenen in \(\mathfrak{D}_{1}\), welche durch die Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) gehen, wie oben (III) durch \(\zeta_{1}\), \(\eta_{1}\), ihre Durchschnittslinie durch \(\mathrm{t}_{1}\), wird ferner der Punct, in welchem \(\varepsilon\) vom Strahle \(\mathrm{t}_{1}\) getroffen wird, durch \(\mathfrak{t}\), und werden die Geraden, in welchen sie von den Ebenen \(\zeta_{1}\), \(\eta_{1}\) geschnitten wird, durch \(\mathrm{z}\), \(\mathrm{y}\); und wird endlich diejenige Ebene in \(\mathfrak{D}_{1}\), welche durch den Strahl \(\mathrm{x}\) geht, durch \(\xi_{1}\), und werden die Strahlen, in welchen sie die Ebenen \(\zeta_{1}\), \(\eta_{1}\) schneidet (oder welche durch jene Puncte \(\mathfrak{r}\), \(\mathfrak{s}\) gehen), durch \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\) bezeichnet: so kann, in ähnlichem Sinne, wie oben (II und III), das Dreieck \(\mathfrak{rst}\) \Sp{Hauptdreieck} der Ebene \(\varepsilon\), und das Dreiflach \(\zeta_{1}\eta_{1}\xi_{1}\) \Sp{Hauptdreiflach} des Strahlbüschels \(\mathfrak{D}_{1}\), und ferner können z. B. derjenige Punct \(\mathfrak{a}\) in \(\varepsilon\) und diejenige Ebene \(\alpha_{1}\) in \(\mathfrak{D}_{1}\), welche beide durch irgend einen und denselben Strahl \(\mathrm{a}\) des Strahlsystems \([\mathrm{AA}_{1}]\) bestimmt werden, \Sp{entsprechende Elemente} der Gebilde \(\varepsilon\), \(\mathfrak{D}_{1}\) genannt werden, u. s. w., so dass sich alsdann zwischen diesen zwei Gebilden eine analoge Beziehungstabelle aufstellen lässt, wie oben zwischen gleichartigen Gebilde-Paaren; was etwa durch folgende einzelne Beispiele erläutert werden mag:

\Center{\(\alpha\)) \Sp{Den Elementen und Gebilden}}
\Center{\Sp{in der Ebene \(\varepsilon\) \(\ldots\) entsprechen \(\ldots\) im Strahlbüschel \(\mathfrak{D}_{1}\):}}
\begin{Facing}
1) \Sp{Irgend einem Puncte \(\mathfrak{a}\)} (im Allgemeinen):

\Across
1) \Sp{Eine bestimmte Ebene \(\alpha_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{Irgend einer Geraden \(\mathrm{l}\), d. h. den gesammten Puncten, die in irgend einer Geraden \(\mathrm{l}\) liegen, welche durch keinen der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht:}

\Across
2) \Sp{Eine bestimmte Kegelfläche \([\mathrm{l}_{1}]\), d. h. die gesammten Berührungsebenen einer Kegelfläche zweiten Grades, welche dem Hauptdreiflach \(\zeta_{1}\eta_{1}\xi_{1}\) eingeschrieben ist.}

\end{Facing}

\begin{Facing}
3) \Sp{Irgend einem Strahlbüschel \(\mathfrak{B}\), d. h. den gesammten Geraden, die durch irgend einen Punct \(\mathfrak{B}\) gehen, welcher in keiner der drei Hauptgeraden \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) liegt:}

\Across
3) \Sp{Eine bestimmte Schaar Kegelflächen \([\mathfrak{B}_{1}]\) zweiten Grades, welche ausser den drei Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) eine bestimmte vierte Ebene \(\mathfrak{B}_{1}\) berühren.}

\end{Facing}

\begin{Facing}
4) \Sp{Irgend einem dem Hauptdreieck \(\mathfrak{rst}\) umschriebenen Kegelschnitt \([\mathrm{l}]\):}

\Across
4) \Sp{Ein bestimmter Strahl \(\mathrm{l}_{1}\)} (oder Ebenenbüschel \(\mathrm{l}_{1}\)), \Sp{der in keiner der 3 Hauptebenen \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) liegt.}

\end{Facing}

\begin{Facing}
5) \Sp{Irgend einem Kegelschnitt, welcher durch irgend} \NFolio{S1}{430}\Sp{zwei Hauptpuncte geht, etwa einem Kegelschnitt \([\mathfrak{rs}]\):}

\Across
5) \Sp{Eine Kegelfläche zweiten Grades, welche die entsprechenden \NFolioR{S1}{430}zwei Hauptebenen berührt, also eine Kegelfläche \([\zeta_{1}\eta_{1}]\).}

\end{Facing}

Oder denkt man sich nun eine neue Ebene \(\mathrm{E}_{1}\), welche den Strahlbüschel \(\mathfrak{D}_{1}\) schneidet, und behält die oben (1) für die Hauptelemente derselben festgesetzten Bezeichnungen und Benennungen bei, so hat man zwischen den Ebenen \(\varepsilon\), \(\mathrm{E}_{1}\) folgende gegenseitige Beziehung:

\Center{\(\beta\)) \Sp{Den Elementen und Gebilden}}
\Center{\Sp{in der Ebene \(\varepsilon\) \(\ldots\) entsprechen \(\ldots\) in der Ebene \(\mathrm{E}_{1}\):}}
\begin{Facing}
1) \Sp{Irgend einem Punct \(\mathfrak{a}\) im Allgemeinen:}

\Across
1) \Sp{Irgend eine bestimmte Gerade \(\mathrm{a}_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{Den gesammten Puncten, welche in einer der drei Hauptgeraden \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) liegen:}

\Across
2) \Sp{Eine und dieselbe Gerade, nämlich eine der drei Hauptgeraden \(\mathrm{x}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{z}_{1}\).}

\end{Facing}

\begin{Facing}
3) \Sp{Den einzelnen Hauptpuncten \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
3) \Sp{Die sämmtlichen Strahlen der Hauptstrahlbüschel \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{Einem gewissen besonderen Punct \(\mathfrak{R}\):}

\Across
4) \Sp{Die unendlich entfernte Gerade \(\mathrm{R}_{1}\).}

\end{Facing}

\begin{Facing}
5) \Sp{Irgend einer Geraden \(\mathrm{g}\), welche durch keinen der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht; der Schaar Puncte, die in ihr liegen:}

\Across
5) \Sp{Ein bestimmter Kegelschnitt \([\mathrm{g}_{1}]\), welcher dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben ist; die Schaar Gerader, die ihn berühren.}

\end{Facing}

\Center{Daher:}
\begin{Facing}
\Sp{Den gesammten Geraden (in der Ebene):}

\Across
\Sp{Die gesammten Kegelschnitte \([\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}]\).}

\end{Facing}

\begin{Facing}
6) Der unendlich entfernten Geraden \(\mathrm{Q}\):

\Across
6) Ein bestimmter besonderer Kegelschnitt \([\mathrm{Q}_{1}]\).

\end{Facing}

\begin{Facing}
7) \Sp{Irgend einer Geraden, welche durch einen der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht; der Schaar Puncte, die in ihr liegen:}

\Across
7) \Sp{Ein bestimmter Punct, der in einer der drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) liegt; die Schaar Gerader, die durch ihn gehen.}

\end{Facing}

\Center{Oder:}
\begin{Facing}
\Sp{Irgend einer Geraden, welche durch einen der drei Hauptpuncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) geht:}

\Across
\Sp{Ein bestimmter Strahlbüschel, dessen Mittelpunct in einer der drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) liegt.}

\end{Facing}

\NFolio{S1}{431}\Center{Und also:}
\begin{Facing}
\Sp{Den gesammten Strahlen eines der drei Strahlbüschel \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
\Sp{Die gesammten Puncte der entsprechenden Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\)\Sic{95}.}

\end{Facing}

\begin{Facing}
8) \Sp{Irgend einem Strahlbüschel \(\mathfrak{B}\), d. h. den gesammten Geraden, welche durch irgend einen Punct \(\mathfrak{B}\) gehen, (der in keiner der drei Hauptgeraden \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) liegt):}

\Across
8) \Sp{Eine Schaar Kegelschnitte \([\mathrm{B}_{1}]\), d. h. alle Kegelschnitte, welche ausser den drei Hauptgeraden \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) noch eine bestimmte vierte Gerade \(\mathrm{B}_{1}\) berühren.}

\end{Facing}

\begin{Facing}
9) \Sp{Dem besonderen Strahlbüschel \(\mathfrak{R}\)} (4):

\Across
9) \Sp{Die Schaar Parabeln \([\mathrm{R}_{1}]\), (welche dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben werden können).}

\end{Facing}

\begin{Facing}
10) \Sp{Da von den Strahlen des Strahlbüschels \(\mathfrak{B}\)} (8) \Sp{nur ein einziger durch den besonderen Punct \(\mathfrak{R}\) geht:}

\Across
10) \Sp{So befindet sich unter der Schaar Kegelschnitte \([\mathrm{B}_{1}]\), welche irgend vier Gerade \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), \(\mathrm{B}_{1}\) berühren, nur eine einzige Parabel} (9).

\end{Facing}

\begin{Facing}
11) \Sp{Irgend einem Kegelschnitt \([\mathrm{T}]\), welcher dem Hauptdreieck \(\mathfrak{rst}\) umschrieben ist; der Schaar Puncte, welche in ihm liegen; und der Schaar Gerader, welche ihn berühren:}

\Across
11) \Sp{Ein bestimmter Punct \(\mathfrak{T}_{1}\); die Schaar Gerader, die durch ihn gehen} (d. i. der Strahlbüschel \(\mathfrak{T}_{1}\)); \Sp{und die Schaar Kegelschnitte \([\mathfrak{T}_{1}]\), die durch ihn gehen (und dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben sind).}

\end{Facing}

\Center{Daher:}
\begin{Facing}
\Sp{Den gesammten Kegelschnitten \([\mathfrak{rst}]\):}

\Across
\Sp{Die gesammten Puncte.}

\end{Facing}

\begin{Facing}
12) \Sp{Da der Kegelschnitt \([\mathrm{T}]\)} (11) \Sp{im Allgemeinen und höchstens von zwei Strahlen des Strahlbüschels \(\mathfrak{R}\)} (9) \Sp{berührt wird:}

\Across
12) \Sp{So sind unter der Schaar Kegelschnitte \([\mathfrak{T}_{1}]\), welche durch einen Punct \(\mathfrak{T}_{1}\) gehen und drei Gerade \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) berühren im Allgemeinen zwei Parabeln \([\mathrm{R}_{1}]\).}

\end{Facing}

\begin{Facing}
13) \Sp{Der Schaar Kegelschnitte \([\mathrm{P}]\), welche durch irgend einen Punct \(\mathfrak{P}\) gehen, (und dem Hauptdreieck \(\mathfrak{rst}\) umschrieben sind):}

\Across
13) \Sp{Die Schaar Puncte \(\mathfrak{P}_{1}\), welche in irgend einer Geraden \(\mathrm{P}_{1}\) liegen, (die durch keinen der drei Hauptpuncte \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\) geht).}

\end{Facing}

\begin{Facing}
\NFolio{S1}{432}14) \Sp{Der Schaar Kegelschnitte \([\mathrm{G}]\), welche irgend eine Gerade \(\mathrm{G}\) berühren (und dem Hauptdreieck \(\mathfrak{rst}\) umschrieben sind):}

\Across
\NFolioR{S1}{432}14) \Sp{Die Schaar Puncte \(\mathfrak{G}_{1}\), welche in einem bestimmten Kegelschnitt \([\mathfrak{G}_{1}]\) liegen, (der dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben ist).}

\end{Facing}

\begin{Facing}
15) \Sp{Der Schaar Parabeln \([\mathrm{Q}]\), die dem Hauptdreieck \(\mathfrak{rst}\) umschrieben werden können:}

\Across
15) \Sp{Die Schaar Puncte \(\mathfrak{Q}_{1}\) des besonderen (dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschriebenen) Kegelschnittes \([\mathfrak{Q}_{1}]\).}

\end{Facing}

\begin{Facing}
16) \Sp{Unter der Schaar Kegelschnitte \([\mathrm{P}]\), welche durch vier gegebene Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), \(\mathfrak{P}\) gehen} (13), \Sp{befinden sich im Allgemeinen zwei Parabeln;}

\Across
16) \Sp{Weil die Gerade \(\mathrm{P}_{1}\) mit dem Kegelschnitt \([\mathfrak{Q}_{1}]\) im Allgemeinen und höchstens zwei Puncte gemein hat.}

\end{Facing}

\begin{Facing}
17) \Sp{Da irgend zwei Kegelschnitte \([\mathrm{M}]\), \([\mathrm{N}]\), (welche dem Hauptdreieck \(\mathfrak{rst}\) umschrieben sind), im Allgemeinen und höchstens von vier Geraden \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) berührt werden:}

\Across
17) \Sp{So giebt es im Allgemeinen und höchstens vier Kegelschnitte \([\mathfrak{a}_{1}]\), \([\mathfrak{b}_{1}]\), \([\mathfrak{c}_{1}]\), \([\mathfrak{d}_{1}]\), welche drei gegebene Gerade \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) berühren und durch zwei gegebene Puncte \(\mathfrak{M}_{1}\), \(\mathfrak{N}_{1}\) gehen.}

\end{Facing}

\begin{Facing}
18) \Sp{Durch drei gegebene Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) gehen im Allgemeinen und höchstens vier Kegelschnitte \([\mathrm{a}]\), \([\mathrm{b}]\), \([\mathrm{c}]\), \([\mathrm{d}]\), wovon jeder irgend zwei gegebene Gerade \(\mathrm{M}\), \(\mathrm{N}\) berührt:}

\Center{U. s. w.}
\Across
18) \Sp{Weil irgend zwei Kegelschnitte \([\mathfrak{M}_{1}]\), \([\mathfrak{N}_{1}]\), welche dem Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) eingeschrieben sind, einander im Allgemeinen und höchstens in irgend vier Puncten \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\) schneiden.} U. s. w.

\end{Facing}

Wenn insbesondere die Ebene \(\mathrm{E}_{1}\) mit der Ebene \(\varepsilon\) zusammenfällt, dann decken sich das Hauptdreiseit \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) und das Hauptdreieck \(\mathfrak{rst}\), und es finden sodann einige merkwürdige Umstände statt, welche später berücksichtigt werden mögen. Ebenso giebt es eine besondere gegenseitige Lage für die Ebene \(\varepsilon\) und für den Strahlbüschel \(\mathfrak{D}_{1}\), durch welche eigenthümliche interessante Umstände verursacht werden, und welche gehörigen Orts (im zweiten Abschnitte) ausführlich entwickelt werden sollen.

3) Es kann nun ferner noch erinnert werden, dass, da alles, was soeben über die zwei Ebenen \(\varepsilon\), \(\mathrm{E}_{1}\) bemerkt worden, ähnlicherweise von zwei Strahlbüscheln \(\mathfrak{D}\), \(\mathrm{D}_{1}\), oder da überhaupt alles, was in den vorstehenden Betrachtungen über die Ebenenpaare \(\varepsilon\) und \(\varepsilon_{1}\) (II), \(\mathrm{E}\) und \(\mathrm{E}_{1}\) (1), \(\varepsilon\) und \(\mathrm{E}_{1}\) (2) gesagt und angedeutet worden, ähnlicherweise von Strahlbüschelpaaren \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\) (III), \(\mathrm{D}\) und \(\mathrm{D}_{1}\), \(\mathfrak{D}\) und \(\mathrm{D}_{1}\) gilt, dass also, sage ich, \NFolio{S1}{433}\Sp{die gesammten Resultate, welche in den vorstehenden Betrachtungen} (von II bis hierher), \Sp{theils entwickelt, theils bloss angedeutet worden, sich mittelst der Strahlbüschelpaare \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\), \(\mathrm{D}\) und \(\mathrm{D}_{1}\), \(\mathfrak{D}\) und \(\mathrm{D}_{1}\) auf die Kugelfläche übertragen lassen} (siehe Anmerk. \Go{or-I19-s34}{§ 34} und \Go{or-I19-s48}{§ 48}).

V. Bei den vorstehenden Betrachtungen sind, ähnlicherweise wie bei vielen früheren Betrachtungen, verschiedene besondere Fälle möglich, die nämlich dadurch entstehen, dass man den Axen \(\mathrm{A}\), \(\mathrm{A}_{1}\) und den Gebilden \(\varepsilon\) und \(\varepsilon_{1}\), \(\mathfrak{D}\) und \(\mathfrak{D}_{1}\), u. s. w. eigenthümliche Lage zukommen lässt, dass man z. B. die eine oder andere Axe, oder das eine oder andere Gebilde in unendliche Ferne versetzt, u. s. w.; dadurch erhalten dann auch die Resultate eigenthümliche Aussagen, wodurch sie oft mehr Interesse erregen, als die allgemeinen Resultate. In der Folge wird sich Gelegenheit darbieten, alle diese Fälle zu erörtern, wo alsdann nach vorangegangener Entwickelung der Eigenschaften projectivischer Ebenen und Strahlbüschel die Masse der Resultate etwas ausgedehnter und umfassender sein wird. Hier mag zum Schlusse mit den betrachteten Figuren noch folgendes Manöver vorgenommen werden, wodurch einige Eigenschaften, die vorhin mit Stillschweigen übergangen worden, klarer und bestimmter hervortreten, und wodurch man eines Theils eine freiere Uebersicht über die vorhergehenden Betrachtungen, über deren Zusammenhang und über die daraus entsprungenen Resultate gewinnt.

Das den obigen Betrachtungen zu Grunde liegende Strahlsystem \([\mathrm{AA}_{1}]\), welches einerseits durch zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), und andererseits durch zwei Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) erzeugt wird, indem nämlich jeder Strahl desselben sowohl durch irgend zwei Puncte dieser Geraden, als durch irgend zwei Ebenen dieser Ebenenbüschel bestimmt wird, kann durch Veränderung der Lage dieser Gebilde in folgende besondere Fälle übergehen. Man kann nämlich einerseits die Geraden, für sich betrachtet, so legen, dass sie einander schneiden, mithin in irgend einer Ebene liegen, die durch \(\varepsilon_{2}\) bezeichnet werden mag, wodurch dann offenbar alle Strahlen in diese Ebene hineingezogen werden, und zwar dergestalt, dass sie genau die gesammten Strahlen (Geraden) dieser Ebene sind; und andererseits kann man die Ebenenbüschel, für sich betrachtet, so legen, dass ihre Axen sich schneiden, dass sie mithin in irgend einem Strahlbüschel liegen, der durch \(\mathfrak{D}_{2}\) bezeichnet werden mag, wodurch dann offenbar alle jene Strahlen in diesen Strahlbüschel zusammengedrängt werden, und zwar dergestalt, dass sie genau, oder einfach, die gesammten Strahlen dieses Strahlbüschels sind. Denkt man sich nun nebst diesen zwei besonderen Strahlsystemen \(\varepsilon_{2}\) und \(\mathfrak{D}_{2}\) auch noch zugleich jenes ursprüngliche Strahlsystem \([\mathrm{AA}_{1}]\), und bezeichnet das letztere, um anzudeuten, dass es im Raume beliebig liege, durch \(\mathrm{R}\), so findet alsdann zwischen den drei Strahlsystemen \(\mathrm{R}\), \(\varepsilon_{2}\), \(\mathfrak{D}_{2}\) \NFolio{S1}{434}die Beziehung statt, dass jedem beliebigen Strahl in einem derselben, irgend ein bestimmter Strahl, sowohl in dem einen, als in dem anderen, der zwei übrigen (Strahlsysteme) entspricht; z. B. irgend einem Strahl \(\mathrm{a}\) in \(\mathrm{R}\), welcher die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in den Puncten \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) trifft, und in welchem sich die zwei Ebenen \(\alpha\), \(\alpha_{1}\) der Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) schneiden, entspricht in \(\varepsilon_{2}\) ein bestimmter Strahl \(\mathfrak{aa}_{1}\), und in \(\mathfrak{D}_{2}\) ein bestimmter Strahl \(\alpha\alpha_{1}\) (d. i. die Durchschnittslinie der Ebenen \(\alpha\), \(\alpha_{1}\)). Daher ist leicht zu erachten, dass gewisse Eigenschaften, welche einem der drei Strahlsysteme zukommen, auch in irgend einer entsprechenden Form auf die jedesmaligen beiden übrigen Systeme übergehen müssen, und zwar beruht diese Abhängigkeit vornehmlich auf den projectivischen Eigenschaften der Grundgebilde, d. h. auf den vielfältigen projectivischen Beziehungen der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und der Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\). Man denke sich z. B. im ersten Strahlsystem \(\mathrm{R}\) irgend eine Schaar Strahlen, welche in einem einfachen Hyperboloïd liegen, so werden durch sie einerseits die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und andererseits die Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectivisch auf einander bezogen, und daher werden im Allgemeinen die ihnen entsprechenden Strahlen in \(\varepsilon_{2}\) einen Kegelschnitt umhüllen, welcher die Hauptgeraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) berührt (\Go{or-I19-s38}{§ 38}, IV), und die ihnen entsprechenden Strahlen in \(\mathfrak{D}_{2}\) werden in einer Kegelfläche zweiten Grades liegen, welche durch die Axen (der Hauptebenenbüschel) \(\mathrm{A}\), \(\mathrm{A}_{1}\) geht (\Go{or-I19-s38}{§ 38}, II). Werden diejenigen zwei Puncte der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\varepsilon_{2}\), welche in ihrem gegenseitigen Durchschnitte vereinigt sind, durch \(\mathfrak{e}\), \(\mathfrak{e}_{1}\), und werden diejenigen zwei Ebenen der Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\), welche aufeinander fallen, durch \(\eta\), \(\eta_{1}\) bezeichnet, und wird ferner angenommen, es sei \(\mathrm{e}\) derjenige Strahl in \(\mathrm{R}\), welcher zugleich einerseits die Puncte \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) der Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) verbindet, und andererseits die Durchschnittslinie der Ebenen \(\eta\), \(\eta_{1}\) der Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) ist, so werden also, im Falle dieser Strahl \(\mathrm{e}\) zu der Schaar Strahlen des genannten Hyperboloïds gehört, einerseits die Hauptgeraden in \(\varepsilon_{2}\), und andererseits die Hauptebenenbüschel in \(\mathfrak{D}_{2}\), allemal perspectivisch sein, so dass folglich in jedem solchen Falle dem Hyperboloïd in \(\mathrm{R}\) irgend ein Punct \(\mathfrak{B}\) (der Projectionspunct der Hauptgeraden \(\mathrm{A}\), \(\mathrm{A}_{1}\)) in \(\varepsilon_{2}\), und irgend eine Ebene \(\beta\) (der perspectivische Durchschnitt der Hauptebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\)) in \(\mathfrak{D}_{2}\) entspricht. Einem Hyperboloïd aber, welches nicht durch den Strahl \(\mathrm{e}\) geht, wird in \(\varepsilon_{2}\) irgend ein Kegelschnitt, welcher dem Winkel \(\mathrm{AA}_{1}\) eingeschrieben und in \(\mathfrak{D}_{2}\) irgend eine Kegelfläche zweiten Grades, welche dem Winkel \(\mathrm{AA}_{1}\) umschrieben ist, entsprechen. Es ist klar, dass, wenn man umgekehrt die Hauptgeraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\varepsilon_{2}\) von irgend einem Puncte \(\mathfrak{B}\) aus perspectivisch, oder mittelst eines sie berührenden Kegelschnittes \([\mathrm{AA}_{1}]\) projectivisch auf einander bezieht, dass dann diesem Punct, oder diesem Kegelschnitt, irgend ein einfaches Hyperboloïd in \(\mathrm{R}\) entspricht, welches im ersten Falle durch den Strahl \(\mathrm{e}\) geht; und dass Entsprechendes \NFolio{S1}{435}in Hinsicht der Hauptebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\) stattfindet. Demnach entsprechen den gesammten einfachen Hyperboloïden in \(\mathrm{R}\), welche den Strahl \(\mathrm{e}\) gemein haben, einerseits die gesammten Puncte der Ebene \(\varepsilon_{2}\), und andererseits die gesammten Ebenen des Strahlbüschels \(\mathfrak{D}_{2}\); den gesammten Hyperboloïden in \(\mathrm{R}\) aber, welche nicht durch den Strahl \(\mathrm{e}\) gehen, entsprechen in \(\varepsilon_{2}\) die gesammten Kegelschnitte, welche dem Winkel \(\mathrm{AA}_{1}\) eingeschrieben, und in \(\mathfrak{D}_{2}\) die gesammten Kegelflächen zweiten Grades, welche dem Winkel \(\mathrm{AA}_{1}\) umschrieben sind. U. s. w.

Zufolge dieser Betrachtung lassen sich also zwischen den drei Strahlsystemen \(\mathrm{R}\), \(\varepsilon_{2}\), \(\mathfrak{D}_{2}\) ähnliche Beziehungstabellen aufstellen, wie oben (II, III u. IV). Die Form dieses Papiers gestattet aber nicht, die entsprechenden Eigenschaften \Sp{aller drei} Systeme neben einander zu stellen, wie es vermöge ihres Zusammenhanges eigentlich sein sollte. Sie sollen daher \Sp{nur paarweise} neben einander gesetzt werden, und zwar nur die zwei Paare \(\mathrm{R}\) und \(\varepsilon_{2}\), \(\varepsilon_{2}\) und \(\mathfrak{D}_{2}\). Die Fundamentaleigenschaften, auf denen die Beziehung dieser zwei Paare beruht, sind folgende:

\Center{\(\alpha\)) \Sp{Den Elementen und Figuren}}
\Center{in \(\varepsilon_{2}\) \(\ldots\) entsprechen \(\ldots\) in \(\mathrm{R}\):}
\begin{Facing}
1) \Sp{Irgend einem Strahle \(\mathrm{a}\):}

\Sp{(Dem unendlich entfernten Strahle \(\mathrm{Q}\):)}

\Across
1) \Sp{Irgend ein Strahl \(\mathrm{a}\).}

\Sp{(Der unendlich entfernte Strahl \(\mathrm{Q}\).)}

\end{Facing}

\begin{Facing}
2) \Sp{Irgend einem Puncte \(\mathfrak{B}\) als Mittelpunct eines Strahlbüschels angesehen:}

\Across
2) \Sp{Irgend ein einfaches Hyperboloïd \([\mathfrak{B}]\), welches durch \(\mathrm{A}\), \(\mathrm{A}_{1}\) und den Strahl \(\mathrm{e}\) geht.}

\end{Facing}

\begin{Facing}
3) \Sp{Also den gesammten Puncten:}

\Across
3) \Sp{Die gesammten einfachen Hyperboloïde, welche die drei Strahlen \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{e}\) gemein haben.}

\end{Facing}

\begin{Facing}
4) \Sp{Irgend einer Geraden \(\mathrm{g}\), das heisst, der Schaar Puncte, welche in ihr liegen:}

\Across
4) \Sp{Eine Schaar einfacher Hyperboloïde \([\mathrm{G}]\), welche ausser \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{e}\), irgend einen vierten Strahl \(\mathrm{g}\) gemein haben.}

\end{Facing}

\begin{Facing}
\Sp{(Der unendlich entfernten Geraden \(\mathrm{Q}\):)}

\Across
\Sp{(Die gesammten hyperbolischen Paraboloïde, welche durch die drei Strahlen \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{e}\) gehen.)}

\end{Facing}

\begin{Facing}
5) \Sp{Irgend einem Kegelschnitt \([\mathrm{AA}_{1}]\), welcher die Hauptgeraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) berührt:}

\Across
5) \Sp{Irgend ein einfaches Hyperboloïd \([\mathrm{AA}_{1}]\).}

\end{Facing}

\begin{Facing}
6) \Sp{Irgend einer Curve \(\mathrm{C}\); irgend einem Puncte \(\mathrm{P}\) in derselben; und der sie in demselben \NFolio{S1}{436}berührenden Tangente \(\mathrm{T}\):}

\Center{U. s. w.}
\Across
6) \Sp{Irgend eine geradlinige Fläche \(\mathrm{C}\); irgend ein sie berührendes einfaches Hyperboloïd \NFolioR{S1}{436}\(\mathrm{P}\); und der Strahl, längs dessen es dieselbe berührt.}

\Center{U. s. w.}
\end{Facing}

\Center{\(\beta\)) \Sp{Den Elementen und Figuren}}
\Center{in \(\varepsilon_{2}\) \(\ldots\) entsprechen \(\ldots\) in \(\mathfrak{D}_{2}\):}
\begin{Facing}
1) \Sp{Jedem Strahl (Geraden) \(\mathrm{a}\):}

\Across
1) \Sp{Irgend ein Strahl \(\mathrm{a}\).}

\end{Facing}

\begin{Facing}
2) \Sp{Jedem Punkt oder Strahlbüschel \(\mathfrak{B}\):}

\Across
2) \Sp{Eine Ebene oder ein ebener Strahlbüschel \(\beta\).}

\end{Facing}

\begin{Facing}
3) \Sp{Jeder Geraden \(\mathrm{g}\), als Gebilde, welches eine Schaar Punkte enthält, angesehen:}

\Across
3) \Sp{Irgend ein Ebenenbüschel \(\gamma\).}

\end{Facing}

\begin{Facing}
\Sp{(Der unendlich entfernten Geraden \(\mathrm{Q}\):)}

\Across
\Sp{(Ein bestimmter Ebenenbüschel.)}

\end{Facing}

\begin{Facing}
4) \Sp{Einem Kegelschnitt \([\mathrm{AA}_{1}]\), der die Hauptgeraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) berührt:}

\Across
4) \Sp{Eine Kegelfläche \([\mathrm{AA}_{1}]\) zweiten Grades, die durch die Hauptstrahlen \(\mathrm{A}\), \(\mathrm{A}_{1}\) geht.}

\end{Facing}

\begin{Facing}
5) \Sp{Irgend einem beliebigen Kegelschnitte \(\mathrm{C}\):}

\Across
5) \Sp{Irgend eine Kegelfläche zweiten Grades \(\gamma\).}

\end{Facing}

\begin{Facing}
6) \Sp{Irgend einer beliebigen Curve \(\mathrm{C}\); irgend einem Punkte \(\mathfrak{B}\) derselben; und der zugehörigen Tangente \(\mathrm{T}\);}

\Center{U. s. w.}
\Across
6) \Sp{Irgend eine bestimmte Kegelfläche \(\gamma\); irgend eine sie berührende Ebene \(\beta\); und ihr Berührungsstrahl \(\mathrm{t}\).}

\Center{U. s. w.}
\end{Facing}

Wird der Strahlbüschel \(\mathfrak{D}_{2}\) durch irgend eine Ebene \(\mathrm{E}_{2}\) geschnitten, so beruht die Beziehung der Ebenen \(\varepsilon_{2}\) und \(\mathrm{E}_{2}\) auf folgenden Fundamentaleigenschaften:

\Center{\(\gamma\)) \Sp{Den Elementen und Figuren}}
\Center{\Sp{in \(\varepsilon_{2}\) \(\ldots\) entsprechen \(\ldots\) in \(\mathrm{E}_{2}\):}}
\begin{Facing}
1) \Sp{Jedem Punkt oder Strahlbüschel \(\mathfrak{B}\):}

\Across
1) \Sp{Ein Strahl oder eine Gerade \(\mathrm{b}\).}

\end{Facing}

\begin{Facing}
2) \Sp{Jedem Strahl oder jeder Geraden \(\mathrm{g}\):}

\Across
2) \Sp{Ein Punct oder ein Strahlbüschel \(\mathfrak{G}\).}

\end{Facing}

\begin{Facing}
\Sp{(Der unendlich entfernten Geraden \(\mathrm{Q}\):)}

\Across
\Sp{(Ein bestimmter Punct \(\mathfrak{Q}\).)}

\end{Facing}

\begin{Facing}
3) \Sp{Jedem Punct \(\mathfrak{B}\), und irgend einem durch ihn gehenden Strahle \(\mathrm{a}\):}

\Across
3) \Sp{Eine Gerade \(\mathrm{b}\), und irgend ein in ihr liegender Punct \(\mathfrak{A}\).}

\end{Facing}

\begin{Facing}
4) \Sp{Irgend einer Curve \(\mathrm{C}\); irgend einem Punct \(\mathfrak{P}\) derselben; und der Tangente \(\mathrm{T}\) in diesem:}

\Across
4) \Sp{Irgend eine Curve \(\mathfrak{C}\); irgend eine Tangente \(\mathrm{p}\) derselben; ihr Berührungspunct \(\mathfrak{T}\).}

\end{Facing}

\NFolio{S1}{437}\Center{Daher:}
\begin{Facing}
5) \Sp{Irgend einer Curve \(\mathrm{C}\) vom \(\mathrm{n}^{\text{ten}}\) Grade:}

\Center{U. s. w.}
\Across
5) \Sp{Eine Curve \(\mathfrak{C}\) vom \(\mathrm{n}(\mathrm{n}-1)^{\text{ten}}\) Grade, oder von der \(\mathrm{n}^{\text{ten}}\) Classe.}

\Center{U. s. w.}
\end{Facing}

Wenn bei den Ebenenbüscheln \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\), wie vorhin angenommen worden, die Ebenen \(\eta\), \(\eta_{1}\) aufeinander liegen, dagegen die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\varepsilon_{2}\) so gelegt werden, dass statt der Puncte \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) irgend zwei andere Puncte, etwa \(\mathfrak{d}\), \(\mathfrak{d}_{1}\), in ihrem Durchschnitte vereinigt sind, und wenn sodann die gegenseitige Beziehung der Strahlsysteme \(\mathfrak{D}_{2}\), \(\varepsilon_{2}\), in Rücksicht auf ihre entsprechenden Elemente, wie diese bei ihrem ursprünglichen Zusammenhange in \(\mathrm{R}\) bestimmt werden, betrachtet wird, so ist diese Beziehung gleich derjenigen, welche zwischen den obigen Gebilden \(\varepsilon\), \(\mathfrak{D}_{1}\) (IV, 2, \(\alpha\)) stattfand. Das vorstehende Beziehungssystem (\(\gamma\)) ist daher nur ein besonderer Fall des obigen (IV, 2, \(\beta\)). (Ebenso erhält man, wenn man das Strahlsystem \(\mathrm{R}\) durch irgend eine Ebene \(\varepsilon_{1}\) schneidet, ein Beziehungssystem zwischen den Ebenen \(\varepsilon_{2}\) und \(\varepsilon_{1}\), welches ein besonderer Fall des obigen (IV, 2, \(\beta\)) ist.)

Das vorstehende Beziehungssystem (\(\gamma\)) enthält übrigens die Fundamentalsätze, auf denen die sogenannte „\emph{Théorie des polaires réciproques}“ beruht, welche Theorie gewöhnlich mittelst eines Hülfskegelschnitts dargestellt wird (\Go{or-I19-s44}{§ 44}), wobei nothwendigerweise beide Systeme von Figuren in einer und derselben Ebene liegen (d. h. die Ebenen \(\varepsilon_{2}\), \(E_{2}\Sic{96}\) liegen aufeinander). Hier stellen sich diese Eigenschaften auf allgemeinere Weise unabhängig vom Kegelschnitt dar, und zwar, wie schon bemerkt worden, nur als besonderer Fall des obigen Beziehungssystems (IV, 2, \(\beta\)). Indessen gebührt das Verdienst, die genannte Theorie zuerst freier, unabhängig vom Kegelschnitt, aufgefasst zu haben, dem gründlichen Forscher \Name{Möbius} (\Sp{Barycentr. Calcül}).

Aus der vorstehenden Betrachtung sieht man, dass dem Strahlsystem \(\mathrm{R}\), welches bei den obigen Betrachtungen (II, III u. IV) nur als Mittel diente, selbst alle Eigenschaften auf bestimmte entsprechende Weise zukommen, welche dort von anderen Gebilden entwickelt und angedeutet worden. In der That sind die Figuren in den obigen Ebenen \(\varepsilon\), \(\varepsilon_{1}\) (II) als beliebige Schnitte (dieser Ebenen und) des Strahlsystems \(\mathrm{R}\) anzusehen, so dass also ihre Eigenschaften nur als Folgen der Eigenschaften des letzteren erscheinen; ebenso sind die Strahlbüschel \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) (III) nur mittelst der Eigenschaften des Strahlsystems \(\mathrm{R}\) auf einander bezogen worden, u. s. w. Da hiernach gewisse netzgewebeartige Eigenschaften (fast sämmtliche Resultate des ersten und dritten Kapitels) in jedem der 9 Gebilde \(\varepsilon\), \(\varepsilon_{1}\), \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), \(\mathrm{E}\), \(\mathrm{E}_{1}\), \(\mathrm{D}\), \(\mathrm{D}_{1}\) und \(\mathrm{R}\) auf bestimmte entsprechende Weise stattfinden, so sind also die Eigenschaften des Strahlsystems \(\mathrm{R}\) keine eigentlich \NFolio{S1}{438}räumlichen, wiewohl dasselbe den ganzen Raum erfüllt, sondern sie sind bloss solche, welche ihrem wahren Wesen nach der Ebene (\(\varepsilon\)), oder dem Strahlbüschel (\(\mathfrak{D}\)) angehören. (Von eigentlich räumlichen Eigenschaften der Art wird im dritten und vierten Abschnitte die Rede sein.) Auch ist zufolge der vorstehenden Betrachtung das Strahlsystem \(\mathrm{R}\) in der That einerseits als eine durch den ganzen Raum ausgebreitete Ebene \(\varepsilon_{2}\), und andererseits als ein aufgelöster, durch den ganzen Raum ausgestreuter Strahlbüschel \(\mathfrak{D}_{2}\) anzusehen. In diesem Sinne lassen sich übrigens auch jene früheren Gebilde \(\varepsilon\), \(\varepsilon_{1}\), \(\mathrm{E}\), \(\mathrm{E}_{1}\), \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), \(\mathrm{D}\), \(\mathrm{D}_{1}\) als Umwandlungen der Strahlsysteme \(\varepsilon_{2}\) und \(\mathfrak{D}_{2}\) (oder des Strahlsystems \(\mathrm{R}\)) ansehen, wodurch der Zusammenhang aller dieser Gebilde von einer neuen Seite sich offenbart, und zwar, wie folgt:

Werden nämlich die zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), so wie sie hier oben in eine Ebene \(\varepsilon_{2}\) gelegt worden, zum zweiten Mal in dieselbe, oder in irgend eine andere Ebene \(\varepsilon_{3}\) gelegt, jedoch so, dass nicht die nämlichen zwei Punkte \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) in ihrem Durchschnitte vereinigt sind, wie das erste Mal, so findet zwischen den Strahlsystemen \(\varepsilon_{2}\), \(\varepsilon_{3}\), bis auf einige Nebenumstände, offenbar dieselbe Beziehung statt, wie oben zwischen den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) (IV, 1). Bezeichnet man die zwei ebenen Strahlbüschel, in welchen die oben genannte Ebene \(\mathrm{E}_{2}\) (\(\gamma\)) die Hauptebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\) schneidet, durch \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), und denkt man sich dieselben zum zweiten Mal (in derselben, oder) in irgend einer anderen Ebene \(\mathrm{E}_{3}\) so gelegt, dass nicht mehr die nämlichen zwei Strahlen derselben vereinigt sind, wie dort in \(\varepsilon_{2}\Sic{97}\), so findet zwischen den Ebenen \(\mathrm{E}_{2}\), \(\mathrm{E}_{3}\) in Ansehung ihrer entsprechenden Elemente ähnliche Beziehung statt, wie oben zwischen den Ebenen \(\varepsilon\), \(\varepsilon_{1}\) (II). Entsprechendes findet statt, wenn man die obigen Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in zwei verschiedenen Lagen, in einem und demselben, oder in zwei verschiedenen Strahlbüscheln \(\mathfrak{D}_{2}\), \(\mathfrak{D}_{3}\) festhält und auf einander bezieht. In dieser Hinsicht hätten also alle vorhergehenden Beziehungssysteme unmittelbar an die obigen Fundamentalsätze (\Go{or-I19-s38}{§ 38}) angeschlossen werden können. Im fünften Abschnitt wird diese letzte Betrachtungsweise ausführlicher erörtert und mit Erfolg angewandt werden.

Zum Schlusse bemerke ich nochmals, dass alle vorhergehenden Beziehungssysteme auf verschiedene andere, zum Theil einfachere und leichter zu fassende Weisen erzeugt und betrachtet werden können, wobei eines Theils ebenfalls projectivische Eigenschaften (wie hier oben), anderen Theils aber andere Bestimmungen zur Grundlage dienen, was durch die späteren Entwickelungen ausführlich gezeigt werden wird. Es werden alsdann die Beziehungssysteme in solcher Allgemeinheit dargestellt, dass sie auch diejenigen Fälle umfassen, wo einige von den Hauptelementen (Hauptpuncte, Hauptgerade u. s. w., siehe oben II, III und IV), welche bei der gegenwärtigen Betrachtung immer reell waren, imaginär sind. Auch werden \NFolio{S1}{439}dann ähnliche Beziehungssysteme im Raume vorkommen, wo namentlich in gewissen besonderen Fällen zwei Räume so auf einander bezogen werden, dass jeder Ebene in dem einen Raume irgend eine Fläche zweiten Grades im anderen Raume entspricht, wodurch man sodann in Stand gesetzt wird, mit Leichtigkeit alle Flächen zweiten Grades unter gewissen Bedingungen zu erzeugen und ihre Eigenschaften aus den Eigenschaften der ihnen entsprechenden Ebenen abzuleiten\Fn{In Bezug auf die gegenwärtige Betrachtung mögen hier noch folgende Beispiele von besonderen Beziehungssystemen erwähnt werden. Zufolge jedes der zwei ersten (neben einander stehenden) Sätze in \Go{or-I19-s46}{§ 46}, I hat man nämlich ein Beziehungssystem zwischen zwei auf einander liegend gedachten Ebenen, wo z. B. nach dem Satze rechts, die Beziehung darin besteht, dass jedem beliebigen Puncte \(\mathfrak{B}_{2}\) in der einen Ebene irgend ein bestimmter Kegelschnitt \([\mathfrak{BB}_{1}]\) in der anderen Ebene entspricht, welcher durch drei bestimmte feste Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\(\mathrm{AA}_{1}\)) geht; u. s. w. Eine andere Art, wodurch solche besondere Beziehungssysteme zu Stande gebracht werden, habe ich bereits im Jahre 1828 in einzelnen Lehrsätzen angedeutet (Journal für Mathematik, Bd. III. S. 211, Lehrs. 22--25). (Cf. \Go{or-f-S1-178}{S. 178} dieser Ausgabe, Lehrsatz 12--15.) --- Wie auf diese Weise andere zusammengesetztere Systeme der Art aufgestellt werden können, ist leicht zu sehen. Nämlich durch jedes Porisma, worin z. B. die Abhängigkeit zweier Puncte von einander so beschaffen ist, dass während der eine sich längs irgend einer Geraden (oder Curve) bewegt, der andere irgend eine bestimmte Curve durchläuft, entsteht ein solches Beziehungssystem; u. s. w.}.

\ShortRule
\Head{\HeadMark{I19-h2500}{Anhang. Aufgaben und Lehrsätze}Anhang.\NL Aufgaben und Lehrsätze.}
\SecKey{I19-s60}60. Die nachfolgenden Aufgaben und Lehrsätze sind zu dem Zwecke hierher gesetzt, um denjenigen Lesern, welche sich selbstthätig mit der in diesem Werke aufgestellten Methode beschäftigen wollen, Gelegenheit zu geben, sich an zweckmässigen Beispielen zu üben. Sollten sich in der That Liebhaber finden, welche dem einen oder anderen dieser Sätze ihre Aufmerksamkeit mit Erfolg schenkten, oder welche selbst andere dahin gehörige Sätze aufsuchten und bewiesen, und sollte ihnen daran gelegen sein, sie mir mitzutheilen, um sie bekannt zu machen, so würde ich gern bei der nächsten schicklichen Gelegenheit darauf Rücksicht nehmen, oder, im Falle sie nach einer anderen Methode behandelt, aber von allgemeinem Interesse wären, würde ich sie Herrn \Name{Crelle} übergeben und ihn ersuchen, dieselben in sein \Sp{Journal für Mathematik} aufzunehmen. Die Zusendungen müssten jedoch, wie es sich von selbst versteht, portofrei geschehen, und könnten nach Belieben an den Herrn Redacteur des genannten Journals oder an mich adressirt werden.

\ShortRule
\NFolio{S1}{440}1) Wenn in einer Geraden \(\mathrm{A}\) vier harmonische Puncte und in einem ebenen Strahlbüschel \(\mathfrak{B}\) vier harmonische Strahlen gegeben sind, so sind die zwei Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) in Ansehung dieser gegebenen Elemente auf 8 verschiedene Arten projectivisch (\Go{or-I19-s8}{§ 8}, I, \(\beta\)), und können in Rücksicht auf jede Art in perspectivische Lage gebracht werden (\Go{or-I19-s6}{§ 6}). Wenn nun in einer Ebene die Lage

\begin{Facing}
\noindent der Geraden \(\mathrm{A}\) als fest angenommen und der Strahlbüschel \(\mathfrak{B}\) auf alle Arten mit ihr perspectivisch gelegt wird, welche gegenseitige Beziehung haben dann die 8 (oder 16) Puncte, in welche sein Mittelpunct fällt?

\Across
\noindent des Strahlbüschels \(\mathfrak{B}\) als fest angenommen und die Gerade \(\mathrm{A}\) auf alle Arten mit ihm perspectivisch gelegt wird, welche gegenseitige Beziehung haben dann die 8 (oder 16) Geraden, in welche sie zu liegen kommt?

\end{Facing}

2) Die der vorstehenden Aufgabe (1) entsprechende Aufgabe im Strahlbüschel \(\mathfrak{D}\), wenn nämlich hier in einem ebenen Strahlbüschel \(\mathfrak{B}\) und in einem Ebenenbüschel \(\mathrm{A}\) vier harmonische Elemente gegeben sind (\Go{or-I19-s53}{§ 53}, \Go{or-I19-s15}{15}).

\begin{Facing}
3) Wenn in einer Ebene zwei beliebige Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) und in jeder irgend vier harmonische Puncte gegeben sind, so bestimmen die letzteren, paarweise genommen, 16 Strahlen \(\mathrm{s}\), diese schneiden sich in 72 Puncten \(\mathfrak{p}\), u. s. w.; welche Eigenschaft haben die Strahlen \(\mathrm{s}\) in Hinsicht ihrer gegenseitigen Lage, und welche die Puncte \(\mathfrak{p}\)? wie oft liegen von den letzteren 3, und wie oft 6 in einer Geraden? u. s. w. (Giebt es z. B. 8 Kegelschnitte, wovon jeder die gegebenen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) und 4 Strahlen \(\mathrm{s}\) berührt? Liegen unter anderen von den Puncten \(\mathfrak{p}\) 8 mal 6 in einer Geraden, und schneiden sich von diesen 4 und 4 in einem Punct? u. s. w.)

\Across
3) Wenn in einer Ebene zwei beliebige Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) und in jedem irgend vier harmonische Strahlen gegeben sind, so schneiden sich die letzteren, paarweise genommen, in 16 Puncten \(\mathfrak{p}\), diese bestimmen 72 Strahlen \(\mathrm{s}\), u. s. w.; welche Eigenschaft haben die Puncte \(\mathfrak{p}\) in Hinsicht ihrer gegenseitigen Lage, und welche die Strahlen \(\mathrm{s}\)? wie oft gehen von den letzteren 3, und wie oft 6 durch einen Punct? u. s. w. (Giebt es z. B. 8 Kegelschnitte, wovon jeder durch die Mittelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) und durch 4 Puncte \(\mathfrak{p}\) geht? Gehen unter anderen von den Strahlen \(\mathrm{s}\) 8mal 6 durch einen Punct, und liegen von diesen 4 und 4 in einer Geraden? u. s. w.)

\end{Facing}

4) Die den vorstehenden (3) ähnlichen Aufgaben im Raume, wenn nämlich in zwei festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), oder in zwei festen Ebenenbüscheln \(B\), \(B_{1}\) vier harmonische Elemente gegeben sind.

\NFolio{S1}{441}5) Die den vorstehenden (3) ähnlichen Aufgaben, wenn in einem Kegelschnitt zweimal vier harmonische Puncte, oder zweimal vier harmonische Tangenten gegeben sind (\Go{or-I19-s43}{§ 43}, II).

6) Hierher die obigen Aufgaben (\Go{or-I19-s21}{§ 21}, IV).

7) Die den vorstehenden (6) entsprechenden Aufgaben im Strahlbüschel \(\mathfrak{D}\), wenn nämlich drei projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) und drei projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) gegeben sind.

\begin{Facing}
8) Wenn drei unter sich projectivische Gerade \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) im Raume beliebig liegen, so bestimmen je drei entsprechende Puncte derselben eine Ebene; welche krumme Fläche wird von allen diesen Ebenen berührt?

\Across
8) Wenn drei unter sich projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) im Raume beliebig liegen, so schneiden sich je drei entsprechende Ebenen derselben in einem Punct; in welcher krummen Linie liegen alle diese Puncte?

\end{Facing}

\begin{Facing}
9) Wenn vier unter sich projectivische Gerade im Raume beliebig liegen, wie oft befinden sich dann vier entsprechende Puncte derselben in einer Ebene?

\Across
9) Wenn vier unter sich projectivische Ebenenbüschel im Raume beliebig liegen, wie oft treffen sich dann vier entsprechende Ebenen derselben in einem Punct?

\end{Facing}

10) Zwei beliebige projectivische Gerade \(\mathrm{a}\), \(\mathrm{a}_{1}\) in einer Ebene so zu legen, dass sie einen Kreis erzeugen (\Go{or-I19-s40}{§ 40}, I).

11) Zwei beliebige projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), oder zwei beliebige projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Strahlbüschel \(\mathfrak{D}\) so zu legen, dass sie einen geraden Kegel erzeugen.

12) Zwei beliebige projectivische Gerade \(\mathrm{a}\), \(\mathrm{a}_{1}\) oder zwei beliebige projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume so zu legen, dass sie entweder a) ein rundes einfaches Hyperboloïd (dessen Strahlen den Strahlen eines geraden Kegels parallel sind (\Go{or-I19-s51}{§ 51}, IV)), oder b) dass sie das in (\Go{or-I19-s53}{§ 53}, II, 1) beschriebene besondere einfache Hyperboloïd erzeugen.

13) Zwei beliebige projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in einer Ebene so zu legen, dass sie entweder a) die dem Kreise am nächsten kommende Ellipse, oder b) die am meisten von der gleichseitigen abweichende Hyperbel erzeugen (\Go{or-I19-s40}{§ 40}, II).

14) Einen gegebenen Kegel zweiten Grades oder ein gegebenes einfaches Hyperboloïd (mittelst einer Ebene) in einem Kreise zu schneiden; oder: Wenn zwei projectivische Ebenenbüschel \(\mathrm{A}\), \(\mathrm{A}_{1}\) in beliebiger fester Lage gegeben sind, sie mittelst einer Ebene \(\varepsilon\) so zu schneiden, dass die dadurch entstehenden ebenen Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gleich und gleichliegend sind, und mithin einen Kreis erzeugen (\Go{or-I19-s40}{§ 40}, II); (desgleichen wenn in einem Strahlbüschel \(\mathfrak{D}\) irgend zwei projectivische ebene Strahlbüschel \(\beta\), \(\beta_{1}\) gegeben sind).

\NFolio{S1}{442}15) Wenn im Raume vier beliebige feste Ebenen gegeben sind, welchem geometrischen Orte werden dann alle Geraden, die von denselben in einem und demselben gegebenen Doppelverhältniss geschnitten werden, angehören?

Dieser Aufgabe steht eine andere zur Seite; welche? Was findet insbesondere statt, wenn das gegebene Doppelverhältniss harmonisch ist?

16) Drehen sich zwei beliebige, der Grösse nach unveränderliche Winkel (\(\mathrm{ab}\)), (\(\mathrm{a}_{1}\mathrm{b}_{1}\)) (\Go{or-fig-I19.56}{Fig. 56}) in einer Ebene dergestalt um ihre festen Scheitelpuncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einem gegebenen Kegelschnitte liegen, dass der Durchschnittspunct \(\mathfrak{a}\) zweier ihrer Schenkel \(\mathrm{a}\), \(\mathrm{a}_{1}\) diesen Kegelschnitt durchläuft, so beschreibt jeder der drei übrigen Puncte \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), in denen sich ihre Schenkel paarweise schneiden, einen Kegelschnitt, welcher durch die zwei festen Scheitel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) geht. --- Hierzu gehört ein Gegensatz; welcher?

\Figs{\OneFig{I19.56}{56}}
17) Drehen sich zwei der Grösse nach gegebene Flächenwinkel (\(\alpha\beta\)), (\(\alpha_{1}\beta_{1}\)) um ihre festen Kanten \(\mathrm{A}\), \(\mathrm{A}_{1}\) dergestalt, dass die Durchschnittslinie (\(\alpha\alpha_{1}\)) zweier Seiten-Ebenen \(\alpha\), \(\alpha_{1}\) stets eine gegebene feste Gerade \(\mathrm{A}_{2}\) trifft, so beschreibt jede der drei übrigen Durchschnittslinien (\(\beta\beta_{1}\)), (\(\alpha\beta_{1}\)), (\(\beta\alpha_{1}\)), welche die Seiten-Ebenen paarweise bilden, ein einfaches Hyperboloïd, welches durch die festen Kanten \(\mathrm{A}\), \(\mathrm{A}_{1}\) geht. --- Hierzu der Gegensatz; wie heisst er?

\begin{Facing}
18) Wenn die Grundlinie eines Dreiecks der Grösse und Lage nach gegeben ist, und wenn entweder a) die Summe, oder b) der Unterschied der an derselben liegenden Winkel gegeben ist, so ist der Ort der Spitze des Dreiecks: a) auf zwei gleiche Kreise beschränkt, welche die Grundlinie zur gemeinschaftlichen Sehne haben, oder b) auf zwei gleiche gleichseitige Hyperbeln, welche ebenfalls die Grundlinie zur gemeinschaftlichen Sehne haben.

\Across
18) Wenn der Winkel an der Spitze eines Dreiecks der Grösse und Lage nach gegeben ist, und wenn entweder a) die Summe, oder b) der Unterschied der ihn einschliessenden Seiten gegeben ist, so berührt die Grundlinie in allen ihr zukommenden Lagen stets eine von vier Parabeln, welche dem gegebenen Winkel (und dessen Neben- und Scheitelwinkel) eingeschrieben sind, und wovon 2 und 2 (die in den Scheitelwinkeln liegen) gleich sind.

\end{Facing}

\begin{Facing}
19) Wenn ein Kantenwinkel (\(\mathrm{ab}\)) eines dreikantigen Körperwinkels (\(\mathrm{abc}\)) der Grösse und Lage nach gegeben, und wenn entweder a) die Summe, oder b) der Unterschied der beiden daran liegenden Flächenwinkel gegeben ist, so ist \NFolio{S1}{443}der Ort der dritten Kante \(\mathrm{c}\) auf vier bestimmte (und besondere) Kegelflächen zweiten Grades beschränkt, welche dem gegebenen Kantenwinkel (\(\mathrm{ab}\)) umschrieben, und wovon zwei und zwei einander gleich sind.

\Across
19) Wenn ein Flächenwinkel (\(\alpha\beta\)) eines dreiflächigen Körperwinkels (\(\alpha\beta\gamma\)) der Grösse und Lage nach gegeben, und wenn entweder a) die Summe oder b) der Unterschied der beiden daran liegenden Kantenwinkel gegeben ist, so berührt die dritte \NFolioR{S1}{443}Seitenfläche \(\gamma\), in allen ihr zukommenden Lagen stets eine von vier bestimmten Kegelflächen zweiten Grades, welche dem gegebenen Flächenwinkel eingeschrieben, und wovon zwei und zwei gleich sind.

\end{Facing}

\Center{Oder:}
\begin{Facing}
Wenn die Grundlinie eines sphärischen Dreiecks der Grösse und Lage nach gegeben, und wenn entweder a) die Summe, oder b) der Unterschied der daran liegenden zwei Winkel gegeben ist, so ist der Ort der Spitze des Dreiecks auf vier bestimmte sphärische Kegelschnitte beschränkt, welche jene Grundlinie zur gemeinschaftlichen Sehne haben, und wovon zwei und zwei einander gleich sind.

\Across
Wenn zwei Seiten eines sphärischen Dreiecks in zwei gegebenen Hauptkreisen liegen sollen, und wenn entweder a) ihre Summe, oder b) ihr Unterschied gegeben ist, so berührt die dritte Seite in allen ihr möglicherweise zukommenden Lagen stets einen von vier bestimmten sphärischen Kegelschnitten, welche jene Hauptkreise berühren, und wovon zwei und zwei einander gleich sind.

\end{Facing}

20) Bewegen sich zwei Ebenen \(\alpha\), \(\alpha_{1}\), die sich um zwei feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) drehen, dergestalt, dass entweder a) die Summe, oder b) der Unterschied der Winkel, welche sie mit einer festen dritten Ebene \(\varepsilon\), die jenen beiden Geraden parallel ist, bilden, constant bleibt, so beschreibt ihre Durchschnittslinie (\(\alpha\alpha_{1}\)) ein einfaches Hyperboloïd, welches durch die festen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) geht. --- Wie lautet der hierzu gehörige Satz?

21) Bewegen sich zwei Ebenen \(\alpha\), \(\alpha_{1}\), die sich um zwei feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) drehen, dergestalt, dass sie stets irgend zwei zugeordneten Durchmessern eines gegebenen festen Kegelschnittes parallel sind, so beschreibt ihre Durchschnittslinie (\(\alpha\alpha_{1}\)) ein einfaches Hyperboloid (vergl. \Go{or-I19-s53}{§ 53}, II, 2). Liegen die Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) in einer Ebene, so tritt an die Stelle des Hyperboloïds eine Kegelfläche zweiten Grades.

\begin{Facing}
22) Wenn ein Kantenwinkel eines dreikantigen Körperwinkels der Grösse und Lage nach, und wenn der ihm gegenüberliegende Flächenwinkel der Grösse nach gegeben ist, in welcher Kegelfläche befindet sich dann die Kante des letzteren bei allen ihren verschiedenen Lagen?

\Across
22) Wenn ein Flächenwinkel eines dreiflächigen Körperwinkels der Grösse und Lage nach, und wenn der ihm gegenüber liegende Kantenwinkel der Grösse nach gegeben ist, welche Kegelfläche berührt dann die Ebene des letzteren in allen ihren verschiedenen Lagen?

\end{Facing}

\NFolio{S1}{444}Diese Aufgaben sind Bedürfniss in der Stereometrie. Wenn auch die genannten Kegelflächen vom vierten Grade sind, so sind sie vielleicht von solcher besonderen Art, dass sie deshalb doch bequem bei verschiedenen Constructionen angewandt werden können. Wie lauten die den vorstehenden entsprechenden sphärischen Aufgaben? (\Go{or-I19-s34}{§ 34} und \Go{or-I19-s48}{§ 48}.)

\begin{Facing}
23) Wenn ein der Grösse nach unveränderlicher Winkel (\(\mathrm{aa}_{1}\)) sich so um seinen festen Scheitel dreht, dass seine Schenkel \(\mathrm{a}\), \(\mathrm{a}_{1}\) stets irgend zwei feste Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) im Raume schneiden, welche krumme Fläche wird dann von der durch die Durchschnittspuncte gehenden Geraden beschrieben?

\Across
23) Wenn ein der Grösse nach unveränderlicher Flächenwinkel (\(\alpha\alpha_{1}\)) sich dergestalt bewegt, dass seine Seitenflächen \(\alpha\), \(\alpha_{1}\) stets durch irgend zwei feste Gerade \(\mathrm{a}\), \(\mathrm{a}_{1}\) im Raume gehen, welche krumme Fläche wird dann von seiner Kante (\(\alpha\alpha_{1}\)) beschrieben?

\end{Facing}

24) Befinden sich zwei projectivische Gebilde, eine Gerade \(\mathrm{A}\) und ein ebener Strahlbüschel \(\mathfrak{B}\), in beliebiger schiefer Lage in einer Ebene, und man zieht durch jeden Punct der Geraden einen Strahl, welcher entweder a) dem (dem jedesmaligen Punct) entsprechenden Strahl des Strahlbüschels parallel ist, oder b) welcher zu ihm rechtwinklig ist, so berühren alle solche Strahlen eine bestimmte Parabel, welche auch von der gegebenen Geraden \(\mathrm{A}\) berührt wird.

25) Befinden sich dieselben Gebilde \(\mathrm{A}\), \(\mathfrak{B}\) (24) in beliebiger schiefer Lage im Raume, und zieht man durch die Puncte in \(\mathrm{A}\) Strahlen, welche den entsprechenden Strahlen in \(\mathfrak{B}\) parallel sind, so liegen dieselben in einem hyperbolischen Paraboloïd (\Go{or-I19-s52}{§ 52}); und fällt man aus den Puncten in \(\mathrm{A}\) senkrechte Ebenen auf die ihnen entsprechenden Strahlen in \(\mathfrak{B}\), so berühren alle diese Ebenen einen bestimmten parabolischen Cylinder (\Go{or-I19-s40}{§ 40}, III).

26) Befinden sich zwei projectivische Gebilde, eine Gerade \(\mathrm{A}\) und ein Ebenenbüschel \(\mathrm{a}\), in schiefer Lage, und fällt man aus den Puncten in \(\mathrm{A}\) Lothe auf die ihnen entsprechenden Ebenen in \(\mathrm{a}\), so liegen alle diese Lothe in einem hyperbolischen Paraboloïd. --- Was findet statt, wenn man durch die Puncte in \(\mathrm{A}\) Ebenen legt, die den entsprechenden Ebenen in \(\mathrm{a}\) parallel sind?

27) Liegen zwei projectivische ebene Strahlbüschel \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) beliebig im Raume, und legt man durch irgend einen gegebenen Punct \(\mathfrak{D}\) Ebenen, wovon jede irgend zwei entsprechenden Strahlen der Strahlbüschel parallel ist, so umhüllen sie eine Kegelfläche \(\mathfrak{D}\) zweiten Grades; oder legt man durch \(\mathfrak{D}\) solche Gerade, wovon jede zu irgend zwei entsprechenden Strahlen der Strahlbüschel der Richtung nach rechtwinklig ist, so liegen sie in einer Kegelfläche zweiten Grades.

28) Sind im Raume irgend zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) und irgend ein Ebenenbüschel \(\mathrm{a}\) in fester Lage gegeben, und eine andere Gerade \(\mathrm{g}\) bewegt sich \NFolio{S1}{445}längs jenen beiden so, dass sie stets zu irgend einer Ebene des Ebenenbüschels senkrecht ist, so beschreibt sie ein gleichseitiges hyperbolisches Paraboloïd (\Go{or-I19-s52}{§ 52}, II).

29) Ist irgend ein Kegel zweiten Grades und sind irgend zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\), die auf zwei beliebigen Berührungsebenen desselben senkrecht stehen, gegeben, und eine dritte Gerade \(\mathrm{a}\) bewegt sich so, dass sie stets jene zwei Geraden schneidet und beständig zu irgend einer Berührungsebene des Kegels rechtwinklig ist, so beschreibt sie ein einfaches Hyperboloïd.

30) Alle Ebenen, welche durch irgend einen festen Punct \(\mathfrak{D}\) gehen und ein gegebenes einfaches Hyperboloïd in gleichseitigen Hyperbeln schneiden, berühren einen Kegel \(\mathfrak{D}\) zweiten Grades\Fn{Alle Ebenen, welche durch irgend einen gegebenen Punct \(\mathfrak{D}\) gehen und irgend eine gegebene Fläche zweiten Grades in Parabeln schneiden, umhüllen einen Kegel zweiten Grades, welcher dem Asymptoten-Kegel jener Fläche gleich und mit ihm parallel ist.}. --- Beim hyperbolischen Paraboloïd ist dieser Satz immer möglich (\Go{or-I19-s52}{§ 52} und \Go{or-I19-s53}{§ 53}, \Go{or-I19-s4}{4}, links).

31) Alle Ebenen die durch irgend einen gegebenen Punct gehen und irgend eine gegebene Fläche zweiten Grades in ähnlichen Curven schneiden, umhüllen was für eine Kegelfläche?

32) „Beim einfachen Hyperboloïd liegen alle Normalen längs irgend eines Strahles desselben in einem gleichseitigen hyperbolischen Paraboloïd.“ --- Dieser bekannte Satz lässt sich leicht durch projectivische Eigenschaften beweisen (\Go{or-I19-s52}{§ 52} und \Go{or-I19-s53}{§ 53}).

33) Bei jeder Fläche zweiten Grades sind die Normalen längs irgend eines ebenen Schnittes derselben jedesmal den Strahlen irgend eines Kegels zweiten Grades parallel.

34) Wie viele Normalen sind im Allgemeinen von einem beliebigen Puncte aus auf irgend eine gegebene Fläche zweiten Grades möglich, und welche Beziehung haben sie unter sich?

35) Im Allgemeinen steht auf jedem Durchmesser einer Fläche zweiten Grades ein bestimmter, ihm zugeordneter, anderer Durchmesser senkrecht. Alle Durchmesser, welche zu solchen anderen, die in irgend einer Durchmesser-Ebene \(\varepsilon\) (d. i. eine Ebene, die durch den Mittelpunct der Fläche geht) liegen, zugeordnet und rechtwinklig sind, befinden sich in einer Kegelfläche zweiten Grades, welche durch den jener Ebene \(\varepsilon\) zugeordneten und durch den auf ihr senkrecht stehenden Durchmesser der Fläche geht.

36) Alle Durchmesser-Ebenen einer Fläche zweiten Grades, die zu solchen Durchmessern zugeordnet sind, welche in irgend einer Kegelfläche zweiten Grades liegen, berühren eine andere Kegelfläche desselben Grades; und auch umgekehrt.

37) In jeder Durchmesser-Ebene einer Fläche zweiten Grades liegen im Allgemeinen zwei zugeordnete, zu einander rechtwinklige Durchmesser; \NFolio{S1}{446}welches ist der Ort der letzteren bei einem Durchmesser-Ebenenbüschel \(\mathrm{A}\) (d. h. bei einer Schaar Ebenen, die durch einen Durchmesser \(\mathrm{A}\) der Fläche gehen)?

\ShortRule
38) Wenn im Raume irgend zwei Gerade \(\mathrm{A}\), \(\mathrm{A}_{1}\) und irgend eine ebene Curve \(\mathrm{n}^{\text{ten}}\) Grades \(\mathrm{C}\) gegeben sind, und es bewegt sich eine dritte Gerade \(\mathrm{a}\) so, dass sie stets jene drei festen Elemente \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{C}\) schneidet, so beschreibt sie eine Fläche vom \(2\mathrm{n}^{\text{ten}}\) Grade, welche jedoch von unzähligen Ebenen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) in Curven vom \(\mathrm{n}^{\text{ten}}\) Gerade\Sic{98} geschnitten werden kann, und zwar bilden alle solche Ebenen einen bestimmten Ebenenbüschel. --- Es giebt einen anderen Satz, welcher diesem zur Seite steht; wie lautet er?

39) Denkt man sich um ein gegebenes Dreieck \(\mathfrak{xyz}\) eine Schaar (d. i. alle möglichen) ähnlicher Kegelschnitte von irgend einer bestimmten Gattung beschrieben, so werden dieselben allemal von irgend einer bestimmten Curve vierten Grades \(\mathrm{C}\) umhüllt (berührt), welche die drei Eckpuncte des Dreiecks \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) zu singulären Puncten hat. Derjenige Punct, in welchem jeder Kegelschnitt von der Curve \(\mathrm{C}\) berührt wird, und derjenige Punct, in welchem er den dem Dreieck \(\mathfrak{xyz}\) umschriebenen Kreis \(\mathrm{K}\) zum vierten Mal schneidet (ausser den Puncten \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\)), sind allemal Endpuncte eines und desselben Durchmessers des Kegelschnittes. Der Kreis \(\mathrm{K}\) wird in jedem Punct von zwei der genannten Kegelschnitte geschnitten, und die zwei Puncte, in welchen diese von der Curve \(\mathrm{C}\) berührt werden, liegen allemal in einer gleichseitigen Hyperbel, die dem Dreieck \(\mathfrak{xyz}\) umschrieben ist; u. s. w. In Hinsicht der Curve \(\mathrm{C}\) finden folgende wesentliche Grenzfälle statt: a) Geht die Schaar Kegelschnitte in \Sp{Kreise} über, so fallen sie alle in einen einzigen zusammen, in welchen ebenfalls die Curve \(\mathrm{C}\) übergeht, und welcher der dem Dreieck \Sp{umschriebene Kreis \(\mathrm{K}\)} ist; b) verwandeln sich die Kegelschnitte in \Sp{Parabeln}, so geht die Curve \(\mathrm{C}\) in eine \Sp{unendlich entfernte Gerade} über; und c) sind die Kegelschnitte \Sp{gleichseitige Hyperbeln}, so reducirt sich die Curve \(\mathrm{C}\) auf einen \Sp{Punct}, nämlich auf denjenigen, in welchem sich die drei Höhen des Dreiecks schneiden, d. h. „durch diesen Punct geht jede der genannten Hyperbeln“.

Welches ist der Ort der Mittelpuncte, und welches ist der Ort der Brennpuncte der vorgenannten Schaar Kegelschnitte?

40) Legt man an je zwei von drei Kreisen \(\alpha\), \(\beta\), \(\gamma\) (\Go{or-fig-I19.57}{Fig. 57}), welche irgend einem Dreiseit \(\mathrm{xyz}\) eingeschrieben sind, eine (vierte) gemeinschaftliche Tangente \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), so bilden diese ein Dreiseit \(\mathrm{AA}_{1}\mathrm{A}_{2}\), in welches sich unzählige Dreiecke \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) so beschreiben lassen, dass ihre Seiten jene Kreise berühren; legt man nämlich aus einem beliebigen Punct \(\mathfrak{a}\) in \(\mathrm{A}\) \NFolio{S1}{447}eine Tangente \(\mathfrak{aa}_{1}\) an den Kreis \(\gamma\), aus dem dadurch bestimmten Puncte \(\mathfrak{a}_{1}\) in \(\mathrm{A}_{1}\) ferner eine Tangente \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) an den Kreis \(\alpha\), so berührt allemal die Gerade \(\mathfrak{aa}_{2}\) den Kreis \(\beta\). --- Man erhält einen ähnlichen Satz, wenn man noch den vierten Kreis \(\delta\), welcher dem gegebenen Dreiseit \(\mathrm{xyz}\) eingeschrieben werden kann, zu Hülfe nimmt. Beide Sätze sind jedoch nur besondere Fälle des folgenden allgemeinen Satzes (rechts).

\Figs{\OneFig{I19.57}{57}}
\begin{Facing}
41) Werden einem gegebenen Dreieck \(\mathfrak{xyz}\) beliebige \(\mathrm{n}\) Kegelschnitte umschrieben, und berücksichtigt man die \(\mathrm{n}\) Puncte \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\), in welchen je zwei, nach der Reihe unmittelbar auf einander folgende Kegelschnitte sich schneiden, so lassen sich unzählige \(\mathrm{n}\)-Ecke so beschreiben, dass ihre Seiten nach der Reihe durch jene Puncte gehen, und dass ihre Ecken nach der Ordnung in jenen Kegelschnitten liegen.

\Across
41) Werden einem gegebenem\Sic{99} Dreiseit \(\mathrm{xyz}\) beliebige \(\mathrm{n}\) Kegelschnitte eingeschrieben und legt man an je zwei, nach der Reihe unmittelbar auf einander folgende Kegelschnitte eine (vierte) gemeinschaftliche Tangente \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\), so lassen sich unzählige \(\mathrm{n}\)-Ecke so beschreiben, dass ihre Ecken nach der Reihe in jenen Tangenten liegen, und dass ihre Seiten nach der Ordnung jene Kegelschnitte berühren.

\end{Facing}

Wofern man \Sp{eine} oder \Sp{zwei} Gerade als Kegelschnitt betrachtet, so sind in diesen Sätzen, unter anderen, auch die obigen Sätze (\Go{or-I19-s23}{§ 23}, II und III) und (\Go{or-I19-s42}{§ 42}, I) als besondere Fälle enthalten. Ausserdem entstehen auch merkwürdige besondere Fälle, wenn angenommen wird, von den gegebenen Elementen \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) und \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) sollen einige \Sp{imaginär} oder \Sp{unendlich entfernt} sein.

42) Wenn in einer Ebene ein beliebiges \(\mathrm{n}\)-Seit und alle Ecken eines \(\mathrm{n}\)-Ecks, bis auf zwei, gegeben sind, so sollen diese zwei unter der Bedingung gefunden werden, dass sodann unendlich viele \(\mathrm{n}\)-Ecke möglich sind, welche zugleich jenem \(\mathrm{n}\)-Seit eingeschrieben und jenem \(\mathrm{n}\)-Eck umschrieben sind. (Der Ort der zwei gesuchten Eckpuncte ist auf zwei bestimmte Gerade beschränkt, welche durch dieselben projectivisch getheilt werden, so dass also die sie verbindende Seite, in allen ihren möglich verschiedenen Lagen, stets einen bestimmten Kegelschnitt berührt.) --- Wie heisst die dieser Aufgabe entgegenstehende Aufgabe? Beide Aufgaben finden auch statt, wenn das gegebene \(\mathrm{n}\)-Seit und \(\mathrm{n}\)-Eck nicht in einer Ebene, sondern im Raume (\Go{or-I19-s55}{§ 55}) sich befinden, wozu insbesondere die nacherwähnte Aufgabe gehört.

43) Hierher die Aufgabe und der Satz in \Go{or-I19-s58}{§ 58}, Note.

44) Wenn in der Ebene ein beliebiges \(\mathrm{n}\)-Eck gegeben ist, ein anderes zu beschreiben, welches jenem zugleich \Sp{um-} und \Sp{eingeschrieben} ist. --- \Name{Moebius} hat gezeigt, dass diese Aufgabe beim Dreieck und Viereck noch nicht möglich ist (\Sp{Journ. f. Mathem.}). Die in \Go{or-I19-s25}{§ 25} gegebene Auflösung \NFolio{S1}{448}muss dies bestätigen, wenn man die beiden Vierecke gleich werden und auf einander fallen lässt; man wird dann finden, dass bei den auf einander liegenden projectivischen Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\) keine entsprechenden Puncte vereinigt sind. Ebenso muss man finden können, ob die vorgelegte Aufgabe für das Fünfeck u. s. w. möglich ist.

45) Wenn im Raume irgend ein \(\mathrm{n}\)-Flach (\Go{or-I19-s55}{§ 55}) und irgend ein \(\mathrm{n}\)-Eck gegeben sind:

\begin{Facing}
Ein \(\mathrm{n}\)-Eck (im Raume) zu beschreiben, welches dem \(\mathrm{n}\)-Flach eingeschrieben und jenem \(\mathrm{n}\)-Eck umschrieben ist.

\Across
Ein \(\mathrm{n}\)-Flach (im Raume) zu beschreiben, welches jenem \(\mathrm{n}\)-Flach eingeschrieben und dem \(\mathrm{n}\)-Eck umschrieben ist.

\end{Facing}

\Center{Oder:}
Wenn im Raume \(\mathrm{n}\) beliebige Ebenen und \(\mathrm{n}\) beliebige Puncte gegeben sind, ein \(\mathrm{n}\)-Eck im Raume (\Go{or-I19-s55}{§ 55}) so zu beschreiben, dass seine Ecken nach der Reihe in jenen Ebenen liegen, und seine Seiten nach der Reihe durch jene Puncte gehen. --- Diese Aufgabe lässt im Allgemeinen wieviel Auflösungen zu (vergl. \Go{or-I19-s25}{§ 25} Note)? Giebt es Fälle, wo alle diese Auflösungen zugleich möglich sind, oder verhält es sich damit so, dass, während ein Theil derselben möglich ist, die anderen \Sp{nicht} stattfinden können? Dasselbe kann bei \Go{or-I19-s25}{§ 25} und \Go{or-I19-s56}{§ 56}, \Go{or-I19-s4}{4} gefragt werden.

\begin{Facing}
46) Zweimal drei zugeordnete harmonische Pole in Bezug auf einen gegebenen Kegelschnitt (\Go{or-I19-s44}{§ 44}) liegen allemal in irgend einem andern Kegelschnitt.

\Across
46) Zweimal drei zugeordnete Harmonische in Bezug auf einen gegebenen Kegelschnitt (\Go{or-I19-s44}{§ 44}) berühren allemal irgend einen andern Kegelschnitt.

\end{Facing}

\begin{Facing}
47) Haben irgend drei Kegelschnitte \(\mathrm{K}\), \(\mathrm{K}_{1}\), \(\mathrm{K}_{2}\) in einer Ebene zwei gemeinschaftliche (reelle oder imaginäre) Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), so ist der Ort desjenigen Punctes \(\mathfrak{P}\), dessen drei Harmonische in Bezug auf dieselben (\Go{or-I19-s44}{§ 44}) sich in irgend einem Punct \(\mathfrak{P}_{1}\) schneiden, so wie der Ort dieses letzteren Punctes, ein und derselbe bestimmte vierte Kegelschnitt \(\mathrm{K}_{3}\), welcher mit jenen dreien die nämlichen zwei Puncte gemein hat; und ferner: die Gerade \(\mathfrak{PP}_{1}\) geht stets durch einen bestimmten festen Punct \(\mathfrak{Q}\), welcher der harmonische Pol der Geraden \(\mathfrak{rs}\) in Bezug auf den vierten Kegelschnitt \NFolio{S1}{449}\(\mathrm{K}_{3}\) ist, und in welchem sich die drei Sekanten, welche die drei gegebenen Kegelschnitte, paarweise genommen, gemein haben (ausser der Sekante \(\mathfrak{rs}\)), schneiden; u. s w.

\Across
47) Haben irgend drei Kegelschnitte \(\mathfrak{K}\), \(\mathfrak{K}_{1}\), \(\mathfrak{K}_{2}\) in einer Ebene zwei gemeinschaftliche (reelle oder imaginäre) Tangenten \(\mathrm{r}\), \(\mathrm{s}\), so berührt jede Grade\Sic{100} \(\mathrm{g}\), deren drei harmonische Pole in Bezug auf dieselben (\Go{or-I19-s44}{§ 44}) in irgend einer andern Geraden \(\mathrm{g}_{1}\) liegen, so wie auch diese letztere Gerade, stets einen und denselben bestimmten vierten Kegelschnitt \(\mathfrak{K}_{3}\), welcher mit jenen dreien die nämlichen zwei Tangenten gemein hat; und ferner: der Punct (\(\mathrm{gg}_{1}\)) liegt stets auf einer bestimmten festen Geraden \(\mathrm{Q}\), welche die Harmonische des Durchschnittspunctes (\(\mathrm{rs}\)) in Bezug auf den vierten \NFolioR{S1}{449}Kegelschnitt \(\mathfrak{K}_{3}\) ist, und in welcher die drei Durchschnittspuncte der drei Paar Tangenten, welche die drei gegebenen Kegelschnitte, paarweise genommen, gemein haben, liegen; u. s. w.

\end{Facing}

\begin{Facing}
48) Wenn in einer Ebene drei beliebige Kegelschnitte gegeben sind, welches ist dann der Ort desjenigen Punctes \(\mathfrak{P}\), dessen drei Harmonische in Bezug auf die Kegelschnitte sich in irgend einem anderen Puncte \(\mathfrak{P}_{1}\) schneiden? und welche Curve wird von der Geraden \(\mathfrak{PP}_{1}\) berührt?

\Across
48) Wenn in einer Ebene drei beliebige Kegelschnitte gegeben sind, welche Curve wird dann von derjenigen Geraden \(\mathrm{g}\), deren drei harmonische Pole in Bezug auf die Kegelschnitte in irgend einer anderen Geraden \(\mathrm{g}_{1}\) liegen, berührt? und welches ist der Ort des Durchschnittspunctes (\(\mathrm{gg}_{1}\))?

\end{Facing}

49) Wie steht es mit den vorstehenden Sätzen (47) und Aufgaben (48) in den besonderen Fällen, wo statt jedes gegebenen Kegelschnittes zwei Gerade (links) oder zwei Puncte (rechts) angenommen werden?

\begin{Facing}
50) Haben irgend vier gegebene Flächen zweiten Grades einen (reellen oder imaginären) Kegelschnitt \(\mathrm{K}\) gemein, so ist der Ort desjenigen Punctes \(\mathfrak{P}\), dessen vier harmonische Ebenen in Bezug auf dieselben sich in irgend einem anderen Punct \(\mathfrak{P}_{1}\) schneiden, so wie der Ort des letzteren Punctes, eine und dieselbe bestimmte fünfte Fläche desselben Grades, welche mit jenen vieren den nämlichen Kegelschnitt \(\mathrm{K}\) gemein hat; und ferner: die Gerade \(\mathfrak{PP}_{1}\) geht stets durch einen bestimmten festen Punct \(\mathfrak{Q}\), welcher der harmonische Pol der Ebene \(\mathrm{K}\) in Bezug auf die fünfte Fläche ist, und durch welchen die Ebenen der sechs Kegelschnitte gehen, welche die vier gegebenen Flächen, paarweise genommen, gemein haben; u. s. w.

\Across
50) Haben irgend vier gegebene Flächen zweiten Grades einen gemeinschaftlichen Berührungskegel \(\mathfrak{K}\), so berührt jede solche Ebene \(\varepsilon\), deren vier harmonische Pole in Bezug auf jene Flächen in irgend einer anderen Ebene \(\varepsilon_{1}\) liegen, so wie auch diese letztere Ebene, stets eine und dieselbe bestimmte fünfte Fläche desselben Grades, welche mit jenen vieren den nämlichen Berührungskegel \(\mathfrak{K}\) gemein hat; und ferner: die Gerade (\(\varepsilon\varepsilon_{1}\)) liegt stets in einer bestimmten festen Ebene \(\varkappa\), welche die harmonische Ebene des Punctes \(\mathfrak{K}\) in Bezug auf die fünfte Fläche ist, und in welcher die Mittelpuncte der sechs Berührungskegel liegen, welche die vier gegebenen Flächen, paarweise genommen, gemein haben; u. s. w.

\end{Facing}

\begin{Facing}
\NFolio{S1}{450}51) Wenn vier beliebige Flächen zweiten Grades gegeben sind, welches ist dann der Ort desjenigen Punctes \(\mathfrak{P}\), dessen vier harmonische Ebenen in Bezug auf dieselben sich in irgend einem anderen Punct \(\mathfrak{P}_{1}\) schneiden? und welches ist der Ort der Geraden (\(\mathfrak{PP}_{1}\))?\FnM{or15}

\Across
\NFolioR{S1}{450}51) Wenn vier beliebige Flächen zweiten Grades gegeben sind, welche krumme Fläche wird dann von derjenigen Ebene \(\varepsilon\) berührt, deren vier harmonische Pole in Bezug auf dieselben in irgend einer anderen Ebene \(\varepsilon_{1}\) liegen? und welches ist der Ort der Durchschnittslinie (\(\varepsilon\varepsilon_{1}\))?\FnAgain{}

\end{Facing}\FnT{or15}{Welche Eigenthümlichkeiten finden bei diesen Aufgaben, sowie bei den Sätzen (50) statt, wenn für jede angegebene Fläche insbesondere eine Kegelfläche zweiten Grades oder zwei Ebenen angenommen werden?}

\begin{Facing}
52) Haben irgend zwei Kegelschnitte vier gemeinschaftliche Puncte, und gehen von den acht Tangenten, von welchen sie in denselben berührt werden, drei durch irgend einen Punct, so geht allemal noch eine vierte Tangente durch denselben Punct, und es gehen alsdann auch die vier übrigen Tangenten durch irgend einen und denselben Punct.

\Across
52) Haben irgend zwei Kegelschnitte vier gemeinschaftliche Tangenten, und liegen von den acht Puncten, in welchen sie von denselben berührt werden, drei in irgend einer Geraden, so liegt allemal noch ein vierter Punct in derselben Geraden, und es liegen alsdann auch die vier übrigen Puncte in irgend einer und derselben Geraden.

\end{Facing}

Solche Beziehung, wie hier die zwei Kegelschnitte, hat bei den obigen Sätzen (47) der vierte Kegelschnitt zu jedem der drei gegebenen.

\begin{Facing}
53) Haben irgend zwei Flächen zweiten Grades zwei gemeinschaftliche Kegelschnitte, und haben von den vier Kegelflächen, von welchen sie in denselben berührt werden, zwei einen und denselben Mittelpunct, so haben auch die zwei übrigen Kegelflächen irgend einen Punct zum gemeinschaftlichen Mittelpunct.

\Across
53) Haben irgend zwei Flächen zweiten Grades zwei gemeinschaftliche Berührungskegel, und liegen von den vier Kegelschnitten, in welchen sie von denselben berührt werden, zwei in einer und derselben Ebene, so liegen auch die zwei übrigen Kegelschnitte in irgend einer und derselben Ebene.

\end{Facing}

Solche Beziehung, wie hier die zwei Flächen zweiten Grades, hat bei den obigen Sätzen (50) die fünfte Fläche zu jeder der vier gegebenen.

\begin{Facing}
54) „Irgend 6 Puncte eines beliebigen Kegelschnittes bestimmen 60 eingeschriebene einfache Sechsecke \NFolio{S1}{451}(\Go{or-I19-s19}{§ 19}); in jedem der letzteren liegen die drei Puncte, in welchen die gegenüber liegenden Seiten sich schneiden, in einer Geraden \(\mathrm{G}\) (\Go{or-I19-s42}{§ 42}, I), so dass also 60 solcher Geraden \(\mathrm{G}\) stattfinden; von diesen 60 Geraden gehen drei und drei durch irgend einen Punct \(\mathrm{P}\), so dass 20 solcher Puncte \(\mathrm{P}\) entstehen; und von diesen 20 Puncten liegen 15mal 4 in einer Geraden \(\mathrm{g}\), so dass jeder in drei solchen Geraden liegt.“ (Welche Beziehung haben diese 15 Geraden \(\mathrm{g}\) weiter zu einander?\Sic{101}

\Across
54) „Irgend 6 Tangenten eines beliebigen Kegelschnittes bestimmen 60 umschriebene einfache Sechsseite \NFolioR{S1}{451}(\Go{or-I19-s19}{§ 19}); in jedem der letzteren gehen die drei Diagonalen, welche die gegenüber stehenden Ecken verbinden, durch einen Punct \(\mathfrak{P}\) (\Go{or-I19-s42}{§ 42}, I), so dass also 60 solcher Puncte \(\mathfrak{P}\) stattfinden; von diesen 60 Puncten liegen drei und drei in irgend einer Geraden \(\mathfrak{G}\), so dass 20 solcher Geraden \(\mathfrak{G}\) entstehen; und von diesen 20 Geraden gehen 15 mal 4 durch einen Punct \(\mathfrak{p}\), so dass jede durch drei solche Puncte geht.“ (Welche Beziehung haben diese 15 Puncte \(\mathfrak{p}\) weiter zu einander?)

\end{Facing}

„Sind bei einem und demselben Kegelschnitt die gegebenen sechs Puncte (links) zugleich die Berührungspuncte der gegebenen sechs Tangenten (rechts), so sind:

die 60 Geraden \(\mathrm{G}\) die Harmonischen der 60 Puncte \(\mathfrak{P}\) (\Go{or-I19-s44}{§ 44}),

die 20 Puncte \(\mathrm{P}\) die harmonischen Pole der 20 Geraden \(\mathfrak{G}\),

die 15 Geraden \(\mathrm{g}\) die Harmonischen der 15 Puncte \(\mathfrak{p}\) in Bezug auf den Kegelschnitt.“\Fn{Bei der ersten Bekanntmachung dieser Sätze (\emph{Annales de Mathématiques}, t. XVIII, Cf. \Go{or-f-S1-224}{S. 224} dieser Ausgabe) hatte sich in Betreff der Geraden \(\mathrm{g}\) und der Puncte \(\mathfrak{p}\) eine Unrichtigkeit eingeschlichen. --- Hülfsmittel, durch welche die Sätze sich beweisen lassen, sind im gegenwärtigen Theile enthalten (\Go{or-I19-s42}{§ 42} und \Go{or-I19-s46}{§ 46}). --- Die Sätze (56) habe ich ebendaselbst zuerst bekannt gemacht.}

\begin{Facing}
55) Wenn bei dem vorhergehenden Satze (54) die 6 Puncte insbesondere so angenommen werden, dass sie, paarweise, in drei Geraden liegen, welche durch irgend einen und denselben Punct gehen: welche besondere Lage haben alsdann die 60 Geraden \(\mathrm{G}\), die 20 Puncte \(\mathrm{P}\), und die 15 Geraden \(\mathrm{g}\)?

\Across
55) Wenn bei dem vorhergehenden Satze (54) die 6 Tangenten insbesondere so angenommen werden, dass sie sich, paarweise, in drei Puncten schneiden, welche in irgend einer und derselben Geraden liegen: welche besondere Lage haben alsdann die 60 Puncte \(\mathfrak{P}\), die 20 Geraden \(\mathfrak{G}\), und die 15 Puncte \(\mathfrak{p}\)?

\end{Facing}

56) Besteht, in Betracht der Sätze (54), der gegebene Kegelschnitt links aus zwei Geraden und rechts aus zwei Puncten, so hat man ferner insbesondere folgende Sätze (\Go{or-I19-s23}{§ 23}, III):

\begin{Facing}
„Wenn in jeder von zwei Geraden \(\mathrm{A}\), \(\mathrm{A}_{1}\), die in einer Ebene liegen, drei beliebige Puncte angenommen \NFolio{S1}{452}werden, so lassen sich durch diese, paarweise, 9 Gerade \(\mathrm{G}\) legen, welche sich, paarweise, in 18 Puncten \(\mathrm{P}\) schneiden, wovon 6 mal 3 in einer Geraden \(\mathrm{g}\) liegen, und von diesen 6 Geraden \(\mathrm{g}\) gehen 3 und 3 durch einen Punct.“

\Across
„Wenn in jedem von zwei Strahlbüscheln \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), die in einer Ebene liegen, drei beliebige Strahlen angenommen \NFolioR{S1}{452}werden, so schneiden sich diese, paarweise, in 9 Puncten \(\mathfrak{P}\), durch welche sich, paarweise, 18 Gerade \(\mathfrak{G}\) legen lassen, wovon 6 mal 3 durch einen Punct \(\mathfrak{p}\) gehen, und von diesen 6 Puncten \(\mathfrak{p}\) liegen 3 und 3 in einer Geraden.“

\end{Facing}

57) Wenn in Ansehung der obigen Sätze (54):

\begin{Facing}
Von den angenommenen sechs Puncten fünf fest bleiben, während der sechste den Kegelschnitt durchläuft: wie bewegen sich dann die 60 Geraden \(\mathrm{G}\), wie die 20 Puncte \(\mathrm{P}\), und wie die 15 Geraden \(\mathrm{g}\)?

\Across
Von den angenommenen sechs Tangenten fünf fest bleiben, während die sechste sich um den Kegelschnitt herumbewegt: wie bewegen sich dann die 60 Puncte \(\mathfrak{P}\), wie die 20 Geraden \(\mathfrak{G}\), und wie die 15 Puncte \(\mathfrak{p}\)?

\end{Facing}

58) Die Sätze (54) beziehen sich auf sechs gleichartige Elemente eines Kegelschnittes, welche eigenthümlichen Sätze finden bei sechs ungleichnamigen Elementen statt, d. h., wenn 5, 4, 3, 2, 1 Puncte und respective 1, 2, 3, 4, 5 Tangenten eines Kegelschnittes gegeben sind?

59) Denkt man sich im Raume irgend zwei rechtwinklige Coordinatensysteme um einen und denselben Anfangspunct, so findet Folgendes statt:

\begin{Facing}
Die 6 Coordinatenaxen liegen allemal in irgend einer Kegelfläche zweiten Grades.

\Across
Die 6 Coordinatenebenen berühren allemal irgend eine Kegelfläche zweiten Grades.

\end{Facing}

Dieser Satz ist ein besonderer Fall eines umfassenderen Satzes. Auch kann er auf entsprechende Weise, wie der obige (54), weiter ausgedehnt werden (\Go{or-I19-s33}{§ 33} und \Go{or-I19-s48}{§ 48}).

60) Wenn irgend 9 Puncte einer Fläche zweiten Grades gegeben sind, beliebige andere Puncte derselben (durch Construction) zu finden; oder: „Welche Relation findet zwischen irgend 10 Puncten einer Fläche zweiten Grades statt?“

Die zweite Frage ist bereits zweimal von der Brüsseler Akademie als Preisaufgabe gegeben worden, aber beidemal, so viel ich weiss, ohne Erfolg.

61) Wenn von der Durchschnittscurve zweier Flächen zweiten Grades irgend acht Puncte gegeben sind, beliebige andere Puncte derselben (durch Construction) zu finden.

62) Durch acht beliebige gegebene Puncte im Raume eine Kegelfläche zweiten Grades zu legen. --- Lässt im Allgemeinen vier Auflösungen zu.

\NFolio{S1}{453}63) Welches ist der Ort der Mittelpuncte (Scheitel) aller Kegelflächen zweiten Grades, welche durch irgend 6 oder 7 gegebene Puncte im Raume gehen?

64) Wenn acht beliebige Gerade im Raume gegeben sind, eine Kegelfläche zweiten Grades zu finden, welche dieselben berührt.

65) Welches ist der Ort der Mittelpuncte (Scheitel) aller Kegelflächen zweiten Grades, welche irgend 6 oder 7 gegebene Gerade im Raume berühren?

66) Welches ist der Ort aller Ebenen, welche irgend 6 oder 7 gegebene Gerade im Raume so schneiden, dass das durch die Durchschnittspuncte bestimmte Sechseck oder Siebeneck irgend einem Kegelschnitt umschrieben ist?

67) Der Ort der Mittelpuncte aller Kegelflächen zweiten Grades, welche irgend einem gegebenen Sechseck im Raume (\Go{or-I19-s55}{§ 55}) eingeschrieben sind (d. h. dessen Seiten berühren), ist ein einfaches Hyperboloïd.

Dieser Satz und die vorhergehenden Aufgaben (60 bis 66) haben ihre zugeordneten; wie lauten sie?

68) Welches ist der Ort des Mittelpunctes der geraden Kegelfläche, a) welche durch irgend 4 oder 5 gegebene Puncte im Raume geht, oder b) welche irgend 4 oder 5 gegebene Gerade im Raume berührt?

69) Welches ist der Ort der Ebene des Kreises, a) welcher irgend 4 oder 5 gegebene Ebenen berührt, oder b) welcher irgend 4 oder 5 gegebene Gerade im Raume schneidet?

70) Welche Eigenschaften hat eine Schaar ähnlicher Sphäroïde, welche durch irgend 4 oder 5 gegebene Puncte im Raume gehen; z. B. von welcher krummen Fläche werden sie umhüllt (vergl. 39), welches ist der Ort ihrer Mittelpuncte oder ihrer Brennpuncte? u. s. w.

71) Welches ist der Ort der Mittelpuncte aller einfachen Hyperboloïde, welche durch die Seiten eines gegebenen Vierseits im Raume (\Go{or-I19-s55}{§ 55}) gehen?

72) „Eine Kugel zu finden, welche irgend vier gegebene Gerade im Raume berührt.“

73) Eine Fläche zweiten Grades zu finden, welche irgend 9 gegebene Gerade im Raume berührt. (Wie viele Auflösungen sind möglich?)

74) Die Axen (d. i. die drei zu einander rechtwinkligen conjugirten Durchmesser) eines gegebenen schiefen Kegels zweiten Grades zu finden.

\ShortRule
75) Werden zwei beliebige Ebenen \(\varepsilon\), \(\varepsilon_{1}\) mittelst irgend eines Strahlbüschels \(\mathfrak{D}\) aufeinander projicirt, so dass jedem Punct der einen ein bestimmter Punct in der andern entspricht, und werden sofort die Ebenen in beliebige andere (schiefe) Lage gebracht, so entsteht die Frage, welchem Gesetz sodann die Projectionsstrahlen, d. h. die Geraden, welche die entsprechenden \NFolio{S1}{454}Puncte verbinden, unterworfen seien, oder welche krumme Fläche von ihnen berührt werde? --- Diese Aufgabe, nebst der ihr zugeordneten, werden durch die Betrachtungen des zweiten Abschnittes gelöst werden.

76) Wenn man Polyëder nur in Hinsicht der Art oder Gattung ihrer Grenzflächen von einander unterscheidet, d. h., je nachdem diese Dreiecke, Vierecke, Fünfecke, u. s. w. sind, so giebt es bekanntlich nur \Sp{einen} vierflächigen, \Sp{zwei} fünfflächige, und \Sp{sieben} sechsflächige Körper\Fn{Siehe \Sp{System der Geometrie} von \Name{Schweins}.}. „Wie viel verschiedene 7, 8, 9, \(\ldots\) \(\mathrm{n}\) flächige Körper sind in dieser Hinsicht möglich?“\Fn{Diese Aufgabe habe ich schon an einem anderen Orte (\emph{Annales de Mathém.} tom. XIX. p. 36. Cf. S. 227 dieser Ausg.) gegeben, aber es ist noch keine Lösung erfolgt.}

77) Wenn irgend ein convexes Polyëder gegeben ist, lässt sich dann immer (oder in welchen Fällen nur) irgend ein anderes, welches mit ihm in Hinsicht der Art und der Zusammensetzung der Grenzflächen übereinstimmt (oder von gleicher Gattung ist), in oder um eine Kugelfläche, oder in oder um irgend eine andere Fläche zweiten Grades beschreiben (d. h. dass seine Ecken alle in dieser Fläche liegen, oder seine Grenzflächen alle diese Fläche berühren)?

78) „Fällt man aus den Ecken eines beliebigen viereckigen Körpers (dreiseit. Pyramide) Lothe auf die gegenüber liegenden Grenzflächen, so liegen alle vier Lothe im Allgemeinen in einem Hyperboloïd, und zwar gehören sie zu einer und derselben Schaar Strahlen desselben, so dass es also unzählige Gerade giebt, wovon jede alle vier Lothe schneidet (\Go{or-I19-s51}{§ 51}). Wenn insbesondere zwei der vier Lothe sich schneiden, so schneiden sich auch die zwei übrigen; und wenn insbesondere drei Lothe sich schneiden, so schneiden sich nothwendigerweise alle vier in \Sp{einem und demselben} Punct.“

In den besonderen Fällen geht offenbar das Hyperboloïd in einen Grenzfall (in zwei Ebenen, und in einen Kegel) über. Bei der ersten Bekanntmachung dieses Satzes (\Sp{Journal f. Mathem.} Bd. II. S. 97)\Fn{Cf. \Go{or-f-S1-128}{S. 128} dieser Ausgabe, Lehrsatz 10.} habe ich die besonderen Fälle unrichtig angegeben.

Es findet ein dem vorstehenden zugeordneter Satz statt; wie heisst er?

79) „Haben irgend zwei vierflächige Körper (dreiseitige Pyramiden) solche Lage, dass die vier Lothe, welche aus den Ecken des einen in bestimmter Ordnung auf die Grenzflächen des anderen gefällt werden, in irgend einem Punct zusammentreffen, so gehen allemal auch diejenigen vier Lothe, welche man in entsprechender Ordnung aus den Ecken des zweiten auf die Grenzflächen des ersten fällt, durch irgend einen und denselben Punct.“ Oder:

\NFolio{S1}{455}a) „Fällt man aus einem beliebigen Punct \(\mathrm{E}\) auf die Grenzflächen \(\mathrm{ABC}\), \(\mathrm{ABD}\), \(\mathrm{ACD}\), \(\mathrm{BCD}\) irgend eines gegebenen Tetraëders \(\mathrm{ABCD}\) Lothe \(\mathrm{Ed}\), \(\mathrm{Ec}\), \(\mathrm{Eb}\), \(\mathrm{Ea}\), nimmt in diesen Lothen vier beliebige Puncte \(\mathrm{d}\), \(\mathrm{c}\), \(\mathrm{b}\), \(\mathrm{a}\) als Ecken eines zweiten Tetraëders \(\mathrm{dcba}\) an, und fällt auf dessen Grenzflächen \(\mathrm{dcb}\), \(\mathrm{dca}\), \(\mathrm{dba}\), \(\mathrm{cba}\) aus den Ecken \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\) des ersteren Lothe \(\mathrm{Ae}\), \(\mathrm{Be}\), \(\mathrm{Ce}\), \(\mathrm{De}\), so treffen diese einander allemal in irgend einem Puncte \(\mathrm{e}\).“ Und ferner:

b) „Nimmt man in den vier ersteren Lothen ähnlicherweise vier andere Puncte \(\mathrm{d}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{a}_{1}\) als Ecken eines dritten Tetraëders an, so wird diesem in gleicher Beziehung ein Punct \(\mathrm{e}_{1}\) entsprechen; und alsdann liegen die vier Durchschnittslinien \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der vier einander entsprechenden Grenzflächenpaare des zweiten und dritten Tetraëders (d. i. die Durchschnittslinien der Ebenenpaare \(\mathrm{dcb}\) und \(\mathrm{d}_{1}\mathrm{c}_{1}\mathrm{b}_{1}\), \(\mathrm{dca}\) und \(\mathrm{d}_{1}\mathrm{c}_{1}\mathrm{a}_{1}\), \(\mathrm{dba}\) und \(\mathrm{d}_{1}\mathrm{b}_{1}\mathrm{a}_{1}\), \(\mathrm{cba}\) und \(\mathrm{c}_{1}\mathrm{b}_{1}\mathrm{a}_{1}\)), allemal in irgend einer Ebene (\(\alpha\beta\gamma\delta\)); und

c) diese Ebene (\(\alpha\beta\gamma\delta\)) steht allemal auf derjenigen Geraden \(\mathrm{ee}_{1}\), welche durch jene zwei genannten Puncte \(\mathrm{e}\), \(\mathrm{e}_{1}\) geht, senkrecht.“

Diesen Satz, nebst den zwei analogen Sätzen in der Ebene und auf der Kugelfläche, bei welchen nämlich, statt wie hier Tetraëder, ähnlicherweise Dreiecke in Betracht kommen\Fn{Auch findet ein analoger Satz im Strahlbüschel statt.}, habe ich schon an einem anderen Orte zu beweisen vorgelegt (\Sp{Journal f. Mathem.} Bd. II. S. 287)\Fn{Cf. \Go{or-f-S1-157}{S. 157} dieser Ausgabe, Lehrsatz 1--3.}. Alle drei Sätze sind übrigens besondere Fälle von etwas allgemeineren Sätzen, wie man zu seiner Zeit sehen wird. Auch haben alle drei Sätze ihre zugeordneten Sätze; wie lauten diese?

80) \(\alpha\)) „Sind in einer Ebene irgend zwei einander nicht schneidende Kreise \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) gegebenen\Sic{102}, wovon man sich den einen zunächst innerhalb des anderen liegend denken mag, und man beschreibt in dem zwischen beiden Kreisen liegenden Raume eine Reihe Kreise \(\mathrm{m}_{1}\), \(\mathrm{m}_{2}\), \(\mathrm{m}_{3}\), \(\mathrm{m}_{4}\) \(\ldots\) so, dass jeder jene zwei und den ihm unmittelbar vorangehenden berührt, so findet einer von folgenden zwei Fällen statt: entweder a) die Reihe verlängert sich ins Unendliche und ist incommensurabel, oder b) sie kehrt in sich selbst zurück und ist commensurabel, d. h. nachdem sie in jenem Zwischenraum irgend eine Anzahl \(\mathrm{u}\) Umläufe zurückgelegt hat, gelangt man zu einem \(\mathrm{n}^{\text{ten}}\) Kreise \(\mathrm{m}_{\mathrm{n}}\), welcher den ersten \(\mathrm{m}_{1}\) berührt, diesen also zu seinem Nachfolgenden hat, so dass hier die Reihe sich schliesst.“

\(\beta\)) „Von diesen zwei Fällen findet immer der nämliche und zwar auf einerlei Weise statt, man mag den ersten Kreis \(\mathrm{m}_{1}\) annehmen, wo man will, so dass also das Vorhandensein des einen oder anderen Falles lediglich von der Grösse und Lage der zwei festen Kreise \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) abhängt.“

\NFolio{S1}{456}\(\gamma\)) „Bezeichnet man die Radien der Kreise \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) durch \(\mathrm{R}_{1}\), \(\mathrm{R}_{2}\) und den Abstand ihrer Mittelpuncte von einander durch \(\mathrm{A}\), so hat man für den Fall, wo die genannte Kreisreihe auf die angegebene Art commensurabel ist, folgende einfache Bedingungsgleichung:
\[(\mathrm{R}_{1}\mp\mathrm{R}_{2})^{2}\mp 4\mathrm{R}_{1}\mathrm{R}_{2}\operatorname{tang}^{2}\frac{\mathrm{u}}{\mathrm{n}}\pi = \mathrm{A}^{2},\]
woraus jede der fünf Grössen \(\mathrm{R}_{1}\), \(\mathrm{R}_{2}\), \(\mathrm{A}\), \(\mathrm{u}\), \(\mathrm{n}\) gefunden wird, wenn die vier übrigen gegeben sind. Liegen die Kreise \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) in einander, so hat man die oberen, und liegen sie ausser einander die unteren Vorzeichen zu nehmen.“

81) „Bei Kreisen auf der Kugelfläche (so wie auch bei geraden Kegeln im Strahlbüschel) finden analoge Umstände statt, wie im vorstehenden Satze bei Kreisen in der Ebene, und zwar hat man die Bedingungsgleichung:
\[\cos(\mathrm{R}_{1}\mp\mathrm{R}_{2})\pm 2\sin\mathrm{R}_{1}\sin\mathrm{R}_{2}\operatorname{tang}^{2}\frac{\mathrm{u}}{\mathrm{n}}\pi = \cos\mathrm{A}.\text{“}\]

82) „Es seien \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) irgend zwei Kugeln, wovon, zum leichteren Verständniss, die eine \(\mathrm{M}_{3}\) innerhalb der anderen gedacht werden soll, und ferner sei \(\mathrm{M}_{2}\) eine beliebige solche Kugel, welche im Zwischenraum zwischen jenen zwei Kugelflächen liegt und sie berührt.“

„Wird eine Reihe Kugeln \(\mathrm{m}_{1}\), \(\mathrm{m}_{2}\), \(\mathrm{m}_{3}\), \(\ldots\) so beschrieben, dass jede die drei Kugeln \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\) berührt und dass sie einander der Ordnung nach berühren, so ist sie entweder commensurabel, oder nicht, d. h. entweder a) gelangt man, nachdem die Reihe \(\mathrm{u}\) Umläufe um die Kugel \(\mathrm{M}_{2}\) gemacht hat, zu einer \(\mathrm{n}^{\text{ten}}\) Kugel \(\mathrm{m}_{\mathrm{n}}\), welche wiederum die erste \(\mathrm{m}_{1}\) berührt, oder b) dies tritt nie ein, wenn auch die Reihe unendlich fortgesetzt wird.“

„Auf diese zwei Umstände hat weder der Ort, wo die Kugel \(\mathrm{M}_{2}\) angenommen, noch die Lage, die der ersten Kugel \(\mathrm{m}_{1}\) der Reihe angewiesen wird, Einfluss, d. h. es findet immer derselbe Fall auf dieselbe Weise statt, es mögen die Kugeln \(\mathrm{M}_{2}\), \(\mathrm{m}_{1}\) unter den vorgenannten Bedingungen angenommen werden, wo man will, so dass also bloss die Grösse und Lage der festen zwei Kugeln \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) über das Vorhandensein des einen oder anderen Falles entscheidet.“

„Sind \(\mathrm{R}_{1}\), \(\mathrm{R}_{3}\) die Radien der Kugeln \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\), und ist \(\mathrm{A}\) der Abstand ihrer Mittelpuncte von einander, so hat man für den commensurabeln Fall (a):
\[(\mathrm{R}_{1}\pm\mathrm{R}_{3})^{2}\mp 16\mathrm{R}_{1}\mathrm{R}_{3}\sin^{2}\frac{\mathrm{u}}{\mathrm{n}}\pi = \mathrm{A}^{2}.\]
Die unteren Zeichen gelten für den Fall, wo die festen Kugeln \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) ausser einander liegen.

\NFolio{S1}{457}83) „Nach Angabe des letzten Satzes (82) berühren die drei Kugeln \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\) einander der Reihe nach, und jede von ihnen berührt die Reihe Kugeln \(\mathrm{m}_{1}\), \(\mathrm{m}_{2}\), \(\mathrm{m}_{3}\), \(\ldots\). Es schliessen sich daran folgende weitere Eigenschaften.“

a) „Die drei Kugeln \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\) sind Glieder einer zweiten Kugelreihe \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\), \(\mathrm{M}_{4}\), \(\ldots\) wovon jede alle Kugeln jener ersten Reihe und zugleich die ihr unmittelbar vorhergehende berührt.“

b) „Die Mittelpuncte jeder Kugelreihe, für sich genommen, liegen in einem Kegelschnitte; die Ebenen der zwei Kegelschnitte sind zu einander senkrecht, und die Hauptscheitel eines jeden sind zugleich die Brennpuncte des anderen, so dass also entweder \(\alpha\)) beide Kegelschnitte (gleiche) Parabeln, oder \(\beta\)) der eine Ellipse und der andere Hyperbel ist.“

c) „Beide Kugelreihen hängen so von einander ab, \Sp{dass sie zugleich commensurabel, und zugleich incommensurabel sind};

d) und zwar findet für den commensurabeln Fall das folgende merkwürdige Gesetz statt, dass allemal
\[\frac{\mathrm{u}}{\mathrm{n}}+\frac{\mathrm{U}}{\mathrm{N}} = \frac{1}{2}\]
ist, wobei nämlich \(\mathrm{U}\) die Zahl der Umläufe und \(\mathrm{N}\) die Zahl der Glieder der zweiten Kugelreihe bezeichnet (82).“

Die Sätze 80, 81 und 82 habe ich schon in den \emph{Annales de Mathém.} tom. XVIII\Fn{Cf. \Go{or-f-S1-225}{S. 225} dieser Ausgabe.} und den Satz 83 im \Sp{Journal für Mathematik} Bd. II, S. 192\Fn{Cf. \Go{or-f-S1-135}{S. 135} dieser Ausgabe, Lehrsatz 11.} zum Beweisen vorgelegt. Im nämlichen Bande des \Sp{Journals} habe ich (S. 290, Lehrs. 59, 60 und 61)\Fn{Cf. \Go{or-f-S1-160}{S. 160} dieser Ausgabe, Lehrsatz 6--8.} einige besondere Fälle des Satzes 82, so wie (S. 96)\Fn{Cf. \Go{or-f-S1-127}{S. 127} dieser Ausgabe, Lehrsatz 4.} eine Aufgabe, welche den Satz 80 zum Ziele hatte, aufgestellt. In Folge dieser besonderen Fälle und dieser Aufgabe hat \Name{Clausen} im 6. und 7. Bande des \Sp{Journals} die Sätze 80 und 81 analytisch bewiesen, ohne dass er von jenen Sätzen in den \Sp{Annalen} Kenntniss gehabt zu haben scheint; auch sind seine Ausdrücke der Form nach von den meinigen verschieden. Ein Theil des Satzes 80, nämlich (\(\beta\)), ist schon im ersten Bande (S. 256) des genannten Journals\Fn{Cf. \Go{or-f-S1-43}{S. 43} dieser Ausgabe.} von mir bewiesen. Bei späteren Entwickelungen wird sich Gelegenheit darbieten, alle vier Sätze so elementar als möglich zu beweisen. --- Es entstehen verschiedene interessante Fälle, wenn man statt der einen festen Kugel (in 82 und 83) eine Ebene, oder statt des einen festen Kreises (in 80 oder 81) eine Gerade oder einen Hauptkreis annimmt.

\NFolio{S1}{458}84) Wenn beim letzten Satze (83) die Kugelreihen commensurabel sind, so findet in jeder für je zwei Kugeln, die als fest angenommen werden, und zwischen denen nach der Reihe nur \Sp{eine} andere Kugel liegt, wie z. B. für \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) in der zweiten Reihe, die obige Bedingungsgleichung (82) statt. Es kann gefragt werden: ob auch für Kugeln, zwischen denen \Sp{zwei}, oder irgend eine Anzahl \(\mathrm{x}\), Kugeln liegen, in gleichem Sinne eine Bedingungsgleichung stattfinde? und welche es sei?

\Head{\HeadMark{I19-h2650}{Anmerkung}Anmerkung.}
85) Viele von den vorstehenden Aufgaben und Sätzen lassen sich mittelst der obigen Correlations-Systeme (\Go{or-I19-s59}{§ 59}), so wie auch zufolge der Anmerkungen (\Go{or-I19-s33}{§ 33}, \Go{or-I19-s34}{§ 34} und \Go{or-I19-s48}{§ 48}) auf verschiedene Weise umwandeln. Welche sind es? und wie lauten die neuen Aufgaben und Sätze?

\ShortRule
\Center{\Sp{Ende des ersten Theiles.}}
\selectlanguage{german}\frenchspacing
\UnitStart{I20}{No. 20}{20. Geometrische Constructionen (1833)}
\Source{Book, Berlin: Dümmler, 1833}
\PaperTitle{\NFolio{S1}{461}Die geometrischen Constructionen, ausgeführt mittelst der geraden Linie und Eines festen Kreises, als Lehrgegenstand auf höheren Unterrichts-Anstalten und zur practischen Benutzung.}
\Center{Hierzu Taf. XXXVIII--XLIV \Go{or-fig-I20.1}{Fig. 1}--\Go{or-fig-I20.25}{25}.}
\NFolio{S1}{462}\Center{Dies Werk ist im J. 1833 (zu Berlin bei Ferdinand Dümmler) erschienen.}
\NFolio{S1}{463}\Head{\HeadMark{I20-h2656}{Einleitende Uebersicht}Einleitende Uebersicht.}
\ShortRule
\Head{\SecKey{I20-s1}§ 1.}
Die Geometrie im engeren Sinne bedarf zu ihren Constructionen zweier Instrumente, des Zirkels und des Lineals. Ein italienischer Mathematiker, \Name{Mascheroni}, hat auf eine scharfsinnige Weise gezeigt\Fn{\Name{Mascheroni}'s „\Sp{Gebrauch des Zirkels}“ aus dem Italienischen in's Französische übersetzt von \Name{Carette} und in's Deutsche von \Name{Grüson}, Berlin 1825.}, dass alle geometrischen Aufgaben mittelst des Zirkels allein gelöst werden können. Andererseits haben in der neuesten Zeit einige französische Mathematiker auf zahlreiche Aufgaben aufmerksam gemacht, deren Lösung nur die Hülfe des Lineals, oder das Ziehen gerader Linien zwischen gegebenen Puncten, erfordert. Ja es haben Einige sogar schon die Vermuthung ausgesprochen, dass mittelst des Lineals alle Constructionen ausführbar seien, sobald in der Ebene irgend ein fester Hülfskreis gegeben ist. Die vorliegende kleine Schrift hat zum Zweck, diese Vermuthung zu bestätigen. Und zwar wird dieser Zweck leichter erreicht, als ich anfangs glaubte und als es, nach dem Umfange des Gegenstandes, den Anschein hatte. Denn, wirft man einen strengen Blick auf die gesammten Constructionen, wie sie in der gewöhnlichen Geometrie, beim freien Gebrauch des Zirkels und Lineals vorkommen, so sieht man, dass sie, die Fälle ausgenommen, wo das Lineal allein genügt, im Grunde nur auf den folgenden zwei Hauptconstructionen:

a) „\Sp{die Durchschnitte einer Geraden und eines Kreises}“ und

b) „\Sp{die Durchschnitte zweier Kreise zu finden}“,

\noindent beruhen, so zusammengesetzt sie übrigens auch sein mögen. Für die gegenwärtigen beschränkteren Hülfsmittel zeigte es sich, dass von diesen zwei Aufgaben die erste allein als Hauptaufgabe sich geltend macht, dass also die Lösungen aller Aufgaben auf der einzigen Hauptaufgabe:

A) „\Sp{die Durchschnitte einer Geraden und eines Kreises zu finden}“,

\noindent beruhen, indem auch die vorstehende andere Aufgabe (b) auf diese zurückgeführt werden muss und kann. Der Umstand aber, dass die Durchschnitte \NFolio{S1}{464}einer Geraden und des gegebenen Hülfskreises unmittelbar gegeben sind, bewirkt, dass man zunächst die folgenden, häufig vorkommenden und ihrem Wesen nach die meisten Elementaraufgaben umfassenden Hülfsaufgaben:

c) „\Sp{parallele Gerade zu ziehen}“;

d) „\Sp{der Grösse nach gegebene Gerade beliebig zu vervielfachen oder in beliebig viele gleiche Theile zu theilen}“;

e) „\Sp{zu einander rechtwinklige Gerade zu ziehen}“;

f) „\Sp{durch einen gegebenen Punct eine Gerade zu ziehen, die mit einer gegebenen Geraden einen Winkel einschliesst, welcher einem der Grösse und Lage nach gegebenen Winkel gleich ist}“;

g) „\Sp{einen gegebenen Winkel zu hälften}, oder beliebig oft zu vervielfachen“;

h) „\Sp{an einen gegebenen Punct nach beliebiger Richtung eine Gerade anzulegen, welche einer der Grösse und Lage nach gegebenen Geraden gleich ist}“,

\noindent leicht lösen kann. Die Art und Weise, wie diese Aufgaben gelöst werden, weicht natürlicherweise von der in der Geometrie üblichen ganz und gar ab, und zwar dergestalt, dass hier einige von diesen Aufgaben dazu dienen, die obigen zwei Hauptaufgaben (a), (b), oder vielmehr die einzige Hauptaufgabe (A) unter allen Umständen zu lösen, also auch die Durchschnitte einer Geraden und eines nur der Lage und Grösse nach gegebenen Kreises (d. h. nur der Mittelpunct und der Radius sind gegeben, der Kreis selbst nicht gezeichnet) zu finden, statt dass dort jene mittelst dieser gelöst werden.

Ob es mir gelungen sei, den vorgesteckten Zweck auf die einfachste Weise zu erreichen, vermag ich nicht zu entscheiden, auch bin ich nicht einmal überzeugt, ob selbst bei dem von mir eingeschlagenen Weg überall die bequemsten Constructionen angewendet worden sind oder nicht. Wenn indessen der Gegenstand einiges Interesse erregen sollte, so wird bei dem eifrigen Betriebe der Geometrie in unserer Zeit das Fehlende bald von Anderen ergänzt werden, und ich dürfte dann wohl auf einige Nachsicht rechnen.

Sind die \Name{Mascheroni}'schen Constructionen für die Mechaniker und besonders zur Anfertigung astronomischer Instrumente von grossem Vortheil, wie er behauptet, so dürften dagegen die gegenwärtigen für die Ingenieurs und Feldmesser von nicht geringerem Nutzen sein, worüber ich jedoch von diesen letzteren selbst das sachverständige Urtheil erwarten will.

\Head{\SecKey{I20-s2}§ 2.}
Die Sätze und Eigenschaften der Figuren, auf welchen die Lösungen der vorgenannten Aufgaben (\Go{or-I20-s1}{§ 1}) beruhen, sind unter anderen theils im \NFolio{S1}{465}ersten Theil der „\Sp{Systematischen Entwickelung der Abhängigkeit geometrischer Gestalten von einander}“\Fn{Cf. \Go{or-f-S1-229}{S. 229} dieser Ausgabe.} und theils in der Abhandlung „\Sp{Einige geometrische Betrachtungen}“ (Journal für Mathematik, Bd. I, S. 161)\Fn{Cf. S. 17 dieser Ausgabe.} enthalten, so dass also mit Beziehung auf dieselben die vorgelegten Aufgaben auf einem Raume von wenig Seiten erledigt werden könnten. Allein da das gegenwärtige Werkchen leicht in Vieler Hände kommen kann, welche jene Schriften nicht besitzen, so hielt ich es für zweckmässig, jene Sätze und Eigenschaften hier kurz zu wiederholen, wobei ich mich bemühte, sie so elementar als möglich darzustellen. Diesem gemäss besteht die gegenwärtige Arbeit aus drei Kapiteln, die folgenden Inhalts sind:

\Sp{Erstes Kapitel.} Einige Eigenschaften geradliniger Figuren in Rücksicht auf Transversalen, harmonische Strahlen und Puncte; Constructionen mittelst des Lineals allein unter bestimmten Voraussetzungen, d. h. wenn entweder parallele oder in gegebenem Verhältniss getheilte Gerade gegeben sind, so lassen sich andere der Grösse und Lage nach gegebene Gerade beliebig vervielfachen und theilen, und andere Parallele ziehen (sowie auch rechte Winkel hälften und beliebige gegebene Winkel vervielfachen).

\Sp{Zweites Kapitel.} Vom Kreise. I. Harmonische Eigenschaften des Kreises. II. Von den Aehnlichkeitspuncten (oder Projectionspuncten) zweier und mehrerer Kreise. III. Von der Potenz bei Kreisen; A. Ort der gleichen Potenzen; B. gemeinschaftliche Potenz in Beziehung auf die Aehnlichkeitspuncte.

\Sp{Drittes Kapitel.} Lösung aller geometrischen Aufgaben mittelst des Lineals, wenn irgend ein fester Hülfskreis gegeben ist; enthaltend die obigen acht Aufgaben (\Go{or-I20-s1}{§ 1}, a bis h). Schlussbemerkung.

Ausserdem werden in einem Anhange noch einige wesentliche Aufgaben über Kegelschnitte aufgestellt, welche als zweckmässige Beispiele der Anwendung der gegenwärtigen Methode dienen sollen.

\ShortRule
\Head{\HeadMark{I20-h2681}{Erstes Kapitel. Einige Eigenschaften geradliniger Figuren und darauf gegründete Constructionen mittelst des Lineals allein}Erstes Kapitel.\NL Einige Eigenschaften geradliniger Figuren und darauf gegründete Constructionen mittelst des Lineals allein.}
\ShortRule
\Head{\SecKey{I20-s3}\HeadMark{I20-h2683}{I. Harmonische Strahlen und Puncte, Transversalen. § 3}I. Harmonische Strahlen und Puncte, Transversalen.\NL § 3.}
I. Es sei \(ABC\) (\Go{or-fig-I20.1}{Fig. 1}) ein beliebiges Dreieck; aus der Spitze \(B\) gehe der Strahl \(b\) durch die Mitte \(\mathfrak{b}\) und der Strahl \(d\) parallel der Grundlinie \NFolio{S1}{466}\(AC\). Zieht man durch die Mitte \(\mathfrak{b}\) der Grundlinie irgend eine Gerade, oder Transversale \(\mathfrak{ad}\), so wird diese von den zwei Seiten \(a\), \(c\) und von den Strahlen \(b\), \(d\) in den vier Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) so geschnitten, dass
\[\begin{aligned} A\mathfrak{b}:B\mathfrak{d} &= \mathfrak{ab}:\mathfrak{ad} \quad (\text{weil } \triangle \mathfrak{a}A\mathfrak{b} \infty \triangle \mathfrak{a}B\mathfrak{d}),\\ C\mathfrak{b}:B\mathfrak{d} &= \mathfrak{cb}:\mathfrak{cd} \quad (\text{weil } \triangle \mathfrak{c}C\mathfrak{b} \infty \triangle \mathfrak{c}B\mathfrak{d}), \end{aligned}\]
folglich, weil
\[A\mathfrak{b} = C\mathfrak{b}\]
ist, wird
\[\mathfrak{ab}:\mathfrak{ad} = \mathfrak{cb}:\mathfrak{cd},\]
oder
\[\mathfrak{ab}:\mathfrak{bc} = \mathfrak{ad}:\mathfrak{cd},\]
das heisst: die Strecke \(\mathfrak{ad}\) wird so in drei Abschnitte getheilt, dass sich der erste \(\mathfrak{ab}\) zum zweiten \(\mathfrak{bc}\), wie die Ganze \(\mathfrak{ad}\) zum dritten \(\mathfrak{cd}\) verhält.

\Figs{\OneFig{I20.1}{1}}
Vermöge dieser Eigenschaft werden die vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) „\Sp{vier harmonische Puncte}“ genannt, und zwar heissen \(\mathfrak{a}\) und \(\mathfrak{c}\), sowie \(\mathfrak{b}\) und \(\mathfrak{d}\) „\Sp{zugeordnete harmonische Puncte}“. Ebenso werden die vier Strahlen \(a\), \(b\), \(c\), \(d\) „\Sp{vier harmonische Strahlen}“ und sowohl \(a\) und \(c\), als \(b\) und \(d\) „\Sp{zugeordnete harmonische Strahlen}“ genannt.

II. Werden die Strahlen \(a\), \(b\), \(c\), \(d\) als fest und unbegrenzt angenommen, so theilen sie nicht allein jede Transversale, welche durch den Punct \(\mathfrak{b}\) geht, harmonisch, sondern es wird offenbar jede beliebige Transversale von ihnen in vier harmonischen Puncten geschnitten; denn in welchem Puncte eine solche Transversale auch dem Strahle \(b\) begegnen mag, so kann man immer durch denselben eine Gerade sich denken, die der \(AC\) parallel ist, und sodann den vorstehenden Beweis anwenden. Ist insbesondere die Transversale mit einem der vier harmonischen Strahlen \(a\), \(b\), \(c\), \(d\) parallel, wie zum Beispiel \(AC\) mit \(d\), so liegt der Punct \(\mathfrak{b}\), in welchem sie den dem Parallelstrahl \(d\) zugeordneten harmonischen Strahl \(b\) schneidet, in der Mitte zwischen den zwei Puncten \(\mathfrak{a}\) und \(\mathfrak{c}\), in welchen sie von den zwei übrigen Strahlen \(a\) und \(c\) geschnitten wird; und umgekehrt: findet das Letztere statt, so ist die Transversale mit jenem Strahle parallel.

Werden andererseits die vier harmonischen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) als fest angenommen, so folgt ähnlicherweise, dass jede vier Strahlen \(a\), \(b\), \(c\), \(d\), welche von irgend einem beliebigen Puncte \(B\) aus durch dieselben gehen, vier harmonische Strahlen sind.

III. Es ist leicht zu sehen, dass, wenn drei Strahlen (die durch einen Punct gehen) gegeben sind, wovon zwei als zugeordnet angenommen werden, alsdann nur ein einziger bestimmter Strahl möglich ist, welcher zu dem dritten Strahle zugeordneter harmonischer Strahl ist. Denn sind z. B. die drei Strahlen \(a\), \(c\), \(d\) gegeben, und sollen etwa \(a\) und \(c\) zugeordnet sein, so denke man sich irgend eine Gerade \(AC\) parallel dem dritten \NFolio{S1}{467}Strahle \(d\), so muss der vierte dem \(d\) zugeordnete Strahl \(b\) durch die Mitte \(\mathfrak{b}\) der Geraden \(AC\) gehen, und ist also genau bestimmt. Oder durch irgend einen Punct des dritten Strahls, wie etwa durch den Punct \(\mathfrak{b}\) des Strahls \(b\), wenn die drei Strahlen \(a\), \(b\), \(c\) als gegeben und \(a\) und \(c\) als zugeordnet angenommen werden, denke man sich eine Gerade \(AC\) zwischen \(a\) und \(c\) so gezogen, dass sie durch jenen Punkt \(\mathfrak{b}\) gehälftet wird, so wird alsdann derjenige Strahl \(d\), welcher der Geraden \(AC\) parallel ist, der einzig mögliche, dem \(b\) zugeordnete, vierte harmonische Strahl sein. Aehnliches gilt von vier harmonischen Puncten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\).

IV. Wenn insbesondere das Dreieck \(ABC\) gleichschenklig ist, nämlich \(BA = BC\), so wird der Strahl \(b\), da er durch die Mitte \(\mathfrak{b}\) der Grundlinie \(AC\) geht, auf dieser, so wie auf dem Strahle \(d\), senkrecht stehen und mit den Strahlen \(a\) und \(c\) gleiche Winkel einschliessen, so dass Winkel \((ab) = (bc)\); und daher muss auch \(d\) mit \(a\) und \(c\) gleiche Winkel \((ad) = (dc)\) bilden. Das heisst:

„\Sp{Wenn von vier harmonischen Strahlen \(a\), \(b\), \(c\), \(d\) einer, etwa \(b\), mit zwei zugeordneten \(a\) und \(c\) gleiche Winkel bildet, so findet dasselbe auch bei seinem zugeordneten Strahle \(d\) statt, und beide Strahlen \(b\) und \(d\) stehen auf einander rechtwinklig; und umgekehrt: wenn bei vier harmonischen Strahlen zwei zugeordnete \(b\) und \(d\) auf einander rechtwinklig sind, so hälften sie die von den zwei übrigen Strahlen \(a\), \(c\) eingeschlossenen Winkel.}“

\Head{\SecKey{I20-s4}§ 4.}
Irgend vier Gerade \(a\), \(c\), \(a_{1}\), \(c_{1}\) (\Go{or-fig-I20.2}{Fig. 2}) in einer Ebene, die einander im Allgemeinen paarweise in sechs Puncten \(A\), \(C\), \(F\), \(G\), \(H\), \(I\) schneiden, heissen „\Sp{vollständiges Vierseit}“. Ein solches Vierseit hat, wie man sieht, drei Diagonalen \(AC\), \(GF\), \(HI\), die sich in den drei Puncten \(B\), \(D\), \(E\) schneiden. Es lässt sich leicht zeigen, dass diese drei Diagonalen einander harmonisch schneiden, nämlich wie folgt:

\Figs{\OneFig{I20.2}{2}}
Denkt man sich zu den drei Strahlen \(a\), \(c\), \(d\) den vierten, dem \(d\) zugeordneten, harmonischen Strahl \(b\), und ebenso zu den drei Strahlen \(a_{1}\), \(c_{1}\), \(d_{1}\) den vierten, dem \(d_{1}\) zugeordneten, harmonischen Strahl \(b_{1}\), so muss jeder der zwei Strahlen \(b\), \(b_{1}\) die Diagonale \(ACD\) in demjenigen Puncte \(B\) schneiden, welcher zu den gegebenen drei Puncten \(A\), \(C\), \(D\) der vierte, dem \(D\) zugeordnete, harmonische Punct ist (\Go{or-I20-s3}{§ 3}); ebenso müssen beide Strahlen \(b\), \(b_{1}\) die Diagonale \(HIE\) in demjenigen Puncte \(B\) schneiden, welcher zu den drei Puncten \(H\), \(I\), \(E\) der vierte, dem \(E\) zugeordnete, harmonische Punct ist; da aber \(b\) und \(b_{1}\) nur einen einzigen Punct \(B\) gemein haben können, so muss folglich derselbe zugleich der Durchschnittspunct der Diagonalen \(AC\), \(HI\) sein, woraus denn hervorgeht, dass diese Diagonalen harmonisch geschnitten werden. Aehnlicherweise kann gezeigt \NFolio{S1}{468}werden, dass die dritte Diagonale \(GF\) von den zwei anderen in den Puncten \(D\), \(E\) harmonisch getheilt wird. Also:

„\Sp{Bei jedem vollständigen Vierseit wird jede der drei Diagonalen von den zwei übrigen harmonisch geschnitten, d. h. die Puncte, in welchen eine der drei Diagonalen von den zwei übrigen geschnitten wird, sind zu den Eckpuncten, welche sie verbindet, zugeordnete harmonische Puncte, zum Beispiel \(A\), \(B\), \(C\), \(D\) sind harmonisch und \(B\), \(D\) sind zugeordnete harmonische Puncte.}“

\Head{\SecKey{I20-s5}§ 5.}
Von den zahlreichen Folgerungen und Anwendungen, die sich aus dem letzten Satze (\Go{or-I20-s4}{§ 4}) ziehen lassen, sollen hier nur einige und zwar zunächst folgende herausgehoben werden:

I. „\Sp{Zu irgend drei gegebenen Puncten in einer Geraden einen vierten harmonischen Punct mittelst des Lineals allein zu finden.}“

\(a\)) Sind etwa die drei Puncte \(G\), \(D\), \(F\) (\Go{or-fig-I20.2}{Fig. 2}) gegeben, und es soll der dem \(D\) zugeordnete vierte harmonische Punct \(E\) gefunden werden, so ziehe man nach einem beliebigen Punct \(A\) die Geraden \(AG\), \(AD\), \(AF\), nehme in \(AD\) einen beliebigen Punct \(C\), ziehe die Geraden \(GCI\), \(FCH\), wodurch man die zwei Durchschnitte \(I\) und \(H\) erhält, und ziehe endlich die Gerade \(HI\), so wird diese den verlangten Punct \(E\) angeben. Oder:

\(b\)) Sind \(G\), \(F\), \(E\) gegeben, und es soll der dem \(E\) zugeordnete vierte harmonische Punct \(D\) gefunden werden, so ziehe man nach einem willkürlichen Punct \(A\) die Geraden \(FA\), \(GA\), schneide sie durch eine beliebige, durch \(E\) gehende Gerade \(EIH\) in den Puncten \(I\), \(H\), ziehe sofort die Geraden \(GI\), \(FH\), die sich in \(C\) kreuzen, und ziehe endlich die Gerade \(AC\), so wird diese durch den gesuchten Punct \(D\) gehen.

II. „\Sp{Zu irgend drei gegebenen Strahlen, die durch einen Punct gehen, einen vierten harmonischen Strahl mittelst des Lineals zu finden.}“

Sind etwa die drei Strahlen \(a\), \(c\), \(d\) (\Go{or-fig-I20.2}{Fig. 2}) gegeben, und soll der dem \(d\) zugeordnete vierte harmonische Strahl \(b\) gefunden werden, so ziehe man durch einen beliebigen Punct \(G\) des Strahls \(d\) irgend zwei Gerade \(GA\), \(GI\), welche die Strahlen \(a\), \(c\) in \(A\), \(I\), \(C\), \(H\) schneiden, ziehe sodann die Geraden \(AC\), \(HI\), die sich in \(B\) kreuzen, so wird \(FB\) der gesuchte Strahl sein.

Auf dieselbe Weise wird, wenn die Strahlen \(a\), \(b\), \(c\) gegeben sind, der dem \(b\) zugeordnete vierte harmonische Strahl \(d\) gefunden.

III. „\Sp{Wenn ein rechter Winkel und ein anderer beliebiger Winkel einerlei Scheitelpunct und einen gemeinschaftlichen} \NFolio{S1}{469}\Sp{Schenkel haben, so soll der letzte Winkel mittelst des Lineals verdoppelt werden.}“

Angenommen, es sei \((bd)\) (\Go{or-fig-I20.1}{Fig. 1}) der rechte und \((bc)\) der andere Winkel, so suche man zu den drei Strahlen \(b\), \(c\), \(d\) einen vierten, dem \(c\) zugeordneten, harmonischen Strahl \(a\) (II), so wird alsdann zufolge (\Go{or-I20-s3}{§ 3}, IV) Winkel \((ab) = (bc)\) und mithin Winkel \((ac)\) der verlangte doppelte Winkel sein.

IV. „\Sp{Wenn von drei Strahlen, die durch einen Punct gehen, der eine mit den zwei anderen gleiche Winkel bildet, so soll mittelst des Lineals ein vierter Strahl gefunden werden, welcher ebenfalls mit den zwei letzteren gleiche Winkel einschliesst und mithin zu jenem ersten rechtwinklig ist.}“

Die Lösung dieser Aufgabe gründet sich ebenfalls auf (II) und (\Go{or-I20-s3}{§ 3}, IV), wie die vorige.

V. „\Sp{Werden irgend zwei Gerade \(a\), \(c\)} (\Go{or-fig-I20.2}{Fig. 2}) \Sp{von beliebigen Geraden \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\), die durch irgend einen Punct \(G\) gehen, geschnitten, und man verbindet die Durchschnittspuncte von je zwei der letzteren kreuzweise durch ein Paar Gerade, wie etwa \(AC\) und \(HI\), \(AL\) und \(HM\), so liegen alle Puncte, wie \(B\), \(K\), in welchen sich diese Geradenpaare kreuzen, in einer bestimmten Geraden \(b\), welche durch den Durchschnittspunct \(F\) der zwei erstgenannten Geraden \(a\), \(c\) geht und welche zu diesen und zu der Geraden \(FG\) oder \(d\) die vierte, der letzteren zugeordnete, harmonische Gerade ist.}“

Die Richtigkeit dieses Satzes folgt, wie man leicht sehen wird, aus (II) oder (\Go{or-I20-s4}{§ 4}).

VI. „\Sp{Durch einen gegebenen Punct mittelst des Lineals eine Gerade zu ziehen, welche mit zwei gegebenen Geraden nach einem und demselben Puncte gerichtet ist, wenn nämlich dieser Punct vorhandener Hindernisse wegen unzugänglich ist.}“

Es sei etwa \(B\) (\Go{or-fig-I20.2}{Fig. 2}) der gegebene Punct und \(AM\), \(HL\) die gegebenen Geraden, welche aber nicht bis zu dem Puncte \(F\), nach welchem sie gerichtet sind, sollen verlängert werden können. Man ziehe die Geraden \(AB\), \(HB\), welche die gegebenen Geraden in \(C\), \(I\) schneiden, und ziehe ferner die Geraden \(AH\), \(IC\), die sich in \(G\) kreuzen; durch diesen Punct \(G\) lege man eine beliebige Gerade \(GM\) (die nicht durch \(B\) zu gehen braucht), welche die gegebenen in \(M\), \(L\) schneidet, und ziehe sofort \(AL\), \(HM\), die sich in \(K\) kreuzen, so wird die Gerade \(KB\) der Aufgabe genügen. Das Verfahren bleibt sich gleich, der Punct \(B\) mag zu den gegebenen Geraden \(AM\), \(HL\) eine Lage haben, welche man will, wie z. B. die Lage von \(G\); ebenso können diese Geraden gegen einander eine Lage haben, welche man will, z. B. parallel sein.

\NFolio{S1}{470}Die Richtigkeit dieser Auflösung beruht, wie man bemerken wird, auf dem vorhergehenden Satze (V). (Vergl. \Sp{Abhäng. geom. Gestalten.} Thl. I. S. 77.)\Fn{Cf. \Go{or-f-S1-291}{S. 291} dieser Ausgabe.}

\Head{\SecKey{I20-s6}\HeadMark{I20-h2712}{II. Constructionen mittelst des Lineals unter gewissen Voraussetzungen. A. Wenn Parallele, oder rational getheilte Strecken gegeben sind. § 6}II. Constructionen mittelst des Lineals unter gewissen Voraussetzungen.\NL A. Wenn Parallele, oder rational getheilte Strecken gegeben sind.\NL § 6.}
In Ansehung der obigen Aufgabe (\Go{or-I20-s5}{§ 5}, I) findet ein wichtiger besonderer Fall statt, der näher betrachtet werden muss.

Tritt nämlich der besondere Fall ein, dass bei den drei gegebenen Puncten \(G\), \(D\), \(F\) der Punct \(D\) gerade in der Mitte zwischen den Puncten \(G\) und \(F\) liegt, so wird der vierte, ihm zugeordnete, harmonische Punct \(E\) sich in's Unendliche entfernen, d. h. so muss die Gerade \(HI\), durch welche er gefunden wird, mit der gegebenen Geraden \(GDF\) parallel sein. Und umgekehrt: Schneidet man zwei Seiten \(AG\), \(AF\) eines beliebigen Dreiecks \(GAF\) durch irgend eine, der Grundlinie \(GF\) parallele Gerade \(HI\) (\Go{or-fig-I20.3}{Fig. 3}), verbindet die Durchschnittspuncte \(H\), \(I\) mit den gegenüber liegenden Ecken an der Grundlinie durch Gerade \(FH\), \(GI\), welche sich im Puncte \(C\) kreuzen, und zieht durch diesen und durch die Spitze \(A\) des Dreiecks die Gerade \(ACD\), so geht diese allemal durch die Mitte \(D\) der Grundlinie.

\Figs{\OneFig{I20.3}{3}}
Hierauf gründen sich die Auflösungen folgender Aufgaben:

I. „\Sp{Wenn in einer Geraden drei Puncte \(G\), \(D\), \(F\)} (\Go{or-fig-I20.3}{Fig. 3}) \Sp{gegeben sind, wovon der eine, \(D\), in der Mitte zwischen den zwei übrigen liegt, so soll (mittelst des Lineals allein) durch irgend einen beliebigen Punct \(H\) mit jener Geraden eine Parallele gezogen werden.}“

Man ziehe die Geraden \(GH\), \(FH\), nehme in \(GH\) einen willkürlichen Punct \(A\) und ziehe \(AD\), \(AF\); durch den Durchschnitt \(C\) der Geraden \(FH\) und \(AD\) ziehe man aus \(G\) die Gerade \(GCI\), welche \(AF\) in \(I\) schneidet, so ist endlich \(HI\) die geforderte Parallele.

II. „\Sp{Wenn irgend zwei parallele Gerade \(GF\), \(HI\)} (\Go{or-fig-I20.3}{Fig. 3}) \Sp{gegeben sind, so soll irgend eine gegebene Strecke in der einen oder anderen, etwa die Strecke \(GF\), gehälftet werden.}“

Man ziehe aus einem willkürlichen Puncte \(A\) nach den Endpuncten \(G\), \(F\) der gegebenen Strecke Gerade \(AG\), \(AF\), welche die andere Parallele in \(H\), \(I\) schneiden (im Falle der Punct \(A\) zwischen den Parallelen läge, wie \(C\), oder jenseits \(GF\), müsste man die Geraden \(AG\), \(AF\) verlängern, \NFolio{S1}{471}bis sie \(HI\) schnitten); diese Durchschnittspuncte verbinde man mit jenen Endpuncten durch Gerade \(HF\), \(IG\), die sich in irgend einem Puncte \(C\) schneiden; durch diesen und durch jenen angenommenen Punct \(A\) lege man endlich die Gerade \(ACD\), so wird diese durch die Mitte \(D\) der gegebenen Strecke \(GF\) gehen.

III. „\Sp{Wenn irgend zwei parallele Gerade gegeben sind, so soll durch irgend einen gegebenen Punct eine dritte Parallele gezogen werden.}“

Man hälfte nach (II) irgend eine beliebige Strecke in einer der zwei gegebenen Geraden, so ist alsdann die Aufgabe auf (I) zurückgeführt.

IV. „\Sp{Wenn zwei parallele Gerade und in der einen irgend eine begrenzte Strecke gegeben sind, so soll man:}

\(a\)) \Sp{in der nämlichen Geraden eine andere Strecke, welche ein beliebiges Vielfaches, etwa das \(n\)fache von jener Strecke ist, von irgend einem gegebenen Puncte an, abstecken;} oder

\(b\)) \Sp{die gegebene Strecke in irgend eine gegebene Anzahl gleicher Theile theilen, oder in zwei Theile theilen, die sich zu einander verhalten, wie zwei gegebene Zahlen;} oder endlich

\(c\)) \Sp{eine andere Strecke finden (in der nämlichen Geraden), die zu der gegebenen ein gegebenes rationales Verhältniss hat.}“

Es seien \(BF\), \(bf\) (\Go{or-fig-I20.4}{Fig. 4}) die gegebenen Parallelen und etwa \(BC\) die gegebene Strecke. Man ziehe durch einen beliebigen Punct \(A\) eine dritte Parallele \(AG\) (III) und nach den Endpuncten der Strecke die Geraden \(AB\), \(AC\), welche die zweite Parallele in \(b\), \(c\) schneiden; sofort ziehe man die Gerade \(Cb\), die der dritten Parallelen in \(G\) begegnet und ziehe \(GcD\), so wird, wie leicht zu sehen, \(DC = BC\) und folglich \(BD\) doppelt so gross, als die gegebene Strecke \(BC\) sein. Zieht man nun weiter die Gerade \(AD\) und sodann \(GdE\), dann ferner \(AE\) und darauf \(GeF\) u. s. w., so werden offenbar die Strecken \(BC\), \(CD\), \(DE\), \(EF\), \(\ldots\) gleich gross sein, so dass man auf diese Weise jedes beliebige Vielfache der Strecke \(BC\) erhält, wie zum Beispiel \(BF\) ihr Vierfaches ist.

\Figs{\OneFig{I20.4}{4}}
(\(a\)) Soll nun ein solches Vielfaches von irgend einem gegebenen Puncte \(X\) an abgeschnitten werden, so ziehe man die Gerade \(Xb\) (oder \(Xf\)), verlängere sie, wenn es nöthig ist, bis sie die \(AG\) in \(Y\) schneidet, und ziehe \(YfZ\), so wird \(XZ\) die verlangte \(n\)fache (hier vierfache) Strecke sein.

(\(b\)) Soll die gegebene Strecke \(BC\) in \(n\) gleiche Theile getheilt werden, so ziehe man, wenn \(bf\) das \(n\)fache von \(bc\) ist, die Geraden \(Cb\), \(Bf\), die sich in \(I\) kreuzen, und ziehe sofort \(cI\gamma\), \(dI\delta\), \(eI\varepsilon\), \(\ldots\), so werden die \NFolio{S1}{472}Strecken \(C\gamma\), \(\gamma\delta\), \(\delta\varepsilon\), \(\ldots\) einander gleich, und zwar jede der \(n^{\text{te}}\) Theil von der gegebenen Strecke \(BC\) sein.

Soll die gegebene Strecke \(BC\) in zwei Abschnitte getheilt werden, die sich verhalten wie zwei gegebene Zahlen \(p\), \(q\), so muss \(bf\) das \((p+q)\)-fache von \(bc\) sein, und alsdann zählt man von \(b\) an \(p\) Strecken \(bc\), \(cd\), \(\ldots\) ab, zieht vom Endpuncte der letzten, z. B. von \(d\), die Gerade \(dI\delta\), so werden sich die Abschnitte \(C\delta\), \(B\delta\) verhalten wie \(p:q\).

(\(c\)) Soll endlich eine Strecke gefunden werden, die sich zu der gegebenen verhält wie \(q:p\), so ziehe man, wenn etwa \(fd\), \(db\) sich ebenfalls wie \(q:p\) verhalten, die Geraden \(Bb\), \(Cd\), und aus dem Punct, in welchem diese sich kreuzen, ziehe man eine Gerade durch \(f\), so wird diese der Geraden \(BC\) in irgend einem Puncte, der \(W\) heissen mag, begegnen, und es ist sodann \(CW\) die verlangte Strecke, d. h. es wird sich \(BC:CW = p:q\) verhalten.

\Sp{Anmerkung.} Soll von der gegebenen Strecke \(BC\) bloss ein bestimmter einfacher Theil abgeschnitten werden, d. h. ein Stück abgeschnitten werden, welches sich zur ganzen verhält, wie \(1:n\), wo \(n\) eine ganze Zahl ist, so kann man auch wie folgt verfahren:

Aus einem willkürlichen Puncte \(A\) (\Go{or-fig-I20.5}{Fig. 5}) ziehe man nach den Endpuncten der Strecke die Geraden \(AB\), \(AC\), welche mit der anderen Parallelen die Durchschnitte \(b\), \(c\) bilden; sodann ziehe man die Geraden \(Bc\), \(Cb\), die sich in \(d\) schneiden, und ziehe weiter \(AdD\), so ist \(CD\) die Hälfte der gegebenen Strecke \(BC\).

\Figs{\OneFig{I20.5}{5}}
Wird nun ferner die Gerade \(cD\), die der Geraden \(Cb\) in \(e\) begegnet, und sofort \(AeE\) gezogen, so ist \(CE = \frac{1}{3}BC\). Denn vermöge des vollständigen Vierseits \(Aced\) (dessen drei Diagonalen \(Ae\), \(cd\), \(CD\) sind) sind die vier Puncte \(B\), \(D\), \(E\), \(C\) harmonisch (\Go{or-I20-s4}{§ 4}), so dass man hat
\[CE:ED = CB:DB,\]
woraus folgt, da
\[DB = CD = \frac{1}{2}CB,\]
dass
\[CE = \frac{1}{3}CB.\]

Auf ähnliche Weise folgt, dass, wenn man weiter die Gerade \(cE\) zieht, die \(Cb\) in \(f\) schneidet, und sodann \(AfF\), dass dann \(CF = \frac{1}{4}CB\) sei; und dass durch dasselbe Verfahren man zu \(CG = \frac{1}{5}CB\) gelangt, u. s. w. f.

Dieses sinnreiche Verfahren scheint von einem französischen Artillerie-Capitain, \Name{Brianchon}, zuerst angewendet worden zu sein (\emph{Application de la Théorie des Transversales, Paris} 1818, p. 37). Derselbe behandelt auch mehrere der vorhergehenden Aufgaben und zeigt besonders, welche vortheilhafte Anwendungen auf dem Felde, im Kriege u. s. w. sich von solchen Aufgaben machen lassen, weshalb ich Militairs und Feldmesser auf seine Arbeit verweise.

\NFolio{S1}{473}\Head{\SecKey{I20-s7}§ 7.}
„\Sp{Wenn in einer Geraden zwei neben einander liegende Strecken \(BD\), \(DC\)} (\Go{or-fig-I20.6}{Fig. 6}) \Sp{gegeben sind, die irgend ein gegebenes rationales Verhältniss zu einander haben, so soll man} (mittelst des Lineals allein) \Sp{durch irgend einen beliebigen Punct mit der gegebenen Geraden eine Parallele ziehen.}“

\Figs{\OneFig{I20.6}{6}}
Da diese Aufgabe wohl mehr theoretisches Interesse als praktischen Nutzen haben mag, so will ich hier die Möglichkeit ihrer Lösung nur kurz andeuten und das Auffinden der leichtesten und bequemsten Auflösung Anderen überlassen.

Die Aufgabe ist als gelöst zu betrachten, sobald man in der gegebenen Geraden irgend drei Puncte gefunden hat, wovon der eine gleich weit von den zwei übrigen entfernt ist (\Go{or-I20-s6}{§ 6}, I).

Das gegebene rationale Verhältniss der gegebenen Strecken \(BD\), \(DC\) lässt sich immer, in welcher Form es auch gegeben sein mag, durch zwei ganze Zahlen \(a\), \(b\) ausdrücken, welche unter sich Primzahlen sind. Angenommen es sei \(a > b\). Man construire zu den drei gegebenen Puncten \(B\), \(D\), \(C\) den vierten, dem \(D\) zugeordneten, harmonischen Punct \(E\) (\Go{or-I20-s5}{§ 5}, I), so hat man
\[BD:CD = BE:CE,\]
oder, wenn man statt der Linien die ihnen entsprechenden Zahlen setzt und \(CE\) durch die Zahl \(x\) ausdrückt,
\[a:b = (a+b+x):x\]
und folglich
\[x = \frac{b(a+b)}{a-b}.\]

Wird \(BC = a+b = y\) gesetzt, so hat man
\[x:y = \frac{b(a+b)}{a-b}:a+b\]
oder
\[x:y = b:(a-b), \tag{1}\]
das heisst: „\Sp{Aus den gegebenen Strecken \(BD\), \(CD\), die sich verhalten wie die Zahlen \(a\), \(b\), lassen sich zwei neue Strecken \(BC\), \(CE\) oder \(y\), \(x\) finden, die sich verhalten, wie die Differenz der gegebenen Zahlen \(a-b\) zu der kleineren Zahl \(b\).}“ Daher wird man durch wiederholte Anwendung dieses Verfahrens endlich zu zwei Strecken gelangen, die einander gleich sind, d. h. man wird drei Puncte haben, wovon der eine in der Mitte zwischen den zwei übrigen liegt, und wodurch sodann die vorgelegte Aufgabe auf die obige (\Go{or-I20-s6}{§ 6}, I) zurückgebracht ist. Denn ist z. B. die Differenz \(a-b\) grösser als \(b\), so wird man durch eine neue Construction zwei Strecken erhalten, die sich verhalten \NFolio{S1}{474}wie \(b:(a-2b)\); und so kann man fortfahren, bis man zu zwei Strecken gelangt, die sich verhalten wie \(b:(a-nb)\), wo der Rest \(a-nb\) kleiner als \(b\) und etwa \(= c\) ist. Sodann findet man weiter zwei Strecken, die sich verhalten wie \(c:b-c\), u. s. w. f., was nothwendigerweise zuletzt, da \(a\), \(b\), \(c\), \(\ldots\) ganze Zahlen sind, die der Reihe nach immer kleiner werden, zu zwei Strecken führen muss, die sich verhalten wie \(1:1\).

Wird \(DE\) oder \(b+x = z\) gesetzt, so hat man, wenn statt \(x\) der obige Werth gesetzt wird,
\[a:z = a:b+\frac{b(a+b)}{a-b},\]
oder
\[a:z = a-b:2b, \tag{2}\]
das heisst: durch die nämliche Construction gelangt man zu zwei Strecken \(BD\), \(DE\), welche sich verhalten, wie die Differenz der gegebenen Zahlen \(a-b\) zu der doppelten kleineren Zahl \(2b\), wodurch man in gewissen Fällen sich etwas schneller dem verlangten Verhältniss \(1:1\) nähern kann.

Ist zum Beispiel
\[a = 2 \text{ und } b = 1, \tag{\(\alpha\)}\]
so ist \(x = 3\) und mithin \(C\) in der Mitte zwischen \(B\) und \(E\); und wenn
\[a = 3 \text{ und } b = 1, \tag{\(\beta\)}\]
so ist \(x = 2\) und mithin \(D\) in der Mitte zwischen \(B\) und \(E\). Jeder dieser zwei Fälle erfordert also nur eine einzige Hülfsconstruction.

\Head{\SecKey{I20-s8}\HeadMark{I20-h2744}{B. Wenn zwei Paar Parallele, oder zwei rational getheilte Strecken, oder Parallele und rational getheilte Strecken zugleich gegeben sind. § 8}B. Wenn zwei Paar Parallele, oder zwei rational getheilte Strecken, oder Parallele und rational getheilte Strecken zugleich gegeben sind.\NL § 8.}
I. „\Sp{Wenn in einer Ebene irgend zwei Paar parallele Gerade, also irgend ein Parallelogramm gegeben ist, so soll man (mittelst des Lineals allein)}

\(a\)) \Sp{nach allen Richtungen parallele Gerade ziehen, d. h. mit irgend einer gegebenen Geraden durch irgend einen gegebenen Punct eine Parallele ziehen, und}

\(b\)) \Sp{jede beliebige gegebene Strecke nach irgend einem gegebenen Verhältniss vervielfachen oder theilen.}“

Es seien \(AB\) und \(DC\), \(AD\) und \(BC\) (\Go{or-fig-I20.7}{Fig. 7}) die gegebenen Parallelen und mithin \(ABCD\) das gegebene Parallelogramm, dessen Diagonalen \(AC\), \(BD\) sich in \(E\) schneiden. Durch den Punct \(E\) lege man mit einem der zwei Paar Parallelen, etwa mit \(AD\), \(BC\), eine dritte Parallele \(EF\), so befindet sich diese offenbar in der Mitte zwischen jenen zweien, d. h. sie ist von beiden gleich weit entfernt, so dass also diese drei Parallelen jede \NFolio{S1}{475}andere Gerade (die nicht mit ihnen parallel ist) in drei solchen Puncten schneiden, wovon der eine in der Mitte zwischen den zwei übrigen liegt.

\Figs{\OneFig{I20.7}{7}}
Ist nun eine Gerade, etwa \(GK\), gegeben, so wird dieselbe von den drei Parallelen in den drei Puncten \(G\), \(F\), \(H\) geschnitten, wovon der eine, \(F\), in der Mitte zwischen den zwei übrigen, \(G\) und \(H\), liegt, und wodurch also der Forderung (\(a\)): „durch jeden willkürlichen Punct mit der Geraden \(GK\) eine Parallele zu ziehen“, zufolge \Go{or-I20-s6}{§ 6}, I, genügt werden kann.

Oder, anstatt die dritte Parallele \(EF\) zu ziehen, kann man auch, wie folgt, verfahren: Durch die Puncte \(I\), \(K\), in welchen die gegebene Gerade \(GK\) die Parallelen \(AB\), \(DC\) schneidet, ziehe man die Geraden \(IE\), \(KE\), welche diesen Parallelen in \(L\), \(M\) begegnen, so wird die Gerade \(LM\) offenbar der \(IK\) parallel sein, und sodann kann durch jeden beliebigen Punct, zufolge \Go{or-I20-s6}{§ 6}, III, mit \(IK\) eine Parallele gezogen werden.

Die zweite Forderung (\(b\)) wird durch Hülfe der ersten und nach Anleitung von \Go{or-I20-s6}{§ 6}, II\Sic{103} erledigt.

II. „\Sp{Wenn in einer Ebene entweder:}

\(a\)) \Sp{drei Parallele, welche irgend eine vierte Gerade in gegebenem rationalen Verhältniss schneiden; oder}

\(b\)) \Sp{in zwei Parallelen irgend zwei Strecken, welche ein gegebenes rationales Verhältniss zu einander haben; oder}

\(c\)) \Sp{irgend zwei Parallele und irgend eine in gegebenem rationalen Verhältniss getheilte Strecke; oder endlich}

\(d\)) \Sp{zwei beliebige, nicht parallele Strecken, wovon jede in irgend einem gegebenen rationalen Verhältniss getheilt ist,}

\noindent \Sp{gegeben sind, so soll man:}

\(\alpha\)) \Sp{nach jeder beliebigen Richtung Parallele ziehen, und}

\(\beta\)) \Sp{jede beliebige gegebene Strecke nach jedem beliebigen rationalen Verhältniss theilen oder vervielfachen.}“

\Sp{Fall} \(a\). Schneiden etwa die drei Parallelen \(AB\), \(CD\), \(EF\) (\Go{or-fig-I20.8}{Fig. 8}) eine vierte Gerade \(AE\) so, dass sich ihre Abschnitte \(AC\), \(CE\) verhalten wie \(p:q\), wo \(p\), \(q\) relative Primzahlen sind, so vervielfache man in der einen Parallelen, etwa in \(AB\), eine willkürliche Strecke, und nehme \(AG\) gleich dem \(p\)fachen und \(GB\) gleich dem \(q\)fachen dieser Strecke (\Go{or-I20-s6}{§ 6}, IV, \(a\)), ziehe sofort die Geraden \(GC\), \(BE\), so werden diese parallel sein (weil \(AC:CE = AG:GB = p:q\)), und dadurch ist also die vorgelegte Aufgabe auf die vorige (I) zurückgeführt.

\Figs{\OneFig{I20.8}{8}}
Um ein anderes Paar Parallele zu erhalten, könnte man auch, zufolge \Go{or-I20-s7}{§ 7}, mit der in rationalem Verhältniss getheilten Geraden \(AE\) irgend eine Parallele ziehen, was aber weitläuftiger sein würde, als das erste Verfahren.

\Sp{Fall} \(b\). Es seien \(AB\), \(CD\) (\Go{or-fig-I20.8}{Fig. 8}) die gegebenen Parallelen und etwa \(AB\), \(CH\) die gegebenen Strecken, welche sich verhalten wie zwei \NFolio{S1}{476}gegebene Zahlen \(p\), \(q\). Man ziehe durch die Endpuncte der Strecken die Geraden \(AC\), \(BH\), die sich in irgend einem Puncte \(E\) schneiden (man könnte ebenso die Geraden \(AH\), \(BC\) ziehen), so wird man, vermöge der ähnlichen Dreiecke \(AEB\), \(CEH\), z. B. haben
\[AE:CE = AB:CH = p:q;\]
mithin ist auch das Verhältniss der Strecken \(AC:CE\) gegeben, nämlich \(= (p-q):q\), so dass also dadurch der gegenwärtige Fall auf den vorigen (\(a\)) gebracht ist. (Es ist dabei \Sp{nicht} nöthig, die dritte Parallele \(EF\) zu ziehen, was leicht zu sehen ist.)

\Sp{Fall} \(c\). Sind etwa \(A\), \(B\) (\Go{or-fig-I20.9}{Fig. 9}) die gegebenen Parallelen und \(CE\) die gegebene Strecke, welche in \(D\) so getheilt ist, dass die Abschnitte \(CD\), \(DE\) sich verhalten wie zwei gegebene Zahlen \(p\), \(q\). Man ziehe durch die Puncte \(C\), \(D\), \(E\) drei Gerade, welche den Geraden \(A\), \(B\) parallel sind (\Go{or-I20-s6}{§ 6}, III), so hat man alsdann den ersten Fall (\(a\)).

\Figs{\OneFig{I20.9}{9}}
Oder, man ziehe durch irgend einen beliebigen Punct eine Parallele mit \(CE\) (\Go{or-I20-s7}{§ 7}), so hat man die Aufgabe auf die obige (I) gebracht.

\Sp{Fall} \(d\). Sind etwa \(AC\), \(DF\) (\Go{or-fig-I20.10}{Fig. 10}) die gegebenen Strecken, welche durch die Puncte \(B\), \(E\) in gegebenem Verhältniss getheilt sind, so dass \(AB:BC = p:q\) und \(DE:EF = r:s\), wo \(p\), \(q\), \(r\), \(s\) gegebene Zahlen sind, so ziehe man durch irgend einen Punct eine Parallele mit \(AC\) und durch (denselben oder) irgend einen anderen Punct eine Parallele mit \(DF\) (\Go{or-I20-s7}{§ 7}), so hat man die Aufgabe auf die obige (I) zurückgeführt. Oder man ziehe durch zwei Puncte der einen Geraden, etwa durch \(F\), \(E\), mit der anderen Geraden \(AC\) Parallele (\Go{or-I20-s7}{§ 7}), so hat man die Aufgabe auf den Fall (\(a\)) gebracht, und die Construction wird in den meisten Fällen im Ganzen etwas kürzer sein als die vorige.

\Figs{\OneFig{I20.10}{10}}
\Head{\SecKey{I20-s9}\HeadMark{I20-h2766}{C. Wenn ein Quadrat gegeben ist. § 9}C. Wenn ein Quadrat gegeben ist.\NL § 9.}
Ausser den Aufgaben, welche vorhin durch Hülfe eines beliebigen Parallelogramms sich lösen liessen (\Go{or-I20-s8}{§ 8}, I), können in dem besonderen Falle, wo das Parallelogramm ein Quadrat ist, unter anderen noch folgende Aufgaben gelöst werden.

„\Sp{Wenn in einer Ebene irgend ein Quadrat gegeben ist, so soll man:}

\(a\)) \Sp{auf irgend eine gegebene Gerade, aus irgend einem gegebenen Punct einen Perpendikel fällen;}

\(b\)) \Sp{irgend einen gegebenen rechten Winkel hälften;}

\(c\)) \Sp{irgend einen gegebenen Winkel beliebig oft vervielfachen.}“

\NFolio{S1}{477}Es sei \(ABCD\) (\Go{or-fig-I20.11}{Fig. 11}) das gegebene Quadrat, und \(E\) der Durchschnittspunct seiner Diagonalen \(AC\), \(BD\), also sein Mittelpunct.

\Figs{\OneFig{I20.11}{11}}
Zieht man durch den Mittelpunct eine beliebige Gerade \(GF\), so ist es leicht, diejenige Gerade \(IK\) zu finden, welche im Mittelpunct \(E\) auf ihr senkrecht steht. Nämlich man zieht aus \(F\) die Gerade \(FH\) parallel der Seite \(BC\) oder \(AD\) (\Go{or-I20-s6}{§ 6}, III), und sodann aus dem Punct \(H\), in welchem sie die Seite \(AB\) trifft, die Gerade \(HI\) parallel der Diagonale \(AEC\) (\Go{or-I20-s6}{§ 6}, I), so wird die Gerade \(IEK\) zu \(FEG\) senkrecht sein. Denn zufolge dieser Construction ist, wie leicht zu sehen, \(FC = HB = BI\), und ferner ist \(BE = CE\) und Winkel \(EBI = ECF\), folglich die Dreiecke \(EBI\) und \(ECF\) einander congruent, daher Winkel \(BEI = CEF\), und folglich Winkel \(BEC = IEF =\) einem Rechten.

Da aus der Congruenz der Dreiecke \(BEI\) und \(CEF\) ferner folgt, dass \(EI = EF\), mithin das Dreieck \(IEF\) ein gleichschenkliges, so dass also die Gerade \(EL\), welche dessen Winkel an der Spitze \(E\) hälftet, auf der Grundlinie \(IF\) senkrecht steht, so lässt sich dieser Winkel leicht hälften. Denn zu diesem Endzweck ziehe man \(EN\) parallel \(IF\) und \(GK\), und ziehe nach der eben gezeigten Weise \(MEL\) rechtwinklig auf \(EN\), so wird \(EL\) den rechten Winkel \(IEF\) hälften.

Wird nun verlangt, es soll auf eine beliebige gegebene Gerade \(gf\), aus irgend einem gegebenen Puncte \(i\) ein Perpendikel gefällt werden (\(a\)), so zieht man durch den Mittelpunct \(E\) die Gerade \(FG\) parallel \(fg\), errichtet \(KEI\) rechtwinklig auf \(FEG\) und zieht durch den gegebenen Punct \(i\) die Gerade \(ie\) parallel \(IEK\) (\Go{or-I20-s6}{§ 6}, I); so hat man offenbar die Forderung erfüllt. Es ist klar, dass das Verfahren sich gleich bleibt, wenn aus dem Puncte \(e\) in der gegebenen Geraden \(fg\) auf dieser ein Perpendikel errichtet werden soll.

Wird ferner verlangt, man soll irgend einen gegebenen rechten Winkel \(fei\) hälften (\(b\)), so zieht man \(EF\) parallel \(ef\) und \(EI\) parallel \(ei\), hälftet sofort den Winkel \(FEI\) mittelst der Geraden \(EL\) und zieht endlich durch den Punct \(e\), mit \(EL\) parallel, die Gerade \(el\), so wird diese offenbar der Forderung genügen.

Der Fall (\(c\)) endlich lässt sich mittelst des Falles (\(a\)) und einer früheren Aufgabe (\Go{or-I20-s5}{§ 5}, III) leicht erledigen. Denn errichtet man aus dem Scheitel des gegebenen Winkels auf einen seiner Schenkel, welche \(a\), \(b\) heissen mögen, etwa auf \(b\), einen Perpendikel (wie soeben gezeigt worden (\(a\))), so kann sofort dieser Winkel, nach Anweisung von \Go{or-I20-s5}{§ 5}, III, verdoppelt werden, d. h. man hat zwei Winkel \((ab)\), \((bc)\), die einander gleich sind und den Schenkel \(b\) gemein haben, so dass der Winkel \((ac)\) das Zweifache des gegebenen Winkels \((ab)\) ist. Errichtet man nun weiter auf dieselbe Weise auf den Schenkel \(c\) einen Perpendikel und verdoppelt die an diesem Schenkel liegenden beiden Winkel \((cb)\), \((ca)\), so erhält man \NFolio{S1}{478}zwei neue Schenkel \(d\), \(e\), und es ist \((ad)\) das Dreifache und \((ae)\) das Vierfache des gegebenen Winkels \((ab)\). Auf gleiche Weise gelangt man nun mittelst eines Perpendikels auf den letzten Schenkel \(e\) zum 5-, 6-, 7- und 8fachen des gegebenen Winkels, und sodann durch einen neuen Perpendikel zum 9- bis 16fachen u. s. w. f., nämlich durch den \(n^{\text{ten}}\) Perpendikel gelangt man zum \((2^{n}+1)\)- bis \(2^{n+1}\)fachen.

\ShortRule
\Head{\HeadMark{I20-h2779}{Zweites Kapitel. Ueber einige Eigenschaften des Kreises}Zweites Kapitel.\NL Ueber einige Eigenschaften des Kreises.}
\ShortRule
\Head{\SecKey{I20-s10}\HeadMark{I20-h2781}{I. Von harmonischen Eigenschaften}I. Von harmonischen Eigenschaften\Fn{Obschon diese Eigenschaften zu dem Hauptzwecke dieser Schrift (drittes Kapitel) wenig dienlich sind, so werden sie dennoch hier kurz entwickelt, und zwar deshalb, weil sie an und für sich interessant sind, in den Lehrbüchern aber noch fast gänzlich fehlen, und weil sie sich hier aus den vorhergehenden Betrachtungen leicht und elementar ableiten lassen.}.\NL § 10.}
I. Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) (\Go{or-fig-I20.12}{Fig. 12}) irgend vier harmonische Puncte, so sind jede vier Strahlen \(a\), \(b\), \(c\), \(d\), welche von irgend einem Puncte \(B\) aus durch dieselben gehen, ebenfalls harmonisch (\Go{or-I20-s3}{§ 3}). Werden die vier Puncte als fest angenommen, und sollen von den Strahlen zwei zugeordnete, etwa \(a\) und \(c\), zu einander rechtwinklig sein, mithin die von den zwei übrigen eingeschlossenen Winkel hälften, so dass Winkel \((ab) = (ad)\) und \((cb) = (cd)\) (\Go{or-I20-s3}{§ 3}, IV), so ist offenbar der Ort des Punctes \(B\) ein Kreis \(M\), welcher die Strecke \(\mathfrak{ac}\) zum Durchmesser hat.

\Figs{\OneFig{I20.12}{12}}
Die Strahlen \(b\), \(d\) begegnen dem genannten Kreise \(M\) zum zweiten Male in \(\mathfrak{e}\), \(\mathfrak{f}\). Da Winkel \((bc) = (dc)\), so ist auch Bogen \(\mathfrak{ec} = \mathfrak{fc}\). Daher folgt (wenn man die gleichen Sehnen \(\mathfrak{ec}\), \(\mathfrak{fc}\) zieht), dass Winkel \(\gamma = \delta\) und Winkel \(\mathfrak{edc} = \mathfrak{fdc}\); und hieraus folgt weiter, dass der zu den drei Strahlen \(\mathfrak{be}\), \(\mathfrak{bc}\), \(\mathfrak{bf}\) gehörige, dem \(\mathfrak{bc}\) zugeordnete, vierte harmonische Strahl \(\mathfrak{bq}\) zu \(\mathfrak{bc}\) senkrecht ist und mit den beiden übrigen Strahlen \(\mathfrak{be}\) (oder \(\mathfrak{b}B\)), \(\mathfrak{bf}\) gleiche Winkel bildet, nämlich Winkel \(\alpha = \beta\), und dass ebenso der zu den drei Strahlen \(\mathfrak{de}\), \(\mathfrak{dc}\), \(\mathfrak{df}\) gehörige, dem \(\mathfrak{dc}\) zugeordnete, vierte harmonische Strahl \(\mathfrak{dx}\) zu dem Strahle \(\mathfrak{dc}\) senkrecht ist, und mit den zwei übrigen \(\mathfrak{de}\), \(\mathfrak{df}\) gleiche Winkel bildet. Vermöge dieser harmonischen Strahlen folgt endlich weiter, dass \(\mathfrak{d}\), \(\mathfrak{f}\), \(\mathfrak{y}\), \(B\) und ebenso \(B\), \(\mathfrak{b}\), \(\mathfrak{e}\), \(\mathfrak{x}\) vier harmonische Puncte sind.

\NFolio{S1}{479}Da bei dieser Betrachtung die vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), sowie der Kreis \(M\), als fest vorausgesetzt sind, so sind auch die Geraden \(\mathfrak{bq}\) und \(\mathfrak{dx}\), wovon die erste den Kreis in \(\mathfrak{p}\), \(\mathfrak{q}\) schneidet, fest, dagegen ändern die Strahlen \(b\), \(d\), \(\mathfrak{bf}\), \(\mathfrak{de}\) ihre Lage mit dem Puncte \(B\) zugleich, nämlich sie drehen sich um die festen Puncte \(\mathfrak{b}\), \(\mathfrak{d}\), während \(B\) den Kreis durchläuft. Da ferner die veränderlichen Winkel \(\alpha\) und \(\beta\) stets einander gleich sind, so müssen \(B\) und \(\mathfrak{f}\) sich gleichzeitig dem festen Puncte \(\mathfrak{q}\) nähern, so dass sie sich zuletzt zugleich mit ihm vereinigen, und dass folglich die Gerade \(\mathfrak{dq}\), in welche in diesem Falle der Strahl \(d\) übergeht, Tangente des Kreises ist. (Das Letztere folgt auch daraus, dass, wenn man sich den Punct \(B\) nach dem festen Puncte \(\mathfrak{q}\) gelangt vorstellt, und sich sodann die Strahlen \(\mathfrak{qa}\), \(\mathfrak{qb}\), \(\mathfrak{qc}\), \(\mathfrak{qd}\) denkt, diese harmonisch sind, und ausserdem \(\mathfrak{qa}\) und \(\mathfrak{qc}\) zu einander rechtwinklig, mithin Winkel \(\mathfrak{cqb} = \mathfrak{cqd} = \mathfrak{cpb}\), und folglich \(\mathfrak{dq}\) Tangente ist.) Ebenso folgt, dass \(\mathfrak{dp}\) Tangente des Kreises ist.

Aus diesen Betrachtungen folgt unter anderen der nachstehende Satz:

„\Sp{Zieht man durch irgend einen festen Punct, \(\mathfrak{b}\) oder \(\mathfrak{d}\), beliebige Gerade, wie etwa \(B\mathfrak{bex}\) oder \(\mathfrak{dfy}B\), welche einen festen Kreis \(M\) schneiden, so ist der Ort desjenigen Punctes, \(\mathfrak{x}\) oder \(\mathfrak{y}\), welcher zu den zwei Durchschnittspuncten, \(B\) und \(\mathfrak{e}\), oder \(\mathfrak{f}\) und \(B\), und zu jenem festen Puncte, \(\mathfrak{b}\) oder \(\mathfrak{d}\), der vierte, dem letzteren zugeordnete, harmonische Punct ist, eine bestimmte Gerade, \(\mathfrak{xd}\) oder \(\mathfrak{yb}\), welche auf demjenigen Durchmesser des Kreises senkrecht steht, der durch den festen Punct geht, \(\mathfrak{abcd}\), und welche ausserhalb des Kreises liegt (\(\mathfrak{xd}\)) oder ihn schneidet (\(\mathfrak{yb}\)), je nachdem der feste Punct innerhalb (\(\mathfrak{b}\)) oder ausserhalb (\(\mathfrak{d}\)) desselben sich befindet.}“ „\Sp{Im letzteren Falle, wo der feste Punct \(\mathfrak{d}\) ausserhalb des Kreises liegt, schneidet die genannte zugehörige Orts-Gerade \(\mathfrak{yb}\) den Kreis in denjenigen Puncten \(\mathfrak{p}\), \(\mathfrak{q}\), in welchen er von den durch den festen Punct \(\mathfrak{d}\) gehenden Tangenten \(\mathfrak{dp}\), \(\mathfrak{dq}\) berührt wird.}“

Vermöge dieser gegenseitigen Beziehung des jedesmaligen festen Punctes, \(\mathfrak{b}\) oder \(\mathfrak{d}\), und der zugehörigen Orts-Geraden, \(\mathfrak{xd}\) oder \(\mathfrak{yb}\), heisst jener der „\Sp{harmonische Pol}“ der letzteren, und diese heisst die „\Sp{Harmonische}“ jenes Punctes in Bezug auf den festen Kreis.

II. Zieht man aus dem festen Puncte \(\mathfrak{d}\) irgend zwei Secanten durch den Kreis \(M\), etwa \(\mathfrak{dg}\) und \(\mathfrak{di}\), so bestimmen die vier Durchschnittspuncte \(\mathfrak{e}\), \(\mathfrak{g}\), \(\mathfrak{h}\), \(\mathfrak{i}\) vier Gerade \(\mathfrak{hel}\), \(\mathfrak{igl}\), \(\mathfrak{eki}\), \(\mathfrak{gkh}\), oder ein vollständiges Vierseit, dessen Diagonalen einander harmonisch schneiden (\Go{or-I20-s4}{§ 4}), so dass also die zwei Diagonalen \(\mathfrak{eg}\) und \(\mathfrak{hi}\) von der dritten \(\mathfrak{kl}\) in denjenigen Puncten \(\mathfrak{n}\) und \(\mathfrak{m}\) geschnitten werden, welche zu den drei Puncten \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{g}\) und \(\mathfrak{d}\), \(\mathfrak{h}\), \(\mathfrak{i}\) die vierten, dem \(\mathfrak{d}\) zugeordneten, harmonischen Puncte sind; da aber, zufolge des vorstehenden Satzes (I), die nämlichen Geraden \(\mathfrak{deg}\), \(\mathfrak{dhi}\) von \NFolio{S1}{480}der Geraden \(\mathfrak{pbq}\) in denselben harmonischen Puncten \(\mathfrak{n}\), \(\mathfrak{m}\) geschnitten werden, so muss folglich die Diagonale \(\mathfrak{kl}\) mit der Geraden \(\mathfrak{pq}\) zusammenfallen, d. h. die Puncte \(\mathfrak{k}\), \(\mathfrak{l}\) müssen in der Harmonischen \(\mathfrak{pq}\) des Punctes \(\mathfrak{d}\) liegen. Ebenso folgt, dass, wenn man durch den Punct \(\mathfrak{b}\) irgend zwei Secanten \(B\mathfrak{be}\), \(\mathfrak{abc}\) zieht (wovon die letztere nicht Durchmesser zu sein braucht), ihre vier Durchschnittspuncte \(B\), \(\mathfrak{e}\), \(\mathfrak{a}\), \(\mathfrak{c}\) mit dem Kreise ein vollständiges Vierseit \(\mathfrak{aes}\), \(B\mathfrak{cs}\), \(\mathfrak{a}B\mathfrak{r}\), \(\mathfrak{ecr}\) bestimmen, dessen dritte Diagonale \(\mathfrak{rs}\) die zwei übrigen \(B\mathfrak{e}\), \(\mathfrak{ac}\) in denjenigen Puncten \(\mathfrak{x}\), \(\mathfrak{d}\) schneiden muss, welche zu den drei Puncten \(B\), \(\mathfrak{b}\), \(\mathfrak{e}\) und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) die vierten, dem \(\mathfrak{b}\) zugeordneten, harmonischen Puncte sind, dass folglich die Diagonale \(\mathfrak{rs}\) mit der Harmonischen \(\mathfrak{xd}\) des Punctes \(\mathfrak{b}\) zusammenfällt. Also:

„\Sp{Zieht man aus irgend einem festen Puncte, \(\mathfrak{d}\) oder \(\mathfrak{b}\), zwei beliebige Secanten, \(\mathfrak{dg}\), \(\mathfrak{di}\) oder \(B\mathfrak{e}\), \(\mathfrak{ac}\), durch einen festen Kreis \(M\), so bestimmen ihre vier Durchschnittspuncte, \(\mathfrak{e}\), \(\mathfrak{g}\), \(\mathfrak{h}\), \(\mathfrak{i}\) oder \(B\), \(\mathfrak{e}\), \(\mathfrak{a}\), \(\mathfrak{c}\), ein (einfaches) Viereck, (welches jene Secanten zu Diagonalen hat, und) dessen gegenüber stehende Seitenpaare, \(\mathfrak{he}\) und \(\mathfrak{ig}\), \(\mathfrak{ei}\) und \(\mathfrak{gh}\), oder \(B\mathfrak{c}\) und \(\mathfrak{ae}\), \(\mathfrak{a}B\) und \(\mathfrak{ec}\), sich auf der Harmonischen, \(\mathfrak{pq}\) oder \(\mathfrak{xd}\), des jedesmaligen festen Punctes, \(\mathfrak{d}\) oder \(\mathfrak{b}\), schneiden, nämlich in den Puncten \(\mathfrak{l}\), \(\mathfrak{k}\) oder \(\mathfrak{s}\), \(\mathfrak{r}\).}“

III. Zufolge dieses Satzes (II) muss also die Harmonische des Punctes \(\mathfrak{l}\), da \(\mathfrak{he}\) und \(\mathfrak{ig}\) zwei durch diesen Punct gehende Secanten sind, durch die Puncte \(\mathfrak{d}\) und \(\mathfrak{k}\) gehen; sie geht aber auch, zufolge (I), zugleich durch die Berührungspuncte der aus dem Punct \(\mathfrak{l}\) an den Kreis gelegten Tangenten. Daraus kann geschlossen werden, dass die Harmonische jedes beliebigen Punctes \(\mathfrak{l}\), der in der Geraden \(\mathfrak{pq}\), aber jenseits des Kreises, also auf der einen oder anderen Seite in deren Verlängerung liegt, durch den harmonischen Pol \(\mathfrak{d}\) dieser Geraden geht, und dass umgekehrt der harmonische Pol jeder durch den festen Punct \(\mathfrak{d}\) gehenden Secante in der Harmonischen \(\mathfrak{pq}\) dieses Punctes, aber jenseits des Kreises, liegt; so dass also die in den Durchschnittspuncten der Secante, etwa in \(\mathfrak{h}\), \(\mathfrak{i}\) bei der Secante \(\mathfrak{dhi}\), an den Kreis gelegten Tangenten sich in der genannten Harmonischen schneiden. Es gehen aber auch die Harmonischen aller Puncte, welche innerhalb des Kreises in der Geraden \(\mathfrak{pq}\), also in der Strecke \(\mathfrak{pq}\), liegen, durch den harmonischen Pol \(\mathfrak{d}\) dieser Geraden. Denn denkt man sich z. B. die Harmonische des Punctes \(\mathfrak{m}\), so muss dieselbe der Geraden \(\mathfrak{imh}\) in demjenigen Puncte begegnen, welcher zu den drei Puncten \(\mathfrak{i}\), \(\mathfrak{m}\), \(\mathfrak{h}\) der vierte, dem \(\mathfrak{m}\) zugeordnete, harmonische Punct ist (I), folglich muss sie ihr in \(\mathfrak{d}\) begegnen.

Ebenso folgt, dass die Harmonische jedes Punctes in der festen Geraden \(\mathfrak{xd}\) (welche den Kreis nicht schneidet) durch den harmonischen Pol \(\mathfrak{b}\) der letzteren geht. Denn denkt man sich etwa die Harmonische des Punctes \(\mathfrak{x}\), so muss sie der Geraden \(\mathfrak{xe}B\) in demjenigen Puncte begegnen, \NFolio{S1}{481}welcher zu den drei Puncten \(\mathfrak{x}\), \(\mathfrak{e}\), \(B\) der vierte, dem \(\mathfrak{x}\) zugeordnete, harmonische Punct ist (I); da aber, zufolge der obigen Betrachtung, der Punct \(\mathfrak{b}\) diese Eigenschaft besitzt, so muss sie folglich durch \(\mathfrak{b}\) gehen. Da der Punct \(\mathfrak{x}\) ausserhalb des Kreises liegt, so sind aus ihm Tangenten an diesen möglich, durch deren Berührungspuncte seine Harmonische geht (I).

Aus dieser Betrachtung fliessen unter anderen folgende Sätze:

1. „\Sp{Liegt ein Punct in irgend einer Geraden} (wie etwa \(\mathfrak{l}\) oder \(\mathfrak{m}\) in \(\mathfrak{pq}\), oder \(\mathfrak{x}\) oder \(\mathfrak{r}\) in \(\mathfrak{xd}\)), \Sp{so geht seine Harmonische durch ihren harmonischen Pol} (\(\mathfrak{d}\) oder \(\mathfrak{b}\)).“

Oder mit anderen Worten ausführlicher:

2. „\Sp{Die Harmonischen aller Puncte, welche in irgend einer Geraden} (\(\mathfrak{pq}\) oder \(\mathfrak{xd}\)) \Sp{liegen, schneiden einander in einem bestimmten Puncte} (\(\mathfrak{d}\) oder \(\mathfrak{b}\)), \Sp{nämlich im harmonischen Pol jener Geraden;}“ und umgekehrt: „\Sp{die harmonischen Pole aller Geraden, welche durch irgend einen festen Punct} (\(\mathfrak{d}\) oder \(\mathfrak{b}\)) \Sp{gehen, liegen in der Harmonischen} (\(\mathfrak{pq}\) oder \(\mathfrak{xr}\)) \Sp{des letzteren.}“

3. „\Sp{Lässt man in der Vorstellung zwei Tangenten eines festen Kreises \(M\) sich so bewegen, dass ihr gegenseitiger Durchschnittspunct} (\(\mathfrak{l}\) oder \(\mathfrak{x}\)) \Sp{längs irgend einer festen Geraden} (\(\mathfrak{pq}\) oder \(\mathfrak{xr}\)) \Sp{fortgleitet, so dreht sich die Gerade, welche durch ihre Berührungspuncte geht, um irgend einen bestimmten festen Punct} (\(\mathfrak{d}\) oder \(\mathfrak{b}\)).“ Und umgekehrt: „\Sp{Dreht sich eine Secante eines festen Kreises um irgend einen festen Punct} (\(\mathfrak{d}\) oder \(\mathfrak{b}\)), \Sp{so bewegt sich der Durchschnittspunct der Tangenten, durch deren Berührungspuncte sie geht, längs irgend einer bestimmten Geraden} (\(\mathfrak{pq}\) oder \(\mathfrak{xr}\)).“

IV. Die vorstehenden Betrachtungen geben ein bequemes Mittel an die Hand, um die folgenden Aufgaben \Sp{durch Hülfe des Lineals allein} zu lösen:

1. „\Sp{Wenn in einer Ebene irgend ein Kreis \(M\) gegeben ist, so soll man \(\alpha\)) die Harmonische irgend eines gegebenen Punctes, und \(\beta\)) den harmonischen Pol irgend einer gegebenen Geraden finden.}“

Es sei etwa \(\mathfrak{d}\) oder \(\mathfrak{b}\) (\Go{or-fig-I20.12}{Fig. 12}) der gegebene Punct. Man ziehe durch denselben zwei beliebige Secanten, etwa \(\mathfrak{dg}\) und \(\mathfrak{di}\) oder \(B\mathfrak{e}\) und \(\mathfrak{ac}\), verbinde die vier Durchschnittspuncte, \(\mathfrak{e}\), \(\mathfrak{g}\), \(\mathfrak{h}\), \(\mathfrak{i}\) oder \(B\), \(\mathfrak{e}\), \(\mathfrak{a}\), \(\mathfrak{c}\), in welchen sie den Kreis \(M\) schneiden, paarweise durch zwei Paar Gerade, \(\mathfrak{he}\), \(\mathfrak{ig}\) und \(\mathfrak{hg}\), \(\mathfrak{ie}\), oder \(B\mathfrak{c}\), \(\mathfrak{ae}\) und \(\mathfrak{a}B\), \(\mathfrak{ec}\), so werden ihre Durchschnittspuncte, \(\mathfrak{l}\) und \(\mathfrak{k}\) oder \(\mathfrak{s}\) und \(\mathfrak{r}\), in der verlangten Geraden (\(\alpha\)) liegen, wodurch diese sofort gefunden ist.

Ist ferner etwa die Gerade \(\mathfrak{pq}\) oder \(\mathfrak{xr}\) gegeben (\(\beta\)), so suche man auf die eben gezeigte Weise zu irgend zwei Puncten derselben, etwa zu \NFolio{S1}{482}\(\mathfrak{l}\) und \(\mathfrak{m}\) oder \(\mathfrak{x}\) und \(\mathfrak{s}\), die Harmonischen, so wird ihr Durchschnittspunct, \(\mathfrak{d}\) oder \(\mathfrak{b}\), der verlangte Pol sein (III).

2. „\Sp{An einen gegebenen Kreis \(M\) Tangenten zu ziehen, welche durch irgend einen gegebenen} (ausserhalb des Kreises liegenden) \Sp{Punct \(\mathfrak{d}\) gehen.}“

Man construire die Harmonische \(\mathfrak{pq}\) des gegebenen Punctes \(\mathfrak{d}\) (1, \(\alpha\)) und verbinde die Puncte \(\mathfrak{p}\), \(\mathfrak{q}\), in welchen sie den Kreis schneidet, mit jenem Puncte durch Gerade \(\mathfrak{dp}\), \(\mathfrak{dq}\), so sind diese die gesuchten Tangenten.

\Sp{Anmerkung.} Andere Sätze, welche aus der obigen Betrachtung unmittelbar folgen, und welche zum Theil die dem Kreise eingeschriebenen und umschriebenen Dreiecke, Vierecke u. s. w. betreffen, werden hier als zu weit von dem gegenwärtigen Zwecke abliegend übergangen. Man findet dieselben, nebst den vorstehenden Sätzen und Aufgaben, in der oben genannten Schrift (\Sp{Systematische Entwickelung} etc.) auf umfassende, dem Gegenstande angemessene Weise für alle Kegelschnitte zugleich bewiesen. --- Die vorstehenden Sätze sind übrigens die Grundlage der sogenannten „\emph{Théorie des polaires réciproques.}“

\Head{\SecKey{I20-s11}\HeadMark{I20-h2804}{II. Vom Aehnlichkeitspunct. § 11}II. Vom Aehnlichkeitspunct.\NL § 11.}
Zieht man in einer Ebene durch irgend einen Punct \(A\) (\Go{or-fig-I20.13}{Fig. 13}) nach allen Richtungen Strahlen (Gerade) \(A\mathfrak{a}\), \(A\mathfrak{b}\), \(A\mathfrak{c}\), \(\ldots\) und bezieht mittelst dieser Strahlen alle Puncte der Ebene dergestalt auf einander, dass jedem Puncte \(\mathfrak{a}\) in einem solchen Strahl \(A\mathfrak{a}\) ein anderer Punct \(\mathfrak{a}_{1}\) im nämlichen Strahl entspricht und zwar unter der Bedingung, dass die Abstände je zweier entsprechenden Puncte von dem Puncte \(A\), z. B. \(A\mathfrak{a}\) und \(A\mathfrak{a}_{1}\), durchweg ein und dasselbe gegebene Verhältniss haben, etwa \(n:n_{1}\), so wird dadurch ein solches Beziehungssystem bewirkt, in welchem die Ebene doppelt gesetzt ist, oder was man sich auch so vorstellen kann, als lägen zwei Ebenen, die \(E\), \(E_{1}\) heissen mögen, auf einander, indem nämlich jeder Punct sowohl als der einen, wie der anderen Ebene angehörend angesehen werden kann; z. B. den Punct \(\mathfrak{c}(\mathfrak{d}_{1})\) kann man als der Ebene \(E\) angehörend betrachten, also als \(\mathfrak{c}\), und dann entspricht ihm der Punct \(\mathfrak{c}_{1}\), oder man kann ihn als der Ebene \(E_{1}\) angehörend ansehen, das ist als \(\mathfrak{d}_{1}\), und dann entspricht ihm der Punct \(\mathfrak{d}\).

\Figs{\OneFig{I20.13}{13}}
Lässt man in Gedanken den Punct \(\mathfrak{a}\) sich so bewegen, dass er dem Puncte \(A\) näher rückt, so muss nothwendigerweise auch der ihm entsprechende Punct \(\mathfrak{a}_{1}\) gleichzeitig dem festen Puncte \(A\) sich nähern, bis zuletzt beide zugleich sich mit \(A\) vereinigen. Demnach kann man sagen, \Sp{es seien in \(A\) zwei entsprechende Puncte vereinigt}, und es ist klar, dass diese Eigenschaft nur diesem Puncte allein zukommen kann \NFolio{S1}{483}(ausgenommen bei dem besonderen Beziehungssystem, wo das genannte Verhältniss \(n:n_{1} = 1\) ist, in welchem Falle jeder Punct mit seinem entsprechenden zusammenfällt).

Aus dem einfachen Gesetz, durch welches die entsprechenden Puncte der zwei Ebenen \(E\), \(E_{1}\) bestimmt sind, folgt nun auch unmittelbar die gegenseitige Beziehung, welche irgend ein System von Puncten in der einen Ebene zu dem ihm entsprechenden System von Puncten in der anderen Ebene hat; d. h. wenn in der einen Ebene irgend eine Figur gegeben ist, so lässt sich leicht angeben, was für eine Figur ihr in der anderen Ebene entspricht, und welche gegenseitige Beziehung irgend zwei solche entsprechende Figuren zu einander haben. Nämlich die Haupteigenschaften oder Hauptsätze über diese Beziehung gründen sich auf Folgendes:

Es ist zunächst klar, dass die Gerade \(\mathfrak{ab}\), welche durch irgend zwei Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) der einen Ebene \(E\) geht, mit derjenigen Geraden \(\mathfrak{a}_{1}\mathfrak{b}_{1}\), welche durch die entsprechenden zwei Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) der anderen Ebene \(E_{1}\) geht, parallel ist, und dass sich die Strecken \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) in diesen Geraden, welche durch die genannten Puncte begrenzt werden, ebenso zu einander verhalten, wie die Abstände irgend zweier entsprechenden Puncte vom Puncte \(A\); d. h. dass sich verhält
\[\mathfrak{ab}:\mathfrak{a}_{1}\mathfrak{b}_{1} = n:n_{1}.\]
Denn zufolge des Beziehungssystems sind offenbar die Dreiecke \(\mathfrak{a}A\mathfrak{b}\) und \(\mathfrak{a}_{1}A\mathfrak{b}_{1}\) ähnlich, woraus sofort die ausgesprochenen Behauptungen unmittelbar folgen. Aehnlicherweise folgt weiter, dass jede der zwei Geraden \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) alle Puncte enthält, welche den sämmtlichen Puncten in der anderen Geraden entsprechen; nämlich irgend einem Puncte in der einen Geraden, z. B. dem Puncte \(\mathfrak{e}\) in der Geraden \(\mathfrak{ab}\), entspricht derjenige Punct \(\mathfrak{e}_{1}\) in der anderen Geraden \(\mathfrak{a}_{1}\mathfrak{b}_{1}\), welcher mit ihm in demselben (durch \(A\) gehenden) Strahle liegt, so dass also jeder Geraden in der einen Ebene irgend eine bestimmte Gerade in der anderen Ebene entspricht. Daraus fliessen folgende Sätze:

1.\Sic{104} „\Sp{Jeder Geraden in der einen Ebene entspricht eine bestimmte Gerade in der anderen Ebene; d. h. allen Puncten in der ersten Geraden entsprechen die sämmtlichen Puncte in der zweiten Geraden; je zwei solche entsprechende Gerade sind unter sich parallel, und je zwei entsprechende Strecken (in zwei solchen Geraden) verhalten sich ebenso, wie die Abstände irgend zweier entsprechenden Puncte vom Puncte \(A\), also wie \(n:n_{1}\).}“ Und umgekehrt: „\Sp{Eine Gerade, die durch irgend zwei Puncte in der einen Ebene geht, entspricht derjenigen Geraden, welche durch die entsprechenden Puncte in der anderen Ebene bestimmt wird.}“ Ein wesentlicher besonderer Fall hiervon ist der folgende Satz:

\NFolio{S1}{484}II. „\Sp{In jeder Geraden, welche durch \(A\) geht, also in jedem Strahl sind zwei entsprechende Gerade vereinigt.}“

III. „\Sp{Dem Durchschnittspuncte irgend zweier Geraden in der einen Ebene entspricht der Durchschnittspunct der ihnen entsprechenden Geraden in der anderen Ebene.}“

IV. „\Sp{Zieht man aus irgend zwei entsprechenden Puncten,} etwa aus \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \Sp{nach beliebiger Richtung zwei parallele Strecken,} etwa \(\mathfrak{ae}\) und \(\mathfrak{a}_{1}\mathfrak{e}_{1}\), \Sp{die sich dem Beziehungssystem gemäss verhalten, also \(\mathfrak{ae}:\mathfrak{a}_{1}\mathfrak{e}_{1} = n:n_{1}\), so sind ihre anderen Endpuncte,} \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), \Sp{ebenfalls entsprechende Puncte und liegen als solche in irgend einem (durch \(A\) gehenden) Strahl.}“

Aus diesen Fundamentalsätzen folgen nun weiter die nachstehenden Sätze:

V. „\Sp{Irgend einer geradlinigen Figur in der einen Ebene entspricht eine ähnliche und ähnlichliegende Figur in der anderen Ebene, nämlich die Ecken beider Figuren sind entsprechende Puncte, so dass sie paarweise in Strahlen liegen, (die durch \(\mathrm{A}\Sic{105}\) gehen) und ihre Seiten sind entsprechende Gerade (oder Strecken), also paarweise parallel.}“

VI. „\Sp{Irgend einer krummen Linie \(C\) in der einen Ebene \(E\) entspricht eine ähnliche und ähnlichliegende Curve \(C_{1}\) in der anderen Ebene \(E_{1}\); die Puncte, in welchen die erste Curve \(C\) von irgend einer Geraden \(G\) geschnitten wird, entsprechen den Puncten, in welchen die dieser entsprechende Gerade \(G_{1}\) die zweite Curve \(C_{1}\) schneidet, so dass also \(C\) und \(G\) sich in ebenso vielen Puncten schneiden, als \(C_{1}\) und \(G_{1}\); daher wird jeder Tangente der ersten Curve auch eine bestimmte, jener parallele Tangente der zweiten Curve entsprechen, und zwar müssen auch ihre Berührungspuncte entsprechende Puncte sein; jeder durch \(A\) gehende Strahl, welcher die eine Curve berührt, berührt auch die andere Curve, und zwar berührt er sie im entsprechenden Puncte;}“ u. s. w.

Insbesondere folgt also hieraus, dass:

VII. „\Sp{irgend einem Kreise in der einen Ebene ebenfalls ein Kreis in der anderen Ebene entsprechen muss, und dass auch die Mittelpuncte zweier solchen Kreise entsprechende Puncte sind;}“ u. s. w.

Zufolge dieser Eigenschaften des Beziehungssystems wird der Punct \(A\) „\Sp{der Aehnlichkeitspunct}“ oder in Ansehung der beiden auf einander liegenden Ebenen \(E\) und \(E_{1}\) „\Sp{der Projectionspunct}“ genannt.

Bei einem solchen Beziehungssystem sind jedoch zwei wesentlich verschiedene Fälle von einander zu unterscheiden. Man kann nämlich entweder

\NFolio{S1}{485}\(\alpha\)) je zwei entsprechende Puncte, wie \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), auf einerlei Seite vom Aehnlichkeitspunct \(A\) annehmen, wie bei der vorstehenden Betrachtung geschehen ist, oder

\(\beta\)) je zwei entsprechende Puncte auf entgegengesetzten Seiten vom Aehnlichkeitspuncte annehmen, in welchem Falle dieser fortan durch \(I\) bezeichnet werden wird.

Diese beiden Fälle werden in der Folge dadurch unterschieden, dass man beim ersten Falle sagt, das Beziehungssystem habe einen „\Sp{äusseren}“, und beim zweiten Falle, es habe einen „\Sp{inneren}“ Aehnlichkeitspunct.

Je zwei ähnliche Figuren, geradlinige oder krummlinige, lassen sich sowohl so legen, dass sie einen \Sp{äusseren}, als auch so, dass sie einen \Sp{inneren} Aehnlichkeitspunct haben. Es giebt auch eine gewisse Klasse von Figuren, die beiden Forderungen zugleich genügen können, d. h. die sich in solche Lage bringen lassen, dass sie zugleich einen äusseren und einen inneren Aehnlichkeitspunct haben. Wird von zwei Figuren in einer Ebene gesagt, sie seien ähnlich und ähnlichliegend, so haben sie allemal einen Aehnlichkeitspunct (V u. VI).

\Head{\SecKey{I20-s12}§ 12.}
I. Aus den vorstehenden allgemeinen Gesetzen über den Aehnlichkeitspunct folgen für den Kreis insbesondere nachstehende Eigenschaften:

„\Sp{Sind in einer Ebene irgend zwei Kreise gegeben, gleichviel welche gegenseitige Lage sie haben mögen, so haben sie allemal zugleich einen äusseren und einen inneren Aehnlichkeitspunct.}“

Es seien \(M\), \(M_{1}\) (\Go{or-fig-I20.14}{Fig. 14}) die Mittelpuncte der Kreise und etwa \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) irgend zwei parallele Durchmesser derselben, so werden, wenn man durch die Mittelpuncte die Gerade \(MM_{1}\) zieht, die fortan „\Sp{Axe}“ heissen soll, die auf einerlei Seite der Axe liegenden Endpuncte der Durchmesser mit dem äusseren, und die auf entgegengesetzten Seiten derselben liegenden Endpuncte mit dem inneren Aehnlichkeitspunct in Geraden liegen; d. h. die Geraden oder Strahlen \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\) begegnen der Axe in irgend einem und demselben festen Puncte \(A\), und die Strahlen \(\mathfrak{ab}_{1}\), \(\mathfrak{ba}_{1}\) begegnen ihr in einem festen Puncte \(I\). Denn vermöge der Parallelität der Durchmesser sind offenbar die Dreiecke \(AM\mathfrak{a}\) und \(AM_{1}\mathfrak{a}_{1}\), so wie die Dreiecke \(IM\mathfrak{a}\) und \(IM_{1}\mathfrak{b}_{1}\) ähnlich, woraus folgt, dass:
\[AM:AM_{1} = M\mathfrak{a}:M_{1}\mathfrak{a}_{1} \tag{\(a\)}\]
und
\[IM:IM_{1} = M\mathfrak{a}:M_{1}\mathfrak{b}_{1}, \tag{\(b\)}\]
was, wie man sieht, dem Princip des Aehnlichkeitspunctes genügt; da nämlich die Verhältnisse rechts, die aus den Radien der Kreise gebildet \NFolio{S1}{486}sind, constant bleiben, welche parallele Richtung diese Radien immerhin haben mögen, so müssen auch die Verhältnisse links, also \(AM:AM_{1}\) und \(IM:IM_{1}\), denselben beständigen Werth haben, etwa \(n:n_{1}\), und daher müssen (da die Mittelpuncte \(M\), \(M_{1}\) fest sind): „\Sp{alle Geraden oder Strahlen, welche durch die auf einerlei Seite der Axe \(MM_{1}\) liegenden Endpuncte paralleler Durchmesser gehen, der Axe in einem und demselben festen Puncte \(A\), und die Strahlen, welche durch die auf entgegengesetzten Seiten der Axe liegenden Endpuncte gehen, ihr in einem und demselben festen Puncte \(I\) begegnen, und diese zwei festen Puncte sind die Aehnlichkeitspuncte der gegebenen Kreise}“.

\Figs{\OneFig{I20.14}{14}}
Da \(M_{1}\mathfrak{a}_{1} = M_{1}\mathfrak{b}_{1}\) ist, als Halbmesser des Kreises \(M_{1}\), so sind die zwei Verhältnisse rechts (in (\(a\)) und (\(b\))) einander gleich, daher ist auch
\[AM:AM_{1} = IM:IM_{1}; \tag{\(c\)}\]
das heisst: „\Sp{Die zwei Mittelpuncte \(M\), \(M_{1}\) der Kreise und die zwei Aehnlichkeitspuncte \(A\), \(I\) derselben sind allemal zusammen vier harmonische Puncte, und zwar sind sowohl jene zwei, wie diese zwei, zugeordnete harmonische Puncte}“.

Auch kann bemerkt werden, dass die Mittelpuncte der Kreise nothwendigerweise immer auf einerlei Seite des äusseren Aehnlichkeitspunctes liegen, dagegen der innere Aehnlichkeitspunct immer zwischen ihnen liegen muss.

Ferner sind über die gegenseitige Lage der Kreise und ihrer Aehnlichkeitspuncte folgende Umstände zu merken:

1) Wenn die Kreise ganz ausser einander liegen, so schneiden sich ihre äusseren gemeinschaftlichen Tangenten im äusseren Aehnlichkeitspuncte \(A\), und ihre inneren gemeinschaftlichen Tangenten schneiden sich im inneren Aehnlichkeitspuncte \(I\), so dass also beide Aehnlichkeitspuncte ausserhalb beider Kreise liegen.

2) Lässt man in der Vorstellung die Kreise einander näher rücken, oder, wenn die Mittelpuncte und Aehnlichkeitspuncte fest bleiben sollen, in gleichem Verhältniss grösser werden, bis sie sich berühren, d. h. \Sp{äusserlich} berühren, so ist ihr Berührungspunct zugleich ihr \Sp{innerer} Aehnlichkeitspunct.

3) Bewegt man auf dieselbe Weise die Kreise weiter, bis sie einander schneiden, so liegt der innere Aehnlichkeitspunct \(I\) innerhalb beider Kreise.

4) Dringt der kleinere Kreis so tief in den grösseren, dass er ihn nur noch berührt, d. h. \Sp{innerlich} berührt, so ist ihr Berührungspunct zugleich ihr \Sp{äusserer} Aehnlichkeitspunct.

5) Gelangt der kleinere Kreis ganz innerhalb des grösseren, so liegen beide Aehnlichkeitspuncte innerhalb des kleineren Kreises.

\NFolio{S1}{487}6) Werden endlich die Kreise concentrisch, so fallen beide Aehnlichkeitspuncte mit ihrem gemeinschaftlichen Mittelpuncte zusammen.

7) Sind insbesondere die Kreise einander gleich, gleichviel ob sie einander schneiden oder ausser einander liegen, so liegt der innere Aehnlichkeitspunct \(I\) in der Mitte zwischen ihren Mittelpuncten, und der äussere Aehnlichkeitspunct \(A\) ist unendlich entfernt.

Von der Richtigkeit dieser Angaben wird man sich durch Hülfe der obigen Betrachtungen sehr leicht überzeugen können.

II. Nach vorstehender Betrachtung liegen die Endpuncte irgend zweier parallelen Radien der zwei Kreise mit dem äusseren oder inneren Aehnlichkeitspunct in einer Geraden, je nachdem sie auf einerlei oder auf verschiedenen Seiten der Axe \(MM_{1}\) liegen. Daher muss nothwendigerweise auch das Umgekehrte stattfinden, nämlich:

„\Sp{Zieht man durch einen der beiden Aehnlichkeitspuncte \(A\), \(I\) zweier gegebenen Kreise \(M\), \(M_{1}\) irgend eine Gerade, welche den einen Kreis schneidet, so schneidet sie nothwendigerweise auch den anderen Kreis und zwar in entsprechenden Puncten, so dass die nach diesen Puncten gezogenen Radien beider Kreise paarweise parallel sind, z. B. bei einer durch \(A\) gehenden Geraden, welche die Kreise \(M\), \(M_{1}\) etwa in \(\mathfrak{b}\) und \(\mathfrak{c}\), \(\mathfrak{b}_{1}\) und \(\mathfrak{c}_{1}\) schneidet, müssen sowohl die Radien \(M\mathfrak{b}\) und \(M_{1}\mathfrak{b}_{1}\), als \(M\mathfrak{c}\) und \(M_{1}\mathfrak{c}_{1}\) parallel sein}“.

III. Da für beide Aehnlichkeitssysteme das Verhältniss \(n:n_{1}\), durch welches die entsprechenden Puncte bestimmt sind (\Go{or-I20-s11}{§ 11}), durch die Radien der Kreise gegeben ist (I), mithin für beide den nämlichen Werth hat, und da sowohl \(AM:AM_{1}\) als \(IM:IM_{1}\) diesem Werthe gleich ist (I, \(a\) und \(b\)), \Sp{so sind folglich \(M\) und \(M_{1}\) in beiden Systemen zugleich entsprechende Puncte.}

Nimmt man irgend einen beliebigen Punct \(\mathfrak{q}\) an und betrachtet ihn, in Bezug auf beide Aehnlichkeitssysteme, als mit dem Kreise \(M\) derselben Ebene \(E\) angehörend (\Go{or-I20-s11}{§ 11}), so werden ihm in der anderen Ebene \(E_{1}\), welcher der andere Kreis \(M_{1}\) angehört, zwei verschiedene Puncte entsprechen, nämlich es entspricht ihm ein bestimmter Punct \(\mathfrak{q}_{1}\) in Bezug auf den Aehnlichkeitspunct \(A\) und ein bestimmter Punct \(\mathfrak{p}_{1}\) vermöge des Aehnlichkeitspunctes \(I\), und es müssen diese zwei Puncte \(\mathfrak{q}_{1}\), \(\mathfrak{p}_{1}\) offenbar in einem und demselben Durchmesser des Kreises \(M_{1}\) liegen und zwar so, dass sie gleich weit von dessen Mittelpunct entfernt sein\Sic{106}; d. h., es muss \(\mathfrak{q}_{1}M_{1}\mathfrak{p}_{1}\) eine Gerade und \(\mathfrak{q}_{1}M_{1} = M_{1}\mathfrak{p}_{1}\) sind\Sic{107}. Denn da \(M\) und \(M_{1}\) in Bezug auf beide Aehnlichkeitspuncte entsprechende Puncte sind, und da ferner \(\mathfrak{q}\) und \(\mathfrak{q}_{1}\) in Bezug auf den Aehnlichkeitspunct \(A\) und \(\mathfrak{q}\) und \(\mathfrak{p}_{1}\) in Bezug auf den Aehnlichkeitspunct \(I\) entsprechende Puncte sind, so ist demnach sowohl \(M_{1}\mathfrak{q}_{1}\) als \(M_{1}\mathfrak{p}_{1}\) parallel \(M\mathfrak{q}\) (\Go{or-I20-s11}{§ 11}, I), also \(\mathfrak{q}_{1}M_{1}\mathfrak{p}_{1}\) eine Gerade, und \NFolio{S1}{488}es verhält sich
\[AM:AM_{1} = M\mathfrak{q}:M_{1}\mathfrak{q}_{1},\]
und
\[IM:IM_{1} = M\mathfrak{q}:M_{1}\mathfrak{p}_{1},\]
mithin (I, \(c\)):
\[M\mathfrak{q}:M_{1}\mathfrak{q}_{1} = M\mathfrak{q}:M_{1}\mathfrak{p}_{1}\]
und folglich:
\[M_{1}\mathfrak{q}_{1} = M_{1}\mathfrak{p}_{1}.\]
Also: „\Sp{Irgend einem Puncte, welchen man als zu dem einen Kreise gehörend ansieht, wie etwa dem Puncte \(\mathfrak{q}\) als zu dem Kreise \(M\) gehörend angesehen, entsprechen vermöge der zwei Aehnlichkeitspuncte \(A\), \(I\) in Bezug auf den anderen Kreis \(M_{1}\) zwei solche Puncte \(\mathfrak{q}_{1}\), \(\mathfrak{p}_{1}\), welche in einem und demselben Durchmesser dieses Kreises liegen und gleich weit von seinem Mittelpuncte} (auf entgegengesetzten Seiten) \Sp{abstehen; und es haben nur die Mittelpuncte \(M\), \(M_{1}\) der zwei Kreise allein die Eigenschaft, dass sie in Rücksicht auf beide Aehnlichkeitspuncte zugleich entsprechende Puncte sind.}“

Hiernach kann man leicht, wenn etwa der eine Kreis \(M_{1}\) gezeichnet vorliegt aber der andere nicht, und wenn die Aehnlichkeitspuncte \(A\), \(I\) gegeben sind, zu irgend einem Puncte \(\mathfrak{q}_{1}\) oder \(\mathfrak{p}_{1}\), welchen man als zu dem ersten Kreise gehörend ansieht, den entsprechenden Punct in Ansehung des zweiten Kreises für das äussere und innere Aehnlichkeitssystem finden. Nämlich man zieht die Gerade \(\mathfrak{q}_{1}M_{1}\mathfrak{p}_{1}\), nimmt den Punct \(\mathfrak{p}_{1}\) oder \(\mathfrak{q}_{1}\) so an, dass \(\mathfrak{q}_{1}M_{1} = M_{1}\mathfrak{p}_{1}\) (was unter der Voraussetzung, dass der Kreis \(M_{1}\) gegeben sei, leicht geschehen kann) und zieht die Geraden \(A\mathfrak{q}_{1}\), \(I\mathfrak{p}_{1}\), so werden sich diese in dem verlangten Puncte \(\mathfrak{q}\) schneiden. Zieht man ferner die Geraden \(A\mathfrak{p}_{1}\), \(I\mathfrak{q}_{1}\), so schneiden sich diese in einem Puncte \(\mathfrak{p}\), welcher ebenfalls der Forderung genügt, und es ist \(\mathfrak{q}M\mathfrak{p}\) eine Gerade und \(\mathfrak{q}M = M\mathfrak{p}\). Am einfachsten sind die Puncte zu finden, welche in dem Umfange des Kreises liegen, weil nämlich für diesen Fall in jedem Durchmesser des gegebenen Kreises unmittelbar zwei gleiche Strecken gegeben sind, wie z. B. im \Sp{Durchmesser \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) die Strecken \(\mathfrak{a}_{1}M_{1}\) und \(M_{1}\mathfrak{b}_{1}\), wodurch sofort nach der eben angegebenen Weise die Endpuncte \(\mathfrak{a}\), \(\mathfrak{b}\) des entsprechenden Durchmessers im anderen Kreise gefunden werden.} Diese letzte Construction findet bei den unten folgenden Aufgaben (\Go{or-I20-s18}{§ 18}) häufige Anwendung.

Aus dem vorstehenden Satze folgert man ferner leicht: „\Sp{Dass jeder Geraden, die man als zu dem einen Kreise gehörend ansieht, wie z. B. irgend einer Geraden \(G\), die man sich als zum Kreise \(M\) gehörend vorstellt, in Rücksicht auf die zwei Aehnlichkeitspuncte \(A\), \(I\), zwei verschiedene, zum Kreise \(M_{1}\) gehörige Gerade} \NFolio{S1}{489}\Sp{\(G_{1}\), \(H_{1}\) entsprechen, welche unter sich parallel sind (weil jede es mit jener \(G\) ist) und welche gleich weit vom Mittelpuncte \(M_{1}\) abstehen.}“ „Geht die Gerade \(G\) insbesondere durch den Mittelpunct \(M\) des zugehörigen Kreises, so fallen die zwei Geraden \(G_{1}\), \(H_{1}\) auf einander und gehen ebenfalls durch den Mittelpunct \(M_{1}\) ihres zugehörigen Kreises;“ „und fällt endlich \(G\) mit der Axe \(MM_{1}\) zusammen, so vereinigen sich \(G_{1}\), \(H_{1}\) mit ihr.“\Fn{Von der grossen Menge von Anwendungen, die aus den Eigenschaften des Aehnlichkeitspunctes sich ableiten lassen, und die ich an einem anderen Orte ausführlich entwickeln werde, will ich hier nur ein Beispiel kurz andeuten, welches den Zusammenhang einiger häufig betrachteten merkwürdigen Puncte des geradlinigen Dreiecks auf eine eigenthümliche Weise aufklärt, nämlich das folgende Beispiel: \NPar I. Zieht man in einem beliebigen Dreiecke \(\mathfrak{abc}\) (\Go{or-fig-I20.15}{Fig. 15}) aus den Ecken nach den Mitten \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) der gegenüberliegenden Seiten gerade Linien \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), so schneiden sich diese bekanntlich in einem und demselben Puncte \(I\) und theilen einander dergestalt, dass sich die Abschnitte einer jeden zu einander verhalten wie \(2:1\); d. h. es verhält sich: \[I\mathfrak{a}:I\mathfrak{a}_{1} = I\mathfrak{b}:I\mathfrak{b}_{1} = I\mathfrak{c}:I\mathfrak{c}_{1} = 2:1. \tag{1}\] \NPar Daraus folgt also, dass man den Punct \(I\) als Aehnlichkeitspunct (oder Projectionspunct) eines Beziehungssystems ansehen kann, in welchem \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\) entsprechende Puncte sind, so dass \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) der einen Ebene \(E\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) der anderen Ebene \(E_{1}\) angehören, oder dass mit einem Wort die Dreiecke \(\mathfrak{abc}\) und \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) entsprechende Dreiecke sind, und dass je zwei ähnlichliegende Puncte in Bezug auf diese Dreiecke auch zugleich ähnlichliegende Puncte in Bezug auf den Aehnlichkeitspunct \(I\) sind, d. h. mit diesem in einer Geraden liegen und von ihm nach dem beständigen Verhältniss von \(2:1\) entfernt sind (\Go{or-I20-s11}{§ 11}). \NPar Wird nun ferner als bekannt vorausgesetzt, dass die drei Lothe \(\mathfrak{a}_{1}M\), \(\mathfrak{b}_{1}M\), \(\mathfrak{c}_{1}M\), welche aus den Mitten \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) der Seiten des ersten Dreiecks \(\mathfrak{abc}\) auf diesen Seiten errichtet werden, einander in einem Puncte \(M\) treffen, nämlich im Mittelpuncte des dem Dreieck umschriebenen Kreises, und wird bemerkt, dass dieselben zugleich auch auf den entsprechenden Seiten des zweiten Dreiecks \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) perpendicular sind (weil diese beziehlich mit jenen parallel sind), so folgt, wenn man jene Lothe für einen Augenblick als zu dem Dreieck \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) gehörend ansieht, vermöge des Aehnlichkeitspunctes \(I\) unmittelbar, dass auch die ihnen entsprechenden drei Geraden, d. i. die durch die Ecken \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) des ersten Dreiecks mit jenen Lothen parallelen, und mithin zu den Gegenseiten dieses Dreiecks senkrechten Geraden \(\mathfrak{a}A\), \(\mathfrak{b}A\), \(\mathfrak{c}A\) einander in einem bestimmten Puncte \(A\) treffen, und zwar in demjenigen Puncte, welcher jenem Puncte \(M\) entspricht, so dass folglich die drei Puncte \(M\), \(I\), \(A\) in einer Geraden (Projectionsstrahl) liegen, und dass sich verhält: \[IA:IM = 2:1. \tag{2}\] \NPar Zugleich folgt zunächst aus dieser Betrachtung auf doppelte Weise der bekannte Satz: „\Sp{Dass die aus den Ecken auf die Gegenseiten eines Dreiecks} (\(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\), oder \(\mathfrak{abc}\)) \Sp{gefällten Lothe} (\(\mathfrak{a}_{1}M\), \(\mathfrak{b}_{1}M\), \(\mathfrak{c}_{1}M\), oder \(\mathfrak{a}A\), \(\mathfrak{b}A\), \(\mathfrak{c}A\)) \Sp{allemal einander in einem und demselben Puncte (\(M\) oder \(A\)) treffen.}“ \NPar Es folgt weiter, wenn man nämlich den Punct \(M\) als der ersten Ebene \(E\) angehörend ansieht, und zwar als Mittelpunct des dem Dreieck \(\mathfrak{abc}\) umschriebenen Kreises, dass ihm dann der Mittelpunct \(M_{1}\) des dem Dreieck \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) umschriebenen Kreises entspricht, und dass folglich dieser letztere Punct \(M_{1}\) ebenfalls in dem vorgenannten Projectionsstrahl \(MIA\) liegen muss, und zwar so liegen muss, dass sich verhält: \[IM:IM_{1} = 2:1. \tag{3}\] \NPar Aus diesem und dem vorigen (2) Verhältniss folgt, wie man in der Figur sieht, dass sich auch verhält: \[AM:AM_{1} = 2:1, \tag{4}\] so dass also der Punct \(A\) offenbar der äussere Aehnlichkeitspunct der zwei Kreise \(M\), \(M_{1}\) ist. \NPar Demnach hat man den folgenden Satz: \NPar „\Sp{Bei jedem beliebigen Dreieck \(\mathfrak{abc}\) liegen die zwei Puncte \(A\) und \(I\), wovon der eine \(A\) der Durchschnittspunct der drei Höhen und der andere \(I\) der Durchschnittspunct der drei aus den Ecken nach den Mitten der Gegenseiten gezogenen Geraden ist, mit den Mittelpuncten \(M\) und \(M_{1}\) der zwei Kreise, wovon der eine dem Dreieck umschrieben ist und der andere durch die Mitten der Seiten desselben geht, allemal in einer und derselben Geraden, und zwar sind die erstgenannten zwei Puncte die Aehnlichkeitspuncte der zwei Kreise, so dass also die vier genannten Puncte harmonisch liegen} (\Go{or-I20-s12}{§ 12}, I), \Sp{wobei sowohl das erste wie das zweite Punctepaar zugeordnete harmonische Puncte sind; und ferner sind die Abstände der vier Puncte von einander namentlich so beschaffen, dass sich verhält:} \[IM_{1}:IM:AM_{1}:AM = 1:2:3:6.\text{“} \tag{5}\] \NPar II. Vermöge der Kreise \(M\), \(M_{1}\) und ihrer Aehnlichkeitspuncte \(A\), \(I\) folgert man unmittelbar noch mehr Eigenschaften, z. B. nachstehende: \NPar 1) Die Strecken \(A\mathfrak{a}\), \(A\mathfrak{b}\), \(A\mathfrak{c}\) in \(E\) entsprechen in Ansehung des inneren Aehnlichkeitspunctes \(I\) den Strecken \(M\mathfrak{a}_{1}\), \(M\mathfrak{b}_{1}\), \(M\mathfrak{c}_{1}\) in \(E_{1}\); daher verhält sich: \[A\mathfrak{a}:M\mathfrak{a}_{1} = A\mathfrak{b}:M\mathfrak{b}_{1} = A\mathfrak{c}:M\mathfrak{c}_{1} = 2:1.\] \NPar 2) Die Puncte \(a_{1}\), \(b_{1}\), \(c_{1}\), in welchen der Kreis \(M_{1}\) die Strahlen \(A\mathfrak{a}\), \(A\mathfrak{b}\), \(A\mathfrak{c}\) schneidet, sind, vermöge des äusseren Aehnlichkeitspunctes \(A\), die Mitten dieser Strahlen, so dass sich verhält: \[A\mathfrak{a}:Aa_{1} = A\mathfrak{b}:Ab_{1} = A\mathfrak{c}:Ac_{1} = 2:1.\] \NPar 3) Bezeichnet man die Puncte, in welchen die Kreise \(M\) und \(M_{1}\) von den drei durch ihren inneren Aehnlichkeitspunct \(I\) gehenden Strahlen \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\) geschnitten werden, beziehlich durch \(\mathfrak{d}\) und \(\mathfrak{d}_{1}\), \(\mathfrak{e}\) und \(\mathfrak{e}_{1}\), \(\mathfrak{f}\) und \(\mathfrak{f}_{1}\), so verhält sich: \[I\mathfrak{d}:I\mathfrak{d}_{1} = I\mathfrak{e}:I\mathfrak{e}_{1} = I\mathfrak{f}:I\mathfrak{f}_{1} = 2:1.\] \NPar 4) Da der Punct \(M_{1}\) in der Mitte zwischen \(M\) und \(A\) liegt (I, 4), und da \(M\mathfrak{a}_{1}\) und \(A\alpha_{1}\) zu \(\mathfrak{a}_{1}\alpha_{1}\) senkrecht sind, so muss folglich der Kreis \(M_{1}\) auch durch \(\alpha_{1}\) gehen, weil er durch \(\mathfrak{a}_{1}\) geht; ebenso muss er durch \(\beta_{1}\) und \(\gamma_{1}\) gehen. Oder dasselbe folgt auch daraus, dass \(M_{1}\mathfrak{a}_{1}\) parallel \(M\mathfrak{a}\), vermöge des Aehnlichkeitspunctes \(I\), und auch \(M_{1}a_{1}\) parallel \(M\mathfrak{a}\), vermöge des Aehnlichkeitspunctes \(A\), dass mithin \(\mathfrak{a}_{1}M_{1}a_{1}\) ein Durchmesser des Kreises \(M_{1}\), und folglich \(\mathfrak{a}_{1}\alpha_{1}a_{1}\) ein rechter Winkel im Halbkreise ist, u. s. w. \NPar 5) Werden also die Strahlen \(A\alpha_{1}\), \(A\beta_{1}\), \(A\gamma_{1}\) verlängert, bis sie den ersten Kreis \(M\) in \(\alpha\), \(\beta\), \(\gamma\) schneiden, so verhält sich, vermöge des Aehnlichkeitspunctes \(A\): \[A\alpha:A\alpha_{1} = A\beta:A\beta_{1} = A\gamma:A\gamma_{1} = 2:1.\] \NPar 6) Vermöge des Kreises \(M_{1}\) folgt nun weiter (4 und \Go{or-I20-s17}{§ 17}), dass: \[\begin{aligned} \text{Rechteck } \mathfrak{ab}_{1}.\mathfrak{a}\beta_{1} &= \mathfrak{ac}_{1}.\mathfrak{a}\gamma_{1},\\ \text{- } \mathfrak{ba}_{1}.\mathfrak{b}\alpha_{1} &= \mathfrak{bc}_{1}.\mathfrak{b}\gamma_{1}, \end{aligned}\] und \[\text{- } \mathfrak{ca}_{1}.\mathfrak{c}\alpha_{1} = \mathfrak{cb}_{1}.\mathfrak{c}\beta_{1}.\] \NPar 7) Vermöge des Aehnlichkeitspunctes \(A\) folgt (\Go{or-I20-s17}{§ 17}), dass: \[\begin{aligned} \text{Rechteck } & A\mathfrak{a}.A\alpha_{1} = A\mathfrak{b}.A\beta_{1} = A\mathfrak{c}.A\gamma_{1} =\\ \text{- } & A\alpha.Aa_{1} = A\beta.Ab_{1} = A\gamma.Ac_{1}; \end{aligned}\] und vermöge des Aehnlichkeitspunctes \(I\) folgt, dass: \[\begin{aligned} \text{Rechteck } & I\mathfrak{a}.I\mathfrak{d}_{1} = I\mathfrak{b}.I\mathfrak{e}_{1} = I\mathfrak{c}.I\mathfrak{f}_{1} =\\ \text{- } & I\mathfrak{d}.I\mathfrak{a}_{1} = I\mathfrak{e}.I\mathfrak{b}_{1} = I\mathfrak{f}.I\mathfrak{c}_{1}. \end{aligned}\] \NPar Diese vorstehenden Sätze (1 bis 7) wird man leicht nach gewöhnlicher Weise in Worten abfassen können, wie z. B. folgenden Satz: \NPar „\Sp{In jedem Dreieck \(\mathfrak{abc}\) liegen die 12 Puncte --- nämlich die drei Mittelpuncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) der Seiten, die drei Fusspuncte \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\) der Höhen, die drei Mittelpuncte \(a_{1}\), \(b_{1}\), \(c_{1}\) derjenigen Strecken der Höhen, welche zwischen ihrem Durchschnittspuncte \(A\) und den Ecken des Dreiecks liegen, und endlich die drei Puncte \(\mathfrak{d}_{1}\), \(\mathfrak{e}_{1}\), \(\mathfrak{f}_{1}\), welche in den aus den Ecken durch die Mitten der Gegenseiten gezogenen Geraden liegen, und von deren gemeinschaftlichem Durchschnittspuncte \(I\) halb so weit entfernt sind, als die Puncte \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{f}\), in welchen dieselben Geraden den umschriebenen Kreis \(M\) schneiden, aber mit den letzteren nicht auf einerlei Seiten jenes Punctes \(I\) liegen --- allemal zusammen in einem und demselben Kreise \(M_{1}\).}“ U. s. w. \NPar III. In Folge der obigen Bemerkung (I), dass ähnlichliegende Puncte in Bezug auf die Dreiecke \(\mathfrak{abc}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) auch zugleich in Betracht des Aehnlichkeitspunctes \(I\) ähnlichliegende Puncte sind, kann noch hinzugefügt werden, dass, wenn man sich die vier Kreise denkt, wovon jeder die drei Seiten (oder deren Verlängerung) des Dreiecks \(\mathfrak{abc}\) berührt, und ebenso die vier dem zweiten Dreieck \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) eingeschriebenen Kreise, dass dann die vier letzteren den vier ersteren beziehlich entsprechen; d. h. dass dann diese Kreise paarweise den Punct \(I\) zum inneren Aehnlichkeitspunct haben, und dass also ihre Mittelpuncte paarweise in Strahlen liegen, welche durch diesen Punct gehen, und dass ihre Abstände von demselben sich verhalten wie \(2:1\). Aehnliches gilt von den Dreiecken \(\mathfrak{abc}\) und \(a_{1}b_{1}c_{1}\) in Hinsicht ihres Aehnlichkeitspunctes \(A\). --- Die Dreiecke \(a_{1}b_{1}c_{1}\) und \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) sind gleich, und \(M_{1}\) ist ihr (innerer) Aehnlichkeitspunct, weil \(\mathfrak{a}_{1}M_{1}a_{1}\) eine Gerade ist, und \(M_{1}\) in der Mitte zwischen \(\mathfrak{a}_{1}\) und \(a_{1}\) liegt. --- U. s. w. \NPar IV. „\Sp{Wenn man in der Peripherie eines Kreises \(M\) irgend vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{g}\) annimmt, so bestimmen diese, zu drei und drei genommen, vier Dreiecke, welchen der Punct \(M\) als Mittelpunct des umschriebenen Kreises gemeinschaftlich angehört, wogegen aber zu denselben sowohl vier verschiedene Puncte \(I\), als \(M_{1}\), als \(A\) gehören. Je vier gleichnamige von diesen Puncten, für sich genommen, liegen in einem Kreise; die Radien dieser drei neuen Kreise sind nach der Reihe \(\frac{1}{3}\), \(\frac{1}{2}\), \(\frac{1}{1}\) vom Radius des gegebenen Kreises \(M\), und ihre Mittelpuncte liegen mit dem Mittelpunct des letzteren in einer Geraden, und zwar in solchen Abständen von diesem, die sich nach der Reihe verhalten wie \(2:3:6\), so dass also der Punct \(M\) der gemeinschaftliche Aehnlichkeitspunct der drei neuen Kreise ist.}“ Und ferner: „\Sp{Verbindet man jeden der vier angenommenen Puncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{g}\), wie etwa \(\mathfrak{g}\), mit dem zu den drei übrigen gehörigen Punct \(A\)} (d. h. mit dem Durchschnittspunct der Höhen des durch die drei übrigen bestimmten Dreiecks) \Sp{durch eine Gerade, so schneiden sich die auf diese Weise entstehenden vier Geraden in einem und demselben Punct, und es wird jede durch diesen gehälftet.}“ U. s. w. \NPar V. Die wesentlichsten von den vorstehenden Sätzen habe ich schon an einem anderen Orte angedeutet, nämlich bei Gelegenheit der Abhandlung: „\emph{Développement d'une série de théorèmes relatifs aux sections coniques}“, in den \emph{Annales de Mathématiques, rédigé par \Name{Gergonne}, à Montpellier}, tom. XIX. 1828 (Cf. S. 189 dieser Ausgabe). Ebendaselbst deutete ich auch den Satz an: „\Sp{dass der Kreis \(M_{1}\) alle vier Kreise, welche dem Dreieck \(\mathfrak{abc}\) eingeschrieben werden können, berührt,}“ ohne zu wissen, dass derselbe schon früher von \Name{Feuerbach} bekannt gemacht worden war. Uebrigens hat auch Herr Prof. \Name{Dove} die Relation zwischen den vier Puncten in I, 5, sowie die Eigenschaft II, 4 durch unmittelbare Beziehung beider Dreiecke \(\mathfrak{abc}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) auf einander ohne Anwendung des Aehnlichkeitspunctes auf einfache Weise abgeleitet.}

\Figs{\OneFig{I20.15}{15}}
Zum Behufe des Folgenden ist es zweckmässig, den hier betrachteten Elementen bestimmte Benennungen beizulegen. Nämlich irgend zwei entsprechende \NFolio{S1}{490}Puncte, wie etwa \(\mathfrak{q}\) und \(\mathfrak{q}_{1}\), oder \(\mathfrak{q}\) und \(\mathfrak{p}_{1}\), sollen in der Folge, in Rücksicht auf die zwei Kreise \(M\), \(M_{1}\), denen sie zugehören, „\Sp{ähnlich liegende Puncte}“ genannt werden. Ebenso sollen zwei Gerade, welche in Bezug auf eines der zwei Aehnlichkeitssysteme entsprechende Gerade sind, fortan in Rücksicht auf die Kreise „\Sp{ähnlich liegende Gerade}“ heissen. Endlich soll jeder Strahl, welcher durch einen der zwei Aehnlichkeitspuncte \(A\) oder \(I\) geht, in Rücksicht auf die Kreise „\Sp{Aehnlichkeitsstrahl}“ (oder „\Sp{Projectionsstrahl}“) genannt werden.

\NFolio{S1}{491}\Head{\SecKey{I20-s13}§ 13.}
I. Betrachtet man in einer Ebene irgend drei Kreise, deren Mittelpuncte \(M_{1}\), \(M_{2}\), \(M_{3}\) (\Go{or-fig-I20.17}{Fig. 17}) nicht in einer Geraden liegen, so gehören zu je zwei derselben zwei Aehnlichkeitspuncte, ein äusserer und ein innerer (\Go{or-I20-s12}{§ 12}); es seien \(A_{3}\) und \(I_{3}\), \(A_{2}\) und \(I_{2}\), \(A_{1}\) und \(I_{1}\) beziehlich die Aehnlichkeitspuncte der Kreispaare \(M_{1}\) und \(M_{2}\), \(M_{1}\) und \(M_{3}\), \(M_{2}\) und \(M_{3}\). Von diesen sechs Aehnlichkeitspuncten liegen immer viermal drei in einer Geraden, nämlich die drei äusseren liegen in einer Geraden, und jeder äussere liegt mit den beiden ihm nicht zugehörigen inneren in einer \NFolio{S1}{492}Geraden; d. h. es ist sowohl \(A_{3}A_{2}A_{1}\), als \(A_{3}I_{2}I_{1}\), als \(A_{2}I_{1}I_{3}\), als \(A_{1}I_{2}I_{3}\) eine Gerade. Denn zieht man z. B. die Gerade \(A_{3}A_{2}\), so ist sie, vermöge der Puncte \(A_{3}\), \(A_{2}\), eine äussere Aehnlichkeitslinie sowohl zu den Kreisen \(M_{1}\) und \(M_{2}\), als \(M_{1}\) und \(M_{3}\), mithin muss sie auch eine äussere Aehnlichkeitslinie der Kreise \(M_{2}\) und \(M_{3}\) sein und als solche durch ihren äusseren Aehnlichkeitspunct \(A_{1}\) gehen. Oder, um sich hiervon augenscheinlicher zu überzeugen, denke man sich aus den Mittelpuncten \(M_{1}\), \(M_{2}\), \(M_{3}\) der Kreise, nach irgend einer beliebigen Richtung, bis an die Gerade \(A_{3}A_{2}\) Parallele \(M_{1}N_{1}\), \(M_{2}N_{2}\), \(M_{3}N_{3}\) gezogen, so verhalten sich diese, vermöge \NFolio{S1}{493}der Aehnlichkeitspuncte \(A_{3}\) und \(A_{2}\), wie die Radien der Kreise; also, wenn diese Radien durch \(R_{1}\), \(R_{2}\), \(R_{3}\) vorgestellt werden, so verhält sich:
\[\begin{aligned} M_{1}N_{1}:M_{2}N_{2} &= R_{1}:R_{2} \quad (\text{vermöge } A_{3})\\ M_{1}N_{1}:M_{3}N_{3} &= R_{1}:R_{3} \quad (\text{vermöge } A_{2}), \end{aligned}\]
daher verhält sich auch:
\[M_{2}N_{2}:M_{3}N_{3} = R_{2}:R_{3},\]
woraus denn folgt (\Go{or-I20-s11}{§ 11}, IV), dass die Gerade \(N_{2}N_{3}\) oder \(A_{3}A_{2}\) durch den Aehnlichkeitspunct \(A_{1}\) der Kreise \(M_{2}\), \(M_{3}\) geht.

\Figs{\OneFig{I20.17}{17}}
Aehnlicherweise folgen die übrigen drei Fälle. Also:

1) „\Sp{Von den sechs Aehnlichkeitspuncten, welche zu drei beliebigen in einer Ebene liegenden Kreisen, paarweise genommen, gehören, liegen viermal drei in einer Geraden, nämlich es liegen die drei äusseren und jeder äussere liegt mit den beiden ihm nicht zugehörigen inneren in einer Geraden;}“ oder mit anderen Worten: „\Sp{die drei Kreise haben vier gemeinschaftliche Aehnlichkeitsstrahlen, einen äusseren und drei innere}“.

2) Wenn die drei Kreise insbesondere alle ausser einander liegen, so schneiden sich ihre gemeinschaftlichen Tangenten in ihren sechs Aehnlichkeitspuncten (\Go{or-I20-s12}{§ 12}, I, 1), so dass also der vorstehende Satz sich auch auf die Durchschnittspuncte der sechs Paar Tangenten, welche die Kreise, paarweise genommen, gemein haben, übertragen lässt.

3) Wenn insbesondere der eine Kreis, etwa \(M_{3}\), die beiden übrigen berührt, so sind die zwei Berührungspuncte zugleich \(a\)) entweder (\Go{or-I20-s12}{§ 12}, I, 2 und 4) die Aehnlichkeitspuncte \(A_{1}\) und \(A_{2}\) oder \(I_{1}\) und \(I_{2}\), oder \(b\)) die Aehnlichkeitspuncte \(A_{1}\) und \(I_{2}\) oder \(A_{2}\) und \(I_{1}\), je nachdem er sie nämlich (\(a\)) gleichartig, oder (\(b\)) ungleichartig berührt (d. h. in Rücksicht auf äusserliche oder innerliche Berührung); daher kann man auch sagen (1): „\Sp{Wenn irgend zwei Kreise \(M_{1}\), \(M_{2}\) von einem beliebigen dritten Kreise \(M_{3}\) berührt werden, so liegen die zwei Berührungspuncte allemal mit dem äusseren (\(A_{3}\)) oder inneren (\(I_{3}\)) Aehnlichkeitspunct derselben in gerader Linie, je nachdem sie gleichartig oder ungleichartig vom dritten Kreise berührt werden.}“

4) Wenn ferner insbesondere zwei Kreise einander gleich sind, etwa \(R_{1} = R_{3}\), so liegt ihr innerer Aehnlichkeitspunct \(I_{2}\) in der Mitte zwischen ihren Mittelpuncten \(M_{1}\), \(M_{3}\), und ihr äusserer Aehnlichkeitspunct \(A_{2}\) liegt unendlich entfernt (\Go{or-I20-s12}{§ 12}, I, 7), so dass also nothwendigerweise die Aehnlichkeitsstrahlen \(I_{1}I_{3}[A_{2}]\), \(A_{1}A_{3}[A_{2}]\) mit der Axe \(M_{1}M_{3}\) parallel gehen. Werden alle drei Kreise einander gleich, so entfernt sich der Aehnlichkeitsstrahl \(A_{1}A_{3}A_{2}\) in's Unendliche, und die drei inneren Aehnlichkeitsstrahlen \(I_{1}I_{2}\), \(I_{2}I_{3}\), \(I_{3}I_{1}\) werden den Axen \(M_{1}M_{2}\), \(M_{2}M_{3}\), \(M_{3}M_{1}\) parallel.

II. Ueber die drei betrachteten Kreise soll hier nur noch eine Bemerkung in Bezug auf ähnlich liegende Puncte hinzugefügt werden. Sind \NFolio{S1}{494}etwa \(\mathfrak{q}_{1}\) und \(\mathfrak{q}_{2}\) irgend zwei ähnlich liegende Puncte zu den Kreisen \(M_{1}\) und \(M_{2}\) in Bezug auf ihren äusseren Aehnlichkeitspunct \(A_{3}\), so werden sich die Strahlen \(A_{2}\mathfrak{q}_{1}\) und \(A_{1}\mathfrak{q}_{2}\) in demjenigen Puncte \(\mathfrak{q}_{3}\) schneiden, welcher jenen zwei Puncten in Bezug auf die Aehnlichkeitspuncte \(A_{2}\), \(A_{1}\) entspricht, d. h. es sind \(\mathfrak{q}_{1}\) und \(\mathfrak{q}_{3}\), \(\mathfrak{q}_{2}\) und \(\mathfrak{q}_{3}\) beziehlich ähnlich liegende Puncte zu den Kreisen \(M_{1}\) und \(M_{3}\), \(M_{2}\) und \(M_{3}\); und ebenso werden sich die Strahlen \(I_{2}\mathfrak{q}_{1}\) und \(I_{1}\mathfrak{q}_{2}\) in demjenigen Puncte \(\mathfrak{p}_{3}\) schneiden, welcher den zwei Puncten \(\mathfrak{q}_{1}\), \(\mathfrak{q}_{2}\) in Hinsicht der Aehnlichkeitspuncte \(I_{2}\), \(I_{1}\) entspricht; die zwei Puncte \(\mathfrak{q}_{3}\) und \(\mathfrak{p}_{3}\) aber werden allemal in einem Durchmesser des dritten Kreises \(M_{3}\) liegen und gleich weit von seinem Mittelpuncte abstehen. Von der Richtigkeit dieser Eigenschaften wird man mittelst des Vorhergehenden sich leicht überzeugen.

\Head{\SecKey{I20-s14}\HeadMark{I20-h2854}{III. Von der Potenz bei Kreisen. A. Vom Ort der gleichen Potenzen. § 14}III. Von der Potenz bei Kreisen.\NL A. Vom Ort der gleichen Potenzen.\NL § 14.}
Sind in einer Ebene irgend zwei feste Puncte \(M\), \(M_{1}\) (\Go{or-fig-I20.16}{Fig. 16}) gegeben, und soll der Ort desjenigen Punctes \(N\) gefunden werden, für welchen der Unterschied der Quadrate seiner Abstände von den zwei festen Puncten eine gegebene Grösse, etwa \(= u^{2}\), ist, also
\[MN^{2} - M_{1}N^{2} = u^{2},\]
so ist der in Frage stehende Ort offenbar eine Gerade \(NQ\), welche auf der durch die zwei festen Puncte bestimmten Geraden \(MM_{1}\) senkrecht steht und sie dergestalt theilt, dass auch der Unterschied der Quadrate ihrer Abschnitte gleich jener gegebenen Grösse ist, d. h. dass auch
\[MQ^{2} - M_{1}Q^{2} = u^{2}\]
ist. Denn erfüllt der Punct \(N\) die gegebene Bedingung, so hat man, wenn man aus ihm auf die Gerade \(MM_{1}\) das Loth \(NQ\) fällt, vermöge der rechtwinkligen Dreiecke \(NQM\) und \(NQM_{1}\):
\[NM^{2} - QM^{2} = NM_{1}^{2} - QM_{1}^{2} = NQ^{2},\]
mithin
\[NM^{2} - NM_{1}^{2} = QM^{2} - QM_{1}^{2} = u^{2}.\]

\Figs{\OneFig{I20.16}{16}}
Da nun aber die Gerade \(MM_{1}\) nur in einem einzigen Puncte \(Q\) so getheilt werden kann, dass der Unterschied der Quadrate der Abschnitte, das ist \(QM^{2} - QM_{1}^{2}\), eine gegebene Grösse \(u^{2}\) hat, so trifft also das genannte Loth \(NQ\) die Gerade \(MM_{1}\) allemal in dem nämlichen festen Puncte \(Q\) und folglich ist der Ort von \(N\) eine feste Gerade \(NQ\).

Ob der Punct \(Q\) zwischen den zwei festen Puncten \(M\), \(M_{1}\) liege, oder jenseits derselben, hängt von dem gegenseitigen Verhältniss der Grösse \(u\) und der Strecke \(MM_{1}\) ab, je nachdem nämlich \(u\) kleiner oder grösser als \(MM_{1}\) ist.

\NFolio{S1}{495}\Head{\SecKey{I20-s15}§ 15.}
Denkt man sich um die Puncte \(M\), \(M_{1}\) mit beliebigen Radien \(R\), \(R_{1}\) Kreise beschrieben, und verlangt den Ort des Punctes \(N\) für den besonderen Fall, wo die Differenz der Quadrate seiner Abstände von jenen Puncten gleich ist der Differenz der Quadrate der Radien, also
\[MN^{2} - M_{1}N^{2} = R^{2} - R_{1}^{2} = u^{2},\]
so wird, wenn insbesondere die Kreise einander schneiden, die gesuchte Ortslinie \(NQ\) nothwendigerweise ihre gemeinschaftliche Secante sein, d. h. sie wird durch ihre gegenseitigen Durchschnittspuncte gehen. Denn für jeden dieser zwei Puncte, wenn man ihn mit \(N\) bezeichnet, hat man:
\[MN = R \text{ und } M_{1}N = R_{1},\]
welches offenbar der vorliegenden, für \(N\) festgesetzten Bedingung genügt.

Wenn aber die Kreise einander nicht schneiden, so wird auch keiner von ihnen von der Ortslinie \(NQ\) getroffen, sondern diese liegt alsdann entweder \Sp{zwischen} oder \Sp{jenseits} der Kreise, je nachdem diese \Sp{ausser} oder \Sp{in einander} liegen.

Im Allgemeinen hat die Ortslinie \(NQ\) ferner folgende Beziehung zu den zwei Kreisen:

\(a\)) „\Sp{Die aus irgend einem Puncte derselben an die Kreise gelegten Tangenten sind einander gleich;}“ und:

\(b\)) „\Sp{Die durch irgend einen Punct derselben, welcher innerhalb der Kreise liegt} (also im Falle, wo diese einander schneiden), \Sp{in beiden Kreisen gezogenen kleinsten Sehnen sind einander gleich.}“ Und umgekehrt:

\(c\)) „\Sp{Jeder Punct, welchem eine von diesen zwei Eigenschaften (\(a\)) oder (\(b\)) zukömmt, liegt in der Ortslinie \(NQ\).}“

Denn denkt man sich aus irgend einem Puncte \(N\) der Ortslinie an jeden Kreis eine Tangente gelegt, bezeichnet die Berührungspuncte durch \(B\), \(B_{1}\), und denkt sich ferner die Geraden \(MN\), \(M_{1}N\), so wie die Radien \(MB\), \(M_{1}B_{1}\) gezogen, so hat man vermöge der rechtwinkligen Dreiecke \(MBN\) und \(M_{1}B_{1}N\):
\[NB^{2} = MN^{2} - MB^{2} = MN^{2} - R^{2}\]
und
\[NB_{1}^{2} = M_{1}N^{2} - M_{1}B_{1}^{2} = M_{1}N^{2} - R_{1}^{2}.\]
Zufolge der obigen Gleichung sind aber in diesen zweien die Differenzen rechts einander gleich, daher muss auch
\[NB^{2} = NB_{1}^{2},\]
oder
\[NB = NB_{1}\]
sein, d. h. es müssen die Tangenten einander gleich sein (\(a\)). Aehnlicherweise wird der zweite Fall (\(b\)) bewiesen.

\NFolio{S1}{496}Die Ortslinie \(NQ\) wird vermöge dieser Eigenschaft „\Sp{die Linie der gleichen Potenzen}“, oder auch, in Ansehung ihrer Puncte, welche ausserhalb der Kreise liegen, „\Sp{die Linie der gleichen Tangenten}“ der zwei Kreise genannt. Ueber die eigentlichen Gründe für die erste Benennung sehe man die oben (\Go{or-I20-s2}{§ 2}) erwähnte Abhandlung (im \emph{Journ. f. Mathem.})\Fn{Cf. \Go{or-f-S1-22}{S. 22} dieser Ausgabe, Note.}, wo dieser Gegenstand etwas ausführlicher behandelt ist.

Wenn insbesondere die Kreise einander berühren, so ist die Linie der gleichen Potenzen zugleich ihre gemeinschaftliche Tangente in ihrem Berührungspuncte.

\Head{\SecKey{I20-s16}§ 16.}
Betrachtet man in einer Ebene irgend drei Kreise \(M_{1}\), \(M_{2}\), \(M_{3}\), deren Mittelpuncte nicht in einer Geraden liegen, so haben je zwei derselben eine Linie der gleichen Potenzen; es seien \(N_{3}Q_{3}\), \(N_{2}Q_{2}\), \(N_{1}Q_{1}\) beziehlich die Linien der gleichen Potenzen der Kreise \(M_{1}\) und \(M_{2}\), \(M_{1}\) und \(M_{3}\), \(M_{2}\) und \(M_{3}\).

Denkt man sich den Punct \(\mathfrak{q}\), in welchem sich zwei der drei Linien der gleichen Potenzen, etwa die Linien \(N_{3}Q_{3}\) und \(N_{2}Q_{2}\), schneiden, so hat dieser Punct vermöge der Linie \(N_{3}Q_{3}\) zu den Kreisen \(M_{1}\) und \(M_{2}\), und vermöge der Linie \(N_{2}Q_{2}\) zu den Kreisen \(M_{1}\) und \(M_{3}\) gleiche Potenzen --- d. h., wenn der Punct \(\mathfrak{q}\) ausserhalb der Kreise liegt, so sind die durch denselben gehenden Tangenten der Kreise \(M_{1}\) und \(M_{2}\), sowie der Kreise \(M_{1}\) und \(M_{3}\), einander gleich, also Tangente \(\mathfrak{q}B_{1} = \mathfrak{q}B_{2}\) und \(\mathfrak{q}B_{1} = \mathfrak{q}B_{3}\), und wenn er innerhalb der Kreise liegt, so sind die durch denselben gehenden kleinsten Sehnen der Kreise \(M_{1}\) und \(M_{2}\), sowie der Kreise \(M_{1}\) und \(M_{3}\), einander gleich --- daher hat er auch zu den Kreisen \(M_{2}\) und \(M_{3}\) gleiche Potenzen (d. h. die durch ihn gehenden Tangenten oder kleinsten Sehnen dieser Kreise sind einander gleich, nämlich Tangente \(\mathfrak{q}B_{2} = \mathfrak{q}B_{3}\)), und folglich liegt er in der zu diesen Kreisen gehörenden dritten Ortslinie \(N_{1}Q_{1}\). Der Punct \(\mathfrak{q}\) heisst vermöge dieser Eigenschaft „\Sp{der Punct der gleichen Potenzen der drei Kreise}“.

Aus dieser Betrachtung ergeben sich folgende Sätze:

\(a\)) „\Sp{Die drei Linien der gleichen Potenzen \(N_{3}Q_{3}\), \(N_{2}Q_{2}\), \(N_{1}Q_{1}\), welche zu irgend drei Kreisen in einer Ebene, paarweise genommen, gehören, treffen allemal in irgend einem Puncte \(\mathfrak{q}\) zusammen, nämlich im Puncte der gleichen Potenzen aller drei Kreise.}“ Und insbesondere:

\(b\)) „\Sp{Wenn drei Kreise in einer Ebene einander schneiden, so treffen sich die drei Secanten (oder Sehnen), welche sie, paarweise genommen, gemein haben, allemal in irgend einem Puncte \(\mathfrak{q}\)} (\Go{or-I20-s15}{§ 15}).“

\NFolio{S1}{497}\(c\)) „\Sp{Wenn drei Kreise in einer Ebene einander berühren, so treffen sich die in den Berührungspuncten an sie gelegten Tangenten in irgend einem Puncte \(\mathfrak{q}\)}“.

Schneiden die drei Kreise einander in einem Puncte, so ist dieser offenbar zugleich der Punct ihrer gleichen Potenzen \(\mathfrak{q}\).

\Head{\SecKey{I20-s17}\HeadMark{I20-h2876}{B. Von der gemeinschaftlichen Potenz. § 17}B. Von der gemeinschaftlichen Potenz.\NL § 17.}
I. Zieht man aus einem der beiden Aehnlichkeitspuncte zweier Kreise \(M\), \(M_{1}\) (\Go{or-fig-I20.18}{Fig. 18}), etwa aus dem äusseren Aehnlichkeitspuncte \(A\), irgend eine die Kreise schneidende Gerade \(A\mathfrak{b}_{1}\), so sind von den vier Schnittpuncten zwei und zwei, nämlich \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), ähnlichliegende Puncte (\Go{or-I20-s12}{§ 12}, III). Die zwei Schnittpuncte des einen Kreises lassen sich aber mit denen des anderen noch in einer anderen Ordnung paarweise gruppiren, nämlich \(\mathfrak{a}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{a}_{1}\); jedes dieser zwei Paare soll vorläufig ein Paar \Sp{unähnlichliegender Puncte} heissen. Zieht man nun ferner durch denselben Aehnlichkeitspunct \(A\) irgend eine zweite die Kreise schneidende Gerade \(A\mathfrak{d}_{1}\), so liegen in ihr ebenfalls zwei Paare unähnlichliegender Puncte, nämlich \(\mathfrak{c}\) und \(\mathfrak{d}_{1}\), \(\mathfrak{d}\) und \(\mathfrak{c}_{1}\), und es kann leicht gezeigt werden, dass jedes dieser Punctepaare mit jedem Paar unähnlichliegender Puncte der ersten Geraden in irgend einem Kreise liegt, also dass sowohl die vier Puncte \(\mathfrak{a}\), \(\mathfrak{b}_{1}\) und \(\mathfrak{c}\), \(\mathfrak{d}_{1}\), als \(\mathfrak{a}\), \(\mathfrak{b}_{1}\) und \(\mathfrak{d}\), \(\mathfrak{c}_{1}\), als \(\mathfrak{b}\), \(\mathfrak{a}_{1}\) und \(\mathfrak{c}\), \(\mathfrak{d}_{1}\), als \(\mathfrak{b}\), \(\mathfrak{a}_{1}\) und \(\mathfrak{d}\), \(\mathfrak{c}_{1}\) in irgend einem Kreise liegen; nämlich, wie folgt:

\Figs{\OneFig{I20.18}{18}}
Man ziehe z. B. die Sehnen \(\mathfrak{ac}\), \(\mathfrak{bd}\), \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), so sind \(\mathfrak{ac}\) und \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), als entsprechende oder ähnlichliegende Gerade, parallel (\Go{or-I20-s11}{§ 11}, I und \Go{or-I20-s12}{§ 12}, III), daher müssen die Winkel der zwei Vierecke \(\mathfrak{abdc}\) und \(\mathfrak{a}_{1}\mathfrak{bdc}_{1}\) paarweise gleich sein, und daher muss, da das erstere einem Kreise \(M\) eingeschrieben ist, auch das andere einem Kreise eingeschrieben sein, d. h., die vier Puncte \(\mathfrak{a}_{1}\), \(\mathfrak{b}\), \(\mathfrak{d}\), \(\mathfrak{c}_{1}\) müssen in irgend einem und demselben Kreise liegen. Ebenso folgt, da die Sehnen \(\mathfrak{bc}\) und \(\mathfrak{b}_{1}\mathfrak{c}_{1}\) als ähnlichliegende Gerade parallel sind, dass das Viereck \(\mathfrak{adc}_{1}\mathfrak{b}_{1}\) einem Kreise eingeschrieben ist; u. s. w.

Da die vier Puncte \(\mathfrak{b}\), \(\mathfrak{d}\), \(\mathfrak{a}_{1}\), \(\mathfrak{c}_{1}\) in einem Kreise liegen, so ist in Rücksicht auf die Secanten \(A\mathfrak{b}\), \(A\mathfrak{c}_{1}\), zufolge eines bekannten Satzes (der Potenz des Punctes \(A\) in Bezug auf den Kreis \(\mathfrak{ba}_{1}\mathfrak{dc}_{1}\), siehe die vorher (\Go{or-I20-s15}{§ 15}) erwähnte Abhandl. § I, \Go{or-I20-s2}{No. 2})\Fn{Cf. \Go{or-f-S1-22}{S. 22} dieser Ausgabe.}:
\[A\mathfrak{b} . A\mathfrak{a}_{1} = A\mathfrak{d} . A\mathfrak{c}_{1};\]
ebenso folgt, da \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{c}_{1}\), \(\mathfrak{b}_{1}\) in einem Kreise liegen:
\[A\mathfrak{a} . A\mathfrak{b}_{1} = A\mathfrak{d} . A\mathfrak{c}_{1};\] \NFolio{S1}{498}und aus ähnlichen Gründen folgt:
\[A\mathfrak{a} . A\mathfrak{b}_{1} = A\mathfrak{c} . A\mathfrak{d}_{1}\]
und
\[A\mathfrak{b} . A\mathfrak{a}_{1} = A\mathfrak{c} . A\mathfrak{d}_{1};\]
und folglich zusammengefasst:
\[A\mathfrak{a} . A\mathfrak{b}_{1} = A\mathfrak{b} . A\mathfrak{a}_{1} = A\mathfrak{c} . A\mathfrak{d}_{1} = A\mathfrak{d} . A\mathfrak{c}_{1}.\]

Da diese Gleichungen immer stattfinden, welche Richtung die schneidenden Geraden \(A\mathfrak{b}_{1}\), \(A\mathfrak{d}_{1}\) haben mögen, also immer stattfinden, während man z. B. den Strahl \(A\mathfrak{b}_{1}\) um den festen Aehnlichkeitspunct \(A\) herumbewegt, und da Aehnliches in Bezug auf den inneren Aehnlichkeitspunct \(I\) stattfindet, so hat man den folgenden Satz:

„\Sp{Zieht man aus einem der beiden Aehnlichkeitspuncte irgend zweier Kreise \(M\), \(M_{1}\) beliebige die Kreise schneidende Strahlen, so liegen je zwei Paar unähnlichliegender Schnittpuncte, welche irgend zwei verschiedenen Strahlen angehören, allemal in irgend einem Kreis;}“ und ferner: „\Sp{das Rechteck unter den Abständen je zweier unähnlichliegenden Puncte vom jedesmaligen Aehnlichkeitspunct ist von beständigem Inhalt, d. h. für alle Strahlen oder für alle Punctepaare hat dieses Rechteck einen und denselben bestimmten Inhalt.}“

Dieser constante Inhalt aller Rechtecke wird „\Sp{die gemeinschaftliche Potenz}“ der Kreise \(M\), \(M_{1}\) in Bezug auf den jedesmaligen Aehnlichkeitspunct genannt, und zwar „\Sp{äussere}“ oder „\Sp{innere}“ gemeinschaftliche Potenz, je nachdem dieser Aehnlichkeitspunct der äussere \(A\) oder der innere \(I\) ist; und ferner werden je zwei unähnlichliegende Puncte, durch welche ein Rechteck bestimmt wird, wie etwa \(\mathfrak{a}\) und \(\mathfrak{b}_{1}\), „\Sp{potenzhaltende}“ Puncte genannt. (Zwei potenzhaltende Puncte brauchen jedoch nicht in den gegebenen Kreisen selbst zu liegen, sondern nur in einem Strahl und zwar so, dass das Rechteck unter ihren Abständen vom Aehnlichkeitspuncte den bestimmten constanten Inhalt hat, und dass sie auf \Sp{einerlei} oder auf \Sp{entgegengesetzten} Seiten des Aehnlichkeitspunctes liegen, je nachdem dieser \(A\) oder \(I\) ist.)

II. Zum Behufe später folgender Aufgaben ist es wichtig, hierbei noch auf folgende Umstände aufmerksam zu machen.

Da nämlich die vier Puncte \(\mathfrak{b}\), \(\mathfrak{a}_{1}\), \(\mathfrak{d}\), \(\mathfrak{c}_{1}\) in einem Kreise liegen, so müssen die Sehnen \(\mathfrak{bd}\) und \(\mathfrak{a}_{1}\mathfrak{c}_{1}\) als gemeinschaftliche Sehnen dieses Kreises und der gegebenen Kreise \(M\) und \(M_{1}\) einander in irgend einem Puncte \(\mathfrak{q}\) der gemeinschaftlichen Sehne \(\mathfrak{rs}\) der letzteren Kreise schneiden (\Go{or-I20-s16}{§ 16}, \(b\)). Aus ähnlichen Gründen müssen die Sehnen (oder Secanten) \(\mathfrak{ac}\) und \(\mathfrak{b}_{1}\mathfrak{d}_{1}\), \(\mathfrak{ad}\) und \(\mathfrak{b}_{1}\mathfrak{c}_{1}\), \(\mathfrak{bc}\) und \(\mathfrak{a}_{1}\mathfrak{d}_{1}\) einander auf der gemeinschaftlichen Sehne (oder Secante) \(\mathfrak{rs}\) der gegebenen Kreise \(M\), \(M_{1}\) schneiden. Entsprechendes findet in Rücksicht auf den inneren Aehnlichkeitspunct \(I\) statt. Also:

\NFolio{S1}{499}„\Sp{Durch je zwei Paar potenzhaltender Puncte, welche in den Kreisen selbst} (aber nicht in einem und demselben Strahle) \Sp{liegen, werden in diesen Kreisen allemal zwei solche Sehnen (oder Secanten) bestimmt, welche einander in irgend einem Puncte ihrer gemeinschaftlichen Secante \(\mathfrak{rs}\) schneiden.}“

\ShortRule
\Head{\SecKey{I20-s18}\HeadMark{I20-h2887}{Drittes Kapitel. Lösung aller geometrischen Aufgaben mittelst des Lineals, wenn ein fester Kreis gegeben ist. § 18}Drittes Kapitel.\NL Lösung aller geometrischen Aufgaben mittelst des Lineals, wenn ein fester Kreis gegeben ist.\NL § 18.}
I. Durch die in den beiden vorhergehenden Kapiteln enthaltenen Betrachtungen über Eigenschaften der Figuren sind wir nun in Stand gesetzt, dem eigentlichen Zwecke dieser Schrift, nämlich der Forderung: „\Sp{alle geometrischen Aufgaben nur mittelst des Lineals zu lösen, wenn in der Ebene irgend ein fester Kreis gegeben ist}“, zu genügen. Und zwar kommt es hierbei, wie schon Eingangs bemerkt worden (\Go{or-I20-s1}{§ 1}), hauptsächlich nur auf die Lösung der nachstehenden acht Aufgaben an. Die Beweisgründe, auf welchen die Richtigkeit der zur Lösung dieser Aufgaben angewendeten Constructionen beruht, werde ich, wenn sie in vorhergehenden Sätzen enthalten sind, kurz andeuten, wenn sie aber in leichten, allgemein bekannten Elementarsätzen bestehen, mit Stillschweigen übergehen.

II. Nehmen wir also an, es sei in der Ebene irgend ein gezeichnet vorliegender Kreis, so wie dessen Mittelpunct, welcher fortan durch \(M\) bezeichnet werden soll, gegeben, und es sei nur der Gebrauch des Lineals, um zwischen gegebenen Puncten gerade Linien zu ziehen, gestattet; dabei sei man jedoch berechtigt, die gegenseitigen Durchschnittspuncte des Hülfskreises \(M\) und beliebiger Gerader als unmittelbar gegeben anzusehen, so lassen sich die in Rede stehenden Aufgaben, wie folgt, lösen.

\Head{\HeadMark{I20-h2890}{Erste Aufgabe}Erste Aufgabe.}
„\Sp{Mit irgend einer gegebenen Geraden, durch jeden beliebigen Punct eine Parallele zu ziehen.}“

\(a\)) \Sp{Wenn die gegebene Gerade durch den Mittelpunct des Hülfskreises geht, wie etwa \(aMb\)} (\Go{or-fig-I20.19}{Fig. 19}). --- In diesem Falle hat man in der Geraden unmittelbar drei Puncte, nämlich die zwei Puncte \(a\) und \(b\), in welchen sie den Kreis schneidet, und den Mittelpunct \(M\) des letzteren, wovon der eine, nämlich \(M\), in der Mitte zwischen den zwei \NFolio{S1}{500}übrigen liegt, so dass durch deren Hülfe sofort nach (\Go{or-I20-s6}{§ 6}, I) durch jeden beliebigen Punct mit \(ab\) eine Parallele gezogen werden kann.

\Figs{\OneFig{I20.19}{19}}
\(b\)) \Sp{Wenn die gegebene Gerade den Hülfskreis schneidet, aber nicht durch seinen Mittelpunct geht, wie etwa \(cd\).} --- Ziehe aus den Schnittpuncten \(c\), \(d\) durch den Mittelpunct \(M\) des Kreises die Durchmesser \(cMc_{1}\), \(dMd_{1}\), so bestimmen deren andere Endpuncte \(c_{1}\), \(d_{1}\) eine Sehne \(c_{1}d_{1}\), welche mit der gegebenen \(cd\) parallel ist, und durch deren Hülfe also sofort der Aufgabe genügt werden kann (\Go{or-I20-s6}{§ 6}, III).

\(c\)) \Sp{Wenn die gegebene Gerade beliebige Lage hat, wie etwa die Gerade \(ef\).} --- 1. Ziehe aus einem willkürlichen Puncte der gegebenen Geraden, etwa aus \(g\), den Durchmesser \(abg\), lege durch einen beliebigen Punct \(c\) der Kreislinie die Sehne \(cde\) mit \(ab\) parallel (\(a\)), ziehe sofort die Durchmesser \(cMc_{1}\), \(dMd_{1}\) und durch ihre Endpuncte \(c_{1}\), \(d_{1}\) die Gerade \(d_{1}c_{1}f\), so hat man in der gegebenen Geraden drei Puncte \(e\), \(g\), \(f\), wovon offenbar der eine, \(g\), gleich weit von den zwei übrigen entfernt ist, so dass man sofort durch jeden beliebigen Punct mit dieser Geraden eine Parallele ziehen kann (\Go{or-I20-s6}{§ 6}, I). --- Oder 2. Ziehe aus zwei beliebigen Puncten \(h\), \(i\) der gegebenen Geraden die Durchmesser \(hc_{1}c\), \(idd_{1}\) und durch deren Endpuncte die parallelen Sehnen \(cde\), \(d_{1}c_{1}f\), die der Geraden in den Puncten \(e\), \(f\) begegnen; aus diesen Puncten ziehe ferner die Durchmesser \(eMe_{1}\), \(fMf_{1}\), welche jene Sehnen in \(e_{1}\), \(f_{1}\) schneiden, so wird die Gerade \(e_{1}f_{1}\) der gegebenen Geraden \(ef\) parallel sein, und man kann sofort durch jeden beliebigen Punct mit der letzteren eine Parallele legen (\Go{or-I20-s6}{§ 6}, III).

\Sp{Anmerkung.} 1) Der dritte Fall (\(c\)) ist allgemein, er umfasst auch die beiden vorhergehenden Fälle, so wie auch den besonderen Fall, wo die gegebene Gerade den Kreis berührt.

2) Sollten mit mehreren gegebenen Geraden durch gegebene Puncte Parallele gezogen werden, so würde man am zweckmässigsten verfahren, wenn man irgend einen Durchmesser \(ab\) und sofort zwei gleichweit von ihm abstehende und mit ihm parallele Sehnen \(cd\), \(c_{1}d_{1}\) zöge, weil alsdann diese drei Parallelen offenbar in jeder Geraden (mit welcher sie nicht etwa zufällig parallel wären) drei Puncte, wie etwa \(e\), \(g\) und \(f\), bestimmten, wovon der eine, \(g\), in der Mitte zwischen den zwei übrigen läge.

\Head{\HeadMark{I20-h2897}{Zweite Aufgabe}Zweite Aufgabe.}
„\Sp{Wenn in einer Geraden irgend eine begrenzte Strecke gegeben ist, so soll man a) eine andere Strecke finden, welche ein gegebenes Vielfaches von jener ist; oder b) die gegebene Strecke in irgend eine gegebene Anzahl gleicher Theile theilen; oder endlich c) eine andere Strecke finden, welche zu der gegebenen irgend ein gegebenes rationales Verhältniss hat.}“

\NFolio{S1}{501}Man ziehe mit der gegebenen Geraden irgend eine Parallele (erste Aufgabe), so kann sofort die vorgelegte Aufgabe nach Anleitung von \Go{or-I20-s6}{§ 6}, IV gelöst werden.

\Head{\HeadMark{I20-h2900}{Dritte Aufgabe}Dritte Aufgabe.}
„\Sp{Auf eine gegebene Gerade durch irgend einen gegebenen Punct eine andere Gerade rechtwinklig zu ziehen.}“

\Head{\HeadMark{I20-h2902}{A. Mittelst Paralleler}A. Mittelst Paralleler.}
a. \Sp{Wenn die gegebene Gerade irgend ein Durchmesser des Hülfskreises ist, wie etwa \(ab\)} (\Go{or-fig-I20.19}{Fig. 19}). --- Man ziehe irgend eine mit dem gegebenen Durchmesser \(ab\) parallele Sehne \(cd\) (\Go{or-I20-s6}{§ 6}, I), ziehe sodann den Durchmesser \(dMd_{1}\) und ferner die Sehne \(cd_{1}\), so wird diese zu dem gegebenen Durchmesser \(ab\) rechtwinklig sein und von ihm im Puncte \(k\) gehälftet werden; man hat daher nur nöthig, durch den gegebenen Punct mit der Sehne \(ckd_{1}\) eine Parallele zu ziehen (\Go{or-I20-s6}{§ 6}, I), um sofort der Aufgabe zu genügen.

Um insbesondere denjenigen Durchmesser zu finden, welcher auf dem gegebenen \(ab\) senkrecht steht, denke man sich die Geraden \(ac\), \(bd\) gezogen (nachdem man zuvor \(cd\) mit \(ab\) parallel gelegt hat), lege durch ihren Durchschnittspunct und durch den Mittelpunct \(M\) eine Gerade, so ist diese der verlangte Durchmesser; ebenso schneiden sich die Geraden \(ad_{1}\), \(bc_{1}\) auf dem gesuchten Durchmesser.

b. \Sp{Wenn die gegebene Gerade den Hülfskreis schneidet, wie etwa \(cd\).} --- Ziehe die Durchmesser \(cc_{1}\), \(dd_{1}\) und sodann die Sehnen \(cd_{1}\), \(dc_{1}\), so werden diese letzteren zu der gegebenen Geraden \(cd\) rechtwinklig und mithin unter sich parallel sein; daher wird der Aufgabe genügt, wenn man durch den jedesmaligen gegebenen Punct mit jenen Sehnen eine Parallele zieht (\Go{or-I20-s6}{§ 6}, III).

c. \Sp{Wenn die gegebene Gerade den Hülfskreis nicht schneidet, wie etwa \(ef\).} --- Ziehe irgend eine Sehne der gegebenen Geraden \(ef\) parallel (1. Aufg.), es sei etwa \(dc_{1}\) eine solche Sehne, sodann ziehe die Durchmesser \(dd_{1}\), \(c_{1}c\) und dann weiter die Sehnen \(cd\), \(d_{1}c_{1}\), so sind diese zu der Sehne \(dc_{1}\) und mithin auch zu der gegebenen Geraden \(ef\) senkrecht, also unter sich parallel, und daher wird der Aufgabe sofort genügt, wenn man durch den gegebenen Punct mit den Sehnen \(cd\), \(d_{1}c_{1}\) eine Parallele zieht (\Go{or-I20-s6}{§ 6}, III).

Der gegebene Punct kann, wie leicht zu sehen, in allen drei Fällen (a), (b), (c) liegen, wo man will, in der gegebenen Geraden selbst, oder ausserhalb derselben.

\Head{\HeadMark{I20-h2908}{B. Mittelst harmonischer Eigenschaften}B. Mittelst harmonischer Eigenschaften.}
a. \Sp{Wenn die gegebene Gerade Durchmesser des Hülfskreises ist, wie etwa \(ab\)} (\Go{or-fig-I20.20}{Fig. 20}). --- \(\alpha\). Der gegebene Punct liege ausserhalb \NFolio{S1}{502}des Hülfskreises, wie etwa \(p\). Ziehe durch den Punct \(p\) und durch die Endpuncte des Durchmessers \(ab\) die Geraden \(pa\), \(pb\), die den Kreis zum zweiten Mal in \(c\), \(d\) schneiden, und ziehe die Geraden \(ad\), \(cb\), die sich in irgend einem Puncte \(p_{1}\) schneiden, so wird die Gerade \(pp_{1}\) die verlangte sein. Denn da \(acb\) und \(adb\) rechte Winkel sind, so sind \(p_{1}c\) und \(pd\), in Hinsicht des Dreiecks \(pap_{1}\), zwei aus den Ecken auf die Gegenseiten gefällte Lothe, und daher muss \(ab\) das aus der dritten Ecke auf die Gegenseite gefällte Loth sein, weil alle drei Lothe sich in einem und demselben Puncte \(b\) schneiden müssen. Der Beweis folgt auch aus harmonischen Eigenschaften, zu welchem Ende man nur noch die Gerade \(csd\) ziehen muss (\Go{or-I20-s10}{§ 10}). Liegt insbesondere der gegebene Punct in dem gegebenen Durchmesser, wie etwa \(r\), so ziehe man durch ihn irgend eine den Kreis schneidende Gerade \(ref\), ziehe weiter die Geraden \(ae\) und \(bf\), \(af\) und \(be\), die sich in den Puncten \(q\), \(q_{1}\) schneiden, lege durch diese die Gerade \(qq_{1}\), die den gegebenen Durchmesser \(ab\) in \(s\) trifft, lege durch diesen Punct \(s\) eine beliebige Secante \(csd\), ziehe sofort die Geraden \(ac\) und \(db\), \(ad\) und \(cb\), die sich in \(p\), \(p_{1}\) schneiden, und ziehe endlich die Gerade \(pp_{1}\), so wird diese der Aufgabe genügen. Die Richtigkeit dieser Construction folgt aus \Go{or-I20-s10}{§ 10}, III und IV; nämlich es ist zu bemerken, dass \(sqq_{1}\) die Harmonische des Punctes \(r\) und \(prp_{1}\) die Harmonische des Punctes \(s\) ist u. s. w. --- \(\beta\). Der gegebene Punct liege innerhalb des Hülfskreises, wie etwa \(q\). Man ziehe die Geraden \(aq\), \(bq\), die den Kreis in \(e\), \(f\) schneiden, ziehe weiter die Geraden \(af\), \(be\), die sich in \(q_{1}\) schneiden, so ist \(qq_{1}\) die verlangte Gerade. Ist \(s\) der gegebene Punct, so ziehe man durch ihn eine beliebige Sehne \(csd\) und sodann die Geraden \(ac\) und \(db\), \(ad\) und \(cb\), die sich in \(p\), \(p_{1}\) schneiden, ziehe ferner die Gerade \(pp_{1}\), die den Durchmesser \(ab\) in \(r\) trifft, lege durch diesen Punct eine beliebige Secante \(ref\) und ziehe weiter die Geraden \(ae\) und \(bf\), \(af\) und \(be\), die sich in \(q\), \(q_{1}\) schneiden, so wird die Gerade \(qq_{1}\) der Forderung genügen, d. h. sie wird in dem gegebenen Puncte \(s\) auf dem gegebenen Durchmesser \(ab\) senkrecht stehen. Alles beruht auf ähnlichen Gründen, wie vorhin (\(\alpha\)).

\Figs{\OneFig{I20.20}{20}}
b. \Sp{Wenn die gegebene Gerade beliebige Lage hat, z. B. sie sei \(pp_{1}\) (oder \(qq_{1}\)).} --- Man suche ihren harmonischen Pol \(s\) (oder \(r\)) in Bezug auf den Hülfskreis (\Go{or-I20-s10}{§ 10}, IV), ziehe den durch denselben gehenden Durchmesser \(Ms\) (oder \(Mr\)), so steht dieser auf der gegebenen Geraden \(pp_{1}\) (oder \(qq_{1}\)) im Puncte \(r\) (oder \(s\)) senkrecht; man suche weiter zu diesem Puncte \(r\) die Harmonische \(xy\), ziehe sofort \(yMz\) und ferner \(az\), \(bx\), die sich in \(v\) schneiden, so wird der Durchmesser \(vM\) der gegebenen Geraden \(pp_{1}\) (oder \(qq_{1}\)) parallel sein, und man hat sofort nur auf ihn aus dem gegebenen Punct ein Loth zu fällen, nach (a), um der Aufgabe zu genügen. Für die Gerade \(qq_{1}\) ist die Lösung etwas einfacher, wie man leicht bemerken wird.

\NFolio{S1}{503}\Head{\HeadMark{I20-h2911}{Vierte Aufgabe}Vierte Aufgabe.}
„\Sp{Durch einen gegebenen Punct eine Gerade zu ziehen, die mit einer gegebenen Geraden einen Winkel einschliesst, welcher einem gegebenen Winkel gleich ist.}“

Es sei \(AmC\) (\Go{or-fig-I20.21}{Fig. 21}) der gegebene Winkel, \(EF\) die gegebene Gerade und etwa \(p\) der gegebene Punct. --- Man ziehe die Durchmesser \(ab\), \(cd\) den Schenkeln des Winkels parallel (1. Aufg.), so dass Winkel \(aMc = AmC\), und ferner den Durchmesser \(ef\) der gegebenen Geraden \(EF\) parallel; sodann ziehe man weiter die Sehne \(ce\) und durch \(a\) die Sehne \(ag\) mit ihr parallel, und ferner den Durchmesser \(gh\), so ist Bogen \(ac = ge\), und mithin Winkel \(gMe = aMc = AmC\); daher ziehe man endlich durch den gegebenen Punct \(p\) mit dem Durchmesser \(gMh\) eine Parallele \(pq\) (\Go{or-I20-s6}{§ 6}, I), so wird \(pqE\) (\(= gMe = AmC\)) der verlangte Winkel sein. Zöge man die Sehne \(ae\), statt \(ce\), un\(\mathfrak{d}\Sic{108}\) durch \(c\) mit ihr eine parallele Sehne u. s. w., so würde man den anderen Winkel erhalten, welcher ebenfalls der Aufgabe genügt, und welcher nach \(F\) hin, statt nach \(E\) hin, gekehrt wäre.

\Figs{\OneFig{I20.21}{21}}
Ebenso wird die Aufgabe gelöst, wenn insbesondere der gegebene Punct in der gegebenen Geraden \(EF\) selbst liegt, wie etwa \(q\), d. h. wenn die gewöhnliche Aufgabe gestellt wird: „An eine gegebene Gerade \(EF\), in einem gegebenen Punct \(q\), einen Winkel anzulegen, welcher einem der Grösse und Lage nach gegebenen Winkel \(AmC\) gleich ist.“

\Head{\HeadMark{I20-h2915}{Fünfte Aufgabe}Fünfte Aufgabe.}
„\Sp{Einen gegebenen Winkel a) zu hälften, oder b) beliebig oft zu vervielfachen.}“

\Sp{Fall a.} Es sei \(AmC\) (\Go{or-fig-I20.21}{Fig. 21}) der gegebene Winkel. --- Ziehe die Durchmesser \(ab\), \(cd\) den Schenkeln \(mA\), \(mC\) des Winkels parallel, so dass Winkel \(aMc = AmC\) ist; ziehe sofort die Sehne \(ad\) (oder \(cb\)) und durch den Scheitel des gegebenen Winkels die Gerade \(mn\) mit \(ad\) (oder \(cb\)) parallel, so wird \(mn\) den Winkel \(AmC\) hälften.

\Sp{Fall b.} Dieser Fall kann durch Hülfe der dritten Aufgabe nach Anleitung von \Go{or-I20-s9}{§ 9} erledigt werden. Hier liesse er sich übrigens noch auf andere Weise bewerkstelligen, dessen ich mich aber enthebe, weil er mir nicht als sehr wesentlich erscheint.

\Head{\HeadMark{I20-h2919}{Sechste Aufgabe}Sechste Aufgabe.}
„\Sp{An einen gegebenen Punct eine Gerade zu legen, welche einer der Grösse und Lage nach gegebenen Geraden gleich ist.}“

Es sei \(M_{1}a_{1}\) (\Go{or-fig-I20.22}{Fig. 22}) die gegebene Gerade und etwa \(M_{2}\) der gegebene Punct. Sollen viele Gerade zugleich an den Punct \(M_{2}\) gelegt werden, die der gegebenen Strecke \(M_{1}a_{1}\) gleich sind, so scheint das folgende Verfahren am zweckmässigsten zu sein. Zum leichteren Verständniss \NFolio{S1}{504}ist jedoch zuvörderst noch zu bemerken, dass die Endpuncte aller Geraden, welche der Aufgabe genügen, offenbar in einem Kreise \(M_{2}\) liegen, dessen Halbmesser der gegebenen Strecke \(M_{1}a_{1}\) gleich ist. Dieses leitet daher darauf, den Punct \(M_{2}\) und den einen Endpunct der gegebenen Geraden, etwa \(M_{1}\), als Mittelpuncte zweier gleichen Kreise anzusehen, deren Radien nämlich der gegebenen Strecke \(M_{1}a_{1}\) gleich sind, um sodann durch die gegenseitige Beziehung der drei Kreise \(M\), \(M_{1}\), \(M_{2}\), und zwar namentlich durch ihre Aehnlichkeitspuncte, die Mittel zu finden, durch deren Hülfe der vorgelegten Aufgabe genügt werden kann. Zu diesem Endzweck stelle man sich unter \(A_{2}\) und \(I_{2}\), \(A_{1}\) und \(I_{1}\), \(A\) und \(I\) beziehlich die Aehnlichkeitspuncte der Kreispaare \(M\) und \(M_{1}\), \(M\) und \(M_{2}\), \(M_{1}\) und \(M_{2}\) vor. Da die Kreise \(M_{1}\), \(M_{2}\) gleich sind, so liegt ihr innerer Aehnlichkeitspunct \(I\) in der Mitte zwischen ihren Mittelpuncten \(M_{1}\), \(M_{2}\), und ihr äusserer Aehnlichkeitspunct \(A\) ist unendlich entfernt (\Go{or-I20-s12}{§ 12}, I, 7); es müssen daher die Aehnlichkeitsstrahlen \(A_{1}A_{2}[A]\), \(I_{2}I_{1}[A]\) mit der Axe \(M_{1}M_{2}\) parallel sein (\Go{or-I20-s13}{§ 13}, I, 4). Hiernach kann die vorgelegte Aufgabe, wie folgt, gelöst werden:

\Figs{\OneFig{I20.22}{22}}
Man ziehe die Geraden \(MM_{1}\), \(MM_{2}\) und \(M_{1}M_{2}\); ziehe ferner den Durchmesser \(ab\) parallel der gegebenen Geraden \(M_{1}a_{1}\) und sodann die Geraden \(a_{1}a\), \(a_{1}b\), welche \(M_{1}M\) in \(A_{2}\), \(I_{2}\) schneiden; hierauf ziehe man weiter durch den Punct \(A_{2}\) mit \(M_{2}M_{1}\) parallel die Gerade \(A_{2}A_{1}\), die \(M_{2}M\) in \(A_{1}\) begegnet, und ziehe ferner die Gerade \(A_{1}I_{2}\), welche \(M_{1}M_{2}\) in \(I\) trifft, und endlich die Gerade \(IA_{2}\), welche \(MM_{2}\) in \(I_{1}\) schneidet\Fn{Um die Puncte \(A_{1}\), \(I_{1}\) zu finden, kann man auch zufolge der obigen Vorbereitung statt durch \(A_{2}\) die Gerade \(A_{2}A_{1}\), durch \(I_{2}\) die Gerade \(I_{2}I_{1}\) mit \(M_{2}M_{1}\) parallel ziehen, wo man sofort durch die Gerade \(A_{2}I_{1}\) den Punct \(I\) und durch die Gerade \(II_{2}\) den Punct \(A_{1}\) erhält; oder man kann drittens zuerst die Mitte \(I\) der Geraden \(M_{1}M_{2}\) suchen (2. Aufg.) und dann mittelst der Geraden \(II_{2}\), \(IA_{2}\) die Puncte \(A_{1}\), \(I_{1}\) finden.}, so sind alsdann die Puncte \(A_{1}\), \(I_{1}\) die Aehnlichkeitspuncte zweier Kreise \(M\), \(M_{2}\), wovon der letztere die gegebene Strecke \(M_{1}a_{1}\) zum Halbmesser hat.

Nach diesen Vorbereitungen ist es nun leicht, an den Punct \(M_{2}\) so viele Gerade anzutragen, als man will, die der gegebenen Strecke \(M_{1}a_{1}\) gleich sind. Denn zieht man im Hülfskreise irgend einen Durchmesser, wie z. B. \(ab\) (welcher aber nicht mit \(M_{1}a_{1}\) parallel zu sein braucht), verbindet seine Endpuncte \(a\), \(b\) mit den Puncten \(A_{1}\), \(I_{1}\) durch Gerade \(A_{1}a\) und \(bI_{1}\), \(A_{1}b\) und \(aI_{1}\), so schneiden sich diese in zwei Puncten \(a_{2}\), \(b_{2}\), wovon jeder um die gegebene Länge \(M_{1}a_{1}\) von dem gegebenen Puncte \(M_{2}\) absteht, und zwar liegen diese drei Puncte \(a_{2}\), \(M_{2}\), \(b_{2}\) in einer Geraden (\Go{or-I20-s12}{§ 12}, III).

Ist aber die Richtung der anzutragenden Geraden gegeben, ist z. B. eine durch \(M_{2}\) gehende Gerade gegeben, in welcher sie liegen soll, oder \NFolio{S1}{505}ist irgend eine Gerade gegeben, welcher sie parallel sein soll, so muss man zuerst den mit dieser Geraden parallelen Durchmesser des Hülfskreises \(M\) ziehen (1. Aufg.) und sodann ebenso verfahren wie vorhin.

\Head{\HeadMark{I20-h2925}{Siebente Aufgabe}Siebente Aufgabe.}
„\Sp{Die gegenseitigen Durchschnittspuncte einer gegebenen Geraden und eines der Grösse und Lage nach gegebenen Kreises (welcher aber nicht gezeichnet vorliegt) zu finden.}“

Es sei \(G_{1}\) (\Go{or-fig-I20.23}{Fig. 23}) die gegebene Gerade, \(M_{1}\) der Mittelpunct und etwa \(M_{1}a_{1}\) der Radius des gegebenen Kreises.

\Figs{\OneFig{I20.23}{23}}
Die vorgelegte Aufgabe kann dadurch gelöst werden, dass man die Aehnlichkeitspuncte \(A\), \(I\) der zwei Kreise \(M\), \(M_{1}\) construirt und sodann diejenige Gerade \(G\) sucht, welche zu dem Hülfskreise \(M\), in Ansehung des einen oder anderen Aehnlichkeitspunctes, ähnliche Lage hat wie die gegebene Gerade \(G_{1}\) zu dem Kreise \(M_{1}\); denn alsdann müssen die Durchschnittspuncte \(g\), \(h\) der ersteren (\(G\) und \(M\)) den Durchschnittspuncten \(g_{1}\), \(h_{1}\) der letzteren (\(G_{1}\) und \(M_{1}\)) entsprechen oder mit ihnen ähnlichliegende Puncte sein, so dass diese (\(g_{1}\), \(h_{1}\)) mittelst jener (\(g\), \(h\)) sofort gefunden werden. Dieses alles geschieht aber, wie folgt:

Man ziehe den Durchmesser \(ab\) mit dem gegebenen Radius \(M_{1}a_{1}\) parallel, ziehe ferner die Axe \(MM_{1}\) nebst den Geraden \(a_{1}a\), \(a_{1}b\), welche die Axe in den Aehnlichkeitspuncten \(A\), \(I\) schneiden (\Go{or-I20-s12}{§ 12}, I). Man verlängere den Radius \(a_{1}M_{1}\), bis er die gegebene Gerade \(G_{1}\) in \(c_{1}\) trifft, und ziehe sodann den Strahl \(Ac_{1}\), der dem Durchmesser \(ab\) in \(c\) begegnet, so sind \(c\) und \(c_{1}\) zwei ähnlichliegende Puncte, in Bezug auf den äusseren Aehnlichkeitspunct \(A\) (weil \(aM\), \(a_{1}M_{1}\) ähnlichliegende Gerade sind (\Go{or-I20-s11}{§ 11})). Nun ziehe man ferner im Hülfskreise einen beliebigen Durchmesser \(de\), lege die Geraden \(Ae\), \(dI\), die sich in \(e_{1}\) schneiden (oder die Geraden \(Ad\), \(eI\), die sich in \(d_{1}\) schneiden), ziehe den Durchmesser \(e_{1}M_{1}\) (oder \(d_{1}M_{1}\)), der jenem \(de\) entspricht, also mit ihm parallel ist, und der die Gerade \(G_{1}\) in \(f_{1}\) schneidet, und ziehe endlich den Strahl \(Af_{1}\), welcher dem Durchmesser \(de\) in \(f\) begegnet, so sind \(f\) und \(f_{1}\) ebenfalls ähnlichliegende Puncte in Bezug auf den Aehnlichkeitspunct \(A\). Daher sind die Geraden \(ef\), \(e_{1}f_{1}\)\Sic{109} oder \(G\), \(G_{1}\), in Bezug auf den Aehnlichkeitspunct \(A\), ähnlichliegend (\Go{or-I20-s11}{§ 11}, I), und ebenso die Puncte \(g\) und \(g_{1}\), \(h\) und \(h_{1}\), in welchen sie die zugehörigen Kreise \(M\), \(M_{1}\) schneiden. Man ziehe demnach weiter die Gerade \(cf\), die den Kreis \(M\) in \(g\), \(h\) schneidet, und sodann die Strahlen \(Ag\), \(Ah\), so treffen diese die gegebene Gerade \(G_{1}\) in den in der Aufgabe verlangten Puncten \(g_{1}\), \(h_{1}\).

\Sp{Anmerkung.} 1. In Hinsicht der gegenseitigen Lage des Kreises \(M\) und der Geraden \(G\) sind drei Fälle möglich, nämlich entweder 1) schneiden sie sich in zwei Puncten, oder 2) sie berühren sich in einem Puncte, \NFolio{S1}{506}oder 3) sie treffen einander gar nicht; in jedem dieser drei Fälle findet dann offenbar in Hinsicht der gegenseitigen Lage des gegebenen Kreises \(M_{1}\) und der gegebenen Geraden \(G_{1}\) ein Gleiches statt.

2. Wäre der Radius \(M_{1}a_{1}\) zufällig mit der gegebenen Geraden \(G_{1}\) parallel, so würde der Punct \(c_{1}\) unendlich entfernt liegen, und alsdann wäre es bequemer, statt seiner irgend einen anderen Punct in der Construction zu gebrauchen, der nämlich auf dieselbe Weise, wie der Punct \(f_{1}\) hervorgebracht und benutzt würde. Bei Anwendungen auf dem Felde würde zur Bequemlichkeit auch schon in dem Falle ein anderer Punct zu Hülfe genommen werden, wenn nur der Punct \(c_{1}\) sehr entfernt läge, d. h. schon wenn die Geraden \(a_{1}M_{1}\) und \(G_{1}\) einen sehr spitzen Winkel bildeten.

3. So wie man durch Hülfe des äusseren Aehnlichkeitspunctes \(A\) die zur Lösung der Aufgabe nöthige Gerade \(G\), oder Sehne \(gh\), construirt hat, ebenso kann man mittelst des inneren Aehnlichkeitspunctes \(I\) eine Gerade \(H\) hervorbringen, die in Bezug auf denselben der gegebenen Geraden \(G_{1}\) entspricht, und wo man alsdann mittelst zweier durch \(I\) (und durch die Durchschnittspuncte der Geraden \(H\) und des Hülfskreises \(M\), die nämlich die anderen Endpuncte der durch \(g\), \(h\) gehenden Durchmesser des Kreises \(M\) sind (\Go{or-I20-s12}{§ 12}, III)) gehenden Strahlen die nämlichen gesuchten Puncte \(g_{1}\), \(h_{1}\) findet, wie dort. Kämen daher bei einem practischen Falle, etwa auf dem Felde, Hindernisse vor, wäre z. B. die gegebene Gerade \(G_{1}\) nicht überall zugänglich, sondern wäre sie nur durch zwei Puncte, etwa durch \(c_{1}\) und \(f_{1}\), gegeben, die so lägen, dass man nicht von dem einen bis zu dem anderen hinsehen könnte, so würde man auf die angegebene Weise beide Aehnlichkeitspuncte \(A\) und \(I\) zugleich benutzen, um jeden der beiden gesuchten Puncte \(g_{1}\), \(h_{1}\) als Durchschnittspunct zweier Strahlen, wovon der eine durch \(A\) und der andere durch \(I\) ginge, zu erhalten. In diesem Falle müsste aber der Gang der Auflösung etwas geändert werden. Nämlich man würde zuerst durch die gegebenen Puncte \(c_{1}\), \(f_{1}\) die Durchmesser \(c_{1}M_{1}\), \(f_{1}M_{1}\) ziehen, ferner mit diesen parallel die Durchmesser \(ab\), \(de\), und dann wäre von da an das Weitere wie zuvor.

4. Wenn der gegebene Radius \(M_{1}a_{1}\) insbesondere in der Axe \(MM_{1}\) läge, z. B. wenn er \(M_{1}k_{1}\) wäre, wie müsste dann bei der Lösung verfahren werden? Ein ähnlicher besonderer Fall kann bei der vorhergehenden Aufgabe eintreten, wenn nämlich die daselbst gegebene Strecke \(M_{1}a_{1}\) in der Richtung irgend eines Durchmessers des Hülfskreises \(M\) liegt, und Aehnliches kann ferner bei der nachfolgenden Aufgabe (8. Aufg.) stattfinden. Die Lösung dieser besonderen Fälle wird den Liebhabern zur Selbstübung überlassen.

\Head{\HeadMark{I20-h2934}{Achte Aufgabe}Achte Aufgabe.}
„\Sp{Die gegenseitigen Durchschnittspuncte zweier gegebenen Kreise zu finden.}“

\NFolio{S1}{507}\Sp{Erster Fall.} Wenn der eine Kreis gezeichnet vorliegt, nämlich wenn er der Hülfskreis \(M\) selbst ist, und der andere Kreis nur der Grösse und Lage nach gegeben ist. Es sei z. B. \(M_{1}\) (\Go{or-fig-I20.18}{Fig. 18}) der Mittelpunct und \(M_{1}\mathfrak{b}_{1}\) der gegebene Radius des zweiten Kreises.

Bei der Lösung dieses Falles kommt es offenbar darauf an, die gemeinschaftliche Secante der zwei Kreise zu finden, weil diese sodann auf dem Hülfskreise unmittelbar die gesuchten Puncte \(\mathfrak{r}\), \(\mathfrak{s}\) giebt. Dieses kann zufolge \Go{or-I20-s17}{§ 17} unter anderen auf nachstehende Weise geschehen:

Man ziehe im Hülfskreise \(M\) den Durchmesser \(\mathfrak{bc}\) dem gegebenen Radius \(M_{1}\mathfrak{b}_{1}\) parallel, ziehe ferner die Axe \(MM_{1}\) nebst den Geraden \(\mathfrak{b}_{1}\mathfrak{b}\), \(\mathfrak{b}_{1}\mathfrak{c}\), die jener in den Aehnlichkeitspuncten \(A\), \(I\) begegnen und den Kreis \(M\) zum zweiten Mal in \(\mathfrak{a}\), \(\mathfrak{e}\) schneiden; nun ziehe man weiter den Strahl \(A\mathfrak{c}\), der den Kreis \(M\) zum zweiten Mal in \(\mathfrak{d}\) und den verlängerten Radius \(\mathfrak{b}_{1}M_{1}\) in \(\mathfrak{c}_{1}\) trifft, welcher letztere Punct zugleich im Kreise \(M_{1}\) liegt; sodann ziehe man den Durchmesser \(\mathfrak{af}\) und sofort die Gerade \(\mathfrak{f}I\), die dem Strahle \(A\mathfrak{b}_{1}\) im Puncte \(\mathfrak{a}_{1}\) begegnet, welcher zugleich dem Kreise \(M_{1}\) angehört (\Go{or-I20-s12}{§ 12}, III), so sind alsdann sowohl die zwei Puncte \(\mathfrak{a}\) und \(\mathfrak{b}_{1}\), als \(\mathfrak{b}\) und \(\mathfrak{a}_{1}\), als \(\mathfrak{d}\) und \(\mathfrak{c}_{1}\) potenzhaltende Puncte in Bezug auf den Aehnlichkeitspunct \(A\) (\Go{or-I20-s17}{§ 17}, I); zieht man daher weiter die zwei Paar Sehnen \(\mathfrak{ad}\) und \(\mathfrak{b}_{1}\mathfrak{c}_{1}\) (diese verlängert), \(\mathfrak{bd}\) und \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), welche sich in \(\mathfrak{p}\), \(\mathfrak{q}\) schneiden, und zieht endlich die Gerade \(\mathfrak{pq}\), so ist diese die gemeinschaftliche Secante der gegebenen Kreise (\Go{or-I20-s17}{§ 17}, II) und schneidet den Hülfskreis \(M\) in den in der Aufgabe geforderten Puncten \(\mathfrak{r}\), \(\mathfrak{s}\).

\Sp{Anmerkung.} 1. Würde ausser den vorausgesetzten Beschränkungen der Hülfsmittel noch die Bedingung hinzugefügt, man solle von dem Kreise \(M_{1}\) ausser dem Puncte \(\mathfrak{b}_{1}\) (und dem Mittelpuncte \(M_{1}\)) keinen anderen Punct benutzen, wäre dies etwa durch irgend obwaltende Hindernisse bedingt, so könnte man der Aufgabe mittelst des anderen Kreises \(M\) allein auch, wie folgt, genügen. Nachdem man auf dieselbe Weise wie vorhin mittelst der Geraden \(\mathfrak{b}_{1}\mathfrak{b}\), \(\mathfrak{b}_{1}\mathfrak{c}\) die Aehnlichkeitspuncte \(A\), \(I\), so wie die Schnittpuncte \(\mathfrak{a}\), \(\mathfrak{e}\) gefunden hätte, fände man mittelst des Strahles \(A\mathfrak{c}\) den Punct \(\mathfrak{d}\) und mittelst des Strahles \(\mathfrak{b}I\) den Punct \(\mathfrak{g}\); sodann mittelst der Sehnen \(\mathfrak{ad}\) und \(\mathfrak{eg}\) den Punct \(\mathfrak{p}\) und mittelst der Sehnen \(\mathfrak{ag}\) und \(\mathfrak{de}\) den Punct \(\mathfrak{t}\); alsdann lägen diese Puncte \(\mathfrak{p}\), \(\mathfrak{t}\) in der gemeinschaftlichen Secante \(\mathfrak{rs}\) der beiden gegebenen Kreise \(M\), \(M_{1}\). Die Gründe, auf welchen die Richtigkeit dieses Verfahrens beruht, sind leicht aufzufinden (2. Kapitel).

2. Wenn die gefundene Gerade \(\mathfrak{pq}\) den Kreis \(M\) nur berührt, oder ihn gar nicht trifft, so zeigt dies an, dass auch der Kreis \(M_{1}\) ihn berührt, oder ihn gar nicht trifft.

\Sp{Zweiter Fall.} Wenn die zwei Kreise bloss der Grösse und Lage nach gegeben sind. Es seien z. B. \(M_{1}\), \(M_{2}\) (\Go{or-fig-I20.24}{Fig. 24}) die Mittelpuncte und etwa \(M_{1}a_{1}\), \(M_{2}c_{2}\) die Radien der zwei gegebenen Kreise.

\Figs{\OneFig{I20.24}{24}}
\NFolio{S1}{508}Dieser Fall kann unter anderen dadurch gelöst werden, dass man die gemeinschaftliche Secante der beiden gegebenen Kreise construirt und sodann die gegenseitigen Durchschnittspuncte dieser Secante und eines der beiden Kreise sucht. Dieses kann z. B., wie folgt, geschehen:

Man ziehe im Hülfskreise \(M\) die Durchmesser \(ab\), \(cd\) den gegebenen Radien \(M_{1}a_{1}\), \(M_{2}c_{2}\) parallel und suche sofort die Aehnlichkeitspuncte \(A_{2}\) und \(I_{2}\), \(A_{1}\) und \(I_{1}\) der Kreispaare \(M\) und \(M_{1}\), \(M\) und \(M_{2}\). Hierauf construire man durch Hülfe der Aehnlichkeitspuncte \(A_{2}\) und \(I_{2}\) den mit \(cd\) und also auch mit \(c_{2}M_{2}\) parallelen Durchmesser \(c_{1}d_{1}\) des Kreises \(M_{1}\) (\Go{or-I20-s12}{§ 12}, III) und bestimme gleicherweise den zweiten Endpunct \(d_{2}\) des Durchmessers \(c_{2}M_{2}\). Sodann ziehe man die Geraden \(c_{2}c_{1}\), \(d_{1}d_{2}\), welche den Radius \(a_{1}M_{1}\) in \(e_{1}\), \(f_{1}\) schneiden, und ziehe ferner die Strahlen \(A_{2}e_{1}\), \(A_{2}f_{1}\), welche dem Durchmesser \(aMb\) in \(e\), \(f\) begegnen, und wo \(e\) und \(e_{1}\), \(f\) und \(f_{1}\) ähnlichliegende Puncte zu den Kreisen \(M\), \(M_{1}\) in Bezug auf den Aehnlichkeitspunct \(A_{2}\) sind. Man ziehe weiter die Geraden \(ce\), \(df\), welche den Hülfskreis \(M\) (zum zweiten Mal) in \(g\), \(h\) schneiden, und lege sofort die Strahlen \(A_{2}g\) und \(A_{2}h\), \(A_{1}g\) und \(A_{1}h\), welche den Geraden \(c_{2}c_{1}\), \(d_{1}d_{2}\) beziehlich in den Puncten \(g_{1}\) und \(h_{1}\), \(g_{2}\) und \(h_{2}\) begegnen, so liegen diese Puncte zugleich auf den Kreisen \(M_{1}\), \(M_{2}\), und zwar sind sowohl \(c_{1}\) und \(g_{2}\), als \(g_{1}\) und \(c_{2}\), als \(d_{1}\) und \(h_{2}\), als \(h_{1}\) und \(g_{2}\Sic{110}\) potenzhaltende Puncte derselben in Bezug auf ihren äusseren Aehnlichkeitspunct (\(A\)). Denkt man sich also weiter die Sehnen (\(g_{1}h_{1}\)), (\(g_{2}h_{2}\)) gezogen (um die Figur nicht zu überfüllen, sind diese und einige folgende Linien nicht wirklich gezogen worden), bezeichnet die Puncte, in welchen sie beziehlich die Durchmesser \(c_{2}d_{2}\), \(c_{1}d_{1}\) schneiden, durch \(\mathfrak{p}\), \(\mathfrak{q}\) und zieht endlich die Gerade (\(\mathfrak{pq}\)), so ist diese die gemeinschaftliche Secante der Kreise \(M_{1}\), \(M_{2}\) (\Go{or-I20-s17}{§ 17}, II), und es ist somit die vorgelegte Aufgabe auf die vorhergehende (7. Aufg.) zurückgebracht, indem man nunmehr nur noch die gegenseitigen Durchschnittspuncte der Geraden (\(\mathfrak{pq}\)) und eines der beiden Kreise, etwa des Kreises \(M_{1}\), zu finden nöthig hat. Dieses kann aber mittelst der bereits vorhandenen Hülfslinien sehr leicht geschehen. Nämlich man ziehe die Strahlen (\(A_{2}\mathfrak{p}\)), (\(A_{2}\mathfrak{q}\)), nenne die Puncte, in welchen sie der Sehne (\(gh\)) und dem Durchmesser \(cd\) beziehlich begegnen (\(p\)), (\(q\)); ziehe weiter die Gerade (\(pq\)), nenne die Puncte, in welchen sie den Hülfskreis \(M\) schneidet (\(r\)), (\(s\)) und ziehe endlich die Strahlen (\(A_{2}r\)), (\(A_{2}s\)), so werden diese die Gerade (\(\mathfrak{pq}\)) in den der Aufgabe genügenden Puncten \(\mathfrak{r}\), \(\mathfrak{s}\) treffen.

Mehrere andere Auflösungsarten der vorliegenden Aufgabe übergehe ich hier, weil keine einfacher ist, als die eben beendigte. Die eine besteht z. B. darin, dass man die Linien der gleichen Potenzen (oder gemeinschaftlichen Secanten) der Kreispaare \(M\) und \(M_{1}\), \(M\) und \(M_{2}\) sucht (1. Fall) und aus ihrem Durchschnittspuncte (\(\mathfrak{q}\)) auf die Axe \(M_{1}M_{2}\) ein \NFolio{S1}{509}Loth fällt, welches alsdann die gemeinschaftliche Secante der Kreise \(M_{1}\), \(M_{2}\) ist, u. s. w.

\Head{\SecKey{I20-s19}\HeadMark{I20-h2945}{§ 19. Schlussbemerkung}§ 19.\NL Schlussbemerkung.}
Dass nunmehr alle geometrischen Aufgaben, im engeren Sinne genommen, sich in der That durch Hülfe der vorhergehenden acht Aufgaben (\Go{or-I20-s18}{§ 18}) behandeln lassen, das heisst, dass ihre Auflösung in einer geringeren oder grösseren Zusammensetzung und Wiederholung der für diese gegebenen Constructionen besteht, wie verwickelt sie auch immerhin scheinen mögen, ist leicht einzusehen, so dass also der Zweck dieser Arbeit jetzt als erreicht zu betrachten ist. Die Möglichkeit dieser Behandlung gründet sich vornehmlich auf die vorstehende \Sp{siebente} und \Sp{achte} Aufgabe, indem nämlich, wie schon im Eingange bemerkt worden, bei der gewöhnlichen Geometrie die meisten und schwierigsten Aufgaben bloss mittelst dieser beiden gelöst werden. Wollte man aber in der That alle geometrischen Aufgaben nach der gegenwärtigen Methode, und zwar auf die möglichst einfachste Art lösen, so dürfte man natürlicherweise bei zusammengesetzten Constructionen nicht Schritt für Schritt dem Verfahren folgen, welches gewöhnlich angewendet wird, wenn der freie Gebrauch beider Instrumente, des Zirkels und des Lineals, gestattet ist, sondern man müsste vielmehr darauf bedacht sein, die Auflösungen so viel wie möglich für die hier erlaubten Hülfsmittel einfach und bequem zu machen. In dieser Hinsicht sind die obigen sechs ersten Aufgaben selbst als wesentliche Beispiele zu betrachten. Ausserdem zeigen die vorstehenden Aufgaben insgesammt, dass es auch hierbei, wie denn in der Geometrie überhaupt, vornehmlich darauf ankommt, die \Sp{Eigenschaften der Abhängigkeit der Figuren von einander genauer zu erforschen.} --- Insbesondere will ich hier nur noch bemerken, dass z. B. bei solchen Aufgaben, wo verlangt wird: „einem bloss der Grösse und Lage nach gegebenen Kreise \(M_{1}\) (oder auch einem bloss durch irgend drei Bedingungen bestimmten Kreise \(M_{1}\)), ein regelmässiges Vieleck ein- oder umzuschreiben“, man unter anderen so verfahren kann, dass man dieselbe Aufgabe vorerst für den gegebenen Hülfskreis \(M\) löst und sodann das gefundene Vieleck, mittelst der zu den Kreisen gehörenden Aehnlichkeitspuncte \(A\) und \(I\) auf den Kreis \(M_{1}\) projicirt u. s. w.; wozu die obigen Constructionen hinreichende Anleitung geben.

Bei dieser Gelegenheit füge ich noch folgende Bemerkung hinzu:

Es scheint, dass man im Allgemeinen bis jetzt noch zu wenig Sorgfalt auf die geometrischen Constructionen verwendet habe. Die hergebrachte von den Alten uns überlieferte Weise, wonach man nämlich Aufgaben als gelöst betrachtet, sobald nachgewiesen worden, durch welche \NFolio{S1}{510}Mittel sie sich auf andere vorher betrachtete zurückführen lassen, ist der richtigen Beurtheilung dessen, was ihre vollständige Lösung erheischt, sehr hinderlich. So geschieht es denn auch, dass auf diese Weise häufig Constructionen angegeben werden, die, wenn man in die Nothwendigkeit versetzt wäre, alles, was sie einschliessen, \Sp{wirklich} und \Sp{genau} auszuführen, bald aufgegeben würden, indem man dadurch sich gewiss bald überzeugen müsste, dass es eine ganz andere Sache sei, die Constructionen in der That, d. h. mit den Instrumenten in der Hand, oder, um mich des Ausdrucks zu bedienen, bloss mittelst der Zunge auszuführen\Fn{Ich brauche hierbei z. B. nur an die frühere Construction desjenigen Kreises, welcher drei gegebene Kreise berühren soll, zu erinnern. Und dass selbst beim gegewöhnlichen\Sic{111} Schulunterrichte bei viel einfacheren Aufgaben ähnliche Beispiele vorkommen, davon wird sich jeder aufmerksame Lehrer leicht überzeugen können.}. Es lässt sich gar leicht sagen: ich thue das, und dann das, und dann jenes; allein die Schwierigkeit, und man kann in gewissen Fällen sagen, die Unmöglichkeit, Constructionen, welche in einem hohen Grade zusammengesetzt sind, wirklich zu vollenden, verlangt, dass man bei einer vorgelegten Aufgabe genau erwäge, welches von den verschiedenen Verfahren bei der gänzlichen Ausführung das einfachste, oder welches unter besonderen Umständen das zweckmässigste sei, und wie viel von dem, was die Zunge etwas leichtfertig ausführt, zu umgehen sei, wenn es darauf ankommt, alle überflüssige Mühe zu sparen, oder die grösste Genauigkeit zu erreichen, oder den Plan (das Papier), worauf gezeichnet wird, möglichst zu schonen, u. s. w. Es käme also mit einem Worte darauf an: „\Sp{zu untersuchen, auf welche Weise jede geometrische Aufgabe theoretisch oder practisch am einfachsten, genauesten oder sichersten construirt werden könne, und zwar 1) welches im Allgemeinen, 2) welches bei beschränkten Hülfsmitteln und 3) welches bei obwaltenden Hindernissen das zweckmässigste Verfahren sei.}“ Diese Untersuchung würde also auch sowohl die \Name{Mascheroni}'sche als die gegenwärtige Constructions-Methode umfassen, und es würde alsdann eine Vergleichung aller Methoden mit einander eine richtige Kenntniss der Sache gewähren und gewiss nicht ohne Interesse für die Wissenschaft selbst sein. Dass die vorhergehenden Aufgaben etwas lang scheinen mögen, darf deshalb nicht von der gegenwärtigen Methode abschrecken; denn wenn man, wie schon gesagt worden, in der gewöhnlichen Geometrie ebenso alles, was zur Construction einer zusammengesetzten Aufgabe erforderlich ist, wirklich ausführt, so wird man bald sehen, dass auch da Vieles gar nicht so einfach ist, als es scheint, wenn die Geschäfte bloss mit Worten abgemacht werden. Auch habe ich mich bereits überzeugt, dass man auf dem gegenwärtigen Wege, und zwar bei anscheinend schweren Aufgaben, sogar zu solchen einfachen Auflösungen \NFolio{S1}{511}gelangt, welche mit allen beliebigen Hülfsmitteln weder kürzer noch bequemer gemacht werden können, wie dies namentlich durch die nachfolgenden Beispiele bestätigt werden wird.

\ShortRule
\Head{\SecKey{I20-s20}\HeadMark{I20-h2950}{Anhang. Vermischte Aufgaben, nebst Andeutung ihrer Lösung mittelst des Lineals und eines festen Kreises. § 20}Anhang.\NL Vermischte Aufgaben, nebst Andeutung ihrer Lösung mittelst des Lineals und eines festen Kreises.\NL § 20.}
Um zu zeigen, wie einfach sich manche anscheinend schwierige Aufgaben bloss mittelst des Lineals lösen lassen, wenn in der Ebene irgend ein fester Kreis \(M\) gegeben ist, füge ich hier noch einige zweckmässige Beispiele bei. Die Gründe, auf welchen einige der dabei angedeuteten Auflösungen beruhen, findet man im ersten Theil der „\Sp{Systematischen Entwickelung} etc.“\Fn{Cf. \Go{or-f-S1-229}{S. 229}--460 dieser Ausgabe.}, und die, auf welchen die übrigen beruhen, werden in den späteren Theilen desselben Werkes entwickelt werden. Ausserdem wird dasselbe Werk noch viele andere Aufgaben dieser Art enthalten, wie namentlich im ersten Theil schon mehrere vorkommen, welche alle hier zu wiederholen mir jedoch unnöthig schien.~---

In Betreff der nachfolgenden Auflösungen muss ich noch bevorworten, dass der Leser, falls es ihm darum zu thun sein sollte, die beschriebenen Constructionen auf dem Papiere wirklich zu sehen, sich, nach Anleitung der Auflösung, die jedesmaligen erforderlichen Bilder (Figuren) selber zeichnen möge.

\Head{\HeadMark{I20-h2953}{Aufgabe 1}Aufgabe 1.}
„\Sp{Wenn in einer Ebene zwei beliebige Dreiecke gegeben sind, so soll man ein drittes finden, welches zugleich dem ersten um- und dem zweiten eingeschrieben ist.}“

Es seien \(B\), \(B_{1}\), \(B_{2}\) die Eckpuncte des ersten, und \(A\), \(A_{1}\), \(A_{2}\) die Seiten, und zwar die unbegrenzt verlängerten Seiten des zweiten Dreiecks.

Man nehme in \(A\) einen willkürlichen Punct \(\mathfrak{a}\) an, ziehe den Strahl \(\mathfrak{a}B\), der die Gerade \(A_{1}\) (beide genugsam verlängert) in einem Puncte \(\mathfrak{a}_{1}\) trifft, ziehe sofort den Strahl \(\mathfrak{a}_{1}B_{1}\), der \(A_{2}\) in einem Puncte \(\mathfrak{a}_{2}\) schneidet, und ziehe endlich den Strahl \(\mathfrak{a}_{2}B_{2}\), welcher \(A\) in einem Puncte \(\alpha\) begegnet. Nun hat die Aufgabe offenbar keinen anderen Zweck, als den ersten Punct \(\mathfrak{a}\) so zu bestimmen, dass der zuletzt erhaltene Punct \(\alpha\) mit ihm zusammenfällt, indem in diesem Falle das Dreieck \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\alpha\) der Aufgabe genügt. Da aber im Allgemeinen dieses Zusammenfallen nicht stattfindet, sondern \(\mathfrak{a}\) und \(\alpha\) zwei verschiedene, aber von einander abhängige, \NFolio{S1}{512}einander entsprechende Puncte sein werden, so suche man ähnlicherweise zu zwei anderen, beliebig angenommenen Puncten \(\mathfrak{b}\), \(\mathfrak{c}\) in der Geraden \(A\), die ihnen entsprechenden Puncte \(\beta\), \(\gamma\) in der nämlichen Geraden. Sodann nehme man im Umfange des Hülfskreises \(M\) irgend einen Punct \(P\) an und ziehe die Strahlen \(P\mathfrak{a}\) und \(P\alpha\), \(P\mathfrak{b}\) und \(P\beta\), \(P\mathfrak{c}\) und \(P\gamma\), die den Kreis (zum zweiten Mal) beziehlich in den Puncten \(a\) und \(\alpha_{1}\), \(b\) und \(\beta_{1}\), \(c\) und \(\gamma_{1}\) schneiden; eines dieser Punctepaare, z. B. das erste, verbinde man kreuzweise mit jedem der übrigen, d. h. man ziehe die Geraden \(a\beta_{1}\) und \(\alpha_{1}b\), die sich in einem Puncte \(\mathfrak{p}\), sowie die Geraden \(a\gamma_{1}\) und \(\alpha_{1}c\), die sich in einem Puncte \(\mathfrak{q}\) schneiden, ziehe weiter die Gerade \(\mathfrak{pq}\), die den Kreis \(M\) im Allgemeinen in zwei Puncten \(r\), \(s\) schneidet, und ziehe endlich die Strahlen \(Pr\), \(Ps\), so werden diese die Seite (oder Gerade) \(A\) in denjenigen Puncten \(\mathfrak{r}\), \(\mathfrak{s}\) treffen, in welchen allein und in der That die Ecke des zu beschreibenden Dreiecks liegen muss, so dass also dieses somit gefunden ist. Demnach giebt es im Allgemeinen \Sp{zwei} Dreiecke \(\mathfrak{rr}_{1}\mathfrak{r}_{2}\mathfrak{r}\), \(\mathfrak{ss}_{1}\mathfrak{s}_{2}\mathfrak{s}\), wovon jedes der vorgelegten Aufgabe Genüge leistet. Wenn aber insbesondere die Gerade \(\mathfrak{pq}\) den Kreis nur berührt, so giebt es nur \Sp{ein}, und wenn sie ihn gar nicht trifft, so giebt es \Sp{gar kein} Dreieck, welches die Bedingungen der Aufgabe erfüllt.

\Sp{Anmerkung.} Ganz ebenso wird die Aufgabe gelöst, wenn statt der Dreiecke beliebige Vierecke oder Fünfecke u. s. w. gesetzt werden.

\Head{\HeadMark{I20-h2958}{Aufgabe 2}Aufgabe 2.}
„\Sp{Die gegenseitigen Durchschnittspuncte einer gegebenen Geraden und eines bloss durch}

a) \Sp{fünf Puncte,} oder

b) \Sp{fünf Tangenten}

\noindent \Sp{gegebenen} (also nicht gezeichnet vorliegenden) \Sp{Kegelschnittes zu finden.}“

\Sp{Fall a.} Es heisse die Gerade \(A\), und die fünf Puncte des Kegelschnittes \(B\), \(B_{1}\), \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\). --- Aus irgend zweien der fünf Puncte, etwa aus \(B\), \(B_{1}\), ziehe man Strahlen durch die drei übrigen, also die Strahlen \(B\mathfrak{A}\) und \(B_{1}\mathfrak{A}\), \(B\mathfrak{B}\) und \(B_{1}\mathfrak{B}\), \(B\mathfrak{C}\) und \(B_{1}\mathfrak{C}\), und nenne die Puncte, in welchen sie (genugsam verlängert) der Geraden \(A\) begegnen, beziehlich \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\), \(\mathfrak{c}\) und \(\gamma\). Mittelst dieser drei Punctepaare suche man sofort, genau auf dieselbe Weise wie bei der vorhergehenden Auflösung (Aufg. 1), also durch Benutzung des Hülfskreises \(M\), in der Geraden \(A\) die zwei Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), so sind diese die verlangten Schnittpuncte. Trifft die Gerade \(\mathfrak{pq}\), welche man durch die weitere Construction findet, den Hülfskreis \(M\) nicht, so schneiden die gegebene Gerade und der Kegelschnitt einander auch nicht; berühren sich jene, so berühren sich auch diese, so dass in diesem Falle die Puncte \(\mathfrak{r}\) und \(\mathfrak{s}\) zusammenfallen.

\NFolio{S1}{513}\Sp{Fall b.} Dieser Fall lässt sich leicht auf den ersten bringen, indem man nämlich mittelst des Lineals allein die fünf Puncte finden kann, in welchen der Kegelschnitt von den gegebenen fünf Tangenten berührt wird. (\Sp{Abhängigk. geom. Gestalten}, I. Thl. S. 152.)\Fn{Cf. \Go{or-f-S1-341}{S. 341} dieser Ausgabe.}

\Head{\HeadMark{I20-h2965}{Aufgabe 3}Aufgabe 3.}
„\Sp{Diejenigen Geraden zu finden, welche durch einen gegebenen Punct gehen und einen nur durch}

a) \Sp{fünf Tangenten,} oder

b) \Sp{fünf Puncte}

\noindent \Sp{gegebenen Kegelschnitt berühren.}“

\Sp{Fall a.} Es heisse der gegebene Punct \(B\) und die fünf gegebenen Tangenten des Kegelschnittes \(A\), \(A_{1}\), \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\). Man bezeichne die Puncte, in welchen \(A\) und \(A_{1}\) von \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) geschnitten werden, beziehlich durch \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) und \(\mathfrak{c}_{1}\). Man ziehe die Strahlen \(B\mathfrak{a}_{1}\), \(B\mathfrak{b}_{1}\), \(B\mathfrak{c}_{1}\) und nenne die Puncte, in welchen sie die Gerade \(A\) treffen, beziehlich \(\alpha\), \(\beta\), \(\gamma\). Hierauf suche man auf gleiche Weise wie bei den beiden vorhergehenden Aufgaben mittelst der drei Punctepaare \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\), \(\mathfrak{c}\) und \(\gamma\) und des Hülfskreises \(M\) in der Geraden \(A\) die zwei Puncte \(\mathfrak{r}\), \(\mathfrak{s}\) und ziehe sofort die Geraden \(B\mathfrak{r}\), \(B\mathfrak{s}\), so werden diese, und zwar diese allein, der Forderung der Aufgabe genügen. Wenn die Gerade \(\mathfrak{pq}\), welche durch die weitere Construction gefunden wird (siehe Aufg. 1), den Hülfskreis \(M\) nicht schneidet, so zeigt dies an, dass der gegebene Punct \(B\) innerhalb des Kegelschnittes liegt, und mithin die Auflösung der Aufgabe unmöglich ist; und wenn jene Gerade den Kreis berührt, so zeigt dies an, dass der Punct im Kegelschnitte selbst liegt, und mithin nur eine einzige Gerade (in der sich zwei vereinigt haben) der Aufgabe genügen kann.

\Sp{Fall b.} Dieser Fall kann auf entsprechende Weise auf den ersten (a) gebracht werden, wie solches bei der vorigen Aufgabe (2) stattfand, worüber ebenfalls an dem daselbst angeführten Orte das Nähere zu finden ist.

\Head{\HeadMark{I20-h2972}{Aufgabe 4}Aufgabe 4.}
„\Sp{Wenn von einem Kegelschnitte vier Puncte und eine Tangente gegeben sind, so soll man den Punct finden, in welchem die letztere vom Kegelschnitte berührt wird.}“

I. Es heisse die gegebene Gerade \(A\) und die vier gegebenen Puncte \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\). Man ziehe durch diese Puncte drei Paar Gerade, nämlich \(\mathfrak{AB}\) und \(\mathfrak{CD}\), \(\mathfrak{AC}\) und \(\mathfrak{BD}\), \(\mathfrak{AD}\) und \(\mathfrak{BC}\), nenne die Puncte, in welchen sie der Geraden \(A\) begegnen, beziehlich \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\), \(\mathfrak{c}\) und \(\gamma\) und suche sofort auf dieselbe Weise, wie bei den vorhergehenden Aufgaben, in \NFolio{S1}{514}der Geraden \(A\) die Puncte \(\mathfrak{r}\) und \(\mathfrak{s}\), so wird jeder von diesen der vorgelegten Aufgabe genügen, so dass es also im Allgemeinen \Sp{zwei} Kegelschnitte giebt, von denen jeder durch die vier gegebenen Puncte geht und die gegebene Gerade berührt. Die Merkmale, woran man erkennt, ob die Aufgabe in der That \Sp{zwei}, oder \Sp{nur eine}, oder \Sp{gar keine} Auflösung zulässt (d. h. ob 2, oder nur 1, oder \Sp{kein} Kegelschnitt möglich sei), sind die nämlichen, wie bei den vorhergehenden Aufgaben.

II. Um die Construction etwas abzukürzen, kann man bei dieser Aufgabe auch, wie folgt, verfahren: Man ziehe nur zwei Paar Gerade (I), etwa \(\mathfrak{AB}\) und \(\mathfrak{CD}\), \(\mathfrak{AC}\) und \(\mathfrak{BD}\), welche der Tangente \(A\) in den Puncten \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\) begegnen, und ziehe sofort aus dem im Hülfskreise \(M\) beliebig angenommenen Puncte \(P\) (vergl. Aufg. 1) die Strahlen \(P\mathfrak{a}\) und \(P\alpha\), \(P\mathfrak{b}\) und \(P\beta\), welche den Kreis in \(a\) und \(\alpha_{1}\), \(b\) und \(\beta_{1}\) schneiden, und ziehe ferner die Geraden \(a\beta_{1}\) und \(b\alpha_{1}\), die sich in einem Puncte \(\mathfrak{p}\), sowie die Geraden \(ab\) und \(\alpha_{1}\beta_{1}\), die sich in einem Puncte \(\mathfrak{t}\) schneiden, lege weiter die Gerade \(\mathfrak{pt}\), die den Kreis \(M\) im Allgemeinen in zwei Puncten \(r\) und \(s\) schneiden wird, und ziehe endlich die Strahlen \(Pr\) und \(Ps\), so werden diese der Geraden \(A\) in den gesuchten Puncten \(\mathfrak{r}\) und \(\mathfrak{s}\) begegnen.

\Head{\HeadMark{I20-h2976}{Aufgabe 5}Aufgabe 5.}
„\Sp{Wenn von einem Kegelschnitte vier Tangenten und ein Punct gegeben sind, so soll man die Tangente finden, welche den Kegelschnitt in diesem Puncte berührt.}“

Es seien \(A\), \(B\), \(C\), \(D\) die gegebenen vier Tangenten und \(\mathfrak{A}\) der gegebene Punct. Es heissen die Puncte, in welchen \(A\) von \(B\), \(C\), \(D\) geschnitten wird, beziehlich \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), und die Puncte, in welchen \(D\) und \(C\), \(D\) und \(B\), \(C\) und \(B\) einander schneiden, beziehlich \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\). Man ziehe die Strahlen \(\mathfrak{Aa}_{1}\), \(\mathfrak{Ab}_{1}\), \(\mathfrak{Ac}_{1}\), und nenne die Puncte, in welchen sie die Tangente \(A\) treffen, beziehlich \(\alpha\), \(\beta\), \(\gamma\). Sodann suche man auf dieselbe Weise, wie bisher, mittelst der Punctepaare \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\), \(\mathfrak{c}\) und \(\gamma\) in der Geraden \(A\) die Puncte \(\mathfrak{r}\) und \(\mathfrak{s}\), und ziehe sofort die Strahlen \(\mathfrak{Ar}\) und \(\mathfrak{As}\), so wird jeder von diesen der Aufgabe genügen. --- Uebrigens lassen sich die zwei Puncte \(\mathfrak{r}\), \(\mathfrak{s}\) auch hier durch dasselbe abgekürzte Verfahren finden, wie bei der vorigen Aufgabe (Aufg. 4, II), wozu man nämlich nur zwei der drei Punctepaare, etwa \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\), nöthig hat.

\Head{\HeadMark{I20-h2979}{Aufgabe 6}Aufgabe 6.}
„\Sp{Wenn drei Puncte und zwei Tangenten eines Kegelschnittes gegeben sind, so soll man die Puncte finden, in welchen derselbe die Tangenten berührt.}“

Man bezeichne die gegebenen Tangenten durch \(B\), \(C\) und irgend zwei der drei gegebenen Puncte durch \(\mathfrak{a}\), \(\alpha\). Man ziehe die Gerade \(\mathfrak{a}\alpha\) und \NFolio{S1}{515}nenne die Puncte, in welchen sie die \(B\) und \(C\) schneidet, \(\mathfrak{b}\) und \(\beta\), und suche sodann auf die nämliche Weise, wie oben, (Aufg. 4, II) in der Geraden \(\mathfrak{a}\alpha\) (dort \(A\)) die zwei Puncte \(\mathfrak{r}\) und \(\mathfrak{s}\). Nun lege man ferner durch den dritten gegebenen Punct und einen der beiden anderen, \(\mathfrak{a}\) oder \(\alpha\), eine Gerade, und suche auf ganz gleiche Weise in ihr die zwei Puncte \(\mathfrak{r}_{1}\) und \(\mathfrak{s}_{1}\). Sodann ziehe man die vier Geraden \(\mathfrak{rr}_{1}\), \(\mathfrak{rs}_{1}\), \(\mathfrak{sr}_{1}\) und \(\mathfrak{ss}_{1}\), so wird jede von diesen insbesondere die Tangenten \(B\), \(C\) in solchen Puncten schneiden, in welchen sie von einem und demselben durch die drei gegebenen Puncte gehenden Kegelschnitte berührt werden. Die vorgelegte Aufgabe lässt demnach im Allgemeinen vier Auflösungen zu, oder es giebt im Allgemeinen vier Kegelschnitte, welche die drei gegebenen Puncte sowie die zwei gegebenen Tangenten gemein haben\Fn{Vergl. \emph{Mémoire sur les lignes du second ordre}, par \Name{Brianchon}, Capitaine d'Artillerie, ancien élève de l'École Polytechnique. Paris 1817 p. 47; und \Sp{Abhäng. geom. Gestalten}, S. 285 (Cf. \Go{or-f-S1-432}{S. 432} dieser Ausgabe).}. Die Aufgabe wird (oder die Kegelschnitte werden) unmöglich, wenn eines der genannten Punctepaare \(\mathfrak{r}\) und \(\mathfrak{s}\), \(\mathfrak{r}_{1}\) und \(\mathfrak{s}_{1}\), nicht reell ist. Dieser Fall lässt sich aber, ohne vorherige Construction, unmittelbar aus der gegenseitigen Lage der gegebenen fünf Elemente erkennen, nämlich er tritt ein, wenn die gegebenen Puncte, in Rücksicht auf die durch die Tangenten \(B\), \(C\) gebildeten Winkel, in \Sp{Nebenwinkeln} (aber keine zwei derselben mit dem Durchschnitte der Tangenten in einer Geraden) liegen. Besondere oder Grenzfälle entstehen, wenn entweder die drei gegebenen Puncte in einer Geraden, oder zwei derselben mit dem Durchschnitte der Tangenten \(B\), \(C\) in einer Geraden liegen; u. s. w.

\Head{\HeadMark{I20-h2982}{Aufgabe 7}Aufgabe 7.}
„\Sp{Wenn drei Tangenten und zwei Puncte eines Kegelschnittes gegeben sind, so soll man die Tangenten finden, welche denselben in jenen Puncten berühren.}“

Man bezeichne die gegebenen drei Tangenten durch \(B\), \(C\), \(D\) und die gegebenen zwei Puncte durch \(\mathfrak{a}\), \(\alpha\), und ferner die gegenseitigen Durchschnittspuncte der Tangentenpaare \(B\) und \(C\), \(B\) und \(D\), \(C\) und \(D\) beziehlich durch \(\mathfrak{D}\), \(\mathfrak{C}\), \(\mathfrak{B}\). Man ziehe die Gerade \(\mathfrak{a}\alpha\) und nenne die Puncte, in welchen sie das eine Tangentenpaar, etwa \(B\) und \(C\), schneidet, \(\mathfrak{b}\) und \(\beta\), und suche sodann in der Geraden \(\mathfrak{a}\alpha\) zu den zwei Punctepaaren \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\) das durch dieselben bestimmte Punctepaar \(\mathfrak{r}\) und \(\mathfrak{s}\) (Aufg. 4, II). Aehnlicherweise suche man zu dem gegebenen Punctepaare \(\mathfrak{a}\) und \(\alpha\), und zu dem Punctepaare, in welchem die Gerade \(\mathfrak{a}\alpha\) von einem anderen Tangentenpaare, etwa von \(B\) und \(D\), geschnitten wird, das durch dieselben bestimmte Punctepaar \(\mathfrak{r}_{1}\) und \(\mathfrak{s}_{1}\). Sodann ziehe man die Strahlen \(\mathfrak{Dr}\) \NFolio{S1}{516}und \(\mathfrak{Ds}\), \(\mathfrak{Cr}_{1}\) und \(\mathfrak{Cs}_{1}\), bezeichne die Durchschnittspuncte von \(\mathfrak{Dr}\) und \(\mathfrak{Cr}_{1}\), \(\mathfrak{Dr}\) und \(\mathfrak{Cs}_{1}\), \(\mathfrak{Ds}\) und \(\mathfrak{Cr}_{1}\), \(\mathfrak{Ds}\) und \(\mathfrak{Cs}_{1}\) beziehlich durch \(u\), \(x\), \(y\), \(z\) und ziehe endlich die Geradenpaare \(u\mathfrak{a}\) und \(u\alpha\), \(x\mathfrak{a}\) und \(x\alpha\), \(y\mathfrak{a}\) und \(y\alpha\), \(z\mathfrak{a}\) und \(z\alpha\), so wird jedes von diesen, für sich genommen, der vorgelegten Aufgabe genügen, d. h. je zwei solche Gerade berühren in den zugehörigen Puncten \(\mathfrak{a}\) und \(\alpha\) einen bestimmten Kegelschnitt, welcher ebenfalls von den drei gegebenen Geraden \(B\), \(C\), \(D\) berührt wird. Demnach lässt die Aufgabe im Allgemeinen vier Auflösungen zu, oder es finden vier Kegelschnitte statt, welche sowohl die drei gegebenen Tangenten, als die zwei gegebenen Puncte gemein haben, u. s. w.

Mittelst der vorstehenden Aufgaben (2 bis 7) lassen sich nunmehr auch die folgenden Doppelaufgaben, welche, wie man bemerken wird, theils Zusammensetzungen theils besondere Fälle von jenen sind, leicht lösen.

\Head{\HeadMark{I20-h2986}{Aufgabe 8}Aufgabe 8.}
„\Sp{Die gegenseitigen Durchschnittspuncte einer gegebenen Geraden und eines Kegelschnittes, von welchem}

a) \Sp{vier Puncte und eine Tangente,} oder

b) \Sp{vier Tangenten und ein Punct}

\noindent \Sp{gegeben sind, zu finden.}“

\Head{\HeadMark{I20-h2991}{Aufgabe 9}Aufgabe 9.}
„\Sp{Diejenigen Geraden, die durch einen gegebenen Punct gehen und einen Kegelschnitt berühren, von welchem}

a) \Sp{vier Tangenten und ein Punct,} oder

b) \Sp{vier Puncte und eine Tangente}

\noindent \Sp{gegeben sind, zu finden.}“

\Head{\HeadMark{I20-h2996}{Aufgabe 10}Aufgabe 10.}
„\Sp{Die gegenseitigen Durchschnittspuncte einer gegebenen Geraden und eines Kegelschnittes, von welchem}

a) \Sp{drei Puncte und zwei Tangenten,} oder

b) \Sp{drei Tangenten und zwei Puncte}

\noindent \Sp{gegeben sind, zu finden.}“

\Head{\HeadMark{I20-h3001}{Aufgabe 11}Aufgabe 11.}
„\Sp{Diejenigen Geraden, die durch einen gegebenen Punct gehen und einen Kegelschnitt berühren, von welchem}

a) \Sp{drei Tangenten und zwei Puncte,} oder

b) \Sp{drei Puncte und zwei Tangenten}

\noindent \Sp{gegeben sind, zu finden.}“

\NFolio{S1}{517}\Head{\HeadMark{I20-h3006}{Aufgabe 12}Aufgabe 12.}
„\Sp{Die gegenseitigen Durchschnittspuncte einer gegebenen Geraden und eines durch}

a) \Sp{vier Puncte und die Tangente in einem derselben,} oder

b) \Sp{vier Tangenten und den Berührungspunct einer derselben}

\noindent \Sp{gegebenen Kegelschnittes zu finden.}“

\Head{\HeadMark{I20-h3011}{Aufgabe 13}Aufgabe 13.}
„\Sp{Diejenigen Geraden, welche durch einen gegebenen Punct gehen und einen durch}

a) \Sp{vier Tangenten und den Berührungspunct einer derselben,} oder

b) \Sp{vier Puncte und die Tangente in einem derselben}

\noindent \Sp{gegebenen Kegelschnitt berühren, zu finden.}“

\Head{\HeadMark{I20-h3016}{Aufgabe 14}Aufgabe 14.}
„\Sp{Die gegenseitigen Durchschnittspuncte einer gegebenen Geraden und eines durch}

a) \Sp{drei Puncte und die Tangenten in zwei derselben,} oder

b) \Sp{drei Tangenten und die Berührungspuncte von zwei derselben}

\noindent \Sp{gegebenen Kegelschnittes zu finden.}“

\Head{\HeadMark{I20-h3021}{Aufgabe 15}Aufgabe 15.}
„\Sp{Diejenigen Geraden, welche durch einen gegebenen Punct gehen und einen durch}

a) \Sp{drei Tangenten und die Berührungspuncte von zwei derselben,} oder

b) \Sp{drei Puncte und die Tangenten in zwei derselben}

\noindent \Sp{gegebenen Kegelschnitt berühren, zu finden.}“

Wie man sieht, lassen sich z. B. die Aufgaben 8 und 9 mittelst der Aufgaben 4 und 5 auf die Aufgaben 2 und 3 zurückführen, ebenso die Aufgaben 10 und 11 mittelst der Aufgaben 6 und 7 auf die Aufgaben 2 und 3 u. s. w., woraus die Zahl der Auflösungen, welche jeder der gegenwärtigen Aufgaben möglicherweise zukommen können, leicht zu finden ist.

\Head{\HeadMark{I20-h3027}{Aufgabe 16}Aufgabe 16.}
„\Sp{Wenn von zwei Kegelschnitten zwei gemeinschaftliche (oder Durchschnitts-) Puncte und ausserdem von jedem insbesondere irgend drei Puncte gegeben sind, so soll man ihre übrigen zwei gemeinschaftlichen Puncte, sowie ihre vier gemeinschaftlichen Tangenten finden.}“

\NFolio{S1}{518}Es mögen die Kegelschnitte durch \(K\) und \(K_{1}\), ihre gegebenen zwei gemeinschaftlichen Puncte durch \(\mathfrak{R}\), \(\mathfrak{S}\), die übrigen gegebenen drei Puncte des Kegelschnittes \(K\) durch \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), die des \(K_{1}\) durch \(\mathfrak{A}_{1}\), \(\mathfrak{B}_{1}\), \(\mathfrak{C}_{1}\) bezeichnet und die gesuchten zwei gemeinschaftlichen Puncte \(\mathfrak{r}\), \(\mathfrak{s}\) genannt werden; dann kann die Aufgabe unter anderem z. B., wie folgt, gelöst werden:

Man ziehe etwa die Geraden \(\mathfrak{AR}\) und \(\mathfrak{BS}\), \(\mathfrak{CS}\), suche die Puncte \(\mathfrak{a}_{1}\) und \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), in welchen sie \(K_{1}\) (ausser in \(\mathfrak{R}\) und \(\mathfrak{S}\)) zum zweiten Mal schneiden --- welches bekanntlich mittelst des Lineals allein leicht geschehen kann, da fünf Puncte von \(K_{1}\) gegeben sind --- ziehe sofort die Geradenpaare \(\mathfrak{AB}\) und \(\mathfrak{a}_{1}\mathfrak{b}_{1}\), \(\mathfrak{AC}\) und \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), nenne die Puncte, in welchen sie sich kreuzen, beziehlich \(\mathfrak{p}\), \(\mathfrak{q}\), und ziehe die Gerade \(\mathfrak{pq}\), so ist diese eine (der gegebenen \(\mathfrak{RS}\) zugeordnete) gemeinschaftliche Secante der zwei Kegelschnitte \(K\), \(K_{1}\), so dass also nur noch nöthig ist, die Durchschnitte derselben mit einem der letzteren zu finden (Aufg. 2, \(a\)), um die in der Aufgabe verlangten Puncte \(\mathfrak{r}\), \(\mathfrak{s}\) zu haben.

Um andererseits die vier gemeinschaftlichen Tangenten zu finden, nehme man in der gegebenen Secante \(\mathfrak{RS}\) irgend einen Punct \(\mathfrak{P}\) an (welcher aber ausserhalb der Kegelschnitte liegt), ziehe aus demselben an jeden Kegelschnitt zwei Tangenten, suche sofort mittelst des Lineals die Berührungspuncte \(a\) und \(b\), \(a_{1}\) und \(b_{1}\) derselben und ziehe sodann die Geradenpaare \(aa_{1}\) und \(bb_{1}\), \(ab_{1}\) und \(ba_{1}\), die sich beziehlich in den Puncten \(A\), \(I\) schneiden, welche zugleich die Durchschnittspuncte der zwei gesuchten Paare gemeinschaftlicher Tangenten sind, so dass also diese letzteren sofort nach Aufgabe 3 gefunden werden.

Eine einfachere Auflösung der vorgelegten Aufgabe werde ich an einem anderen Orte mittheilen und beweisen.

\Head{\HeadMark{I20-h3033}{Aufgabe 17}Aufgabe 17.}
„\Sp{Wenn von zwei Kegelschnitten \(K\), \(K_{1}\) zwei gemeinschaftliche Tangenten \(A\), \(A_{1}\) und ausserdem von jedem insbesondere irgend drei Tangenten, etwa \(a\), \(b\), \(c\) und \(a_{1}\), \(b_{1}\), \(c_{1}\), gegeben sind, so soll man ihre übrigen zwei gemeinschaftlichen Tangenten sowie ihre vier gemeinschaftlichen Puncte finden.}“

Heissen die Puncte, in welchen \(A\) und \(A_{1}\) von \(a\), \(b\), \(c\) geschnitten werden, beziehlich \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\). Aus jedem der letzteren drei Puncte lege man an \(K_{1}\) eine zweite Tangente (welche nämlich ausser der schon vorhandenen \(A_{1}\) noch stattfindet), nenne die Puncte, in welchen sie die \(A\) schneiden, beziehlich \(\alpha\), \(\beta\), \(\gamma\), suche sofort mittelst des Hülfskreises in der Geraden \(A\) zu den drei Punctepaaren \(\mathfrak{a}\) und \(\alpha\), \(\mathfrak{b}\) und \(\beta\), \(\mathfrak{c}\) und \(\gamma\) die zwei Puncte \(\mathfrak{r}\) und \(\mathfrak{s}\) und lege endlich aus jedem dieser Puncte eine (zweite) Tangente an \(K\) (oder \(K_{1}\)), so werden dieselben auch \(K_{1}\) (oder \(K\)) \NFolio{S1}{519}berühren, und mithin die gesuchten zwei gemeinschaftlichen Tangenten sein. --- Die gemeinschaftlichen Puncte der Kegelschnitte werden sofort auf eine entsprechende Weise gefunden, wie bei der vorigen Aufgabe die gemeinschaftlichen Tangenten.

Es lassen sich nun weiter eine Menge Aufgaben aufstellen, welche aus den zwei letzten (16 und 17) und aus den früheren Aufgaben zusammengesetzt sind, wie z. B. die folgenden:

\Head{\HeadMark{I20-h3037}{Aufgabe 18}Aufgabe 18.}
„\Sp{Wenn von zwei Kegelschnitten zwei gemeinschaftliche Puncte und nebstdem von jedem insbesondere irgend drei Tangenten gegeben sind, so soll man ihre übrigen gemeinschaftlichen Puncte, sowie ihre gemeinschaftlichen Tangenten finden.}“

\Head{\HeadMark{I20-h3039}{Aufgabe 19}Aufgabe 19.}
„\Sp{Wenn von zwei Kegelschnitten zwei gemeinschaftliche Tangenten und nebstdem von jedem insbesondere irgend drei Puncte gegeben sind, so soll man ihre übrigen gemeinschaftlichen Tangenten, sowie ihre gemeinschaftlichen Puncte finden.}“

\Center{U. s. w.}
Die Lösung aller solcher Aufgaben hat, wie die obigen Beispiele zur Genüge zeigen, gar keine Schwierigkeit, so dass ich es nicht für nöthig erachte, mich weiter darauf einzulassen. Denn man wird leicht bemerken, dass z. B. die Aufgabe 18 im Allgemeinen zufolge der Endbemerkung in der Auflösung von 7, 16 Fälle umfasst, wovon jeder insbesondere sich auf die Aufgabe 16 bringen lässt. Aehnlich verhält es sich mit 19.

Von den Aufgaben über Kegelschnitte will ich hier nur noch das folgende Paar hinzufügen:

\Head{\HeadMark{I20-h3044}{Aufgabe 20}Aufgabe 20.}
„\Sp{In einen durch irgend fünf Puncte (oder durch irgend fünf Bedingungen) gegebenen Kegelschnitt ein \(n\)-Eck zu beschreiben, welches zugleich irgend einem gegebenen \(n\)-Eck umschrieben ist (d. h. dessen Seiten zugleich nach bestimmter Ordnung durch \(n\) beliebige gegebene Puncte gehen).}“

\Head{\HeadMark{I20-h3046}{Aufgabe 21}Aufgabe 21.}
„\Sp{Um einen durch irgend fünf Tangenten gegebenen Kegelschnitt ein \(n\)-Eck zu beschreiben, welches zugleich irgend einem gegebenen \(n\)-Seit eingeschrieben ist (d. h. dessen Ecken zugleich nach der Reihe in \(n\) beliebigen Geraden liegen).}“

Von diesen zwei Aufgaben hat die erste, oder vielmehr nur ein besonderer Fall derselben, eine seltene Berühmtheit erlangt, indem nämlich \NFolio{S1}{520}die bedeutendsten Mathematiker sich damit beschäftigt haben\Fn{Man sehe \Name{Klügel}'s \Sp{Mathematisches Wörterbuch}, Th. III. Art. \Sp{Kreis}, § 115, S. 155 und ausserdem die späteren Arbeiten über denselben Gegenstand von den Mathematikern \Name{Gergonne}, \Name{Encontre}, \Name{Servois}, \Name{Rochat}, \Name{Brianchon}, \Name{Poncelet}, \Name{Lhuilier}, etc., in den \emph{Annales de Mathématiques}, t. I. und VIII., im \emph{Journal de l'École Polytechnique}, cahier X., etc.}. Das Verfahren, durch welches dieselbe mittelst der hier gestatteten Hülfsmittel gelöst werden kann, besteht der Hauptsache nach z. B. in Folgendem:

Der Kegelschnitt heisse \(M_{2}\) und das gegebene \(n\)-Eck \(N_{2}\). Durch irgend drei der fünf gegebenen Puncte des Kegelschnittes, die etwa durch \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\) bezeichnet werden mögen, ist ein Kreis bestimmt; er heisse \(M_{1}\). Zuvörderst lassen sich nun mittelst des Hülfskreises \(M\) die Aehnlichkeitspuncte \(A\) und \(I\) der Kreise \(M\), \(M_{1}\) finden (wozu man von \(M_{1}\) nicht mehr als jene drei Puncte nöthig hat). Mittelst \(A\) und \(I\) bestimme man irgend zwei neue Puncte des Keises\Sic{112} \(M_{1}\), etwa \(\mathfrak{d}_{1}\), \(\mathfrak{e}_{1}\). Sodann lässt sich für \(M_{1}\) und \(M_{2}\), da von jedem fünf Puncte gegeben sind, ein Projectionspunct (der nämlich in den meisten Fällen der Durchschnittspunct zweier gemeinschaftlichen Tangenten derselben ist) finden; er heisse \(P\). Mittelst \(P\) und einer gemeinschaftlichen Secante von \(M_{1}\) und \(M_{2}\), etwa der Secante \(\mathfrak{a}_{2}\mathfrak{b}_{2}\), findet man sofort das zu \(M_{1}\) gehörige \(n\)-Eck \(N_{1}\), welches dem zu \(M_{2}\) gehörigen gegebenen \(n\)-Ecke \(N_{2}\) entspricht; und sodann findet man ferner mittelst \(A\) und \(I\) leicht das zu \(M\) gehörige \(n\)-Eck \(N\), welches dem zu \(M_{1}\) gehörigen \(n\)-Ecke \(N_{1}\) entspricht. Hierauf beschreibe man mittelst des Lineals allein in den gezeichnet vorliegenden Kreis \(M\) ein \(n\)-Eck \(\mathfrak{N}\), welches zugleich dem gegebenen \(n\)-Eck \(N\) umschrieben ist\Fn{Dieses geschieht z. B. nach dem Verfahren, welches \Name{Poncelet} in den \emph{Annales de Mathématiques}, t. VIII. zuerst bekannt gemacht hat.}, suche sofort mittelst \(A\) und \(I\) das ihm in Bezug auf den Aehnlichkeitspunct \(A\) (oder \(I\)) entsprechende, zum Kreise \(M_{1}\) gehörige \(n\)-Eck \(\mathfrak{N}_{1}\), und sodann (mittelst \(P\) und \(\mathfrak{a}_{2}\mathfrak{b}_{2}\)) das diesem entsprechende zum Kegelschnitte \(M_{2}\) gehörige \(n\)-Eck \(\mathfrak{N}_{2}\), so wird dieses letztere der Forderung der Aufgabe genugthun. Auf entsprechende Weise kann auch die andere Aufgabe (21) gelöst werden.

\Sp{Anmerkung.} Die vorstehenden Aufgaben, von der zweiten an, sind, wie man bemerken wird, nach dem sogenannten Gesetze der Dualität einander paarweise zugeordnet, nämlich: 2 und 3, 4 und 5, \(\ldots\), 20 und 21.

\ShortRule
\Head{\HeadMark{I20-h3052}{Aufgabe 22}Aufgabe 22.}
„\Sp{Wenn irgend ein Punct \(a_{1}\)} (\Go{or-fig-I20.25}{Fig. 25}) \Sp{eines Kreises und dessen Mittelpunct \(M_{1}\) gegeben sind, wovon der letztere jedoch als unzugänglich vorausgesetzt wird, so soll man beliebig viele andere \NFolio{S1}{521}Puncte des Kreises finden.}“ Wenn z. B. der Punct \(M_{1}\) durch irgend einen hohen Gegenstand, etwa durch einen Thurm oder Baum etc., der sich auf einer kleinen Insel oder in der Mitte einer Stadt befindet, gegeben ist, so dass man nicht leicht von allen Seiten durch den Raum \(RS\) hindurch zu demselben gelangen, wohl aber ihn aus dem Puncte \(a_{1}\) und aus anderen Puncten \(M\), \(A\), \(a\), \(\ldots\) sehen kann, und wenn verlangt wird, man soll um das die Insel umgebende Wasser \(RS\) oder um die Stadt einen kreisförmigen Weg, Kanal etc. herumführen, welcher durch den gegebenen Punct \(a_{1}\) geht, und in dessen Mittelpunct der Gegenstand \(M_{1}\) steht, so kann \Sp{ein Mann allein} mit wenig Hülfsmitteln, nämlich mittelst Stäben und einer Kette (oder Schnur) von bestimmter Länge beliebig viele Puncte, durch welche der genannte Weg etc. führt, wie folgt, finden:

\Figs{\OneFig{I20.25}{25}}
Man setze in \(a_{1}\) einen Stab und nehme in der Richtung \(M_{1}a_{1}\), nach welcher \(M_{1}\) sichtbar ist, zwei beliebige gleiche Strecken, etwa \(a_{1}m = mn\), und setze in \(m\), \(n\) ebenfalls Stäbe. Auf einem ebenen Platze stecke man eine Gerade \(ab\) ab, welche mit \(a_{1}mn\) parallel ist (\Go{or-I20-s6}{§ 6}, I), setze in dem Puncte \(M\), den man als Mittelpunct des Hülfskreises annimmt, einen Stab, der von einem an dem einen Ende der Kette befindlichen Ringe lose umschlossen wird, und nehme \(Ma = Mb =\) der Länge der Kette und setze in \(a\) und \(b\) Stäbe. Nun setze man ferner in \(A\), wo sich die Geraden \(a_{1}a\) und \(M_{1}M\) kreuzen, sowie in \(I\), wo sich die Geraden \(a_{1}b\) und \(M_{1}M\) durchschneiden, einen Stab, so lassen sich alsdann mit Hülfe dieser Vorbereitungen leicht so viele Puncte des Kreises \(M_{1}\) finden, als man will. Denn man spanne z. B. die Kette nach einer beliebigen Richtung, etwa nach \(c\) hin, aus, setze hier einen Stab und spanne sie sodann nach der gerade entgegengesetzten Richtung bis \(d\) aus, und setze hier auch einen Stab, so ist sowohl der Durchschnitt der Geraden \(Ac\) und \(dI\), als der Geraden \(Ad\) und \(cI\), also sowohl \(c_{1}\), als \(d_{1}\) ein Punct des Kreises \(M_{1}\).

Fänden solche Hindernisse statt, dass man nicht über den Raum \(R\) hinwegsehen, also nicht aus \(A\) und \(I\) nach \(c_{1}\) sehen könnte, so würde man vorerst nur die erforderliche Menge von Puncten längs des sichtbaren Bogens \(a_{1}d_{1}\) bestimmen und sodann den Hülfskreis anderswo annehmen, um einen neuen Bogen zu erhalten oder um den vorigen zu verlängern, und so würde man fortfahren, bis der Kreis \(M_{1}\) vollständig wäre.

Wären anstatt des Mittelpunctes \(M_{1}\) des zu construirenden Kreises und des einen Punctes \(a_{1}\) in dem Umfange desselben irgend drei Puncte des letzteren, etwa \(a_{1}\), \(d_{1}\), \(e_{1}\), gegeben, so liesse sich die Aufgabe z. B. folgendergestalt lösen:

Man stecke irgend ein Dreieck \(ade\) ab, dessen Seiten den Seiten des gegebenen Dreiecks \(a_{1}d_{1}e_{1}\) beziehlich parallel sind; suche den Mittelpunct \(M\) des Kreises \(ade\) (d. h. des dem Dreiecke \(ade\) umschriebenen Kreises), \NFolio{S1}{522}sowie die Aehnlichkeitspuncte \(A\), \(I\) der Kreise \(ade\), \(a_{1}d_{1}e_{1}\) und verfahre sodann ebenso, wie oben. Um nämlich z. B. die Gerade \(ad\) mit der durch die zwei Puncte \(a_{1}\) und \(d_{1}\) gegebenen Geraden \(a_{1}d_{1}\) parallel zu ziehen, ist es nöthig, die letztere über einen ihrer Endpuncte hinaus zu verlängern, um in dieser Verlängerung zwei gleiche Strecken annehmen zu können, wie vorhin die Strecken \(a_{1}m = mn\). Dieses Verlängern ist aber bekanntlich auch in demjenigen Falle möglich, wo weder einer der beiden Endpuncte \(a_{1}\), \(d_{1}\) aus dem anderen zu sehen, noch die zwischen ihnen befindliche Strecke (von \(a_{1}\) bis \(d_{1}\)) zugänglich ist, sondern wenn nur dieselben von der Seite her, wie etwa aus \(B\), sichtbar sind\Fn{Man sehe „\Sp{Handbuch des Feldmessens und Nivellirens}“ von \Name{Crelle}, Berlin 1826, § 67, S. 116, wo unter anderen auch diese Aufgabe mit Umsicht behandelt wird.}. Gleiches gilt von den übrigen Seitenpaaren \(ae\) und \(a_{1}e_{1}\), \(de\) und \(d_{1}e_{1}\). Die einander ähnlichen Dreiecke \(a_{1}d_{1}e_{1}\), \(ade\) sind alsdann entweder \Sp{gleichliegend} oder \Sp{ungleichliegend}; im ersten Falle, welcher in der gegenwärtigen Figur stattfindet, schneiden sich die Geraden, welche durch die entsprechenden Ecken der Dreiecke gehen, wie etwa die Geraden \(a_{1}a\) und \(d_{1}d\), im \Sp{äusseren} Aehnlichkeitspuncte \(A\), u. s. w.

\selectlanguage{german}\frenchspacing
\UnitStart{I21}{No. 21}{21. Anmerkungen zum ersten Bande (1881)}
\Source{Weierstrass and his helpers, 1881}
\PaperTitle{\NFolio{S1}{523}Anmerkungen zu den Abhandlungen des ersten Bandes\Fn{In diesen Anmerkungen sind diejenigen Stellen der im vorliegenden Bande enthaltenen \Name{Steiner}'schen Arbeiten angegeben, an denen bei der Revision Irrthümer, die sich nicht sofort als Schreib- oder Rechenfehler zu erkennen gaben, bemerkt worden sind, oder welche einer Erläuterung zu bedürfen schienen. Dabei ist jedoch Folgendes zu bemerken. Bei der grossen Menge von Sätzen, die \Name{Steiner} ohne Beweis giebt, war es unmöglich, die Richtigkeit aller dieser Sätze festzustellen. Dieselben sind daher durchgehends so, wie \Name{Steiner} sie ausgesprochen, beibehalten worden, selbst wenn sie zu Bedenken Anlass gaben. Grammatikalische Verstösse und stylistische Unebenheiten, die sich an manchen Stellen fanden, sind da, wo es ohne eingreifende Veränderung des Textes geschehen konnte, beseitigt worden. Einige Abweichungen des Textes der neuen Ausgabe von dem ursprünglichen haben aber darin ihren Grund, dass in den im \Name{Crelle}'schen Journal erschienenen Abhandlungen \Name{Steiner}'s von der Hand des Herausgebers, wie aus den erhaltenen Manuscripten hervorgeht, an einigen Stellen stylistische Veränderungen vorgenommen worden sind, welche in den meisten Fällen keine Verbesserungen waren, so dass es angemessen erschien, solche Stellen in der ursprünglichen Fassung abdrucken zu lassen. \emph{W.}}.}
\Head{\HeadMark{I21-h3058}{Einige geometrische Betrachtungen}Einige geometrische Betrachtungen.}
\textbf{1)} \Go{or-f-S1-51}{S. 51}, Satz (c). Wenn die beiden Kreise \(M_{1}\), \(M_{2}\) einander äusserlich berühren, so kann auch der Fall eintreten, dass einer der beiden Kreise \(m_{1}\), \(m_{2}\), z. B. \(m_{2}\) die drei übrigen einschliessend berührt, und es ist alsdann nicht
\[2 + \frac{M_{1}P_{1}}{r_{1}} = \frac{M_{2}P_{2}}{r_{2}},\]
sondern
\[2 - \frac{M_{1}P_{1}}{r_{1}} = \frac{M_{2}P_{2}}{r_{2}}.\]
Deshalb ist hier durch den Zusatz, dass die Kreise \(m_{1}\), \(m_{2}\) sich äusserlich berühren sollen, die von \Name{Steiner} angegebene Gleichung richtig gestellt worden, des anderen Falles aber in einer \Go{or-f-S1-50}{S. 50}, Z. 4 dem Beweise des Satzes (c) hinzugefügten Bemerkung Erwähnung geschehen, was nöthig war, weil später (\Go{or-f-S1-62}{S. 62}) gerade dieser Fall in Betracht kommt.

\NFolio{S1}{524}\textbf{2)} \Go{or-f-S1-62}{S. 62}, Z. 4. Im Original finden sich statt der hier angegebenen drei Gleichungen die folgenden:
\[\frac{P_{1}}{R} + 2 = \frac{h_{1}}{R_{1}}, \quad \frac{P_{2}}{R} + 2 = \frac{h_{2}}{R_{2}}, \quad \frac{P_{3}}{R} + 2 = \frac{h_{3}}{R_{3}},\]
welche nach dem eben Bemerkten nicht richtig sind. Gleichwohl ist die Endformel (2) richtig, was sich dadurch erklärt, dass in der Rechnung zweimal ein Zeichenfehler vorkommt.

\textbf{3)} Es könnte scheinen, als ob \Name{Steiner} die in No. 29 behandelte Aufgabe nicht vollständig gelöst habe. Denn einmal betrachtet er nur den Fall, wo je zwei der gegebenen Kreise \(M_{1}\), \(M_{2}\), \(M_{3}\) einander äusserlich berühren, und zweitens lässt er ausser Acht, dass es nicht immer einen Kreis giebt, der die gegebenen Kreise alle drei einschliessend berührt, dann aber zwei Kreise, welche jeden der gegebenen äusserlich berühren, existiren. Indessen reichen die Schlussgleichungen (8, 9) zur Erledigung der Aufgabe in allen Fällen aus. Wenn nämlich von vier Kreisen, deren Mittelpuncte nicht in einer geraden Linie liegen, jeder die drei anderen berührt, so können nur zwei Fälle eintreten: entweder berühren je zwei einander äusserlich, und dann gilt die Gleichung (8), oder drei berühren einander äusserlich, der vierte aber berührt jeden von ihnen einschliessend, und dann besteht, wenn man unter \(Q\) den reciproken Werth des Radius des letzteren Kreises versteht, die Gleichung (9). Setzt man ferner fest, dass in dem zweiten Falle der Radius des Kreises, welcher die übrigen einschliessend berührt, als eine negative Grösse betrachtet werden solle, so gilt die Gleichung (8) ganz allgemein. Aus derselben erhält man dann, wenn die Kreise \(M_{1}\), \(M_{2}\), \(M_{3}\) als gegeben angenommen werden, für \(q\) zwei Werthe, die mit \(q'\), \(q''\) bezeichnet werden mögen:
\[\begin{aligned} q' &= q_{1} + q_{2} + q_{3} + 2\sqrt{q_{2}q_{3} + q_{3}q_{1} + q_{1}q_{2}} \\ q'' &= q_{1} + q_{2} + q_{3} - 2\sqrt{q_{2}q_{3} + q_{3}q_{1} + q_{1}q_{2}}. \end{aligned}\]
Daraus folgt
\[\begin{aligned} q'q'' &= q_{1}^{2} + q_{2}^{2} + q_{3}^{2} - 2q_{2}q_{3} - 2q_{3}q_{1} - 2q_{1}q_{2} \\ &= (\sqrt{q_{1}}\Sic{113} + \sqrt{q_{2}} + \sqrt{q_{3}})(\sqrt{q_{2}} + \sqrt{q_{3}} - \sqrt{q_{1}})(\sqrt{q_{3}} + \sqrt{q_{1}} - \sqrt{q_{2}})(\sqrt{q_{1}} + \sqrt{q_{2}} - \sqrt{q_{3}}). \end{aligned}\]
Berührt nun von den gegebenen Kreisen jeder die beiden anderen äusserlich, so sind \(q_{1}\), \(q_{2}\), \(q_{3}\) alle drei positiv, von den drei Grössen
\[\sqrt{q_{2}} + \sqrt{q_{3}} - \sqrt{q_{1}}, \quad \sqrt{q_{3}} + \sqrt{q_{1}} - \sqrt{q_{2}}, \quad \sqrt{q_{1}} + \sqrt{q_{2}} - \sqrt{q_{3}}\]
aber kann eine negativ oder gleich Null sein; es ist also \(q'\) stets positiv, \(q''\) aber kann sowohl einen positiven als einen negativen Werth erhalten, und auch gleich Null werden. Der zu \(q'\) gehörige Kreis berührt die gegebenen Kreise stets äusserlich, der zu \(q''\) gehörige dagegen berührt dieselben äusserlich oder einschliessend, je nachdem \(q''\) positiv oder negativ ist, und geht in eine gerade Linie über, wenn \(q'' = 0\).

Berührt einer der gegebenen Kreise, z. B. \(M_{1}\), die beiden anderen einschliessend, so ist in den vorstehenden Gleichungen \(q_{1}\) negativ zu nehmen, so dass sich \(q'q''\) als eine positive Grösse ergiebt. Es ist aber, da \(q_{1}\) dem absoluten Betrage nach kleiner als jede der Grössen \(q_{2}\), \(q_{3}\) ist, auch \(q_{1} + q_{2} + q_{3}\), und somit sowohl \(q'\) als \(q''\) positiv. Es existiren demnach in diesem Falle zwei Kreise, welche beide die gegebenen äusserlich berühren.

\textbf{4)} \Go{or-f-S1-75}{S. 75}, Z. 27. Die Gleichung
\[q = Qx^{2} + 2x\] \NFolio{S1}{525}ist in No. 27 nur für den Fall, dass \(x\) eine ganze Zahl ist, bewiesen worden, während hier dieser Grösse beliebige Werthe sollen beigelegt werden können.

\Head{\HeadMark{I21-h3064}{Ueber die Theilung der Ebenen und des Raumes}Ueber die Theilung der Ebenen und des Raumes.}
\textbf{5)} \Go{or-f-S1-82}{S. 82}, Z. 17. Es wird hierbei vorausgesetzt, dass wenigstens zwei Systeme von Parallelen vorhanden seien.

\Head{\HeadMark{I21-h3066}{Verwandlung und Theilung sphärischer Figuren durch Construction}Verwandlung und Theilung sphärischer Figuren durch Construction.}
\textbf{6)} Die Figuren zu dieser Abhandlung sind unter Anwendung stereometrischer Projection neu gezeichnet worden, so dass sämmtliche Winkel in der Zeichnung den Winkeln, deren Bild sie vorstellen, gleich sind.

\textbf{7)} \Go{or-f-S1-115}{S. 115}, Z. 12. Die letzten Angaben sind nicht richtig; denn wäre \(HG\) mit \(PC\) parallel, so hätte man
\[\triangle PCH = \triangle PCG\]
oder
\[\begin{aligned} PIL + ILCK + CKH &= PIL + PFI + ILCK + FIKG, \\ \triangle CKH &= \triangle PFI + FIKG, \end{aligned}\]
während
\[\triangle CKH = \triangle\Sic{114} FIKG\]
werden soll.

\Head{\HeadMark{I21-h3069}{Aufgaben und Lehrsätze}Aufgaben und Lehrsätze.}
\textbf{8)} \Go{or-f-S1-128}{S. 128}, Lehrsatz 10. Wie \Name{Steiner} an einer anderen Stelle (\Go{or-f-S1-454}{S. 454}, Lehrsatz 78) selbst bemerkt, ist der besondere Fall hier unrichtig angegeben, denn es treffen sich nicht nothwendig alle vier Lothe in einem Puncte, sobald sich irgend zwei von ihnen schneiden, sondern es folgt dann nur, dass auch die beiden anderen Lothe sich schneiden

\textbf{9)} \Go{or-f-S1-130}{S. 130}, Z. 5. In der Formel für \(\frac{R_{2}}{R_{1}}\) findet sich im Original ein Irrthum.

\Head{\HeadMark{I21-h3072}{Bemerkungen zu einer Aufgabe in Crelle’s Journal Band III}Bemerkungen zu einer Aufgabe in \Name{Crelle}'s Journal Band III.}
\textbf{10)} In den Gleichungen (7, 8) auf \Go{or-f-S1-166}{S. 166} und in den Gleichungen (III, V) auf \Go{or-f-S1-168}{S. 168} finden sich im Original Irrthümer.

\Head{\HeadMark{I21-h3074}{Théorèmes relatifs aux sections coniques}Théorèmes relatifs aux sections coniques.}
\textbf{11)} \Go{or-f-S1-202}{S. 202}, Z. 11 v. u. ist circonscrites statt inscrites,

\Go{or-f-S1-202}{S. 202}, Z. 10 v. u. sommets statt cotés\Sic{115},

\Go{or-f-S1-203}{S. 203}, Z. 3 v. u. passant par les trois points \(\alpha\), \(\beta\), \(\gamma\) statt circonscrite au quadrilatère

\noindent gesetzt worden.

\Head{\HeadMark{I21-h3079}{Cercles touchant trois droites, et sphères touchant quatre plans}Cercles touchant trois droites, et sphères touchant quatre plans.}
\textbf{12)} \Go{or-f-S1-214}{S. 214}. In der Formel für \(\sin\frac{1}{2}\tau\) findet sich im Original ein Irrthum.

\textbf{13)} \Go{or-f-S1-218}{S. 218}. In den Gleichungen (7) und (8) kann nur das obere Zeichen gelten, da unter den gemachten Voraussetzungen \(a - b\), \(c - d\), \(a - c\), \(b - d\) sämmtlich positiv sind.

\NFolio{S1}{526}\Head{\HeadMark{I21-h3082}{Théorèmes sur l’Hexagrammum mysticum}Théorèmes sur l'Hexagrammum mysticum.}
\textbf{14)} \Go{or-f-S1-224}{S. 224} und 225. Die hier aufgestellten Sätze bedürfen einer Berichtigung, die von \Name{Steiner} selbst in der „Systematischen Entwickelung“ (\Go{or-f-S1-451}{S. 451} dieser Ausgabe, Lehrsatz 54) gegeben worden ist, nachdem bereits \Name{Plücker} (\Name{Crelle}'s Journal, B. V. \Go{or-f-S1-280}{S. 280}) an die Stelle der Sätze \(3^{0}\) bis \(8^{0}\) die folgenden substituirt hatte:

\begin{Facing}
\(3^{0}\). Ces vingt points appartiennent à quinze droites \(\delta\), dont chacune en contient quatre, de sorte que par chacun des vingt points passent trois de ces quinze droites.

\Across
\(3^{0}\). Ces vingt droites concourent en quinze points \(\varpi\), par chacun desquels en passent quatre, de sorte que chacune des vingt droites contient trois de ces quinze points.

\end{Facing}

\(4^{0}\). Les soixante points \(P\) sont les pôles respectifs des vingt\Sic{116} droites \(D\).

\(5^{0}\). Les vingt points \(p\) sont les pôles respectifs des vingt droites \(d\).

\(6^{0}\). Les quinze points \(\varpi\) sont les pôles respectifs des quinze droites \(\delta\).

\Head{\HeadMark{I21-h3089}{Théorèmes de géométrie}Théorèmes de géométrie.}
\textbf{15)} \Go{or-f-S1-225}{S. 225}--227. Die hier aufgestellten Theoreme sind zum Theil schon in vorhergehenden Abhandlungen \Name{Steiner}'s erledigt. (Man vergl. S. 17--76 und \Go{or-f-S1-129}{S. 129}, Lehrsatz 12 dieser Ausgabe.)

\Head{\HeadMark{I21-h3091}{Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander}Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander.}
\textbf{16)} Von diesem Werke, das laut der Vorrede auf sieben Theile angelegt war, ist nur der erste Theil erschienen. In dieser Ausgabe desselben sind einige Veränderungen in den Bezeichnungen vorgenommen worden, indem das von \Name{Steiner} im Allgemeinen befolgte Princip, Puncte durch deutsche, Gerade durch lateinische und Ebenen durch griechische Buchstaben zu bezeichnen, strenger als im Original durchgeführt ist. Als Regel ist dabei festgehalten, kleine Buchstaben anzuwenden, wenn die zu bezeichnenden Puncte, Geraden und Ebenen als Elemente eines Gebildes auftreten, dagegen den Mittelpunct eines Strahlbüschels und die als Träger einer Punctreihe betrachteten Geraden durch grosse Buchstaben zu bezeichnen. Consequenterweise hätte auch zur Bezeichnung der Axe eines Ebenenbüschels überall ein grosser lateinischer Buchstabe gebraucht werden sollen, doch ist, um zu starke Aenderungen zu vermeiden, hiervon mehrfach, namentlich in dem letzten Abschnitte des Werks und in der „Allgemeinen Anmerkung“ abgewichen worden.

\textbf{17)} \Go{or-f-S1-251}{S. 251} (8). Obwohl \Name{Steiner} in der Anmerkung auf \Go{or-f-S1-247}{S. 247} darauf hingewiesen hat, dass man, um aus dem Werthe eines Doppelverhältnisses, wenn drei seiner Elemente gegeben sind, das vierte unzweideutig bestimmen zu können, die Verschiedenheit der Lage der Elemente gegen einander durch die Zeichen \(+\) und \(-\) bemerklich machen müsse, so hat er doch von diesem Hülfsmittel nirgends Gebrauch gemacht, und deswegen auch den Werth eines Doppelverhältnisses aus vier harmonischen Elementen nicht, wie es gegenwärtig allgemein geschieht, gleich \(-1\), sondern schlechthin gleich 1 angegeben.

\textbf{18)} \Go{or-f-S1-258}{S. 258}, Z. 3. Die Figur 1, auf die hier verwiesen wird, ist für den vorliegenden Zweck nicht passend angeordnet, weil hier vorausgesetzt wird, dass die Puncte \(\mathfrak{a}\), \(\mathfrak{b}\) durch die Puncte \(\mathfrak{c}\), \(\mathfrak{d}\) harmonisch getrennt werden.

\textbf{19)} \Go{or-f-S1-294}{S. 294}, Z. 32 rechts. Hier ist \(\mathrm{n}\)-Seit statt \(\mathrm{n}\)-Eck gesetzt worden.

\NFolio{S1}{527}\textbf{20)} \Go{or-f-S1-304}{S. 304}. In der Anmerkung steht im Original statt der Formel
\[3.4.5 \ldots (\mathrm{n} - 1)\]
irrthümlicherweise
\[3.4.5 \ldots \mathrm{n}.\]

\textbf{21)} \Go{or-f-S1-352}{S. 352}, Z. 20. \Name{Steiner} bezieht sich hier auf die in seinen späteren Vorlesungen eingeführten Punct- und Strahlensysteme (Involutionen), die aus projectivisch auf einander bezogenen einfachen Gebilden bei involutorischer Lage derselben entspringen, sowie auf das ebene Polarsystem (Involutionsnetz).

\textbf{22)} \Go{or-f-S1-359}{S. 359}, Z. 9 links. Hier ist „Vierseits“ statt „Vierecks“ gesetzt worden.

\textbf{23)} \Go{or-f-S1-388}{S. 388}, Anm. Unter dem „rechtwinkligen dreiflächigen Körperwinkel“ ist hier ein solches Dreiflach zu verstehen, in welchem zwei Ebenen senkrecht zu einander stehen; die dritte Ebene heisst dann die „Hypotenusen-Fläche“.

\textbf{24)} \Go{or-f-S1-396}{S. 396}, Z. 1 und 2 v. u. Vgl. die vorhergehende Anm. (20).

\textbf{25)} \Go{or-f-S1-442}{S. 442}. Die Frage (15) muss modificirt werden, da der gesuchte Ort der in Rede stehenden Geraden nicht eine Fläche bildet, sondern das gesammte Secanten-System einer Raumcurve dritter Ordnung.

\Head{\HeadMark{I21-h3102}{Geometrische Constructionen}Geometrische Constructionen.}
\textbf{26)} \Go{or-f-S1-472}{S. 472}, Z. 15 v. u. Hier ist
\[CE:ED = CB:DB\]
statt
\[CE:ED = DB:CB\]
gesetzt worden.

\textbf{27)} \Go{or-f-S1-479}{S. 479}, Z. 4 v. u. Hier ist
\[\mathfrak{hi} \text{ statt } \mathfrak{fi}\]
gesetzt.

\ShortRule
\Head{\HeadMark{I21-h3106}{Berichtigung}Berichtigung.}
\Go{or-f-S1-359}{S. 359}, Z. 7 rechts muss es heissen
\[(\mathrm{aa}_{2}) \text{ statt } (\mathrm{aa}_{3}).\]

\selectlanguage{german}\frenchspacing
\clearpage\VolumeStart{II0}{Zweiter Band, 1834--1868}
\UnitStart{II0}{PREFACE}{Vorrede}
\Source{Weierstrass, preface to volume II, 1882}
\PaperTitle{\NFolio{S2}{V}Vorrede.}
Indem ich den zweiten (und letzten) Band der Werke \Name{Steiner}'s dem mathematischen Publikum übergebe, habe ich zunächst zu bemerken, dass die in mehreren, an mich gerichteten Zuschriften ausgesprochene und, wie ich höre, von Vielen getheilte Erwartung, es werde dieser Band eine Reihe interessanter, noch nicht veröffentlichter Mittheilungen aus dem \Name{Steiner}'schen Nachlasse bringen, auf einer falschen Vorstellung von dem Inhalte dieses Nachlasses beruht. Nach der Auskunft, die der Besitzer desselben, Herr Professor \Name{Geiser} in Zürich, mir zu geben die Güte hatte, besteht er hauptsächlich aus den Vorarbeiten und den verschiedenen Redactionsentwürfen zu einer Anzahl der bereits veröffentlichten Abhandlungen, und es würde das in demselben enthaltene Material, wenn es nutzbar gemacht werden sollte, einer durchgreifenden Bearbeitung in derselben Weise bedürfen, wie sie denjenigen Stücken, welche den von den Herren \Name{Schröter} und \Name{Geiser} herausgegebenen Vorlesungen \Name{Steiner}'s zum Grunde liegen, zutheil geworden ist. Eine Verwerthung des Nachlasses für die von mir im Auftrage der Akademie besorgte neue Ausgabe der Werke \Name{Steiner}'s, welche nur die von diesem selbst veröffentlichten oder im Wesentlichen druckfertig hinterlassenen Arbeiten enthalten \NFolio{S2}{VI}sollte, war also ausgeschlossen. (Vergl. die Vorrede zum ersten Bande von \Name{Jacobi}'s gesammelten Werken.) Nur einige Zusätze, die von \Name{Steiner} mehreren Abhandlungen nach deren Herausgabe handschriftlich beigefügt und von Herrn \Name{Geiser} mir mitgetheilt worden sind, konnten in die diesem Bande angehängten „Anmerkungen und Zusätze“ aufgenommen werden. Ausserdem habe ich mir erlaubt, eine schon früher nach einer mündlichen Mittheilung \Name{Steiner}'s von mir veröffentlichte Notiz über die seitdem so bekannt gewordene „\Name{Steiner}'sche Fläche“ wieder abdrucken zu lassen, sowie bei dieser Gelegenheit eine nicht uninteressante, auf eine andere Fläche vierten Grades sich beziehende und von \Name{Steiner} mir vorgelegte Aufgabe mitzutheilen.

Zwei der bedeutendsten Abhandlungen \Name{Steiner}'s, in denen er die Ergebnisse seiner langjährigen Untersuchungen „über Maximum und Minimum bei den Figuren in der Ebene, auf der Kugelfläche und im Raum überhaupt“, niedergelegt hat, waren bisher nur in französischen Uebersetzungen bekannt. \Name{Steiner} hatte nämlich diese Arbeiten der Pariser Akademie vorgelegt, und zwar in deutscher Sprache, auf \Name{Liouville}'s, des Berichterstatters, Wunsch aber in dessen Journal die erste Abhandlung in französischer Sprache erscheinen lassen, was zur Folge hatte, dass nicht nur diese, sondern auch die zweite Abhandlung später im \Name{Crelle}'schen Journal in derselben Sprache veröffentlicht wurde. Glücklicherweise ist aber \Name{Steiner}'s Originalmanuscript erhalten geblieben und mir von Herrn \Name{Geiser} mit dankenswerthestem Entgegenkommen zur Verfügung gestellt worden. Die Vergleichung desselben mit den genannten Uebersetzungen liess sofort erkennen, dass es vor diesen, in denen an nicht wenigen Stellen der Sinn verfehlt, oder der Ausdruck nicht klar und bestimmt genug ist, hie und da auch Fehler vorkommen, die das Original nicht hat, \NFolio{S2}{VII}bedeutende Vorzüge besitze. Ich habe es deshalb für geboten erachtet, bei der neuen Ausgabe der in Rede stehenden Abhandlungen den ursprünglichen \Name{Steiner}'schen Text wieder herzustellen, um so mehr, als das gedachte Manuscript so sorgfältig ausgearbeitet ist, dass es mit Ausahme\Sic{117} sehr weniger Stellen ganz unverändert abgedruckt werden konnte.

Sämmtliche Abhandlungen dieses Bandes sind --- in ähnlicher Weise, wie es bei denen des ersten Bandes geschehen ist --- vor dem Abdrucke theils von Herrn Professor \Name{Kiepert} (Bogen 1--20), theils von Herrn Dr. \Name{Schur} (Bogen 21--42), und dann bei der Correctur noch einmal von dem ersteren sorgfältig revidirt worden. Indem ich beiden Herren für die Hülfe, die sie mir geleistet, meinen aufrichtigsten Dank ausspreche, habe ich noch hinzuzufügen, dass von Herrn \Name{Kiepert} --- ohne dessen eifrige Mitwirkung es mir überhaupt unmöglich gewesen wäre, mit der übernommenen Aufgabe in verhältnissmässig kurzer Zeit fertig zu werden --- auch sämmtliche zu diesem Bande gehörigen Figuren neu gezeichnet worden sind.

\Sp{Berlin}, 6. März 1882.

\Right{\Name{Weierstrass.}}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{II1}{No. 1}{1. Attraction d’une couche ellipsoïdique (1834)}
\Source{\emph{J.~reine angew. Math.} 12 (1834), pp.~141--143}
\PaperTitle{\NFolio{S2}{3}Démonstration géométrique d'un théorème relatif à l'attraction d'une couche ellipsoïdique sur un point extérieur.}
Le numéro du 12. Oct. 1833 du Journal „\emph{l'Institut}“ contient l'extrait d'un mémoire sur l'attraction d'un ellipsoïde homogène que M. \Name{Poisson} a lu à l'Académie des sciences de Paris. On y trouve l'énoncé d'un théorème remarquable par sa simplicité et qui consiste en ce „\Sp{qu'une couche infiniment mince et comprise entre deux ellipsoïdes concentriques, semblables et semblablement placés exerce sur un point extérieur une attraction, dirigée suivant l'axe du cône circonscrit à la couche et ayant pour sommet le point attiré}“. C'est ce théorème que nous allons démontrer par des considérations géométriques fort simples.

\ShortRule
\Head{\HeadMark{II1-h3115}{Lemme}Lemme.}
„\Sp{L'ellipse \(ABCD\)} (Tab. I, \Go{or-fig-II1.1}{fig. 1}) \Sp{étant touchée par les côtés \(PA\), \(PB\) de l'angle \(APB\), si l'on divise cet angle en deux parties égales par la droite \(PQ\) qui coupe en \(Q\) la corde de contact \(AB\), polaire du point \(P\), je dis que \(PQ\) formera des angles égaux avec les droites \(PC\), \(PD\) qui joignent le point \(P\) aux deux extrémités d'une corde quelconque passant par le point \(Q\).}“

\Figs{\OneFig{II1.1}{1}}
\Sp{Démonstration.} Si l'on mène \(PR\) perpendiculairement à \(PQ\), on sait que \(PR\), \(PA\), \(PQ\), \(PB\) seront quatre droites harmoniques. Par conséquent les quatre points \(R\), \(A\), \(Q\), \(B\) de même que les suivants \(P\), \(G\), \(Q\), \(F\) sont harmoniques, et \(PR\) est la polaire du point \(Q\); il suit de là que \(D\), \(Q\), \(C\), \(E\) sont quatre points harmoniques et par conséquent \(PD\), \(PQ\), \(PC\), \(PE\) quatre droites harmoniques, et comme les droites conjuguées \(PE\) et \(PQ\) sont perpendiculaires entre elles, on en conclut qu'elles doivent \NFolio{S2}{4}partager en deux parties égales l'angle formé par les droites conjuguées \(PD\), \(PC\) de sorte que
\[DPQ = CPQ\]
c. q. f. d.\Fn{On trouve les démonstrations des propriétés sur lesquelles nous nous appuyons ici dans les ouvrages suivants: \emph{La Perspective} de \Name{Lambert}; \emph{les Mémoires} de M. \Name{Brianchon}; \emph{le traité des propriétés projectives} par M. \Name{Poncelet}; ou mes deux ouvrages intitulés: „\emph{Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander}“ (Cf. Bd. I. \Go{or-f-S1-229}{S. 229} dieser Ausgabe) et „\emph{Die geometrischen Constructionen, ausgeführt mittelst der geraden Linie und Eines festen Kreises}“ (Cf. Bd. I. \Go{or-f-S1-461}{S. 461} dieser Ausgabe).}.

\Head{Théorème.}
„\Sp{L'attraction, exercée par une couche homogène infiniment mince et comprise entre deux ellipsoïdes concentriques, semblables et semblablement placés sur un point extérieur \(P\), est dirigée suivant l'axe du cône qui a son centre au point attiré et qui enveloppe la couche attirante.}“

\Sp{Démonstration.} Concevons sur la surface extérieure de la couche un élément infiniment petit, et soit \(C\) un point de cet élément. Le plan déterminé par ce point et par l'axe du cône circonscrit à la surface extérieure coupera cette surface en une ellipse \(ACBD\) qui sera touchée par les deux arêtes \(PA\), \(PB\) du cône comprises dans ce plan. Il est évident en même temps que la droite \(AB\) est l'intersection du plan en question et de celui qui contient la courbe de contact du cône et de la surface extérieure, et que \(Q\) est le point de rencontre de ce dernier plan et de l'axe du cône. Comme l'axe \(PQ\) divise en deux parties égales l'angle \(APB\) formé par les deux arêtes, comprises dans un même plan avec lui, on conclura en vertu du lemme précédent que les angles \(CPQ\), \(DPQ\) sont égaux. Si l'on conçoit maintenant une droite mobile autour du point \(Q\) et parcourant le contour de l'élément de surface précédemment nommé, cette droite déterminera dans la couche ellipsoïdique deux éléments de volume situés de part et d'autre du point \(Q\) et dont nous allons considérer l'attraction d'abord sur le point intérieur \(Q\) et ensuite sur le point extérieur \(P\). Quant à l'attraction exercée par ces éléments sur le point \(Q\), on sait qu'elles sont égales et opposées, et c'est sur la destruction mutuelle des attractions exercées par deux éléments ainsi opposés qu'est fondé l'équilibre d'un point quelconque dans l'intérieur de la couche ellipsoïdique, comme \Name{Mac-Laurin} l'a fait voir par la simple géométrie, et comme \Name{Lagrange} l'a confirmé depuis par l'analyse. En supposant ce résultat, on en conclut que les deux éléments de volume que nous désignons pour un instant par (\(C\)) et (\(D\)) vérifient la proportion
\[(C):(D) = (QC)^{2}:(QD)^{2}.\]

\NFolio{S2}{5}Il suit d'un autre côté de l'égalité des angles \(CPQ\) et \(DPQ\), précédemment établie, qu'on a
\[QC:QD = PC:PD\]
et par conséquent, en comparant:
\[(C):(D) = (PC)^{2}:(PD)^{2},\]
proportion qui prouve que les deux éléments attirent également le point \(P\), et partant que la résultante de ces deux actions est dirigée suivant l'axe \(PQ\). Ce résultat étant applicable a\Sic{118} tous les éléments de la couche qui se correspondent deux à deux, le théorème énoncé se trouve rigoureusement établi.

La démonstration précédente fournit en outre le corollaire suivant:

„\Sp{Un plan quelconque passant par le point \(Q\) partage la couche ellipsoïdique en deux parties qui exercent des attractions égales sur le point \(P\).}“

On peut également tirer des considérations précédentes plusieurs vérités géométriques, dont je me contenterai d'énoncer une seule:

„\Sp{Si par l'ellipse, intersection de l'ellipsoïde et d'un plan quelconque passant par le point \(Q\), l'on conçoit un cône ayant son sommet au point \(P\), l'axe de ce cône coïncidera avec la droite \(PQ\).}“

Berlin, au mois de Janvier 1834.

\selectlanguage{german}\frenchspacing
\UnitStart{II2}{No. 2}{2. Ein Satz über die Primzahlen (1835)}
\Source{\emph{J.~reine angew. Math.} 13 (1835), pp.~356--360}
\PaperTitle{\NFolio{S2}{9}Ein neuer Satz über die Primzahlen.}
\SecKey{II2-s1}1. Der Satz, welcher hier bewiesen werden soll, lautet, wie folgt:

„\Sp{Hat man irgend eine Primzahl \(p\) und \(p-1\) beliebige andere Zahlen, welche durch \(p\) nicht theilbar sind, sondern nach irgend einer Ordnung die verschiedenen Reste \(1\), \(2\), \(3\), \(\ldots\) \(p-1\) geben, oder auch, was im Grunde auf dasselbe hinauskommt, nach irgend einer Ordnung genommen, diese Reste selbst sind, combinirt man von diesen Zahlen irgend eine Anzahl \(n\) zur \((p-n)^{\text{ten}}\) Classe mit Wiederholung aber ohne Versetzung und multiplicirt die Zahlen jeder Complexion in einander, so ist die Summe aller dieser Producte immer durch \(p\) theilbar, die Zahl \(n\) mag sein, von \(2\) bis \(p-1\) inclusive, welche man will.}“

\Sp{Beweis.} Wird jeder Theil der identischen Gleichung
\[x = (x-a_{1})+a_{1}\]
mit \(x\) multiplicirt, nämlich der Theil links mit \(x\), das erste Glied rechts mit \((x-a_{2})+a_{2}\) und das zweite mit \((x-a_{1})+a_{1}\), so erhält man nach gehöriger Ordnung
\[x^{2} = (x-a_{1})(x-a_{2})+(a_{1}+a_{2})(x-a_{1})+a_{1}^{2}.\]
Werden die Glieder der letzten Gleichung ähnlicher Weise beziehlich mit
\[x = (x-a_{3})+a_{3} = (x-a_{2})+a_{2} = (x-a_{1})+a_{1}\]
multiplicirt, so kommt
\[\begin{aligned} x^{3} = {}& (x-a_{1})(x-a_{2})(x-a_{3})+(a_{1}+a_{2}+a_{3})(x-a_{1})(x-a_{2}) \\ & +(a_{1}^{2}+a_{1}a_{2}+a_{2}^{2})(x-a_{1})+a_{1}^{3}. \end{aligned}\]

Gleicherweise gelangt man zu der Gleichung
\[\begin{aligned} x^{4} = {}& (x-a_{1})(x-a_{2})(x-a_{3})(x-a_{4}) \\ & +(a_{1}+a_{2}+a_{3}+a_{4})(x-a_{1})(x-a_{2})(x-a_{3}) \\ & +(a_{1}^{2}+a_{1}a_{2}+a_{1}a_{3}+a_{2}^{2}+a_{2}a_{3}+a_{3}^{2})(x-a_{1})(x-a_{2}) \\ & +(a_{1}^{3}+a_{1}^{2}a_{2}+a_{1}a_{2}^{2}+a_{2}^{3})(x-a_{1})+a_{1}^{4}, \end{aligned}\]
und durch Wiederholung desselben Verfahrens zu der allgemeinen Gleichung
\[\begin{aligned} x^{p-1} = {}& (x-a_{1})(x-a_{2})\ldots(x-a_{p-1}) \\ & +(a_{1}+a_{2}+\cdots+a_{p-1})(x-a_{1})(x-a_{2})\ldots(x-a_{p-2}) \\ & +(a_{1}^{2}+a_{1}a_{2}+\cdots+a_{1}a_{p-2}+a_{2}^{2}+a_{2}a_{3}+\cdots \\ & \quad \cdots+a_{p-2}^{2})(x-a_{1})(x-a_{2})\ldots(x-a_{p-3}) \\ & +\cdots \\ & +(a_{1}^{p-2}+a_{1}^{p-3}a_{2}+a_{1}^{p-4}a_{2}^{2}+\cdots+a_{2}^{p-2})(x-a_{1})+a_{1}^{p-1}, \end{aligned}\] \NFolio{S2}{10}oder in einfachen Zeichen
\[x^{p-1} = X_{p-1}+A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1}+A_{p-1}. \tag{1}\]
Das Gesetz, wonach die Glieder dieser Gleichung gebildet werden, fällt in die Augen. Nämlich der Coefficient \(A_{1}\) des zweiten Gliedes rechts ist die Summe der Zahlen \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\); der Coefficient \(A_{2}\) des dritten Gliedes ist die Summe der Producte, die entstehen, wenn man die \(p-2\) Zahlen \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-2}\) mit Wiederholung aber ohne Versetzung zu zweien combinirt und in einander multiplicirt; u. s. w.

Wird nun angenommen, \(p\) sei irgend eine Primzahl, und die Zahlen \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\) seien nicht durch \(p\) theilbar und lassen, durch \(p\) dividirt, verschiedene Reste, also, nach irgend einer Ordnung genommen, die Reste \(1\), \(2\), \(3\), \(\ldots\) \(p-1\); und wird ferner auch die willkürliche Zahl \(x\) als nicht durch \(p\) theilbar vorausgesetzt, so ist, wenn man das letzte Glied rechts auf die linke Seite bringt, die Differenz
\[x^{p-1}-a_{1}^{p-1}\]
vermöge des \Name{Fermat}'schen Satzes durch \(p\) theilbar. Giebt man nun dem \(x\) für einen Augenblick einen solchen Werth, dass \(x-a_{2}\) durch \(p\) theilbar wird, so sind alle Glieder rechts, welche \(x-a_{2}\) zum Factor haben, durch \(p\) theilbar; daher muss auch das nunmehrige letzte Glied
\[A_{p-2}X_{1} = (a_{1}^{p-2}+a_{1}^{p-3}a_{2}+a_{1}^{p-4}a_{2}^{2}+\cdots+a_{2}^{p-2})(x-a_{1})\]
durch \(p\) theilbar sein; und zwar muss es nothwendig der erste Factor dieses Gliedes sein, da vermöge der Voraussetzung der andere, \(x-a_{1}\), es nicht sein kann.

Bringt man nun ferner auch dieses letzte Glied \(A_{p-2}X_{1}\) auf die linke Seite der Gleichung, so ist der erste Theil derselben durch \(p\) theilbar; und giebt man sodann dem \(x\) einen solchen besondern Werth, dass der Factor \(x-a_{3}\) durch \(p\) theilbar wird, so folgt ähnlicherweise wie vorhin, dass nun auch das gegenwärtige letzte Glied rechts, \(A_{p-3}X_{2}\) durch \(p\) theilbar sein muss, und zwar, da von den zwei Factoren \(x-a_{1}\), \(x-a_{2}\) jetzt keiner durch \(p\) theilbar sein kann, dass sein Coefficient, nämlich
\[A_{p-3} = a_{1}^{p-3}+a_{1}^{p-4}a_{2}+a_{1}^{p-4}a_{3}+a_{1}^{p-5}a_{2}^{2}+\cdots+a_{2}a_{3}^{p-4}+a_{3}^{p-3},\]
durch \(p\) theilbar ist.

Gleicherweise folgert man, dass jeder der übrigen Coefficienten \(A_{p-4}\), \(A_{p-5}\), \(\ldots\) \(A_{2}\), \(A_{1}\) durch \(p\) theilbar ist, wodurch die Richtigkeit des oben stehenden Satzes dargethan wird.

Um den Satz durch ein Beispiel anschaulich zu machen, sei
\[p = 7, \quad n = 3 \text{ und } a_{1} = 5, \quad a_{2} = 4, \quad a_{3} = 3,\]
also
\[p-n = 7-3 = 4,\]
so sind die Zahlen \(5\), \(4\), \(3\) zur \(4^{\text{ten}}\) Classe mit Wiederholung aber ohne Versetzung zu combiniren, sodann in einander zu multipliciren und die \NFolio{S2}{11}Producte zu addiren. Dies giebt
\[\begin{gathered} 5^{4}+5^{3}.4+5^{3}.3+5^{2}.4^{2}+5^{2}.4.3+5^{2}.3^{2}+5.4^{3}+5.4^{2}.3+5.4.3^{2}+5.3^{3}+4^{4} \\ +4^{3}.3+4^{2}.3^{2}+4.3^{3}+3^{4} \\ = 625+500+375+400+300+225+320+240+180+135+256 \\ +192+144+108+81 = 4081 = 583.7, \end{gathered}\]
ein Resultat, welches, wie man sieht, dem obigen Satze genügt.

\SecKey{II2-s2}2. Aus dem ersten Gliede rechts in der Gleichung (1), nämlich aus dem Gliede
\[X_{p-1} = (x-a_{1})(x-a_{2})(x-a_{3})\ldots(x-a_{p-1}),\]
lassen sich, mit Rücksicht auf den vorstehenden Beweis, leicht zwei andere bekannte Sätze ableiten. Wird nämlich dieses Glied entwickelt, so hat man
\[\begin{aligned} X_{p-1} = {}& x^{p-1}-(a_{1}+a_{2}+a_{3}+\cdots+a_{p-1})x^{p-2} \\ & +(a_{1}a_{2}+a_{1}a_{3}+\cdots+a_{p-2}a_{p-1})x^{p-3}-\cdots+a_{1}a_{2}\ldots a_{p-1}, \end{aligned}\]
oder
\[X_{p-1} = x^{p-1}-\mathfrak{A}_{1}x^{p-2}+\mathfrak{A}_{2}x^{p-3}-\mathfrak{A}_{3}x^{p-4}+\cdots-\mathfrak{A}_{p-2}x+\mathfrak{A}_{p-1},\]
wo, wie man sieht, die Coefficienten \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\mathfrak{A}_{3}\), \(\ldots\) \(\mathfrak{A}_{p-1}\) die einfachen Combinationen ohne Wiederholung und ohne Versetzung der Zahlen \(a_{1}\), \(a_{2}\), \(\ldots\) \(a_{p-1}\) zur ersten, zweiten, dritten, \(\ldots\) \((p-1)^{\text{ten}}\) Classe vorstellen. Hierdurch lässt sich die Gleichung (1), wie folgt, umändern:
\[\left\{\begin{aligned} & (\mathfrak{A}_{1}x^{p-2}-\mathfrak{A}_{2}x^{p-3}+\mathfrak{A}_{3}x^{p-4}-\cdots+\mathfrak{A}_{p-2}x) \\ & -(A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1}) = \mathfrak{A}_{p-1}+A_{p-1}. \end{aligned}\right. \tag{2}\]

Wird nun angenommen, \(x\) sei durch \(p\) theilbar, oder, was dasselbe bewirkt, es sei \(x\) gleich \(0\), so ist der erste Theil der gegenwärtigen Gleichung durch \(p\) theilbar, (weil jedes Glied in der ersten Klammer den Factor \(x\) enthält, und die Coefficienten der Glieder in der zweiten Klammer zufolge des obigen Beweises einzeln durch \(p\) theilbar sind); daher muss auch der zweite Theil derselben, d. i.
\[\mathfrak{A}_{p-1}+A_{p-1}, \text{ oder } a_{1}a_{2}a_{3}\ldots a_{p-1}+a_{1}^{p-1},\]
durch \(p\) theilbar sein; und da nach dem \Name{Fermat}'schen Satze das eine Glied \(a_{1}^{p-1}\), durch \(p\) dividirt, den Rest \(+1\) giebt, so muss das andere
\[a_{1}a_{2}a_{3}\ldots a_{p-1},\]
durch \(p\) dividirt, den Rest \(p-1\) oder \(-1\) geben, oder, in der einfachsten Form, es muss
\[1.2.3.4\ldots(p-1)+1\]
durch \(p\) theilbar sein, d. h. „\Sp{wird dem Product aus allen Zahlen \(1\), \(2\), \(3\), \(\ldots\) \((p-1)\), welche kleiner als eine gegebene Primzahl \(p\) sind, \(1\) zugezählt, so ist die Summe allemal durch \(p\) theilbar}“; welches der bekannte \Name{Wilson}'sche Satz ist.

Werden ferner alle Glieder, welche in der Gleichung (2) auf der linken Seite in der zweiten Klammer stehen, nämlich die Glieder
\[A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1}\] \NFolio{S2}{12}nach Potenzen von \(x\) entwickelt, so erhält man ein Aggregat von der Form
\[\begin{aligned} & A_{1}x^{p-2}+(A_{1}B_{1}+A_{2})x^{p-3}+(A_{1}B_{2}+A_{2}C_{1}+A_{3})x^{p-4} \\ & \quad +(A_{1}B_{3}+A_{2}C_{2}+A_{3}D_{1}+A_{4})x^{p-5}+ \\ & \quad +\cdots \\ & \quad +(A_{1}B_{p-3}+A_{2}C_{p-4}+A_{3}D_{p-5}+\cdots+A_{p-2})x+S, \end{aligned}\]
wo die Grössen \(B_{1}\), \(B_{2}\), \(\ldots\) \(B_{p-2}\); \(C_{1}\), \(C_{2}\), \(\ldots\); \(D_{1}\), \(D_{2}\), \(\ldots\) u. s. w. kein \(x\) enthalten, sondern, vom Zeichen abgesehen, nur bestimmte Combinationen der Zahlen \(a_{1}\), \(a_{2}\), \(\ldots\) \(a_{p-2}\); \(a_{1}\), \(a_{2}\), \(\ldots\) \(a_{p-3}\); \(\ldots\).

Werden diese Werthe in die Gleichung (2)
\[\left\{\begin{aligned} & (\mathfrak{A}_{1}x^{p-2}-\mathfrak{A}_{2}x^{p-3}+\mathfrak{A}_{3}x^{p-4}-\cdots+\mathfrak{A}_{p-2}x) \\ & -(A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1}) = \mathfrak{A}_{p-1}+A_{p-1}. \end{aligned}\right.\]
substituirt, und wird bemerkt, dass diese Gleichung für jeden Werth, welchen man dem \(x\) beilegen mag, stattfinden muss, so folgt, dass die Coefficienten gleich hoher Potenzen von \(x\) einander gleich sein müssen, dass also, absolut genommen,
\[\mathfrak{A}_{1} = A_{1}; \quad -\mathfrak{A}_{2} = A_{1}B_{1}+A_{2}; \quad \mathfrak{A}_{3} = A_{1}B_{2}+A_{2}C_{1}+A_{3}; \quad \ldots\]
sein muss. Da nun vermöge des obigen Beweises von den Grössen \(A_{1}\), \(A_{2}\), \(A_{3}\), \(\ldots\) \(A_{p-2}\) jede, einzeln genommen, durch \(p\) theilbar ist, so folgt aus den letzten Gleichungen, dass auch jede der Grössen
\[\mathfrak{A}_{1}, \quad \mathfrak{A}_{2}, \quad \mathfrak{A}_{3}, \quad \mathfrak{A}_{4}, \quad \ldots \quad \mathfrak{A}_{p-2}\]
durch \(p\) theilbar sein muss. Das heisst:

„\Sp{Hat man eine Primzahl \(p\) und \(p-1\) beliebige andere Zahlen \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\), welche nicht durch \(p\) theilbar sind und auch nicht gleiche Reste geben, oder welche, in einfachster Form, die Zahlen \(1\), \(2\), \(3\), \(4\), \(\ldots\) \(p-1\) selbst sind, so ist sowohl die Summe dieser Zahlen \(\mathfrak{A}_{1}\), als die Summe ihrer Producte, wenn sie zu \(2\), oder \(3\), oder \(4\), \(\ldots\) oder \(p-2\) ohne Wiederholung und ohne Versetzung combinirt werden, d. i. \(\mathfrak{A}_{2}\), \(\mathfrak{A}_{3}\), \(\mathfrak{A}_{4}\), \(\ldots\) \(\mathfrak{A}_{p-2}\) durch \(p\) theilbar.}“

Diesen Satz hat bekanntlich \Name{Lagrange} zuerst bewiesen.

Ich will noch bemerken, dass die Grösse \(\mathfrak{A}_{3}\), d. i. die Summe der Producte zu dreien, nicht nur durch \(p\), sondern auch allemal durch \(p^{2}\) theilbar ist, was leicht zu beweisen ist. Ferner lässt sich beweisen, dass die Summe der Producte aus den Zahlen \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\) zu \(2\), oder \(3\), oder \(4\), \(\ldots\), mit Wiederholung aber ohne Versetzung combinirt, stets durch \(p\) theilbar ist; und dass dasselbe stattfindet, wenn man die zweiten, oder dritten, oder vierten, \(\ldots\) Potenzen derselben Zahlen auf gleiche Weise, oder nach einer der oben angegebenen Arten combinirt.

Berlin, im December 1834.

\selectlanguage{german}\frenchspacing
\UnitStart{II3}{No. 3}{3. Aufgaben und Lehrsätze (1835, a) (1835)}
\Source{\emph{J.~reine angew. Math.} 13 (1835), pp.~361--364}
\PaperTitle{\NFolio{S2}{15}Aufgaben und Lehrsätze.}
\SecKey{II3-s1}1. Die Summe aller Brüche von der Form
\[\frac{1}{(2+x)^{2+y}-1},\]
wo sowohl für \(x\) als für \(y\) jede ganze positive Zahl von \(0\) an gesetzt werden muss, ist gleich \(1\), jedoch mit der Bedingung, dass jeder Bruch, welcher mehrmals durch diese Form erhalten wird, wie z. B. \(\frac{1}{63}\), welcher dreimal sich unter dieser Form darstellen lässt, nämlich als
\[\frac{1}{2^{6}-1}, \quad \frac{1}{4^{3}-1}, \quad \frac{1}{8^{2}-1},\]
nur einmal gerechnet wird, was auch durch die Einschränkung erreicht werden kann, dass \(2+x\) keine höhere Potenz (d. i. zweite, dritte, vierte u. s. w.) von irgend einer Zahl sein darf, woraus hervorgeht, dass \(x\) nicht\Sic{119} \(6\), \(7\), \(14\), \(23\), \(25\), \(30\), \(34\), \(47\), \(62\), \(79\) u. s. w. sein darf. In Zeichen heisst dies also:
\[\begin{aligned} 1 = \sum\frac{1}{(2+x)^{2+y}-1} = {}& \frac{1}{3}+\frac{1}{7}+\frac{1}{8}+\frac{1}{15}+\frac{1}{24}+\frac{1}{26}+\frac{1}{31}+\frac{1}{35}+\frac{1}{48}+\frac{1}{63} \\ & +\frac{1}{80}+\frac{1}{99}+\frac{1}{120}+\frac{1}{124}+\frac{1}{127}+\cdots \text{ in infin.} \end{aligned}\]

\SecKey{II3-s2}2. Die Summe aller negativen Potenzen, von der zweiten an, aller ganzen positiven Zahlen, von \(2\) an, ist gleich \(1\), oder in Zeichen:
\[1 = \Sigma(2+x)^{-2}+\Sigma(2+x)^{-3}+\Sigma(2+x)^{-4}+\Sigma(2+x)^{-5}+\cdots \text{ in infin.},\]
wo unter jedes Summenzeichen für \(x\) alle ganzen positiven Zahlen \(0\), \(1\), \(2\), \(3\), \(4\), \(\ldots\) zu setzen sind.

Hieraus folgt insbesondere der bekannte Satz:

„\Sp{Dass die negativen zweiten Potenzen aller ganzen positiven Zahlen eine convergirende Reihe bilden.}“

\NFolio{S2}{16}Ferner folgt daraus, dass, da man bekanntlich die Werthe der einzelnen Summen
\[\Sigma(2+x)^{-2}, \quad \Sigma(2+x)^{-4}, \quad \Sigma(2+x)^{-6}, \quad \ldots \quad \Sigma(2+x)^{-2n}\]
angeben kann, man auch, wenn gleich nicht die Werthe der einzelnen Summen
\[\Sigma(2+x)^{-3}, \quad \Sigma(2+x)^{-5}, \quad \ldots \quad \Sigma(2+x)^{-2n+1},\]
so doch den Werth der Summe dieser Summen darstellen kann, indem zufolge des vorstehenden Satzes
\[\begin{aligned} & \Sigma(2+x)^{-3}+\Sigma(2+x)^{-5}+\Sigma(2+x)^{-7}+\cdots \\ & \quad = 1-[\Sigma(2+x)^{-2}+\Sigma(2+x)^{-4}+\Sigma(2+x)^{-6}+\cdots]. \end{aligned}\]

\SecKey{II3-s3}3. Durch Verbindung der beiden vorstehenden Sätze 1 und 2 gelangt man zu dem folgenden Satze:

„Die Summe aller Brüche von der Form
\[\frac{1}{(2+x)^{2+y}[(2+x)^{2+y}-1]}\]
ist gleich der Summe aller Brüche (oder negativen Potenzen) von der Form
\[(2+z)^{-(2+y)},\]
wo für \(y\) jede ganze positive Zahl, von \(0\) an, gesetzt werden muss, für \(x\) aber nur diejenigen ganzen positiven Zahlen, für welche die Summe \(2+x\) keine (höhere) Potenz von irgend einer Zahl wird (wie oben Lehrsatz 1), für \(z\) dagegen alle diejenigen ganzen positiven Zahlen, welche für \(x\) ausgeschlossen sind, so dass also die Summe \(2+z\) allemal irgend eine höhere Potenz sein muss. Unter diesen Bedingungen ist also
\[\sum\frac{(2+x)^{-(2+y)}}{(2+x)^{2+y}-1} = \Sigma(2+z)^{-(2+y)},\]
oder
\[\begin{aligned} & \frac{1}{12}+\frac{1}{56}+\frac{1}{72}+\frac{1}{240}+\frac{1}{600}+\frac{1}{702}+\frac{1}{992}+\cdots \text{ in infin.} \\ & = \frac{1}{16}+\frac{1}{64}+\frac{1}{64}+\frac{1}{81}+\frac{1}{256}+\frac{1}{256}+\cdots \text{ in infin.“} \end{aligned}\]

Die vorstehenden drei Sätze lassen sich durch eine ganz elementare Betrachtung beweisen.

\SecKey{II3-s4}4. Bezeichnet man die Geraden, welche drei feste Puncte \(A\), \(B\), \(C\) mit irgend einem vierten Puncte \(P\) in ihrer Ebene verbinden, durch \(a\), \(b\), \(c\), und die Winkel, die sie mit einander bilden, durch (\(ab\)), (\(bc\)), (\(ca\)), so müssen, wenn der Punct \(P\) die Eigenschaft haben soll, dass die Summe der \(x^{\text{ten}}\) Potenzen der Geraden \(a\), \(b\), \(c\) ein Minimum, also
\[a^{x}+b^{x}+c^{x} = \text{ minim.}\] \NFolio{S2}{17}sei, im Allgemeinen die folgenden zwei Bedingungen stattfinden:
\[a^{x-1}\sin(ca) = b^{x-1}\sin(bc) \tag{\(\alpha\)}\]
und
\[a^{x-1}\sin(ab) = c^{x-1}\sin(bc). \tag{\(\beta\)}\]
Dieser Satz umfasst insbesondere zwei bekannte Sätze\Fn{Andererseits ist er ein besonderer Fall eines mehrfach allgemeineren Satzes, welchen ich bei einer anderen Gelegenheit beweisen werde.}, die man erhält, wenn man

1) \(x\) gleich \(2\) setzt, oder wenn die Summe der Quadrate \(a^{2}+b^{2}+c^{2}\) ein Minimum sein soll. Für diesen Fall ist \(P\) der Schwerpunct des Dreiecks \(ABC\), und man hat als Bedingungen
\[a\sin(ca) = b\sin(bc)\]
und
\[a\sin(ab) = c\sin(bc);\]

2) wenn man \(x\) gleich \(1\) setzt, oder wenn die Summe der drei Abstände \(a+b+c\) ein Minimum, also \(P\) der Punct der kleinsten Entfernung von den drei festen Puncten \(A\), \(B\), \(C\) sein soll. Für diesen Fall reduciren sich die obigen Bedingungen auf
\[\sin(ab) = \sin(ca) = \sin(bc),\]
oder auch
\[(ab) = (ca) = (bc).\]

\SecKey{II3-s5}5. Wenn man bei dem vorigen Satze (4) dem Exponenten \(x\) alle möglichen Werthe giebt, oder wenn man \(x\) sich stetig verändern lässt: welches ist alsdann der Ort des Punctes \(P\), und welche eigenthümliche Beziehung hat dieser Ort zu den drei festen Puncten \(A\), \(B\), \(C\)?

\SecKey{II3-s6}6. Für beliebige Puncte eines Kegelschnittes lässt sich der Krümmungshalbmesser auf folgende sehr einfache Weise construiren.

Es sei z. B. eine Ellipse \(ABC\) (Taf. I, \Go{or-fig-II3.2}{Fig. 2}) gegeben, man soll den Krümmungshalbmesser für irgend einen Punct \(C\) finden.

\Figs{\OneFig{II3.2}{2}}
Man ziehe eine Axe \(AB\) der Ellipse (gleichviel welche), lege in dem Puncte \(C\) die Tangente \(CD\), die von der Axe in \(D\) begrenzt wird, und errichte auf derselben in \(C\) die Normale \(CM\). Mit der Tangente \(CD\) beschreibe man um \(C\) einen Kreis, welcher die Axe \(AB\) zum zweiten Male in \(E\) schneidet, ziehe die Gerade \(CE\), welche der Ellipse zum zweiten Male in \(F\) begegnet, errichte auf der Sehne \(CF\) in ihrer Mitte \(G\) die Senkrechte \(GM\), so wird diese die Normale \(CM\) im Krümmungsmittelpuncte \(M\) schneiden, so dass \(MC\) der verlangte Krümmungshalbmesser ist.

\ShortRule
\NFolio{S2}{18}\Sp{Bemerkung} zu dem Aufsatze No. 14 in Band XIII des \Name{Crelle}'schen Journals. Das hier gefundene Resultat: „dass die geordneten Verbindungen mit Wiederholungen aus geordneten Verbindungen ohne Wiederholungen abgeleitet werden können,“ findet sich auch in der „\emph{Analysis}“ von \Name{Schweins}, vom Jahre 1820, und besonders klar und umfassend hat dieser nämliche ausgezeichnete Combinatoriker denselben Gegenstand in seiner neueren Schrift „\emph{Grössenlehre, systematisch bearbeitet}“, Leipzig, bei Leop. Voss, 1833, behandelt.

\selectlanguage{german}\frenchspacing
\UnitStart{II4}{No. 4}{4. Tangente an die Lemniscate (1835)}
\Source{\emph{J.~reine angew. Math.} 14 (1835), pp.~80--82}
\PaperTitle{\NFolio{S2}{21}Einfache Construction der Tangente an die allgemeine Lemniscate.}
\SecKey{II4-s1}1. Da in neuerer Zeit die Lemniscate bei gewissen physikalischen Untersuchungen mehrfach in Betracht gekommen ist, so halte ich es nicht für unnütz, nachstehende einfache Construction ihrer Tangente in einem beliebigen Puncte hier mitzutheilen.

Eine charakteristische Bestimmung der allgemeinen Lemniscate ist bekanntlich folgende:

„\Sp{Wenn die Grundlinie \(AB\)} (Taf. II, \Go{or-fig-II4.1}{Fig. 1}) \Sp{eines Dreiecks der Grösse und Lage nach und das Rechteck unter den beiden anderen Seiten \(AC\), \(BC\) der Grösse nach gegeben ist, so ist der Ort der Spitze \(C\) eine Lemniscate.}“ Oder umgekehrt:

\Figs{\OneFig{II4.1}{1}}
„\Sp{In der Hauptaxe einer Lemniscate giebt es allemal zwei Grundpuncte \(A\), \(B\), welche die Eigenschaft haben, dass, wenn man aus denselben nach irgend einem Puncte \(C\) des Umfanges Strahlen zieht, das Rechteck unter je zwei solchen Leitstrahlen \(AC\), \(BC\) einen constanten Inhalt hat.}“

Aus dieser Bestimmung folgt unmittelbar, dass die in Rede stehende Curve einen Mittelpunct hat, der in der Mitte zwischen den zwei Grundpuncten \(A\), \(B\) liegt, und dass die Curve auf einen endlichen Raum beschränkt ist. Angenommen, es seien \(D\), \(E\) die Endpuncte oder Scheitel der Hauptaxe. Man setze 1) die Hauptaxe
\[DE = 2d, \text{ also } d = MD = ME,\]
2) den Abstand der Grundpuncte von einander
\[AB = 2c, \text{ also } c = MA = MB,\]
und 3) den constanten Inhalt des Rechtecks unter je zwei zusammengehörigen Leitstrahlen \(AC\), \(BC\), oder \(a\), \(b\), gleich \(h^{2}\), so ist
\[h^{2} = ab = (d+c)(d-c) = d^{2}-c^{2},\] \NFolio{S2}{22}und die drei verschiedenen Gestalten, welche die Curve im Allgemeinen haben kann, lassen sich durch folgende Bedingungen bestimmen:

\(\alpha\)) wenn \(h^{2} > c^{2}\), dann ist die Curve in allen ihren Theilen zusammenhängend und hat im Allgemeinen in den Scheiteln ihrer zweiten Axe eine Einsenkung;

\(\beta\)) wenn \(h^{2} = c^{2}\), dann schneidet sich die Curve in ihrem Mittelpuncte \(M\), so dass also dieser Punct ein Doppelpunct der Curve ist, und zwar ist er für jeden Zweig ein sogenannter Wendungspunct; die beiden Tangenten in diesem Puncte sind auf einander senkrecht, und die Curve wird durch ihn in zwei geschlossene, congruente Theile getheilt, welche in Scheitelwinkeln jener Tangenten liegen;

\(\gamma\)) wenn \(h^{2} < c^{2}\), so besteht die Curve aus zwei isolirten, congruenten Theilen, wovon jeder sich dem Auge als eine geschlossene Curve darstellt, und wovon der eine den Grundpunct \(A\), der andere den Grundpunct \(B\) umschliesst.

Häufig wird die Curve nur unter der Form (\(\beta\)) „\Sp{Lemniscate}“ genannt\Fn{Ueber diese besondere Lemniscate vergleiche man den ersten Lehrsatz der nächsten Abhandlung (S. 27).}.

\SecKey{II4-s2}2. Mit Rücksicht auf die vorgenannte charakteristische Eigenschaft der allgemeinen Lemniscate gelangt man nun durch folgende Betrachtung zur Construction ihrer Tangente in einem beliebigen Puncte.

Zieht man nach den Endpuncten \(C\), \(C_{1}\) eines beliebigen Bogens der Curve die Leitstrahlen \(a\) und \(b\), \(a_{1}\) und \(b_{1}\), so ist nach dem Vorhergehenden (1)
\[ab = a_{1}b_{1} = h^{2},\]
und daraus folgt
\[a:a_{1} = b_{1}:b.\]

Zieht man ferner die Secante \(CC_{1}\) und hälftet in dem Dreieck \(CAC_{1}\) den Winkel an der Spitze \(A\) mittelst der Geraden \(AA_{1}\), so wie dessen Nebenwinkel mittelst der Geraden \(AA_{2}\), hälftet man ebenso in dem Dreiecke \(CBC_{1}\) den Winkel an der Spitze \(B\) und dessen Nebenwinkel mittelst der Geraden \(BB_{1}\), \(BB_{2}\), so wird die gemeinschaftliche Grundlinie \(CC_{1}\) der beiden Dreiecke von diesen Geraden bekanntlich so getheilt, dass sich die Abschnitte wie die zwei übrigen Seiten verhalten, d. h. dass sich verhält
\[CA_{1}:C_{1}A_{1} = CA_{2}:C_{1}A_{2} = a:a_{1}\]
und
\[C_{1}B_{1}:CB_{1} = C_{1}B_{2}:CB_{2} = b_{1}:b,\]
woraus vermöge der obigen Proportion
\[a:a_{1} = b_{1}:b\] \NFolio{S2}{23}leicht folgt, dass
\[CA_{1} = C_{1}B_{1}\]
und
\[CA_{2} = C_{1}B_{2}.\]

Da die Geraden \(AA_{1}\) und \(AA_{2}\), weil sie Nebenwinkel hälften, zu einander rechtwinklig sind, und aus dem gleichen Grunde die Geraden \(BB_{1}\) und \(BB_{2}\) auf einander senkrecht stehen; und da ferner, wenn man die Secante \(CC_{1}\) so bewegt, dass ihre Durchschnitte \(C\), \(C_{1}\) mit der Curve einander immer näher rücken, z. B. wenn man sie um \(C\) sich drehen lässt, bis endlich \(C_{1}\) mit \(C\) zusammenfällt, in welchem Falle die Secante in eine Tangente übergeht, und die Geraden \(AA_{1}\), \(BB_{1}\) sich beziehlich mit den festen Strahlen \(AC\), \(BC\) vereinigen, so wird die Tangente in irgend einem Puncte \(C\) der Curve durch folgendes einfache Verfahren gefunden.

„\Sp{Man ziehe die beiden Leitstrahlen \(AC\), \(BC\) nach dem gegebenen Puncte \(C\), errichte auf denselben in den Grundpuncten \(A\), \(B\) die Perpendikel \(AA_{2}\), \(BB_{2}\) und ziehe zwischen diesen diejenige Gerade \(A_{2}CB_{2}\), welche durch jenen Punct \(C\) gehälftet wird, so dass}
\[CA_{2} = CB_{2},\]
\Sp{so ist diese Gerade die verlangte Tangente.}“

Berlin, im December 1834.

\selectlanguage{german}\frenchspacing
\UnitStart{II5}{No. 5}{5. Aufgaben und Lehrsätze (1835, b) (1835)}
\Source{\emph{J.~reine angew. Math.} 14 (1835), pp.~88--92}
\PaperTitle{\NFolio{S2}{27}Aufgaben und Lehrsätze.}
\SecKey{II5-s1}1. \Sp{Lehrsatz.} Bestimmt man in der Hauptaxe \(DE\) (Taf. II \Go{or-fig-II5.2}{Fig. 2}) einer gewöhnlichen Lemniscate\Fn{Man vergleiche die vorhergehende Abhandlung über die allgemeine Lemniscate (1, \(\beta\)) S. 22.} denjenigen Punct \(F\) oder \(G\), welcher zu den Scheiteln dieser Axe \(D\), \(E\) und dem einen oder anderen Grundpuncte \(A\) oder \(B\) der vierte, dem letzteren zugeordnete, harmonische Punct ist, und fällt man aus diesem Puncte auf irgend einen reellen Durchmesser der Curve, d. i. auf irgend eine Gerade \(HK\), welche durch den Mittelpunct \(M\) der Curve geht und dieselbe ausserdem in zwei Puncten \(L\), \(N\) schneidet, ein Perpendikel \(FH\) oder \(GK\), so ist das Rechteck unter den Abständen des Fusspunctes dieses Perpendikels von den Endpuncten jenes Durchmessers, also das Rechteck \(HL.HN\) oder \(KN.KL\), für alle Durchmesser von constantem Inhalt, und zwar ist dieser Inhalt gleich dem Quadrat der halben Hauptaxe, d. i. gleich \(MD^{2}\), und somit gleich dem Flächeninhalte der Curve (wenn die von ihr eingeschlossenen Räume beide positiv genommen werden).

\Figs{\OneFig{II5.2}{2}}
\SecKey{II5-s2}2. Fällt man aus einem willkürlichen Puncte \(p\) in der Ebene irgend einer gegebenen Curve \(A\) Lothe auf die Tangenten der letzteren, so liegen ihre Fusspuncte in irgend einer anderen bestimmten Curve \(B\), und es ist die Frage:

\(a\)) wie lässt sich der Flächeninhalt der Curve \(B\), und

\(b\)) wie ihre Länge ausdrücken, wenn die Curve \(A\) und die Lage des Punctes \(p\) gegeben ist? und ferner:

\(c\)) welche Lage muss der Punct \(p\) in Bezug auf die Curve \(A\) haben, damit der Flächeninhalt, oder

\(d\)) damit die Länge der Curve \(B\) ein \Sp{Minimum} wird? und endlich:

\(e\)) welches ist der Ort des Punctes \(p\), wenn der Inhalt oder die Länge von \(B\) gegeben ist?

\SecKey{II5-s3}\NFolio{S2}{28}3. Angenommen es sei die gegebene Curve \(A\) (2) geschlossen und überall convex, und man lasse sie auf einer festen Geraden \(G\) rollen, bis sie sich ganz umgedreht hat, so wird jeder mit ihr fest verbunden gedachte Punct \(p\) (er liege in, innerhalb oder ausserhalb \(A\)), irgend eine Curve beschreiben, welche, wenn die Lage des beschreibenden Punctes am Ende seiner Bewegung \(p_{1}\) heisst, durch \(pp_{1}\) bezeichnet werden mag. Heissen ferner die Puncte, in welchen die feste Gerade \(G\) von der rollenden Curve \(A\) anfänglich und am Ende der Bewegung berührt wird, \(g\) und \(g_{1}\), und zieht man die Geraden \(pg\), \(p_{1}g_{1}\), so entsteht ein gemischtliniges Viereck \(pgg_{1}p_{1}p\), von dessen drei geradlinigen Seiten zwei, nämlich \(pg\) und \(p_{1}g_{1}\), gleich und parallel sind, und die dritte \(gg_{1}\) dem Umfange der Curve \(A\) gleich ist. (Die vierte Seite ist nämlich die genannte Curve \(pp_{1}\).) Nun kann gefragt werden:

\(a\)) wie lässt sich der Inhalt des Vierecks \(pgg_{1}p_{1}p\), und

\(b\)) wie die Länge der Curve \(pp_{1}\) ausdrücken, wenn die rollende Curve \(A\) nebst der Lage des beschreibenden Punctes \(p\) in Bezug auf dieselbe gegeben ist? und ferner:

\(c\)) welche Lage muss der Punct \(p\) (in Bezug auf \(A\)) haben, damit der Inhalt des Vierecks, oder

\(d\)) damit die Länge der Curve \(pp_{1}\) ein Minimum wird? und endlich:

\(e\)) welches ist der Ort des Punctes \(p\), wenn der Inhalt des Vierecks \(pgg_{1}p_{1}p\), oder die Länge der Curve \(pp_{1}\) gegeben ist?

Dieselben Fragen sind zu stellen, wenn die Curve \(A\) (statt auf der Geraden \(G\)) auf einem gegebenen festen Kreise oder auf irgend einer anderen gegebenen festen Curve rollt.

Wenn bei dieser und bei der vorigen Aufgabe (2) eine und dieselbe Curve \(A\) und der nämliche Punct \(p\) zugleich betrachtet werden, welches merkwürdige Verhältniss findet dann zwischen den Flächeninhalten der Curve \(B\) und des Vierecks \(pgg_{1}p_{1}p\) statt, und welches zwischen den Längen der Curven \(B\) und \(pp_{1}\)? Durch dieses Verhältniss sind nämlich beide Aufgaben von einander abhängig, so dass sie im Grunde in eine einzige zusammenfallen.

\SecKey{II5-s4}4. Wenn die Grundlinien zweier Dreiecke, einzeln genommen, ihrer Grösse nach gegeben sind, und wenn die Summe der vier übrigen Seiten gegeben ist, so sollen die letzteren einzeln so bestimmt werden, dass die Summe der Flächeninhalte beider Dreiecke ein \Sp{Maximum} wird. Oder umgekehrt: Wenn die Summe der Flächeninhalte zweier Dreiecke und ihre Grundlinien einzeln gegeben sind, so soll man ihre übrigen vier Seiten finden für den Fall, wo die Summe derselben ein \Sp{Minimum} ist.

Die nämlichen Fragen sind auf Vierecke, Fünfecke u. s. w. anzuwenden. Sie führen zuletzt auf nachstehende Fragen:

\SecKey{II5-s5}\NFolio{S2}{29}5. Wenn von zwei Kreis-Segmenten (von verschiedenen Kreisen) die Grundlinien (oder Sehnen) einzeln gegeben sind, und wenn entweder \(\alpha\)) die Summe ihrer Bogen, oder \(\beta\)) die Summe ihrer Flächeninhalte gegeben ist, so soll das Verhältniss der Radien der beiden Kreise, oder das Verhältniss der Bogen, oder das Verhältniss der Inhalte der Segmente gefunden werden, welches stattfinden muss, damit im Falle (\(\alpha\)) die Summe der Inhalte der Segmente ein \Sp{Maximum}, oder im Falle (\(\beta\)) die Summe der Bogen ein \Sp{Minimum} wird.

\SecKey{II5-s6}6. Wenn die Grundflächen zweier dreiseitigen Pyramiden der Form und Grösse nach gegeben sind, und wenn ferner entweder \(\alpha\)) die Summe ihrer übrigen sechs Flächen, oder \(\beta\)) die Summe ihrer Körperinhalte gegeben ist, so ist die Frage: wie müssen sich ihre Oberflächen, oder wie ihre Körperinhalte zu einander verhalten, damit im ersten Falle (\(\alpha\)) die Summe ihrer Körperinhalte ein \Sp{Maximum}, oder im anderen Falle (\(\beta\)) die Summe ihrer Oberflächen (also auch ihrer \(6\) Seitenflächen) ein \Sp{Minimum} sei?

Dieselben Fragen bei \(4\), \(5\), \(6\), \(\ldots\) \(n\)-seitigen Pyramiden; desgleichen bei Kegeln, wenn z. B. die gegebenen Grundflächen Kreise sind.

\SecKey{II5-s7}7. Wenn die Grundflächen (oder Grundkreise) zweier Kugel-Segmente einzeln gegeben sind, und wenn entweder \(\alpha\)) die Summe ihrer Oberflächen, oder \(\beta\)) die Summe ihrer Körperinhalte gegeben ist, so ist die Frage: wie müssen sich die Radien der zugehörigen Kugeln, oder wie müssen sich die Oberflächen, oder die Körperinhalte der Segmente zu einander verhalten, damit im Falle (\(\alpha\)) die Summe der Körperinhalte ein \Sp{Maximum}, oder im Falle (\(\beta\)) die Summe der Oberflächen ein \Sp{Minimum} sei?

\SecKey{II5-s8}8. Sind zwei gegenüberstehende Kanten einer dreiseitigen Pyramide der Grösse nach gegeben und liegen sie in zwei gegebenen festen Geraden \(A\), \(A_{1}\), so ist bekanntlich der Körperinhalt der Pyramide constant, man mag jene Kanten auf diesen festen Geraden annehmen, wo man will. „Dagegen ist die Oberfläche der Pyramide ein \Sp{Minimum}, wenn man die Kanten so annimmt, dass die Gerade, welche ihre Mitten verbindet, auf beiden senkrecht steht.“

\SecKey{II5-s9}9. Wenn im Raume irgend drei unbegrenzte feste Geraden, wovon keine zwei in einer Ebene liegen, gegeben sind, so soll \Sp{erstens} unter allen Dreiecken, deren Ecken beziehlich in den drei Geraden liegen, dasjenige gefunden werden, \(a\)) dessen Umfang, oder \(b\)) dessen Flächeninhalt, oder \(c\)) dessen umschriebener Kreis ein \Sp{Minimum} ist\Fn{Das verlangte Dreieck mit dem kleinsten Umfange hat nothwendigerweise die Eigenschaft, dass die Geraden, welche seine Winkel hälften, beziehlich auf den drei gegebenen festen Geraden senkrecht stehen.}; oder es soll \NFolio{S2}{30}\Sp{zweitens} unter allen Kugeln, welche die drei Geraden berühren, die \Sp{kleinste} gefunden werden.

\SecKey{II5-s10}10. Sind die Grundlinien dreier Dreiecke im Raume der Grösse und Lage nach gegeben, und sollen ihre Spitzen in irgend einem Puncte vereinigt sein, so soll diejenige Lage dieses Punctes gefunden werden, für welche die Summe der Flächeninhalte der drei Dreiecke ein \Sp{Minimum} ist. --- Wenn ferner die drei Grundlinien der Grösse nach gegeben sind, und wenn sie respective in irgend drei der Lage nach gegebenen unbegrenzten Geraden im Raume liegen sollen, so soll ihre Lage in diesen, so wie die Lage ihrer gemeinschaftlichen Spitze gefunden werden, für welche die Summe ihrer Flächeninhalte ein \Sp{Minimum} wird.

\SecKey{II5-s11}11. Wenn irgend eine Curve \(C\) von doppelter Krümmung gegeben ist, und man zieht aus einem beliebigen Puncte \(P\) im Raume nach allen Puncten derselben gerade Linien, so erfüllen diese irgend eine kegelförmige krumme Fläche \(F\). Es soll derjenige Punct \(P\) gefunden werden, für welchen die Fläche \(F\) ein \Sp{Minimum} wird.

Diese Aufgabe wird einfacher, wenn statt der Curve \(C\) irgend ein geradliniges schiefes Vieleck (Viereck, Fünfeck u. s. w.) im Raume gegeben ist.

\SecKey{II5-s12}12. Wenn die Seiten (oder ihre Verlängerungen) eines beliebigen gleichseitigen \(n\)-Ecks in der Ebene beziehlich durch irgend \(n\) gegebene Puncte gehen, so soll der Ort seiner Ecken, einzeln genommen, gefunden werden\Fn{Die Grösse der Seiten des in Rede stehenden \(n\)-Ecks ist natürlicherweise willkürlich; ebenso braucht es nicht convex zu sein, sondern es ist im allgemeinsten Sinne zu nehmen.}. --- Giebt es unter den verschiedenen \(n\)-Ecken im Allgemeinen ein solches, welches die Eigenschaft hat, dass, wenn man in den gegebenen \(n\) Puncten auf seinen Seiten Lothe errichtet, diese einander in irgend einem und demselben Puncte treffen?

Die nämlichen Fragen finden statt, wenn die Seiten des \(n\)-Ecks, anstatt gleich zu sein, irgend ein gegebenes Verhältniss zu einander haben sollen, z. B. sich verhalten sollen, wie irgend \(n\) gegebene Grössen.

\SecKey{II5-s13}13. Wenn die Ecken eines \(\alpha\)) gleichseitigen, oder \(\beta\)) gleichwinkligen ebenen \(n\)-Ecks nach der Reihe in irgend \(n\) festen unbegrenzten Geraden liegen: welche Curven umhüllen dann seine Seiten, einzeln genommen, in dem einen (\(\alpha\)) und in dem anderen (\(\beta\)) Falle?

\SecKey{II5-s14}14. Lässt man bei einem gegebenen Kreise \(ADBE\) (Taf. II, \Go{or-fig-II5.3}{Fig. 3}) einen Bogen \(AB\), von dessen Endpuncten der eine \(A\) fest ist, von Null an stetig wachsen, so beschreibt sein Schwerpunct \(C\) irgend eine krumme Linie \(ACM\). Welche Eigenschaft hat diese barycentrische Linie? --- Es ist leicht zu sehen, dass dieselbe so oft durch den Mittelpunct \(M\) des \NFolio{S2}{31}Kreises geht, als der bewegliche Endpunct \(B\) des Bogens seine Peripherie durchläuft, oder zu dem festen Endpuncte \(A\) zurückkehrt, dass sie daselbst (in \(M\)) den festen Durchmesser \(AME\) ebenso oft berührt, und dass sie ausserdem bei jedem späteren Umlaufe des Punctes \(B\) eine Schleife beschreibt, die sich immer mehr zusammenzieht, so dass jede Schleife die darauf folgende einschliesst. Ferner bemerkt man leicht die Eigenschaft, dass jede Tangente \(BC\) der barycentrischen Curve durch den beweglichen Endpunct \(B\) des jedesmaligen Bogens \(AB\) geht, welcher den Berührungspunct \(C\) der Tangente zum Schwerpunct hat.

\Figs{\OneFig{II5.3}{3}}
Dieselbe Frage ist allgemein zu stellen, wo statt des Kreises irgend eine Curve gegeben ist.

Auch kann die Frage umgekehrt werden, d. h. es kann zu einer gegebenen barycentrischen Curve die ihr zugehörige Curve gesucht werden. Wenn z. B. die barycentrische Curve ein Kreis ist: welches ist dann die zugehörige Curve? Oder wenn ferner die Tangente \(BC\) zum Bogen \(AC\) ein constantes Verhältniss haben soll, etwa wie \(2:3\): welches ist alsdann die gegebene Curve \(ADBE\)?

\SecKey{II5-s15}15. Es finden ähnliche Fragen statt, wie bei der vorigen Aufgabe (14), wenn man den Schwerpunct des Segmentes (anstatt des Bogens) \(ADB\) berücksichtigt; wobei nämlich ebenfalls der Punct \(A\) fest bleibt und der andere \(B\) sich in der gegebenen Curve fortbewegt. --- Ferner finden gleiche Fragen in Rücksicht auf den Schwerpunct eines veränderlichen Sectors \(AMB\) statt, wenn nämlich \(M\) irgend ein fester Pol (nicht nothwendig der Mittelpunct der gegebenen Curve, welche beliebig ist), und wenn der eine Schenkel \(MA\) des Sectors fest ist, dagegen der andere \(MB\) sich um den Pol \(M\) dreht\Fn{Es ist leicht zu sehen, dass der bewegliche Schenkel \(MB\) des Sectors (oder im ersten Falle die Sehne \(AB\) des Segments) von derjenigen Tangente, welche die barycentrische Curve in dem Schwerpunct des jedesmaligen Sectors berührt, in einem constanten Verhältniss geschnitten wird, dass nämlich der dem festen Puncte \(M\) (oder \(A\)) anliegende Abschnitt sich zum anderen verhält, wie \(2:1\).}. Uebrigens lässt sich die gegenwärtige Aufgabe auf die vorige (14) zurückführen, oder sie fällt im Grunde ganz mit ihr zusammen.

Es darf wohl kaum erwähnt werden, dass ähnliche Fragen über krumme Flächen, so wie über Linien von doppelter Krümmung aufzustellen sind.

\SecKey{II5-s16}16. In der Elementargeometrie wird gelehrt, unter welchen Bedingungen ein \(n\)-Eck in der Ebene bestimmt sei, welche und wie viele von seinen Elementen, Seiten und Winkeln, gegeben sein müssen, damit die übrigen dadurch bestimmt sind.

Es käme nun darauf an, zu untersuchen, unter welchen Bedingungen ein schiefes \(n\)-Eck im Raume bestimmt sei, d. h., welche und wie viele von seinen \(3n\) Elementen oder Stücken (nämlich \(n\) Seiten, \(n\) Winkeln und \(n\) Flächenwinkeln) gegeben sein müssen, damit alle fehlenden dadurch bestimmt \NFolio{S2}{32}sind. --- Wenn z. B. im Allgemeinen nur \(6\) Stücke fehlen dürfen, so würde folgen, dass ein schiefes \(n\)-Eck nur bis zum Sechsecke durch \Sp{bloss zwei Arten} von Elementen, z. B. bloss durch Seiten und Winkel, bestimmt ist, und dass dagegen zur Bestimmung der folgenden schiefen Vielecke, vom Siebenecke an, nothwendig dreierlei Elemente erforderlich sind. Durch nur zweierlei Elemente, etwa durch Seiten und Winkel, ist unter anderen z. B. das schiefe Viereck bestimmt, wenn die vier Seiten und zwei an einer Seite liegende Winkel gegeben sind; das schiefe Fünfeck, wenn alle \(5\) Seiten und \(4\) Winkel, und das schiefe Sechseck, wenn alle Seiten und alle Winkel gegeben sind.

Das Wort „\Sp{bestimmt}“ ist hier in der allgemeineren Bedeutung zu nehmen, dass es nämlich nicht unendlich viele, sondern nur irgend eine bestimmte Zahl von verschiedenen Vielecken mit den gegebenen Elementen giebt. In den Fällen, wo mehr als \Sp{ein} Vieleck möglich ist, müssen der Aufgabe, damit auf die Congruenz zweier, aus den nämlichen gegebenen Stücken gebildeten Vielecke zu schliessen sei, noch Nebenbedingungen hinzugefügt werden, ebenso wie bei einigen Fällen der Congruenz ebener Vielecke.

\selectlanguage{german}\frenchspacing
\UnitStart{II6}{No. 6}{6. Aufgaben und Lehrsätze (1836) (1836)}
\Source{\emph{J.~reine angew. Math.} 15 (1836), pp.~373--378}
\PaperTitle{\NFolio{S2}{35}Aufgaben und Lehrsätze.}
\SecKey{II6-s1}1. Sind \(n\) beliebige Ebenen \(A\), \(B\), \(C\), \(D\), \(\ldots\) gegeben (z. B. die Ebenen, in welchen die Seitenflächen irgend eines Polyëders liegen), und legt man durch irgend einen festen Punct \(K\) eine willkürliche Ebene \(P\), nennt die Winkel, welche diese mit ihnen bildet, beziehlich \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) und multiplicirt die Cosinus dieser Winkel beziehlich mit beliebigen gegebenen Grössen \(a\), \(b\), \(c\), \(d\), \(\ldots\), so wird die Summe dieser Producte irgend einen bestimmten Werth \(S\) haben, so dass
\[a\cos\alpha+b\cos\beta+c\cos\gamma+d\cos\delta+\cdots = S\]
ist. Soll nun die Ebene \(P\) um den festen Punct \(K\) sich so bewegen, dass (wenn auch die Winkel \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) sich ändern) die Summe \(S\) constant bleibt, so berührt sie stets irgend einen geraden Kegel \(K\) (zweiten Grades), dessen Axe \(Q\) fest ist, d. h. die unzähligen Kegel \(K\), welche auf diese Weise entstehen, wenn man die beschreibende Ebene in immer anderer ursprünglicher Lage annimmt, wobei sich zugleich der Werth \(S\) ändert, haben eine gemeinschaftliche Axe \(Q\). Die Grenzen der Kegelschaar sind einerseits die Axe \(Q\), wo der Erzeugungswinkel des Kegels gleich \(0\) ist, und andererseits diejenige Ebene \(R\), welche im Puncte \(K\) auf der Axe \(Q\) senkrecht steht, und wo der Erzeugungswinkel gleich \(\frac{1}{2}\pi\) ist. In diesen Grenzen erreicht der Werth \(S\) sein Minimum und Maximum. (Die Ebene \(R\) ist demnach einzig in ihrer Art, indem ihr allein ein bestimmter Werth \(S_{1}\) entspricht; andererseits entspricht allen Ebenen, welche durch die Axe \(Q\) gehen, gemeinschaftlich ein eigenthümlicher Werth \(S_{2}\), und diese zwei Werthe sind also unter allen der kleinste und der grösste, oder die Grenzen von \(S\).)

Nimmt man statt \(K\) irgend einen anderen festen Punct \(K_{1}\) an, so sind natürlicherweise die neuen Grenzen \(Q\) und \(R\)\Sic{120} den vorigen parallel, d. i.
\[Q_{1} \parallel Q \text{ und } R_{1} \parallel R.\]

\SecKey{II6-s2}2. Wenn in der Ebene irgend ein Netz von geradlinigen convexen Vielecken gegeben ist, dessen Grenze selbst ein convexes Vieleck ist, so \NFolio{S2}{36}soll gezeigt werden, ob allemal ein analoges Netz möglich sei, welches in der Zahl, Gattung und Zusammenfügung der Vielecke mit jenem übereinstimmt, aber die Eigenschaft hat, dass sich um jedes Vieleck insbesondere ein Kreis beschreiben lässt.

\SecKey{II6-s3}3. Es seien \(AB\) (Taf. III \Go{or-fig-II6.1}{Fig. 1}) die grosse Axe, \(C\), \(D\) die Brennpuncte und \(M\) der Mittelpunct einer Ellipse. Wird die Axe durch irgend einen Punct \(X\), der zwischen den Brennpuncten liegt, in zwei Abschnitte \(AX\), \(BX\) getheilt, und beschreibt man mit denselben beziehlich um die Brennpuncte \(C\), \(D\) Kreise, so schneiden sich diese bekanntlich in zwei Puncten \(a\), \(b\) der Ellipse; und beschreibt man umgekehrt mit \(AX\), \(BX\) beziehlich aus \(D\), \(C\) Kreise, so schneiden sich auch diese in zwei Puncten \(\alpha\), \(\beta\), die in der Ellipse liegen, und es sind sowohl \(a\) und \(\alpha\), als \(b\) und \(\beta\) Endpuncte eines Durchmessers derselben; und zwar sind die Durchmesser \(a\alpha\), \(b\beta\) einander gleich und bilden mit der Axe \(AB\) gleiche Winkel. Gleicherweise entsprechen jedem anderen Puncte \(Y\) der Axe, der zwischen \(C\) und \(D\) liegt, in der Ellipse vier bestimmte Puncte \(a_{1}\), \(b_{1}\), \(\alpha_{1}\), \(\beta_{1}\), oder zwei einander gleiche und gegen die Axe \(AB\) gleich geneigte Durchmesser \(a_{1}\alpha_{1}\), \(b_{1}\beta_{1}\). Verlangt man nun zu wissen, welche Lage zwei Puncte \(X\), \(Y\) in der Axe haben müssen, damit die ihnen entsprechenden Durchmesser einander gegenseitig zugeordnet sind, d. h. damit sowohl \(a\alpha\) und \(a_{1}\alpha_{1}\), als \(b\beta\) und \(b_{1}\beta_{1}\) conjugirte Durchmesser der Ellipse sind, so wird man finden, dass sie nach einem bestimmten Gesetze von einander abhängig sind, welches durch folgende Construction übersichtlich und klar sich darstellt. Ueber dem halben Abstande der Brennpuncte von einander, z. B. über \(MD\), beschreibe man einen Halbkreis \(MED\), nehme in demselben einen beliebigen Punct \(E\), ziehe die Sehnen \(ME\), \(DE\) und trage diese vom Mittelpuncte \(M\) aus in entgegengesetzter Richtung auf der Axe ab, z. B.
\[ME = MX \text{ und } DE = MY,\]
so werden die Puncte \(X\), \(Y\) allemal der verlangten Bedingung genügen. (Ist der Punct \(E\) die Mitte des Halbkreises, so fallen die zwei Paare conjugirter Durchmesser in eines zusammen, und diese sind alsdann die \Sp{gleichen} conjugirten Durchmesser. Aehnliches findet statt, wenn der Punct \(E\) in einem Endpuncte \(M\) oder \(D\) des Halbkreises angenommen wird, in welchem Falle ihm die Axen der Ellipse entsprechen.)

\Figs{\OneFig{II6.1}{1}}
Wie lautet der analoge Satz für die Hyperbel?

\SecKey{II6-s4}4. Man denke sich eine beliebige Hyperbel; \(C\) und \(D\) (Taf. III \Go{or-fig-II6.2}{Fig. 2}) seien ihre Brennpuncte, \(A\) ein Scheitel ihrer Hauptaxe und \(M\) ihr Mittelpunct. Nimmt man in der Hyperbel irgend einen Punct \(E\) an, z. B. in dem Zweige, welcher den Brennpunct \(C\) umschliesst, zieht die Leitstrahlen \(CE\), \(DE\), trägt auf jedem von \(E\) aus die halbe Axe \(MA\) ab, jedoch beim ersten \(CE\) auf dessen Verlängerung über \(E\) hinaus, so liegen die Endpuncte \NFolio{S2}{37}\(F\), \(G\) der abgetragenen Strecken (\(EF = EG = MA\)) allemal in demjenigen Durchmesser der Hyperbel, welcher dem Durchmesser \(ME\) zugeordnet ist. Oder: Bewegt sich ein gleichschenkliges Dreieck \(FEG\), dessen Schenkel \(FE\), \(GE\) der Grösse nach constant sind, so, dass seine drei Seiten \(FE\), \(FG\), \(GE\), oder deren Verlängerungen, stets beziehlich durch drei feste Puncte \(C\), \(M\), \(D\) einer Geraden gehen, von denen der eine \(M\), um welchen die Grundlinie \(FG\) sich dreht, in der Mitte zwischen den zwei anderen \(C\), \(D\) liegt, so beschreibt seine Spitze \(E\) eine Hyperbel, welche \(M\) zum Mittelpunct und \(C\), \(D\) zu Brennpuncten hat, deren halbe Hauptaxe (\(MA\)) den constanten Schenkeln des Dreiecks gleich ist, und von welcher endlich der Strahl \(ME\) stets der zu der Grundlinie \(MGF\) conjugirte Durchmesser ist.

\Figs{\OneFig{II6.2}{2}}
Wie lautet der analoge Satz für die Ellipse?

Auch bei den sphärischen Kegelschnitten findet ein analoger Satz statt, der nur in Hinsicht der conjugirten Durchmesser (\(ME\), \(MGF\)) von den Sätzen in der Ebene abweicht.

\SecKey{II6-s5}5. Zwei Seiten \(ac\), \(bc\) eines beliebigen gegebenen Dreiecks \(acb\) beziehlich durch zwei Puncte \(x\), \(y\) so zu theilen, dass
\[ax:cy = ac:bc\]
(wo dann immer auch
\[cx:by = ac:bc,\]
und also der untere Abschnitt der einen Seite sich zum oberen der anderen verhält, wie jene Seite zu dieser), und dass zugleich die Gerade \(xy\), welche die Theilungspuncte verbindet, ein Minimum ist. (Diese Aufgabe ist geometrisch zu lösen.)

\SecKey{II6-s6}6. „\Sp{Sind von zwei beliebigen geradlinigen ebenen Vielecken, einem \(N\)-Eck und einem \(N_{1}\)-Eck, die Grundlinien \(a\), \(a_{1}\) nebst der Summe ihrer Umfänge \(U+U_{1}\) gegeben, so ist die Summe ihrer Flächeninhalte \(F+F_{1}\) dann am grössten, wenn 1) jedes Vieleck einem Kreise eingeschrieben ist; wenn 2) die unbestimmten Seiten in jedem, für sich betrachtet, einander gleich sind, so dass also diese Seiten in jedem Vieleck von einem Kreise berührt werden können; und wenn endlich 3) diese beiden, zum Theil eingeschriebenen Kreise einander gleich sind.}“ Und umgekehrt: „\Sp{Sind die Grundlinien \(a\), \(a_{1}\) nebst der Summe der Inhalte \(F+F_{1}\) gegeben, so ist die Summe der Umfänge \(U+U_{1}\) ein Minimum, wenn die Vielecke den nämlichen drei genannten Bedingungen genügen.}“

Dieser allgemeine Satz findet natürlicherweise auch für den Fall statt, wo die beiden Vielecke von gleicher Gattung sind, d. h., wo die Seitenzahl \(N\) gleich \(N_{1}\) ist.

\NFolio{S2}{38}Wird insbesondere
\[N = N_{1} = 3\]
angenommen, so entspricht der Satz derjenigen Aufgabe (4), welche ich im XIV. Bd. S. 89 von \Name{Crelle}'s Journal vorlegte\Fn{Cf. Band II. \Go{or-f-S2-28}{S. 28} dieser Ausgabe.}, von der aber bis jetzt, wie es scheint, noch keine befriedigende Lösung eingegangen ist.

Der vorstehende Satz hat unter anderen auch die zwei nachstehenden Sätze zur Folge.

\SecKey{II6-s7}7. „\Sp{Sind die geraden Grundlinien \(a\), \(a_{1}\) nebst der Summe der Umfänge \(U+U_{1}\) zweier beliebigen Figuren \(A\), \(A_{1}\)} (deren Begrenzung nämlich, ausser jenen Grundlinien, ganz beliebig, gerad-, krumm- oder gemischtlinig sein darf) \Sp{gegeben, so ist die Summe ihrer Flächeninhalte \(F+F_{1}\) dann am grössten, wenn beide Figuren Segmente gleicher Kreise sind.}“ Und umgekehrt: „\Sp{Sind die Grundlinien \(a\), \(a_{1}\) nebst der Summe der Flächeninhalte gegeben, so ist unter der nämlichen Bedingung die Summe der Umfänge beider Figuren ein Minimum.}“

\SecKey{II6-s8}8. I. „\Sp{Sind die Grundlinien \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) und die Summe der Umfänge \(U_{1}+U_{2}+U_{3}+\cdots\) beliebig vieler ebenen geradlinigen Vielecke \(N_{1}\), \(N_{2}\), \(N_{3}\), \(\ldots\) gegeben, so ist die Summe ihrer Flächeninhalte \(F_{1}+F_{2}+F_{3}+\cdots\) ein Maximum, wenn 1) jedes Vieleck einem Kreise eingeschrieben ist; wenn 2) die unbestimmten Seiten eines jeden unter sich gleich sind, und somit} (vermöge 1) \Sp{von einem Kreise berührt werden; und wenn 3) alle diese zum Theil eingeschriebenen Kreise einander gleich sind.}“ Und umgekehrt: „\Sp{Wenn die Grundlinien der Vielecke nebst der Summe ihrer Inhalte gegeben sind, so ist unter den nämlichen drei Bedingungen die Summe ihrer Umfänge ein Minimum.}“

II. „\Sp{Sind die geradlinigen Grundlinien \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) und die Summe der Umfänge \(U_{1}+U_{2}+U_{3}+\cdots\) beliebiger Figuren \(A_{1}\), \(A_{2}\), \(A_{3}\), \(\ldots\) gegeben, so ist die Summe ihrer Inhalte ein Maximum, wenn sie sämmtlich Segmente gleicher Kreise sind. Sind die Grundlinien und die Summe der Flächeninhalte gegeben, so ist unter derselben Bedingung die Summe der Umfänge ein Minimum.}“

\Sp{Anmerkung.} Die Schwierigkeiten, welche die Sätze über Maximum und Minimum bei geometrischen Gegenständen häufig darbieten, und die nicht selten der Art sind, dass sie den gewöhnlichen allgemeinen Regeln Trotz bieten, reizten mich zu dem Versuche, solche Sätze rein geometrisch zu behandeln, um auf diesem Wege ihren eigentlichen Grund zu erforschen. Meine Bemühungen wurden bei vielen Sätzen mit dem besten Erfolge \NFolio{S2}{39}belohnt; und blieben sie auch in Rücksicht anderer Sätze vor der Hand noch fruchtlos, so bin ich doch der Meinung, dass es in den meisten Fällen gelingen werde, ein günstiges Resultat zu erhalten; damit wird dann zugleich der Vortheil verbunden sein, dass das wahre Wesen der Sätze mehr aufgeklärt, d. h. ihr Ursprung oder die nothwendige Bedingung ihrer Existenz nachgewiesen wird, welches Alles bei der anderen Methode weder gefordert, noch in derselben Einfachheit erlangt werden kann. Freilich wird die letztere Methode jeden aufgestellten Satz sofort auch leicht beweisen, sobald man nämlich sieht, worauf es eigentlich ankommt, welche Grössen in Rechnung zu bringen sind u. s. w. Aber dieses ist unstreitig weniger wichtig als jenes, nämlich den Satz aus seinen primitiven Gründen auf die einfachste Art herzuleiten und dadurch seinen natürlichen Zusammenhang mit anderen Sätzen, oder die Abhängigkeit der Sätze von einander nachzuweisen. Zudem giebt es viele Sätze, die ausschliesslich nur durch geometrische Betrachtungen und als Folgen einer stufenweisen Entwickelung sich mit gehöriger Eleganz beweisen lassen. So z. B. ergab es sich, dass die vorstehenden Sätze (6, 7 und 8) im Grunde nur auf dem einfachen Elementarsatze beruhen: „\Sp{Dass unter den Sehnen eines Kreises der Durchmesser die grösste sei}“, wiewohl sie beim ersten Anblick viel schwieriger zu sein scheinen, und besonders, als Aufgaben gestellt, noch eher zu verwickelten Rechnungen Anlass geben könnten, aus denen die einfache Bedingung, welche die Sätze enthalten, schwer zu erkennen sein dürfte. Jetzt mögen sie leichter zu beweisen sein.

Da meine Untersuchungen über die oben genannten Gegenstände sich zu sehr ausdehnten und mich theilweise auf Hindernisse führten, deren Ueberwindung mir noch nicht gelungen ist, so habe ich mich entschlossen, vorerst nur einen Abschnitt, welcher insbesondere das „\Sp{Isoperimetrische}“ (in der Ebene, auf der Kugelfläche und im Raume) enthalten wird, auszuarbeiten und demnächst in einer kleinen Schrift bekannt zu machen. Die genannten Sätze sind dem Inhalte dieser Schrift entnommen, wo sie auf die angedeutete Art bewiesen werden. Gleicherweise werden in derselben durch ebenso elementare, als der Natur des Gegenstandes angemessene, geometrische Betrachtungen mehrere andere interessante Sätze bewiesen werden, welche jeder anderen Betrachtungsweise, wie es wenigstens nach den bisherigen Leistungen den Anschein hat, weniger leicht zugänglich sein möchten. Dahin rechne ich, --- ausser den obigen Sätzen und denen, welche den Aufgaben im XIV. Bande von \Name{Crelle}'s Journal (S. 88, Aufg. 2 \(a\), \(c\), \(e\); 3 \(a\), \(c\), \(e\); 6, 7)\Fn{Cf. Band II. \Go{or-f-S2-27}{S. 27}--29 dieser Ausgabe.} entsprechen --- namentlich die Sätze über regelmässige sphärische Figuren, indem bis jetzt, so viel mir \NFolio{S2}{40}bekannt, noch auf keine Weise die Frage erledigt ist, ob bei diesen Figuren, wenn sie gleichen Umfang haben, diejenige, welche mehr Seiten hat, auch grösseren Inhalt habe, wie solches bei den regelmässigen Figuren in der Ebene der Fall ist; ja nicht einmal für das sphärische Dreieck und Viereck ist diese Frage entschieden. In der genannten Schrift wird die Frage allgemein, und ich darf wohl sagen, auf die einfachste Art beantwortet, was ohne Zweifel auch jeder Unparteiische zugestehen wird. Uebrigens sind die in Rede stehenden sphärischen Sätze, nebst den neuen Beweisen der analogen Sätze in der Ebene, der Gegenstand einer am 7. Dec. v. J. in der Königl. Akademie der Wissenschaften zu Berlin gehaltenen Vorlesung.

\selectlanguage{german}\frenchspacing
\UnitStart{II7}{No. 7}{7. Aufgaben und Lehrsätze (1837) (1837)}
\Source{\emph{J.~reine angew. Math.} 16 (1837), pp.~86--94}
\PaperTitle{\NFolio{S2}{43}Aufgaben und Lehrsätze.}
Die nachstehenden Sätze stehen zum Theil, wie man bemerken wird, mit den drei letzten, die in der vorhergehenden Abhandlung von mir gegeben worden, in eigenthümlicher Beziehung. Was in der dortigen Anmerkung gesagt worden, gilt daher zugleich auch für einige der hier folgenden Sätze.

\SecKey{II7-s1}1. Wenn ein Winkel und der Umfang eines ebenen oder sphärischen \(n\)-Ecks gegeben sind, so ist sein Inhalt ein Maximum, wenn \(\alpha\)) alle übrigen Winkel einander gleich und wenn es \(\beta\)) einem Kreise umschrieben ist.

\SecKey{II7-s2}2. Ist von zwei beliebigen Vielecken, einem \(n\)-Eck und einem \(n_{1}\)-Eck, von jedem ein Winkel \(\alpha\), \(\alpha_{1}\), und ist die Summe ihrer Umfänge \(U+U_{1}\) gegeben, so ist die Summe ihrer Flächeninhalte \(F+F_{1}\) dann ein \Sp{Minimum Maximorum}, wenn jedes Vieleck, für sich betrachtet, den Bedingungen (\(\alpha\), \(\beta\)) des vorigen Satzes (1) genügt, und wenn die ihnen eingeschriebenen Kreise einander gleich sind. (Das heisst: Wird die gegebene Summe \(U+U_{1}\) auf alle möglichen Arten unter die Umfänge \(U\), \(U_{1}\) vertheilt, so ist für jeden Fall insbesondere die Summe der Flächeninhalte \(F+F_{1}\) am grössten, wenn jedes Vieleck den Bedingungen des Satzes (1) genügt; und nun ist unter allen diesen grössten Summen diejenige die kleinste (Minimum Maximorum), welche stattfindet, wenn die den Vielecken eingeschriebenen Kreise einander gleich sind.)

Dieser Satz gilt gleicherweise für drei, vier, fünf, \(\ldots\) Vielecke.

\SecKey{II7-s3}3. Sind von einem ebenen oder sphärischen \(n\)-Eck die Summe von \(n-1\) Seiten und die dazwischen liegenden \(n-2\) Winkel (einzeln) gegeben, so ist sein Inhalt dann am grössten, wenn die übrigen zwei Winkel einander gleich, und wenn jene \(n-1\) Seiten von einem Kreise berührt werden, dessen Mittelpunct in der \(n^{\text{ten}}\) Seite liegt.

\SecKey{II7-s4}4. I. Wenn von einem ebenen oder sphärischen Vierecke zwei Winkel, eine Seite und die Summe der drei übrigen Seiten gegeben sind, so sind dabei vier Fälle zu unterscheiden, nämlich 1) die gegebenen Winkel liegen an der gegebenen Seite, oder 2) keiner liegt an derselben, oder 3) sie stehen einander gegenüber, oder endlich 4) sie liegen beide an einer Seite, die der gegebenen anliegt. Es ist die Frage, unter welcher Bedingung \NFolio{S2}{44}der Inhalt des Vierecks in jedem der vier Fälle, für sich betrachtet, ein Maximum oder Minimum sei. Für den ersten Fall (1) findet dies z. B. statt, wenn die nicht gegebenen zwei Winkel einander gleich sind; und zwar findet dabei ein \Sp{Maximum} oder \Sp{Minimum} statt, je nachdem die Summe der gegebenen zwei Winkel \Sp{grösser} oder \Sp{kleiner} als \(\pi\) (\(2\) Rechte); ist sie gerade gleich \(\pi\), so ist die Aufgabe unbestimmt, d. h. alle Vierecke haben gleichen Inhalt.

II. Die analoge Aufgabe, wenn ein Winkel, zwei Seiten und die Summe der zwei übrigen Seiten gegeben sind.

\SecKey{II7-s5}5. Heissen die Seiten eines ebenen oder sphärischen Dreiecks \(a\), \(b\), \(c\), die ihnen gegenüberstehenden Winkel beziehlich \(\alpha\), \(\beta\), \(\gamma\), und bezeichnet man den Inhalt des Dreiecks durch \(\triangle\), den Umfang durch \(u\), die Summe der Seiten \(a\), \(b\) durch \(\mathrm{s}\) und die Summe der Winkel \(\alpha\), \(\beta\) durch \(\sigma\), so finden für diese verschiedenen Grössen, in Hinsicht auf Maximum und Minimum, unter anderen folgende Sätze statt (von denen aber einige nur für das sphärische Dreieck gelten):
\[\begin{array}{|r|c|c|c|c|} \hline & \text{Gegeben.} & \text{Maximum.} & \text{Minimum.} & \text{Bedingung.} \\ \hline 1. & u, \quad c & \triangle, \quad \gamma & & a = b. \\ \hline 2. & u & \triangle & & a = b = c. \\ \hline 3. & \triangle, \quad \gamma & & u, \quad c & a = b, \text{ oder } \alpha = \beta. \\ \hline 4. & \triangle & & u & a = b = c. \\ \hline 5. & a, \quad b & \triangle & & \gamma = \alpha+\beta. \\ \hline 6. & \alpha, \quad \beta & & u & c+\pi = a+b. \\ \hline 7. & \mathrm{s} & \triangle & & a = b \text{ und } \gamma = \alpha+\beta. \\ \hline 8. & \sigma & & u & \alpha = \beta \text{ und } c+\pi = a+b. \\ \hline 9. & \triangle, \quad c & \gamma & \sigma, \quad u, \quad \mathrm{s} & a = b. \\ \hline 10. & u, \quad \gamma & \mathrm{s}, \quad \triangle, \quad \sigma & c & \alpha = \beta. \\ \hline 11. & \triangle, \quad \mathrm{s} & & \gamma, \quad u, \quad c & a = b. \\ \hline 12. & u, \quad \sigma & c, \quad \triangle, \quad \gamma & & \alpha = \beta. \\ \hline 13. & c, \quad \gamma & \triangle, \quad u & & a = b, \text{ oder } \alpha = \beta. \\ \hline 14. & \mathrm{s}, \quad \gamma & \triangle & c & a = b. \\ \hline 15. & \sigma, \quad c & \gamma & u & \alpha = \beta. \\ \hline 16. & u, \quad \triangle & c, \quad \gamma & c, \quad \gamma & a = b, \text{ oder } \alpha = \beta. \\ \hline 17. & \mathrm{s}, \quad \alpha & \triangle & & \gamma = 2\beta. \\ \hline 18. & \sigma, \quad a & & u & c+\pi = 2b. \\ \hline 19. & \mathrm{s}-c, \quad \gamma & \triangle & u & a = b. \\ \hline 20. & \sigma-\gamma, \quad c & u & \triangle & \alpha = \beta. \\ \hline \end{array}\]

Viele von diesen Sätzen sind allgemein bekannt, namentlich in Beziehung auf das ebene Dreieck. Man wird sie leicht in Worten aussprechen können, z. B. der Satz \Go{or-II7-s17}{No. 17} lautet, wie folgt:

\NFolio{S2}{45}„\Sp{Wenn ein Winkel (\(\alpha\)) eines ebenen oder sphärischen Dreiecks und die Summe \(\mathrm{s}\) zweier Seiten (\(a\), \(b\)), wovon die eine dem Winkel gegenüberliegt, gegeben sind, so ist sein Flächeninhalt (\(\triangle\)) dann am grössten, wenn der Winkel (\(\gamma\)), welcher der dritten Seite gegenübersteht, doppelt so gross ist, als der andere nicht gegebene Winkel (\(\beta\)).}“

\SecKey{II7-s6}6. I. „\Sp{Die unbegrenzten Schenkel eines gegebenen Winkels mit einer beliebigen krummen Linie so zu verbinden, dass die dadurch entstehende Figur bei gegebenem Umfange den grössten Inhalt, oder bei gegebenem Inhalte den kleinsten Umfang habe. Welche Form muss die genannte Linie haben, und welche Lage gegen die Schenkel des Winkels?}“

II. Die analoge sphärische Aufgabe.

III. Die analoge Aufgabe im Raume, wenn z. B. (statt jenes Winkels) ein gerader Kegel gegeben ist, von welchem ein Stück (dem Scheitel anliegend) abgeschnitten werden soll, das bei gegebener Oberfläche den grössten Körperinhalt hat.

\SecKey{II7-s7}7. Unter allen sphärischen Dreiecken, welche irgend einem gegebenen sphärischen Dreiecke eingeschrieben sind, hat dasjenige den kleinsten Umfang, dessen Ecken in den Fusspuncten der (sphärischen) Perpendikel liegen, welche aus den Spitzen des gegebenen Dreiecks auf die gegenüberstehenden Seiten herabgelassen werden. (Beim ebenen Dreieck findet bekanntlich ein gleichlautender Satz statt.)

\SecKey{II7-s8}8. Unter allen sphärischen Dreiecken, welche irgend einem gegebenen sphärischen Dreiecke umschrieben sind, hat dasjenige den grössten Inhalt, dessen Seiten auf die Quadranten fallen, welche zwischen den Seiten des gegebenen Dreiecks und den ihnen gegenüberliegenden Ecken sich ziehen lassen.

\SecKey{II7-s9}9. Unter allen sphärischen Vierecken, welche einem gegebenen sphärischen Vierecke um- oder eingeschrieben sind, die besondere Eigenschaft desjenigen anzugeben, dessen Inhalt ein Maximum, oder dessen Umfang ein Minimum ist.

\SecKey{II7-s10}10. Unter allen dreiseitigen Pyramiden, welche einer gegebenen dreiseitigen Pyramide eingeschrieben sind, diejenige zu bestimmen, deren Oberfläche ein Minimum ist. (Desgleichen bei anderen Polyedern.)

\SecKey{II7-s11}11. I. Unter allen Kreissectoren (verschiedener Kreise aber) von gleichem Umfange, denjenigen zu finden, der so beschaffen ist, dass der ihm eingeschriebene Kreis (der die beiden Radien und den Bogen berührt) ein \Sp{Maximum}, oder der ihm umschriebene Kreis ein \Sp{Minimum ist}.

II. Desgleichen die analoge sphärische Aufgabe.

\SecKey{II7-s12}12. Unter allen Kugelsectoren (d. i. ein gerader Kegel, dessen Grundfläche ein Theil der aus seinem Scheitel beschriebenen Kugelfläche ist) \NFolio{S2}{46}von gleicher Oberfläche denjenigen anzugeben, in welchen sich die \Sp{grösste}, oder um welchen sich die \Sp{kleinste} Kugel beschreiben lässt.

\SecKey{II7-s13}13. I. Unter allen sphärischen Kreissectoren auf der nämlichen Kugelfläche und von gegebenem Umfange hat derjenige den grössten Flächeninhalt, dessen Centriwinkel (den die zwei sphärischen Radien am Pol des Kreises bilden) gleich \(\frac{4}{\pi}\) Rechte, und zwar ist dieser grösste Inhalt dem Quadrat der Sehne gleich, welche einem der beiden sphärischen Radien, die den Sector bilden, zugehört (d. i. diejenige Gerade, welche die Endpuncte eines der genannten Radien innerhalb der Kugel mit einander verbindet).

II. Wenn der Umfang des Sectors gegeben ist, die Kugel aber nicht, so soll diese so bestimmt werden, dass der Inhalt des Sectors ein Maximum Maximorum wird.

\SecKey{II7-s14}14. I. Unter den verschiedenen Geraden, welche die Fläche eines gegebenen Dreiecks in zwei gleiche Theile theilen, die \Sp{kleinste} oder \Sp{grösste} anzugeben. Desgleichen, wenn sich die Theile verhalten wie \(n:m\).

II. Desgleichen, wenn statt des Dreiecks irgend ein Vieleck, oder irgend eine ebene geschlossene Curve gegeben ist.

III. Desgleichen bei den Figuren auf der Kugelfläche.

\SecKey{II7-s15}15. I. Unter allen Ebenen, welche den Körperraum einer gegebenen dreiseitigen Pyramide in zwei gleiche Theile theilen (oder im Verhältniss \(n:m\)) diejenige anzugeben, bei welcher die Durchschnittsfigur den \Sp{kleinsten} oder \Sp{grössten} Inhalt oder Umfang hat.

II. Desgleichen, wenn statt der genannten Pyramide irgend ein anderer Körper, von ebenen oder krummen Flächen begrenzt, gegeben ist.

\SecKey{II7-s16}16. I. Wird eine unbegrenzte prismatische (oder cylindrische) Säule von beliebigen Ebenen, die nicht mit den Kanten derselben parallel sind, geschnitten, so liegen die Schwerpuncte der Flächen der Durchschnittsfiguren alle in einer bestimmten Geraden \(A\), welche den Kanten der Säule parallel ist. Diese Gerade \(A\) soll die „\Sp{barycentrische Axe}“ der Säule heissen.

II. „\Sp{Nimmt man in der barycentrischen Axe \(A\) einer prismatischen Säule irgend zwei Puncte \(b\), \(c\) an, legt durch jeden eine Ebene \(B\), \(C\), welche die Säule und ihre Kanten schneidet, so dass ein schief oder parallel abgeschnittenes Prisma (oder Cylinder) entsteht, so hat dieses Prisma immer den nämlichen Inhalt, welche Lage man auch den schneidenden Ebenen oder Grundflächen \(B\), \(C\) geben mag, wenn dieselben nur stets durch die festen Puncte \(b\), \(c\) gehen.}“

Oder:

III. „\Sp{Der Körperinhalt jedes beliebigen, schief oder parallel abgeschnittenen Prismas (oder Cylinders) ist gleich dem} \NFolio{S2}{47}\Sp{Product aus der einen (oder anderen) Grundfläche \(B\) oder \(C\) in das aus dem Schwerpuncte (\(c\) oder \(b\)) der anderen auf sie gefällte Perpendikel.}“ (Daher folgt auch, dass der Inhalt jeder Grundfläche oder jeder ebenen Durchschnitts-Figur um so kleiner ist, je mehr der Neigungswinkel, den sie mit der barycentrischen Axe bildet, sich dem Rechten nähert; dass also jener ein Minimum wird, wenn letzterer diese Grenze erreicht.)

IV. „\Sp{Sind von einem beliebigen Prisma (oder Cylinder) die eine Grundfläche (\(B\)), die Lage der Seitenflächen, oder die Richtung der Längen-Kanten und der Körperinhalt gegeben, so ist die Grösse und Lage der anderen Grundfläche (\(C\)) zwar unbestimmt, aber in allen ihren unzähligen verschiedenen Lagen geht sie stets durch einen und denselben bestimmten Punct (\(c\)), welcher zugleich ihr Schwerpunct ist und in der barycentrischen Axe des Prismas liegt.}“

In den besseren Lehrbüchern der Stereometrie wird ein Satz bewiesen, welcher der einfachste Fall des vorstehenden Satzes (III) ist; nur wird er unter einem anderen Gesichtspuncte aufgefasst, nämlich es wird gezeigt: „\Sp{dass der Inhalt des schief abgeschnittenen dreiseitigen Prismas gleich sei dem Producte aus der einen Grundfläche in ein Drittheil der Summe der drei Perpendikel, welche aus den Ecken der anderen Grundfläche auf jene herabgelassen werden.}“ Durch den obigen Satz wird der eigentliche Grund dieses Ausdrucks aufgeklärt, nämlich er ist durch die besondere Eigenschaft des Dreiecks bedingt, \Sp{dass der Schwerpunct seiner Fläche mit dem Schwerpunct seiner drei Eckpuncte zusammenfällt}, denn diese Eigenschaft hat zur Folge, dass die Summe der vorgenannten drei Perpendikel gerade dreimal so gross ist, als das aus dem Schwerpuncte der zweiten Grundfläche auf die erste gefällte Perpendikel.

\SecKey{II7-s17}17. I. Wenn der Körperwinkel an der Spitze einer beliebigen Pyramide (oder eines Kegels) nebst dem Körperinhalte derselben gegeben ist, so kann zwar ihre Grundfläche der Grösse und Lage nach sich unendlichfach verändern, aber sie ist dabei dem Gesetz unterworfen: „\Sp{dass sie in allen ihren verschiedenen Lagen eine bestimmte krumme Fläche berührt, und dass der Berührungspunct zugleich ihr Schwerpunct ist.}“ Der Körperwinkel (oder Kegel) ist ein „\Sp{Asymptoten-Körperwinkel}“ der krummen Fläche.

II. Es sollen die Gleichung und die Eigenschaften der genannten krummen Fläche gefunden werden\Fn{Ist der gegebene Körperwinkel insbesondere dreikantig, und werden seine Kanten zu Coordinaten-Axen angenommen, so hat die Gleichung der in Frage stehenden Fläche (wie aus I leicht folgt) die einfache Form \[xyz=A,\] woraus man sieht, dass die Fläche drei Systeme von Kegelschnitten enthält, nämlich dass sie von jeder Ebene, welche mit einer der drei Coordinaten-Ebenen (Seitenflächen des Körperwinkels) parallel ist, in einem Kegelschnitt, und zwar in einer Hyperbel geschnitten wird. \NPar Ist ferner statt des Körperwinkels ein Kegel zweiten Grades gegeben, so ist die zugehörige krumme Fläche ebenfalls nur von diesem Grade, nämlich sie ist das zweitheilige Hyperboloïd.}.

\NFolio{S2}{48}Aus der angegebenen Eigenschaft (I) folgt weiter:

III. „\Sp{Dass unter allen Pyramiden (oder Kegeln) von gleichem Inhalt und gemeinschaftlichem Körperwinkel an der Spitze, diejenige die kleinste Grundfläche hat, bei welcher das Perpendikel aus der Spitze auf die Grundfläche den Schwerpunct der letzteren trifft.}“

IV. „\Sp{Und dass unter allen Pyramiden (oder Kegeln) von gleich grossen Grundflächen und gemeinschaftlichem Körperwinkel an der Spitze diejenige den grössten Körperinhalt hat, welche die nämliche Eigenschaft (III) besitzt.}“

\SecKey{II7-s18}18. I. Wenn ein beliebiger Körper der Form und Grösse nach gegeben ist: von welcher krummen Fläche werden dann die gesammten Ebenen, die von demselben gleich grosse Segmente abschneiden, berührt? und in welchem Puncte wird jede Ebene, als Grundfläche des Segments betrachtet, von derselben berührt? (Ist z. B. die Oberfläche des gegebenen Körpers vom zweiten Grade, so ist die gesuchte Fläche ihr ähnlich, mit ihr concentrisch, und die Grundfläche des Segments wird in ihrem Schwerpuncte berührt.)

II. Dieselben Fragen, wenn nicht das Segment, sondern die Grundfläche constanten Inhalt haben soll.

\SecKey{II7-s19}19. Es giebt drei Polyeder, wovon jedes entweder fünf Seitenflächen oder fünf Ecken hat, nämlich 1) die vierseitige Pyramide (hat fünf Ecken und fünf Flächen), 2) die abgestumpfte dreiseitige Pyramide (oder das Prisma) und 3) die sechsflächige Doppelpyramide (diese ist von sechs Dreiecken begrenzt und hat fünf Ecken). Angenommen diese drei Körper haben gleich grosse Oberflächen, und jeder sei so construirt, dass sein Inhalt ein Maximum ist, so wird, wenn man die Inhalte nach der Reihe durch \(a\), \(b\), \(c\) bezeichnet,
\[a:b=b:c,\text{ oder }b^{2}=ac,\text{ wobei }c>b>a;\]
und umgekehrt: haben die Körper gleichen Inhalt, und ist jeder so beschaffen, dass seine Oberfläche ein Minimum ist, so hat man, wenn diese Oberflächen durch \(\alpha\), \(\beta\), \(\gamma\) bezeichnet werden,
\[\alpha:\beta=\beta:\gamma,\text{ wobei }\alpha>\beta>\gamma.\]

\SecKey{II7-s20}\NFolio{S2}{49}20. Welche Relationen finden nach Analogie des vorigen Satzes (19) bei den verschiedenen Körpern statt, welche sechs Ecken oder sechs Flächen haben? --- Oder wenn die 7 verschiedenen sechsflächigen Körper gleich grosse Oberflächen haben, und wenn jeder so beschaffen ist, dass er den grössten Inhalt hat: in welcher Ordnung folgen dann diese Maxima ihrer Grösse nach auf einander? welches ist z. B. das kleinste? Und welches Verhältniss haben unter diesen Umständen die Inhalte der einzelnen Seitenflächen jedes Körpers, für sich betrachtet, zu einander?

\SecKey{II7-s21}21. „\Sp{Wenn die Netzform eines Polyëders} (d. h. die Anzahl, Gattung und Aufeinanderfolge seiner Seitenflächen) \Sp{so wie seine Oberfläche} (Summe aller Seitenflächen) \Sp{gegeben ist: unter welchen Bedingungen ist dann sein Körperinhalt ein Maximum?}“

\SecKey{II7-s22}22. „\Sp{Wenn die Grundfläche einer vierseitigen Pyramide der Form und Grösse nach, und wenn die Summe der Seitenflächen gegeben ist, so soll die Bedingung gefunden werden, unter welcher der Inhalt der Pyramide ein Maximum wird.}“

Dieselbe Aufgabe in Rücksicht auf Pyramiden von beliebig vielen Seitenflächen.

Die Lösung dieser Aufgabe ist meines Wissens nur für den besonderen Fall bekannt, wo die Grundfläche der Pyramide einem Kreise umschrieben ist. Für den gegenwärtigen allgemeinen Fall ist die Lösung weniger leicht und einfach.

\SecKey{II7-s23}23. Wenn die Grundfläche einer beliebigen Pyramide der Form und Grösse nach nebst dem Körperinhalte derselben gegeben ist, so soll die Bedingung gefunden werden, unter welcher entweder 1) der Inhalt des Körperwinkels an der Spitze (d. i. die Summe seiner Flächenwinkel), oder 2) die Summe der Kantenwinkel an der Spitze, oder 3) die Summe der Körperwinkel an der Grundfläche ein \Sp{Maximum} wird.

\SecKey{II7-s24}24. Wenn von einer beliebigen Pyramide der Körperwinkel an der Spitze (der Form und Grösse nach) nebst dem Körperinhalte gegeben ist, so soll die Bedingung angegeben werden, unter welcher entweder 1) der Umfang der Grundfläche, oder 2) die Summe der Seitenflächen, oder 3) die ganze Oberfläche, oder 4) die Summe der Kanten, etc. ein \Sp{Minimum} wird.

\SecKey{II7-s25}25. Wenn die Grundfläche einer beliebigen Pyramide (oder eines Kegels) der Form und Art nach (d. h. sie ist einer gegebenen Figur ähnlich) und wenn die Oberfläche derselben gegeben ist: unter welchen Bedingungen ist dann ihr Körperinhalt ein Maximum?

Wenn insbesondere die Grundfläche ein Kreis, oder ein dem Kreise umgeschriebenes Vieleck ist, so ist bekanntlich der Inhalt der Pyramide ein Maximum, wenn die Summe der Seitenflächen dreimal so gross als die Grundfläche ist.

\SecKey{II7-s26}\NFolio{S2}{50}26. Wenn die Grundfläche einer Pyramide der Form und Grösse nach, und wenn die Summe der an der Spitze liegenden Kanten gegeben ist, so ist ihr Inhalt dann ein Maximum, wenn jede durch die Spitze der Grundfläche parallel gezogene Gerade mit jenen Kanten solche Winkel \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) bildet, für welche stets die Gleichung
\[\cos\alpha+\cos\beta+\cos\gamma+\cdots=0\]
stattfindet.

\SecKey{II7-s27}27. „\Sp{Wenn die Grundfläche einer abgestumpften dreiseitigen Pyramide der Form und Grösse nach, und wenn die Summe der vier übrigen Flächen gegeben ist: unter welcher Bedingung ist dann ihr Inhalt ein Maximum?}“

Dieselbe Aufgabe für andere Pyramiden, oder für den abgestumpften Kegel, dessen gegebene Grundfläche ein Kreis ist.

\SecKey{II7-s28}28. „\Sp{Besteht die Oberfläche eines Körpers aus zwei Theilen: aus einer der Form und Grösse nach gegebenen ebenen Figur \(A\) (als Grundfläche angesehen) und aus einer nur der Grösse nach gegebenen Fläche \(B\), so soll man die Form der letzteren für den Fall finden, wo der Inhalt des Körpers ein Maximum wird.}“

Dieselbe Aufgabe für irgend einen besonderen Fall, z. B. wenn die gegebene Grundfläche \(A\) ein Dreieck, Viereck, etc. oder ein regelmässiges Vieleck, oder ein Kreissegment, oder eine Ellipse ist. (Ist \(A\) ein Kreis, so ist \(B\) ein Segment der Kugelfläche.)

Oder dieselbe Aufgabe allgemeiner, wo \(A\) eine beliebige (nicht ebene) gegebene Fläche, und wo ihre Grenze, die sie mit \(B\) gemein hat, irgend ein (gegebenes) schiefes Vieleck, oder irgend eine Curve von doppelter Krümmung ist.

\SecKey{II7-s29}29. Wenn die Grundlinie eines Dreiecks, so wie ihre Lage gegen eine in derselben Ebene liegende Gerade \(A\), nebst der Summe der Schenkel desselben gegeben ist, so sollen die Schenkel so bestimmt werden, dass sie, wenn man das Dreieck um jene Gerade \(A\) (als feste Axe) herumbewegt, zusammen die \Sp{kleinste} oder \Sp{grösste} Fläche beschreiben.

\SecKey{II7-s30}30. Wenn der Radius einer Kugel und der Abstand ihres Mittelpunctes von einer festen Axe \(A\) gegeben sind, so wird, wenn man die Kugel um die feste Axe herumbewegt, jeder Durchmesser derselben irgend eine bestimmte Fläche beschreiben; dabei werden alle Durchmesser, welche mit der Axe in einer Ebene liegen, gleich grosse, und zwar unter allen die \Sp{grösste}, derjenige Durchmesser dagegen, welcher auf jener Ebene senkrecht steht, wird unter allen die \Sp{kleinste} Fläche beschreiben. Es ist nun die Frage, welchem Gesetze von den übrigen Durchmessern diejenigen unterworfen sind, welche gleich grosse Flächen beschreiben (d. h. in was für einer Kegelfläche sie liegen).

\selectlanguage{german}\frenchspacing
\UnitStart{II8}{No. 8}{8. Maximum und Minimum des Bogens (1837)}
\Source{\emph{J.~reine angew. Math.} 17 (1837), pp.~83--91}
\PaperTitle{\NFolio{S2}{53}Maximum und Minimum des Bogens einer beliebigen Curve im Verhältniss zur zugehörigen Abscisse oder Ordinate.}
\SecKey{II8-s1}1. Die nachstehenden Resultate gründen sich auf den folgenden

\Head{\HeadMark{II8-h3289}{Fundamentalsatz}Fundamentalsatz.}
„\Sp{Wenn die Ordinate \(y\) in irgend einem Puncte \(C\) einer beliebigen algebraischen oder transcendenten Curve \(BGCH\)} (Taf. III \Go{or-fig-II8.3}{Fig. 3}) \Sp{auf der zugehörigen Tangente \(ECF\) nicht normal steht, sondern auf der concaven Seite der Curve einerseits einen stumpfen Winkel (\(yt_{1}\)) gleich \(\alpha\), und andererseits einen spitzen Winkel (\(yt_{2}\)) gleich \(\beta\) mit derselben bildet, so schneidet die im stumpfen Winkel zunächst folgende Ordinate \(y_{1}\) von der Curve ein kleineres Element \(CG\) gleich \(b_{1}\) ab als von der Tangente \(CE\) gleich \(t_{1}\), dagegen ist bei der im spitzen Winkel zunächst folgenden Ordinate \(y_{2}\) das Curven-Element \(CH\) gleich \(b_{2}\) grösser als das der Tangente \(CF\) gleich \(t_{2}\), also ist}
\[b_{1}<t_{1}\text{ und }b_{2}>t_{2}.\]“\Fn{Man vergleiche unter anderen die kleine Schrift von \Name{Crelle} „\emph{Ueber die Anwendung der Rechnung mit veränderlichen Grössen auf Geometrie und Mechanik}, Berlin, bei Maurer 1816“, wo ein Satz, der mit dem gegenwärtigen nahe übereinkommt, ausführlich erörtert und begründet wird.}

\Figs{\OneFig{II8.3}{3}}
Die Richtigkeit des einen Theiles dieses Satzes, nämlich dass der Bogen \(CH\) im spitzen Winkel \(\beta\) grösser ist als die Tangente \(CF\), oder \(b_{2}>t_{2}\), liegt klar vor Augen. Denn zieht man die Sehne \(CH\), so ist sie, weil \(\alpha_{1}\) gleich \(\alpha\) ein stumpfer Winkel ist, die grösste Seite im Dreieck \(CHF\), also \(CH>CF\), und da offenbar
\[\text{Bogen }b_{2}>\text{ Sehne }CH,\]
so ist folglich um so mehr
\[b_{2}>CF\text{ oder }b_{2}>t_{2}.\]

\NFolio{S2}{54}Was den anderen Theil des Satzes betrifft, so ist zunächst zu bemerken, dass, wenn die Curve in der Nähe des Punctes \(C\) nach \(G\) hin keinen singulären Punct hat, dann die Tangente von \(C\) bis \(G\) ihre Richtung in gleichem Sinne und zwar stetig ändert, so dass der anfänglich stumpfe Winkel \(\alpha\), welchen die Tangente \(CE\) mit der Ordinate \(y\) bildet, stetig abnimmt; da aber diese Abnahme nur allmälig geschieht, so muss es nothwendig immer nahe bei \(C\) solche Puncte \(G\) geben, wo die zugehörige Tangente \(GL\) und Ordinate \(y_{1}\) nach derselben Seite einen Winkel \(\gamma\) einschliessen, welcher kleiner als \(\alpha\) und grösser (oder nicht kleiner) als \(\beta\) ist; dann aber ist in dem Dreiecke \(GKE\) Winkel
\[\gamma_{1}>\beta_{1},\]
weil \(\gamma_{1}\) gleich \(\gamma\) und \(\beta_{1}\) gleich \(\beta\), daher weiter Seite
\[EK>GK,\]
und da zufolge des \Name{Archimed}ischen Grundsatzes
\[CK+GK>b_{1},\]
so ist folglich um so mehr
\[CK+KE>b_{1},\]
das ist
\[t_{1}>b_{1},\]
was im Satze behauptet wird.

\SecKey{II8-s2}2. Der vorstehende Satz verliert unter anderen namentlich in folgenden drei Fällen seine Gültigkeit: 1) wenn \(y\) die \Sp{Normale} im Puncte \(C\) ist; 2) wenn \(C\) ein \Sp{Wendungspunct}, oder 3) ein \Sp{Rückkehrpunct} der Curve ist, oder einem solchen Puncte unendlich nahe liegt.

\SecKey{II8-s3}3. Durch Hülfe des obigen Satzes (1) ist die folgende Aufgabe leicht zu lösen:

„\Sp{Die besondere Eigenschaft desjenigen Punctes \(C\) einer beliebigen, auf irgend ein (geradliniges) Coordinaten-System bezogenen Curve anzugeben, dessen Abscisse \(x\) im Verhältniss zu dem zugehörigen Bogen \(\mathrm{s}\), der von irgend einem gegebenen Puncte \(B\) der Curve bis zu jenem Puncte \(C\) genommen wird, ein Maximum oder Minimum ist.}“

Es sei \(BCC_{1}\) (Taf. IV \Go{or-fig-II8.4}{Fig. 4}) die vorgelegte Curve, \(B\) der in ihr gegebene Punct, von welchem der Bogen \(\mathrm{s}\) anfangen und sich nach der Richtung \(C\), \(C_{1}\), \(\ldots\) erstrecken soll; ferner seien \(X\), \(Y\) die Coordinaten-Axen, \(A\) der Anfangspunct, und die Abscisse werde nach Umständen durch \(x\) oder \(z\) bezeichnet.

\Figs{\OneFig{II8.4}{4}}
Man denke sich in der Curve einen Punct \(C\) von der Beschaffenheit, dass, wenn man von der Tangente \(CD\) in demselben die Länge des entsprechenden Bogens \(BC\) abschneidet, und zwar nach der Seite dieses \NFolio{S2}{55}Bogens hin, also etwa
\[CD=BC=\mathrm{s}\]
macht, dann der Endpunct \(D\) der Tangente gerade in die Ordinaten-Axe \(Y\) fällt, so wird der Punct \(C\) im Allgemeinen der Aufgabe genügen. Denn unter diesen Umständen hat man, vermöge der Parallelität der Ordinaten \(y\), \(y_{1}\), \(y_{2}\) und ihrer Axe \(Y\)
\[x:DC=x_{1}:DE,\]
oder
\[x:\mathrm{s}=x_{1}:\mathrm{s}-t_{1},\]
und ist nun z. B. der Winkel (\(yt_{1}\)), das ist \(yCD\), spitz und \(y_{1}\) nahe an \(y\), wo dann \(t_{1}<b_{1}\) (1), so hat man
\[x:\mathrm{s}<x_{1}:\mathrm{s}-b_{1},\]
oder
\[x:\mathrm{s}<x_{1}:\mathrm{s}_{1},\tag{I}\]
wenn nämlich der Bogen \(BG\) gleich \(\mathrm{s}-b_{1}\) gleich \(\mathrm{s}_{1}\) gesetzt wird.

Ebenso hat man
\[x:DC=x_{2}:DF,\]
oder
\[x:\mathrm{s}=x_{2}:\mathrm{s}+t_{2},\]
und daher, da \(t_{2}>b_{2}\) (1),
\[x:\mathrm{s}<x_{2}:\mathrm{s}+b_{2},\]
oder
\[x:\mathrm{s}<x_{2}:\mathrm{s}_{2},\tag{II}\]
wo \(\mathrm{s}_{2}\) den Bogen \(BH\) bezeichnet.

Demnach ist in der That unter den vorausgesetzten Umständen die Abscisse \(x\) des Punctes \(C\) im Verhältniss zum zugehörigen Bogen \(\mathrm{s}\) (gleich \(BC\)) \Sp{kleiner} als zunächst vor oder nach diesem Puncte, nämlich kleiner als \(x_{1}:\mathrm{s}_{1}\) (I) und auch kleiner als \(x_{2}:\mathrm{s}_{2}\) (II), folglich ist \(x:\mathrm{s}\) ein \Sp{Minimum} (oder \(\mathrm{s}:x\) ein \Sp{Maximum}). Das charakteristische Merkmal dieses Minimums besteht darin, dass das Ende des Bogens \(\mathrm{s}\), in Rücksicht der beiden Winkel (\(yt_{1}\)), (\(yt_{2}\)), welche die Ordinate auf der concaven Seite der Curve mit der Tangente bildet, in demjenigen Winkel (\(yt_{1}\)) liegt, welcher \Sp{spitz} ist. Findet nämlich das Umgekehrte statt, d. h. ist der Winkel, in welchem das Ende des Bogens \(\mathrm{s}\) liegt, \Sp{stumpf}, wie etwa bei dem Puncte \(C_{1}\), wo gleichfalls die Tangente \(C_{1}D_{1}\) gleich dem Bogen \(BC_{1}\) gleich \(\mathrm{s}\), und der Winkel (\(yt_{1}\)) stumpf sein soll, so folgt auf dieselbe Weise, wie vorhin, dass jetzt, wenn die Abscisse für einen Augenblick durch \(z\) bezeichnet wird,
\[z:\mathrm{s}>z_{1}:\mathrm{s}_{1},\tag{I}\]
und
\[z:\mathrm{s}>z_{2}:\mathrm{s}_{2};\tag{II}\] \NFolio{S2}{56}dass also in diesem Falle das Verhältniss der Abscisse zum zugehörigen Bogen, das ist \(z:s\), ein \Sp{Maximum} (oder umgekehrt \(s:z\) ein \Sp{Minimum}) ist.

Dass unter ganz ähnlichen Umständen die Ordinate \(y\) im Verhältniss zum zugehörigen Bogen \(s\) ein Minimum oder Maximum wird, ist einleuchtend und zwar durch den vorstehenden Beweis zugleich dargethan, wofern man nämlich die Namen der Coordinaten-Axen \(X\), \(Y\) vertauscht.

\SecKey{II8-s4}4. Aus der vorstehenden Betrachtung (3) schliesst man zunächst folgende allgemeine Sätze:

a. „\Sp{Wird irgend eine Curve \(BCC_{1}C_{2}\ldots\) auf beliebige Coordinaten-Axen \(X\), \(Y\) bezogen, und betrachtet man einen veränderlichen Bogen \(BC\) gleich \(\mathrm{s}\) derselben, der von irgend einem festen Puncte \(B\) anfängt, so ist dieser Bogen im Verhältniss zu der Abscisse \(x\) (oder Ordinate \(y\)) seines beweglichen Endpunctes \(C\) unter anderen im Allgemeinen ein Maximum oder Minimum, wenn die Tangente in dem letzteren Puncte \(C\), nach der Seite des Bogens hin und bis an die Axe \(Y\) (oder \(X\)) genommen, gerade dem zugehörigen Bogen gleich ist; und zwar findet ein Maximum oder Minimum statt, je nachdem der Winkel, welchen die Ordinate \(y\) (oder Abscisse \(x\)) in dem genannten Endpuncte mit der Tangente (nach derselben Seite hin) bildet, beziehlich spitz oder stumpf ist.}“ Oder mit anderen Worten und anschaulicher:

b. „\Sp{Wird die gegebene Curve von dem Puncte \(B\) an, von welchem der Bogen anfängt, abgewickelt, so entspricht jedem Puncte \(D\), \(D_{1}\), \(D_{2}\), \(\ldots\) (oder \(d\), \(d_{1}\), \(d_{2}\), \(\ldots\)), in welchem die Evolvente \(BDD_{1}\) die Axe \(Y\) (oder \(X\)) schneidet, auf der gegebenen Curve ein solcher Punct \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) (oder \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\)), dessen Abscisse (oder Ordinate) im Verhältniss zum zugehörigen Bogen ein Maximum oder Minimum ist. Ist die gegebene Curve insbesondere endlich und geschlossen oder in sich zurückkehrend, wo dann der Bogen grösser als ihr Umfang oder als ein beliebiges Vielfache desselben genommen werden kann, oder ist sie spiralförmig, so kann die Evolvente die Axe \(Y\) (oder \(X\)) unendlich oft schneiden, und alsdann giebt es in der gegebenen Curve auch unzählige Puncte \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) (oder \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\)), denen die angegebene Eigenschaft zukommt.}“ Es folgt ferner:

c. „\Sp{Wenn die Evolvente die Axe \(Y\) (oder \(X\)) in irgend einem Puncte berührt, so fallen in demselben zwei auf einander folgende Durchschnittspuncte, etwa \(D\) in \(D_{1}\), zusammen, und dann vereinigen sich auch die ihnen entsprechenden Puncte \(C\), \(C_{1}\) auf der gegebenen Curve, wovon dem einen ein Minimum und dem anderen ein Maximum entspricht; diese verschiedenen} \NFolio{S2}{57}\Sp{Eigenschaften heben aber einander auf, so dass dem vereinigten Puncte (\(CC_{1}\)) keine von beiden zukommen kann, vielmehr besitzt er die Eigenschaft, dass die zugehörige Ordinate \(y\) zugleich die Normale ist. Wenn dagegen die gegebene Curve \(BCC_{1}\) die Axe \(Y\) (oder \(X\)) berührt, so ist der Berührungspunct zugleich einer der genannten Puncte \(C\), \(C_{1}\), \(\ldots\) (oder \(c\), \(c_{1}\), \(\ldots\)), und zwar ein solcher, für welchen \(x:\mathrm{s}\) ein Minimum wird, und im Falle die gegebene Curve endlich und geschlossen ist (b), fallen unendlich viele solche Puncte mit jenem Berührungspuncte zusammen.}“

Sieht man die Curve \(BDD_{1}\ldots\) als gegeben an, so folgt durch Umkehrung:

d. „\Sp{Wird eine beliebige Curve \(BDD_{1}\ldots\) auf irgend ein Coordinaten-System \(YX\) bezogen, so sind diejenigen Puncte in ihr (\(D\), \(D_{1}\), \(D_{2}\), \(\ldots\) oder \(d\), \(d_{1}\), \(d_{2}\), \(\ldots\)), deren zugehöriger Krümmungshalbmesser (\(DC\), \(D_{1}C_{1}\), \(D_{2}C_{2}\), \(\ldots\)) im Verhältniss zu der Abscisse \(x\) oder Ordinate \(y\) des Krümmungsmittelpunctes (\(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) oder \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\)) ein Maximum oder Minimum sind, unmittelbar gegeben, nämlich sie sind die Puncte, in welchen die Curve beziehlich von der Ordinaten-Axe (\(Y\)) oder Abscissen-Axe (\(X\)) geschnitten wird.}“

\SecKey{II8-s5}5. Aus den vorstehenden Sätzen (4) lassen sich nun weiter unter anderen nachstehende besondere Sätze folgern:

Wird angenommen, die Coordinaten-Axen \(Y\), \(X\) seien zu einander rechtwinklig, und irgend eine endliche, geschlossene, überall convexe Curve \(A\mathfrak{C}BCA\) (Taf. IV \Go{or-fig-II8.5}{Fig. 5}) sei in Bezug auf die Axe \(Y\) symmetrisch und werde von ihr in den Puncten \(A\), \(B\) geschnitten, so dass also jede Sehne \(C\mathfrak{C}\), \(C_{1}\mathfrak{C}_{1}\), \(\ldots\), welche der Axe \(X\) parallel ist, von der Axe \(Y\) gehälftet wird, und dass die Tangenten in \(A\), \(B\) der Axe \(X\) parallel sind, so wird, wenn man den Bogen \(\mathrm{s}\) von \(A\) anfangen lässt, der Punct \(C\) in dem Falle, wo die Tangente \(CD\) dem Bogen \(A\mathfrak{C}C\) gleich ist, der erste sein, dessen Abscisse \(CE\) gleich \(x\) im Verhältniss zum zugehörigen Bogen \(A\mathfrak{C}C\) gleich \(\mathrm{s}_{1}\) ein Maximum wird (4). Dann ist aber auch zugleich vermöge der Symmetrie die Abscisse \(\mathfrak{C}E\) im Verhältniss zum Bogen \(AC\mathfrak{C}\) ein Maximum, und folglich ist sofort die Sehne \(C\mathfrak{C}\) im Verhältniss zur Summe beider Bogen
\[A\mathfrak{C}C+AC\mathfrak{C}=u+CB\mathfrak{C},\]
wo \(u\) den Umfang der Curve bezeichnet, ein Maximum. Gleicherweise folgt, dass, wenn bei der Sehne \(C_{1}\mathfrak{C}_{1}\) die Tangenten
\[C_{1}D_{1}+\mathfrak{C}_{1}D_{1}=\text{Bog. }A\mathfrak{C}CAC_{1}+AC\mathfrak{C}A\mathfrak{C}_{1}=2u+C_{1}A\mathfrak{C}_{1}=\mathrm{s}_{2},\]
dann das Verhältniss \(C_{1}\mathfrak{C}_{1}:\mathrm{s}_{2}\) ein Maximum ist. Ebenso wird das Verhältniss \NFolio{S2}{58}\(C\mathfrak{C}:s_{2n-1}\) oder \(C_{1}\mathfrak{C}_{1}:s_{2n}\) ein Maximum, wenn die Sehne \(C\mathfrak{C}\) oder \(C_{1}\mathfrak{C}_{1}\) so beschaffen ist, dass
\[CD+\mathfrak{C}D=(2n-1)u+CB\mathfrak{C}=s_{2n-1},\]
oder
\[C_{1}D_{1}+\mathfrak{C}_{1}D_{1}=2nu+C_{1}A\mathfrak{C}_{1}=s_{2n},\]
wo \(n\) irgend eine ganze positive Zahl (1, 2, 3, \(\ldots\)) bezeichnet. Aehnliche Resultate erhält man, wenn die Theile des Bogens \(s\) von \(B\), statt von \(A\), anfangen. Also:

\Figs{\OneFig{II8.5}{5}}
a. \Sp{Wenn eine geschlossene convexe Curve \(A\mathfrak{C}BCA\) in Bezug auf irgend eine Axe \(Y\) senkrecht symmetrisch ist, so ist jede zur Axe senkrechte Sehne \(C\mathfrak{C}\), \(C_{1}\mathfrak{C}_{1}\) im Verhältniss zum zugehörigen Bogen \(s\) ein Maximum, wenn dieser Bogen der Summe der Tangenten in seinen Endpuncten, von da bis zu ihrem gegenseitigen Durchschnitte \(D\), \(D_{1}\) genommen (\(CD+\mathfrak{C}D\), \(C_{1}D_{1}+\mathfrak{C}_{1}D_{1}\)), gleich ist; und zwar ist dabei der Bogen jedesmal grösser als der Umfang \(u\) der Curve, nämlich er besteht aus dem einfachen Bogenstück (\(CB\mathfrak{C}\), \(C_{1}A\mathfrak{C}_{1}\)), welches nach der Seite hin, wo die Tangenten sich treffen, über der Sehne liegt, und ausserdem aus \(n\)-mal dem Umfange \(u\), wo \(n\) irgend eine ganze positive Zahl (die mindestens gleich 1 ist) bezeichnet.}“

Fügt man zu den obigen Annahmen noch die hinzu, dass die Axe \(X\) die Curve in \(A\) berühren soll, und denkt sich sofort den Punct \(C\) so beschaffen, dass Tangente \(Cd\) gleich Bogen \(AC\), so ist die Ordinate \(y\) gleich \(AE\) dieses Punctes im Verhältniss zum Bogen \(AC\) ein Maximum (4), und weil vermöge der Symmetrie
\[A\mathfrak{C}=AC\text{ und }\mathfrak{Cd}=Cd,\]
so ist zugleich auch \(AE:A\mathfrak{C}\) ein Maximum und folglich auch \(AE:AC+A\mathfrak{C}\) oder \(AE:CA\mathfrak{C}\) ein Maximum, d. h. „sodann ist die Höhe \(AE\) gleich \(y\) des Curven-Segments \(CA\mathfrak{C}C\) im Verhältniss zum Bogen \(CA\mathfrak{C}\) ein Maximum.“ Dasselbe trifft offenbar ein, wenn Tangente
\[Cd=\text{ Bogen }AC\mathfrak{C}AC=u+AC,\]
oder allgemein
\[Cd=nu+AC,\]
wo dann zugleich
\[\mathfrak{Cd}=nu+A\mathfrak{C},\]
und mithin
\[Cd+\mathfrak{Cd}=2nu+CA\mathfrak{C}\]
ist. Fangen dagegen die Theile des Bogens von \(B\) an, und ist z. B. Tangente \(Cd\) gleich Bogen \(B\mathfrak{C}AC\) und Tangente \(\mathfrak{Cd}\) gleich Bogen \(BCA\mathfrak{C}\), mithin der ganze Bogen gleich \(u+CA\mathfrak{C}\), so ist ebenfalls das genannte \NFolio{S2}{59}Verhältniss ein Maximum, so wie, wenn allgemein
\[Cd+\mathfrak{Cd}=(2n-1)u+CA\mathfrak{C}\]
ist. Also:

b. „\Sp{Ist eine geschlossene convexe Curve \(ACB\mathfrak{C}A\) in Bezug auf irgend eine Axe \(Y\) symmetrisch, und schneidet man durch eine zur Axe senkrechte Sehne \(C\mathfrak{C}\) ein Segment ab, so ist die Höhe \(AE\) gleich \(y\) desselben im Verhältniss zum Bogen \(s\) im Allgemeinen ein Maximum, wenn die Tangente \(X\) im Scheitel der Curve (oder in der Mitte \(A\) des Bogens) von den Tangenten \(Cd\), \(\mathfrak{Cd}\) in den Endpuncten \(C\), \(\mathfrak{C}\) des Bogens solche Stücke abschneidet, dass jedes dem halben Bogen gleich ist. Dieser Zustand kann unendlich oft eintreten, aber von dem einen Mal bis zum nächstfolgenden nimmt der Bogen zu, enthält den Umfang \(u\) der Curve einmal mehr, so dass er im Allgemeinen aus \((n-1)u\) und aus einem Stück \(CA\mathfrak{C}\) besteht; auch sind die Maxima der Reihe nach immer kleiner, so dass das erste, wo \(n\) gleich 1 und der Bogen \(s\) nur aus dem Stück \(CA\mathfrak{C}\) besteht, das grösste ist.}“

\SecKey{II8-s6}6. Wenn die gegebene Curve \(ACB\mathfrak{C}A\) insbesondere ein Kreis ist, so folgen, wenn man bemerkt, dass alle Kreise einander ähnlich sind, aus den vorstehenden Sätzen (5) unmittelbar die folgenden:

a. „\Sp{Unter allen Kreissegmenten (von verschiedenen Kreisen, aber) von gleich langem Bogen, ist bei demjenigen die Sehne (\(C\mathfrak{C}\)) im Verhältniss zum Bogen (\(s\)) ein Maximum, bei welchem die Summe der Tangenten in den Endpuncten des Bogens, von da bis zu ihrem gegenseitigen Durchschnitt (\(D\) oder \(D_{1}\)) genommen, dem Bogen gleich ist; dieser Zustand tritt bei unendlich vielen Kreisen ein, aber jedesmal ist der Bogen \(s\) grösser als der Umfang \(u\) des Kreises, nämlich er besteht aus \(nu\) und aus dem kleineren Bogenstück (\(CB\mathfrak{C}\) oder \(C_{1}A\mathfrak{C}_{1}\)) über der Sehne (\(C\mathfrak{C}\) oder \(C_{1}\mathfrak{C}_{1}\)); auch werden die Maxima der Reihe nach, wenn \(n\) gleich 1, 2, 3, 4, \(\ldots\) ist, immer kleiner.}“

b. „\Sp{Unter allen Kreissegmenten von gleich langem Bogen hat dasjenige die grösste Höhe \(AE\) gleich \(y\), bei welchem die Tangenten (\(Cd\), \(\mathfrak{Cd}\)) in den Endpuncten des Bogens von derjenigen in der Mitte \(A\) desselben ein Stück \(d\mathfrak{d}\) (gleich \(Cd+\mathfrak{Cd}\)) begrenzen, welches dem Bogen gleich ist; dieser Zustand kann bei unendlich vielen Kreisen eintreten, aber nur das erste Mal ist der Bogen \(CA\mathfrak{C}\) kleiner als der zugehörige Kreis; bei jedem späteren Male besteht er aus \(nu\) und aus dem grösseren Bogenstück (\(CA\mathfrak{C}\)) über der Sehne, wo \(n\) nach einander die Werthe 1, 2, 3, 4, \(\ldots\) hat; dabei werden die verschiedenen Maxima der Reihe nach immer kleiner.}“

\SecKey{II8-s7}\NFolio{S2}{60}7. Man denke sich die Schaar von Kreisen (d. i. alle möglichen), welche die Axe \(X\) (Taf. IV \Go{or-fig-II8.6}{Fig. 6}) in demselben festen Puncte \(A\) berühren und deren Mittelpuncte \(M\), \(m\), \(M_{1}\), \(m_{1}\), \(\ldots\) auf einerlei Seite von \(X\) in der Axe \(Y\) liegen, nehme auf allen Kreisen, von \(A\) an und nach gleicher Richtung, Bogen \(AD\), \(AC\), \(Ac\), \(\ldots\) von derselben gegebenen Länge \(s\), so dass
\[AD=AC=Ac=\cdots=s,\]
so werden die Endpuncte \(D\), \(C\), \(c\), \(\ldots\) der Bogen in irgend einer bestimmten Curve \(DCcAc_{1}C_{1}\ldots\) liegen. Die Gerade \(AD\) ist nämlich in dem Falle als Bogen anzusehen, wo der Kreis unendlich gross wird und mit der Axe \(X\) zusammenfällt. Die Curve fängt also von \(D\) an, geht von da, indem der erzeugende Kreis kleiner wird, aber sein Umfang \(u\) noch stets grösser als \(s\) ist, über \(C\), \(c\) nach \(A\), wo sie die Axe \(X\) berührt, und wo der Umfang \(u\) des zugehörigen Kreises gerade gleich \(s\) wird. Von \(A\) kehrt die Curve zurück, bildet die Schleife \(Ac_{1}C_{1}c_{2}A\), für welche \(s\) zwischen \(u\) und \(2u\) liegt, berührt dann abermals die Axe \(X\) in \(A\), wenn \(s\) gerade gleich \(2u\) ist, u. s. w., nämlich die Curve enthält unendlich viele Schleifen, die sich immer enger zusammenziehen, so dass jede die nachfolgende umschliesst, und ebenso oft berührt sie die Axe \(X\) in \(A\), wo jedesmal \(s\) gerade ein Vielfaches von \(u\) wird. Fragt man nun nach der Eigenschaft derjenigen Puncte der in Betracht stehenden Curve, für welche die Ordinate \(y\) oder die Abscisse \(x\) ein \Sp{Maximum} wird, so geben die obigen Sätze (6) unmittelbar folgende Antwort:

\Figs{\OneFig{II8.6}{6}}
a. „\Sp{Die Abscisse \(x\) wird in allen denjenigen Puncten \(D\), \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\) ein Maximum, wo die Normale des zugehörigen Erzeugungskreises durch den festen Punct \(D\) geht, oder wo die Tangente (z. B. \(cd\)) des Kreises (\(m\)) bis an die Axe \(Y\) genommen, dem constanten Kreisbogen \(s\) (oder \(AD\)) gleich ist.}“

b. „\Sp{Die Ordinate \(y\) wird in allen denjenigen Puncten \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) ein Maximum, wo die Tangente (\(CD\), \(C_{1}D_{1}\), \(\ldots\)) an den zugehörigen Erzeugungskreis (\(M\), \(M_{1}\), \(\ldots\)) durch den festen Punct \(D\) geht, daher liegen alle Puncte, für welche die Ordinate ein Maximum wird, in einem Kreise \(CC_{1}C_{2}\ldots A\), welcher \(D\) zum Mittelpunct und \(DA\) gleich \(s\) zum Radius hat.}“

Dass in dem Falle, wo die Tangente
\[cd=DA=s,\]
alsdann die Normale oder der Radius \(cm\) des Kreises durch \(D\) geht (a), oder auch umgekehrt, folgt aus der Congruenz der Dreiecke \(mcd\) und \(mAD\).

Die in Rede stehende Curve \(DCcAc_{1}\ldots\) ist übrigens dieselbe, welche in dem Satze 14, Bd. XIV. S. 91 des \Name{Crelle}'schen Journals\Fn{Cf. Band II. \Go{or-f-S2-30}{S. 30} dieser Ausgabe.} durch eine \NFolio{S2}{61}scheinbar andere Bedingung bestimmt wird, und welche daselbst „\Sp{barycentrische Curve}“ genannt worden. Beschreibt man nämlich mit dem Radius \(AD\) gleich \(s\) aus \(A\) den Kreis \(DGE\) und lässt in diesem von dem festen Puncte \(D\) an nach \(G\), \(E\) hin einen Bogen stetig wachsen, so ist der Ort seines Schwerpunctes die oben beschriebene Curve \(DCcAc_{1}C_{1}\ldots\). Denn angenommen, die Sehnen \(DE\) und \(AC\) irgend zweier Bogen \(DGE\) und \(AFC\) gleich \(AD\) gleich \(s\) stehen auf einander rechtwinklig, so liegt der Schwerpunct des Bogens \(DGE\) in \(AC\), und dann sind die Kreissegmente \(DGED\) und \(AFCA\) einander ähnlich (weil \(DA\) nach der obigen Construction den Bogen \(AFC\) in \(A\) berührt), so dass man hat
\[DGE:DE=AFC:AC,\]
oder
\[DGE:DE=AD:AC,\]
woraus folgt, dass \(C\) der Schwerpunct des Bogens \(DGE\) ist.

Nun hat die Curve \(DCcA\ldots\) nach Angabe des citirten Satzes die Eigenschaft, dass für jeden Punct \(C\) derselben \(EC\) die zugehörige Tangente ist; wobei dann ferner \(EC\) gleich \(DC\) und Winkel \(\alpha\) gleich \(\alpha_{1}\), \(\gamma\) gleich \(\gamma_{1}\). Daraus folgen die vorstehenden Sätze leicht. Denn in dem Falle, wo die Ordinate \(y\) irgend eines Punctes \(C\) ein Maximum werden soll, muss die Tangente \(EC\) der Axe \(X\) parallel sein; alsdann aber ist \(\beta\) gleich \(\alpha_{1}\), daher auch \(\beta\) gleich \(\alpha\) und daher weiter \(DA\) gleich \(DC\) (weil \(DE\) auf \(AC\) senkrecht), folglich ist auch \(DC\) Tangente des Kreises \(AFC\), weil \(DA\) es ist. Ebenso muss, wenn die Abscisse \(x\) irgend eines Punctes \(c\) ein Maximum werden soll, die zugehörige Tangente \(cx\) der Axe \(Y\) parallel sein; alsdann ist \(\varepsilon\) gleich \(\delta_{1}\), und da stets \(\delta\) gleich \(\delta_{1}\), so ist also \(\varepsilon\) gleich \(\delta\), daher \(mc\) gleich \(mA\), mithin \(m\) der Mittelpunct des entsprechenden Erzeugungskreises und folglich, vermöge der Congruenz der Dreiecke \(mcd\) und \(mAD\), die Tangente \(dc\) gleich \(DA\). Dies Alles stimmt mit den obigen Sätzen überein.

\selectlanguage{german}\frenchspacing
\UnitStart{II9}{No. 9}{9. Aufgaben und Lehrsätze (1838) (1838)}
\Source{\emph{J.~reine angew. Math.} 18 (1838), pp.~278--280 and 369--375}
\PaperTitle{\NFolio{S2}{65}Aufgaben und Lehrsätze.}
Ist \(C\) irgend eine ebene geschlossene und überall convexe Curve in fester Lage, und rollt ein gegebener Kreis \(K\) in der nämlichen Ebene auf der convexen Seite derselben, so beschreibt jeder mit dem Kreise fest verbunden gedachte Punct \(P\) irgend eine Curve \(V\), welche, wenn \(K\) immer fortrollt, beliebig oft um \(C\) herumläuft, entweder nach einem oder nach mehreren Umläufen in sich zurückkehrt, sich schliesst, oder nie in sich zurückkehrt (oder nur nach unendlich vielen Umläufen), je nachdem nämlich die Umfänge von \(K\) und \(C\) beziehlich \Sp{commensurabel} oder \Sp{incommensurabel} sind. Für den ersten Fall, welcher hier allein betrachtet werden soll, sei
\[\text{Umfang }K:\text{ Umfang }C=k:c,\]
wo \(k\) und \(c\) beliebige ganze Zahlen, jedoch relative Primzahlen sind; alsdann wird nach \(k\) Umläufen jede Curve \(V\) in sich zurückkehren. Nur die vom Mittelpuncte \(p\) des Kreises \(K\) beschriebene Curve \(v\) macht hierbei eine Ausnahme, indem sie nämlich schon nach dem ersten Umlaufe in sich zurückkehrt und dann diesen geschlossenen Theil von ihr \(k\)-mal wiederholt, bis sich die anderen Curven \(V\) schliessen. Der zwischen einer solchen geschlossenen Curve \(V\) und der Basis \(C\) liegende Flächenraum soll ebenfalls durch \(V\) bezeichnet und Inhalt der Curve \(V\) genannt werden. Dabei sind jedoch, wenn \(k>1\) und mithin mehrere (\(k\)) Umläufe stattfinden, gewisse Theile der Ebene mehrfach zu nehmen und zu jenem Inhalte zu rechnen; so ist namentlich der Inhalt der Curve \(v\) gleich dem \(k\)-mal genommenen Raume, welcher zwischen dem einfachen Bogen derselben, der beim ersten Umlaufe beschrieben wird, und der Basis \(C\) liegt. Bezeichnet man ferner den Radius des Kreises \(K\) durch \(r\) und den Abstand des Punctes \(P\) vom Mittelpuncte \(p\) desselben durch \(a\), so finden unter anderen nachstehende Sätze und Gleichungen statt:

\SecKey{II9-s1}1. „\Sp{Die von dem Mittelpuncte \(p\) des Kreises \(K\) beschriebene Curve \(v\) hat unter allen den kleinsten Inhalt und zwar ist} \NFolio{S2}{66}\Sp{derselbe}
\[v=(2c+k)\pi r^{2},\]
d. h. \Sp{\((2c+k)\)-mal so gross als die Fläche des rollenden Kreises.}“

\SecKey{II9-s2}2. „\Sp{Puncte \(P\), welche gleich weit vom Mittelpuncte \(p\) des Kreises entfernt sind, beschreiben Curven \(V\) von gleichem Inhalte, und auch umgekehrt; und zwar ist}
\[V=(2c+k)\pi r^{2}+(c+k)\pi a^{2}=v+(c+k)\pi a^{2},\]
d. h. \Sp{der Inhalt jeder solchen Curve ist um die \((c+k)\)-fache Fläche desjenigen Kreises, welcher mit dem rollenden concentrisch ist und durch den erzeugenden Punct \(P\) geht, grösser als der Inhalt der vom Mittelpuncte \(p\) beschriebenen Curve \(v\).}“ \Sp{Liegt insbesondere der Punct \(P\) in der Kreislinie \(K\), so dass \(a\) gleich \(r\), so ist}
\[V=(3c+2k)\pi r^{2}.\]“

\SecKey{II9-s3}3. „\Sp{Die von dem Mittelpuncte \(p\) beschriebene Curve \(v\) ist unter allen die kürzeste und zwar ist ihre Länge}
\[(v)=(c+k)2\pi r,\]
d. h. \Sp{\((c+k)\)-mal so gross als der Umfang des rollenden Kreises.}“\Fn{Betrachtet man von der Curve \(v\) nur einen Umlauf, nur den einfachen Bogen und bezeichnet ihn durch \(v_{1}\), so ist der zugehörige Inhalt (1) \[v_{1}=\left(2\frac{c}{k}+1\right)\pi r^{2},\] und der Umfang (3) \[(v_{1})=\left(\frac{c}{k}+1\right)2\pi r.\] Diese beiden Resultate folgen auch aus den Sätzen, welche \Name{Crelle} in den \Name{Gergonne}'schen Annalen (tom. 12, pag. 1--36) bewiesen hat, wo er zuerst den Begriff paralleler Curven und die wesentlichsten Eigenschaften derselben aufstellte. Denn nach diesem Begriffe ist die Curve \(v_{1}\) der Basis \(C\) parallel.}

Die vorstehenden drei Sätze verlieren nur in dem ganz speciellen Falle ihre Gültigkeit, wo
\[k=c=1,\]
d. h. wo der Kreis \(K\) und die Basis \(C\) gleichen Umfang haben, denn in diesem Falle sind sie nur unter gewissen Bedingungen wahr, wie z. B. wenn die Curve \(C\) einen Mittelpunct hat. Dagegen finden aber andere Sätze statt, wovon der folgende einer der einfachsten ist:

\SecKey{II9-s4}4. „\Sp{Rollt ein Kreis \(K\) um irgend eine geschlossene convexe Curve \(C\) von gleichem Umfange, bis er in seine anfängliche Lage zurückkehrt, so ist die Summe \(S\) der Inhalte der \(n\) Curven \(V_{1}\), \(V_{2}\), \(\ldots\) \(V_{n}\), die von je \(n\) Puncten \(P_{1}\), \(P_{2}\), \(\ldots\) \(P_{n}\), welche die Kreislinie \(K\) in \(n\) gleiche Theile theilen (also die} \NFolio{S2}{67}\Sp{Ecken eines regelmässigen \(n\)-Ecks sind), beschrieben werden, constant, die Curve \(C\) mag sein, welche man will, nämlich die Summe ist allemal der \(5n\)-fachen Kreisfläche \(K\) gleich,} d. i.
\[S=5n\pi r^{2}.\]“

Es kann noch bemerkt werden, dass im Allgemeinen analoge Sätze stattfinden, wenn der Kreis \(K\) auf der inneren concaven Seite der Basis \(C\) rollt, und dass man zum Theil die entsprechenden Gleichungen unmittelbar erhält, wenn in den obigen \(-k\) statt \(+k\) gesetzt wird.

Wenn insbesondere die Basis \(C\) ein Kreis ist, so reduciren sich die Sätze zum Theil auf bekannte Sätze über die Epicycloiden und Hypocycloiden.

Dagegen finden auch allgemeinere Sätze statt, wie z. B. die folgenden:

\SecKey{II9-s5}5. „\Sp{Wenn \(K\) kein Kreis, sondern irgend eine geschlossene convexe Curve ist, die einen Mittelpunct \(p\) hat, und wenn bei denselben übrigen Voraussetzungen, wie oben, \(k\) eine gerade Zahl ist, so ist gleichfalls sowohl der Inhalt als der Umfang der vom Mittelpuncte \(p\) beschriebenen Curve \(v\) ein Minimum, und für den Inhalt der von irgend einem anderen Puncte \(P\) beschriebenen Curve \(V\) hat man, wie oben} (2)
\[V=v+(c+k)\pi a^{2};\]“

\noindent wobei \(a\), wie früher, den Abstand des Punctes \(P\) vom Mittelpuncte \(p\) bezeichnet. Hier kehrt die Curve \(v\) nicht mehr früher als die übrigen \(V\), also ebenfalls erst nach \(k\) Umläufen in sich zurück.

\SecKey{II9-s6}6. „\Sp{Ist die rollende Curve \(K\) beschaffen, wie vorhin} (5), \Sp{hat dagegen die Basis \(C\) auch einen Mittelpunct und sind die Zahlen \(k\) und \(c\) beide ungerade (aber immerhin relative Primzahlen), so repräsentirt die von dem Mittelpuncte \(p\) erzeugte Curve \(v\) ebenfalls, in Rücksicht des Inhaltes sowohl als des Umfanges, ein Minimum, und für den Inhalt der von irgend einem Puncte \(P\) beschriebenen Curve \(V\) hat man denselben Ausdruck, wie vorhin} (5).“ --- Dieser Satz gilt auch für den besonderen Fall, wo
\[k=c=1.\]

\SecKey{II9-s7}7. Sind die Curven \(K\), \(C\) beschaffen, wie beim letzten Satze (6), so wird die vom Mittelpuncte \(p\) der rollenden Curve \(K\) beschriebene Curve \(v\) grösseren oder kleineren Inhalt haben, je nachdem diejenigen Puncte, in welchen \(K\) und \(C\) anfänglich einander berühren, gewählt werden. Daher kann gefragt werden: „\Sp{In welchen Puncten müssen \(K\) und \(C\) anfänglich einander berühren, damit der Inhalt (oder Umfang) der Curve \(v\) (für sich betrachtet) ein Maximum oder Minimum wird?}“ Offenbar wird damit zugleich auch der Inhalt der irgend einem \NFolio{S2}{68}anderen bestimmten Puncte \(P\) entsprechenden Curve \(V\) beziehlich ein Maximum oder Minimum.

Ein einfaches Beispiel dieser Aufgabe wäre, wenn \(K\) und \(C\) Ellipsen von gleichem Umfange sind, oder noch beschränkter, wenn sie gleiche Ellipsen sind.

Ferner kann gefragt werden: wenn \(K\) und \(C\) gleichen Umfang haben und einander in beliebigen Puncten berühren, und wenn sodann das eine Mal \(K\) auf \(C\) und das andere Mal \(C\) auf \(K\) rollt, wie sich dann die von ihren Mittelpuncten beschriebenen Curven in Rücksicht des Inhaltes oder Umfanges zu einander verhalten? und ob namentlich, wenn der von dem einen Mittelpuncte beschriebenen Curve ein Maximum oder Minimum zukommt, dann auch die andere eine gleiche Eigenschaft habe?

\SecKey{II9-s8}8. „\Sp{Sind \(K\) und \(C\) gleiche Ellipsen und berühren sie einander, während \(K\) auf \(C\) rollt, stets in entsprechenden oder homologen Puncten, so ist}
\[v=2\pi(\alpha^{2}+\beta^{2})-\pi\alpha\beta\text{ und }V=2\pi(\alpha^{2}+\beta^{2}+a^{2})-\pi\alpha\beta,\]
\Sp{wo \(\alpha\), \(\beta\) die halben Axen der Ellipse sind, und \(v\), \(V\) und \(a\) die ihnen oben zugeschriebene Bedeutung haben. Oder bezeichnet man die von den Curven \(v\), \(V\) allein eingeschlossenen ganzen Räume durch \(v_{1}\), \(V_{1}\), so ist}
\[v_{1}=2\pi(\alpha^{2}+\beta^{2})\text{ und }V_{1}=2\pi(\alpha^{2}+\beta^{2}+a^{2}).\]“

\SecKey{II9-s9}9. Wenn von zwei beliebigen (algebraischen oder transcendenten) Curven \(AB\), \(\mathfrak{AB}\) (Taf. V \Go{or-fig-II9.1}{Fig. 1}) in derselben Ebene die erste auf der anderen, die als fest betrachtet wird, rollt, bis etwa der Punct \(B\) mit \(\mathfrak{B}\) zusammentrifft, wo also die Bogen \(AB\) und \(\mathfrak{AB}\) von irgend einer bestimmten, gleichen Länge sind, aber keiner einen singulären Punct enthalten soll, so beschreibt jeder mit der rollenden Curve fest verbunden gedachte Punct \(P\) irgend ein gemischtliniges Viereck \(\mathfrak{A}PP_{1}\mathfrak{BA}\), welches von zwei Geraden \(P\mathfrak{A}\), \(P_{1}\mathfrak{B}\), die den Punct am Anfange und am Ende der Bewegung mit den respectiven Berührungspuncten \(\mathfrak{A}\), \(\mathfrak{B}\) der Basis verbinden, und von den zwei Curvenbogen \(\mathfrak{AB}\), \(PP_{1}\), (wo \(PP_{1}\) der Weg des Punctes \(P\) ist) begrenzt wird. Der Inhalt dieses Vierecks werde durch \(F\), die Winkel, welche die Normalen in den Endpuncten der Bogen \(AB\), \(\mathfrak{AB}\) unter sich bilden, durch \(a\), \(\mathfrak{a}\) bezeichnet; so findet folgendes Gesetz statt:

\Figs{\OneFig{II9.1}{1}}
„\Sp{Es giebt allemal einen bestimmten Punct \(p\), welcher unter allen das kleinste Viereck \(\mathfrak{A}pp_{1}\mathfrak{BA}\) gleich \(f\) beschreibt; Puncte \(P\), welche gleich weit von \(p\) entfernt sind, beschreiben Vierecke von gleichem Inhalte \(F\), und auch umgekehrt; so dass also allen Puncten, die in irgend einer um \(p\) beschriebenen Kreislinie liegen, gleich grosse Vierecke entsprechen; und zwar ist jedes} \NFolio{S2}{69}\Sp{derselben gerade um einen Sector des zugehörigen Kreises, dessen Centriwinkel der Summe der zwei Winkel \(a\), \(\mathfrak{a}\) gleich ist, grösser als jenes kleinste Viereck. Oder wird der Abstand eines beliebigen Punctes \(P\) von dem Puncte \(p\) durch \(r\) bezeichnet, so ist allgemein}
\[F=f+\frac{1}{2}r^{2}(a+\mathfrak{a}).\]“

Dieser Satz gestattet zahlreiche Folgerungen. Ist der eigenthümliche Punct \(p\) gefunden, so können sofort z. B. auch unter allen Puncten, welche in der rollenden Curve selbst liegen, diejenigen bestimmt werden, deren entsprechende Vierecke ein (relatives) Maximum oder Minimum sind; denn dieselben müssen offenbar in den Fusspuncten der aus \(p\) auf die Curve gefällten Normalen liegen. Die vorhergehenden Sätze sind theilweise besondere Fälle dieses Satzes; und ein sehr specieller Fall desselben führt zur Quadratur der verschiedenen Cykloiden.

„\Sp{Welche charakteristische Eigenschaft hat aber der merkwürdige Punct \(p\) in Beziehung auf die gegebenen Curven \(AB\), \(\mathfrak{AB}\)? wie wird er durch diese bestimmt?}“

\SecKey{II9-s10}10. „\Sp{Ist \(AB\)} (Taf. V \Go{or-fig-II9.2}{Fig. 2}) \Sp{ein beliebiger Bogen irgend einer ebenen Curve, der jedoch keinen singulären Punct enthält, und bewegt sich die veränderliche Tangente \(AC\) oder \(AD\) längs desselben unter der Bedingung, dass sie stets dem Leitstrahle \(AP\) gleich ist, welcher den jedesmaligen Berührungspunct mit irgend einem festen Pole \(P\) in der Ebene der Curve verbindet, so beschreibt die Tangente ein gemischtliniges Viereck \(ACC_{1}BA\) oder \(ADD_{1}BA\), dessen Inhalt \(F\) grösser oder kleiner ist, je nachdem der Pol \(P\) gewählt wird; jedoch haben jedesmal die beiden Vierecke \(ACC_{1}B\), \(ADD_{1}B\) unter sich gleichen Inhalt. Es giebt allemal einen bestimmten Pol \(p\), welchem das kleinste Viereck \(Acc_{1}B\) gleich \(f\) entspricht. Auch findet die Gleichung statt}
\[F=f+\frac{1}{2}r^{2}a,\]
\Sp{wo \(r\) den Abstand des Poles \(P\) von \(p\) und \(a\) den Winkel zwischen den Normalen in den Endpuncten \(A\), \(B\) des gegebenen Bogens \(AB\) bezeichnet.}“

\Figs{\OneFig{II9.2}{2}}
Der Satz findet auf gleiche Weise statt, wenn die Tangente (\(AC\)) zu dem entsprechenden Leitstrahle (\(AP\)) ein gegebenes oder constantes Verhältniss haben soll, und zwar bleibt der eigenthümliche Pol \(p\) der nämliche.

Von dem vorstehenden Satze mögen folgende specielle Fälle hier erwähnt werden:

\(\alpha\)) Es sei die gegebene Curve eine Ellipse; ihre halben Axen seien \(\alpha\), \(\beta\); der Bogen \(AB\) sei ihr ganzer Umfang, so dass \(B\) und \(A\) zusammenfallen, \NFolio{S2}{70}\(a\) gleich \(2\pi\) wird, und die von dem Endpuncte \(C\) oder \(c\) der Tangente beschriebene Curve \(CC_{1}\), oder \(cc_{1}\), sich schliesst und in sich zurückkehrt; der von dieser Curve umschlossene ganze Raum heisse \(F_{1}\) oder \(f_{1}\) (er besteht aus dem obigen Viereck \(F\) und dem Inhalte der Ellipse); so fällt der eigenthümliche Punct \(p\) mit dem Mittelpuncte der Ellipse zusammen, und es ist
\[\begin{aligned}f_{1}&=(\alpha^{2}+\beta^{2})\pi,\\F_{1}&=f_{1}+r^{2}\pi=(\alpha^{2}+\beta^{2}+r^{2})\pi;\end{aligned}\]
das heisst: „\Sp{der Inhalt (\(f_{1}\)) der dem Mittelpuncte \(p\) der Ellipse entsprechenden Curve \(cc_{1}\) ist gleich der Summe der zwei Kreisflächen, welche die Axen der Ellipse zu Durchmessern haben;}“ und „\Sp{der Inhalt \(F_{1}\) der einem beliebigen Puncte \(P\) entsprechenden Curve (\(CC_{1}\)) ist so gross als drei Kreisflächen, welche beziehlich die halben Axen der Ellipse und den Abstand ihres Mittelpunctes von jenem Puncte zu Radien haben.}“

Liegt der Pol \(P\) insbesondere in der Kreislinie, welche mit der Ellipse concentrisch ist und durch die Brennpuncte derselben geht, so ist
\[F_{1}=2\alpha^{2}\pi,\]
d. h. „\Sp{der Inhalt der ihm entsprechenden Curve \(CC_{1}\) ist gerade doppelt so gross als die Kreisfläche, welche die grosse Axe der Ellipse zum Durchmesser hat.}“

\(\beta\)) Geht die Ellipse in einen Kreis über, so dass \(\beta\) gleich \(\alpha\), so hat man
\[f_{1}=2\alpha^{2}\pi,\text{ und }F_{1}=2\alpha^{2}\pi+r^{2}\pi.\]

Liegt der Pol \(P\) in der Kreislinie selbst, so ist
\[F_{1}=3\alpha^{2}\pi,\]
d. h. der Inhalt der ihm entsprechenden Curve ist dreimal so gross als die Kreisfläche.

\SecKey{II9-s11}11. „\Sp{Sind \(AB\), \(\mathfrak{AB}\)} (Taf. V \Go{or-fig-II9.3}{Fig. 3}) \Sp{gleich lange Bogen zweier beliebigen ebenen Curven, wovon jedoch keiner einen singulären Punct enthalten soll, und bewegt sich eine veränderliche Tangente \(\mathfrak{QP}\) längs dem Bogen \(\mathfrak{AB}\) unter der Bedingung, dass sie stets dem Leitstrahle \(QP\) gleich ist, welcher den ihrem Berührungspuncte \(\mathfrak{Q}\) correspondirenden Punct \(Q\) im anderen Bogen \(AB\) mit irgend einem festen Pole \(P\) in der Ebene dieses Bogens verbindet,} d. h. \Sp{dass in jedem Augenblicke}
\[\mathfrak{QP}=QP\text{ und }\mathfrak{AQ}=AQ\]
\Sp{ist, so beschreibt die Tangente ein bestimmtes Viereck \(\mathfrak{ACC}_{1}\mathfrak{BA}\), dessen Inhalt \(F\) kleiner oder grösser ist, je nachdem der Pol \(P\) gewählt wird; jedoch bleibt für jeden einzelnen Fall der Inhalt der nämliche, wenn die Tangente nach entgegengesetzter Richtung \NFolio{S2}{71}genommen wird, nämlich \(\mathfrak{AD}\) statt \(\mathfrak{AC}\). Es giebt allemal einen bestimmten Pol \(p\), welchem das kleinste Viereck \(\mathfrak{A}cc_{1}\mathfrak{B}\) gleich \(f\) entspricht. Auch findet die Relation statt}
\[F=f+\frac{1}{2}r^{2}\mathfrak{a},\]
\Sp{wo \(\mathfrak{a}\) der Winkel zwischen den Normalen in den Endpuncten des gegebenen Bogens \(\mathfrak{AB}\) und \(r\) gleich \(Pp\) ist.}“

\Figs{\OneFig{II9.3}{3}}
\SecKey{II9-s12}12. Fällt man aus einem beliebigen Puncte \(P\) in der Ebene irgend einer geschlossenen convexen Curve \(C\), die keinen singulären Punct enthält (eines sogenannten Ovales), Perpendikel auf alle Tangenten derselben, so liegen die Fusspuncte in irgend einer neuen, in sich zurückkehrenden Curve, die allemal irgend einen bestimmten endlichen Inhalt gleich \(F\) haben wird, und welche „\Sp{Fusspuncten-Curve}“ des Punctes \(P\) in Bezug auf die gegebene Curve \(C\) heissen mag.

„\Sp{Sind in einer Ebene \(n\) beliebige Curven \(C_{1}\), \(C_{2}\), \(\ldots\) \(C_{n}\) von der eben genannten Art in beliebiger Lage gegeben, so giebt es allemal einen bestimmten Punct \(p\), der die Eigenschaft besitzt, dass die Summe der Inhalte der ihm entsprechenden Fusspuncten-Curven, \(f_{1}+f_{2}+\cdots+f_{n}\) gleich \(s\), ein Minimum ist. Für irgend einen anderen Punct (wenn die Summe der Inhalte der ihm entsprechenden Fusspuncten-Curven,} d. i. \Sp{\(F_{1}+F_{2}+\cdots+F_{n}\), durch \(S\) und sein Abstand von \(p\) durch \(r\) bezeichnet wird), hat man}
\[S=s+\frac{1}{2}nr^{2}\pi.\]“

\SecKey{II9-s13}13. „\Sp{Unter allen Fusspuncten-Curven, in Bezug auf eine gegebene Hyperbel, hat diejenige ihres Mittelpunctes \(p\) den kleinsten Inhalt gleich \(f\).}“ Diese Fusspuncten-Curve \(IKLM\) (Taf. V \Go{or-fig-II9.4}{Fig. 4}) hat ungefähr gleiche Form wie die Lemniscate, in welche sie in der That übergeht, wenn die Hyperbel gleichseitig ist; der Punct \(p\) ist ein Durchschnittspunct und zugleich ein zweifacher Wendungspunct derselben. Es seien \(A\), \(B\) die Brennpuncte und \(C\), \(D\) die Scheitel der Hauptaxe der Hyperbel. Ueber den Durchmessern \(Ap\), \(pB\) und \(CD\) beschreibe man Kreise, so entstehen zwei krummlinige Dreiecke \(pEF\), \(pGH\), oder \(x\), \(x_{1}\), deren Summe gerade dem Inhalte \(f\) der Curve \(IKLM\) gleich ist, so dass
\[x+x_{1}=2x=f,\]
und auch, da die beiden Schleifen der Curve einander gleich sind,
\[x=IM=KL=\frac{1}{2}f.\]
Auch ist jeder Sector der Curve, aus ihrem Mittelpuncte \(p\) genommen, einem bestimmten correspondirenden Abschnitte von einem der beiden Dreiecke \(x\), \(x_{1}\) gleich.

\Figs{\OneFig{II9.4}{4}}
Der Inhalt \(F\) der Fusspuncten-Curve eines beliebigen Punctes \(P\) (Taf. V \Go{or-fig-II9.5}{Fig. 5}), in Bezug auf die Hyperbel, kann (wenn er im gehörigen Sinne \NFolio{S2}{72}genommen wird) unter anderem, wie folgt, dargestellt werden. Es seien \(RV\), \(SU\) die Asymptoten der Hyperbel. Ueber \(Pp\) als Durchmesser sei der Kreis \(NPO\) und mit \(Pp\) um \(p\) der Kreis \(QPT\) beschrieben; ferner sei \(QT\) die Tangente des ersten Kreises im Puncte \(p\), so entstehen die zwei Paar Räume \(y\) und \(z\), \(y_{1}\) und \(z_{1}\), deren Grenzen sichtbar sind (nämlich sie sind gemischtlinige Dreiecke und Vierecke). Nun ist entweder
\[F=f+2y+2z=2(x+y+z),\tag{I}\]
oder
\[F=2x+2y_{1}+2z_{1},\tag{II}\]
je nachdem nämlich \(P\) in einem äusseren oder inneren (wirklichen) Asymptoten-Winkel liegt, d. h. je nachdem beziehlich die Hyperbel in den Winkeln \(RpU\) und \(SpV\), oder \(RpS\) und \(UpV\) liegt. Es sind besondere Fälle möglich, wo die Form der Räume \(y\), \(z\), \(y_{1}\), \(z_{1}\) etwas modificirt wird.

\Figs{\OneFig{II9.5}{5}}
„\Sp{Soll der Inhalt \(F\) der Fusspuncten-Curve constant sein, so ist der Ort des Punctes \(P\) eine Ellipse, deren Axen auf die Axen der Hyperbel fallen, so dass beide concentrisch sind, und zwar fällt die grosse Axe der Ellipse auf die zweite Axe der Hyperbel. Alle Orts-Ellipsen, welche auf diese Weise stattfinden, wenn der Inhalt \(F\) der Fusspuncten-Curve grösser oder kleiner angenommen wird, sind einander ähnlich; also ist das Verhältniss ihrer halben Axen \(a_{1}\), \(b_{1}\) constant, und zwar ist}
\[a_{1}:b_{1}=2\alpha b^{2}+f:2\alpha a^{2}-f=\alpha(a^{2}+b^{2})+ab:\alpha(a^{2}+b^{2})-ab,\]
\Sp{wo \(a\), \(b\) die halben Axen der Hyperbel (beide reell genommen) sind, und wo \(\alpha\) der Winkel ist, welchen die zweite Axe (\(b\)) der Hyperbel mit einer Asymptote bildet, oder \(\alpha\) gleich \(\operatorname{arc}\left(\operatorname{tang}=\frac{a}{b}\right)\).}“ Ist die Hyperbel gleichseitig, so hat man
\[a_{1}:b_{1}=\pi+2:\pi-2.\]

Die Gleichung der Ellipse in Bezug auf ihre Axen ist im Allgemeinen
\[y^{2}(\alpha c^{2}+ab)+x^{2}(\alpha c^{2}-ab)=(F-f)c^{2},\]
wo \(c^{2}\) gleich \(a^{2}+b^{2}\); und für den besonderen Fall, wo die gegebene Hyperbel gleichseitig ist,
\[y^{2}(\pi+2)+x^{2}(\pi-2)=4(F-a^{2}).\]

\SecKey{II9-s14}14. Fällt man aus irgend einem Puncte \(P\) in der Axe einer gegebenen Parabel auf alle Tangenten der letzteren Perpendikel, so entsteht eine Fusspuncten-Curve, welche eine zu der Axe senkrechte Asymptote und \(P\) zum singulären Puncte hat. Der ganze Inhalt dieser Fusspuncten-Curve ist unendlich gross. (Beliebige Sectoren derselben aus dem Pole \(P\) sind leicht zu bestimmen.) Dagegen ist der Raum, welchen die Curve mit ihrer Asymptote einschliesst, von bestimmter endlicher Grösse. Bezeichnet \NFolio{S2}{73}man denselben durch \(F\), den Abstand des Brennpunctes \(B\) der Parabel vom Scheitel \(A\) derselben durch \(a\) und die Entfernung des Punctes \(P\) von \(B\) durch \(2x\), so ist
\[F=x(2a\mp x)\pi,\]
wo das untere Zeichen (\(+\)) zu nehmen ist, wenn \(P\) innerhalb der Parabel, und zwar jenseits \(B\) liegt. Liegt \(P\) diesseits \(B\), und namentlich ausserhalb der Parabel, so schneidet sich die Fusspuncten-Curve in \(P\) selbst und bildet eine Schleife, deren Fläche gleich \(S\) in dem Raume \(F\) mit inbegriffen, jedoch als negativ genommen ist; d. h. in diesem Falle ist \(F\) die Differenz zwischen dem Raume \(T\), der von der Asymptote und den beiden Armen der Curve, welche von \(P\) aus nach entgegengesetzten Richtungen neben jener ins Unendliche fortlaufen, eingeschlossen wird, und der genannten Schleife \(S\); so dass also
\[F=T-S=x(2a-x)\pi.\]

Die Räume \(S\) und \(T\) lassen sich aber auch einzeln angeben; nämlich es ist
\[\begin{aligned}S&=(x+a)\sqrt{a(2x-a)}-x(2a-x)2\alpha,\\T&=(x+a)\sqrt{a(2x-a)}+x(2a-x)(\pi-2\alpha),\end{aligned}\]
und mithin ist der ganze, von der Curve und Asymptote begrenzte Raum \(R\), wenn beide Theile absolut genommen werden,
\[R=2(x+a)\sqrt{a(2x-a)}+x(2a-x)(\pi-4\alpha),\]
wo \(\alpha\) gleich \(\operatorname{arc}\left(\operatorname{tang}=\sqrt{\frac{2x}{a}-1}\right)\).

Wenn insbesondere \(x\) gleich \(a\), also \(P\) in der Leitlinie der Parabel liegt, so ist \(\alpha\) gleich \(\frac{1}{4}\pi\) und die vier Formeln reduciren sich auf folgende:
\[\begin{aligned}F&=\pi a^{2};&R&=4a^{2};\\S&=2a^{2}-\frac{1}{2}\pi a^{2};&T&=2a^{2}+\frac{1}{2}\pi a^{2}.\end{aligned}\]

Wenn ferner \(x\) gleich \(2a\) (also \(PB\) oder \(2x\) dem Parameter der Parabel gleich ist), so ist \(\alpha\) gleich \(\frac{1}{3}\pi\) und die Formeln sind
\[F=0;\quad R=6a^{2}\sqrt{3};\quad S=T=3a^{2}\sqrt{3}.\]

Wird der Punct \(P\) in der Ebene der Parabel beliebig angenommen, so hat die ihm zugehörige Fusspuncten-Curve immer eine zur Axe der Parabel senkrechte Asymptote, deren Abstand von \(P\) constant ist.

„\Sp{Welche Ausdrücke erhält man in diesem Falle für die Flächenräume \(F\), \(S\), \(T\)? und welches ist der Ort des Punctes \(P\), wenn einer dieser Räume constant sein soll?}“

\SecKey{II9-s15}15. „\Sp{Wenn eine gegebene Ellipse \(E\) auf irgend einer geschlossenen convexen Curve \(C\) von gleichem Umfange, die keinen \NFolio{S2}{74}singulären Punct, aber einen Mittelpunct hat, rollt, bis sie wieder in ihre ursprüngliche Lage zurückkehrt, so beschreibt ihr Brennpunct \(B\) irgend eine in sich zurückkehrende Curve \([B]\), deren Länge constant ist,} d. h. \Sp{die Basis \(C\) mag unter den vorausgesetzten Bedingungen sein, welche man will, und in welchen Puncten die Curven \(E\) und \(C\) einander anfänglich berühren mögen --- die Curve \([B]\) hat immer dieselbe bestimmte Länge; nämlich sie ist allemal dem Umfange des Kreises gleich, welcher die grosse Axe gleich \(2a\) der Ellipse zum Radius hat; also ist stets}
\[[B]=4a\pi.\]“

\selectlanguage{german}\frenchspacing
\UnitStart{II10}{No. 10}{10. Die isoperimetrischen Hauptsätze (1838)}
\Source{\emph{J.~reine angew. Math.} 18 (1838), pp.~281--296}
\PaperTitle{\NFolio{S2}{77}Einfache Beweise der isoperimetrischen Hauptsätze.}
Die Relationen zwischen dem Umfange und Inhalte der Figuren in der Ebene, auf der Kugelfläche und im Raume geben zu einer Menge von Fragen über Maximum und Minimum Anlass, deren leichte und klare Beantwortung sich fast durchweg auf die Eigenschaften des Kreises, des geraden Kegels oder Cylinders und der Kugel stützt. \Name{Lhuilier} hat dieses Gesetz (namentlich für die Figuren in der Ebene und im Raume) zuerst erkannt und in seinem Werke „\emph{De relatione mutua capacitatis et terminorum figurarum etc. Varsaviae}, 1782“ ziemlich deutlich ausgesprochen. Alles, was vor ihm auf elementarem Wege hierin geleistet worden ist, hat er mit grosser Umsicht zusammengefasst und mit Scharfsinn verbessert und erweitert. Leider scheint sein Werk öfter citirt, als die darin herrschende Methode richtig verstanden oder gehörig gewürdigt und befolgt worden zu sein; denn alle seine Nachfolger sind mehr oder minder von seiner einfachen natürlichen Betrachtungsweise abgewichen, --- abgesehen davon, dass sie sich auch auf eine viel geringere Zahl von Aufgaben und Sätzen beschränkten, --- wodurch aber auch in gleichem Maasse die schöne Einfachheit der Beweise, der innige Zusammenhang der Sätze zusammt seiner inneren Begründung verschwand. Die rein geometrische Betrachtung ist indess weit davon entfernt, die ihr, als einer unbequemen und unzulänglichen, vielfältig wiederfahrene Missachtung zu verdienen; vielmehr macht gerade sie es möglich, die Eigenschaften, auf die es hierbei hauptsächlich ankommt, auf eine höchst einfache und zugleich elegante Weise darzustellen, und zeigt überdies jeder anderen Methode den Weg, auf welchem sie sich ohne grosse Schwierigkeit des Gegenstandes bemächtigen könne.

Das eigentliche Wesen des hier zu befolgenden Ganges besteht darin, dass nach den primitiven Ursachen und Umständen geforscht wird, welche das Maximum oder Minimum bewirken. Es zeigt sich hierbei, dass aus \NFolio{S2}{78}wenigen einfachen Fundamentalsätzen leicht gewisse Hauptsätze folgen, aus denen sodann alle übrigen gleichsam wie blosse Zusätze sich stufenweise entwickeln lassen. Auf diese Weise giebt sich ein eigenthümlicher Zusammenhang zwischen allen denjenigen Figuren kund, welchen die Eigenschaft eines Maximums oder Minimums zukommt; es tritt nämlich klar hervor, dass dieselben nur verschiedene Theile derjenigen Figuren sind, auf welche sich die Hauptsätze beziehen, und dass die nämlichen Gründe, auf denen die letzteren beruhen, auch in jenen zusammengesetzteren, anscheinend schwierigeren Sätzen fortwirken.

Bei den von mir angestellten Versuchen, die genannten Gegenstände rein synthetisch zu behandeln, stellte es sich heraus, dass die drei Gattungen von Figuren, ebene, sphärische und körperliche, nicht gleichförmige Beweise gestatten, vielmehr die sphärischen ein ganz anderes Verfahren erheischen, als die körperlichen, während die ebenen beide Beweisarten zulassen. Hier wird, als eine kleine Probe, nur diejenige gegeben, welche für die Figuren in der Ebene und im Raume auf analoge Weise stattfindet.

\ShortRule
\Head{\HeadMark{II10-h3366}{Von den ebenen Figuren}Von den ebenen Figuren.}
\SecKey{II10-s1}§ 1. \Sp{Fundamentalsatz.} „\Sp{Unter allen Dreiecken über gleichen Grundlinien und von gleicher Höhe (oder gleichem Inhalte) hat das gleichschenklige die kleinste Schenkelsumme; und auch umgekehrt.}“ Oder mit anderen Worten:

„\Sp{Jedes ungleichschenklige Dreieck \(ABC\)} (Taf. VI \Go{or-fig-II10.1}{Fig. 1}) \Sp{lässt sich in ein anderes (gleichschenkliges) \(abc\) von gleichem Inhalte und gleicher Grundlinie (\(AB\) gleich \(ab\)) verwandeln, welches kleinere Schenkelsumme hat und in Bezug auf eine bestimmte Axe \(X\), die durch die Spitze \(c\) und die Mitte \(m\) der Grundlinie geht, symmetrisch ist.}“

\Figs{\OneFig{II10.1}{1}}
Dieser allgemein bekannte Satz bedarf hier keines Beweises.

\SecKey{II10-s2}§ 2. „Sind die parallelen Seiten oder Grundlinien \(AB\), \(DE\) eines Paralleltrapezes \(ADEB\), so wie die Höhe oder der Inhalt desselben gegeben, so ist die Summe der übrigen zwei Seiten \(AD+BE\) dann am kleinsten, wenn sie einander gleich, oder, was auf dasselbe hinauskommt, wenn sie gegen jede der parallelen Seiten unter gleichen Winkeln geneigt sind.“ Oder:

„\Sp{Jedes Paralleltrapez \(ADEB\), welches an der einen oder anderen Grundlinie \(AB\) oder \(DE\) nicht zwei gleiche Winkel hat, kann in ein anderes \(adeb\) von gleichem Inhalte und gleichen Grundlinien (\(AB\) gleich \(ab\), \(DE\) gleich \(de\)) verwandelt werden, in welchem die zwei übrigen Seiten eine kleinere Summe} \NFolio{S2}{79}\Sp{haben, und welches in Bezug auf eine Axe \(X\), die durch die Mitten (\(m\), \(h\)) der parallelen Seiten geht und auf diesen senkrecht steht, symmetrisch ist.}“

Wie leicht zu sehen, folgt dieser Satz unmittelbar aus dem vorhergehenden (\Go{or-II10-s1}{§ 1}). Denn ist \(DE<AB\), so sind die Paralleltrapeze \(ADEB\), \(adeb\) immer als Theile zweier Dreiecke \(ACB\), \(acb\) anzusehen, von welchen sie mittelst der Geraden \(De\) abgeschnitten sind; und da vermöge der Parallelität der drei Geraden \(Aa\), \(De\) und \(Cc\) die Seiten der Paralleltrapeze, nämlich \(AD\) und \(BE\), \(ad\) und \(be\), von den zugehörigen Seiten der Dreiecke \(AC\) und \(BC\), \(ac\) und \(bc\) proportionale Theile sind, so muss folglich, wenn \(ac+bc<AC+BC\), auch \(ad+be<AD+BE\) sein. --- Wenn insbesondere die gegebenen Grundlinien einander gleich sind, also \(AB\) gleich \(DE\), dann ist \(ADEB\) ein Parallelogramm, \(adeb\) ein Rechteck, und der Satz bleibt offenbar auch für diesen Fall gültig.

\SecKey{II10-s3}§ 3. Mittelst der beiden vorstehenden Sätze kann nun jedes beliebige convexe Vieleck \(V\) in ein anderes Vieleck \(V_{1}\) von gleichem Inhalte verwandelt werden, welches kleineren Umfang hat und in Bezug auf irgend eine Axe \(X\) symmetrisch ist. Dies mag durch folgende Beispiele anschaulich gemacht werden.

I. Es sei ein Dreieck \(ABC\) (Taf. VI \Go{or-fig-II10.2}{Fig. 2}) gegeben. Aus den Ecken desselben fälle man auf die beliebig angenommene Axe \(X\) Perpendikel \(Aa\), \(Be\), \(Cc\), trage das Stück \(BD\) des einen Perpendikels \(Be\), welches innerhalb des Dreiecks liegt, symmetrisch auf die Axe \(X\), so dass
\[eb=ed\text{ und }bd=BD,\]
so hat man das symmetrische Viereck \(abcd\), welches mit dem gegebenen Dreieck gleichen Inhalt aber kleineren Umfang hat. Denn vermöge der Construction und zufolge \Go{or-II10-s1}{§ 1} ist
\[\triangle BAD=\triangle bad,\]
aber im Allgemeinen \(ab+ad<AB+AD\); ebenso
\[\triangle BCD=\triangle bcd,\]
und \(cb+cd<CB+CD\); mithin ist der Inhalt des Dreiecks \(ABC\) gleich dem Inhalt von \(abcd\), aber \(ab+bc+cd+da<AB+BC+CA\).

\Figs{\OneFig{II10.2}{2}}
II. Durch eine neue Axe \(Y\), welche zu der vorigen \(X\) senkrecht ist, wird das erhaltene Viereck \(abcd\) auf gleiche Weise in ein anderes Viereck \(\alpha\beta\gamma\delta\) verwandelt, welches bei gleichem Inhalte wiederum kleineren Umfang hat als jenes, und welches in Rücksicht beider Axen symmetrisch, mithin gleichseitig oder eine Raute ist und den gegenseitigen Durchschnitt der Axen, nämlich \(\mu\), zum Mittelpuncte hat. Also wird mittelst zweier nach einander folgenden und zu einander senkrechten Axen \(X\), \(Y\) jedes beliebige Dreieck \(ABC\) in eine Raute \(\alpha\beta\gamma\delta\) von gleichem Inhalte aber kleinerem Umfange verwandelt. Es kann aber auch mittelst der ersten Axe \(X\) allein \NFolio{S2}{80}das Dreieck \(ABC\) in eine Raute verwandelt werden; denn wenn z. B. der Inhalt desselben durch das Perpendikel \(Be\) gehälftet wird, so dass
\[\triangle BAD=\triangle BCD,\]
so ist \(abcd\) eine Raute.

III. Es sei ferner das gegebene Vieleck \(V\) etwa ein Sechseck \(ABCDEF\) (Taf. VI \Go{or-fig-II10.3}{Fig. 3}), so wird dasselbe durch ein gleiches Verfahren mittelst der Axe \(X\) in ein symmetrisches Zehneck \(abf_{1}ce_{1}dec_{1}fb_{1}\) verwandelt, welches vermöge der correspondirenden Dreiecke und Paralleltrapeze, zufolge \Go{or-II10-s1}{§ 1} und \Go{or-II10-s2}{§ 2}, gleichen Inhalt aber kleineren Umfang hat als jenes. --- Es ist klar, dass durch eine neue, zu \(X\) senkrechte Axe \(Y\) das eben erhaltene Zehneck im Allgemeinen in ein 16-Eck verwandelt wird, welches bei gleichem Inhalte abermals kleineren Umfang hat, und welches in Rücksicht beider Axen \(X\), \(Y\) symmetrisch ist, also deren Durchschnitt zum Mittelpuncte hat.

\Figs{\OneFig{II10.3}{3}}
IV. Gleicherweise wird jedes gegebene Vieleck \(V\) von irgend einer Anzahl \(n\) Seiten mittelst einer ersten Axe \(X_{1}\) in ein symmetrisches Vieleck \(V_{1}\) von gleichem Inhalte aber kleinerem Umfange verwandelt, welches, im Allgemeinen und höchstens, \(2n-2\) Seiten hat; ferner mittelst einer zweiten beliebigen Axe \(X_{2}\) in ein symmetrisches Vieleck \(V_{2}\) von höchstens \(2(2n-2)-2\) Seiten; und fährt man so fort, so gelangt man mittelst der \(x^{\text{ten}}\) willkürlichen Axe \(X_{x}\) zu einem symmetrischen Vieleck \(V_{x}\) von höchstens \(2^{x}(n-2)+2\) Seiten, welches bei gleichem Inhalte kleineren Umfang hat als jedes der vorhergehenden. --- Wenn insbesondere die zweite Axe \(X_{2}\) zu der ersten \(X_{1}\) senkrecht ist, so hat das Vieleck \(V_{2}\) einen Mittelpunct \(M\) und zwei zu einander rechtwinklige Symmetral-Axen (\(X_{2}\) und \(X_{1}\)), aber höchstens nur \(2(2n-4)\) Seiten, und alsdann hat auch jedes folgende Vieleck \(V_{3}\), \(V_{4}\), \(\ldots\) \(V_{x}\) einen Mittelpunct \(M\) und zwei zu einander senkrechte Symmetral-Axen, man mag die späteren Axen \(X_{3}\), \(X_{4}\), \(\ldots\) \(X_{x}\) annehmen, wie man will, was leicht zu sehen ist.

\SecKey{II10-s4}§ 4. Diese Beispiele zeigen, dass durch Wiederholung desselben Verfahrens jedes gegebene convexe Vieleck \(V\) sich in ein anderes Vieleck \(V_{x}\) von gleichem Inhalte aber kleinerem Umfange verwandeln lässt, welches so viele Seiten haben kann, als man will. Wird aber die Zahl der Seiten sehr gross, oder unendlich gross gedacht, so muss, da der Umfang nicht wächst, sondern schwindet, jede Seite einzeln sehr klein, oder unendlich klein werden, und mithin der Umfang des Vielecks \(V_{x}\) irgend einer Curve sehr nahe, oder unendlich nahe, kommen. Da in gleichem Sinne jede gegebene Curve \(V\) als Vieleck von unendlich vielen und unendlich kleinen Seiten angesehen werden kann, so folgt, dass dieselbe, durch das nämliche Verfahren mittelst einer beliebigen Axe \(X_{1}\) sich in eine andere Curve \(V_{1}\) von gleichem Inhalte aber kleinerem Umfange verwandeln lässt, welche in Rücksicht der Axe \(X_{1}\) symmetrisch ist. Ebenso gelangt man \NFolio{S2}{81}mittelst einer zweiten, zu \(X_{1}\) senkrechten Axe \(X_{2}\) zu einer Curve \(V_{2}\) von abermals kleinerem Umfange, aber demselben Inhalte, welche zwei zu einander senkrechte Symmetral-Axen \(X_{1}\), \(X_{2}\) und daher einen Mittelpunct \(M\) hat. Durch fernere beliebig gewählte Axen \(X_{3}\), \(X_{4}\), \(\ldots\) entstehen neue Curven \(V_{3}\), \(V_{4}\), \(\ldots\), welche bei gleichem Inhalte nach der Reihe immer kleineren Umfang haben, und wovon jede einen Mittelpunct und irgend zwei zu einander rechtwinklige Symmetral-Axen hat; auch nähern sich dadurch die Durchmesser der Curve offenbar immer mehr der Gleichheit, d. h. der Unterschied zwischen dem kleinsten und grössten Durchmesser wird immer kleiner, indem durch die Verwandlung, wie auch die neue Axe gewählt werden mag (nur nicht dem grössten oder kleinsten Durchmesser parallel), der grösste Durchmesser verkleinert und der kleinste vergrössert wird, wie leicht zu sehen. Durch zweckmässige Wahl der neuen Axen können jedoch die Durchmesser rascher der Gleichheit näher gebracht werden\Fn{So z. B. kann auf diese Weise eine gegebene Ellipse \(V\) mittelst einer einzigen Axe \(X\) in einen Kreis \(V_{1}\) verwandelt werden, dessen Durchmesser alle einander gleich sind, und welcher unzählige Paare zu einander rechtwinklige Symmetral-Axen hat. Nämlich sind \(a\), \(b\) die halben Axen der Ellipse, so construire man die Gerade \(r\) gleich \(\sqrt{ab}\), trage dieselbe als Halbmesser in die Ellipse ein und nehme sofort \(X\) zu diesem Halbmesser senkrecht an, so wird die neue Figur \(V_{1}\) ein Kreis sein. Da \(r\) nach zwei verschiedenen Richtungen sich als Halbmesser in die Ellipse eintragen lässt, so kann auch die Axe \(X\) in zwei verschiedenen Richtungen der Forderung genügen.}.

Demnach kann jede geschlossene convexe Figur \(V\), mag sie von geraden oder krummen, oder geraden und krummen Linien begrenzt sein, mit Beibehaltung ihres Inhaltes, so lange verwandelt und dadurch ihr Umfang verkleinert werden, als dieselbe nach irgend einer Richtung keine Symmetral-Axe hat. Hätte aber die Figur nach jeder beliebigen Richtung eine Symmetral-Axe, oder würde dieser Zustand nach einigen Verwandlungen herbeigeführt, so bliebe sofort bei allen folgenden Verwandlungen der Umfang sowohl als der Inhalt constant, oder vielmehr, es fände keine eigentliche Verwandlung mehr statt, sondern die neue Figur (\(V_{1}\)) würde stets mit der alten (\(V\)) congruent sein. Eine solche Figur aber, die nach allen Richtungen Symmetral-Axen hat, muss nothwendig einen Mittelpunct \(M\) haben, in welchem sich alle Axen schneiden; denn derselbe wird nach dem Obigen schon durch irgend zwei zu einander senkrechte Axen bedingt. Ferner müssen alle Axen oder Durchmesser der Figur einander gleich sein. Denn sind z. B. \(X_{1}\), \(X_{2}\) (Taf. VI \Go{or-fig-II10.4}{Fig. 4}) zwei beliebige Axen derselben und \(X\) diejenige dritte, welche mit jenen gleiche Winkel bildet, (also \(\alpha\) gleich \(\beta\)), so muss dem Endpuncte \(A\) der Axe \(X_{1}\) in Bezug auf die Axe \(X\) ein solcher Punct \(C\) entsprechen, welcher sowohl im Umfange der Figur \(V\), als in der Axe \(X_{2}\) liegt, folglich muss \(C\) der Endpunct der Axe \NFolio{S2}{82}\(X_{2}\) sein; daher sind ferner die halben Axen \(MA\), \(MC\) und mithin auch die ganzen \(AB\), \(CD\) einander gleich. Demzufolge giebt es nur eine einzige solche Figur, welche nach jeder Richtung eine Symmetral-Axe hat, und dieselbe ist der Kreis.

\Figs{\OneFig{II10.4}{4}}
\SecKey{II10-s5}§ 5. Aus der vorstehenden Betrachtung schliesst man unter anderen den folgenden

\Head{\HeadMark{II10-h3381}{Hauptsatz}Hauptsatz.}
„\Sp{Unter allen Figuren von gleichem Inhalte hat der Kreis den kleinsten Umfang;}“ und umgekehrt: „\Sp{unter allen Figuren von gleichem Umfange hat der Kreis den grössten Inhalt.}“

Denn man denke sich diejenige Figur \(V\), welche bei irgend einem bestimmten Inhalte den möglichst kleinsten Umfang habe, so muss dieselbe nach allen Richtungen symmetrisch sein. Denn wäre sie es nach irgend einer Richtung nicht, so liesse sie sich mittelst einer nach dieser Richtung gezogenen Axe \(X\) in eine andere Figur \(V_{1}\) verwandeln, welche denselben Inhalt, aber kleineren Umfang hätte; dann aber würde eine dritte Figur \(V'\), welche der zweiten \(V_{1}\) ähnlich und mit der ersten \(V\) gleichen Umfang hätte, offenbar grösseren Inhalt haben als die zweite, also \(V'>V_{1}\) und also auch \(V'>V\), was der Annahme widerspräche; daher muss \(V\) nach allen Richtungen symmetrisch und folglich der Kreis sein.

Der umgekehrte Satz folgt nach bekannter Art indirect aus dem ersten.

\SecKey{II10-s6}§ 6. Aus dem vorstehenden Hauptsatze lassen sich, wie schon Eingangs erwähnt worden, eine sehr grosse Reihe von Aufgaben und Sätzen über Maximum und Minimum, welche bei ebenen Figuren unter mannigfaltigen Bedingungen stattfinden, meist fast unmittelbar beantworten und als blosse Zusätze herleiten, was ich bei einer anderen Gelegenheit ausführlich nachweisen werde. Uebrigens kann der Hauptsatz unter anderen noch auf zwei Arten einfach bewiesen werden, wovon die eine Art, ausser ihrer Strenge, sich dadurch auszeichnet, dass sie auf analoge Weise auch für die sphärischen Figuren stattfindet.

\SecKey{II10-s7}§ 7. In Bezug auf die obige Betrachtung (\Go{or-II10-s4}{§ 4}) lässt sich hier noch fragen:

„\Sp{Welche Form kann eine Figur \(V\) möglicherweise haben, wenn sie zwei Symmetral-Axen \(X\), \(Y\) hat, die sich unter einem beliebigen gegebenen Winkel \(\alpha\) schneiden, und von denen jede dem Umfange der Figur nur in zwei Puncten begegnet?}“

Die Erörterung dieser Frage liefert folgendes Ergebniss. Die Figur hat ausser den beiden gegebenen Symmetral-Axen \(X\) und \(Y\) im Allgemeinen noch mehr, nämlich \(X_{1}\), \(Y_{1}\), \(X_{2}\), \(Y_{2}\), \(\ldots\) und zwar entweder 1) eine bestimmte endliche Anzahl, oder 2) unendlich viele, je nachdem nämlich beziehlich \(\alpha:\pi\) \Sp{commensurabel} oder \Sp{incommensurabel} ist.

\NFolio{S2}{83}I. Wenn \(\alpha:\pi\) commensurabel, etwa gleich \(1:m\), wo \(m\) irgend eine ganze Zahl ist (wäre \(\alpha:\pi\) gleich \(n:m\), und \(n\) ebenfalls eine ganze Zahl \(>1\), so würden, in Bezug auf alle Axen, \(X\) und \(Y\) nicht unmittelbar auf einander folgen, sondern es lägen \(n-1\) andere Axen zwischen ihnen), so hat die Figur \(V\) im Ganzen \(m\) Symmetral-Axen, die sich in demselben Puncte \(M\) schneiden, und deren Abschnitte nach der Reihe um den Punct \(M\) herum genommen, abwechselnd einander gleich sind. Der Umfang der Figur besteht aus \(2m\) gleichen Theilen, nämlich zwischen den nach gleicher Seite hin liegenden Endpuncten je zweier unmittelbar auf einander folgenden Axen liegt ein solcher Umfangstheil; diese Theile bleiben unbestimmt, d. h. einer derselben kann willkürlich angenommen werden, kann eine beliebige Linie oder Curve sein, und dann sind alle anderen durch ihn bestimmt. Im übrigen sind dabei noch zwei Fälle zu unterscheiden, ob \(m\) \Sp{gerade} oder \Sp{ungerade} ist.

1) Wenn \(m\) gerade, so ist \(M\) Mittelpunct der Figur \(V\), und die \(m\) Axen sind abwechselnd einander gleich.

2) Ist \(m\) ungerade, so sind alle Axen einander gleich, die Abschnitte aber, in welche sie durch den gemeinschaftlichen Durchschnittspunct \(M\) getheilt werden, sind nach ihrer Aufeinanderfolge abwechselnd einander gleich.

II. Wenn \(\alpha:\pi\) incommensurabel, so hat die Figur \(V\) unendlich viele Symmetral-Axen, so dass nothwendig nach jeder beliebigen Richtung eine solche stattfindet, woraus man schliesst, dass in diesem Falle die Figur nur \Sp{der Kreis} sein kann.

\Head{\HeadMark{II10-h3393}{Von den Körpern}Von den Körpern.}
\SecKey{II10-s8}§ 8. \Sp{Fundamentalsatz. Wenn von einer dreiseitigen Pyramide die eine Kante, die daran liegenden zwei Seitenflächen, so wie deren Flächenwinkel der Grösse nach gegeben sind, so ist die Summe der beiden übrigen Seitenflächen dann ein Minimum, wenn dieselben zu jeder der ersteren, für sich betrachtet, unter gleichen Winkeln geneigt, und mithin einander gleich (congruent) sind.} Oder mit anderen Worten:

„\Sp{Eine beliebige dreiseitige Pyramide \(ABCD\)} (Taf. VI \Go{or-fig-II10.5}{Fig. 5}) \Sp{lässt sich in eine andere \(abcd\) mit einer gleichen Kante (\(ab\) gleich \(AB\)), gleich grossen daran liegenden Seitenflächen und gleichem anliegenden Flächenwinkel verwandeln, in welcher die Summe der beiden übrigen Seitenflächen kleiner ist als in jener, und welche eine Symmetral-Ebene hat, die nämlich die genannte Kante \(ab\) hälftet, auf ihr senkrecht steht und durch die zwei übrigen Ecken der Pyramide geht.}“

\Figs{\OneFig{II10.5}{5}}
\NFolio{S2}{84}\Sp{Beweis.} Man bezeichne die unbegrenzte Gerade, in welcher die gegebene Kante \(AB\) liegt, durch \(P\) und denke sich durch die Ecken \(C\), \(D\) die unbegrenzten Geraden \(Q\), \(R\) parallel mit \(P\), so können die Kante \(AB\) und die Ecken \(C\), \(D\) beziehlich in diesen Geraden \(P\), \(Q\), \(R\) angenommen werden, wo man will, die Pyramide wird immer alle gegebenen Elemente enthalten und stets denselben Inhalt haben.

In \(P\) sei \(ab\) gleich \(AB\) und \(m\) sei die Mitte von \(ab\), also \(ma\) gleich \(mb\). Die Ebene \(X\), welche in \(m\) auf \(P\) senkrecht steht, treffe die zwei anderen Geraden \(Q\) und \(R\), zu welchen sie gleichfalls senkrecht ist, in \(c\) und \(d\), so wird die Pyramide \(abcd\) alle gegebenen Elemente enthalten und nach der Behauptung des Satzes die Eigenschaft haben, dass die Summe der zwei Seitenflächen \(acd+bcd\) ein Minimum ist. Aus der Construction folgt (da nämlich die Dreiecke \(acd\), \(bcd\) einander gleich sind, und ihre Ebenen mit der Ebene \(X\) gleiche Winkel bilden), dass die in den Puncten \(a\), \(b\) auf den Flächen \(acd\), \(bcd\) errichteten Perpendikel \(ax\), \(bx\) einander in einem Puncte \(x\) treffen müssen, der in der Ebene \(X\) liegt, und dass
\[ax=bx=r\]
ist. Betrachtet man die vier Pyramiden, welche den Punct \(x\) zur gemeinschaftlichen Spitze und die vier Seitenflächen der Pyramide \(abcd\) beziehlich zu Grundflächen haben, so kann die letztere, wie man sieht, durch jene, wie folgt, ausgedrückt werden:
\[abcd=xacd+xbcd-xabc-xabd.\]

Hält man die Kante \(ab\) fest, lässt dagegen die Ecken \(c\), \(d\) in den zugehörigen festen Geraden \(Q\), \(R\) beliebig rücken, bezeichnet sie in der neuen Lage durch \(c_{1}\), \(d_{1}\), so hat die neue Pyramide \(abc_{1}d_{1}\) alle gegebenen Elemente, und es muss gezeigt werden, dass die Flächensumme
\[ac_{1}d_{1}+bc_{1}d_{1}>acd+bcd.\]
Da gleicherweise, wie vorhin,
\[abc_{1}d_{1}=xac_{1}d_{1}+xbc_{1}d_{1}-xabc_{1}-xabd_{1},\]
und da von diesen fünf Pyramiden die erste, vierte und fünfte beziehlich den vorigen an Inhalt gleich sind, so muss auch
\[xac_{1}d_{1}+xbc_{1}d_{1}=xacd+xbcd\]
sein. Diese beiden Pyramidenpaare haben die obigen beiden Flächenpaare, die mit einander verglichen werden sollen, zu Grundflächen. Die Pyramiden \(xacd\), \(xbcd\) haben gleiche Höhe, nämlich \(xa\) gleich \(xb\) gleich \(r\), und offenbar ist dieselbe grösser als die Höhe jeder der beiden Pyramiden \(xac_{1}d_{1}\), \(xbc_{1}d_{1}\), weil deren Grundflächen \(ac_{1}d_{1}\), \(bc_{1}d_{1}\) nicht auch zu den festen Strahlen \(xa\), \(xb\) senkrecht sein können; daher muss nothwendig die Summe der Grundflächen bei den letzteren zwei Pyramiden grösser sein, als bei den zwei ersteren. Oder, um diesen Schluss anschaulicher zu \NFolio{S2}{85}machen, bezeichne man die Höhen der Pyramiden \(xac_{1}d_{1}\), \(xbc_{1}d_{1}\), da dieselben kleiner als \(r\) sind, durch \(r-u\), \(r-v\), so hat man nach der letzten Gleichung
\[(r-u)ac_{1}d_{1}+(r-v)bc_{1}d_{1}=r.acd+r.bcd,\]
daraus
\[r(ac_{1}d_{1}+bc_{1}d_{1}-acd-bcd)=u.ac_{1}d_{1}+v.bc_{1}d_{1}\]
und folglich
\[ac_{1}d_{1}+bc_{1}d_{1}>acd+bcd,\]
was die Wahrheit des obigen Satzes bestätigt.

\SecKey{II10-s9}§ 9. \Sp{Ist die Grundfläche einer vierseitigen Pyramide \(DAEFB\)} (Taf. VI \Go{or-fig-II10.5}{Fig. 5}) \Sp{ein Paralleltrapez \(AEFB\), dessen parallele Seiten \(AB\), \(EF\) der Grösse nach gegeben sind, und sollen diese Seiten und die Spitze \(D\) der Pyramide beziehlich in drei festen parallelen Geraden \(P\), \(S\) und \(R\) liegen, so bleibt der Inhalt der Pyramide constant, man mag die Elemente \(AB\), \(EF\), \(D\) in den festen Geraden \(P\), \(S\), \(R\) annehmen, wo man will; hingegen ist die Summe der beiden Seitenflächen, \(ADE+BDF\), welche die nicht gegebenen Seiten (\(AE\), \(BF\)) der Grundfläche zu Grundlinien haben, dann ein Minimum, wenn die Pyramide \(daefb\) eine Symmetral-Ebene \(X\) hat,} d. h. \Sp{wenn die Ebene, welche durch die Spitze \(d\) der Pyramide und durch die Mitten \(m\), \(m_{1}\) der gegebenen parallelen Kanten \(ab\), \(ef\) geht, auf diesen Kanten senkrecht steht.}

Dieser Satz folgt, wie der blosse Anblick der Figur zeigt, leicht aus dem vorhergehenden Satze. Denn die gegenwärtige vierseitige Pyramide \(DAEFB\) kann im Allgemeinen als ein bestimmter constanter Theil von der vorigen dreiseitigen Pyramide \(DABC\) angesehen werden, wobei dann die Summe der beiden Seitenflächen \(ADE+BDF\), deren Minimum hier bestimmt werden soll, ebenfalls zu der Summe der Seitenflächen, \(ADC+BDC\), welche dort betrachtet worden, ein bestimmtes constantes Verhältniss hat, so dass also beide Summen zugleich, und zwar unter der nämlichen Bedingung, ihr Minimum erreichen.

\SecKey{II10-s10}§ 10. \Sp{Sind die parallelen Kanten \(AB\), \(EF\), \(GH\) eines schiefabgeschnittenen dreiseitigen Prismas \(AEGHFB\)} (Taf. VI \Go{or-fig-II10.5}{Fig. 5}) \Sp{der Grösse nach gegeben, und sollen dieselben beziehlich in drei festen Geraden \(P\), \(S\), \(T\) liegen, so bleibt der Inhalt des Prismas constant, man mag die Kanten in den festen Geraden annehmen, wo man will, hingegen ist die Summe der beiden Grundflächen, \(AGE+BHF\), dann ein Minimum, wenn das Prisma, wie etwa \(aeghfb\), eine Symmetral-Ebene \(X\) hat,} d. h. \Sp{wenn die Ebene, welche durch die Mitten \(m\), \(m_{1}\), \(m_{2}\) der gegebenen parallelen Kanten \(ab\), \(ef\), \(gh\) geht, auf diesen senkrecht steht.}

\NFolio{S2}{86}Auch dieser Satz folgt, wie leicht zu sehen, ähnlicherweise wie der vorige fast unmittelbar aus dem obigen Fundamentalsatze (\Go{or-II10-s8}{§ 8}). --- Wenn insbesondere von den drei gegebenen Kanten irgend zwei, oder alle drei einander gleich sind, so folgt aus anderen Gründen leicht, dass auch für diesen Fall der Satz unter den nämlichen Bedingungen stattfindet. Gleiches gilt von dem vorhergehenden Satze (\Go{or-II10-s9}{§ 9}), wenn die beiden gegebenen Kanten einander gleich sind.

\Sp{Anmerkung.} Es kann noch bemerkt werden, dass auch für das \(n\)-seitige schief abgeschnittene Prisma, wenn dessen parallele Kanten gegeben sind und in festen Geraden liegen sollen, der Satz auf analoge Weise stattfindet, nämlich: dass die Summe der beiden Grundflächen dann ein Minimum ist, wenn die Ebene, welche durch die Mitten jener Kanten geht, auf denselben senkrecht steht und mithin eine Symmetral-Ebene des Prismas ist. Denn auch hier bleibt der Inhalt des Prismas constant, wenn die gegebenen Kanten in den festen Geraden verrückt werden; jedoch ist durch die Lage je dreier Kanten die Lage aller übrigen bestimmt. Man schliesst daraus weiter, dass der Satz auch für einen beliebigen Cylinder gültig sei, wenn nämlich in irgend drei Geraden, welche in der Cylinderfläche liegen (etwa \(P\), \(S\), \(T\)), drei Kanten (\(AB\), \(EF\), \(GH\)) des Cylinders gegeben sind.

\SecKey{II10-s11}§ 11. Mittelst der vorstehenden drei Hülfssätze (\Go{or-II10-s8}{§ 8}--\Go{or-II10-s10}{10}) lässt sich jeder beliebige gegebene convexe Körper \(K\) unter Beibehaltung seines Inhaltes in einen anderen Körper \(K_{1}\) verwandeln, welcher kleinere Oberfläche hat, und welcher in Bezug auf irgend eine Ebene \(X\) symmetrisch ist. Die Verwandlung geschieht auf ganz analoge Weise, wie oben bei den ebenen Figuren (\Go{or-II10-s3}{§ 3}), nur kann sie nicht ebenso bequem durch Zeichnung veranschaulicht werden. Daher begnüge ich mich, das Verfahren durch folgende Beschreibung anzudeuten.

Es sei z. B. irgend ein convexes Polyëder \(K\) gegeben. Aus den Ecken desselben fälle man auf eine beliebig gewählte Ebene \(X\) Perpendikel, durch diese Perpendikel, in bestimmter Ordnung paarweise genommen, lege man Ebenen, so wird durch die letzteren das Polyëder \(K\) in solche Stücke zerschnitten, welche im Allgemeinen nur von dreierlei Art sind, nämlich nur Körper solcher Art, die den Gegenstand der obigen drei Sätze ausmachen; und zwar vertreten die Perpendikel hier die Stelle der dortigen festen Geraden \(P\), \(Q\), \(R\), \(S\), \(T\), \(\ldots\); die veränderlichen Seitenflächen der gegenwärtigen Körper sind Theile der Oberfläche des gegebenen Polyëders \(K\), so dass die Summe aller jener Seitenflächen gerade aus dieser Oberfläche besteht, oder ihr gleich ist. Werden nun alle diese Körpertheile --- jeder zwischen den zugehörigen drei Perpendikeln, als feste Gerade angesehen --- in solche umgewandelt, welche die angenommene feste Ebene \(X\) zur Symmetral-Ebene haben, so bilden sie zusammen ein neues Polyëder \(K_{1}\), \NFolio{S2}{87}welches mit dem gegebenen \(K\) gleichen Inhalt, aber offenbar kleinere Oberfläche hat als dieses, indem nämlich seine Oberfläche die Summe jener veränderlichen Seitenflächen gerade für den besonderen Fall repräsentirt, wo von den letzteren zufolge der obigen Sätze die Summe je zweier zusammengehörigen ihr Minimum erreicht. Das neue Polyëder \(K_{1}\) hat demnach eine Symmetral-Ebene \(X\) und nothwendigerweise im Allgemeinen mehr Ecken und mehr Seitenflächen als das gegebene Polyëder \(K\). Die Vermehrung der Ecken und Seitenflächen hängt nämlich, wie man bemerken wird, von denjenigen Perpendikeln ab, welche durch das Innere des Polyëders \(K\) gehen, die also ausser einer Ecke auch noch irgend eine Seitenfläche desselben treffen; durch jedes solche Perpendikel nimmt die Zahl der Ecken um eine Einheit zu, und zwar auch in dem Falle, wo das Perpendikel eine Kante trifft, oder in einer Seitenfläche liegt; geht aber das Perpendikel insbesondere durch zwei Ecken, oder geht es nicht durch das Innere des Polyëders \(K\), sondern nur durch eine Ecke desselben, so bewirkt es keine Vermehrung der Ecken. Die Zahl der Seitenflächen vermehrt sich rascher, nämlich durch jedes Perpendikel, welches eine Seitenfläche des Polyëders \(K\) trifft, kann sie um zwei oder mehr Einheiten zunehmen.

Auf gleiche Weise kann nun ferner das Polyëder \(K_{1}\) mittelst einer neuen beliebigen Ebene \(Y\) in ein anderes Polyëder \(K_{2}\) verwandelt werden, welches bei gleichem Inhalte abermals kleinere Oberfläche, dagegen mehr Ecken und mehr Seitenflächen hat, und welches in Bezug auf die Ebene \(Y\) symmetrisch ist. Ebenso lässt sich dieses neue Polyëder \(K_{2}\) wiederum verwandeln, wobei der Inhalt constant bleibt, dagegen die Oberfläche sich verkleinert, die Zahl der Ecken und Seitenflächen aber sich vermehrt, und wo das neu entstandene Polyëder \(K_{3}\) gleichfalls eine Symmetral-Ebene hat; u. s. w.

Wird insbesondere die zweite Hülfs-Ebene \(Y\) zu der ersten \(X\) senkrecht angenommen, und wird die Durchschnittslinie beider Ebenen durch \(z\) bezeichnet, so ist das (dritte) Polyëder \(K_{2}\) in Bezug auf beide Ebenen \(X\), \(Y\) zugleich symmetrisch, so dass \(z\) eine Symmetral-Axe desselben ist, d. h. dass jede zu \(z\) senkrechte Gerade \(ab\), welche der Oberfläche des Polyëders in irgend einem Puncte \(a\) begegnet, dieselbe noch in einem anderen Puncte \(b\) trifft, und die Strecke \(ab\) durch die Axe \(z\) gehälftet wird. Durch eine dritte Ebene \(Z\), welche zu den beiden vorigen, oder zu der Axe \(z\), senkrecht ist, erhält man ein neues Polyëder \(K_{3}\), welches in Bezug auf jede der drei Ebenen \(X\), \(Y\), \(Z\) symmetrisch ist, deren Durchschnittslinien \(z\), \(y\), \(x\) zu Symmetral-Axen, so wie deren gemeinschaftlichen Durchschnittspunct \(M\) zum Mittelpunct hat. Wird nun das Polyëder \(K_{3}\) mittelst beliebiger Ebenen weiter verwandelt, so hat es sofort stets einen Mittelpunct \(M\), so wie irgend drei zu einander senkrechte Symmetral-Ebenen, \NFolio{S2}{88}die sich in demselben schneiden, und drei Symmetral-Axen, welche die Durchschnittslinien dieser Ebenen sind.

Da durch wiederholtes Verwandeln das Polyëder so viele Seitenflächen und Ecken erhalten kann, als man will, die Oberfläche aber stets schwindet, so müssen nothwendig die einzelnen Seitenflächen zuletzt sehr klein werden, so dass die Oberfläche sich irgend einer krummen Fläche nähert und endlich einer solchen sehr nahe, oder wie man sagt, unendlich nahe kommt. Wird in gleichem Sinne eine beliebige convexe krumme Oberfläche als aus unendlich kleinen ebenen Theilchen bestehend angesehen, so lässt sich der Körper, der von derselben umschlossen wird, offenbar auf die nämliche Weise in einen anderen, symmetrischen Körper von kleinerer Oberfläche verwandeln.

Mag demnach die Oberfläche eines gegebenen convexen Körpers \(K\) beschaffen sein, wie man will, aus ebenen Flächen, oder aus einer einzigen krummen, oder aus ebenen und krummen Flächen bestehen, so lässt sich derselbe nach obiger Art so lange verwandeln und dadurch, unter Beibehaltung des Inhaltes, seine Oberfläche verkleinern, als er nicht nach allen Richtungen Symmetral-Ebenen hat. Wenn aber der Körper nach einigen Verwandlungen diesen Zustand erreicht, wo er nach jeder beliebigen Richtung eine Symmetral-Ebene hat\Fn{Z. B. ein beliebiges Ellipsoïd \(K\) kann durch zwei nach einander folgende Verwandlungen in den bezeichneten Zustand gebracht, nämlich in eine Kugel \(K_{2}\) verwandelt werden. Es seien \(a\), \(b\), \(c\) die halben Axen des Ellipsoïds nach der Ordnung ihrer Grösse, und zwar sei \(a\) die grösste. Man denke oder verschaffe sich die Gerade \(r\) gleich \(\sqrt[3]{abc}\), trage dieselbe als Halbmesser in das Ellipsoïd \(K\) ein, was nach unendlich vielen verschiedenen Richtungen geschehen kann, nehme sofort die Hülfs-Ebene \(X\) zu diesem Halbmesser \(r\) senkrecht an und verwandle \(K\), so ist der neue Körper \(K_{1}\) gleichfalls ein Ellipsoïd, wovon man sich leicht überzeugen wird, und zwar fällt offenbar eine Axe desselben auf den Halbmesser \(r\), und ihre Hälfte ist diesem gleich. Sind \(a_{1}\), \(b_{1}\), \(c_{1}\) die halben Axen des Ellipsoïds \(K_{1}\), so ist vermöge des constanten Inhaltes \[abc=a_{1}b_{1}c_{1}=r^{3};\] daher kann \(r\) nur der halben mittleren Axe \(b_{1}\) gleich sein, also \[r=b_{1}=\sqrt{a_{1}c_{1}}.\] Nun denke man sich denjenigen Hauptschnitt des Ellipsoïds \(K_{1}\), welcher durch die grösste und kleinste Axe desselben geht, der also eine Ellipse ist, welche mit \(K_{1}\) die halben Axen \(a_{1}\), \(c_{1}\) gemein hat, trage in diese Ellipse wiederum die Gerade \(r\) als Halbmesser ein, nehme die Hülfs-Ebene darauf senkrecht an und verwandle mittelst derselben \(K_{1}\), so wird der neue Körper \(K_{2}\) eine Kugel sein, die der obigen Forderung genügt. --- Die Richtigkeit dieser Angaben ist leicht zu bestätigen. \NPar Wenn demnach ein gegebenes Ellipsoïd \(K_{1}\) insbesondere so beschaffen ist, dass das Quadrat der mittleren Axe gleich dem Rechteck der beiden übrigen Axen, oder \(b_{1}^{2}\) gleich \(a_{1}c_{1}\), so kann dasselbe mittelst einer einzigen, gehörig gewählten Ebene \(Y\) in eine Kugel verwandelt werden. \NPar Um den Spielraum der verschiedenen Richtungen, nach welchen die Gerade \(r\) sich als Halbmesser in das beliebige Ellipsoïd \(K\) eintragen lässt, anzuschauen, denke man sich die mit dem letzteren concentrische Kugelfläche, welche \(r\) zum Radius hat; die beiden Oberflächen werden einander in einer Curve von doppelter Krümmung schneiden, durch welche zugleich eine mit jenen concentrische Kegelfläche zweiten Grades geht --- und diese ist, wie man sieht, der Ort des Halbmessers \(r\).}, oder wenn er sich schon Anfangs in diesem Zustande befindet, so hört die Verwandlung auf, nämlich so bleibt die Oberfläche sowohl als der Inhalt, mithin der Körper selbst constant. Ein solcher Körper aber, welcher nach allen Richtungen Symmetral-Ebenen (und somit auch Symmetral-Axen) hat, besitzt nothwendigerweise einen Mittelpunct, und es müssen alle seine Durchmesser einander gleich sein, woraus folgt, dass es nur einen einzigen solchen Körper geben kann, und dass dieser die Kugel ist.

\SecKey{II10-s12}\NFolio{S2}{89}§ 12. Aus der vorstehenden Betrachtung schliesst man zunächst folgenden

\Head{\HeadMark{II10-h3411}{Hauptsatz}Hauptsatz.}
„\Sp{Unter allen Körpern von gleichem Inhalte hat die Kugel die kleinste Oberfläche;}“ und umgekehrt: „\Sp{unter allen Körpern von gleicher Oberfläche hat die Kugel den grössten Inhalt.}“

Der Beweis dieses Satzes ist deutlich in dem Vorhergehenden enthalten, bedarf also keiner Wiederholung, die indessen auf analoge Weise geschehen könnte, wie bei dem obigen Hauptsatze (\Go{or-II10-s5}{§ 5}).

\SecKey{II10-s13}§ 13. Aehnlicherweise, wie soeben auf Körper im Allgemeinen (\Go{or-II10-s12}{§ 12}), kann auch auf solche Körper insbesondere geschlossen werden, welche zwischen bestimmten gegebenen Grenzen sich befinden, oder sonstigen Bedingungen unterworfen sind, wie z. B. auf prismatische oder pyramidalische Körper von gleicher Höhe und gleichem Inhalte oder gleicher Summe der Seitenflächen. Für diese genannten Körper tritt in Hinsicht der obigen Verwandlung (\Go{or-II10-s11}{§ 11}) die Beschränkung ein, dass die Hülfs-Ebenen \(X\), \(Y\), \(\ldots\) sämmtlich zu der Grundfläche des Körpers senkrecht sein müssen; ausserdem aber können sie beliebige Richtung haben. Bei den prismatischen Körpern kann jedoch eine einzige besondere Hülfs-Ebene mit den beiden Grundflächen parallel sein, und zwar ist es diejenige, die von den beiden letzteren gleich weit entfernt ist. Für die beiden Arten von Körpern ergeben sich aus der obigen Betrachtung, wie man leicht bemerken wird, folgende zwei Sätze:

I. „\Sp{Unter allen prismatischen Körpern von gleicher Höhe und gleichem Inhalte hat der gerade Cylinder die kleinste Seitenfläche.}“ Und umgekehrt: „\Sp{Unter allen prismatischen Körpern von gleicher Höhe und gleicher Seitenfläche hat der gerade Cylinder den grössten Inhalt.}“

II. „\Sp{Der gerade Kegel besitzt die doppelte Eigenschaft, dass er unter allen pyramidalischen Körpern von gleicher Höhe,} \NFolio{S2}{90}\Sp{bei gleichem Inhalte die kleinste Seitenfläche, und bei gleicher Seitenfläche den grössten Inhalt hat.}“

\SecKey{II10-s14}§ 14. In Rücksicht auf die obige Betrachtung (\Go{or-II10-s11}{§ 11}) ist hier ähnlicherweise, wie in \Go{or-II10-s7}{§ 7}, die folgende Frage zu stellen:

„\Sp{Welche Gestalt kann ein Körper \(K\) möglicherweise haben, wenn er zwei oder drei beliebige gegebene Symmetral-Ebenen hat, und wenn die Durchschnittslinie jeder dieser Ebenen mit der Oberfläche des Körpers von jeder beliebigen Geraden in nicht mehr als zwei Puncten getroffen wird?}“

I. Hat der Körper \(K\) zwei Symmetral-Ebenen \(X\), \(Y\), die einen gegebenen Winkel \(\alpha\) einschliessen, und ist \Sp{erstens} \(\alpha:\pi\) \Sp{commensurabel}, etwa gleich \(1:m\), so finden im Ganzen \(m\) Symmetral-Ebenen statt, die sich in einer und derselben Geraden \(z\) schneiden; die Durchschnitts-Figuren in diesen \(m\) Ebenen, so wie die Theile, in welche dieselben durch die Gerade \(z\) getheilt werden, sind auf entsprechende Weise einander gleich, wie bei der obigen Figur \(V\) (\Go{or-II10-s7}{§ 7}, I) die \(m\) Axen und deren Abschnitte. Die Oberfläche des Körpers besteht aus \(2m\) Theilen, wovon jeder durch zwei unmittelbar auf einander folgende Symmetral-Ebenen begrenzt wird; sie sind abwechselnd einander gleich, so dass sie in zwei Abtheilungen zerfallen, deren jede \(m\) Theile umfasst, welche unter sich gleich sind; ausserdem sind die zu der einen Abtheilung gehörigen Theile denen der anderen symmetrisch gleich. Im übrigen bleiben diese Theile unbestimmt, sie können beliebige Flächen zwischen jenen angegebenen Grenzen sein. Ist \Sp{zweitens} \(\alpha:\pi\) \Sp{incommensurabel}, so hat der Körper \(K\) unendlich viele Symmetral-Ebenen, die sich in einer einzigen Geraden \(z\) schneiden; alle Durchschnitts-Figuren dieser Ebenen mit der Oberfläche des Körpers sind einander gleich und jede wird durch die Gerade \(z\) in zwei gleiche Theile getheilt, so dass also die Oberfläche offenbar durch Umdrehung irgend einer Curve um die Axe \(z\) erzeugt wird; diese Curve aber bleibt, bis auf die vorausgesetzte Eigenschaft, dass sie von irgend einer Geraden in nur zwei Puncten geschnitten werden kann, unbestimmt.

II. Hat ferner der Körper \(K\) irgend drei Symmetral-Ebenen \(X\), \(Y\) und \(Z\), welche einander paarweise \(X\) und \(Y\), \(X\) und \(Z\), \(Y\) und \(Z\) in drei Geraden \(z\), \(y\), \(x\) und unter gegebenen Winkeln \(\alpha\), \(\beta\), \(\gamma\) schneiden, und welche zusammen nur einen Punct \(M\) gemein haben, so muss, sobald von den drei Winkeln irgend zwei, etwa \(\alpha\) und \(\beta\), mit \(\pi\) incommensurabel sind, der Körper in Rücksicht zweier Axen \(z\) und \(y\) durch Umdrehung erzeugt (I, 2) und daher nothwendig eine Kugel sein. Wenn aber nur einer der drei Winkel mit \(\pi\) incommensurabel ist, oder gar keiner, also alle drei mit \(\pi\) commensurabel, so werden doch, selbst in dem letzteren Falle, unter den drei Systemen von Symmetral-Ebenen, die beziehlich durch die Geraden \(z\), \(y\), \(x\) gehen, und welche durch die gegebenen Ebenen, die paarweise \NFolio{S2}{91}genommen mit dazu gehören, nach dem Vorigen (I, 1) bestimmt werden, im Allgemeinen irgend zwei Paare sich befinden (wo nämlich die zwei Ebenen jedes Paares verschiedenen Systemen angehören), die sich unter Winkeln schneiden, welche mit \(\pi\) incommensurabel sind, so dass also wiederum der Körper eine Kugel sein muss. Nur wenige einzelne Fälle scheinen hierbei eine Ausnahme zu machen, wie namentlich die zwei, wo von den gegebenen drei Winkeln \(\alpha\), \(\beta\), \(\gamma\), 1) irgend zwei Rechte sind, und 2) wo jeder derselben gleich \(\frac{1}{3}\pi\), oder, was bei näherer Ansicht auf dasselbe hinauskommt, wo der eine gleich \(\frac{1}{2}\pi\) und jeder der beiden übrigen gleich \(\frac{1}{3}\pi\). Also:

\Sp{Wenn der Körper \(K\) drei beliebige Symmetral-Ebenen hat, die einander in drei Geraden schneiden, so ist er im Allgemeinen eine Kugel.}

\selectlanguage{german}\frenchspacing
\UnitStart{II11}{No. 11}{11. Der Punct der kleinsten Entfernung (1837)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1837), p.~144}
\PaperTitle{\NFolio{S2}{95}Ueber den Punct der kleinsten Entfernung.}
\Center{(Bericht über einen am 13. November 1837 in der Akademie der Wissenschaften zu Berlin gehaltenen Vortrag.)}
Durch leichte geometrische Betrachtungen wird die charakteristische Eigenschaft desjenigen Punctes gefunden und bewiesen, für den die Summe seiner Abstände von beliebig gegebenen Puncten ein \Sp{Minimum} ist, d. h. kleiner ist als die Summe der Entfernungen jedes anderen, ihm nahe liegenden Punctes, und welcher demgemäss „Punct kleinster Entfernung von jenen Puncten“ heisst. Die Betrachtung gründet sich auf bekannte polygonometrische und polyëdrometrische Sätze und umfasst alle Fälle, die gegebenen Puncte mögen liegen, wo man will, in derselben Ebene oder beliebig im Raume. Ebenso wird als besonderer Fall unter allen Puncten, die in irgend einer gegebenen Linie oder Fläche liegen, derjenige bestimmt, welcher in Bezug auf die gegebenen Puncte die kleinste Summe der Entfernungen hat, oder ein \Sp{relativer Punct kleinster Entfernung} ist. Auch wird ähnlicherweise die Eigenschaft desjenigen Punctes gefunden, für welchen, wenn man seine Abstände von den gegebenen Puncten mit gegebenen Coefficienten multiplicirt, die Summe der Producte ein Minimum ist; was übrigens der allgemeine Fall ist, indem er den vorigen zugleich umfasst. Ferner wird noch durch ein anderes elementares Verfahren derjenige Punct bestimmt, für welchen, wenn man die \(n^{\text{ten}}\) Potenzen seiner Abstände von den gegebenen Puncten mit gegebenen Coefficienten multiplicirt, die Summe der Producte ein Minimum ist, welcher Fall wiederum die beiden vorigen umfasst und von dem Verfasser bereits bei einer anderen Gelegenheit angedeutet worden ist (\Name{Crelle}'s Journal Bd. XIII. S. 362)\Fn{Bd. II. \Go{or-f-S2-16}{S. 16} dieser Ausgabe.}.

\selectlanguage{german}\frenchspacing
\UnitStart{II12}{No. 12}{12. Der Krümmungs-Schwerpunct (1840)}
\Source{\emph{J.~reine angew. Math.} 21 (1840), pp.~33--63 and 101--133}
\PaperTitle{\NFolio{S2}{99}Von dem Krümmungs-Schwerpuncte ebener Curven.}
Bei Untersuchungen über Maximum und Minimum in Rücksicht geometrischer Gegenstände wurde ich auf nachstehende Aufgaben geführt:

\(a\)) „\Sp{Wenn aus einem beliebigen Puncte \(P\) in der Ebene einer gegebenen und stetig convexen Curve \(\mathfrak{V}\) auf alle Tangenten der letzteren Perpendikel gefällt werden, so liegen die Fusspuncte in irgend einer Curve \(V\); denjenigen Punct \(S\) zu finden, dessen Fusspuncten-Curve \(v\) den kleinsten Inhalt hat.}“

\(b\)) „\Sp{Wenn die gegebene Curve \(\mathfrak{V}\) in ihrer Ebene auf einer festen Geraden \(G\) so lange rollt, bis sie sich ganz umgedreht hat, so beschreibt jeder mit ihr verbundene Punct \(P\) irgend eine Curve \(W\); denjenigen Punct \(S\) anzugeben, welcher die Curve \(w\) vom kleinsten Inhalte beschreibt.}“ Und

\(c\)) „\Sp{Die analoge Frage, wenn die Curve \(\mathfrak{V}\) auf einer festen Curve \(\mathfrak{U}\) so lange rollt, bis ihr ganzer Umfang die letztere berührt hat.}“

Es zeigte sich, dass den beiden ersteren Aufgaben ein und derselbe bestimmte Punct \(S\) genügt, und dass überhaupt das Gesetz stattfindet: \Sp{dass für irgend einen Punct \(P\) die Curve \(W\) allemal gerade doppelt so grossen Inhalt hat als die Curve \(V\).}“ Jener ausgezeichnete Punct \(S\) aber, welcher die Curven (\(v\) und \(w\)) vom kleinsten Inhalte erzeugt, hat in Bezug auf die gegebene Curve \(\mathfrak{V}\) die merkwürdige Eigenschaft: „\Sp{dass er ihr Schwerpunct ist, wenn die Gewichte ihrer einzelnen Puncte (die sie in unendlich kleine gleiche Elemente theilen) sich verhalten, wie die respectiven Krümmungen, oder wie die umgekehrten Werthe der zugehörigen Krümmungsradien.}“ Deshalb ist der Punct \(S\) „\Sp{Krümmungs-Schwerpunct}“ der Curve \(\mathfrak{V}\) genannt worden. Von ihm und von dem Inhalte der ihm entsprechenden Curve \(v\) oder \(w\) hängt der Inhalt der jedem anderen \NFolio{S2}{100}Puncte \(P\) entsprechenden Curve \(V\) oder \(W\) ab, und zwar nach dem Gesetz: „\Sp{dass Puncten, welche gleich weit von \(S\) entfernt sind, Curven von gleichem Inhalte entsprechen; und dass die Inhalts-Zunahme dem Quadrate jener Entfernung proportional ist.}“

Bei der dritten Aufgabe (\(c\)) ist zwar derjenige Punct \(\mathfrak{S}\), welcher die Curve \(w\) vom kleinsten Inhalte beschreibt, im Allgemeinen von dem vorigen (\(S\)) verschieden, indessen hängt er doch wesentlich von diesem ab, und seine Eigenschaft ist der des letzteren ganz analog.

Ist die gegebene Curve \(\mathfrak{V}\) nicht geschlossen, oder wird nur ein beliebiger Bogen \(AB\) derselben berücksichtigt, so dass nur auf die Tangenten dieses Bogens Perpendikel gefällt werden, oder nur dieser Bogen auf der Basis rollt, so giebt es gleichwohl einen bestimmten Punct \(R\), welchem die kleinste Figur \(v\) oder \(w\) entspricht, und derselbe hängt wesentlich von dem dem Bogen \(AB\) entsprechenden Puncte \(S\) oder \(\mathfrak{S}\) ab (ausserdem noch von der Sehne \(AB\) und bestimmten Winkeln). Auch ist dann ebenso der Inhalt der jedem anderen Puncte \(P\) entsprechenden Figur \(V\) oder \(W\) von dem Abstande des Punctes \(P\) von \(R\) abhängig, nämlich die Inhalts-Zunahme \(V-v\) oder \(W-w\) ist allemal gleich dem Quadrate dieses Abstandes, multiplicirt in einen constanten Coefficienten. Dadurch wird die Quadratur aller solchen Curven \(V\) oder \(W\) auf die von \(v\) oder \(w\) zurückgeführt. Wiewohl man sich vielfach mit dergleichen Curven beschäftigt hat, so findet doch meines Wissens dieses einfache Gesetz sich nirgends aufgestellt. Trotzdem ist der Beweis desselben, so wie der zuvor angedeuteten Sätze, keineswegs schwierig, sondern es kam vielmehr nur auf das Auffinden der Sätze selbst an\Fn{Die obigen Aufgaben habe ich bereits in Bd. XIV. S. 88 des \Name{Crelle}'schen Journals (cf. Band II. \Go{or-f-S2-27}{S. 27} und 28 dieser Ausgabe) zur Lösung vorgelegt und dabei zugleich einige der eben erwähnten Resultate angedeutet; sie blieben aber, wie es scheint, unbeantwortet.}. Jetzt werden sie sich auf verschiedene Arten leicht beweisen lassen. Hier geschieht es auf geometrischem Wege, durch bloss elementare Betrachtungen, und zwar ohne Voraussetzung der erforderlichen, anderweitig bekannten Hülfssätze. Nämlich die Betrachtung nimmt der Hauptsache nach folgenden Gang.

Zuerst werden aus einem einfachen Fundamentalsatze die wesentlichsten Eigenschaften des Punctes der mittleren Entfernung oder des Schwerpunctes eines Systems gegebener Puncte entwickelt. Sodann wendet sich die Betrachtung zu den Fusspuncten-Vielecken \(V\) in Bezug auf ein gegebenes Vieleck \(\mathfrak{V}\), wobei die wichtigsten Resultate auf jene Eigenschaften des Schwerpunctes sich stützen. Diese Resultate gelten zugleich auch für die Fusspuncten-Curven \(V\) in Bezug auf eine gegebene Curve \(\mathfrak{V}\); was unmittelbar folgt, wenn man jenes Vieleck \(\mathfrak{V}\) in eine Curve übergehen lässt, d. h. wenn man die Zahl der Seiten unendlich gross und jede Seite unendlich \NFolio{S2}{101}klein werden lässt. Wird nun weiter das Vieleck \(\mathfrak{V}\) auf einer festen Geraden rollend fortbewegt und dabei die von den mit ihm verbundenen Puncten beschriebenen Figuren \(W\) berücksichtigt, so zeigt sich, dass auch hierbei die Hauptresultate sich gleicherweise auf die Eigenschaft des Schwerpunctes gründen, und dass dieselben bestehen bleiben, wenn das rollende Vieleck in eine Curve \(\mathfrak{V}\) übergeht. Endlich lässt man das Vieleck \(\mathfrak{V}\) auf einem festen Vielecke \(\mathfrak{U}\) rollen, wobei sich wiederum analoge Resultate ergeben, die auch fortbestehen, wenn die Vielecke in Curven \(\mathfrak{V}\) und \(\mathfrak{U}\) übergehen\Fn{Zu diesem Gange der Betrachtung gaben die beiden speciellen Sätze von \Name{Querret}, \Name{Sturm} und \Name{Lhuilier} den ersten Anlass, welche in Bd. I. S. 51 des \Name{Crelle}'schen Journals (cf. Bd. I. \Go{or-f-S1-15}{S. 15} dieser Ausgabe) sich angeführt finden, und welche zunächst den daselbst (so wie Bd. II. S. 265 desselben Journals, cf. Bd. I. \Go{or-f-S1-141}{S. 141} dieser Ausgabe) bewiesenen allgemeinen Satz zur Folge hatten, als dessen weitere Entwickelung die vorliegende Abhandlung zum Theil anzusehen ist,}. In diesem letzten Falle gelangt man zu den allgemeinsten Resultaten (\Go{or-II12-s34}{§ 34}); sie umfassen gewissermassen alle vorhergehenden und gestatten ausserdem noch zahlreiche andere specielle Folgerungen (\Go{or-II12-s35}{§ 35}); auch folgt daraus unmittelbar die Quadratur vieler Curven, wie z. B. der verschiedenen Arten Cykloiden, des Raumes zwischen parallelen Curven, u. s. w.

Beiläufig bemerke ich noch, dass der gegenwärtigen Untersuchung eine andere zur Seite steht, welche sich mit den folgenden Aufgaben und dem, was unmittelbar damit zusammenhängt, beschäftigt, nämlich:

\(\alpha\)) In der Ebene einer gegebenen Curve \(\mathfrak{V}\) denjenigen Punct \(M\) zu bestimmen, dessen Fusspuncten-Curve \(v\) in Rücksicht auf jene unter allen die kürzeste ist?

\(\beta\)) Wenn in der Ebene eine gegebene Curve \(\mathfrak{V}\) auf einer festen Geraden \(G\) rollt, denjenigen mit ihr verbundenen Punct \(M\) anzugeben, welcher die kürzeste Curve \(w\) beschreibt? Und

\(\gamma\)) Dasselbe, wenn die Curve \(\mathfrak{V}\) auf einer festen Curve \(\mathfrak{U}\) rollt?

Auch hier findet sich: „\Sp{dass ein und derselbe Punct \(M\) den beiden ersteren Aufgaben zugleich genügt}“; oder noch mehr, es findet sich das allgemeine Gesetz: „\Sp{dass die irgend einem Puncte \(P\) entsprechende Fusspuncten-Curve \(V\) (\(\alpha\)) gerade ebenso lang ist, als die von ihm beim Rollen (\(\beta\)) beschriebene Curve \(W\).}“ Dies führt zur Vergleichung der Länge vieler, anscheinend sehr verschiedener Curvenpaare und gewährt dadurch einige interessante Sätze.

Für alle drei Aufgaben lässt sich die charakteristische Eigenschaft des Punctes \(M\) auf geometrischem Wege angeben.

Durch diese Untersuchung gelangt man auch unmittelbar zur Rectification einer bestimmten Reihe von Curven.

\ShortRule
\NFolio{S2}{102}\Head{\SecKey{II12-s1}\HeadMark{II12-h3440}{Vom Puncte der mittleren Entfernung. § 1}Vom Puncte der mittleren Entfernung.\NL § 1.}
\Sp{Fundamentalsatz.} „\Sp{Zieht man aus drei beliebigen Puncten \(A\), \(M\), \(B\)} (Taf. VII \Go{or-fig-II12.1}{Fig. 1}) \Sp{einer Geraden \(AB\) drei parallele Strahlen}
\[AC = a,\quad MN = m,\quad BD = b\]
\Sp{in beliebiger Richtung nach einer anderen Geraden \(X\), so ist, wenn man \(AM\) gleich \(b_{1}\) und \(BM\) gleich \(a_{1}\) setzt,}
\[aa_{1}+bb_{1} = (a_{1}+b_{1})m.\text{“}\tag{1}\]

\Figs{\OneFig{II12.1}{1}}
Denn zieht man die Gerade \(BC\), welche \(MN\) in \(E\) schneidet, so ist wegen der parallelen Strahlen
\[ME:a = a_{1}:a_{1}+b_{1} \text{ und } NE:b = b_{1}:a_{1}+b_{1},\]
woraus, da
\[ME+EN = MN = m\]
ist, jene Gleichung (1) folgt.

Hierbei ist noch zu bemerken:

\(a\)) Der Satz findet statt, mögen die Puncte \(A\), \(M\), \(B\) auf derselben oder auf verschiedenen Seiten der Geraden \(X\) liegen. Nur sind im letzteren Falle Strahlen, die auf verschiedenen Seiten von \(X\) liegen, als entgegengesetzt, die einen als positiv, die anderen als negativ zu betrachten. Dieser Gegensatz kann entweder in der Gleichung (1) durch die Zeichen \(+\) und \(-\) angezeigt, oder unmittelbar in der Figur berücksichtigt werden. Hier soll fortan dieses Letztere geschehen, und also auch im Falle der \Go{or-fig-II12.2}{Fig. 2} auf Taf. VII statt der Gleichung
\[bb_{1}-aa_{1} = (a_{1}+b_{1})m,\]
die jenen Zeichen entspräche, ebenfalls die obige Gleichung (1) geschrieben werden.

\Figs{\OneFig{II12.2}{2}}
\(b\)) Geht insbesondere die Gerade \(X\) durch den Punct \(M\), so hat man
\[aa_{1}+bb_{1} = 0.\tag{2}\]

\(c\)) Der Satz ist von dem Winkel unabhängig, welchen die Strahlen \(a\), \(m\), \(b\) mit der Geraden \(X\) bilden. Der Einfachheit wegen soll daher dieser Winkel fortan ein rechter sein. Bei einigen späteren Sätzen ist übrigens nur dieser Fall allein zulässig; andere Sätze hingegen würden einen beliebigen Winkel gestatten und dadurch etwas allgemeiner werden, was indessen unerheblich ist.

\Head{\SecKey{II12-s2}§ 2.}
Sind \(\alpha\) und \(\beta\) zwei beliebige gleichartige Grössen oder Zahlen, und ist
\[\alpha:\beta = a_{1}:b_{1},\tag{3}\] \NFolio{S2}{103}so folgt aus jener Gleichung (1)
\[\alpha a+\beta b = (\alpha+\beta)m.\tag{4}\]

Werden daher die Puncte \(A\) und \(B\) als fest, und die Grössen \(\alpha\) und \(\beta\) als ihnen zugeordnet gegebene positive Coefficienten betrachtet, so ergeben sich aus der Gleichung (4) nachfolgende Sätze:

\(a\)) Sind in einer Ebene zwei feste Puncte \(A\) und \(B\) nebst zugehörigen Coefficienten \(\alpha\) und \(\beta\) gegeben, und sind \(a\) und \(b\) die Abstände der beiden Puncte von einer beliebigen Geraden \(X\), so ist die Summe \(\alpha a+\beta b\) stets gleich dem Producte \((\alpha+\beta)m\) aus der Summe \(\alpha+\beta\) der Coefficienten in den Abstand \(m\) eines dritten bestimmten Punctes \(M\) von jener Geraden \(X\). Dieser dritte Punct \(M\) liegt in der Geraden, die \(A\) und \(B\) verbindet, und theilt sie in Abschnitte, die sich umgekehrt verhalten wie die ihren Endpuncten zugeordneten Coefficienten (3).

\(b\)) Soll die Summe \(\alpha a+\beta b\) einer Constanten \(K\) gleich sein, so dass
\[\alpha a+\beta b = (\alpha+\beta)m = K,\tag{5}\]
so ist auch das Perpendikel \(m\) constant, so dass der Ort seines Fusspunctes \(N\) eine Kreislinie ist, welche \(M\) zum Centrum und die Gerade \(X\) in allen ihren Lagen zur Tangente hat.

\(c\)) Ist insbesondere \(K\) gleich 0, also
\[\alpha a+\beta b = 0,\tag{6}\]
so geht die Gerade \(X\), weil \(m\) gleich 0 wird, in allen ihren Lagen durch den Punct \(M\).

\Head{\SecKey{II12-s3}§ 3.}
„\Sp{Sind in einer Ebene irgend \(n\) beliebige Puncte \(A\), \(B\), \(C\), \(D\), \(\ldots\) nebst zugehörigen (positiven) Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) gegeben, so giebt es immer einen anderen bestimmten Punct \(S\) von der Beschaffenheit, dass, wenn aus jenen Puncten sowohl als aus ihm Perpendikel \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(s\) auf jede beliebige Gerade \(X\) gefällt werden, dann jedesmal folgende Gleichung besteht:}
\[\alpha a+\beta b+\gamma c+\delta d+\cdots = (\alpha+\beta+\gamma+\delta+\cdots)s.\text{“}\tag{7}\]

Der Beweis dieses Satzes ergiebt sich leicht durch wiederholte Anwendung des obigen Satzes (\Go{or-II12-s2}{§ 2}, \(a\)), nämlich, wie folgt:

Es seien zunächst nur drei Puncte \(A\), \(B\), \(C\) gegeben. In der Geraden \(AB\) construire man den Punct \(M\), für welchen
\[AM:BM = \beta:\alpha\]
ist, so kann in Rücksicht jeder Geraden \(X\) stets gesetzt werden
\[\alpha a+\beta b = (\alpha+\beta)m.\] \NFolio{S2}{104}Nun suche man in der Geraden \(MC\) den Punct \(N\), für welchen
\[MN:CN = \gamma:(\alpha+\beta),\]
so ist in Rücksicht jeder Geraden \(X\)
\[(\alpha+\beta)m+\gamma c = (\alpha+\beta+\gamma)n,\]
und mithin
\[\alpha a+\beta b+\gamma c = (\alpha+\beta+\gamma)n,\]
was unserem Satze gemäss ist, indem der Punct \(N\) und das aus ihm auf die Gerade \(X\) gefällte Perpendikel \(n\) beziehlich die Stelle von \(S\) und \(s\) vertreten.

Wäre nun noch ein vierter Punct \(D\) gegeben, so suche man in der Geraden \(ND\) den Punct \(P\), für welchen
\[NP:DP = \delta:(\alpha+\beta+\gamma).\]
Dann hat man für jede Gerade \(X\)
\[(\alpha+\beta+\gamma)n+\delta d = (\alpha+\beta+\gamma+\delta)p\]
und folglich
\[\alpha a+\beta b+\gamma c+\delta d = (\alpha+\beta+\gamma+\delta)p,\]
was wiederum dem Satze gemäss ist, indem \(P\) und \(p\) die Stelle von \(S\) und \(s\) einnehmen.

Es ist klar, dass man ähnlicherweise zur Bestätigung des Satzes gelangt, wenn 5, 6, \(\ldots\) \(n\) Puncte gegeben sind, und dass durch dieses Verfahren nicht nur die Existenz des eigenthümlichen Punctes \(S\) erwiesen, sondern derselbe auch zugleich gefunden wird.

\Head{\SecKey{II12-s4}§ 4.}
Vermöge der eben bewiesenen Eigenschaft heisst der Punct \(S\) „\Sp{Punct der mittleren Entfernung}“ in Rücksicht auf die gegebenen Puncte \(A\), \(B\), \(C\), \(\ldots\) und deren Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). Er ist, wie man sieht, identisch mit dem Mittelpuncte paralleler Kräfte, welche auf die gegebenen Puncte wirken und sich verhalten, wie deren respective Coefficienten; oder identisch mit dem Schwerpuncte der gegebenen Puncte, wenn diese mit Gewichten belastet sind, die sich wie jene Coefficienten verhalten. Der Kürze wegen mag daher der Punct \(S\) künftig \Sp{Schwerpunct} genannt werden, ohne dass dabei an die statische Eigenschaft gedacht werden soll.

Dass die Bedingungen des vorstehenden Satzes (\Go{or-II12-s3}{§ 3}) nur von einem einzigen Puncte \(S\) erfüllt werden können, geht aus dem Beweise selbst klar hervor, kann aber auch, wie folgt, indirect bewiesen werden. Angenommen nämlich, es gäbe noch einen zweiten Punct \(S_{1}\) von gleicher Beschaffenheit, so müsste in Rücksicht jeder Geraden \(X\)
\[\alpha a+\beta b+\gamma c+\delta d+\cdots = (\alpha+\beta+\gamma+\delta\ldots)s = (\alpha+\beta+\gamma+\delta+\cdots)s_{1}\] \NFolio{S2}{105}und mithin \(s\) gleich \(s_{1}\) sein. Daher müsste die Gerade \(SS_{1}\) mit jeder beliebigen Geraden \(X\) parallel sein, was offenbar unmöglich ist. Also: „\Sp{Ein gegebenes System von Puncten \(A\), \(B\), \(C\), \(\ldots\) und zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) hat nur einen einzigen Punct der mittleren Entfernung, oder nur einen einzigen Schwerpunct \(S\).}“

Daher gelangt man durch die obige Construction (\Go{or-II12-s3}{§ 3}), man mag nun die gegebenen Puncte in dieser oder jener beliebigen Reihenfolge combiniren, stets zu demselben Puncte \(S\). Hieraus ergiebt sich unmittelbar eine Reihe von Sätzen über die geradlinigen Vielecke (welche durch die jedesmaligen gegebenen Puncte bestimmt werden). Diese Sätze sollen an einem anderen Orte ausführlich entwickelt werden.

\Head{\SecKey{II12-s5}§ 5.}
Soll die Summe der Producte aus den Perpendikeln in die respectiven Coefficienten einen gegebenen oder constanten Werth \(K\) haben, soll also
\[\alpha a+\beta b+\gamma c+\delta d+\cdots = (\alpha+\beta+\gamma+\delta\ldots)s = K\tag{8}\]
sein, so ist der Ort der Geraden \(X\) eine Kreislinie, die \(S\) zum Mittelpuncte hat. Der Radius \(s\) dieses Kreises ändert sich zugleich mit der Summe \(K\), und wird im directen Verhältniss mit ihr kleiner und grösser.

Ist insbesondere \(K\) gleich 0, also
\[\alpha a+\beta b+\gamma c+\cdots = (\alpha+\beta+\gamma\ldots)s = 0,\tag{9}\]
so ist auch \(s\) gleich 0, d. h. die Gerade \(X\) geht stets durch den Schwerpunct \(S\); und umgekehrt, geht die Gerade \(X\) durch \(S\), so ist jene Summe \(K\) stets gleich 0.

Aus diesem besonderen Falle ergeben sich weiter nachstehende Folgerungen.

\Head{\SecKey{II12-s6}§ 6.}
Zieht man aus dem Puncte \(S\) Strahlen \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) nach den Puncten \(A\), \(B\), \(C\), \(\ldots\) und bezeichnet die Winkel, welche diese Strahlen mit einer durch \(S\) gehenden Geraden \(X\), nach einerlei Richtung genommen, bilden, mit \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), so hat man
\[a = a_{1}\sin\mathfrak{a},\quad b = b_{1}\sin\mathfrak{b},\quad c = c_{1}\sin\mathfrak{c},\quad \ldots;\tag{10}\]
und werden diese Werthe der Perpendikel \(a\), \(b\), \(c\), \(\ldots\) in die vorige Gleichung (9) gesetzt, so erhält man folgende neue Gleichung
\[\alpha a_{1}\sin\mathfrak{a}+\beta b_{1}\sin\mathfrak{b}+\gamma c_{1}\sin\mathfrak{c}+\cdots = 0,\tag{11}\]
welche, in Worten ausgedrückt, heisst:

„\Sp{Der Schwerpunct \(S\) eines Systems von Puncten \(A\), \(B\), \(C\), \(\ldots\) mit den zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) hat die Eigenschaft,} \NFolio{S2}{106}\Sp{dass, wenn man die aus ihm nach jenen Puncten gezogenen Strahlen \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) mit den Sinus der Winkel \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), die sie mit irgend einer durch \(S\) gehenden Geraden \(X\) bilden, und mit den zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) multiplicirt, die Summe aller dieser Producte beständig gleich 0 ist.}“

Der Satz gilt auch, wenn statt der Sinus der Winkel \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) die Cosinus derselben genommen werden; was aus der Betrachtung zweier unter sich senkrechten Geraden \(X\) klar hervorgeht. Man hat also auch
\[\alpha a_{1}\cos\mathfrak{a}+\beta b_{1}\cos\mathfrak{b}+\gamma c_{1}\cos\mathfrak{c}+\cdots = 0.\tag{12}\]
Dieser Satz hat bekanntlich auch eine statische Bedeutung. Wenn in den Richtungen von \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) Kräfte auf den Punct \(S\) wirken, die den Producten \(\alpha a_{1}\), \(\beta b_{1}\), \(\gamma c_{1}\), \(\ldots\) proportional sind, so herrscht Gleichgewicht.

\Head{\SecKey{II12-s7}§ 7.}
Zieht man ferner aus irgend einem Puncte \(P\) der durch \(S\) gehenden Geraden \(X\) Strahlen \(a\), \(b\), \(c\), \(\ldots\) nach den Puncten \(A\), \(B\), \(C\), \(\ldots\) (die oben durch \(a\), \(b\), \(c\), \(\ldots\) bezeichneten Perpendikel kommen hier nicht in Betracht), so hat man, wenn \(PS\) gleich \(s\) gesetzt wird,
\[\left\{\begin{aligned} a^{2} &= a_{1}^{2}+s^{2}-2a_{1}s\cos\mathfrak{a},\\ b^{2} &= b_{1}^{2}+s^{2}-2b_{1}s\cos\mathfrak{b},\\ c^{2} &= c_{1}^{2}+s^{2}-2c_{1}s\cos\mathfrak{c},\\ &\ldots \end{aligned}\right.\tag{13}\]
woraus durch Multiplication mit den respectiven Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) und nachherige Addition entsteht
\[\left\{\begin{aligned} \alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = {}&\alpha a_{1}^{2}+\beta b_{1}^{2}+\gamma c_{1}^{2}+\cdots+(\alpha+\beta+\gamma+\cdots)s^{2}\\ &-2s(\alpha a_{1}\cos\mathfrak{a}+\beta b_{1}\cos\mathfrak{b}+\gamma c_{1}\cos\mathfrak{c}+\cdots), \end{aligned}\right.\tag{14}\]
und mithin zufolge der Gleichung (12)
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = \alpha a_{1}^{2}+\beta b_{1}^{2}+\gamma c_{1}^{2}+\cdots+(\alpha+\beta+\gamma+\cdots)s^{2},\tag{15}\]
oder in abkürzenden Zeichen geschrieben,
\[\Sigma(\alpha a^{2}) = \Sigma(\alpha a_{1}^{2})+s^{2}\Sigma(\alpha).\tag{16}\]
Das heisst:

\(a\)) „\Sp{Ist in einer Ebene eine beliebige Anzahl von Puncten \(A\), \(B\), \(C\), \(\ldots\) mit den zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gegeben, und zieht man aus einem anderen beliebigen Puncte \(P\) (oder \(S\)) nach allen jenen Puncten Strahlen \(a\), \(b\), \(c\), \(\ldots\) (oder \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\)), multiplicirt die Quadrate dieser Strahlen mit den zugehörigen Coefficienten, so ist die Summe dieser Producte dann ein Minimum, wenn der gewählte Punct der Schwerpunct \(S\) der gegebenen Puncte ist. Ist der gewählte Punct aber irgend} \NFolio{S2}{107}\Sp{ein anderer \(P\), so ist die ihm entsprechende Summe \(\Sigma(\alpha a^{2})\) um das \((\alpha+\beta+\gamma\ldots)\)-fache Quadrat seines Abstandes \(s\) vom Schwerpuncte \(S\) grösser als jenes Minimum \(\Sigma(\alpha a_{1}^{2})\).}“

\(b\)) „\Sp{Soll die genannte Summe der Producte \(\Sigma(\alpha a^{2})\) constant, etwa gleich \(\Sigma\) sein, so dass}
\[\Sigma(\alpha a_{1}^{2})+s^{2}\Sigma(\alpha) = \Sigma,\]
\Sp{so ist der Ort des Punctes \(P\) eine Kreislinie, welche allemal \(S\) zum Mittelpuncte und \(s\) zum Radius hat.}“ Und umgekehrt: „\Sp{Puncten, welche gleichweit vom Schwerpuncte \(S\) abstehen, entsprechen gleiche Summen.}“ Und ferner: „\Sp{die Summe \(\Sigma\) und der Radius \(s\) ändern sich gleichzeitig und nehmen zugleich zu oder ab.}“

Hiernach hat der Punct \(S\) die dritte wesentliche Eigenschaft: dass er der \Sp{Punct kleinster Quadrate der Entfernungen} ist in Rücksicht der gegebenen Puncte und Coefficienten\Fn{Aus der obigen Gleichung (16) --- welche auf gleiche Weise stattfindet, die gegebenen Puncte \(A\), \(B\), \(C\), \(\ldots\) mögen in einer Ebene oder im Raume beliebig liegen --- folgen leicht noch einige andere Relationen; wie z. B. die nachstehenden: \NPar Lässt man den willkürlichen Punct \(P\) mit einem der gegebenen \(n\) Puncte \(A\), \(B\), \(C\), \(\ldots\), z. B. mit \(A\) zusammenfallen, so ist \[a = 0,\quad b = AB,\quad c = AC,\quad d = AD,\quad \ldots,\quad s = a_{1} = AS,\] und die obige Gleichung (16) wird für diesen Fall \[\beta(AB)^{2}+\gamma(AC)^{2}+\delta(AD)^{2}+\cdots = \Sigma(\alpha a_{1}^{2})+a_{1}^{2}\Sigma(\alpha).\tag{I}\] Für jeden der gegebenen \(n\) Puncte findet eine analoge Gleichung statt. Wird jede dieser Gleichungen mit dem dem jedesmaligen Puncte \(A\), \(B\), \(C\), \(\ldots\) zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) multiplicirt, und werden sodann alle Gleichungen addirt, so kommt \[\Sigma[\alpha\beta(AB)^{2}] = \Sigma(\alpha)\Sigma(\alpha a_{1}^{2}),\tag{II}\] d. h. „wird das Quadrat jeder der \(\frac{1}{2}n(n-1)\) Geraden, welche die gegebenen \(n\) Puncte paarweise verbinden, in die dem jedesmaligen Punctepaare zugehörigen Coefficienten multiplicirt, so ist die Summe aller dieser Producte \(\Sigma[\alpha\beta(AB)^{2}]\) gleich einem Producte, dessen einer Factor die Summe der Coefficienten \(\Sigma(\alpha)\) und der andere die Summe der Producte \(\Sigma(\alpha a_{1}^{2})\) aus den Quadraten der Abstände der gegebenen Puncte von ihrem Schwerpuncte \(S\) in die respectiven Coefficienten ist.“ \NPar Wird die Gleichung (II) mit der obigen (16) verbunden und die Grösse \(\Sigma(\alpha a_{1}^{2})\) fortgeschafft, so erhält man \[s\Sigma(\alpha) = \sqrt{\Sigma(\alpha)\Sigma(\alpha a^{2})-\Sigma[\alpha\beta(AB)^{2}]}.\tag{III}\] \NPar Diese Gleichung, durch \(\Sigma(\alpha)\) dividirt, giebt den Abstand \(s\) des willkürlichen Punctes \(P\) von dem Schwerpuncte \(S\); ein Ausdruck, welchen \Name{Lagrange} zuerst aufgestellt und auf eigenthümliche (doch nicht einfache) Art bewiesen hat (\emph{Mécanique analytique}, t. I, première partie, sect. III, no. 20). Denkt man sich nach den Richtungen der Strahlen \(a\), \(b\), \(c\), \(\ldots\) Kräfte \(\alpha a\), \(\beta b\), \(\gamma c\), \(\ldots\) wirkend, so giebt, wie leicht zu sehen, die vorstehende Gleichung (III) die Grösse der Resultante \(s\Sigma(\alpha)\), und zwar hat sie die Richtung des Strahles \(s\), so dass sie also jedesmal durch den Schwerpunct \(S\) geht. Demnach wird sowohl jener Abstand \(s\) als diese Resultante \(s\Sigma(\alpha)\) gefunden, sobald die Abstände der \(n\) Puncte \(A\), \(B\), \(C\), \(\ldots\) von einander und von dem Puncte \(P\), nebst den zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gegeben sind. \NPar Für jeden der \(n\) Puncte \(A\), \(B\), \(C\), \(\ldots\) findet eine Gleichung von der Form (I) statt. Werden diese \(n\) Gleichungen addirt, so erhält man \[\Sigma[(\alpha+\beta)(AB)^{2}] = n\Sigma(\alpha a_{1}^{2})+\Sigma(\alpha)\Sigma(a_{1}^{2});\tag{IV}\] d. h. „wird das Quadrat des Abstandes je zweier der gegebenen \(n\) Puncte \(A\), \(B\), \(C\), \(\ldots\) mit der Summe der den beiden Puncten zugehörigen Coefficienten multiplicirt, so ist die Summe der Producte \(\Sigma[(\alpha+\beta)(AB)^{2}]\) gleich der \(n\)-fachen Summe der Producte aus den Quadraten der Abstände (\(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\)) der gegebenen Puncte von ihrem Schwerpuncte \(S\) in die zugehörigen Coefficienten \(n\Sigma(\alpha a_{1}^{2})\), mehr dem Producte aus der Summe der Coefficienten in die Summe der letztgenannten Quadrate \(\Sigma(\alpha)\Sigma(a_{1}^{2})\).“ \NPar Aus (II) und (IV) die Grösse \(\Sigma(\alpha a_{1}^{2})\) eliminirt, giebt \[\Sigma(a_{1}^{2})(\Sigma(\alpha))^{2} = \Sigma(\alpha)\Sigma[(\alpha+\beta)(AB)^{2}]-n\Sigma[\alpha\beta(AB)^{2}],\tag{V}\] woraus z. B. die Summe der Quadrate \(\Sigma(a_{1}^{2})\) der Abstände des Schwerpunctes \(S\) von den \(n\) Puncten \(A\), \(B\), \(C\), \(\ldots\) gefunden wird, wenn diese Puncte nebst den zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gegeben sind. \NPar Für den besonderen Fall, wo die Coefficienten einander gleich sind, also \[\alpha = \beta = \gamma = \cdots = 1\] gesetzt werden kann, reduciren sich die Gleichungen (II), (IV) und (V) auf folgende: \[\Sigma(AB)^{2} = n\Sigma(a_{1}^{2}),\tag{VI}\] welche zeigt: „dass die \(n\)-fache Summe der Quadrate der Strahlen \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\), die den Schwerpunct \(S\) mit den gegebenen Puncten \(A\), \(B\), \(C\), \(\ldots\) verbinden, gleich ist der Summe der Quadrate der Abstände dieser letzteren Puncte von einander.“ --- Dieser Satz, auf regelmässige Vielecke angewendet, giebt unmittelbar einige bekannte Sätze. Analoge Sätze folgen aus ihm über regelmässige Polyëder. \NPar Unter derselben Beschränkung reducirt sich die Gleichung (III) auf folgende: \[(ns)^{2} = n\Sigma(a^{2})-\Sigma(AB)^{2}.\tag{VII}\]}.

\NFolio{S2}{108}\Head{\SecKey{II12-s8}§ 8.}
Zu der vorstehenden Reihe von Sätzen kann man auch durch eine andere elementare Entwickelung gelangen, welche sich auf einen ebenso einfachen Fundamentalsatz gründet als die vorige (\Go{or-II12-s1}{§ 1}). Die Sätze gehen dann in umgekehrter Ordnung aus einander hervor, so dass man zuerst auf die eben ausgesprochenen Resultate (\Go{or-II12-s7}{§ 7}) geführt wird und sofort aus diesen die ihnen im Obigen vorangehenden Sätze ableiten kann. Für Freunde einfacher geometrischer Betrachtungen möchte eine kurze Andeutung dieser anderen Entwickelungsart nicht uninteressant sein; deshalb Folgendes:

\Head{\SecKey{II12-s9}§ 9.}
\Sp{Fundamentalsatz.} „\Sp{Zieht man aus der Spitze \(P\) eines beliebigen Dreiecks \(APB\)} (Taf. VII \Go{or-fig-II12.3}{Fig. 3}) \Sp{nach irgend einem Puncte \(M\) der Grundlinie \(AB\) die Gerade \(PM\) gleich \(m\), bezeichnet die} \NFolio{S2}{109}\Sp{Abschnitte \(AM\) und \(BM\) der Grundlinie beziehlich durch \(b_{1}\) und \(a_{1}\) und die Schenkel \(AP\) und \(BP\) durch \(a\) und \(b\), so ist immer}
\[a_{1}a^{2}+b_{1}b^{2} = (a_{1}+b_{1})m^{2}+(a_{1}+b_{1})a_{1}b_{1}.\tag{17}\]

\Figs{\OneFig{II12.3}{3}}
Denn zufolge einer trigonometrischen Grundgleichung hat man, wenn \(\varphi\) den Winkel \(AMP\) bezeichnet
\[\cos\varphi = \frac{m^{2}+b_{1}^{2}-a^{2}}{2mb_{1}} = -\frac{m^{2}+a_{1}^{2}-b^{2}}{2ma_{1}},\tag{18}\]
woraus leicht jene Gleichung (17) folgt. Der Beweis kann übrigens auch geometrisch durch den sogenannten verallgemeinerten pythagoräischen Lehrsatz ebenso einfach geführt werden.

\Head{\SecKey{II12-s10}§ 10.}
Setzt man
\[a_{1}:b_{1} = \alpha:\beta,\tag{19}\]
wo \(\alpha\) und \(\beta\) beliebige gleichartige Grössen oder Zahlen sind, so lässt sich dadurch die obige Gleichung (17) in folgende verwandeln:
\[\alpha a^{2}+\beta b^{2} = (\alpha+\beta)m^{2}+(\alpha+\beta)a_{1}b_{1},\tag{20}\]
woraus man unter anderen nachstehende Sätze schliesst:

\(a\)) „\Sp{Sind in einer Ebene zwei feste Puncte \(A\) und \(B\) nebst zugehörigen Coefficienten \(\alpha\), \(\beta\) gegeben, und werden die Quadrate ihrer Abstände \(a\), \(b\) von einem beliebigen Puncte \(P\) mit den respectiven Coefficienten multiplicirt, so ist die Summe der Producte \(\alpha a^{2}+\beta b^{2}\) stets um die Constante \((\alpha+\beta)a_{1}b_{1}\) grösser als das Product \((\alpha+\beta)m^{2}\), dessen einer Factor die Summe \(\alpha+\beta\) der Coefficienten und der andere das Quadrat des Abstandes \(m\) des Punctes \(P\) von einem dritten, festen Puncte \(M\) ist. Dieser dritte bestimmte Punct \(M\) liegt auf der Geraden, welche \(A\) und \(B\) verbindet und theilt sie in Abschnitte, die sich umgekehrt verhalten wie die ihren Endpuncten zugehörigen Coefficienten}“ (19).

\(b\)) \Sp{Sind die Puncte \(A\) und \(B\) nebst den Coefficienten \(\alpha\) und \(\beta\) gegeben, und soll die Summe \(\alpha a^{2}+\beta b^{2}\) constant, etwa gleich \(K\) sein, so ist auch \(m\) constant und mithin der Ort des Punctes \(P\) eine Kreislinie, deren Mittelpunct \(M\) ist. Umgekehrt entsprechen Puncten \(P\), die gleich weit von \(M\) abstehen, gleiche Summen \(\alpha a^{2}+\beta b^{2}\). Auch nehmen diese Summe und der Radius \(m\) des Kreises gleichzeitig zu und ab, so dass also}

\(c\)) \Sp{Die Summe \(\alpha a^{2}+\beta b^{2}\) ein Minimum, gleich \(\alpha b_{1}^{2}+\beta a_{1}^{2}\) wird, wenn \(m\) gleich 0 ist, d. h. wenn der Punct \(P\) auf den festen Punct \(M\) fällt.}

\NFolio{S2}{110}\Head{\SecKey{II12-s11}§ 11.}
\(a\)) „\Sp{Ist in einer Ebene irgend eine Anzahl beliebiger Puncte \(A\), \(B\), \(C\), \(\ldots\) nebst zugehörigen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gegeben, so giebt es einen anderen bestimmten Punct \(S\) von der Beschaffenheit, dass, wenn man aus jedem beliebigen Puncte \(P\) Strahlen \(a\), \(b\), \(c\), \(\ldots\) \(s\) nach allen Puncten zieht, immer}
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = (\alpha+\beta+\gamma+\cdots)s^{2}+K\tag{21}\]
\Sp{ist, wo \(K\) eine constante, aber von den gegebenen Elementen abhängige Grösse bezeichnet.}“

Der Beweis dieses Satzes ist dem des entsprechenden Satzes in \Go{or-II12-s3}{§ 3} analog. Er beruht nämlich bloss auf wiederholter Anwendung des vorigen Satzes (\Go{or-II12-s10}{§ 10}). Denn, seien zunächst nur drei Puncte \(A\), \(B\), \(C\) gegeben, so hat man in Rücksicht der Puncte \(A\) und \(B\)
\[\alpha a^{2}+\beta b^{2} = (\alpha+\beta)m^{2}+(\alpha+\beta)a_{1}b_{1} = (\alpha+\beta)m^{2}+(\alpha+\beta)AM.BM,\]
und ferner in Rücksicht der Puncte \(M\) und \(C\), denen die Coefficienten \(\alpha+\beta\) und \(\gamma\) zugehören,
\[(\alpha+\beta)m^{2}+\gamma c^{2} = (\alpha+\beta+\gamma)n^{2}+(\alpha+\beta+\gamma)MN.CN;\]
woraus durch Verbindung beider Gleichungen folgt:
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2} = (\alpha+\beta+\gamma)n^{2}+(\alpha+\beta+\gamma)MN.CN+(\alpha+\beta)AM.BM,\]
was dem Satze gemäss ist, da die zwei letzten Glieder rechts constant sind. Der Punct \(N\) nämlich liegt auf der Geraden \(MC\) und theilt sie in Abschnitte \(MN\) und \(CN\), die sich verhalten wie \(\gamma\) zu \(\alpha+\beta\), gerade ebenso wie in \Go{or-II12-s3}{§ 3}; \(n\) ist der Strahl, der \(N\) mit dem beliebigen Puncte \(P\) verbindet.

Gleicherweise gelangt man zum Beweise des Satzes für vier, fünf, \(\ldots\) \(n\) Puncte.

Aus dem vorstehenden Satze ergeben sich ferner folgende Sätze:

\(b\)) „\Sp{Soll die Summe der Producte \(\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots\) constant, etwa gleich \(\Sigma\) sein, so dass}
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = \Sigma = (\alpha+\beta+\gamma+\cdots)s^{2}+K,\tag{22}\]
\Sp{so ist der Ort des Punctes \(P\) eine Kreislinie, welche stets den festen Punct \(S\) zum Mittelpuncte und \(s\) zum Radius hat. Die Summe \(\Sigma\) und der Radius \(s\) des Kreises nehmen gleichzeitig zu oder ab.}“ Daher folgt weiter:

\(c\)) „\Sp{Die Summe \(\Sigma\) wird ein Minimum, wenn \(s\) gleich 0, d. h. wenn \(P\) auf den bestimmten Punct \(S\) fällt. Also entspricht unter allen Puncten der Ebene dem Puncte \(S\) die kleinste Summe, und zwar ist in diesem Falle}
\[\Sigma = \alpha a_{1}^{2}+\beta b_{1}^{2}+\gamma c_{1}^{2}+\cdots = K,\tag{23}\] \NFolio{S2}{111}\Sp{wo \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) die Strahlen sind, welche \(S\) mit den gegebenen Puncten \(A\), \(B\), \(C\), \(\ldots\) verbinden} (\Go{or-II12-s6}{§ 6}), \Sp{und wodurch die Constante \(K\) auf eine zweite Art bestimmt wird.}“

\Head{\SecKey{II12-s12}§ 12.}
Wie man sieht, sind wir auf diesem zweiten Wege zu denselben Sätzen gelangt, welche sich in \Go{or-II12-s7}{§ 7} finden. Die diesen letzteren vorangehenden Sätze kann man nun, wie schon in \Go{or-II12-s8}{§ 8} erwähnt worden, umgekehrt aus den vorstehenden leicht erhalten.

Ferner lassen sich aus der gegenwärtigen Betrachtung unmittelbar eine grosse Reihe von Sätzen über die geradlinigen Vielecke und den Kreis entwickeln, welche von den früher erwähnten (\Go{or-II12-s4}{§ 4}) verschieden sind, ihnen jedoch zum Theil, als in gewissem Sinne entsprechend, an die Seite gesetzt werden können. Diese Sätze sind wegen ihrer Einfachheit und ihres innigen Zusammenhanges unter sich besonders geeignet, beim Unterrichte das Interesse der Schüler zu erwecken und dieselben zur Selbstthätigkeit anzuregen; wovon mich frühere Erfahrungen überzeugt haben. Ich werde dieselben an geeignetem Orte abhandeln; hier liegen sie ausser unserem eigentlichen Zwecke. Aber auch ein grosser Theil der in dieser Abhandlung enthaltenen Sätze lassen sich ohne Schwierigkeit dem Schulpensum einverleiben, und zwar um so leichter, wenn sie mit den hier übergegangenen Sätzen, so wie mit denjenigen, welche bei den nachfolgenden Betrachtungen, als von unserem nächsten Zwecke abliegend, unberücksichtigt bleiben müssen, im Zusammenhange vorgetragen werden.

\Head{\SecKey{II12-s13}§ 13.}
In Bezug auf die obigen Sätze (\Go{or-II12-s11}{§ 11} oder \Go{or-II12-s7}{7}) kann noch Folgendes bemerkt werden:

Sind die Summen der Producte \(\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots\) für zwei gegebene Puncte \(P\) und \(P_{1}\) bekannt, sind sie z. B. \(\Sigma\) und \(\Sigma_{1}\), so hat man vermöge Gl. (22) in \Go{or-II12-s11}{§ 11}
\[\Sigma-\Sigma_{1} = (\alpha+\beta+\gamma+\cdots)(s^{2}-s_{1}^{2}),\]
oder
\[s^{2}-s_{1}^{2} = \frac{\Sigma-\Sigma_{1}}{\alpha+\beta+\gamma+\cdots},\tag{24}\]
wo \(s\) und \(s_{1}\) die Strahlen sind, welche die gegebenen Puncte \(P\) und \(P_{1}\) mit dem Schwerpuncte \(S\) verbinden. Diese Strahlen \(s\) und \(s_{1}\) werden durch die Gleichung (24) nicht bestimmt. Sieht man sie aber als veränderlich an, als Strahlen, welche die Puncte \(P\) und \(P_{1}\) mit irgend einem Puncte \(S_{1}\) verbinden, so ist, da der Ausdruck rechts in Gl. (24) constant oder gegeben ist, der Ort des Punctes \(S_{1}\) eine leicht zu construirende Gerade, \NFolio{S2}{112}welche auf der Geraden \(PP_{1}\) senkrecht steht und durch den Schwerpunct \(S\) geht. Kennt man daher noch von einem dritten gegebenen Puncte \(P_{2}\) (welcher jedoch nicht in der Geraden \(PP_{1}\) liegen darf) die ihm entsprechende Summe \(\Sigma_{2}\), so ist der Schwerpunct \(S\) bestimmt und leicht zu finden. Nämlich er muss dann in noch zwei Geraden liegen, welche mittelst der Gleichungen
\[s^{2}-s_{2}^{2} = \frac{\Sigma-\Sigma_{2}}{\alpha+\beta+\gamma+\cdots} \text{ und } s_{1}^{2}-s_{2}^{2} = \frac{\Sigma_{1}-\Sigma_{2}}{\alpha+\beta+\gamma+\cdots}\]
gefunden werden. Der gemeinsame Durchschnitt dieser beiden Geraden mit der ersten (24) ist der verlangte Schwerpunct \(S\).

Ferner mag noch erwähnt werden, dass, wenn statt der Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), welche einem gegebenen Systeme von Puncten \(A\), \(B\), \(C\), \(\ldots\) angehören, andere genommen werden, \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\), die sich unter einander so verhalten wie jene ersten, der Schwerpunct \(S\) des Systems für beide Fälle derselbe ist. Denn alsdann lassen sich die neuen Coefficienten \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) immer durch \(x\alpha\), \(x\beta\), \(x\gamma\), \(\ldots\) ausdrücken, wo \(x\) irgend eine bestimmte Zahlengrösse bezeichnet.

\Head{\SecKey{II12-s14}\HeadMark{II12-h3500}{Von den Fusspuncten-Vielecken und Fusspuncten-Curven. A. Von den Fusspuncten-Vielecken. § 14}Von den Fusspuncten-Vielecken und Fusspuncten-Curven.\NL A. Von den Fusspuncten-Vielecken.\NL § 14.}
\Sp{Erklärung.} Fällt man auf alle Seiten eines gegebenen Vielecks \(\mathfrak{V}\) aus einem in seiner Ebene liegenden Puncte \(P\) Perpendikel und verbindet deren Fusspuncte der Reihe nach paarweise durch Gerade, so entsteht ein neues Vieleck \(V\), welches dem gegebenen eingeschrieben und mit demselben von gleicher Gattung ist. Dieses neue Vieleck \(V\) soll fortan „\Sp{Fusspuncten-Vieleck des Punctes \(P\) in Bezug auf das gegebene Vieleck \(\mathfrak{V}\)}“ heissen.

Jedem Puncte \(P\) in der Ebene des gegebenen Vielecks \(\mathfrak{V}\) entspricht also ein bestimmtes Fusspuncten-Vieleck \(V\), selbst in dem Falle, wo der Punct \(P\) mit einer Ecke des gegebenen Vielecks \(\mathfrak{V}\) zusammen, oder in eine Seite desselben fällt. Dabei kann unter besonderen Umständen das Fusspuncten-Vieleck in gewisse Grenzfälle übergehen.

\Head{\SecKey{II12-s15}§ 15.}
„\Sp{In der Ebene eines gegebenen Vielecks \(\mathfrak{V}\) ist der Ort aller Puncte \(P\), deren Fusspuncten-Vielecke \(V\) in Bezug auf \(\mathfrak{V}\) einen gleichen gegebenen Inhalt haben sollen, eine bestimmte Kreislinie, deren Radius mit diesem Inhalte sich gleichzeitig} \NFolio{S2}{113}\Sp{ändert, deren Mittelpunct aber stets ein und derselbe feste Punct \(S\) ist. Dieser Punct \(S\) ist nämlich der Schwerpunct der Ecken des gegebenen Vielecks \(\mathfrak{V}\), insofern jeder derselben der Sinus des doppelten Nebenwinkels von dem an ihr liegenden Winkel des gegebenen Vielecks \(\mathfrak{V}\) als Coefficient zugeordnet wird.}“

Es sei etwa \(ABCD\) (Taf. VII \Go{or-fig-II12.4}{Fig. 4}) das gegebene Vieleck \(\mathfrak{V}\), und aus einem beliebigen Puncte \(P\) seien auf die Seiten desselben die Perpendikel \(PA_{1}\), \(PB_{1}\), \(PC_{1}\), \(PD_{1}\) gefällt, so ist \(A_{1}B_{1}C_{1}D_{1}\) das dem Puncte \(P\) entsprechende veränderliche Fusspuncten-Vieleck \(V\). Bezeichnen wir ferner durch \(a\), \(b\), \(c\), \(d\) die veränderlichen Strahlen \(PA\), \(PB\), \(PC\), \(PD\), welche von dem Puncte \(P\) nach den Ecken des gegebenen Vielecks \(\mathfrak{V}\) gehen, und durch \(A\), \(B\), \(C\), \(D\) die Nebenwinkel der diesen Ecken anliegenden Winkel \(DAB\), \(ABC\), \(BCD\), \(CDA\), so hat man vermöge der constanten (und theils rechten) Winkel der Vierecke \(AD_{1}PA_{1}\), \(BA_{1}PB_{1}\), \(\ldots\) zwischen dem Inhalte dieser Vierecke und dem der entsprechenden Dreiecke \(D_{1}PA_{1}\), \(A_{1}PB_{1}\), \(\ldots\) folgende Gleichungen:
\[\left\{\begin{aligned} 2D_{1}PA_{1}-AD_{1}PA_{1} &= \frac{1}{4}a^{2}\sin 2A,\\ 2A_{1}PB_{1}-BA_{1}PB_{1} &= \frac{1}{4}b^{2}\sin 2B,\\ 2B_{1}PC_{1}-CB_{1}PC_{1} &= \frac{1}{4}c^{2}\sin 2C,\\ 2C_{1}PD_{1}-DC_{1}PD_{1} &= \frac{1}{4}d^{2}\sin 2D. \end{aligned}\right.\tag{25}\]

\Figs{\OneFig{II12.4}{4}}
Nun machen aber die in diesen Gleichungen enthaltenen Dreiecke zusammen das Vieleck \(A_{1}B_{1}C_{1}D_{1}\), und die vorkommenden Vierecke zusammen das Vieleck \(ABCD\) aus; also folgt durch Addition derselben:
\[2A_{1}B_{1}C_{1}D_{1}-ABCD = \frac{1}{4}(a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+d^{2}\sin 2D).\tag{26}\]

Es ist klar, dass man allemal eine ähnliche Gleichung erhält, so viele Seiten auch immer das gegebene Vieleck \(\mathfrak{V}\) haben mag. Daher ist allgemein, wenn \(\mathfrak{V}\) den Inhalt des gegebenen und \(V\) den Inhalt des Fusspuncten-Vielecks bezeichnet,
\[4(2V-\mathfrak{V}) = a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+\cdots = \Sigma(a^{2}\sin 2A).\tag{27}\]

Durch diese Gleichung wird die Richtigkeit des Satzes vollständig dargethan. Denn soll der Punct \(P\) so gewählt sein, dass der Inhalt \(V\) seines Fusspuncten-Vielecks eine gegebene constante Grösse sei, so ist auch die Differenz \((2V-\mathfrak{V})\) constant; und dann stimmt die Gleichung (27) ganz mit der früheren (Gl. (22) in \Go{or-II12-s11}{§ 11}, oder Gl. (16) in \Go{or-II12-s7}{§ 7}) überein, indem die bekannten Grössen \(\sin 2A\), \(\sin 2B\), \(\ldots\) die Stelle der früheren Coefficienten \(\alpha\), \(\beta\), \(\ldots\) vertreten. Deshalb muss auch im gegenwärtigen Falle der Ort des Punctes \(P\) eine Kreislinie sein, welche den im Satze beschriebenen Schwerpunct \(S\) zum Mittelpuncte hat.

\NFolio{S2}{114}\Head{\SecKey{II12-s16}§ 16.}
Um den aufgestellten Satz ausführlicher zu erörtern, werde die letzte Gleichung (27) nach dem Muster der Gleichung (16) in \Go{or-II12-s7}{§ 7} umgewandelt; dadurch erhält man
\[\left\{\begin{aligned} 4(2V-\mathfrak{V}) &= a_{1}^{2}\sin 2A+b_{1}^{2}\sin 2B+c_{1}^{2}\sin 2C+\cdots\\ &+s^{2}(\sin 2A+\sin 2B+\sin 2C+\cdots)\\ &= \Sigma(a_{1}^{2}\sin 2A)+s^{2}\Sigma(\sin 2A), \end{aligned}\right.\tag{28}\]
wo nämlich \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) und \(s\) die Strahlen sind, welche den beschriebenen Schwerpunct \(S\) mit den Ecken \(A\), \(B\), \(C\), \(\ldots\) und mit dem beliebigen Puncte \(P\) verbinden.

Bezeichnet man also mit \(v\) den Inhalt desjenigen Fusspuncten-Vielecks, welches dem Schwerpuncte \(S\) selbst entspricht, so ist für diesen Fall \(s\) gleich 0, und mithin
\[4(2v-\mathfrak{V}) = \Sigma(a_{1}^{2}\sin 2A).\tag{29}\]
Zieht man diese Gleichung von der vorhergehenden (28) ab, so erhält man
\[4(V-v) = \frac{1}{2}s^{2}\Sigma(\sin 2A).\tag{30}\]
Hieraus sieht man: „\Sp{dass die Inhalts-Zunahme des Fusspuncten-Vielecks \(V\) mit dem Quadrate des Abstandes \(s\) des zugehörigen Punctes \(P\) vom Schwerpuncte \(S\) in gleichem Verhältnisse wächst oder schwindet.}“ Ferner folgt daraus:

„\Sp{Dass im Allgemeinen unter allen Fusspuncten-Vielecken dasjenige \(v\), welches dem Schwerpuncte \(S\) entspricht, entweder ein Minimum oder ein Maximum des Inhalts hat, je nachdem beziehlich die constante Grösse \(\Sigma(\sin 2A)\) positiv oder negativ ist.}“

Ob aber diese Grösse \(\Sigma(\sin 2A)\) positiv oder negativ sei, hängt von folgenden Umständen ab. Nämlich: 1) sind die Winkel \(A\), \(B\), \(C\), \(\ldots\) alle spitz, so ist die Grösse offenbar positiv, und dann findet also für das Fusspuncten-Vieleck von \(S\) ein Minimum des Inhalts statt. 2) Sind dagegen unter den Winkeln \(A\), \(B\), \(C\), \(\ldots\) einige stumpf, so kann möglicherweise \(\Sigma(\sin 2A)\) negativ, also der Inhalt des Fusspuncten-Vielecks von \(S\) ein Maximum werden. Dieser Fall kann besonders eintreten, wenn das gegebene Vieleck \(\mathfrak{V}\) nicht convex ist; er kann aber auch bei convexen Vielecken stattfinden und tritt insbesondere beim Dreieck immer ein, (denn, wenn das gegebene Vieleck \(\mathfrak{V}\) ein Dreieck ist, so sind mindestens zwei von den drei Winkeln \(A\), \(B\), \(C\) stumpf, und man überzeugt sich leicht, dass dabei immer \(\Sigma(\sin 2A)\) negativ ausfällt).

Ist insbesondere \(\Sigma(\sin 2A)\) gleich 0, so findet weder ein Minimum noch ein Maximum statt, sondern in diesem Falle ist der Inhalt des Fusspuncten-Vielecks \(V\) für alle Puncte \(P\) constant.

\NFolio{S2}{115}\Head{\SecKey{II12-s17}§ 17.}
Für spätere Untersuchungen ist es zweckmässig, die Bedeutung des Ausdruckes
\[\frac{1}{2}s^{2}\Sigma(\sin 2A) = \frac{1}{2}s^{2}\sin 2A+\frac{1}{2}s^{2}\sin 2B+\frac{1}{2}s^{2}\sin 2C+\cdots,\tag{31}\]
welcher die vierfache Differenz zwischen den Inhalten der Fusspuncten-Vielecke eines beliebigen Punctes \(P\) und des Punctes \(S\) repräsentirt (30), näher anzugeben. Wir beschränken uns hierbei auf den bestimmten Fall, wo das gegebene Vieleck \(\mathfrak{V}\) convex ist, und wo überdies die Nebenwinkel \(A\), \(B\), \(C\), \(\ldots\) seiner sämmtlichen Winkel spitz, also \(\Sigma(\sin 2A)\) positiv ist. In diesem Falle ist bekanntlich die Summe der Nebenwinkel \(A\), \(B\), \(C\), \(\ldots\) gleich \(2\pi\), und daher
\[2A+2B+2C+2D+\cdots = 4\pi.\tag{32}\]
Wird bemerkt, dass \(\frac{1}{2}s^{2}\sin 2A\) der Flächen-Inhalt eines gleichschenkligen Dreiecks ist, dessen Schenkel gleich \(s\) sind, und dessen Winkel an der Spitze gleich \(2A\) ist, so folgt, dass die Grösse \(\frac{1}{2}s^{2}\Sigma(\sin 2A)\) in Gl. (31) als die Inhaltssumme von \(n\) gleichschenkligen Dreiecken anzusehen ist, deren Schenkel alle gleich \(s\), und deren Winkel an der Spitze beziehlich \(2A\), \(2B\), \(2C\), \(\ldots\) sind. Man denke sich ein Vieleck \(U\) von der Beschaffenheit, dass es einem Kreise vom Radius \(s\) eingeschrieben ist, in demselben zwei Umläufe macht\Fn{Leser, welche mit solchen Vielecken nicht vertraut sind, können sich einen Begriff davon machen, wenn sie z. B. in einem beliebigen Fünfecke im Kreise die fünf Diagonalen in einem Zuge ziehen; denn diese sind sofort die Seiten eines Fünfecks von zwei Umläufen.}, und dass die über seinen Seiten \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) stehenden Centriwinkel jenen Winkeln \(2A\), \(2B\), \(2C\), \(\ldots\) beziehlich gleich (und zusammen gleich \(4\pi\)) sind, so ist der Inhalt dieses Vielecks offenbar die Summe der genannten Dreiecke; denn jenes wird durch die nach seinen Ecken gehenden Radien in der That in diese zerlegt. Also ist
\[\frac{1}{2}s^{2}\Sigma(\sin 2A) = U,\tag{33}\]
und daher (30)
\[4(V-v) = U,\]
oder
\[V = v+\frac{1}{4}.U.\tag{34}\]
Somit hat man für den gegenwärtigen Fall folgenden Satz:

„\Sp{Ist in Rücksicht eines gegebenen Vielecks \(\mathfrak{V}\) der Inhalt des dem Schwerpuncte \(S\) entsprechenden Fusspuncten-Vielecks \(v\) bekannt, so kann der Inhalt jedes Fusspuncten-Vielecks \(V\), welches einem beliebigen, von \(S\) um die Entfernung \(s\) abstehenden Puncte \(P\) entspricht, dadurch gefunden werden, dass man zu jenem Inhalte \(v\) den vierten Theil des Inhalts eines anderen} \NFolio{S2}{116}\Sp{bestimmten Vielecks \(U\) addirt. Dieses andere Vieleck \(U\) ist einem Kreise vom Radius \(s\) eingeschrieben, macht in demselben zwei Umläufe, und über seinen Seiten stehen Centriwinkel, die den doppelten Nebenwinkeln der Winkel des gegebenen Vielecks \(\mathfrak{V}\) gleich sind.}“

\Head{\SecKey{II12-s18}§ 18.}
\Sp{Anmerkung.} Auch hier müssen zahlreiche specielle Sätze übergangen werden, welche sich unmittelbar aus dem Vorstehenden ableiten liessen. Nur folgende im Eingange erwähnte Sätze von \Name{Querret}, \Name{Sturm} und \Name{Lhuilier} über das beliebige Dreieck und das regelmässige Vieleck (\(n\)-Eck) mögen hier Platz finden.

1. Bei einem beliebigen Dreieck \(\mathfrak{V}\) (\(ABC\)) kann leicht direct nachgewiesen werden, dass der Mittelpunct des ihm umschriebenen Kreises zugleich der Schwerpunct \(S\) der Ecken ist, wenn diesen die Sinus der doppelten Nebenwinkel als Coefficienten zugeordnet sind. Dasselbe kann aber auch aus dem obigen Satze (\Go{or-II12-s17}{§ 17}) geschlossen werden. Denn fällt der Punct \(P\) mit einer der Ecken des Dreiecks zusammen, so wird der Inhalt des Fusspuncten-Dreiecks jedesmal gleich 0; daher liegen die drei Ecken in einem Ortskreise, dessen Mittelpunct der genannte Schwerpunct \(S\) sein muss. Ferner schliesst man hieraus den bekannten Satz: „dass, wenn aus irgend einem Puncte des dem Dreiecke umschriebenen Kreises Perpendikel auf die drei Seiten des Dreiecks gefällt werden, dann die Fusspuncte dieser Perpendikel allemal in einer Geraden liegen. Es muss nämlich wieder der Inhalt des Fusspuncten-Dreiecks gleich 0 sein.

2. Der citirte Satz über jedes regelmässige Vieleck \(\mathfrak{V}\) folgt gleichfalls sehr leicht. Nämlich einmal daraus, dass alle Winkel des Vielecks und also auch alle Coefficienten \(\sin 2A\), \(\sin 2B\), \(\sin 2C\), \(\ldots\) unter sich gleich sind, mithin der Mittelpunct des Vielecks zugleich der ihm zugehörige Schwerpunct \(S\) sein muss. Zweitens daraus, dass allen Ecken des Vielecks \(\mathfrak{V}\), wenn der Punct \(P\) der Reihe nach in sie verlegt wird, Fusspuncten-Vielecke \(V\) von gleichem Inhalte, und zwar congruente, entsprechen, so dass also der durch die Ecken gehende Kreis ein Ortskreis (für \(P\)) ist und als solcher den Schwerpunct \(S\) zum Mittelpuncte haben muss. Ebenso würden den Mitten der Seiten des gegebenen Vielecks \(\mathfrak{V}\) congruente Fusspuncten-Vielecke \(V\) entsprechen, was zu ähnlichen Schlüssen berechtigte.

\Head{\SecKey{II12-s19}§ 19.}
Kennt man in Bezug auf ein gegebenes Vieleck \(\mathfrak{V}\) die Inhalte der Fusspuncten-Vielecke \(V\), \(V_{1}\), \(V_{2}\) irgend dreier gegebenen Puncte \(P\), \(P_{1}\), \(P_{2}\) und bezeichnet man durch \(s\), \(s_{1}\), \(s_{2}\) die Abstände dieser Puncte vom Schwerpuncte \NFolio{S2}{117}\(S\), so hat man folgende Gleichungen (\Go{or-II12-s17}{§ 17} und \Go{or-II12-s13}{§ 13}):
\[\left\{\begin{aligned} V-V_{1} &= \frac{1}{8}(s^{2}-s_{1}^{2})\Sigma(\sin 2A),\\ V-V_{2} &= \frac{1}{8}(s^{2}-s_{2}^{2})\Sigma(\sin 2A),\\ V_{1}-V_{2} &= \frac{1}{8}(s_{1}^{2}-s_{2}^{2})\Sigma(\sin 2A). \end{aligned}\right.\tag{35}\]
Sieht man \(s\), \(s_{1}\), \(s_{2}\) als veränderlich an, dagegen \(V\), \(V_{1}\), \(V_{2}\) und \(\Sigma(\sin 2A)\) als constant oder die Puncte \(P\), \(P_{1}\), \(P_{2}\) als fest, so werden durch diese Gleichungen drei Gerade \(X_{2}\), \(X_{1}\), \(X\) bestimmt, welche auf den Seiten des Dreiecks \(PP_{1}P_{2}\) senkrecht stehen und sich im Schwerpuncte \(S\) gegenseitig schneiden (\Go{or-II12-s13}{§ 13}). Durch je zwei derselben wird also im Allgemeinen der Schwerpunct \(S\) gefunden.

\Head{\SecKey{II12-s20}\HeadMark{II12-h3524}{B. Von den Fusspuncten-Curven. § 20}B. Von den Fusspuncten-Curven.\NL § 20.}
Das der vorigen Betrachtung zu Grunde liegende Vieleck \(\mathfrak{V}\) kann man in der Vorstellung sich so verändern lassen, dass es immer mehr sich irgend einer Curve nähert und endlich in diese übergeht. Lässt man nämlich die Seitenzahl des Vielecks immer mehr zunehmen, jede einzelne Seite aber zugleich schwinden, so nähert sich das Vieleck, wenn die Seitenzahl sehr gross und jede Seite sehr klein geworden ist, offenbar irgend einer Curve; und wird die Seitenzahl unendlich gross und jede Seite unendlich klein (wie man zu sagen pflegt), so kann schlechthin das Vieleck als eine Curve angesehen werden. Ebenso kann man umgekehrt jede gegebene Curve \(\mathfrak{V}\) als ein Vieleck von unendlich vielen Seiten betrachten, die alle unendlich klein sind. Dabei ist klar, dass die verlängerten Seiten des Vielecks in die Tangenten der Curve übergehen, und dass die oben betrachteten Nebenwinkel \(A\), \(B\), \(C\), \(\ldots\) bei der Curve unendlich klein werden, indem sie nämlich hier die äusseren Winkel sind, unter welchen sich die zunächst auf einander folgenden Tangenten der Curve gegenseitig schneiden, oder, wenn man sich kurz fassen will, als die Winkel angesehen werden können, welche die einzelnen Tangenten in ihren Berührungspuncten mit der Curve selbst bilden. Ferner ist klar, dass beim Uebergang des Vielecks \(\mathfrak{V}\) in eine Curve, auch das irgend einem Puncte \(P\) zugehörige Fusspuncten-Vieleck \(V\) in eine Curve übergeht, welche daher gleicherweise: „\Sp{Fusspuncten-Curve des Punctes \(P\) in Bezug auf die gegebene Curve \(\mathfrak{V}\)}“ heissen soll. Sie ist nämlich der Ort der Fusspuncte aller aus dem Puncte \(P\) auf die Tangenten der Curve \(\mathfrak{V}\) gefällten Perpendikel. Dass diese Fusspuncte in der That eine continuirliche Curve bilden, erhellt auch unmittelbar aus der Anschauung. Denn wenn ein rechter Winkel sich so bewegt, dass, während der eine Schenkel als Tangente an der Curve \(\mathfrak{V}\) fortschreitet, der andere beständig durch den festen \NFolio{S2}{118}Punct \(P\) geht, so beschreibt sein Scheitel eine Curve, nämlich die genannte Fusspuncten-Curve \(V\).

Da auf diese Weise die Vielecke \(\mathfrak{V}\) und \(V\) in die Curven \(\mathfrak{V}\) und \(V\) übergehen, so müssen nothwendig die oben über jene aufgestellten Sätze auch für diese ihre Gültigkeit behalten. Daher kann z. B. unmittelbar geschlossen werden: \(a\)) dass es für jede geschlossene und convexe Curve \(\mathfrak{V}\) einen Punct \(S\) geben muss, dessen Fusspuncten-Curve \(v\) in Bezug auf jene unter allen den kleinsten Inhalt hat, und dass allen um einen gleichen Abstand \(s\) von \(S\) entfernten Puncten \(P\) Fusspuncten-Curven \(V\) von gleichem Inhalt entsprechen, und auch umgekehrt; \(b\)) dass unter den genannten Grössen (\(\mathfrak{V}\), \(v\), \(s\), \(V\) etc.) auch die obigen Gleichungen (\Go{or-II12-s16}{§ 16} und \Go{or-II12-s17}{§ 17}) bestehen; \(c\)) dass ferner, wenn die gegebene Curve \(\mathfrak{V}\) einen Mittelpunct besitzt, derselbe auch zugleich jener eigenthümliche Punct \(S\) sein muss (\Go{or-II12-s18}{§ 18}, \Go{or-II12-s2}{2}) u. s. w.

Aus diesen angedeuteten Sätzen liessen sich nun z. B. in Bezug auf den Kreis und die Ellipse unmittelbar eine Reihe von Sätzen ableiten. Denn da man in Bezug auf den Kreis die Fusspuncten-Curve \(v\) seines Mittelpunctes \(S\), und bei der Ellipse die Fusspuncten-Curve \(V\) ihres Brennpunctes \(P\), so wie dessen Abstand \(s\) vom Mittelpunct \(S\) kennt, so kann für beide leicht der Inhalt der Fusspuncten-Curve jedes beliebigen Punctes \(P\) gefunden werden. Auf diese Sätze werden wir später zurückkommen. Zunächst aber ist die Eigenschaft des Punctes \(S\) bei allgemeinen Curven bestimmter anzugeben und dessen Beziehung zu der Curve selbst genauer zu erforschen.

\Head{\SecKey{II12-s21}§ 21.}
Da die Bestimmung des Punctes \(S\) beim Vielecke \(\mathfrak{V}\) von den Sinus der doppelten Nebenwinkel \(2A\), \(2B\), \(2C\), \(\ldots\) abhängt, diese Winkel aber bei der Curve \(\mathfrak{V}\) unendlich klein, ihre Sinus mithin unbrauchbar werden, so kommt es darauf an, zu erforschen, welche andere bestimmte Grössen an die Stelle dieser Sinus treten können.

Zu diesem Zwecke nehmen wir das ursprüngliche Vieleck \(\mathfrak{V}\) gleichseitig an, was unbeschadet der Allgemeinheit der daraus zu folgernden Resultate geschehen darf. Es sei also z. B. \(ZABCD\ldots\) (Taf. VII \Go{or-fig-II12.5}{Fig. 5}) ein Theil eines beliebigen gleichseitigen, convexen Vielecks \(\mathfrak{V}\). In den Mitten \(A_{1}\), \(B_{1}\), \(C_{1}\), \(D_{1}\), \(\ldots\) der Seiten errichte man auf diesen die Perpendikel \(A_{1}R\), \(B_{1}RS\), \(C_{1}ST\), \(\ldots\), nehme jedes davon bis zu dem Puncte \(R\), \(S\), \(T\), \(\ldots\), wo es von dem nachfolgenden geschnitten wird, und setze die Abschnitte
\[A_{1}R = \alpha_{1},\quad B_{1}S = \beta_{1},\quad C_{1}T = \gamma_{1},\quad \ldots;\]
ferner ziehe man die Strahlen
\[AR = \alpha,\quad BS = \beta,\quad CT = \gamma,\quad \ldots\] \NFolio{S2}{119}und bezeichne durch \(h\) die halbe Seite des Vielecks, so dass
\[h = AA_{1} = AB_{1} = BC_{1} = \cdots,\]
so hat man z. B. vermöge des Vierecks \(AA_{1}RB_{1}\), in welchem \(RA_{1}\) gleich \(RB_{1}\) gleich \(\alpha_{1}\) und die Winkel bei \(A_{1}\) und \(B_{1}\) rechte sind, folgende Gleichung:
\[\sin(2A) = 4\frac{h\alpha_{1}(\alpha_{1}^{2}-h^{2})}{\alpha^{4}} = 4\frac{h}{\alpha}\left(\frac{\alpha_{1}^{3}}{\alpha^{3}}-\frac{h^{2}\alpha_{1}}{\alpha^{3}}\right).\tag{36}\]
Ebenso ist
\[\begin{aligned} \sin 2B &= 4\frac{h}{\beta}\left(\frac{\beta_{1}^{3}}{\beta^{3}}-\frac{h^{2}\beta_{1}}{\beta^{3}}\right),\\ \sin 2C &= 4\frac{h}{\gamma}\left(\frac{\gamma_{1}^{3}}{\gamma^{3}}-\frac{h^{2}\gamma_{1}}{\gamma^{3}}\right),\\ &\ldots \end{aligned}\]
und daher ist z. B.
\[\frac{\sin(2A)}{\sin(2C)} = \frac{\gamma}{\alpha}\left(\frac{\alpha_{1}^{3}}{\alpha^{3}}-\frac{h^{2}\alpha_{1}}{\alpha^{3}}\right):\left(\frac{\gamma_{1}^{3}}{\gamma^{3}}-\frac{h^{2}\gamma_{1}}{\gamma^{3}}\right).\tag{37}\]

\Figs{\OneFig{II12.5}{5}}
Es kommt nun darauf an, den Werth dieses Verhältnisses (37) für den Fall zu bestimmen, wo das Vieleck \(\mathfrak{V}\) in eine Curve übergegangen ist. Da, um zu diesem Falle zu gelangen, die halbe Seite \(h\) immer kleiner und zuletzt unendlich klein werden muss, so nähern sich \(\alpha_{1}\) und \(\alpha\), \(\gamma_{1}\) und \(\gamma\) immer mehr der Gleichheit, bis zuletzt schlechterdings \(\alpha_{1}\) gleich \(\alpha\) und \(\gamma_{1}\) gleich \(\gamma\) zu setzen ist. Dann wird aber zugleich
\[\alpha_{1}^{3}:\alpha^{3} = 1,\quad \gamma_{1}^{3}:\gamma^{3} = 1\]
und, weil \(h\) gegen \(\alpha\) und \(\gamma\) unendlich klein ist,
\[\frac{h^{2}\alpha_{1}}{\alpha^{3}} = 0 \text{ und } \frac{h^{2}\gamma_{1}}{\gamma^{3}} = 0.\]
Demnach hat man als Grenzwerth des Verhältnisses (37), oder für die Curve \(\mathfrak{V}\):
\[\sin(2A):\sin(2C) = \gamma:\alpha = \frac{1}{\alpha}:\frac{1}{\gamma}.\tag{38}\]

In diesem Falle aber sind die Strahlen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) die Krümmungsradien der Curve \(\mathfrak{V}\) in den Puncten \(A\), \(B\), \(C\), \(\ldots\), was aus der Construction erhellt. Denn es ist z. B. \(R\) der Mittelpunct und \(\alpha\) der Radius eines Kreises, der durch drei auf einander folgende Ecken \(Z\), \(A\), \(B\) des Vielecks \(\mathfrak{V}\) geht, und welcher beim Uebergang des Vielecks in die Curve zum Krümmungskreise dieser letzteren im Puncte \(A\) wird. Somit sind wir zu folgendem Resultate gelangt (38):

„\Sp{Die Sinus der doppelten Winkel \(2A\), \(2B\), \(2C\), \(\ldots\), welche die Tangenten einer Curve \(\mathfrak{V}\) in ihren Berührungspuncten mit der Curve selbst bilden (oder unter welchen sich die auf einander \NFolio{S2}{120}folgenden Tangenten schneiden), verhalten sich umgekehrt wie die Krümmungsradien \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), oder direct wie die Krümmungen der Curve in den betreffenden Berührungspuncten.}“

Dieses Resultat kann auch aus folgender Betrachtung abgeleitet werden. Da der durch \(A\) bezeichnete Winkel (Nebenwinkel von \(ZAB\)) dem Winkel \(A_{1}RB_{1}\) gleich und dieser durch den Strahl \(RA\) gleich \(\alpha\) gehälftet ist, so hat man
\[\sin A = 2\sin(\frac{1}{2}A).\cos(\frac{1}{2}A) = 2\frac{h\alpha_{1}}{\alpha^{2}},\]
und ebenso
\[\sin B = 2\frac{h\beta_{1}}{\beta^{2}},\quad \sin C = 2\frac{h\gamma_{1}}{\gamma^{2}},\quad \ldots.\]
Daher ist z. B.
\[\frac{\sin A}{\sin C} = \frac{\gamma}{\alpha}\cdot\frac{\alpha_{1}\gamma}{\alpha\gamma_{1}},\]
und für den Fall, wo das Vieleck in eine Curve übergeht, also \(\alpha_{1}\) gleich \(\alpha\) und \(\gamma_{1}\) gleich \(\gamma\) wird, erhält man
\[\sin A:\sin C = \gamma:\alpha = \frac{1}{\alpha}:\frac{1}{\gamma}.\tag{39}\]
Hiermit sind wir zu dem zweiten Resultate gelangt: „\Sp{dass auch die Sinus der einfachen Winkel, welche die Tangenten in ihren Berührungspuncten mit der Curve \(\mathfrak{V}\) bilden, sich verhalten wie die diesen Puncten zugehörigen Krümmungen der Curve.}“

Dieses Resultat steht mit dem vorigen (38) nicht im Widerspruche; vielmehr wird das eine durch das andere bestätigt. Denn weil
\[\sin(2A):\sin(2C) = \sin A\cos A:\sin C\cos C,\]
für sehr kleine oder unendlich kleine Winkel \(A\) und \(C\) aber schlechthin gesetzt werden darf
\[\cos A:\cos C = 1,\]
so ist (für die Curve \(\mathfrak{V}\))
\[\sin(2A):\sin(2C) = \sin A:\sin C;\tag{40}\]
woraus das Gesagte folgt. Endlich mag noch behufs späterer Betrachtungen bemerkt werden, dass sehr kleine Winkel (in Bogen oder Zahlen ausgedrückt) sich verhalten wie ihre Sinus, so dass also
\[\sin A:\sin C = A:C = \frac{1}{\alpha}:\frac{1}{\gamma},\tag{41}\]
wonach drittens: „\Sp{auch die Winkel, welche die Tangenten an die Curve \(\mathfrak{V}\) mit ihr bilden, sich wie die den Berührungspuncten zugehörigen Krümmungen der Curve verhalten.}“

\NFolio{S2}{121}\Head{\SecKey{II12-s22}§ 22.}
Durch das obige Resultat sind wir nunmehr in den Stand gesetzt, bei jeder Curve \(\mathfrak{V}\) den Punct \(S\) vermittelst gewisser anschaulichen und endlichen Grössen zu bestimmen. Nämlich es können zur Bestimmung von \(S\) statt der unendlich kleinen Coefficienten \(\sin 2A\), \(\sin 2B\), \(\sin 2C\), \(\ldots\) die ihnen proportionalen umgekehrten Werthe
\[\frac{1}{\alpha},\quad \frac{1}{\beta},\quad \frac{1}{\gamma},\quad \ldots\]
der respectiven Krümmungshalbmesser \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) der Curve \(\mathfrak{V}\) genommen werden. Hiernach steht der bestimmte Punct \(S\) in folgender Beziehung zu der Curve \(\mathfrak{V}\). „\Sp{Er ist ihr Schwerpunct, wenn sie in unendlich kleine gleiche Elemente getheilt und in den Theilungspuncten mit Gewichten belastet gedacht wird, welche sich umgekehrt verhalten wie die zugehörigen Krümmungshalbmesser, oder direct wie die zugehörigen Krümmungen.}“ Aus diesem Grunde soll der Punct \(S\) künftig „\Sp{Krümmungs-Schwerpunct}“ der Curve \(\mathfrak{V}\) genannt werden.

Es wird hiermit wiederum augenscheinlich (\Go{or-II12-s20}{§ 20}), dass, wenn die Curve \(\mathfrak{V}\) einen Mittelpunct hat, dann ihr Krümmungs-Schwerpunct \(S\) mit diesem zusammenfallen muss.

\Head{\SecKey{II12-s23}§ 23.}
Dass die früher über das Vieleck \(\mathfrak{V}\) aufgestellten Gleichungen und Sätze auch für den Grenzfall, wo dasselbe in eine Curve \(\mathfrak{V}\) übergeht, noch gültig sein müssen, ist einleuchtend und früher schon erwähnt worden (\Go{or-II12-s20}{§ 20}). Daher hat man auch für die Curve, in den nämlichen Zeichen und im nämlichen Sinne verstanden, unmittelbar, den Gleichungen (27), (28) und (34) entsprechend, folgende Gleichungen
\[4(2V-\mathfrak{V}) = \Sigma(a^{2}\sin 2A),\tag{42}\]
\[4(2V-\mathfrak{V}) = \Sigma(a_{1}^{2}\sin 2A)+s^{2}\Sigma(\sin 2A),\tag{43}\]
\[4(V-v) = \frac{1}{2}s^{2}\Sigma(\sin 2A) = U.\tag{44}\]
Diese Gleichungen, in Worten ausgesprochen, enthalten zunächst folgende Sätze:

\(a\)) „\Sp{Soll in Rücksicht einer gegebenen geschlossenen und überall convexen Curve \(\mathfrak{V}\) der Inhalt der irgend einem veränderlichen Puncte \(P\) entsprechenden Fusspuncten-Curve \(V\) constant bleiben, so ist der Ort des Punctes \(P\) eine bestimmte Kreislinie, deren Radius \(s\) mit jenem Inhalte \(V\) zugleich grösser oder kleiner wird, deren Mittelpunct aber immer ein und derselbe feste Punct, nämlich der Krümmungs-Schwerpunct \(S\) der gegebenen Curve \(\mathfrak{V}\) ist.}“ Und umgekehrt: „\Sp{Beschreibt man aus} \NFolio{S2}{122}\Sp{dem Krümmungs-Schwerpuncte \(S\) der gegebenen Curve \(\mathfrak{V}\) irgend einen Kreis, so entsprechen allen auf dieser Kreislinie liegenden Puncten \(P\) Fusspuncten-Curven \(V\) von gleichem Inhalte.}“

\(b\)) „\Sp{Unter allen Fusspuncten-Curven \(V\) einer gegebenen geschlossenen und überall convexen Curve \(\mathfrak{V}\) hat diejenige den kleinsten Inhalt \(v\), welche dem Krümmungs-Schwerpuncte \(S\) der Curve \(\mathfrak{V}\) entspricht.}“

Um die Inhalts-Zunahme genauer angeben zu können, welche die einem Puncte \(P\) entsprechende Fusspuncten-Curve \(V\) erfährt, wenn er sich vom Krümmungs-Schwerpuncte \(S\) entfernt, muss die Grösse \(\frac{1}{2}s^{2}\Sigma(\sin 2A)\) oder das Vieleck \(U\) näher bestimmt werden. Da dieses Vieleck \(U\) nach dem Früheren (\Go{or-II12-s17}{§ 17}) einem Kreise eingeschrieben ist, der \(s\) zum Radius hat, da es in demselben zwei Umläufe macht, und da die Centriwinkel \(2A\), \(2B\), \(2C\), \(\ldots\), welche seinen Seiten \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) gegenüberstehen, in dem gegenwärtigen Falle (für die Curve \(\mathfrak{V}\)) alle unendlich klein sind, so folgt, dass in diesem Falle auch die Seiten \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) alle unendlich klein sind, und dass daher der Umfang des Vielecks mit demjenigen des Kreises zusammenfällt, aber diesen zweimal umfasst. Somit besteht auch der Inhalt des Vielecks \(U\) aus der zweifachen Kreisfläche, oder es ist
\[U = \frac{1}{2}s^{2}\Sigma(\sin 2A) = 2\pi s^{2} \text{ und } \Sigma(\sin 2A) = 4\pi;\tag{45}\]
daher hat man statt der Gleichungen (43) und (44) folgende:
\[4(2V-\mathfrak{V}) = \Sigma(a_{1}^{2}\sin 2A)+4\pi s^{2},\tag{46}\]
\[V = v+\frac{1}{2}\pi s^{2}.\tag{47}\]
Aus dieser letzten Gleichung (47) schliesst man folgende Sätze:

\(c\)) „\Sp{In Rücksicht der gegebenen geschlossenen und convexen Curve \(\mathfrak{V}\) ist der Inhalt \(V\) der Fusspuncten-Curve eines beliebigen Punctes \(P\) immer so gross wie der Inhalt \(v\) der dem Krümmungs-Schwerpuncte \(S\) entsprechenden Fusspuncten-Curve, vermehrt um die halbe Kreisfläche, welche den Abstand \(PS\) gleich \(s\) beider Puncte \(P\) und \(S\) von einander zum Radius hat.}“

Kennt man also in Bezug auf die gegebene Curve \(\mathfrak{V}\) den Inhalt \(v\) der Fusspuncten-Curve, welche dem Krümmungs-Schwerpuncte \(S\) entspricht, so kann sogleich der Inhalt \(V\) der Fusspuncten-Curve jedes anderen beliebigen Punctes \(P\) gefunden werden, insofern nur dessen Abstand \(s\) vom Schwerpuncte \(S\) bekannt ist. Und umgekehrt: kennt man in Bezug auf eine Curve \(\mathfrak{V}\) und für irgend einen Punct \(P\) die Grössen \(V\) und \(s\), so wird dadurch augenblicklich auch \(v\), und somit dann auch der Inhalt der Fusspuncten-Curve für jeden anderen Punct gefunden, wofern sein Abstand von \(S\) gegeben ist.

\(d\)) „\Sp{Kennt man in Rücksicht einer gegebenen Curve \(\mathfrak{V}\) die Inhalte \(V\), \(V_{1}\), \(V_{2}\) der Fusspuncten-Curven irgend dreier gegebenen \NFolio{S2}{123}Puncte \(P\), \(P_{1}\), \(P_{2}\), die nicht in einer Geraden liegen, so ist dadurch der Krümmungs-Schwerpunct \(S\) der gegebenen Curve \(\mathfrak{V}\), sowie der Inhalt \(v\) seiner Fusspuncten-Curve bestimmt und leicht zu finden.}“

Denn zu diesem Behufe hat man nach \Go{or-II12-s19}{§ 19} und nach Gl. (47) folgende drei Gleichungen:
\[\left\{\begin{aligned} V-V_{1} &= \frac{1}{2}\pi(s^{2}-s_{1}^{2}),\\ V-V_{2} &= \frac{1}{2}\pi(s^{2}-s_{2}^{2}),\\ V_{1}-V_{2} &= \frac{1}{2}\pi(s_{1}^{2}-s_{2}^{2}), \end{aligned}\right.\tag{48}\]
wodurch drei Gerade \(X_{2}\), \(X_{1}\), \(X\) bestimmt werden, deren gemeinschaftlicher Durchschnitt der gesuchte Krümmungs-Schwerpunct \(S\) ist.

\Head{\SecKey{II12-s24}\HeadMark{II12-h3548}{§ 24. Besondere Fälle}§ 24.\NL Besondere Fälle.}
Ist insbesondere die gegebene Curve ein Kreis oder eine Ellipse, so lässt sich in Folge der vorstehenden Sätze leicht der Inhalt \(V\) der Fusspuncten-Curve jedes beliebigen Punctes \(P\) angeben. Nämlich, wie folgt:

\Head{\HeadMark{II12-h3550}{A. Wenn die gegebene Curve V ein Kreis ist}A. Wenn die gegebene Curve \(\mathfrak{V}\) ein Kreis ist.}
Es ist klar und bereits oben erwähnt worden (\Go{or-II12-s22}{§ 22}), dass der Krümmungs-Schwerpunct \(S\) des Kreises mit seinem Mittelpuncte zusammenfällt. Daher fällt auch die Fusspuncten-Curve des Punctes \(S\) mit dem Kreise selbst zusammen, und ihr Inhalt ist gleich der Kreisfläche. Wird also der Radius des gegebenen Kreises \(\mathfrak{V}\) mit \(r\) bezeichnet, so hat man
\[v = \pi r^{2}\tag{49}\]
und weiter nach Gl. (47)
\[V = \pi r^{2}+\frac{1}{2}\pi s^{2},\tag{50}\]
d. h. „\Sp{der Inhalt der Fusspuncten-Curve \(V\) irgend eines Punctes \(P\) in Bezug auf den gegebenen Kreis \(\mathfrak{V}\) ist gleich der Summe dieser Kreisfläche und der halben Kreisfläche \(\frac{1}{2}\pi s^{2}\), welche den Abstand \(s\) des Punctes \(P\) vom Mittelpuncte \(S\) des gegebenen Kreises zum Radius hat.}“

Ueber die Form und sonstigen Eigenschaften dieser Fusspuncten-Curve \(V\) mag Folgendes angegeben werden, was leicht wahrzunehmen ist.

Die Curve \(V\) berührt den Kreis \(\mathfrak{V}\) in den beiden Endpuncten des durch \(P\) gehenden Durchmessers, welchen sie zur Symmetralaxe hat, liegt sonst ganz ausserhalb \(\mathfrak{V}\), ist auf einen endlichen Raum beschränkt und kehrt in sich zurück. Sie ist vom vierten Grade, und \(P\) ist ein singulärer Punct derselben, nämlich \(\alpha\)) ein reeller oder \(\beta\)) ein imaginärer Doppelpunct, je nachdem beziehlich \(P\) ausserhalb oder innerhalb des Kreises \(\mathfrak{V}\) liegt, \NFolio{S2}{124}oder endlich \(\gamma\)) ein Rückkehrpunct, wenn \(P\) auf der Kreislinie \(\mathfrak{V}\) selbst liegt. Im Falle \(\alpha\)) schneidet sich die Curve in \(P\), und die beiden Tangenten, die von \(P\) aus an den Kreis \(\mathfrak{V}\) gelegt werden können, sind die Normalen der Curve \(V\) im Puncte \(P\), so dass sie den Winkel bestimmen, unter welchem die Curve sich in \(P\) schneidet. Ist \(s^{2}\) gleich \(2r^{2}\), so ist dieser Winkel ein rechter. Die Curve bildet ferner zwei Blätter oder Schleifen, von denen die eine die andere nebst dem Kreise \(\mathfrak{V}\) umschliesst. Der Inhalt der Curve besteht aus demjenigen beider Schleifen, so dass also der von der kleineren Schleife eingeschlossene Raum hierbei zweimal in Betracht kommt. Ist \(s^{2}\) gleich \(2r^{2}\), so ist der Inhalt der Curve gleich \(2\pi r^{2}\).

In Rücksicht aller drei Fälle sind die verschiedenen Curven \(V\), wie sich später zeigen wird (\Go{or-II12-s36}{§ 36}), identisch mit den verschiedenen Epicykloïden, welche entstehen, wenn ein Kreis vom Radius \(\frac{1}{2}r\) auf einem ihm gleichen Kreise rollt. So ist namentlich im Falle \(\gamma\)), wo \(P\) in der Kreislinie liegt, d. h. wo \(s\) gleich \(r\) ist, die Curve \(V\) die sogenannte \Sp{Cardioïde}, und ihr Inhalt ist
\[V = \frac{3}{2}\pi r^{2} = 6\pi(\frac{1}{2}r)^{2}\tag{51}\]
d. h. „\Sp{anderthalbmal so gross als die gegebene Kreisfläche \(\mathfrak{V}\),}“ oder sechsmal so gross als die Kreisfläche, deren Radius gleich \(\frac{1}{2}r\) ist, was mit dem bekannten Ausdrucke für die Cardioïde übereinstimmt. Von den beiden mondförmigen Räumen, welche in diesem Falle zwischen den Umfängen \(\mathfrak{V}\) und \(V\) liegen, ist jeder gleich \(\frac{1}{4}\pi r^{2}\), d. i. ein Viertheil der Kreisfläche \(\mathfrak{V}\). Ebenso kommen im Falle \(\beta\)) zwischen \(\mathfrak{V}\) und \(V\) zwei mondförmige Räume vor, von denen jeder gleich \(\frac{1}{4}\pi s^{2}\) ist.

\Head{\HeadMark{II12-h3555}{B. Wenn die gegebene Curve V eine Ellipse ist}B. Wenn die gegebene Curve \(\mathfrak{V}\) eine Ellipse ist.}
Auch bei der Ellipse fällt offenbar der Krümmungs-Schwerpunct \(S\) mit dem Mittelpuncte zusammen. Es seien also \(a\) und \(b\) die halben Axen der Ellipse, \(s_{1}\) der Abstand ihres Brennpunctes \(P_{1}\) vom Mittelpuncte \(S\), und \(V_{1}\) der Inhalt der Fusspuncten-Curve des einen oder des anderen Brennpunctes \(P_{1}\), welche bekanntlich ein Kreis ist, der die grosse Axe gleich \(2a\) zum Durchmesser hat, so ist also
\[V_{1} = \pi a^{2};\tag{52}\]
und hieraus wird zunächst geschlossen (\Go{or-II12-s23}{§ 23}):

„\Sp{Nimmt man in der Kreislinie, welche mit einer Ellipse \(\mathfrak{V}\) concentrisch ist und durch deren Brennpuncte geht, irgend einen Punct \(P_{1}\) an, so ist der Inhalt seiner Fusspuncten-Curve \(V_{1}\) in Bezug auf die Ellipse gleich derjenigen Kreisfläche, welche die grosse Axe \(2a\) der Ellipse zum Durchmesser hat.}“

\NFolio{S2}{125}Nun kann ferner der Inhalt jeder anderen Fusspuncten-Curve für die Ellipse gefunden werden. Nämlich für die Fusspuncten-Curve \(v\) des Mittelpunctes \(S\), der um \(s_{1}\) gleich \(\sqrt{a^{2}-b^{2}}\) vom Brennpuncte \(P_{1}\) absteht, hat man nach \Go{or-II12-s23}{§ 23}, Gl. (47)
\[v = V_{1}-\frac{1}{2}\pi s_{1}^{2} = \frac{1}{2}\pi(a^{2}+b^{2}) = \pi g^{2},\tag{53}\]
das heisst:

„\Sp{Der Inhalt der dem Mittelpuncte \(S\) der Ellipse \(\mathfrak{V}\) entsprechenden Fusspuncten-Curve \(v\) ist halb so gross als die Summe der beiden Kreisflächen, welche die Axen (\(2a\), \(2b\)) der Ellipse zu Durchmessern haben; oder er ist gleich derjenigen Kreisfläche, welche einen der beiden gleichen conjugirten Durchmesser (\(2g\)) der Ellipse zum Durchmesser hat.}“

Die Curve \(v\) berührt die Ellipse \(\mathfrak{V}\) in den vier Scheiteln der Axen; ausserdem liegt sie ganz ausserhalb derselben, so dass zwischen beiden Curven vier mondförmige Räume entstehen, welche nothwendig einander gleich sind. Der Inhalt eines jeden sei gleich \(m\), so hat man, da der Inhalt der Ellipse gleich \(\pi ab\) ist,
\[4m = \frac{1}{2}\pi(a^{2}+b^{2})-\pi ab = \frac{1}{2}\pi(a-b)^{2}\tag{54}\]
und
\[m = \frac{1}{8}\pi(a-b)^{2},\]
d. h. „\Sp{die Summe der vier Möndchen ist gleich der halben Kreisfläche, welche die Differenz beider Axen der Ellipse zum Durchmesser hat, und jedes einzelne derselben ist dem achten Theile dieser Kreisfläche gleich.}“

Für den Inhalt \(V\) der Fusspuncten-Curve jedes beliebigen Punctes \(P\) in Bezug auf die Ellipse ergiebt sich nun aus den Gl. (47) und (53) der folgende Ausdruck:
\[V = \frac{1}{2}\pi(a^{2}+b^{2}+s^{2}),\tag{55}\]
d. h. „\Sp{der Inhalt \(V\) der Fusspuncten-Curve eines beliebigen Punctes \(P\) in Bezug auf eine gegebene Ellipse \(\mathfrak{V}\) ist gleich der halben Summe dreier Kreisflächen, welche die halben Axen der Ellipse und den Abstand \(s\) des Punctes \(P\) vom Mittelpuncte \(S\) der Ellipse zu Radien haben.}“

Diese allgemeine Fusspuncten-Curve \(V\) der Ellipse \(\mathfrak{V}\) hat analoge Form und Eigenschaften mit der Fusspuncten-Curve des Kreises (\(A\)), so weit nämlich die Verschiedenheit der Ellipse und des Kreises eine solche Analogie gestatten. Z. B. die Curve \(V\) ist auf einen endlichen Raum beschränkt, in sich zurückkehrend und liegt ausserhalb der Ellipse. Sie berührt jedoch diese im Allgemeinen und höchstens in vier Puncten. Liegt der Punct \(P\) ausserhalb der Ellipse \(\mathfrak{V}\), so ist er ein reeller Doppel- oder \NFolio{S2}{126}Durchschnittspunct der Curve \(V\); die aus ihm an die Ellipse \(\mathfrak{V}\) gezogenen Tangenten sind zugleich in ihm die Normalen der Curve \(V\) und bestimmen daher den Winkel, unter welchem sie sich schneidet. Der Inhalt der Curve \(V\) besteht hierbei aus der Summe der Räume oder Blätter, welche die beiden von ihr gebildeten Schleifen umschliessen. Soll insbesondere die Curve im Puncte \(P\) sich unter einem rechten Winkel schneiden, so ist der Ort des Punctes \(P\) derjenige Kreis, welcher zugleich der Ort des Scheitels eines rechten Winkels ist, dessen Schenkel die Ellipse berühren; also ein mit der Ellipse concentrischer Kreis, dessen Radius \(s\) gleich \(\sqrt{a^{2}+b^{2}}\) ist. Daher ist in diesem Falle der Inhalt der Curve \(V\) constant, nämlich nach Gl. (55)
\[V = \pi s^{2} = \pi(a^{2}+b^{2}),\tag{56}\]
d. h. „\Sp{er ist gleich der Summe beider Kreisflächen, welche die Axen der Ellipse zu Durchmessern haben, oder gleich der Fläche des zugehörigen Ortskreises.}“ Liegt ferner der Punct \(P\) innerhalb der Ellipse \(\mathfrak{V}\), so ist von der Curve \(V\) nur noch \Sp{eine} Schleife vorhanden, welche die Ellipse \(\mathfrak{V}\) umschliesst, so dass zwischen beiden Curven, je nach der Anzahl ihrer Berührungspuncte, vier, drei oder zwei mondförmige Räume entstehen, deren Summe \(M\) jedesmal genau bestimmt ist. Nämlich es ist
\[M = \frac{1}{2}\pi(a-b)^{2}+\frac{1}{2}\pi s^{2},\tag{57}\]
worin auch das besondere obige Beispiel (54) als der Fall inbegriffen ist, wo \(s\) gleich 0 wird.

Die sämmtlichen Curven \(V\), welche hier als Fusspuncten-Curven der Ellipse erscheinen, können auch auf ähnliche Art wie die Epicykloïden erzeugt werden, indem man eine Ellipse auf einer ihr gleichen rollen lässt; was sich unten zeigen wird (\Go{or-II12-s36}{§ 36}).

\Sp{Anmerkung.} Beiläufig mag noch Folgendes bemerkt werden. Wird eine gegebene Ellipse \(v\) als die Fusspuncten-Curve ihres Mittelpunctes \(S\) in Bezug auf eine unbekannte Curve \(\mathfrak{V}\) angesehen, so kann sofort der Inhalt \(V\) der Fusspuncten-Curve jedes beliebigen Punctes \(P\) in Bezug auf die unbekannte Basis \(\mathfrak{V}\) angegeben werden. Nämlich: wenn \(a\) und \(b\) die halben Axen der Ellipse sind und \(s\) der Abstand \(PS\) ist, so hat man
\[V = v+\frac{1}{2}\pi s^{2} = \pi ab+\frac{1}{2}\pi s^{2};\tag{58}\]
denn unter den vorausgesetzten Umständen ist offenbar \(S\) auch der Mittelpunct der unbekannten Curve \(\mathfrak{V}\). --- Gleicherweise lassen sich andere Sätze aufstellen.

\NFolio{S2}{127}\Head{\SecKey{II12-s25}\HeadMark{II12-h3565}{§ 25. Ausgedehntere Sätze}§ 25.\NL Ausgedehntere Sätze.}
Die über das Fusspuncten-Vieleck \(V\) und über die Fusspuncten-Curve \(V\) aufgestellten Sätze führen, wenn sie auf mehrere gegebene Figuren zugleich angewandt werden, zu zusammengesetzteren Sätzen.

Es seien z. B. in einer Ebene irgend eine Anzahl \(n\) beliebiger und beliebig liegender Curven \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\mathfrak{V}_{3}\), \(\ldots\) \(\mathfrak{V}_{n}\) gegeben (alle jedoch geschlossen und überall convex \Go{or-II12-s23}{§ 23}); ihre Krümmungs-Schwerpuncte seien \(S_{1}\), \(S_{2}\), \(S_{3}\), \(\ldots\) \(S_{n}\) und der Punct mittlerer Entfernung dieser \(n\) Puncte heisse \(S\). Ferner mögen \(v_{1}\), \(v_{2}\), \(v_{3}\), \(\ldots\) \(v_{n}\) die Inhalte der Fusspuncten-Curven dieses Punctes \(S\), so wie \(V_{1}\), \(V_{2}\), \(\ldots\) \(V_{n}\) die Inhalte der Fusspuncten-Curven eines beliebigen, von \(S\) um \(s\) abstehenden Punctes \(P\) in Bezug auf die gegebenen Curven \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\) \(\mathfrak{V}_{n}\) bezeichnen. Dann folgt aus dem Bisherigen (\Go{or-II12-s7}{§ 7} und \Go{or-II12-s23}{§ 23} Gl. (47)) nachstehende Gleichung:
\[V_{1}+V_{2}+V_{3}+\cdots+V_{n} = v_{1}+v_{2}+\cdots+v_{n}+n(\frac{1}{2}\pi s^{2}),\tag{59}\]
oder
\[\Sigma(V_{1}) = \Sigma(v_{1})+n\frac{1}{2}\pi s^{2},\tag{60}\]
d. h. \(a\)) „\Sp{Sind in einer Ebene \(n\) beliebige und beliebig liegende, geschlossene und überall convexe Curven \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\mathfrak{V}_{3}\), \(\ldots\) \(\mathfrak{V}_{n}\) gegeben, so ist der Ort aller Puncte \(P\), für welche die Summe der \(n\) Fusspuncten-Curven \(V_{1}\), \(V_{2}\), \(\ldots\) \(V_{n}\) constant sein soll, jedesmal ein Kreis, dessen Radius \(s\) mit jener Summe zugleich wächst oder schwindet, dessen Mittelpunct aber immer ein und derselbe feste Punct, nämlich der Schwerpunct \(S\) der (mit gleichen Coefficienten behafteten) Krümmungs-Schwerpuncte \(S_{1}\), \(S_{2}\), \(\ldots\) \(S_{n}\) der gegebenen Curven \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\) \(\mathfrak{V}_{n}\) ist.}“ Und ferner:

\(b\)) „\Sp{Die diesem Schwerpuncte \(S\) entsprechende Summe \(\Sigma(v_{1})\) der Fusspuncten-Curven ist unter allen die kleinste und wird von der irgend einem anderen Puncte \(P\) zugehörigen Summe \(\Sigma(V_{1})\) \(n\)-mal um die halbe Kreisfläche übertroffen, welche den Abstand \(s\) des Punctes \(P\) von \(S\) zum Radius hat.}“

In ähnlicher Weise hat man, wenn statt der Curven \(n\) beliebige convexe Vielecke \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\) \(\mathfrak{V}_{n}\) gegeben sind,
\[V_{1}+V_{2}+\cdots+V_{n} = v_{1}+v_{2}+\cdots+v_{n}+U_{1}+U_{2}+\cdots+U_{n}\Sic{121},\tag{61}\]
wo die Vielecke \(U_{1}\), \(U_{2}\), \(\ldots\) \(U_{n}\) nach der Art, wie oben (\Go{or-II12-s17}{§ 17}) das Vieleck \(U\), alle demselben Kreise vom Radius \(s\) eingeschrieben sind, so dass
\[U_{1}+U_{2}+\cdots+U_{n} = \frac{1}{2}s^{2}[\Sigma(\sin 2A_{1})+\Sigma(\sin 2A_{2})+\cdots+\Sigma(\sin 2A_{n})].\tag{62}\]

Ebenso finden analoge Formeln statt, wenn die gegebenen Figuren \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\) \(\mathfrak{V}_{n}\) theils Vielecke, theils Curven sind.

\NFolio{S2}{128}\Head{\SecKey{II12-s26}\HeadMark{II12-h3571}{Von Figuren, die durch rollende Bewegung erzeugt werden. A. Wenn eine gegebene Figur V auf einer festen Geraden G rollt. § 26}Von Figuren, die durch rollende Bewegung erzeugt werden.\NL A. Wenn eine gegebene Figur \(\mathfrak{V}\) auf einer festen Geraden \(G\) rollt.\NL § 26.}
Rollt ein beliebiges convexes Vieleck \(\mathfrak{V}\), z. B. das Fünfeck \(ABCDE\) (Taf. VII \Go{or-fig-II12.6}{Fig. 6}) auf einer festen Geraden \(G\), bis es sich ganz umgedreht hat, --- wobei seine Seiten alle nach und neben einander auf die Gerade \(G\) zu liegen kommen, und das Vieleck zuletzt wieder auf derselben Seite steht wie anfangs, so dass also die Strecke \(AA_{1}\) seinem Umfange gleich ist, --- so beschreibt jeder mit dem Vielecke fest verbunden gedachte Punct \(P\) eine Linie \(PP_{1}P_{2}P_{3}P_{4}P_{5}\), die aus so vielen Kreisbogen zusammengesetzt ist, als das Vieleck Seiten hat. Und zwar haben diese Kreisbogen \(PP_{1}\), \(P_{1}P_{2}\), \(P_{2}P_{3}\), \(P_{3}P_{4}\), \(P_{4}P_{5}\) die Puncte \(A\), \(B_{1}\), \(C_{1}\), \(D_{1}\), \(E_{1}\), in welchen die Ecken \(A\), \(B\), \(C\), \(D\), \(E\) des Vielecks \(\mathfrak{V}\) auf die Gerade \(G\) treffen, zu Mittelpuncten, die Strahlen \(a\), \(b\), \(c\), \(d\), \(e\), welche den Punct \(P\) mit den Ecken \(A\), \(B\), \(C\), \(D\), \(E\) des Vielecks verbinden, zu Radien, und zu Centriwinkeln die Nebenwinkel \(A\), \(B\), \(C\), \(D\), \(E\) der an diesen Ecken gelegenen Winkel des Vielecks. Die Linie \(PP_{1}P_{2}P_{3}P_{4}P_{5}\) und die drei Geraden \(AP\), \(AA_{1}\) und \(A_{1}P_{5}\) begrenzen eine Figur \(APP_{1}P_{2}P_{3}P_{4}P_{5}A_{1}\), welche als aus folgenden Theilen zusammengesetzt betrachtet werden kann: 1) Aus einer Reihe von Dreiecken \(AP_{1}B_{1}\), \(B_{1}P_{2}C_{1}\), \(\ldots\) \(E_{1}P_{5}A_{1}\), welche beziehlich den Dreiecken \(APB\), \(BPC\), \(\ldots\) \(EPA\) gleich sind, in die das gegebene Vieleck \(\mathfrak{V}\) durch die Strahlen \(a\), \(b\), \(\ldots\) \(e\) zerfällt wird, so dass die Inhaltssumme jener Dreiecke dem Inhalte dieses Vielecks gleich ist; und 2) aus einer gleichen Anzahl von Kreissectoren, deren Mittelpuncte, Radien und Centriwinkel bereits näher angegeben worden sind. Diese Figur \(APP_{1}P_{2}\ldots P_{5}A_{1}\) soll fortan „\Sp{von dem Puncte \(P\) beschrieben}“ heissen. Bezeichnen wir sie oder ihren Inhalt mit \(W\), so erhellt aus dem Gesagten, dass
\[W = \mathfrak{V}+\frac{1}{2}a^{2}A+\frac{1}{2}b^{2}B+\frac{1}{2}c^{2}C+\cdots = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A),\tag{63}\]
wobei \(A\), \(B\), \(C\), \(\ldots\) die genannten Nebenwinkel des Vielecks \(\mathfrak{V}\), in Zahlen ausgedrückt, sind.

\Figs{\OneFig{II12.6}{6}}
Nach \Go{or-II12-s7}{§ 7} lässt sich die vorstehende Gleichung in folgende umwandeln:
\[\left\{\begin{aligned} W &= \mathfrak{V}+\frac{1}{2}a_{1}^{2}A+\frac{1}{2}b_{1}^{2}B+\frac{1}{2}c_{1}^{2}C+\cdots+\frac{1}{2}s^{2}(A+B+C+\cdots),\\ &= \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A)+\frac{1}{2}s^{2}\Sigma(A), \end{aligned}\right.\tag{64}\]
wo \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) \(s\) die Strahlen sind, welche einen in Rücksicht des Vielecks \(\mathfrak{V}\) bestimmten eigenthümlichen Punct \(S\) mit den Ecken \(A\), \(B\), \(C\), \(\ldots\) desselben und mit dem Puncte \(P\) verbinden.

\NFolio{S2}{129}Bemerkt man, dass nach \Go{or-II12-s17}{§ 17}, Gl. (32)
\[\Sigma(A) = A+B+C+\cdots = 2\pi,\tag{65}\]
so folgt aus Gl. (64)
\[W = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A)+\pi s^{2},\tag{66}\]
und daher für den Inhalt \(w\) der von dem Puncte \(S\) beschriebenen Figur, für welchen \(s\) gleich 0 ist,
\[w = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A),\tag{67}\]
woraus in Verbindung mit (66) endlich folgt:
\[W = w+\pi s^{2}.\tag{68}\]

Aus allen diesen Formeln zusammen ergeben sich folgende Sätze:

\(a\)) „\Sp{Rollt ein beliebiges convexes Vieleck \(\mathfrak{V}\) in einer Ebene auf einer festen Geraden \(G\), bis es sich ganz umgedreht hat, so giebt es einen eigenthümlichen Punct \(S\), der unter allen mit dem Vieleck fest verbundenen Puncten \(P\) die dem Inhalte nach kleinste Figur \(w\) beschreibt. Dieser ausgezeichnete Punct \(S\) ist der Schwerpunct der Ecken des gegebenen Vielecks \(\mathfrak{V}\), wenn denselben die respectiven Nebenwinkel des Vielecks als Coefficienten zugeordnet werden.}“

\(b\)) „\Sp{Jeder andere Punct \(P\) beschreibt eine Figur, deren Inhalt \(W\) gerade um diejenige Kreisfläche, welche den Abstand \(s\) des Punctes \(P\) von \(S\) zum Radius hat, grösser ist als der Inhalt jener kleinsten Figur \(w\);}“ so dass also:

\(c\)) „\Sp{Alle Puncte \(P\), welche in einer Kreislinie liegen, die \(S\) zum Mittelpuncte hat, Figuren \(W\) von gleichem Inhalte beschreiben}“; und auch umgekehrt: „\Sp{Alle Puncte \(P\), welche Figuren \(W\) von gleichem Inhalte beschreiben, liegen in einem Kreise, dessen Mittelpunct der Schwerpunct \(S\) ist.}“

Dass bei einem regelmässigen Vieleck \(\mathfrak{V}\) der hier in Rede stehende Schwerpunct \(S\) mit dem Mittelpuncte des Vielecks zusammenfallen muss, ist einleuchtend. Auch in anderen besonderen Fällen lässt sich dieser Schwerpunct \(S\) leicht angeben, oder geometrisch construiren, wie z. B. namentlich in dem Falle, wo die Nebenwinkel des Vielecks \(\mathfrak{V}\) unter einander commensurabel sind. Beim Dreieck, Viereck etc. ergeben sich in dieser Hinsicht einige interessante specielle Sätze.

\Head{\SecKey{II12-s27}§ 27.}
Der Inhalt der Figur \(W\) kann unter Beibehaltung seiner Bestandtheile auch in anderer Form oder durch eine andere Figur \(\mathfrak{W}\) dargestellt werden, wobei es nicht nöthig ist, das Vieleck \(\mathfrak{V}\) auf der Geraden \(G\) rollen zu \NFolio{S2}{130}lassen. Nämlich die in der Figur \(W\) vorkommenden Kreissectoren (Taf. VII \Go{or-fig-II12.6}{Fig. 6}) können unmittelbar an das Vieleck \(\mathfrak{V}\) angeschlossen und zwar in seinen Nebenwinkeln \(A\), \(B\), \(C\), \(\ldots\) beschrieben werden, wie z. B. in \Go{or-fig-II12.7}{Fig. 7} auf Taf. VII, wo die Kreisbogen \(\mathfrak{AA}_{1}\), \(\mathfrak{BB}_{1}\), \(\mathfrak{CC}_{1}\), \(\ldots\) aus den Ecken \(A\), \(B\), \(C\), \(\ldots\) mit den Radien \(a\), \(b\), \(c\), \(\ldots\) beschrieben sind. Auf diese Weise hat offenbar die Figur \(\mathfrak{AA}_{1}\mathfrak{BB}_{1}\mathfrak{CC}_{1}\mathfrak{DD}_{1}\mathfrak{EE}_{1}\) gleich \(\mathfrak{W}\) gleichen Inhalt mit jener Figur \(W\), welche der Punct \(P\) beim Rollen des Vielecks \(\mathfrak{V}\) auf der Geraden \(G\) (Taf. VII \Go{or-fig-II12.6}{Fig. 6}) beschreibt. Da die Kreissectoren sich auf zwei verschiedene Arten so an das Vieleck \(\mathfrak{V}\) antragen lassen, dass sie alle nach einer Richtung um dasselbe herumliegen (je nachdem man die Nebenwinkel des Vielecks durch Verlängerung der Seiten nach der einen oder der anderen Richtung hin entstehen lässt), so giebt es auf diese Weise zwei verschiedene Figuren \(\mathfrak{W}\) und \(\mathfrak{W}_{1}\), die aber nothwendig gleichen Inhalt haben.

\Figs{\OneFig{II12.7}{7}}
Hiernach ist klar, dass die oben (\Go{or-II12-s26}{§ 26}) für die Figuren \(W\) und \(w\) entwickelten Formeln und Sätze auf gleiche Weise auch für die Figuren \(\mathfrak{W}\) und \(\mathfrak{w}\) stattfinden müssen, wo nämlich \(\mathfrak{w}\) dem Schwerpuncte \(S\) entspricht und mit \(w\) gleichen Inhalt hat. Daher hat man
\[\mathfrak{W}-\mathfrak{V} = \mathfrak{W}_{1}-\mathfrak{V} = \frac{1}{2}\Sigma(a_{1}^{2}A)+\pi s^{2},\tag{69}\]
\[\mathfrak{w}-\mathfrak{V} = \mathfrak{w}_{1}-\mathfrak{V} = \frac{1}{2}\Sigma(a_{1}^{2}A),\tag{70}\]
\[\mathfrak{W}-\mathfrak{w} = \mathfrak{W}_{1}-\mathfrak{w}_{1} = \pi s^{2},\tag{71}\]
und daraus folgende Sätze:

\(a\)) „\Sp{Zieht man aus den Ecken \(A\), \(B\), \(C\), \(\ldots\) eines beliebigen convexen Vielecks \(\mathfrak{V}\) nach irgend einem in seiner Ebene liegenden Puncte \(P\) Strahlen \(a\), \(b\), \(c\), \(\ldots\) und beschreibt mit diesen als Radien in den respectiven Nebenwinkeln \(A\), \(B\), \(C\), \(\ldots\) des Vielecks \(\mathfrak{V}\) Kreissectoren, so ist die Inhaltssumme (\(\mathfrak{W}-\mathfrak{V}\)) dieser Kreissectoren dann ein Minimum (\(\mathfrak{w}-\mathfrak{V}\)), wenn der Punct \(P\) mit demjenigen Puncte \(S\) zusammenfällt, welcher der Schwerpunct der Ecken des Vielecks \(\mathfrak{V}\) ist, insofern denselben Coefficienten zugehören, die sich wie die respectiven Nebenwinkel verhalten.}“

\(b\)) „\Sp{Für jeden anderen Punct \(P\) ist die Inhaltssumme (\(\mathfrak{W}-\mathfrak{V}\)) der Kreissectoren um diejenige Kreisfläche \(\pi s^{2}\), welche den Abstand \(s\) des Punctes \(P\) von \(S\) zum Radius hat, grösser als die dem Schwerpuncte \(S\) entsprechende Summe (\(\mathfrak{w}-\mathfrak{V}\)).}“

\(c\)) „\Sp{Puncten \(P\), die in einem Kreise liegen, dessen Mittelpunct \(S\) ist, entsprechen gleiche Summen (\(\mathfrak{W}-\mathfrak{V}\)) der Kreissectoren}“, und umgekehrt: „\Sp{alle Puncte \(P\), für welche die Inhaltssumme der Kreissectoren die nämliche ist, liegen in einem und demselben Kreise, dessen Mittelpunct \(S\) ist.}“

\NFolio{S2}{131}\Head{\SecKey{II12-s28}§ 28.}
Lässt man das bisher betrachtete Vieleck \(\mathfrak{V}\) in eine Curve \(\mathfrak{V}\) übergehen, wie oben in \Go{or-II12-s20}{§ 20}, so müssen die aufgestellten Gleichungen und Sätze (\Go{or-II12-s26}{§ 26} und \Go{or-II12-s27}{§ 27}) auch für diesen Grenzfall noch stattfinden. Die übrigen zugleich betrachteten Figuren \(W\) und \(\mathfrak{W}\) erhalten aber dadurch ebenfalls andere Formen, so wie der beschriebene Schwerpunct \(S\) eine charakteristische Eigenschaft. Nämlich es treten folgende Aenderungen ein:

1) Rollt die geschlossene und convexe Curve \(\mathfrak{V}\) auf der Geraden \(G\) (Taf. VII \Go{or-fig-II12.6}{Fig. 6}), so ist die von jedem (mit der Curve \(\mathfrak{V}\) fest verbundenen) Puncte \(P\) beschriebene Linie \(PP_{1}\ldots P_{n}\), die früher aus Kreisbogen zusammengesetzt war, nun irgend eine bestimmte Curve \(PP_{n}\) (oder besteht aus unendlich vielen unendlich kleinen Kreisbogen). Die von dem Puncte \(P\) beschriebene Figur \(W\) ist das von der Curve \(PP_{n}\) und den drei Geraden \(AP\), \(P_{n}A_{1}\) und \(AA_{1}\) eingeschlossene Viereck \(APP_{n}A_{1}\), wo, wie früher, die beiden ersten Geraden \(AP\) und \(A_{1}P_{n}\) gleich und parallel sind, und die dritte \(AA_{1}\) dem Umfange der rollenden Curve \(\mathfrak{V}\) gleich ist.

2) Nach der in \Go{or-II12-s27}{§ 27} beschriebenen und in \Go{or-fig-II12.7}{Fig. 7} auf Taf. VII dargestellten Construction der Figur \(\mathfrak{W}\) folgt leicht, dass für den gegenwärtigen Fall ihr Umfang in irgend eine bestimmte Curve \(\mathfrak{W}\) übergeht. Denn da für diesen Fall die Nebenwinkel und die Seiten des Vielecks \(\mathfrak{V}\) alle unendlich klein werden, und die letzteren in die Tangenten der Curve \(\mathfrak{V}\) übergehen, so werden also auch die Kreisbogen \(\mathfrak{AA}_{1}\), \(\mathfrak{BB}_{1}\), \(\mathfrak{CC}_{1}\), \(\ldots\) sowohl als die Strecken \(\mathfrak{A}_{1}\mathfrak{B}\), \(\mathfrak{B}_{1}\mathfrak{C}\), \(\mathfrak{C}_{1}\mathfrak{D}\), \(\ldots\) alle unendlich klein; daher müssen je drei auf einander folgende Puncte, wie z. B. \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) und \(\mathfrak{B}\) unendlich nahe bei einander liegen, so dass also die genannte Curve \(\mathfrak{W}\) schlechthin als Ort der Puncte \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) angesehen werden kann. Das heisst, wird auf jeder Tangente \(A\mathfrak{A}\) der gegebenen Curve \(\mathfrak{V}\) der ihrem Berührungspuncte \(A\) entsprechende Strahl \(AP\) gleich \(a\) abgetragen, wird also \(A\mathfrak{A}\) gleich \(a\) genommen, so ist der Ort des Endpunctes \(\mathfrak{A}\) der Tangente irgend eine bestimmte Curve \(\mathfrak{W}\), welche die früher betrachtete Figur \(\mathfrak{W}\) repräsentirt. Der Strahl \(a\) kann aber von dem Berührungspuncte \(A\) aus nach zwei entgegengesetzten Richtungen hin auf der Tangente \(A\mathfrak{A}\) abgetragen werden. Daher entstehen durch das angegebene Verfahren zwei Figuren \(\mathfrak{W}\) und \(\mathfrak{W}_{1}\), welche zwar im Allgemeinen der Form nach von einander verschieden, aber stets von gleichem Inhalte sind, so dass immer
\[\mathfrak{W} = \mathfrak{W}_{1}.\]

3) Da der eigenthümliche Punct \(S\) beim Vieleck \(\mathfrak{V}\) durch dessen Nebenwinkel \(A\), \(B\), \(C\), \(\ldots\) bestimmt wird (\Go{or-II12-s26}{§ 26}), diese Winkel aber bei der Curve \(\mathfrak{V}\), --- wo sie unendlich klein sind --- sich verhalten, wie die respectiven Krümmungen dieser Curve, oder wie die umgekehrten Werthe der respectiven Krümmungshalbmesser (\Go{or-II12-s21}{§ 21}), so folgt: „\Sp{dass im} \NFolio{S2}{132}\Sp{gegenwärtigen Falle der eigenthümliche Punct \(S\) der nämliche ist, welcher oben} (\Go{or-II12-s22}{§ 22}) \Sp{Krümmungs-Schwerpunct der Curve \(\mathfrak{V}\) genannt wurde.}“

Wenngleich hier die Winkel \(A\), \(B\), \(C\), \(\ldots\) einzeln alle unendlich klein werden, so bleibt doch offenbar ihre Summe die nämliche, wie früher (\Go{or-II12-s26}{§ 26}, Gl. (65)), also \(\Sigma(A)\) gleich \(2\pi\); und auch der Ausdruck \(\frac{1}{2}s^{2}\Sigma(A)\) behält seinen früheren Werth gleich \(\pi s^{2}\). Demnach finden für die eben beschriebenen Figuren \(\mathfrak{V}\), \(\mathfrak{W}\), \(W\) ganz dieselben Gleichungen statt, wie oben (\Go{or-II12-s26}{§ 26} und \Go{or-II12-s27}{§ 27}), nämlich
\[W = \mathfrak{W} = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A),\tag{72}\]
\[W = \mathfrak{W} = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A)+\pi s^{2},\tag{73}\]
\[w = \mathfrak{w} = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A),\tag{74}\]
\[W = \mathfrak{W} = w+\pi s^{2} = \mathfrak{w}+\pi s^{2},\tag{75}\]
\[\mathfrak{W} = \mathfrak{W}_{1} \text{ und } \mathfrak{w} = \mathfrak{w}_{1},\tag{76}\]
\[(\mathfrak{W}-\mathfrak{V}) = (\mathfrak{W}_{1}-\mathfrak{V}) = (\mathfrak{w}-\mathfrak{V})+\pi s^{2} = (\mathfrak{w}_{1}-\mathfrak{V})+\pi s^{2}.\tag{77}\]

Die Vergleichung dieser Formeln mit denjenigen in \Go{or-II12-s23}{§ 23} --- insofern für alle dieselbe Curve \(\mathfrak{V}\) zu Grunde gelegt und bemerkt wird, dass für unendlich kleine Winkel
\[\sin 2A = 2\sin A = 2A,\]
also
\[\Sigma(a^{2}\sin 2A) = 2\Sigma(a^{2}A)\]
ist, --- führt zu folgendem interessanten Resultate:
\[W = \mathfrak{W} = 2V \text{ und } \mathfrak{w} = w = 2v.\tag{78}\]

Aus allen diesen Formeln ergeben sich folgende Sätze:

\(a\)) „\Sp{Rollt eine beliebige geschlossene und überall convexe Curve \(\mathfrak{V}\) in ihrer Ebene auf einer festen Geraden \(G\), bis sie sich ganz umgedreht hat, so beschreibt jeder mit ihr fest verbunden gedachte Punct \(P\) eine Figur \(W\) (gemischtliniges Viereck), deren Inhalt von der Lage des Punctes \(P\) abhängt. Die vom Krümmungs-Schwerpuncte \(S\) der gegebenen Curve \(\mathfrak{V}\) beschriebene Figur hat unter allen den kleinsten Inhalt \(w\). Für jeden anderen Punct \(P\) ist der Inhalt der von ihm beschriebenen Figur \(W\) grösser als dieses Minimum \(w\), und zwar um diejenige Kreisfläche \(\pi s^{2}\) grösser, welche den Abstand \(s\) des Punctes \(P\) vom Krümmungs-Schwerpuncte \(S\) zum Radius hat} (75). \Sp{Alle Puncte \(P\) also, die in einem um den Schwerpunct \(S\) gezogenen Kreise liegen, beschreiben Figuren \(W\) von gleichem Inhalte}“; und auch umgekehrt.

\(b\)) „\Sp{Werden aus irgend einem Puncte \(P\) in der Ebene einer beliebigen geschlossenen und convexen Curve \(\mathfrak{V}\) Strahlen \(a\), \(b\), \(c\), \(\ldots\)} \NFolio{S2}{133}\Sp{nach allen Puncten \(A\), \(B\), \(C\), \(\ldots\) der Curve gezogen, und wird aus jedem Puncte der zugehörige Strahl auf die anliegende Tangente der Curve (nach einerlei Richtung) abgetragen, so bilden die Endpuncte \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) der Tangenten eine geschlossene Curve \(\mathfrak{W}\). Unter allen Curven \(\mathfrak{W}\), die auf solche Weise entstehen können, hat diejenige den kleinsten Inhalt \(\mathfrak{w}\), welche dem Krümmungs-Schwerpuncte \(S\) der gegebenen Curve entspricht. Für jeden anderen Punct \(P\) hat die entstehende Curve einen Inhalt \(\mathfrak{W}\), der jenes Minimum \(\mathfrak{w}\) um diejenige Kreisfläche \(\pi s^{2}\) übertrifft, weche\Sic{122} den Abstand \(s\) des Punctes \(P\) vom Schwerpuncte \(S\) zum Radius hat. Also entsprechen Puncten \(P\), die in einem um \(S\) (als Mittelpunct) gezogenen Kreise liegen, Curven \(\mathfrak{W}\) von gleichem Inhalte;}“ und auch umgekehrt. Ferner: „\Sp{Je nachdem die Strahlen \(a\), \(b\), \(c\), \(\ldots\) in der einen oder der anderen Richtung auf die Tangenten der Curve \(\mathfrak{V}\) abgetragen werden, entstehen für den nämlichen Punct \(P\) (\(S\)) zwei verschiedene Curven \(\mathfrak{W}\) und \(\mathfrak{W}_{1}\) (\(\mathfrak{w}\) und \(\mathfrak{w}_{1}\)), welche aber gleichen Inhalt haben} (76).“ Und weiter: „\Sp{Die Räume (\(\mathfrak{W}-\mathfrak{V}\)), (\(\mathfrak{W}_{1}-\mathfrak{V}\)), welche die Curven \(\mathfrak{V}\) und \(\mathfrak{W}\), \(\mathfrak{V}\) und \(\mathfrak{W}_{1}\) zwischen sich abschliessen, sind für jeden Punct \(P\) einander gleich und bleiben für alle Puncte \(P\), die in gleicher Entfernung \(s\) vom Krümmungs-Schwerpuncte \(S\) liegen, constant. Diese Räume haben den kleinsten Inhalt (\(\mathfrak{w}-\mathfrak{V}\), \(\mathfrak{w}_{1}-\mathfrak{V}\)), wenn sie dem Puncte \(S\) entsprechen; für jeden anderen Punct \(P\) sind sie um die Kreisfläche \(\pi s^{2}\), welche den Abstand \(PS\) gleich \(s\) zum Radius hat, grösser als jenes Minimum (\(\mathfrak{w}-\mathfrak{V}\))} (77)“.

\(c\)) „\Sp{Betrachtet man dieselbe Curve \(\mathfrak{V}\) und denselben Punct \(P\) in Rücksicht auf die beiden vorigen Sätze \(a\)) und \(b\)), so hat die vom Puncte \(P\) nach dem Satze \(a\)) beschriebene Figur \(W\) mit der ihm im Sinne des Satzes \(b\)) entsprechenden Figur \(\mathfrak{W}\) oder \(\mathfrak{W}_{1}\) stets gleichen Inhalt, so dass immer}
\[W = \mathfrak{W} = \mathfrak{W}_{1}.\text{“}\]
Und ferner:

\(d\)) „\Sp{Jede von den beiden Figuren \(W\) oder \(\mathfrak{W}\) hat gerade doppelt so grossen Inhalt als die demselben Puncte \(P\) in Bezug auf dieselbe gegebene Curve \(\mathfrak{V}\) entsprechende Fusspuncten-Curve \(V\)} (78).“ Oder ausführlicher:

\(\alpha\)) „\Sp{Rollt die gegebene Curve \(\mathfrak{V}\) auf einer festen Geraden \(G\), so beschreibt jeder mit ihr fest verbunden gedachte Punct \(P\) eine Figur \(W\), deren Inhalt gerade doppelt so gross ist als derjenige der Fusspuncten-Curve \(V\), die dem nämlichen Puncte \(P\) in Bezug auf die nämliche gegebene Curve \(\mathfrak{V}\) entspricht}“; und:

\NFolio{S2}{134}\(\beta\)) „\Sp{Bewegt sich ein veränderliches gleichschenkliges Dreieck \(PA\mathfrak{A}\) unter der Bedingung, dass seine Spitze \(A\) die gegebene Curve \(\mathfrak{V}\) durchläuft, und dass der eine Schenkel \(A\mathfrak{A}\) diese Curve \(\mathfrak{V}\) stets in jener Spitze \(A\) tangirt, während die dem Schenkel \(A\mathfrak{A}\) gegenüberliegende Ecke in einem und demselben Puncte \(P\) fest bleibt, so beschreiben die dritte Ecke \(\mathfrak{A}\) des Dreiecks und der Fusspunct \(A_{1}\) des aus der festen Ecke \(P\) auf den Schenkel \(A\mathfrak{A}\) gefällten Perpendikels zwei Curven \(\mathfrak{W}\) und \(V\), von denen die erste \(\mathfrak{W}\) jedesmal doppelt so grossen Inhalt hat als die zweite \(V\).}“

\Head{\SecKey{II12-s29}\HeadMark{II12-h3600}{§ 29. Besondere Fälle}§ 29.\NL Besondere Fälle.}
Die vorstehenden allgemeinen Resultate, --- bei welchen die gegebene Curve \(\mathfrak{V}\), mit Ausnahme der Bedingung, dass sie geschlossen und überall convex ist, eine ganz beliebige, ihre Gleichung z. B. algebraisch oder transcendent sein kann, und bei welchen ebenso die Gleichungen der erzeugten Curven \(V\), \(W\), \(\mathfrak{W}\) und \(\mathfrak{W}_{1}\) nicht in Betracht kommen, die, wie leicht zu ermessen, sowohl von der Gleichung der gegebenen Curve \(\mathfrak{V}\), als auch unter sich sehr verschieden sein können, --- umfassen unter anderen folgende sehr specielle Sätze:

\Head{\HeadMark{II12-h3602}{α. Wenn die gegebene Curve V ein Kreis ist}\(\alpha\). Wenn die gegebene Curve \(\mathfrak{V}\) ein Kreis ist.}
Rollt der Kreis \(\mathfrak{V}\), dessen Radius gleich \(r\), auf der festen Geraden \(G\), so beschreibt jeder mit ihm verbundene Punct \(P\) eine gewöhnliche Cykloide \(W\), --- eine gemeine, gestreckte oder verkürzte, je nachdem beziehlich \(P\) auf der Kreislinie, innerhalb oder ausserhalb derselben liegt, --- und zufolge \Go{or-II12-s28}{§ 28}, Gl. (78) und \Go{or-II12-s24}{§ 24}, Gl. (50) ist
\[W = 2\pi r^{2}+\pi s^{2},\tag{79}\]
d. h. „\Sp{der Inhalt jeder gewöhnlichen Cykloide \(W\) ist so gross, als die Summe der doppelten Fläche des Erzeugungskreises \(\mathfrak{V}\) und der Fläche desjenigen Kreises, der mit jenem concentrisch ist und durch den beschreibenden Punct \(P\) geht.}“

Ist insbesondere \(s\) gleich \(r\), oder liegt der beschreibende Punct \(P\) auf der Kreislinie \(\mathfrak{V}\), so ist, wenn man in diesem Falle den Inhalt mit \(W^{1}\) bezeichnet,
\[W^{1} = 3\pi r^{2},\tag{80}\]
d. h. „\Sp{der Inhalt der gemeinen Cykloide ist dreimal so gross als die Fläche des Erzeugungskreises;}“ ein Satz, der allgemein bekannt ist.

\NFolio{S2}{135}Wenn ferner \(s\) gleich \(0\), also wenn \(P\) mit dem Mittelpuncte \(S\) des Kreises \(\mathfrak{V}\) zusammenfällt, so ist
\[w = 2\pi r^{2}, \tag{81}\]
was auch daraus erhellt, dass in diesem Falle \(w\) ein Rechteck ist, dessen Seiten beziehlich dem Radius \(r\) und dem Umfange \(2\pi r\) des Erzeugungskreises \(\mathfrak{V}\) gleich sind.

Diesen drei Fällen entsprechend hat man (\Go{or-II12-s28}{§ 28})
\[\mathfrak{W} = 2\pi r^{2}+\pi s^{2}, \tag{82}\]
\[\mathfrak{W}^{1} = 3\pi r^{2}, \tag{83}\]
\[\mathfrak{w} = 2\pi r^{2}, \tag{84}\]
d. h. „\Sp{den nämlichen Inhalt, wie die dem Puncte \(P\) entsprechende Cykloide \(W\), hat diejenige Curve \(\mathfrak{W}\), welche der Ort des Endpunctes \(\mathfrak{A}\) aller Tangenten \(A\mathfrak{A}\) des Erzeugungskreises \(\mathfrak{V}\) ist, wenn auf jeder derselben der aus ihrem Berührungspuncte \(A\) nach dem festen Pole \(P\) gehende Strahl \(PA\) gleich \(a\) abgetragen wird.}“

Die Curve \(\mathfrak{w}\) ist hier ein mit dem gegebenen Kreise \(\mathfrak{V}\) concentrischer Kreis, dessen Radius gleich \(r\sqrt{2}\) wird, was leicht zu sehen ist.

Auch der Inhalt der Ringe, die zwischen der Curve \(\mathfrak{W}\) und dem Kreise \(\mathfrak{V}\) liegen, lässt sich hier genau angeben, nämlich er ist
\[\mathfrak{W}-\mathfrak{V} = \pi r^{2}+\pi s^{2}; \quad \mathfrak{W}^{1}-\mathfrak{V} = 2\pi r^{2}; \quad \mathfrak{w}-\mathfrak{V} = \pi r^{2}. \tag{85}\]
Im zweiten Falle \(\mathfrak{W}^{1}-\mathfrak{V}\), findet kein eigentlicher Ring statt, sondern ein sichelförmiger Raum (Mond), dessen Spitzen jedoch im Puncte \(P\) an einander stossen.

\Sp{Anmerkung.} Bei der verkürzten Cykloide entsteht, wenn z. B. der Punct \(P\) in dem durch den anfänglichen Berührungspunct \(A\) gehenden Durchmesser des Kreises \(\mathfrak{V}\) und oberhalb dieses letzteren und der Basis \(G\) liegt, wie in \Go{or-fig-II12.8}{Fig. 8} auf Taf. VIII, eine Schleife \(QQ_{1}\), indem die Cykloide im Puncte \(Q\) sich selbst schneidet. Alsdann besteht ihr Inhalt, d. i. \(W\), aus den zwei Räumen
\[APQP_{1}A_{1}A+QRQ_{1}TQ,\]
oder aus den drei Stücken
\[APRA+A_{1}TP_{1}A_{1}+RQ_{1}TR.\]

\Figs{\OneFig{II12.8}{8}}
In allen analogen Fällen, die Curve \(\mathfrak{V}\) mag sein, welche man will, ist der Inhalt der Figur \(W\) auf gleiche Weise zu bestimmen.

Zieht man die Gerade \(PP_{1}\), welche die Cykloide in den Puncten \(P\) und \(P_{1}\) berührt, so entsteht der Arbelos \(PQP_{1}P\), dessen Inhalt mit dem der Schleife \(QRQ_{1}TQ\) immer einen leicht angeblichen Unterschied macht. Nämlich dieser Unterschied ist stets demjenigen zwischen dem Rechtecke \NFolio{S2}{136}\(APP_{1}A_{1}A\) und der Figur \(W\) gleich. Oder wird
\[BP = x, \text{ also } s = r+x\]
gesetzt, so ist
\[\begin{gathered} \text{Arbelos}(PQP_{1}P)-\text{Schleife}(QRQ_{1}TQ) = APP_{1}A_{1}A-W \\ = \pi(2rs-s^{2}) = \pi(r^{2}-x^{2}), \end{gathered}\]
d. h. „\Sp{der Unterschied zwischen dem Inhalt des Arbelos \(PQP_{1}\) und dem der Schleife \(QQ_{1}\) ist auch gleich dem Unterschiede zwischen der Fläche des rollenden Kreises und der Fläche desjenigen Kreises, dessen Radius \(x\) gleich \(s-r\) ist.}“

Ist also \(x\) gleich \(r\), d. h. \(s\) gleich \(2r\), so ist auch
\[PQP_{1} = QRQ_{1}TQ,\]
oder: der Arbelos hat gerade gleichen Inhalt mit der Schleife.

\Head{\HeadMark{II12-h3613}{β. Wenn die gegebene Curve V eine Ellipse ist}\(\beta\). Wenn die gegebene Curve \(\mathfrak{V}\) eine Ellipse ist.}
Aus \Go{or-II12-s28}{§ 28}, Gl. (78) und \Go{or-II12-s24}{§ 24}, Gl. (55) folgt
\[W = \pi(a^{2}+b^{2}+s^{2}); \tag{86}\]
d. h. „\Sp{rollt eine Ellipse \(\mathfrak{V}\) in ihrer Ebene auf der festen Geraden \(G\), bis sie sich ganz umgedreht hat, so beschreibt jeder mit ihr fest verbundene Punct \(P\) eine Figur \(W\), deren Inhalt gleich ist der Summe dreier Kreisflächen, welche beziehlich die halben Axen \(a\) und \(b\) der Ellipse und den Abstand \(s\) des Punctes \(P\) von ihrem Mittelpuncte \(S\) zu Radien haben.}“

Liegt insbesondere der beschreibende Punct \(P^{1}\) in der mit der Ellipse concentrischen und durch ihre Brennpuncte gehenden Kreislinie, ist also \(s^{2}\) gleich \(a^{2}-b^{2}\), so ist
\[W^{1} = 2\pi a^{2}; \tag{87}\]
d. h. „\Sp{der Inhalt der von dem Puncte \(P^{1}\) beschriebenen Figur \(W^{1}\) ist gerade doppelt so gross als die Kreisfläche, welche die grosse Axe \(2a\) der Ellipse \(\mathfrak{V}\) zum Durchmesser hat.}“

Dem Mittelpuncte \(S\) der Ellipse entspricht
\[w = \pi(a^{2}+b^{2}) = 2\pi g^{2}; \tag{88}\]
d. h. „\Sp{die von dem Mittelpuncte \(S\) der Ellipse beschriebene Figur hat einen Inhalt \(w\), der so gross ist als die Summe zweier Kreisflächen, welche die Axen der Ellipse \(\mathfrak{V}\) zu Durchmessern haben; oder doppelt so gross als die Kreisfläche, welche einen der gleichen conjugirten Durchmesser der Ellipse zum Durchmesser hat} (\Go{or-II12-s24}{§ 24}, B).

Die vorstehenden drei Formeln (86), (87) und (88) stellen zugleich auch die Inhalte der respective entsprechenden Curven \(\mathfrak{W}\), \(\mathfrak{W}^{1}\), \(\mathfrak{w}\) dar, ebenso wie oben beim Kreise (\(\alpha\)). Für die zwischen diesen Curven und \NFolio{S2}{137}der Ellipse \(\mathfrak{V}\) liegenden Räume oder Ringe hat man
\[\left\{\begin{aligned} \mathfrak{W}-\mathfrak{V} &= \pi(a^{2}+b^{2}-ab+s^{2}), \\ \mathfrak{W}^{1}-\mathfrak{V} &= a\pi(2a-b), \\ \mathfrak{w}-\mathfrak{V} &= \pi(a^{2}+b^{2}-ab). \end{aligned}\right. \tag{89}\]

\Head{\SecKey{II12-s30}\HeadMark{II12-h3618}{B. Wenn eine Figur V auf einer anderen festen Figur U rollt. § 30}B. Wenn eine Figur \(\mathfrak{V}\) auf einer anderen festen Figur \(\mathfrak{U}\) rollt.\NL § 30.}
Wenn in einer Ebene ein beliebiges convexes Vieleck \(\mathfrak{V}\), z. B. \(ABCD\) (Taf. VIII \Go{or-fig-II12.9}{Fig. 9}) auf der Aussenseite eines anderen festen convexen Vielecks \(\mathfrak{U}\) gleich \(\mathfrak{D}_{1}\mathfrak{ABCDA}_{1}\) (welches auch bloss eine aus Geraden zusammengesetzte gebrochene Linie sein kann), mit welchem es nach der Reihe gleiche Seiten hat, so lange rollt (wobei je ein Paar gleiche Seiten auf einander zu liegen kommen), bis es wieder mit der nämlichen Seite (\(DA\)), wie anfangs, auf der Basis \(\mathfrak{U}\) aufliegt, z. B. bis es in die Lage von \(A_{1}B_{1}C_{1}D_{1}\) (gleich \(ABCD\)) gelangt, so beschreibt jeder mit dem rollenden Vielecke \(\mathfrak{V}\) fest verbundene Punct \(P\) irgend eine Figur
\[W = PP_{1}P_{2}P_{3}P_{4}\mathfrak{A}_{1}\mathfrak{DCBA}P,\]
welche (wie oben in \Go{or-II12-s26}{§ 26}) aus so vielen Dreiecken und aus so vielen Kreissectoren zusammengesetzt ist, als das rollende Vieleck \(\mathfrak{V}\) Ecken hat. Die Dreiecke sind beziehlich denen gleich, in welche das Vieleck \(\mathfrak{V}\) durch die aus seinen Ecken \(A\), \(B\), \(C\), \(D\) nach dem Puncte \(P\) gezogenen Strahlen \(a\), \(b\), \(c\), \(d\) zerlegt wird; also ist ihre Summe gleich dem Inhalte dieses Vielecks \(\mathfrak{V}\). Die Kreissectoren haben beziehlich die nämlichen Strahlen \(a\), \(b\), \(c\), \(d\) zu Radien, die Ecken \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\) des Vielecks \(\mathfrak{U}\) zu Mittelpuncten, und zu Centriwinkeln die Summen der entsprechenden Nebenwinkel beider Vielecke \(\mathfrak{V}\) und \(\mathfrak{U}\). Werden also, wie früher, die Nebenwinkel des Vielecks \(\mathfrak{V}\) durch \(A\), \(B\), \(C\), \(\ldots\), diejenigen des Vielecks \(\mathfrak{U}\) durch \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) bezeichnet, so ist zufolge des Gesagten
\[\left\{\begin{aligned} W &= \mathfrak{V}+\frac{1}{2}a^{2}(A+\mathfrak{A})+\frac{1}{2}b^{2}(B+\mathfrak{B})+\frac{1}{2}c^{2}(C+\mathfrak{C})+\cdots \\ &= \mathfrak{V}+\frac{1}{2}\Sigma[a^{2}(A+\mathfrak{A})]. \end{aligned}\right. \tag{90}\]

\Figs{\OneFig{II12.9}{9}}
Aus der Uebereinstimmung dieser Gleichung mit jener obigen in \Go{or-II12-s26}{§ 26}, Gl. (63) erkennt man sogleich, dass auch für die gegenwärtige Betrachtung analoge Gesetze stattfinden, wie dort. Nämlich: wird der Schwerpunct der Ecken \(A\), \(B\), \(C\), \(\ldots\) des Vielecks \(\mathfrak{V}\), wenn denselben die Coefficienten \((A+\mathfrak{A})\), \((B+\mathfrak{B})\), \((C+\mathfrak{C})\), \(\ldots\) zugeordnet sind, durch \(\mathfrak{S}\), und werden seine Abstände von den Ecken \(A\), \(B\), \(C\), \(\ldots\) des Vielecks \(\mathfrak{V}\) und von dem Puncte \(P\) beziehlich durch \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) und \(\mathfrak{s}\) bezeichnet, so lässt sich die vorstehende Gleichung (90) in folgende verwandeln (\Go{or-II12-s7}{§ 7} und \Go{or-II12-s26}{§ 26}):
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}\Sigma(A+\mathfrak{A}), \tag{91}\] \NFolio{S2}{138}oder, da nach \Go{or-II12-s26}{§ 26}, Gl. (65)
\[\Sigma(A) = 2\pi\]
ist, so hat man, wenn
\[\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\cdots = \mathfrak{q}\]
gesetzt wird,
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}), \tag{92}\]
wobei \(\mathfrak{q}\) in der \Go{or-fig-II12.9}{Figur 9} dem Winkel \(\mathfrak{MQN}\) gleich ist, unter welchem die auf die erste und die letzte Seite (\(\mathfrak{D}_{1}\mathfrak{A}\) und \(\mathfrak{DA}_{1}\)) von \(\mathfrak{U}\) errichteten Perpendikel \(\mathfrak{MQ}\) und \(\mathfrak{NQ}\) sich schneiden.

Für die von dem Schwerpuncte \(\mathfrak{S}\) beschriebene Figur \(w\) hat man demnach
\[w = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})], \tag{93}\]
und daher folgt weiter
\[W = w+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}). \tag{94}\]
Diese Gleichung enthält folgenden Satz:

„\Sp{Wenn in einer Ebene ein beliebiges convexes Vieleck \(\mathfrak{V}\) auf der Aussenseite eines beliebigen festen convexen Vielecks \(\mathfrak{U}\), mit dem es respective gleiche Seiten hat, so lange rollt, bis es wieder mit der anfänglichen Seite auf demselben aufliegt, so beschreibt jeder mit ihm fest verbundene Punct \(P\) eine Figur \(W\), deren Inhalt ein Minimum gleich \(w\) wird, wenn der beschreibende Punct \(P\) mit dem Schwerpuncte \(\mathfrak{S}\) der Ecken des Vielecks \(\mathfrak{V}\) zusammenfällt, insofern denselben die Summen der entsprechenden Nebenwinkel beider Vielecke \(\mathfrak{V}\) und \(\mathfrak{U}\) als Coefficienten zugehören. Alle Puncte \(P\), welche gleichweit von diesem Schwerpuncte \(\mathfrak{S}\) abstehen, beschreiben Figuren \(W\) von gleichem Inhalte}“, und auch umgekehrt; „\Sp{und zwar ist für jeden Punct \(P\) der Inhalt \(W\) gerade um denjenigen Kreissector, der den Abstand \(\mathfrak{s}\) zwischen \(P\) und \(\mathfrak{S}\) zum Radius und die Summe \((2\pi+\mathfrak{q})\) aller jener Nebenwinkel zum Centriwinkel hat, grösser als jenes genannte Minimum \(w\).}“

\Head{\SecKey{II12-s31}§ 31.}
Vornehmlich zum Behufe späterer Betrachtungen mag über das Vorstehende noch Folgendes bemerkt werden:

Es ist klar, dass der Schwerpunct \(\mathfrak{S}\) sowohl direct, als auf folgendem Wege gefunden werden kann. Man suche für die Ecken \(A\), \(B\), \(C\), \(\ldots\) des Vielecks \(\mathfrak{V}\) zwei Schwerpuncte \(S\) und \(S_{1}\), indem man für den ersten \(S\) die Nebenwinkel des Vielecks \(\mathfrak{V}\) selbst, für den zweiten \(S_{1}\) die respectiven Nebenwinkel \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) des Vielecks \(\mathfrak{U}\) als zugehörige Coefficienten ansieht. \NFolio{S2}{139}Nimmt man alsdann in der Geraden \(SS_{1}\) denjenigen Punct \(\mathfrak{S}\), der sie so theilt, dass
\[S\mathfrak{S}:S_{1}\mathfrak{S} = \mathfrak{q}:2\pi, \tag{95}\]
so ist derselbe offenbar der verlangte Schwerpunct \(S\Sic{123}\). --- Sind insbesondere die Nebenwinkel eines jeden Vielecks unter sich gleich, so fallen die drei Puncte \(S\), \(S_{1}\) und \(\mathfrak{S}\) zusammen. Dasselbe kann aber auch unter anderen Bedingungen eintreffen.

Ferner kann der Inhalt der Figur \(W\) unter anderer Form, nämlich durch zwei Figuren \(\mathfrak{W}\) und \(\mathfrak{T}\) dargestellt werden. Denn wird der obige Ausdruck für \(W\), wie folgt, zerlegt (90):
\[W = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A)+\frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \mathfrak{W}+\mathfrak{T}, \tag{96}\]
und einzeln gesetzt
\[\mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A) = \mathfrak{W}; \quad \frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \mathfrak{T}, \tag{97}\]
so kann man sich unter \(\mathfrak{W}\) die nämliche Figur denken, welche bereits oben (\Go{or-II12-s27}{§ 27}) construirt worden; \(\mathfrak{T}\) aber soll diejenige Figur sein, welche durch die gesammten Kreissectoren gebildet wird, die in den Nebenwinkeln \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) des Vielecks \(\mathfrak{U}\) mit den Strahlen \(a\), \(b\), \(c\), \(\ldots\) als Radien und zwar unter der Bedingung beschrieben werden, dass alle Sectoren nach einerlei Richtung hin liegen, was wie bei \(\mathfrak{W}\) auf zwei verschiedene Arten geschehen kann.

Ueber den Inhalt der Figur \(\mathfrak{W}\) sind die wesentlichsten Relationen am genannten Orte aufgestellt; nämlich er wird ein Minimum gleich \(\mathfrak{w}\), wenn sie dem Schwerpuncte \(S\) entspricht; ausserdem ist für jeden anderen Punct \(P\)
\[\mathfrak{W} = \mathfrak{w}+\pi s^{2}, \tag{98}\]
wo \(s\) den Abstand des Punctes \(P\) von \(S\) bezeichnet.

Wird die Figur \(\mathfrak{T}\) für sich betrachtet, so folgt in ähnlicher Weise, dass ihr Inhalt dann ein Minimum gleich \(\mathfrak{t}\) wird, wenn sie dem oben genannten Schwerpuncte \(S_{1}\) entspricht, und dass für jeden anderen Punct \(P\)
\[\mathfrak{T} = \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2} \tag{99}\]
ist, wo \(s_{1}\) gleich \(PS_{1}\) und \(\mathfrak{q}\) gleich \(\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\cdots\) (\Go{or-II12-s30}{§ 30}).

Demnach hat man nach Gl. (96)
\[W = \mathfrak{W}+\mathfrak{T} = \mathfrak{w}+\pi s^{2}+\mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}. \tag{100}\]
Die Formel (99) enthält folgenden Satz:

„\Sp{Der Inhalt der Figur \(\mathfrak{T}\) ist dann ein Minimum gleich \(\mathfrak{t}\), wenn sie dem Schwerpuncte \(S_{1}\) entspricht; beliebigen Puncten \(P\), welche gleichweit vom Schwerpuncte \(S_{1}\) abstehen, entsprechen Figuren \(\mathfrak{T}\) von gleichem Inhalte}“, und auch umgekehrt; „\Sp{und zwar ist der jedesmalige Inhalt gerade um denjenigen Kreissector grösser als jenes Minimum \(\mathfrak{t}\), welcher den Abstand} \NFolio{S2}{140}\Sp{\(s_{1}\) der Puncte \(P\) von \(S_{1}\) zum Radius und den constanten Winkel \(\mathfrak{q}\) zum Centriwinkel hat.}“

\Head{\SecKey{II12-s32}§ 32.}
Bleiben alle Vorausssetzungen\Sic{124} über die Vielecke \(\mathfrak{V}\) und \(\mathfrak{U}\) die nämlichen, wie oben (\Go{or-II12-s30}{§ 30}), nur dass \(\mathfrak{V}\), statt auf der Aussenseite, jetzt auf der inneren, concaven Seite von \(\mathfrak{U}\) rollen soll; so sind dabei im Allgemeinen drei Fälle zu unterscheiden, nämlich entweder sind:

\(\alpha\)) Die Nebenwinkel \(A\), \(B\), \(C\), \(\ldots\) des Vielecks \(\mathfrak{V}\) alle grösser als die ihnen entsprechenden Nebenwinkel \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) von \(\mathfrak{U}\); oder:

\(\beta\)) die ersteren alle kleiner als die letzteren, oder endlich

\(\gamma\)) die Nebenwinkel \(A\), \(B\), \(C\), \(\ldots\) von \(\mathfrak{V}\) theils kleiner, theils grösser (oder theils, wenn man will, auch gleich) als die Nebenwinkel \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) von \(\mathfrak{U}\).

Im ersten Fall --- der am leichtesten darzustellen ist und am meisten mit dem früheren übereinstimmt, daher hier auch allein berücksichtigt werden soll --- beschreibt jeder mit dem Vieleck \(\mathfrak{V}\) fest verbundene Punct \(P\) irgend eine Figur \(W\), welche auf analoge Weise, wie oben, aus Dreiecken, deren Summe gleich \(\mathfrak{V}\) ist, und aus Kreissectoren besteht, deren Radien \(a\), \(b\), \(c\), \(\ldots\), deren Centriwinkel dagegen \(A-\mathfrak{A}\), \(B-\mathfrak{B}\), \(C-\mathfrak{C}\), \(\ldots\) sind; so dass also hier
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a^{2}(A-\mathfrak{A})] = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A)-\frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \mathfrak{W}-\mathfrak{T}, \tag{101}\]
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A-\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}(2\pi-\mathfrak{q}), \tag{102}\]
\[w = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A-\mathfrak{A})], \tag{103}\]
\[W = w+\frac{1}{2}\mathfrak{s}^{2}(2\pi-\mathfrak{q}), \tag{104}\]
\[\left\{\begin{aligned} \mathfrak{W} &= \mathfrak{w}+\pi s^{2}, \\ \mathfrak{T} &= \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \end{aligned}\right. \tag{105}\]
\[W = \mathfrak{w}+\pi s^{2}-\mathfrak{t}-\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{106}\]
wobei \(w\) und die Strahlen \(a_{1}\) (d. i. \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\)) sich auf den Punct \(\mathfrak{S}\), dagegen \(\mathfrak{w}\) und \(s\), \(\mathfrak{t}\) und \(s_{1}\) auf die Puncte \(S\), \(S_{1}\) beziehen, und die drei Puncte \(S\), \(S_{1}\) und \(\mathfrak{S}\) die Schwerpuncte der Ecken \(A\), \(B\), \(C\), \(\ldots\) des Vielecks \(\mathfrak{V}\) sind, wenn ihnen beziehlich die Winkel 1) \(A\), \(B\), \(C\), \(\ldots\), 2) \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) und 3) \(A-\mathfrak{A}\), \(B-\mathfrak{B}\), \(C-\mathfrak{C}\), \(\ldots\) als Coefficienten zugehören. --- Der gegenwärtige Schwerpunct \(\mathfrak{S}\) ist hiernach von dem obigen gleichnamigen (\Go{or-II12-s30}{§ 30}) im Allgemeinen wesentlich verschieden. Aus den vorstehenden Gleichungen folgen übrigens analoge Sätze wie dort.

\Head{\SecKey{II12-s33}§ 33.}
Lässt man die der bisherigen Betrachtung zu Grunde liegenden Vielecke \(\mathfrak{V}\) und \(\mathfrak{U}\) in Curven \(\mathfrak{V}\) und \(\mathfrak{U}\) übergehen, wobei jedoch vorläufig \(\mathfrak{V}\) geschlossen und stetig convex, dagegen \(\mathfrak{U}\) nur längs des Bogens \(\mathfrak{AA}_{1}\) \NFolio{S2}{141}(Taf. VIII \Go{or-fig-II12.10}{Fig. 10}), so weit jene auf ihr rollt, stetig convex sein soll, so bleiben die obigen Gleichungen offenbar auch noch für den gegenwärtigen Fall gültig, so dass man also auch für diese Curven unmittelbar hat (\Go{or-II12-s30}{§ 30} und \Go{or-II12-s31}{§ 31})
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a^{2}(A+\mathfrak{A})] = \mathfrak{W}+\mathfrak{T}, \tag{107}\]
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}), \tag{108}\]
\[w = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})], \tag{109}\]
\[W = w+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}), \tag{110}\]
\[\left\{\begin{aligned} \mathfrak{W} &= \mathfrak{w}+\pi s^{2}, \\ \mathfrak{T} &= \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \end{aligned}\right. \tag{111}\]
\[W = \mathfrak{w}+\pi s^{2}+\mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}. \tag{112}\]

\Figs{\OneFig{II12.10}{10}}
Der Weg jedes mit der Curve \(\mathfrak{V}\) verbundenen Punctes \(P\) --- der früher aus einer Reihe Kreisbogen bestand --- wird hier irgend eine Curve \(PP_{1}\), so dass die von \(P\) beschriebene Figur \(W\) von zwei gleichen Geraden \(P\mathfrak{A}\), \(P_{1}\mathfrak{A}_{1}\) und zwei Curven \(PP_{1}\), \(\mathfrak{AA}_{1}\) begrenzt wird, wovon die letztere als Basis allen Figuren \(W\) gemein und gleich dem Umfange der Curve \(\mathfrak{V}\) ist.

Der eigenthümliche Punct \(\mathfrak{S}\), welchem die Figur \(w\) vom kleinsten Inhalte entspricht, behält seine frühere Eigenschaft; nämlich er ist der Schwerpunct der Curve \(\mathfrak{V}\), wenn ihren einzelnen Puncten Coefficienten zugeordnet sind, die sich verhalten wie die Summen der unendlich kleinen Winkel, welche die Curven \(\mathfrak{V}\) und \(\mathfrak{U}\) in den correspondirenden Puncten mit der Tangente bilden, oder wie die Summen der correspondirenden Krümmungen beider Curven (vergl. \Go{or-II12-s28}{§ 28} und \Go{or-II12-s30}{§ 30}). Oder nach \Go{or-II12-s31}{§ 31} kann der Punct \(\mathfrak{S}\), wie folgt, gefunden werden. Nämlich von den zwei Puncten \(S\) und \(S_{1}\), welche dort zu Hülfe genommen worden, ist hier der erste \(S\) der Krümmungs-Schwerpunct der Curve \(\mathfrak{V}\) (\Go{or-II12-s22}{§ 22}); der andere \(S_{1}\) ist Schwerpunct derselben, wenn ihren einzelnen Puncten Coefficienten gegeben werden, die sich umgekehrt verhalten wie die Krümmungsradien der Basis \(\mathfrak{U}\) in den correspondirenden Puncten. Der Punct \(\mathfrak{S}\) ist alsdann der Schwerpunct der Puncte \(S\) und \(S_{1}\), insofern diesen beziehlich die Coefficienten \(2\pi\) und \(\mathfrak{q}\) zugeordnet werden, so dass also \(\mathfrak{S}\), wie früher, durch die Gleichung
\[S\mathfrak{S}:S_{1}\mathfrak{S} = \mathfrak{q}:2\pi\]
gefunden wird, wo jetzt \(\mathfrak{q}\) der Winkel ist, unter welchem die Normalen \(\mathfrak{AQ}\), \(\mathfrak{A}_{1}\mathfrak{Q}\) der Basis \(\mathfrak{U}\) in den Endpuncten des von \(\mathfrak{V}\) überrollten Bogens sich schneiden (\Go{or-II12-s30}{§ 30}).

Die Figur \(\mathfrak{W}\) ist die nämliche, welche bereits in \Go{or-II12-s28}{§ 28} näher beschrieben worden. Die Figur \(\mathfrak{T}\) entsteht zufolge \Go{or-II12-s31}{§ 31} dadurch, dass der veränderliche Strahl \(PA\) gleich \(a\) (d. h. jede Gerade aus dem festen Pole \(P\) nach irgend einem Puncte \(A\) der Curve \(\mathfrak{V}\)) auf der Tangente \(\mathfrak{AP}\) im \NFolio{S2}{142}correspondirenden Puncte \(\mathfrak{A}\) der Basis \(\mathfrak{U}\) nach constanter Richtung abgetragen, also \(\mathfrak{AP}\) gleich \(a\) genommen wird; wo dann dieses begrenzte Stück der Tangente die Fläche der Figur \(\mathfrak{T}\) gleich \(\mathfrak{PP}_{1}\mathfrak{A}_{1}\mathfrak{AP}\) beschreibt, welche somit von zwei Geraden \(\mathfrak{AP}\), \(\mathfrak{A}_{1}\mathfrak{P}_{1}\) und zwei Curven \(\mathfrak{AA}_{1}\), \(\mathfrak{PP}_{1}\) begrenzt wird, von welchen die letztere der Ort des Endpunctes der Tangente ist. Durch \(\mathfrak{w}\) und \(\mathfrak{t}\) sind die kleinsten Inhalte der Figuren \(\mathfrak{W}\) und \(\mathfrak{T}\) bezeichnet, die stattfinden, wenn diese beziehlich den Schwerpuncten \(S\) und \(S_{1}\) entsprechen. Endlich sind \(s\) und \(s_{1}\) die Entfernungen des Punctes \(P\) von den Schwerpuncten \(S\) und \(S_{1}\).

Die obigen Gleichungen enthalten hiernach unter anderen folgenden Satz:

„\Sp{Wenn in einer Ebene eine geschlossene, stetig convexe Curve \(\mathfrak{V}\) auf einer beliebigen festen, convexen Curve \(\mathfrak{U}\) rollt, bis sie wieder mit dem anfänglichen Puncte (\(A\)) auf dieser aufliegt, so beschreibt jeder mit ihr verbundene Punct \(P\) irgend eine Figur \(W\), deren Inhalt dann ein Minimum gleich \(w\) wird, wenn der beschreibende Punct der oben genannte Schwerpunct \(\mathfrak{S}\) der Curve \(\mathfrak{V}\) ist. Puncte \(P\), welche von diesem Schwerpuncte \(\mathfrak{S}\) gleich weit abstehen, beschreiben Figuren \(W\) von gleichem Inhalte}“, und auch umgekehrt; „\Sp{und zwar übertrifft dieser Inhalt jenes Minimum \(w\) jedesmal gerade um den Kreissector, welcher den Abstand \(\mathfrak{s}\) des Punctes \(P\) von \(\mathfrak{S}\) zum Radius und den constanten Winkel \(2\pi+\mathfrak{q}\) zum Centriwinkel hat} (110).“

Ueber die Figur \(\mathfrak{T}\) wird im Folgenden ein allgemeiner Satz aufgestellt werden.

\Sp{Anmerkung.} Rollt die Curve \(\mathfrak{V}\) auf der concaven Seite der Basis \(\mathfrak{U}\), und findet dabei der besondere Umstand statt, dass in je zwei entsprechenden Puncten beider Curven die erste \(\mathfrak{V}\) grössere Krümmung hat als die andere \(\mathfrak{U}\), so erhält man analoge Gleichungen, wie vorhin, nämlich man hat nur in diesen
\[-\mathfrak{A}, \quad -\mathfrak{q}, \quad -\mathfrak{T}, \quad -\mathfrak{t}\]
beziehlich statt
\[+\mathfrak{A}, \quad +\mathfrak{q}, \quad +\mathfrak{T}, \quad +\mathfrak{t}\]
zu setzen, um jene zu erhalten (\Go{or-II12-s32}{§ 32}). Auch wenn umgekehrt die Curve \(\mathfrak{V}\) in jedem Puncte kleinere Krümmung hat als die Basis \(\mathfrak{U}\) im entsprechenden Puncte, lassen sich analoge Formeln aufstellen.

\Head{\SecKey{II12-s34}§ 34.}
Die vorstehende Betrachtung (\Go{or-II12-s33}{§ 33}) kann dadurch verallgemeinert werden, dass man die Bedingung: „die Curve \(\mathfrak{V}\) solle geschlossen sein und so lange rollen, bis sie wieder mit dem anfänglichen Puncte auf der \NFolio{S2}{143}Basis \(\mathfrak{U}\) aufliege“ weglässt und vielmehr annimmt, sie rolle um einen beliebigen Bogen, etwa um den Bogen \(ACB\) gleich \(\mathfrak{ACB}\) (Taf. VIII \Go{or-fig-II12.11}{Fig. 11}), dabei jedoch immer noch die Bedingung festhält, „dass von den beiden Bogen, dem rollenden \(AB\) und dem überrollten festen \(\mathfrak{AB}\), keiner einen singulären Punct habe.“ Unter diesen Umständen gelangt man in der That zu umfassenderen Resultaten und es sind dieselben durch das nämliche einfache und anschauliche Verfahren zu beweisen, wie die bisherigen.

\Figs{\OneFig{II12.11}{11}}
Denn ebenso, wie vorhin, folgt auch für den gegenwärtigen Fall, dass die von irgend einem mit der rollenden Curve \(AB\) (oder \(\mathfrak{V}\)) verbundenen Puncte \(P\) beschriebene Figur \(W\) gleich \(PP_{1}\mathfrak{BCA}P\) ihrem Inhalte nach gleich ist der Summe zweier anderen Figuren \(\mathfrak{W}\) gleich \(PA\mathfrak{PP}_{2}BP\) und \(\mathfrak{T}\) gleich \(\mathfrak{APP}_{1}\mathfrak{BCA}\), welche auf die früher angegebene Weise entstehen (\Go{or-II12-s28}{§ 28} und \Go{or-II12-s33}{§ 33}). Die Figur \(\mathfrak{W}\) besteht aber selbst aus zwei anderen Figuren \(F\) und \(T\), von welchen die erste \(F\) gleich Sector \(PACBP\), und die andere \(T\) gleich \(A\mathfrak{PP}_{2}BCA\), so dass also
\[W = F+T+\mathfrak{T}. \tag{113}\]

Für die Figuren \(T\) und \(\mathfrak{T}\), jede für sich betrachtet, hat man zunächst, dem Früheren gemäss, nachstehende Formeln:
\[T = \frac{1}{2}\Sigma(a^{2}A) = \frac{1}{2}\Sigma(a_{1}^{2}A)+\frac{1}{2}qs^{2}, \tag{114}\]
\[\mathfrak{T} = \frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \frac{1}{2}\Sigma(a_{1}^{2}\mathfrak{A})+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{115}\]
\[t = \frac{1}{2}\Sigma(a_{1}^{2}A) \text{ und } \mathfrak{t} = \frac{1}{2}\Sigma(a_{1}^{2}\mathfrak{A}), \tag{116}\]
\[T = t+\frac{1}{2}qs^{2} \text{ und } \mathfrak{T} = \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{117}\]
wobei \(t\) und \(\mathfrak{t}\) die kleinsten Werthe von \(T\) und \(\mathfrak{T}\) bezeichnen, welche stattfinden, wenn der Pol \(P\) beziehlich mit dem Schwerpuncte \(S\) oder \(S_{1}\) zusammenfällt, d. h. mit dem Krümmungs-Schwerpuncte \(S\) des Bogens \(AB\), oder mit dem Schwerpuncte \(S_{1}\) desselben Bogens, wofern die Gewichte seiner einzelnen Puncte sich verhalten wie die Krümmungen des Bogens \(\mathfrak{AB}\) in den correspondirenden Puncten. Der Strahl \(a_{1}\) repräsentirt die Abstände sowohl des Punctes \(S\) als des Punctes \(S_{1}\) von den verschiedenen Puncten des Bogens \(AB\); \(s\) und \(s_{1}\) sind die Entfernungen des Punctes \(P\) von \(S\) und \(S_{1}\); und endlich sind \(q\) und \(\mathfrak{q}\) die Winkel zwischen den Normalen \(AQ\) und \(BQ\), \(\mathfrak{AQ}\) und \(\mathfrak{BQ}\) in den Endpuncten der Bogen \(AB\), \(\mathfrak{AB}\).

In der Geraden \(SS_{1}\) gleich \(d\) nehme man den Punct \(\mathfrak{S}\) so, dass
\[S\mathfrak{S}:S_{1}\mathfrak{S} = \mathfrak{q}:q,\]
dass also \(\mathfrak{S}\) der Schwerpunct von \(S\) und \(S_{1}\) ist, wenn diesen die Coefficienten \(q\) und \(\mathfrak{q}\) zugehören (oder der Schwerpunct des Bogens \(AB\) in Rücksicht der Krümmungs-Summen beider Bogen \(AB\) und \(\mathfrak{AB}\) in ihren entsprechenden Puncten). Wird ferner \(P\mathfrak{S}\) gleich \(\mathfrak{s}\) gesetzt, so hat man \NFolio{S2}{144}für die Summe beider Figuren \(T\) und \(\mathfrak{T}\)
\[T+\mathfrak{T} = t+\mathfrak{t}+\frac{1}{2}qs^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2} = t+\mathfrak{t}+\frac{1}{2}\frac{q\mathfrak{q}}{q+\mathfrak{q}}d^{2}+\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}, \tag{118}\]
\[T_{1}+\mathfrak{T}_{1} = t+\mathfrak{t}+\frac{1}{2}\frac{q\mathfrak{q}}{q+\mathfrak{q}}d^{2}, \tag{119}\]
\[T+\mathfrak{T} = T_{1}+\mathfrak{T}_{1}+\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}, \tag{120}\]
wo \(T_{1}\) und \(\mathfrak{T}_{1}\) die Stelle von \(T\) und \(\mathfrak{T}\) in dem Falle vertreten, wenn \(P\) in den genannten Schwerpunct \(\mathfrak{S}\) fällt, ein Fall, in welchem, wie man sieht, die Summe \(T+\mathfrak{T}\) ein Minimum wird (120).

Nun kann ferner der Sector \(F\) immer als Differenz (oder als Summe) von zwei anderen Figuren angesehen werden, nämlich des Segmentes
\[ACBDA = G\]
und des Dreiecks
\[APB = \frac{1}{2}by,\]
dessen gegebene Grundlinie \(AB\) gleich \(b\) und die veränderliche Höhe \(PE\) gleich \(y\) ist, so dass also
\[F = G-\frac{1}{2}by.\]

Hierdurch und vermöge der Gl. (120) geht die Formel (113) in folgende über:
\[W = G+T_{1}+\mathfrak{T}_{1}+\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}-\frac{1}{2}by, \tag{121}\]
wo rechts alle Grössen, ausser \(\mathfrak{s}\) und \(y\), constant sind. Diese zwei Veränderlichen lassen sich aber durch eine einzige ersetzen. Aus \(\mathfrak{S}\) auf die Sehne \(AB\) fälle man das Perpendikel \(\mathfrak{S}D\) gleich \(p\), nehme in der Verlängerung desselben, hinter \(\mathfrak{S}\), den Punct \(R\) so, dass
\[\mathfrak{S}R = \frac{b}{2(q+\mathfrak{q})}, \tag{122}\]
so ist, wenn \(PR\) gleich \(r\) gesetzt wird (durch Hülfe des Perpendikels von \(P\) auf \(\mathfrak{S}D\)),
\[r^{2}-\mathfrak{s}^{2} = (RD-y)^{2}-(\mathfrak{S}D-y)^{2},\]
und daraus folgt:
\[\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}-\frac{1}{2}by = \frac{1}{2}(q+\mathfrak{q})r^{2}-\frac{1}{4}b\left(2p+\frac{b}{2(q+\mathfrak{q})}\right), \tag{123}\]
und mithin geht Gl. (121) über in
\[W = G+T_{1}+\mathfrak{T}_{1}-\frac{1}{4}b\left(2p+\frac{b}{2(q+\mathfrak{q})}\right)+\frac{1}{2}(q+\mathfrak{q})r^{2}, \tag{124}\]
wo nunmehr rechts \(r\) die einzige veränderliche Grösse ist. Der Inhalt der Figur \(W\) ändert sich demnach mit der Entfernung \(r\) des beschreibenden Punctes \(P\) von dem ausgezeichneten Puncte \(R\) zugleich, und zwar ist seine Zu- oder Abnahme dem Quadrate dieser Entfernung proportional, so dass \NFolio{S2}{145}\(W\) ein Minimum gleich \(w\) wird, wenn \(r\) gleich \(0\), d. h. wenn \(P\) in \(R\) fällt. Also ist
\[w = G+T_{1}+\mathfrak{T}_{1}-\frac{1}{4}b\left(2p+\frac{b}{2(q+\mathfrak{q})}\right), \tag{125}\]
und
\[W = w+\frac{1}{2}(q+\mathfrak{q})r^{2}. \tag{126}\]

Die wesentlichsten Sätze aus dieser Betrachtung sind folgende:

\(a\). „\Sp{Wenn in einer Ebene ein beliebiger, stetig convexer Curvenbogen \(AB\) auf der convexen Seite irgend eines anderen stetig convexen, festen Curvenbogens \(\mathfrak{AB}\) rollt, so beschreibt jeder mit der rollenden Curve fest verbundene Punct \(P\) irgend eine Figur \(W\), deren Inhalt dann ein Minimum gleich \(w\) wird, wenn jener Punct der oben construirte besondere Punct \(R\) ist. Puncte \(P\), welche gleich weit von diesem eigenthümlichen Puncte \(R\) entfernt sind, also in irgend einer um \(R\) beschriebenen Kreislinie liegen, erzeugen gleich grosse Figuren \(W\),}“ und auch umgekehrt; „\Sp{und zwar ist ihr Inhalt gerade um den Sector des genannten Kreises, dessen Centriwinkel gleich \(q+\mathfrak{q}\), also constant ist, grösser als jener kleinste Inhalt \(w\)} (126).“

\(b\). 1) „\Sp{Bewegt sich eine veränderliche Tangente \(A\mathfrak{P}\) an einem stetig convexen Curvenbogen \(ACB\) unter der Bedingung, dass sie in jedem Augenblicke dem Strahle \(PA\) gleich ist, welcher ihren Berührungspunct (\(A\)) mit irgend einem festen Pole \(P\) in der Ebene der Curve verbindet, so beschreibt sie irgend eine Figur \(T\), deren Inhalt dann ein Minimum gleich \(t\) wird, wenn jener Pol der Krümmungs-Schwerpunct \(S\) des gegebenen Bogens \(ACB\) ist. Polen \(P\), welche in irgend einer um \(S\) beschriebenen Kreislinie liegen, entsprechen Figuren \(T\) von gleichem Inhalte, der jedesmal gerade um einen Sector jenes Kreises, welcher den constanten Winkel \(q\) zum Centriwinkel hat, grösser ist als jener kleinste \(t\)} (117).“ Und

2) „\Sp{Ist ausser dem Bogen \(AB\) noch irgend ein anderer stetig convexer Bogen \(\mathfrak{ACB}\) von gleicher Länge gegeben, und bewegt sich an demselben die Tangente \(\mathfrak{AP}\) unter der Bedingung, dass sie stets dem Strahle \(AP\) gleich ist, welcher den ihrem Berührungspuncte correspondirenden Punct in der Curve \(AB\) mit dem festen Pole \(P\) verbindet, so beschreibt sie irgend eine Figur \(\mathfrak{T}\), deren Inhalt ein Minimum gleich \(\mathfrak{t}\) wird, wenn der Pol der oben bestimmte Schwerpunct \(S_{1}\) des Bogens \(AB\) ist; liegt der Pol \(P\) in irgend einer um \(S_{1}\) beschriebenen Kreislinie, so nimmt der Inhalt von \(\mathfrak{T}\) gerade um einen Sector dieses Kreises, dessen Centriwinkel dem constanten Winkel \(\mathfrak{q}\) gleich ist, zu} (117).“

\NFolio{S2}{146}3) „\Sp{Werden für einen und denselben Pol \(P\) die beiden Figuren \(T\) und \(\mathfrak{T}\) zugleich betrachtet, so ist ihre Summe \(T+\mathfrak{T}\) dann ein Minimum gleich \(T_{1}+\mathfrak{T}_{1}\), wenn der Pol der Schwerpunct \(\mathfrak{S}\) ist} (d. h. der Schwerpunct des Bogens \(AB\) in Rücksicht der Krümmungs-Summen beider Bogen \(AB\) und \(\mathfrak{AB}\) in den correspondirenden Puncten, oder der Schwerpunct der Puncte \(S\) und \(S_{1}\) in Rücksicht der Coefficienten \(q\) und \(\mathfrak{q}\)). \Sp{Liegt aber der Pol \(P\) in einer Kreislinie, deren Mittelpunct \(\mathfrak{S}\) ist, so nimmt die Summe \(T+\mathfrak{T}\) um einen Sector dieses Kreises zu, dessen Centriwinkel immer gleich \(q+\mathfrak{q}\) ist} (120).“

\Sp{Anmerkung} 1. Die Tangente \(A\mathfrak{P}\) oder \(\mathfrak{AP}\) kann vom Berührungspuncte aus nach zwei entgegengesetzten Richtungen genommen werden, wodurch zugleich zwei verschiedene Figuren \(T\) und \(T_{1}\), oder \(\mathfrak{T}\) und \(\mathfrak{T}_{1}\) entstehen, aber jedesmal haben beide unter sich gleichen Inhalt, so dass immer \(T\) gleich \(T_{1}\), oder \(\mathfrak{T}\) gleich \(\mathfrak{T}_{1}\) (vergl. \Go{or-II12-s28}{§ 28}).

2. Der letzte Satz (\(b\), 3) findet ähnlicherweise statt, wenn ausser dem Bogen \(\mathfrak{ABC}\Sic{125}\) noch mehrere andere Bogen \(\mathfrak{A}_{1}\mathfrak{B}_{1}\), \(\mathfrak{A}_{2}\mathfrak{B}_{2}\), \(\ldots\) unter denselben Bedingungen gegeben sind, denen dann ebenfalls Schwerpuncte \(S_{2}\), \(S_{3}\), \(\ldots\), so wie Winkel \(\mathfrak{q}_{1}\), \(\mathfrak{q}_{2}\), \(\ldots\) und Figuren \(\mathfrak{T}_{1}\), \(\mathfrak{T}_{2}\), \(\ldots\) entsprechen. Nämlich ebenso wird alsdann die Summe \(T+\mathfrak{T}+\mathfrak{T}_{1}+\mathfrak{T}_{2}+\cdots\) ein Minimum gleich \(m\), wenn der Pol \(P\) in den Schwerpunct \(\mathfrak{S}\) der Puncte \(S\), \(S_{1}\), \(S_{2}\), \(S_{3}\), \(\ldots\) fällt, wofern diesen die Coefficienten \(q\), \(\mathfrak{q}\), \(\mathfrak{q}_{1}\), \(\mathfrak{q}_{2}\), \(\ldots\) zugeordnet sind; und ausserdem hat man für einen beliebigen Pol \(P\), wenn \(P\mathfrak{S}\) gleich \(r\) gesetzt wird, die Relation
\[T+\mathfrak{T}+\mathfrak{T}_{1}+\mathfrak{T}_{2}+\cdots = m+\frac{1}{2}(q+\mathfrak{q}+\mathfrak{q}_{1}+\mathfrak{q}_{2}+\cdots)r^{2}. \tag{127}\]

Die Richtigkeit dieser Angaben folgt leicht aus \Go{or-II12-s7}{§ 7}.

3. Soll in Ansehung des obigen Satzes \(a\)) unter allen Puncten \(P\), die in der rollenden Curve \(\mathfrak{V}\) (wovon \(ACB\) nur ein begrenztes Stück ist) selbst liegen, derjenige gefunden werden, welcher die kleinste oder grösste Figur \(W\) beschreibt, so ist klar, dass derselbe nur der Fusspunct einer Normale sein kann, die aus dem eigenthümlichen Puncte \(R\) auf die Curve \(\mathfrak{V}\) gefällt wird. Ebenso verhält es sich, wenn der Punct \(P\) in irgend einer anderen, in der Ebene der \(\mathfrak{V}\) gegebenen Curve liegen soll. --- Dasselbe kann auch über die Sätze \(b\)) bemerkt werden.

\Head{\SecKey{II12-s35}§ 35.}
Durch die vorstehende Betrachtung (\Go{or-II12-s34}{§ 34}) sind wir zu den allgemeinsten Resultaten gelangt. Denn nicht nur umfassen dieselben die meisten früheren als besondere Fälle, sondern es folgen daraus noch zahlreiche andere specielle Sätze, wofern man nämlich in Rücksicht der gegebenen Elemente bestimmte Einschränkungen und Modificationen eintreten \NFolio{S2}{147}lässt\Fn{Da man sich in älterer und in neuerer Zeit so vielfach mit Betrachtung der durch Rollen erzeugten Curven (\Sp{Roulettes}) beschäftigt hat, so dürfte es wohl auffallend scheinen, dass das obige einfache und allgemeine Gesetz, dem die Quadratur je eines Systems solcher Curven unterworfen ist, so lange verborgen bleiben konnte.}. Dahin gehört unter anderem, dass die Winkel \(q\) und \(\mathfrak{q}\) bestimmte Werthe haben (wie z. B. wenn \(q\) gleich \(2\pi\) und die Curve \(\mathfrak{V}\) geschlossen, also die Sehne \(AB\) gleich \(0\) ist, wodurch man zu den Resultaten in \Go{or-II12-s33}{§ 33} gelangt), dass die eine oder die andere gegebene Curve \(\mathfrak{V}\) oder \(\mathfrak{U}\) in eine Gerade übergeht, dass ferner die eine oder die andere, oder dass beide zugleich in bestimmte einfache Curven übergehen, etwa in Kreise, u. s. w.

Von solchen speciellen Sätzen mögen hier noch folgende Platz finden:

I. \Sp{Wenn die Basis \(\mathfrak{AB}\) eine Gerade wird und}

1) \Sp{\(ACB\) ein beliebiger Curvenbogen bleibt.}

In diesem Falle wird \(\mathfrak{q}\) gleich \(0\), \(\mathfrak{T}\) gleich \(0\) und \(S_{1}\) verschwindet oder kommt nicht in Betracht, so dass \(\mathfrak{S}\) mit \(S\) zusammenfällt. Daher wird der ausgezeichnete Punct \(R\) gefunden, wenn man aus dem Krümmungs-Schwerpuncte \(S\) des rollenden Bogens \(AB\) auf die Sehne \(AB\) das Perpendikel \(SD\) fällt und auf dessen Verlängerung über \(S\) hinaus den Punct \(R\) so nimmt, dass (122)
\[RS = \frac{b}{2q}. \tag{128}\]

Die obige Formel (126) reducirt sich hier auf folgende:
\[W = w+\frac{1}{2}qr^{2}. \tag{129}\]
Das heisst:

„\Sp{Rollt ein stetig convexer Curvenbogen \(AB\) auf einer festen Geraden \(\mathfrak{AB}\), so beschreibt jeder mit ihm verbundene Punct \(P\) irgend eine Figur \(W\), die am kleinsten wird, nämlich gleich \(w\), wenn jener Punct der vorgenannte Punct \(R\) ist. Puncte \(P\), welche in irgend einer um \(R\) beschriebenen Kreislinie liegen, erzeugen Figuren \(W\), deren Inhalt gerade um einen dem Centriwinkel \(q\) entsprechenden Sector des Kreises grösser als jener kleinste Inhalt \(w\) ist.}“

\Sp{Anmerkung.} Da auch hier, ebenso wie in \Go{or-II12-s21}{§ 21}, die Figur \(W\) allemal gerade doppelt so gross ist, als die dem nämlichen Puncte \(P\) entsprechende Fusspuncten-Figur \(V\) in Bezug auf den gegebenen Bogen \(AB\), was sich gleicherweise zeigen lässt, so ist die Figur \(V\) demselben Gesetze unterworfen, wie die Figur \(W\), d. h. „\Sp{ihr Inhalt wird ein Minimum, gleich \(v\), wenn sie dem ausgezeichneten Puncte \(R\) entspricht; für einen beliebigen anderen Punct \(P\) ist, wenn \(PR\) gleich \(r\) gesetzt wird,}
\[V = v+\frac{1}{4}qr^{2}, \tag{130}\] \NFolio{S2}{148}\Sp{also die Inhalts-Zunahme ist gerade die Hälfte des Kreissectors, der \(r\) zum Radius und \(q\) zum Centriwinkel hat.}“

2) \Sp{Wenn \(AB\) insbesondere ein Kreisbogen ist.}

Dann wird \(Q\) der Mittelpunct des Kreises, also \(q\) der Centriwinkel über dem Bogen \(AB\), und dann fällt der Krümmungs-Schwerpunct \(S\) offenbar mit dem gewöhnlichen Schwerpuncte des Bogens \(AB\) zusammen, so dass sein Abstand vom Mittelpunct, wie bekannt
\[QS = \frac{b}{q}. \tag{131}\]

Diese Gerade \(QS\) steht auf der Sehne \(AB\) gleich \(b\) senkrecht; daher liegt auch der ausgezeichnete Punct \(R\) in ihr, und seine Entfernung vom Mittelpuncte \(Q\) ist nach den Gl. (128) und (131)
\[QR = QS+SR = \frac{3b}{2q}, \tag{132}\]
also: „\Sp{gleich der dreifachen Sehne, dividirt durch den doppelten Centriwinkel.}“ Man erkennt daraus, dass \(R\) sowohl innerhalb als jenseits des Kreises liegen kann, je nachdem nämlich \(3b < 2qa\) oder \(3b > 2qa\), wenn \(a\) der Radius des Kreises ist. Ist
\[3b = 2qa = 2ACB,\]
also der Bogen gerade anderthalbmal so gross als die Sehne, so fällt \(R\) in den Bogen \(AB\) selbst und zwar in dessen Mitte.

Da \(\mathfrak{T}\) gleich \(0\) (1), so ist nach Gl. (113):
\[W = F+T,\]
und wenn \(P\) im Mittelpuncte \(Q\) des Kreises liegt, so ist
\[F = \frac{1}{2}qa^{2},\]
und nach Gl. (114)
\[T = \frac{1}{2}qa^{2},\]
daher ist für diesen besonderen Fall (was auch unmittelbar folgt, da die von \(Q\) beschriebene Figur \(W_{1}\) ein Rechteck ist, dessen Seiten \(a\) und \(qa\) gleich \(ACB\) sind)
\[W_{1} = qa^{2},\]
und daher folgt für die von \(R\) beschriebene kleinste Figur nach den Gl. (129) und (132)
\[w = qa^{2}-\frac{1}{2}q\left(\frac{3b}{2q}\right)^{2} = qa^{2}-\frac{9}{8q}b^{2} = a^{2}\left(q-\frac{9}{2q}\sin^{2}(\frac{1}{2}q)\right). \tag{133}\]

Für die von einem beliebigen Puncte \(P\) beschriebene Figur folgt nunmehr nach Gl. (129)
\[W = qa^{2}-\frac{9}{8q}b^{2}+\frac{1}{2}qr^{2}. \tag{134}\]

\NFolio{S2}{149}Die Figuren \(W\) und \(w\) sind hier bestimmte Stücke von gewöhnlichen Cykloiden (gestreckte oder verkürzte), nämlich solche Stücke, welche von einem Cykloidenbogen \(PP_{1}\), den beiden Normalen in seinen Endpuncten \(P\mathfrak{A}\) und \(P_{1}\mathfrak{B}\), und der zwischen den letzteren liegenden (geradlinigen) Strecke \(\mathfrak{AB}\) der Basis begrenzt werden. Die Formeln (133) und (134) geben die Quadratur dieser Stücke mittelst der gegebenen Elemente.

In dem oben genannten besonderen Falle, wo \(3b\) gleich \(2qa\) ist und \(R\) in die Mitte des Bogens \(AB\) fällt, besteht die kleinste Figur \(w\) aus zwei einander gleichen Sectoren der sogenannten gemeinen Cykloide, und alsdann ist
\[W = \frac{1}{2}q(a^{2}+r^{2}).\]

Insbesondere kann auch \(w\) gleich \(0\) werden, nämlich in dem Falle, wo
\[qa:b = 3:\sqrt{8}, \quad \text{Gl. (133)}\]
d. h. wo der Bogen \(ACB\) sich zur Sehne \(AB\) verhält, wie \(3\) zu \(\sqrt{8}\). Alsdann ist \(W\) gleich \(\frac{1}{2}qr^{2}\), und \(R\) liegt jenseits des Kreises.

II. \Sp{Wenn \(ACB\) in eine Gerade übergeht und}

1) \Sp{die Basis \(\mathfrak{AB}\) eine beliebige Curve bleibt.}

In diesem Falle ist offenbar
\[T = 0, \quad G = 0 \text{ und } q = 0,\]
und deshalb verschwindet der Punct \(S\); daher vereinigt sich der Punct \(\mathfrak{S}\) mit \(S_{1}\), dieser aber liegt in der Geraden \(AB\) selbst, nämlich er ist ihr Schwerpunct, wenn sie so schwer gedacht wird, dass die Gewichte ihrer einzelnen Puncte sich verhalten, wie die Krümmungen der Basis \(\mathfrak{AB}\) in den correspondirenden Puncten. Daher wird ferner der ausgezeichnete Punct \(R\) erhalten, wenn man in dem Puncte \(S_{1}\) auf der Geraden \(AB\) gleich \(b\) ein Perpendikel errichtet (nach der Basis \(\mathfrak{AB}\) hin) und in demselben \(R\) so nimmt, dass (122)
\[S_{1}R = \frac{b}{2\mathfrak{q}} = \beta. \tag{135}\]

Hiernach reduciren sich die obigen Formeln (125) und (126) --- da auch \(p\) gleich \(0\), weil \(S_{1}\) in \(AB\) liegt --- auf folgende:
\[w = \mathfrak{t}-\frac{1}{4}b\frac{b}{2\mathfrak{q}} = \mathfrak{t}-\frac{1}{2}\mathfrak{q}\beta^{2}, \tag{136}\]
\[W = w+\frac{1}{2}\mathfrak{q}r^{2} = \mathfrak{t}-\frac{1}{8\mathfrak{q}}b^{2}+\frac{1}{2}\mathfrak{q}r^{2} = \mathfrak{t}+\frac{1}{2}\mathfrak{q}(r^{2}-\beta^{2}). \tag{137}\]
Also: „\Sp{Wälzt sich eine Gerade \(AB\)} (von dem einen Endpuncte \(A\) bis zum anderen \(B\)) \Sp{auf irgend einer festen, stetig convexen Curve \(\mathfrak{AB}\), so beschreibt unter allen mit ihr fest verbundenen Puncten} (d. h. die ihre Lage gegen die Gerade \(AB\), während diese sich bewegt, nicht ändern) \Sp{der besonders bestimmte Punct \(R\) die kleinste Figur \NFolio{S2}{150}\(w\); die von irgend einem anderen Puncte \(P\) beschriebene Figur \(W\) ist jedesmal um den Kreissector, dessen Radius \(r\) gleich \(PR\) und dessen Centriwinkel \(\mathfrak{q}\)} (gleich dem Winkel zwischen den Normalen in den Endpuncten der Basis \(\mathfrak{AB}\)) \Sp{grösser als jene.}“

Für den besonderen Fall, wo \(r\) gleich \(\beta\) ist, und somit der Punct \(P\) in der mit dem Radius \(\beta\) gleich \(RS_{1}\) um den Punct \(R\) beschriebenen Kreislinie liegt, hat man nach Gl. (137)
\[W_{1} = \mathfrak{t}; \tag{138}\]
und in der That fällt die von dem in dieser Kreislinie liegenden Puncte \(S_{1}\) beschriebene Figur mit der Figur \(\mathfrak{t}\) zusammen.

Unter allen Puncten, welche in der Geraden \(AB\) selbst liegen, beschreibt \(S_{1}\) die kleinste Figur \(\mathfrak{t}\); jeder aber beschreibt eine Evolvente der Curve \(\mathfrak{AB}\) (oder vielmehr zwei Bogen derselben, nur der Endpunct \(A\) oder \(B\) beschreibt bloss einen Bogen), so dass also in diesem Falle die Figur \(W\) irgend ein bestimmtes Stück der Evolvente ist (im Allgemeinen zwei Sectoren derselben); zudem fällt \(W\) mit der durch \(\mathfrak{T}\) bezeichneten Figur zusammen (\Go{or-II12-s34}{§ 34}), und in der That geben die Formeln (117) und (137) für beide den nämlichen Inhalt, indem \(r\), \(\beta\) und \(s_{1}\) die Seiten eines rechtwinkligen Dreiecks sind, so dass
\[r^{2}-\beta^{2} = s_{1}^{2}\]
ist.

2) \Sp{Wenn die Basis \(\mathfrak{AB}\) insbesondere ein Kreisbogen ist,} dann liegt \(S_{1}\) nothwendig in der Mitte der Geraden \(AB\). Der Radius der Basis sei gleich \(\alpha\); so ist der überrollte Bogen
\[\mathfrak{AB} = \mathfrak{q}\alpha = b,\]
und folglich nach Gl. (135):
\[\beta = \frac{1}{2}\alpha, \tag{139}\]
d. h. „\Sp{der Abstand \(\beta\) des ausgezeichneten Punctes \(R\) von der Geraden \(AB\) ist halb so gross als der Radius \(\alpha\) der Basis, so dass er also constant bleibt, wenn der letztere gegeben ist, mag die rollende Gerade \(AB\) grösser oder kleiner angenommen werden; zudem liegt \(R\) nach der Basis \(\mathfrak{AB}\) hin, und das aus ihm auf \(AB\) gefällte Perpendikel trifft die Mitte \(S_{1}\) der letzteren.}“

Die von dem Puncte \(S_{1}\) beschriebene Figur \(\mathfrak{t}\) (137) besteht hier aus zwei gleichen Sectoren der Evolvente des Grundkreises, wenn dieser von der Mitte \(\mathfrak{S}_{1}\) des gegebenen Bogens \(\mathfrak{AB}\) bis zu dessen Endpuncten \(\mathfrak{A}\) und \(\mathfrak{B}\) abgewickelt wird. Daher ist
\[\mathfrak{t} = \frac{1}{24}\mathfrak{q}b^{2} = \frac{1}{24}\mathfrak{q}(\mathfrak{q}\alpha)^{2} = \frac{1}{6}\mathfrak{q}^{3}\beta^{2}, \tag{140}\] \NFolio{S2}{151}und nach den Gl. (136) und (137)
\[w = \frac{\mathfrak{q}^{2}-3}{24\mathfrak{q}}b^{2} = \frac{\mathfrak{q}^{2}-3}{24}\mathfrak{q}\alpha^{2} = \frac{\mathfrak{q}^{2}-3}{6}\mathfrak{q}\beta^{2}, \tag{141}\]
\[W = \frac{\mathfrak{q}^{2}-3}{24\mathfrak{q}}b^{2}+\frac{1}{2}\mathfrak{q}r^{2} = \frac{\mathfrak{q}^{2}-3}{24}\mathfrak{q}a^{2}\Sic{126}+\frac{1}{2}\mathfrak{q}r^{2} = \frac{\mathfrak{q}^{2}-3}{6}\mathfrak{q}\beta^{2}+\frac{1}{2}\mathfrak{q}r^{2}. \tag{142}\]

Die von dem Puncte \(R\) beschriebene kleinste Figur \(w\) kann, wie man sieht (141), negativ oder positiv werden; auch wird insbesondere \(w\) gleich \(0\), wenn der Winkel \(\mathfrak{q}\) gleich \(\sqrt{3}\), oder \(b\) gleich \(\alpha\sqrt{3}\); alsdann ist die von irgend einem Puncte \(P\) beschriebene Figur
\[W = \frac{1}{2}r^{2}\sqrt{3}, \tag{143}\]
d. h. \Sp{gleich dem doppelten Inhalte des gleichseitigen Dreiecks über dem Abstande des Punctes \(P\) von \(R\).}“

Liegt der Punct \(P\) in der rollenden Geraden \(AB\) selbst und wird \(PS_{1}\) gleich \(s_{1}\) gesetzt, so ist
\[r^{2} = \beta^{2}+s_{1}^{2},\]
und daher hat man nach Gl. (142)
\[W = \frac{1}{24}\mathfrak{q}b^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2} = \frac{1}{24}\mathfrak{q}^{3}\alpha^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2} = \frac{1}{6}\mathfrak{q}^{3}\beta^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{144}\]
wo jetzt \(W\) ein bestimmtes Stück irgend einer Evolvente des Grundkreises ist, welches von einem Bogen \(PP_{1}\) derselben, den Normalen \(P\mathfrak{A}\) und \(P_{1}\mathfrak{B}\) in dessen Endpuncten und dem correspondirenden Bogen \(\mathfrak{AB}\) der Basis begrenzt wird.

Es ist klar, dass auch in anderen Fällen der Schwerpunct \(S_{1}\) in die Mitte der Geraden \(AB\) fallen kann, wie z. B. wenn die Basis \(\mathfrak{AB}\) in Bezug auf eine Axe senkrecht symmetrisch ist, also etwa der Bogen eines Kegelschnittes, in dessen Mitte der Scheitel einer Axe desselben liegt. Von solchen Beispielen mag hier noch das folgende in Betracht kommen, wo nämlich

3) \Sp{die Basis \(\mathfrak{AB}\) ein ganzer Bogen der gemeinen Cykloide ist.}

In diesem Falle wird
\[\mathfrak{q} = \pi, \text{ also } \beta = \frac{b}{2\pi},\]
wodurch die Lage des Punctes \(R\) (in Rücksicht der rollenden Geraden \(AB\)) vollkommen bekannt ist, indem \(S_{1}\) in der Mitte von \(AB\) liegt. Der Radius des Kreises, durch welchen die Cykloide \(\mathfrak{AB}\) erzeugt worden, sei \(\alpha\), so ist bekanntlich
\[8\alpha = \mathfrak{AB} = AB = b = 2\pi\beta.\]
Aus einer anderen allgemein bekannten Eigenschaft der Cykloide folgt leicht, dass der Inhalt der von \(S_{1}\) beschriebenen Figur
\[\mathfrak{t} = 4\pi\alpha^{2} = \frac{1}{16}\pi b^{2} = \frac{1}{4}\pi^{3}\beta^{2}. \tag{145}\] \NFolio{S2}{152}Daraus folgt weiter nach den Gl. (136) und (137)
\[w = \frac{\pi^{2}-2}{16\pi}b^{2} = 4\frac{\pi^{2}-2}{\pi}\alpha^{2} = \frac{\pi^{2}-2}{4}\pi\beta^{2}, \tag{146}\]
\[W = \frac{\pi^{2}-2}{16\pi}b^{2}+\frac{1}{2}\pi r^{2} = 4\frac{\pi^{2}-2}{\pi}\alpha^{2}+\frac{1}{2}\pi r^{2} = \frac{1}{4}(\pi^{2}-2)\pi\beta^{2}+\frac{1}{2}\pi r^{2}. \tag{147}\]

Für die von dem Endpuncte \(A\) oder \(B\) beschriebene Figur (die Evolvente der Cykloide \(\mathfrak{AB}\)), für welche
\[r^{2} = \beta^{2}+(\frac{1}{2}b)^{2} = \frac{\pi^{2}+1}{4\pi^{2}}b^{2},\]
hat man
\[W = \frac{3}{16}\pi b^{2} = 12\pi\alpha^{2} = \frac{3}{4}\pi^{3}\beta^{2}. \tag{148}\]

III. \Sp{Wenn \(ACB\) ein Kreisbogen und}

1) \Sp{die Basis \(\mathfrak{AB}\) eine beliebige Curve ist.}

Hier fällt \(S\) in den gewöhnlichen Schwerpunct des Bogens \(AB\); die übrigen wesentlichen Puncte \(S_{1}\), \(\mathfrak{S}\) und \(R\) werden nicht näher bestimmt; allein ohne dieselben genauer zu kennen, kann doch der Inhalt der dem Mittelpuncte \(Q\) des Kreises \(AB\) entsprechenden Figuren \(W\) und \(\mathfrak{T}\) gefunden werden. Denn da für diesen Fall in den obigen Formeln (114) und (115) der Strahl \(a\) constant, nämlich gleich dem Radius des Kreises \(AB\) ist, so wird
\[T = \frac{1}{2}\Sigma(a^{2}A) = \frac{1}{2}a^{2}\Sigma(A) = \frac{1}{2}qa^{2},\]
und
\[\mathfrak{T} = \frac{1}{2}\mathfrak{q}a^{2}; \tag{149}\]
ferner ist der Sector
\[F = \frac{1}{2}qa^{2},\]
so dass (113)
\[W = \frac{1}{2}(2q+\mathfrak{q})a^{2}. \tag{150}\]

Hiernach hat man folgende zwei Sätze:

\(\alpha\)) „\Sp{Bewegt sich eine constante Tangente \(\mathfrak{AP}\) gleich \(a\) längs einer festen, stetig convexen Curve \(\mathfrak{AB}\), so beschreibt sie eine Figur \(\mathfrak{T}\), deren Inhalt einem Kreissector gleich ist, gleich \(\frac{1}{2}\mathfrak{q}a^{2}\)} (149), \Sp{welcher die Tangente zum Radius und den Winkel zwischen den Normalen in den Endpuncten der Curve zum Centriwinkel hat.}“ --- Hierdurch lassen sich verschiedene sogenannte „\Sp{Zuglinien}“ (Tractorien) unmittelbar quadriren.

\(\beta\)) „\Sp{Rollt ein Kreis auf der convexen Seite einer festen Curve \(\mathfrak{AB}\)} (um einen beliebigen Bogen \(AB\) gleich \(\mathfrak{AB}\), der kleiner oder grösser als der Kreisumfang sein kann), \Sp{so beschreibt sein Mittelpunct \(Q\) eine Figur \(W\), die allemal dem Sector des Kreises gleich ist, welcher den doppelten Centriwinkel über dem abgerollten \NFolio{S2}{153}Bogen \(AB\) und den Winkel zwischen den Normalen in den Endpuncten der Basis \(\mathfrak{AB}\) zusammengenommen, zum Centriwinkel hat} (150).“ --- Die vom Mittelpuncte \(Q\) des Kreises beschriebene Curve \(QQ_{1}\) und die Basis \(\mathfrak{AB}\) heissen „\Sp{parallele Curven}“. Die Figur \(W\) ist ein Stück des Ringes zwischen denselben, begrenzt durch die gemeinschaftlichen Normalen \(Q\mathfrak{A}\) und \(Q_{1}\mathfrak{B}\). Die Länge der Curve \(QQ_{1}\) ist gleich \((q+\mathfrak{q})a\), was aus einer anderen geometrischen Betrachtung leicht folgt. (Vergl. Abh. von \Name{Crelle} in \Name{Gergonne}'s \emph{Annales de Mathématiques}, t. XII.)

2) \Sp{Wenn die Basis \(\mathfrak{AB}\) auch ein Kreisbogen ist,}

\noindent dann fällt auch \(S_{1}\) in den gewöhnlichen Schwerpunct des Bogens \(AB\), so dass folglich die drei Puncte \(S\), \(S_{1}\) und \(\mathfrak{S}\) in demselben vereinigt sind. Nun liegt der eigenthümliche Punct \(R\) in dem durch \(\mathfrak{S}\) gehenden Durchmesser des Kreises \(AB\), und sein Abstand vom Mittelpuncte \(P\Sic{127}\) des letzteren ist nach den Gl. (131) und (122)
\[\left\{\begin{aligned} QR &= \frac{b}{q}+\frac{b}{2(q+\mathfrak{q})} = \frac{3q+2\mathfrak{q}}{2q+2\mathfrak{q}}\cdot\frac{b}{q} \\ &= \frac{2a+3\mathfrak{a}}{2a+2\mathfrak{a}}\cdot\frac{b}{q} = \frac{3+2n}{2(1+n)}\cdot\frac{b}{q} = r_{1}, \end{aligned}\right. \tag{151}\]
wo \(\mathfrak{a}\) der Radius der Basis \(\mathfrak{AB}\) und das Verhältniss der Radien \(a:\mathfrak{a}\) gleich \(n\) gesetzt ist (es ist dann auch \(\mathfrak{q}:q\) gleich \(n\)).

Da hierdurch der Abstand \(r_{1}\) des Mittelpunctes \(Q\) von dem Puncte \(R\) gegeben ist, und da man auch den Inhalt der von ihm beschriebenen Figur \(W\) kennt (150), so wird dadurch der Inhalt der von \(R\) beschriebenen kleinsten Figur \(w\) gefunden, nämlich nach den Gl. (126) und (150) ist
\[\left\{\begin{aligned} w &= \frac{1}{2}(2q+\mathfrak{q})a^{2}-\frac{1}{2}(q+\mathfrak{q})r_{1}^{2} = \frac{1}{2}(2q+\mathfrak{q})a^{2}-\frac{1}{8}\frac{(3q+2\mathfrak{q})^{2}}{q+\mathfrak{q}}\cdot\left(\frac{b}{q}\right)^{2} \\ &= \frac{1}{2}qa^{2}+\frac{1}{2}(q+\mathfrak{q})(a^{2}-r_{1}^{2}) = \frac{1}{2}\frac{a+2\mathfrak{a}}{\mathfrak{a}}qa^{2}-\frac{1}{8}\frac{(2a+3\mathfrak{a})^{2}}{(a+\mathfrak{a})q\mathfrak{a}}b^{2} \\ &= \frac{1}{2}qa^{2}+\frac{1}{2}(1+n)q(a^{2}-r_{1}^{2}) = \frac{1}{2}(2+n)qa^{2}-\frac{1}{8}\frac{(3+2n)^{2}}{(1+n)q}b^{2}. \end{aligned}\right. \tag{152}\]

Nun wird weiter der Inhalt der von einem beliebigen Puncte \(P\) beschriebenen Figur \(W\) gefunden, sobald man dessen Abstand \(r\) von \(R\) kennt, nämlich es ist nach Gl. (126)
\[\left\{\begin{aligned} W &= \frac{1}{2}(2q+\mathfrak{q})a^{2}-\frac{1}{2}(q+\mathfrak{q})r_{1}^{2}+\frac{1}{2}(q+\mathfrak{q})r^{2} \\ &= \frac{1}{2}qa^{2}+\frac{1}{2}(q+\mathfrak{q})(a^{2}-r_{1}^{2}+r^{2}) \\ &= \frac{1}{2}\frac{a+2\mathfrak{a}}{\mathfrak{a}}qa^{2}-\frac{1}{8}\frac{(2a+3\mathfrak{a})^{2}}{(a+\mathfrak{a})q\mathfrak{a}}b^{2}+\frac{1}{2}\frac{a+\mathfrak{a}}{\mathfrak{a}}qr^{2} \\ &= \frac{1}{2}q[(2+n)a^{2}+(1+n)r^{2}]-\frac{1}{8}\frac{(3+2n)^{2}}{(1+n)q}b^{2} \\ &= \frac{1}{2}q\left[(2+n)a^{2}+(1+n)r^{2}-\frac{1}{4}\frac{(3+2n)^{2}}{1+n}\left(\frac{b}{q}\right)^{2}\right], \text{ etc.} \end{aligned}\right. \tag{153}\]

\NFolio{S2}{154}Die Figur \(W\) ist hier ein bestimmtes Stück irgend einer Epicykloide, dessen Quadratur durch die vorstehende allgemeine Formel gegeben wird. Der Winkel \(q\) (so wie \(\mathfrak{q}\)) kann beliebig gross sein, d. h. er kann beliebige Vielfache von \(2\pi\) enthalten, wo dann zugleich auch der Bogen \(AB\) ebenso oft den ganzen Kreisumfang umfasst. Ist \(q\) gerade ein Vielfaches von \(2\pi\), so ist allemal die Sehne \(b\) gleich \(0\), und daher auch \(QR\) oder \(r_{1}\) gleich \(0\), d. h. dann fällt der ausgezeichnete Punct \(R\) in den Mittelpunct \(Q\) des rollenden Kreises, und aus den Formeln (152) und (153) verschwinden die mit \(b\) (oder \(r_{1}\)) behafteten Glieder. Um dieses Verschwinden in den Formeln selbst anzudeuten, darf nur \(2a\sin\frac{1}{2}q\) statt \(b\) gesetzt werden. --- Es sei \(q\) gleich \(m2\pi\), wo \(m\) eine ganze Zahl ist, so hat man
\[w = m(2+n)\pi a^{2}; \quad W = m(2+n)\pi a^{2}+m(1+n)\pi r^{2},\]
und wenn zugleich \(\mathfrak{q}\) gleich \(\mathfrak{m}2\pi\), wo \(\mathfrak{m}\) ebenfalls eine ganze Zahl, jedoch \(m\) und \(\mathfrak{m}\) relative Primzahlen sind, so ist
\[w = (2m+\mathfrak{m})\pi a^{2}, \tag{154}\]
und
\[W = (2m+\mathfrak{m})\pi a^{2}+(m+\mathfrak{m})\pi r^{2}, \tag{155}\]
wobei nämlich die von dem Puncte \(P\) beschriebene Curve (Epicykloide) sich schliesst (oder in sich zurückkehrt), und der Kreis \(\mathfrak{V}\) oder \(AB\) gerade \(m\Sic{128}\)-mal um die Basis \(\mathfrak{U}\) oder \(\mathfrak{AB}\) herumrollt.

In Hinsicht der kleinsten Figur \(w\), wofern der Winkel \(q\) beliebig ist, wie in Gl. (152), kann noch bemerkt werden, dass ihr Inhalt positiv oder negativ sein kann, und dass dazwischen \(w\) gleich \(0\) wird, wenn
\[r_{1}^{2} = \frac{n+2}{n+1}a^{2}, \tag{156}\]
oder
\[\left(\frac{b}{q}\right)^{2} = 4\frac{(n+1)(n+2)}{(2n+3)^{2}}a^{2}, \tag{156\(^{a}\)}\]
und somit die Abstände \(r_{1}\) und \(\frac{b}{q}\) der Puncte \(R\) und \(\mathfrak{S}\) von dem Mittelpuncte \(Q\) des rollenden Kreises durch die Radien beider Kreise gegeben sind. Die Werthe von \(W\) sind dann
\[W = \frac{1}{2}(q+\mathfrak{q})r^{2} = \frac{1}{2}(1+n)qr^{2}. \tag{157}\]
Und wenn für diesen Fall insbesondere
\[a = \mathfrak{a}, \text{ also } n = 1\]
ist, so hat man
\[r_{1}^{2} = \frac{3}{2}a^{2}; \quad \left(\frac{b}{q}\right)^{2} = \frac{24}{25}a^{2}; \quad W = qr^{2}. \tag{158}\]

Es giebt noch andere Fälle, bei allgemeineren Curven, wo der eigenthümliche Punct \(R\) sich unmittelbar angeben lässt, wie z. B. folgende:

\NFolio{S2}{155}IV. \Sp{Wenn jede der beiden Curven \(\mathfrak{V}\), \(\mathfrak{U}\) geschlossen ist, und die rollende \(\mathfrak{V}\) einen Mittelpunct hat; wenn ferner ihre Umfänge sich verhalten, wie zwei ganze Zahlen \(v:u\), die keinen gemeinschaftlichen Theiler haben, jedoch \(v\) gerade ist; und wenn endlich \(\mathfrak{V}\) so lange rollt, bis sie wieder genau in ihre anfängliche Lage gelangt, d. h. bis wieder die nämlichen Puncte \(A\) und \(\mathfrak{A}\) beider Curven sich treffen, was erst nach \(v\) Umläufen der \(\mathfrak{V}\) um \(\mathfrak{U}\) eintritt, und wo dann jeder mit \(\mathfrak{V}\) verbundene Punct \(P\) in seine ursprüngliche Lage kommt, also die von ihm beschriebene Curve \(W\) in sich zurückkehrt, so fällt der eigenthümliche Punct \(R\) allemal mit dem Mitelpuncte\Sic{129} der rollenden Curve \(\mathfrak{V}\) zusammen.}

Nämlich unter diesen Bedingungen vereinigen sich die vier Puncte \(S\), \(S_{1}\), \(\mathfrak{S}\) und \(R\) alle mit dem Mittelpuncte der Curve \(\mathfrak{V}\). Denn dass zunächst \(S\) in denselben fällt, ergiebt sich daraus, dass der in Betracht kommende Bogen \(AB\) bei \(\mathfrak{V}\) gerade aus dem \(u\)-fachen Umfange dieser Curve besteht, folglich der Krümmungs-Schwerpunct \(S\) des ganzen Bogens mit dem des einfachen Umfanges der Curve \(\mathfrak{V}\) zusammenfällt und mithin der Mittelpunct der letzteren ist (\Go{or-II12-s22}{§ 22}). Zugleich folgt hieraus, dass der Winkel
\[q = u2\pi,\]
und da der Endpunct \(B\) des Bogens mit dem Anfangspuncte \(A\) zusammenfällt, dass die Sehne \(b\) gleich \(0\) ist. Ebenso ist der Winkel
\[\mathfrak{q} = v2\pi,\]
weil der überrollte Bogen \(\mathfrak{AB}\) aus dem \(v\)-fachen Umringe der Basis \(\mathfrak{U}\) besteht.

Um zu zeigen, dass auch der Schwerpunct \(S_{1}\) des Bogens \(AB\), welcher von der Krümmung der Basis \(\mathfrak{AB}\) abhängt, in denselben Mittelpunct fällt, denke man die Curven \(\mathfrak{V}\) und \(\mathfrak{U}\) von den Anfangspuncten \(A\) und \(\mathfrak{A}\) aus beziehlich in \(v\) und \(u\) gleiche Theile getheilt, so sind diese Theile alle von gleicher Länge. Die Theile von \(\mathfrak{V}\) mögen nach der Reihe, von \(A\) anfangend, durch \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\mathfrak{V}_{3}\), \(\ldots\) \(\mathfrak{V}_{v}\) bezeichnet werden. Sie stehen einander paarweise gegenüber und sind congruent --- weil \(\mathfrak{V}\) einen Mittelpunct hat und \(v\) gleich \(2n\) eine gerade Zahl ist --- so dass also
\[\mathfrak{V}_{1} = \mathfrak{V}_{n+1}, \quad \mathfrak{V}_{2} = \mathfrak{V}_{n+2}, \quad \ldots \quad \mathfrak{V}_{n} = \mathfrak{V}_{2n},\]
und dass ferner irgend ein Punct \(X_{1}\) in \(\mathfrak{V}_{1}\) und der homologe Punct \(X_{n+1}\) in \(\mathfrak{V}_{n+1}\) allemal die Endpuncte eines Durchmessers der Curve \(\mathfrak{V}\) sind, also ihr Mittelpunct in der Mitte der Geraden \(X_{1}X_{n+1}\) liegt. Heissen die Theile der Basis \(\mathfrak{U}\), von \(\mathfrak{A}\) aus nach entsprechender Richtung genommen, \NFolio{S2}{156}\(\mathfrak{U}_{1}\), \(\mathfrak{U}_{2}\), \(\mathfrak{U}_{3}\), \(\ldots\) \(\mathfrak{U}_{u}\). Jeder dieser Theile wird je einmal von jedem der \(v\) Umfangstheile der \(\mathfrak{V}\) --- während diese \(v\) Umläufe um \(\mathfrak{U}\) macht --- überrollt, wovon man sich durch blosses Abzählen leicht überzeugt. In irgend einem Theile von \(\mathfrak{U}\), etwa in \(\mathfrak{U}_{x}\), fixire man einen beliebigen Punct \(\mathfrak{X}\), so kommt derselbe mit solchen \(v\) Puncten \(X_{1}\), \(X_{2}\), \(X_{3}\), \(\ldots\) \(X_{2n}\) der rollenden Curve \(\mathfrak{V}\) in Berührung, welche auf ihre \(v\) Umfangstheile \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\) \(\mathfrak{V}_{2n}\) so vertheilt werden, dass sie die Endpuncte von \(n\) Durchmessern der \(\mathfrak{V}\) sind. Daher haben die Gewichte, welche je einem System von solchen \(v\) Puncten \(X_{1}\), \(X_{2}\), \(\ldots\) \(X_{2n}\) vermöge der Krümmung der Basis \(\mathfrak{U}\) im Puncte \(\mathfrak{X}\) zukommen, allemal den Mittelpunct der Curve \(\mathfrak{V}\) zum Schwerpunct; und folglich muss auch der gemeinschaftliche Schwerpunct aller Systeme, d. i. \(S_{1}\), in diesen Mittelpunct fallen.

Wenn aber \(S\) und \(S_{1}\) zusammenfallen, so vereinigt sich auch \(\mathfrak{S}\) mit ihnen; und da ferner die Sehne \(b\) gleich \(0\) ist, so liegt auch \(R\) im nämlichen Puncte, so dass also die vier Puncte \(S\), \(S_{1}\), \(\mathfrak{S}\) und \(R\) alle mit dem Mittelpuncte der rollenden Curve \(\mathfrak{V}\) zusammenfallen.

Werden die oben angezeigten Werthe für die Winkel \(q\) und \(\mathfrak{q}\) in die Formel (126) eingesetzt, so hat man für den gegenwärtigen Fall
\[W = w+(v+u)\pi r^{2}, \tag{159}\]
das heisst:

„\Sp{Wird in einer beliebigen Kreislinie, welche mit der rollenden Curve \(\mathfrak{V}\) denselben Mittelpunct \(R\) hat, irgend ein Punct \(P\) angenommen, so ist die von ihm beschriebene Figur \(W\) allemal gerade um die \((v+u)\)-fache Kreisfläche grösser als die vom Mittelpuncte \(R\) beschriebene Figur \(w\).}“

In Rücksicht der obigen Bedingungen (IV) kann man verschiedene Modificationen eintreten lassen, wobei dann analoge Resultate stattfinden, wie z. B.

1) „\Sp{Wenn \(\mathfrak{V}\) insbesondere ein Kreis, dagegen die Zahl \(v\) beliebig --- gerade oder ungerade --- nur nicht gleich \(1\)}\Fn{Diese Bedingung wurde durch ein Versehen bei der ersten Mittheilung des Satzes (in \Name{Crelle}'s Journal Bd. XVIII. S. 278, cf. Bd. II. \Go{or-f-S2-65}{S. 65} dieser Ausgabe) nicht ganz richtig angegeben.} \Sp{und wenn immerhin \(v\) und \(u\) relative Primzahlen sind, so findet der Satz gleicherweise statt.}“

Denn wenn auch \(v\) ungerade ist, so haben doch die Puncte \(X_{1}\), \(X_{2}\), \(X_{3}\), \(\ldots\) \(X_{v}\), da sie nothwendig den Umfang des Kreises \(\mathfrak{V}\) in \(v\) gleiche Theile theilen, immerhin dessen Mittelpunct zum Schwerpunct.

Für diesen Fall hat man, wenn der Radius des Kreises gleich \(a\) gesetzt wird, nach den Gl. (150) und (159)
\[w = (2v+u)\pi a^{2}, \tag{160}\] \NFolio{S2}{157}und
\[W = (2v+u)\pi a^{2}+(v+u)\pi r^{2}, \tag{161}\]
und für den speciellen Fall, wo \(P\) in der Kreislinie \(\mathfrak{V}\) selbst liegt,
\[W = (3v+2u)\pi a^{2}. \tag{162}\]

In Hinsicht dieser Formeln, sowie in Bezug auf Gl. (159), ist zu bemerken: „\Sp{dass die nähere Form der Basis \(\mathfrak{U}\), wofern nur ihr Umfang den geforderten Bedingungen genügt, auf den Inhalt der Figuren \(W\) und \(w\) keinen Einfluss hat.}“ Ebenso verhält es sich bei einigen früheren Formeln.

2) „\Sp{Wenn \(\mathfrak{V}\) beschaffen ist wie anfangs} (IV), \Sp{dagegen \(\mathfrak{U}\) auch einen Mittelpunct hat, und wenn die Zahlen \(v\) und \(u\) beide ungerade --- aber immerhin relative Primzahlen --- sind, so findet der Satz sammt der Formel} (159) \Sp{gleicherweise statt.}“

Denn wenn \(\mathfrak{U}\) einen Mittelpunct hat, so hat sie in den Endpuncten \(\mathfrak{X}\), \(\mathfrak{Y}\) jedes Durchmessers gleiche Krümmung; zwei solche Puncte aber treffen mit zwei Reihen Puncten auf \(\mathfrak{V}\) zusammen, etwa mit \(X_{1}\), \(X_{2}\), \(\ldots\) \(X_{v}\) und \(Y_{1}\), \(Y_{2}\), \(\ldots\) \(Y_{v}\), welche paarweise die Endpuncte von Durchmessern der \(\mathfrak{V}\) sind, nämlich so gepaart, dass je ein Punct \(X\) mit irgend einem Puncte \(Y\) zusammengehört (weil \(v\) und \(u\) ungerade sind); daher muss der Schwerpunct dieser zwei Reihen Puncte, wenn sie --- vermöge der Krümmungen in \(\mathfrak{X}\) und \(\mathfrak{Y}\) --- gleiche Gewichte haben, in den Mittelpunct der Curve \(\mathfrak{V}\) fallen; woraus folgt, dass auch der Schwerpunct \(S_{1}\) in denselben Mittelpunct fällt.

Dieser Satz findet auch statt, wenn insbesondere
\[v = u = 1.\]

\Head{\SecKey{II12-s36}§ 36.}
Zum Schlusse füge ich noch folgende Bemerkungen hinzu:

1) Wenn insbesondere die beiden Curven \(\mathfrak{V}\) und \(\mathfrak{U}\) einander gleich sind (congruent), und wenn sie einander --- während \(\mathfrak{V}\) auf \(\mathfrak{U}\) rollt --- stets in homologen Puncten berühren, so ist die von irgend einem mit \(\mathfrak{V}\) verbundenen Puncte \(P\) beschriebene Curve \(W\) allemal der dem homologen Puncte \(\mathfrak{P}\) in Bezug auf die Basis \(\mathfrak{U}\) entsprechenden Fusspuncten-Curve \(V\) ähnlich, und zwar haben dieselben den festen Punct \(\mathfrak{P}\) zum (äusseren) Aehnlichkeitspunct und ihre entsprechenden Dimensionen verhalten sich, wie \(2:1\). Denn die gemeinschaftliche Tangente der Curven \(\mathfrak{V}\) und \(\mathfrak{U}\) in ihrem Berührungspuncte (\(A\mathfrak{A}\)) geht offenbar in jedem Augenblicke durch die Mitte der Geraden \(\mathfrak{P}P\) und steht auf ihr senkrecht, woraus das Behauptete folgt.

\NFolio{S2}{158}Zugleich folgt hieraus, dass die Curve \(W\) selbst als Fusspuncten-Curve angesehen werden kann, nämlich des Punctes \(\mathfrak{P}\) in Bezug auf eine Curve \(\mathfrak{U}_{1}\), welche der Curve \(\mathfrak{U}\) ähnlich, mit ihr \(\mathfrak{P}\) zum Aehnlichkeitspunct und zudem doppelt so grosse Dimensionen als diese hat. So z. B. sind also die sämmtlichen Fusspuncten-Curven in Bezug auf einen gegebenen Kreis nichts anderes, als die verschiedenen Epicykloiden, welche entstehen, wenn der rollende Kreis der Basis gleich, und wenn ihr Durchmesser dem Radius jenes Kreises gleich ist. Gleiche Folgerungen ergeben sich für die übrigen Kegelschnitte; woraus verschiedene Sätze hervorgehen, deren nähere Angabe hier übergangen wird\Fn{Einige von diesen Sätzen befinden sich in \Name{Klügel}'s \emph{Math. Wörterb.} Art. \Sp{Epicykloide}, wo es aber (Bd. II. S. 128) statt: der „\Sp{Durchmesser}“ der von den Brennpuncten beschriebenen Kreise sei gleich der Hauptaxe der Ellipse oder Hyperbel; heissen muss: der „\Sp{Radius}“ etc.}.

Ueberhaupt finden also hier für die Figuren \(W\) die nämlichen Gesetze statt, wie oben für die Fusspuncten-Figuren \(V\) (Anm. \Go{or-II12-s35}{§ 35}, I, 1 und \Go{or-II12-s21}{§ 21}); denn immer fällt der Punct \(S_{1}\) --- und somit auch \(\mathfrak{S}\) --- mit dem Krümmungs-Schwerpuncte \(S\) zusammen, und der nämliche Punct \(R\), welchem die kleinste Fusspuncten-Figur \(v\) entspricht, beschreibt auch die kleinste Figur \(w\).

2) Ist \(AB\) Bogen eines Kreises \(\mathfrak{V}\), dessen Radius gleich \(a\), und \(\mathfrak{AB}\) eine beliebige, stetig convexe Curve, auf deren convexen Seite \(AB\) rollt; sind ferner \(P_{1}\), \(P_{2}\), \(P_{3}\), \(\ldots\) \(P_{n}\) irgend ein System von \(n\) Puncten in der Ebene des Kreises, die dessen Mittelpunct \(Q\) zum Schwerpuncte haben und von ihm beziehlich um \(r_{1}\), \(r_{2}\), \(r_{3}\), \(\ldots\) \(r_{n}\) abstehen, wird
\[r_{1}^{2}+r_{2}^{2}+r_{3}^{2}+\cdots+r_{n}^{2} = s^{2}\]
gesetzt, und ebenso die Summe der von den \(n\) Puncten beschriebenen Figuren \(W_{1}\), \(W_{2}\), \(\ldots\) \(W_{n}\) durch \(S\), so wie die Summe der \(n\) excentrischen Kreissectoren \(P_{1}AB\), \(P_{2}AB\), \(\ldots\) \(P_{n}AB\) durch \(\mathfrak{S}\) bezeichnet, so hat man
\[S = \mathfrak{S}+\frac{1}{2}n(q+\mathfrak{q})a^{2}+\frac{1}{2}(q+\mathfrak{q})s^{2}. \tag{163}\]
Liegen die \(n\) Puncte \(P_{1}\), \(P_{2}\), \(\ldots\) in einer mit \(\mathfrak{V}\) concentrischen Kreislinie, deren Radius gleich \(r\), so ist
\[S = \mathfrak{S}+\frac{1}{2}n(q+\mathfrak{q})(a^{2}+r^{2}). \tag{164}\]

Ist die Curve \(\mathfrak{AB}\) oder \(\mathfrak{U}\) geschlossen, verhalten sich die Umfänge von \(\mathfrak{V}\) und \(\mathfrak{U}\) wie zwei relative Primzahlen \(v\) und \(u\), und rollt \(\mathfrak{V}\) gerade \(v\)-mal um \(\mathfrak{U}\) herum, wo dann die \(n\) Puncte in ihre anfängliche Lage zurückkehren und
\[q = u2\pi, \quad \mathfrak{q} = v2\pi\]
wird, so ist jeder Sector gleich \(u\pi a^{2}\) und die Gleichungen (163) und (164) \NFolio{S2}{159}gehen über in
\[S = nu\pi a^{2}+n(u+v)\pi a^{2}+(u+v)\pi s^{2}, \tag{165}\]
und
\[S = n(2u+v)\pi a^{2}+n(u+v)\pi r^{2}. \tag{166}\]

Haben \(\mathfrak{V}\) und \(\mathfrak{U}\) gleichen Umfang, so dass
\[v = u = 1,\]
so ist beziehlich
\[S = 3n\pi a^{2}+2\pi s^{2}, \tag{167}\]
und
\[S = 3n\pi a^{2}+2n\pi r^{2}, \tag{168}\]
und wenn \(r\) gleich \(a\), also die \(n\) Puncte in der Kreislinie \(\mathfrak{V}\) selbst liegen, so ist
\[S = 5n\pi a^{2}. \tag{169}\]

Hat die Basis \(\mathfrak{U}\) einen Mittelpunct, so haben die Figuren \(W_{1}\), \(W_{2}\), \(\ldots\) \(W_{n}\) in jedem der zwei letzteren Fälle (168) und (169), unter sich gleichen Inhalt, so dass also für jede einzeln, beziehlich
\[W = 3\pi a^{2}+2\pi r^{2}, \tag{170}\]
und
\[W = 5\pi a^{2}. \tag{171}\]

Wie man sieht, sind auch die vorstehenden Formeln von der speciellen Natur der Basis \(\mathfrak{U}\) (ihrer Gleichung etc.) unabhängig (s. \Go{or-II12-s35}{§ 35}, IV, 1).

Mehrere von den in dieser Abhandlung vorgetragenen Sätzen habe ich bereits früher in \Name{Crelle}'s Journal Bd. XVIII. (cf. Bd. II. S. 63--74 dieser Ausgabe) zu beweisen vorgelegt.

\selectlanguage{german}\frenchspacing
\UnitStart{II13}{No. 13}{13. Curven von doppelter Krümmung (1839)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1839), pp.~76--80}
\PaperTitle{\NFolio{S2}{163}Ueber einige allgemeine Eigenschaften der Curven von doppelter Krümmung.}
\Center{(Bericht über eine am 25. April 1839 in der Akademie der Wissenschaften zu Berlin gelesene Abhandlung.)}
Zuerst wird die charakteristische Eigenschaft der kürzesten Linie auf irgend einer krummen Fläche auf elementare Weise bewiesen; sodann wendet sich die Betrachtung zu dem berühmten \Name{Gauss}ischen Satze über das Dreieck, welches auf einer solchen Fläche durch drei jener Linien gebildet wird. Den Beweis dieses Satzes hat \Name{Jacobi} (im \Name{Crelle}'schen Journal Bd. XVI) bereits bedeutend vereinfacht und ihn auf ein anderes Theorem zurückgeführt, was der geometrischen Betrachtung anheimfällt. Hier wird eine noch weitere Vereinfachung gegeben, wodurch die Beweisgründe aus einer fast unmittelbaren geometrischen Anschauung hervorgehen. Ferner ergeben sich bei dieser Untersuchung zugleich einige Eigenschaften der Curven von doppelter Krümmung. Es sei nämlich \(C\) irgend eine solche Curve. Die Normalebenen längs derselben berühren bekanntlich eine abwickelbare krumme Fläche \(F\), die vom Verfasser „Evolutfläche“ der Curve \(C\) genannt wird; auch berühren jene Ebenen zugleich die Knotenlinie (arête de rebroussement) \(K\) der Fläche \(F\), sowie die Durchschnitte der unmittelbar auf einander folgenden Ebenen die Tangenten der Curve \(K\), oder das System von Geraden sind, welche die Fläche \(F\) enthält. Die Knotenlinie \(K\) ist der Ort der Mittelpuncte aller Schmiegungskugeln der Curve \(C\); letztere hat eine unendliche Menge von Evoluten, sie liegen sämmtlich auf der Fläche \(F\), sind kürzeste Linien auf dieser, jede ist Knotenlinie einer abwickelbaren Fläche und von diesen Flächen schneiden sich je zwei längs der Curve \(C\) überall unter demselben bestimmten Winkel. Die Krümmungsmittelpuncte der Curve \(C\) liegen in einer bestimmten Curve \(M\) auf der Fläche \(F\); sie ist eine\Sic{130} kürzeste Linie für die letztere. Rollt eine Ebene \(E\), ohne zu gleiten, als Tangentialebene \NFolio{S2}{164}auf der Fläche \(F\) (also eine der vorgenannten Normalebenen), so wird sie stets im nämlichen Puncte \(P\) von der Curve \(C\) geschnitten, oder so beschreibt ein bestimmter Punct \(P\) derselben die Curve \(C\). Auf diese Weise beschreibt jeder Punct der rollenden Ebene \(E\) irgend eine Curve \(C\) von doppelter Krümmung, und diese Schaar von Curven haben die nämliche Evolutfläche \(F\) gemein; dagegen sind die Curven ihrer Krümmungsmittelpuncte (\(M\)), so wie ihre Evoluten verschieden. Wird umgekehrt die Ebene \(E\) als fest angenommen, und lässt man die Evolutfläche \(F\) darauf rollen, wodurch diese auf der Ebene abgewickelt wird, so geht wiederum die Curve \(C\) stets durch den nämlichen Punct \(P\) der Ebene, so dass man sagen kann, sie reducire sich auf diesen Punct. Dagegen wird die Knotenlinie \(K\) in eine andere Curve \(K_{1}\) umgebogen, die ihr an Länge gleich und in den correspondirenden Puncten mit ihr gleiche Krümmungshalbmesser hat. Die verschiedenen Evoluten der Curve \(C\) wickeln sich auf der festen Ebene in gerade Linien ab, welche sämmtlich durch den Punct \(P\) gehen. Die Curve der Krümmungsmittelpuncte \(M\) drückt sich mit unveränderter Länge in einer anderen bestimmten Curve \(M_{1}\) auf der festen Ebene ab, und zwar ist diese Curve der Ort der Fusspuncte der aus dem Puncte \(P\) auf die Tangenten der Curve \(K_{1}\) gefällten Perpendikel. Diese Perpendikel selbst sind den ihnen correspondirenden Krümmungsradien der Curve \(C\) gleich, sowie die Strahlen, die den Punct \(P\) mit den Berührungspuncten der Tangenten verbinden, den Radien der entsprechenden Schmiegungskugeln gleich sind. Ferner ist der Flächenraum zwischen der Curve \(K_{1}\) und der Fusspuncten-Curve \(M_{1}\) gleich dem entsprechenden Theile der Evolutfläche \(F\) zwischen ihrer Knotenlinie \(K\) und der Curve der Krümmungsmittelpuncte \(M\); u. s. w. Die Relationen zwischen den verschiedenen Grössen: dem Krümmungshalbmesser der Curve \(C\), dem Radius der Schmiegungskugel, dem Winkel, den beide mit einander bilden, den Bogenelementen der Curven \(C\) und \(K\), welche \Name{Jacobi} im XIV. Bande des \Name{Crelle}'schen Journals in besonders symmetrischer Form ausgedrückt hat, lassen sich hiernach auch von ebenen Curven ableiten, nämlich sie sind Eigenschaften der Curve \(K_{1}\) und der Fusspuncten-Curve \(M_{1}\). Ebenso sind umgekehrt die Sätze über die Fusspuncten-Curven, welche vom Verfasser in einer im vorigen Jahre gelesenen Abhandlung\Fn{Cf. Bd. II. Seite 97--157 dieser Ausgabe.} bewiesen worden, unmittelbar auf Curven von doppelter Krümmung zu übertragen; so namentlich der Satz über diejenige Fusspuncten-Curve, deren Inhalt ein Minimum ist.

Die angedeuteten Sätze haben auch eigenthümliches Interesse in dem besonderen Falle, wo die Evolutfläche \(F\) irgend eine Kegelfläche, und somit \(C\) eine sphärische Curve ist. Die Curve \(M_{1}\) ist alsdann immer ein Kreisbogen, dessen Radius gerade halb so gross als der Radius der Kugelfläche \NFolio{S2}{165}ist, auf welcher \(C\) liegt. Ein anderer besonderer Fall ist derjenige, wo überhaupt der Radius der Schmiegungskugel der Curve \(C\) constant ist. Die beiden Curven \(C\) und \(K\) haben dann eine bestimmte Reciprocität, jede ist der Ort der Mittelpuncte der Schmiegungskugeln der anderen, sowie zugleich der Ort der Krümmungsmittelpuncte, so dass also auch der Krümmungshalbmesser für beide constant und zwar dem Radius der Schmiegungskugel gleich ist. Wird in diesem Falle die Evolutfläche \(F\) der einen oder anderen Curve auf einer Ebene \(E\) abgewickelt, so wird \(K_{1}\) ein Kreis, dessen Mittelpunct \(P\) und dessen Radius jenem constanten Radius gleich ist. Wenn insbesondere die eine Curve eine Schraubenlinie, cylindrische Spirale, so ist die andere von gleicher Art; die Cylinder, in denen sie liegen, haben dieselbe Axe; die Summe der Steigungswinkel beider Spiralen ist gleich einem Rechten; wenn also der eine Winkel gleich \(45^{0}\), so ist der andere ihm gleich, und es liegen dann die Spiralen im nämlichen Cylinder, sind symmetrisch gleich, d. h. die eine rechts die andere links um den Cylinder gewunden. Hierauf gründet sich die einfache und strenge Lösung eines in der Technik (bei der Tuchscheermaschine) vorkommenden Problems.

Noch bemerkt der Verfasser beiläufig, dass er bei gelegentlichen Untersuchungen über die Curve vom kürzesten Perimeter zu einem neuen und sehr allgemeinen Satze gelangt ist, nämlich: „Wenn auf irgend einer krummen Oberfläche ein von beliebigen Curvenbogen begrenztes Vieleck gegeben ist, und wenn in dasselbe eine andere Figur von gegebenem Umfange so beschrieben werden soll, dass ihre Grenzlinie an jede Seite jenes Vielecks anstösst, aber über keine hinausreicht, jedoch Strecken mit denselben gemein haben darf, und dass ihr Inhalt ein Maximum sei, so besteht ihre charakteristische Eigenschaft darin, dass 1) sämmtliche Theile ihres Umfanges, die nicht auf die Seiten jenes Vielecks fallen, mit der Curve vom kürzesten Perimeter von gleicher Beschaffenheit sind, so dass, wenn man längs eines solchen Theiles an die gegebene Fläche die berührende abwickelbare Fläche legt, und diese sodann abwickelt, jener Theil in einen Kreisbogen übergeht; dass ferner 2) alle diese Kreisbogen gleiche Radien haben; und dass endlich 3) jede der genannten Vielecksseiten, für sich betrachtet, von den beiden an sie anstossenden Theilen unter gleichen Winkeln geschnitten, oder insbesondere von beiden berührt wird.“

\selectlanguage{german}\frenchspacing
\UnitStart{II14}{No. 14}{14. Quadriren verschiedener Curven (1840)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1840), pp.~46, 47}
\PaperTitle{\NFolio{S2}{169}Ueber ein einfaches Princip zum Quadriren verschiedener Curven.}
\Center{(Bericht über eine am 17. Februar 1840 in der Akademie der Wissenschaften zu Berlin gelesene Abhandlung.)}
Durch elementare Betrachtung gelangt man leicht zur Quadratur vieler Curven, ohne die Gleichung der letzteren zu kennen, sondern wenn nur gewisse geometrische Bedingungen gegeben sind, durch welche dieselben bestimmt oder erzeugt werden. Das Princip dieser Quadratur beruht auf folgenden Sätzen:

1) „Bewegen sich in der Ebene ein veränderlicher Strahl \(a\) um seinen festen Endpunct und eine veränderliche Tangente \(b\) längs einer festen, stetig convexen Curve mit gleicher Winkelgeschwindigkeit und unter der Bedingung, dass in jedem Augenblicke
\[a = b,\]
so sind die von \(a\) und \(b\) beschriebenen Flächenräume jedesmal von gleicher Grösse.“

2) „Bewegen sich drei veränderliche Strahlen \(a\), \(b\), \(c\) in einer Ebene um ihre festen Endpuncte mit gleicher Winkelgeschwindigkeit und unter der Bedingung, dass stets
\[c^{2} = a^{2}+b^{2}\]
so ist der Inhalt der von dem Strahle \(c\) beschriebenen Figur (Sector) gleich der Summe der von \(a\) und \(b\) beschriebenen Flächenräume.“

Aus diesen Sätzen folgt leicht ein zusammengesetzterer Satz, nämlich: „Bewegen sich beliebig viele veränderliche Strahlen \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) um ihre festen Endpuncte und beliebig viele veränderliche Tangenten \(b_{1}\), \(b_{2}\), \(b_{3}\), \(\ldots\) längs festen stetig convexen Curven, alle mit gleicher Winkelgeschwindigkeit, und findet in jedem Augenblicke zwischen den Quadraten der Strahlen und Tangenten irgend eine constante Relation statt, wobei jedoch die Quadrate nur durch Addition und Subtraction mit einander \NFolio{S2}{170}verbunden sein dürfen, so findet die nämliche Relation auch für die von den Strahlen und Tangenten beschriebenen Flächenräume statt.“

Sind die einzelnen Quadrate der Strahlen und Tangenten mit gegebenen Coefficienten multiplicirt, so muss man auch die respectiven Flächenräume mit den letzteren multipliciren.

Es zeigt sich, dass unendlich viele Curven durch geometrische Bedingungen bestimmt und durch die angeführten Sätze unmittelbar quadrirt werden können, ohne dass man nöthig hat, vorerst ihre Gleichung aufzusuchen. Insbesondere gehören dahin, als einfachste Beispiele, die verschiedenen Fusspunct-Curven in Bezug auf die Kegelschnitte, welche bei der Ellipse und Hyperbel vom vierten, bei der Parabel aber nur vom dritten Grade sind. Ferner die sogenannten Tractorien oder Zuglinien; u. s. w. Auch viele in des Verfassers Abhandlung\Fn{Ueber den Krümmungs-Schwerpunct ebener Curven. Cf. Bd. II, S. 97--159 dieser Ausgabe.} vom 5. April 1838 enthaltene Sätze lassen sich aus dem gegenwärtigen Principe herleiten.

\selectlanguage{german}\frenchspacing
\UnitStart{II15}{No. 15}{15. Parallele Flächen (1840)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1840), pp.~114--118}
\PaperTitle{\NFolio{S2}{173}Ueber parallele Flächen.}
\Center{(Bericht über eine am 14. Mai 1840 in der Akademie der Wissenschaften zu Berlin gelesene Abhandlung.)}
Unter parallelen ebenen Curven versteht man bekanntlich solche, die überall gleichweit von einander abstehen, oder die gemeinschaftliche Normalen haben, oder die Evolventen einer und derselben Curve sind. \Name{Leibniz} scheint zuerst solche Curven angedeutet zu haben; \Name{Kästner} und \emph{de Prasse} haben sich später mit ihrer Betrachtung beschäftigt. In neuerer Zeit hat \Name{Crelle} zwei wesentliche Sätze über dieselben aufgestellt und bewiesen (Annales de Mathém.). Zu diesen zwei Sätzen kann man auch auf elementarem Wege gelangen. Rollt ein constanter Kreis, dessen Radius gleich \(h\), auf einer gegebenen Curve \(A\), so beschreibt sein Mittelpunct eine mit \(A\) parallele Curve \(B\). Wird nun anfänglich die Curve \(A\) als Vieleck angenommen, so ergeben sich die genannten zwei Eigenschaften unmittelbar. Nämlich es zeigt sich, dass \(B\) gleich \(A\pm h\varphi\), wo \(\varphi\) der Winkel zwischen den gemeinschaftlichen Normalen in den Endpuncten der Bogen \(A\), \(B\) (oder die Totalkrümmung des Bogens \(A\)) ist; und dass der von beiden Bogen und jenen Normalen eingeschlossene Flächenraum gleich \(\frac{1}{2}h(A+B)\) ist. Der letzte Satz wurde bereits in der Abhandlung vom 5. April 1838\Fn{Cf. Bd. II. S. 97--159 dieser Ausgabe.} auf diese Art bewiesen.

Bei Curven von doppelter Krümmung kann der Parallelismus durch \Sp{constanten Abstand} im engeren oder weiteren Sinne bestimmt werden: entweder durch \Sp{gerade} oder bestimmte \Sp{krumme} Linien. Durch die gegebene Curve \(A\) (von doppelter Krümmung) denke man irgend eine krumme Fläche \(F\) und auf dieser alle kürzesten Linien, die zu \(A\) rechtwinklig sind, schneide von denselben (auf einerlei Seite von \(A\)) gleich lange Stücke gleich \(h\) ab, so liegen die Endpuncte in einer Curve \(B\), die auf den nämlichen kürzesten Linien rechtwinklig ist, und welche der Curve \(A\) parallel heisst (\emph{Gauss Disqu. gen. cir. supf. curv.}). Ist nun die Fläche \(F\) geradlinig (d. h. durch Bewegung einer Geraden erzeugt), und ist \(A\) zu den \NFolio{S2}{174}Geraden rechtwinklig, so sind diese das vorgenannte System von kürzesten Linien, auf denen man die constante Strecke \(h\) abzutragen hat, um die mit \(A\) parallele Curve \(B\) zu erhalten. Und ist ferner die Fläche \(F\) insbesondere eine abwickelbare, so ist ihre Knotenlinie eine gemeinsame Evolute der parallelen Curven \(A\) und \(B\), und in diesem Falle allein haben letztere die Eigenschaft, dass auch ihre Tangenten in entsprechenden Puncten parallel sind. Für beliebige parallele Curven \(A\) und \(B\) auf einer abwickelbaren Fläche \(F\) findet der obige zweite Satz auf analoge Weise statt, was sogleich folgt, wenn die Fläche auf einer Ebene abgewickelt wird. --- Parallele sphärische Curven \(A\), \(B\) haben die besondere Eigenschaft, dass sie zugleich in einer abwickelbaren Fläche \(F\) liegen und zu ihrem System von Geraden normal sind, so dass also sowohl ihr sphärischer Abstand \(h\), als auch ihr geradliniger Abstand \(g\), constant ist: jener (\(h\)) ist ein Bogen des Hauptkreises (kürzeste Linie auf der Kugel) und dieser (\(g\)) die zugehörige Sehne. Die Differenz der Curvenbogen \(A\) und \(B\) lässt sich hier auf zwei verschiedene Arten angeben, den beiden Flächen gemäss, in denen sie liegen. Noch leichter sind die Räume zu finden, welche die Bogen \(A\) und \(B\) mit ihren Grenznormalen auf beiden Flächen begrenzen; dieselben sind von einander abhängig, nämlich es verhält sich der sphärische Raum zum Raume auf der geradlinigen Fläche \(F\), wie \(g\) zu \(\sin h\).

Zur Bestimmung paralleler, krummer Flächen kann derselbe Begriff dienen, wie bei Curven. Zwei Flächen \(A\) und \(B\) sollen parallel heissen, wenn sie gemeinschaftliche Normalen haben, oder wenn sie überall gleich weit von einander abstehen, etc. Dann folgt umgekehrt: werden von den Normalen der Fläche \(A\) auf einerlei Seite derselben gleiche Stücke, gleich \(h\), abgeschnitten, so liegen die Endpuncte in einer mit \(A\) parallelen Fläche \(B\); oder: rollt eine constante Kugel, deren Radius gleich \(h\), auf der gegebenen Fläche \(A\), so beschreibt ihr Mittelpunct \(M\) eine mit \(A\) parallele Fläche \(B\). Aus dieser Entstehungsart paralleler Flächen \(A\), \(B\) ergeben sich leicht Ausdrücke für ihre Differenz, so wie für den zwischen ihnen liegenden Körperraum. Man denke sich für einen Augenblick die gegebene Fläche \(A\) polyedrisch und lasse die Kugel \(M\) auf ihrer convexen Seite rollen, so sieht man, dass die Fläche \(B\), sowie der zwischen beiden Flächen enthaltene Raum, aus folgenden Theilen bestehen:

\(\alpha\)) Während die Kugel auf der nämlichen Seitenfläche \(a\) von \(A\) rollt, beschreibt ihr Mittelpunct ein der \(a\) gleiches ebenes Vieleck \(a_{1}\) in der Fläche \(B\), und der zwischen den Flächentheilen \(a\) und \(a_{1}\) befindliche Körperraum ist ein senkrechtes Prisma, dessen Inhalt gleich \(ha\). Die Summe aller solcher Vielecke \(a_{1}\) ist gleich \(A\) und die Summe aller Prismen gleich \(hA\).

\(\beta\)) So lange die Kugel eine und dieselbe Kante \(\gamma\) von \(A\) berührt, beschreibt ihr Mittelpunct \(M\) ein Stück \(\gamma_{1}\) von \(B\), welches einer geraden \NFolio{S2}{175}Cylinderfläche angehört, die \(\gamma\) zur Axe und \(h\) zum Radius hat, und der zwischen \(\gamma\) und \(\gamma_{1}\) befindliche Körperraum ist ein Ausschnitt \(c\) des Cylinders. Heisst der an der Kante \(\gamma\) liegende Nebenflächenwinkel \(\varphi\), so ist
\[\gamma_{1} = \gamma h\varphi \text{ und } c = \frac{1}{2}\gamma h^{2}\varphi.\]
Wird die Summe aller solchen Flächenstücke \(\gamma_{1}\) durch \(K\) und die Summe aller Cylinderausschnitte \(c\) durch \(C\) bezeichnet, so ist
\[K = h\Sigma(\gamma\varphi) \text{ und } C = \frac{1}{2}hK = \frac{1}{2}h^{2}\Sigma(\gamma\varphi).\]

\(\gamma\)) So lange die Kugel die nämliche Ecke \(\varepsilon\) der polyedrischen Fläche \(A\) berührt, beschreibt ihr Mittelpunct ein sphärisches Vieleck \(\varepsilon_{1}\) in der Fläche \(B\), das ebenso viele Seiten hat, als die Ecke \(\varepsilon\) Kanten, welche Seiten die an diesen Kanten liegenden Nebenflächenwinkel messen. Der zwischen der Ecke \(\varepsilon\) und dem Vielecke \(\varepsilon_{1}\) liegende Raum ist eine sogenannte Kugelpyramide \(p\), deren Inhalt gleich \(\frac{1}{3}h\varepsilon_{1}\). Die Summe aller sphärischen Vielecke \(\varepsilon_{1}\) heisse \(E\) und die Summe der Pyramiden \(p\) sei \(P\), so ist
\[E = \Sigma\varepsilon_{1} \text{ und } P = \frac{1}{3}h\Sigma\varepsilon_{1} = \frac{1}{3}hE.\]

Hiernach hat man für die Fläche \(B\) und für den zwischen beiden Flächen \(A\) und \(B\) liegenden Körperraum \(I\) folgende Ausdrücke:
\[B = A+h\Sigma(\gamma\varphi)+\Sigma\varepsilon_{1} = A+K+E, \tag{1}\]
\[I = hA+\frac{1}{2}h^{2}\Sigma(\gamma\varphi)+\frac{1}{3}h\Sigma\varepsilon_{1} = hA+\frac{1}{2}hK+\frac{1}{3}hE; \tag{2}\]
oder, wird irgend eine bestimmte Länge des willkürlichen Abstandes \(h\) zur Einheit angenommen, gleich \(1\) gesetzt, und werden für diesen Fall die Grössen \(K\) und \(E\) durch \(k\) und \(e\) bezeichnet, wo dann für jeden anderen Fall \(K\) gleich \(hk\) und \(E\) gleich \(h^{2}e\) ist, so hat man:
\[B = A+hk+h^{2}e, \tag{3}\]
\[I = hA+\frac{1}{2}h^{2}k+\frac{1}{3}h^{3}e = \frac{1}{2}h(A+B-\frac{1}{3}h^{2}e). \tag{4}\]

Die Constante \(k\) ist eine Längen-Grösse, nämlich
\[k = \Sigma(\gamma\varphi),\]
d. h. gleich der Summe der Produkte aus den Kanten des Polyeders \(A\) in die anliegenden Nebenflächenwinkel, diese in Zahlen ausgedrückt; wogegen \(e\) gleich \(\Sigma\varepsilon_{1}\) eine Zahl ist, nämlich die Summe der Zahlenwerthe der den Ecken \(\varepsilon\) des Polyeders \(A\) entsprechenden Polar-Körperwinkel. Da die Grössen \(k\) und \(e\) bloss von den Krümmungen der Fläche \(A\) abhängen, so mögen sie die \Sp{Krümmungs-Summen} derselben heissen, und zwar „\Sp{\(k\) die Summe der Kanten-Krümmung}“ und „\Sp{\(e\) die Summe der Ecken-Krümmung}“.

Die obigen Formeln bleiben offenbar bestehen, wenn die polyedrische Fläche \(A\) in eine krumme Fläche übergeht. In diesem Falle gelangt man aber zu neuen Ausdrücken für die Grössen \(B\) und \(I\), so wie für \(k\) und \(e\).

In irgend einem Puncte der gegebenen Fläche \(A\) seien die Hauptkrümmungsradien \(r\) und \(r_{1}\); das Flächenelement sei \(a\). Im correspondirenden \NFolio{S2}{176}Puncte der mit \(A\) parallelen Fläche \(B\) heisse das Flächenelement \(b\), so ist
\[b = a\left(1+\frac{h}{r}\right)\left(1+\frac{h}{r_{1}}\right) = a+h\left(\frac{a}{r}+\frac{a}{r_{1}}\right)+h^{2}\frac{a}{rr_{1}}. \tag{5}\]

Für die Summe aller Elemente \(b\), oder für die Fläche \(B\), hat man demnach
\[B = A+h\Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right)+h^{2}\Sigma\frac{a}{rr_{1}}, \tag{6}\]
und für den Körperraum \(I\):
\[I = hA+\frac{1}{2}h^{2}\Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right)+\frac{1}{3}h^{3}\Sigma\frac{a}{rr_{1}}. \tag{7}\]
Aus den Formeln (3) und (6) folgt:
\[k = \Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right) \tag{8}\]
und
\[e = \Sigma\frac{a}{rr_{1}}, \tag{9}\]
woraus erkannt wird, welche Bedeutung die Grössen \(\Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right)\) und \(\Sigma\frac{a}{rr_{1}}\) bei der krummen Fläche \(A\) haben. Sie sind zusammen die „\Sp{Totalkrümmung}“ der Fläche \(A\). \Name{Gauss} giebt diesen Namen dem Ausdrucke \(\Sigma\frac{a}{rr_{1}}\) allein, welcher aber nur die Summe der Eckenkrümmung \(e\) repräsentirt.

Die Grösse \(e\) lässt sich im Allgemeinen bestimmen, die Grösse \(k\) nicht. In einigen besonderen Fällen kann jedoch \(k\) auf \(e\) zurückgeführt werden, wie z. B., wenn für alle Puncte der Fläche \(A\) die Summe der Krümmungsradien \(r+r_{1}\) gleich \(s\) constant ist, denn alsdann ist
\[k:e = s:h\Sic{131}.\]

Ist insbesondere \(A\) eine \Sp{kleinste} Fläche, so sind bekanntlich in jedem Puncte derselben die Krümmungsradien einander gleich und entgegengesetzt, also
\[r = -r_{1} \text{ und } \frac{a}{r}+\frac{a}{r_{1}} = 0 \quad \text{(auch } k = 0),\]
und daher
\[B = A-h^{2}\Sigma\frac{a}{r^{2}}, \tag{10}\]
d. h. „jede kleinste Fläche \(A\) hat die Eigenschaft: 1) dass in jedem Puncte derselben die Kantenkrümmung \(\frac{a}{r}+\frac{a}{r_{1}}\) Null ist; 2) dass sie unter allen mit ihr parallelen Flächen \(B\) ein \Sp{Maximum} ist, und dass von diesen Flächen (\(B\)) je zwei, welche gleichweit von jener abstehen (auf entgegengesetzten Seiten), gleich gross sind.“

\selectlanguage{german}\frenchspacing
\UnitStart{II16}{No. 16}{16. Maximum und Minimum, I (1841)}
\Source{Laid before the Paris Academy in 1841. German text first in these \emph{Works}, 1882; in French in \emph{J.~reine angew. Math.} 24 (1842), pp.~93--162, and in \emph{J.~Math. Pures Appl.} 6 (1841), pp.~105--170}
\PaperTitle{\NFolio{S2}{179}Ueber Maximum und Minimum bei den Figuren in der Ebene, auf der Kugelfläche und im Raume überhaupt.}
\Center{Erste Abhandlung.}
\Center{Hierzu Taf. IX--XI \Go{or-fig-II16.1}{Fig. 1}--\Go{or-fig-II16.19}{19}.}
\NFolio{S2}{178}Diese und die folgende Abhandlung, welche von \Name{Steiner} der Pariser Akademie vorgelegt waren (\emph{Compt. rend.} XII. 1841, p. 479), erscheinen hier zum erstenmale nach dem deutschen Original-Manuscripte gedruckt. In französischer Uebersetzung ist die erste im \Name{Liouville}'schen Journal (t. VI. p. 105--170) und im \Name{Crelle}'schen Journal (Bd. XXIV. S. 93--162), die zweite bloss in letzterem (Bd. XXIV. S. 189--250) veröffentlicht worden.

\Center{Erste Abhandlung.}
Die Erforschung der Eigenschaften, durch welche bei geometrischen Figuren ein \Sp{Maximum} oder ein \Sp{Minimum} bedingt wird, bietet ungewöhnliche Schwierigkeiten dar, mit deren Ueberwindung man sich bis dahin noch nicht genug beschäftigt zu haben scheint, oder wenigstens nicht mit genügendem Erfolg. Von den zwei Methoden, welche man bei der Behandlungsweise des Gegenstandes zu unterscheiden pflegt, hat man die eine, die \Sp{synthetische}, sehr vernachlässigt und sie überhaupt als eine unzulängliche hintansetzen zu müssen geglaubt, während man in der anderen, der \Sp{analytischen}, alle Vorzüge zu besitzen wähnte. Allein die allgemeinen Vorschriften, welche die Analysis zu diesem Zwecke giebt, führen in vielen Fällen nicht leicht zum Ziele; ja oft scheinen sie gar nicht geeignet, das eigentliche Wesen oder die wahre Ursache des Maximums und Minimums anzugeben, sowie sie in anderen Fällen nur irgend eine, von der primitiven Ursache mehr oder weniger weit entfernte, jedoch von ihr abhängige Eigenschaft anzeigen, nicht aber diese Ursache selbst. Es schien daher zweckmässig, einen anderen Weg der Betrachtung einzuschlagen, oder vielmehr zu jener verlassenen Methode zurückzukehren, und zwar vor Allem nach den Grundursachen zu forschen, durch welche das Maximum und Minimum auf diesem Felde bedingt wird. Wenn sich nun auch für alle zu betrachtenden Gegenstände nicht ein einziges gemeinsames Grundprincip aufstellen lässt, so giebt es doch verschiedene Fundamental-Eigenschaften, aus deren jeder ein System von innig zusammenhängenden Sätzen folgt. Dabei gelangt man zu vielen Sätzen, deren Beweis ausser diesem Zusammenhange oft grosse Schwierigkeiten darbieten möchte, wie z. B. die Sätze 62 und 65 in der nachfolgenden Abhandlung. \NFolio{S2}{180}Die Fundamental-Eigenschaften sind gleichsam der Keim, aus welchem die Sätze nebst ihrem Zusammenhange als nothwendige Folgen hervorgehen; diese Abhängigkeit aber dürfte wohl als wichtiger angesehen werden, oder grösseres Interesse gewähren, als die einzelnen Sätze selbst.

Die umfassendsten Arbeiten über elementare Behandlung des Maximums und Minimums in der Geometrie verdankt die Wissenschaft \Name{Lhuilier}\Fn{\emph{De relatione mutua capacitatis et terminorum figurarum} etc. Varsaviae 1782 und \emph{Abrégé d'isopérimétrie élémentaire} etc. Genêve.}. Er bediente sich bei seinen Forschungen der synthetischen Methode und behauptete, dass dieselbe hierfür die geeignetste sei. Alles, was seine Vorgänger auf diesem Wege geleistet, von den ersten Anfängen der Griechen bis auf die Fortsetzungen durch \Name{R. Simson} und Andere, hat er mit Umsicht zusammengefasst, mit Scharfsinn verbessert und beträchtlich erweitert. Leider haben seine Nachfolger diesen natürlichen Gang verlassen; wohl haben sie sein Werk öfter citirt und einzelne Beispiele daraus entlehnt --- aber nicht die darin herrschende Methode befolgt. Anstatt jene natürliche Betrachtungsweise zu vervollkommnen, nahm man lieber zu künstlichen Mitteln, zur Rechnung Zuflucht; ja selbst, wo man geometrisch verfuhr, verschmähte man, die von ihm gegebenen einfachen Beweise mit den Sätzen zugleich aufzunehmen (wie z. B. \Name{Legendre}, \Name{M. Hirsch} und Andere). Dadurch verschwand aber auch immer mehr die schöne Einfachheit und Eleganz der Beweise, sowie der organische Zusammenhang der Sätze, und die wünschenswerthe Fortentwickelung der ganzen Doctrin gerieth unvermerkt in's Stocken. Verleitet durch den fast mühelosen Mechanismus, womit die Rechnung eine gewisse Klasse von Aufgaben löst, wollten Einige alles diesem bequemen Hülfsmittel überlassen, so dass sie sogar glaubten, von der synthetischen Methode abrathen zu müssen. Allein hierin hat man sich gewiss ebenso sehr geirrt als \Name{Lhuilier}, wenn er behauptet, dass viele Sätze durch Differentialrechnung gar nicht zu beweisen seien. Bei diesen Untersuchungen sind allerdings die Schwierigkeiten sehr gross und mannigfaltig, die unerledigten Fragen zahlreich; aber eben deshalb scheinen mir die beiden Methoden noch nicht berechtigt, einander auszuschliessen, oder sich über einander zu erheben; vielmehr möchten beide, gesondert und vereint, noch lange Zeit vollauf zu thun haben, um des Gegenstandes auch nur einigermassen Herr zu werden; und alsdann erst mag über ihr gegenseitiges Verdienst gerichtet werden.

Denn in der That scheint kein Theil der Geometrie so vielen Schwiekeiten\Sic{132} unterworfen zu sein, als eben dieser. Ueberall, wo man umfassend zu Werke gehen will, finden sich neben den leichtesten Aufgaben sogleich solche, welche ganz unerwartet schwer zu behandeln sind. Dazu gesellt sich noch die Eigenthümlichkeit, dass es in vielen Fällen besonders darauf \NFolio{S2}{181}ankommt, auf welche Weise der Satz oder die Aufgabe angefasst wird; denn oft stösst man von der einen Seite her auf unüberwindliche Hindernisse, während von einer anderen Seite durch die trivialsten Mittel das Ziel erreicht wird (wie in der nachfolgenden Abhandlung z. B. der Satz 26 über sphärische Polygone). So wie für einzelne Sätze, verhält es sich in dieser Hinsicht auch mit ganzen Systemen von Sätzen. Für mehrere Betrachtungen glaube ich nun wohl so ziemlich die vortheilhafteste Seite aufgefunden zu haben, indem ich nämlich solche Fundamentalsätze auffand, aus denen sich eine grosse Reihe von Sätzen mit Leichtigkeit und Eleganz entwickeln lässt; allein inmitten einer solchen Reihe bieten sich wieder Fragen dar, deren Beantwortung ganz andere, neue Hülfsmittel erheischt. Besonders gross sind aber die Schwierigkeiten bei den Untersuchungen im Raume (in der Stereometrie); dabei haben die beiden Methoden, in Rücksicht des Vorzugs, sich gegenseitig nicht viel vorzuwerfen; denn hier haben beide bis jetzt noch so wenig geleistet, dass man sich kaum eines eigentlichen Anfangs zu erfreuen hat.

Wenn nun auch die synthetische Methode meines Erachtens zur Erforschung und Begründung jener Fundamentalsätze, sowie zu deren nächsten Entwickelung am geeignetsten ist, so dürfte dagegen bei den sich später einstellenden Fragen die Hülfe der Analysis nicht am unrechten Orte sein, um in passenden Fällen den Gegenstand weiter zu verfolgen. Der letzteren muss durch die Forschungen der ersteren vorerst die richtige Grundlage gegeben werden, auf der sie sodann, ihre Kraft entfaltend, mit Erfolg weiter bauen kann; wie dies überhaupt in der Geometrie meist geschah, ohne dass man es immer eingestand.

Von meinen Versuchen über diesen Gegenstand habe ich bereits mehrere Proben bekannt gemacht\Fn{Im \emph{Journal für Mathem.} von \Name{Crelle}, und in den \emph{Schriften der Königl. Akademie der Wissenschaften zu Berlin.} Auch finden sich in den Berichten derselben Akademie einige noch nicht gedruckte Abhandlungen dem Inhalte nach angezeigt. (Cf. Bd. II. S. 28, S. 75 und \Go{or-f-S2-165}{S. 165} dieser Ausgabe.)}. Die gegenwärtige Abhandlung beschäftigt sich insbesondere mit den Relationen zwischen dem Umfange und Inhalte der Figuren in der Ebene und auf der Kugelfläche; und zwar enthält sie nur die erste von den fünf Entwickelungsarten, nach welchen ich diesen Theil behandelt habe. Diese fünf Beweisarten gelten sämmtlich für die ebenen Figuren; sie unterscheiden sich zwar nur durch den Gang der Betrachtung, welche zum Hauptsatze führt; aber doch bieten sich auf jedem dieser Wege manche Sätze von selbst dar, welche auf den übrigen nur mit Mühe zu beweisen sein dürften. Ausser der Beweisart der gegenwärtigen Abhandlung ist auch die zweite auf die sphärischen Figuren gleichmässig anwendbar; wogegen die Figuren im Raume sich nur nach den drei übrigen Methoden einigermassen analog behandeln lassen.

\NFolio{S2}{182}Die erste Beweisart, welche in dieser Abhandlung allein zur Anwendung kommt, besteht darin, dass aus zwei einfachen Fundamentalsätzen zunächst ein gewisser Hauptsatz gefolgert wird, aus welchem sodann die übrigen Sätze sich entwickeln lassen. Denn es zeigt sich dabei, dass zwischen den Figuren, denen ein Maximum oder ein Minimum zukommt, selbst ein eigenthümlicher Zusammenhang stattfindet, nämlich dass sie gewissermassen nur Theile von derjenigen Figur sind, auf welche sich der Hauptsatz bezieht, und dass die Gründe, auf denen dieser beruht, auch alle jene zusammengesetzten anscheinend schwierigeren Sätze bedingen.

\ShortRule
\Head{\HeadMark{II16-h3767}{Erster Abschnitt. Von den ebenen und sphärischen Figuren. Erste Beweisart. § 1. Fundamentalsätze für die ebenen Figuren}Erster Abschnitt.\NL Von den ebenen und sphärischen Figuren.\NL Erste Beweisart.\NL § 1. Fundamentalsätze für die ebenen Figuren.}
\SecKey{II16-s1}1. \Sp{Hülfssatz.} Die Spitzen aller gleichschenkligen Dreiecke über derselben Grundlinie liegen in der Geraden, welche die Grundlinie in ihrer Mitte rechtwinklig durchschneidet. Von je zwei solchen Dreiecken hat dasjenige grösseren Inhalt, welches grösseren Umfang hat, und auch umgekehrt.

\SecKey{II16-s2}2. \Sp{Hülfssatz.} Die Inhalte beliebiger Dreiecke über derselben Grundlinie verhalten sich wie ihre Höhen. Haben die Dreiecke gleichen Inhalt, und liegen sie auf einerlei Seite, so liegen ihre Spitzen in einer mit der Grundlinie parallelen Geraden.

\Head{\HeadMark{II16-h3770}{Erster Fundamentalsatz}Erster Fundamentalsatz.}
\SecKey{II16-s3}3. I. „\Sp{Unter allen möglichen Dreiecken über derselben Grundlinie und von gleichem Umfange hat das gleichschenklige den grössten Inhalt.}“

II. „\Sp{Von je zwei der genannten Dreiecke hat dasjenige den kleineren Inhalt, welches an der Grundlinie den kleinsten oder grössten Winkel, oder welches den kleinsten oder grössten Schenkel hat; und auch umgekehrt.}“

\Sp{Beweis.} I. Von den zwei Dreiecken \(ACB\), \(ADB\) (Taf. IX \Go{or-fig-II16.1}{Fig. 1}) über der Grundlinie \(AB\) sei das erste gleichschenklig, also
\[AC = BC,\] \NFolio{S2}{183}und nach der Forderung des Satzes sei
\[AC+BC = AD+BD.\]
Da die Flächen der Dreiecke immer ein Stück \(AEB\) gemein haben\Fn{Denn es kann niemals die Spitze des einen Dreiecks innerhalb des anderen liegen (\Name{Euklides}, Buch I. Satz 21).}, so ist der Satz bewiesen, wenn gezeigt wird, dass Dreieck
\[AEC > BED.\]

\Figs{\OneFig{II16.1}{1}}
Da Winkel
\[\alpha = \beta,\]
so ist \(\beta > \gamma\), und daher \(AE > BE\). Man nehme
\[EF = EB.\]
Wird \(ED\) von \(E\) aus auf \(EC\) abgetragen, sei etwa
\[EG = ED,\]
so muss der Endpunct \(G\) nothwendig zwischen \(E\) und \(C\) fallen. Denn fiele er in \(C\), so wäre
\[ED = EC,\]
und mithin die Dreiecke \(BED\) und \(FEC\) congruent, daher
\[FC = BD;\]
ferner wäre
\[BC = FD,\]
und folglich müsste, da nach der Voraussetzung
\[AC+BC = AD+BD,\]
\(BD+AF\) oder \(FC+AF\) gleich \(AC\) sein, d. i. die Summe zweier Seiten des Dreiecks \(AFC\) gleich der dritten, was unmöglich ist. Noch weniger kann aber der Punct \(G\) jenseits \(C\), etwa in \(H\) fallen, weil sonst aus gleichen Gründen
\[AF+FH+HC = AC\]
sein müsste, d. h. die gebrochene Linie \(AFHC\) gleich der Geraden \(AC\). Demnach kann der Endpunct \(G\) nur zwischen \(E\) und \(C\) fallen. Dann aber ist Dreieck
\[FEG = BED,\]
daher Dreieck \(AEC > BED\), und folglich auch das gleichschenklige Dreieck \(ACB\) grösser als das ungleichschenklige \(ADB\).

II. Sind \(ACB\) und \(ADB\) (Taf. IX \Go{or-fig-II16.2}{Fig. 2}) zwei beliebige Dreiecke von gleichem Umfange (also das erste nicht nothwendig gleichschenklig, wie vorhin), und wird angenommen, von ihren vier Winkeln an der Grundlinie sei \(\gamma\) der kleinste, also \(\gamma < \beta\), so kann ebenso, wie vorhin (I), gezeigt werden, dass Dreieck \(ADB < ACB\), d. h. dass das Dreieck mit dem kleinsten Winkel an der Grundlinie kleineren Inhalt hat als das andere. \NFolio{S2}{184}Dass ferner ebenfalls Dreieck \(ADB < ACB\), wenn angenommen wird, es sei entweder \(\delta\) der grösste Winkel, oder es sei \(BD\) der kleinste oder \(AD\) der grösste Schenkel, kann, wie folgt, geschlossen werden. Nämlich zunächst folgt, dass diese drei Bedingungen mit der vorigen Annahme, \(\gamma < \beta\), zugleich stattfinden. Denn um zu zeigen, dass \(\delta\) der grösste Winkel, d. h. dass \(\delta > \alpha\) sei, wenn \(\gamma < \beta\) ist, darf man nur das Dreieck \(ADB\) so umwenden, dass es in die Lage von \(AD_{1}B\) kommt, wodurch die Winkel \(\gamma\), \(\delta\) die Lage von \(\gamma_{1}\), \(\delta_{1}\) erhalten, so dass also
\[\gamma_{1} = \gamma \text{ und } \delta_{1} = \delta\]
ist; denn dabei muss nothwendig die Spitze \(D_{1}\) jenseits der Seite \(AC\) fallen, weil \(\beta > \gamma\) und \(\gamma\) gleich \(\gamma_{1}\) ist, und dann ist offenbar \(\delta_{1} > \alpha\) oder \(\delta > \alpha\). Um weiter darzuthun, dass \(BD\) der \Sp{kleinste} und \(AD\) der \Sp{grösste} Schenkel sei, behaupte ich, es könne \(AD\) weder \Sp{gleich} noch \Sp{kleiner} als \(AC\), also nur \(AD > AC\) und daher \(BC > BD\) sein. Denn wäre
\[AD = AC,\]
so würde auch
\[BC = BD,\]
und folglich Dreieck \(ACB\) congruent \(ADB\) sein. Wäre aber \(AD < AC\), so wäre \(BD > BC\), und in Hinsicht der Dreiecke \(ACD\) und \(BCD\) müsste Winkel \(ACD < ADC\), und zugleich Winkel \(BCD > BDC\) sein, was unmöglich ist. Folglich ist
\[AD > AC \text{ und } BD < BC.\]
Nun folgt in gleicher Weise für die Dreiecke \(ACB\) und \(AD_{1}B\), dass \(BD_{1} > BC\) und \(AD_{1} < AC\), oder dass also
\[AD > BC \text{ und } BD < AC.\]
Demnach ist in der That \(BD\) der kleinste und \(AD\) der grösste unter allen vier Schenkeln. Nunmehr ergiebt sich leicht durch indirecte Schlüsse, dass umgekehrt jede der drei genannten Bedingungen auch jene erste, \(\gamma < \beta\), und dadurch allemal die Behauptung des Satzes: „Dreieck \(ADB < ACB\)“, zur Folge hat, und dass ebenso mit der Annahme: „Dreieck \(ADB < ACB\)“, jene vier Beziehungen zugleich stattfinden.

\Figs{\OneFig{II16.2}{2}}
Der zweite Theil (II) des Satzes umfasst, wie man sieht, den ersten (I), welcher das Maximum ausspricht, als besonderen Fall. Jeder Theil findet in der Folge seine eigenthümliche Anwendung.

\SecKey{II16-s4}4. \Sp{Von allen Dreiecken über derselben Grundlinie und von gleichem Inhalte hat das gleichschenklige den kleinsten Umfang.}

\Sp{Beweis.} Es sei \(G\) das gleichschenklige und \(U\) irgend ein ungleichschenkliges Dreieck über derselben Grundlinie und von gleichem Inhalte. Ueber der nämlichen Grundlinie denke man sich ein zweites gleichschenkliges \NFolio{S2}{185}Dreieck \(G_{1}\), mit \(U\) von gleichem Umfange, so ist \(G_{1} > U\) (3) und mithin, da \(U\) gleich \(G\) ist, auch \(G_{1} > G\), daher weiter:
\[\text{Umfang } G_{1} > \text{ Umfang } G \quad (1),\]
und folglich auch
\[\text{Umfang } U > \text{ Umfang } G.\]

\SecKey{II16-s5}5. \Sp{Unter allen Dreiecken von gleichem Umfange hat das gleichseitige den grössten Inhalt.} Und umgekehrt: \Sp{Unter allen Dreiecken von gleichem Inhalte hat das gleichseitige den kleinsten Umfang.}

\Sp{Beweis} I. Dasjenige Dreieck, welches bei gegebenem Umfange den möglichst grössten Inhalt haben soll, muss über jeder Seite, als Grundlinie angesehen, gleichschenklig sein (3), daher müssen je zwei Seiten, und folglich alle drei Seiten einander gleich sein.

Wenn auch gegen die Richtigkeit und Strenge dieses Beweises nichts einzuwenden ist, so hat er doch in der Beziehung etwas unbefriedigendes, dass, wenn ein gleichseitiges und ein beliebiges ungleichseitiges Dreieck von gleichem Umfange gegeben sind, durch denselben nicht direct gezeigt werden kann, dass ersteres in der That grösseren Inhalt hat als das andere. Um diesem Mangel abzuhelfen, gab \Name{Lhuilier} einen anderen Beweis, gegründet auf wiederholte Verwandlung des gegebenen ungleichseitigen Dreiecks in gleichschenklige von gleichem Umfange, wodurch man sich durch einen unendlichen Process immer mehr dem gleichseitigen nähert\Fn{Z. B. es sei irgend ein ungleichseitiges Dreieck \(U\) gegeben; man denke sich über seiner Grundlinie ein gleichschenkliges Dreieck \(G\) von gleichem Umfange, so ist \(G > U\). Der Unterschied zwischen der Grundlinie und einem Schenkel des Dreiecks \(G\) sei gleich \(u\); über einem dieser Schenkel, als Grundlinie angesehen, denke man sich ein neues gleichschenkliges Dreieck \(G_{1}\) von demselben Umfange, so ist \(G_{1} > G\), und es wird der Unterschied zwischen der Grundlinie und einem Schenkel des Dreiecks \(G_{1}\) gleich \(\frac{1}{2}u\) sein. Fährt man so fort, so erhält man eine Reihe gleichschenkliger Dreiecke \(G\), \(G_{1}\), \(G_{2}\), \(G_{3}\), \(\ldots\) von gleichem Umfange, wovon jedes folgende grösser ist als das vorhergehende, und wobei der Unterschied zwischen der Grundlinie und einem Schenkel immer kleiner wird, und zwar bilden diese Unterschiede die abnehmende geometrische Reihe \[u, \quad \frac{1}{2}u, \quad \frac{1}{4}u, \quad \frac{1}{8}u, \quad \ldots \quad \frac{1}{2^{\infty}}u.\] Demnach nähern sich die Dreiecke \(G\), \(G_{1}\), \(G_{2}\), \(\ldots\) immer mehr dem gleichseitigen, welches als Grenze oder als letztes Glied ihrer Reihe anzusehen, und dessen Inhalt somit ein Maximum ist.}. Allein auch dieser Beweis gewährt noch nicht die gewünschte Befriedigung. Durch den hier folgenden Beweis suchte ich der Forderung zu genügen.

\Sp{Beweis} II. Es sei ein beliebiges ungleichseitiges Dreieck \(U\) gegeben; über der grössten Seite, als Grundlinie, construire man ein gleichschenkliges \(G\) von gleichem Umfange, so ist \(G > U\) (3). Das Dreieck \(G\) sei \NFolio{S2}{186}\(ACB\) (Taf. IX \Go{or-fig-II16.3}{Fig. 3}), so ist also die Grundlinie \(AB\) grösser und jeder der beiden Schenkel \(AC\), \(BC\) ist kleiner als ein Drittel des Umfanges. Das Stück \(BD\) der Grundlinie sei ein Drittel des Umfanges; auf der Verlängerung des anliegenden Schenkels \(BC\) nehme man den Punct \(E\) so, dass das Dreieck \(DEB\) mit \(ACB\) gleichen Umfang hat, dass also
\[DE+EC = DA+AC\]
ist (weil \(BC\) und \(BD\) zu beiden Umfängen gehören)\Fn{Der Punct \(E\) kann übrigens auch leicht construirt werden nach der bekannten Aufgabe: „Aus einer Seite \(BD\), einem daran liegenden Winkel \(B\) und der Summe der beiden übrigen Seiten \(BE+DE\) das Dreieck zu construiren.“}. Da \(BC\) kleiner als ein Drittel des Umfanges, so ist \(BD > BC\), daher Winkel \(x > y\), mithin Winkel \(ADC > ECD\), folglich Dreieck \(ECD > ADC\) (3, II), und daher endlich Dreieck
\[DEB > ACB \text{ oder } DEB > G.\]
Es sei Dreieck \(DFB\) gleichseitig, also mit \(DEB\) (sowie mit \(G\) und \(U\)) von gleichem Umfange (weil \(DB\) ein Drittel dieses Umfanges ist), so ist Dreieck \(DFB > DEB\) (3), also auch \(DFB > G\), und folglich um so mehr
\[DFB > U.\]
Hiermit ist der Satz ebenso angenfällig\Sic{133} als streng bewiesen.

\Figs{\OneFig{II16.3}{3}}
Der umgekehrte Satz ist leicht indirect zu beweisen, wie der vorige (4), oder er kann auch aus diesem gefolgert werden.

\Head{\HeadMark{II16-h3784}{Zweiter Fundamentalsatz}Zweiter Fundamentalsatz.}
\SecKey{II16-s6}6. „\Sp{Sind zwei Seiten eines Dreiecks gegeben, so hat es dann den grössten Inhalt, wenn dieselben einen rechten Winkel einschliessen.}“

\Sp{Beweis.} Sieht man die eine gegebene Seite als Grundlinie an, so ist der Inhalt des Dreiecks um so grösser, je grösser die Höhe wird; diese ist aber offenbar am grössten, wenn sie der anderen gegebenen Seite gleich ist, also wenn letztere auf der Grundlinie rechtwinklig steht.

Um den Beweis anschaulicher und mit dem Beweise des unten folgenden analogen sphärischen Satzes (14) übereinstimmender zu machen, kann man, wie folgt, verfahren:

Es sei \(AB\) (Taf. IX \Go{or-fig-II16.4}{Fig. 4}) die eine gegebene Seite als feste Grundlinie angesehen, so ist der Ort der Spitzen aller Dreiecke, die mit den gegebenen Seiten möglich sind, eine Kreislinie \(FCG\), welche \(A\) zum Mittelpunct und die andere gegebene Seite \(AC\) zum Radius hat. Zieht man Gerade \(FG\), \(DE\), \(\ldots\), die der Grundlinie \(AB\) parallel sind und den Kreis schneiden, so sind die zwei Schnittpuncte einer jeden die Spitzen zweier Dreiecke mit den gegebenen Seiten, wie z. B. die Dreiecke \(ADB\) und \NFolio{S2}{187}\(AEB\), welche gleichen Inhalt haben; dieser Inhalt wird um so grösser, je weiter jene Gerade sich von der Grundlinie entfernt; sie ist aber offenbar am weitesten entfernt, wenn sie den Kreis in \(C\) berührt, wo ihr also nur ein Dreieck \(ACB\) entspricht; folglich hat dieses Dreieck unter allen den grössten Inhalt und auch die Eigenschaft, dass die gegebenen Seiten \(AB\), \(AC\) einen rechten Winkel einschliessen.

\Figs{\OneFig{II16.4}{4}}
\SecKey{II16-s7}7. \Sp{Ist die Summe zweier Seiten eines Dreiecks gegeben, so hat es dann den grössten Inhalt, wenn dieselben einander gleich und zu einander rechtwinklig sind.}

\Sp{Beweis.} Wie auch die gegebene Summe unter die zwei Seiten vertheilt werden mag, so hat jedesmal das Dreieck den grössten Inhalt, wenn es zwischen denselben rechtwinklig ist (6). Daher ist nur noch zu zeigen, dass unter allen diesen rechtwinkligen Dreiecken das gleichschenklige das grösste ist. Ueber der Hypotenuse eines der ungleichschenkligen Dreiecke denke man sich ein gleichschenkliges Dreieck von gleicher Schenkelsumme, so ist dieses grösser als jenes, hingegen aber ist es kleiner als das genannte rechtwinklig-gleichschenklige Dreieck, mit dem es gleiche Schenkel hat.

Es folgen hier auch die Zusätze: „Dass das Product aus den zwei Abschnitten einer gegebenen Geraden am grössten ist, wenn die Abschnitte einander gleich sind“, oder: „Dass unter allen Parallelogrammen mit den nämlichen Seiten das Rechteck das grösste, und dass unter allen Rechtecken von gleichem Umfange das Quadrat das grösste ist.“

\Head{\HeadMark{II16-h3792}{§ 2. Fundamentalsätze für die sphärischen Figuren}§ 2. Fundamentalsätze für die sphärischen Figuren.}
\SecKey{II16-s8}8. \Sp{Hülfssatz.} Die Scheitel aller gleichschenkligen sphärischen Dreiecke über derselben Grundlinie liegen in dem Hauptkreise (grösster Kreis), welcher die Grundlinie in ihrer Mitte rechtwinklig durchschneidet. Von je zweien dieser Dreiecke hat dasjenige den grösseren Inhalt, welches grösseren Umfang hat, und auch umgekehrt.

\SecKey{II16-s9}9. \Sp{Hülfssatz.} Der Inhalt beliebiger sphärischer Dreiecke über derselben Grundlinie ist \Sp{kleiner} oder \Sp{grösser}, je nachdem der Kreis, welcher durch die Spitze des (jedesmaligen) Dreiecks und durch die Gegenpuncte\Fn{Von den Endpuncten eines Kugel-Durchmessers heisst jeder „\Sp{der Gegenpunct}“ des anderen.} der Endpuncte seiner Grundlinie geht, sich \Sp{weniger} oder \Sp{mehr} von der Grundlinie abneigt (d. h. je nachdem der Winkel zwischen dem Kreise und der Grundlinie \Sp{kleiner} oder \Sp{grösser} ist), so dass also die Spitzen aller Dreiecke, welche je einen gleichen Inhalt haben, in dem nämlichen Kreise liegen, und auch umgekehrt\Fn{Diesen Satz habe ich zuerst in einer Abhandlung, betitelt: „\Sp{Verwandlung und Theilung sphärischer Figuren durch Construction}“ im \Name{Crelle}'schen \emph{Journ. für Mathem.} Band II. S. 45, März 1827 (Cf. Bd. I. S. 101 dieser Ausgabe) bekannt gemacht. Er diente dieser Abhandlung zur Grundlage und sollte eine nähere Uebereinstimmung der sphärischen und ebenen Geometrie in Betracht der genannten Operationen bewirken. War auch ein Theil des Satzes zuerst von \Name{Lexell} und später von \Name{Legendre} bewiesen, so wurde er doch erst durch die wesentliche Ergänzung: „\Sp{Dass der Kreis, welcher die Spitzen aller Dreiecke von gleichem Inhalte enthält, durch die Gegenpuncte der Endpuncte der Grundlinie geht}“ zur Anwendung recht bequem gemacht. Für Leser, denen die citirte Abhandlung nicht zu Gebote steht, mag der Beweis des obigen Satzes hier kurz angedeutet werden. Die erforderlichen Figuren lassen sich gemäss der Beschreibung leicht zeichnen.\NPar 1. Im gleichschenkligen sphärischen Dreiecke sind die Winkel an der Grundlinie einander gleich.\NPar 2. In jedem sphärischen Vierecke \(ABCD\), das einem Kreise eingeschrieben ist, sind die Summen der gegenüber stehenden Winkel gleich gross, also \[A+C = B+D.\] Denn zieht man aus dem Pole \(P\) des Kreises nach den Ecken des Vierecks die sphärischen Radien \(PA\), \(PB\), \(PC\), \(PD\), so entstehen vier gleichschenklige sphärische Dreiecke \(APB\), \(BPC\), \(\ldots\), wovon jedes an der Grundlinie gleiche Winkel hat, und woraus sofort die Gleichung \[A+C = B+D\] folgt.\NPar 3. Man ziehe in dem nämlichen eingeschriebenen Vierecke \(ABCD\) die sphärische Diagonale \(AC\), nenne die Stücke, in welche sie die Winkel \(A\), \(C\) theilt, beziehlich \(\alpha\) und \(\alpha_{1}\), \(\gamma\) und \(\gamma_{1}\), und zwar so, dass \(\alpha\), \(\gamma\) im Dreieck \(ABC\), und \(\alpha_{1}\), \(\gamma_{1}\) im Dreieck \(ADC\) liegen, so hat man, da \(\alpha+\alpha_{1}+\gamma+\gamma_{1}\) gleich \(B+D\) (2) ist, \[(\alpha+\gamma)-B = D-(\alpha_{1}+\gamma_{1}).\]\NPar Bleiben die drei Ecken \(A\), \(D\), \(C\) fest, während \(B\) sich in dem Bogen \(ABC\) des Kreises \(P\) bewegt, so ändern zwar die Winkel \(B\), \(\alpha\), \(\gamma\) ihre Grösse, aber die Differenz \((\alpha+\gamma)-B\) bleibt constant, denn sie ist stets der unveränderlichen Differenz \(D-(\alpha_{1}+\gamma_{1})\) gleich. Also: \Sp{Ist die Grundlinie \(AC\) eines sphärischen Dreiecks \(ABC\) der Grösse und Lage nach, und ist die Differenz zwischen der Summe der Winkel an der Grundlinie (\(\alpha+\gamma\)) und dem Winkel an der Spitze (\(B\)) gegeben, so ist der Ort der Spitze \(B\) ein bestimmter Kreis \(P\), welcher allemal durch die Endpuncte \(A\), \(C\) der Grundlinie geht.}\NPar 4. Es seien ferner \(A_{1}\), \(C_{1}\) die Gegenpuncte der festen Puncte \(A\), \(C\); sie liegen in den über \(B\) hinaus verlängerten Schenkeln \(AB\), \(CB\), so dass man zwei Scheitel-Dreiecke \(ABC\) und \(A_{1}BC_{1}\) hat, die sich gleichzeitig ändern; ihre Winkel an der gemeinschaftlichen Spitze \(B\) sind gleich als Scheitelwinkel, und von den Winkeln \(\alpha\) und \(\gamma\), \(A_{1}\) und \(C_{1}\) an den festen Grundlinien \(AC\), \(A_{1}C_{1}\) sind die in dem einen Dreieck beziehlich den Nebenwinkeln von denen in dem anderen Dreieck gleich, so dass \[\alpha+A_{1} = \pi \text{ und } \gamma+C_{1} = \pi.\] Da nach (3) \(\alpha+\gamma-B\) constant ist, nämlich gleich \(D-\alpha_{1}-\gamma_{1}\) gleich \(K\), so ist folglich \[A_{1}+B+C_{1} = 2\pi-K,\] d. h. wenn im ersten Dreieck \(ABC\) die Differenz \(\alpha+\gamma-B\) constant ist, so ist im anderen \(A_{1}BC_{1}\) die Summe der drei Winkel, also auch sein Inhalt constant, und auch umgekehrt. Da nun aber unter dieser Bedingung der Ort der Spitze \(B\) ein Kreis \(P\) ist, der allemal durch die festen Puncte \(A\), \(C\) geht, so ist dadurch die Wahrheit des obigen Satzes dargethan.\NPar Wenn insbesondere die feste Grundlinie \(AC\) Durchmesser des Kreises \(P\) wird, so ist \(K\) gleich 0 (also \(D\) gleich \(\alpha_{1}+\gamma_{1}\) und \(B\) gleich \(\alpha+\gamma\)), und auch umgekehrt. In diesem Falle ist dann \[A_{1}+B+C_{1} = 2\pi,\] und folglich der Inhalt des Dreiecks \(A_{1}BC_{1}\) gleich dem vierten Theile der Kugelfläche.\NPar Ein anderer, noch einfacherer Beweis des obigen Satzes ergiebt sich durch stereometrische Betrachtungen.}; und dass dann jedes \NFolio{S2}{188}andere Dreieck kleineren oder grösseren Inhalt hat als jene, je nachdem seine Spitze zwischen dem Kreise und der Grundlinie oder jenseits des Kreises liegt.

\SecKey{II16-s10}10. \Sp{Hülfssatz.} Wenn zwei Kreise auf der Kugelfläche einander berühren, so liegt der Berührungspunct mit ihren Polen in einem Hauptkreise; so dass also der Hauptkreis, welcher durch irgend zwei der genannten drei Puncte bestimmt wird, allemal auch durch den dritten geht.

\Head{\HeadMark{II16-h3796}{Erster Fundamentalsatz}Erster Fundamentalsatz.}
\SecKey{II16-s11}11. I. „\Sp{Unter allen sphärischen Dreiecken über derselben Grundlinie und von gleichem Umfange hat das gleichschenklige den grössten Inhalt.}“

II. „\Sp{Von je zweien der genannten Dreiecke hat dasjenige den kleineren Inhalt, welches an der Grundlinie den kleinsten oder grössten Winkel, oder welches den kleinsten oder grössten Schenkel hat; und auch umgekehrt.}“

\NFolio{S2}{189}Der Beweis dieses Satzes ist dem Beweise des obigen analogen Satzes (3) ganz ähnlich; nur ist zu bemerken, dass hier die den Dreiecken \(BED\) und \(FEG\) (Taf. IX \Go{or-fig-II16.1}{Fig. 1}) entsprechenden sphärischen Dreiecke nicht congruent, wohl aber symmetrisch gleich sind, wodurch die Schlussfolge nicht gestört wird; (zudem kann man bekanntlich zwei solche Dreiecke immer in congruente Stücke zerschneiden). Diese Bemerkung gilt zugleich für alle folgenden Fälle, wo eine ähnliche Verschiedenheit eintritt.

\SecKey{II16-s12}12. \Sp{Von allen sphärischen Dreiecken über derselben Grundlinie und von gleichem Inhalte hat das gleichschenklige den kleinsten Umfang.}

Der Beweis dieses Satzes ist dem des obigen entsprechenden Satzes (4) ähnlich.

\SecKey{II16-s13}13. \Sp{Unter allen sphärischen Dreiecken von gleichem Umfange hat das gleichseitige den grössten Inhalt; und unter allen sphärischen Dreiecken von gleichem Inhalte hat das gleichseitige den kleinsten Umfang.}

Die Beweise des obigen Satzes (5) finden in ähnlicher Weise für den gegenwärtigen Satz statt.

\NFolio{S2}{190}\Head{\HeadMark{II16-h3804}{Zweiter Fundamentalsatz}Zweiter Fundamentalsatz.}
\SecKey{II16-s14}14. „\Sp{Sind zwei Seiten eines sphärischen Dreiecks gegeben, so hat es dann den grössten Inhalt, wenn der von denselben eingeschlossene Winkel so gross ist als die Summe der beiden übrigen Winkel, oder wenn der umschriebene Kreis die dritte Seite zum Durchmesser hat.}“

\Sp{Beweis.} Die eine gegebene Seite \(AC\) (Taf. IX \Go{or-fig-II16.5}{Fig. 5}) sei die Grundlinie und fest, so ist der Ort der Spitze des Dreiecks eine Kreislinie \(DBE\), welche \(A\) zum Pol und die andere gegebene Seite \(AB\) zum (sphärischen) Radius hat. Seien \(A_{1}\), \(C_{1}\) die Gegenpuncte der festen Puncte \(A\), \(C\). Jeder Kreis durch \(A_{1}\) und \(C_{1}\), wie z. B. der Kreis \(A_{1}DEC_{1}\), ist Ort der Spitzen eines Systems Dreiecke von gleichem Inhalte über der Grundlinie \(AC\) (9); schneidet er den festen Kreis \(A\) in zwei Puncten \(D\) und \(E\), so sind diese die Spitzen zweier Dreiecke \(ADC\) und \(AEC\) mit den gegebenen Seiten und von gleichem Inhalte, woraus also beiläufig folgt: „\Sp{Dass unter den gesammten Dreiecken, welche mit den gegebenen zwei Seiten möglich sind, immer zwei und zwei gleichen Inhalt haben.}“ Der Inhalt wird um so grösser, je mehr der Ortskreis \(A_{1}DEC_{1}\) sich von der Grundlinie \(AC\) abneigt (9); wofern aber dieser Kreis dem festen Kreise \(A\) begegnen soll, so entfernt er sich am meisten von der Grundlinie, wenn er denselben nur noch in einem Puncte \(B\) berührt; folglich hat das Dreieck \(ABC\) unter allen, die mit den gegebenen Seiten möglich sind, den grössten Inhalt. Der Pol \(F\) des berührenden Kreises \(A_{1}BC_{1}\) liegt in der Verlängerung des Schenkels \(AB\) (10). Da
\[FA_{1} = FB = FC_{1},\]
so ist im Dreieck \(A_{1}BC_{1}\) Winkel
\[\gamma_{1} = \alpha_{1}+\beta_{1};\]
da ferner
\[\alpha+\alpha_{1} = \gamma+\gamma_{1} = \pi\]
(weil \(\alpha_{1}\), \(\gamma_{1}\) den Nebenwinkeln von \(\alpha\), \(\gamma\) gleich sind) und
\[\beta_{1} = \beta,\]
so ist folglich
\[\alpha = \beta+\gamma,\]
d. h. in dem genannten grössten Dreiecke \(ABC\) ist der von den gegebenen Seiten \(AB\), \(AC\) eingeschlossene Winkel \(\alpha\) so gross als die Summe der beiden übrigen \(\beta+\gamma\), wie im Satze behauptet wird. Durch den Hauptkreis \(AG\) theile man den Winkel \(\alpha\) so, dass Winkel \(BAG\) gleich \(\beta\) und Winkel \(CAG\) gleich \(\gamma\), so ist
\[AG = BG = CG,\] \NFolio{S2}{191}und folglich ist \(G\) der Pol und \(BC\) der Durchmesser des dem Dreieck \(ABC\) umschriebenen Kreises, was die weitere Angabe des Satzes bestätigt.

\Figs{\OneFig{II16.5}{5}}
\SecKey{II16-s15}15. \Sp{Ist die Summe zweier Seiten eines sphärischen Dreiecks gegeben, so hat es dann den grössten Inhalt, wenn dieselben einander gleich sind und einen Winkel einschliessen, der so gross ist als die Summe der beiden übrigen.}

Der Beweis dieses Satzes ist dem des entsprechenden ebenen Satzes (7) ganz analog. Auch hier finden analoge Zusätze über sphärische Vierecke statt.

\Head{\HeadMark{II16-h3809}{§ 3. Ausgedehntere Sätze über ebene und sphärische Figuren. Allgemeine Vorbemerkung}§ 3. Ausgedehntere Sätze über ebene und sphärische Figuren.\NL Allgemeine Vorbemerkung.}
\SecKey{II16-s16}16. Gleichwie im Vorhergehenden die Sätze über das ebene und sphärische Dreieck gewissermassen gleichlautend ausgesprochen und ihre Beweise übereinstimmend geführt werden konnten, ebenso kann es auch mit den Sätzen und Beweisen über andere Figuren geschehen. Der Kürze wegen sollen aber im Folgenden die Sätze für beide Figuren-Arten, ebene und sphärische, immer vereinigt ausgesprochen, oder doch, wenn auch bloss die für die ebenen Figuren passenden Benennungen gebraucht werden, vereinigt ausgesprochen gedacht werden. Ich habe mich bemüht, die Beweise so zu führen, dass sie für die sphärischen Figuren meist gleichförmig und möglichst gleichlautend abgefasst werden können. Bei denjenigen Beweisen, wo ein wesentlicher Unterschied stattfindet, ist derselbe angedeutet, zuweilen auch näher erörtert. Um den Grund (Ursprung) dieser Unterschiede im Allgemeinen anzuzeigen, mag schon hier auf einige besondere Eigenschaften der sphärischen Figuren, sowie auf eine eigenthümliche Beziehung derselben unter sich aufmerksam gemacht werden.

I. Der Umfang eines convexen, sphärischen Vielecks ist im Allgemeinen kleiner als der Hauptkreis, welchen er zur Grenze hat. Ebenso kann der Inhalt (oder die Summe der Winkel) nicht jede beliebige Grösse haben (wenn die Kugel gegeben ist); sondern er hat die halbe Kugelfläche zur Grenze. Oder, wofern man nach Belieben den einen oder anderen der zwei Theile, in welche die Kugelfläche durch die Grenzlinie des Vielecks geschieden wird, als Inhalt des letzteren ansehen wollte, so hätte der Inhalt die \Sp{ganze} Kugelfläche zur Grenze. In diesem Falle aber, wo der grössere Theil als Inhalt angenommen würde, wäre das Vieleck nicht \Sp{convex}, sondern \Sp{concav} zu nennen. Gewöhnlich pflegt man den kleineren Theil als Inhalt zu betrachten. Indessen sind beide Theile von einander so abhängig, dass mit dem einen auch zugleich der andere gegeben ist, und dass, wenn z. B. der eine unter irgend welchen Bedingungen ein Maximum wird, dann gleichzeitig der andere ein Minimum sein muss, \NFolio{S2}{192}und auch umgekehrt. --- Was hier von Vielecken gesagt worden, gilt auch von convexen geschlossenen Curven.

II. Die Eigenschaft der Polarfiguren auf der Kugelfläche bewirkt eine bestimmte Dualität und Reciprocität der sphärischen Sätze, so nämlich, dass jedem Satze über ein \(n\)-Eck, welcher unter gewissen Voraussetzungen in Betreff der Seiten und Winkel, des Umfanges und Inhaltes u. s. w. stattfindet, allemal ein bestimmter anderer Satz, ebenfalls über das \(n\)-Eck, entgegensteht, welcher durch jenen bedingt und dadurch aus ihm abgeleitet wird, dass man in Hinsicht der gegebenen Voraussetzungen sowohl als in Rücksicht der daraus geschlossenen Eigenschaften, überall Seite mit Winkel, Umfang mit Inhalt, sowie z. B. Maximum mit Minimum, u. s. w. vertauscht\Fn{So ist z. B. aus dem obigen Satze (11) unmittelbar der folgende abzuleiten:\NPar I. „\Sp{Unter allen sphärischen Dreiecken mit demselben Winkel an der Spitze und von gleichem Inhalte hat das an der Grundlinie gleichwinklige den kleinsten Umfang.}“\NPar II. „\Sp{Von je zwei der genannten Dreiecke hat dasjenige den grösseren Umfang, welches den grössten oder kleinsten Schenkel, oder welches an der Grundlinie den grössten oder kleinsten Winkel hat; und auch umgekehrt.}“}. Von diesem Ableitungsgesetz der Sätze von einander werden wir jedoch im Folgenden keinen Gebrauch machen, weil es für die Figuren in der Ebene nicht auf gleiche Weise vorhanden ist. Nur die folgende Eigenschaft, die aus demselben entspringt, mag hier noch angedeutet werden.

Bei je zwei sphärischen reciproken Polarfiguren findet zwischen dem Umfange einer jeden und dem Inhalte der anderen eine bestimmte constante Relation statt, wodurch jede der beiden Grössen sogleich gefunden wird, wenn die andere bekannt ist. Wird nämlich einerseits der vierte Theil des Hauptkreises (Quadrant) und andererseits der achte Theil der Kugelfläche (Octant) zur Einheit angenommen, und werden der Umfang der einen und der Inhalt der anderen Figur beziehlich in solchen Einheiten ausgedrückt, durch (die Zahlen) \(u\) und \(f\) bezeichnet, so ist allemal
\[u+f = 4,\]
d. h. „\Sp{je zwei sphärische gegenseitige Polarfiguren haben die Eigenschaft, dass der Umfang (\(u\)) einer jeden mit dem Inhalte (\(f\)) der anderen gerade vier beträgt.}“

Aus diesem Gesetz ergeben sich z. B. nachstehende Folgerungen:

„\Sp{Wenn von den zwei Grössen \(u\) und \(f\), d. i. dem Umfange der einen und dem Inhalte der anderen Figur, die eine ein Maximum oder Minimum wird, dann geht gleichzeitig die andere in ein Minimum oder Maximum über.}“

\NFolio{S2}{193}„\Sp{Wenn eine sphärische Curve entweder rectificirbar oder quadrirbar ist, alsdann muss ihre Polarcurve beziehlich quadrirbar oder rectificirbar sein; und wenn jenes nicht stattfindet, dann ist auch dieses unmöglich.}“

Und ferner:

„\Sp{Wenn man die eine Curve rectificirt oder quadrirt hat, dann kennt man zugleich beziehlich den Inhalt oder den Umfang der anderen.}“ U. s. w.

\Head{\HeadMark{II16-h3819}{Hauptsatz}Hauptsatz.}
\SecKey{II16-s17}17. „\Sp{Unter allen ebenen (oder sphärischen) Figuren von gleichem Umfange hat der Kreis den grössten Inhalt.}“ Und umgekehrt: „\Sp{Unter allen Figuren von gleichem Inhalte hat der Kreis den kleinsten Umfang.}“

\Sp{Beweis.} Dass bei gegebenem Umfange unendlich viele Figuren von verschiedener Form, sowie von ungleichem Inhalte möglich sind, ist von selbst klar. Ebenso ist es einleuchtend, dass der Inhalt (wohl beliebig klein, aber) nicht beliebig gross sein kann, indem sich allemal, nach Massgabe des gegebenen Umfanges, leicht eine Fläche angeben lässt, die ihn an Grösse übertrifft. Eine solche Fläche ist z. B. der Kreis, dessen Mittelpunct auf der Umgrenzung liegt, und dessen Radius der Hälfte des gegebenen Umfanges gleich ist. Wenn aber bei demselben gegebenen Umfange die Figuren ungleichen Inhalt haben können, dieser jedoch nicht beliebig gross sein kann, so muss es nothwendig entweder \Sp{eine} Figur geben, die unter allen den grössten Inhalt hat, oder es müssen \Sp{mehrere}, verschieden geformte Figuren stattfinden, die diese Eigenschaft gemein haben, d. h. welche unter sich gleichen, aber grösseren Inhalt haben als jede der übrigen. Dabei ist klar: „\Sp{Dass jede Figur, deren Inhalt unter Beibehaltung des Umfanges sich vergrössern lässt, nicht zu jenen grössten Figuren gehört.}“ Daraus folgt zunächst, dass jede von jenen Figuren, die den möglich grössten Inhalt haben sollen, nothwendig convex sein muss, und dass sie nicht geradlinig sein kann, oder wenigstens keine zwei auf einander folgende gerade Seiten haben kann; denn in beiden Fällen liesse sie sich vergrössern, wie leicht zu sehen ist.

Es sei \(EFGH\) (Taf. IX \Go{or-fig-II16.6}{Fig. 6}) eine von den genannten Figuren mit dem grössten Inhalte. Zu jedem beliebigen Puncte \(A\) in der Grenzlinie giebt es einen bestimmten zugehörigen Punct \(B\), der mit ihm zusammen den Umfang hälftet, so dass in Hinsicht der Länge Linie
\[AEFB = AHGB\]
ist. Angenommen \(A\) und \(B\) haben diese Eigenschaft, so muss die Gerade \(AB\) nothwendig auch die Fläche der Figur in zwei gleich grosse Stücke \NFolio{S2}{194}theilen; denn wäre das eine, etwa \(AHGBA\), grösser als das andere \(AEFBA\), so könnte letzteres jenem gleich gemacht werden, da beide die Grundlinie \(AB\) gemein und somit gleichen Umfang haben; dadurch würde aber der Inhalt der ganzen Figur bei gleichem Umfange vergrössert, was gegen die Voraussetzung wäre; folglich müssen beide Stücke gleich gross sein. Wären sie nun ferner in Form verschieden, so kann man immerhin das eine, z. B. \(AEFBA\), sich so ändern lassen, dass es dem anderen \(AHGBA\) symmetrisch gleich wird, so nämlich, dass die gemeinschaftliche Grundlinie \(AB\) die Symmetral-Axe ist; denn alsdann wäre die aus beiden Stücken bestehende neue Figur an Umfang und Inhalt der vorigen gleich, und gehörte daher mit zu den grössten Figuren. Nehmen wir also auf einen Augenblick an, es sei \(AEFBA\) das umgewandelte, zu \(AHGBA\) symmetrische Stück selbst, so folgt, dass das aus irgend einem Puncte \(D\) der einen Umfangs-Hälfte \(AHGB\) auf die Axe \(AB\) gefällte Perpendikel \(DJ\), verlängert, die andere Hälfte \(AEFB\) in einem von der Axe gleich weit abstehenden Puncte \(C\) trifft, so dass immer
\[DJ = JC\]
ist; und weiter folgt, dass die Dreiecke \(ADB\) und \(ACB\) symmetrisch gleich oder congruent sind. Wären nun in diesen Dreiecken die homologen Winkel bei \(D\) und \(C\) \Sp{nicht rechte}, so liessen sich ihre Inhalte, unter Beibehaltung der Schenkel \(DA\) und \(DB\), \(CA\) und \(CB\), gleichzeitig vergrössern (6), während die über den Schenkeln liegenden Segmente der Figur, nämlich \(AHD\), \(DGB\), \(BFC\), \(CEA\), constant blieben, und nur die gemeinschaftliche Grundlinie \(AB\) sich änderte; aber dadurch würde dann auch der Inhalt der ganzen Figur vergrössert (nämlich ein Theil von ihr, das Viereck \(ADBC\)), ohne dass ihr Umfang seine Grösse änderte, was der Voraussetzung widerspräche; demnach müssen die genannten Winkel bei \(D\) und \(C\) \Sp{rechte} sein. Und daher muss ferner --- da die Puncte \(A\) und \(B\) fest, der Punct \(D\) aber jeder beliebige in der Umfangs-Hälfte \(AHGB\) sein kann --- die in Betracht stehende Figur ein Kreis sein. Nun gehört freilich nur die eine Hälfte dieses Kreises, nämlich \(AHGBA\), der ursprünglichen Figur an, denn von der anderen, \(AEFBA\), musste oben eingeräumt werden, dass sie andere Form haben könne; allein da nach dem eben ausgesprochenen Resultate die unveränderte Hälfte der ursprünglichen Figur allemal ein Halbkreis (\(AHGBA\)) sein muss, dabei aber einerseits die Wahl der Theilungspuncte \(A\) und \(B\), oder andererseits die Wahl derjenigen Hälfte, welche unverändert bleiben soll, willkürlich ist, so schliesst man aus dem Einen oder Anderen, dass die ganze Figur ein Kreis sein muss. Demnach sind also auch \Sp{nicht mehrere} verschieden geformte Figuren möglich, welchen die Eigenschaft „bei gegebenem Umfange den grössten Inhalt zu haben“ zukommt, sondern nur \Sp{eine}, und diese ist der Kreis.

\Figs{\OneFig{II16.6}{6}}
\NFolio{S2}{195}\Sp{Anmerkung.} I. Was den obigen umgekehrten Satz betrifft, so folgt sein Beweis indirect, gestützt auf den ersten Satz. --- Aehnlich verhält es sich mit den meisten später folgenden umgekehrten Sätzen, weshalb ihre Beweise fortan mit Stillschweigen übergangen werden sollen.

II. In Hinsicht der sphärischen Figuren mag nochmals erinnert werden (16), dass, wenn in einem Beweise auf einen Fundamentalsatz über das ebene Dreieck oder auf andere Sätze verwiesen wird, dann für jene Figuren gewöhnlich der entsprechende Satz über das sphärische Dreieck u. s. w. zu berücksichtigen ist. Wenn also z. B. im vorstehenden Beweise geschlossen wird: „dass in den Dreiecken \(ADB\) und \(ACB\) die Winkel \(D\) und \(C\) rechte sein müssen“, so schliesst man bei den sphärischen Figuren (14): „dass jeder dieser Winkel der Summe der beiden Winkel an der Grundlinie gleich sein müsse.“

\SecKey{II16-s18}18. Der vorstehende Satz (17) bewährt sich in der That dadurch als „\Sp{Hauptsatz}“, dass in ihm, gleichsam wie in einem Ganzen, die wesentlichsten Gründe concentrirt sind, welche die meisten Fragen über Maximum und Minimum in Hinsicht des Inhalts, Umfangs, u. s. w. bei ebenen und sphärischen Figuren entscheiden. Und zwar geschieht die Beantwortung dieser Fragen möglichst einfach und unmittelbar, indem nämlich die darüber entscheidenden Sätze durch stufenweise Ableitung aus jenem Hauptsatze folgen, von welchem sie deshalb nur als Theile, oder vielmehr nur als Sätze über einzelne Theile derjenigen Figur, welche der Gegenstand dieses Satzes ist, erscheinen. Denn gleichwie der ganze Kreis die doppelte Eigenschaft besitzt: „dass er unter allen Figuren von gleichem Umfange oder gleichem Inhalt beziehlich den grössten Inhalt oder den kleinsten Umfang hat“, ebenso verhält es sich auch mit den einzelnen Theilen oder Stücken von ihm, woraus denn jene Sätze hervorgehen. Dadurch stehen diese Sätze mit dem Hauptsatze in einem solchen Zusammenhange, dass sie wie Zusätze aus ihm folgen, oder dass doch ihre Beweise sehr einfach und meist indirect zu führen sind. Gleichwohl möchten sich viele derselben weniger leicht und einfach behandeln lassen, wenn man sie ausser diesem natürlichen Zusammenhange, einzeln und auf anderem Wege beweisen wollte; es ist dies auch vielleicht der Grund, warum dieselben, meines Wissens, bisher noch nicht aufgestellt und bewiesen worden sind.

Um aber die abzuleitenden Sätze leichter aussprechen und sicherer behandeln zu können, wäre es zweckmässig, für die verschiedenen Theile oder Stücke, in welche die Kreisfläche sammt dem sie umgebenden übrigen Raume der Ebene durch Sehnen, Secanten und Tangenten zerschnitten werden, bestimmte Benennungen festzusetzen, sowie einige darauf bezügliche Hülfssätze voranzustellen. Allein da die vollständige Erörterung dieser Gegenstände hier zu viel Raum einnehmen würde, so soll nur Einiges davon kurz angedeutet werden.

\NFolio{S2}{196}Sowie man nämlich gewissen Stücken der Kreisfläche die Namen: „\Sp{Segment}“ und „\Sp{Sector}“ gegeben hat, ebenso müsste auch jedem anderen Flächenstück, welches z. B.

\(a\)) von mehreren Sehnen und den dazwischen liegenden Bogen; oder

\(b\)) von mehreren umschriebenen Winkeln und den dazwischen liegenden Bogen; oder

\(c\)) von Sehnen und umschriebenen Winkeln nebst den dazwischen befindlichen Bogen; u. s. w.

\noindent begrenzt wird, ein eigenthümlicher Namen beigelegt werden. Ich wählte dazu beziehlich folgende:

\(a\)) „\Sp{Kreisstück zwischen \(n\) Sehnen}“;

\(b\)) „\Sp{Kreisstück zwischen \(m\) umschriebenen Winkeln}“;

\(c\)) „\Sp{Kreisstück zwischen \(n\) Sehnen und \(m\) umschriebenen Winkeln}“; u. s. w.

\noindent Sodann müsste ferner untersucht werden: unter welchen Bedingungen jedes dieser Kreisstücke bestimmt sei; wenn gewisse Elemente desselben gegeben sind, welchen Spielraum und welche Grenzen dann die übrigen haben; u. s. w. Diese Untersuchung kann auf geometrischem Wege dadurch geschehen, dass man den Kreis (oder andere Elemente) sich stetig ändern lässt, wobei man dann durch unmittelbare Anschauung sich von der Möglichkeit gewisser Zustände und Eigenschaften überzeugt, welche die oben genannten Hülfssätze enthalten. Im Folgenden werden wir also diese Hülfssätze ohne Weiteres voraussetzen, sowie man schon einen Theil derselben gewöhnlich anzunehmen pflegt, als z. B. „dass, wenn die Seiten eines Vielecks gegeben sind, dann ein Kreis möglich sei, in welchen es eingeschrieben werden kann“.

Zur Erläuterung des Gesagten möge hier das einfachste Kreisstück, das Segment, auf die angezeigte Weise betrachtet werden.

1) Die Kreisfläche wird durch eine Sehne \(a\) (Taf. IX \Go{or-fig-II16.7}{Fig. 7}) in zwei Abschnitte \(a\alpha\), \(a\beta\) getheilt, welche durch die Beiwörter: das „\Sp{spitzwinklige}“ und das „\Sp{stumpfwinklige}“ Segment, sich genau von einander unterscheiden lassen; wo nämlich die Benennung von dem Winkel herrührt, welchen die Sehne mit dem Bogen bildet. Darnach ist \Sp{rechtwinkliges} Segment gleichbedeutend mit \Sp{Halbkreis}.

\Figs{\OneFig{II16.7}{7}}
2) Sind die Sehne \(a\) und der Kreis \(K\) gegeben, so bleiben die Inhalte und die Bogen (\(\alpha\), \(\beta\)) der Segmente constant, es mag die Sehne ihre Lage ändern, wie man will.

3) Ist nur die Sehne \(a\) gegeben, und lässt man den Kreis \Sp{wachsen} oder \Sp{abnehmen}, so ändert sich der grössere Bogen \(\beta\) auf gleiche Art, wogegen der kleinere \(\alpha\) umgekehrt \Sp{abnimmt} oder \Sp{wächst}; auch die Inhalte der Segmente \(a\beta\), \(a\alpha\) ändern sich gleicherweise wie die zugehörigen \NFolio{S2}{197}Bogen. Die Zu- oder Abnahme des grösseren Bogens \(\beta\) ist grösser als die Ab- oder Zunahme des kleineren \(\alpha\), und ebenso verhält es sich mit den zugehörigen Segmenten. --- Erreicht der Kreis sein Minimum, wird \(a\) sein Durchmesser, so ist
\[\alpha = \beta\]
und
\[a\alpha = a\beta;\]
wird dagegen der Kreis unendlich gross, so geht der Bogen \(\alpha\) in seine Grenze, in die Sehne \(a\) über, sowie das Segment \(a\alpha\) seinen Grenzwerth 0 erreicht, wogegen \(\beta\) und \(a\beta\) unendlich gross werden. Also: während der Kreis sich so viel wie möglich ändert, durchlaufen die Bogen \(\alpha\) und \(\beta\) zusammen alle möglichen Grössen von \(a\) bis \(\infty\), und die Inhalte der Segmente \(a\alpha\) und \(a\beta\) alle Grössen von 0 bis \(\infty\). Man schliesst ferner:

4) Wenn von den vier Grössen: 1. der Kreis \(K\), 2. die Sehne \(a\), 3. der Bogen \(\alpha\) oder \(\beta\), 4. der Inhalt des Segments \(a\alpha\) oder \(a\beta\), irgend zwei gegeben sind, alsdann sind die jedesmaligen beiden übrigen \Sp{einfach} (oder absolut) bestimmt; ausgenommen ist der Fall, wo der Bogen und der Inhalt gegeben sind, wobei im Allgemeinen \Sp{zwei} verschiedene Segmente möglich sind, das eine spitz-, das andere stumpfwinklig, was sich später zeigen wird (33). Die gegebenen Grössen dürfen jedoch in Rücksicht der angezeigten Grenzen (3) einander nicht widersprechen.

\Head{\HeadMark{II16-h3841}{Folgerungen aus dem Hauptsatze}Folgerungen aus dem Hauptsatze.}
\SecKey{II16-s19}19. \Sp{Besteht die Grenze einer Figur aus einer beliebig langen Geraden \(G\) und einer nach Form willkürlichen Linie \(L\), und ist entweder die Länge der Linie \(L\) oder der Inhalt gegeben, so ist beziehlich der Inhalt am grössten oder die Linie \(L\) am kleinsten, wenn die Figur ein Halbkreis ist.}

\Sp{Beweis.} Jede im Satze inbegriffene Figur kann als die eine Hälfte einer symmetrischen Figur angesehen werden, welche die Gerade \(G\) zur Symmetral-Axe hat, und deren Umfang, aus \(2L\) bestehend, gegeben ist. Da nun der Inhalt der Hälfte mit dem der ganzen Figur gleichzeitig ein Maximum werden muss, so folgt also aus \Go{or-II16-s17}{No. 17} die Richtigkeit des Satzes\Fn{Der gegenwärtige Satz kann auch für sich bewiesen und dann umgekehrt der Hauptsatz (17) aus ihm gefolgert werden, und zwar lässt sich der Beweis sehr kurz führen, wenn man weniger streng und allgemein als bei diesem verfahren will, nämlich, wenn man voraussetzt, dass es eine grösste Figur geben müsse; denn alsdann folgt leicht, dass dieselbe nur der Halbkreis sein kann, weil jede andere Figur sich vergrössern lässt, wie \(AEFBA\) (Taf. IX \Go{or-fig-II16.6}{Fig. 6}) (wo \(AB\) die beliebige Gerade \(G\) und \(AEFB\) die gegebene Linie \(L\) vorstellt), wenn nicht für jeden Punct \(C\) in der Linie \(AEFB\) der Winkel \(ACB\) ein rechter ist.}.

\NFolio{S2}{198}Insbesondere folgt aus dem vorstehenden Satze: „\Sp{Dass unter allen Kreissegmenten von gleich langem Bogen oder von gleichem Inhalte der Halbkreis beziehlich den grössten Inhalt oder den kürzesten Bogen hat.}“

\SecKey{II16-s20}20. \Sp{Von allen Figuren, die von einer gegebenen Geraden \(a\) und einer willkürlich geformten Linie \(L\) begrenzt werden, hat das Kreissegment bei gleicher Länge der Linie \(L\) den grössten Inhalt und bei gleichem Inhalte die kürzeste Linie \(L\).}

\Sp{Beweis.} Die Linie \(L\) habe irgend welche Form und begrenze mit der Geraden \(a\) eine Figur \(aL\). Immer ist über \(a\) ein Kreissegment \(a\alpha\) möglich, dessen Bogen \(\alpha\) gleich \(L\) (18), und zwar mögen \(\alpha\) und \(L\) auf gleicher Seite von \(a\) liegen. Man denke sich den ganzen Kreis und nenne den anderen Bogen \(\beta\), so ist der von \(\alpha+\beta\) begrenzte Kreis grösser als die von \(L+\beta\) begrenzte Figur (17), also
\[a\alpha+a\beta > aL+a\beta,\]
folglich
\[a\alpha > aL.\]

\Sp{Anmerkung.} Aus dem vorstehenden Satze entnimmt man die allgemeine Regel, welche zum Behufe späterer Sätze wohl zu beachten ist, nämlich:

\Sp{Dass bei jeder Figur, deren Inhalt unter irgend welchen Bedingungen ein Maximum sein soll, jeder Theil des Umfanges, welcher zwischen irgend zwei festen Puncten beliebige Form haben kann, allemal ein Kreisbogen sein muss.}

\SecKey{II16-s21}21. \Sp{Von allen Figuren, deren Grenzlinie aus zwei gegebenen Geraden \(a\), \(b\) und aus einer oder zwei willkürlichen Linien \(l\), \(l_{1}\) bestehen soll, hat das Kreisstück zwischen den Geraden, als Sehnen genommen} (18), \Sp{bei gleicher Summe der Linien \(l+l_{1}\) gleich \(L\) den grössten Inhalt und bei gleichem Inhalte die kleinste Summe \(L\) der Linie\Sic{134} \(l\), \(l_{1}\).}

\Sp{Beweis.} Es sei \(K\) das Kreisstück und \(F\) irgend eine andere, im Satze inbegriffene Figur. Man ergänze \(K\) mittelst der zwei Segmente \(a\alpha\), \(b\beta\) über den Sehnen \(a\), \(b\) zu einem Kreise \(K_{1}\) und vermehre \(F\) um die nämlichen Segmente über den Seiten \(a\), \(b\) zu einer Figur \(F_{1}\), so haben \(K_{1}\) und \(F_{1}\) den gleichen Umfang \(L+\alpha+\beta\); an Inhalt ist daher \(K_{1} > F_{1}\), und folglich auch
\[K > F.\]

\Sp{Anmerkung.} Wie man sieht, ist es gleichgültig, ob die Geraden \(a\), \(b\) im Umfange unmittelbar auf einander folgen, einen Endpunct gemein haben, oder nicht, ob also nur eine Linie \(L\) stattfindet, oder zwei \(l\), \(l_{1}\), deren Summe gleich \(L\) ist.

\SecKey{II16-s22}\NFolio{S2}{199}22. \Sp{Ist statt der einzelnen Geraden \(a\), \(b\) wie im vorigen Satze} (21), \Sp{deren Summe \(s\) gleich \(a+b\) gegeben, so wird unter denselben übrigen Bedingungen der Inhalt des Kreisstücks ein Maximum Maximorum, oder die Summe \(L\) der Linien \(l\), \(l_{1}\) ein Minimum Minimorum, wenn die Geraden einander gleich sind, wenn also}
\[a = b = \frac{1}{2}s.\]

\Sp{Beweis.} Man nehme \(a\) und \(b\) beliebig ungleich an und denke das Kreisstück zwischen ihnen, aber so, dass sie einen Endpunct \(C\) gemein haben (wobei also etwa \(l_{1}\) gleich 0 und \(l\) gleich \(L\) ist); verbinde ihre anderen Endpuncte \(A\), \(B\) durch die Sehne \(AB\), wodurch die Figur in ein Segment \(AlB\) und in ein Dreieck \(ACB\) getheilt wird, so wird dieses Dreieck über seiner Grundlinie \(AB\) vergrössert, wenn man die Schenkel \(a\), \(b\) gleich macht; aber dadurch wird auch die ganze Figur grösser, und vergrössert sich noch mehr, wenn sie in ein Kreisstück zwischen den gleichen Schenkeln, als Sehnen, übergeht, was die Wahrheit des Satzes bestätigt.

\SecKey{II16-s23}23. \Sp{Unter allen Figuren, deren Grenzlinie aus \(n\) gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\) und aus 1, oder 2, oder 3, \(\ldots\) oder \(n\) beliebigen Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) \(l_{n}\Sic{135}\) besteht, hat das Kreisstück zwischen jenen Geraden, als Sehnen} (18), \Sp{bei gleicher Summe \(L\) der Linien \(l\), \(l_{1}\), \(\ldots\) den grössten Inhalt und bei gleichem Inhalte die kleinste Summe \(L\) jener Linien.}

Der Beweis ist dem des Satzes (21) ähnlich.

\SecKey{II16-s24}24. \Sp{Ist in Hinsicht des vorigen Satzes} (23) \Sp{statt der \(n\) einzelnen Geraden \(a\), \(b\), \(c\), \(\ldots\) deren Summe gleich \(s\) gegeben, so wird bei gleichem Umfange der Inhalt des Kreisstücks ein Maximum Maximorum, oder bei gleichem Inhalte die Summe \(L\) der Linien \(l\), \(l_{1}\), \(\ldots\) ein Minimum Minimorum, wenn die Geraden einander gleich sind.} --- Aehnlich verhält es sich, wenn bloss die Summe einzelner Geraden gegeben ist, oder wenn in verschiedenen Abtheilungen die Summen von einzelnen Geraden gegeben sind, wo dann die Geraden jeder Abtheilung unter sich gleich sein müssen.

Der Beweis ist ähnlich wie beim obigen Satze (22).

\SecKey{II16-s25}25. Wenn bei den Sätzen 23 und 24 insbesondere die Bogen \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) alle Null sind, so hat man folgende bekannte Sätze:

I. \Sp{Sind die Seiten \(a\), \(b\), \(c\), \(\ldots\) eines Vielecks gegeben, so hat es den grössten Inhalt, wenn es ein Kreisstück zwischen den Sehnen \(a\), \(b\), \(c\), \(\ldots\) ist, d. h. wenn es einem Kreise eingeschrieben ist.}

II. \Sp{Ist der Umfang eines \(n\)-Ecks gegeben, so ist sein Inhalt am grössten, wenn es gleichseitig und einem Kreise eingeschrieben, \NFolio{S2}{200}d. h. wenn es regelmässig ist.} Und umgekehrt: \Sp{Unter allen \(n\)-Ecken von gleichem Inhalte hat das regelmässige den kleinsten Umfang.}

\SecKey{II16-s26}26. Betrachtet man Vielecke von ungleicher Seitenzahl aber von gleichem Umfange oder gleichem Inhalte und fragt, welches beziehlich den grössten Inhalt oder den kleinsten Umfang habe, so hat man es nur mit den regelmässigen zu thun (25); für diese aber findet folgendes Gesetz statt:

\Sp{Bei regelmässigen Vielecken von gleichem Umfange bilden die Inhalte eine steigende Reihe, welche mit dem Dreiecke beginnt und mit dem Kreise schliesst; und bei gleichem Inhalte bilden die Umfänge vom Dreieck bis zum Kreise eine abnehmende Reihe.}

\Sp{Beweis.} Haben zwei regelmässige Vielecke von gleichem Umfange ungleiche Seitenzahl, wie z. B. ein Fünfeck \(ABCDE\) und ein Viereck \(abcd\), so kann man immer das letztere als ein Fünfeck ansehen, dessen eine Seite Null ist; oder --- wenn in der einen Seite \(ad\) ein Punct \(e\) angenommen wird --- als ein Fünfeck \(abcde\), dessen Winkel bei \(e\) gleich \(\pi\) ist; also ist das regelmässige Viereck \(abcd\) ein ungleichseitiges Fünfeck und hat folglich kleineren Inhalt als jenes regelmässige Fünfeck \(ABCDE\).

\Sp{Bemerkung.} I. Aehnliche Steigerungen oder Gesetze finden sich beim obigen Satze (24), sowie bei vielen später folgenden Sätzen, wenn man nämlich die Summe aller geradlinigen Seiten \(a\), \(b\), \(c\), \(\ldots\) als gegeben annimmt und die Zahl derselben sich ändern lässt; es genügt, bloss darauf aufmerksam gemacht zu haben.

II. So auffallend vielleicht der vorstehende Beweis ist, ebenso auffallend ist es, dass er nicht schon früher gefunden worden. Die mir bekannten Beweise des Satzes für die ebenen Figuren sind mehr oder weniger unbehülflich und weitläuftig, den elegantesten gab \Name{Lhuilier}; für die sphärischen Figuren aber scheint gar kein Beweis vorhanden zu sein. Allein ich muss gestehen, dass erst, nachdem ich für die ebenen Figuren verschiedene andere Beweise aufgestellt und mich nicht wenig bemüht hatte, dieselben in analoger Weise auf die sphärischen Figuren zu übertragen --- dass ich erst dann auf den obigen Beweis geführt wurde, welcher nun für beide Arten von Figuren gleichmässig gilt.

\SecKey{II16-s27}27. I. \Sp{Von allen Figuren, deren Grenzlinie aus \(n\) gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\), aus einer willkürlich langen Geraden \(G\) und aus beliebig geformten Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) besteht, (wobei die Anzahl dieser Linien von 1 bis \(n\) variiren kann), hat das Kreisstück zwischen den Sehnen \(a\), \(b\), \(c\), \(\ldots\) und der Geraden \(G\) als Durchmesser bei gleicher Summe \(L\) der Linien} \NFolio{S2}{201}\Sp{\(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) den grössten Inhalt, und bei gleichem Inhalte die kleinste Summe \(L\) jener Linien.}

II. \Sp{Ist die Summe der \(n\) Geraden \(a\), \(b\), \(c\), \(\ldots\) gegeben, so findet der Satz in ähnlicher Weise statt, wenn dieselben einander gleich sind.}

III. \Sp{Sind in beiden Fällen I und II die Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) alle gleich Null, so geht die Figur in ein (\(n+1\))-Eck über, das einem Kreise eingeschrieben ist, welcher die willkürliche Seite \(G\) zum Durchmesser hat.}

Der Beweis stützt sich auf vorhergehende Sätze und ist dem des Satzes (19) ähnlich.

\SecKey{II16-s28}28. Von allen Figuren, deren Grenzlinie aus den beliebig langen Schenkeln \(AB\), \(AC\) eines rechten Winkels \(A\) und aus einer beliebigen Linie \(L\) besteht, hat der Kreisquadrant bei gleicher Länge der Linie \(L\) den grössten Inhalt, und bei gleichem Inhalte die kürzeste Linie \(L\). --- Ist die Linie \(L\) zusammengesetzt aus gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\) und aus beliebigen Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), so findet der Satz in ähnlicher Weise statt, wenn die Figur ein Kreisstück ist zwischen den Sehnen \(a\), \(b\), \(\ldots\) und den Radien \(AB\), \(AC\). Ebenso, wenn die Summe und Anzahl der Geraden \(a\), \(b\), \(c\), \(\ldots\) gegeben ist.

In allen diesen Fällen kann die Figur als die eine Hälfte einer anderen Figur angesehen werden, welche \(AB\) oder \(AC\) zur Symmetral-Axe hat, und dann folgen die Sätze unmittelbar aus den früheren (19 und 27).

\SecKey{II16-s29}29. I. Wenn ferner die Linie \(L\) von einem gegebenen Puncte \(B\) des einen Schenkels \(AB\) ausgehen soll, so findet das genannte Maximum oder Minimum statt (28), wenn die Figur die eine Hälfte eines Kreisstückes ist, welches den anderen Schenkel \(AC\) zur Symmetral-Axe hat, so dass also der Mittelpunct des Kreises in diesem Schenkel liegt, und \(L\) zu ihm rechtwinklig ist.

II. Wäre statt des rechten Winkels ein spitzer \(BDC\) und im Schenkel \(DB\) der Punct \(B\) gegeben, so hat man dieselben Sätze, nur dass die Figur um ein constantes Dreieck \(BAD\) vermehrt ist, welches durch das Perpendikel \(BA\) aus \(B\) auf den Schenkel \(DC\) von dem Winkel abgeschnitten wird. Auch hier liegt der Mittelpunct des Kreises in dem Schenkel \(DC\).

\SecKey{II16-s30}30. \Sp{Von allen Figuren, welche von den willkürlich langen Schenkeln \(AB\), \(AC\) eines gegebenen Winkels \(BAC\) und von einer beliebigen Linie \(L\), deren Länge aber gegeben ist, begrenzt werden, hat der Kreissector den grössten Inhalt.}

\Sp{Beweis.} Ueber dem einen Schenkel \(AC\) denke man sich die Figur doppelt und symmetrisch, auf der einen Seite \(ABLC\) und auf der anderen \(AB_{1}L_{1}C\), so muss, wofern der Inhalt ein Maximum sein soll, die Linie \(BLCL_{1}B_{1}\) und also auch ihre Hälfte \(L\) ein Kreisbogen sein, dessen Mittelpunct \NFolio{S2}{202}im Schenkel \(AC\) liegt; aber aus gleichen Gründen muss dieser Mittelpunct (von \(L\)) auch im Schenkel \(AB\) liegen; er liegt folglich in ihrem Durchschnitte, in \(A\).

Ein anderer Beweis folgt aus (29, I).

\SecKey{II16-s31}31. I. \Sp{Wenn die Linie \(L\)} (30) \Sp{aus gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\) und aus beliebigen Linien \(l\), \(l_{1}\), \(\ldots\) bestehen soll, so findet der Satz in analoger Weise statt, nämlich die grösste Figur ist ein Sector-Kreisstück zwischen den Sehnen \(a\), \(b\), \(c\), \(\ldots\) und den Radien \(AB\), \(AC\).} Und:

II. \Sp{Lässt man die Bogen \(l\), \(l_{1}\), \(\ldots\) schwinden, bis jeder gleich Null wird, so hat man einen Satz über das Vieleck, wenn ein Winkel \(BAC\) desselben und alle nicht daran liegenden Seiten \(a\), \(b\), \(\ldots\) gegeben sind}\Fn{Insbesondere folgt: \Sp{Von allen Dreiecken mit demselben Winkel \(A\) an der Spitze hat das gleichschenklige bei gleicher Grundlinie \(a\) den grössten Inhalt und bei gleichem Inhalte die kleinste Grundlinie.}}.

Diese Sätze, sammt dem vorigen (30), gehen in verschiedene frühere Sätze über, wenn man dem Winkel \(A\) die Werthe \(\frac{1}{2}\pi\), \(\pi\), \(2\pi\) giebt.

\SecKey{II16-s32}32. \Sp{Unter allen Kreissectoren von gleichem Umfang hat derjenige den grössten Inhalt, dessen Bogen dem Durchmesser gleich ist.}

\Sp{Beweis.} Jeder Sector ist gleich der Hälfte eines rechtwinkligen Dreiecks, dessen Katheten beziehlich dem Bogen und dem Durchmesser gleich sind; dieses Dreieck aber wird ein Maximum, wenn es gleichschenklig ist (7).

\Sp{Bemerkung.} Für den sphärischen Kreissector findet der Satz nicht ganz gleichmässig statt, nämlich der Bogen ist nicht dem sphärischen, sondern dem wirklichen geradlinigen Durchmesser des Kreises gleich. Auch der Beweis scheint nicht auf analoge Art geometrisch geführt werden zu können; dagegen ergiebt er sich leicht durch Rechnung.

Beide Sätze stimmen ausserdem folgendermassen überein:

I. Der Centriwinkel des grössten Sectors bleibt constant, mag der Umfang kleiner oder grösser angenommen werden, und zwar ist er auf der Kugel und in der Ebene derselbe, nämlich gleich \(\frac{4}{\pi}90^{0}\).

II. Der Inhalt des ebenen Sectors ist gleich dem Quadrate des Radius; der Inhalt des sphärischen Sectors ist gleich dem Quadrate der geradlinigen Sehne, welche zum sphärischen Radius gehört (welche also dessen Endpuncte verbindet).

Ist insbesondere der Umfang des sphärischen Sectors gleich dem ganzen Umfange des halben Hauptkreises, also gleich \(r\pi+2r\), so gehört \NFolio{S2}{203}der Sector zu einem Hauptkreise, und sein Inhalt ist gleich \(2r^{2}\), oder gleich \(\frac{0}{2\pi}\Sic{136}\), wo \(0\Sic{137}\) die Oberfläche der ganzen Kugel mit dem Radius \(r\) ist.

\SecKey{II16-s33}33. \Sp{Von je zwei spitzwinkligen} (18) \Sp{Kreissegmenten mit gleich langem Bogen hat dasjenige grösseren Inhalt, welches den grösseren Winkel oder die kleinere Sehne hat; und von je zwei stumpfwinkligen Segmenten mit gleich langem Bogen hat dasjenige grösseren Inhalt, dessen Winkel kleiner oder dessen Sehne grösser ist.}

\Sp{Beweis.} Es seien \(ALB\) und \(A_{1}L_{1}B_{1}\) zwei spitzwinklige Segmente (Taf. X \Go{or-fig-II16.8}{Fig. 8}), Bogen \(L\) gleich \(L_{1}\) und Sehne \(AB < A_{1}B_{1}\); ferner sei \(C\) das Centrum von \(L\); man verlängere die Radien \(CA\), \(CB\) und trage zwischen ihnen die Sehne \(A_{1}B_{1}\) ein, parallel zu \(AB\) (also jenseits dieser), und über ihr das Segment \(A_{1}L_{1}B_{1}\), nach aussen liegend, so ist der Sector \(CALBC > CA_{1}L_{1}B_{1}C\) (30), daher auch, wenn man von beiden das Dreieck \(ACB\) wegnimmt, Segment \(ALB > AA_{1}L_{1}B_{1}BA\), und folglich um so mehr
\[\text{Segment } ALB > \text{ Segment } A_{1}L_{1}B_{1}.\]
Aehnlich wird der andere Theil des Satzes bewiesen.

\Figs{\OneFig{II16.8}{8}}
\Sp{Bemerkung.} I. Zwischen den spitzwinkligen und stumpfwinkligen Segmenten mit gleich langem Bogen steht das rechtwinklige oder der Halbkreis in der Mitte und hat den grössten Inhalt (19), jene aber werden um so kleiner, je mehr sie von ihm abweichen, und da ihre Grösse stetig abnimmt, so müssen immer zwei und zwei gleichen Inhalt haben, nämlich je ein spitzwinkliges mit einem stumpfwinkligen, so dass also, wenn der Inhalt und der Bogen gegeben, immer zwei, aber nur zwei verschiedene Segmente möglich sind; nur muss der Inhalt kleiner sein, als der Halbkreis mit dem gegebenen Bogen. Hierdurch wird die obige Behauptung (18, 4) bestätigt.

II. Für andere Figuren (Kreisstücke) über zwei ungleichen Grundlinien (Sehnen) \(AB\) und \(A_{1}B_{1}\), deren übrige Umfangstheile \(L\) und \(L_{1}\) aus den nämlichen gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\) und aus anderen beliebigen Stücken \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) von gleicher Summe bestehen, so dass \(L\) gleich \(L_{1}\), finden analoge Sätze statt, deren Beweis aus (31) folgt.

\SecKey{II16-s34}34. \Sp{Von allen Figuren, deren Grenzlinie aus den Schenkeln eines gegebenen Winkels \(A\), wovon der eine \(AB\) in \(B\) begrenzt und gegeben, der andere \(AC\) aber willkürlich ist, und aus einer von \(B\) nach dem Schenkel \(AC\) gezogenen, aber nicht darüber hinaustretenden beliebigen Linie \(L\) besteht, hat das convexe Kreisstück zwischen der Secante \(AB\) und der Tangente \(AC\) bei gleichem Umfange (oder bei gleicher Summe \(L+AC\)) den grössten Inhalt}; und auch umgekehrt.

\NFolio{S2}{204}\Sp{Beweis.} Es sei \(BLC\) (Taf. X \Go{or-fig-II16.9}{Fig. 9}) ein Kreisbogen, der den Schenkel \(AC\) in \(C\) berühre, wobei \(L+AC\) die gegebene Länge habe, so dass \(ABLCA\) das genannte Kreisstück ist, so ist zu zeigen, dass aus \(B\) keine andere Linie \(L_{1}\) nach irgend einem Puncte \(E\) oder \(F\) des Schenkels \(AC\) möglich sei, welche, ohne über diesen Schenkel hinauszutreten, eine Figur von gleichem Umfange und gleichem oder von grösserem Inhalte gäbe.

\Figs{\OneFig{II16.9}{9}}
Man denke sich die Linie \(L_{1}\) nach \(E\) gezogen (Taf. X \Go{or-fig-II16.9}{Fig. 9}), so haben das Segment \(BLC\) und die Figur \(BL_{1}EC\) dieselbe Grundlinie \(BC\) und gleichen Umfang, daher ist (20) \(BLC > BL_{1}EC\), und folglich
\[ABLCA > ABL_{1}EA.\]

Nun denke man sich die Linie \(L_{1}\) nach \(F\) gezogen, so muss sie, um einen möglichst grossen Raum zu begrenzen, immerhin ein Kreisbogen sein (20, Anmerk.) und auch sich zum Theil über den Bogen \(L\) erheben, ihn also, ausser in \(B\), noch einmal schneiden, aber offenbar muss sie auch die Verlängerung von \(L\), den Bogen \(CD\) schneiden, somit müssten zwei Kreise drei Puncte gemein haben, was unmöglich ist. --- Sollte diese Schlussfolge nicht ganz befriedigend erscheinen, so kann man, wie folgt, anschaulicher verfahren.

Welche Form die von \(B\) nach \(F\) gehende Linie \(L_{1}\) haben mag, sie muss nothwendig immer den Kreisbogen \(CD\) (Verlängerung von \(L\)) in irgend einem Puncte \(G\) schneiden (weil sie weder zwischen dem Kreise und dem Schenkel \(AC\) durchgehen kann, noch über den letzteren hinaustreten darf), so dass ein gemischtliniges Dreieck \(FGC\) entsteht, in welchem
\[FG+CG > CF,\]
oder
\[CF-CG < FG. \tag{\(\alpha\)}\]
Da die Figuren \(ABLCA\) und \(ABL_{1}FA\) gleichen Umfang haben sollen, so ist
\[BLC+CF = BL_{1}G+GF, \tag{\(\beta\)}\]
und daher ist, wenn man (\(\alpha\)) von (\(\beta\)) abzieht,
\[BLC+CG > BL_{1}G, \tag{\(\gamma\)}\]
woraus man schliesst, dass das Kreissegment \(BLCG\) grösser ist als die über der nämlichen Grundlinie \(BG\) stehende Figur \(BL_{1}G\); folglich ist auch
\[ABLCA > ABL_{1}FA,\]
und zwar um so mehr, indem zu der ersteren noch das Dreieck \(FGC\) mehr hinzukommt.

Ueber den Spielraum und die Grenzen des Satzes ist zu bemerken, dass, wenn auch der Umfang der Figur im Verhältniss zu dem gegebenen Schenkel \(AB\) sehr gross angenommen wird, der Satz doch immer möglich ist, es sei denn, dass man die Bedingung stellte: „\Sp{die Linie \(L\)} \NFolio{S2}{205}\Sp{dürfe auch nicht über die Verlängerung des Schenkels \(AB\) hinaustreten}“, weil alsdann der Satz nur so lange möglich wäre, bis der Punct \(D\) in \(B\) fiele, und der Kreis \(L\) den Schenkel \(AB\) in \(B\) berührte; denn über diese Grenze hinaus müsste der Satz sich ändern, nämlich er müsste in einen später folgenden Satz (37) übergehen. Wird hingegen der Umfang kleiner, oder der Winkel \(A\) grösser, so rückt der Berührungspunct \(C\) dem Scheitel \(A\) näher, bis er ihn endlich erreicht, wobei die Figur ein Kreissegment über der Sehne \(AB\) wird, welches in gewissem Sinne als Grenze des Satzes zu betrachten ist, indem der Schenkel \(AC\) gleich 0 wird; denn wird alsdann der Umfang noch kleiner oder der Winkel \(A\) noch grösser, so bleibt die Figur ein Kreissegment über der Sehne \(AB\), aber der Bogen \(L\) berührt nicht mehr den Schenkel \(AC\), sondern schneidet ihn in \(A\).

\SecKey{II16-s35}35. \Sp{Wenn in Rücksicht des vorigen Satzes} (34) \Sp{anstatt der Summe \(L+AC\) die Differenz \(L-AC\) oder \(AC-L\) gegeben wird, so ist der Inhalt der Figur ein Minimum (statt Maximum), wenn sie ein concaves Kreisstück} (Taf. X \Go{or-fig-II16.10}{Fig. 10}) \Sp{zwischen der Secante \(AB\) und der Tangente \(AC\) ist.}

\Figs{\OneFig{II16.10}{10}}
Denn zieht man aus \(B\) nach einem hinreichend entfernten Puncte \(A_{1}\) des Schenkels \(AC\) die Gerade \(BA_{1}\), so ist, wenn \(L-AC\) oder \(AC-L\) gegeben wird, auch zugleich \(L+A_{1}C\) gegeben, indem man \(AA_{1}\) kennt. Nun ist offenbar der Raum \(ABLC\) ein Minimum, wenn \(A_{1}BLC\) ein Maximum wird, dieses aber tritt ein, wenn die im Satze ausgesprochene Bedingung erfüllt wird (34).

\SecKey{II16-s36}36. \Sp{Wenn in Rücksicht der beiden letzten Sätze} (34 und 35) \Sp{die Linie \(L\) aus gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\) und aus beliebigen Stücken \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) bestehen soll, so ist in gleicher Weise die Figur beziehlich ein Maximum oder ein Minimum, wenn sie ein convexes oder ein concaves Kreisstück zwischen der Secante \(AB\), der Tangente \(AC\) und den Sehnen \(a\), \(b\), \(c\), \(\ldots\) ist.}

Die Erörterung des Spielraums und der Grenzen dieser zwei Sätze gehört in den Bereich der in (18) angezeigten Untersuchungen. Hier mag nur bemerkt werden, dass, wenn der Winkel \(A\), der Schenkel \(AB\) und die Geraden \(a\), \(b\), \(c\), \(\ldots\) gegeben sind, dann im Allgemeinen für zwei bestimmte Werthe des Umfanges das genannte Kreisstück in ein Vieleck übergeht (also alle Bogen \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) Null werden), und dass in dem Intervall zwischen beiden Vielecken der Satz unmöglich wird.

\SecKey{II16-s37}37. \Sp{Soll die Grenze einer Figur aus den beliebig langen Schenkeln \(AB\), \(AC\) eines gegebenen Winkels \(A\) und aus einer dieselben verbindenden aber nicht darüber hinaustretenden, beliebigen Linie \(L\) bestehen, und ist der Umfang der Figur gegeben, so ist sie ein Maximum, wenn sie ein convexes Kreisstück \NFolio{S2}{206}\(ABLCA\)} (Taf. X \Go{or-fig-II16.11}{Fig. 11}) \Sp{im umschriebenen Winkel \(A\) ist (d. h. wenn \(L\) ein die Schenkel berührender Kreisbogen ist).}

\Figs{\OneFig{II16.11}{11}}
\Sp{Und wenn statt des Umfanges die Differenz zwischen der Linie \(L_{1}\) (statt \(L\)) und der Summe der Schenkel \(AB+AC\) gegeben, so ist die Figur ein Minimum, wenn sie ein concaves Kreisstück (\(ABL_{1}CA\)) im umschriebenen Winkel ist.}

\Sp{Beweis.} Nimmt man in der Linie \(L\) irgend einen Punct \(D\) an und zieht die Gerade \(AD\), so müssen, wofern die Figur ein Maximum sein soll, die Theile \(DB\) und \(DC\) Kreisbogen sein, welche die Schenkel \(AB\) und \(AC\) berühren (34); da aber der Punct \(D\) ein beliebiger ist, so muss die ganze Linie \(L\) ein Kreisbogen sein, welcher beide Schenkel berührt.

\Sp{Bemerkung.} I. Wird der Winkel
\[A = \pi \text{ oder } A > \pi,\]
so geht das convexe Kreisstück in den ganzen Kreis über und der Satz verliert seine eigentliche Bedeutung. Das concave Kreisstück verschwindet.

II. Werden die Schenkel des Winkels \(A\) mittelst einer Geraden \(EF\) oder \(GH\) begrenzt, und wird dieselbe nebst den anliegenden Winkeln \(E\), \(F\) oder \(G\), \(H\) als gegeben angesehen, so gelten die Sätze in gleicher Weise für die Figuren \(EBLCF\) und \(EBL_{1}CF\), oder \(GBL_{1}CH\) und \(GBLCH\), nämlich die erste ist bei gegebenem Umfange ein Maximum, und die andere bei gegebener Differenz \((EB+FC)-L_{1}\), oder \((GB+HC)-L\) ein Minimum. Und diese Sätze bleiben bestehen, wenn insbesondere (\(A\) gleich 0 und) die Schenkel \(EG\) und \(FH\) parallel werden.

\SecKey{II16-s38}38. \Sp{Wenn die Linie \(L\) oder \(L_{1}\)} (37) \Sp{aus gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\) und aus beliebigen Bogen \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) bestehen soll, so ist in gleicher Weise die Figur ein Maximum oder Minimum, wenn sie ein convexes oder ein concaves Kreisstück zwischen den Sehnen \(a\), \(b\), \(c\), \(\ldots\) und dem umschriebenen Winkel \(A\) ist.}

Bei den Grenzfällen dieses Satzes werden die Bogen \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) Null und die Figur geht in ein Vieleck über, in welchem die Seiten \(AB\) und \(AC\) einander gleich sind.

\SecKey{II16-s39}39. I. \Sp{Besteht die Grenze einer Figur aus den unbestimmt langen Schenkeln \(AB\), \(AC\) eines gegebenen Winkels \(A\) und aus einer dieselben verbindenden, aber nicht darüber hinaustretenden Linie \(L\), und ist die Summe der Linie \(L\) und des einen Schenkels \(AC\) gegeben, so ist die Figur ein Maximum, wenn sie ein convexes Kreisstück zwischen der Tangente \(AC\) und der normalen Secante \(AB\) (die durch den Mittelpunct geht) ist.}

II. \Sp{Und ist die Differenz zwischen \(L\) und \(AC\) gegeben, so ist die Figur ein Minimum, wenn sie ein concaves Kreisstück zwischen der Tangente \(AC\) und der normalen Secante \(AB\) ist.}

\NFolio{S2}{207}III. \Sp{Ist die Linie \(L\) aus gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\) und aus beliebigen Bogen \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) zusammengesetzt, so finden beide Sätze in ähnlicher Weise statt.}

\Sp{Beweis.} Wird die jedesmalige Figur über dem Schenkel \(AB\) symmetrisch verdoppelt, so folgen die Sätze aus den vorhergehenden (37 und 38).

\SecKey{II16-s40}40. I. \Sp{Soll eine Figur durch die willkürlich langen Schenkel \(AC\) und \(AF\), \(BD\) und \(BE\) zweier gegebenen Winkel \(A\), \(B\) (deren Lage unbestimmt ist) und durch eine oder zwei beliebige Linien \(l\), \(l_{1}\), welche jene Schenkel gegenseitig verbinden, begrenzt werden, und soll dieselbe innerhalb beider Winkelräume liegen, während ihr Umfang gegeben ist, so ist sie ein Maximum, wenn sie ein convexes Kreisstück \(AClDBEl_{1}FA\)} (Taf. X \Go{or-fig-II16.12a}{Fig. 12}\(a\)) \Sp{zwischen den umschriebenen Winkeln \(A\), \(B\) ist.}

\Figs{\OneFig{II16.12a}{12, a}\FigGap \OneFig{II16.12b}{12, b}\FigGap \OneFig{II16.12c}{12, c}}
\Sp{Oder wenn die Differenz zwischen der Summe der Schenkel des kleineren Winkels \(A\) und der Summe aller übrigen Umfangstheile, also wenn}
\[(AC+AF)-(BD+BE+l+l_{1})\]
\Sp{gegeben, so ist die Figur ein Minimum, wenn sie ein concaves Kreisstück \(AClDBEl_{1}FA\)} (Taf. X \Go{or-fig-II16.12a}{Fig. 12}\(b\)) \Sp{zwischen den umschriebenen Winkeln \(A\), \(B\) ist.}

\Sp{Beweis.} Das convexe Kreisstück
\[AClDBEl_{1}F = K\]
(Taf. X \Go{or-fig-II16.12a}{Fig. 12}\(a\)) besteht (wenn mittelst der Bogen \(\alpha\), \(\beta\) der Kreis ergänzt wird) aus dem ganzen Kreise \(\alpha l\beta l_{1}\) gleich \(K_{1}\) und aus den zwei Stücken \(A\alpha\), \(B\beta\) (concave Kreisstücke in den umschriebenen Winkeln \(A\), \(B\)). Nun denke man sich irgend eine im Satze inbegriffene Figur \(F\) und schneide von ihr (in den Winkeln \(A\), \(B\)) die nämlichen zwei Stücke \(A\alpha\), \(B\beta\) ab, so bleibt als Rest eine Figur \(F_{1}\), welche, wie leicht zu sehen, entweder \Sp{gleichen} oder \Sp{kleineren} Umfang hat als jener Kreis \(K_{1}\), so dass in allen Fällen \(K_{1} > F_{1}\), und folglich auch \(K > F\) ist.

Ein anderer Beweis ergiebt sich durch folgende Schlussfolge: Zuerst lässt sich zeigen, dass die grösste Figur nicht durch die Schenkel der Winkel \(A\), \(B\) allein begrenzt werden kann (also kein Viereck sein kann), sondern dass Linien \(l\), \(l_{1}\) vorhanden sein müssen; sodann folgt, dass diese Linien Kreisbogen sein müssen (20), welche die Schenkel berühren (34 oder 37), und dass sie einem und demselben Kreise angehören (38). Denn nimmt man in \(l\), \(l_{1}\) zwei beliebige Puncte \(x\), \(x_{1}\) an und zieht die Gerade \(xx_{1}\) gleich \(a\), so theilt diese die Figur in zwei Theile, wovon jeder ein Maximum, wenn er ein Kreisstück zwischen dem Winkel \(A\) oder \(B\) und der Sehne \(a\) ist (38).

II. Die Form der grössten Figur ist nicht absolut bestimmt, vielmehr können die Bogen \(l\), \(l_{1}\) ihre Grösse beliebig ändern, wenn nur ihre \NFolio{S2}{208}Summe constant und der Kreis derselbe bleibt; nämlich während z. B. der Winkel \(A\) fest bleibt, kann der andere Winkel \(B\) sich um den Kreis bewegen, und zwar von dem Zustande, wo sein Schenkel \(BE\) mit \(AF\) in einer Geraden liegt, bis dahin, wo der andere Schenkel \(BD\) auf \(AC\) (oder dessen Verlängerung) fällt. Inzwischen kommt er in die Lage, wo die Gerade \(AB\) durch die Scheitel der Winkel diese, sowie die ganze Figur, hälftet und durch den Mittelpunct des Kreises geht.

In dem Grenzzustande, wo die Schenkel \(BE\) und \(AF\) in einer Geraden liegen (Taf. X \Go{or-fig-II16.12a}{Fig. 12}\(c\)), kann der Satz auch, wie folgt, ausgesprochen werden:

\Sp{Soll die Grenze einer Figur aus drei auf einander folgenden, unbestimmt langen Geraden \(CA\), \(AB\), \(BD\) und aus einer die erste und dritte (Gerade) verbindenden, aber nicht darüber hinaustretenden, beliebigen Linie \(L\) bestehen, und sind die zwischen den Geraden liegenden zwei Winkel \(A\), \(B\) nebst dem Umfange der Figur gegeben, so ist diese ein Maximum, wenn die Linie \(L\) ein Bogen des die drei Geraden berührenden Kreises ist.}

Für das concave Kreisstück (I) findet ein analoger Zustand statt.

III. In dem angezeigten besonderen Falle (II), wo die Diagonale \(AB\) durch den Mittelpunct des Kreises geht und die Figur in zwei symmetrische Hälften theilt, hat man den folgenden Zusatz:

\Sp{Besteht die Grenze einer Figur aus drei auf einander folgenden Geraden \(CA\), \(AB\), \(BD\) und aus einer die erste und dritte Gerade verbindenden, aber nicht darüber hinaustretenden Linie \(l\), und sind die zwei Winkel \(\frac{1}{2}A\), \(\frac{1}{2}B\), zwischen den Seiten, sowie die Summe der Linie \(l\) und der beiden äusseren Seiten \(CA\), \(BD\) gegeben, so ist die Figur ein Maximum, wenn \(l\) Bogen eines Kreises ist, der die äusseren Seiten berührt, und dessen Mittelpuncte\Sic{138} in der mittleren Seite \(AB\) liegt.}

\SecKey{II16-s41}41. \Sp{Wenn, in Rücksicht des vorigen Satzes} (40), \Sp{statt der einzelnen Winkel \(A\), \(B\) deren Summe \(S\) gleich \(A+B\) gegeben ist, so wird unter den nämlichen übrigen Bedingungen die Figur ein Maximum Maximorum, wenn die Winkel einander gleich sind.}

\Sp{Beweis.} Man nehme die Winkel ungleich an, es sei \(A > B\); das Kreisstück habe die Form, wie vorhin (40, II, Taf. X \Go{or-fig-II16.12a}{Fig. 12}\(c\)). Die Gerade \(A_{1}B_{1}\) ziehe man so, dass Winkel
\[CA_{1}B_{1} = DB_{1}A_{1}\]
und die Dreiecke \(AA_{1}B_{1}\), \(ABB_{1}\) gleich gross sind; dann ist auch die Figur \(A_{1}CLDB_{1}\) mit \(ACLDB\) von gleichem Inhalte. Hätten die Dreiecke gleichen Umfang, wäre
\[AA_{1}+A_{1}B_{1} = AB+BB_{1},\] \NFolio{S2}{209}so müsste Dreieck \(AA_{1}B_{1} > ABB_{1}\) sein, weil \(x > y\) ist (3, II); es sind aber die Dreiecke gleich gross, folglich muss nothwendig
\[AA_{1}+A_{1}B_{1} < AB+BB_{1},\]
und mithin auch
\[\text{Umfang } A_{1}CLDB_{1} < \text{ Umfang } ACLDB\]
sein. Wenn aber die erstere Figur bei gleichem Inhalte kleineren Umfang hat als die andere, so kann sie offenbar bei gleichem Umfange grösseren Inhalt haben als diese, und zwar wird sie um so mehr grösser sein, wenn sie, wie die andere, ein Kreisstück ist.

Bei diesem Beweise ist hauptsächlich auf die sphärischen Figuren Rücksicht genommen; denn für die ebenen Figuren allein könnte man einfacher verfahren, oder directer schliessen, z. B. wie folgt:

Die Gerade \(A_{1}B_{1}\) sei so gezogen, dass Winkel
\[A_{1} = B_{1}\]
und
\[AA_{1}+A_{1}B_{1} = AB+BB_{1},\]
so ist, weil \(x > y\), Dreieck
\[AA_{1}B_{1} > ABB_{1} \quad (3, \text{ II}),\]
und folglich bei gleichem Umfange die Figur
\[A_{1}CLDB_{1} > ACLDB, \quad \text{u. s. w.}\]

Ferner kann auch die Figur, welche Gegenstand des vorigen Zusatzes (40, III) ist, zu einem anderen Beweise benutzt werden.

\SecKey{II16-s42}42. I. \Sp{Soll die Grenze einer Figur bestehen:}

1) \Sp{aus den unbestimmt langen Schenkeln von \(m\) gegebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\), deren Summe grösser als \((m-2)\pi\),}

2) \Sp{aus beliebigen Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), welche die Schenkel verschiedener Winkel verbinden, und deren Anzahl von 1 bis \(m\) beliebig sein kann;}

\Sp{soll ferner die Figur über keinen der \(m\) Winkelräume hinaustreten, und ist ihr ganzer Umfang gegeben, so ist ihr Inhalt ein Maximum, wenn sie ein convexes Kreisstück zwischen den umschriebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\) ist.}

\Sp{Ist \(A\) der kleinste unter den gegebenen Winkeln, und zwar so beschaffen, dass sein Nebenwinkel grösser als die Summe der Nebenwinkel aller übrigen ist, und ist die Differenz zwischen der Summe der Schenkel des Winkels \(A\) und der Summe aller übrigen Umfangstheile gegeben, so ist die Figur ein Minimum, wenn sie ein concaves Kreisstück zwischen den umschriebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\) ist.}

\NFolio{S2}{210}Dieses concave Kreisstück hat gleiche Form wie das in (40) betrachtete. Bei den folgenden Sätzen werden wir dasselbe übergehen.

II. \Sp{Wenn statt der einzelnen Winkel \(A\), \(B\), \(C\), \(\ldots\) deren Summe \(S\) gegeben ist, so wird die Figur ein Maximum Maximorum, wenn die Winkel einander gleich sind, und die Figur in gleicher Weise ein Kreisstück zwischen ihnen ist.}

Der Beweis dieser Sätze ist ähnlich wie beim obigen Satze (40).

\SecKey{II16-s43}43. I. \Sp{Sind die Winkel und der Umfang eines \(m\)-Ecks gegeben}\Fn{Beim ebenen \(m\)-Eck dürfen nur \(m-1\) Winkel gegeben sein, indem der letzte dadurch bestimmt wird. Beim sphärischen \(m\)-Eck ist dagegen durch die gegebenen \(m\) Winkel der Inhalt schon bestimmt, daher muss für dasselbe der Satz anders lauten, nämlich: \Sp{Sind die Winkel eines sphärischen \(m\)-Ecks gegeben, so ist sein Umfang ein Minimum, wenn es einem Kreise umschrieben ist.} Der Satz über das ebene \(m\)-Eck wird mit diesem übereinstimmender, wenn man die Winkel und den Inhalt als gegeben annimmt.}, \Sp{so ist sein Inhalt ein Maximum, wenn es einem Kreise umschrieben ist}\Fn{Diesen Satz (für die ebenen Figuren) scheint \Name{Lhuilier} in seinem Eingangs genannten Werke zuerst aufgestellt zu haben. Er beweist ihn durch Rechnung, nicht sehr einfach, aber scharfsinnig. Bei späteren Schriftstellern habe ich den Satz nicht gefunden; sie scheuten wahrscheinlich den Beweis.}.

II. \Sp{Ist bloss der Umfang gegeben, so ist das \(m\)-Eck ein Maximum, wenn es gleichwinklig und einem Kreise umschrieben, also wenn es regelmässig ist} (vergl. 25, II).

Diese Sätze folgen als Grenzfälle aus den vorigen (42), wofern man bei diesen die Summe der gegebenen Winkel kleiner werden lässt, bis sie zuletzt gleich \((m-2)\pi\) wird, in welchem Falle dann das Kreisstück in ein \(m\)-Eck übergeht, indem die Bogen \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) (deren Summe gleich \(A+B+C+\cdots-(m-2)\pi\)) alle Null werden. --- Uebrigens kann man die gegenwärtigen Sätze auch unmittelbar beweisen, auf gleiche Art, wie den Satz (40).

\SecKey{II16-s44}44. I. \Sp{Soll eine Figur begrenzt werden:}

1) \Sp{durch die unbestimmt langen Schenkel von \(m\) gegebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\), deren Summe grösser als \((m-1)\pi\),}

2) \Sp{durch eine Gerade \(g\) von willkürlicher Länge, und}

3) \Sp{durch beliebige Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\);}

\Sp{soll ferner die Figur sich innerhalb jedes Winkelraumes befinden, und ist, ausser der Grundlinie \(g\), der übrige Theil des Umfanges gegeben, so ist ihr Inhalt ein Maximum, wenn sie ein Kreisstück zwischen den umschriebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\) und dem Durchmesser \(g\) ist.}

Wird also die Grundlinie \(g\) von einem Schenkel eines der gegebenen Winkel begrenzt, so ist sie auf demselben rechtwinklig.

\NFolio{S2}{211}Lässt man die Summe der Winkel schwinden, bis sie gleich \((m-1)\pi\) wird, so hat man folgenden Zusatz:

II. \Sp{Ist die Summe der beiden Winkel an der Grundlinie \(g\) eines Vielecks gleich \(\pi\), sind alle übrigen Winkel einzeln und ist die Summe aller Seiten, ausser der Grundlinie gegeben, so ist das Vieleck ein Maximum, wenn jene Seiten alle den Kreis berühren, welcher die willkürliche Grundlinie \(g\) zum Durchmesser hat; die an der Grundlinie liegenden Winkel müssen somit rechte sein.}

Wenn statt der einzelnen Winkel \(A\), \(B\), \(C\), \(\ldots\) die Summe von zweien, dreien, \(\ldots\) gegeben ist, mögen sie im Umfange auf einander folgen oder nicht, so wird der Inhalt am grössten, wenn dieselben einander gleich sind.

Diese Sätze folgen aus den vorhergehenden (42), wenn die Figur über der Grundlinie \(g\) symmetrisch verdoppelt wird.

\SecKey{II16-s45}45. I. \Sp{Wird in} \Go{or-II16-s44}{No. 44} \Sp{die Gerade \(g\) weggelassen und dagegen angenommen, es sei die Summe der \(m\) Winkel grösser als \((m-\frac{3}{2})\pi\), der Winkel \(A < \frac{1}{2}\pi\), von seinen Schenkeln \(AA_{1}\), \(AA_{2}\) sei der erste \(AA_{1}\) willkürlich, und also nur der übrige Theil des Umfanges gegeben, so ist die Figur ein Maximum, wenn sie ein Kreisstück zwischen den umschriebenen Winkeln \(B\), \(C\), \(\ldots\), der Tangente \(AA_{2}\) und der normalen Secante \(AA_{1}\) ist.}

Wird die Summe der Winkel gleich \((m-\frac{3}{2})\pi\), so heisst der Satz:

II. \Sp{Sind die Winkel eines Vielecks gegeben, ist jedoch von den beiden Winkeln an der Grundlinie \(AA_{1}\) der eine \(A < \frac{1}{2}\pi\) und der andere \(A_{1}\) gleich \(\frac{1}{2}\pi\), ist ferner die Summe aller Seiten ausser der Grundlinie gegeben, so ist das Vieleck ein Maximum, wenn die Seiten einen Kreis berühren, dessen Mittelpunct in der Grundlinie \(AA_{1}\) liegt.}

III. \Sp{Wenn statt der einzelnen Winkel \(A\), \(B\), \(C\), \(D\), \(\ldots\) deren Summe gegeben ist, so wird in beiden Fällen} (I und II) \Sp{die Figur ein Maximum Maximorum, wenn Winkel}
\[B = C = D = \cdots = 2A\]
\Sp{ist, und die Figur den genannten übrigen Bedingungen genügt; auch sind die zwischen den Winkeln \(B\), \(C\), \(D\), \(\ldots\) liegenden Seiten einander gleich und zwar ist jede doppelt so gross als die in \(A_{1}\) zur Grundlinie rechtwinklige Seite.}

Diese Sätze folgen in gleicher Weise aus \Go{or-II16-s42}{No. 42}, wie die vorigen in \Go{or-II16-s44}{No. 44}.

\SecKey{II16-s46}46. I. \Sp{Besteht die Grenze einer Figur}

1) \Sp{aus den Schenkeln von \(m\) gegebenen Winkeln \(A\), \(B\), \(C\), \(D\), \(\ldots\), deren Summe grösser als \((m-2)\pi\),}

\NFolio{S2}{212}2) \Sp{aus beliebigen Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\);}

\Sp{sind die Winkel \(A\), \(B\) beide spitz, und fallen von ihren Schenkeln \(AA_{1}\), \(AA_{2}\) und \(BB_{1}\), \(BB_{2}\) zwei, etwa \(AA_{1}\) und \(BB_{1}\), in eine Gerade \(AB\); ist ferner der Umfang, ausser der Grundlinie \(AB\), gegeben, so ist der Inhalt der Figur ein Maximum, wenn sie ein Kreisstück zwischen den umschriebenen Winkeln \(C\), \(D\), \(\ldots\), den Tangenten \(AA_{2}\), \(BB_{2}\) und der normalen Secante \(AB\) ist.}

II. \Sp{Sind die Winkel eines Vielecks gegeben, sind jedoch die beiden Winkel \(A\), \(B\) an der Grundlinie \(AB\) spitz, oder höchstens rechte, und ist die Summe aller Seiten, ausser der Grundlinie, gegeben, so ist das Vieleck ein Maximum, wenn diese Seiten alle einen Kreis berühren, dessen Mittelpunct in der Grundlinie \(AB\) liegt.} Und ferner:

III. \Sp{Sind die Winkel beliebig, so ist das Vieleck ein Maximum, wenn Winkel}
\[C = D = \cdots = 2A = 2B\]
\Sp{ist; auch sind alle Seiten, ausser der Grundlinie, einander gleich}; oder:

IV. \Sp{Ist nur der Winkel \(A\) gegeben, jedoch nicht grösser als \(\frac{1}{2}\pi\), so ist das Vieleck am grössten, wenn}
\[C = D = \cdots = 2B;\]
\Sp{zugleich sind alle Seiten, die nicht am Winkel \(A\) liegen, einander gleich.} Für das Viereck und Dreieck mag dieser Satz (IV) noch besonders wiederholt werden:

1) Wenn von einem Viereck \(ABCD\) der eine Winkel \(A\), der \(< \frac{1}{2}\pi\) ist, und die Summe der drei Seiten \(BC\), \(CD\), \(DA\) gegeben sind, so ist sein Inhalt am grössten, wenn Winkel
\[C = D = 2B,\]
und
\[BC = CD;\]
--- und wenn \(A\) gleich \(\frac{1}{2}\pi\), so ist zudem noch
\[2DA = BC = CD.\]

2) Wenn von einem Dreieck \(ABC\) der eine Winkel \(A\) an der Grundlinie \(AB\), der \(< \frac{1}{2}\pi\) ist, und die Summe der Schenkel \(AC+BC\) gegeben sind, so ist der Inhalt am grössten, wenn der Winkel \(C\) an der Spitze doppelt so gross als der andere Winkel \(B\) an der Grundlinie ist\Fn{Selbst in diesem einfachsten Falle ist die Construction der grössten Figur (des Dreiecks) nicht geometrisch ausführbar, weil sie, wie man sieht, die Trisection des Winkels erfordert, nämlich des Nebenwinkels von \(A\), welcher gleich \(3B\) ist.}; --- \NFolio{S2}{213}oder wenn \(A\) gleich \(\frac{1}{2}\pi\), so ist
\[C = 2B = \frac{1}{3}\pi\]
und zudem
\[BC = 2CA,\]
was eine bekannte Eigenschaft ist.

\SecKey{II16-s47}47. I. \Sp{Wird eine Figur begrenzt:}

1) \Sp{durch die Schenkel von \(m\) gegebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\), deren Summe \(> (m-1)\pi\) ist,}

2) \Sp{durch beliebige Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\);}

\Sp{sind die Schenkel \(AA_{1}\), \(AA_{2}\) des Winkels \(A\) von willkürlicher Länge, ist dagegen der übrige Theil des Umfanges gegeben, so ist die Figur ein Maximum, wenn sie ein Kreisstück zwischen den umschriebenen Winkeln \(B\), \(C\), \(\ldots\) und dem Centriwinkel \(A\) ist.}

Die Schenkel \(AA_{1}\), \(AA_{2}\) sind somit Radien des Kreises; wird einer derselben nicht von einem Bogen (\(l\)), sondern von einem Schenkel eines Winkels begrenzt, so steht er darauf rechtwinklig.

II. \Sp{Ist die Summe zweier Winkel \(A_{1}\), \(A_{2}\) eines Vielecks, zwischen welchen nur ein anderer Winkel \(A\) liegt, gleich \(\pi\), sind die übrigen Winkel \(A\), \(B\), \(C\), \(\ldots\) einzeln und ist die Summe aller nicht am Winkel \(A\) liegenden Seiten gegeben, so ist das Vieleck ein Maximum, wenn die willkürlichen Seiten \(AA_{1}\) und \(AA_{2}\) Radien eines Kreises sind, welcher alle übrigen Seiten berührt; so dass also die Winkel \(A_{1}\), \(A_{2}\) einander gleich und rechte sind.} Oder:

III. \Sp{Ist von den übrigen Winkeln nur der Winkel \(A\) einzeln gegeben, so ist unter denselben Bedingungen das Vieleck ein Maximum, wenn die Winkel \(B\), \(C\), \(\ldots\) \(X\) einander gleich sind; wo dann zugleich auch die zwischen diesen Winkeln liegenden Seiten einander gleich, sowie die zwei am ersten und letzten Winkel liegenden Seiten \(BA_{1}\) und \(XA_{2}\) unter sich gleich und halb so gross wie jene sind.}

Nämlich in diesem Falle ist das Vieleck beschaffen, wie ein Sector eines regelmässigen Vielecks, und es wird in der That ein solcher, wenn der Winkel \(A\) zu \(\pi\) commensurabel ist.

Bei diesen Sätzen kann der Winkel \(A\) jede beliebige Grösse haben. Ist insbesondere \(A\) gleich \(\pi\), oder \(A\) gleich \(2\pi\), so gehen die Sätze über in (44) oder in (42).

\SecKey{II16-s48}48. I. \Sp{Bleibt alles wie vorhin} (47), \Sp{nur dass der eine Schenkel \(AA_{2}\) des Winkels \(A\) gegeben ist, und also bloss der andere \(AA_{1}\) willkürlich ist, so ist die Figur ein Maximum, wenn} \NFolio{S2}{214}\Sp{sie ein convexes Kreisstück zwischen den umschriebenen Winkeln \(B\), \(C\), \(\ldots\), der Secante \(AA_{2}\) und der normalen Secante \(AA_{1}\) ist.}

Bei einer bestimmten Grösse des gegebenen Umfangstheiles geht die Figur in ein Vieleck über, welches sich als Grenzfall des Satzes darstellt.

II. \Sp{Ist Winkel \(A < \frac{1}{2}\pi\), und ist \(AA_{2}\) einzeln (wie vorhin) und die Summe aller übrigen Umfangstheile (also \(AA_{1}\) inbegriffen) gegeben, so ist die Figur ein Maximum, wenn sie ein convexes Kreisstück zwischen den umschriebenen Winkeln \(B\), \(C\), \(\ldots\), der Tangente \(AA_{1}\) und der Secante \(AA_{2}\) ist.}

Auch hier stellt sich der Grenzfall des Satzes in einem Vieleck dar.

\SecKey{II16-s49}49. I. \Sp{Soll die Grenzlinie einer Figur bestehen:}

1) \Sp{aus \(n\) gegebenen Geraden \(a\), \(b\), \(c\), \(\ldots\),}

2) \Sp{aus den unbestimmt langen Schenkeln von \(m\) gegebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\), deren Summe grösser als \((m-2)\pi\),}

3) \Sp{aus beliebigen Linien \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), deren Anzahl von 1 bis \(n+m\) beliebig ist;}

\noindent \Sp{soll ferner die Figur über keinen der \(m\) Winkelräume hinaustreten, und ist ihr ganzer Umfang gegeben, so ist ihr Inhalt ein Maximum, wenn sie ein convexes Kreisstück zwischen den \(n\) Sehnen \(a\), \(b\), \(c\), \(\ldots\) und den \(m\) umschriebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\) ist.}

II. \Sp{Wenn statt einzelner Seiten oder Winkel deren Summe gegeben ist, so wird der Inhalt der Figur gesteigert, wenn die zu je einer Abtheilung gehörigen Elemente, deren Summe gegeben, unter sich gleich sind, und die Figur den nämlichen genannten Bedingungen genügt; so dass also bei gleicher Summe der \(n\) Geraden, gleicher Summe der \(m\) Winkel und gleichem Umfange die Figur ein Maximum Maximorum wird, wenn sowohl die Geraden (Sehnen) als die Winkel unter sich gleich sind.}

An der Grenze dieser beiden Sätze (I und II), bei einer bestimmten Grösse des Umfanges, geht das Kreisstück in ein Vieleck über, welches dem Kreise zum Theil eingeschrieben und zum Theil umschrieben ist, und welches von wenigstens \(n+m+1\) bis höchstens \(2n+m\) oder \(n+2m\) (jenachdem \(m > n\) oder \(n > m\)), nach Belieben jede Zahl von Seiten haben kann, je nachdem man nämlich die Elemente \(a\), \(b\), \(c\), \(\ldots\) und \(A\), \(B\), \(C\), \(\ldots\) in seinem Umfange auf einander folgen lässt. Die Sätze umfassen übrigens viele vorhergehende.

\SecKey{II16-s50}50. I. \Sp{Wenn die Grenzlinie der Figur ausser den vorigen Stücken} (49, I) \Sp{noch eine willkürlich lange Gerade \(g\) enthalten darf, und wenn die Summe der gegebenen \(m\) Winkel grösser ist als \((m-1)\pi\), so ist die Figur ein Maximum, wenn sie ein convexes \NFolio{S2}{215}Kreisstück zwischen den Sehnen \(a\), \(b\), \(c\), \(\ldots\), den umschriebenen Winkeln \(A\), \(B\), \(C\), \(\ldots\) und dem Durchmesser \(g\) ist.}

Beim Grenzfalle dieses Satzes geht das Kreisstück in ein Vieleck über; er tritt ein, wenn man den Umfang bis zu einer bestimmten Grösse abnehmen lässt.

II. \Sp{Bleibt die Grenzlinie wie in} (49, I), \Sp{soll dagegen der Winkel \(A < \frac{1}{2}\pi\), und von dessen Schenkeln \(AA_{1}\), \(AA_{2}\) der eine \(AA_{1}\) von dem gegebenen Umfange ausgeschlossen, und soll die Summe aller Winkel grösser als \((m-\frac{3}{2})\pi\) sein, so ist für das Maximum die Figur ein Kreisstück zwischen den Sehnen \(a\), \(b\), \(c\), \(\ldots\), den umschriebenen Winkeln \(B\), \(C\), \(\ldots\), der Tangente \(AA_{2}\) und der normalen Secante \(AA_{1}\).}

Wäre der Schenkel \(AA_{2}\) einzeln gegeben, so müsste er Secante des Kreisstückes sein. --- Oder:

III. \Sp{Ist der Winkel \(A\) von beliebiger gegebener Grösse, sind seine Schenkel beide von dem gegebenen Umfangstheile ausgeschlossen, also willkürlich lang, und ist die Summe aller \(m\) Winkel grösser als \((m-1)\pi\), so muss für den Fall des Maximums \(A\) Centriwinkel und seine Schenkel \(AA_{1}\), \(AA_{2}\) müssen Radien des Kreisstückes sein.}

Der letzte Satz (III) umfasst viele frühere Sätze, welche aus ihm folgen, wenn der Winkel \(A\) gleich \(\pi\) oder gleich \(2\pi\) wird; oder wenn man die \(n\) Sehnen \(a\), \(b\), \(c\), \(\ldots\), oder die \(m\) Winkel \(A\), \(B\), \(C\), \(\ldots\) weglässt. Bei seinem Grenzfalle, welcher eintritt, wenn der gegebene Umfangstheil bis zu einer bestimmten Grösse schwindet, geht das Kreisstück in ein Vieleck über.

\Head{\HeadMark{II16-h3988}{Anmerkung}Anmerkung.}
\SecKey{II16-s51}51. Bei den meisten vorhergehenden Sätzen, wo ein Kreisstück in seinem Grenzfalle in ein Vieleck übergeht, ist der jedesmalige Satz für dieses Vieleck noch gültig, aber er ist zugleich für dieses Vieleck selbst nur ein bestimmter besonderer Fall, wofern man dasselbe für sich betrachtet und den Elementen, welche zuvor (beim Kreisstück) veränderlich waren, andere Werthe beilegt, als ihnen im Grenzfalle gerade zukommen. Denn werden diese Werthe überschritten, und soll dabei die Figur ein gleichnamiges Vieleck bleiben (also keine Bogen \(l\), \(l_{1}\), \(\ldots\) erhalten oder kein Kreisstück werden dürfen), so ist dasselbe, für den Fall des Maximums, ganz anderen Bedingungen unterworfen, welche selbst noch verschieden sind, je nachdem der gegebene Werth \Sp{grösser} oder \Sp{kleiner} als jener Grenzwerth ist.

Auf diese angedeuteten Eigenschaften des Vielecks wird man geführt, wenn dasselbe in Rücksicht auf Maximum und Minimum etwas allgemeiner \NFolio{S2}{216}und vollständiger untersucht werden soll, als es bisher geschehen ist; nämlich wenn man in allen Fällen, wo von dem Vielecke weniger Elemente gegeben sind, als zu dessen Bestimmung erforderlich, nach dem Maximum oder Minimum der übrigen Elemente fragt. Die Zahl dieser Fälle ist, wie leicht zu ermessen, ansehnlich gross, selbst wenn jene Elemente nur auf Seiten, Winkel, Summe von mehreren Seiten oder Winkeln, und Inhalt beschränkt werden. Indessen scheint sich die ganze Untersuchung bloss auf das Viereck zu gründen (ebenso wie die Lehre von der Congruenz der Vielecke), so dass es also zunächst nur darauf ankäme, alle Fälle des Vierecks zu beantworten. Diese Fälle aber belaufen sich vielleicht auf 25 bis 30, wovon durch die gegenwärtigen Hülfsmittel sich, wie es scheint, kaum die Hälfte unmittelbar beantworten lässt. Allein die übrigen hängen wahrscheinlich so von einander ab, dass nur wenige unter ihnen eines selbständigen Beweises bedürfen, um alle anderen daraus zu folgern.

\Head{\HeadMark{II16-h3991}{Sätze, welche sich auf mehrere Figuren zugleich beziehen, sowie auf Figuren, welche durch feste Grenzen beschränkt oder durch feste Elemente bedingt sind}Sätze, welche sich auf mehrere Figuren zugleich beziehen, sowie auf Figuren, welche durch feste Grenzen beschränkt oder durch feste Elemente bedingt sind.}
\SecKey{II16-s52}52. I. \Sp{Wird jede von zwei Figuren \(a\alpha\), \(b\beta\) durch eine gerade Grundlinie \(a\), \(b\) und durch eine beliebige Linie \(\alpha\), \(\beta\) begrenzt; sind die Grundlinien \(a\), \(b\) einzeln, und ist die Summe der Linien \(\alpha\), \(\beta\), etwa \(\alpha+\beta\) gleich \(\sigma\), gegeben, so ist die Summe der Inhalte \(a\alpha+b\beta\) gleich \(S\) ein Maximum, wenn die Figuren Segmente gleicher Kreise sind, und wenn ausdrücklich das Segment über der kleineren Grundlinie \(b\) spitzwinklig ist.}

\Sp{Beweis.} Angenommen es sei ein Kreis \(ABC\) (Taf. XI \Go{or-fig-II16.13}{Fig. 13}) möglich, in welchem die Grundlinien \(a\) und \(b\), als Sehnen \(AC\) und \(BC\) eingetragen, über sich zwei Bogen \(\alpha\) und \(\beta\) haben, deren Summe gleich \(\sigma\), aber kleiner als der ganze Kreis ist, so wird offenbar die Summe der beiden Segmente \(a\alpha+b\beta\) unter den gegebenen Bedingungen ein Maximum. Denn hält man das Kreisstück \(ab\gamma\) fest und lässt die Bogen \(\alpha\) und \(\beta\) sich beliebig ändern, jedoch unter der Bedingung, dass \(\alpha+\beta\) gleich \(\sigma\) bleibt, so werden dieselben mit dem festen Bogen \(\gamma\) immer eine Figur begrenzen, welche (bei gleichem Umfange) kleiner als der Kreis \(ABC\) ist, und folglich muss auch die Summe der beiden Figuren, welche sie mit den Grundlinien \(a\) und \(b\) begrenzen, kleiner als die Summe jener Kreissegmente \(a\alpha+b\beta\) sein. Dabei ist das Segment \(b\beta\) über der kleineren Sehne nothwendig spitzwinklig, wogegen das Segment \(a\alpha\) über der grösseren Sehne spitz- oder stumpfwinklig sein kann.

\Figs{\OneFig{II16.13}{13}}
Es bleibt nun noch nachzuweisen, dass der angenommene Kreis in der That in allen Fällen möglich sei.

\NFolio{S2}{217}Der kleinste Kreis \(M\), in welchen die gegebenen Grundlinien \(a\), \(b\) sich als Sehnen eintragen lassen, hat die grössere Sehne \(a\) zum Durchmesser. Man nehme für einen Augenblick an, \(ABC\) sei dieser Kreis \(M\), so sind drei Zustände möglich, nämlich entweder ist
\[\alpha+\beta = \sigma, \tag{1}\]
oder
\[\alpha+\beta > \sigma, \tag{2}\]
oder
\[\alpha+\beta < \sigma. \tag{3}\]

Im ersten Falle (1) genügt der Kreis \(M\) der obigen Forderung.

Im zweiten Falle (2) lasse man den Kreis \(M\) wachsen und dabei die Sehnen \(a\), \(b\) sich von einander entfernen, so dass der Mittelpunct des Kreises zwischen beide, nämlich in den Raum \(ab\gamma\), zu liegen kommt, und dass die Segmente \(a\alpha\), \(b\beta\) beide spitzwinklig sind, so müssen beide Bogen \(\alpha\), \(\beta\) und somit auch ihre Summe \(\alpha+\beta\) stetig schwinden, also wird sich diese Summe der gegebenen Grösse \(\sigma\) nähern, bis sie endlich bei einem bestimmten Kreise \(M_{1}\) ihr gleich und folglich wiederum die Forderung erfüllt wird.

Im dritten Falle (3) lasse man den Kreis \(M\) ebenfalls wachsen, aber die Sehne \(a\) sich der Sehne \(b\) nähern, so dass der Mittelpunct des Kreises in das Segment \(a\alpha\) zu liegen kommt (welches also stumpfwinklig wird, während \(b\beta\) immer spitzwinklig bleibt), so wird zwar nur der Bogen \(\alpha\) wachsen, dagegen \(\beta\) schwinden; allein da offenbar die Zunahme von \(\alpha\) grösser ist als die Abnahme von \(\beta\), so muss die Summe \(\alpha+\beta\) wachsen; und da ferner \(\alpha\) beliebig gross werden, dagegen \(\beta\) nur bis zu der Grenze \(b\) schwinden kann, so muss auch die Summe \(\alpha+\beta\) jede Grösse erreichen und folglich immerhin einmal bei einem bestimmten Kreise \(M_{1}\) der gegebenen Grösse \(\sigma\) gleich werden, wie gross diese auch sein mag, wo dann wiederum der Forderung Genüge geschieht.

Demnach ist es unter allen Umständen möglich, der obigen Forderung zu genügen (wofern nur \(\sigma > a+b\)), jedoch jedesmal nur auf eine einzige Art. Dabei ist in allen Fällen das Segment \(b\beta\) über der kleineren Sehne spitzwinklig, wogegen das andere \(a\alpha\) spitz-, recht- oder stumpfwinklig sein kann.

II. Der vorstehende Satz (I) bezeichnet nur das absolute oder das Hauptmaximum, welches der Summe beider Figuren zukommt, wenn sich diese so viel wie möglich ändern, nämlich so viel es die gegebenen Elemente gestatten. Will man den Gegenstand umfassender behandeln, so kann man, wie folgt, zu Werke gehen:

Wie auch die gegebene Summe \(\sigma\) unter die Umfangstheile \(\alpha\), \(\beta\) beider Figuren \(a\alpha\), \(b\beta\) vertheilt werden mag, so ist allemal jede von diesen, und \NFolio{S2}{218}somit auch ihre Summe \(S\), ein Maximum, wenn sie Kreissegmente sind. Daher mag festgesetzt werden, die Figuren \(a\alpha\), \(b\beta\) sollen in der That nur Kreissegmente sein. Lässt man nun ihre Bogen \(\alpha\), \(\beta\) sich stetig ändern, jedoch unter der Bedingung, dass stets
\[\alpha+\beta = \sigma\]
ist, so wird auch die Summe ihrer Inhalte
\[a\alpha+b\beta = S\]
sich stetig ändern, und es kann gefragt werden: \Sp{unter welchen Bedingungen und wie oft diese letztere Summe ein Maximum oder ein Minimum werde?}

Die nähere Erörterung dieser Frage liefert folgendes Resultat:

\Sp{Sind von zwei Kreissegmenten \(a\alpha\), \(b\beta\) die Sehnen \(a\), \(b\) und die Summe der Bogen \(\alpha+\beta\) gleich \(\sigma\) gegeben, so ist die Summe ihrer Inhalte \(a\alpha+b\beta\) gleich \(S\) im Allgemeinen ein Maximum oder ein Minimum, wenn die Segmente gleiche Radien haben;} und ferner: \Sp{wenn keines der beiden Segmente grösser als der ganze Kreis sein soll, so ist jener Zustand, dass sie gleiche Radien haben, im Allgemeinen und höchstens nur dreimal möglich; dürfen dagegen die Segmente ohne Einschränkung auch grösser als der Kreis sein, so kann der genannte Zustand häufiger eintreten, und zwar um so öfter, je grösser die Bogensumme \(\sigma\) im Verhältniss zu den Sehnen \(a\), \(b\) ist.}

In dem beschränkteren Falle, wo von den Bogen \(\alpha\), \(\beta\) keiner grösser als die ganze Kreislinie sein soll, lässt sich die Existenz derjenigen Kreise, bei welchen ein Maximum oder ein Minimum stattfindet, wie folgt, nachweisen.

Werden die gegebenen Geraden \(a\), \(b\) in irgend einem Kreise als Sehnen eingetragen, und werden die kleineren Bogen über denselben durch \(\alpha\), \(\beta\) und die grösseren durch \(\alpha_{1}\), \(\beta_{1}\) bezeichnet, so hat man zwischen diesen vier Bogen vier verschiedene Summen, nämlich
\[\alpha+\beta, \quad \alpha_{1}+\beta, \quad \alpha+\beta_{1}, \quad \alpha_{1}+\beta_{1},\]
und es ist zu beantworten, bei wie vielen Kreisen eine von diesen Summen der gegebenen Grösse \(\sigma\) gleich sein könne.

In Rücksicht der beiden ersten Summen \(\alpha+\beta\) und \(\alpha_{1}+\beta\), worin sich der kleinere Bogen \(\beta\) über der kleineren Sehne \(b\) befindet, ist bereits oben (I) gezeigt worden, dass es allemal einen, aber nur einen einzigen Kreis \(M_{1}\) giebt, welcher einer derselben genügt. Es bleibt daher nur noch zu erforschen, wie viele Kreise einer der beiden Summen \(\alpha+\beta_{1}\) und \(\alpha_{1}+\beta_{1}\), wobei das Segment über der kleineren Sehne \(b\) stumpfwinklig ist, genügen können.

\NFolio{S2}{219}Man denke sich denjenigen Kreis \(N\), bei welchem die Summe des kleineren Bogens \(\alpha\) über der grösseren Sehne \(a\) und des grösseren Bogens \(\beta_{1}\) über der kleineren Sehne \(b\), also die Summe \(\alpha+\beta_{1}\), ein Minimum gleich \(\sigma_{1}\) wird, so sind drei Zustände möglich, nämlich entweder ist
\[\sigma_{1} > \sigma, \tag{1}\]
oder
\[\sigma_{1} = \sigma, \tag{2}\]
oder
\[\sigma_{1} < \sigma. \tag{3}\]

Im Falle (1) ist offenbar kein Kreis möglich, welcher der obigen Forderung genügt.

Im Falle (2) wird die Forderung durch den Kreis \(N\) selbst erfüllt, aber durch keinen anderen.

Im Falle (3) wird die Forderung im Allgemeinen durch zwei verschiedene Kreise befriedigt, wovon man sich durch Berücksichtigung folgender näheren Umstände überzeugt:

Es ist leicht zu sehen, dass die Summe der beiden grösseren Bogen \(\alpha_{1}+\beta_{1}\) bei demjenigen Kreise \(M\) am kleinsten wird, welcher die grössere Sehne \(a\) zum Durchmesser hat; dabei ist \(\alpha_{1}\) nicht mehr eigentlich der grössere Bogen, sondern es ist
\[\alpha_{1} = \alpha;\]
es sei diese kleinste Summe gleich \(\sigma_{2}\), so sind, in Verbindung mit (3), folgende drei Zustände möglich, nämlich es ist entweder
\[\sigma_{1} < \sigma \text{ und zugleich } \sigma_{2} < \sigma, \tag{\(a\)}\]
oder
\[\sigma_{1} < \sigma \text{ und zugleich } \sigma_{2} = \sigma, \tag{\(b\)}\]
oder
\[\sigma_{1} < \sigma \text{ und zugleich } \sigma_{2} > \sigma. \tag{\(c\)}\]

Bei jedem dieser drei Zustände kann man nun, von den zu Grunde gelegten Kreisen \(N\) und \(M\) ausgehend, zu zwei solchen Kreisen gelangen, welche der obigen Forderung genügen, und zwar, wie folgt:

\(A\). Bei (\(a\)) lasse man \Sp{erstens} den Kreis \(N\) wachsen, so muss auch die Bogensumme \(\alpha+\beta_{1}\) zunehmen (weil sie anfänglich ein Minimum gleich \(\sigma_{1}\) ist und \(\beta_{1}\) rascher wächst, als \(\alpha\) schwindet), und da \(\beta_{1}\) beliebig gross werden, wogegen \(\alpha\) nur bis auf \(a\) schwinden kann, so muss man zu einem Kreise \(N_{1}\) gelangen, welcher die Forderung befriedigt, d. h. bei welchem
\[\alpha+\beta_{1} = \sigma\]
wird. --- \Sp{Zweitens} lasse man den Kreis \(M\) wachsen, so wächst auch die \NFolio{S2}{220}Summe \(\alpha_1+\beta_1\), und man muss zu einem Kreise \(M_2\) gelangen, bei welchem
\[\alpha_1+\beta_1 = \sigma\]
wird, und welcher also ebenfalls die Forderung erfüllt.

\(B\). Bei (\(b\)) genügt \Sp{erstens} der Kreis \(M\) selbst. --- \Sp{Zweitens} lasse man den Kreis \(N\) wachsen, so wächst auch \(\alpha+\beta_1\) und man wird, wie vorhin, zu einem Kreise \(N_1\) gelangen, bei welchem
\[\alpha+\beta_1 = \sigma\]
ist.

\(C\). Bei (\(c\)) lasse man \Sp{erstens} den Kreis \(N\) wachsen, so gelangt man, wie zuvor, zu einem Kreise \(N_1\), welcher genügt, bei welchem also
\[\alpha+\beta_1 = \sigma\]
wird. --- \Sp{Zweitens} lasse man den Kreis \(N\) schwinden, so muss \(\alpha+\beta_1\) wachsen, und man muss, bevor der Kreis in den kleinsten Kreis \(M\) übergeht, zu einem Kreise \(N_2\) gelangen, bei welchem
\[\alpha+\beta_1 = \sigma\]
wird.

Nun lässt sich ferner durch Hülfe des Satzes (I) geometrisch erweisen, dass diese verschiedenen Kreise, welche der obigen Forderung genügen, folgende Eigenschaft haben:

\(\alpha\)) Bei allen durch \(N_1\) bezeichneten Kreisen ist die Summe der Segmente \(a\alpha+b\beta_1\) ein relatives Maximum.

\(\beta\)) Beim Kreise \(M_2\), sowie beim Kreise \(M\) (in dem Falle \(B\)), ist die Summe der Segmente \(a\alpha_1+b\beta_1\), und beim Kreise \(N_2\) ist die Summe der Segmente \(a\alpha+b\beta_1\) ein Minimum.

\(\gamma\)) Beim Kreise \(N\) aber in dem obigen besonderen Falle (2) ist die Summe der Segmente \(a\alpha+b\beta_1\) weder ein Maximum noch ein Minimum, denn dieser Fall ist nur als Grenze des Falles (\(C\)) anzusehen, weil nämlich hier die beiden Kreise \(N_1\) und \(N_2\) sich mit \(N\) vereinigen, wo dann ihre entgegengesetzten Eigenschaften nothwendig einander aufheben.

Ausser den bis dahin angegebenen Fällen finden für die Summe der beiden Kreissegmente auch noch zwei bestimmte Grenzminima statt, wenn nämlich die Bogen \(\alpha\), \(\beta\) (hierbei sollen \(\alpha\), \(\beta\) nicht mehr ausdrücklich die kleineren Bogen bedeuten) bei stetiger Aenderung in ihre Grenzen übergehen, d. h. wenn einerseits der Bogen \(\beta\) schwindet, bis er mit seiner Sehne \(b\), oder andererseits der Bogen \(\alpha\) stetig abnimmt, bis er mit seiner Sehne \(a\) zusammenfällt; denn in beiden Fällen nimmt dann auch die Summe der Segmente \(a\alpha+b\beta\) stetig ab, so dass sie in der Grenze selbst am kleinsten wird. Jedes dieser Grenzminima besteht demnach nur aus einem Segmente \(a\alpha'\) oder \(b\beta'\), indem das andere gleich \(0\) wird, und die Bogen dieser Segmente sind beziehlich
\[\alpha' = \sigma-b \text{ und } \beta' = \sigma-a;\] \NFolio{S2}{221}auch ist von diesen Segmenten dasjenige das kleinere, welches die kleinere Sehne hat, also
\[a\alpha' > b\beta'.\]

III. Die über die zwei Kreissegmente \(a\alpha\), \(b\beta\) aufgestellten Resultate erleiden verschiedene Modificationen, jenachdem die gegebenen Sehnen \(a\), \(b\) besondere relative Grösse haben, wie z. B. in den folgenden zwei Fällen:

1) Wenn
\[a = b,\]
so fällt der Kreis \(N\) mit \(M\) und der Kreis \(N_1\) mit \(M_1\) zusammen, der Kreis \(N_2\) wird unmöglich, und bei den übrigen treten folgende nähere Bestimmungen ein:

\(\alpha\)) Ist
\[\sigma > \pi a \text{ oder } \sigma = \pi a,\]
d. h. ist die gegebene Bogensumme \(\sigma\) nicht kleiner als die Kreislinie \(M\), welche \(a\) zum Durchmesser hat, so bestehen beim Hauptmaximum (I) die Bogen \(\alpha_1\) und \(\beta\) (gleich \(\alpha\)) zusammen aus der ganzen Kreislinie \(M_1\), oder es ergänzen sich die Segmente \(a\alpha_1\) und \(b\beta\) zur ganzen Kreisfläche \(M_1\). Beim Kreise \(M_2\) (II, \(\beta\)), wo die Summe \(a\alpha_1+b\beta_1\) ein Minimum wird, sind dagegen die Segmente einander gleich,
\[a\alpha_1 = b\beta_1 \text{ und } \alpha_1 = \beta_1,\]
beide stumpfwinklig und somit zusammen grösser als der Kreis \(M_2\).

\(\beta\)) Ist
\[\sigma < \pi a,\]
so findet nur das Hauptmaximum beim Kreise \(M_1\) statt für die Summe der Segmente \(a\alpha+b\beta\), welche einander gleich und spitzwinklig sind, also
\[a\alpha = b\beta.\]
In beiden Fällen bleiben übrigens die Grenzminima (II) bestehen.

2) Wenn
\[b = 0\]
wird, so wird auch
\[\beta = 0 \text{ und } b\beta = 0;\]
dagegen ist \(\beta_1\) die ganze Kreislinie, sowie \(b\beta_1\) die ganze Kreisfläche. Daher besteht in diesem Falle das Hauptmaximum (beim Kreise \(M_1\)) nur aus einem Segmente \(a\alpha\) oder \(a\alpha_1\). Der Kreis \(N\), bei welchem die Summe
\[\alpha+\beta_1 = 2\alpha+\alpha_1\]
ein Minimum gleich \(\sigma_1\) wird (II), hat hier die besondere Eigenschaft: \Sp{Dass die Summe der Tangenten \(AD+BD\) in den Endpuncten der Sehne \(a\) gleich \(AB\) bis zu ihrem gegenseitigen Durchschnitte \(D\) genommen, gerade gleich \(\alpha+\beta_1\) ist, d. h. gerade} \NFolio{S2}{222}\Sp{gleich der Summe des kleineren Bogens \(\alpha\) über der Sehne und der ganzen Kreislinie \(\beta_1\).}

Das Minimum \(\sigma_2\) der Summe \(\alpha_1+\beta_1\), welches bei dem Kreise \(M\), der \(a\) zum Durchmesser hat, stattfindet, ist hier
\[\sigma_2 = \frac{3}{2}\pi a.\]

\(\alpha\)) Wenn
\[\sigma_1 < \sigma \text{ und zugleich } \sigma_2 > \sigma \quad (\text{II}, c),\]
so finden die zwei Kreise \(N_1\) und \(N_2\) statt, wo beim ersten die Summe \(a\alpha+b\beta_1\) (d. i. die Summe des Segmentes \(a\alpha\) und des ganzen Kreises \(N_1\)) ein relatives Maximum, und beim anderen die Summe \(a\alpha+b\beta_1\) ein Minimum wird, und zwar ist
\[N_1 > N \text{ und } N_2 < N \quad (\text{II}, C).\]

\(\beta\)) Wenn \(\sigma_2 < \sigma\), so tritt an die Stelle des Kreises \(N_2\) der Kreis \(M_2\), bei welchem die Summe \(a\alpha_1+b\beta_1\) ein Minimum wird.

Mit Rücksicht auf die zuvor angegebene Eigenschaft des Kreises \(N\) lassen sich die zwei Sätze (\(\alpha\)) und (\(\beta\)) umgekehrt, wie folgt, aussprechen: \Sp{Wenn man in einem beliebigen Kreise \(\beta_1\) eine Sehne \(AB\) gleich \(a\) und in deren Endpuncten die Tangenten \(AD\), \(BD\) zieht, so ist die Summe des Kreises und des kleineren (spitzwinkligen) Segmentes, also die Summe \(b\beta_1+a\alpha\), ein Maximum oder ein Minimum, jenachdem die Summe der Tangenten kleiner oder grösser als die Summe der ganzen Kreislinie und des kleineren Bogens ist, also jenachdem}
\[AD+BD \lessgtr \beta_1+\alpha\]
\Sp{ist; nämlich insofern dabei der Bogen \(\alpha\) und der Kreis \(\beta_1\) sich gegenseitig ändern (ungleiche Radien erhalten) dürfen, aber unter der Bedingung, dass die Summe \(\beta_1+\alpha\) gleich \(\sigma\), sowie die Sehne \(a\) constant bleiben sollen.}

In gleichem Sinne ist die Summe \(b\beta_1+a\alpha_1\) in allen Fällen ein Minimum.

IV. Aus den obigen Sätzen folgen ferner unter anderen nachstehende Zusätze:

1) Ein spitzwinkliges Kreissegment \(b\beta\) ist grösser als ein Sector \(C\gamma\) des nämlichen Kreises \(C\), wenn der Bogen \(\gamma\) des Sectors doppelt so gross als die Differenz zwischen dem Bogen \(\beta\) und der Sehne \(b\) des Segmentes ist, also wenn
\[\gamma = 2(\beta-b).\]

Dieser Satz gilt übrigens auch noch für Segmente, die grösser als der Halbkreis sind, nämlich bis zu einem bestimmten stumpfwinkligen Segment, welches dem genannten Sector gerade gleich wird; über dasselbe hinaus wird dann der Sector grösser als das Segment.

\NFolio{S2}{223}Ebenso ist die Differenz zwischen den Inhalten des Kreises und eines eingeschriebenen convexen Vielecks grösser als ein Sector, dessen Bogen der doppelten Differenz zwischen den Umfängen jener Figuren gleich ist, wofern der Mittelpunct \(C\) des Kreises nicht ausserhalb des Vielecks liegt. Gleicherweise ist die Differenz zweier spitzwinkligen Segmente \(b\alpha-b\beta\) über derselben Sehne \(b\) grösser als ein Sector \(C\gamma\) des kleineren Kreises (von dem \(\beta\Sic{139}\) ein Bogen ist), wenn
\[\gamma = 2(\alpha-\beta).\]

2) Hat man über derselben Sehne \(a\) und auf der nämlichen Seite drei Kreissegmente \(a\alpha\), \(a\beta\), \(a\gamma\), zwischen deren Bogen die Gleichung
\[2\beta = \alpha+\gamma\]
stattfindet, so verhalten sich die zwischen diesen Bogen liegenden Möndchen \(\alpha\beta\), \(\beta\gamma\) ihrer Grösse nach, wie folgt:
\[\text{Wenn } \beta < \pi, \text{ so ist } \alpha\beta > \beta\gamma; \tag*{1.}\]
und
\[\text{wenn } \beta > \pi, \text{ so ist } \alpha\beta < \beta\gamma. \tag*{2.}\]

\SecKey{II16-s53}53. \Sp{Wenn in Rücksicht des obigen Satzes} (52, I) \Sp{statt der einzelnen Grundlinien \(a\) und \(b\) deren Summe \(a+b\) gleich \(s\) gegeben ist, so wird die Summe der beiden Kreissegmente \(a\alpha+b\beta\) gleich \(S\) unter den nämlichen angegebenen Bedingungen um so kleiner, je kleiner die Diffferenz\Sic{140} zwischen \(a\) und \(b\) ist, so dass also die Summe \(S\) ein Minimum Maximorum wird, wenn}
\[a = b = \frac{1}{2}s\]
\Sp{ist; und dass dagegen \(S\) am allergrössten, oder ein Grenzmaximum wird, wenn} z. B.
\[a = s \text{ und } b = 0\]
\Sp{ist, wo dann \(b\beta\) gleich \(0\) und mithin \(a\alpha\) allein diesen grössten Werth repräsentirt.}

\Sp{Beweis.} Man nehme \(a\) und \(b\) beliebig ungleich an, es sei z. B. \(a > b\); die Kreissegmente, deren Summe \(a\alpha+b\beta\) für diesen Fall das Hauptmaximum darstellt, seien in solcher Lage, dass sie einem und demselben Kreise \(\alpha\beta\gamma\) angehören (Taf. XI \Go{or-fig-II16.14}{Fig. 14}), und dass ihre Sehnen \(AC\) und \(BC\) (d. i. \(a\) und \(b\)) einen Endpunct \(C\) gemein haben. Nun sei ferner
\[a_1+b_1 = a+b = s,\]
aber
\[a_1-b_1 < a-b,\]
so ist zunächst Dreieck \(AC_1B > ACB\) (3). Ueber \(a_1\), \(b_1\) denke man sich die Kreissegmente \(a_1\alpha_1\), \(b_1\beta_1\), deren Summe für diesen Fall das Maximum darstellt, so dass also auch die Bogen
\[\alpha_1+\beta_1 = \alpha+\beta = \sigma \quad (52),\] \NFolio{S2}{224}so schliessen die drei Bogen \(\alpha_1\), \(\beta_1\), \(\gamma\) eine Figur ein, welche bei gleichem Umfange kleiner als der Kreis \(\alpha\beta\gamma\) ist, woraus man schliesst, dass die Summe der Segmente
\[a_1\alpha_1+b_1\beta_1 < a\alpha+b\beta\]
ist, da jene Figur aus den Segmenten \(a_1\alpha_1\), \(b_1\beta_1\), \(c\gamma\) und dem Dreieck \(AC_1B\) besteht.

\Figs{\OneFig{II16.14}{14}}
\SecKey{II16-s54}54. \Sp{Sind die geraden Grundlinien \(a\), \(b\), \(c\), \(d\), \(\ldots\) beliebig vieler Figuren \(a\alpha\), \(b\beta\), \(c\gamma\), \(d\delta\), \(\ldots\) einzeln, und ist die Summe ihrer übrigen Umfangstheile \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), also ist}
\[\alpha+\beta+\gamma+\delta+\cdots = \sigma\]
\Sp{gegeben, so kann die Summe ihrer Inhalte nur dann ein Maximum sein, wenn diese Figuren alle Segmente gleicher Kreise sind; und für das Hauptmaximum ist zudem noch erforderlich, dass nur allein das Segment über der grössten Grundlinie stumpfwinklig sein darf.}

Dieser Satz ist eine Folge des obigen (52, I).

Es kann gefragt werden, ob nicht mehrere Fälle möglich seien, wo die Figuren den Forderungen des Satzes genügen, nämlich dass sie Segmente gleicher Kreise sind, und dass entweder keines oder nur dasjenige über der grössten Sehne stumpfwinklig ist? und ob dann in jedem Falle die Summe ihrer Inhalte ein Maximum sei?

In dem Kreise \(M\), welcher die grösste Grundlinie, die \(a\) sein mag, zum Durchmesser hat (und welcher überhaupt der kleinste Kreis ist, der in Betracht kommen kann), trage man alle übrigen Grundlinien \(b\), \(c\), \(d\), \(\ldots\) als Sehnen ein, bezeichne die kleineren Bogen über denselben durch \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), sowie die Bogen über \(a\) durch \(\alpha\) und \(\alpha_1\), wo nachher, wenn der Kreis wächst, \(\alpha_1\) der grössere Bogen sein soll, so sind drei verschiedene Zustände möglich, nämlich entweder ist
\[\alpha+\beta+\gamma+\delta+\cdots < \sigma, \tag{1}\]
oder
\[\alpha+\beta+\gamma+\delta+\cdots = \sigma, \tag{2}\]
oder
\[\alpha+\beta+\gamma+\delta+\cdots > \sigma. \tag{3}\]

I. Im ersten Zustande lasse man den Kreis \(M\) wachsen, nehme \(\alpha_1\) statt \(\alpha\), so wird man immer einmal zu einem Kreise \(M_1\) gelangen, bei welchem die Summe
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma\]
wird. Denn sollten auch anfänglich die Bogen \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) zusammen mehr abnehmen, als \(\alpha_1\) zunimmt, so muss doch später das Umgekehrte eintreten, indem \(\alpha_1\) bis zu unendlicher Grösse anwachsen, wogegen \NFolio{S2}{225}\(\beta+\gamma+\delta+\cdots\) nur bis zu der Grenze \(b+c+d+\cdots\) schwinden kann; folglich kann auch jene Summe jede gegebene Grösse \(\sigma\) erreichen. Aber zugleich ist klar, dass der Forderung in diesem Falle nur einmal genügt werden kann.

II. Im zweiten Zustande genügt zunächst der Kreis \(M\) selbst. Ferner gelangt man, wenn \(\alpha_1\) anfänglich weniger schnell zunimmt, als die Summe \(\beta+\gamma+\delta+\cdots\) abnimmt, in gleicher Weise, wie vorhin (I), zu einem Kreise \(M_1\), bei welchem
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma\]
wird.

III. Beim dritten Zustande gelangt man zunächst, wenn der Kreis \(M\) wächst, zu einem Kreise \(M_3\), bei welchem
\[\alpha+\beta+\gamma+\delta+\cdots = \sigma\]
wird, indem die Bogen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) alle schwinden. Wenn nun ferner anfänglich \(\alpha_1\) weniger zunimmt, als \(\beta+\gamma+\delta+\cdots\) zusammen abnehmen, so dass also die Summe \(\alpha_1+\beta+\gamma+\delta+\cdots\) schwindet, so muss es einen bestimmten Kreis \(M_m\) geben, bei welchem diese Summe ein Minimum gleich \(\sigma_1\) wird, und nach welchem dieselbe zu wachsen beginnt und dann zu jeder beliebigen Grösse anwachsen kann, indem \(\alpha_1\) keine Grenze hat. Wofern nun \(\sigma_1 < \sigma\), so muss es zwischen \(M\) und \(M_m\) einen Kreis \(M_2\) geben, bei welchem
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma\]
wird, und ferner muss man nach \(M_m\), wenn der Kreis weiter wächst, zu einem Kreise \(M_1\) gelangen, bei welchem wiederum
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma\]
wird.

Diese verschiedenen Kreise, welche der obigen Forderung genügen, haben nun weiter folgende Eigenschaften:

\(a\)) Bei allen durch \(M_1\) bezeichneten Kreisen ist die Summe der Segmente \(a\alpha_1+b\beta+c\gamma+d\delta+\cdots\), sowie beim Kreise \(M_3\) die Summe der Segmente \(a\alpha+b\beta+c\gamma+\cdots\) ein Maximum.

\(b\)) Beim Kreise \(M_2\) (III) dagegen ist die Summe der Segmente \(a\alpha_1+b\beta+c\gamma+\cdots\) ein Minimum.

Wenn in (III) insbesondere
\[\sigma_1 = \sigma\]
ist, so vereinigen sich die Kreise \(M_2\) und \(M_1\) beide mit \(M_m\), und es kann diesem sodann weder ein Maximum noch Minimum entsprechen.

In Hinsicht der beiden Maxima, welche in (III) bei den Kreisen \(M_3\) und \(M_1\) zugleich eintreten, bleibt zu erforschen, welches von beiden das grössere, also das Hauptmaximum sei.

\Sp{Bemerkung.} Durch den obigen Satz wird unter anderen die folgende Aufgabe beantwortet:

\NFolio{S2}{226}„\Sp{Einen biegsamen Faden von gegebener Länge \(\sigma\) um ein gegebenes convexes Polygon so zu spannen, dass er durch alle Ecken desselben geht und den möglichst grössten Raum einschliesst}“. Oder sphärisch kann man die Aufgabe so stellen: „\Sp{Wenn in der Grenze eines Landes (Staates) mehrere feste Puncte, und wenn der ganze Umfang desselben gegeben ist, die Grenzlinie so zu ziehen, dass der Flächenraum ein Maximum wird}“.

\SecKey{II16-s55}55. \Sp{Wenn beim vorigen Satze} (54) \Sp{die Figuren als Kreissegmente vorausgesetzt werden, und zwar ohne Einschränkung, so dass jedes Segment nach Belieben kleiner oder grösser als der ganze Kreis sein darf, so ist ihre Summe unter den übrigen gegebenen Bedingungen im Allgemeinen jedesmal ein Maximum oder ein Minimum, wenn sie gleiche Radien haben.}

Dass unter diesen Voraussetzungen die Zahl der Fälle, in welchen dem Satze genügt wird, sehr gross sein kann, ist leicht zu ermessen; ja selbst wenn die Segmente, welche grösser als der Kreis sind, ausgeschlossen werden, sind doch noch zahlreiche Fälle möglich, wofern nur über jeder Sehne das kleinere oder grössere Segment genommen werden darf. Um dabei zu entscheiden, ob gewisse Fälle möglich seien oder nicht, kann man sich ebensolcher Hülfskreise bedienen, wie vorhin (54, III) des Kreises \(M_m\), d. h. solcher Kreise, bei welchen, wenn man die gegebenen Sehnen \(a\), \(b\), \(c\), \(d\), \(\ldots\) einschreibt, die Summe der darüber stehenden Bogen ein Minimum ist, wofern in Rücksicht jeder Sehne bestimmt ist, ob der kleinere oder grössere Bogen genommen werden soll. Diese Kreise wären also der Gegenstand einer vorläufigen Aufgabe. Es kann nach ihrer charakteristischen Eigenschaft gefragt werden. In einem sehr speciellen Falle spricht sich diese Eigenschaft, wie folgt, aus:

„\Sp{Sind nämlich die gegebenen Sehnen einander gleich}
\[a = b = c = \cdots\]
\Sp{und ist ihre Anzahl ungerade, etwa gleich \(2n+1\), und soll, wenn dieselben einem veränderlichen Kreise \(M_m\) eingeschrieben sind, über \(n\) Sehnen der grössere Bogen \(\alpha_1\) und über den \(n+1\) übrigen der kleinere \(\alpha\) genommen werden, so ist diese Bogensumme \(n\alpha_1+(n+1)\alpha\) ein Minimum, wenn sie gerade der Summe der Tangenten \(AD+BD\) in den Endpuncten der einen Sehne \(a\) gleich ist}“ (52, III).

Mit Bezug auf diese Eigenschaft würde hier ein analoger Satz folgen, wie in (52, III, 2).

\SecKey{II16-s56}56. Die Sätze (52) und (54) gestatten zahlreiche Anwendungen, wovon einige hier nur flüchtig angedeutet, andere etwas ausführlicher erörtert werden sollen.

\NFolio{S2}{227}Zunächst mag bemerkt werden, dass ebenso, wie der Satz (52) zwei Kreisstücke der einfachsten Art zum Gegenstande hat, über irgend zwei complicirtere Kreisstücke ein Satz aufgestellt werden kann. Ohne auf diese zahlreichen Sätze einzeln einzugehen, sollen dieselben, wie folgt, summarisch ausgesprochen werden:

I. \Sp{Wenn von jeder der beiden Figuren \(F\) und \(F_1\) angegeben ist, aus welchen Elementen ihre Grenzlinie besteht, und welche von diesen Elementen gegeben sind, ebenso wie bei den früheren Sätzen von \Go{or-II16-s21}{No. 21} bis \Go{or-II16-s50}{No. 50}, und wenn ferner die Summe ihrer Umfänge gegeben ist, so kann die Summe ihrer Inhalte nur dann ein Maximum sein, wenn die Figuren Kreisstücke gleicher Kreise sind; oder sollen die Figuren Kreisstücke sein, so ist die Summe ihrer Inhalte im Allgemeinen jedesmal ein Maximum oder ein Minimum, wenn sie gleiche Radien haben.}

Diese Behauptung wird durch Hülfe des Satzes (52, I) leicht bestätigt. Denn soll die Summe der Figuren \(F+F_1\) ein Maximum werden, so müssen dieselben zunächst Kreisstücke sein und somit Kreisbogen \(L\), \(L_1\) enthalten; sodann muss, wenn man im Bereich dieser Bogen von den Figuren beliebige spitzwinklige Segmente \(a\alpha\), \(b\beta\) abschneidet und für einen Augenblick die Sehnen \(a\), \(b\), sowie die Summe
\[\alpha+\beta = \sigma\]
als gegeben betrachtet, die Summe der Segmente \(a\alpha+b\beta\) ein Maximum sein; daher müssen die Bogen \(\alpha\), \(\beta\) und folglich auch \(L\), \(L_1\) gleiche Radien haben.

II. \Sp{Sollen die Figuren \(F\) und \(F_1\) insbesondere Kreisstücke zwischen bloss umschriebenen (gegebenen) Winkeln sein (also ihre Grenzlinien keine gegebenen Sehnen enthalten), und ist die Summe ihrer Umfänge gegeben, so ist die Summe ihrer Inhalte ein Minimum, wenn dieselben gleiche Radien haben.}

Auch finden hierbei zwei Grenzmaxima statt, wenn nämlich die eine oder andere Figur gleich \(0\) wird. Es kann gefragt werden, welches von beiden das grössere sei? Sind \(F\) und \(F_1\) Kreisstücke in nur einem umschriebenen Winkel, etwa \(F\) in \(A\) und \(F_1\) in \(B\), so haben sie in jenen Grenzfällen gleichen Umfang, und dann ist \(F > F_1\), wenn Winkel \(A > B\) ist.

In Betracht der ebenen Figuren ist der Satz II noch in einer anderen Beziehung nur ein besonderer Fall, nämlich von dem folgenden Satze:

III. \Sp{Sind zwei beliebige ebene Figuren \(F\), \(F_1\) der Form nach gegeben} (d. h. \Sp{sollen sie zwei gegebenen Figuren \(f\), \(f_1\) ähnlich sein), und ist die Summe ihrer Umfänge \(U+U_1\) gegeben, so ist die Summe ihrer Inhalte ein Minimum, wenn sich die Inhalte wie die Umfänge verhalten, also wenn}
\[F:F_1 = U:U_1.\]

\NFolio{S2}{228}Vermöge des Satzes (54) sind die vorstehenden Sätze I und II in gleicher Weise auf irgend eine Anzahl beliebiger Kreisstücke auszudehnen.

Weiter folgt aus den beiden Sätzen (52) und (54) unmittelbar nachstehende neue Reihe von Sätzen über Figuren, welche theils durch feste Elemente bedingt, theils durch feste Grenzen beschränkt sind.

\SecKey{II16-s57}57. I. \Sp{Soll die Grenzlinie einer Figur durch die Endpuncte einer gegebenen Geraden \(AB\) gleich \(a\)} (Taf. XI \Go{or-fig-II16.15}{Fig. 15}) \Sp{gehen, und ist ihr Umfang gleich \(U\) gegeben, ist dieser jedoch kleiner als die Kreislinie über dem Durchmesser \(a\), also}
\[U < \pi a,\]
\Sp{so ist der Inhalt der Figur ein Maximum, wenn sie aus zwei gleichen Kreissegmenten \(a\alpha\), \(a\beta\) über der Sehne \(AB\) besteht} (52, I).

\Figs{\OneFig{II16.15}{15}}
Ist
\[U > \pi a \text{ oder } U = \pi a,\]
so hat die Bedingung, dass die Grenzlinie durch \(A\) und \(B\) gehen soll, keinen Einfluss mehr, die Figur ist dann immer ein Kreis.

II. \Sp{Behält der Umfang \(U\) constante Länge, während die Gerade \(a\) sich ändert, wächst oder schwindet, so muss der Inhalt beziehlich schwinden oder wachsen} (33).

Hat \(a\) abgenommen, bis \(U\) gleich \(\pi a\) wird, so bleibt von da an der Inhalt constant, nämlich die Figur ist dann stets ein Kreis.

\SecKey{II16-s58}58. I. Besteht die Grenzlinie einer Figur aus einer willkürlich langen Geraden \(G\) und aus einer beliebigen Linie \(L\) von gegebener Länge; soll die Linie \(L\) durch einen Punct \(A\) gehen, dessen Abstand von der Geraden \(G\) gleich \(p\) gegeben ist, und ist
\[L < \pi p,\]
so ist der Inhalt der Figur ein Maximum, wenn die Linie \(L\) aus zwei gleichen Kreisbogen \(\alpha\), \(\beta\) besteht, welche auf \(G\) normal stehen, so dass ihre Mittelpuncte in \(G\) liegen (57, I). Ist
\[L > \pi p \text{ oder } L = \pi p,\]
so ist die Figur immer ein Halbkreis, \(L\) der Bogen und \(G\) der Durchmesser.

II. Besteht die Grenzlinie einer Figur aus zwei festen Geraden \(AB\) und \(G\), wovon die erste begrenzt und gegeben, die andere willkürlich lang sein darf, und ferner aus zwei beliebigen Linien \(\alpha\) und \(\beta\), deren Summe
\[\alpha+\beta = \sigma\]
gegeben ist, und welche die Endpuncte von \(AB\) mit irgend welchen Puncten in \(G\) verbinden, so kann der Inhalt der Figur nur dann ein Maximum sein, wenn \(\alpha\) und \(\beta\) Bogen gleicher Kreise sind, und wenn sie auf \(G\) normal stehen.

\NFolio{S2}{229}Wäre statt der Geraden \(G\) ein fester Winkel \(GH\) gegeben, und läge die feste Gerade \(AB\) innerhalb desselben, so müssten \(\alpha\) und \(\beta\) beziehlich auf dessen Schenkeln \(G\) und \(H\) normal stehen und gleiche Radien haben.

III. Soll die Grenzlinie einer Figur aus einer willkürlich langen festen Geraden \(G\) und aus einer nach Länge gegebenen Linie \(L\) bestehen, und soll die Linie \(L\) durch eine Reihe gegebener Puncte \(A\), \(B\), \(C\), \(\ldots\) gehen, welche alle auf einerlei Seite von \(G\) liegen, so kann der Inhalt der Figur nur dann ein Maximum sein, wenn alle Theile der Linie \(L\) zwischen den auf einander folgenden festen Puncten, sowie die beiden äussersten Theile, welche den ersten und letzten Punct mit der Geraden \(G\) verbinden, Bogen gleicher Kreise sind (54), und wenn die beiden letzteren zu der Geraden \(G\) normal sind (I).

Analog ist der Satz, wenn statt der Geraden \(G\) ein fester Winkel \(GH\) gegeben ist. U. s. w.

\SecKey{II16-s59}59. \Sp{Sind eine Gerade \(G\) und ein Punct \(A\) in fester Lage gegeben} (Taf. XI \Go{or-fig-II16.16}{Fig. 16}), \Sp{ist \(AB\) gleich \(a\) das Perpendikel aus \(A\) auf \(G\); ist ferner die Länge der Grenzlinie \(L\) einer Figur gegeben, und soll dieselbe durch \(A\) gehen und bis an \(G\) reichen, und ist}
\[L < \pi a,\]
\Sp{so ist der Inhalt der Figur ein Maximum, wenn \(L\) aus zwei gleichen Kreisbogen \(\alpha\) und \(\beta\) besteht, welche \(AB\) zur gemeinschaftlichen Sehne haben, und welche somit die Gerade \(G\) unter gleichen Winkeln schneiden. Wenn aber}
\[L > \pi a \text{ oder } L = \pi a,\]
\Sp{so ist die Figur immer ein Kreis \(ACD\), welcher die Gerade \(G\) berührt.}

\Figs{\OneFig{II16.16}{16}}
\SecKey{II16-s60}60. \Sp{Sind zwei feste parallele Gerade \(G\), \(H\)} (Taf. XI \Go{or-fig-II16.17}{Fig. 17}) \Sp{gegeben, ist ihr Abstand von einander gleich \(a\); ist ferner die Länge der Grenzlinie \(L\) einer Figur gegeben, welche an beide Geraden anstossen soll, aber über keine hinaustreten, jedoch nach Belieben entweder nur einen Punct oder eine Strecke mit jeder gemein haben darf, so ist der Inhalt der Figur ein Maximum, wenn die Grenzlinie, je nach Massgabe ihrer Länge, folgende verschiedene Formen hat, nämlich wenn sie}

\Figs{\OneFig{II16.17}{17}}
1) \Sp{im Falle \(L\) gleich \(\pi a\), ein Kreis \(\gamma\gamma\) ist, welcher \(G\) und \(H\) berührt, also \(a\) zum Durchmesser hat;}

2) \Sp{im Falle \(L < \pi a\), aus zwei gleichen Kreisbogen \(\alpha\) und \(\beta\) besteht, welche das Perpendikel \(AB\) gleich \(a\) zur gemeinschaftlichen Sehne haben und sowohl \(G\) als \(H\) unter gleichen Winkeln schneiden; und}

\NFolio{S2}{230}3) \Sp{im Falle \(L > \pi a\), aus zwei Halbkreisen \(\alpha_1\) und \(\beta_1\), wovon jeder \(G\) und \(H\) berührt und somit \(a\) zum Durchmesser hat, und aus zwei gleichen Strecken \(CD\) und \(EF\) besteht.}

\SecKey{II16-s61}61. I. \Sp{Besteht die Grenzlinie einer Figur aus einer gegebenen festen Geraden \(AB\) gleich \(2b\)} (Taf. XI \Go{or-fig-II16.18}{Fig. 18}) \Sp{und aus einer beliebigen Linie \(L\) von gegebener Länge, welche an eine im Abstande gleich \(a\) mit \(AB\) parallele Gerade \(G\) anstossen, aber nicht darüber hinaustreten soll, jedoch nach Belieben nur einen Punct oder eine Strecke mit ihr gemein haben darf, und soll der Inhalt der Figur ein Maximum sein, so muss die Linie \(L\), je nach Massgabe ihrer Länge, folgende verschiedene Gestalten annehmen:}

\Figs{\OneFig{II16.18}{18}}
1) \Sp{bei ihrem kleinsten Werthe gleich \(2c\), der ein Grenzwerth ist, besteht \(L\) aus zwei gleichen Geraden \(AC\) und \(BC\), und die Figur ist ein gleichschenkliges Dreieck \(ACB\);}

2) \Sp{bei einer bestimmten Länge gleich \(\gamma\) wird \(L\) ein Kreisbogen \(ACB\), welcher die Gerade \(G\) in \(C\) berührt, und die Figur ist ein Kreissegment \(A\gamma C\gamma B\);}

3) \Sp{bei einer anderen bestimmten Länge gleich \(2b+\pi a\) besteht \(L\) aus zwei gleichen Halbkreisen \(\delta\), \(\varepsilon\), welche die Gerade \(G\) in \(D\) und \(E\) berühren, und deren Durchmesser \(AD\), \(BE\) auf derselben senkrecht und gleich \(a\) sind, und aus der Strecke \(DE\) gleich \(2b\); die Figur besteht aus dem Rechteck \(ADEB\) und aus den Halbkreisen \(A\delta D\) und \(B\varepsilon E\).}

\Sp{Zwischen diesen besonderen Fällen nun und über den letzten hinaus nimmt die Linie \(L\) folgende Formen an:}

4) \Sp{Wenn}
\[2c < L < \gamma,\]
\Sp{so besteht \(L\) aus zwei gleichen Kreisbogen \(\alpha\) und \(\beta\), welche die Gerade \(G\) in dem bestimmten Puncte \(C\) unter gleichen Winkeln schneiden;}

5) \Sp{wenn}
\[\gamma < L < 2b+\pi a,\]
\Sp{so besteht \(L\) aus zwei gleichen Kreisbogen \(\alpha_1\) und \(\beta_1\), welche die Gerade \(G\) in \(A_1\) und \(B_1\) berühren, und aus der Strecke \(A_1B_1\), deren Mitte der feste Punct \(C\) ist; und}

6) \Sp{wenn}
\[2b+\pi a < L,\]
\Sp{so besteht \(L\) aus zwei Kreisbogen \(\alpha_2\) und \(\beta_2\) von einerlei Radius, welche die Gerade \(G\) in \(A_2\) und \(B_2\) berühren und einander zu einem Kreise ergänzen} (59), \Sp{indem ihre Sehnen \(AA_2\) und \(BB_2\)} \NFolio{S2}{231}\Sp{parallel sind, und aus der Strecke \(A_2B_2\), deren Länge constant gleich \(2b\), deren Lage aber veränderlich ist.}

Es ist klar, dass im letzten Falle (6) der grössere Bogen sowohl am Puncte \(A\) als an \(B\) liegen kann.

In allen Fällen lässt sich der Inhalt der Figur durch die gegebenen Grössen \(a\), \(b\) und \(L\) leicht ausdrücken, z. B. im Falle (6) ist er gleich
\[2ab+\frac{(L-2b)^{2}}{4\pi}.\]

II. \Sp{Wenn die Gerade \(G\) beliebige feste Lage hat (nur nicht zwischen den Endpuncten der Geraden \(AB\) durchgeht), wenn sie z. B. von \(B\) weiter entfernt ist als von \(A\), wie in \Go{or-fig-II16.19}{Fig. 19} auf Taf. XI, so nimmt die Linie \(L\), wofern der Inhalt der Figur ein Maximum sein soll, nach einander folgende verschiedene Formen an: Im Grenzfalle, wo sie am kleinsten ist, besteht sie aus zwei Geraden \(AC\) und \(BC\), welche die Gerade \(G\) unter gleichen Winkeln schneiden, und deren Summe überhaupt ein Minimum ist in Rücksicht der Abstände irgend eines Punctes in \(G\) von den Puncten \(A\) und \(B\); wird nun}
\[L > AC+BC,\]
\Sp{so besteht sie zunächst aus zwei Kreisbogen \(\alpha\) und \(\beta\) von einerlei Radius \(r\), welche die Gerade \(G\) in dem nämlichen Puncte \(D\) (zwischen \(C\) und \(E\)) und unter einerlei Winkel \(\varphi\) schneiden; der Punct \(D\) bewegt sich von \(C\) nach \(E\), und der Radius \(r\) und der Winkel \(\varphi\) schwinden; erlangt \(L\) eine bestimmte Länge gleich \(\varepsilon\), so besteht sie aus einem einzigen Kreisbogen \(A\varepsilon E\varepsilon B\), welcher \(G\) in \(E\) berührt, wobei \(\varphi\) gleich \(0\) wird und es fortan bleibt; von da an, wenn die Linie \(L\) fortwächst, besteht sie aus zwei Kreisbogen \(\alpha_1\) und \(\beta_1\) von einerlei Radius \(r\), welche die Gerade \(G\) in \(A_1\) und \(B_1\) berühren, und aus der Strecke \(A_1B_1\); die Puncte \(A_1\) und \(B_1\) entfernen sich von \(E\) beziehlich nach \(C\) und \(F\) hin, der Radius \(r\) schwindet noch immer, und von den Bogen \(\alpha_1\) und \(\beta_1\) ist jeder kleiner als der Halbkreis; endlich tritt der Zustand ein, wo der Bogen \(\beta_1\) ein Halbkreis wird, welcher das Perpendikel \(BF\) von \(B\) auf \(G\) zum Durchmesser hat, und in welchem Falle der Radius \(r\) ein Minimum wird, \(B_1\) in \(F\) fällt und \(A_1\) die grösste Entfernung von \(E\) erreicht, nach \(C\) hin oder darüber hinaus; von da an, wenn \(L\) weiter wächst, wird \(\beta_1\) immer mehr grösser und \(\alpha_1\) immer mehr kleiner als der Halbkreis, der Punct \(A_1\) bewegt sich rückwärts nach \(E\), \(F\), \(\ldots\) hin, er folgt dem Puncte \(B_1\) nach, der Radius \(r\) und die Strecke \(A_1B_1\) wachsen immer fort.}

\Figs{\OneFig{II16.19}{19}}
\SecKey{II16-s62}\NFolio{S2}{232}62. \Sp{Soll die Grenzlinie einer Figur \(F\) an jede Seite eines gegebenen Polygons \(P\) anstossen, kann sie jedoch nach Belieben nur einen Punct oder eine willkürliche Strecke mit der jedesmaligen Seite gemein haben, und ist der ganze Umfang der Figur \(F\) gegeben, so kann ihr Inhalt nur dann ein Maximum sein, wenn alle ihre Umfangstheile, welche die auf einander folgenden Seiten des Polygons \(P\) verbinden, Bogen gleicher Kreise sind, und wenn jede Seite von den beiden an sie anstossenden Bogen unter demselben Winkel geschnitten wird, der gleich \(0\) ist, wenn die Seite eine Strecke mit der Grenzlinie von \(F\) gemein hat, oder wenn insbesondere beide Bogen denselben Mittelpunct haben} (61, II).

Die Betrachtung der Grenzen der Figur \(F\) führt zu einigen interessanten Resultaten, welche im Nachfolgenden zum Theil näher erörtert werden sollen.

\SecKey{II16-s63}63. I. Lässt man den Umfang der eingeschriebenen Figur \(F\) sich ändern, kleiner oder grösser werden, während das Polygon \(P\) unverändert bleibt, so lassen sich die Grenzen, welche jenem Umfange zukommen, sowie die Form, welche die Figur \(F\) dabei annimmt, im Allgemeinen nicht leicht angeben, zumal wenn das gegebene Polygon \(P\) im weiteren Sinne genommen wird. Ja selbst wenn \(P\) ein convexes Polygon ist und die Figur \(F\) ausdrücklich auf dessen inneren Raum beschränkt sein soll, lassen sich die genannten Grenzfälle nicht immer leicht erkennen, indem diese Bedingung in gewissen Fällen der Natur der Sache widerstreitet. Wohl kann man sagen, dass unter dieser Voraussetzung der Umfang von \(F\) eine bestimmte obere Grenze habe, nämlich den Umfang des Polygons \(P\) selbst. Dagegen kann die untere Grenze, wo der Umfang von \(F\) am kleinsten ist, in Ansehung der Form von \(F\) sehr verschieden ausfallen, je nach Beschaffenheit des Polygons \(P\). Indessen giebt es verschiedene bestimmte Fälle, wo die Figur \(F\) bei dieser Grenze in ein (geradliniges) Polygon \(F_1\) übergeht, welches dem Polygon \(P\) eingeschrieben und mit ihm von gleicher Gattung (gleicher Seitenzahl) ist. Dabei sind die Seiten des Polygons \(F_1\) als Kreisbogen von einerlei Radius anzusehen, welcher unendlich gross geworden ist, und es muss, wie zuvor bei den wirklichen Kreisbogen bei \(F\), jede Seite des Polygons \(P\) mit den beiden anstossenden Seiten des Polygons \(F_1\) gleiche Winkel bilden. Aus dieser Eigenschaft des Polygons \(F_1\) folgt zugleich, \Sp{dass in Rücksicht auf alle dem gegebenen Polygon \(P\) eingeschriebenen Polygone sein Umfang ein Minimum ist} (oder dass es wenigstens mit zu denjenigen Polygonen gehört, deren Umfang ein Minimum ist, wie sich in dem Folgenden zeigen wird). Ob aber, wenn ein Polygon \(F_1\) die genannte Eigenschaft hat, dass nämlich jede Seite von \(P\) mit den beiden anstossenden \NFolio{S2}{233}Seiten von \(F_1\) gleiche Winkel bildet --- ob dann auch allemal umgekehrt dasselbe als Grenze der Figur \(F\) anzusehen sei, muss noch näher untersucht werden. Ueberhaupt entsteht hier die Frage, ob einem gegebenen Polygon \(P\) im Allgemeinen immer ein Polygon \(F_1\) mit der genannten Eigenschaft sich einschreiben lasse, oder welche besondere Eigenschaft \(P\) haben müsse, damit dies möglich sei; und wenn es möglich ist, ob dann \(F_1\) auch in der That als Grenze der Figur \(F\) zu betrachten sei.

Dass in gewissen Fällen das Polygon \(F_1\) mit der geforderten Eigenschaft möglich ist, davon überzeugt man sich leicht. Denn wird umgekehrt dasselbe für einen Augenblick als gegeben angenommen, so ist das zugehörige Polygon \(P\) bestimmt und leicht zu construiren; nämlich die Geraden, welche die äusseren Winkel des Polygons \(F_1\) hälften, sind die Seiten des Polygons \(P\).

Die aufgestellten Fragen werden durch folgende Andeutungen beantwortet:

II. Angenommen das Polygon \(F_1\) sei dem Polygon \(P\) auf die besprochene Weise eingeschrieben. Heissen die Winkel von \(P\) nach der Reihe \(A_1\), \(A_2\), \(A_3\), \(\ldots\) \(A_m\), und die Winkel von \(F_1\) gleicherweise \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_m\), wo die Ecke \(a_1\) in der Seite \(A_1A_2\), \(a_2\) in \(A_2A_3\), u. s. w. liegen soll. Dann hat man
\[\left\{\begin{aligned} 2A_1 &= a_m+a_1, \\ 2A_2 &= a_1+a_2, \\ 2A_3 &= a_2+a_3, \\ &\ldots \\ 2A_m &= a_{m-1}+a_m. \end{aligned}\right. \tag{\(A\)}\]

Aus diesen Gleichungen schliesst man Folgendes:

1) \Sp{Ist die Seitenzahl der Polygone ungerade, ist}
\[m = 2n+1,\]
\Sp{so sind die Winkel des einzuschreibenden Polygons \(F_1\) durch die Winkel des gegebenen Polygons \(P\) bestimmt und unmittelbar durch dieselben auszudrücken; nämlich jeder Winkel von \(F_1\) ist gleich der Differenz zwischen der Summe der Winkel von \(P\) mit ungeradem Index und der Summe der Winkel von \(P\) mit geradem Index, wofern die Zählung der letzteren so geschieht, dass von den beiden Winkeln, welche jenem zunächst liegen, der eine der erste und der andere der letzte ist. So ist} z. B.
\[a_m = (A_1+A_3+\cdots+A_{2n+1})-(A_2+A_4+\cdots+A_{2n}). \tag{\(B\)}\]

2) \Sp{Ist dagegen die Seitenzahl gerade, ist}
\[m = 2n,\] \NFolio{S2}{234}\Sp{so sind die Winkel des Polygons \(F_1\) nicht in gleicher Weise bestimmt. Aber dafür sind die Winkel des Polygons \(P\) einer bestimmten Bedingung unterworfen, so dass also dasselbe kein beliebiges Polygon sein kann, nämlich es ist die Summe seiner geraden Winkel gleich der Summe der ungeraden, also}
\[A_1+A_3+\cdots+A_{2n-1} = A_2+A_4+\cdots+A_{2n}. \tag{\(C\)}\]

Im Falle (1) ist das Polygon \(F_1\) im Allgemeinen immer möglich, ohne dass das Polygon \(P\) besonderen Bedingungen unterworfen wird, und zwar ist jenes absolut (oder einfach) bestimmt. Dasselbe wird jedoch als Repräsentant und Grenzfall der Figur \(F\) (nach der obigen engeren Forderung I) im Allgemeinen untauglich, sobald einige von seinen Winkeln negativ werden, was, wie aus dem vorstehenden Ausdrucke (\(B\)) zu sehen ist, leicht eintreten kann.

Im Falle (2) aber, wenn die Winkel von \(P\) der aufgestellten Bedingung (\(C\)) genügen, ist \(F_1\) nicht in gleicher Weise absolut bestimmt, vielmehr sind dann zugleich unendlich viele Polygone \(f_1\) möglich, welche alle dem Polygon \(P\) unter den obigen Bedingungen eingeschrieben sind, und deren Umfang also ein Minimum ist, d. h. sie haben alle unter sich gleichen aber kleineren Umfang als jedes andere dem \(P\) eingeschriebene Polygon. Unter dieser Menge von Polygonen \(f_1\) befindet sich nun auch das Polygon \(F_1\), welches die Grenze der Figur \(F\) ist, und zwar kann dasselbe offenbar nur dasjenige sein, dessen Inhalt unter allen ein Maximum ist.

Wie in beiden Fällen das Polygon \(F_1\), oder wie im letzten Falle beliebige Polygone \(f_1\) gefunden werden, ersieht man am klarsten aus der folgenden Betrachtung, durch welche die Eigenschaft dieser Polygone von einer neuen Seite beleuchtet wird.

III. \(A\). Sei ein beliebiges Polygon \(P\) mit ungerader Seitenzahl gleich \(2n+1\) gegeben. Von irgend einem Puncte \(a\) der ersten Seite \(A_1A_2\) gehe ein Lichtstrahl aus, der mit ihr einen beliebigen Winkel \(\alpha\) bildet, und falle auf die zweite Seite; von dieser werde er reflectirt oder so gebrochen, dass der gebrochene Strahl gerade die entgegengesetzte Richtung des reflectirten hat, und auf die dritte Seite geworfen, von dieser in gleicher Weise auf die vierte, u. s. w., und wenn er endlich von der letzten Seite auf die erste fällt, diese in einem Puncte \(b\) und unter einem Winkel \(\beta\) trifft, werde er von derselben nochmals auf die zweite, von dieser auf die dritte u. s. w. geworfen, bis er zum zweiten Mal auf die erste Seite zurückfällt, sie in einem Puncte \(c\) und unter einem Winkel \(\gamma\) trifft; so bestehen dabei folgende Gesetze, von deren Richtigkeit man sich leicht überzeugt:

1) \Sp{Es ist allemal Winkel}
\[\gamma = \alpha.\]

\NFolio{S2}{235}2) \Sp{Bleibt der Winkel \(\alpha\) constant, während der Ausgangspunct \(a\) seine Lage (in der Seite \(A_1A_2\)) beliebig ändert, so bleibt auch die Strecke \(ac\) constant, und so bleibt auch in gewissem Sinne der Weg des Lichtstrahles constant, in dem Sinne nämlich, dass wenn der Lichtstrahl allenthalben bloss reflectirt wird, dann alle Theile des Weges positiv, wenn er aber in einzelnen Puncten gebrochen wird, alsdann die Wegtheile vor und nach der jedesmaligen Brechung mit entgegengesetzten Vorzeichen (\(+\) und \(-\)) genommen werden, wenn also, mit einem Worte, nach jeder Brechung der Weg sein Zeichen ändert.}

3) \Sp{Für jeden gegebenen Winkel \(\alpha\) giebt es im Allgemeinen eine bestimmte Lage des Ausgangspunctes \(a\), bei welcher der Punct \(b\) mit ihm zusammentrifft; und für jede Lage des Punctes \(a\) giebt es einen bestimmten Ausfalls-Winkel \(\alpha\), bei welchem gleichfalls \(b\) auf \(a\) fällt.}

4) \Sp{Es giebt allemal einen, aber nur einen bestimmten Winkel \(\alpha\), bei welchem erstens beständig die Strecke}
\[ac = 0\]
\Sp{ist,} d. h. \Sp{bei welchem stets der Endpunct \(c\) auf den Anfangspunct \(a\) fällt, es mag dieser längs der Seite \(A_1A_2\) angenommen werden, wo man will; so dass also der Weg des Lichtstrahles allemal ein Polygon \(f_2\) von}
\[2m = 4n+2\]
\Sp{Seiten ist, welches dem Polygon \(P\) so eingeschrieben ist, dass es in demselben zwei Umläufe macht, also in jeder Seite desselben zwei Ecken hat, wie} z. B. \Sp{in der ersten Seite \(A_1A_2\) die Ecken \(a\) und \(b\). In diesem Falle ist zweitens Winkel}
\[\beta = \alpha,\]
d. h. \Sp{der Lichtstrahl kehrt schon nach dem ersten Umlaufe unter demselben Winkel auf die erste Seite zurück, unter welchem er sie verlassen hat, so dass daher die Seiten jedes Polygons \(f_2\) paarweise parallel sind. Drittens ist der Umfang des Polygons \(f_2\) constant, wofern er als Weg des Lichtstrahles in gleichem Sinne genommen wird, wie im zweiten Falle. Viertens sind die Ecken \(a\) und \(b\) allemal gleich weit von einem festen Puncte \(m\) in der Seite \(A_1A_2\) entfernt, so dass immer}
\[am = mb\]
\Sp{ist, und dasselbe gilt von jeder anderen Seite; wird \(a\) in \(m\) angenommen, so fällt auch \(b\) dahin,} d. h. \Sp{so kehrt der Lichtstrahl schon nach dem ersten Umlaufe in seine Bahn zurück,} \NFolio{S2}{236}\Sp{er beschreibt ein Polygon \(F_1\) von \(2n+1\) Seiten, welches er beim zweiten Umlaufe nur wiederholt, so dass also dasselbe, um als Polygon \(f_2\) angesehen zu werden, doppelt genommen werden muss. Endlich ist dieses besondere Polygon fünftens gerade das oben} (II) \Sp{besprochene Polygon \(F_1\); dasselbe ist auch unter allen Polygonen \(f_2\) dasjenige, dessen Inhalt ein Maximum ist (wofern es nämlich, wie soeben bemerkt worden, doppelt genommen wird).}

\(B\). Das gegebene Polygon \(P\) habe eine gerade Zahl gleich \(2n\) von Seiten. Ein Lichtstrahl bewege sich auf gleiche Weise in demselben, wie vorhin, er gehe von irgend einem Puncte \(a\) der ersten Seite \(A_1A_2\) aus, bilde mit ihr einen beliebigen Winkel \(\alpha\), treffe sie nach dem ersten Umlaufe in einem Puncte \(b\) und unter einem Winkel \(\beta\), u. s. w., so finden hier folgende Gesetze statt:

1) \Sp{Es ist allemal}
\[\alpha-\beta = (A_1+A_3+\cdots+A_{2n-1})-(A_2+A_4+\cdots+A_{2n}) = u.\]

2) \Sp{Ist nun diese Differenz \(u\) zu \(\pi\) commensurabel, so wird der Lichtstrahl nach einer bestimmten Zahl von Umläufen unter demselben Winkel auf die erste Seite fallen, unter welchem er anfänglich von ihr ausgegangen ist; er treffe sie im Puncte \(t\) und unter dem Winkel \(\tau\), so ist also}
\[\tau = \alpha.\]
\Sp{Bleibt \(\alpha\) constant, während \(a\) seine Lage ändert, so bleibt auch die Strecke \(at\) sowohl, als der Weg des Lichtstrahles constant;} u. s. w.

3) \Sp{Es sei}
\[u = 0,\]
d. h. \Sp{es sei die Summe der geraden Winkel des gegebenen Polygons \(P\) gleich der Summe der ungeraden, so ist erstens}
\[\beta = \alpha,\]
d. h. \Sp{so fällt der Lichtstrahl schon nach dem ersten Umlaufe unter demselben Winkel auf die erste Seite zurück, unter welchem er sie anfänglich verlassen hat. Wenn zweitens der Winkel \(\alpha\) derselbe bleibt, aber der Anfangspunct \(a\) seine Lage ändert, so bleibt sowohl der Weg des Lichtstrahles, als der Abstand \(ab\) seiner Endpuncte \(a\) und \(b\) von einander constant. Drittens giebt es allemal einen bestimmten Anfangs-Winkel \(\alpha\), bei welchem immer der Punct \(b\) auf \(a\) fällt, mag letzterer angenommen werden, wo man will; so dass also der Weg des Lichtstrahles allemal ein dem gegebenen Polygon \(P\) eingeschriebenes Polygon \(f_1\) von gleicher Gattung und von constantem \NFolio{S2}{237}Umfange ist. Viertens befindet sich unter diesen Polygonen \(f_1\) das oben} (II) \Sp{genannte Polygon \(F_1\), welches die Grenze der Figur \(F\) darstellt, und zwar ist es dasjenige, dessen Inhalt ein Maximum ist; andererseits hat dasselbe die charakteristische Eigenschaft:} „\emph{dass die Summe seiner geraden Seiten gleich ist der Summe der ungeraden}“, \Sp{wodurch dasselbe vollkommen bestimmt ist.}

\(C\). Es ist zu bemerken, dass der erste Satz (\(A\)), bei welchem das gegebene Polygon \(P\) eine ungerade Zahl von Seiten hat, als besonderer Fall des zweiten (\(B\), 3), wo die Seitenzahl gerade ist, angesehen werden kann; denn da bei (\(A\)) zwei Umläufe stattfinden, so ist dies ebenso viel, als wenn das Polygon \(P\) die doppelte Zahl von Seiten, also \(2m\) oder \(4n+2\) Seiten hätte und nur ein Umlauf stattfände, wobei auch in der That der Bedingung in (\(B\), 3), dass \(u\) gleich \(0\) sei, genügt wird. Demgemäss gilt denn auch die folgende Construction sowohl für die Polygone \(f_1\) als \(f_2\).

Zum Behufe dieser Construction mag zuvörderst bemerkt werden:

1) dass die entsprechenden Seiten der verschiedenen Polygone \(f_1\) unter sich parallel sind (vermöge des constanten Winkels \(\alpha\));

2) dass ferner, sobald die Richtung irgend einer bestimmten Seite gefunden ist, dann die Richtungen aller übrigen Seiten als gegeben, und somit auch alle Polygone \(f_1\) als gegeben oder als gefunden zu betrachten sind;

3) und dass endlich z. B. die erste Seite \(a_1a_2\) irgend eines der Polygone \(f_1\), deren Endpuncte \(a_1\) und \(a_2\) in den zwei ersten Seiten \(A_1A_2\) und \(A_2A_3\) des Polygons \(P\) liegen, durch einen beliebigen gegebenen Punct \(p_1\) gehen kann. In der That wird diese Seite, wie folgt, gefunden:

„Aus dem gegebenen Puncte \(p_1\) fälle man auf die zweite Seite \(A_2A_3\) von \(P\) das Perpendikel \(p_1q_1\), nehme in dessen Verlängerung den Punct \(p_2\) so, dass
\[p_2q_1 = p_1q_1;\]
aus \(p_2\) fälle man auf die dritte Seite \(A_3A_4\) das Perpendikel \(p_2q_2\) und nehme in dessen Verlängerung den Punct \(p_3\) so, dass
\[p_3q_2 = p_2q_2;\]
ebenso construire man durch das Perpendikel aus \(p_3\) auf die Seite \(A_4A_5\) den Punct \(p_4\), u. s. w., bis man endlich durch das Perpendikel aus dem Puncte \(p_m\) auf die erste Seite \(A_1A_2\) zu einem Puncte \(p_{m+1}\) gelangt, welcher in der verlangten Seite \(a_1a_2\) (oder in ihrer Verlängerung) liegt, so dass also dieselbe in der durch die beiden Puncte \(p_1\) und \(p_{m+1}\) bestimmten Geraden liegen muss“.

Nach den früheren Andeutungen ist es nunmehr auch leicht, für beide Fälle das besondere Polygon \(F_1\) zu finden, sobald man durch das \NFolio{S2}{238}eben beschriebene Verfahren bereits irgend ein Polygon \(f_1\) oder \(f_2\) construirt hat.

Hat \(P\) eine ungerade Zahl von Seiten, so ergiebt sich für die Polygone \(f_2\) noch eine andere Construction aus der obigen Eigenschaft (II, 1), wonach nämlich der Winkel \(\alpha\) oder die Richtung der Seite \(a_1a_2\) aus den Winkeln des gegebenen Polygons \(P\) unmittelbar gefunden wird.

\SecKey{II16-s64}64. Folgende einfache Beispiele von den betrachteten Figuren und Sätzen (62 und 63) verdienen noch besonders erwähnt zu werden:

I. Wenn das gegebene Polygon \(P\) in (63, III, \(B\), 3) insbesondere ein Viereck \(ABCD\) ist, so muss dasselbe einem Kreise eingeschrieben sein, weil Winkel
\[A+C = B+D.\]
Die ihm eingeschriebenen Vierecke \(f_1\) vom kleinsten Umfange sind durch ein neues, etwas einfacheres Verfahren zu finden als das vorige, und zwar wird zunächst das besondere Viereck \(F_1\), dessen Inhalt ein Maximum ist, und welches die Grenze der Figur \(F\) darstellt, durch folgende Construction gefunden:

„Man ziehe in dem Vierecke \(ABCD\) die Diagonalen \(AC\) und \(BD\), fälle aus ihrem Durchschnitte \(E\) die Perpendikel \(Ea\), \(Eb\), \(Ec\) und \(Ed\) auf die Seiten des Vierecks, so sind die Fusspuncte \(a\), \(b\), \(c\) und \(d\) die Ecken des genannten Vierecks \(F_1\).“

Dieses Viereck \(F_1\) oder \(abcd\) hat auch die Eigenschaft, \Sp{dass es einem Kreise umschrieben ist, welcher \(E\) zum Mittelpunct hat.}

Die übrigen Vierecke \(f_1\) oder \(a_1b_1c_1d_1\) werden nunmehr erhalten, wenn man eine Ecke \(a_1\) beliebig annimmt und sodann die Seiten \(a_1b_1\), \(b_1c_1\), \(\ldots\) den entsprechenden Seiten \(ab\), \(bc\), \(\ldots\) des Vierecks \(abcd\) parallel zieht.

II. Wenn im obigen Satze (62) das gegebene Polygon \(P\) insbesondere ein Dreieck \(ABC\) ist, und wenn die einzuschreibende Figur \(F\) ausdrücklich auf dessen inneren Raum beschränkt sein soll, so kommen der Grenzlinie \(L\) von \(F\) folgende verschiedene Formen und Grenzen zu:

1) \Sp{Bei einer bestimmten Länge von \(L\), etwa bei \(L\) gleich \(a\), wird \(F\) der dem Dreieck eingeschriebene Kreis.}

2) \Sp{Ist \(L > a\), so besteht \(L\) aus drei, die Seiten des Dreiecks paarweise berührenden Kreisbogen von einerlei Radius, und aus drei Strecken der genannten Seiten.}

3) \Sp{Ist \(L < a\), so besteht \(L\) aus drei Bogen gleicher Kreise, welche ein dem Dreieck \(ABC\) eingeschriebenes, krummliniges Dreieck \(\alpha\beta\gamma\) bilden, und wobei jede Seite des ersteren von den beiden anstossenden Seiten des letzteren unter gleichen Winkeln geschnitten wird. Die drei Geraden, welche die Winkel des krummlinigen Dreiecks \(\alpha\beta\gamma\) hälften, treffen sich in irgend einem Puncte \(D\). Ist das gegebene Dreieck \(ABC\) spitzwinklig,} \NFolio{S2}{239}\Sp{so ist die untere Grenze von \(F\) (oder vom Dreieck \(\alpha\beta\gamma\)), nämlich \(F_1\)} (63), \Sp{dasjenige geradlinige Dreieck \(abc\), dessen Ecken in den Fusspuncten \(a\), \(b\), \(c\) der Perpendikel liegen, welche aus den Ecken des Dreiecks \(ABC\) auf die Gegenseiten gefällt werden. Das Dreieck \(abc\) hat demnach unter allen dem gegebenen Dreieck \(ABC\) eingeschriebenen Dreiecken den kleinsten Umfang; die Geraden, welche seine Winkel hälften, sind zugleich die genannten Perpendikel, die sich in einem Puncte \(D\) treffen; seine äusseren Winkel aber werden durch die Seiten des Dreiecks \(ABC\) gehälftet.}

\Sp{Bemerkung.} Die hier angegebenen Eigenschaften und Sätze vom ebenen Dreieck \(ABC\) finden in ganz analoger Weise für das sphärische Dreieck statt. In wie weit der vorige Satz (I) über das Viereck \(ABCD\), oder überhaupt die obigen Sätze (63) über die Polygone \(P\), \(f_1\) und \(f_2\) auf der Kugelfläche in analoger Weise stattfinden, oder was an deren Stelle tritt, ist noch zu untersuchen. Dass das Polygon \(F_1\), als Grenze der Figur \(F\), auf gleiche Weise existirt, ist einleuchtend, ebenso, dass zugleich sein Umfang ein Minimum ist. Auch wird, wenn man das Polygon \(F_1\) als gegeben annimmt, dann das Polygon \(P\) durch die nämliche Construction erhalten, wie oben (63, I).

\SecKey{II16-s65}65. Gleichwie bei dem obigen Satze (62) die zu beschreibende Figur \(F\) durch feste Gerade, durch die Seiten eines geradlinigen Polygons \(P\), beschränkt ward, ebenso können zu gleichem Zwecke beliebige feste Curven, oder ein Curven-Polygon \(P_1\) angewendet werden. Der Satz scheint dann allgemeiner --- aber im Grunde beruht er doch nur auf dem vorigen Satze, weshalb denn auch die Haupteigenschaften der Figur \(F\) dieselben bleiben, wie dort, nämlich: \Sp{Der Inhalt der Figur \(F\) kann nur dann ein Maximum sein, wenn 1) alle Theile ihres Umfanges, welche die auf einander folgenden festen Curven oder Seiten von \(P_1\) verbinden, Bogen gleicher Kreise sind, und 2) wenn je zwei von diesen Kreisbogen, welche an dieselbe Curve (oder Seite von) \(P_1\) anstossen, diese entweder im nämlichen Puncte und unter gleichen Winkeln treffen, oder sie in verschiedenen Puncten berühren.} Dieser Satz gilt übrigens nicht nur in der Ebene und auf der Kugelfläche, sondern er findet in analoger Weise auf jeder beliebigen krummen Fläche statt, was ich bereits schon bei einer anderen Gelegenheit ausgesprochen habe\Fn{S. „Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Akademie der Wissenschaften zu Berlin“, April 1839. Cf. Bd. II. \Go{or-f-S2-165}{S. 165} dieser Ausgabe.}. Nämlich man hat folgenden allgemeinen Satz:

\NFolio{S2}{240}„\Sp{Wenn auf irgend einer krummen Fläche \(S\) irgend eine Anzahl beliebiger Curven, oder ein Curven-Polygon \(P_1\) gegeben ist, und wenn in dasselbe eine Figur \(F\) von gegebenem Umfange so eingeschrieben werden soll, dass ihre Grenzlinie an jede Seite des Polygons \(P_1\) anstösst, so kann ihr Inhalt nur dann ein Maximum sein, wenn sie die charakteristische Eigenschaft hat,}

1) \Sp{dass die Theile ihrer Grenzlinie, welche die auf einander folgenden Curven oder Seiten von \(P_1\) verbinden, so beschaffen sind, dass, wenn man längs eines solchen Theiles an die Fläche \(S\) eine berührende abwickelbare Fläche legt und diese sodann abwickelt, jener Theil dabei in einen Kreisbogen übergeht;}

2) \Sp{dass alle diese Kreisbogen gleiche Radien haben;}

3) \Sp{und dass endlich jede Curve oder jede Seite von \(P_1\) von den beiden an sie anstossenden Theilen entweder im nämlichen Puncte getroffen und unter gleichen Winkeln geschnitten, oder in verschiedenen Puncten berührt wird.}“

\SecKey{II16-s66}66. Auch bei diesem allgemeinen Satze (65) kann die Figur \(F\) in ihrem Grenzfalle in ein Polygon \(F_1\) übergehen (63), dessen Seiten nämlich \Sp{kürzeste Linien} auf der gegebenen Fläche \(S\) sind, welche bei der vorgenannten Abwickelung in \Sp{Gerade} übergehen. Zugleich hat dieses Polygon \(F_1\) auch die Eigenschaft, dass sein Umfang im Allgemeinen ein Minimum oder Maximum ist in Beziehung auf alle Polygone, welche dem Polygon \(P_1\) in gleicher Weise mit kürzesten Linien eingeschrieben sind. Im Allgemeinen scheint auch das Umgekehrte behauptet werden zu können, nämlich: dass, wenn dem Polygon \(P_1\) ein Polygon \(F_1\) mit kürzesten Linien eingeschrieben ist, dessen Umfang ein Minimum oder Maximum wird, dass dann dasselbe zugleich auch ein Grenzfall der Figur \(F\) sei. Der folgende specielle Fall macht jedoch zum Theil hiervon eine Ausnahme.

In der Ebene insbesondere, wo \(P_1\) irgend ein System von \(m\) festen Curven oder ein Curven-Polygon ist, wird \(F_1\) ein geradliniges Polygon, und die in seinen Ecken an die respectiven Curven gelegten Tangenten bilden ein Polygon \(P\), zu welchem \(F_1\) dieselbe Beziehung hat, wie oben (63). Nämlich es muss offenbar das Polygon \(F_1\) auch in Rücksicht des Polygons \(P\) ein Grenzfall der diesem letzteren eingeschriebenen Figur \(F\) sein; der Umfang von \(F_1\) muss in Beziehung auf alle dem Polygon \(P\) eingeschriebenen Polygone ein Minimum sein; die äusseren Winkel von \(F_1\) müssen durch die Seiten von \(P\) gehälftet werden; und endlich muss, im Falle \(m\) gerade, also
\[m = 2n\]
ist, die Summe der Winkel von \(P\) mit geradem Index der Summe der \NFolio{S2}{241}Winkel mit ungeradem Index gleich sein. In diesem Falle, wo
\[m = 2n\]
muss ferner das Polygon \(F_1\) die Eigenschaft haben, dass die Summe seiner Seiten mit geradem Index gleich ist der Summe der Seiten mit ungeradem Index (63, III, \(B\), 3). Wenn daher dem Curven-Polygon \(P_1\) von \(2n\) Seiten ein Polygon \(f_1\) so eingeschrieben wird, dass sein Umfang ein Minimum oder ein Maximum ist, so folgt daraus noch nicht, dass dasselbe auch zugleich ein Grenzfall der Figur \(F\) sei; sondern dies ist nur dann möglich, wenn auch zugleich die Summe seiner Seiten mit geradem Index gleich ist der Summe seiner Seiten mit ungeradem Index. Dies ist die vorerwähnte Ausnahme; sie findet nicht statt, wenn \(m\) ungerade, also wenn
\[m = 2n+1\]
ist. In diesem Falle hat man unter anderen den folgenden speciellen Satz:

\Sp{Sollen die Ecken eines Dreiecks \(abc\) (oder \(F_1\)) beziehlich in drei festen Curven \(A\), \(B\), \(C\) (oder \(P_1\)) liegen, so ist sein Umfang nur dann ein Minimum oder Maximum, wenn die Normalen der Curven in den Ecken des Dreiecks dessen Winkel hälften und somit alle drei sich in einem Puncte treffen; oder wenn die Normale in jeder Ecke mit den Tangenten in den beiden anderen Ecken in einem und demselben Puncte zusammentrifft} (64, II).

Dieser Satz findet auf der Kugelfläche in analoger Weise statt.

\SecKey{II16-s67}67. Bei der letzten Betrachtung kann man in der Ebene noch in anderer Hinsicht zu speciellen Fällen übergehen, wie z. B. wenn statt der \(m\) festen Curven \(P_1\) eine einzige Curve \(P_1\) gegeben ist, in welche eine Figur \(F\) oder ein geradliniges Polygon \(f_1\) unter ähnlichen Bedingungen eingeschrieben werden soll. Die Eigenschaft des Polygons \(f_1\) bleibt dieselbe wie vorhin, nämlich:

\Sp{Unter allen einer gegebenen Curve \(P_1\) eingeschriebenen, geradlinigen, \(m\)-seitigen Polygonen kann nur bei demjenigen \(f_1\) der Umfang ein Minimum oder ein Maximum sein, welches die Eigenschaft hat, dass seine Winkel durch die Normalen der Curve gehälftet werden.}

Es kann hierbei die Aufgabe gestellt werden: \Sp{Für den besonderen Fall, wo die gegebene Curve \(P_1\) eine Ellipse ist, das genannte Polygon \(f_1\) vom grössten Umfange näher zu bestimmen oder zu finden.}

\SecKey{II16-s68}68. Von dem eben betrachteten Polygon \(f_1\) vom kleinsten (oder grössten) Perimeter nehme ich Anlass schliesslich noch von dem geradlinigen Polygon \(p\) zu sprechen, welches einem Curven-Polygon oder einer Curve \(P_1\) in ähnlicher Weise eingeschrieben ist, und dessen Inhalt ein Maximum oder ein Minimum sein soll. Man hat den folgenden Satz:

\NFolio{S2}{242}\Sp{Wenn ein \(m\)-seitiges, geradliniges Polygon \(p\) einem gegebenen \(m\)-seitigen Curven-Polygon (oder einer einzigen Curve) \(P_1\) eingeschrieben ist, so kann sein Inhalt nur dann ein Maximum oder ein Minimum sein, wenn die Tangente in jeder Ecke (des Polygons \(p\) an die respective Curve) mit der Diagonale, welche die zu beiden Seiten zunächst folgenden Ecken verbindet, parallel ist.}

Auf der Kugelfläche hat man einen gewissermassen analogen Satz.

Ist insbesondere \(P_1\) eine Ellipse, so sind bekanntlich zugleich unendlich viele Polygone \(p\) möglich, welche der genannten Bedingung genügen; sie haben alle unter sich gleichen Inhalt, der ein Maximum ist.

\Sp{Bemerkung.} Wie im Vorstehenden die Polygone \(f_1\) und \(p\) dem Curven-Polygon \(P_1\) eingeschrieben sind, ebenso können sie demselben umschrieben und dabei in gleicher Weise nach der charakteristischen Eigenschaft gefragt werden, welche sie haben müssen, damit entweder ihr Umfang oder ihr Inhalt ein Maximum oder ein Minimum sei.

\selectlanguage{german}\frenchspacing
\UnitStart{II17}{No. 17}{17. Maximum und Minimum, II (1841)}
\Source{Laid before the Paris Academy in 1841. German text first in these \emph{Works}, 1882; in French in \emph{J.~reine angew. Math.} 24 (1842), pp.~189--250}
\PaperTitle{\NFolio{S2}{245}Ueber Maximum und Minimum bei den Figuren in der Ebene, auf der Kugelfläche und im Raume überhaupt.}
\Center{Zweite Abhandlung.}
\Center{Hierzu Taf. XII--XIV \Go{or-fig-II17.1}{Fig. 1}--\Go{or-fig-II17.17}{17}.}
\Center{Zweite Abhandlung.}
\Head{\HeadMark{II17-h4150}{Von den ebenen und sphärischen Figuren (Fortsetzung)}Von den ebenen und sphärischen Figuren (Fortsetzung).}
Wiewohl die in der ersten Abhandlung für die ebenen und sphärischen Figuren befolgte Beweisart in Rücksicht auf Eleganz und Allgemeinheit nichts zu wünschen lässt, und obschon sie in dieser Beziehung alle folgenden Beweisarten weit übertreffen möchte, so halte ich es doch in der Hinsicht für dienlich, die letzteren hier kurz anzudeuten, weil es bei einem Gegenstande wie der gegenwärtige, welcher noch so sehr der Ausbildung bedarf, immer wünschenswerth ist, verschiedene Wege zu kennen, auf denen irgend welche Sätze sich besonders leicht oder klar darstellen lassen, um ein analoges Verfahren in anderen Fällen, wo es mit Vortheil geschehen kann, in Anwendung zu bringen. Die vielen Beweisarten sind Folgen der verschiedenen Versuche, welche ich zu Anfang meiner Untersuchungen in der Absicht unternommen habe, den Gegenstand möglichst zweckmässig und vollständig zu behandeln.

Wie bereits im Eingange der ersten Abhandlung bemerkt worden, ist von den nachfolgenden vier Beweisarten nur eine für die sphärischen Figuren gültig.

\ShortRule
\NFolio{S2}{246}\Head{\HeadMark{II17-h4154}{Zweite Beweisart. Für die ebenen und sphärischen Figuren. Erster Fundamentalsatz}Zweite Beweisart.\NL Für die ebenen und sphärischen Figuren.\NL Erster Fundamentalsatz.}
\SecKey{II17-s1}1. „\Sp{Unter allen Dreiecken über derselben Grundlinie und von gleicher Schenkelsumme hat das gleichschenklige den grössten Inhalt.}“

Ich begnüge mich, auf den Beweis dieses Satzes in der ersten Abhandlung (3) zu verweisen.

\Head{\HeadMark{II17-h4157}{Zweiter Fundamentalsatz}Zweiter Fundamentalsatz.}
\SecKey{II17-s2}2. „\Sp{Von allen Dreiecken mit demselben Winkel an der Spitze und von gleicher Schenkelsumme hat dasjenige den grössten Inhalt und zugleich die kleinste Grundlinie, welches gleichschenklig ist.}“

\Sp{Beweis.} Von den zwei Dreiecken \(ACB\) und \(DCE\) (Taf. XII \Go{or-fig-II17.1}{Fig. 1}), die den Winkel \(C\) an der Spitze gemein haben, sei das erste gleichschenklig, also
\[CA = CB,\]
und dem Satze gemäss sei
\[AC+BC = DC+EC;\]
so ist zunächst
\[AD = BE\]
und Winkel
\[\alpha = \beta.\]
Man ziehe die Gerade \(DF\) so, dass sie gleich \(DA\), so ist auch
\[DF = BE\]
und Winkel
\[\gamma = \alpha = \beta,\]
woraus man schliesst, dass die Dreiecke \(DFH\) und \(EBH\) congruent sind, also Dreieck \(DAH > EBH\) und folglich auch Dreieck
\[ACB > DCE,\]
was die erste Behauptung des Satzes ist.

\Figs{\OneFig{II17.1}{1}}
Die andere Behauptung folgt daraus, dass
\[DH = HE = \frac{1}{2}DE \text{ und } FH = HB,\]
sowie ferner, wenn \(DG\) auf \(AF\) perpendiculär,
\[AG = GF,\]
und daher
\[GH = \frac{1}{2}AB;\] \NFolio{S2}{247}im rechtwinkligen Dreieck \(DGH\) ist aber \(DH > GH\), also \(\frac{1}{2}DE > \frac{1}{2}AB\), und folglich
\[DE > AB.\]

\Sp{Bemerkung.} Wie man sieht, gilt dieser Beweis für die sphärischen Dreiecke im Allgemeinen auf übereinstimmende Weise (s. Abh. I, 16), nur bedarf der Satz einer näheren Bestimmung; nämlich es kommt darauf an, ob die gegebene Schenkelsumme 1) \Sp{kleiner}, 2) \Sp{gleich}, oder 3) \Sp{grösser} als der halbe Hauptkreis sei; denn im ersten Falle ist das gleichschenklige Dreieck ein \Sp{Maximum}, wogegen es im dritten ein \Sp{Minimum} und im zweiten keines von beiden ist, weil hier alle im Satze inbegriffenen Dreiecke gleichen Inhalt haben. In allen diesen Fällen hat aber immer das gleichschenklige Dreieck die kleinste Grundlinie.

\SecKey{II17-s3}3. \Sp{Zusätze.} I. \Sp{Von je zwei der im vorigen Satze inbegriffenen Dreiecke hat dasjenige kleineren Inhalt und zugleich die grössere Grundlinie, dessen Schenkel die grössere Differenz haben; und auch umgekehrt.}

Denn da nach dem vorigen Beweise (2) die Differenz zwischen dem gleichschenkligen Dreieck \(ACB\) (Taf. XII \Go{or-fig-II17.1}{Fig. 1}) und irgend einem ungleichschenkligen \(DCE\) aus einem gleichschenkligen Dreieck \(ADF\) besteht, dessen Schenkel
\[AD = FD = BE = \frac{1}{2}(CE-CD),\]
d. h. gleich der halben Differenz zwischen den Schenkeln des Dreiecks \(DCE\) ist, so ist klar, dass dieses Dreieck \(DCE\) um so kleiner wird, je mehr die Differenz seiner Schenkel zunimmt. --- Dass dabei zugleich auch die Grundlinie \(DE\) wächst, ersieht man aus dem rechtwinkligen Dreieck \(DGH\), dessen eine Kathete \(GH\) constant bleibt, während die andere \(GD\) mit \(AD\) gleichzeitig zunimmt, so dass folglich auch die Hypotenuse \(DH\) und somit die Grundlinie \(DE\) wachsen muss.

II. \Sp{Der Ort der Mitten (\(H\)) der Grundlinien (\(DE\)) aller im Satze} (2) \Sp{inbegriffenen Dreiecke (\(DCE\)) ist eine bestimmte Gerade, nämlich die Grundlinie \(AB\) des gleichschenkligen Dreiecks \(ACB\) selbst}\Fn{Man denke sich ein zweites ungleichschenkliges Dreieck \(D_1CE_1\), so ist \[DD_1 = EE_1,\] und der Satz kann, wie folgt, ausgesprochen werden: \NPar \Sp{Sind in zwei festen Geraden \(CA\) und \(CB\) zwei beliebige Puncte \(D\) und \(E\) gegeben, und nimmt man in denselben andere Punctepaare \(D_1\) und \(E_1\) in gleichem Abstande von den ersteren an, so dass} \[DD_1 = EE_1,\] \Sp{so ist der Ort der Mitte \(H_1\) der Geraden \(D_1E_1\) eine bestimmte Gerade \(AB\), welche die gegebenen festen Geraden unter gleichen Winkeln schneidet.} \Sp{Oder, wofern man gleichzeitig zwei Puncte \(E_1\) und \(E'\), auf entgegengesetzten Seiten von \(E\) und in gleichem Abstande annimmt, so haben die Mitten \(H_1\) und \(H'\) der Geraden \(D_1E_1\) und \(D_1E'\) beziehlich zwei bestimmte Gerade \(AB\) und \(A_1B_1\) zum Ort, welche einander unter rechten Winkeln schneiden, und von denen jede die beiden festen Geraden unter gleichen Winkeln schneidet.} \NPar Es kann ferner bemerkt werden: \Sp{Dass alle Perpendikel, welche in den Mitten \(H_1\) auf den Geraden \(D_1E_1\) errichtet werden, sich in einem bestimmten Puncte \(p\), und ebenso die Perpendikel, welche auf den Geraden \(D_1E'\) in ihren Mitten \(H'\) errichtet werden, sich in einem bestimmten Puncte \(p_1\) treffen. Nämlich die Geraden \(D_1E_1\) und \(D_1E'\) berühren in allen ihren Lagen respective zwei bestimmte Parabeln \(P\) und \(P_1\), welche die festen Geraden \(CA\), \(CB\) zu gemeinschaftlichen Tangenten, die Puncte \(p\) und \(p_1\) zu Brennpuncten und die Geraden \(AB\) und \(A_1B_1\) zu Tangenten in ihren Scheiteln haben, und deren Axen die von den festen Geraden gebildeten Winkel hälften, sich somit im Puncte \(C\) unter rechten Winkeln schneiden.}}.

\NFolio{S2}{248}III. \Sp{Unter allen Dreiecken mit demselben Winkel \(C\) an der Spitze und von gleichem Inhalte hat das gleichschenklige die kleinste Grundlinie und die kleinste Schenkelsumme, also auch den kleinsten Umfang}\Fn{Es lässt sich leicht zeigen, dass die Grundlinie\Sic{141} je zweier in diesem Satze inbegriffenen Dreiecke einander in gleichem Verhältnisse schneiden, welches dem Verhältnisse \(1:1\) so nahe kommen kann, als man will, aber es nie erreicht, so dass also keine Grundlinie von einer anderen in ihrer Mitte geschnitten werden kann, wogegen sie in jedem anderen Puncte allemal von einer, aber nur von einer geschnitten wird. Bekanntlich werden alle diese Grundlinien in ihren Mitten von einer Hyperbel berührt, welche die festen Schenkel \(CA\), \(CB\) zu Asymptoten hat. Auf der Kugelfläche ist diese berührende Curve ein sogenannter sphärischer Kegelschnitt. \NPar Es folgt weiter leicht: \Sp{Dass unter allen Dreiecken mit demselben Winkel an der Spitze, deren Grundlinien durch denselben gegebenen Punct \(H\) gehen, dasjenige den kleinsten Inhalt hat, dessen Grundlinie durch den Punct \(H\) gehälftet wird.} Denn ist (Taf. XII \Go{or-fig-II17.1}{Fig. 1}) \(H\) die Mitte der Grundlinie \(DE\), und ist \(AB\) irgend eine andere Grundlinie, so ist immer, wenn man \(DF\) so zieht, dass Winkel \(FDH\) gleich \(BEH\), Dreieck \[FDH = BEH,\] also Dreieck \(ADH > BEH\), und folglich auch Dreieck \[ACB > DCE.\]}.

Denn sei Dreieck \(ACB\) (Taf. XII \Go{or-fig-II17.2}{Fig. 2}) gleichschenklig; man denke sich irgend ein ungleichschenkliges \(D_1CE_1\) von gleichem Inhalte, so ist immer ein ihm ähnliches Dreieck \(DCE\) möglich, welches mit \(ACB\) gleiche Schenkelsumme hat; dann aber ist Dreieck \(DCE < ACB\) (2), also auch Dreieck
\[DCE < D_1CE_1,\]
und da nun \(DE > AB\) und
\[CD+CE = CA+CB,\] \NFolio{S2}{249}so ist folglich Grundlinie
\[D_1E_1 > AB,\]
und die Schenkelsumme
\[CD_1+CE_1 > CA+CB.\]

\Figs{\OneFig{II17.2}{2}}
IV. 1) \Sp{Unter allen Dreiecken mit demselben Winkel \(C\) an der Spitze und von gleichem Umfange hat das gleichschenklige den grössten Inhalt, die grösste Schenkelsumme und somit die kleinste Grundlinie.}

Denn angenommen das gleichschenklige Dreieck \(ACB\) (Taf. XII \Go{or-fig-II17.1}{Fig. 1}) habe den gegebenen Umfang, und irgend ein Dreieck \(DCE\) habe mit ihm gleiche Schenkelsumme, so hat letzteres eine grössere Grundlinie und somit auch grösseren Umfang, aber dennoch kleineren Inhalt (2); um so mehr muss es also kleiner werden, wenn man seine Grundlinie \(DE\) sich selbst parallel bewegt, bis es mit \(ACB\) gleichen Umfang erhält; auch wird dabei zugleich seine Schenkelsumme kleiner.

2) \Sp{Unter allen Dreiecken mit demselben Winkel \(C\) an der Spitze und mit dem nämlichen gegebenen Unterschiede zwischen der Schenkelsumme und der Grundlinie hat das gleichschenklige zugleich den kleinsten Inhalt und die kleinste Grundlinie.}

Dieser Satz folgt am leichtesten aus dem Satze \Go{or-II17-s3}{No. 3}, II in der ersten Abhandlung\Fn{Cf. Band II. \Go{or-f-S2-182}{S. 182} dieser Ausgabe.}. Ich habe ihn hier deshalb aufgenommen, weil er mit dem ersten (1) in eigenthümlichem Zusammenhange steht, was aus dem späteren Satze (VIII) sowie aus der folgenden Angabe erhellt:

\Sp{Bei jedem der beiden vorstehenden Sätze berühren die Grundlinien aller inbegriffenen Dreiecke einen bestimmten Kreisbogen, welcher auch von den Schenkeln des gegebenen Winkels \(C\) in seinen Endpuncten berührt wird.}

\Sp{Ist der gegebene Winkel für beide Sätze ein und derselbe, und ist der gegebene Umfang beim ersten Satz} (1) \Sp{gleich der gegebenen Differenz beim zweiten} (2), \Sp{so gehören die beiden Kreisbogen einem und demselben Kreise an;} u. s. w.

V. \Sp{Unter allen Dreiecken mit demselben Winkel \(C\) an der Spitze und mit gleichen Grundlinien hat das gleichschenklige sowohl den grössten Inhalt als die grösste Schenkelsumme.}

Denn haben wieder die Dreiecke \(ACB\) und \(DCE\) (Taf. XII \Go{or-fig-II17.1}{Fig. 1}) gleiche Schenkelsumme, und bewegt man die Grundlinie \(DE\) sich selbst parallel nach \(C\) hin, bis sie gleich \(AB\) wird, so schwindet sowohl der Inhalt als die Schenkelsumme des Dreiecks \(DCE\), und folglich müssen dieselben beziehlich kleiner sein als der Inhalt und die Schenkelsumme des gleichschenkligen Dreiecks \(ACB\).

\NFolio{S2}{250}Werden --- in Rücksicht der vorhergehenden Sätze --- die Schenkel des gegebenen Winkels \(C\) durch eine beliebige Gerade \(JK\) oder \(LM\) begrenzt, wie etwa in \Go{or-fig-II17.3}{Fig. 3} auf Taf. XII, und wird diese Gerade nebst den anliegenden Winkeln \(J\) und \(K\) oder \(L\) und \(M\) als gegeben angenommen, so ergeben sich ferner unter anderen folgende Zusätze:

\Figs{\OneFig{II17.3}{3}}
VI. \Sp{Wenn von einem Viereck \(JKBA\) oder \(LMBA\)} (Taf. XII \Go{or-fig-II17.3}{Fig. 3}) \Sp{die Grundlinie \(JK\) oder \(LM\), die beiden anliegenden Winkel \(J\) und \(K\) oder \(L\) und \(M\) nebst der Summe der anliegenden Seiten \(JA+KB\) oder \(LA+MB\) gegeben, so ist die vierte Seite \(AB\) ein Minimum und der Inhalt im Allgemeinen ein Maximum oder ein Minimum, wenn die beiden nicht gegebenen Winkel \(A\) und \(B\) einander gleich sind. Nämlich der Inhalt ist ein Maximum oder Minimum, jenachdem die Summe der gegebenen Winkel beziehlich grösser oder kleiner als \(\pi\) ist; ist aber diese Summe gerade gleich \(\pi\), so findet keines von beiden statt, sondern der Inhalt ist dann constant.} Dies folgt aus \Go{or-II17-s2}{No. 2}.

VII. \Sp{Wenn von einem Viereck \(JKBA\) oder \(LMBA\) die Grundlinie \(JK\) oder \(LM\), die anliegenden Winkel, sowie der Inhalt gegeben sind, so ist die der Grundlinie gegenüberliegende Seite \(AB\) ein Minimum und die Summe der beiden übrigen Seiten ist ein Minimum oder Maximum, wenn die beiden nicht gegebenen Winkel gleich sind. Nämlich die Summe der zwei Seiten ist ein Minimum oder Maximum, jenachdem die Summe der zwei gegebenen Winkel grösser oder kleiner als \(\pi\) ist; ist sie gleich \(\pi\), so ist jene Summe constant.} Dies folgt aus dem Satz III.

VIII. 1) \Sp{Ist von einem Viereck \(JKBA\) die Grundlinie \(JK\) nebst den anliegenden Winkeln, sowie die Summe der drei übrigen Seiten gegeben, so ist sowohl der Inhalt als die Summe der beiden an die Grundlinie anstossenden Seiten ein Maximum, dagegen die vierte Seite ein Minimum, wenn die beiden nicht gegebenen Winkel einander gleich sind} (IV, 1).

2) \Sp{Ist von einem Viereck \(LMBA\) die Grundlinie \(LM\), die daran liegenden Winkel, sowie die Differenz zwischen der Summe der an die Grundlinie anstossenden Seiten und der vierten Seite (\(LA+MB-AB\)) gegeben, so ist der Inhalt sowohl als jene Summe der zwei Seiten, sowie die vierte Seite ein Minimum, wenn die nicht gegebenen Winkel \(A\) und \(B\) gleich sind.}

Ist die Summe der gegebenen Winkel grösser als \(\pi\), also
\[L+M > \pi,\] \NFolio{S2}{251}so treffen sich die Seiten \(AL\) und \(BM\), verlängert, jenseits \(L\) und \(M\) in einem Puncte \(C_1\), und man kann dann von diesem Satze zu dem obigen (IV, 2) übergehen.

IX. \Sp{Wenn von einem Viereck \(JKBA\) oder \(LMBA\) die Grundlinie \(JK\) oder \(LM\), die beiden daran liegenden Winkel nebst der ihr gegenüberstehenden Seite \(AB\) gegeben sind, so ist die Summe der zwei übrigen Seiten, sowie der Inhalt ein Maximum oder ein Minimum (jenachdem die Summe der beiden gegebenen Winkel beziehlich grösser oder kleiner als \(\pi\) ist), wenn die zwei übrigen Winkel einander gleich sind} (V). Ist insbesondere die Summe der gegebenen Winkel gleich \(\pi\), so findet der Satz nicht statt.

\Sp{Bemerkung.} Diese verschiedenen Zusätze lassen sich auch leicht auf beliebige Vielecke und auf Curven ausdehnen; man gelangt dadurch zu Sätzen, die, für sich betrachtet, viel schwieriger scheinen als die vorstehenden, aus denen sie zu folgern sind. Es ist hier nicht der Ort, weiter darauf einzugehen.

\SecKey{II17-s4}4. I. \Sp{Wenn von einem Viereck ein Winkel und die beiden ihm gegenüberliegenden Seiten \(a\) und \(b\) gegeben sind, so ist sein Inhalt ein Maximum, wenn der Scheitel des gegebenen Winkels von den drei übrigen Ecken gleich weit absteht.}

\Sp{Beweis.} Unter der Voraussetzung, dass es ein Viereck mit dem grössten Inhalt giebt, lässt sich der Satz, wie folgt, beweisen:

Angenommen, das Viereck \(CABD\) (Taf. XII \Go{or-fig-II17.4}{Fig. 4}) habe den grössten Inhalt; \(AB\) und \(BD\) seien die gegebenen Seiten \(a\) und \(b\), und \(C\) sei der gegebene Winkel, so folgt zunächst, dass die beiden nicht gegebenen Seiten \(CA\) und \(CD\) einander gleich sein müssen. Denn zieht man die Diagonale \(AD\) und betrachtet sie für einen Augenblick als gegeben, so muss sie in dem gegebenen festen Winkel \(C\) das grösste Dreieck \(ACD\) begrenzen, weil sonst, wenn dasselbe sich vergrössern liesse, auch das Viereck \(CABD\) grösser würde (da das Dreieck \(ABD\) constant bleibt), was der Annahme widerspräche; folglich muss
\[CA = CD\]
sein (2).

\Figs{\OneFig{II17.4}{4}}
Wäre nun ferner die Diagonale \(CB\) nicht den Seiten \(CA\) und \(CD\) gleich, so müsste sie grösser oder kleiner sein, also es müsste z. B. etwa
\[CA = CE < CB \text{ oder } CA = CF > CB\]
sein. Allein wäre
\[CA = CE = CD,\]
so würde, wenn man aus der Mitte \(B_1\) von \(BE\) durch die Mitten \(H\) und \(G\) der Seiten \(AB\) und \(BD\) die Geraden \(B_1HJ\) und \(B_1GK\) zöge, Dreieck
\[JCB_1 > ACB\] \NFolio{S2}{252}und Dreieck
\[KCB_1 > DCB\]
sein (2), folglich auch Viereck \(CJB_1K > CABD\); und wenn man ferner (da nach \Go{or-II17-s2}{No. 2} \(JB_1 < AB\) und \(KB_1 < DB\)), aus \(B_1\) die Gerade
\[B_1A_1 = BA = a\]
und
\[B_1D_1 = BD = b\]
zöge, so wäre um so mehr Viereck
\[CA_1B_1D_1 > CABD,\]
was gegen die Annahme ist. Demnach kann nicht
\[CA = CE < CB\]
sein. Ebenso lässt sich zeigen, dass auch nicht
\[CA = CF > CB\]
sein kann. Folglich muss
\[CA = CB = CD\]
sein.

II. Ist der gegebene Winkel \(C\) insbesondere gleich \(\pi\), und somit \(ACD\) eine Gerade, so geht das Viereck in ein Dreieck \(ABD\) über, und man hat den folgenden Satz:

\Sp{Unter allen Dreiecken mit denselben zwei gegebenen Seiten \(a\) gleich \(AB\) und \(b\) gleich \(BD\) hat dasjenige den grössten Inhalt, in welchem die drei Ecken von der Mitte \(C\) der dritten Seite \(AD\) gleich weit abstehen; oder in welchem der Winkel \(B\) zwischen den gegebenen Seiten so gross ist wie die Summe der beiden übrigen Winkel \(A\) und \(D\).}

Dieser Satz enthält die Fundamentalsätze 6 und 14 der ersten Abhandlung.

\SecKey{II17-s5}5. \Sp{Ist in Rücksicht des vorigen Satzes} (4) \Sp{statt der einzelnen Seiten \(a\) und \(b\) deren Summe}
\[s = a+b\]
\Sp{gegeben, so ist unter derselben Bedingung der Inhalt ein Maximum, wenn noch diese Seiten gleich sind, wenn also}
\[a = b = \frac{1}{2}s\]
\Sp{ist.}

Denn zieht man die Diagonale \(AD\), so lässt sich das Dreieck \(ABD\) vergrössern, wenn nicht \(AB\) gleich \(BD\) ist (1), und dadurch wird auch zugleich das Viereck \(CABD\) grösser.

\SecKey{II17-s6}6. I. \Sp{Sind von einem Vieleck \(CABD\ldots T\) ein Winkel \(C\) und alle nicht daran liegenden Seiten \(a\), \(b\), \(c\), \(\ldots\) gegeben, so ist sein Inhalt ein Maximum, wenn der Scheitel des gegebenen} \NFolio{S2}{253}\Sp{Winkels von allen übrigen Ecken gleich weit absteht. Dieser grösste Inhalt bleibt derselbe, gleichviel in welcher Ordnung die gegebenen Seiten auf einander folgen.}

\Sp{Beweis.} Zunächst folgt in gleicher Weise wie oben beim Viereck (4), dass die den gegebenen Winkel \(C\) einschliessenden Seiten \(CA\) und \(CT\) gleich sein müssen. Nun ziehe man nach irgend einer Ecke \(P\) des Vielecks die Diagonalen \(AP\) und \(TP\), betrachte sie für einen Augenblick als gegeben und halte die darüber stehenden Segmente des Vielecks unveränderlich fest, so muss das Viereck \(CAPT\), von welchem der Winkel \(C\) und die Seiten \(AP\) und \(TP\) gegeben sind, ein Maximum und folglich
\[CA = CP = CT\]
sein (4). Da \(P\) eine beliebige Ecke ist, so schliesst man, dass die Ecke \(C\) von allen übrigen Ecken gleich weit absteht.

II. Wenn insbesondere der gegebene Winkel \(C\) gleich \(\pi\), und somit \(ACT\) eine Gerade ist, so heisst der Satz:

\Sp{Sind die Seiten \(a\), \(b\), \(c\), \(\ldots\) eines Vielecks, ausgenommen die Grundlinie \(AT\), gegeben, so ist sein Inhalt ein Maximum, wenn alle Ecken von der Mitte \(C\) der Grundlinie gleich weit abstehen, oder wenn es einem Kreise eingeschrieben ist, welcher die Grundlinie zum Durchmesser hat.}

\SecKey{II17-s7}7. Ist in Rücksicht der vorigen Sätze (6) statt der einzelnen Seiten \(a\), \(b\), \(c\), \(\ldots\) deren Summe
\[s = a+b+c+\cdots\]
gegeben, so ist der Inhalt des Vielecks ein Maximum Maximorum, wenn ausser den genannten Bedingungen noch die erfüllt wird, \Sp{dass alle diese Seiten einander gleich sind} (5).

Man hat daher beziehlich folgende Sätze:

I. \Sp{Ist von einem Vieleck ein Winkel \(C\) nebst der Summe \(s\) und der Anzahl \(m\) aller nicht daran liegenden Seiten \(a\), \(b\), \(c\), \(\ldots\) gegeben, so ist sein Inhalt ein Maximum, wenn alle diese Seiten einander gleich sind, und wenn der Scheitel des gegebenen Winkels von allen übrigen Ecken gleich weit absteht.}

II. \Sp{Sind von einem Vieleck die Summe \(s\) und die Anzahl \(m\) aller Seiten ausser der Grundlinie \(AT\), welche willkürlich ist, gegeben, so ist sein Inhalt ein Maximum, wenn jene Seiten alle gleich sind, und wenn alle Ecken von der Mitte \(C\) der Grundlinie gleich weit abstehen.}

\SecKey{II17-s8}8. Wenn ferner nur die Summe \(s\) der Seiten gegeben, die Anzahl \(m\) dagegen willkürlich ist, so folgt in gleicher Weise wie beim Satze \Go{or-II17-s26}{No. 26} der ersten Abhandlung, dass der grösste Inhalt des Vielecks immer zunimmt, wenn man die Seitenzahl \(m\) vermehrt, so dass er also ein Maximum Maximorum wird, wenn die Seitenzahl \(m\) unendlich gross gedacht \NFolio{S2}{254}wird, d. h. wenn die Summe \(s\) in einen Kreisbogen übergeht. Somit hat man folgende Sätze:

I. \Sp{Wenn von einem Vieleck ein Winkel \(C\) nebst der Summe \(s\) aller nicht daran liegenden Seiten gegeben ist, so wird der grösste Inhalt desselben immer grösser, je mehr Seiten es hat, so dass er ein Maximum Maximorum wird, wenn die Seitenzahl \(m\) unendlich gross gedacht wird, oder wenn das Vieleck in einen Kreissector übergeht} (7, I).

II. \Sp{Ist von einem Vieleck die Summe aller Seiten ausser der Grundlinie gegeben, so wird der grösste Inhalt desselben} (7, II) \Sp{immer grösser, je mehr Seiten es hat, so dass er ein Maximum Maximorum wird, wenn man die Seitenzahl unendlich gross annimmt,} d. h. \Sp{wenn das Vieleck in einen Halbkreis übergeht, welcher die willkürliche Grundlinie zum Durchmesser hat.}

III. \Sp{Ist der Umfang \(s\) eines Vielecks gegeben, so nimmt der grösste Inhalt desselben immer mehr zu, je grösser die Seitenzahl \(m\) ist, so dass er ein Maximum Maximorum wird, wenn man die Seitenzahl unendlich gross annimmt,} d. h. \Sp{wenn das Vieleck in einen Kreis übergeht.}

\Head{\HeadMark{II17-h4204}{Allgemeine Anmerkung}Allgemeine Anmerkung.}
\SecKey{II17-s9}9. Das Bisherige genügt, um zu zeigen, wie der Gegenstand nach der gegenwärtigen Beweisart sich behandeln lässt. Von hier an kann man in den Gang der ersten Beweisart einlenken, indem man vorerst die Allgemeinheit des letzten Satzes (8, III) nachweist und ihn sodann, wie dort, zum Hauptsatze macht. Mittelst der vorstehenden Sätze lässt sich leicht zeigen: „\Sp{dass der Kreis unter allen möglichen Figuren von gleichem Umfange den grössten Inhalt habe}“. Denn man denke sich irgend eine krummlinige Figur, deren Inhalt bei gegebenem Umfange ein Maximum sein soll, so muss, wenn man derselben irgend ein Viereck \(ABCD\) einschreibt und dessen Seiten, sowie die darüber stehenden Segmente der Figur als constant annimmt, auch der Inhalt dieses Vierecks ein Maximum sein; denn liesse er sich vergrössern, so nähme auch der Inhalt der ganzen Figur zu, ohne dass ihr Umfang sich änderte (da die vier Segmente constant bleiben), was der Annahme widerspräche; der Inhalt des Vierecks ist aber nur dann ein Maximum, wenn es einem Kreise eingeschrieben ist; folglich müssen je vier Puncte \(A\), \(B\), \(C\), \(D\) im Umfange der gedachten grössten Figur in einem Kreise liegen, und folglich muss dieselbe selbst ein Kreis sein.

\ShortRule
\NFolio{S2}{255}\Head{\HeadMark{II17-h4207}{Dritte Beweisart. Für die ebenen Figuren}Dritte Beweisart.\NL Für die ebenen Figuren.}
Die Eigenthümlichkeit dieser Beweisart besteht darin, dass alles aus einem einzigen einfachen Hülfssatze abgeleitet wird. Ich beschränke mich jedoch dabei bloss auf einige Sätze, nämlich auf die Ableitung der beiden Fundamentalsätze in der ersten Abhandlung (\Go{or-II17-s3}{No. 3} und \Go{or-II17-s6}{No. 6}), sowie auf die Darstellung einiger Sätze, welche, wie man weiter unten sehen wird, bei stereometrischen Figuren in analoger Weise stattfinden.

\Head{\HeadMark{II17-h4209}{Fundamentalsatz}Fundamentalsatz.}
\SecKey{II17-s10}10. \Sp{Unter allen Perpendikeln, welche aus einem gegebenen Puncte \(A\) auf alle durch einen anderen gegebenen Punct \(B\) gehenden Geraden gefällt werden, ist dasjenige ein Maximum, welches in die Gerade \(AB\) selbst fällt.} Oder:

\Sp{Unter allen Sehnen eines Kreises, welche von demselben Puncte \(A\) ausgehen, ist der Durchmesser \(AB\) ein Maximum.}

Denn im rechtwinkligen Dreieck ist die Hypotenuse grösser als jede Kathete --- und daraus folgt der Satz.

\Sp{Bemerkung.} Zunächst folgt aus diesem Satze der zweite Fundamentalsatz in der ersten Abhandlung (6). Denn ist \(AB\) die eine gegebene Seite des Dreiecks und \(BC\) die andere, deren Lage beliebig sein soll, so wird der Inhalt mit dem Perpendikel aus \(A\) auf \(BC\) zugleich ein Maximum.

\SecKey{II17-s11}11. \Sp{Unter allen Dreiecken über derselben Grundlinie und von gleichem Inhalte hat das gleichschenklige die kleinste Schenkelsumme oder den kleinsten Umfang.}

\Sp{Beweis.} Seien \(ACB\) und \(ADB\) (Taf. XII \Go{or-fig-II17.5}{Fig. 5}) zwei Dreiecke über derselben Grundlinie \(AB\) und von gleichem Inhalte; sei das erste gleichschenklig, also
\[AC = BC \text{ oder } a = b.\]
Auf diesen gleichen Schenkeln errichte man in ihren Endpuncten \(A\) und \(B\) die Perpendikel \(AM\) und \(BM\), so entsteht ein zweites gleichschenkliges Dreieck \(AMB\), indem
\[AM = BM = r\]
ist. Für die Inhaltssumme beider gleichschenkligen Dreiecke oder für den Inhalt des Vierecks \(MACB\) hat man
\[MACB = \frac{1}{2}r(a+b).\]
Fällt man aus \(M\) auf die Schenkel
\[AD = a_1 \text{ und } BD = b_1\] \NFolio{S2}{256}des ungleichschenkligen Dreiecks \(ADB\) Perpendikel, so ist jedes kleiner als \(r\) (10); man bezeichne dieselben beziehlich durch \(r-x\) und \(r-y\), so hat man für die Inhaltssumme der Dreiecke \(AMB\) und \(ADB\) oder für den Inhalt des Vierecks \(MADB\)
\[MADB = \frac{1}{2}(r-x)a_1+\frac{1}{2}(r-y)b_1 = \frac{1}{2}r(a_1+b_1)-\frac{1}{2}xa_1-\frac{1}{2}yb_1.\]
Die Vierecke \(MACB\) und \(MADB\) haben aber gleichen Inhalt, daher ist
\[r(a+b) = r(a_1+b_1)-xa_1-yb_1,\]
und folglich
\[a+b < a_1+b_1,\]
d. h. die Schenkelsumme des gleichschenkligen Dreiecks ist kleiner als die irgend eines anderen. --- (Bekanntlich giebt es einen viel einfacheren Beweis.)

\Figs{\OneFig{II17.5}{5}}
\SecKey{II17-s12}12. \Sp{Unter allen Dreiecken über derselben Grundlinie und von gleicher Schenkelsumme hat das gleichschenklige den grössten Inhalt.}

\Sp{Beweis.} Denn haben die Dreiecke \(ACB\) und \(ADB\) (Taf. XII \Go{or-fig-II17.6}{Fig. 6}), wovon das erste gleichschenklig sein soll, gleiche Schenkelsumme, ist also
\[a+b = a_1+b_1,\]
so folgt aus dem vorigen Beweise, dass
\[r(a+b) > r(a_1+b_1)-xa_1-yb_1,\]
oder Viereck \(MACB > MADB\) und folglich auch Dreieck
\[ACB > ADB.\]

\Figs{\OneFig{II17.6}{6}}
Dieser Satz liesse sich auch indirect aus dem vorigen ableiten.

Er ist, wie man sieht, der erste Fundamentalsatz in der ersten Abhandlung (3).

\SecKey{II17-s13}13. Ich übergehe hier die weitere Entwickelung und füge nur noch einige Sätze hinzu, die sich nach der gegenwärtigen Beweisart besonders einfach behandeln lassen. Zunächst ist es eine durch \Name{Pappus} uns von den Alten überlieferte Aufgabe, mit der verschiedene spätere Geometer sich beschäftigt haben, und welche zuletzt von \Name{Lhuilier} richtig beantwortet und zugleich historisch-kritisch beleuchtet worden ist; nämlich die folgende Aufgabe:

„\Sp{Wenn die Grundlinie zweier Dreiecke nebst der Summe ihrer vier Schenkel gegeben ist, die Bedingung zu finden, unter welcher die Summe ihrer Inhalte ein Maximum wird.}“

\Sp{Auflösung.} Zunächst ist klar, dass jedes der beiden Dreiecke gleichschenklig sein muss (12).

Seien \(AB\) und \(DE\) (Taf. XIII \Go{or-fig-II17.7}{Fig. 7}) die gegebenen Grundlinien und darüber die gleichschenkligen Dreiecke \(ACB\) und \(DFE\), deren vier \NFolio{S2}{257}Schenkel zusammen der gegebenen Summe \(2s\) gleich sind, also
\[2a+2b = 2s \text{ oder } a+b = s;\]
seien ferner die Dreiecke so beschaffen, dass die in den Endpuncten der Grundlinien auf den Schenkeln errichteten Perpendikel \(AM\), \(BM\) und \(DN\), \(EN\), jedes Paar bis zu ihrem gegenseitigen Durchschnitte \(M\) und \(N\) genommen, bei dem einen Dreieck so gross sind wie bei dem anderen, also dass
\[AM = BM = DN = EN = r.\]
Alsdann hat man für die Inhaltssumme der beiden Vierecke \(MACB\) und \(NDFE\) (11)
\[MACB+NDFE = r(a+b) = rs.\]
Nun denke man sich über den gegebenen Grundlinien irgend zwei andere gleichschenklige Dreiecke \(AC_1B\) und \(DF_1E\), deren Schenkel beziehlich gleich \(a_1\) und \(b_1\) sein mögen und der Bedingung der Aufgabe genügen, so dass
\[a_1+b_1 = a+b = s,\]
wobei also entweder
\[a_1 > a \text{ und } b_1 < b,\]
oder
\[a_1 < a \text{ und } b_1 > b,\]
so sind die Perpendikel aus \(M\) und \(N\) auf die Schenkel der neuen Dreiecke kleiner als \(r\); man setze dieselben beziehlich gleich \(r-x\) und gleich \(r-y\), so hat man für die Inhaltssumme der Vierecke \(MAC_1B\) und \(NDF_1E\)
\[MAC_1B+NDF_1E = (r-x)a_1+(r-y)b_1 = rs-xa_1-yb_1.\]
Wie man sieht, ist diese Summe kleiner als die vorige. Werden von jedem Paar Vierecke die beiden Dreiecke \(AMB\) und \(DNE\) fortgenommen, so folgt für die Summen der übrig bleibenden Dreiecke, dass
\[ACB+DFE > AC_1B+DF_1E,\]
d. h. dass die Inhaltssumme der Dreiecke \(ACB\) und \(DFE\) grösser ist als diejenige irgend zweier anderen Dreiecke, welche denselben gegebenen Bedingungen der Aufgabe genügen.

\Figs{\OneFig{II17.7}{7}}
\SecKey{II17-s14}14. Die Lösung der vorstehenden Aufgabe (13) liefert uns einen Satz, der sich auf nachfolgende drei Arten aussprechen lässt:

I. \Sp{Sind die Grundlinien zweier Dreiecke nebst der Summe ihrer vier Schenkel gegeben, so ist die Summe ihrer Inhalte dann ein Maximum, wenn beide Dreiecke gleichschenklig sind, und wenn die in den Endpuncten der Grundlinien auf den Schenkeln errichteten Perpendikel, bis zu ihrem gegenseitigen Durchschnitte genommen, bei dem einen Dreieck so gross sind als bei dem anderen.}

\NFolio{S2}{258}Wenn man in den beiden Dreiecken \(ACB\) und \(DFE\), welche dem Satze genügen, aus den Mitten der Schenkel auf denselben Perpendikel errichtet, so sind diese, bis zu ihrem gegenseitigen Durchschnitte genommen, in dem einen Dreieck so gross als in dem anderen, nämlich sie sind gerade die Hälfte der oben durch \(r\) bezeichneten Perpendikel (13). Daher kann der Satz auch so ausgesprochen werden:

II. \Sp{Die Inhaltssumme der in Betracht stehenden Dreiecke ist ein Maximum, wenn die aus den Mittelpuncten der den Dreiecken umschriebenen Kreise auf die Schenkel gefällten Perpendikel in beiden Dreiecken gleich sind, oder wenn die Kreise, welche die Schenkelpaare in ihren Mitten berühren, einander gleich sind.}

Zieht man die Geraden \(MC\) und \(NF\) (Taf. XIII \Go{or-fig-II17.7}{Fig. 7}), so ist Winkel
\[\alpha_1 = \alpha, \quad \beta_1 = \beta,\]
und da
\[\sin\alpha_1 = \frac{AB}{2r} \text{ und } \sin\beta_1 = \frac{DE}{2r},\]
so ist
\[AB:DE = \sin\alpha_1:\sin\beta_1 = \sin\alpha:\sin\beta,\]
das heisst:

III. \Sp{Die beiden Dreiecke, deren Inhaltssumme ein Maximum ist, haben die Eigenschaft, dass ihre Grundlinien sich verhalten wie die Sinus der daran liegenden Winkel \(\alpha\) und \(\beta\).}

Diese Eigenschaft (III) theilt \Name{Lhuilier} in seinem Werke (\emph{De relatione mutua capacitatis et terminorum figurarum} etc.) mit, bemerkend, dass er sie durch Differentialrechnung gefunden habe; er schien an der Möglichkeit eines elementar-geometrischen Beweises zu zweifeln. Durch seine Lösung widerlegte er die falschen Beantwortungen, welche seine Vorgänger für die obige Aufgabe (13) gegeben hatten.

\SecKey{II17-s15}15. I. \Sp{Sind die Grundlinien zweier beliebigen Vielecke --- eines \(m\)-Ecks und eines \(n\)-Ecks --- und ist die Summe ihrer übrigen Seiten zusammengenommen gegeben, so kann die Summe ihrer Inhalte nur dann ein Maximum sein, wenn 1) in jedem Vieleck alle Seiten, ausser der Grundlinie, einander gleich sind und zudem jedes einem Kreise eingeschrieben ist, und wenn 2) die aus den Mittelpuncten dieser Kreise auf die gleichen Seiten gefällten Perpendikel bei dem einen Vieleck so gross sind wie bei dem anderen; so dass also alle gleichen Seiten in ihren Mitten von einem Kreise berührt werden, welcher mit dem umschriebenen Kreise concentrisch ist, und dass diese zwei berührenden Kreise einander gleich sind.}

\NFolio{S2}{259}\Sp{Beweis.} Dass bei jedem der beiden Vielecke alle nicht gegebenen Seiten einander gleich sein müssen, folgt aus \Go{or-II17-s12}{No. 12}; dass aber jedes einem Kreise eingeschrieben sein muss, kann hier, als aus den beiden vorhergehenden Beweisarten bekannt vorausgesetzt werden (da wir die Entwickelung der gegenwärtigen oben (13) abgebrochen haben).

Werden von den beiden Vielecken durch Diagonalen, welche die Endpuncte irgend zweier auf einander folgenden, nicht gegebenen Seiten verbinden, zwei Dreiecke abgeschnitten, und werden diese Diagonalen, als Grundlinien der Dreiecke, sowie die Summe der vier Schenkel als gegeben angesehen, so muss die Inhaltssumme der Dreiecke ein Maximum sein; und demzufolge müssen die in den Mitten der Schenkel auf diesen errichteten Perpendikel, bis zu ihrem Durchschnitte genommen, einander gleich sein; diese Durchschnitte sind aber offenbar die Mittelpuncte der den Vielecken umschriebenen Kreise, und somit zwei feste Puncte --- woraus die Richtigkeit des Satzes folgt.

Der Satz kann ferner auch, analog dem obigen Satze \Go{or-II17-s14}{No. 14}, III, wie folgt, abgefasst werden:

II. \Sp{Die Inhaltssumme der beiden Vielecke kann nur dann ein Maximum sein, wenn jedes einem Kreise eingeschrieben ist, und in jedem alle nicht gegebenen Seiten gleich sind, und wenn ferner zwischen den gegebenen Grundlinien \(AB\), \(DE\) und den daran liegenden Winkeln \(\alpha\), \(\beta\) die folgende Proportion (Gleichung) stattfindet}
\[AB:DE = \frac{\sin\frac{m-1}{m-2}\alpha}{\cos\frac{1}{m-2}\alpha}:\frac{\sin\frac{n-1}{n-2}\beta}{\cos\frac{1}{n-2}\beta},\]
\Sp{wo \(m\) und \(n\) die Seitenzahlen der Vielecke bezeichnen.}

\SecKey{II17-s16}16. \Sp{Bemerkung.} Es ist klar, dass der vorstehende Satz (15) in ähnlicher Weise für beliebig viele Vielecke stattfindet, wenn respective ihre Seitenzahlen, ihre Grundlinien und die Summe aller ihrer übrigen Seiten zusammengenommen gegeben sind; denn die Summe ihrer Inhalte kann nur dann ein Maximum sein, wenn die Perpendikel, welche aus den Mittelpuncten der den Vielecken umschriebenen Kreise auf die nicht gegebenen Seiten gefällt werden können, in allen gleich sind. Wird bei einem der Vielecke die Seitenzahl unendlich gross vorausgesetzt, so geht dasselbe in ein Kreissegment über, dessen Radius alsdann den Perpendikeln in den übrigen Vielecken gleich sein muss. Dadurch gelangt man also auch zu den Sätzen über Kreissegmente, welche in der ersten Abhandlung bewiesen worden sind (\Go{or-II17-s52}{No. 52} und \Go{or-II17-s54}{No. 54}); und zwar stellen sich dieselben hier nur als besondere Fälle dar. Dagegen scheinen sich \NFolio{S2}{260}die gegenwärtigen allgemeineren Sätze nach keiner der übrigen Beweisarten leicht beweisen zu lassen.

\ShortRule
\Head{\HeadMark{II17-h4238}{Vierte Beweisart. Für die ebenen Figuren}Vierte Beweisart.\NL Für die ebenen Figuren.}
\SecKey{II17-s17}17. \Sp{Hülfssätze.} I. \Sp{Unter allen Linien zwischen zwei gegebenen Puncten ist die Gerade ein Minimum (die kürzeste).}

II. \Sp{Die Summe je zweier Seiten eines Dreiecks ist grösser als die dritte Seite.}

\Head{\HeadMark{II17-h4241}{Fundamentalsatz}Fundamentalsatz.}
\SecKey{II17-s18}18. I. \Sp{Die Gerade \(CD\) aus der Spitze \(C\) eines Dreiecks \(ACB\) nach der Mitte \(D\) der Grundlinie \(AB\) hälftet die Fläche des Dreiecks und ist kleiner als die halbe Summe der Schenkel, also}
\[2CD < AC+BC.\]

Der letzte Theil dieses Satzes folgt aus \Go{or-II17-s17}{No. 17}, II. Denn man verlängere \(CD\) über \(D\) hinaus, nehme darauf den Punct \(C_1\) so, dass
\[DC_1 = CD\]
und ziehe die Gerade \(AC_1\), so ist
\[AC_1 = BC,\]
und im Dreieck \(CAC_1\) ist
\[CA+AC_1 > CC_1,\]
also ist auch
\[CA+CB > 2CD.\]

II. \Sp{Die Gerade \(dD\), welche die Mitten \(d\) und \(D\) der parallelen Seiten \(ab\) und \(AB\) eines Paralleltrapezes \(AabB\) verbindet, hälftet die Fläche desselben und ist kleiner als die halbe Summe der beiden übrigen Seiten \(Aa\) und \(Bb\). Beim Parallelogramm insbesondere wird die Gerade \(dD\) gleich der halben Summe der letztgenannten Seiten, und zwar ist}
\[Dd = Aa = Bb.\]

Dieser Fall folgt als Zusatz aus dem ersten (I), wenn man hier zwischen den Schenkeln des gegebenen Dreiecks \(ACB\) eine Gerade \(ab\) mit der Grundlinie \(AB\) parallel zieht.

\SecKey{II17-s19}19. \Sp{Wird eine Figur von zwei parallelen Geraden \(AB\) und \(CD\)} (Taf. XIII \Go{or-fig-II17.8a}{Fig. 8}\(a\)) \Sp{und von zwei beliebig geformten Linien \(AC\) und \(BD\) oder \(a\) und \(b\) begrenzt, und zieht man zwischen} \NFolio{S2}{261}\Sp{diesen Linien Gerade \(xy\) den Grundlinien parallel, so ist der Ort ihrer Mitten \(z\) irgend eine bestimmte Linie \(c\), welche die Fläche der Figur hälftet, und welche im Allgemeinen kleiner ist als die halbe Summe der Linien \(a\) und \(b\). Nur in dem besonderen Falle, wo die Transversale \(xy\) constant ist, wird \(c\) der halben Summe von \(a\) und \(b\) gleich, und zwar ist dann}
\[c = a = b.\]

\Figs{\OneFig{II17.8a}{8, a}\FigGap \OneFig{II17.8b}{8, b}\FigGap \OneFig{II17.8c}{8, c}}
Denn denkt man sich die Transversalen \(xy\) in sehr kleinen Abständen auf einander folgend, so können die zwischen ihnen enthaltenen Theile der Linien \(a\) und \(b\) als geradlinig, und somit das zwischen je zwei auf einander folgenden Transversalen befindliche Flächenelement als Paralleltrapez angesehen werden; für jedes dieser Trapeze findet aber der Satz statt (18, II), daher auch für ihre Summe, d. i. für die ganze Figur.

\Sp{Bemerkung.} Der vorstehende Satz bleibt bestehen, wenn insbesondere die eine Grundlinie \(CD\) gleich \(0\) wird, wie in \Go{or-fig-II17.8a}{Fig. 8}\(b\) auf Taf. XIII; ebenso wenn beide Grundlinien \(AB\) und \(CD\) Null werden, wie in \Go{or-fig-II17.8a}{Fig. 8}\(c\) auf Taf. XIII.

\SecKey{II17-s20}20. \Sp{Soll zwischen den unbegrenzten Schenkeln eines gegebenen Winkels eine Linie von gegebener Länge gleich \(L\), aber willkürlicher Form, so gezogen werden, dass der begrenzte Raum ein Maximum sei, so kann sie nur ein Kreisbogen sein, dessen Mittelpunct im Scheitel des Winkels liegt.}

\Sp{Beweis.} Sei \(ACB\) (Taf. XIII \Go{or-fig-II17.9}{Fig. 9}) der gegebene Winkel. Nehmen wir an, die Linie \(ADB\) habe die gegebene Länge gleich \(L\) und sei so beschaffen, dass sie den möglich grössten Raum begrenzt, so folgt zunächst, dass sie, sowie die ganze Figur \(CADBC\), durch die den Winkel \(C\) hälftende Gerade \(CD\) in zwei congruente Hälften getheilt wird, so dass \(AD\) und \(BD\) oder \(a\) und \(b\) congruent und namentlich
\[CA = CB\]
ist. Denn wäre dies nicht der Fall, so gäbe es immer eine zweite Figur \(CA_1DB_1C\) die jener \(CADBC\) durchaus gleich wäre, nämlich die mit ihr zusammenfiele, wenn man sie um die Gerade \(CD\) herumbewegte, so dass also die Linie
\[A_1DB_1 = ADB\]
und einzeln
\[a_1 = a, \quad b_1 = b,\]
sowie auch die Räume \(ADB_1\) und \(A_1DB\) congruent wären. Ferner gäbe es sodann eine Linie \(DE\) oder \(c\), welche, als Ort der Mitten aller zwischen den Linien \(a\) und \(b_1\) mit der Grundlinie \(AB_1\) parallel gezogenen Geraden, den Raum \(ADB\Sic{142}\) hälftete, so dass
\[2c < a+b_1 \text{ oder } 2c < a+b\] \NFolio{S2}{262}wäre (19); und ebenso würde der Raum \(A_1DB\) durch eine gleiche Linie \(DF\) gleich \(c\) gehälftet, so dass also die Figur \(CEDFC\) mit \(CADBC\) gleichen Inhalt hätte, obschon die Linie \(EDF\) kleiner als \(ADB\), nämlich \(2c < a+b\), wäre. Dieses widerspricht aber der obigen Annahme, dass die Linie \(ADB\) den möglich grössten Raum begrenzt (indem eine Linie, die grösser ist als \(EDF\), offenbar auch einen grösseren Raum begrenzen kann als diese). Folglich müssen die Theile \(a\) und \(b\) der Linie \(ADB\) congruent und
\[CA = CB\]
sein, oder die ganze Figur \(CADBC\) muss durch die Gerade \(CD\) in zwei congruente Hälften \(CADC\) und \(CBDC\) getheilt werden.

\Figs{\OneFig{II17.9}{9}}
Nun folgt für diese Hälften \(CADC\) und \(CBDC\) in gleicher Weise, dass sie durch die Geraden \(CG\) und \(CH\), welche ihre Winkel \(ACD\) und \(BCD\) hälften und die Linien \(a\) und \(b\) in den Puncten \(G\) und \(H\) treffen (diese Puncte und jene Geraden sind in der Figur nicht gezeichnet), in congruente Theile getheilt werden, welche alle einander gleich und somit Viertel der ganzen Figur sind, so dass also
\[CA = CD = CB\]
sein muss. Dieselben Schlüsse sind weiter auf diese vier Viertel anwendbar, wodurch folgt, dass
\[CA = CG = CD = CH = CB;\]
u. s. w. Dies berechtigt zu dem Schluss, dass alle Puncte der Linie \(ADB\) gleich weit von dem Scheitel \(C\) entfernt sein müssen, was die Behauptung des Satzes ist.

\SecKey{II17-s21}21. Mit dem letzten Satze (20) können wir die gegenwärtige Beweisart beendigen. Er ist in der Art umfassend, dass alles Weitere aus ihm folgt. Nämlich zunächst folgen aus ihm die Sätze über den Halbkreis und über den ganzen Kreis, wenn der gegebene Winkel \(C\) beziehlich gleich \(\pi\) und \(2\pi\) angenommen wird. Sodann folgen die Sätze über das Kreissegment, über Kreisstücke, Vielecke, u. s. w. in gleicher Weise wie in der ersten Abhandlung\Fn{Der für einige dieser Sätze unerlässliche Hülfssatz, der oben unter \Go{or-II17-s1}{No. 1} und \Go{or-II17-s12}{No. 12} (und in der ersten Abhandlung unter \Go{or-II17-s3}{No. 3}) sich aufgestellt findet, kann nach der gegenwärtigen Beweisart auch leicht aus dem Fundamentalsatze (18, I) gefolgert werden. Man denke sich über der nämlichen Grundlinie \(AB\) auf einerlei Seite derselben zwei Dreiecke \(ACB\) und \(ADB\) mit gleicher Schenkelsumme, wovon das erste gleichschenklig ist, so dass \[AC+BC = 2AC = AD+BD.\] Auf der nämlichen Seite der Grundlinie ist allemal ein drittes, dem Dreieck \(ADB\) gleiches Dreieck \(BD_1A\) möglich, wo nämlich Seite \[BD_1 = AD \text{ und } AD_1 = BD.\] Dabei ist die Gerade \(DD_1\) parallel \(AB\), und wenn \(F\) ihre Mitte ist, so ist die Gerade \(CF\) senkrecht auf \(AB\). In Ansehung des Dreiecks \(DAD_1\) ist nun \[2AF < AD+AD_1 \quad (18, \text{I});\] und da \[2AC = AD+BD = AD+AD_1,\] so ist \[AC > AF;\] daher muss \(C\) oberhalb \(F\) liegen, und folglich das Dreieck \(ACB\) grössere Höhe und somit auch grösseren Inhalt haben, als das Dreieck \(ADB\) oder \(AD_1B\).}.

\NFolio{S2}{263}Oder man kann auch statt des Satzes (20), oder vor demselben, den Satz vom Kreise aufstellen und z. B., wie folgt, beweisen.

\Sp{Unter allen ebenen Figuren hat der Kreis bei gleichem Umfange den grössten Inhalt und bei gleichem Inhalte den kleinsten Umfang.}

1. \Sp{Beweis.} Man denke eine Figur, die bei gegebenem Umfange den möglichst grössten Inhalt haben soll. Jede Gerade \(AB\) gleich \(a\), welche ihren Umfang in zwei gleich lange Theile \(\alpha\) und \(\beta\) theilt, muss auch ihre Fläche hälften, so dass \(a\alpha\) und \(a\beta\) von gleichem Inhalte sind; denn wäre etwa
\[a\beta < a\alpha,\]
so könnte man über der festen Sehne \(a\) statt der Linie \(\beta\) eine der \(\alpha\) symmetrisch gleiche Linie \(\alpha_1\) nehmen, und dann wäre die Figur \(\alpha\alpha_1\) bei gleichem Umfange grösser als \(\alpha\beta\), was der Voraussetzung widerspräche; folglich muss
\[a\beta = a\alpha\]
sein. Wäre nun ferner \(\beta\) verschieden von \(\alpha_1\), so gäbe es zwischen \(\beta\) und \(\alpha_1\) eine dritte Linie \(\gamma\), welche kleiner als \(\frac{1}{2}(\beta+\alpha_1)\), und somit kleiner als \(\beta\), aber wo dennoch
\[a\gamma = a\beta = a\alpha_1\]
wäre (19), was offenbar wiederum der Annahme widerspräche. Folglich können \(\beta\) und \(\alpha_1\) nicht von einander verschieden sein, d. h. es muss \(\beta\) symmetrisch gleich \(\alpha\), und somit \(a\) eine Axe der Figur sein. Da die Richtung dieser Axe beliebig ist, so folgt leicht, dass die Figur ein Kreis sein muss.

2. \Sp{Beweis.} Von der, wie vorhin, bei gegebenem Umfange möglichst gross vorausgesetzten Figur schneide man mittelst einer beliebigen Sehne \(a\) ein Segment \(a\alpha\) ab, denke sich dasselbe zugleich in einer zweiten Lage in die es gelangt, wenn es um die in der Mitte auf der Sehne senkrechte Gerade herumbewegt wird. In dieser zweiten Lage des Segmentes heisse sein Bogen \(\alpha_1\). Fiele \(\alpha_1\) nicht mit \(\alpha\) zusammen, so wäre zwischen beiden eine dritte Linie \(\beta\) von der Beschaffenheit möglich, dass, während
\[2\beta < \alpha+\alpha_1 \text{ oder } \beta < \alpha,\] \NFolio{S2}{264}dennoch das Segment
\[a\beta = a\alpha \quad (19),\]
was offenbar der Voraussetzung widerstritte. Folglich muss \(\alpha_1\) ganz auf \(\alpha\) fallen, und es muss \(\alpha\) eine in Rücksicht der genannten Senkrechten symmetrische Linie sein. Daraus folgt weiter, dass die Figur ein Kreis sein muss. --- Oder werden durch zwei gleiche Sehnen \(a\) und \(b\) an beliebigen Stellen zwei Segmente \(a\alpha\) und \(b\beta\) abgeschnitten, so folgt aus gleichen Gründen (wenn man die Segmente auf einander legt), dass die Bogen \(\alpha\) und \(\beta\) gleich sein müssen; was wiederum die Natur des Kreises anzeigt.

\ShortRule
\Head{\HeadMark{II17-h4258}{Fünfte Beweisart. Für die ebenen Figuren}Fünfte Beweisart.\NL Für die ebenen Figuren.}
Diese Beweisart beruht auf dem Princip der Symmetrie. Das Maximum und Minimum wird dadurch auf interessante Weise von einer neuen Seite, nach seiner eigenthümlichen Erscheinung in der äusseren Form der Figur beleuchtet.

\Head{\HeadMark{II17-h4260}{Fundamentalsatz}Fundamentalsatz.}
\SecKey{II17-s22}22. I. \Sp{Jedes ungleichschenklige Dreieck \(ACB\)} (Taf. XIII \Go{or-fig-II17.10}{Fig. 10}) \Sp{lässt sich in ein anderes (gleichschenkliges) \(acb\) von gleichem Inhalte und gleicher Grundlinie}
\[ab = AB\]
\Sp{verwandeln, welches kleinere Schenkelsumme hat und in Bezug auf eine bestimmte Axe \(X\), die durch die Spitze \(c\) und durch die Mitte \(m\) der Grundlinie geht und auf dieser senkrecht steht, symmetrisch ist.}

\Figs{\OneFig{II17.10}{10}}
II. \Sp{Jedes Paralleltrapez \(ADEB\) lässt sich in ein anderes \(adeb\) von gleichem Inhalte und gleichen parallelen Seiten}
\[ab = AB \text{ und } de = DE\]
\Sp{verwandeln, in welchem die Summe der zwei übrigen Seiten kleiner ist, also}
\[ad+be < AD+BE,\]
\Sp{und welches in Bezug auf eine Axe \(X\), die durch die Mitten \(m\) und \(n\) der parallelen Seiten geht und auf diesen senkrecht steht, symmetrisch ist.}

Der Beweis des ersten Theiles (I) ist einfach und allgemein bekannt; der zweite folgt als Zusatz aus ihm.

\NFolio{S2}{265}Wenn im zweiten Theile (II) die gegebenen Seiten insbesondere einander gleich sind,
\[AB = DE,\]
so ist \(ADEB\) ein Parallelogramm und \(adeb\) ein Rechteck; der Satz bleibt offenbar auch für diesen Fall gültig.

\SecKey{II17-s23}23. Infolge des vorstehenden Satzes kann nun jedes gegebene convexe Polygon \(P\) in ein anderes Polygon \(P_1\) von gleichem Inhalte verwandelt werden, welches kleineren Umfang hat und in Bezug auf irgend eine Axe \(X\) symmetrisch ist. Dies mag durch folgende Beispiele anschaulich gemacht werden.

1) Es sei das gegebene Polygon zunächst ein Dreieck \(ABC\) (Taf. XIII \Go{or-fig-II17.11}{Fig. 11}). Aus den Ecken desselben fälle man auf eine beliebige Axe \(X\) Perpendikel \(Aa\), \(Bb\Sic{143}\), \(Cc\), trage das Stück \(BD\) des einen, welches innerhalb des Dreiecks liegt, symmetrisch auf die Axe \(X\), d. h. so, dass
\[bd = BD \text{ und } be = ed,\]
so hat das symmetrische Viereck \(abcd\) mit dem Dreieck \(ABC\) gleichen Inhalt, aber kleineren Umfang. Denn vermöge der Construction haben sowohl die Dreiecke \(BAD\) und \(bad\), als \(BCD\) und \(bcd\) gleichen Inhalt, aber es ist
\[ab+ad < AB+AD\]
und
\[cb+cd < CB+CD \quad (22, \text{I}),\]
woraus die Behauptung folgt.

\Figs{\OneFig{II17.11}{11}}
Mittelst einer neuen Axe \(Y\), welche zur vorigen \(X\) senkrecht ist, kann weiter das Viereck \(abcd\) auf gleiche Weise in ein anderes Viereck \(\alpha\beta\gamma\delta\) von gleichem Inhalte, aber von noch kleinerem Umfange verwandelt werden, welches in Rücksicht beider Axen symmetrisch, daher gleichseitig (also eine Raute) ist und den Durchschnitt \(\mu\) der Axen zum Mittelpuncte hat.

Demnach kann jedes gegebene Dreieck \(ABC\) mittelst zweier zu einander rechtwinkligen Axen \(X\) und \(Y\) in eine Raute \(\alpha\beta\gamma\delta\) von gleichem Inhalte aber kleinerem Umfange verwandelt werden. Dies kann aber auch mittelst einer einzigen Axe \(X\) geschehen; denn wenn die Fläche des Dreiecks \(ABC\) durch das Perpendikel \(BDe\) gehälftet wird (wenn \(D\) die Mitte der Seite \(AC\) ist), so ist \(abcd\) eine Raute.

2) Es sei ferner das gegebene Polygon \(P\) etwa ein Fünfeck \(ABCDE\) (Taf. XIV \Go{or-fig-II17.12}{Fig. 12}), so wird es durch ein gleiches Verfahren mittelst einer Axe \(X\) in ein Achteck \(abe_1cdc_1eb_1\) verwandelt, welches vermöge der correspondirenden Dreiecke und Paralleltrapeze nach \Go{or-II17-s22}{No. 22} gleichen Inhalt aber kleineren Umfang hat. --- Durch eine zu \(X\) senkrechte neue Axe \(Y\) wird dieses Achteck in ein Zwölfeck von gleichem Inhalte verwandelt, welches abermals kleineren Umfang und zudem den Durchschnitt der beiden Axen zum Mittelpuncte hat.

\Figs{\OneFig{II17.12}{12}}
\NFolio{S2}{266}3) Auf gleiche Weise wird jedes gegebene, convexe Polygon \(P\) von \(m\) Seiten mittelst einer ersten Axe \(X_1\) in ein symmetrisches Polygon \(P_1\) von gleichem Inhalte aber kleinerem Umfange verwandelt, welches im Allgemeinen und höchstens \(2m-2\) Seiten hat; ferner mittelst einer zweiten beliebigen Axe \(X_2\) in ein symmetrisches Polygon \(P_2\) von höchstens \(2(2m-2)-2\) Seiten; und fährt man so fort, so gelangt man mittelst der \(n^{\text{ten}}\) Axe \(X_n\) zu einem symmetrischen Polygon \(P_n\) von höchstens \(2^{n}(m-2)+2\) Seiten, welches bei gleichem Inhalte kleineren Umfang hat als jedes vorhergehende.

Wenn eine Axe zu der ihr vorhergehenden senkrecht angenommen wird, z. B. wenn \(X_2\) und\Sic{144} \(X_1\) senkrecht ist, so hat das Polygon \(P_2\) einen Mittelpunct \(C\) (der Durchschnitt der beiden Axen), aber höchstens nur \(2(2m-4)\) Seiten; und alsdann hat auch jedes folgende Polygon \(P_3\), \(P_4\), \(\ldots\) \(P_n\) einen Mittelpunct \(C\) und zwei zu einander senkrechte Symmetral-Axen, man mag die späteren Axen \(X_3\), \(X_4\), \(\ldots\) \(X_n\) annehmen, wie man will.

\SecKey{II17-s24}24. Diese Beispiele zeigen, wie jedes gegebene convexe Polygon \(P\) sich in ein anderes Polygon \(P_n\) von gleichem Inhalte aber kleinerem Umfange und grösserer Seitenzahl verwandeln lässt. Wird die Verwandlung oft wiederholt, so kann die Seitenzahl sehr gross und jede Seite einzeln sehr klein werden, so dass zuletzt, wenn man die Verwandlungen bis ins Unendliche fortgesetzt denkt, die Zahl der Seiten unendlich gross und jede Seite unendlich klein wird, wodurch das Polygon \(P_n\) sich irgend einer Curve nähert, oder vielmehr schlechthin in eine solche übergeht.

Da in gleichem Sinne umgekehrt jede gegebene geschlossene convexe Curve \(P\) als Polygon mit unendlich vielen unendlich kleinen Seiten anzusehen ist, so kann dieselbe auch durch das nämliche Verfahren mittelst einer beliebigen Axe \(X_1\) in eine andere Curve \(P_1\) von gleichem Inhalte aber kleinerem Umfange verwandelt werden, welche in Rücksicht der Axe \(X_1\) symmetrisch ist. Ebenso gelangt man mittelst einer zu \(X_1\) senkrechten, zweiten Axe \(X_2\) zu einer Curve von abermals kleinerem Umfange aber demselben Inhalte, welche zwei zu einander senkrechte Symmetral-Axen und somit deren Durchschnitt \(C\) zum Mittelpuncte hat. Durch fernere, beliebig gewählte Axen \(X_3\), \(X_4\), \(\ldots\) entstehen neue Curven \(P_3\), \(P_4\), \(\ldots\) von gleichem Inhalte, welche nach der Reihe immer kleineren Umfang haben, und wovon jede einen Mittelpunct und mindestens zwei zu einander rechtwinklige Symmetral-Axen hat. Durch zweckmässige Wahl der neuen Axen lassen sich die Durchmesser der Curve der Gleichheit immer näher bringen, d. h. der Unterschied zwischen dem grössten und kleinsten Durchmesser kann immer kleiner gemacht werden\Fn{So z. B. kann auf diese Weise eine gegebene Ellipse \(P\) mittelst einer einzigen gehörig gewählten Axe \(X\) in einen Kreis \(P_1\) verwandelt werden, dessen Durchmesser alle einander gleich sind. Nämlich sind \(a\), \(b\) die halben Axen der Ellipse, so construire man die Gerade \[r = \sqrt{ab},\] trage sie als Halbmesser in die Ellipse ein und nehme \(X\) darauf senkrecht an, dann wird die neue Figur \(P_1\) ein Kreis sein. Da \(r\) nach zwei verschiedenen Richtungen sich als Halbmesser in die Ellipse eintragen lässt, so kann die Axe \(X\) auch in zwei verschiedenen Richtungen der Forderung genügen.}.

\NFolio{S2}{267}Demnach kann jede geschlossene, convexe Figur \(P\), mag sie von geraden oder krummen Linien (oder von beiden Arten zugleich) begrenzt sein, unter Beibehaltung ihres Inhaltes, so lange verwandelt und dadurch ihr Umfang verkleinert werden, wie sie nach irgend einer Richtung keine Symmetral-Axe hat. Hätte aber die Figur nach jeder beliebigen Richtung eine Symmetral-Axe, oder würde sie nach einigen Verwandlungen in diesen Zustand gebracht, so bliebe alsdann bei allen folgenden Verwandlungen ihr Umfang sowohl als der Inhalt constant, oder vielmehr, es fände dann keine Verwandlung mehr statt, sondern die neue Figur würde stets der alten gleich sein.

Eine solche Figur aber, welche nach allen Richtungen Symmetral-Axen hat, muss nothwendig einen Mittelpunct \(C\) haben, in welchem sich alle Axen schneiden (denn derselbe wird nach dem Obigen schon durch irgend zwei zu einander senkrechte Axen bedingt). Ferner müssen alle Axen einander gleich sein. Denn seien \(X\), \(Y\) (Taf. XIV \Go{or-fig-II17.13}{Fig. 13}) irgend zwei Axen der Figur und sei \(Z\) diejenige Axe, welche mit ihnen gleiche Winkel bildet, also
\[\alpha = \beta,\]
so muss dem Endpuncte \(A\) der Axe \(X\) in Rücksicht der Axe \(Z\) ein solcher Punct \(D\) entsprechen, welcher sowohl im Umfange der Figur \(P\), als in der Axe \(Y\) liegt; folglich muss \(D\) Endpunct der Axe \(Y\) sein, und folglich müssen die halben Axen \(CA\) und \(CD\) (und ebenso die ganzen \(AB\) und \(DE\)) einander gleich sein. Demzufolge kann es nur eine einzige solche Figur geben, welche nach jeder Richtung eine Symmetral-Axe hat, und diese Figur ist der \Sp{Kreis}.

\Figs{\OneFig{II17.13}{13}}
\SecKey{II17-s25}25. Aus der vorstehenden Betrachtung schliesst man zunächst den folgenden

\Head{\HeadMark{II17-h4277}{Hauptsatz}Hauptsatz.}
\Sp{Unter allen Figuren von gleichem Inhalte hat der Kreis den kleinsten Umfang}; und umgekehrt: \Sp{unter allen Figuren von gleichem Umfange hat der Kreis den grössten Inhalt.}

Denn man denke sich eine Figur \(P\), welche bei gegebenem Inhalte den möglichst kleinsten Umfang habe, so muss dieselbe nach allen Richtungen symmetrisch und folglich ein Kreis sein. Denn wäre sie nach irgend einer Richtung nicht symmetrisch, so liesse sie sich mittelst einer \NFolio{S2}{268}dieser Richtung entsprechenden Axe \(X\) in eine andere Figur \(P_1\) von gleichem Inhalte aber kleinerem Umfange verwandeln, was der Voraussetzung widerspräche.

\SecKey{II17-s26}26. In Rücksicht der obigen Betrachtung (24) kann hier beiläufig noch folgende Frage aufgeworfen werden:

\Sp{Welche Form kann eine Figur möglicherweise haben, wenn sie zwei Symmetral-Axen \(X\) und \(Y\) hat, die sich unter einem beliebigen, gegebenen Winkel \(\alpha\) schneiden, und von denen jede dem Umfange der Figur in nur zwei Puncten begegnet?}

Die Erörterung dieser Frage liefert folgendes Resultat: Die Figur hat, ausser den beiden gegebenen, im Allgemeinen noch mehr Axen, und zwar entweder eine bestimmte endliche Anzahl oder unendlich viele, jenachdem beziehlich \(\alpha:\pi\) \Sp{commensurabel} oder \Sp{incommensurabel} ist.

I. Wenn \(\alpha:\pi\) commensurabel ist, etwa gleich \(1:m\), wo \(m\) eine ganze Zahl ist, so hat die Figur im Ganzen \(m\) Symmetral-Axen, die einander in demselben Puncte \(C\) schneiden, und deren Abschnitte, nach der Reihe um den Punct \(C\) herum genommen, abwechselnd einander gleich sind\Fn{Wäre \[\alpha:\pi = n:m,\] und \(n\) ebenfalls eine ganze Zahl, so hätte die Figur gleichfalls \(m\) Axen, deren Abschnitte sich ebenso verhielten, aber die gegebenen Axen \(X\) und \(Y\) würden dann nicht unmittelbar auf einander folgen, sondern es lägen \(n-1\) andere Axen zwischen ihnen.}. Der Umfang der Figur besteht aus \(2m\) gleichen Theilen, nämlich zwischen den nach gleicher Seite hin liegenden Endpuncten je zweier unmittelbar auf einander folgenden Axen liegt ein solcher Umfangstheil. Diese Theile bleiben unbestimmt, d. h. einer derselben kann willkürlich angenommen werden, kann eine beliebige gerade Linie oder Curve sein, und dann sind alle anderen durch ihn bestimmt, ihm gleich.

Uebrigens sind dabei noch zwei Fälle zu unterscheiden, ob die Zahl \(m\) \Sp{gerade} oder \Sp{ungerade} ist.

1) Ist \(m\) gerade, so ist \(C\) Mittelpunct der Figur und die \(m\) Axen sind abwechselnd einander gleich.

2) Ist \(m\) ungerade, so sind alle Axen einander gleich, ihre Abschnitte aber, in welche sie durch den Punct \(C\) getheilt werden, sind nach ihrer Aufeinanderfolge abwechselnd einander gleich (und somit sind die beiden Abschnitte jeder Axe ungleich).

II. Wenn \(\alpha:\pi\) incommensurabel ist, so hat die Figur unendlich viele Symmetral-Axen, so dass nach jeder Richtung eine solche stattfindet, woraus man schliesst, dass die Figur in diesem Falle ein \Sp{Kreis} sein muss.

Wird im Umfange der Figur irgend ein Punct \(P\) angenommen, so entspricht ihm, z. B. in Bezug auf die Axe \(X\), ein anderer Punct \(P_1\) des \NFolio{S2}{269}Umfanges, und es ist
\[CP = CP_1;\]
dem Puncte \(P_1\) entspricht weiter in Rücksicht der Axe \(Y\) ein Punct \(P_2\), und es ist
\[CP_1 = CP_2;\]
ebenso entspricht dem Puncte \(P_2\) vermöge der Axe \(X\) weiter ein Punct \(P_3\), diesem wieder vermöge der Axe \(Y\) ein Punct \(P_4\), u. s. w. bis ins Unendliche. Diese Reihe von Puncten erschöpfen den Umfang der Figur und sind alle gleich weit vom Durchschnitte \(C\) der Axen entfernt, was beweist, dass die Figur ein Kreis und \(C\) dessen Mittelpunct ist.

\ShortRule
\Head{\HeadMark{II17-h4290}{Von den Figuren im Raume. Von den prismatischen Körpern}Von den Figuren im Raume.\NL Von den prismatischen Körpern.}
\SecKey{II17-s27}27. \Sp{Der Inhalt eines beliebigen Prismas ist gleich dem Product aus der Grundfläche in die Höhe.}

\Sp{Die Seitenfläche eines senkrechten Prismas ist gleich einem Rechteck, dessen Höhe und Grundlinie beziehlich der Höhe des Prismas und dem Umfange der Grundfläche gleich sind.}

\SecKey{II17-s28}28. \Sp{Unter allen Prismen über der nämlichen Grundfläche und von gleicher Höhe hat das senkrechte die kleinste Seitenfläche oder die kleinste Oberfläche}; und umgekehrt: \Sp{unter allen Prismen über derselben Grundfläche und von gleich grosser Seitenfläche hat das senkrechte die grösste Höhe oder den grössten Inhalt.}

Ist die Grundfläche ein Polygon, so ist der Beweis dieses Satzes einleuchtend, und ist sie eine Curve, mithin der Körper ein Cylinder, so folgt der Beweis dadurch, dass man die Grundfläche als Grenze von ein- oder umschriebenen Polygonen ansieht.

\SecKey{II17-s29}29. I. \Sp{Unter allen \(n\)-seitigen Prismen hat das senkrechte regelmässige die Eigenschaft, dass es}

1) \Sp{bei gleich grosser Grundfläche und gleicher Höhe die kleinste Seitenfläche;}

2) \Sp{bei gleicher Seitenfläche und gleicher Höhe die grösste Grundfläche und den grössten Inhalt;}

3) \Sp{bei gleich grosser Grundfläche und gleich grosser Seitenfläche die grösste Höhe oder den grössten Inhalt}; und endlich

4) \Sp{bei gleicher Seitenfläche und gleichem Inhalte die kleinste Grundfläche und die grösste Höhe besitzt.}

\NFolio{S2}{270}II. \Sp{Von zwei regelmässigen, senkrechten Prismen hat dasjenige, welches grössere Seitenzahl besitzt,}

1) \Sp{bei gleich grosser Grundfläche und gleicher Höhe eine kleinere Seitenfläche;}

2) \Sp{bei gleicher Seitenfläche und gleicher Höhe eine grössere Grundfläche und grösseren Inhalt;}

3) \Sp{bei gleich grosser Grundfläche und gleich grosser Seitenfläche eine grössere Höhe oder einen grösseren Inhalt}; und endlich

4) \Sp{bei gleicher Seitenfläche und gleichem Inhalte eine kleinere Grundfläche aber grössere Höhe.}

III. \Sp{Unter allen prismatischen Körpern hat der senkrechte gerade Cylinder die Eigenschaft, dass er}

1) \Sp{bei gleich grosser Grundfläche und gleicher Höhe die kleinste Seitenfläche;}

2) \Sp{bei gleicher Seitenfläche und gleicher Höhe die grösste Grundfläche und den grössten Inhalt;}

3) \Sp{bei gleich grosser Grundfläche und gleich grosser Seitenfläche die grösste Höhe oder den grössten Inhalt}; und endlich

4) \Sp{bei gleicher Seitenfläche und gleichem Inhalte die kleinste Grundfläche und die grösste Höhe besitzt.}

\Sp{Beweis.} Zufolge des Satzes \Go{or-II17-s28}{No. 28} hat man es in allen Fällen nur mit senkrechten Prismen zu thun. Unter dieser Voraussetzung lassen sich die einzelnen Fälle, wie folgt, beweisen:

I. 1) Da die Seitenfläche gleich einem Rechteck, dessen Höhe und Grundlinie beziehlich der Höhe des Prismas und dem Umfange seiner Grundfläche gleich sind (27), und da diese Höhe gegeben ist, so wird folglich die Seitenfläche mit dem Umfange der Grundfläche gleichzeitig ein Minimum; dies tritt aber ein, wenn die Grundfläche regelmässig ist.

2) Da die Höhe und die Seitenfläche gegeben sind, so ist dadurch auch der Umfang der Grundfläche bekannt, welche also am grössten wird, wenn sie regelmässig ist.

3) Da die Seitenfläche gegeben ist, so wird die Höhe am grössten, wenn der Umfang der Grundfläche ein Minimum ist, also wenn die Grundfläche regelmässig ist.

4) Hier bemerke man zunächst, \Sp{dass bei jedem senkrechten Prisma der Inhalt, dividirt durch die Seitenfläche, gleich ist der Grundfläche, dividirt durch ihren Umfang}; da nun die zwei ersteren Grössen gegeben sind, so ist ihr Quotient \(q\) constant, und folglich müssen die Grundfläche und ihr Umfang (da sie denselben Quotienten haben) gleichzeitig kleiner oder grösser werden. Denkt man sich für \NFolio{S2}{271}einen Augenblick den Inhalt der Grundfläche gegeben, so ist ihr Umfang am kleinsten, und daher der Quotient am grössten, wenn die Grundfläche regelmässig ist; für jedes regelmässige Polygon aber ist der genannte Quotient dem\Sic{145} Radius des eingeschriebenen Kreises gleich, und wird somit mit dem Inhalte des Polygons gleichzeitig kleiner oder grösser; folglich kann nur bei einer einzigen bestimmten, regelmässigen Grundfläche \(B\) der Quotient jenem gegebenen Quotienten \(q\) gleich werden. Da nun jede andere Grundfläche, mag sie regelmässig sein oder nicht, welche kleiner als \(B\) ist, auch einen kleineren Quotienten als diese hat und somit unzulässig ist (weil der Quotient gleich \(q\) sein muss), so ist folglich \(B\) unter allen möglichen Grundflächen die kleinste.

Man kann auch, wie folgt, schliessen: Zuvörderst bemerke man, \Sp{dass der Inhalt eines senkrechten, regelmässigen Prismas gleich ist dem halben Product aus der Seitenfläche in den Radius des der Grundfläche eingeschriebenen Kreises.} Nun sei \(P\) irgend ein Prisma mit dem gegebenen Inhalte und der gegebenen Seitenfläche, und ferner sei \(P_1\) ein senkrechtes, regelmässiges Prisma mit respective gleich grosser Seitenfläche und Grundfläche; so ist zufolge des Falles 3)
\[P_1 > P.\]
Soll nun \(P_1\) bei gleicher Seitenfläche kleiner werden, bis
\[P_1 = P,\]
so muss der Radius seiner Grundfläche, und somit diese Grundfläche selbst abnehmen, woraus wiederum die Wahrheit des Theorems folgt.

II. Hier folgt der Beweis für alle vier Fälle aus den vorigen (I), wofern man dabei den Satz \Go{or-II17-s26}{No. 26} in der ersten Abhandlung berücksichtigt.

III. Diese Fälle sind eine unmittelbare Folge der vorigen (II).

\Sp{Bemerkung.} Wie die vorstehenden Sätze gewissermassen auf die früher betrachteten Eigenschaften ebener Figuren sich gründen, ebenso lassen sich viele andere Sätze über Prismen aus entsprechenden Sätzen über ebene Figuren ableiten; so z. B. kann fast die ganze Reihe von Sätzen, welche in der ersten Abhandlung über ebene Figuren enthalten sind, unmittelbar auf senkrechte Prismen von gegebener Höhe, welche die genannten Figuren zu Grundflächen haben, übertragen werden; u. s. w. Indessen sind diese Sätze keine eigenthümlich stereometrischen, weshalb ich mich mit ihrer blossen Andeutung begnüge.

\SecKey{II17-s30}30. \Sp{Unter allen vierseitigen Prismen hat der Cubus die Eigenschaft, dass er bei gleicher Oberfläche den grössten Inhalt, und bei gleichem Inhalte die kleinste Oberfläche hat.}

Denn man denke sich ein vierseitiges Prisma, welches bei gegebener Oberfläche den möglich grössten Inhalt haben soll, so muss dasselbe, wenn man für einen Augenblick seine Seitenfläche und die eine Grundfläche \NFolio{S2}{272}einzeln als gegeben ansieht, senkrecht und regelmässig, also ein Parallelepipedon mit quadratischer Grundfläche sein; und da nun die beiden übrigen Paare paralleler Seitenflächen auch als Grundflächen angesehen werden können, so müssen sie ebenfalls Quadrate, und folglich der Körper ein Cubus sein.

\Sp{Bemerkung.} In Rücksicht auf spätere Betrachtungen sind hierbei folgende charakteristische Eigenschaften hervorzuheben:

I. \Sp{Beim grössten vierseitigen Prisma mit gegebener Oberfläche ist die Seitenfläche doppelt so gross als die Summe beider Grundflächen, oder die Seitenfläche beträgt zwei Drittel und jede Grundfläche ein Sechstel von der Oberfläche.}

II. \Sp{Dieses Prisma ist einer Kugel umschrieben, welche jede seiner sechs Grenzflächen in ihrem Schwerpuncte berührt.}

\SecKey{II17-s31}31. Wenn in der Folge gesagt wird:

1) \Sp{Ein Polygon oder ein Polyeder sei der Gattung nach gegeben}, so soll dies heissen, es sei beim ersten bloss die Zahl der Seiten, oder beim anderen die Zahl der Seitenflächen nebst ihrer Gattung und Aufeinanderfolge (also auch die Zahl der Ecken nebst ihrer Gattung u. s. w.) gegeben.

2) \Sp{Ein Polygon oder ein Polyeder sei der Form nach gegeben}, so soll dies heissen, es sei irgend einem gegebenen Polygon oder Polyeder ähnlich.

\SecKey{II17-s32}32. I. \Sp{Unter allen \(n\)-seitigen Prismen hat dasjenige senkrechte und regelmässige, dessen Grundfläche ein Sechstel der Oberfläche ist, bei gleicher Oberfläche den grössten Inhalt, und bei gleichem Inhalte die kleinste Oberfläche. Auch ist dieses besondere Prisma einer Kugel umschrieben, welche jede einzelne Fläche desselben in ihrem Schwerpuncte berührt.}

II. \Sp{Giebt man der Seitenzahl \(n\) nach der Reihe alle Werthe: \(3\), \(4\), \(5\), \(6\), \(\ldots\), so haben die entsprechenden Prismen bei gleicher Oberfläche nach der Reihe immer grösseren Inhalt, und bei gleichem Inhalte immer kleinere Oberfläche}; daraus folgt also:

III. \Sp{Unter allen prismatischen Körpern hat der senkrechte Cylinder, dessen Mantelfläche viermal so gross als die Grundfläche, oder dessen Höhe dem Durchmesser der Grundfläche gleich ist, die Eigenschaft, dass bei gleicher Oberfläche sein Inhalt ein Maximum Maximorum, und bei gleichem Inhalte seine Oberfläche ein Minimum Minimorum ist.}

\Sp{Beweis.} Dass man es nur mit senkrechten, regelmässigen Prismen zu thun hat, ist aus dem Vorhergehenden klar (29).

\NFolio{S2}{273}Man denke sich in Rücksicht des ersten Falles (I) zwei senkrechte, regelmässige Prismen, ein \(n\)-seitiges \(P_n\) und ein vierseitiges \(P_4\), beide in solcher gegenseitigen Beziehung, dass sie dieselbe Höhe haben, und dass ihre Grundflächen gleichen Kreisen (oder einem und demselben Kreise) umschrieben sind. Dann verhalten sich die Inhalte der Prismen sowohl als die Oberflächen und die Grundflächen wie die Umfänge der letzteren. Daher ist mit der Oberfläche von \(P_n\) auch zugleich die Oberfläche von \(P_4\) gegeben, und wenn sodann, bei gleichzeitiger Aenderung beider Prismen, der Inhalt von \(P_4\) ein Maximum wird, so muss auch zugleich der Inhalt von \(P_n\) ein Maximum werden, und dabei muss \(P_n\) die im Satze angezeigte Eigenschaft haben, weil \(P_4\) die analoge Eigenschaft (30) besitzt.

Der Beweis für die übrigen Fälle (II und III) ergiebt sich nunmehr leicht.

\SecKey{II17-s33}33. \Sp{Wenn die Grundfläche eines dreiseitigen Prismas der Form nach} (31), \Sp{und wenn die Summe der beiden Grundflächen und einer der drei Seitenflächen gegeben ist, so ist der Inhalt ein Maximum, wenn das Prisma senkrecht (oder wenn nur die Grundflächen zu der genannten} \emph{einen} \Sp{Seitenfläche senkrecht), und wenn jede Grundfläche ein Sechstel von der gegebenen Summe ist.}

\Sp{Beweis.} Unter Voraussetzung senkrechter Prismen \(P_3\) sei \(ACB\) (Taf. XIV \Go{or-fig-II17.14}{Fig. 14}) die der Form nach gegebene, aber der Grösse nach veränderliche Grundfläche; über der Basis \(AB\) stehe diejenige Seitenfläche, welche mit den beiden Grundflächen zusammen die gegebene Summe \(S\) ausmacht; und endlich sei die Spitze \(C\) des Dreiecks zugleich der Mittelpunct eines Quadrates \(DEFG\), wovon die eine Seite \(DG\) mit der Basis \(AB\) in derselben Geraden liegt, und welches die Grundfläche eines senkrechten Prismas \(P_4\) sein soll, das mit \(P_3\) gleiche Höhe hat und sich mit diesem gleichzeitig ändert. Dann verhalten sich die Prismen \(P_3\) und \(P_4\) sowohl, als ihre Grundflächen, wie die Basis \(AB\) zum Umfange des Quadrates \(DEFG\); und ebenso verhält sich auch der von \(P_3\) gegebene Oberflächentheil \(S\) zur ganzen Oberfläche von \(P_4\); so dass also mit \(S\) auch zugleich die Oberfläche von \(P_4\) gegeben ist, und dass weiter mit \(P_4\) auch gleichzeitig \(P_3\) ein Maximum wird, woraus sofort die im Satze genannte Eigenschaft folgt.

\Figs{\OneFig{II17.14}{14}}
Der obige Satz lässt sich auch umkehren, nämlich: wenn statt der Summe \(S\) der Inhalt des Prismas gegeben ist, so ist unter denselben Bedingungen die Summe \(S\) ein Minimum. --- In gleicher Weise lassen sich die meisten nachfolgenden Sätze umkehren.

\SecKey{II17-s34}34. \Sp{Ist die Grundfläche eines \(n\)-seitigen Prismas der Form nach, und ist die ganze Oberfläche desselben gegeben, so ist der Inhalt ein Maximum, wenn es senkrecht, und wenn die Grundfläche ein Sechstel der Oberfläche ist.}

\NFolio{S2}{274}Der Beweis dieses Satzes ergiebt sich mittelst des vorigen (33). Nämlich man denke sich ausser einem senkrechten Prisma \(P_n\), dessen Grundfläche \(B_n\) die gegebene Form hat, noch ein senkrechtes, dreiseitiges Prisma \(P_3\) von gleicher Höhe und gleich grosser Grundfläche; ausserdem sei die Grundfläche \(ACB\) von \(P_3\) so beschaffen, dass ihre Grundlinie \(AB\) dem Umfange der Grundfläche \(B_n\) gleich ist, und zudem setze man fest, dass dieselbe ihre Form ebenfalls nicht ändern soll. Dann haben die Prismen gleichen Inhalt, und die Summe \(S\) der beiden Grundflächen und der über \(AB\) stehenden Seitenfläche des Prismas \(P_3\) ist gleich der gegebenen Oberfläche von \(P_n\), woraus also nach \Go{or-II17-s33}{No. 33} die Wahrheit des Satzes folgt.

\SecKey{II17-s35}35. I. \Sp{Ist die Oberfläche eines \(n\)-seitigen Prismas mit Ausnahme der einen Grundfläche gegeben, so ist der Inhalt ein Maximum, wenn es senkrecht und regelmässig, und wenn die Grundfläche halb so gross ist als die Seitenfläche.}

\Sp{Setzt man successive}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{so haben die grössten Prismen nach der Reihe immer grösseren Inhalt, so dass also der gerade Cylinder das Maximum Maximorum darstellt.}

II. \Sp{Ist der nämliche Theil der Oberfläche gegeben, und ist zudem die Grundfläche der Form nach gegeben, so ist der Inhalt des Prismas ein Maximum, wenn es senkrecht, und wenn die Grundfläche halb so gross ist wie die Seitenfläche.}

Beide Fälle folgen unmittelbar aus vorhergehenden Sätzen, wenn man das Prisma als die eine Hälfte eines anderen Prismas ansieht, welches von der Ebene der ausgeschlossenen (nicht gegebenen) Grundfläche gehälftet wird, so dass also die andere Hälfte unterhalb dieser Fläche liegt.

\SecKey{II17-s36}36. I. \Sp{Ist die Oberfläche eines \(n\)-seitigen Prismas, ausgenommen eine einzelne Seitenfläche, gegeben, so ist der Inhalt desselben ein Maximum, wenn es die eine Hälfte eines senkrechten, regelmässigen Prismas ist, welches durch jene ausgeschlossene Seitenfläche gehälftet wird, und wenn die Grundfläche ein Sechstel von dem gegebenen Flächentheil ist.}

II. \Sp{Ist die Grundfläche der Form nach gegeben, und bleiben die übrigen Bedingungen dieselben, so wird das Prisma ein Maximum, wenn es senkrecht und wenn die Grundfläche gleichfalls ein Sechstel des gegebenen Flächentheils ist.}

\SecKey{II17-s37}37. I. \Sp{Ist die Oberfläche eines \(n\)-seitigen Prismas, mit Ausnahme der einen Grundfläche und einer Seitenfläche, gegeben, so ist dasselbe ein Maximum, wenn es die eine Hälfte eines senkrechten, regelmässigen Prismas ist, welches durch} \NFolio{S2}{275}\Sp{die ausgenommene Seitenfläche gehälftet wird, und wenn die Grundfläche ein Drittel von dem gegebenen Flächentheil ist.}

II. \Sp{Und wenn zudem die Grundfläche der Form nach gegeben ist, so wird das Prisma ein Maximum, wenn es senkrecht, und wenn gleichfalls die Grundfläche ein Drittel des gegebenen Flächentheils ist.}

In ähnlicher Weise kann man noch mehr Sätze aufstellen, wie z. B. den folgenden Satz:

III. \Sp{Ist die Grundfläche eines Prismas der Form nach, und ist die Summe derselben und einer einzelnen Seitenfläche gegeben, so ist das Prisma ein Maximum, wenn die genannte Seitenfläche auf der Grundfläche senkrecht steht und doppelt so gross ist wie diese.}

Die übrigen Seitenflächen brauchen in diesem Falle nicht auf der Grundfläche senkrecht zu stehen, oder das Prisma braucht nicht senkrecht zu sein.

\SecKey{II17-s38}38. Man denke sich eine beliebige, dreiseitige, unbegrenzte, prismatische Säule.

1) Wird dieselbe von beliebigen Ebenen, die den Kanten nicht parallel sind, geschnitten, so sind die Schnitte Dreiecke \(A\), \(B\), \(C\), \(\ldots\), deren Schwerpuncte \(a\), \(b\), \(c\), \(\ldots\) alle in einer bestimmten Geraden \(Q\) liegen, welche den Kanten der Säule parallel ist.

2) Fixirt man irgend zwei Ebenen, welche von der Säule einen prismatischen Körper abschneiden und dessen Grundflächen \(A\) und \(B\) bilden, so ist bekanntlich der Inhalt dieses Körpers gleich dem Producte aus der einen oder anderen Grundfläche (\(A\) oder \(B\)) in das aus dem Schwerpuncte (\(b\) oder \(a\)) der anderen auf sie gefällte Perpendikel\Fn{Nämlich man sagt gewöhnlich, der Inhalt sei gleich dem Producte aus der einen Grundfläche in ein Drittel der Summe der aus den Ecken der anderen Grundfläche auf jene gefällten Perpendikel; die Summe dieser Perpendikel ist aber gerade dreimal so gross wie das Perpendikel aus dem genannten Schwerpuncte.}. Daher folgt weiter:

3) Hält man die eine Grundfläche, etwa \(A\), in ihrer Lage fest und lässt die andere \(B\) sich beliebig um den festen Punct \(b\) bewegen, wobei dieser stets Schwerpunct des veränderlichen Dreiecks \(B\) bleibt, so bleibt der Inhalt des Körpers constant (weil die Grundfläche \(A\) und das aus \(b\) auf sie gefällte Perpendikel sich nicht ändern); und umgekehrt, ist der Inhalt des Körpers gegeben, so muss die Grundfläche \(B\) bei allen ihren möglichen, verschiedenen Lagen, stets durch denselben festen Punct \(b\) gehen, der immer ihr Schwerpunct ist. Die Grundfläche \(B\) und das aus \(a\) auf sie gefällte Perpendikel müssen ihre Grösse gleichzeitig ändern, aber im umgekehrten Sinne; nun wird das Perpendikel ein Maximum, wenn es mit der festen Geraden \(ab\) zusammenfällt; daher muss die Grundfläche \NFolio{S2}{276}\(B\) in diesem Falle (wo sie nämlich zu der Geraden \(Q\) und somit auch zu den Kanten der Säule senkrecht ist) ein Minimum werden.

\SecKey{II17-s39}39. Von den über die dreiseitige Säule angegebenen Eigenschaften (38) gelangt man stufenweise leicht zu analogen Eigenschaften bei der \(4\), \(5\), \(6\), \(\ldots\) \(n\)-seitigen Säule, mit Einschluss des Cylinders; nämlich man gelangt zu folgenden Sätzen:

1) \Sp{Wird irgend eine unbegrenzte, prismatische Säule (mit Einschluss des Cylinders) von beliebigen Ebenen, die jedoch den Kanten derselben nicht parallel sind, geschnitten, so ist der Ort der Schwerpuncte \(a\), \(b\), \(c\), \(\ldots\) aller Durchschnittsfiguren \(A\), \(B\), \(C\), \(\ldots\) eine bestimmte, den Kanten der Säule parallele Gerade \(Q\).}

2) \Sp{Irgend zwei der genannten Ebenen schneiden von der Säule einen prismatischen Körper ab und bilden dessen Grundflächen, wie etwa \(A\) und \(B\); der Inhalt dieses Körpers ist allemal gleich dem Producte aus der einen oder anderen Grundfläche (\(A\) oder \(B\)) in das aus dem Schwerpuncte (\(b\) oder \(a\)) der anderen auf sie gefällten\Sic{146} Perpendikel.}

\Sp{Begegnen sich die Grundflächen \(A\) und \(B\) innerhalb der Säule, so besteht der Körper aus zwei Theilen, wovon der eine als negativ anzusehen ist; und fallen dabei die Schwerpuncte \(a\) und \(b\) der Grundflächen zusammen, so sind diese Theile gleich gross und somit der Inhalt des Körpers gleich \(0\), weil nämlich die genannten Perpendikel Null werden.}

3) \Sp{Hält man die eine Grundfläche \(A\) fest, während die andere \(B\) sich um ihren Schwerpunct \(b\) beliebig bewegt (der dabei immer ihr Schwerpunct bleibt} (1)\Sp{), so bleibt der Inhalt des Körpers constant}; und umgekehrt: \Sp{ist die feste Grundfläche \(A\) (oder bloss ihr Schwerpunct \(a\)) nebst dem Inhalte des Körpers gegeben, so ist zwar die Lage und Grösse der anderen Grundfläche \(B\) unbestimmt, aber bei allen ihren verschiedenen Lagen geht sie stets durch einen bestimmten Punct \(b\), welcher beständig ihr Schwerpunct ist.}

\Sp{Dabei wird der Inhalt der Grundfläche \(B\) ein Minimum, wenn sie auf den Kanten der Säule senkrecht steht}; d. h. \Sp{unter allen die gegebene Säule schneidenden Ebenen ist der Flächeninhalt des Schnittes bei derjenigen ein Minimum, welche auf den Kanten senkrecht steht; und je mehr die Ebene von dieser Lage abweicht, desto grösser wird ihr Schnitt.}

Wenn die Säule und der Inhalt des von ihr abgeschnittenen Körpers gegeben sind, so könnte gefragt werden, unter welcher Bedingung alsdann die Oberfläche oder die Seitenfläche dieses prismatischen Körpers ein \NFolio{S2}{277}Minimum sei? Die Beantwortung dieser Frage ergiebt sich leicht aus folgender Betrachtung:

Die Schwerpuncte der Umfänge aller senkrechten Schnitte liegen in einer den Kanten (sowie der Geraden \(Q\)) parallelen Geraden \(q\)\Fn{Nämlich bei je einem System paralleler Schnitte liegen die Schwerpuncte der Umfänge in einer den Kanten der Säule parallelen Geraden, die sich aber mit der Richtung des Schnittes zugleich ändert, so dass also für beliebige, nicht parallele Schnitte, jenes nicht der Fall sein kann. Daher ist denn auch der von \Name{M. Hirsch} in seinem Werke: „\emph{Sammlung geom. Aufgaben}“ Theil II. S. 216, § 163 \Go{or-II17-s4}{No. 4} aufgestellte Satz im Allgemeinen falsch, und ebenso sind mehrere in demselben Werke darauf basirte Sätze, die Fläche der Körper betreffend, unrichtig, wie z. B. die Sätze § 163 \Go{or-II17-s5}{No. 5}, \Go{or-II17-s6}{6}; § 164; § 191 und § 192. Der Satz § 175 ist zufällig richtig, trotzdem er aus demselben falschen Principe geschlossen wird. Die Sätze § 176 und § 177 sind unverständlich abgefasst, es bleibt deshalb unentschieden, ob sie falsch oder richtig sind.}. Sind \(\alpha\) und \(\beta\) die Puncte, in welchen dieselbe von den beliebigen Grundflächen \(A\) und \(B\) geschnitten wird, und bezeichnet \(P\) den Umfang des senkrechten Schnittes, so ist die Seitenfläche gleich \(\alpha\beta.P\). Drehen sich die Grundflächen \(A\) und \(B\) beliebig um die festen Puncte \(\alpha\) und \(\beta\), so bleibt die Seitenfläche constant; sie besteht aus zwei Theilen, wovon der eine als negativ anzusehen ist, wenn \(A\) und \(B\) sich innerhalb der Säule kreuzen; und sie wird gleich \(0\), wenn \(\alpha\) und \(\beta\) zusammenfallen; dabei kann in allen diesen Fällen das Volumen des Körpers beliebig gross oder klein werden, indem der Abstand der Puncte \(a\) und \(b\), in welchen \(A\) und \(B\) die Gerade \(Q\) schneiden, jede Grösse haben kann.

Sind umgekehrt die Puncte \(a\) und \(b\) fest, und somit das Volumen constant, so ist klar, dass dann die Seitenfläche \Sp{jede beliebige Grösse haben kann}, jenachdem die Länge von \(\alpha\beta\) beschaffen ist.

Fallen insbesondere die Geraden \(Q\) und \(q\) auf einander, und gehen die Grundflächen \(A\) und \(B\) durch zwei feste Puncte \(a\) und \(b\) (oder \(\alpha\) und \(\beta\)) derselben, so bleibt das Volumen sowohl als die Seitenfläche constant, die Grundflächen mögen ihre Lage ändern, wie man will. Dieser Zustand, dass \(Q\) und \(q\) zusammenfallen, findet unter anderen in folgenden zwei Fällen statt:

1. wenn die Säule regelmässig, d. h. wenn der zu ihren Kanten (oder zu \(Q\)) rechtwinklige Schnitt ein regelmässiges Vieleck ist;

2. wenn \(Q\) eine Central-Axe der Säule ist, d. h. wenn jeder Schnitt ein solches Polygon ist, welches einen Mittelpunct (und somit eine gerade Zahl von Seiten) hat. Zu diesem zweiten Falle bietet der elliptische Cylinder ein Beispiel.

Werden insbesondere die schneidenden Ebenen oder Grundflächen \(A\) und \(B\) parallel angenommen, so folgen weiter leicht nachstehende Sätze:

4) \Sp{Ist die prismatische Säule nebst dem Abstande der parallelen schneidenden Ebenen (oder Grundflächen) \(A\) und \(B\)} \NFolio{S2}{278}\Sp{von einander gegeben, so ist der Inhalt des abgeschnittenen Körpers ein Minimum, wenn die Ebenen zu den Kanten der Säule senkrecht sind.}

5) \Sp{Ist die Säule einer Kugel umschrieben, und sollen die parallelen Grundflächen \(A\) und \(B\) ebenfalls die Kugel berühren, so ist der Körper unter derselben Bedingung ein Minimum.}

6) \Sp{Unter allen einer Kugel umschriebenen, \(n\)-seitigen Prismen hat das senkrechte, regelmässige den kleinsten Inhalt, sowie die kleinste Oberfläche, kleinste Seitenfläche und kleinste Grundfläche.} Und weiter:

7) \Sp{Setzt man}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{so haben die entsprechenden Prismen nach der Reihe immer kleineren Inhalt, sowie kleinere Oberfläche, Seitenfläche und Grundfläche; so dass also unter allen der gegebenen Kugel umschriebenen Prismen dem senkrechten geraden Cylinder ein Minimum Minimorum des Inhalts sowohl, als der Oberfläche, Seitenfläche und Grundfläche zukommt.}

\Head{\HeadMark{II17-h4370}{Von den pyramidalischen Körpern}Von den pyramidalischen Körpern.}
\SecKey{II17-s40}40. I. \Sp{Ist die Grundfläche einer Pyramide einem Kreise umschrieben und gegeben, und ist ferner die Höhe (oder der Inhalt) der Pyramide gegeben, so ist die Summe ihrer Seitenflächen dann ein Minimum, wenn die Pyramide einem geraden Kegel umschrieben ist.}

Ist umgekehrt statt der Höhe (oder dem Inhalte) die Summe der Seitenflächen gegeben, so ist unter der nämlichen Bedingung die Höhe (oder der Inhalt) ein Maximum. Dergleichen Umkehrungen werden wir in der Folge meist mit Stillschweigen übergehen.

\Sp{Beweis.} Sei \(B\) die gegebene Grundfläche und \(C\) der ihr eingeschriebene Kreis. Ueber \(C\) denke man sich den geraden Kegel \(K\) mit der gegebenen Höhe, und über \(B\) die ihm umschriebene Pyramide \(P\), deren Seitenflächen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) heissen mögen. Ferner denke man sich einen zweiten Kegel \(\mathfrak{k}\), welcher den ersten im Kreise \(C\) orthogonal schneidet und somit auf der anderen Seite der Grundfläche steht; jeder heisse der \Sp{Polar-Kegel} des anderen; die Länge der Kanten des Kegels \(\mathfrak{k}\) sei gleich \(r\). Endlich denke man sich noch die dem Kegel \(\mathfrak{k}\) umschriebene Pyramide \(p\) über der Grundfläche \(B\); ihre Seitenflächen berühren den Kegel \(\mathfrak{k}\) in solchen Kanten, welche respective auf den Seitenflächen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) von \(P\) perpendikulär sind. Der aus beiden Pyramiden \(P\) und \(p\) zusammengesetzte \NFolio{S2}{279}Körper kann auch als aus einer Reihe dreiseitiger Pyramiden bestehend angesehen werden, welche die Seitenflächen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) von \(P\) zu Grundflächen haben, deren Spitzen sämmtlich im Scheitel von \(p\) (oder \(\mathfrak{k}\)) liegen, und deren Höhen alle gleich \(r\) (nämlich die genannten perpendikulären Kanten) sind. Daher hat man
\[P+p = \frac{1}{3}r(\alpha+\beta+\gamma+\cdots).\]

Nun sei \(P_1\) irgend eine dritte Pyramide über der Grundfläche \(B\), mit \(P\) auf gleicher Seite und von gleicher Höhe, und somit auch von gleichem Inhalte, so bilden \(P_1\) und \(p\) zusammen einen Körper, der ebenso aus dreiseitigen Pyramiden besteht, welche die Seitenflächen \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\ldots\) von \(P_1\) zu Grundflächen haben, und deren Spitzen im Scheitel von \(p\) vereinigt sind; aber ihre Höhen sind im Allgeneinen\Sic{147} alle kleiner als \(r\), nur in besonderen Fällen kann eine oder zwei derselben höchstens gleich \(r\) sein; bezeichnen wir dieselben durch \(r-z\), \(r-y\), \(r-x\), \(\ldots\), so hat man
\[\begin{aligned} P_1+p &= \frac{1}{3}(r-z)\alpha_1+\frac{1}{3}(r-y)\beta_1+\frac{1}{3}(r-x)\gamma_1+\cdots \\ &= \frac{1}{3}r(\alpha_1+\beta_1+\gamma_1+\cdots)-\frac{1}{3}(z\alpha_1+y\beta_1+x\gamma_1+\cdots), \end{aligned}\]
und daher, da \(P_1\) gleich \(P\),
\[r(\alpha+\beta+\gamma+\cdots) = r(\alpha_1+\beta_1+\gamma_1+\cdots)-(z\alpha_1+y\beta_1+x\gamma_1+\cdots),\]
woraus folgt, dass
\[\alpha+\beta+\gamma+\cdots < \alpha_1+\beta_1+\gamma_1+\cdots,\]
d. h. dass \(P\) die kleinste Summe der Seitenflächen hat.

II. Da der Kegel \(K\) immer als Grenze der Pyramide \(P\) anzusehen ist, wofern man bei dieser die Zahl der Seitenflächen unendlich gross und ihre Grundlinien (d. i. die Seiten von \(B\)) unendlich klein werden lässt, so gilt der vorstehende Satz in gleicher Weise auch für den Kegel, nämlich:

\Sp{Unter allen Kegeln über demselben Kreise \(C\) als Grundfläche und von gleicher Höhe (oder Inhalt) hat der gerade die kleinste Mantelfläche.}

\SecKey{II17-s41}41. I. \Sp{Sind die Grundflächen \(B\) und \(B_1\) zweier Pyramiden respective Kreisen umschrieben und gegeben, und ist ferner die Summe ihrer Volumina gegeben, so ist die Summe ihrer Seitenflächen, zusammengenommen, nur dann ein Minimum, wenn}

1) \Sp{die Pyramiden geraden Kegeln \(K\) und \(K_1\) umschrieben sind, und wenn}

2) \Sp{die diesen Kegeln entsprechenden Polar-Kegel \(\mathfrak{k}\) und \(\mathfrak{k}_{1}\)} (40) \Sp{gleiche Kanten (\(r\) gleich \(r_1\)) haben.}

Der Beweis dieses Satzes ergiebt sich leicht, wenn man den vorigen Satz (40) berücksichtigt; er ist dem für den entsprechenden Fall bei ebenen Figuren analog (13).

\NFolio{S2}{280}Der Satz findet auch für Kegel statt, im Falle nämlich die gegebenen Grundflächen Kreise sind. Auch lässt er sich unmittelbar auf beliebig viele pyramidalische Körper ausdehnen, so dass man den folgenden Satz hat:

II. \Sp{Sind die Grundflächen beliebig vieler Pyramiden gegeben, ist jedoch jede entweder einem Kreise umschrieben oder selbst ein Kreis, und ist ferner die Summe der Seitenflächen aller Pyramiden gegeben, so kann die Summe ihrer Inhalte nur dann ein Maximum sein, wenn}

1) \Sp{alle Pyramiden geraden Kegeln umschrieben, oder theils selbst gerade Kegel sind, und wenn}

2) \Sp{die diesen Kegeln entsprechenden Polar-Kegel alle gleiche Kanten haben.}

Ein besonderer Fall des ersten Satzes (I) mag noch erwähnt werden, derjenige nämlich, wo die beiden Pyramiden über der nämlichen Grundfläche aber auf entgegengesetzten Seiten derselben stehen, so dass sie zusammen eine sogenannte Doppelpyramide bilden. Für diesen Fall heisst der Satz:

III. \Sp{Ist die Grundfläche einer Doppelpyramide einem Kreise umschrieben und gegeben, und ist ferner ihre Oberfläche gegeben, so ist ihr Inhalt ein Maximum, wenn sie einem geraden, symmetrischen Doppelkegel umschrieben und daher selbst symmetrisch ist, so dass die beiden einfachen Pyramiden, aus denen sie besteht, symmetrisch gleich sind.}

\SecKey{II17-s42}42. I. \Sp{Sind von zwei rechtwinkligen Dreiecken von jedem eine Kathete und ist die Summe der beiden übrigen Katheten gegeben, so ist die Summe der Hypotenusen ein Minimum, wenn die Dreiecke ähnlich sind.}

Denn sind \(AB\) und \(DE\) oder \(a\) und \(c\) (Taf. XIV \Go{or-fig-II17.15}{Fig. 15}) die einzeln gegebenen Katheten, und ist \(BE\) die gegebene Summe der zwei übrigen Katheten \(b\) und \(d\), so ist, da die Puncte \(A\), \(D\) nebst der Geraden \(BE\) fest sind, die Summe der Hypotenusen \(z+y\) ein Minimum, wenn Winkel
\[\alpha = \gamma,\]
also wenn die Dreiecke \(ABC\) und \(DEC\) ähnlich sind.

\Figs{\OneFig{II17.15}{15}}
II. Aus der Aehnlichkeit der Dreiecke folgt:
\[a:b:z = c:d:y. \tag{\(\alpha\)}\]
Man setze
\[\left\{\begin{aligned} ma &= m_1a_1, & mc &= n_1c_1, \\ mb &= m_1b_1, & md &= n_1d_1, \\ mz &= m_1z_1, & my &= n_1y_1, \end{aligned}\right. \tag{\(\beta\)}\]
wo \(m\), \(m_1\) und \(n_1\) beliebige gegebene Gerade sind, so sind auch \(a_1\) und \(c_1\) bekannte Gerade, wogegen \(b_1\) und \(d_1\) nicht einzeln bestimmt sind, sondern \NFolio{S2}{281}nur die Summe \(m_1b_1+n_1d_1\) ist constant, nämlich gleich \(m(b+d)\), wo \(m\) und \(b+d\) gegebene Gerade sind. Endlich folgt für \(z_1\) und \(y_1\), dass \(m_1z_1+n_1y_1\) mit der Summe \(z+y\) gleichzeitig ein Minimum wird, indem
\[m_1z_1+n_1y_1 = m(z+y)\]
ist.

Da vermöge der Gleichungen (\(\alpha\)) und (\(\beta\))
\[a_1:b_1:z_1 = c_1:d_1:y_1 = a:b:z = c:d:y, \tag{\(\gamma\)}\]
so können \(a_1\), \(b_1\), \(z_1\) und \(c_1\), \(d_1\), \(y_1\) als die Seiten zweier rechtwinkligen, ähnlichen Dreiecke angesehen werden, welche zugleich den vorigen Dreiecken, die \(a\), \(b\), \(z\) und \(c\), \(d\), \(y\) zu Seiten haben, ähnlich sind. Man hat daher den folgenden allgemeineren Satz:

\Sp{Sind von zwei rechtwinkligen Dreiecken von jedem eine Kathete \(a_1\) und \(c_1\), und ist die Summe der Rechtecke der beiden anderen Katheten \(b_1\) und \(d_1\) in gegebene Gerade \(m_1\) und \(n_1\) (also \(m_1b_1+n_1d_1\)) gegeben, so ist die Summe der Rechtecke der Hypotenusen \(z_1\) und \(y_1\) in die nämlichen Geraden \(m_1\) und \(n_1\) ein Minimum, wenn die Dreiecke ähnlich sind.}

Es ist leicht zu sehen, dass der Satz noch etwas allgemeiner existirt, wenn nämlich die Dreiecke statt der rechten Winkel \(B_1\) und \(E_1\) beliebige gegebene Winkel haben; die Bedingung ist dann nur: dass die den gegebenen Seiten \(a_1\) und \(c_1\) gegenüberliegenden Winkel \(\alpha_1\) und \(\gamma_1\) gleich sein müssen.

III. Der Satz ist auch unmittelbar auf mehr Dreiecke auszudehnen, nämlich:

\Sp{Sind von beliebig vielen rechtwinkligen Dreiecken von jedem eine Kathete \(a\), \(c\), \(e\), \(\ldots\), und ist die Summe der Rechtecke der übrigen Katheten \(b\), \(d\), \(f\), \(\ldots\) in gegebene Gerade \(m\), \(n\), \(o\), \(\ldots\), also die Summe}
\[\beta = mb+nd+of+\cdots,\]
\Sp{gegeben, so ist die Summe der Rechtecke der Hypotenusen \(z\), \(y\), \(x\), \(\ldots\) in die nämlichen Geraden, also die Summe}
\[\mu = mz+ny+ox+\cdots,\]
\Sp{ein Minimum, wenn die Dreiecke ähnlich sind.}

\Sp{Wenn insbesondere die gegebenen Katheten gleich sind, wenn}
\[a = c = e = \cdots,\]
\Sp{so sind auch die Dreiecke gleich, daher auch}
\[b = d = f = \cdots\]
\Sp{und}
\[z = y = x = \cdots,\]
\Sp{und sodann hat das Minimum \(\mu\) immer denselben constanten} \NFolio{S2}{282}\Sp{Werth, mag die Zahl der Dreiecke kleiner oder grösser angenommen werden, wofern nur \(a\), sowie \(\beta\) und}
\[\sigma = m+n+o+\cdots\]
\Sp{unverändert bleiben.}

Denn durch
\[\beta = b\sigma\]
ist alsdann \(b\), und durch \(a\) und \(b\) ist weiter \(z\) bestimmt, so dass
\[\mu = z\sigma\]
constant sein muss.

\SecKey{II17-s43}43. \Sp{Wenn zwei Pyramiden von gleicher Höhe gleich grosse Grundflächen von gleichem Umfange haben, und wenn nur die eine einem geraden Kegel umschrieben ist, so hat sie kleinere Seitenfläche als die andere; oder sind beide Pyramiden geraden Kegeln umschrieben, so haben sie gleich grosse Seitenflächen, und die Kegel sind gleich.}

Und ferner:

\Sp{Pyramiden, welche demselben geraden Kegel umschrieben sind, und deren Grundflächen entweder gleichen Inhalt oder gleichen Umfang haben, haben gleiche\Sic{148} grosse Seitenflächen.}

Bezeichnet man die Höhe einer der genannten Pyramiden durch \(a\), ihre Grundfläche durch \(\beta\), die Seiten derselben durch \(m\), \(n\), \(o\), \(\ldots\), die aus dem Fusspuncte der Höhe \(a\) auf diese Seiten gefällten Perpendikel durch \(b\), \(d\), \(f\), \(\ldots\), und den Umfang derselben, nämlich \(m+n+o+\cdots\), durch \(\sigma\), die Höhen der einzelnen Seitenflächen durch \(z\), \(y\), \(x\), \(\ldots\), und endlich die ganze Seitenfläche durch \(\mu\), so folgt dieser Satz, wie leicht zu sehen, unmittelbar aus dem besondern Falle des vorigen Satzes (42, III).

Den gegenwärtigen Satz nebst dem vorigen Hülfssatze verdankt man \Name{Lhuilier}. Hier sind sie nur etwas anders vorgetragen.

\SecKey{II17-s44}44. \Sp{Unter allen \(n\)-seitigen Pyramiden von gleicher Höhe hat die regelmässige bei gleich grosser Grundfläche die kleinste Seitenfläche, und bei gleich grosser Seitenfläche die grösste Grundfläche und den grössten Inhalt.} Und: \Sp{Unter allen \(n\)-seitigen Pyramiden von gleich grosser Grundfläche und gleich grosser Seitenfläche hat die regelmässige die grösste Höhe oder den grössten Inhalt.} U. s. w.

Der Beweis dieses Satzes ergiebt sich leicht.

\SecKey{II17-s45}45. \Sp{Von zwei Pyramiden, welche geraden Kegeln umschrieben sind und gleiche Höhe und gleich grosse Grundflächen haben, hat diejenige kleinere Seitenfläche, deren Grundfläche dem grösseren Kreise umschrieben ist.}

Heissen die Pyramiden \(P\) und \(P_1\), ihre Seitenflächen \(\mu\) und \(\mu_1\), und sei die Grundfläche von \(P\) dem grösseren Kreise umschrieben. Aus den \NFolio{S2}{283}Mittelpuncten der den Grundflächen eingeschriebenen Kreise fälle man Perpendikel \(p\) und \(p_1\) auf die Seitenflächen, so ist offenbar
\[p > p_1;\]
und da nun
\[P = \frac{1}{3}p\mu, \quad P_1 = \frac{1}{3}p_1\mu_1\]
und nach Voraussetzung \(P\) gleich \(P_1\), so muss
\[\mu < \mu_1\]
sein.

\SecKey{II17-s46}46. \Sp{Unter regelmässigen Pyramiden von gleicher Höhe und gleich grossen Grundflächen hat immer diejenige die kleinere Seitenfläche, deren Grundfläche mehr Seiten hat, so dass also der gerade Kegel unter allen die kleinste Seitenfläche besitzt} (45). Oder: \Sp{Unter allen pyramidalischen Körpern von gleicher Höhe hat der gerade Kegel die Eigenschaft, dass bei gleichem Volumen seine Seitenfläche ein Minimum Minimorum, und bei gleicher Seitenfläche sein Inhalt (oder seine Grundfläche) ein Maximum Maximorum ist.} U. s. w.

\SecKey{II17-s47}47. I. \Sp{Unter allen Tetraëdern hat das regelmässige die Eigenschaft, dass es bei gleicher Oberfläche den grössten Inhalt und bei gleichem Inhalte die kleinste Oberfläche besitzt.}

Denn in Rücksicht jeder der vier Flächen, wenn man sie als Grundfläche ansieht, muss der Körper eine regelmässige Pyramide sein (44); daher müssen alle vier Flächen regelmässig, und somit muss auch der Körper regelmässig sein.

Oder der Beweis folgt auch schon aus dem obigen ersten Satze über Pyramiden (40). Denn wird irgend eine der vier Flächen als Grundfläche angesehen, so muss der Körper (als Pyramide) einem geraden Kegel umschrieben sein, und die drei übrigen Flächen müssen mit der Grundfläche gleiche Winkel bilden; daraus folgt, dass alle sechs Flächenwinkel des Körpers gleich, daher die vier Körperwinkel regelmässig und gleich, und somit auch die vier Flächen regelmässig und gleich sein müssen.

II. Zum Behufe späterer Sätze sind noch folgende Eigenschaften des regelmässigen Tetraëders zu merken:

Wird eine der vier Flächen zur Grundfläche angenommen, so kann man sagen:

1) Die Grundfläche ist ein Viertel von der Oberfläche, oder ein Drittel von der Seitenfläche.

2) Die Höhe \(l\) einer Seitenfläche, oder die Kante des der Pyramide eingeschriebenen geraden Kegels ist dreimal so gross wie der Radius \(r\) des der Grundfläche eingeschriebenen Kreises; also ist
\[l = 3r.\]

\NFolio{S2}{284}3) Der Durchmesser \(d\) des genannten Kreises verhält sich zur Höhe \(h\) der Pyramide, wie \(1\) zu \(\sqrt{2}\), d. i. wie die Seite eines Quadrates zur Diagonale; denn man hat
\[h^{2} = l^{2}-r^{2} = 8r^{2} = 2d^{2},\]
also
\[d:h = 1:\sqrt{2}.\]

4) Die eingeschriebene Kugel berührt jede Fläche in ihrem Schwerpuncte, und ihr Mittelpunct fällt mit dem Schwerpuncte der Pyramide zusammen. Daher ist die Höhe der Pyramide doppelt so gross wie der Durchmesser \(\delta\), oder viermal so gross wie der Radius \(\varrho\) der Kugel; also
\[h = 2\delta = 4\varrho,\]
und daher weiter
\[\delta:d = 1:\sqrt{2},\]
folglich wird
\[h:d = d:\delta,\]
oder
\[d^{2} = h\delta;\]
u. s. w.

\SecKey{II17-s48}48. Da bei beliebigen Pyramiden, welche demselben geraden Kegel umschrieben sind, die Inhalte sowohl, als die Oberflächen, Seitenflächen und Grundflächen sich verhalten, wie die Umfänge der Grundflächen, so folgen aus den angegebenen Eigenschaften des Tetraëders (47) leicht die nachstehenden Sätze:

I. \Sp{Ist die Oberfläche einer \(n\)-seitigen Pyramide dem Inhalte nach und ihre Grundfläche der Form nach gegeben, und kann die letztere einem Kreise umschrieben werden, so ist der Inhalt der Pyramide ein Maximum, wenn dieselbe einem geraden Kegel umschrieben. und wenn die Grundfläche ein Viertel von der Oberfläche ist}; u. s. w.

II. \Sp{Unter allen \(n\)-seitigen Pyramiden von gleicher Oberfläche ist diejenige regelmässige ein Maximum, deren Grundfläche ein Drittel von der Seitenfläche ist, oder bei welcher die eingeschriebene Kugel jede Fläche in ihrem Schwerpuncte berührt (und den Schwerpunct der Pyramide zum Mittelpuncte hat, so dass der Durchmesser der Kugel die Hälfte von der Höhe der Pyramide ist}; u. s. w.).

III. \Sp{Setzt man für dieselbe gegebene Oberfläche}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{so haben die entsprechenden grössten Pyramiden nach der Reihe immer grösseren Inhalt; daraus folgt also:}

\Sp{Unter allen Pyramiden und Kegeln besitzt derjenige gerade Kegel, dessen Grundfläche ein Viertel von der ganzen Oberfläche \NFolio{S2}{285}ist, die doppelte Eigenschaft, dass bei gegebener Oberfläche sein Inhalt ein Maximum Maximorum, und bei gegebenem Inhalte seine Oberfläche ein Minimum Minimorum ist.}

Bei diesem besonderen Kegel finden auch alle oben (47, II) angegebenen Verhältnisse zwischen den Grössen \(l\), \(r\), \(d\), \(h\), \(\varrho\) und \(\delta\) statt, sowie die Eigenschaft, dass sein Schwerpunct mit dem Mittelpuncte der ihm eingeschriebenen Kugel zusammenfällt, und dass diese Kugel seine Kanten in einem Puncte berührt, dessen Abstand vom Scheitel zwei Drittel der ganzen Kante beträgt, d. h. sie berührt die Elemente seiner Mantelfläche in ihren Schwerpuncten.

IV. \Sp{Unter allen \(n\)-seitigen Pyramiden von gleicher Oberfläche (oder von gleichem Inhalte), welche Kugeln umschrieben sind, ist diejenige der grössten Kugel umschrieben, deren Inhalt ein Maximum (oder deren Oberfläche ein Minimum) ist; also diejenige, welche regelmässig ist, und deren Grundfläche ein Viertel von der ganzen Oberfläche beträgt. Setzt man}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{während die gegebene Oberfläche (oder der gegebene Inhalt) constant bleibt, so sind die entsprechenden grössten Kugeln nach der Reihe immer grösser, so dass also die dem Kegel entsprechende Kugel ein Maximum Maximorum ist.}

Sei \(P\) der Inhalt einer Pyramide, \(S\) ihre Oberfläche und \(\varrho\) der Radius der eingeschriebenen Kugel, so hat man
\[P = \frac{1}{3}\varrho S,\]
und daraus ist zu sehen, dass, wenn \(S\) gegeben ist, dann mit \(P\) auch zugleich \(\varrho\) ein Maximum wird, und wenn \(P\) gegeben ist, dann mit dem Minimum von \(S\) das Maximum von \(\varrho\) zusammentrifft.

V. \Sp{Unter allen \(n\)-seitigen Pyramiden, welche derselben gegebenen Kugel umschrieben sind, hat diejenige regelmässige, deren Grundfläche ein Viertel von der Oberfläche ist, sowohl den kleinsten Inhalt als die kleinste Oberfläche} (IV).

\Sp{Setzt man}
\[n = 3, 4, 5, \ldots,\]
\Sp{so haben bei derselben gegebenen Kugel die entsprechenden kleinsten Pyramiden nach der Reihe immer kleineren Inhalt und immer kleinere Oberfläche, so dass also unter allen einer gegebenen Kugel umschriebenen Pyramiden und Kegeln derjenige gerade Kegel, dessen Höhe dem doppelten Kugel-Durchmesser gleich ist, sowohl an Inhalt als an Oberfläche ein Minimum Minimorum repräsentirt.}

\NFolio{S2}{286}Denn alle diese kleinsten Pyramiden (und der Kegel) haben gleiche Höhe,
\[h = 2\delta,\]
und ihre Grundflächen sind gleichen Kreisen umschrieben,
\[d = \delta\sqrt{2},\]
u. s. w.

\SecKey{II17-s49}49. \Sp{Ist die Grundfläche einer dreiseitigen Pyramide der Form nach, und ist die Summe derselben und einer Seitenfläche gegeben, und sind ferner die zwei übrigen Seitenflächen zu der Grundfläche senkrecht, so ist die Pyramide ein Maximum, wenn die Grundfläche ein Viertel von der gegebenen Summe ist.}

Dieser Satz folgt in ähnlicher Weise aus \Go{or-II17-s47}{No. 47}, wie der Satz \Go{or-II17-s33}{No. 33} aus \Go{or-II17-s31}{No. 31}\Sic{149}.

\SecKey{II17-s50}50. \Sp{Ist die Grundfläche \(\beta\) einer (\(n\)-seitigen) Pyramide der Form nach, und ist die Summe derselben und einer Seitenfläche \(\alpha\) gegeben, so ist die Pyramide ein Maximum, wenn die Grundfläche ein Drittel von der gegebenen Summe ist, also}
\[\alpha = 2\beta,\]
\Sp{und wenn jene Seitenfläche auf ihr senkrecht steht.}

Dieser Satz folgt aus \Go{or-II17-s37}{No. 37}, III.

\SecKey{II17-s51}51. Um die Eigenschaft derjenigen \(n\)-seitigen Pyramide zu finden, welche bei gegebener Seitenfläche den grössten Inhalt, oder bei gegebenem Inhalte die kleinste Seitenfläche hat, kann man, wie oben in \Go{or-II17-s47}{No. 47}, von der dreiseitigen ausgehen und sodann die gefundene Eigenschaft von dieser auf alle anderen Pyramiden übertragen.

Wir bemerken zuvörderst, dass zufolge \Go{or-II17-s44}{No. 44} eine \(n\)-seitige Pyramide bei gegebener Seitenfläche nur dann den grössten Inhalt haben kann, wenn sie regelmässig ist. Daher können wir uns bei dieser Untersuchung von vornherein auf regelmässige Pyramiden beschränken.

Für die dreiseitige Pyramide ergiebt sich die Lösung unserer Aufgabe, abgesehen von der eben gemachten Bemerkung, unmittelbar aus einem früheren Satze über das vierseitige Prisma, nämlich, wie folgt:

\SecKey{II17-s52}52. I. \Sp{Ist die Summe der drei Seitenflächen einer dreiseitigen Pyramide gegeben, so ist ihr Volumen ein Maximum, wenn sie regelmässig, und wenn der Körperwinkel an der Spitze ein rechter ist}, d. h. \Sp{wenn die Seitenflächen gleiche, rechtwinklig-gleichschenklige Dreiecke sind, und somit auf einander senkrecht stehen.}

Denn man ergänze die Pyramide zu einem Parallelepipedon, d. h. man denke sich dasjenige Parallelepipedon, welches mit der Pyramide den Körperwinkel an der Spitze und dessen drei Kanten gemein hat, so ist die Summe der drei Seitenflächen der Pyramide ein Viertel von der \NFolio{S2}{287}Oberfläche des Parallelepipedons und der Inhalt der ersteren ist ein Sechstel vom Inhalte des letzteren. Nun wird das Parallelepipedon bei gegebener Oberfläche ein Maximum, wenn es ein Cubus ist (30), woraus die Richtigkeit des vorstehenden Satzes geschlossen wird.

II. Von der in Betracht stehenden Pyramide, deren Grundfläche ein regelmässiges Dreieck ist, und deren Seitenflächen gleiche, rechtwinklig-gleichschenklige Dreiecke sind, hat man zum Behufe späterer Sätze noch folgende Eigenschaften zu merken:

1) Die Höhe \(l\) jeder Seitenfläche, oder die Kante des der Pyramide eingeschriebenen geraden Kegels, verhält sich zum Radius \(r\) des der Grundfläche eingeschriebenen Kreises, wie \(\sqrt{3}:1\), d. i. wie die Höhe eines gleichseitigen Dreiecks zur halben Seite. Ebenso verhält sich also auch die Summe der drei Seitenflächen zur Grundfläche.

2) Die Höhe \(h\) der Pyramide verhält sich zum genannten Radius \(r\), wie \(\sqrt{2}:1\), und zur Höhe \(l\) der Seitenflächen wie \(\sqrt{2}:\sqrt{3}\).

3) Die aus dem Mittelpuncte des genannten Kreises auf die Seitenflächen gefällten Perpendikel sind gleich, ihre Länge sei gleich \(\varrho\), und ihre Fusspuncte sind die Schwerpuncte dieser Flächen, oder die drei Seitenflächen werden in ihren Schwerpuncten von einer Kugel berührt, welche den Schwerpunct der Grundfläche zum Mittelpuncte hat. Zwischen dem Radius \(\varrho\) der Kugel und den Grössen \(l\), \(r\), \(h\) finden folgende Verhältnisse statt:
\[\begin{aligned} \varrho:l &= \sqrt{2}:3; \\ \varrho:r &= \sqrt{2}:\sqrt{3}; \\ \varrho:h &= 1:\sqrt{3}, \end{aligned}\]
oder
\[\delta:h = 2:\sqrt{3},\]
d. h. der Durchmesser \(\delta\) der Kugel verhält sich zur Höhe \(h\) der Pyramide, wie die Seite eines gleichseitigen Dreiecks zu der Höhe desselben.

\SecKey{II17-s53}53. Für andere Pyramiden folgen nun leicht nachstehende Sätze:

I. \Sp{Ist die Grundfläche einer Pyramide der Form nach gegeben, jedoch der Art, dass sie einem Kreise umschrieben werden kann, und ist ferner die Seitenfläche gegeben, so ist die Pyramide ein Maximum, wenn sie einem geraden Kegel umschrieben ist, und wenn sich die Grundfläche zur Seitenfläche verhält wie \(1:\sqrt{3}\), oder der Radius \(r\) des der Grundfläche eingeschriebenen Kreises zur Höhe \(h\) der Pyramide wie \(1:\sqrt{2}\)}; u. s. w.

II. \Sp{Ist die Grundfläche einer dreiseitigen Pyramide der Form nach und eine der drei Seitenflächen der Grösse nach gegeben, und sollen die beiden übrigen Seitenflächen auf der Grundfläche senkrecht stehen, so ist die Pyramide ein} \NFolio{S2}{288}\Sp{Maximum, wenn sich die Grundfläche zur gegebenen Seitenfläche verhält wie \(1:\sqrt{3}\).}

III. \Sp{Ist die Seitenfläche einer \(n\)-seitigen Pyramide gegeben, so ist ihr Volumen ein Maximum, wenn sie regelmässig ist, und wenn sich die Grundfläche zur Seitenfläche wie \(1:\sqrt{3}\) verhält, oder}
\[r:h = 1:\sqrt{2};\]
\Sp{oder wenn alle Seitenflächen in ihren Schwerpuncten von einer Kugel berührt werden, deren Mittelpunct in der Grundfläche liegt (ihr Schwerpunct ist).}

IV. \Sp{Setzt man}
\[n = 3, 4, 5, \ldots,\]
\Sp{so haben die entsprechenden grössten Pyramiden nach der Reihe immer grösseren Inhalt; so dass also unter allen Pyramiden (und Kegeln) von gleicher Seitenfläche derjenige gerade Kegel ein Maximum Maximorum ist, dessen Höhe \(h\) sich zum Radius \(r\) der Grundfläche wie \(\sqrt{2}:1\) verhält, oder dessen Grundfläche sich zur Mantelfläche wie \(1:\sqrt{3}\) verhält. Auch hat dieser Kegel die Eigenschaft, dass die Elemente der Mantelfläche in ihren Schwerpuncten (oder die Kanten in Puncten, deren Abstand vom Scheitel zwei Drittel der ganzen Kante beträgt) von einer Kugel berührt werden, welche mit der Grundfläche concentrisch ist}; u. s. w.

\SecKey{II17-s54}54. Aus diesen Sätzen (53), verbunden mit dem Satze \Go{or-II17-s41}{No. 41}, III, folgen weiter nachstehende Sätze:

I. \Sp{Ist die Oberfläche einer \(n\)-seitigen Doppelpyramide, sowie ferner die im Innern liegende Grundfläche der Form nach gegeben, und kann die letztere einem Kreise umschrieben werden, so ist die Pyramide ein Maximum, wenn die beiden einfachen Pyramiden, aus denen sie besteht, symmetrisch gleich sind, und jede so beschaffen ist, wie es der vorige Satz} (53, I) \Sp{fordert.} Diese Doppelpyramide ist demnach einem geraden symmetrischen Doppelkegel und zugleich einer Kugel umschrieben.

II. \Sp{Ist von einer dreiseitigen Pyramide ein Flächenwinkel, das Verhältniss der anliegenden Flächen \(\alpha\) und \(\beta\), und die Summe der beiden übrigen Flächen \(\gamma\) und \(\delta\) gegeben, so ist ihr Inhalt ein Maximum, wenn die Flächen \(\alpha\) und \(\beta\) über ihrer gemeinschaftlichen Grundlinie \(h\) gleichschenklig, die Flächen \(\gamma\) und \(\delta\) gleich (congruent) sind, und wenn die zu der Kante \(h\) und der ihr gegenüber liegenden Kante senkrechte Gerade \(r\) sich zur Kante \(h\) wie \(1:\sqrt{8}\) verhält.}

\NFolio{S2}{289}III. \Sp{Ist die Oberfläche einer \(n\)-seitigen Doppelpyramide gegeben, so ist ihr Inhalt ein Maximum, wenn sie einer Kugel umschrieben ist, welche jede Fläche in ihrem Schwerpuncte berührt; oder wenn sie regelmässig und symmetrisch ist, und ihre Axe \(h\) sich zum Durchmesser \(\delta\) der eingeschriebenen Kugel wie \(\sqrt{3}:1\) verhält}; u. s. w.

IV. \Sp{Setzt man bei gleicher Oberfläche}
\[n = 3, 4, 5, \ldots,\]
\Sp{so haben die entsprechenden grössten Doppelpyramiden nach der Reihe immer grösseren Inhalt, so dass also der Doppelkegel das Maximum Maximorum repräsentirt.}

\Sp{Bemerkung.} Die Doppelpyramiden sind ein besonderer Fall von der Körpergattung, welche durch eine gerade Zahl \(2n\) von Dreiecken begrenzt werden, und welche zwei einander gegenüberstehende \(n\)-kantige Ecken und dazwischen \(n\) vierkantige Ecken haben. Die Kanten, welche diese letzteren mittleren Ecken verbinden, bilden im allgemeineren Falle ein \Sp{schiefes}, bei der Doppelpyramide dagegen ein \Sp{ebenes} \(n\)-Eck. Die vorstehenden Sätze III und IV gelten aber in Bezug auf diesen allgemeineren Körper, nämlich wenn seine Oberfläche gegeben ist, so ist sein Inhalt ein Maximum, wenn er die Form der beschriebenen Doppelpyramide annimmt. Dass er diese Form annehmen muss, folgt leicht aus einer späteren Betrachtung, die sich auf das Princip der Symmetrie gründet (cf. \Go{or-II17-s66}{No. 66} und d. folg.).

Insbesondere geht hieraus hervor:

\Sp{Dass das regelmässige Octaëder unter allen Körpern seiner Gattung bei gleicher Oberfläche den grössten Inhalt und bei gleichem Inhalte die kleinste Oberfläche hat.}

\SecKey{II17-s55}55. Man denke sich einen beliebigen (\(n\)-kantigen) convexen Körperwinkel (eine unbegrenzte, pyramidalische Säule); sein Scheitel heisse \(S\). Jede Ebene, welche allen Kanten begegnet, schneidet von demselben eine Pyramide ab und bildet ihre Grundfläche \(\beta\). Wird die Ebene sich selbst parallel bewegt, so wächst oder schwindet die Grundfläche sowohl, als der Inhalt der Pyramide, je nachdem sich die Ebene beziehlich vom Scheitel \(S\) entfernt oder demselben näher rückt; dabei ändern sich beide Grössen stetig, und zwar jede von \(0\) bis \(\infty\). Der ganze Spielraum, welchen die Grundfläche \(\beta\) ihrer Richtung nach haben kann, lässt sich klar übersehen, wenn man eine andere Ebene \(\alpha\) betrachtet, die durch den Scheitel \(S\), aber nicht durch das Innere des Körperwinkels geht. Denn die Gesammtheit aller Lagen, welche \(\alpha\) unter dieser Bedingung einnehmen kann, bestimmt alle möglichen Richtungen von \(\beta\), indem \(\beta\) immer mit \(\alpha\) parallel genommen werden darf. Nach jeder dieser verschiedenen Richtungen kann nun, wie \NFolio{S2}{290}schon bemerkt, die Grundfläche \(\beta\) sowohl, als die abgeschnittene Pyramide, jede beliebige gegebene Grösse haben.

Was hier von einem beliebigen Körperwinkel gesagt worden, gilt in gleicher Weise, wenn derselbe in einen Kegel übergeht. Dasselbe ist auch für die folgenden Sätze der Fall.

\SecKey{II17-s56}56. \Sp{Unter allen von demselben Körperwinkel \(S\) abgeschnittenen Pyramiden, deren Grundflächen \(\beta\) durch einen innerhalb desselben liegenden gegebenen Punct \(P\) gehen, ist diejenige ein Minimum, deren Grundfläche den Punct \(P\) zum Schwerpuncte hat.}

\Sp{Beweis.} Um der Vorstellung zu Hülfe zu kommen, denke man sich unter \(RST\) (Taf. XIV \Go{or-fig-II17.16}{Fig. 16}) den gegebenen Körperwinkel \(S\); unter \(AB\) diejenige Grundfläche \(\beta\), welche den gegebenen Punct \(P\) zum Schwerpunct hat; und unter \(AA_1BB_1\) eine prismatische Säule über der Grundfläche \(AB\) (oder \(\beta\)), deren Kanten der Geraden \(SP\) parallel sind, oder wenigstens eine solche Lage haben, dass \(S\) innerhalb der Säule liegt. Sei \(CD\) irgend eine andere Grundfläche, deren Ebene mit der prismatischen Säule die Durchschnittsfigur \(EF\) bildet; so sind die zwischen den beiden Schnitten \(AB\) und \(EF\) befindlichen keilförmigen Abschnitte \(APE\) und \(BPF\) der prismatischen Säule gleich gross (39, 2); daher müssen die zwischen den Grundflächen \(AB\) und \(CD\) liegenden Abschnitte \(APC\) und \(BPD\) des Körperwinkels \(S\) ungleich sein, und zwar ist, da augenfällig
\[APC > APE,\]
dagegen
\[BPD < BPF\]
ist,
\[APC > BPD,\]
und folglich auch Pyramide
\[CSD > ASB,\]
was die Wahrheit des Satzes beweist.

\Figs{\OneFig{II17.16}{16}}
\SecKey{II17-s57}57. \Sp{Unter allen von demselben Körperwinkel abgeschnittenen Pyramiden von gleichem Inhalte hat diejenige die kleinste Grundfläche, bei welcher das Perpendikel \(SP\) aus der Spitze \(S\) auf die Grundfläche \(\beta\) den Schwerpunct \(P\) der letzteren trifft.}

Denn jede durch den Schwerpunct \(P\) von \(\beta\) gehende Ebene \(\beta_1\) schneidet eine Pyramide \(S\beta_1\) ab, welche grösser als \(S\beta\) (56), deren Höhe aber kleiner als \(SP\), d. h. kleiner als die Höhe der Pyramide \(S\beta\) ist. Ist nun \(S\alpha\) irgend eine im Satze inbegriffene Pyramide, also
\[S\alpha = S\beta,\]
und wird \(\beta_1\) mit ihrer Grundfläche \(\alpha\) parallel angenommen, so ist, weil \NFolio{S2}{291}\(S\beta_1 > S\beta\), auch
\[S\beta_1 > S\alpha,\]
daher ist \(\beta_1\) weiter von \(S\) entfernt als \(\alpha\) (55), und daher hat um so mehr die Pyramide \(S\beta\) grössere Höhe als die Pyramide \(S\alpha\), und folglich muss
\[\beta < \alpha\]
sein.

\SecKey{II17-s58}58. \Sp{Unter allen von demselben gegebenen Körperwinkel \(S\) abgeschnittenen Pyramiden mit gleich grossen Grundflächen ist diejenige ein Maximum, welche die nämliche Eigenschaft besitzt wie vorhin} (57).

\SecKey{II17-s59}59. \Sp{Unter allen von demselben Körperwinkel abgeschnittenen Pyramiden von gleicher Höhe ist diejenige ein Minimum, welche die nämliche Eigenschaft besitzt.}

\SecKey{II17-s60}60. \Sp{Ist der Körperwinkel an der Spitze einer \(n\)-seitigen Pyramide einem geraden Kegel umschrieben und gegeben, und ist entweder:}

1) \Sp{der Inhalt der Pyramide oder die Seitenfläche gegeben, so ist beziehlich die Seitenfläche ein Minimum oder der Inhalt ein Maximum, wenn die Axe des genannten Kegels den Schwerpunct der Grundfläche trifft}; oder ist

2) \Sp{der Inhalt oder die ganze Oberfläche der Pyramide gegeben, so ist beziehlich die Oberfläche ein Minimum oder der Inhalt ein Maximum, wenn die eingeschriebene Kugel die Grundfläche in ihrem Schwerpuncte berührt.}

Für die dreiseitige Pyramide finden diese beiden Sätze immer statt, da der Körperwinkel an der Spitze immer einem geraden Kegel umschrieben ist.

\SecKey{II17-s61}61. \Sp{Ist innerhalb des gegebenen Körperwinkels \(S\) eine stetig convexe, krumme Fläche \(F\) gegeben, deren concave Seite nach dem Scheitel \(S\) gekehrt ist, und soll die Grundfläche \(\beta\) der abzuschneidenden Pyramide die Fläche \(F\) berühren, so ist die Pyramide ein Minimum, wenn der Berührungspunct zugleich der Schwerpunct der Grundfläche ist.}

Ist \(F\) insbesondere ein Stück einer Kugelfläche, deren Mittelpunct im Scheitel \(S\) liegt, so fällt der Satz mit dem Satze in \Go{or-II17-s59}{No. 59} zusammen.

Der Beweis dieser Sätze (58, 59, 60 und 61) folgt nach den vorhergehenden Beweisen leicht.

\SecKey{II17-s62}62. \Sp{Die Grundflächen aller von demselben Körperwinkel \(S\) abgeschnittenen Pyramiden von gleichem Inhalte berühren eine bestimmte krumme Fläche \(F\), und zwar wird jede Grundfläche in ihrem Schwerpuncte berührt. Der Körperwinkel ist für die Fläche asymptotisch.} --- Insbesondere kann bemerkt werden:

\NFolio{S2}{292}1) \Sp{Ist der Körperwinkel \(S\) nur dreikantig, und werden seine Kanten zu Coordinaten-Axen angenommen, so ist die Gleichung der Fläche \(F\)}
\[xyz = A,\]
\Sp{woraus man sieht, dass die Fläche drei Systeme von Kegelschnitten enthält}; u. s. w.

2) \Sp{Ist \(S\) ein Kegel zweiten Grades, so ist die Fläche \(F\) ein zweitheiliges Hyperboloïd} (\emph{hyperboloïde à deux nappes}).

3) \Sp{Schneidet man von einer Fläche zweiten Grades (mittelst Ebenen) constante Segmente ab, so werden die Grundflächen \(\beta\) der Segmente in ihren Schwerpuncten von einer anderen Fläche zweiten Grades berührt, welche der ersten ähnlich, mit ihr ähnlich liegend und concentrisch ist}\Fn{Es wäre zu untersuchen, welcher analoge Satz für eine beliebige krumme Fläche stattfindet; nämlich: wenn man von derselben mittelst Ebenen constante Segmente abschneidet, zu untersuchen, von welcher anderen Fläche dann die Grundflächen der Segmente berührt werden, und in welchem Puncte jede berührt wird; oder welche Eigenschaft sonst dabei stattfindet.}.

\SecKey{II17-s63}63. Zwischen den drei Arten von Körpern: Prismen, Pyramiden und Doppelpyramiden, wenn dieselben so construirt gedacht werden, dass sie die Eigenschaft des Maximums und Minimums besitzen, lassen sich unter anderen folgende nicht uninteressante Vergleichungen anstellen.

Wir bemerken zuvor:

Bezeichnet man den Inhalt eines regelmässigen Polygons durch \(b\), die Seitenzahl durch \(n\) und den Radius des eingeschriebenen Kreises durch \(r\), so ist
\[b = r^{2}n\operatorname{tang}\frac{\pi}{n} = r^{2}m.\]
Für \(n\) gleich \(\infty\) oder für den Kreis hat man
\[m = n\operatorname{tang}\frac{\pi}{n} = \pi,\]
und
\[b = r^{2}\pi.\]

I. Ein Prisma sei so construirt, dass bei gegebener Oberfläche der Inhalt ein Maximum, und bei gegebenem Inhalte die Oberfläche ein Minimum ist (32, I). Sei \(v\) das Volumen, \(s\) die gesammte Oberfläche, \(b\) die Grundfläche, \(n\) ihre Seitenzahl und \(r\) der Radius des ihr eingeschriebenen Kreises; ferner sei \(h\) die Höhe des Prismas und \(\varrho\) der Radius der eingeschriebenen Kugel, so hat man
\[r = \varrho = \frac{1}{2}h; \quad s = 6b = 6r^{2}m = 6\varrho^{2}m; \tag{1}\] \NFolio{S2}{293}und daher weiter, da \(v\) gleich \(\frac{1}{3}\varrho s\) ist,
\[v = 2\varrho^{3}m = \frac{\sqrt{s^{3}}}{3\sqrt{6m}}; \quad \frac{(\sqrt{s})^{3}}{v} = 3\sqrt{6m}. \tag{2}\]

II. Eine Pyramide sei so beschaffen, dass ihr bei gegebener Oberfläche ein Maximum des Inhalts, und bei gegebenem Inhalte ein Minimum der Oberfläche zukommt (48, II). Sei \(v_1\) das Volumen, \(s_1\) die ganze Oberfläche, \(b_1\) die Grundfläche, \(n\) ihre Seitenzahl und \(r_1\) der Radius des eingeschriebenen Kreises; sei ferner \(h_1\) die Höhe der Pyramide und \(\varrho_1\) der Radius der eingeschriebenen Kugel, so hat man (47, II und 48, II)
\[\varrho_1 = \frac{1}{4}h_1; \quad h_1^{2} = 8r_1^{2}; \quad s_1 = 4b_1 = 4r_1^{2}m = 8\varrho_1^{2}m; \tag{1}\]
und da \(v_1\) gleich \(\frac{1}{3}\varrho_1s_1\) ist, so ist weiter
\[v_1 = \frac{8}{3}\varrho_1^{3}m = \frac{\sqrt{s_1^{3}}}{6\sqrt{2m}}; \quad \frac{(\sqrt{s_1})^{3}}{v_1} = 6\sqrt{2m}. \tag{2}\]

III. Eine Doppelpyramide sei so beschaffen, wie es der Satz \Go{or-II17-s54}{No. 54}, III verlangt. Seien \(v_2\), \(s_2\), \(b_2\), \(n\), \(r_2\), \(h_2\) und \(\varrho_2\) beziehlich die analogen Grössen, wie vorhin (II), so hat man (52 und 54)
\[2r_2^{2} = 3\varrho_2^{2}; \quad s_2 = 2b_2\sqrt{3} = 2\sqrt{3}r^{2}\Sic{150}m = \varrho_2^{2}3m\sqrt{3}; \tag{1}\]
und da \(v_2\) gleich \(\frac{1}{3}\varrho_2s_2\) wird, so ist ferner
\[v_2 = \varrho_2^{3}m\sqrt{3} = \frac{\sqrt{s_2^{3}}}{3\sqrt{3m\sqrt{3}}}; \quad \frac{(\sqrt{s_2})^{3}}{v_2} = 3\sqrt{3m\sqrt{3}}. \tag{2}\]

IV. In allen drei Fällen (I, II, III) zeigt die Formel (2), wie bei den respectiven Körpern die Oberfläche, der Inhalt und der Radius der eingeschriebenen Kugel einander gegenseitig bestimmen, wie aus jeder dieser Grössen die beiden anderen zu berechnen sind. Die Ausdrücke \((\sqrt{s})^{3}\), \((\sqrt{s_1})^{3}\), \((\sqrt{s_2})^{3}\) bezeichnen Würfel, deren Grundflächen den Oberflächen \(s\), \(s_1\), \(s_2\) der Körper gleich sind; die Zahlen \(3\sqrt{6m}\), \(6\sqrt{2m}\), \(3\sqrt{3m\sqrt{3}}\) drücken das Verhältniss dieser Würfel zu den respectiven Körpern aus.

Werden die Zahlen \(n\) und \(m\) \(\left(\text{gleich } n\operatorname{tang}\frac{\pi}{n}\right)\) für alle drei Fälle gleich angenommen, so resultiren aus den genannten Formeln folgende Relationen:
\[\frac{(\sqrt{s_1})^{3}}{v_1}:\frac{(\sqrt{s})^{3}}{v} = \left(\frac{(\sqrt{s})^{3}}{v}\right)^{2}:\left(\frac{(\sqrt{s_2})^{3}}{v_2}\right)^{2},\]
oder
\[\left(\frac{(\sqrt{s})^{3}}{v}\right)^{3} = \frac{(\sqrt{s_1})^{3}}{v_1}\left(\frac{(\sqrt{s_2})^{3}}{v_2}\right)^{2}.\]

\NFolio{S2}{294}Sollen die Körper gleichen Inhalt haben, wird also
\[v = v_1 = v_2\]
gesetzt, so folgt:
\[\begin{gathered} s_1:s = s^{2}:s_2^{2}, \text{ oder } s^{3} = s_1s_2^{2}; \\ s_1:s = \sqrt[3]{4}:\sqrt[3]{3} \text{ und } s:s_2 = \sqrt[6]{4}:\sqrt[6]{3}, \end{gathered}\]
oder
\[s_1^{6}:s^{6}:s_2^{6} = 64:36:27;\]
und ebenso ist
\[\begin{gathered} \varrho_1:\varrho = \varrho^{2}:\varrho_2^{2}, \text{ oder } \varrho^{3} = \varrho_1\varrho_2^{2}; \\ \varrho_1:\varrho = \sqrt[3]{3}:\sqrt[3]{4} \text{ und } \varrho:\varrho_2 = \sqrt[6]{3}:\sqrt[6]{4}, \end{gathered}\]
oder
\[\varrho_1^{6}:\varrho^{6}:\varrho_2^{6} = 27:48:64.\]

Soll
\[s = s_1 = s_2\]
sein, so hat man
\[\begin{gathered} v_1:v = v^{2}:v_2^{2} \text{ und } \varrho_1:\varrho = \varrho^{2}:\varrho_2^{2}; \\ v_1^{4}:v^{4}:v_2^{4} = \varrho_1^{4}:\varrho^{4}:\varrho_2^{4} = 27:48:64. \end{gathered}\]

Und wird endlich
\[\varrho = \varrho_1 = \varrho_2\]
angenommen, so hat man
\[\begin{gathered} v_1:v = v^{2}:v_2^{2} \text{ und } s_1:s = s^{2}:s_2^{2}; \\ v_1^{2}:v^{2}:v_2^{2} = s_1^{2}:s^{2}:s_2^{2} = 64:36:27. \end{gathered}\]

Oefter in Betracht kommende Körper, für welche diese Relationen gelten, sind z. B.

1) das Hexaëder, die vierseitige Pyramide und das Octaëder;

2) der Cylinder, der Kegel und der Doppelkegel.

\Head{\HeadMark{II17-h4486}{Allgemeine Bemerkung}Allgemeine Bemerkung.}
\SecKey{II17-s64}64. Die hier vorgetragenen Sätze über die prismatischen und pyramidalischen Körper sind als ein Anfang zur Untersuchung der Polyëder im Allgemeinen anzusehen. Ja selbst über die beiden genannten beschränkteren Körpergattungen bleiben noch viele Fragen zu erledigen, wovon ich mir erlaube, nachfolgend einige aufzustellen und zugleich bei einzelnen derselben meine Vermuthung über ihre Beantwortung anzudeuten.

I. Wie kann gezeigt werden, dass das in \Go{or-II17-s32}{No. 32}, I beschriebene \(n\)-seitige Prisma bei gleicher Oberfläche grösser ist als jedes andere Polyëder von gleicher Gattung (d. h. als jedes beliebige Polyëder, welches von zwei sich gegenüberstehenden \(n\)-Ecken und \(n\) Vierecken begrenzt wird). Z. B. zu zeigen:

\NFolio{S2}{295}1) dass das dreiseitige Prisma, wenn es der Bedingung (32, I) genügt, grösser ist als irgend eine schief abgeschnittene dreiseitige Pyramide von gleicher Oberfläche;

2) dass der Cubus bei gleicher Oberfläche grösser ist als jeder andere von sechs Vierecken begrenzte Körper.

II. \Sp{Wenn ein convexes Polyëder der Gattung nach bestimmt, und wenn seine Oberfläche gegeben ist, unter welcher Bedingung ist dann sein Inhalt ein Maximum?}

Bei den obigen Beispielen, das Prisma, die Pyramide und die Doppelpyramide betreffend (32; 48, II; 54, III), welche von dieser Aufgabe umfasst werden, habe ich absichtlich die Eigenschaft hervorgehoben:

„\Sp{dass das jedesmalige grösste Polyëder einer Kugel umschrieben sei, welche jede Fläche desselben in ihrem Schwerpuncte berührt}“.

Es wäre zu untersuchen, \Sp{ob diese Eigenschaft allgemein für jedes convexe Polyëder stattfindet, oder welcher Klasse von Polyëdern dieselbe nur zukommt.}

Dass das regelmässige Dodekaëder und Ikosaëder, jedes unter allen Körpern, die mit ihm von gleicher Gattung sind, bei gleicher Oberfläche das Maximum des Inhalts repräsentirt, ist nicht zu bezweifeln; --- und in der That besitzen dieselben ebenfalls die genannte Eigenschaft.

Ferner deuten auch die Sätze \Go{or-II17-s57}{No. 57}, \Go{or-II17-s58}{58}, \Go{or-II17-s59}{59} und \Go{or-II17-s60}{60} gewissermassen auf dieselbe Eigenschaft hin, wofern man sich nämlich das Polyëder in Pyramiden zerlegt denkt, deren Scheitel im Mittelpuncte der Kugel vereinigt, und deren Grundflächen die einzelnen Flächen des Polyëders sind.

III. Einfache Beispiele, welche der vorstehenden Aufgabe (II) untergeordnet sind, und mit denen man beginnen kann, sind folgende:

1) Wenn der Körper mit einem nach beiden Seiten zugespitzten Prisma von gleicher Gattung ist; d. h. wenn er zwei sich gegenüberstehende \(n\)-kantige Ecken hat, wovon jede von \(n\) Dreiecken eingeschlossen wird, und wenn zwischen diesen Dreiecken \(n\) Vierecke liegen. Oder allgemeiner: wenn zwischen den genannten Dreiecken zwei oder mehr Schichten (Zonen), jede von \(n\) Vierecken, liegen.

2) Wenn der Körper zwei sich gegenüberstehende \(n\)-seitige Grundflächen und dazwischen zwei (oder mehr) Schichten von \(n\) Vierecken hat.

3) Wenn der Körper mit einer abgestumpften \(n\)-seitigen Pyramide von gleicher Gattung ist (31), und wenn seine Oberfläche, mit Ausnahme der einen Grundfläche, gegeben ist. --- Wenn insbesondere die Grundfläche ein Quadrat, oder ein Kreis sein soll. --- Oder: wenn der Körper statt der oberen Grundfläche eine pyramidalische Zuspitzung hat, so dass der gegebene Flächentheil aus \(n\) Dreiecken (an der Spitze) und aus \(n\) Vierecken besteht. U. s. w.

\NFolio{S2}{296}4) Wenn der Körper eine \(n\)-seitige Pyramide, und wenn seine Oberfläche, mit Ausnahme einer Seitenfläche, gegeben ist. --- Dass die Seitenflächen, ausser der ausgeschlossenen, an der Spitze gleiche Winkel haben müssen, kann leicht gezeigt werden. --- Man betrachte zunächst die vierseitige Pyramide. (Sie muss, wenn die obige Eigenschaft (II) allgemein stattfindet, die eine Hälfte einer sechsseitigen Pyramide sein, welcher diese Eigenschaft zukommt.)

IV. 1) Wenn die Grundfläche einer Pyramide der Form und Grösse nach (aber ohne die Bedingung, dass sie einem Kreise umschrieben sei), und wenn die ganze Oberfläche gegeben ist, unter welcher Bedingung ist dann der Inhalt ein Maximum?

2) Dieselbe Frage, wenn die Grundfläche bloss der Form nach (31) und nebstdem die Oberfläche gegeben ist.

3) Desgleichen, wenn die Grundfläche der Form nach, und wenn die Seitenfläche gegeben ist.

Dem ersten Falle (1) wird genügt, wenn die Pyramide so beschaffen ist, dass jede durch die Spitze mit der Grundfläche parallel gezogene Gerade \(D\) ihrer Richtung nach mit den Seiten \(a\), \(b\), \(c\), \(\ldots\) der Grundfläche solche Winkel \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) bildet, für welche stets die Gleichung
\[a\sin\alpha\cos\alpha_1+b\sin\beta\cos\beta_1+c\sin\gamma\cos\gamma_1+\cdots = 0\]
stattfindet; wobei \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\ldots\) die Winkel sind, welche die respectiven Seitenflächen mit der Grundfläche bilden.

V. 1) Ist im Raume ein geradliniges, schiefes Polygon \(P\) gegeben, und wird dasselbe als Grenze der Seitenfläche eines Körperwinkels angesehen, so soll die Lage des Scheitels \(S\) dieses Körperwinkels für den Fall bestimmt werden, wo die Seitenfläche ein Minimum wird.

2) Dieselbe Forderung, wenn statt des Polygons \(P\) eine beliebige Curve von doppelter Krümmung gegeben ist.

Im ersten Falle (1) wird der Forderung genügt, wenn die folgende Bedingung erfüllt wird, nämlich:

Sind \(a\), \(b\), \(c\), \(\ldots\) die Seiten des Polygons \(P\); \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) die Winkel, welche dieselben (der Richtung nach) mit irgend einer durch den Scheitel \(S\) gezogenen Geraden \(D\) bilden; \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\ldots\) die Winkel, welche die durch die Gerade \(D\) den Seiten \(a\), \(b\), \(c\), \(\ldots\) parallel gelegten Ebenen mit den respectiven Seitenflächen des Körperwinkels bilden, so wird der Forderung genügt, wenn für jede Richtung der Geraden \(D\) stets die Gleichung
\[a\sin\alpha\cos\alpha_1+b\sin\beta\cos\beta_1+c\sin\gamma\cos\gamma_1+\cdots = 0\]
stattfindet.

Es ist die Frage, ob diese Bedingungsgleichung allgemein gültig ist, d. h. ob das Minimum der Seitenfläche nur unter dieser Bedingung möglich ist.

\NFolio{S2}{297}Bekanntlich bietet die Erforschung der kleinsten Fläche zwischen gegebenen Grenzen solche Schwierigkeiten dar, dass alle bisherigen Bemühungen noch nicht zum gewünschten Ziele geführt haben. Dies veranlasste mich zur Betrachtung der vorstehenden Aufgabe, in der Hoffnung, auf diesem Wege zu neuen Elementen für die genannte Fläche zu gelangen; dadurch nämlich, dass, wenn man z. B. vier einander nahe liegende Puncte in der Fläche annimmt und sie als die Ecken eines schiefen Vierecks betrachtet, alsdann der in (1) geforderte Punct \(S\) als ein fünfter Punct der Fläche anzusehen ist. Allein die vorstehende Formel scheint zu complicirt, um der Absicht leicht zu genügen.

VI. Wenn die Grundfläche einer Pyramide der Form und Grösse nach, und wenn die Höhe derselben gegeben ist, unter welcher Bedingung ist dann der Körperwinkel an der Spitze ein Maximum? --- (Ist die Bedingung vielleicht dieselbe, wie in \Go{or-II17-s57}{No. 57}, \Go{or-II17-s58}{58} und \Go{or-II17-s59}{59}?)

\Head{\HeadMark{II17-h4513}{Von Körpern im Allgemeinen und insbesondere von der Kugel}Von Körpern im Allgemeinen und insbesondere von der Kugel.}
Das hier zu betrachtende Hauptproblem:

„\Sp{Welcher unter allen Körpern von gleicher Oberfläche hat den grössten Inhalt, oder welcher hat bei gleichem Inhalte die kleinste Oberfläche?}“

\noindent kann auf geometrischem Wege unter anderen auf nachfolgende zwei Arten gelöst werden.

\Head{\HeadMark{II17-h4517}{Erste Methode. Fundamentalsatz}Erste Methode.\NL Fundamentalsatz.}
\SecKey{II17-s65}65. I. \Sp{Jede dreiseitige Pyramide \(abcd\)} (Taf. XIV \Go{or-fig-II17.17}{Fig. 17}) \Sp{wird durch die Ebene, welche durch irgend eine Kante \(cd\) und durch die Mitte \(m\) der ihr gegenüberstehenden Kante \(ab\) geht, in zwei gleich grosse Theile zerschnitten, und es ist die Durchschnitts-Figur \(cdm\) allemal kleiner als die halbe Summe der beiden Seitenflächen \(acd\) und \(bcd\), welche nicht durchschnitten werden.}

\Figs{\OneFig{II17.17}{17}}
II. \Sp{Eine vierseitige Pyramide \(abfed\)} (Taf. XIV \Go{or-fig-II17.17}{Fig. 17}), \Sp{deren Grundfläche ein Paralleltrapez \(abfe\) ist, wird durch die Ebene, welche durch die Spitze \(d\) und durch die Mitten \(m\) und \(n\) der parallelen Seiten \(ab\) und \(ef\) der Grundfläche geht, gehälftet, und es ist der Durchschnitt \(dmn\) allemal kleiner als die halbe Summe der zwei Seitenflächen \(aed\) und \(bfd\), welche nicht durchschnitten werden.}

III. \Sp{Jedes schief abgeschnittene, dreiseitige Prisma \(aegbfh\)} (Taf. XIV \Go{or-fig-II17.17}{Fig. 17}) \Sp{wird von der durch die Mitten \(m\), \(n\) und \(o\) der} \NFolio{S2}{298}\Sp{Längenkanten \(ab\), \(ef\) und \(gh\) gehenden Ebene gehälftet, und es ist der Durchschnitt \(mno\) im Allgemeinen kleiner als die halbe Summe der Grundflächen \(aeg\) und \(bfh\).}

Sind insbesondere die Grundflächen parallel, so ist \(mno\) gerade die Hälfte von ihrer Summe.

\Sp{Beweis.} Fall I. Man projicire die Dreiecke \(acd\) und \(bcd\) auf die Ebene des Dreiecks \(mcd\); seien \(a_1\) und \(b_1\) die Projectionen ihrer Scheitel \(a\) und \(b\), so liegen \(a_1\), \(m\) und \(b_1\) in einer Geraden, und es ist
\[ma_1 = mb_1,\]
woraus folgt, dass Dreieck
\[mcd = \frac{1}{2}(a_1cd+b_1cd).\]
Da nun \(acd > a_1cd\) und \(bcd > b_1cd\), so ist folglich Dreieck
\[mcd < \frac{1}{2}(acd+bcd),\]
was dem Satze gemäss ist.

Fall II. Da \(ef\) parallel \(ab\), so sind die Dreiecke \(aed\), \(mnd\) und \(bfd\) beziehlich aliquote Theile von den Dreiecken \(acd\), \(mcd\) und \(bcd\), und daher folgt der gegenwärtige Fall aus dem vorigen.

Fall III. Da \(gh\) parallel \(ef\) und \(ab\), so folgt dieser Fall in gleicher Weise aus dem vorigen.

(N. B. Der Satz lässt sich viertens auch auf das \(n\)-seitige Prisma ausdehnen, wie unten in \Go{or-II17-s68}{No. 68}, IV.)

\SecKey{II17-s66}66. \Sp{Wird ein Körper von einer beliebigen krummen Fläche begrenzt, und giebt es irgend eine Richtung, nach welcher jede Gerade die Oberfläche in nicht mehr als zwei Puncten trifft, so liegen die Mitten aller nach dieser Richtung gezogenen Geraden in irgend einer krummen Fläche \(\gamma\), welche den Körper hälftet und kleiner ist als die halbe Oberfläche}\Fn{Aus diesem Satze zieht man beiläufig eine Folgerung in Bezug auf die kleinste Fläche zwischen gegebenen Grenzen, nämlich: \NPar \Sp{Dass im Allgemeinen zwischen gegebenen Grenzen nur eine einzige Fläche möglich sei, welche ein Minimum ist.} \NPar Denn angenommen, es gäbe z. B. zwei, \(\alpha\) und \(\beta\), und es sei etwa \[\alpha > \beta;\] so ist zwischen ihnen --- zufolge der im Satze angedeuteten Construction, wofern die Richtung der Geraden gehörig gewählt wird --- eine dritte Fläche \(\gamma\) von der Beschaffenheit möglich, dass \(2\gamma < \alpha+\beta\), und folglich \(\gamma < \alpha\). Und nun giebt es in gleicher Weise zwischen \(\alpha\) und \(\gamma\) eine Fläche \(\delta\), die so beschaffen ist, dass \(2\delta < \alpha+\gamma\) und somit \(\delta < \alpha\) ist. Ebenso befindet sich ferner zwischen \(\alpha\) und \(\delta\) eine Fläche \(\varepsilon\), welche kleiner als \(\alpha\) ist; u. s. w. Diese Flächen \(\gamma\), \(\delta\), \(\varepsilon\), \(\ldots\) nähern sich der Fläche \(\alpha\) immer mehr und kommen ihr zuletzt unendlich nahe, aber sie bleiben immer kleiner als dieselbe, woraus folgt, dass \(\alpha\) kein Minimum sein kann. --- Sollte \[\alpha = \beta\] sein, so würde durch gleiche Schlüsse folgen, dass keine ein Minimum sein könnte.}.

\NFolio{S2}{299}Denn denkt man sich die Geraden nahe an einander liegend, so sind die zwischen je drei sich zunächst liegenden enthaltenen Elemente des Körpers als dreiseitige Prismen anzusehen, auf welche der vorige Satz (65, III) anwendbar ist; daraus folgt sofort der gegenwärtige Satz.

\SecKey{II17-s67}67. \Sp{Unter allen Körpern von gleicher Oberfläche hat die Kugel den grössten Inhalt; und unter allen Körpern von gleichem Inhalte hat dieselbe die kleinste Oberfläche.}

\Sp{Beweis.} Man denke sich einen Körper, welcher bei gegebener Oberfläche den möglich grössten Inhalt haben soll, so ist unstreitig nach jeder beliebigen Richtung eine solche Ebene möglich, welche seine Oberfläche hälftet.

Es sei \(A\) eine solche Ebene, und \(\alpha\) und \(\beta\) seien die zwei Hälften der Oberfläche. Würde der Körper durch die Ebene \(A\) nicht auch gehälftet, wäre etwa
\[\alpha A > \beta A,\]
so könnte er nicht den grössten Inhalt haben; denn immer könnte man \(\beta\) symmetrisch gleich \(\alpha\) annehmen, wo dann
\[\beta A = \alpha A\]
wäre, und somit der Körper vergrössert würde. Also muss
\[\alpha A = \beta A\]
sein. Wäre nun ferner \(\beta\) nicht symmetrisch gleich \(\alpha\), so denke man sich auf gleicher Seite mit \(\beta\) die der \(\alpha\) symmetrisch gleiche Fläche \(\alpha_1\), so ist
\[\alpha_1A = \alpha A = \beta A,\]
und der Körper
\[\alpha\alpha_1 = \alpha\beta.\]
In den zwischen \(\beta\) und \(\alpha_1\) liegenden Räumen ziehe man parallele Gerade, die von diesen Flächen begrenzt werden, so liegen ihre Mitten in einer dritten Fläche \(\gamma\), welche mit \(\beta\) und \(\alpha_1\) über derselben Grundfläche steht, und es ist
\[\gamma A = \beta A = \alpha_1A \text{ oder } \gamma\alpha = \beta\alpha,\]
wogegen
\[2\gamma < \beta+\alpha_1 \text{ oder } \gamma < \beta,\]
da \(\beta\) gleich \(\alpha_1\) ist (66); also würde eine Fläche \(\gamma\), welche kleiner als \(\beta\), mit \(\alpha\) einen gleichen Raum begrenzen wie diese, was gegen die Annahme ist; folglich muss \(\beta\) symmetrisch gleich \(\alpha\) sein; und folglich ist der vorausgesetzte grösste Körper so beschaffen, dass jede Ebene \(A\), welche seine Oberfläche hälftet, diese (sowie den Körper) in zwei symmetrisch gleiche Hälften theilt.

Nun seien \(A\) und \(B\) irgend zwei Ebenen, welche die Oberfläche des Körpers hälften, und die unter sich einen beliebigen, zu \(\pi\) incommensurablen Winkel \(\varphi\) bilden, so folgt leicht, dass durch ihre Durchschnittslinie \NFolio{S2}{300}\(a\) unendlich viele andere Ebenen \(C\), \(D\), \(\ldots\) gehen, welche dieselbe Eigenschaft haben, so dass demzufolge jede auf \(a\) senkrechte Ebene \(A_1\), wofern sie dem Körper begegnet, ihn in einem Kreise schneidet (26). Da die Gerade \(a\) jede beliebige Richtung haben kann, so wird der Körper von jeder Ebene in einem Kreise geschnitten, woraus folgt, dass er eine Kugel sein muss.

\Sp{Bemerkung.} Der vorstehende Satz kann auch durch einen anderen Gang gefolgert werden. Nämlich man kann zuerst den Körper betrachten, welcher von zwei unbestimmt grossen ebenen Flächen \(A\) und \(B\), die sich unter irgend einem gegebenen Winkel \(\varphi\) schneiden, und von einer der Form nach willkürlichen, aber der Grösse nach gegebenen Fläche \(\alpha\) begrenzt werden soll. Durch ein gewissermassen analoges Verfahren, wie in der vierten Beweisart für ebene Figuren (20), findet man, dass der Körper ein Maximum wird, wenn er ein keilförmiger Kugelsector ist, d. h. wenn \(A\) und \(B\) zwei halbe grösste Kreise einer Kugel sind, und wenn \(\alpha\) das zwischen denselben liegende sphärische Zweieck ist. Setzt man sodann den Winkel \(\varphi\) gleich \(\pi\), so gelangt man zur Halbkugel; u. s. w.

\Head{\HeadMark{II17-h4533}{Zweite Methode. Fundamentalsatz}Zweite Methode.\NL Fundamentalsatz.}
\SecKey{II17-s68}68. I. \Sp{Ist eine Kante \(ab\) einer dreiseitigen Pyramide \(abcd\)} (Taf. XIV \Go{or-fig-II17.17}{Fig. 17}) \Sp{gegeben, soll dieselbe und die zwei nicht daran liegenden Ecken \(c\) und \(d\) beziehlich in drei festen, parallelen Geraden \(P\), \(Q\) und \(R\) liegen, so bleiben die der Kante anliegenden Flächen \(abd\), \(abc\) und die Pyramide an Inhalt constant, man mag jene Elemente (\(d\), \(c\) und \(ab\)) in den festen Geraden annehmen, wo man will; dagegen wird die Summe der beiden übrigen Flächen \(acd\) und \(bcd\) ein Minimum, wenn die durch die zwei Ecken und durch die Mitte \(m\) der Kante gehende Ebene \(dcm\) oder \(X\) auf den festen Geraden senkrecht steht, oder wenn die Pyramide in Bezug auf diese Ebene \(X\) symmetrisch ist.}

II. \Sp{Sind zwei Seiten \(ab\) und \(ef\) der Grundfläche einer vierseitigen Pyramide \(abfed\)} (Taf. XIV \Go{or-fig-II17.17}{Fig. 17}) \Sp{parallel und gegeben, sollen dieselben und die Spitze \(d\) der Pyramide in drei festen, parallelen Geraden \(P\), \(S\) und \(R\) liegen, so bleibt der Inhalt der Pyramide (sowie die drei an den gegebenen Seiten liegenden Flächen \(adb\), \(abfe\) und \(edf\)) constant, mögen jene Elemente in den festen Geraden angenommen werden, wo man will; dagegen wird die Summe der beiden Seitenflächen \(aed\) und \(bfd\), welche über den nicht gegebenen Seiten (\(ae\) und \(bf\)) der Grundfläche stehen, ein Minimum, wenn die durch die Spitze und} \NFolio{S2}{301}\Sp{die Mitten \(m\) und \(n\) der gegebenen Seiten gehende Ebene \(dmn\) gleich \(X\) auf den festen Geraden senkrecht steht, also wenn die Pyramide in Bezug auf diese Ebene \(X\) symmetrisch ist.}

III. \Sp{Sind die Längenkanten \(ab\), \(ef\), \(gh\) eines schräg oder parallel abgeschnittenen dreiseitigen Prismas \(aegbfh\)} (Taf. XIV \Go{or-fig-II17.17}{Fig. 17}) \Sp{gegeben, und sollen dieselben in drei festen, parallelen Geraden \(P\), \(S\), \(T\) liegen, so bleibt das Prisma (sowie die drei Seitenflächen) constant, man mag jene Kanten in den festen Geraden annehmen, wo man will; hingegen wird die Summe der beiden Grundflächen \(aeg\) und \(bfh\) ein Minimum, wenn die durch die Mitten \(m\), \(n\), \(o\) der drei Kanten gehende Ebene \(mno\) gleich \(X\) auf diesen Kanten senkrecht steht, also wenn das Prisma in Bezug auf diese Ebene \(X\) symmetrisch ist.}

IV. \Sp{Gleiches gilt von jedem vielseitigen Prisma, mit Einschluss des Cylinders, nämlich: Sind die Kanten \(P\), \(S\), \(T\), \(U\), \(\ldots\) einer beliebigen prismatischen Säule fest, und sind irgend drei Längenkanten eines von ihr abzuschneidenden prismatischen Körpers gegeben, etwa die in \(P\), \(S\) und \(T\) liegenden Längenkanten \(ab\), \(ef\) und \(gh\), so bleibt der Inhalt des Körpers, sowie alle übrigen Längenkanten desselben, constant, wo auch die drei Kanten auf den festen Geraden \(P\), \(S\) und \(T\) angenommen werden mögen; hingegen wird die Summe der beiden Grundflächen \(aed\Sic{151}\ldots\) und \(bfh\ldots\) ein Minimum, wenn die durch die Mitten \(m\), \(n\), \(o\), \(\ldots\) der Längenkanten gehende Ebene \(X\) auf diesen Kanten senkrecht steht, und somit der Körper in Bezug auf diese Ebenen\Sic{152} symmetrisch ist.}

\Sp{Beweis.} Fall I. Sei die Pyramide so construirt, wie es der Satz erheischt, dass nämlich die Ebene \(dcm\) oder \(X\) zu den festen Geraden \(P\), \(Q\), \(R\) senkrecht ist, so müssen die aus den Ecken \(a\) und \(b\) auf den Flächen \(acd\) und \(bcd\) errichteten Perpendikel \(ax\) und \(bx\) sich in irgend einem, in der Ebene \(X\) gedachten, Puncte \(x\) treffen, und es muss
\[ax = bx = r\]
sein. Durch die vier Pyramiden, deren Spitzen im Puncte \(x\) liegen, und deren Grundflächen die Flächen der Pyramide \(abcd\) sind, kann diese letztere, wie folgt, ausgedrückt werden:
\[abcd = xacd+xbcd-xabc-xabd.\]\Fn{Wären z. B. die einander gleichen Winkel \(acd\) und \(bcd\) stumpf, so hätte man \(+xabc\) statt \(-xabc\) zu setzen, u. s. w.}

Hält man nun die Kante \(ab\) fest und lässt die Ecken \(c\) und \(d\) in den festen Geraden \(Q\) und \(R\) beliebig rücken, bezeichnet sie in irgend einer \NFolio{S2}{302}neuen Lage durch \(c_1\) und \(d_1\), so hat man für die Pyramide \(abc_1d_1\) den analogen Ausdruck
\[abc_1d_1 = xac_1d_1+xbc_1d_1-xabc_1-xabd_1.\]
Da von diesen fünf Pyramiden die erste, vierte und fünfte den correspondirenden vorigen an Inhalt gleich sind, so muss sein
\[xacd+xbcd = xac_1d_1+xbc_1d_1.\]
Diese zwei Paar Pyramiden haben gerade diejenigen Flächen zu Grundflächen (\(acd\) und \(bcd\), \(ac_1d_1\) und \(bc_1d_1\)), deren Summen zu vergleichen sind. Die beiden ersten Pyramiden haben gleiche Höhe, nämlich
\[ax = bx = r;\]
jede der beiden übrigen hat offenbar kleinere Höhe (weil ihre Grundflächen \(ac_1d_1\) und \(bc_1d_1\) nicht auch zu den festen Geraden \(xa\) und \(xb\) senkrecht sein können), man bezeichne sie durch \(r-\alpha\) und \(r-\beta\), so ist vermöge der letzten Gleichung
\[r.acd+r.bcd = (r-\alpha).ac_1d_1+(r-\beta).bc_1d_1,\]
und daraus
\[r(ac_1d_1+bc_1d_1-acd-bcd) = \alpha.ac_1d_1+\beta.bc_1d_1,\]
und folglich
\[ac_1d_1+bc_1d_1 > acd+bcd,\]
was der Behauptung des Satzes gemäss ist.

Die Fälle II, III und IV folgen leicht aus dem ersten, wie der blosse Anblick der Figur zeigt, ebenso wie oben in \Go{or-II17-s65}{No. 65}.

\SecKey{II17-s69}69. Mittelst des vorstehenden Fundamentalsatzes lässt sich jeder gegebene, convexe Körper unter Beibehaltung seines Inhaltes in einen anderen von kleinerer Oberfläche verwandeln, welcher in Bezug auf irgend eine Ebene \(X\) symmetrisch ist. Die Verwandlung geschieht auf analoge Weise, wie oben bei der fünften Beweisart für die ebenen Figuren (23), worauf zum leichteren Verständniss hier Rücksicht genommen werden mag.

Es sei z. B. irgend ein convexes Polyëder \(K\) gegeben. Durch die Ecken denke man unbegrenzte Gerade \(P\), \(Q\), \(R\), \(S\), \(\ldots\), die zu einer beliebigen Ebene \(X\) senkrecht sind. Das Stück jeder Geraden, welches innerhalb des Körpers liegt, schiebe man (auf der Geraden) so weit, bis es zur Ebene \(X\) symmetrisch ist, d. h. bis seine Mitte in \(X\) liegt; lege sodann auf beiden Seiten von \(X\) durch die Endpuncte dieser symmetrischen Geraden Ebenen, nämlich durch die Endpuncte je dreier einander zunächst stehenden Geraden ein ebenes Dreieck, so entsteht ein neues Polyëder \(K_1\), welches --- wie aus dem vorigen Satze (68) leicht zu schliessen --- mit dem gegebenen Polyëder \(K\) gleichen Inhalt aber kleinere Oberfläche hat. Es ist klar, dass \(K_1\) im Allgemeinen mehr Ecken und mehr Seitenflächen hat als \(K\); nämlich durch jede durch das Innere von \(K\) gehende Gerade, \NFolio{S2}{303}wofern sie nicht insbesondere durch zwei Ecken geht, wird die Zahl der Ecken um \Sp{eine} und die Zahl der Flächen wenigstens um \Sp{zwei} Einheiten vermehrt. (Uebrigens sind die Flächen von \(K_1\) nicht bloss Dreiecke, wie nach der Construction scheinen möchte; denn zwei oder mehr an einander liegende Dreiecke können in die nämliche Ebene fallen und sich zu einem vier- oder mehrseitigen Polygon vereinigen.)

Auf gleiche Weise kann nun weiter das Polyëder \(K_1\) mittelst einer neuen beliebigen Ebene \(Y\) in ein anderes \(K_2\) verwandelt werden, welches wiederum kleinere Oberfläche und dabei mehr Ecken und mehr Flächen hat, und welches in Bezug auf die Ebene \(Y\) symmetrisch ist. Ebenso lässt sich das Polyëder \(K_2\) wiederum in ein neues \(K_3\) von demselben Inhalte verwandeln, welches abermals kleinere Oberfläche, dagegen mehr Ecken und mehr Flächen hat, und welches gleichfalls in Bezug auf irgend eine Ebene \(Z\) symmetrisch ist; u. s. w.

Wird insbesondere die zweite Ebene \(Y\) zu der ersten \(X\) senkrecht angenommen, so ist das dritte Polyëder \(K_2\) in Bezug auf beide Ebenen zugleich symmetrisch, so dass es ihren Durchschnitt \(z\) zur Symmetral-Axe hat, d. h. dass jede zu \(z\) senkrechte Gerade \(ab\), welche der Oberfläche von \(K_2\) in irgend einem Puncte \(a\) begegnet, dieselbe in einem gleich weit von \(z\) abstehenden zweiten Puncte \(b\) trifft, und somit \(ab\) durch die Axe \(z\) gehälftet wird. Ist ferner die dritte Ebene \(Z\) zu beiden vorigen \(X\) und \(Y\), oder zu der Axe \(z\) senkrecht, so ist das vierte Polyëder \(K_3\) in Bezug auf alle drei Ebenen zugleich symmetrisch und hat ihre drei Durchschnitte \(z\), \(y\), \(x\) zu Symmetral-Axen, sowie ihren gemeinschaftlichen Durchschnittspunct \(C\) zum Mittelpunct. Wird alsdann das Polyëder \(K_3\) mittelst beliebiger Ebenen weiter verwandelt, so hat auch jedes folgende Polyëder \(K_4\), \(K_5\), \(\ldots\) einen Mittelpunct.

Da durch wiederholtes Verwandeln das Polyëder so viele Flächen und Ecken erhalten kann, als man will, die Oberfläche aber stets schwindet, so können die einzelnen Flächen zuletzt alle sehr klein werden, so dass die Oberfläche sich irgend einer krummen Fläche nähert, und zuletzt einer solchen unendlich nahe kommt. Wird in gleichem Sinne umgekehrt eine beliebige convexe krumme Oberfläche als aus unendlich kleinen ebenen Theilchen bestehend angesehen, so lässt sich der von ihr umschlossene Körper \(K\) offenbar auf die nämliche Weise in einen anderen symmetrischen Körper \(K_1\) von gleichem Inhalte aber kleinerer Oberfläche verwandeln; u. s. w.

Mag demnach die Oberfläche eines gegebenen convexen Körpers \(K\) beschaffen sein, wie man will, aus ebenen Flächen, oder aus einer einzigen krummen, oder aus ebenen und krummen Flächen bestehen, so kann man ihn so lange verwandeln und dadurch bei gleichem Inhalte die Oberfläche verkleinern, als er nicht nach jeder Richtung eine Symmetral-Ebene hat. Wenn aber der Körper in diesen Zustand gelangt, wo er nach jeder Richtung \NFolio{S2}{304}eine Symmetral-Ebene hat\Fn{Zum Beispiel ein beliebiges Ellipsoid \(K\) kann durch zwei nach einander folgende Verwandlungen in den genannten Zustand gebracht werden, d. h. es kann in eine Kugel übergehen. Seien \(a\), \(b\), \(c\) die halben Axen desselben. Man denke sich die mit \(K\) concentrische Kugel \(S\), deren Radius \[r = \sqrt[3]{abc},\] so werden sich die Oberflächen beider Körper \(K\) und \(S\) in einer Curve \(L\) schneiden, und jede aus dem Mittelpuncte \(C\) bis an irgend einen Punct \(P\) in \(L\) gezogene Gerade \(CP\) wird gleich \(r\) sein. Zu einer dieser Geraden \(PC\), und zwar in ihrem Endpuncte \(C\), nehme man die Hülfsebene \(X\) senkrecht an und verwandle \(K\), so ist der neue Körper \(K_1\) gleichfalls ein Ellipsoid, und die Gerade \(PC\) gleich \(r\) ist eine Halbaxe desselben. Die Ebene \(X\) und die Oberflächen \(S\) und \(K_1\) haben zusammen vier gemeinschaftliche Puncte \(Q\). Man nehme die Hülfsebene \(Y\) zu einer der vier Geraden \(CQ\) (gleich \(r\)) senkrecht an und verwandle \(K_1\), so ist der neue Körper \(K_2\) eine Kugel, welche die oben genannte Eigenschaft besitzt. --- Die Richtigkeit dieser Angaben ist leicht zu bestätigen.}, so hört die Verwandlung auf, oder so bleibt der Körper der Form und Grösse nach constant. Ein solcher Körper aber, welcher nach allen Richtungen Symmetral-Ebenen hat, besitzt auch nach jeder Richtung eine Symmetral-Axe, sowie einen Mittelpunct \(C\), in welchem alle Axen sammt jenen Ebenen sich schneiden; woraus weiter folgt, dass alle seine Durchmesser gleich sein müssen, oder dass er von jeder ihm begegnenden Ebene in einem Kreise geschnitten wird; demnach kann es nur einen einzigen solchen Körper geben, nämlich nur die \Sp{Kugel}.

\SecKey{II17-s70}70. Aus der vorstehenden Betrachtung (69) schliesst man zunächst den folgenden Hauptsatz:

\Sp{Unter allen Körpern von gleichem Inhalte hat die Kugel die kleinste Oberfläche; und unter allen Körpern von gleicher Oberfläche hat dieselbe den grössten Inhalt.}

Der Beweis dieses Satzes ist deutlich in dem Vorstehenden enthalten und bedarf keiner Wiederholung.

\SecKey{II17-s71}71. Ferner kann insbesondere auch auf solche Körper geschlossen werden, welche beschränkenden Bedingungen unterworfen sind, die etwa zwischen gegebenen Grenzen liegen sollen, u. s. w.; wie z. B. auf prismatische oder pyramidalische Körper von gegebener Höhe und gegebenem Inhalte oder gegebener Seitenfläche. Für diese Beispiele tritt in Hinsicht der obigen Verwandlung (69) die Beschränkung ein, dass die Hülfsebenen \(X\), \(Y\), \(Z\), \(\ldots\) zu der Grundfläche des Körpers senkrecht sein müssen. Man gelangt hierdurch auf's Neue zu den bereits früher aufgestellten Sätzen \Go{or-II17-s29}{No. 29}, III und \Go{or-II17-s44}{No. 44}.

Durch die genannte Betrachtung wird endlich auch leicht bestätigt, was oben (54, Bemerkung) von dem Körper gesagt worden, zu dessen Gattung die Doppelpyramide gehört. Denn zieht man in einem solchen Körper \(K\) die Hauptdiagonale, d. h. die Gerade zwischen den zwei \(n\)-kantigen Ecken, \NFolio{S2}{305}und nimmt die Hülfsebene \(X\) zu derselben senkrecht an, so wird der neue Körper \(K_1\) eine symmetrische Doppelpyramide von der nämlichen Gattung.

\SecKey{II17-s72}72. In analoger Weise, wie in \Go{or-II17-s26}{No. 26}, kann hier folgende Frage aufgeworfen werden:

\Sp{Welche Gestalt kann ein Körper möglicherweise haben, wenn er} 1) \Sp{zwei, oder wenn er} 2) \Sp{drei gegebene Symmetral-Ebenen hat?}

I. Hat der Körper zwei Symmetral-Ebenen \(X\) und \(Y\), die sich unter einem gegebenen Winkel \(\alpha\) schneiden, und ist \Sp{erstens} \(\alpha:\pi\) commensurabel, etwa gleich \(1:m\), so hat er im Ganzen \(m\) Symmetral-Ebenen, die sich in einer und derselben Geraden \(z\) schneiden; die Durchschnitts-Figuren dieser \(m\) Ebenen mit der Oberfläche des Körpers, sowie die Theile, in welche sie durch die Gerade \(z\) getheilt werden, sind auf entsprechende Art einander gleich, wie oben bei der ebenen Figur die \(m\) Axen und ihre Abschnitte (26). Die Oberfläche besteht aus \(2m\) gleichen oder symmetrisch gleichen Theilen; im Uebrigen bleiben diese Theile unbestimmt. --- Ist \Sp{zweitens} \(\alpha:\pi\) incommensurabel, so finden unendlich viele Symmetral-Ebenen statt, die sich in einer Geraden \(z\) schneiden; ihre Durchschnitts-Figuren mit der Oberfläche sind gleich und jede wird durch die Gerade \(z\) in zwei symmetrische Hälften getheilt, so dass also die Oberfläche offenbar durch Umdrehung irgend einer Curve um die Axe \(z\) erzeugt wird.

II. Hat der Körper drei Symmetral-Ebenen \(X\), \(Y\), \(Z\), die sich in drei Geraden \(z\), \(y\), \(x\) und unter den Winkeln \(\alpha\), \(\beta\), \(\gamma\) schneiden, so muss, sobald von diesen Winkeln zwei, etwa \(\alpha\) und \(\beta\), zu \(\pi\) incommensurabel sind, der Körper in Rücksicht zweier Axen \(z\) und \(y\) durch Umdrehung entstanden und daher eine Kugel --- oder ein System von concentrischen Kugeln --- sein. Ist von den drei Winkeln nur einer zu \(\pi\) incommensurabel oder gar keiner, so werden doch selbst in dem letzten Falle unter den drei Systemen von Symmetral-Ebenen (\(z\)), (\(y\)) und (\(x\)), welche zufolge des vorigen Falles (I) durch die Geraden \(z\), \(y\) und \(x\) gehen, sich im Allgemeinen irgend zwei Paare befinden (wo nämlich die beiden Ebenen jedes Paares verschiedenen Systemen angehören), die sich unter solchen Winkeln schneiden, welche zu \(\pi\) incommensurabel sind, so dass dann der Körper wiederum eine Kugel sein muss. Es sind nur wenige beschränkte Fälle möglich, die hierbei eine Ausnahme machen\Fn{Nämlich im Wesentlichen nur folgende vier: \NPar 1) Wenn \(\alpha = \beta = \frac{1}{2}\pi\) und \(\gamma\) beliebig; \NPar 2) Wenn \(\alpha = \frac{1}{2}\pi\) und \(\beta = \gamma = \frac{1}{3}\pi\); \NPar 3) Wenn \(\alpha = \frac{1}{2}\pi\), \(\beta = \frac{1}{3}\pi\) und \(\gamma = \frac{1}{4}\pi\); \NPar 4) Wenn \(\alpha = \frac{1}{2}\pi\), \(\beta = \frac{1}{3}\pi\) und \(\gamma = \frac{1}{5}\pi\). \NPar Eine weitere Discussion dieser Fälle, die zu einigen interessanten Eigenschaften führt, behalte ich mir für einen anderen Ort vor.}. Daher kann man behaupten:

\NFolio{S2}{306}\Sp{Wenn ein Körper drei Symmetral-Ebenen hat, welche einander in drei Geraden schneiden, so ist er im Allgemeinen eine Kugel, oder ein System von concentrischen Kugeln.}

\Head{\HeadMark{II17-h4557}{Folgerungen aus dem Hauptsatze No. 70}Folgerungen aus dem Hauptsatze No. 70.}
\SecKey{II17-s73}73. Aus diesem Satze kann man zum Theil in gleicher Weise eine Reihe von Folgerungen ziehen, wie in der ersten Abhandlung aus dem Hauptsatze \Go{or-II17-s17}{No. 17}, nur sind dieselben in Rücksicht der Körper im Allgemeinen nicht nach Verhältniss umfassend und bedeutsam, wie dort in Bezug auf die ebenen und sphärischen Figuren. Daher mag es genügen, nur einige dieser Folgerungen hier kurz anzudeuten.

I. \Sp{Unter allen Körpern \(a\alpha\), welche von einer beliebig grossen, ebenen Grundfläche \(a\) und von einer der Form nach willkürlichen, aber der Grösse nach gegebenen Fläche \(\alpha\) begrenzt werden, ist die Halbkugel ein Maximum.}

Also insbesondere: Unter allen Kugelsegmenten mit gleich grosser krummer Fläche \(\alpha\) hat die Halbkugel den grössten Inhalt.

II. \Sp{Unter allen Körpern, deren Oberfläche aus einem gegebenen Kreise \(a\) und einer nach Grösse gegebenen, beliebigen Fläche \(\alpha\) besteht, ist das Kugelsegment ein Maximum.}

III. \Sp{Unter allen Körpern, die von zwei gegebenen Kreisflächen \(a\), \(b\) und einer nach Grösse gegebenen Fläche \(\alpha\) begrenzt werden, ist das Kugelstück zwischen den beiden Kreisflächen ein Maximum}\Fn{Die in diesen Sätzen vorkommenden Benennungen der Kugelstücke sind denen analog, welche in der ersten Abhandlung (\Go{or-II17-s18}{No. 18}) für Kreisstücke festgestellt worden sind.}.

Desgleichen, wenn beliebig viele Kreisflächen \(a\), \(b\), \(c\), \(\ldots\) gegeben sind; u. s. w.

IV. \Sp{Unter allen Körpern, welche von einem gegebenen Körperwinkel \(S\) mittelst einer nach Grösse gegebenen Fläche \(\alpha\) abgeschnitten werden, ist derjenige ein Maximum, bei welchem \(\alpha\) ein Stück einer Kugelfläche ist, deren Mittelpunct im Scheitel \(S\) des Körperwinkels liegt.}

Desgleichen, wenn ein beliebiger Kegel \(S\) gegeben ist.

V. \Sp{Von zwei spitzwinkligen Kugelsegmenten (\(a\alpha\), \(b\beta\)) mit gleich grosser krummer Fläche (\(\alpha\) gleich \(\beta\)) ist dasjenige das grössere, welches die kleinere Grundfläche hat, oder welches der kleineren Kugel angehört; und bei stumpfwinkligen Segmenten ist dasjenige das grössere, welches die grössere Grundfläche hat, oder der grösseren Kugel angehört.}

VI. \Sp{Unter allen kegelförmigen Körpern \(S\alpha\) von gleicher Oberfläche, welche von einem gegebenen geraden Kegel \(S\) mit} \NFolio{S2}{307}\Sp{einer beliebigen, ganz innerhalb des Kegels liegenden Grundfläche \(\alpha\) abgeschnitten werden, ist derjenige ein Maximum, welcher ein convexes Kugelstück im umschriebenen Kegel \(S\) ist} (d. h. \Sp{bei welchem \(\alpha\) Segment einer dem Kegel \(S\) eingeschriebenen Kugelfläche ist). --- In gleicher Weise repräsentirt das concave Kugelstück im umschriebenen Kegel das Minimum, wenn (statt der Oberfläche) die Differenz \(S-\alpha\) zwischen der Mantelfläche \(S\) des Kegels und der Fläche \(\alpha\) gegeben ist.}

\Sp{Soll ein Körper von den Mantelflächen zweier gegebenen geraden Kegel \(S\), \(S_1\) und von einer beliebigen Fläche \(\alpha\) begrenzt werden, soll er innerhalb beider Kegel liegen, und ist seine Oberfläche gegeben, so ist er ein Maximum, wenn er ein convexes Kugelstück zwischen den umschriebenen Kegeln \(S\), \(S_1\) ist.} U. s. w.

VII. \Sp{Sind die Grundflächen \(a\), \(b\) zweier Körper gegebene Kreise, und ist die Summe der übrigen Theile \(\alpha\), \(\beta\) ihrer Oberflächen gegeben, so ist die Summe ihrer Inhalte dann ein Maximum, wenn sie Segmente gleicher Kugeln sind, und wenn ausdrücklich das Segment über der kleineren Grundfläche spitzwinklig ist.}

\Sp{Sind die Grundflächen \(a\), \(b\), \(c\), \(\ldots\) von beliebig vielen Körpern \(a\alpha\), \(b\beta\), \(c\gamma\), \(\ldots\) gegebene Kreise, und ist die Summe der übrigen Theile \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) ihrer Oberflächen gegeben, so kann die Summe ihrer Inhalte nur dann ein Maximum sein, wenn die Körper Segmente gleicher Kugeln sind; und für das Hauptmaximum ist zudem noch erforderlich, dass nur allein das Segment über der grössten Grundfläche stumpfwinklig sein darf.}

Oder: \Sp{Sind die Grundflächen \(a\), \(b\), \(c\), \(\ldots\) von beliebig vielen Kugelsegmenten nebst der Summe ihrer krummen Flächen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) gegeben, so ist die Summe ihrer Inhalte im Allgemeinen so oft ein Maximum oder ein Minimum, als die Segmente gleichen Kugeln angehören.} U. s. w.

\Head{\HeadMark{II17-h4572}{Allgemeine Bemerkung}Allgemeine Bemerkung.}
\SecKey{II17-s74}74. Ueber die Körper im Allgemeinen sind noch viele Fragen zu erledigen, die mehr oder weniger Schwierigkeiten darzubieten scheinen. Hier mögen nur folgende Beispiele namhaft gemacht werden:

I. \Sp{Wenn in Rücksicht des vorstehenden Satzes} 73, VI \Sp{statt des geraden Kegels \(S\) ein beliebiger Kegel (oder nur ein Kegel zweiten Grades) oder ein beliebiger Körperwinkel gegeben} \NFolio{S2}{308}\Sp{ist, welche Eigenschaft muss dann die Fläche \(\alpha\) (für den Fall des Maximums) haben?}

II. \Sp{Soll ein Körper zwischen zwei parallelen Ebenen liegen, und ist seine Oberfläche nebst dem Abstande der Ebenen von einander gegeben, so ist die Frage zu stellen, unter welchen Bedingungen sein Inhalt ein Maximum sei.}

Den Sätzen in \Go{or-II17-s69}{No. 69} und \Go{or-II17-s71}{No. 71} zufolge muss der Körper durch Umdrehung um eine zu den gegebenen Ebenen senkrechte Axe \(z\) entstehen, so dass seine Oberfläche im Allgemeinen zwei in diesen Ebenen liegende Kreise enthält; ferner muss der Körper in Rücksicht der Ebene \(Z\), welche mit den gegebenen Ebenen parallel ist, und von ihnen gleich weit absteht, symmetrisch sein, und daher müssen jene Kreise gleich sein; endlich werden die gegebenen Ebenen den übrigen Theil der Oberfläche in diesen Kreislinien berühren.

Ist die gegebene Oberfläche kleiner als diejenige Kugelfläche, welche die gegebenen Ebenen berührt, aber soll dieselbe an diese beiden Ebenen anstossen (irgend ein Stück oder bloss einen Punct mit jeder gemein haben), so ist der Körper immer eine Kugel, verbunden mit einem oder mit zwei unendlich dünnen Cylindern, die zwischen der Kugel und einer der Ebenen liegen.

III. \Sp{Besteht die Oberfläche eines Körpers aus zwei Theilen \(\alpha\) und \(\beta\), welche in einem festen, geradlinigen, schiefen Polygon \(P\) an einander stossen; ist \(\beta\) eine feste, polyëdrische (oder irgend eine krumme) Fläche und \(\alpha\) die nach Grösse gegebene Seitenfläche eines Körperwinkels \(S\), so ist die Frage, unter welcher Bedingung der Körper ein Maximum wird.}

\Sp{Oder, wenn anstatt der Seitenfläche \(\alpha\) der Inhalt des Körpers gegeben ist, so soll die Lage des Scheitels \(S\) bestimmt werden, für welche \(\alpha\) ein Minimum wird.} (Ist es unter der obigen Bedingungsgleichung \Go{or-II17-s64}{No. 64}, V, 2\Sic{153}?)

Und ferner: \Sp{Wenn das Polygon \(P\) in eine Curve von doppelter Krümmung übergeht, wobei \(S\) ein Kegel wird, welche Bedingung findet dann statt?}

IV. \Sp{Besteht die Oberfläche eines Körpers aus zwei Theilen \(\alpha\) und \(\beta\), wovon der eine \(\beta\) fest, der andere \(\alpha\) nur nach Grösse gegeben ist; so ist die Frage, welche Eigenschaft \(\alpha\) haben müsse, damit der Körper ein Maximum wird.}

Dieselbe Frage, wenn insbesondere \(\beta\) eine ebene Fläche und zwar 1) eine gegebene Ellipse, oder 2) ein gegebenes Quadrat ist; u. s. w.

Mehrere von den in dieser Abhandlung enthaltenen Sätzen und Aufgaben habe ich bereits früher, im \emph{Journal für Mathematik} von \Name{Crelle}, bekannt gemacht. (Cf. Band II. S. 75--91 dieser Ausgabe.)

\selectlanguage{german}\frenchspacing
\UnitStart{II18}{No. 18}{18. Einige stereometrische Sätze (1842)}
\Source{\emph{J.~reine angew. Math.} 23 (1842), pp.~275--284}
\PaperTitle{\NFolio{S2}{311}Ueber einige stereometrische Sätze.}
Die nachstehenden Sätze haben die Berechnung solcher Körper zum Gegenstande, welche von zwei parallelen Grundflächen und von Seitenflächen, die Dreiecke, Paralleltrapeze, windschiefe oder überhaupt geradlinige, krumme Flächen sind, begrenzt werden. Hierbei ging mein Bestreben vornehmlich dahin, für die Berechnung möglichst bequeme Formeln zu finden und dieselben elementar und einfach zu beweisen.

\Head{\SecKey{II18-s1}\HeadMark{II18-h4585}{§ 1. Fundamentalsatz}§ 1.\NL Fundamentalsatz.}
„\Sp{Ist die Grundfläche einer vierseitigen Pyramide \(ABCDE\) ein Paralleltrapez \(ABCD\), ist nämlich \(AD\) parallel mit \(BC\), und wird die Pyramide durch eine Ebene \(EFG\), welche durch ihre Spitze \(E\) und durch die Mitten \(F\), \(G\) der nicht parallelen Seiten \(AB\), \(CD\) der Grundflächen\Sic{154} geht, geschnitten, so sind die aus den Ecken \(A\), \(B\), \(C\), \(D\) auf diese Ebene gefällten Perpendikel gleich, und der Inhalt der Pyramide ist gleich vier Drittel von dem Producte aus dem Durchschnitts-Dreieck \(EFG\) in eines der Perpendikel.}“ Und

„\Sp{Wenn eine der beiden parallelen Seiten der Grundfläche verschwindet,} z. B. \Sp{wenn \(BC\) gleich \(0\) wird, und somit die Pyramide in eine dreiseitige übergeht, so bleibt auch für diese der Satz bestehen.}“

Dieser Satz ist elementar und sehr leicht zu beweisen.

\Head{\SecKey{II18-s2}§ 2.}
Man denke sich nun ein solches Polyëder \(K\), welches von zwei parallelen Vielecken \(A\), \(B\) als Grundflächen, und von Seitenflächen \(s\), \(s_{1}\), \NFolio{S2}{312}\(s_{2}\), \(\ldots\) begrenzt wird, welche Paralleltrapeze, oder auch zum Theil Dreiecke sind. Die Höhe des Körpers sei \(H\) gleich \(2h\). Die Durchschnitts-Figur, in welcher der Körper von der Ebene, die den Grundflächen parallel und in der Mitte zwischen denselben liegt, geschnitten wird, heisse \(C\). In dieser Ebene, z. B. innerhalb des Vielecks \(C\), nehme man einen beliebigen Punct \(P\) an und betrachte ihn als gemeinschaftliche Spitze von Pyramiden, welche die verschiedenen Flächen des Körpers \(K\) zu Grundflächen haben, und welche also zusammen diesen Körper ausmachen. Die Pyramiden über den Seitenflächen \(s\), \(s_{1}\), \(s_{2}\), \(\ldots\) sind alle von der Art, wie die im obigen Fundamentalsatze; jede wird von der genannten Ebene in einem Dreieck geschnitten, das dem obigen Dreiecke \(EFG\) entspricht, und alle diese Dreiecke bilden zusammen das Vieleck \(C\), so dass also die Summe der Pyramiden infolge des Fundamentalsatzes gleich \(\frac{4}{3}hC\) ist. Die Inhalte der Pyramiden über den Grundflächen \(A\) und \(B\) sind \(\frac{1}{3}hA\), \(\frac{1}{3}hB\). Demnach hat man für den Inhalt des Körpers \(K\) folgenden Ausdruck:
\[K = \frac{1}{3}h(A+B+4C) = \frac{1}{6}H(A+B+4C). \tag{1}\]
Das heisst:

„\Sp{Der Inhalt des Körpers \(K\) ist ein Sechstel von einem Prisma von gleicher Höhe \(H\) und über einer Grundfläche, welche so gross ist, als die beiden Grundflächen \(A\), \(B\) und die vierfache mittlere Durchschnitts-Figur \(C\) zusammengenommen.}“

\Head{\SecKey{II18-s3}§ 3.}
In jeder Seitenfläche \(s\) liegen drei entsprechende und parallele Seiten \(a\), \(b\), \(c\) der drei Vielecke \(A\), \(B\), \(C\), und es ist immer
\[2c = a+b;\]
diese Gleichung findet auch in dem Falle statt, wo die Seitenfläche ein Dreieck und also entweder
\[a = 0 \text{ oder } b = 0\]
ist. Daher ist auch, wenn man die Umfänge der Vielecke \(A\), \(B\), \(C\) durch (\(A\)), (\(B\)), (\(C\)) bezeichnet,
\[2(C) = (A)+(B), \tag{2}\]
das heisst:

„\Sp{Der doppelte Umfang des mittleren Durchschnittes ist der Summe der Umfänge beider Grundflächen gleich.}“

\Head{\SecKey{II18-s4}§ 4.}
Wird die Grundfläche \(B\) in ihrer Ebene um irgend einen festen Punct um \(180^{0}\) herumgedreht, so wird jede Seite \(b\) derselben wieder mit der \NFolio{S2}{313}nämlichen Seite \(a\) der festen Grundfläche \(A\) parallel, mit welcher sie zuvor parallel war; und werden sodann die nämlichen Ecken von \(A\) und \(B\), wie anfänglich, durch Gerade (oder Kanten) verbunden, so entsteht ein Körper \(K_1\), dessen Seitenflächen \(\sigma\), \(\sigma_1\), \(\sigma_2\), \(\ldots\) einander durchkreuzen, so dass an die Stelle der früheren Paralleltrapeze, jetzt sogenannte \Sp{überschlagene} Paralleltrapeze treten, und dass der Körper aus verschiedenen Theilen besteht, welche theils positiv, theils negativ zu nehmen sind\Fn{Sind z. B. beide Grundflächen \(A\), \(B\) Vierecke, so besteht der Körper im Allgemeinen aus drei Theilen, nämlich aus zwei schief abgeschnittenen, dreiseitigen Pyramiden, die über den Grundflächen \(A\), \(B\) liegen und sie zu Seitenflächen haben, und aus einer dazwischen liegenden, durch die vier Seitenflächen \(\sigma\), \(\sigma_1\), \(\sigma_2\), \(\sigma_3\) gebildeten dreiseitigen Pyramide; dann sind jene beiden als positiv nnd\Sic{155} diese letztere als negativ anzusehen.}. Heisst für diesen Fall die mittlere Durchschnitts-Figur \(C_1\) und ihre zu \(a\) und \(b\) gehörige Seite \(c_1\), so ist jetzt
\[2c_1 = a-b,\]
wo also \(c_1\) sowohl negativ als positiv sein kann; ebenso der Inhalt der Figur \(C_1\). Ausserdem hat man in analoger Weise, wie oben,
\[K_1 = \frac{1}{6}H(A+B+4C_1), \tag{3}\]
\[2(C_1) = (A)-(B), \tag{4}\]
d. h. „\Sp{Auch dieser Körper \(K_1\) ist ein Sechstel von einem Prisma von gleicher Höhe und über einer Grundfläche, welche so gross ist, als seine beiden Grundflächen und der vierfache mittlere Durchschnitt; und der Umfang dieses Durchschnittes ist der halben Differenz zwischen den Umfängen beider Grundflächen gleich.}“

\Head{\SecKey{II18-s5}§ 5.}
Da die Seiten (wie \(a\), \(b\), \(c\), \(c_1\)) der Vielecke \(A\), \(B\), \(C\), \(C_1\) respective parallel sind, so haben diese beziehlich gleiche Winkel (einzelne Seiten der Grundflächen \(A\), \(B\) sind Null, wofern unter den Seitenflächen der Körper \(K\), \(K_1\) sich Dreiecke befinden); und da ferner zwischen den entsprechenden Seiten die Gleichungen
\[2c = a+b \text{ und } 2c_1 = a-b\]
stattfinden, so folgt aus einer bekannten Formel --- nach welcher der Inhalt eines \(n\)-Ecks durch \(n-1\) Seiten und die von denselben gebildeten Winkel ausgedrückt wird --- für die Inhalte der vier Vielecke nachstehende Gleichung
\[A+B = 2C+2C_1, \tag{5}\]
d. h. „\Sp{die Summe der Grundflächen ist doppelt so gross, als die Summe der mittleren Durchschnitts-Figuren beider Körper}“.

\NFolio{S2}{314}Dadurch verwandeln sich die obigen Ausdrücke (1) und (3) für die Inhalte der beiden Körper \(K\), \(K_1\) in folgende:
\[K = H(C+\frac{1}{3}C_1), \tag{6}\]
\[K_1 = H(\frac{1}{3}C+C_1). \tag{7}\]
Das heisst:

„\Sp{Jeder der beiden Körper ist gleich einem Prisma von gleicher Höhe und über einer Grundfläche, welche so gross ist, wie seine mittlere Durchschnitts-Figur und ein Drittel der mittleren Durchschnitts-Figur des anderen Körpers.}“

Die Formel (6) stimmt mit derjenigen überein, welche Herr \Name{Koppe} in Bd. XVIII. S. 275 von \Name{Crelle}'s Journal aufgestellt und mittelst der Integral-Rechnung bewiesen hat\Fn{Einen besonderen Fall dieser Formel, wo nämlich der Körper \(K\) ein abgestumpfter Kegel ist, hat Herr Hofrath \Name{Schweins} mir schon im Jahre 1835 mitgetheilt; er hatte denselben zur Bequemlichkeit für practische Rechnungen aufgestellt. Für diesen Fall hat man \[K = H\left[\left(\frac{r+r_1}{2}\right)^{2}+\frac{1}{3}\left(\frac{r-r_1}{2}\right)^{2}\right]\pi = H[(r+r_1)^{2}+\frac{1}{3}(r-r_1)^{2}]\frac{\pi}{4},\] wo \(r\) und \(r_1\) die Radien der Grundflächen \(A\) und \(B\) sind.}.

\Head{\SecKey{II18-s6}§ 6.}
Lässt man die Grundflächen \(A\) und \(B\) durch Vermehrung ihrer Seitenzahl in Curven übergehen, so gehen auch die mittleren Durchschnitte \(C\), \(C_1\) in Curven und die Seitenflächen der Körper gehen in bestimmte abwickelbare krumme Flächen \(S\), \(S_1\) über; nämlich jede dieser Flächen ist die Enveloppe einer Ebene, die auf beiden Curven \(A\), \(B\) zugleich rollt. Da die bis dahin aufgestellten Formeln (1) bis (7) für diesen Grenzfall offenbar in gleicher Weise gültig sind, so hat man folgende Sätze:

1) „\Sp{Wenn ein Körper \(K\) oder \(K_1\) von parallelen Grundflächen \(A\) und \(B\), welche beliebige Curven sind, und von einer krummen abwickelbaren Seitenfläche \(S\) oder \(S_1\) begrenzt wird, so ist der Umfang seines mittleren Durchschnittes \(C\) oder \(C_1\) gerade halb so gross wie die Summe oder die Differenz der Umfänge der beiden Grundflächen} (Gl. (2) oder (4)).“

2) „\Sp{Die Summe der Inhalte beider Grundflächen ist doppelt so gross wie die Summe der Inhalte der mittleren Durchschnitte beider Körper} (5).“

3) „\Sp{Der Inhalt jedes der beiden in Betracht stehenden Körper \(K\), \(K_1\) ist ein Sechstel des Productes aus seiner Höhe in die Summe der beiden Grundflächen und des vierfachen mittleren Durchschnittes} (Gl. (1) oder (3)); \Sp{oder gleich dem} \NFolio{S2}{315}\Sp{Producte aus der Höhe in die Summe seines mittleren Durchschnittes und eines Drittels des mittleren Durchschnittes des anderen Körpers} (Gl. (6) oder (7)).“

\Head{\SecKey{II18-s7}§ 7.}
Gehen die Körper \(K\) und \(K_1\) insbesondere in abgestumpfte Pyramiden oder in abgestumpfte Kegel über, so werden die vier Figuren \(A\), \(B\), \(C\), \(C_1\) einander ähnlich, so dass sich verhält
\[\sqrt{A}:\sqrt{B}:\sqrt{C}:\sqrt{C_1} = a:b:c:c_1 = a:b:\frac{a+b}{2}:\frac{a-b}{2}, \tag{8}\]
wo \(a\), \(b\), \(c\), \(c_1\) entsprechende Seiten oder irgend welche homologe Dimensionen der Vielecke oder Curven \(A\), \(B\), \(C\), \(C_1\) sind. Dadurch modificiren sich die Ausdrücke (1) und (3), oder (6) und (7) für die Inhalte der Körper, wie folgt:
\[K = \frac{1}{3}HA\left(1+\frac{b}{a}+\left(\frac{b}{a}\right)^{2}\right) = \frac{1}{3}HA(1+n+n^{2}) = \frac{1}{3}HA\frac{n^{3}-1}{n-1}, \tag{9}\]
\[K_1 = \frac{1}{3}HA\left(1-\frac{b}{a}+\left(\frac{b}{a}\right)^{2}\right) = \frac{1}{3}HA(1-n+n^{2}) = \frac{1}{3}HA\frac{1+n^{3}}{1+n}, \tag{10}\]
wo \(b:a\) gleich \(n\) gesetzt ist. Oder da nach den Gl. (2) und (4)
\[2\sqrt{C} = \sqrt{A}+\sqrt{B} \text{ und } 2\sqrt{C_1} = \sqrt{A}-\sqrt{B},\]
und daher
\[4C = A+B+2\sqrt{AB} \text{ und } 4C_1 = A+B-2\sqrt{AB}, \tag{11}\]
so gehen sie auch in folgende bekannte Ausdrücke über:
\[K = \frac{1}{3}H(A+B+\sqrt{AB}); \quad K_1 = \frac{1}{3}H(A+B-\sqrt{AB}). \tag{12}\]

\Head{\SecKey{II18-s8}§ 8.}
Reduciren sich die Grundflächen auf zwei nicht parallele gerade Linien \(A\) und \(B\), so dass ihre Inhalte gleich \(0\) sind, so wird der Körper \(K\) (oder \(K_1\)) eine dreiseitige Pyramide; \(A\) und \(B\) sind gegenüberliegende Kanten und \(H\) ist ihr senkrechter Abstand von einander; der mittlere Durchschnitt \(C\) wird ein Parallelogramm, dessen Seiten den Kanten \(A\), \(B\) parallel und beziehlich halb so gross wie diese sind, so dass also
\[C = \frac{1}{2}A.\frac{1}{2}B\sin\varphi,\]
wo \(\varphi\) der Winkel ist, welchen \(A\) und \(B\) ihrer Richtung nach bilden. Demnach hat man in diesem Falle für den Inhalt des Körpers nach Gl. (1)
\[K = \frac{1}{6}H.4C = \frac{2}{3}HC = \frac{1}{6}HAB\sin\varphi, \tag{13}\]
d. h. „\Sp{der Inhalt jeder dreiseitigen Pyramide ist zwei Drittel des Productes aus dem Abstande \(H\) zweier gegenüberstehenden Kanten \(A\), \(B\) in den mit diesen Kanten parallelen mittleren \NFolio{S2}{316}Durchschnitt \(C\); oder gleich einem Sechstel des Productes aus den genannten zwei Kanten in ihren Abstand von einander und in den Sinus ihres Winkels.}“

\Head{\SecKey{II18-s9}§ 9.}
Sind \(A\) und \(B\), \(D\) und \(E\), \(F\) und \(G\) gegenüberstehende Kanten einer dreiseitigen Pyramide, so wird diese von jeder den Kanten \(A\) und \(B\) parallelen Ebene in einem Parallelogramm \(defg\) geschnitten, dessen Seiten beziehlich mit \(A\), \(B\) parallel, und dessen Ecken \(d\), \(e\), \(f\), \(g\) in den Kanten \(D\), \(E\), \(F\), \(G\) liegen. Bewegt sich die schneidende Ebene von \(A\) bis \(B\), so beschreibt jede der beiden Diagonalen \(de\), \(fg\) des Parallelogramms, z. B. \(de\), ein sogenanntes \Sp{windschiefes} Viereck \(ADBE\), d. i. ein Stück eines hyperbolischen Paraboloïds; und da die Diagonale beständig das Parallelogramm hälftet, so wird folglich auch die Pyramide von dem windschiefen Vierecke in zwei gleich grosse Theile \(k\) gleich \(k_1\) getheilt. Ein solcher Theil wird von drei Flächen begrenzt, nämlich von dem windschiefen Viereck \(ADBE\) und von zwei (ebenen) Dreiecken, die zwei Seitenflächen der Pyramide sind. Sein mittlerer Durchschnitt ist ein Dreieck \(\gamma\), nämlich die eine Hälfte des Parallelogramms \(C\), welches der mittlere Durchschnitt der Pyramide ist; demnach hat man für seinen Inhalt nach Gl. (13)
\[k = \frac{1}{2}.\frac{2}{3}HC = \frac{2}{3}H\gamma, \tag{14}\]
d. h. „\Sp{der Inhalt jedes der genannten Theile ist zwei Drittel von dem Producte aus der Höhe \(H\) in den mittleren Durchschnitt \(\gamma\)}“.

In gleicher Weise ergeben sich folgende Sätze:

Wird ein dreiseitiges Prisma von einer Ebene geschnitten, welche einer Seitenfläche desselben parallel ist, so ist der Schnitt ein Parallelogramm; bewegt sich die Ebene von der Seitenfläche bis zur gegenüberliegenden Kante, so beschreibt die Diagonale des Parallelogramms ein windschiefes Viereck, welches das Prisma in zwei gleich grosse Theile \(k\), \(k_1\) theilt. Der Inhalt jedes Theiles ist gleich \(\frac{2}{3}H\gamma\)\Sic{156}, d. h. gleich dem Producte aus dem mittleren Durchschnitte \(\gamma\) in die Höhe \(H\) (Abstand der Seitenfläche von der gegenüberliegenden Kante). --- Hier sind \(k\), \(k_1\) Körper, von denen jeder von einem windschiefen Viereck, einem Parallelogramm und zwei Dreiecken begrenzt wird.

Sind die Grundflächen \(A\), \(B\) eines vierseitigen, prismaförmigen Körpers, dessen Seitenkanten, verlängert, nicht in einem Puncte zusammentreffen und auch nicht parallel sind, Parallelogramme, so ist jeder mit ihnen parallele Schnitt gleichfalls ein Parallelogramm, dessen Diagonale, wenn sich die schneidende Ebene von \(A\) bis \(B\) bewegt, ein windschiefes \NFolio{S2}{317}Viereck beschreibt, durch welches das Prisma gehälftet wird, und wo wiederum jede Hälfte
\[k = k_1 = \frac{1}{12}H(A+B\Sic{157}),\]
ist. --- U. s. w.

\Head{\SecKey{II18-s10}§ 10.}
Man denke sich einen Körper \(\mathfrak{K}\), welcher zwei beliebige parallele Vielecke \(A\), \(B\) zu Grundflächen hat, und dessen Seitenflächen \(s\), \(s_{1}\), \(s_{2}\), \(\ldots\) windschiefe Vierecke, oder theils solche Vierecke und theils Paralleltrapeze und Dreiecke sind. Der mittlere Durchschnitt ist, wie früher (\Go{or-II18-s2}{§ 2}), ein geradliniges Vieleck \(\mathfrak{C}\). Ueber jede Seitenfläche \(s\), die ein schiefes Viereck ist, setze man einen solchen Körper \(k\), der die eine Hälfte einer dreiseitigen Pyramide ist, und zwar von derjenigen Pyramide, welche die in den Grundflächen \(A\), \(B\) liegenden Seiten \(a\), \(b\) des windschiefen Vierecks \(s\) zu gegenüberstehenden Kanten hat, also einen solchen Körper \(k\), wie er zu Anfang des vorigen Paragraphen beschrieben worden. Alle diese Körper \(k\) mögen auf der äusseren Seite aufgesetzt werden. Dadurch entsteht ein Körper \(K\), dessen Seitenflächen alle eben, nämlich Dreiecke und Paralleltrapeze, sind, und welcher mit dem vorigen \(\mathfrak{K}\) die Grundflächen \(A\), \(B\) gemein hat. Sein mittlerer Durchschnitt \(C\) besteht aus dem mittleren Durchschnitte \(\mathfrak{C}\) des Körpers \(\mathfrak{K}\) und aus einer Summe von Dreiecken \(\gamma\), welche einzeln die mittleren Durchschnitte der aufgesetzten Körper \(k\) sind (\Go{or-II18-s9}{§ 9}), so dass also
\[C = \mathfrak{C}+\Sigma(\gamma), \text{ oder } \Sigma(\gamma) = C-\mathfrak{C}.\]
Ebenso besteht der Körper \(K\) aus dem Körper \(\mathfrak{K}\) und aus der Summe der Körper \(k\). Daher hat man nach den Gl. (1) und (14)
\[\left\{\begin{aligned} \mathfrak{K} &= K-\Sigma(k) = \frac{1}{6}H(A+B+4C)-\frac{2}{3}H\Sigma(\gamma) \\ &= \frac{1}{6}H(A+B+4C)-\frac{4}{6}H(C-\mathfrak{C}) \\ &= \frac{1}{6}H(A+B+4\mathfrak{C}); \end{aligned}\right. \tag{15}\]
d. h. „\Sp{auch bei dem Körper \(\mathfrak{K}\), dessen Seitenflächen zum Theil oder alle windschiefe Vierecke sind, wird der Inhalt in gleicher Weise gefunden, nämlich er ist ein Sechstel des Productes aus der Höhe in die Summe der Grundflächen und des vierfachen mittleren Durchschnittes.}“

Dieser Satz gilt in gleicher Weise für denjenigen Körper \(\mathfrak{K}_{1}\), welcher entsteht, wenn die Grundfläche \(B\) in ihrer Ebene um \(180^{0}\) herumgedreht wird, und bei welchem also die Seitenflächen einander durchkreuzen, wie oben \Go{or-II18-s4}{§ 4} beim Polyëder \(K_1\). Auch finden hier in analoger Weise, wie oben (Gl. (5), (6) und (7)), die folgenden Gleichungen statt:
\[A+B = 2\mathfrak{C}+2\mathfrak{C}_{1}; \tag{16}\]
\[\mathfrak{K} = H(\mathfrak{C}+\frac{1}{3}\mathfrak{C}_{1}) \text{ und } \mathfrak{K}_{1} = H(\frac{1}{3}\mathfrak{C}+\mathfrak{C}_{1}). \tag{17}\]

\NFolio{S2}{318}\Head{\SecKey{II18-s11}§ 11.}
Lässt man die Grundflächen \(A\) und \(B\), die als Vielecke vorausgesetzt worden, in Curven übergehen, so wird die Seitenfläche des Körpers \(\mathfrak{K}\) irgend eine geradlinige, krumme Fläche \(\mathfrak{S}\), d. h. eine durch Bewegung einer Geraden erzeugte Fläche (\emph{surface réglée}); und dann geht auch der mittlere Durchschnitt \(\mathfrak{C}\) in eine Curve über; die obige Formel (15) bleibt aber offenbar auch für diesen Fall noch gültig. Demnach folgt der Satz:

„\Sp{Sind die Grundflächen \(A\), \(B\) eines cylinderförmigen Körpers \(\mathfrak{K}\) parallel und von beliebigen Curven umschlossen, und ist die Seitenfläche \(\mathfrak{S}\) desselben irgend eine geradlinige, krumme Fläche, so ist sein Inhalt ein Sechstel des Productes aus der Höhe in die Summe der beiden Grundflächen und des vierfachen mittleren Durchschnittes.}“

Der Satz bleibt in gleicher Weise bestehen, wenn die Umfänge der Grundflächen nur zum Theil in Curven übergehen und die übrigen Theile gerade Linien bleiben, wobei dann in entsprechender Weise die Seitenfläche \(\mathfrak{S}\) aus verschiedenartigen Theilen bestehen kann, aus allgemeinen geradlinigen, krummen Flächen und aus ebenen Flächen. Dadurch lässt sich also der Satz auf beliebige geradlinige, krumme Flächen anwenden, d. h. ihre Cubatur lässt sich mittelst desselben bewerkstelligen.

Einen einfachen besonderen Fall des vorstehenden Satzes gewährt das einfache Hyperboloïd (\emph{hyperboloïde à une nappe}). Wird dasselbe z. B. von zwei parallelen Ebenen in Ellipsen \(A\), \(B\) geschnitten, so wird der Inhalt des von den Grundflächen \(A\), \(B\) und dem zwischen ihnen liegenden Theile \(\mathfrak{S}\) des Hyperboloïds begrenzten Körpers \(\mathfrak{K}\) auf die angegebene Weise gefunden. Nämlich es ist dann auch der mittlere Durchschnitt \(\mathfrak{C}\) eine Ellipse, und wenn man die halben Axen der Ellipsen \(A\), \(B\), \(\mathfrak{C}\) durch \(a\) und \(\alpha\), \(b\) und \(\beta\), \(c\) und \(\gamma\) bezeichnet, so hat man
\[\mathfrak{K} = \frac{\pi}{6}H(a\alpha+b\beta+4c\gamma). \tag{18}\]

Ein anderer interessanter besonderer Fall ist folgender:

Sind im Raume zwei unbegrenzte feste Gerade \(A\), \(B\) gegeben, ist ihr senkrechter Abstand von einander \(H\) gleich \(2h\), und soll eine gegebene Gerade gleich \(2a\) sich so bewegen, dass ihre Endpuncte auf den festen Geraden \(A\), \(B\) fortgleiten, so beschreibt sie eine geradlinige krumme Fläche, die einen Körper begrenzt, dessen Inhalt
\[\mathfrak{K} = \frac{4}{3}h(a^{2}-h^{2})\pi \tag{19}\]
ist. Dieses Resultat ist dadurch merkwürdig, dass es von dem Winkel \(\varphi\) unabhängig ist, welchen die festen Geraden \(A\), \(B\) ihrer Richtung nach mit einander bilden, d. h. das Volumen des Körpers bleibt constant, welche Grösse dieser Winkel haben mag, wenn nur \(h\) und \(a\) sich nicht ändern. \NFolio{S2}{319}Nämlich der mittlere Durchschnitt \(\mathfrak{C}\) ist hier eine Ellipse, deren Halbaxen \(\alpha\) und \(\beta\) --- wenn \(a^{2}-h^{2}\) gleich \(b^{2}\) gesetzt wird --- beziehlich \(b\cot\frac{1}{2}\varphi\) und \(b\operatorname{tang}\frac{1}{2}\varphi\) sind, so dass also ihr Inhalt gleich
\[\alpha\beta\pi = b^{2}\pi = (a^{2}-h^{2})\pi\]
constant ist. Wenn insbesondere \(\varphi\) gleich \(90^{0}\) wird, so ist der mittlere Durchschnitt ein Kreis.

\Head{\SecKey{II18-s12}§ 12.}
Viele von den im Vorstehenden betrachteten Körpern behandelt unter anderen auch \Name{M. Hirsch} in seiner „\emph{Sammlung geometrischer Aufgaben}“ (Th. II. § 101--106; § 155--157; § 180--190). Er findet die Formeln für den Inhalt durch Hülfe der Trigonometrie und Projection. Die gegenwärtige Darstellung ist unstreitig einfacher, zusammenhängender und umfassender; auch sind die Formeln zum Theil bequemer. Vergleicht man seine Formeln mit den hier gegebenen, so ergeben sich z. B. folgende Relationen.

Für den in \Go{or-II18-s2}{§ 2} betrachteten Körper \(K\) findet \Name{Hirsch} (S. 204, § 156) --- wenn die Seiten der Grundflächen \(A\) und \(B\) durch \(a\), \(a_1\), \(a_2\), \(\ldots\) und \(b\), \(b_1\), \(b_2\), \(\ldots\) bezeichnet werden --- die Formel
\[K = \frac{1}{3}H(A+B)+\frac{1}{6}H\Sigma[ab_1\sin(aa_1)], \tag{20}\]
wo
\[\begin{aligned} \Sigma[ab_1\sin(aa_1)] = ab_1\sin(aa_1)+ab_2\sin(aa_2)+\cdots+ab_{n-2}\sin(aa_{n-2}) & \\ +a_1b_2\sin(a_1a_2)+\cdots+a_1b_{n-2}\sin(a_1a_{n-2}) & \\ +\ldots & \\ +a_{n-3}b_{n-2}\sin(a_{n-3}a_{n-2}). & \end{aligned}\]
Diese Formel mit der obigen (1) verglichen, giebt
\[\Sigma[ab_1\sin(aa_1)] = 4C-A-B; \tag{21}\]
oder, da nach Gl. (5)
\[A+B = 2C+2C_1,\]
so folgt
\[\Sigma[ab_1\sin(aa_1)] = 2C-2C_1, \tag{22}\]
und in der That sind die beiderseitigen Ausdrücke dieser Gleichung identisch, wenn man das, was oben (\Go{or-II18-s5}{§ 5}) von den Vielecken \(C\) und \(C_1\) angegeben worden, berücksichtigt.

Für den in \Go{or-II18-s10}{§ 10} beschriebenen Körper \(\mathfrak{K}\) giebt \Name{Hirsch} (S. 252, § 189) die Formel
\[\left\{\begin{aligned} \mathfrak{K} &= \frac{1}{2}H(A+B)-\frac{1}{12}H[ab\sin(ab)+bc\sin(bc)+cd\sin(cd)+\cdots+ta\sin(ta)] \\ &= \frac{1}{2}H(A+B)-\frac{1}{12}H\Sigma[ab\sin(ab)], \end{aligned}\right. \tag{23}\]
wo \(a\), \(b\), \(c\), \(\ldots\) \(t\) die Projectionen der Seitenkanten des Körpers auf die \NFolio{S2}{320}Grundfläche \(A\) sind. Durch Vergleichung dieser Formel mit der Gl. (15) folgt
\[\Sigma[ab\sin(ab)] = 4(A+B-2\mathfrak{C}), \tag{24}\]
und vermöge der Gl. (16)
\[\Sigma[ab\sin(ab)] = 8\mathfrak{C}_{1}. \tag{25}\]

Oder, da beide Formeln bestehen bleiben, wenn die windschiefen Seitenflächen in Paralleltrapeze, und damit der Körper \(\mathfrak{K}\) in das Polyëder \(K\) übergeht, so hat man auch für diesen Fall
\[\Sigma[ab\sin(ab)] = 8C_1. \tag{26}\]

\selectlanguage{german}\frenchspacing
\UnitStart{II19}{No. 19}{19. Eine Aufgabe über das Dreieck (1844)}
\Source{\emph{J.~reine angew. Math.} 28 (1844), pp.~375--379}
\PaperTitle{\NFolio{S2}{323}Elementare Lösung einer Aufgabe über das ebene und das sphärische Dreieck.}
Eine elementare Aufgabe über das geradlinige Dreieck, die mir im Jahre 1840 von Herrn Prof. \Name{Lehmus} mit dem Wunsche zukam: „\Sp{eine rein geometrische Lösung derselben zu finden}“ und die ich später gelegentlich Anderen als Uebungsbeispiel mittheilte, ist in neuester Zeit in verschiedenen Druckschriften öffentlich zur Sprache gebracht und gelöst worden. Irrthümlicherweise wurde aber die Aufgabe theils mir zugeschrieben, theils nicht so elementar gelöst, wie der Urheber derselben und ich es verlangten; auch wurde der Gegenstand mit solchen Bemerkungen begleitet, welche meine einfache Absicht, die ich bei gesprächsweiser Mittheilung der Aufgabe hatte, weit übertreffen. Dies veranlasst mich --- um Missverständnisse zu verhindern --- meine eigene Lösung der Aufgabe, welche ich damals gefunden und Herrn \Name{Lehmus} sogleich mitgetheilt habe, hier nachträglich zu veröffentlichen, zumal da ein grosser Kenner der Geometrie, Herr \Name{Sturm}, der von seinen Zuhörern und Anderen verschiedene Lösungen besass, die meinige für die elementarste hielt. Bei dieser Gelegenheit werde ich zugleich auf die Gründe aufmerksam machen, warum die Aufgabe für die Rechnung umständlicher ausfällt, als man auf den ersten Blick vermuthet; ausserdem werde ich auch die Aufgabe etwas allgemeiner fassen, und zuletzt noch die analoge sphärische Aufgabe behandeln.

\ShortRule
\Head{\HeadMark{II19-h4633}{Aufgabe I}Aufgabe I.}
„\Sp{Wenn in einem geradlinigen Dreieck die Abschnitte der zwei Geraden, welche dessen Winkel an der Grundlinie hälften, zwischen den Ecken des Dreiecks und den Gegenseiten gleich lang sind, so ist die Frage, ob dann das Dreieck gleichschenklig sei.}“

Wenn also z. B. in dem Dreiecke \(ACB\) (Taf. XV \Go{or-fig-II19.1}{Fig. 1}) Winkel \(\alpha = \alpha_1\), Winkel \(\beta = \beta_1\) und die Gerade \(AD = BE\) oder \(a = b\), so ist die Frage, ob \(AC = BC\) oder, was auf dasselbe hinausläuft, ob \(\alpha = \beta\) sei.

\Figs{\OneFig{II19.1}{1}}
Wollte man annehmen, die Winkel \(\alpha\) und \(\beta\) könnten ungleich sein, etwa \(\alpha > \beta\) (also auch \(\alpha_1 > \beta_1\)), so zeigt sich die Unmöglichkeit leicht, wie folgt.

Vermöge der Dreiecke \(ADB\) und \(BEA\), die nach Voraussetzung zwei Paar gleiche Seiten und dazwischen die ungleichen Winkel \(\alpha\) und \(\beta\) \NFolio{S2}{324}haben, folgt, dass \(BD > AE\) oder \(d > e\) und Winkel \(ADB > BEA\) (weil \(\alpha_1+\alpha+\beta > \beta_1+\beta+\alpha\)). Diese Dreiecke denke man sich für einen Augenblick (zur bequemeren Uebersicht) in solche Lage gebracht (Taf. XV \Go{or-fig-II19.2}{Fig. 2}), wo sie auf entgegengesetzten Seiten über derselben Grundlinie \(c = AB\) stehen, und wo die Seiten den durch dieselben Buchstaben bezeichneten in \Go{or-fig-II19.1}{Fig. 1} auf Taf. XV gleich sind. Da nach der Annahme \(a = b\) (d. i. \(AD = BE\) Taf. XV \Go{or-fig-II19.1}{Fig. 1}), so ist, wenn man die Gerade \(DE\) zieht, Winkel \(n = m\), und daher, da Winkel \(D > E\) (d. i. Winkel \(ADB > BEA\) Taf. XV \Go{or-fig-II19.1}{Fig. 1}), auch Winkel \(x > y\); daraus folgt, dass \(e > d\) sein muss, was dem Vorigen, \(d > e\), widerspricht. Demnach können \(\alpha\) und \(\beta\) nicht ungleich, und folglich muss das vorgelegte Dreieck \(ACB\) gleichschenklig sein.

\Figs{\OneFig{II19.2}{2}}
Dieses ist meine oben erwähnte erste Lösung der Aufgabe. Die Schwierigkeit, welche die Aufgabe bei anderer Behandlung darbietet, mag ihren Grund darin haben, dass die eine Voraussetzung nicht so absolut bestimmt ist, wie man auf den ersten Blick leicht glauben möchte. Denn wenn gesagt wird: „\Sp{die Winkel an der Grundlinie werden gehälftet,}“ so ist dies sowohl auf die \Sp{inneren} als auf die \Sp{äusseren} Winkel an der Grundlinie anzuwenden; was dann im Wesentlichen drei verschiedene Fälle giebt, indem nämlich, wenn man die bis an die Gegenseiten verlängerten Strahlen, welche die inneren Winkel hälften, durch \(a\) und \(b\), und diejenigen, welche die äusseren Winkel hälften, durch \(a_1\) und \(b_1\) bezeichnet, entweder
\[a = b, \tag{1}\]
oder
\[a_1 = b_1, \tag{2}\]
oder
\[\left\{\begin{aligned} & a = b_1, \\ \text{oder } & \\ & a_1 = b \end{aligned}\right. \tag{3}\]
angenommen werden kann. Im ersten Falle (1) ist nun zufolge des obigen Beweises das Dreieck allemal gleichschenklig. Beim zweiten Falle (2) kommt es noch auf eine nähere Unterscheidung an, ob nämlich \(\alpha\)) beide Strahlen \(a_1\), \(b_1\) die verlängerten Gegenseiten jenseits der Spitze \(C\), oder beide dieselben unterhalb der Grundlinie \(AB\) treffen, oder ob \(\beta\)) der eine die Gegenseite jenseits der Spitze und der andere sie unterhalb der Grundlinie trifft. Unter der Bedingung (\(\alpha\)) ist das Dreieck gleichschenklig; dagegen unter (\(\beta\)) nicht. Im dritten Falle (3) endlich ist das Dreieck im Allgemeinen nicht gleichschenklig (nur scheint die Möglichkeit vorhanden zu sein, dass es in ganz besonderem Falle gleichschenklig sein kann, wobei es dann aber ein der Form nach ganz bestimmtes Dreieck ist, d. h. bestimmte Winkel hat).

Da nun die Aufgabe alle diese Fälle für die Rechnung stillschweigend \NFolio{S2}{325}zugleich umfasst, so begreift man, wie diese, wenn sie nicht geschickt angegriffen wird, auf höhere Gleichungen führen muss.

Für den genannten Fall (\(\alpha\)), mit der Bedingung, dass beide Strahlen \(a_1\), \(b_1\) die Gegenseiten jenseits der Spitze \(C\) treffen, ist der Beweis dem obigen fast gleich.

Nämlich wollte man annehmen, es sei \(\alpha_1 > \beta_1\) (Taf. XV \Go{or-fig-II19.3}{Fig. 3}), so wäre \(p+\beta > q+\alpha\), und daher \(AE > BD\) (als Seiten der Dreiecke \(AEB\) und \(BDA\)) und \(y > x\) (als Winkel der Dreiecke \(BCE\) und \(ACD\), deren Winkel bei \(C\) gleich sind, und wo \(\alpha > \beta\)). Bringt man das Dreieck \(AEB\) in die Lage von \(BE_1A\), wobei also \(BE_1 = AE\), \(q_1 = q\), \(y_1 = y\), \(b_0 = b_1 = a_1\), etc. und zieht die Gerade \(DE_1\), so ist \(n = m\) und \(y_1 > x\), also \(m+y_1 > n+x\), folglich \(BD > BE_1\), oder \(BD > AE\); was dem Vorigen, \(AE > BD\), widerspricht; daraus schliesst man, dass \(\alpha_1 = \beta_1\) und somit das Dreieck \(ACB\) gleichschenklig sein muss\Fn{Man könnte übrigens auch, wie folgt, schliessen. Wäre \(\alpha_1 > \beta_1\), so wäre auch wie oben, \(y > x\) und \(p > q\), und daher \(AC > BC\); dagegen müsste, da die Dreiecke \(ACD\) und \(BCE\), vermöge ihrer gleichen Winkel bei \(C\) und ihrer gleichen Seiten \(AD = BE\), gleichen Kreisen eingeschrieben sind, und da \(y > x\) ist, auch \(BC > AC\) sein, was sich widerspricht. Daher muss \(\alpha_1 = \beta_1\) und demzufolge \(AC = BC\) sein. --- Da dieser Beweis sich auf den Kreis stützt, so ist er nicht so elementar, wie der obige.}.

\Figs{\OneFig{II19.3}{3}}
Wenn dagegen beide Strahlen \(a_1\), \(b_1\) den Gegenseiten unterhalb der Grundlinie begegnen, wie in \Go{or-fig-II19.4}{Fig. 4} auf Taf. XV, so scheint der Beweis nicht auf analoge Weise stattzufinden. Ich habe dafür den folgenden, minder einfachen aufgestellt.

\Figs{\OneFig{II19.4}{4}}
Sollten \(\alpha\) und \(\beta\) ungleich sein können, etwa \(\alpha > \beta\), so wäre \(BF > AF\) und daher \(FD > FE\). Man nehme \(FG = FA\) und \(FH = FE\), so ist \(GB = HD\) (weil nach der Voraussetzung \(AD = BE\) oder \(a_1 = b_1\)). Ferner sind die Dreiecke \(HFG\) und \(EFA\) congruent, daher \(\alpha_2 = \alpha_1 = \alpha\), mithin \(\alpha_2 > \beta_1\), und folglich muss die Gerade \(GH\) der Seite \(CB\) jenseit \(D\), etwa in \(K\) begegnen, und zwar unter einem Winkel \(\gamma\), welcher, wie leicht zu sehen, gleich \(2\varepsilon\) ist. Nun ist vermöge des Dreiecks \(DAC\) Winkel \(\alpha_1 = C+D\), daher \(\alpha > D\) (da \(\alpha = \alpha_1\)), und mithin \(BD > BA\). Nimmt man \(BL = BA\), so sind die Dreiecke \(BAG\) und \(BLG\) congruent, also ist \(\varepsilon_1 = \varepsilon\). Aber als äusserer Winkel des Dreiecks \(GLK\) ist \(\varepsilon_1 > \gamma\), also auch \(\varepsilon > \gamma\); was dem Vorigen, \(\gamma = 2\varepsilon\), widerspricht. Folglich können \(\alpha\) und \(\beta\) nicht ungleich sein, d. h. das Dreieck \(ACB\) muss gleichschenklig sein\Fn{Auf fast ähnliche Art lässt sich auch der obige Fall (1) beweisen.}.

Die obige Aufgabe (I) kann übrigens auch etwas allgemeiner gestellt und doch ebenso leicht gelöst werden, nämlich, wie folgt.

\Head{\HeadMark{II19-h4645}{Aufgabe II}Aufgabe II.}
„\Sp{Wenn die Winkel an der Grundlinie eines Dreiecks in gleichem Verhältniss getheilt werden, so dass \(\alpha:\alpha_1 = \beta:\beta_1\), und} \NFolio{S2}{326}\Sp{wenn die bis an die Gegenseiten verlängerten Theilungslinien \(AD\) und \(BE\) gleich lang sind, so ist die Frage, ob dann das Dreieck gleichschenklig sei.}“

Für die Fälle von \Go{or-fig-II19.1}{Fig. 1} und \Go{or-fig-II19.3}{Fig. 3} auf Taf. XV lässt sich in ähnlicher Weise, wie oben, zeigen, dass das Dreieck auch unter den gegenwärtigen Bedingungen gleichschenklig sein muss.

In Rücksicht des sphärischen Dreiecks lassen sich die beiden entsprechenden Aufgaben zum Theil auf fast gleiche Art elementar behandeln.

\Head{\HeadMark{II19-h4649}{Aufgabe III}Aufgabe III.}
„\Sp{Wenn die beiden Hauptkreisbogen, welche die Winkel an der Grundlinie in einem sphärischen Dreieck hälften, von den Winkeln bis an die Gegenseiten genommen, gleich lang sind, so ist die Frage, ob dann das Dreieck gleichschenklig sei.}“

Es sei im Dreieck \(ACB\) (Taf. XV \Go{or-fig-II19.5}{Fig. 5}) Winkel \(\alpha = \alpha_1\), \(\beta = \beta_1\) und der Hauptkreisbogen \(AD = BE\). Sollten \(\alpha\) und \(\beta\) ungleich sein können, etwa \(\alpha > \beta\), so wäre \(BF > AF\), und daher \(FD > FE\). Man nehme \(FH = FA\) und \(FG = FE\), so sind die Dreiecke \(AFE\) und \(HFG\) symmetrisch gleich, also Winkel \(x_1 = x\) und \(\alpha_2 = \alpha_1\). Da das Dreieck \(BFD\) offenbar grösseren Inhalt hat als das Dreieck \(HFG\), so muss auch seine Winkelsumme grösser sein als die des letzteren; den Winkel bei \(F\) haben sie gemein, und von den übrigen ist \(\alpha_2 > \beta_1\) (weil \(\alpha_2 = \alpha_1 > \beta_1\)), daher muss Winkel \(y > x_1\), und somit auch \(y > x\) sein. Da ferner die Dreiecke \(BAD\) und \(ABE\) zwei Paar gleiche Seiten und dazwischen die ungleichen Winkel \(\alpha > \beta\) haben, so ist Seite \(d > e\) (d. i. \(BD > AE\)). Man denke sich nun das Dreieck \(ABE\) in der Lage von \(BAE_1\), wo nämlich Winkel \(x_2 = x\), \(\gamma = \alpha+\alpha_1\), Seite \(e_1 = e\) (\(BE_1 = AE\)), etc. ist, so wird man --- falls der Winkel \(DBE_1 = \gamma+\beta+\beta_1 < \pi\), d. h. falls die Summe der Winkel an der Grundlinie \(AB\) im gegebenen Dreieck \(ACB\) kleiner als zwei Rechte ist --- durch Hülfe des Hauptkreisbogens \(DE_1\) auf ganz gleiche Weise, wie oben bei \Go{or-fig-II19.2}{Fig. 2} auf Taf. XV, auf den Widerspruch geführt, dass \(e_1 > d\), also \(e > d\) sein müsste; woraus sodann auf die Gleichheit von \(\alpha\) und \(\beta\), und daraus auf die Gleichheit von \(AC\) und \(BC\) geschlossen wird.

\Figs{\OneFig{II19.5}{5}}
Für die andere, allgemeinere Aufgabe, wo die Winkel an der Grundlinie, statt gehälftet, in irgend einem gleichen Verhältniss getheilt werden, folgt auf gleiche Weise, dass das Dreieck gleichschenklig sein muss, falls die Summe der beiden Winkel an der Grundlinie kleiner als zwei Rechte ist.

Wenn dagegen die Summe der Winkel an der Grundlinie grösser als zwei Rechte ist, so wird der Beweis für beide Aufgaben unbrauchbar. --- Ich begnüge mich mit dieser Andeutung und überlasse es den Liebhabern, die vollständige, aber möglichst elementare Lösung aufzufinden.

\selectlanguage{italian}\frenchspacing
\UnitStart{II20}{No. 20}{20. Coniche inscritte e circoscritte (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~97--106; \emph{Giornale arcadico di Roma} 99, pp.~147--161}
\PaperTitle{\NFolio{S2}{329}Teoremi relativi alle coniche inscritte e circoscritte.}
\Head{I.}
Un punto arbitrario \(P\) (Tav. XVI \Go{or-fig-II20.1}{Fig. 1}), preso nel piano di un dato triangolo \(ABC\), si può sempre riguardare come il centro di una sezione conica che tocca i lati del triangolo. La natura di questa sezione conica è messa in evidenza dal criterio che segue. S'immagini un secondo triangolo \(A'B'C'\), i cui vertici siano nel mezzo de' lati del primo triangolo \(ABC\). I lati del nuovo triangolo \(A'B'C'\), prolungati all'infinito, dividono tutto lo spazio del piano in sette parti: cioè, nello spazio finito del triangolo medesimo \(A'B'C'\); nei tre spazi degli angoli opposti ai suoi angoli interni; e finalmente nei tre spazi esterni adiacenti ai suoi lati. La sezione conica sarà ellisse, se il suo centro \(P\) si trova nell' uno de' primi quattro spazi; e sarà iperbola, se \(P\) si trova nell'uno de'tre spazi rimanenti. Quando il punto \(P\) è in uno de'tre lati dello stesso triangolo \(A'B'C'\), o nel loro prolungamento, la sezione conica passa al limite dove si restringe in una retta, e può esser considerata, qual più aggrada, ellisse, od iperbola. Allontanandosi il punto \(P\) all'infinito, la sezione conica diventa una parabola.

\Figs{\OneFig{II20.1}{1}}
Allorchè la sezione conica è un'ellisse, la sua area \(E\) può sempre determinarsi facilmente per la data situazione del suo centro \(P\). Infatti, chiamate \(\alpha'\), \(\beta'\), \(\gamma'\), le perpendicolari abbassate da \(P\) sui lati del secondo triangolo \(A'B'C'\), ed essendo \(r\) il raggio del cerchio circoscritto al primo triangolo \(ABC\), si ha sempre
\[E^{2} = 4\pi^{2}r\alpha'\beta'\gamma'.\]
Pel caso dell' iperbola, si ha la stessa equazione purchè la quantità \(E\) significhi l'area dell'ellisse che ha gli stessi assi principali dell'iperbola.

\Head{II.}
Il punto \(P\) è sempre nello stesso tempo il centro di un'altra sezione conica circoscritta al medesimo dato triangolo \(ABC\), ed ha qui luogo la \NFolio{S2}{330}corrispondenza notabile, che questa conica è dello stesso genere che l'inscritta; e quando ne'casi limiti l'inscritta si riduce ad una retta, la circoscritta viene a risolversi in un sistema di due parallele.

Anche per l'area dell'ellisse circoscritta si ha una formula interessante. Infatti, chiamate \(\alpha\), \(\beta\), \(\gamma\) le tre perpendicolari abbassate da \(P\) sui lati del triangolo \(ABC\), ed essendo \(F\) l'area dell'ellisse, sarà sempre
\[F^{2} = \pi^{2}r\frac{\alpha^{2}\beta^{2}\gamma^{2}}{\alpha'\beta'\gamma'}.\]
Pel caso dell'iperbola vale l'osservazione precedente.

Dalle proposizioni (I) e (II) si ricava il seguente corollario. Designate per \(E'\), \(F'\) le aree di due nuove ellissi le quali abbiano il medesimo centro \(P\), e siano inscritte e circoscritte al secondo triangolo \(A'B'C'\), si ha sempre
\[E^{2} = 4E'F'.\]
Dai teoremi precedenti si deducono inoltre i seguenti.

\Head{III.}
Consideriamo le due coniche inscritta e circoscritta al triangolo \(ABC\), ed aventi comune il centro nel punto arbitrario \(P\). Per il bel teorema del sig. \Name{Poncelet}, vi sono innumerevoli altri triangoli a ciascuno de'quali le medesime coniche sono l'una inscritta e l'altra circoscritta. Pe'vertici del triangolo \(ABC\) si conducano tre rette parallele ai lati opposti: ne risulterà, simile al triangolo \(ABC\), un nuovo triangolo, i cui lati saranno dimezzati da'vertici del triangolo \(ABC\). Ripetendo la medesima costruzione sopra ogni triangolo a cui le due coniche sono l'una inscritta e l'altra circoscritta, si otterrà una serie di nuovi triangoli, rispetto ai quali sussisterà la notabile proprietà, che le coniche loro inscritte dal medesimo centro \(P\), avranno tutte l'area medesima.

\Head{IV.}
Per mezzo del triangolo ausiliare \(A'B'C'\) possono determinarsi facilmente i punti di contatto de'tre lati del triangolo \(ABC\) colla sezione conica del centro \(P\). Infatti, supposto che i vertici \(A'\), \(B'\), \(C'\) siano rispettivamente i punti medii de'lati \(BC\), \(CA\), \(AB\), sia \(\alpha\) la intersezione delle due rette \(PA'\) e \(B'C'\): condotta la retta \(A\alpha\), essa segherà il lato \(BC\) nel punto ov'è in contatto colla sezione conica. Invertendo questa costruzione, trovasi il centro della sezione conica dati che siano due de'tre punti di contatto; ciò che procura sempre la conoscenza della situazione del terzo, essendochè le tre rette condotte ai punti di contatto da'vertici opposti \(A\), \(B\), \(C\), s'intersecano mutuamente in un punto.

Il problema analogo per la sezione conica circoscritta al dato triangolo \(ABC\), sarebbe di determinare le sue tangenti ne'vertici \(A\), \(B\), \(C\), dato il \NFolio{S2}{331}suo centro \(P\). Anche questo problema può risolversi per mezzo del triangolo ausiliare \(A'B'C'\), ma in un modo un poco più complicato.

\Head{V.}
Il luogo geometrico de'centri di tutte le coniche di area eguale ed inscritte al medesimo dato triangolo \(ABC\), è una curva del terzo grado, i cui asintoti sono i lati del secondo triangolo \(A'B'C'\) definito di sopra, ed i loro punti di contatto posti nell'infinito sono nello stesso tempo punti d'inflessione\Fn{Se avviene che una curva abbia un tale asintoto, che il punto di contatto situato nell'infinito sia pure punto d'inflessione, allora i due rami della curva cui si avvicina l'asintoto nelle sue direzioni opposte, si trovano dalla medesima parte dell'asintoto. Quando il contatto nell'infinito è un contatto volgare, i due rami sono situati rispetto all'asintoto in parti diverse. Cotesti due rami possono sempre riguardarsi come formanti un continuo passando per l'infinito; come si vede nella proiezione \Sp{polare}, allorchè si muta il polo, o \Sp{punto di vista}, in modo che la proiezione del contatto cada ad una distanza infinita.}. Pel caso della ellisse, questa curva può avere forme differenti; vale a dire, oltre i tre rami infiniti negli spazi esterni (i quali, mediante il passaggio per l'infinito, formano un tratto continuo) la curva nello spazio interno contiene un'ovale isolata, o un punto isolato (il centro di gravità comune ai due triangoli \(ABC\), \(A'B'C'\)), o nulla più di reale, secondochè la data area dell'ellisse sia inferiore, eguale o superiore all'area del triangolo \(ABC\) moltiplicata per \(\frac{4}{3\sqrt{2}}\Sic{158}\pi\).

\Head{VI.}
Il luogo geometrico de'centri di tutte le sezioni coniche di area data e circoscritte al medesimo dato triangolo \(ABC\), è una curva di sesto grado, la quale ha punti doppi ne'mezzi \(A'\), \(B'\), \(C'\) de'lati del triangolo, e ha un doppio contatto coi lati stessi ne' loro punti all'infinito\Fn{Una curva si dice avere un \Sp{doppio contatto} con una retta ne'punti \Sp{posti all' infinito}, quando questa retta è asintota nello stesso tempo di quattro rami della curva nelle direzioni opposte e dall'una e dall' altra parte della retta. Nella proiezione polare questi quattro rami si cangiano in due rami che si toccano mutuamente, e l'asintoto diventa la loro tangente commune.}. Pel caso della ellisse, questo contatto risulta immaginario; e se l'area resta inferiore ad una certa quantità, i punti doppi riescono tutti punti isolati, e la curva rimane tutta dentro al triangolo \(A'B'C'\); se poi l'area dell'ellisse è appunto eguale a questa quantità (la quale è l'area del triangolo \(ABC\) moltiplicata per \(\pi\)), i tre punti \(A'\), \(B'\), \(C'\) diventano punti di regresso. Se l'area data è superiore alla detta quantità, la curva de'centri non resta soltanto nell'interno del triangolo \(A'B'C'\), ma da' punti \(A'\), \(B'\), \(C'\) esce \NFolio{S2}{332}fuori agli spazi esterni ove forma tre cappi. Le tre \Go{or-fig-II20.1}{figure 1}, \Go{or-fig-II20.2}{2}, \Go{or-fig-II20.3}{3} della tavola XVI annessa mostrano la forma della curva, la prima nel caso dell' iperbola, la seconda e la terza ne'casi della ellisse quando la curva resta tutta dentro al triangolo \(A'B'C'\), e quando esce agli spazi esterni. Si vede che nel caso della ellisse, la curva forma sempre un solo tratto, e che anche nel caso dell'iperbola i sei rami infiniti della curva debbono essere riguardati come formanti un tratto continuo, mediante il passaggio per l'infinito. Infatti nella figura delineata, siano \(abcdef\), ed \(a'b'c'd'e'f'\), punti della curva posti all' infinito: i punti \(a\) e \(a'\), \(b\) e \(b'\), ec., debbono essere riguardati come coincidenti. Ciò posto, si potrà camminare sopra un ramo della curva dal punto \(a\) al punto \(b'\) coincidente con \(b\); dal punto \(b\), sopra un altro ramo, al punto \(c'\) coincidente con \(c\), ec.; e si tornerà infine dal punto \(f\) al punto \(a'\) coincidente col punto di partenza \(a\).

\Figs{\OneFig{II20.2}{2}\FigGap \OneFig{II20.3}{3}}
\Head{VII.}
Dato un quadrilatero completo\Fn{Date quattro rette \(R\), \(R_1\), \(R_2\), \(R_3\), siano \(A\) e \(A_1\) le intersezioni di \(RR_1\), e di \(R_2R_3\); \(B\) e \(B_1\) le intersezioni di \(RR_2\), e di \(R_3R_1\); \(C\) e \(C_1\) le intersezioni di \(RR_3\), e di \(R_1R_2\). Le rette \(AA_1\), \(BB_1\), \(CC_1\), si chiamano le tre diagonali del quadrilatero formato dalle quattro rette \(R\), \(R_1\), \(R_2\), \(R_3\), detto da \Name{Carnot} \Sp{quadrilatero completo}.}, formato da'tre lati del triangolo \(ABC\) e da una quarta retta \(Q\), si sa che i punti medii \(a\), \(b\), \(c\) delle sue tre diagonali giacciono sopra una medesima retta \(R\); e che una conica non può toccare i quattro lati del quadrilatero, senza avere il centro su questa retta \(R\); nè aver il centro su questa retta \(R\) e toccare tre de'quattro lati, senza toccare anche il quarto. Inoltre si vede, dalla ispezione della figura, che i lati \(B'C'\), \(C'A'\), \(A'B'\) del triangolo ausiliare \(A'B'C'\), i cui vertici sono i mezzi de'lati del triangolo \(ABC\), passano per i punti \(a\), \(b\), \(c\) della retta \(R\); e che, pel principio di simmetria, anche tutti i lati de'triangoli ausiliari, inscritti analogamente ne'tre altri triangoli formati da ogni tre de'quattro lati del quadrilatero, hanno le loro intersezioni colla retta \(R\) ne'medesimi punti \(a\), \(b\), \(c\).

Ciò posto, designamo\Sic{159} per \(L\), \(M\), \(N\) gli angoli formati da \(R\) co'tre lati \(B'C'\), \(C'A'\), \(A'B'\), ovvero co'loro paralleli \(BC\), \(CA\), \(AB\): le tre perpendicolari abbassate da \(P\) a \(B'C'\), \(C'A'\), \(A'B'\), saranno
\[\alpha' = Pa.\operatorname{sen}L, \quad \beta' = Pb.\operatorname{sen}M, \quad \gamma' = Pc.\operatorname{sen}N.\]
Quindi essendo, come sopra, \(E\) l'area della sezione conica, si avrà pel n\(^{\text{o}}\) I
\[\frac{E^{2}}{4\pi^{2}.Pa.Pb.Pc} = r\operatorname{sen}L\operatorname{sen}M\operatorname{sen}N,\]
ove \(r\) è il raggio del circolo circoscritto al triangolo \(ABC\). Ma la quantità nella sinistra di cotesta equazione, si conserva la medesima rispetto a \NFolio{S2}{333}ciascuno de'quattro triangoli formati dai lati del quadrilatero; dunque il valore della quantità
\[r\operatorname{sen}L\operatorname{sen}M\operatorname{sen}N,\]
non sarà alterato, se, invece del triangolo \(ABC\), prendiamo uno de'tre rimanenti triangoli. Da ció\Sic{160} la proposizione seguente:

„Dato un quadrilatero completo, la retta \(R\) passante per i mezzi delle tre diagonali, declini cogli angoli \(a\), \(a_1\), \(a_2\), \(a_3\), da'lati \(A\), \(A_1\), \(A_2\), \(A_3\), del quadrilatero, e siano \(r\), \(r_1\), \(r_2\), \(r_3\) i raggi de'circoli circoscritti ai quattro triangoli (\(A_1A_2A_3\)), (\(A_2A_3A\)), (\(A_3AA_1\)), (\(AA_1A_2\)) formati da' lati del quadrilatero: si avrà
\[\frac{r}{\operatorname{sen}a} = \frac{r_1}{\operatorname{sen}a_1} = \frac{r_2}{\operatorname{sen}a_2} = \frac{r_3}{\operatorname{sen}a_3}.\text{“}\]

\Head{\HeadMark{II20-h4674}{VIII}VIII.}
Supponiamo adesso che una retta \(R\) qualunque attraversi i lati \(B'C'\), \(C'A'\), \(A'B'\) del triangolo ausiliare \(A'B'C'\) ne'punti \(a\), \(b\), \(c\), e chiamiamo \Sp{ellittici} ed \Sp{iperbolici} gli spazi del piano in cui, secondo il n\(^{\text{o}}\) I cadono i centri dell'ellissi e dell'iperbole inscritte al dato triangolo \(ABC\). La retta \(R\) non essendo parallela ad alcuno de'lati del triangolo \(A'B'C'\), le sue parti opposte, prolungate all'infinito, si troveranno sempre l'una in uno spazio iperbolico e l'altra in uno spazio ellittico. Il centro \(P\) si muova sulla retta \(R\), sempre nella medesima direzione, a partire dalla parte remota all'infinito nello spazio iperbolico, ove corrisponde ad una iperbola infinita, ossia ad una parabola. L'area dell'iperbola, intesa come sopra è detto (n\(^{\text{o}}\) I), diminuisce continuamente, sino a che il centro \(P\) viene ad incontrare la prima volta un lato del triangolo \(A'B'C'\), ciò che avverrà in uno de'tre punti \(a\), \(b\), \(c\): sia nel punto \(a\). Da qui il centro \(P\) entra e corre in uno spazio ellittico, sino all'incontro di un secondo lato: questo incontro sia nel punto \(b\). Poi il centro \(P\) rientra e si avanza in uno spazio iperbolico, sino all'incontro del terzo lato nel punto \(c\). Finalmente il centro \(P\) esce in uno spazio ellittico, e l'area dell'ellisse va continuamente crescendo da zero sino all'infinito, dov'ella torna a cangiarsi nella medesima parabola che in principio. Mentre il centro \(P\) cammina da \(a\) in \(b\), la sezione conica è un'ellisse, la cui area in que'due punti svanisce: bisogna dunque che l'area abbia un massimo corrispondente alla situazione del suo centro \(P\) in un punto \(e\) fra \(a\) e \(b\). Mentre il centro \(P\) si muove da \(b\) in \(c\), la sezione conica è un'iperbola la cui area svanisce in que'due punti: bisogna dunque che ad una situazione del centro \(P\) in un punto \(h\) fra \(b\) e \(c\) corrisponda un'area iperbolica massima. Questi due massimi saranno gli unici che esistono, e la posizione de'punti \(e\), \(h\) si determina nel modo seguente. Il loro mezzo \(m\) è il centro di gravità \NFolio{S2}{334}de'tre punti \(a\), \(b\), \(c\), e la loro distanza da questo punto è
\[em = mh = \sqrt{\frac{ma^{2}+mb^{2}+mc^{2}}{6}}.\]
Il teorema precedente fornisce la soluzione del famoso problema di trovare la sezione conica inscritta ad un dato quadrilatero la quale goda di un'area massima, problema di cui si sono occupati i più illustri matematici, un \Name{Eulero}, un \Name{Gauss} ed altri. Basta che la retta \(R\) sia quella del n\(^{\text{o}}\) precedente VII, cioè la retta passante per i mezzi \(a\), \(b\), \(c\) delle tre diagonali del dato quadrilatero. Si trova in questa maniera, che fra le sezioni coniche inscritte al dato quadrilatero, sono due che hanno un'area massima, l'una ellisse e l'altra iperbola; che il mezzo \(m\) de'loro centri è il centro di gravità de'mezzi delle tre diagonali del dato quadrilatero, ovvero de'sei punti ne'quali s'intersecano mutuamente i lati del quadrilatero; e che finalmente la distanza de'due centri al punto \(m\) è eguale alla quantità
\[\sqrt{\frac{ma^{2}+mb^{2}+mc^{2}}{6}}.\]

\Head{IX.}
I centri di tutte le sezioni coniche circoscritte al quadrigono\Fn{In un \Sp{quadrigono completo} \(ABCD\) si considerano le sei rette \[AD, \quad BD, \quad CD, \quad BC, \quad CA, \quad AB,\] che uniscono due a due i quattro vertici \(A\), \(B\), \(C\), \(D\), ed inoltre le intersezioni \(A_1\), \(B_1\), \(C_1\) delle tre paia di lati opposti \[AD \text{ e } BC, \quad BD \text{ e } CA, \quad CD \text{ e } AB;\] come nel \Sp{quadrilatero completo} si considerano le sei intersezioni de'quattro lati, e le tre diagonali.} \(ABCD\), trovansi in un'altra sezione conica \(S\) passante per i mezzi di tutti i sei lati, e inoltre per le intersezioni \(A_1\), \(B_1\), \(C_1\) delle tre paia di lati opposti; nè può una conica avere il centro sopra \(S\) e passare per tre de'quattro vertici \(A\), \(B\), \(C\), \(D\), senza passare eziandio per il quarto. Per mezzo di questo teorema, l'altro famoso problema di trovare la conica minima fra tutte le coniche circoscritte ad un dato quadrigono \(ABCD\), si riduce al seguente: trovare la conica minima fra tutte le coniche che sono circoscritte al triangolo \(ABC\), e che hanno il loro centro sulla conica \(S\) or definita, passante pe'mezzi de'lati del triangolo \(ABC\), ovvero pe'vertici del triangolo ausiliare \(A'B'C'\). Al problema proposto sotto tal forma si potrà applicare l'espressione, data nel n\(^{\text{o}}\) II, dell'area della sezione conica circoscritta al triangolo \(ABC\).

\Head{X.}
La conica \(S\) gode di molte proprietà notabili. Gli asintoti di ciascuna iperbola circoscritta al quadrigono, sono paralleli ad un sistema di diametri \NFolio{S2}{335}coniugati della conica \(S\). Il centro di \(S\) è il centro di gravità de'vertici del quadrigono \(ABCD\). Ad ognuno de'quattro triangoli, determinati da'vertici del quadrigono presi a tre a tre, possono essere inscritte quattro coniche simili ad \(S\), e similmente situate con essa; e tutte queste sedici coniche toccano la medesima \(S\). Formato il prodotto delle aree delle quattro coniche inscritte a ciascuno di questi quattro triangoli, de'quattro prodotti, o l'uno sarà eguale alla somma de'tre altri, o la somma di due sarà eguale alla somma de'due altri. Se la conica \(S\) è un'ellisse, e, per mezzo della proiezione parallela, si trasmuta in un circolo, il quadrigono riesce tale nella proiezione, che ciascuno de'suoi quattro vertici è il punto ove si segano le \Sp{altezze} del triangolo determinato da'tre vertici rimanenti\Fn{I vertici del triangolo e la intersezione delle tre \Sp{altezze} (cioè delle tre perpendicolari calate da' vertici ai lati opposti) formano sempre un sistema di quattro punti, ciascuno de'quali è la intersezione delle tre altezze del triangolo determinato dai tre altri. Una proprietà conosciuta di questi triangoli, è, che i quattro circoli circoscritti ai medesimi sono eguali.}. Per questa asservazione\Sic{161}, le varie proprietà della conica \(S\) di sopra eposte\Sic{162}, si cangiano in altre che sono di una grande importanza per la geometria del triangolo rettilineo, e delle quali ho trattato nel libro: „\emph{Die geometrischen Constructionen, ausgeführt mittelst der geraden Linie und Eines festen Kreises}, Berlin 1833 bei Dümmler.“\Fn{Cf. Volume I. pag. 461 di questa edizione.} (\emph{Le costruzioni geometriche eseguite per mezzo della linea retta e di un solo cerchio fisso}, Berlino 1833, presso Dümmler.) Questo libro, per le costruzioni geometriche elementari, è il supplemento della ingegnosa geometria del compasso del \Name{Mascheroni}.

\Head{XI.}
Mediante la proiezione polare ed il principio delle polari reciproche, possono dalle proposizioni antecedenti dedursene altre rispetto alle coniche inscritte ad un quadrilatero, o circoscritte ad un quadrigono. Delle quali citerò le seguenti.

\(a\)) Da'sei vertici di un quadrilatero si conducano altrettante rette parallele in una data direzione: cosi\Sic{163}, per ciascun vertice del quadrilatero passeranno tre rette: due lati del quadrilatero e la retta parallela alla data direzione. Conduciamo la \Sp{quarta armonica}, coniugata a quest'ultima: si otterranno in questa guisa sei nuove rette che toccano una medesima conica \(C\), e questa conica sarà inoltre toccata dalle tre diagonali del quadrilatero. Siano \(t\) e \(t_1\) due tangenti della conica \(C\), parallele alla data direzione; si potranno circoscrivere a ciascuno de'quattro triangoli, formati dai lati del quadrilatero, quattro coniche toccanti le rette \(t\) e \(t_1\), e tutte queste sedici coniche toccheranno la medesima conica \(C\)\Fn{Si possono sempre descrivere quattro coniche, che passino per tre punti dati e tocchino due rette date.}. Osservo inoltre \NFolio{S2}{336}che, cangiando la direzione data, tutte le coniche \(C\) corrispondenti alle diverse direzioni, toccano una medesima retta.

\(b\)) Inscritta una conica alle tre diagonali di un quadrilatero completo, si hanno tre tangenti della conica che passano per le sei intersezioni de' lati del quadrilatero; da ciascuno di questi sei punti si conduca l'altra tangente alla medesima conica, e poi un'altra retta la quale, coniugata con questa tangente, formi co'due lati passanti pel medesimo punto, un \Sp{fascio armonico}. Tutte le sei quarte armoniche nel detto modo condotte, s'intersecano in un medesimo punto.

\(c\)) Dato un quadrigono \(ABCD\), siano \(A_1\), \(B_1\), \(C_1\), le intersezioni di \(AD\) e \(BC\), di \(BD\) e \(CA\), di \(CD\) e \(AB\); una conica qualunque \(S\) circoscritta al triangolo \(A_1B_1C_1\), avrà ne'punti \(A_1\), \(B_1\), \(C_1\) una intersezione co'sei lati \(AD\), \(BD\), \(CD\), \(BC\), \(CA\), \(AB\): dunque la medesima conica avrà con ciascuno di questi sei lati, anche un'altra intersezione. Cerchiamo in ciascun lato un punto, \Sp{quarto armonico} dopo questa intersezione e gli estremi del lato: saranno questi sei quarti armonici in una medesima retta \(L\). I poli di \(L\), rispetto a tutte le coniche circoscritte al quadrigono \(ABCD\), si trovano sulla conica \(S\).

In ciascuno de'quattro triangoli \(ABC\), \(ABD\), \(BCD\), \(CAD\), possono inscriversi quattro coniche che abbiano con \(S\) la retta \(L\) per secante commune (\Sp{reale}, o, secondo la denominazione di \Name{Poncelet}, \Sp{ideale}), e tutte queste sedici coniche sono toccate dalla medesima conica \(S\). Potendosi al triangolo \(A_1B_1C_1\) circoscrivere innumerevoli coniche \(S\), a ciascuna corrisponderà una posizione determinata della retta \(L\): allorchè le coniche \(S\) sono soggette alla condizione di passare per un quarto punto determinato \(Q\), la retta \(L\) girerà intorno ad un altro punto fisso \(Q'\).

\Head{XII.}
Circoscritto ad un circolo un quadrilatero completo, e formato il triangolo dalle tre diagonali; il punto d'intersezione comune delle tre altezze del triangolo, coincide col centro del circolo.

\Head{\HeadMark{II20-h4688}{XIII}XIII.}
Dal foco \(E\) di una conica si descriva un circolo con un raggio uguale all'asse principale della conica: innumerevoli triangoli \(ABC\) possono inscriversi a questo circolo in guisa che siano nello stesso tempo circoscritti alla conica. Le altezze di ciascuno di questi triangoli s'intersecano mutuamente nell' altro foco \(D\). Consideriamo uno di essi \(ABC\). A ciascuno de'quattro triangoli \(ABC\), \(ABD\), \(BCD\), \(CAD\), inscriviamo quattro circoli: questi sedici circoli toccheranno sempre un altro circolo il cui diametro è l'asse grande della conica.

\NFolio{S2}{337}\Head{XIV.}
Ritenute le stesse supposizioni del n\(^{\text{o}}\) precedente, siano \(a\), \(b\), \(c\) i piedi delle altezze del triangolo \(ABC\), ed immaginiamo i quattro circoli inscritti al triangolo \(abc\): i loro centri saranno i punti \(A\), \(B\), \(C\), \(D\), ed il circolo col centro \(D\) sarà costante, e però toccherà i lati di tutto il sistema de'triangoli \(abc\). I quattro circoli precedenti sono toccati da un altro circolo, passante per i mezzi de'lati e per i piedi delle altezze del triangolo \(abc\); ed anche questo circolo sarà costante, e però il luogo geometrico del suo centro sarà anch'esso un circolo del centro \(D\).

\Head{XV.}
In questa occasione comunicherò anche un altro teorema.

Il vertice \(A\) di un cono \(K\) di secondo grado, si trovi sopra una superficie \(S\) del medesimo grado: le due superficie avranno per intersezione comune una curva \(L\). Preso sulla superficie \(S\) un punto arbitrario \(P\), corrisponderà a questo un piano polare rispetto al cono \(K\); questo piano sega, generalmente, la superficie \(S\) secondo una conica \(L'\), la quale, in generale, avrà due intersezioni \(B\) e \(C\) colla curva \(L\). In questi punti \(B\) e \(C\) si conducano le tangenti alla conica \(L'\) le quali s'intersechino in un punto \(P'\): ciò posto, comunque il punto \(P\) si muova sulla superficie \(S\), la retta \(PP'\) passerà sempre per un medesimo punto fisso \(A'\).

\selectlanguage{german}\frenchspacing
\UnitStart{II21}{No. 21}{21. Krümmungshalbmesser der Kegelschnitte (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~271--272}
\PaperTitle{\NFolio{S2}{341}Ueber eine Eigenschaft der Krümmungshalbmesser der Kegelschnitte.}
\SecKey{II21-s1}1. Zum Behuf der hier mitzutheilenden Eigenschaft ist es zweckmässig, den folgenden bekannten Satz etwas umständlicher aufzufassen:

„Der Ort der Scheitel aller rechten Winkel, welche einem gegebenen Kegelschnitte umschrieben sind, ist ein mit dem letzteren concentrischer Kreis \(K\); das Quadrat seines Radius \(r\) ist gleich der Summe der Quadrate der Halbaxen \(a\) und \(b\) des Kegelschnittes, also \(r^{2} = a^{2}\pm b^{2}\).“

Ueber diesen Ortskreis \(K\) ist in Rücksicht der verschiedenen Kegelschnitte Folgendes zu bemerken:

\(a\). Bei der Ellipse ist sein Radius \(r\) gleich der Sehne, welche die Axenscheitel verbindet, also \(r^{2} = a^{2}+b^{2}\). Geht die Ellipse in einen Kreis über, wird also \(a = b\), so ist \(r^{2} = 2a^{2}\).

\(b\). Bei zwei conjugirten Hyperbeln \(H_1\) und \(H_2\) können nur der einen, \(H_1\), welche die grössere reelle Axe \(2a\) hat, oder welche im spitzen Asymptotenwinkel liegt, rechte Winkel umschrieben werden, der anderen \(H_2\) nicht. Also gehört auch nur zu der ersteren ein \Sp{reeller} Ortskreis \(K\), für den \(r^{2} = a^{2}-b^{2}\). Sind die Hyperbeln insbesondere \Sp{gleichseitige}, so wird \(r = 0\), d. h. es reducirt sich der Ortskreis \(K\) auf seinen Mittelpunct, alsdann sind die Asymptoten das einzige Paar zu einander rechtwinkliger (reeller) Tangenten, und dieses Paar gehört dann beiden Hyperbeln zugleich an.

\(c\). Bei der Parabel geht der Ortskreis \(K\) in eine Gerade, nämlich in die Leitlinie, über.

\SecKey{II21-s2}2. Die Krümmungshalbmesser der Kegelschnitte haben nun zu dem genannten Ortskreise nachstehende Beziehung:

„\Sp{Wenn man die Krümmungsradien eines gegebenen Kegelschnittes, jeden nach entgegengesetzter Seite hin um sich selbst verlängert und über den Verlängerungen, als Durchmesser, Kreise \(K_1\) beschreibt, so schneiden alle diese Kreise jenen Ortskreis \(K\) rechtwinklig.}“ Und umgekehrt:

\NFolio{S2}{342}„\Sp{Beschreibt man einen solchen Kreis \(K_1\), welcher den gegebenen Kegelschnitt in irgend einem Puncte \(A\) berührt und zudem dessen Ortskreis \(K\) rechtwinklig schneidet, so ist sein Durchmesser allemal dem Krümmungsradius des Kegelschnittes im genannten Puncte \(A\) gleich. Wird der durch \(A\) gehende Durchmesser des Kreises \(K_1\) über \(A\) hinaus um sich selbst verlängert, so hat man den Krümmungsradius seiner Grösse und Lage nach.}“

Diese Sätze gelten auch für die oben erwähnte zweite Hyperbel \(H_2\) (die im stumpfen Asymptotenwinkel liegt (1, b)), wenn man für sie den Ortskreis \(K\) der ihr conjugirten ersten Hyperbel \(H_1\) benutzt, jedoch unter der veränderten Bedingung, dass dieser Kreis \(K\) von jedem Kreise \(K_1\) im \Sp{Durchmesser} (statt rechtwinklig) geschnitten wird.

Bei der gleichseitigen Hyperbel gehen alle Kreise \(K_1\) durch ihren Mittelpunct, und bei der Parabel liegen die Mittelpuncte aller Kreise \(K_1\) in ihrer Leitlinie.

Soll also in einem gegebenen Puncte \(A\) eines Kegelschnittes der Krümmungsradius bestimmt werden, so ist nur nöthig, den durch \(A\) gehenden Durchmesser des zugehörigen Kreises \(K_1\) zu construiren; was sehr einfach, wie folgt, geschieht:

„\Sp{In \(A\) errichte man die Normale \(AB\) auf den Kegelschnitt und construire die Harmonische (Polare) \(\alpha\) des Punctes \(A\) in Bezug auf den Ortskreis \(K\)}\Fn{Man ziehe in dem Kreise \(K\) zwei beliebige Sehnen \(CD\) und \(C_1D_1\) durch den Punct \(A\), ziehe ferner die Sehnen \(CC_1\) und \(DD_1\), die sich in \(P\), sowie die Sehnen \(CD_1\) und \(DC_1\), die sich in \(Q\) schneiden, so ist bekanntlich die Gerade \(PQ\) die genannte Harmonische \(\alpha\) des Punctes \(A\) in Bezug auf den Kreis \(K\).}; \Sp{sie schneide die Normale in \(B\), so ist \(AB\) Durchmesser des zugehörigen Kreises \(K_1\) und somit dem verlangten Krümmungsradius gleich.}“

Für die Hyperbel \(H_2\) hat man wieder den Ortskreis von \(H_1\) zu benutzen, aber statt \(\alpha\) hat man eine andere Gerade \(\beta\) zu nehmen, welche parallel zu \(\alpha\) ist und so liegt, dass der Mittelpunct von \(K\) oder von \(H_2\) gleich weit von \(\alpha\) und \(\beta\) absteht; diese giebt alsdann in der Normale den Punct \(B\). Bei der gleichseitigen Hyperbel insbesondere hat man aus ihrem Mittelpunct \(M\) auf dem Leitstrahl \(MA\) die Senkrechte zu errichten; diese ist hier die Harmonische \(\alpha\) und trifft die Normale in \(B\). Bei der Parabel liegt der Mittelpunct des Kreises \(K_1\) in der Leitlinie, wodurch der Durchmesser \(AB\) unmittelbar bestimmt ist; dies giebt den bekannten Satz, dass der Krümmungsradius doppelt so gross wie das Stück der Normale bis an die Leitlinie ist.

Berlin, im März 1845.

\selectlanguage{german}\frenchspacing
\UnitStart{II22}{No. 22}{22. Lehrsätze und Aufgaben (1846, a) (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~273--276}
\PaperTitle{\NFolio{S2}{345}Lehrsätze und Aufgaben.}
\SecKey{II22-s1}1. Es sei \(ABC\) ein beliebiges Dreieck, \(H\) der Durchschnitt seiner drei Höhen und \(a\), \(b\), \(c\) seien die Mitten der den Ecken \(A\), \(B\), \(C\) gegenüberstehenden Seiten. Wird um \(H\) irgend ein Kreis beschrieben, welcher die Seiten \(ab\), \(ac\), \(bc\) des Dreiecks \(abc\) beziehlich in den Puncten \(C_1\), \(B_1\), \(A_1\) schneidet, so ist allemal
\[AA_1 = BB_1 = CC_1.\]

\SecKey{II22-s2}2. „\Sp{Sind in einer Ebene ein Dreieck und ein Kegelschnitt gegeben, so kann, wenn das Dreieck fest bleibt, der Kegelschnitt ihm im Allgemeinen auf 6 verschiedene Arten eingeschrieben werden; die 6 Lagen seines Mittelpunctes befinden sich in einem Kreise, dessen Mittelpunct ein bestimmter ausgezeichneter Punct des Dreiecks ist, der also immer der nämliche bleibt, wenn auch der Kegelschnitt seine Form und Grösse ändert.}“ Und umgekehrt: „\Sp{Bleibt der Kegelschnitt fest, so kann ihm das Dreieck in 6 verschiedenen Lagen umschrieben werden, und dann ist der nämliche ausgezeichnete Punct desselben in allen 6 Lagen gleich weit vom Mittelpunct des Kegelschnittes entfernt.}“ Oder:

„\Sp{Unter der unendlichen Menge von Kegelschnitten, welche einem gegebenen Dreieck sich einschreiben lassen, sind nur immer je 6 und 6 einander gleich (congruent); die Mittelpuncte von je 6 gleichen Kegelschnitten liegen in einem Kreise, und alle diese Kreise haben einen ausgezeichneten Punct des Dreiecks zum gemeinsamen Mittelpuncte.}“ --- „\Sp{Ebenso sind unter der unendlichen Schaar von Dreiecken, welche einem gegebenen Kegelschnitte sich umschreiben lassen, nur immer 6 und 6 congruent, und die genannten ausgezeichneten Puncte von je 6 gleichen Dreiecken liegen allemal in einem mit dem Kegelschnitte concentrischen Kreise.}“

\NFolio{S2}{346}„\Sp{Die Mittelpuncte aller einem gegebenen Dreieck eingeschriebenen ähnlichen Kegelschnitte liegen in einer Curve vierter Ordnung; von solchen Kegelschnitten sind nur immer 6 und 6 einander gleich,} u. s. w.“

\SecKey{II22-s3}3. „Einem beliebigen Viereck sei irgend ein Kegelschnitt eingeschrieben; aus jeder Ecke ziehe man nach den Berührungspuncten der beiden gegenüberstehenden Seiten zwei Strahlen; die auf diese Weise erhaltenen 8 Strahlen werden allemal von irgend einem anderen Kegelschnitte berührt.“ Oder vollständiger:

„Werden bei vier beliebigen Tangenten eines Kegelschnittes aus dem Schnittpuncte je zweier, Strahlen nach den Berührungspuncten der beiden anderen gezogen, was zusammen 12 Strahlen giebt, so werden von diesen 12 Strahlen allemal dreimal 8 von irgend einem Kegelschnitte berührt.“

„Einem beliebigen Viereck sei irgend ein Kegelschnitt umschrieben, und in dessen Eckpuncten seien Tangenten an diesen gelegt, so wird jede Seite des Vierecks von den Tangenten in den ihr gegenüberliegenden Ecken in 2 Puncten geschnitten und die auf diese Weise entstehenden 8 Puncte liegen allemal in irgend einem anderen Kegelschnitte.“ Oder vollständig:

„Ist einem vollständigen Viereck ein beliebiger Kegelschnitt umschrieben, und werden in den Ecken desselben an den letzteren die Tangenten gelegt, so wird jede der 6 Seiten des Vierecks von den Tangenten in den ihr nicht anliegenden Ecken in zwei Puncten geschnitten, so dass im Ganzen 12 Puncte entstehen; von diesen 12 Puncten liegen immer dreimal 8 in irgend einem Kegelschnitte.“ --- Und ferner: „Die jedesmaligen 8 Puncte haben zudem die Eigenschaft, dass sie auf dreifache Art paarweise in vier Geraden liegen, welche sich in einem Puncte \(a\), \(b\), \(c\) schneiden; und zwar sind diese drei Schnittpuncte \(a\), \(b\), \(c\) für jedes der drei Systeme von 8 Puncten die nämlichen;“ u. s. w.

\SecKey{II22-s4}4. „Fünf beliebige Puncte \(a\), \(b\), \(c\), \(d\), \(e\) in einer Ebene bestimmen, zu zweien verbunden, 10 Gerade \(G\), welche einander (ausser in den gegebenen 5 Puncten) in 15 Puncten \(r\) schneiden. Von diesen 15 Puncten \(r\) liegen zunächst 10mal 6 in irgend einem Kegelschnitte \(K\). Die 15 Puncte \(r\) bestimmen, zu zweien, 75 neue Gerade, die sich in zwei Arten unterscheiden, nämlich in 60 Gerade \(H\), von welchen jede durch zwei solche Puncte \(r\) geht, die zusammen von allen fünf Fundamentalpuncten \(a\), \(b\), \(c\), \(d\), \(e\) abhängen, und in 15 Gerade \(L\), deren jede durch solche zwei Puncte \(r\) bestimmt wird, die nur von je vier der fünf gegebenen Puncte abhängen; durch jeden Punct \(r\) gehen 8 Gerade \(H\) und 2 Gerade \(L\). Die 15 Geraden \(L\) werden zu 6 und 6 von 10 Kegelschnitten \(K_1\) berührt, die den vorigen 10 Kegelschnitten \(K\) in gewissem Sinne beziehlich entsprechen. Die 60 Geraden \(H\) schneiden einander, in bestimmter Ordnung paarweise genommen, in 30 Puncten \(s\), welche zu 6 und 6 auf 5 Geraden \(A\), \(B\), \(C\), \NFolio{S2}{347}\(D\), \(E\) liegen; diese Geraden gehen beziehlich durch die 5 Fundamentalpuncte \(a\), \(b\), \(c\), \(d\), \(e\); die 6 Puncte \(s\) in jeder dieser fünf Geraden bilden eine Involution etc.; die 30 Puncte \(s\) liegen zugleich in den ersten 10 Geraden \(G\), in jeder \(G\) liegen 3 Puncte \(s\). Die 5 Geraden \(A\), \(B\), \(C\), \(D\), \(E\) schneiden einander in 10 neuen Puncten \(t\). Von den auf diese Weise bestimmten 55 Puncten, nämlich den \(15r+30s+10t\), liegen nun, unter anderen, 120mal 8 in irgend einem Kegelschnitte \(K\), wobei die jedesmaligen 8 Puncte zusammen von allen fünf Fundamentalpuncten abhängen; und ferner liegen von denselben noch 15mal 8 in irgend einem Kegelschnitte \(K_1\), wo aber die jedesmaligen 8 Puncte nur von je vier Fundamentalpuncten abhängen.“

Man gelangt zu Eigenschaften, die diesen zur Seite stehen, wenn man von 5 gegebenen Geraden ausgeht.

\SecKey{II22-s5}5. Zieht man zwischen 6 beliebigen Puncten eines Kegelschnittes die 15 Sehnen \(S\) und legt in denselben Puncten die 6 Tangenten \(T\), so schneiden sich die \(15S\), ausser in den gegebenen Puncten, paarweise in 45 Puncten \(s\), und die \(6T\) schneiden einander in 15 Puncten \(t\), und endlich schneiden die \(15S\) und die \(6T\) einander, ausser in den gegebenen Puncten, in 60 Puncten \(r\). Von diesen 120 Puncten, \(45s+15t+60r\), liegen unter anderen 900mal 8 in irgend einem Kegelschnitte \(K\), wobei die jedesmaligen 8 Puncte zusammen von allen 6 gegebenen Puncten abhängen. Ausserdem liegen von den genannten Puncten auch noch 720mal 8 in irgend einem Kegelschnitte \(K_1\), wo aber jede 8 Puncte nur von je 5 der gegebenen 6 Puncte abhängen; und ferner liegen von denselben noch 45mal 8 in irgend einem Kegelschnitte \(K_2\), wobei aber die jedesmaligen 8 Puncte nur \(s\) und \(r\) sind und von nur je vier gegebenen Puncten abhängen. Im Ganzen liegen somit von den 120 Puncten 1665mal 8 in einem Kegelschnitte.“

\SecKey{II22-s6}6. In eine gegebene Ellipse \(E\) lässt sich eine Schaar grösster Dreiecke \(ABC\) einschreiben; nämlich jeder Punct der Ellipse ist Ecke eines solchen Dreiecks; dieselben haben gleichen Inhalt und ihre Schwerpuncte liegen im Mittelpuncte \(M\) der Ellipse \(E\).

Sind \(a\), \(b\) die Halb-Axen und \(c\) die Excentricität der Ellipse \(E\), ist \(H\) der Schnittpunct der drei Höhen des Dreiecks \(ABC\) und \(N\) der Mittelpunct des ihm umschriebenen Kreises, so finden unter anderen folgende Eigenschaften statt:

1) Der Ort des Mittelpunctes \(N\) ist eine andere Ellipse \(E_1\), ähnlich der gegebenen \(E\); die Axen beider fallen verwechselt auf einander, d. h. die grosse \(2a_1\)-Axe und kleine \(2b_1\)-Axe von \(E_1\) fallen beziehlich auf die kleine \(2b\)-Axe und grosse \(2a\)-Axe von \(E\), und es ist
\[a_1 = \frac{c^2}{4b}; \quad b_1 = \frac{c^2}{4a}; \quad c_1 = \frac{c^3}{4ab}.\]

\NFolio{S2}{348}2) Ebenso ist der Ort des Höhenschnittpunctes \(H\) eine dritte Ellipse \(E_2\), ähnlich den beiden ersten und mit ihnen concentrisch, und zwar fallen ihre Axen \(2a_2\), \(2b_2\) auf die gleichnamigen Axen der zweiten \(E_1\) und in Rücksicht ihrer Grösse ist \(a_2 = 2a_1\), \(b_2 = 2b_1\), oder
\[a_2 = \frac{c^2}{2b}; \quad b_2 = \frac{c^2}{2a}; \quad c_2 = \frac{c^3}{2ab}.\]

3) Wird im Kreise \(N\) (der dem Dreieck \(ABC\) umschrieben) derjenige Durchmesser \(PQ\) gezogen, welcher durch den Mittelpunct \(M\) der Ellipse \(E\) geht, so wird derselbe von diesem Punct \(M\) in zwei solche Abschnitte \(MP\), \(MQ\) getheilt, deren Rechteck constant ist, nämlich es ist allemal
\[PM.MQ = \frac{1}{2}(a^2+b^2).\]

4) Der Radius \(r\) des Kreises \(N\) wird ein \Sp{Maximum} oder \Sp{Minimum}, wenn eine Ecke des Dreiecks \(ABC\) beziehlich in einem Scheitel der \Sp{kleinen} oder \Sp{grossen} Axe der Ellipse \(E\) liegt. Unter derselben Bedingung wird zugleich das Product der drei Seiten \(\alpha\), \(\beta\), \(\gamma\) des Dreiecks \(ABC\) beziehlich ein \Sp{Maximum} oder \Sp{Minimum}. Diese Maxima und Minima haben folgende Werthe:
\[\begin{aligned} &\text{Maximum } r = \frac{a^2+3b^2}{4b}; & &\text{Minimum } r = \frac{3a^2+b^2}{4a}; \\ &\text{Maximum } \alpha\beta\gamma = \frac{3\sqrt{3}}{4}a(a^2+3b^2); & &\text{Minimum } \alpha\beta\gamma = \frac{3\sqrt{3}}{4}b(3a^2+b^2). \end{aligned}\]

Berlin, im Juni 1845.

\selectlanguage{german}\frenchspacing
\UnitStart{II23}{No. 23}{23. Leitstrahlen der Kegelschnitte (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~337--340}
\PaperTitle{\NFolio{S2}{351}Ueber eine Eigenschaft der Leitstrahlen der Kegelschnitte.}
Es seien \(S\), \(S_1\) die Scheitel der Haupt-Axe und \(F\), \(F_1\) die Brennpuncte eines Kegelschnittes; es seien ferner \(P\), \(P_1\) zwei solche Puncte in der Axe, welche zu den Scheiteln \(S\), \(S_1\) harmonisch sind, und zwar liege \(S\) zwischen \(P\) und \(P_1\); ferner liege \(P\) ausserhalb des Kegelschnittes, so dass aus ihm zwei Tangenten \(PT\), \(PT_1\) an diesen gehen, deren Berührungssehne \(TT_1\) die Axe im Puncte \(P_1\) trifft. Aus einem der Puncte \(P\) oder \(P_1\) ziehe man eine beliebige Secante \(PAB\) (oder \(P_1AB\)) durch den Kegelschnitt, und nach den Schnittpuncten \(A\), \(B\) ziehe man aus dem dem Scheitel \(S\) zunächst liegenden Brennpuncte \(F\) die Leitstrahlen \(FA = \alpha\), \(FB = \beta\), sowie endlich nach dem Berührungspuncte \(T\) den Leitstrahl \(FT = \tau\), so giebt es jedesmal zwei bestimmte constante Grössen \(r\) und \(k\) von der Beschaffenheit, dass immer
\[(\alpha-r)(\beta-r) = (\tau-r)^2 = k^2, \tag{1}\]
wie auch die Secante \(AB\) ihre Richtung und dadurch die Strahlen \(\alpha\) und \(\beta\) ihre Grösse ändern mögen, und gleichviel ob die Secante durch \(P\) oder \(P_1\) gehen mag. Verändert man aber die Lage der festen Pole \(P\) und \(P_1\), so ändern sich auch die Constanten \(r\) und \(k\).

Dem anderen Brennpuncte \(F_1\) entspricht gleichzeitig die nämliche Constante \(k\), dagegen eine andere Constante \(r_1\), und wenn man die Leitstrahlen \(F_1A = \alpha_1\), \(F_1B = \beta_1\), \(F_1T = \tau_1\) zieht, so hat man, wie für \(F\),
\[(\alpha_1-r_1)(\beta_1-r_1) = (\tau_1-r_1)^2 = k^2.\]

Aendern die conjugirten Pole \(P\) und \(P_1\) ihre Lage, so bleibt entweder die Summe oder der Unterschied der gleichzeitigen Grössen \(r\) und \(r_1\) constant; nämlich diese Summe oder dieser Unterschied ist stets der Haupt-Axe \(2a\) des Kegelschnittes gleich, also
\[r_1 \pm r = 2a. \tag{2}\]

Bezeichnet man die Excentricität des Kegelschnittes durch \(c\), setzt die Tangente \(PT = t\) und den Winkel, welchen sie mit dem Leitstrahle \NFolio{S2}{352}\(FT = \tau\) bildet, also den Winkel \(PTF = \varphi\), so hat man
\[k^2 = (a-r)^2-c^2, \tag{3}\]
\[k = \tau-r = \frac{1}{2}t\cos\varphi. \tag{4}\]

Unter Umständen können von den Grössen \(r\), \(r_1\), \(\alpha\), \(\beta\), \(\ldots\) einzelne ihr Vorzeichen ändern. Ich will dies nebst einigen anderen Besonderheiten bei den verschiedenen Kegelschnitten etwas näher andeuten.

I. Bei der Ellipse kann die Grösse \(r\) \Sp{positiv}, \Sp{negativ} oder \Sp{Null} sein, jenachdem die Pole \(P\) und \(P_1\) liegen. Im letzten Fall, wo \(r = 0\), wird die Grösse \(k\) der halben kleinen Axe \(b\) der Ellipse gleich, so dass für diesen Fall (1)
\[\alpha\beta = \tau^2 = b^2. \tag{5}\]

Dies giebt den besonderen Satz:

„\Sp{Beschreibt man mit der halben kleinen Axe \(b\) um den Brennpunct \(F\) der Ellipse einen Kreis, der die Ellipse allemal in zwei reellen Puncten \(T\) und \(T_1\) schneidet, zieht die Sehne \(TT_1\), die der Haupt-Axe in \(P_1\) begegnet und legt in \(T\) (oder \(T_1\)) an die Ellipse die Tangente \(TP\), welche die Haupt-Axe in \(P\) trifft, zieht ferner aus einem der Puncte \(P\) oder \(P_1\), gleichviel aus welchem, eine willkürliche Secante \(AB\) durch die Ellipse und nach ihren Schnittpuncten \(A\) und \(B\) aus dem Brennpuncte \(F\) die Strahlen \(\alpha\) und \(\beta\), so ist das Rechteck unter diesen Strahlen constant, und zwar gleich dem Quadrat über der halben kleinen Axe.}“

Rücken nun, von dem genannten Zustande ausgehend, die Pole \(P\) und \(P_1\) dem Scheitel \(S\) näher, so ist \(r\) positiv; entfernen sie sich dagegen von demselben, so wird \(r\) negativ und dann verwandeln sich die obigen Ausdrücke in folgende:
\[(\alpha+r)(\beta+r) = (\tau+r)^2 = k^2, \tag{1}\]
\[r_1-r = 2a, \tag{2}\]
\[k^2 = (a+r)^2-c^2, \tag{3}\]
\[k = \tau+r = \frac{1}{2}t\cos\varphi. \tag{4}\]

Es sei \(M\) der Mittelpunct der Ellipse, und es werde \(MP = p\) und \(MP_1 = p_1\) gesetzt, so finden ferner noch folgende Relationen statt:
\[k = \frac{c}{2a}\cdot\frac{p^2-a^2}{p} = \frac{c}{2a}\cdot\frac{a^2-p_1^2}{p_1} = \frac{c}{2a}(p-p_1), \tag{6}\]
\[r = a\mp\frac{c}{2a}\cdot\frac{p^2+a^2}{p} = a\mp\frac{c}{2a}\cdot\frac{p_1^2+a^2}{p_1} = a\mp\frac{c}{2a}(p+p_1), \tag{7}\]
\[p = \frac{a}{c}(k\pm\sqrt{k^2+c^2}) = \frac{a}{c}[a-r\pm\sqrt{(a-r)^2-c^2}], \tag{8}\] \NFolio{S2}{353}wo die unteren Zeichen in (7) und (8) den Werthen für \(r_1\) und \(p_1\) entsprechen.

II. Bei der Hyperbel sind die Grössen \(r\) und \(r_1\) immer positiv und für alle Lagen der Pole \(P\) und \(P_1\) ist
\[r_1-r = 2a. \tag{2}\]

In Rücksicht der Strahlen \(\alpha\), \(\beta\) kommt es dagegen darauf an, ob die Schnittpuncte \(A\) und \(B\) der Secante \(AB\) im nämlichen Zweige der Hyperbel liegen, oder nicht. Liegen sie im nämlichen Zweige (der also \(S\) zum Scheitel hat und den Brennpunct \(F\) umschliesst), so hat man, wie oben,
\[(\alpha-r)(\beta-r) = (\tau-r)^2 = k^2\]
und
\[(\alpha_1-r_1)(\beta_1-r_1) = (\tau_1-r_1)^2 = k^2.\]
Dreht nun aber die Secante \(AB\) sich so um den festen Pol \(P\) oder \(P_1\), bis \(B\) sich in's Unendliche entfernt und von da in den anderen Zweig hinübergeht, so ändert der Strahl \(\beta\) sein Zeichen, und damit wird nun gleichzeitig \(r > \alpha\), während zuvor \(\alpha > r\) war, so dass alsdann die Formel in folgende übergeht:
\[(r-\alpha)(r+\beta) = (\tau-r)^2 = k^2\]
und
\[(r_1-\alpha_1)(r_1+\beta_1) = (\tau_1-r_1)^2 = k^2.\]
Die Grössen \(r\) und \(r_1\) lassen sich hier auf eigenthümliche Art construiren. Aus einem der Pole \(P\) oder \(P_1\), etwa aus \(P\), ziehe man einer Asymptote parallel die Gerade \(PR\), welche die Hyperbel in \(R\) trifft, und ziehe sodann die Leitstrahlen \(FR\), \(F_1R\), so sind diese die verlangten Grössen \(r\) und \(r_1\).

III. Bei der Parabel sind die Pole \(P\) und \(P_1\) jedesmal gleich weit vom Scheitel \(S\) entfernt. Für alle Lagen dieser Pole bleibt die Grösse \(r\) constant, und zwar ist sie stets der Entfernung des Brennpunctes vom Scheitel gleich, also ist \(r = FS = e\). Die Grösse \(k\) ist jedesmal dem Abstande des Poles \(P\) oder \(P_1\) vom Scheitel \(S\) gleich, also \(k = SP = SP_1 = d\). Daher hat man
\[(\alpha-e)(\beta-e) = d^2,\]
d. h.: „\Sp{Beschreibt man um den Brennpunct \(F\) der Parabel mit dem Abstande \(e\) desselben vom Scheitel \(S\) einen Kreis, zieht sodann aus dem Brennpuncte nach irgend zwei Puncten \(A\) und \(B\) in der Parabel die Leitstrahlen \(FA\) und \(FB\), welche vom Kreise in \(A_1\) und \(B_1\) geschnitten werden, und zieht endlich die Sehne \(AB\), welche die Parabel-Axe in irgend einem Puncte \(Q\) (d. i. \(P\) oder \(P_1\)) trifft, so ist allemal das Rechteck unter denjenigen Abschnitten der Strahlen, welche zwischen dem Kreise und der Parabel liegen, gleich dem Quadrat über dem Abschnitte \NFolio{S2}{354}der Axe, welcher zwischen ihrem Scheitel und dem Puncte \(Q\) enthalten ist, also \(AA_1.BB_1 = SQ^2\).}“

Daraus schliesst man weiter den folgenden Satz:

„\Sp{Schneiden eine beliebige Sehne \(AB\) und die Tangenten in ihren Endpuncten \(A\) und \(B\) die Parabel-Axe beziehlich in \(Q\), \(A_0\), \(B_0\), und trifft das aus dem gegenseitigen Schnittpuncte der Tangenten auf die Axe gefällte Perpendikel dieselbe in \(R\), so ist allemal}
\[SA_0.SB_0 = SQ^2 = SR^2.\]

Berlin, im April 1845.

\selectlanguage{german}\frenchspacing
\UnitStart{II24}{No. 24}{24. Lehrsätze und Aufgaben (1846, b) (1846)}
\Source{\emph{J.~reine angew. Math.} 31 (1846), pp.~90--92}
\PaperTitle{\NFolio{S2}{357}Geometrische Lehrsätze und Aufgaben.}
\Head{\SecKey{II24-s1}\HeadMark{II24-h4744}{1. Lehrsatz}1. Lehrsatz.}
„\Sp{Wird eine gegebene Fläche \(F\) zweiter Ordnung auf ein rechtwinkliges Coordinaten-System \(XYZ\) bezogen, dessen Anfangspunct \(A\) beliebig liegt, so entstehen in jeder Axe \(X\), \(Y\), \(Z\) zwei Abschnitte, von \(A\) bis zu den Schnittpuncten mit \(F\) genommen, die beziehlich durch \(x\) und \(x_1\), \(y\) und \(y_1\), \(z\) und \(z_1\) bezeichnet werden sollen, und ferner drei Abschnitte oder Sehnen zwischen den Schnittpuncten, die \(\alpha\), \(\beta\), \(\gamma\) heissen mögen. Wird das rechtwinklige Coordinaten-System um den nämlichen festen Anfangspunct \(A\) auf beliebige Art herumbewegt, so bleibt der Ausdruck}
\[\frac{\alpha^2}{x^2x_1^2}+\frac{\beta^2}{y^2y_1^2}+\frac{\gamma^2}{z^2z_1^2}\]
\Sp{constant.}“

Für die Curven zweiter Ordnung findet ein analoger Satz statt.

\Head{\SecKey{II24-s2}\HeadMark{II24-h4747}{2. Lehrsatz}2. Lehrsatz.}
„\Sp{Schneiden sich die drei Diagonalen eines Polyëders von octaëdrischer Form in einem Puncte \(D\) und unter rechten Winkeln, so liegen die Fusspuncte der aus jenem Puncte \(D\) auf die Seitenflächen gefällten Perpendikel allemal alle acht in irgend einer Kugelfläche.}“ Oder:

„\Sp{Werden in jeder von drei sich in demselben Puncte \(D\) rechtwinklig schneidenden Geraden \(A\), \(B\), \(C\) zwei beliebige Puncte \(a\) und \(\alpha\), \(b\) und \(\beta\), \(c\) und \(\gamma\) angenommen, gleichviel ob die Puncte eines jeden Paares auf gleichen oder auf entgegengesetzten \NFolio{S2}{358}Seiten von \(D\) liegen, so bestimmen diese Puncte, zu 3 und 3, acht Ebenen}
\[ab\gamma, \quad ac\beta, \quad bc\alpha, \quad a\beta\gamma, \quad b\alpha\gamma, \quad c\alpha\beta, \quad abc, \quad \alpha\beta\gamma,\]
\Sp{und sodann liegen die Fusspuncte der aus dem Puncte \(D\) auf diese acht Ebenen gefällten Perpendikel in irgend einer Kugelfläche, und zugleich liegen zwölf mal vier derselben in einer Ebene und somit in einem Kreise.}“

In der Ebene hat man den einfacheren Satz:

„\Sp{Schneiden sich die Diagonalen eines Vierecks rechtwinklig, so liegen die Fusspuncte der aus ihrem Schnittpuncte \(D\) auf die vier Seiten gefällten Perpendikel in einem Kreise.}“ (Dabei kann das Viereck convex, concav oder überschlagen sein.)

\Head{\SecKey{II24-s3}\HeadMark{II24-h4752}{3. Lehrsatz}3. Lehrsatz.}
Vier beliebige Puncte \(A\), \(B\), \(C\), \(D\) in einer Ebene bestimmen, zu je drei genommen, vier Dreiecke; durch die Mitten der Seiten jedes Dreiecks lege man einen Kreis \(m\), so schneiden sich diese vier Kreise \(m\) in einem und demselben Puncte \(P\). Ferner: die drei Paare von Geraden \(AB\) und \(CD\), \(AC\) und \(BD\), \(AD\) und \(BC\) schneiden sich beziehlich in drei Puncten \(b\), \(c\), \(d\), und der durch diese Puncte gelegte Kreis \(\mu\) geht ebenfalls durch jenen Punct \(P\).

Und ferner: sind \(D_1\), \(C_1\), \(B_1\), \(A_1\) beziehlich die Puncte, in welchen sich die in den Dreiecken \(ABC\), \(ABD\), \(ACD\), \(BCD\) aus den Ecken auf die Gegenseiten gefällten Perpendikel schneiden, so hat der nämliche Punct \(P\) dieselbe Eigenschaft in Rücksicht dieser vier neuen Puncte, d. h. die vier auf gleiche Weise bestimmten Kreise \(m_1\) nebst dem Kreise \(\mu_1\) (der durch die analogen Puncte \(b_1\), \(c_1\), \(d_1\) geht) schneiden sich alle in dem nämlichen vorigen Puncte \(P\). Ebenso hat dieser nämliche Punct \(P\) dieselbe Eigenschaft für die vier neuen Puncte \(A_2\), \(B_2\), \(C_2\), \(D_2\), in welchen die Höhen der vier Dreiecke \(D_1C_1B_1\), \(D_1C_1A_1\), \(D_1B_1A_1\), \(C_1B_1A_1\) sich schneiden; u. s. w. f., in's Unendliche.

Liegen insbesondere die vier ursprünglichen Puncte \(A\), \(B\), \(C\), \(D\) in einem Kreise \(M\), so liegen die vier Puncte \(A_1\), \(B_1\), \(C_1\), \(D_1\) in einem gleichen Kreise \(M_1\), und noch mehr, so sind die zwei Vierecke \(ABCD\) und \(A_1B_1C_1D_1\) symmetrisch gleich und haben den genannten Punct \(P\) zum Symmetralpunct (inneren Aehnlichkeitspunct), so dass die vier Geraden \(AA_1\), \(BB_1\), \(CC_1\), \(DD_1\) alle durch diesen Punct \(P\) gehen und durch ihn gehälftet werden; ebenso die Geraden \(bb_1\), \(cc_1\), \(dd_1\), \(MM_1\), \(\mu\mu_1\) nebst den vier Geraden \(mm_1\). Die acht Kreise, die vier \(m\) und die vier \(m_1\), sind alle einander gleich; ihre acht Mittelpuncte liegen in einem ihnen \NFolio{S2}{359}gleichen Kreise um den Punct \(P\); und dieser Kreis \(P\) hat mit dem Kreise \(M\) den Punct \(M_1\) und mit dem Kreise \(M_1\) den Punct \(M\) zum äusseren Aehnlichkeitspunct. Die vier Mittelpuncte \(m\) (sowie die vier \(m_1\)) sind die Ecken eines Vierecks, welches dem Viereck \(ABCD\) (oder \(A_1B_1C_1D_1\)) ähnlich ist; die entsprechenden Dimensionen verhalten sich wie \(1:2\). Die Kreise \(\mu\) und \(\mu_1\) berühren einander in \(P\) u. s. w. --- Die Puncte \(A_2\), \(B_2\), \(C_2\), \(D_2\) fallen beziehlich mit den Puncten \(A\), \(B\), \(C\), \(D\) zusammen, d. h. letztere sind selbst die Schnittpuncte der Höhen der vier Dreiecke \(D_1C_1B_1\), \(D_1C_1A_1\), \(D_1B_1A_1\), \(C_1B_1A_1\), so dass also in diesem besonderen Falle kein solcher unendlicher Fortgang stattfindet, wie oben, vielmehr den zweimal vier Puncten \(A\), \(B\), \(C\), \(D\) und \(D_1\), \(C_1\), \(B_1\), \(A_1\) die Reciprocität zukommt, dass die vier Puncte jeder Abtheilung die Schnittpuncte der Höhen der durch die andere Abtheilung bestimmten vier Dreiecke sind.

Liegen die vier Puncte \(A\), \(B\), \(C\), \(D\) beliebig, so findet ferner noch folgende Eigenschaft statt. Zieht man aus jedem Puncte Strahlen nach den drei übrigen und legt durch die Mitten dieser Strahlen einen Kreis \(n\), so schneiden sich die auf diese Weise erhaltenen vier Kreise \(n\) ebenfalls in einem und demselben Puncte \(Q\). U. s. w.

Hierdurch wird ein früherer Satz in \Name{Crelle}'s Journal (Bd. II. S. 97, Satz 9)\Fn{Cf. Bd. I. \Go{or-f-S1-128}{S. 128} dieser Ausgabe.} erweitert.

Berlin, im März 1845.

\Head{\SecKey{II24-s4}\HeadMark{II24-h4759}{4. Aufgabe}4. Aufgabe.}
Folgende zwei Sätze werden allgemein als wahr anerkannt:

I. „\Sp{Dass neun beliebige Ebenen allemal wenigstens von einer Fläche zweiter Ordnung berührt werden.}“

II. „\Sp{Dass der Ort der Scheitel aller rechtwinkligen, dreiflächigen Körperwinkel, welche einer Fläche zweiter Ordnung umschrieben sind, eine mit dieser Fläche concentrische Kugelfläche ist, die bei den Paraboloïden in eine Ebene übergeht.}“

Nun denke man sich ein rechtwinkliges Parallelepipedon (oder auch nur einen Würfel) \(P\) und nebstdem durch einen beliebigen Punct \(D\) drei zu einander rechtwinklige Ebenen. Alsdann müssen die sechs Seitenflächen von \(P\) sammt den drei Ebenen durch \(D\) von irgend einer Fläche \(F\) zweiter Ordnung berührt werden (I); und demzufolge müssten dann die acht Ecken \(E\) von \(P\) nebst dem Puncte \(D\) --- als Scheitel rechtwinkliger dreiflächiger Körperwinkel, die der Fläche \(F\) umschrieben sind --- alle neun in einer Kugelfläche liegen (II). Die acht Ecken \(E\) liegen \NFolio{S2}{360}in der That immer in einer Kugel und bestimmen sie; da aber der Punct \(D\) beliebig ist, so liegt er im Allgemeinen nicht in derselben, so dass also die neun Scheitel, \(8E\) und \(D\), zusammen weder in einer Kugel noch in einer Ebene liegen, was offenbar gegen den Satz (II) streitet. Wie ist dieses Paradoxon zu erklären?

Es ist zu zeigen, dass dieser Widerspruch nur scheinbar ist und dass er die allgemeine Gültigkeit der beiden obigen Sätze nicht aufhebt.

Berlin, im April 1845.

\selectlanguage{german}\frenchspacing
\UnitStart{II25}{No. 25}{25. Sätze über parallele Curven (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~75--79}
\PaperTitle{\NFolio{S2}{363}Ueber Lehrsätze, von welchen die bekannten Sätze über parallele Curven besondere Fälle sind.}
Es seien in einer Ebene zwei beliebige Curven \(A\), \(B\) gegeben; \(\mathfrak{A}\), \(\mathfrak{B}\) seien zwei parallele Tangenten derselben und \(a\), \(b\) deren Berührungspuncte. Man lasse die Tangenten auf den Curven gleichzeitig so rollen, dass sie in jedem Augenblicke parallel sind, bezeichne sie in irgend einer Endlage durch \(\mathfrak{A}_1\), \(\mathfrak{B}_1\) und die Berührungspuncte durch \(a_1\), \(b_1\) und nenne die von den Berührungspuncten \(a\), \(b\) durchlaufenen (oder von den Tangenten überrollten) Bogen \(aa_1\), \(bb_1\) \Sp{entsprechende Bogen}, sowie je ein Paar gleichzeitige Berührungspuncte \(a\), \(b\) \Sp{entsprechende Puncte} dieser Bogen.

Aus einem in der Ebene beliebig angenommenen Pole \(P\) ziehe man nach jedem Puncte \(b\) des Bogens \(bb_1\) den Strahl \(Pb\) und aus dem \(b\) entsprechenden Puncte \(a\) des anderen Bogens \(aa_1\) auf dessen concaver Seite den Strahl \(ac\) parallel \(Pb\) und nehme \(ac = Pb\), so ist der Ort des Endpunctes \(c\) des letzteren Strahles irgend ein bestimmter dritter Curvenbogen \(cc_1\), dessen Puncte \(c\) mit den Puncten \(a\), \(b\) der Bogen \(aa_1\), \(bb_1\) in bestimmte Correspondenz treten. \Sp{Dieser Bogen \(cc_1\) bleibt stets sich selbst congruent und gleichliegend, es mag der Pol \(P\) in der Ebene angenommen werden, wo man will}; so dass er aus jeder anderen Lage, die einem Pole \(\mathfrak{P}\) entspricht, in die vorige durch eine bloss geradlinige Bewegung ohne Drehung übergehen kann, indem jeder Punct in ihm eine Gerade beschreibt, welche parallel und gleich \(\mathfrak{P}P\) ist.

Zieht man umgekehrt aus einem beliebigen Pol \(P\) nach jedem Puncte \(a\) des Bogens \(aa_1\) einen Strahl \(Pa\) und aus dem \(a\) entsprechenden Puncte \(b\) in \(bb_1\) den Strahl \(b\gamma\) parallel und gleich \(Pa\), so ist der Ort des Endpunctes \(\gamma\) wiederum ein solcher Curvenbogen \(\gamma\gamma_1\), welcher mit dem vorigen \(cc_1\) congruent ist, aber gegen diesen symmetrisch liegt, so dass er erst mit ihm \Sp{gleichliegend} wird, wenn man ihn \Sp{in seiner Ebene} eine Drehung von \(180^{0}\) machen lässt.

\NFolio{S2}{364}Der Bogen \(cc_1\) wird ferner auch noch auf folgende dritte Art erzeugt. Verbindet man jedes Paar entsprechender Puncte \(a\), \(b\) der Bogen \(aa_1\), \(bb_1\) durch eine Gerade \(ab\) und zieht aus irgend einem Pol \(P\) den Strahl \(PC\) parallel und gleich \(ab\), so ist der Ort seines Endpunctes \(C\) abermals ein solcher Curvenbogen \(CC_1\), der mit dem Bogen \(cc_1\) congruent ist und mit ihm \Sp{gleich} oder \Sp{symmetrisch} liegt, jenachdem der Strahl \(PC\) aus \(P\) nach der einen oder nach der entgegengesetzten Richtung gezogen wird. Der Bogen \(CC_1\) bleibt sich selbst gleich und gleichliegend, während die Bogen \(aa_1\) und \(bb_1\) ihre gegenseitige Lage durch blosse Verschiebung, ohne Drehung, beliebig ändern.

Der auf diese drei verschiedenen Arten erzeugte Bogen \(cc_1\) hat in Bezug auf die Bogen \(aa_1\) und \(bb_1\) die doppelte Eigenschaft: 1) „\Sp{dass seine Tangente \(\mathfrak{C}\) in jedem Puncte \(c\) den Tangenten \(\mathfrak{A}\), \(\mathfrak{B}\) der Bogen \(aa_1\), \(bb_1\) in den correspondirenden Puncten \(a\), \(b\) parallel ist;}“ und 2) „\Sp{dass er in Rücksicht seiner Länge dem Unterschiede der Bogen \(aa_1\) und \(bb_1\) gleich ist.}“

Wird bei der obigen ersten Construction aus dem Puncte \(a\) statt des Strahles \(ac\) in entgegengesetzter Richtung ein Strahl \(ad\) auf der \Sp{convexen} Seite des Bogens \(aa_1\) dem Strahle \(Pb\) parallel gezogen und \(ad\) gleich \(Pb\) genommen, so beschreibt auch der Endpunct \(d\) einen Curvenbogen \(dd_1\), dessen Tangente \(\mathfrak{D}\) in jedem Puncte \(d\) stets den Tangenten \(\mathfrak{A}\), \(\mathfrak{B}\) der Bogen \(aa_1\), \(bb_1\) in den correspondirenden Puncten \(a\), \(b\) parallel ist, und welcher mit sich selbst congruent bleibt, der auf die Curve \(bb_1\) bezogene Pol \(P\) mag liegen, wo man will; seine Länge aber ist der \Sp{Summe} der Bogen \(aa_1\) und \(bb_1\) gleich. Man hat also
\[cc_1 = aa_1-bb_1 \quad (\text{oder } cc_1 = bb_1-aa_1), \tag{I}\]
\[dd_1 = aa_1+bb_1; \tag{II}\]
und daraus weiter:
\[2aa_1 = dd_1+cc_1, \tag{III}\]
\[2bb_1 = dd_1-cc_1. \tag{IV}\]

Zwischen den Flächenräumen des Sectors \(Pbb_1\) und der beiden gemischtlinigen Vierecke \(aa_1c_1c\), \(aa_1d_1d\) (wovon das erste die Grenzstrahlen \(ac\), \(a_1c_1\) und die Bogen \(aa_1\), \(cc_1\) und das andere die Grenzstrahlen \(ad\), \(a_1d_1\) und die Bogen \(aa_1\), \(dd_1\) zu Seiten hat) findet die Relation statt, dass die Differenz der Vierecke dem doppelten Sector gleich ist, also
\[aa_1d_1d-aa_1c_1c = 2Pbb_1. \tag{V}\]

Zwischen den Curven \(bb_1\) und \(cc_1\) findet die Reciprocität statt, dass wenn man für einen Augenblick statt der \(bb_1\) die \(cc_1\) als gegeben annimmt und nach der obigen ersten Construction verfährt, alsdann eine der Curve \(bb_1\) gleiche und gleichliegende resultirt; d. h. wenn man aus einem beliebigen \NFolio{S2}{365}Pol \(P\) nach jedem Puncte \(c\) in \(cc_1\) den Strahl \(Pc\) und aus dem entsprechenden Puncte \(a\) in \(aa_1\) den Strahl \(a\beta\) mit ihm parallel zieht und \(a\beta = Pc\) nimmt, so ist der Ort des Endpunctes \(\beta\) ein dem Bogen \(bb_1\) gleicher und mit ihm gleichliegender Curvenbogen \(\beta\beta_1\).

Zieht man zwischen je zwei entsprechenden Puncten \(a\), \(b\) der gegebenen Curven \(aa_1\), \(bb_1\) die Gerade \(ab\), so ist der Ort ihrer Mitte \(\delta\) ein dem oben beschriebenen Bogen \(dd_1\) ähnlicher und ähnlichliegender Bogen \(\delta\delta_1\), dessen Dimensionen sich zu denen von \(dd_1\) wie \(1:2\) verhalten. Der Bogen \(\delta\delta_1\) bleibt sich selbst congruent, während \(aa_1\) und \(bb_1\) ihre gegenseitige Lage durch blosse parallele Verschiebung ohne Drehung beliebig ändern. Wird aber der Bogen \(bb_1\) in der Ebene um \(180^{0}\) gedreht, und werden sodann wieder die nämlichen entsprechenden Puncte \(a\) und \(b\) durch die Gerade \(ab\) verbunden, so ist der Ort ihrer Mitte \(\gamma\) jetzt ein dem Bogen \(cc_1\) ähnlicher Bogen \(\gamma\gamma_1\), der sich auch zu \(cc_1\) wie \(1:2\) verhält. Zieht man ferner zwischen den entsprechenden Puncten \(b\), \(c\) der Bogen \(bb_1\), \(cc_1\) die Gerade \(bc\), so ist der Ort ihrer Mitte \(\alpha\) ein dem \(aa_1\) ähnlicher und ähnlichliegender Bogen \(\alpha\alpha_1\), der sich zu ihm ebenfalls wie \(1:2\) verhält.

In Rücksicht der vier Curven \(aa_1\), \(bb_1\), \(cc_1\), \(dd_1\) mag noch bemerkt werden, was leicht zu sehen ist, \Sp{dass sowohl ihre Evoluten als auch ihre Evolventen unter sich die nämliche Beziehung haben, wie jene Curven selbst.}

\Sp{Besonderer Fall.} Ist insbesondere die eine gegebene Curve \(bb_1\) ein Kreisbogen, und wird der Pol \(P\) in dessen Mittelpunct angenommen, so werden die beiden Curven \(cc_1\) und \(dd_1\) der anderen gegebenen Curve \(aa_1\) parallel, und alsdann enthalten die obigen Formeln (I) und (II) den einen von den zwei bekannten Sätzen über parallele Curven. Der andere Satz bezieht sich auf den Inhalt der oben genannten Vierecke \(aa_1c_1c\) und \(aa_1d_1d\); er folgt aus dem ersten und aus dem Umstande, dass hier die Strahlen \(Pb = ac = ad\) eine constante Länge haben, nämlich dem Radius \(r\) des Kreises gleich sind; denn hierdurch wird der Sector \(Pbb_1 = \frac{1}{2}r.bb_1\), und für die Vierecke hat man
\[\left\{\begin{aligned} aa_1c_1c &= r.aa_1-\frac{1}{2}r.bb_1 = r.cc_1+\frac{1}{2}r.bb_1, \\ aa_1d_1d &= r.aa_1+\frac{1}{2}r.bb_1 = r.dd_1-\frac{1}{2}r.bb_1, \end{aligned}\right. \tag{VI}\]
was den zweiten Satz ausdrückt.

Wird dagegen der Pol \(P\) in der Ebene des Kreises \(bb_1\) beliebig angenommen, so bleiben zwar die Curven \(cc_1\) und \(dd_1\) zufolge des Obigen sich selbst congruent, aber sie sind nicht mehr der Curve \(aa_1\) parallel; \Sp{jedoch können sie durch Verschiebung immer mit dieser in parallele Lage gebracht werden.}

\NFolio{S2}{366}\Head{\HeadMark{II25-h4778}{Bemerkung}Bemerkung.}
In Bezug auf krumme Oberflächen finden analoge Constructionen und zum Theil auch analoge Sätze statt. Folgende kurze Andeutung darüber mag hier genügen.

Denkt man sich zwei beliebige krumme Oberflächen \(A\) und \(B\) in fester Lage und an denselben irgend zwei parallele Berührungs-Ebenen \(\mathfrak{A}\) und \(\mathfrak{B}\), nennt diese letzteren \Sp{entsprechende Berührungs-Ebenen}, sowie ihre Berührungspuncte \(a\) und \(b\) \Sp{entsprechende Puncte} der Flächen; denkt sich ferner auf diesen Flächen \(A\) und \(B\) zwei solche begrenzte Flächentheile \(A_1\) und \(B_1\), welche überall, bis in ihre Grenzlinien, entsprechende Puncte enthalten, und zieht sodann aus einem im Raume beliebig gewählten Pole \(P\) nach jedem Puncte \(b\) des Flächentheiles \(B_1\) den Strahl \(Pb\) und aus dem entsprechenden Puncte \(a\) des anderen Flächentheiles \(A_1\) mit ihm parallel den Strahl \(ac\), und nimmt \(ac = Pb\), so ist der Ort des Endpunctes \(c\) eine bestimmte dritte Fläche \(C_1\), deren Berührungs-Ebene \(\mathfrak{C}\) im Puncte \(c\) den Berührungs-Ebenen \(\mathfrak{A}\) und \(\mathfrak{B}\) der Flächen \(A_1\) und \(B_1\) in den correspondirenden Puncten \(a\) und \(b\) parallel ist. Die Fläche \(C_1\) bleibt sich selbst congruent und gleichliegend, es mag der auf die Fläche \(B_1\) bezogene Pol \(P\) angenommen werden, wo man will. --- Wird aus dem Puncte \(a\) der Fläche \(A_1\) statt des Strahles \(ac\) ein Strahl \(ad\) nach gerade entgegengesetzter Richtung gezogen, also auch parallel \(Pb\), und wird ebenso \(ad = Pb\) genommen, so ist der Ort des Endpunctes \(d\) in gleicher Weise eine bestimmte vierte Fläche \(D_1\), deren Berührungs-Ebenen denen von \(A_1\) und \(B_1\) in den entsprechenden Puncten parallel sind, und welche sich selbst congruent und gleichliegend bleibt, während der Pol \(P\) seine Lage beliebig ändert. Zwischen den vier Flächen findet unter anderen die folgende Relation statt:
\[C_1+D_1 = 2A_1+2B_1. \tag{VII}\]

Ist die Fläche \(B\) insbesondere eine Kugelfläche und wird ihr Mittelpunct zum Pol \(P\) gewählt, so werden die Flächen \(C_1\) und \(D_1\) der anderen gegebenen Fläche \(A_1\) (sowie auch unter sich) parallel. Denn die Strahlen \(ac\) und \(ad\) sind dann auf der Fläche \(A_1\) normal und haben constante Längen, indem sie alle dem Radius \(Pb = r\) der Kugel \(B\) gleich sind. Diejenigen Strahlen \(ac\) und \(ad\), oder \(cad\), welche durch die Grenzlinie des Flächentheiles \(A_1\) gehen (d. h. die Normalen der Fläche \(A_1\) längs ihrer Grenzlinie), liegen in einer krummen Fläche \(M\), welche mit den Flächen \(C_1\) und \(D_1\) zusammen einen bestimmten Körper \(K\) begrenzt. Für das Volumen dieses Körpers hat man folgenden Ausdruck:
\[K = \frac{1}{3}r(C_1+D_1+4A_1) = \frac{2}{3}r(3A_1+B_1). \tag{VIII}\]

\ShortRule
\NFolio{S2}{367}In derselben Vorlesung wurden ferner die folgenden Aufgaben behandelt:

„\Sp{Zu zwei in derselben Ebene gegebenen beliebigen Kegelschnitten \(A\) und \(B\) denjenigen dritten Kegelschnitt \(C\) zu finden, in Bezug auf welchen sie einander polar entsprechen, d. h. jeder die Polar-Figur des anderen ist.}“

Es wurde gezeigt, dass es im Allgemeinen vier solche Kegelschnitte \(C\) giebt, von denen jeder der Forderung der Aufgabe genügt, und dass dieselben auch unter sich eine merkwürdige Beziehung haben, wonach jeder von jedem anderen auf eigenthümliche Weise abhängt und dadurch bestimmt wird. --- Für die sphärischen Kegelschnitte findet alles in gleicher Weise statt. --- Auch die analoge Aufgabe über Flächen zweiter Ordnung gestattet ähnliche Behandlung; sie lässt im Allgemeinen 8 Auflösungen zu, und die 8 Flächen, welche der Aufgabe genügen, haben ebensolche gegenseitige Beziehung, dass jede durch jede andere auf eigenthümliche Weise bestimmt wird.

Berlin, im März 1846.

\selectlanguage{german}\frenchspacing
\UnitStart{II26}{No. 26}{26. Geometrische Lehrsätze (1846) (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~182--184}
\PaperTitle{\NFolio{S2}{371}Geometrische Lehrsätze.}
\SecKey{II26-s1}1. „\Sp{Eine Curve dritter Ordnung enthält im Allgemeinen 27 solche Puncte \(P\), in deren jedem sie von einem Kegelschnitte sechspunctig berührt werden kann. Von diesen 27 Puncten sind 9 reell und 18 imaginär. Die Gleichung vom \(27^{\text{sten}}\) Grade, durch welche die 27 Puncte \(P\) bestimmt werden, ist immer algebraisch aufzulösen, was für die Algebra selbst von Interesse ist.}“

Von den 27 Puncten \(P\) liegen 108mal drei in einer Geraden, und diese 108 Geraden haben wiederum eigenthümliche Beziehungen, sowohl unter sich, als zu anderen von der Curve abhängigen ausgezeichneten Geraden und Puncten. So z. B. liegen von den 9 reellen Puncten \(P\) neunmal drei in einer Geraden, und von diesen 9 Geraden schneiden sich bestimmte 3, die sich wesentlich von den 6 übrigen unterscheiden, in demselben Puncte \(Q\). Solcher Puncte \(Q\) giebt es im Ganzen 12, wofern alle 27 Puncte \(P\) in Betracht gezogen werden, und diese 12 Puncte \(Q\) haben nebstdem noch andere merkwürdige Beziehungen zu der Curve; etc. etc.

\SecKey{II26-s2}2. Werden in einer Curve dritter Ordnung zwei beliebige Puncte \(P\) und \(Q\) als fest angenommen, wird ferner in derselben ein willkürlicher Punct \(A\) angenommen und die Gerade \(PA\) gezogen, welche der Curve zum dritten Male in einem Puncte \(B\) begegnet, wird sodann weiter die Gerade \(QB\) gezogen, welche die Curve zum dritten Male in einem Puncte \(C\) schneidet, wird ferner die Gerade \(PC\) gezogen, welche die Curve in einem neuen Puncte \(D\) trifft, und werden so weiter die Geraden \(QDE\), \(PEF\), \(QFG\), \(\ldots\) gezogen, welche nach der Reihe in der Curve die neuen Puncte \(E\), \(F\), \(G\), \(\ldots\) bestimmen, so entsteht ein der Curve eingeschriebenes Polygon \(ABCDEFG\ldots\), dessen Seiten der Reihe nach abwechselnd durch die festen Fundamentalpuncte \(P\) und \(Q\) gehen, und welches entweder 1) sich \Sp{nicht schliesst}, wie lange auch die Construction fortgesetzt werden mag, oder 2) sich \Sp{schliesst} und dann eine gerade Zahl \(2n\) von Seiten hat. Im letzteren Falle findet folgender Satz statt:

\NFolio{S2}{372}„\Sp{Wenn das Polygon sich schliesst, so schliesst es sich immer und hat stets die nämliche Seitenzahl \(2n\), man mag die erste Ecke \(A\) desselben in der Curve annehmen, wo man will.}“

Zieht man die Gerade \(PQ\), welche die Curve in einem dritten Puncte \(R\) schneidet, legt aus \(R\) eine Tangente an die Curve und nennt den Berührungspunct \(S\), so hat man folgenden Satz:

„\Sp{Wenn den Fundamentalpuncten \(P\) und \(Q\) ein geschlossenes Polygon von \(2n\) Seiten entspricht, so entspricht sowohl den Puncten \(P\) und \(S\), als den Puncten \(Q\) und \(S\), als Fundamentalpuncten, ein Polygon von \(4n\) Seiten.}“

Kennt man also zwei Fundamentalpuncte \(P\) und \(Q\), denen ein geschlossenes Polygon von \(2n\) Seiten entspricht, so ist es hiernach leicht, zwei solche Fundamentalpuncte (\(P\) und \(S\) oder \(Q\) und \(S\)) zu erhalten, denen ein Polygon von doppelter Seitenzahl \(4n\) entspricht; und auch umgekehrt.

In einer gegebenen Curve dritter Ordnung giebt es immer unendlich viele Paare Fundamentalpuncte \(P\) und \(Q\), denen ein geschlossenes Polygon von vorgeschriebener gerader Seitenzahl entspricht. Man kann sogar den einen Punct willkürlich annehmen, während dann der andere noch in mehrfachen Lagen der Forderung genügen kann.

Solche Punctepaare, denen geschlossene Polygone entsprechen, werden durch den Satz selbst näher bestimmt und sind für die einfacheren Polygone an folgenden Merkmalen zu erkennen.

\(a\)) Soll das Polygon ein \Sp{Viereck} sein, so müssen die Tangenten in \(P\) und \(Q\) einander in irgend einem Puncte \(T\) auf der Curve treffen. In diesem besonderen Falle ist es also leicht, geeignete Fundamentalpuncte \(P\) und \(Q\) zu finden. Auch folgt daraus, dass, wenn \(P\) in der Curve beliebig angenommen wird, dann \(Q\) in drei verschiedenen Lagen der Forderung genügen kann. Ferner folgt daraus, wie Fundamentalpuncte \(P\) und \(S\) zu finden sind, denen ein geschlossenes Achteck entspricht, und dass, wenn \(P\) gegeben ist, dann \(S\) im Allgemeinen in 12 verschiedenen Lagen der Forderung genügen kann; etc.

\(b\)) Soll das Polygon ein \Sp{Sechseck} sein, so müssen, wenn die Tangenten in \(P\) und \(Q\) die Curve beziehlich in \(P_1\) und \(Q_1\) schneiden, die Geraden \(PQ_1\) und \(QP_1\) einander in irgend einem Puncte \(T\) auf der Curve schneiden. --- Hier tritt der besondere Umstand ein, dass sowohl \(P\) und \(T\), als \(Q\) und \(T\) ebenfalls Fundamentalpuncte für das Sechseck sind. Und schneidet die Tangente in \(T\) die Curve im Puncte \(T_1\), so genügen auch je zwei der drei Puncte \(P_1\), \(Q_1\), \(T_1\) zu gleichem Zwecke; u. s. w. --- In diesem Falle genügen insbesondere auch je zwei Wendungspuncte der Curve als Fundamentalpuncte. Zudem sind durch Hülfe der Wendungspuncte alle Paare Fundamentalpuncte für das Sechseck leicht zu bestimmen. \NFolio{S2}{373}Sind \(U\) und \(V\) zwei Wendungspuncte, ist \(X\) ein willkürlicher anderer Punct der Curve, und zieht man die Geraden \(XU\) und \(XV\), so sind ihre dritten Schnittpuncte mit der Curve allemal ein Paar Fundamentalpuncte \(P\) und \(Q\), denen ein Sechseck entspricht. Man schliesst hieraus, dass, wenn der eine Fundamentalpunct \(P\) beliebig angenommen wird, dann der andere \(Q\) in 8 verschiedenen Lagen der Forderung genügen kann; ist \(P\) reell, so sind von den 8 Puncten \(Q\) nur 2 reell, 6 imaginär; etc.

\(c\)) Soll das Polygon ein \Sp{Zehneck} sein, so müssen \(P\) und \(Q\) solche Lage haben, dass, wenn die Tangenten in denselben die Curve in \(P_1\) und \(Q_1\) schneiden, ferner die Geraden \(PQ_1\) und \(QP_1\) der Curve in \(P_2\) und \(Q_2\) begegnen, weiter die Geraden \(PQ_2\) und \(QP_2\) dieselbe in \(P_3\) und \(Q_3\) treffen, dass dann endlich die Geraden \(PQ_3\) und \(QP_3\) die Curve im nämlichen Puncte \(T\) schneiden.

\SecKey{II26-s3}3. Hat eine Curve vierter Ordnung zwei Doppelpuncte \(P\) und \(Q\), so lassen sich ihr in gleicher Weise Polygone \(ABCDEF\ldots\) einschreiben, deren Seiten abwechselnd durch jene festen Puncte \(P\) und \(Q\) gehen, und es findet dasselbe Gesetz statt:

„\Sp{Dass, wenn das Polygon sich schliesst, es sich dann immer schliesst und dabei stets die nämliche gerade Seitenzahl \(2n\) hat, man mag die erste Ecke \(A\) desselben in der Curve annehmen, wo man will.}“ Etc.

\Sp{Bemerkung.} Die vorstehenden Sätze (2 und 3) finden in analoger Weise statt, wenn die Seiten des Polygons Kegelschnitte sind (anstatt Gerade); nämlich wenn man in der gegebenen Curve drei beliebige feste Puncte \(X\), \(Y\), \(Z\) annimmt, durch dieselben und abwechselnd durch \(P\) und \(Q\) Kegelschnitte legt und mittelst solcher Kegelschnitte das der Curve eingeschriebene Polygon construirt. Etc.

\selectlanguage{german}\frenchspacing
\UnitStart{II27}{No. 27}{27. Curven zweiter und dritter Ordnung (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~300--304}
\PaperTitle{\NFolio{S2}{377}Sätze über Curven zweiter und dritter Ordnung.}
\SecKey{II27-s1}1. „Durch jeden Punct \(D\) einer Ellipse gehen drei Krümmungskreise der letzteren, welche sie in irgend drei anderen Puncten \(A\), \(B\), \(C\) osculiren; und jedesmal liegen die vier Puncte \(A\), \(B\), \(C\), \(D\) in einem Kreise.“ Dieser Satz ist gewissermassen ein besonderer Fall von dem folgenden Satze.

\SecKey{II27-s2}2. I. Werden in einer Curve dritter Ordnung drei beliebige Puncte \(A\), \(B\), \(C\) angenommen, so gehen durch dieselben im Allgemeinen 9 Kegelschnitte \(K\), wovon jeder die Curve in irgend einem anderen Puncte osculirt; von diesen 9 Osculationspuncten sind im Allgemeinen drei reell und sechs imaginär, demgemäss sie durch \(3R\) und \(6I\) bezeichnet werden mögen; Diesem entsprechend sind auch von den 9 Kegelschnitten \(K\) drei reell und sechs imaginär.

Von den 9 Osculationspuncten, \(3R+6I\), liegen 12mal 3 mit den drei Puncten \(A\), \(B\), \(C\) zusammen in einem Kegelschnitte \(K_1\); von diesen 12 Kegelschnitten \(K_1\) sind 4 reell und 8 imaginär; nach einer gewissen Beziehung gruppiren sie sich zu 3 und 3 in vier Systeme, wovon jedes einen reellen und zwei imaginäre \(K_1\) enthält, und wobei die \(3K_1\) jedes Systems zusammen durch alle 9 Puncte \(R\) und \(I\) gehen, so dass keiner von diesen in zwei von jenen liegt; bei dem einen System geht der reelle \(K_1\) durch die \(3R\), und die \(6I\) liegen, zu 3 und 3, in den zwei imaginären \(K_1\); bei den drei anderen Systemen gehen die reellen \(K_1\) einzeln durch die Puncte \(3R\) und durch 2 und 2 der Puncte \(6I\). Durch jeden der 9 Puncte \(R\), \(I\) gehen vier Kegelschnitte \(K_1\)\Fn{Es finden noch weitere Eigenschaften statt; z. B.: Die 9 Kegelschnitte \(K\) gruppiren sich zu drei in 12 Systeme, entsprechend dem Umstande, wie ihre Osculationspuncte \(R\), \(I\) zu drei und drei in den 12 Kegelschnitten \(K_1\) liegen. Die \(3K\) jedes Systems schneiden einander (ausser in \(A\), \(B\), \(C\)) paarweise in 3 Puncten \(X\), so dass 12mal \(3X\) oder im Ganzen \(36X\) entstehen. Die \(12K_1\) wurden oben, zu 3 und 3, in vier Systeme geordnet; die \(3K_1\) jedes Systems schneiden einander ebenso paarweise in 3 Puncten \(Y\), was im Ganzen 12 Puncte \(Y\) giebt. Nun lassen sich ferner durch jeden der 9 Puncte \(R\), \(I\) und durch die 3 Puncte \(A\), \(B\), \(C\) drei neue Kegelschnitte \(L\) legen, von denen jeder die Curve \(C_3\) in irgend einem anderen Puncte \(Z\) berührt (was zusammen 27 Kegelschnitte \(L\) und 27 Puncte \(Z\) giebt), und dann liegen die jedesmaligen 3 Puncte \(Z\) wiederum mit \(A\), \(B\), \(C\) zusammen in einem Kegelschnitte \(L_1\), so dass jedem der 9 Puncte \(R\), \(I\) ein solcher Kegelschnitt \(L_1\) entspricht. Diese \(9L_1\) ordnen sich zu 3 in 12 Systeme, gemäss der Art, wie die 9 Puncte \(R\), \(I\) zu drei in den \(12K_1\) liegen, und die \(3L_1\) jedes Systems schneiden sich in einem und demselben Puncte, und zwar sind diese Puncte die nämlichen vorgenannten Puncte \(Y\); zudem gehen die \(3L_1\) einzeln durch die Schnittpuncte \(3X\) des entsprechenden Systems von \(3K\). Endlich haben die 27 Puncte \(Z\) noch die Eigenschaft, dass in jedem derselben die gegebene Curve von einer solchen Curve vierter Ordnung, welche \(A\), \(B\), \(C\) zu Doppelpuncten hat, sechspunctig berührt werden kann; u. s. w.}.

\NFolio{S2}{378}II. Durch die beliebig angenommenen 3 Puncte \(A\), \(B\), \(C\) sind die 9 Puncte \(R\), \(I\) bestimmt; auch sind durch jeden der letzteren die 8 übrigen, aber nicht jene drei bestimmt. Nämlich von den drei Puncten \(A\), \(B\), \(C\) können zwei oder alle drei ihre Lage gleichzeitig ändern, während die 9 Puncte \(R\), \(I\) fest bleiben; ändert dagegen bloss einer von jenen seine Lage, so ändern sich auch die letzteren alle. Folgende Angaben werden dies klarer und übersichtlicher machen. Der Einfachheit wegen wollen wir uns dabei zunächst bloss auf die reellen Puncte \(3R\) beschränken und sie zu diesem Zwecke durch \(R\), \(S\), \(T\) bezeichnen.

Man ziehe die Gerade \(BC\), die der Curve in einem dritten Puncte \(D\) begegnet, und lasse dieselbe sich um diesen festen Punct \(D\) herumbewegen, wobei also die zwei anderen Schnittpuncte \(B\), \(C\) in jedem Momente sich ändern und in neue Schnitte \(B_0\), \(C_1\) übergehen, dann entsprechen den drei Puncten \(A\), \(B_0\), \(C_1\) immer die nämlichen Puncte \(R\), \(S\), \(T\), d. h. es gehen durch \(A\), \(B_0\), \(C_1\) wiederum drei Kegelschnitte \(K\), welche die Curve beziehlich in den Puncten \(R\), \(S\), \(T\) osculiren; und immer liegen die 6 Puncte \(A\), \(B_0\), \(C_1\), \(R\), \(S\), \(T\) in einem Kegelschnitte \(K_1\). Ebenso kann man nun weiter die Gerade \(AB_0\) ziehen und sie um ihren dritten Schnittpunct \(E\) mit der Curve herumbewegen, wodurch man statt \(A\), \(B_0\) neue Schnitte \(A_1\), \(B_1\) erhält, und wo alsdann dem System der drei Puncte \(A_1\), \(B_1\), \(C_1\) die nämlichen Puncte \(R\), \(S\), \(T\) in gleichem Sinne entsprechen wie dem ursprünglichen System \(A\), \(B\), \(C\).

Man sieht hieraus, dass man, um ein neues System von drei Puncten \(A_1\), \(B_1\), \(C_1\) zu haben, welchem die Puncte \(R\), \(S\), \(T\) in gleichem Sinne entsprechen wie den gegebenen Puncten \(A\), \(B\), \(C\), zwei derselben, etwa \(A_1\) und \(B_1\), auf der Curve willkürlich annehmen und dazu den dritten \(C_1\) leicht bestimmen kann.

Alle diese Systeme \(A\), \(B\), \(C\); \(A_1\), \(B_1\), \(C_1\); etc., denen die nämlichen Puncte \(R\), \(S\), \(T\) entsprechen, lassen sich auch, wie folgt, bestimmen und in ihrer Totalität übersehen.

1) Zieht man aus \(A\), \(B\), \(C\) (oder \(A_1\), \(B_1\), \(C_1\)) durch einen der Puncte \(R\), \(S\), \(T\), etwa durch \(R\), Gerade \(AR\), \(BR\), \(CR\), so treffen diese die Curve zum dritten Mal in solchen Puncten \(\alpha\), \(\beta\), \(\gamma\), welche in einer Geraden \(G\) \NFolio{S2}{379}liegen\Fn{Die Aufgabe: „\Sp{Wenn in der Curve dritter Ordnung drei beliebige Puncte \(A\), \(B\), \(C\) gegeben sind, in derselben denjenigen Punct \(X\) zu finden, für welchen die Geraden \(AX\), \(BX\), \(CX\) der Curve zum dritten Mal in solchen Puncten \(\alpha\), \(\beta\), \(\gamma\) begegnen, welche in einer Geraden liegen;}“ hat im Allgemeinen neun Auflösungen; sie giebt für \(X\) die nämlichen, oben (I) betrachteten neun Puncte \(3R\) und \(6I\).}. Und umgekehrt: Zieht man irgend eine Gerade \(G\) und weiter aus den Puncten \(\alpha\), \(\beta\), \(\gamma\), in denen sie die Curve schneidet, durch einen der Puncte \(R\), \(S\), \(T\), etwa durch \(R\), die Geraden \(\alpha R\), \(\beta R\), \(\gamma R\), so treffen diese die Curve allemal in einem der genannten Systeme \(A\), \(B\), \(C\); etc. Hiernach giebt es also ebensoviele Systeme \(A\), \(B\), \(C\), als sich Gerade \(G\) in der Ebene ziehen lassen; jeder Geraden \(G\) entsprechen drei Systeme (in Bezug auf \(R\), \(S\), \(T\)); und umgekehrt, jedem System \(A\), \(B\), \(C\) entsprechen drei Gerade \(G\).

2) Legt man durch die drei Puncte \(R\), \(S\), \(T\) irgend einen Kegelschnitt \(K_1\), so schneidet er die Curve noch in drei Puncten, welche allemal eines der genannten Systeme \(A\), \(B\), \(C\); \(A_1\), \(B_1\), \(C_1\); etc. bilden. (Ebenso schneidet jeder Kegelschnitt \(K\), welcher die Curve in einem der drei Puncte \(R\), \(S\), \(T\) osculirt, dieselbe ausserdem in einem solchen System.) Hieraus ergeben sich folgende nähere Bestimmungen.

Der durch \(R\), \(S\), \(T\) gelegte Kegelschnitt \(K_1\) kann insbesondere die Curve in irgend einem anderen Puncte osculiren, in welchem dann die drei Puncte \(A_1\), \(B_1\), \(C_1\) (oder \(A\), \(B\), \(C\)) zusammenfallen; und zwar kann dies, zufolge (I), in drei reellen Puncten \(R_1\), \(S_1\), \(T_1\) (und in 6 imaginären \(I_1\)) geschehen, und es müssen diese drei Puncte mit jenen \(R\), \(S\), \(T\) in einem Kegelschnitte \(K_0\) liegen. Ferner findet die Wechselbeziehung statt, dass auch durch die Puncte \(R_1\), \(S_1\), \(T_1\) drei Kegelschnitte \(K_0'\) gehen, welche die Curve einzeln in den Puncten \(R\), \(S\), \(T\) osculiren. Weiter giebt es 9 Kegelschnitte \(K_2\), von welchen jeder die Curve in einem der Puncte \(R\), \(S\), \(T\) und zugleich in einem der Puncte \(R_1\), \(S_1\), \(T_1\) osculirt. Endlich haben die zwei einander zugeordneten Systeme von drei Puncten \(R\), \(S\), \(T\) und \(R_1\), \(S_1\), \(T_1\) allemal solche Lage, dass, wenn man aus einem Puncte des einen Systems durch die Puncte des anderen Systems Gerade zieht, diese drei Geraden der Curve stets in den nämlichen drei festen Puncten \(U\), \(V\), \(W\) begegnen. Die neun Geraden, welche die Puncte beider Systeme mit einander verbinden, treffen sich somit, zu 3 und 3, in den festen Puncten \(U\), \(V\), \(W\); diese Puncte liegen in einer Geraden. Sie sind die reellen Wendungspuncte der Curve.

Die Puncte \(R\), \(S\), \(T\) haben ferner die Eigenschaft, dass die Tangente in jedem und die Gerade durch die beiden anderen der Curve im nämlichen Puncte begegnen, so dass also die Geraden \(TS\), \(TR\), \(SR\) und die Tangenten in \(R\), \(S\), \(T\) die Curve in den nämlichen drei Puncten \(r\), \(s\), \(t\) \NFolio{S2}{380}schneiden. Ebenso werden durch \(R_1\), \(S_1\), \(T_1\) drei neue Puncte \(r_1\), \(s_1\), \(t_1\) bestimmt. Diese neuen Systeme \(r\), \(s\), \(t\) und \(r_1\), \(s_1\), \(t_1\) haben durchweg gleiche Eigenschaften wie die vorigen; sie sind einander zugeordnet, und die 9 Geraden, welche sie wechselseitig verbinden, gehen ebenfalls, zu 3 und 3, durch die Wendungspuncte \(U\), \(V\), \(W\); u. s. w.

III. Aendert von den Puncten \(A\), \(B\), \(C\) bloss einer seine Lage, so ändern sich alle 9 Puncte \(R\), \(I\); kommen jene insbesondere in eine Gerade \(ABC\) zu liegen, so lösen sich die oben (I) betrachteten Kegelschnitte \(K\) und \(K_1\) in Systeme von zwei Geraden auf; die eine Gerade jedes Systems ist allen gemein; sie ist die eben genannte Gerade \(ABC\); die andere ist \Sp{reell} oder \Sp{imaginär}, jenachdem zuvor der betreffende Kegelschnitt reell oder imaginär war. Bezeichnen wir diese anderen Geraden, wie zuvor die Kegelschnitte, durch \(K\) und \(K_1\), so ergiebt sich aus dem obigen (I) unmittelbar Folgendes:

„Eine Curve dritter Ordnung hat im Allgemeinen 9 Wendungspuncte, drei reelle \(3R\) und sechs imaginäre \(6I\), (ebenso 9 Wendungstangenten \(K\), drei reelle und sechs imaginäre). Von den 9 Wendungspuncten liegen 12mal 3 in einer Geraden \(K_1\); von diesen 12 Geraden \(K_1\) sind 4 reell und 8 imaginär; sie gruppiren sich zu 3 und 3 in vier Systeme, deren jedes eine reelle und zwei imaginäre Gerade \(K_1\) enthält, die zusammen durch alle 9 Puncte \(R\) und \(I\) gehen; bei dem einen System geht die reelle Gerade durch die \(3R\), und die zwei imaginären Geraden enthalten die \(6I\) zu 3 und 3; bei den drei übrigen Systemen gehen die reellen Geraden einzeln durch die 3 Puncte \(R\) und durch 2 und 2 der 6 Puncte \(I\); durch jeden der 9 Puncte \(R\), \(I\) gehen vier Gerade \(K_1\).“

\SecKey{II27-s3}3. Eine Curve dritter Ordnung kann im Allgemeinen in jedem ihrer Puncte \(P\) von einem Kegelschnitte fünfpunctig berührt werden; beide Curven haben dann ausserdem noch einen sechsten Punct \(A\) gemein, der, wie folgt, bestimmt wird. Die Tangente in \(P\) an die Curve dritter Ordnung schneide diese in \(P_1\); die Tangente in \(P_1\) treffe dieselbe in \(P_2\), dann begegnet ihr die Gerade \(PP_2\) im verlangten Puncte \(A\).

Stellt man sich in irgend zwei anderen Puncten \(Q\) und \(R\) der Curve die sie fünfpunctig berührenden Kegelschnitte und die respectiven sechsten Puncte \(B\) und \(C\), welche sie mit denselben gemein hat, vor, so finden unter anderen folgende Beziehungen statt:

1) Liegen \(P\), \(Q\), \(R\) in einer Geraden, so liegen auch \(A\), \(B\), \(C\) in einer Geraden.

2) Wird die Curve dritter Ordnung in \(P\), \(Q\), \(R\) von einem und demselben Kegelschnitte berührt, so liegen alle 6 Puncte \(P\), \(Q\), \(R\), \(A\), \(B\), \(C\) in irgend einem anderen Kegelschnitte; und auch umgekehrt.

Berlin, im Juni 1845.

\selectlanguage{german}\frenchspacing
\UnitStart{II28}{No. 28}{28. Das umschriebene Viereck (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~305--310}
\PaperTitle{\NFolio{S2}{383}Ueber das dem Kreise umschriebene Viereck.}
Die Lehrbücher der Geometrie enthalten den Satz:

„\Sp{Dass dem Viereck nur dann ein Kreis sich einschreiben lasse, wenn die Summen der Gegenseiten gleich sind.}“

Dieser Satz ist mangelhaft und unvollständig; er ist in zwei Hinsichten nur ein Bruchstück. Man dachte dabei bloss an das convexe Viereck und selbst bei diesem nur an den Fall, wo der Kreis keine Seite in ihrer Verlängerung berührt. Da man aber schon beim Dreieck diese Beschränkung aufgehoben und statt des \Sp{einen} eingeschriebenen Kreises \Sp{vier} eingeschriebene Kreise betrachtet hat, so muss auch dem Viereck eine freiere Auffassung zukommen. Der vollständigere und umfassendere Satz für das Viereck lautet, wie folgt:

„\Sp{Jedes Viereck, bei welchem entweder die Summe irgend zweier Seiten gleich ist der Summe der beiden übrigen, oder die Differenz irgend zweier Seiten gleich ist der Differenz der beiden übrigen, ist allemal einem Kreise umschrieben.}“ Und umgekehrt: „\Sp{Bei jedem dem Kreise umschriebenen Viereck ist, in Betracht je zweier Seiten, entweder ihre Summe oder ihr Unterschied beziehlich gleich der Summe oder dem Unterschiede der beiden anderen Seiten.}“

Dieser Satz gilt gleichmässig für alle drei Arten einfacher Vierecke: für \Sp{convexe}, \Sp{concave} (mit einspringendem Winkel) und \Sp{überschlagene}.

Die beiderlei Bedingungen über \Sp{Summe} oder \Sp{Unterschied} der Seiten des Vierecks finden immer \Sp{zugleich} statt; jedoch die der Summe nur auf \Sp{eine}, dagegen die des Unterschiedes auf \Sp{zwei} verschiedene Arten. Sind \(a\), \(b\), \(c\), \(d\) die Seiten, abgesehen von ihrer Aufeinanderfolge, und ist in Rücksicht ihrer Grösse
\[a > b > c > d, \tag{1}\] \NFolio{S2}{384}so hat man \Sp{zugleich} die drei Gleichungen
\[\left\{\begin{aligned} a+d &= b+c, \\ a-c &= b-d, \\ a-b &= c-d; \end{aligned}\right. \tag{2}\]
von denen jede die beiden anderen zur Folge hat. Sind umgekehrt vier Gerade \(a\), \(b\), \(c\), \(d\) unter einer dieser Bedingungen gegeben, und verbindet man sie nach beliebiger Ordnung zu irgend einem Viereck, so ist dieses dem Satze gemäss, allemal irgend einem Kreise umschrieben. Es können aber die vier Seiten nur nach drei wesentlich verschiedenen Ordnungen auf einander folgen, und somit giebt es in dieser Hinsicht nur drei verschiedene Vierecke \(V_1\), \(V_2\) und \(V_3\), die sich am leichtesten durch ihre Gegenseiten unterscheiden lassen, nämlich:
\[\begin{aligned} V_1 &= abdc \text{ mit den Gegenseiten } a \text{ und } d, b \text{ und } c; \\ V_2 &= abcd \text{ mit den Gegenseiten } a \text{ und } c, b \text{ und } d; \\ V_3 &= acbd \text{ mit den Gegenseiten } a \text{ und } b, c \text{ und } d. \end{aligned}\]

Das Viereck ist durch die vier Seiten nicht bestimmt; vielmehr kann es seine Form in unendlichfacher Weise ändern; es kann sogar aus einer der drei Haupt-Arten (convex, concav und überschlagen) in die anderen übergehen. Von den unzähligen Formen, in welche jedes der drei in Betracht stehenden Vierecke \(V_1\), \(V_2\), \(V_3\) durch stetige Veränderung übergehen kann, mögen sechs besonders hervorgehoben werden. Sie sind in den Figuren-Gruppen 1, 2, 3, Taf. XVII--XIX unter I, II, III, IV, V und VI dargestellt. Für alle drei Fälle ist Fig. I ein convexes Viereck, und aus ihm folgen, durch blosses Verschieben, die fünf übrigen. Wir wollen sie einzeln betrachten.

\Sp{Fig.} 1. Hier kann I übergehen in das Dreieck II, oder in das Dreieck III; dort wird die Diagonale \(AC\), hier die Diagonale \(DB\) ein Maximum. Sodann gehen II und III in die concaven Vierecke IV und V über, und von diesen kann sich jedes zuletzt auf den Grenzfall, die Gerade VI, reduciren, wo beide Diagonalen \(AC\) und \(DB\) zugleich ihr Minimum erreichen.

\Figs{\OneFig{II28.1}{1}}
\Sp{Fig.} 2. Hier kann I in das Dreieck II übergehen, wobei die Diagonale \(AC\) ein Maximum wird. Sodann geht II in das concave Viereck III über; dieses weiter in IV, wo die Seite \(d\) auf \(a\) fällt und die Diagonale \(DB\) ein Minimum wird; ferner geht IV in das überschlagene Viereck V über und dieses zuletzt in die Gerade VI, wo \(DB\) ihr Maximum und zugleich \(AC\) ihr Minimum erreicht. Man kann aber auch das convexe Viereck I unmittelbar in die Gerade VI übergehen lassen durch Verlängerung der Diagonale \(DB\) bis zu ihrem Maximum.

\Figs{\OneFig{II28.2}{2}}
\Sp{Fig.} 3. Hier entsteht aus I das Dreieck II, wobei \(AC\) ein Maximum ist; sodann wird aus II das concave Viereck III; aus diesem der Uebergangsfall IV, wobei \(d\) auf \(a\) fällt und \(DB\) ein Minimum wird; aus diesem \NFolio{S2}{385}weiter das überschlagene Viereck V, welches zuletzt in die Gerade VI übergeht; wobei \(DB\) ein Maximum und zugleich \(AC\) ein Minimum wird. Auch hier kann I unmittelbar in die Gerade VI übergehen.

\Figs{\OneFig{II28.3.I}{3, I}\FigGap \OneFig{II28.3.II}{3, II}\FigGap \OneFig{II28.3.III}{3, III}\FigGap \OneFig{II28.3.IV}{3, IV}\FigGap \OneFig{II28.3.V}{3, V}\FigGap \OneFig{II28.3.VI}{3, VI}}
Jedes der beiden Vierecke \(V_2\) und \(V_3\) kann somit von jeder der drei Arten: convex, concav oder überschlagen sein, wogegen das Viereck \(V_1\) nur convex oder concav, aber nicht überschlagen sein kann, weil in einem überschlagenen Viereck die Summen der Gegenseiten niemals gleich sein können.

Was die Lage des eingeschriebenen Kreises gegen das Viereck betrifft, so liegt er bei allen Vierecken \(V_1\) innerhalb, dagegen bei allen Vierecken \(V_2\) und \(V_3\) ausserhalb derselben. Bei den obigen sechs Formen sind folgende nähere Umstände anzugeben.

\Sp{Fig.} 1. Bei I berührt der Kreis jede Seite zwischen ihren Endpuncten; bei II berührt er die Seiten \(b\) und \(d\) in ihrem gemeinsamen Endpuncte \(B\); bei IV berührt er die Verlängerungen der Seiten \(b\) und \(d\) über \(B\) hinaus; und bei VI reducirt er sich auf seinen Mittelpunct, der zwischen \(B\) und \(D\) liegt. Bei III und V findet Analoges statt wie bei II und IV.

\Sp{Fig.} 2 und \Go{or-fig-II28.3.I}{3}. Bei I berührt der Kreis alle Seiten in ihren Verlängerungen; bei II berührt er zwei Seiten im Puncte \(B\), die zwei anderen in ihren Verlängerungen über \(A\) und \(C\) hinaus, so dass er ausserhalb des Dreiecks \(ADC\) liegt; bei III berührt er die an \(B\) liegenden Seiten zwischen ihren Endpuncten, die beiden anderen in der Verlängerung über \(A\) und \(C\) hinaus; bei IV berührt er zwei Seiten \(a\) und \(d\) in ihrem gemeinsamen Endpuncte \(A\) und von den übrigen die eine zwischen ihren Endpuncten und die andere in der Verlängerung; bei V berührt er die sich kreuzenden Seiten zwischen ihren Endpuncten und die beiden anderen in ihren Verlängerungen über \(A\) und \(C\) hinaus, so dass er zwischen diesen Ecken \(A\) und \(C\) liegt; bei VI endlich reducirt sich der Kreis auf seinen Mittelpunct.

Um die den Vierecken \(V_1\), \(V_2\), \(V_3\) eingeschriebenen Kreise zu unterscheiden, sollen sie beziehlich durch \(K_1\), \(K_2\), \(K_3\) und ihre Radien durch \(r_1\), \(r_2\), \(r_3\) bezeichnet werden. Jeder dieser Kreise hat in Rücksicht seiner Grösse im Allgemeinen einen begrenzten Spielraum; sein Radius kann stetig abnehmen, bis er Null wird; dagegen kann er nicht beliebig zunehmen, sondern nur bis zu einem bestimmten Maximum, welches näher anzugeben ist.

Man setze
\[\left\{\begin{aligned} a+d &= b+c = s, \\ a-c &= b-d = t, \\ a-b &= c-d = u. \end{aligned}\right. \tag{3}\]

\NFolio{S2}{386}Diese Gleichungen drücken beziehlich das Verhalten der Gegenseiten bei den drei Vierecken \(V_1\), \(V_2\), \(V_3\) aus. Werden die Maxima der Radien \(r_1\), \(r_2\), \(r_3\) durch \(R_1\), \(R_2\), \(R_3\) bezeichnet, so hat man
\[R_1 = \frac{\sqrt{abcd}}{s}; \quad R_2 = \frac{\sqrt{abcd}}{t}; \quad R_3 = \frac{\sqrt{abcd}}{u}; \tag{4}\]
und daher
\[R_1:R_2:R_3 = \frac{1}{s}:\frac{1}{t}:\frac{1}{u}; \tag{5}\]
und weil \(s > t > u\) ist, so ist auch
\[R_3 > R_2 > R_1. \tag{6}\]

Hiernach lässt sich die Möglichkeit oder Unmöglichkeit der folgenden Aufgabe leicht ermessen.

„\Sp{Ein Viereck, dessen Seiten gegeben sind und zudem den obigen Bedingungen} (2) \Sp{genügen, einem gegebenen Kreise \(K\) zu umschreiben.}“

Ist \(R\) der Radius des gegebenen Kreises, und ist \(R > R_3\), so ist die Lösung unmöglich. Ist dagegen \(R < R_1\), so sind 6 reelle Lösungen möglich; nämlich von jedem der drei Vierecke \(V_1\), \(V_2\), \(V_3\) sind zwei verschiedene möglich. Ist ferner \(R > R_1\), aber \(R < R_2\), so sind 4 reelle Lösungen möglich; nämlich von den Vierecken \(V_2\) und \(V_3\) sind von jedem zwei möglich. Und ist endlich \(R > R_2\) und \(R < R_3\), so sind nur zwei verschiedene Vierecke \(V_3\) möglich. Diese als möglich angegebenen Vierecke sind zu construiren.

In Betracht der drei Vierecke \(V_1\), \(V_2\), \(V_3\) können auch besondere Fälle eintreten. Die Seiten können theilweise, oder auch alle einander gleich sein, ohne dass dadurch die obige Bedingung (2) gestört wird. Nämlich es kann sein
\[b = c, \tag*{\(\alpha\))}\]
oder
\[a = b, \text{ und } c = d, \tag*{\(\beta\))}\]
oder
\[a = b = c = d. \tag*{\(\gamma\))}\]

Im Falle (\(\alpha\)) verschwindet jeder Unterschied zwischen den Vierecken \(V_2\) und \(V_3\), und die obigen Maxima (4) reduciren sich auf
\[R_1 = \frac{1}{2}\sqrt{ad}; \quad R_2 = R_3 = \frac{b\sqrt{ad}}{a-b}. \tag{7}\]

Im Falle (\(\beta\)) werden die Vierecke \(V_1\) und \(V_2\) identisch, aber die Kreise \(K_1\) und \(K_2\) bleiben verschieden, so dass also demselben Viereck \(V_1\) zwei verschiedene Kreise zugleich eingeschrieben sind. Das Viereck \(V_3\) wird ein Parallelogramm, der ihm eingeschriebene Kreis \(K_3\) wird unendlich gross und sein Mittelpunct ist unendlich weit entfernt. Die \NFolio{S2}{387}Maxima werden hier
\[R_1 = \frac{ac}{a+c}; \quad R_2 = \frac{ac}{a-c}; \quad R_3 = \frac{ac}{0} = \infty. \tag{8}\]

Im Falle (\(\gamma\)) sind alle drei Vierecke gleich, sind Rauten, und für die Maxima hat man
\[R_1 = \frac{1}{2}a; \quad R_2 = R_3 = \frac{a}{0} = \infty. \tag{9}\]

Werden die Seiten eines einfachen Vierecks verlängert, so entsteht das vollständige Vierseit, und dieses besteht dann aus drei einfachen Vierecken, von welchen das eine convex, das andere concav und das dritte überschlagen ist. Ist eines dieser einfachen Vierecke einem Kreise umschrieben, so sind auch die beiden anderen, sowie das vollständige Vierseit demselben umschrieben. Und umgekehrt: je vier Tangenten eines Kreises bilden ein umschriebenes vollständiges Vierseit, bestehend aus drei einfachen Vierecken, die alle demselben Kreise umschrieben sind, so dass die Seiten eines jeden der obigen Bedingung (2) genügen.

Es sei \Go{or-fig-II28.4}{Fig. 4} ein vollständiges Vierseit. Die drei einfachen Vierecke, welche es enthält, sind
\[\begin{aligned} \text{das convexe } ABCDA &= \mathfrak{A}, \\ \text{das concave } EDFBE &= \mathfrak{B}, \\ \text{das überschlagene } AECFA &= \mathfrak{C}. \end{aligned}\]

\Figs{\OneFig{II28.4}{4}}
Nach bloss äusserlichem Ansehen der Figur kann der eingeschriebene Kreis sich nur auf zwei Arten gegen das vollständige Vierseit verhalten; nämlich er liegt entweder
\[\text{im Raume } X, \tag*{\(\alpha\))}\]
oder
\[\text{im Raume } Y. \tag*{\(\beta\))}\]

Im Falle (\(\alpha\)) sind bei den Vierecken \(\mathfrak{A}\) und \(\mathfrak{B}\) die Summen und bei \(\mathfrak{C}\) die Unterschiede der Gegenseiten gleich; oder bei \(\mathfrak{C}\) sind die Summen der den Ecken \(A\) und \(C\) anliegenden Seiten gleich. Also ist
\[\left\{\begin{aligned} AB+CD &= AD+CB, \\ BE+DF &= BF+DE, \\ AE+AF &= CE+CF. \end{aligned}\right. \tag{10}\]

Im Falle (\(\beta\)) sind in jedem der drei einfachen Vierecke die Unterschiede der Gegenseiten gleich; oder bei \(\mathfrak{A}\) sind die Summen der den Ecken \(A\) und \(C\), bei \(\mathfrak{B}\) die Summen der den Ecken \(E\) und \(F\), und bei \(\mathfrak{C}\) die Summen der den Ecken \(E\) und \(F\) anliegenden Seiten gleich. In Zeichen ist also
\[\left\{\begin{aligned} AB+AD &= CB+CD, \\ EB+ED &= FB+FD, \\ EA+EC &= FA+FC. \end{aligned}\right. \tag{11}\]

\NFolio{S2}{388}Hieraus lässt sich entnehmen, wie man, wenn eines der drei einfachen Vierecke \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) unter der Bedingung (2) gegeben ist, alsdann auf das Verhalten der beiden anderen, sowie auf die Lage des Kreises schliessen kann. Z. B. bei dem überschlagenen Viereck \(\mathfrak{C}\) liegt der Kreis immer zwischen denjenigen Gegen-Ecken (\(A\) und \(C\), oder \(E\) und \(F\)), an denen die anliegenden Seiten gleiche Summen haben; u. s. w.

\Sp{Bemerkung.} Der obige Lehrsatz über das dem Kreise umschriebene ebene Viereck, sowie die übrigen Betrachtungen über dasselbe, finden auf gleiche Weise auch für das sphärische Viereck statt.

\selectlanguage{german}\frenchspacing
\UnitStart{II29}{No. 29}{29. Lösung einer geometrischen Aufgabe (1848)}
\Source{\emph{J.~reine angew. Math.} 37 (1848), pp.~161--192}
\PaperTitle{\NFolio{S2}{391}Elementare Lösung einer geometrischen Aufgabe, und über einige damit in Beziehung stehende Eigenschaften der Kegelschnitte.}
\Head{\SecKey{II29-s1}§ 1.}
\Sp{Aufgabe} I. „\Sp{Aus der Spitze \(C\) eines Dreiecks \(ABC\) nach irgend einem Puncte \(D\) der Grundlinie \(AB\) eine solche Gerade \(CD\) zu ziehen, deren Quadrat zu dem Rechteck unter den Abschnitten der Grundlinie, \(AD\) und \(BD\), ein gegebenes Verhältniss hat, wie \(m:n\).}“ Und

II. „\Sp{Wenn die Grundlinie \(AB\) der Grösse und Lage nach gegeben ist, so soll die Grenzlage für die Spitze \(C\) gefunden werden, über welche hinaus die Forderung} (I) \Sp{unmöglich wird.}“

\Head{\HeadMark{II29-h4854}{Erste Auflösung}Erste Auflösung.}
Man setze \(m:n = q\), so soll sein
\[CD^2 = q.AD.BD.\]

I. Was zunächst die Construction der geforderten Geraden \(CD\), sowie deren Möglichkeit und Unmöglichkeit betrifft, so ergiebt sich dieses Alles leicht, wie folgt.

Man beschreibe um das Dreieck \(ABC\) (Taf. XX \Go{or-fig-II29.1}{Fig. 1}) den Kreis und ziehe mit seiner Grundlinie parallel die Geraden \(U\) und \(V\), deren gleicher Abstand \(p\) von derselben sich zu der Höhe \(h\) des Dreiecks verhält, wie \(n:m\), so dass also
\[h:p = m:n = q.\]

\Figs{\OneFig{II29.1}{1}}
Zieht man nun weiter aus der Spitze \(C\) durch die Schnitte \(E\) und \(E_1\), \(F\) und \(F_1\) der Parallelen \(U\), \(V\) und des Kreises die Geraden \(CE\), \(CE_1\), \(CF\), \(CF_1\), welche die Grundlinie in \(D\) und \(D_1\), \(\mathfrak{D}\) und \(\mathfrak{D}_1\) treffen, so sind \NFolio{S2}{392}\(CD\), \(CD_1\), \(C\mathfrak{D}\), \(C\mathfrak{D}_1\) die vier verschiedenen Geraden, welche der Forderung (I) genügen. Denn vermöge des Kreises ist z. B.
\[CD.DE = AD.DB,\]
und zufolge der Construction
\[CD:DE = h:p = q,\]
folglich ist
\[CD^2 = q.AD.DB.\]

Von den vier Puncten der Grundlinie, nach welchen die verlangten Geraden gezogen sind, liegen allemal zwei, \(D\) und \(D_1\), zwischen den Endpuncten der Grundlinie \(AB\), wogegen die beiden anderen, \(\mathfrak{D}\) und \(\mathfrak{D}_1\), auf ihrer Verlängerung, und zwar entweder auf jeder Seite einer, wie in \Go{or-fig-II29.1}{Fig. 1} auf Taf. XX, oder beide auf einerlei Seite wie in \Go{or-fig-II29.2}{Fig. 2} auf Taf. XX liegen, jenachdem nämlich beziehlich \(m > n\), oder \(m < n\) ist. Ist insbesondere \(m = n\) und \(h = p\), so geht \(V\) durch die Spitze \(C\), \(F\) vereinigt sich mit \(C\), und dann fällt \(C\mathfrak{D}_1\) auf \(V\), so dass der Punct \(\mathfrak{D}_1\) sich in's Unendliche entfernt, und die Gerade \(C\mathfrak{D}\) wird Tangente des Kreises im Puncte \(C\).

\Figs{\OneFig{II29.2}{2}}
Hiernach ist es auch klar, wie die construirten vier Geraden paarweise unmöglich oder imaginär werden können. Denn je nach Beschaffenheit der gegebenen Grössen \(m\), \(n\), \(h\) kann die eine oder andere Parallele \(U\) oder \(V\), oder es können beide zugleich jenseits des Kreises liegen, wo dann das eine oder beide Geradenpaare unmöglich werden. Beim Uebergangsfall, wo eine der Parallelen \(U\) oder \(V\) den Kreis berührt, fallen die beiden Geraden des bezüglichen Paares in eine zusammen.

\Sp{Bemerkung.} Die vier Geraden \(CD\), \(CD_1\), \(C\mathfrak{D}\), \(C\mathfrak{D}_1\), oder einfacher bezeichnet, \(d\), \(d_1\), \(\delta\), \(\delta_1\) bilden paarweise mit den Schenkeln des Dreiecks, \(CA\) und \(CB\), oder \(a\) und \(b\), gleiche Winkel, nämlich es ist
\[\begin{aligned} \text{Winkel } (ad) &= (bd_1), & \text{ und } \text{Winkel } (a\delta) &= (b\delta_1), \\ \text{weil Bogen } AE &= BE_1, & \text{ und } \text{Bogen } AF &= BF_1. \end{aligned}\]

Es folgt daraus umgekehrt, \Sp{dass, wenn man aus der Spitze eines Dreiecks nach der Grundlinie zwei Gerade zieht, welche mit den Schenkeln gleiche Winkel bilden, und welche entweder beide innerhalb oder beide ausserhalb des Dreiecks liegen, dann die Quadrate dieser Geraden zu den Rechtecken unter den respectiven Abschnitten der Grundlinie allemal gleiches Verhältniss haben,} d. i.
\[d^2:AD.DB = d_1^2:AD_1.D_1B, \text{ oder } \delta^2:A\mathfrak{D}.\mathfrak{D}B = \delta_1^2:A\mathfrak{D}_1.\mathfrak{D}_1B.\]

Ist insbesondere die Gerade \(CE_1\) Durchmesser des Kreises (Taf. XX \Go{or-fig-II29.1}{Fig. 1}), so ist der Winkel \(CEE_1\) ein rechter, und demzufolge \(CD\) oder \(d\) das Perpendikel aus der Spitze \(C\) auf die Grundlinie \(AB\). Somit hat man den bekannten Satz: „\Sp{Zieht man aus einer Ecke eines Dreiecks} \NFolio{S2}{393}\Sp{den Durchmesser des umschriebenen Kreises und das Perpendikel auf die Gegenseite, so bilden dieselben mit den anliegenden Seiten gleiche Winkel.}“

Nimmt man für einen Augenblick das Dreieck \(ABC\) als gegeben, dagegen \(p\) oder \(q = h:p\) als unbestimmt an, so ist klar, dass \(q\) ein \Sp{Minimum} wird, wenn die Parallele \(U\) oder \(V\) den Kreis berührt, in \(E_0\) oder \(F_0\) (Taf. XX \Go{or-fig-II29.2}{Fig. 2}); dabei fallen \(d\) und \(d_1\) in eine Gerade \(d_0\), oder \(\delta\) und \(\delta_1\) in eine Gerade \(\delta_0\) zusammen, diese Geraden \(d_0\) und \(\delta_0\) hälften also die (inneren und äusseren) Winkel an der Spitze \(C\). Seien \(D_0\) und \(\mathfrak{D}_0\) die Puncte, in welchen diese Geraden die Grundlinie treffen, so ist also einerseits \(d_0^2:AD_0.BD_0\), und andererseits \(\delta_0^2:A\mathfrak{D}_0.B\mathfrak{D}_0\) ein Minimum. --- Ist insbesondere das Dreieck an der Spitze \(C\) rechtwinklig, so ist
\[d_0^2:AD_0.BD_0 = \delta_0^2:A\mathfrak{D}_0.B\mathfrak{D}_0.\]

II. Was nun die zweite Frage über die Grenzlage der Spitze \(C\) betrifft, wenn die Grundlinie \(AB\) als fest und \(q\) als gegeben angenommen wird, so lässt sich dieselbe getrennt, das eine Mal in Betracht der inneren Geraden \(d\), \(d_1\) und das andere Mal in Rücksicht der äusseren Geraden \(\delta\), \(\delta_1\), wie folgt, leicht beantworten.

A. Wir haben bereits gesehen, dass \(d\) und \(d_1\) nur so lange möglich sind, als die Parallele \(U\) den Kreis schneidet, und dass also der Zustand, wo \(U\) den Kreis nur noch berührt, die Grenze bildet. Dabei vereinigt sich der Punct \(E_1\) mit \(E\), \(D_1\) mit \(D\) und die Gerade \(d_1\) mit \(d\). Der Punct \(E\) (Taf. XX \Go{or-fig-II29.3}{Fig. 3}) ist die Mitte des Bogens \(AEB\), und sein Ort --- wenn das Dreieck und der ihm umschriebene Kreis sich ändern --- ist die auf der Grundlinie \(AB\), in deren Mitte \(M\), senkrechte Gerade \(Y\). Die Gerade \(d\) hälftet den Winkel \((ab)\) an der Spitze \(C\). Wird unter diesen Umständen \(AD = a_1\), \(BD = b_1\) und \(a_1+b_1 = 2\gamma\), oder \(MA = MB = \gamma\) gesetzt, so hat man zunächst
\[d^2 = qa_1b_1, \tag{1}\]
\[\frac{a}{a_1} = \frac{b}{b_1}. \tag{2}\]
Da nach einem bekannten Satze über das Dreieck
\[ab = d^2+a_1b_1,\]
so ist ferner (1)
\[ab = (1+q)a_1b_1 = \frac{1+q}{q}d^2. \tag{3}\]
Aus (2) und (3) folgt:
\[\sqrt{1+q} = \frac{a}{a_1} = \frac{b}{b_1}, \tag{4}\]
und daraus weiter
\[a+b = (a_1+b_1)\sqrt{1+q} = 2\gamma\sqrt{1+q}, \tag{5}\] \NFolio{S2}{394}d. h. die Summe der Schenkel \(a+b\) ist constant. Man setze diese Constante
\[2\gamma\sqrt{1+q} = 2\alpha, \text{ und } \alpha^2-\gamma^2 = \beta^2,\]
so ist
\[\frac{\alpha}{\gamma} = \sqrt{1+q} = \frac{a}{a_1} = \frac{b}{b_1}, \tag{6}\]
oder
\[\frac{\alpha^2}{\gamma^2} = 1+q = \frac{ab}{a_1b_1}; \quad \frac{\beta^2}{\alpha^2} = \frac{q}{1+q} = \frac{d^2}{ab}; \quad \frac{\beta^2}{\gamma^2} = q = \frac{d^2}{a_1b_1}, \tag{7}\]
\[d = \frac{\beta}{\alpha}\sqrt{ab} = \frac{\beta}{\gamma}\sqrt{a_1b_1}. \tag{8}\]
Man setze ferner \(CE = e\), \(DE = f\) und \(AE = BE = g\), so ist
\[d:f = h:p = q, \text{ und } e = d+f,\]
oder
\[d = qf, \text{ und } e = (1+q)f = \frac{1+q}{q}d, \tag{9}\]
und weiter
\[e:d:f = \alpha^2:\beta^2:\gamma^2; \tag{10}\]
\[de = ab; \quad df = a_1b_1; \quad ef = \frac{1}{q}ab = \frac{\gamma^2}{\beta^2}ab. \tag{11}\]

\Figs{\OneFig{II29.3}{3}}
Da die Dreiecke \(DEB\) und \(DAC\) ähnlich sind, so ist
\[\frac{g}{f} = \frac{a}{a_1} = \frac{\alpha}{\gamma} = \text{ etc. (6)}, \tag{12}\]
und weiter
\[g = \frac{\alpha}{\gamma}f = \frac{\gamma}{\alpha}e = \frac{\alpha\gamma}{\beta^2}d = \frac{\gamma}{\beta}\sqrt{ab}. \tag{13}\]
Wird der Winkel \((ab)\) oder \(ACB\) durch \(\varphi\) bezeichnet und bemerkt, dass Winkel \(BAE = \frac{1}{2}\varphi\), so ist
\[\cos\frac{1}{2}\varphi = \frac{\gamma}{g} = \frac{\beta}{\sqrt{ab}},\]
oder
\[\sqrt{ab}\cos\frac{1}{2}\varphi = \beta. \tag{14}\]

Die vorstehenden Gleichungen enthalten nebst der Lösung der obigen Aufgabe zugleich auch viele, theils bekannte, Sätze über die Ellipse, nämlich in Worten enthalten sie Folgendes:

„\Sp{Alle Dreiecke \(ABC\), deren Spitzen \(C\) in der verlangten Grenze liegen, haben die gemeinsame Eigenschaft, dass die Gerade \(d\) den Winkel \((ab)\) an der Spitze hälftet; dass die Schenkel \(a\) und \(b\) zu den ihnen anliegenden Abschnitten \(a_1\) und \(b_1\) der Grundlinie constantes Verhältniss haben, nämlich wie} \NFolio{S2}{395}\Sp{\(\sqrt{1+q}:1\); dass daher auch die Summe \(2\alpha\) der Schenkel constant ist und sich zur Grundlinie \(2\gamma\) ebenfalls wie \(\sqrt{1+q}:1\) verhält} (6); u. s. w.“ Oder:

„\Sp{Die gesuchte Grenze ist eine Ellipse, welche die Endpuncte \(A\), \(B\) der festen Grundlinie zu Brennpuncten hat, und deren grosse Axe \(2\alpha\) sich zur Grundlinie oder doppelten Excentricität \(2\gamma\) verhält, wie \(\sqrt{1+q}:1\), oder deren halbe grosse Axe \(\alpha\), halbe kleine Axe \(\beta\) und Excentricität \(\gamma\) sich verhalten, wie \(\sqrt{1+q}:\sqrt{q}:1\).}“

„\Sp{Jede Ellipse hat folgende Eigenschaften: Zieht man aus irgend einem Puncte \(C\) derselben die beiden Leitstrahlen \(a\), \(b\) und errichtet die Normale \(CE\), so theilt letztere das Stück \(AB\) der Hauptaxe \(X\) zwischen den Brennpuncten allemal in solche Abschnitte, \(a_1\) und \(b_1\), welche zu den ihnen anliegenden Leitstrahlen constantes Verhältniss haben, und zwar wie \(\gamma:\alpha\),} d. h. \Sp{wie die Excentricität zur halben grossen Axe.}“ „\Sp{Ebenso hat das Rechteck unter den genannten Abschnitten, \(a_1b_1\), zum Quadrat der Normale \(d^2\) --- diese bis an die Hauptaxe \(X\) genommen --- constantes Verhältniss, nämlich wie \(\gamma^2:\beta^2\),} d. h. \Sp{wie das Quadrat der Excentricität zum Quadrat der halben kleinen Axe.}“ „\Sp{Desgleichen hat das Quadrat der Normale, \(d^2\), zum Rechteck unter den Leitstrahlen, \(ab\), constantes Verhältniss, wie \(\beta^2:\alpha^2\),} d. h. \Sp{wie die Quadrate der halben Axen;} u. s. w. (7).“ „\Sp{Die drei Abschnitte der Normale zwischen ihrem Fusspunct \(C\) und ihren Schnittpuncten \(D\), \(E\) mit den Axen \(X\), \(Y\) haben unter sich constantes Verhältniss, und zwar wie die Quadrate der halben Axen und der Excentricität, nämlich es verhält sich \(e:d:f = \alpha^2:\beta^2:\gamma^2\)} (10); \Sp{also verhalten sich die Stücke, \(d\) und \(e\), der Normale bis an die Axen \(X\), \(Y\) umgekehrt wie die Quadrate der respectiven halben Axen;} u. s. w.“ „\Sp{Das Rechteck, \(de\), unter den Stücken \(d\), \(e\) der Normale bis an die Axen ist gleich dem Rechteck, \(ab\), unter den Leitstrahlen;} u. s. w. (11).“ --- „\Sp{Die Gerade \(g\), welche einen der Brennpuncte mit dem Schnittpunct \(E\) der Normale und der zweiten Axe \(Y\) verbindet, verhält sich zum Stück der Normale bis an diese Axe, \(e\), wie die Excentricität zur halben grossen Axe} (13), \Sp{und zum Stück der Normale zwischen den Axen, \(f\), wie die halbe grosse Axe zur Excentricität} (13); \Sp{so dass also \(g\) die mittlere Proportionale zwischen \(e\) und \(f\), oder \(g^2 = ef\) ist,} u. s. w.“ --- „\Sp{Die mittlere Proportionale, \(\sqrt{ab}\), zwischen den Leitstrahlen, \(a\) und \(b\), multiplicirt in den Cosinus ihres halben Winkels, \(\frac{1}{2}\varphi\), ist constant, nämlich gleich der halben kleinen Axe \(\beta\)} (14).“

\NFolio{S2}{396}Man setze den Halbmesser \(CM = \beta_{1}\) und denke sich den conjugirten Halbmesser \(MH = \alpha_{1}\) gezogen, so ist letzterer bekanntlich gleich der mittleren Proportionale zwischen den Leitstrahlen \(a\) und \(b\) aus \(C_{1}\)\Sic{164}, also \(\alpha_{1} = \sqrt{ab}\) und somit ist (14)
\[\alpha_{1}\cos\frac{1}{2}\varphi = \beta.\]

Wird der Winkel, welchen die Leitstrahlen aus dem Scheitel \(H\) einschliessen durch \(\psi\) bezeichnet, so ist ebenso
\[\beta_{1}\cos\frac{1}{2}\psi = \beta.\]

Nun ist bekanntlich \(\alpha_{1}^{2}+\beta_{1}^{2} = \alpha^{2}+\beta^{2}\); daher folgt für die Winkel \(\varphi\) und \(\psi\) leicht die interessante Relation:
\[\operatorname{tang}\frac{1}{2}\varphi^{2}+\operatorname{tang}\frac{1}{2}\psi^{2} = \frac{\gamma^{2}}{\beta^{2}} = \frac{1}{q}, \tag{15}\]
d. h. „\Sp{Die Winkel, welche die zwei Paar Leitstrahlen aus den Scheiteln \(C\), \(H\) irgend zweier conjugirten Halbmesser der Ellipse unter sich bilden, haben die Eigenschaft, dass die Summe der Quadrate der Tangenten der halben Winkel constant ist, nämlich gleich ist dem Quadrat der Excentricität, dividirt durch das Quadrat der halben kleinen Axe.}“

Für die Axen-Scheitel ist \(\operatorname{tang}\frac{1}{2}\varphi^{2} = \frac{\gamma^{2}}{\beta^{2}}\) und \(\operatorname{tang}\frac{1}{2}\psi^{2} = 0\), was auch stimmt.

Für die besondere Ellipse, deren Axen sich verhalten, wie die Diagonale des Quadrats zur Seite, oder bei welcher \(\alpha^{2} = 2\beta^{2} = 2\gamma^{2}\), hat man
\[\operatorname{tang}\frac{1}{2}\varphi^{2}+\operatorname{tang}\frac{1}{2}\psi^{2} = 1. \tag{16}\]

Für diese besondere Ellipse treten überhaupt in den obigen Gleichungen und Sätzen ähnliche interessante Modificationen ein. Sie entspricht der vorgelegten Aufgabe für den speciellen Fall, wo das Quadrat der aus der Spitze \(C\) des Dreiecks zu ziehenden Geraden, \(CD\) oder \(d\), dem Rechteck unter den Abschnitten, \(AD\) und \(BD\), der Grundlinie gleich, oder \(q = 1\) sein soll.

B. In Rücksicht der äusseren Geraden \(\delta\) und \(\delta_{1}\) findet nun Analoges statt. Nämlich sie sind nur so lange möglich, als die Parallele \(V\) den Kreis schneidet; berührt sie ihn, so befindet sich \(C\) in der gesuchten Grenze, und alsdann vereinigt sich der Punct \(F_{1}\) mit \(F\), \(\mathfrak{D}_{1}\) mit \(\mathfrak{D}\) und die Gerade \(\delta_{1}\) mit \(\delta\), und es ist der Punct \(F\) die Mitte des Bogens \(AFB\), so dass sein Ort dieselbe auf der Grundlinie \(AB\) in deren Mitte \(M\) senkrecht stehende Axe \(Y\) ist, und dass \(\delta\) den äusseren Winkel an der Spitze \(C\) des Dreiecks hälftet. Für diesen Fall setze man
\[A\mathfrak{D} = a_{2}; \quad B\mathfrak{D} = b_{2}; \text{ und } AB = 2\gamma = b_{2}-a_{2},\]
so hat man in gleicher Weise, wie oben (A),
\NFolio{S2}{397}\[\delta^{2} = qa_{2}b_{2}, \tag{1}\]
\[\frac{a}{a_{2}} = \frac{b}{b_{2}}, \tag{2}\]
\[ab = a_{2}b_{2}-\delta^{2} = (1-q)a_{2}b_{2} = \frac{1-q}{q}\delta^{2}, \tag{3}\]
\[\sqrt{1-q} = \frac{a}{a_{2}} = \frac{b}{b_{2}}, \tag{4}\]
\[b-a = (b_{2}-a_{2})\sqrt{1-q} = 2\gamma\sqrt{1-q}, \tag{5}\]
d. h. die Differenz der Schenkel \(a\), \(b\) des Dreiecks ist constant. Man setze
\[2\gamma\sqrt{1-q} = 2\alpha, \text{ und } \gamma^{2}-\alpha^{2} = \beta^{2},\]
so ist
\[\frac{\alpha}{\gamma} = \sqrt{1-q} = \frac{a}{a_{2}} = \frac{b}{b_{2}}; \tag{6}\]
\[\frac{\alpha^{2}}{\gamma^{2}} = 1-q = \frac{ab}{a_{2}b_{2}}; \quad \frac{\beta^{2}}{\alpha^{2}} = \frac{q}{1-q} = \frac{\delta^{2}}{ab}; \quad \frac{\beta^{2}}{\gamma^{2}} = q = \frac{\delta^{2}}{a_{2}b_{2}}; \tag{7}\]
\[\delta = \frac{\beta}{\alpha}\sqrt{ab} = \frac{\beta}{\gamma}\sqrt{a_{2}b_{2}}. \tag{8}\]
Wird \(CF = e\), \(\mathfrak{D}F = f\) und \(AF = BF = g\) gesetzt, so ist ferner
\[\delta:f = h:p = q, \text{ und } e = f-\delta,\]
oder
\[\delta = qf, \text{ und } e = (1-q)f = \frac{1-q}{q}\delta; \tag{9}\]
\[e:\delta:f = \alpha^{2}:\beta^{2}:\gamma^{2}; \tag{10}\]
\[\delta e = ab; \quad \delta f = a_{2}b_{2}; \quad ef = \frac{1}{q}ab = \frac{\gamma^{2}}{\beta^{2}}ab. \tag{11}\]
Da die Dreiecke \(\mathfrak{D}BF\) und \(\mathfrak{D}CA\) ähnlich sind, so ist weiter
\[\frac{g}{f} = \frac{a}{a_{2}} = \frac{\alpha}{\gamma} = \text{ etc. (6)}, \Sic{165}\tag{11}\]
oder
\[g = \frac{\alpha}{\gamma}f = \frac{\gamma}{\alpha}e = \frac{\alpha\gamma}{\beta^{2}}\delta = \frac{\gamma}{\beta}\sqrt{ab}. \tag{13}\]
Wird der äussere Winkel an der Spitze \(C\) durch \(\varphi_{1}\) bezeichnet, so hat man
\[\cos\frac{1}{2}\varphi_{1} = \frac{\gamma}{g} = \frac{\beta}{\sqrt{ab}},\]
oder
\[\sqrt{ab}\cos\frac{1}{2}\varphi_{1} = \beta. \tag{14}\]
Diese verschiedenen Gleichungen besagen in Worten Aehnliches wie die obigen (A), z. B.

\NFolio{S2}{398}„\Sp{Alle Dreiecke, deren Spitzen \(C\) in der gesuchten Grenze liegen, haben die Eigenschaft, dass die Gerade \(\delta\) den äusseren Winkel an der Spitze hälftet; dass die Schenkel \(a\), \(b\) zu den ihnen anliegenden Abschnitten \(a_{2}\), \(b_{2}\) der Grundlinie constantes Verhältniss haben, wie \(\sqrt{1-q}:1\)} (4), \Sp{und dass daher die Differenz \(2\alpha\) der Schenkel (\(b-a\), oder \(a-b\)) constant ist} (5) \Sp{und sich zur Grundlinie \(2\gamma\) ebenfalls wie \(\sqrt{1-q}:1\) verhält} (6), u. s. w.“ Oder:

„\Sp{Die gesuchte Grenze ist im gegenwärtigen Falle eine Hyperbel, welche die Endpuncte \(A\), \(B\) der festen Grundlinie zu Brennpuncten hat, und deren Hauptaxe \(2\alpha\) sich zur Grundlinie oder doppelten Excentricität \(2\gamma\) verhält, wie \(\sqrt{1-q}:1\), oder deren Halbaxen \(\alpha\), \(\beta\) und Excentricität \(\gamma\) sich verhalten, wie \(\sqrt{1-q}:\sqrt{q}:1\), (wenn \(\beta\) als reell angesehen wird).}“

Für die Hyperbel enthalten die Gleichungen analoge Eigenschaften wie oben für die Ellipse, was ich nur anzudeuten brauche.

Wie man sieht, muss hier \(q < 1\), also \(\delta^{2} > a_{2}\Sic{166}b_{2}\) sein, wenn die Hyperbel \Sp{reell} sein soll.

Ist insbesondere \(q = \frac{1}{2}\), so wird die Hyperbel \Sp{gleichseitig}, nämlich \(\alpha = \beta = \frac{1}{2}\gamma\sqrt{2}\), und dann treten in den Formeln und Sätzen Modificationen ein, wie oben bei der speciellen Ellipse, bei welcher \(q = 1\).

\Sp{Bemerkung.} Die in der Aufgabe (II) verlangte Grenze besteht demnach im Allgemeinen aus zwei Kegelschnitten, einer Ellipse und einer Hyperbel, welche confocal sind und zudem die zweite Axe \(2\beta\) gemein haben (abgesehen davon, dass dieselbe für die Hyperbel imaginär ist); ihre Hauptaxen verhalten sich, wie \(\sqrt{1+q}:\sqrt{1-q}\). Die Kegelschnitte schneiden einander in vier Puncten \(C_{0}\) und zwar rechtwinklig. Somit giebt es vier solche besondere (einander gleiche) Dreiecke \(ABC_{0}\), deren Spitzen \(C_{0}\) in beiden Kegelschnitten zugleich liegen. Für jedes dieser Dreiecke ist daher
\[d^{2}:a_{1}b_{1} = \delta^{2}:a_{2}b_{2} = q,\]
woraus man schliesst, dass dieselben an der Spitze \(C_{0}\) rechtwinklig sind (s. oben S. 392, Bemerkung zu Aufgabe I). Demnach folgt:

„\Sp{Bleibt die Grundlinie \(AB\) constant und in fester Lage, während die Verhältnisszahl \(q\) sich ändert, so ändern sich auch die beiden Kegelschnitte, aber der geometrische Ort ihrer vier Schnittpuncte \(C_{0}\) ist ein Kreis, welcher die feste Grundlinie zum Durchmesser hat.}“ Oder

„\Sp{Soll ein Dreieck \(ABC_{0}\), dessen Grundlinie \(AB\) in fester Lage gegeben ist, die Eigenschaft haben, dass die Quadrate der beiden Geraden \(d\) und \(\delta\), welche die Winkel \(\varphi\) und \(\varphi_{1}\) an der Spitze \(C_{0}\) hälften, sich zu den Rechtecken unter den respectiven} \NFolio{S2}{399}\Sp{Abschnitten der Grundlinie gleich verhalten, so muss es an der Spitze rechtwinklig sein, oder so ist der Ort seiner Spitze \(C_{0}\) ein Kreis, welcher die Grundlinie zum Durchmesser hat.}“

Werden die beiden Kegelschnitte, Ellipse und Hyperbel, oder kürzer \(E\) und \(H\), gezeichnet gedacht, so theilen sie zusammen die Ebene in 7 Theile oder Räume \(R\). Von diesen Räumen liegen: 1) zwei sich gleiche \(R_{1}\) innerhalb \(E\) und \(H\) zugleich; 2) einer \(R_{e}\) innerhalb \(E\) allein; 3) zwei gleiche \(R_{h}\) innerhalb \(H\) allein; und endlich 4) zwei gleiche \(R_{0}\) ausserhalb \(E\) und \(H\). Liegt nun die Spitze \(C\) des Dreiecks \(ABC\) entweder: 1) in einem der beiden Räume \(R_{1}\), so sind sowohl zwei Gerade \(d\) (d. h. \(d\) und \(d_{1}\)) als zwei Gerade \(\delta\) möglich; 2) im Raume \(R_{e}\), so sind nur zwei Gerade \(d\) möglich; 3) in einem der zwei Räume \(R_{h}\), so finden nur zwei Gerade \(\delta\) statt; und endlich 4) in einem der zwei Räume \(R_{0}\), so findet weder \(d\) noch \(\delta\) statt, d. h. die Aufgabe (I) ist unmöglich.

\Head{\HeadMark{II29-h4888}{Zweite Auflösung}Zweite Auflösung.}
Von der in der Aufgabe (II) verlangten Grenze kann man sich durch folgende Betrachtung eine klare Anschauung verschaffen.

Wird in der gegebenen Grundlinie \(AB\) der Theilungspunct \(D\) irgendwo angenommen, so ist, wenn zudem auch \(q\) gegeben ist, die Länge der Geraden \(CD\) oder \(d\) bestimmt, da \(d^{2} = q.AD.BD\) sein soll. Daher ist für jeden Theilungspunct \(D\) der Ort der Spitze \(C\) des Dreiecks ein Kreis, der \(D\) zum Mittelpunct und \(d\) zum Radius hat. Und daher ist klar, dass die gemeinsame Enveloppe \(E\) aller dieser Kreise \(D\) die gesuchte Grenze ist. Jeder Kreis wird von der Enveloppe \(E\) in denjenigen zwei Puncten \(C\) berührt, in welchen er von dem ihm zunächst folgenden geschnitten wird, oder, wenn man sich so ausdrücken darf, in welchen er von dem mit ihm zusammenfallenden (oder von sich selbst) geschnitten wird. In jedem anderen Puncte \(C_{1}\) wird er von einem der übrigen Kreise geschnitten, aber nur von einem. Jene zwei Berührungspuncte \(C\) lassen sich z. B. durch die Eigenschaft der Aehnlichkeitspuncte zweier Kreise leicht geometrisch bestimmen.

Es seien \(D\) und \(D_{1}\) zwei der genannten Kreise, und \(F\) und \(F_{1}\) seien ihre Aehnlichkeitspuncte, so sind diese (nicht allein zu den Mittelpuncten \(D\) und \(D_{1}\), sondern zugleich auch) zu den gegebenen Puncten \(A\) und \(B\) harmonisch, was leicht zu erweisen ist. Eine äussere gemeinschaftliche Tangente \(t\), die also durch den äusseren Aehnlichkeitspunct \(F\) geht, berühre die Kreise beziehlich in \(\mathfrak{C}\) und \(\mathfrak{C}_{1}\), und der diesen Puncten zunächst liegende Schnittpunct der Kreise heisse \(C_{1}\). Bleibt nun \(D\) fest, während \(D_{1}\) ihm näher rückt, bis er endlich mit ihm zusammenfällt, so rücken die Puncte \(\mathfrak{C}\) und \(C_{1}\) auf dem festen Kreise \(D\) einander auch näher, bis sie zuletzt sich in einem Punct \(C\) vereinigen, welcher der verlangte Berührungspunct \NFolio{S2}{400}ist; dabei fällt auch \(\mathfrak{C}_{1}\) in \(C\), und der innere Aehnlichkeitspunct \(F_{1}\), der stets zwischen \(D\) und \(D_{1}\) liegt, fällt in \(D\). Demnach werden die zwei Puncte \(C\), in welchen ein beliebiger Kreis \(D\) von der Enveloppe \(E\) berührt wird, wie folgt, gefunden:

„\Sp{Zu den drei Puncten \(A\), \(D\), \(B\) suche man den vierten, dem \(D\) zugeordneten, harmonischen Punct \(F\) und lege aus ihm Tangenten an den Kreis \(D\), so sind deren Berührungspuncte die verlangten zwei Puncte \(C\).}“

Zieht man aus einem der construirten Puncte \(C\) nach den Puncten \(A\), \(D\), \(B\), \(F\) Strahlen \(a\), \(d\), \(b\), \(f\), so sind diese auch harmonisch; und da \(d\) und \(f\) zu einander rechtwinklig (als Radius und Tangente des Kreises \(D\)), so hälften sie die von \(a\) und \(b\) gebildeten Winkel. Hierdurch gelangt man für die Bestimmung des Ortes von \(C\) zu denselben drei Fundamentalgleichungen, wie bei der ersten Auflösung (II, A, 1, 2, 3), woraus also, wie dort, folgt, dass die Enveloppe \(E\) eine Ellipse ist.

Der Kreis \(D\) kann mit der Enveloppe \(E\) \Sp{reelle} oder \Sp{imaginäre} Berührung haben. Ob das Eine oder Andere stattfindet, hängt davon ab, oder wird bei der obigen Construction daran erkannt, ob aus \(F\) Tangenten an den Kreis \(D\) \Sp{möglich} sind oder \Sp{nicht}, also ob \(F\) \Sp{ausserhalb} oder \Sp{innerhalb} des Kreises liegt, oder ob \(d\) \Sp{kleiner} oder \Sp{grösser} als \(DF\) ist. Es finden immer beiderlei Kreise statt, und der besondere Fall, wo gerade \(d = DF\), oder zur Unterscheidung, \(d_{0} = D_{0}F_{0}\), bildet den Uebergang von den einen zu den anderen. Bei diesem Uebergangsfalle vereinigen sich beide Berührungspuncte \(C_{0}\) mit \(F_{0}\), und der Kreis \(D_{0}\) wird der Krümmungskreis der Ellipse \(E\) im Scheitel \(F_{0}\) ihrer Hauptaxe \(2\alpha\). Die Lage des Mittelpunctes \(D_{0}\) wird durch die zwei Gleichungen
\[d_{0}^{2} = q.AD_{0}.BD_{0}, \text{ und } MA^{2} = MD_{0}.MF_{0},\]
oder, wenn \(MD_{0} = x\) und \(MA = MB = \gamma\) gesetzt wird, durch
\[d_{0}^{2} = q(\gamma^{2}-x^{2}), \text{ und } \gamma^{2} = x(x+d_{0})\]
bestimmt. Daraus ergiebt sich
\[x = \frac{\gamma}{\sqrt{1+q}} = \frac{\gamma^{2}}{\alpha}; \text{ und } d_{0} = \alpha-x = \frac{\beta^{2}}{\alpha}.\]
Von den auf diese Weise bestimmten zwei Puncten \(D_{0}\) und \(D_{0}'\) liege der erstere nach \(A\) und der andere nach \(B\) hin. Die Mittelpuncte der beiderlei Kreise \(D\) vertheilen sich nun so: „Die Strecke \(D_{0}D_{0}'\) enthält die Mittelpuncte aller \Sp{reell} berührenden Kreise \(D\), wogegen die Mittelpuncte der \Sp{imaginär} berührenden Kreise \(D\) in den beiden Strecken \(AD_{0}\) und \(BD_{0}'\) liegen.“ Dabei ist
\[D_{0}D_{0}' = \frac{2\gamma^{2}}{\alpha}, \text{ und } AD_{0} = BD_{0}' = \frac{\gamma}{\alpha}(\alpha-\gamma).\]

\NFolio{S2}{401}Die Berührungspuncte \(C\) der Kreise \(D\) mit der Enveloppe \(E\) können ferner auch auf folgende umständlichere Art gefunden werden, was hier noch um eines unten folgenden Satzes willen in Betracht gezogen werden soll.

Zieht man in allen Kreisen \(D\) parallele Durchmesser \(GG_{1} = 2d\) nach einer beliebigen Richtung \(R\), so liegen ihre Endpuncte \(G\) und \(G_{1}\) jedesmal in irgend einem Kegelschnitte \(K\) [denn da \(d^{2} = q.AD.BD\), so ist \(y^{2} = q(\gamma-x)(\gamma+x)\), wenn man \(d = y\), \(MD = x\) und \(MA = \gamma\) setzt]. Wird nun an diesen Kegelschnitt \(K\) im Puncte \(G\) die Tangente \(GF\) gelegt, so trifft diese die Axe \(X\) im nämlichen Puncte \(F\), aus welchem die an den Kreis \(D\) gelegten Tangenten die verlangten Berührungspuncte \(C\) geben (wie bei der obigen Construction). --- Für den oben genannten Uebergangsfall, d. h. für den besonderen Kreis \(D_{0}\), hat man dabei das Merkmal, dass die Tangente \(GF\) mit der Richtung \(R\) und mit der Axe \(X\) gleiche Winkel bildet, oder dass \(D_{0}F = D_{0}G\) ist; und jenachdem sie mit \(R\) einen \Sp{grösseren} oder \Sp{kleineren} Winkel bildet als mit \(X\), berührt der zugehörige Kreis \(D\) die Enveloppe \(E\) \Sp{reell} oder \Sp{imaginär}. Bei dem besonderen Kegelschnitte \(K_{0}\), der entsteht, wenn \(R\) zu \(X\) senkrecht ist, bildet also für jenen Fall die Tangente \(GF\) mit der Axe \(X\) einen Winkel von \(45^{0}\), und je nachdem sie mit derselben einen \Sp{kleineren} oder \Sp{grösseren} Winkel bildet, berühren sich \(D\) und \(E\) \Sp{reell} oder \Sp{imaginär}. --- Da beim Uebergangsfall \(D_{0}F = D_{0}G = D_{0}G_{1}\), so folgt, dass die Tangenten \(GF\) und \(G_{1}F\) dabei einen rechten Winkel bilden. Beiläufig mag noch bemerkt werden, dass aus der Bestimmungsart der Kegelschnitte \(K\) unmittelbar folgt, dass dieselben die Grundlinie \(AB\) zum gemeinsamen Durchmesser haben (somit unter sich und mit \(E\) concentrisch sind), und dass der demselben conjugirte Durchmesser für jeden \(K\) der zugehörigen Richtung \(R\) parallel und für alle \(K\) von constanter Grösse ist, nämlich er ist zugleich ein Durchmesser \(2d\) desjenigen Kreises \(D\) oder \(D_{m}\), dessen Mittelpunct in \(M\) fällt, so dass also \(2d_{m} = 2\beta = 2\gamma\sqrt{q}\). Ferner folgt, dass jeder Kegelschnitt \(K\) die Enveloppe \(E\) in zwei Puncten \(H\) und \(H_{1}\), nämlich in den Endpuncten eines ihnen gemeinsamen Durchmessers, berührt; dieser Durchmesser ist dadurch bestimmt, dass die Normalen (der \(E\)) in seinen Endpuncten der jedesmaligen Richtung \(R\) parallel sind. Demzufolge ist \(E\) zugleich auch die Enveloppe der Schaar Kegelschnitte \(K\), welche sämmtlich Ellipsen sind und innerhalb der Ellipse \(E\) liegen. Jener oben erwähnte besondere \(K_{0}\) hat mit \(E\) die Axe \(2\beta\) gemein und berührt sie in den Scheiteln derselben. --- Für die obige specielle Ellipse, die eintritt, wenn \(q = 1\), und bei der \(\alpha = \beta\sqrt{2} = \gamma\sqrt{2}\), ist \(AB\) für jeden Kegelschnitt \(K\) einer der gleichen conjugirten Durchmesser, indem \(2d_{m} = 2\beta = 2\gamma\); und daher wird in diesem Falle \(K_{0}\) ein Kreis über dem Durchmesser \(AB\).

Wird oben anstatt des Theilungspunctes \(D\) zwischen \(A\) und \(B\) ein Theilungspunct \(\mathfrak{D}\) in der Verlängerung der Grundlinie \(AB\), also jenseits \NFolio{S2}{402}\(A\) oder \(B\) angenommen, und wird sodann mit der dadurch bestimmten Geraden \(\delta\) um ihn ein Kreis \(\mathfrak{D}\) beschrieben, so gelangt man zu analogen Resultaten. Nämlich die Enveloppe \(E\) aller Kreise \(\mathfrak{D}\) ist eine Hyperbel; die Kreise zerfallen in zwei Abtheilungen, die einen haben mit \(E\) \Sp{reelle}, die anderen \Sp{imaginäre} Berührung, und der Uebergang von den einen zu den anderen geschieht durch die Krümmungskreise \(\mathfrak{D}_{0}\) in den Hauptscheiteln der Hyperbel \(E\), etc. Ferner: Zieht man in den Kreisen je ein System paralleler Durchmesser \(GG_{1}\), so liegen deren Endpuncte in einer Hyperbel \(K\), welche die Hyperbel \(E\) in zwei Puncten \(H\) und \(H_{1}\), nämlich in den Endpuncten eines gemeinsamen Durchmessers (eines \Sp{reellen} oder \Sp{imaginären}) berührt; u. s. w.

\Sp{Bemerkung.} Dass die obigen Kreise \(D\) eine Ellipse \(E\) zur Enveloppe haben, und dass die Endpuncte \(G\) und \(G_{1}\) je eines Systems paralleler Durchmesser derselben in einer anderen Ellipse \(K\) liegen, u. s. w., davon kann man sich durch stereometrische Betrachtung, durch Projection, eine klare unmittelbare Anschauung, wie folgt, verschaffen.

Man denke durch den Mittelpunct \(M\) einer Kugel eine feste Ebene \(p\), die sie in einem Hauptkreise \(P\) schneidet; ferner einen der Kugel umschriebenen (geraden) Cylinder \(T\), dessen Axe \(t\), die immer durch \(M\) geht, gegen die Ebene \(p\) unter beliebigem Winkel \(\lambda\) geneigt ist, und welcher die Kugel in einem Hauptkreise \(\mathfrak{E}\) berührt, der mit dem Kreise \(P\) einen Durchmesser \(QR\) oder \(Y\) gemein hat. Der Cylinder \(T\) schneidet die Ebene \(p\) in einer Ellipse \(E\), die \(M\) zum Mittelpunct und \(QR\) zur kleinen Axe (\(2\beta\)) hat. Sei \(Z\) der auf der Ebene \(p\) senkrechte Kugeldurchmesser, und \(\mathfrak{A}\) und \(\mathfrak{B}\) dessen Endpuncte. Jede durch \(Z\) gelegte Ebene schneidet die Kugel in einem Hauptkreise \(\mathfrak{K}\); geht die Ebene insbesondere durch \(Z\) und \(Y\), so heisse der Kreis \(\mathfrak{K}_{0}\). Jeder Kreis \(\mathfrak{K}\) hat mit dem festen Kreise \(\mathfrak{E}\) einen Durchmesser \(\mathfrak{HH}_{1}\) gemein. Alle Kreise \(\mathfrak{K}\) haben den Durchmesser \(\mathfrak{AB}\) (oder \(Z\)) gemein, und die demselben conjugirten Durchmesser haben sie einzeln mit dem Kreise \(P\) gemein. Eine mit der Ebene \(p\) parallele, aber bewegliche, Ebene \(p_{1}\) schneidet die Kugel in einem kleinen Kreise \(\mathfrak{D}\), dessen Mittelpunct \(\mathfrak{D}\) den Durchmesser \(\mathfrak{AB}\) zum Ort hat. Der Kreis \(\mathfrak{D}\) schneidet den festen Kreis \(\mathfrak{E}\) in zwei Puncten \(\mathfrak{C}\), die reell oder imaginär sein können, nämlich es giebt zwei besondere Kreise \(\mathfrak{D}_{0}\) und \(\mathfrak{D}_{0}'\), welche den Kreis \(\mathfrak{E}\) nur berühren, und über diese hinaus schneiden sich \(\mathfrak{D}\) und \(\mathfrak{E}\) nicht mehr reell, aber die Schnittlinie \(\mathfrak{CC}\) ihrer verlängerten Ebenen bleibt immerhin ihre \Sp{ideelle} gemeinschaftliche Chorde. Alle Kreise \(\mathfrak{D}\) werden von der Ebene jedes Kreises \(\mathfrak{K}\) in einem System paralleler Durchmesser \(\mathfrak{GG}_{1}\) geschnitten, deren Endpuncte \(\mathfrak{G}\) und \(\mathfrak{G}_{1}\) in \(\mathfrak{K}\) liegen; u. s. w.

Werden nun diese auf der Kugel beschriebenen Elemente nach der Richtung der Cylinder-Axe \(t\) auf die feste Ebene \(p\) projicirt, so ergiebt sich Folgendes:

\NFolio{S2}{403}Der Kreis \(P\) entspricht sich selbst. Dem Kreise \(\mathfrak{E}\) entspricht die Ellipse \(E\); dem senkrechten Durchmesser \(Z\) entspricht die grosse Axe \(X\) von \(E\); den Endpuncten \(\mathfrak{A}\) und \(\mathfrak{B}\) entsprechen die Brennpuncte \(A\) und \(B\) von \(E\). Jedem Kreise \(\mathfrak{D}\) entspricht ein ihm gleicher Kreis \(D\), dessen Mittelpunct \(D\) die Strecke \(AB\) der Axe \(X\) zum Ort hat; den zwei Schnittpuncten \(\mathfrak{C}\) von \(\mathfrak{D}\) und \(\mathfrak{E}\) entsprechen die zwei Berührungspuncte \(C\) von \(D\) und \(E\); den besonderen zwei Kreisen \(\mathfrak{D}_{0}\) und \(\mathfrak{D}_{0}'\) entsprechen die Krümmungskreise \(D_{0}\) und \(D_{0}'\) in den Scheiteln der grossen Axe \(X\); und überhaupt, jenachdem der Kreis \(\mathfrak{D}\) den Kreis \(\mathfrak{E}\) schneidet oder nicht, hat \(D\) mit \(E\) reelle oder imaginäre Berührung, und der Schnittlinie \(\mathfrak{CC}\) der Ebenen von \(\mathfrak{D}\) und \(\mathfrak{E}\) entspricht immer die \Sp{reelle} oder \Sp{ideelle} Berührungssehne \(CC\) von \(D\) und \(E\). Die Kreise \(\mathfrak{K}\) gehen in eine Schaar Ellipsen \(K\) über; je einem System paralleler Durchmesser \(\mathfrak{GG}_{1}\) der Kreise \(\mathfrak{D}\) entsprechen parallele Durchmesser \(GG_{1}\) der Kreise \(D\), deren Endpuncte \(G\) und \(G_{1}\) in je einer Ellipse \(K\) liegen; den Schnittpuncten \(\mathfrak{H}\) und \(\mathfrak{H}_{1}\) von \(\mathfrak{K}\) und \(\mathfrak{E}\) entsprechen die Berührungspuncte \(H\) und \(H_{1}\) von \(K\) und \(E\), und \(HH_{1}\) ist allemal gemeinsamer Durchmesser der letzteren; dem gemeinsamen Durchmesser \(\mathfrak{AB}\) aller Kreise \(\mathfrak{K}\) entspricht der gemeinsame Durchmesser \(AB\) aller Ellipsen \(K\), und die diesen beiden Durchmessern beiderseits conjugirten Durchmesser fallen zusammen und sind zugleich die Durchmesser des Kreises \(P\). Dem besonderen Kreise \(\mathfrak{K}_{0}\) entspricht die besondere Ellipse \(K_{0}\), u. s. w.

Die Verhältnisszahl oder der Coëfficient \(q\) wird hierbei bestimmt durch
\[q = \operatorname{tang}\lambda^{2}.\]

Ist insbesondere der Winkel \(\lambda = 45^{0}\), so ist \(q = 1\), und dann wird \(E\) die mehrerwähnte besondere Ellipse, bei der \(\alpha = \beta\sqrt{2}\).

Anstatt der Kugel können auch andere Umdrehungsflächen zweiter Ordnung zu Hülfe genommen werden, nämlich die Sphäroïde und das zweitheilige Umdrehungs-Hyperboloïd. Dabei ist in gleicher Weise die feste Ebene \(p\) durch den Mittelpunct \(M\) der Fläche und senkrecht zu ihrer Drehaxe \(Z\) anzunehmen. Beim Hyperboloïd ist dann der umschriebene Cylinder \(T\) ein \Sp{hyperbolischer}, und sein Schnitt \(E\) mit der Ebene \(p\) ist eine Hyperbel, und ebenso werden alle Kegelschnitte \(K\) Hyperbeln, u. s. w.

Bei diesen Fällen wird die Grösse \(q\) durch den Winkel \(\lambda\) und durch die zwei verschiedenen Axen \(2\alpha\), \(2\beta\) der jedesmaligen Fläche bestimmt, nämlich es ist
\[q = \frac{\beta^{2}}{\alpha^{2}}\operatorname{tang}\lambda^{2},\]
wo \(2\alpha\) die ungleiche Axe ist, die in der Drehaxe \(Z\) liegt.

\ShortRule
\NFolio{S2}{404}\Head{\SecKey{II29-s2}§ 2.}
Die vorstehende Untersuchung führte auf ein System von Kreisen, welche einen Kegelschnitt doppelt berühren. Aber es kamen dabei einerseits nicht alle Kreise in Betracht, welche den Kegelschnitt doppelt berühren, und andererseits stellten sich nicht alle Arten Kegelschnitte ein. Dies giebt Anlass, diesen Gegenstand für sich etwas ausführlicher zu erörtern. Es bieten sich dabei noch einige nicht ganz uninteressante Eigenschaften und Sätze dar.

1. Ein gegebener Kegelschnitt \(K\) kann von zwei Systemen oder zwei Schaaren von Kreisen \(P\) und \(Q\) doppelt berührt werden, deren Mittelpuncte in den beiden Axen \(X\) und \(Y\) des Kegelschnittes liegen, und zwar ist jeder Punct in der einen oder der anderen Axe als Mittelpunct eines solchen Kreises anzusehen, der reell oder imaginär ist. Die Kreise \(P\), deren Mittelpuncte in der Hauptaxe \(X\) liegen, berühren den Kegelschnitt \(K\) von Innen und liegen ganz innerhalb desselben, wogegen die Kreise \(Q\), deren Mittelpuncte in der zweiten Axe \(Y\) liegen, denselben entweder von Aussen berühren, oder ihn umschliessen und von ihm von Innen berührt werden. Die erste Kreisschaar \(P\) besteht aus reellen und imaginären Kreisen, wogegen die Kreise \(Q\) der anderen Schaar sämmtlich reell sind. Die reellen Kreise \(P\) der ersten Schaar zerfallen in zwei Abtheilungen, wovon die einen mit \(K\) \Sp{reelle} und die anderen \Sp{imaginäre} Berührung haben, (was bereits im Vorhergehenden sich herausstellte). Bei den Kreisen \(Q\) hängt es von der Art des Kegelschnittes \(K\) ab, ob ihn dieselben alle reell berühren, oder ob sie, ebenso wie jene, in zwei Abtheilungen zerfallen, wovon die einen ihn reell und die anderen imaginär berühren.

Sei \(AA_{1} = 2\alpha\) die Hauptaxe, in \(X\), und \(BB_{1} = 2\beta\) die zweite Axe, in \(Y\), seien ferner \(F\) und \(F_{1}\) die Brennpuncte (in \(X\)) und \(FF_{1} = 2\gamma\); seien ferner \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\), \(\mathfrak{B}\) und \(\mathfrak{B}_{1}\) beziehlich die Krümmungsmittelpuncte der Axen-Scheitel \(A\) und \(A_{1}\), \(B\) und \(B_{1}\), und sei endlich \(M\) der Mittelpunct des Kegelschnittes \(K\), so lässt sich das Gesagte bei den verschiedenartigen Kegelschnitten, wie folgt, specieller angeben.

a. \Sp{Bei der Ellipse.} 1) Die Kreise \(P\) werden von der Ellipse umschlossen. Die Mittelpuncte der \Sp{reellen} Kreise \(P\) sind auf die Strecke \(FF_{1}\) beschränkt, und jeder derselben berührt die Ellipse reell oder imaginär, jenachdem sein Mittelpunct in der Strecke \(\mathfrak{AA}_{1}\), oder in einer der beiden Strecken \(\mathfrak{A}F\) oder \(\mathfrak{A}_{1}F_{1}\) liegt. Der Kreis \(P\) wird am grössten, ein \Sp{Maximum}, wenn er \(M\) zum Mittelpunct und \(BB_{1} = 2\beta\) zum Durchmesser hat; er wird um so kleiner, je weiter sein Mittelpunct von \(M\) absteht, bis er in den Grenzen \(F\) und \(F_{1}\) sich auf seinen Mittelpunct reducirt. 2) Die Kreise \(Q\) umschliessen die Ellipse und berühren sie reell oder imaginär, jenachdem der Mittelpunct in der Strecke \(\mathfrak{BB}_{1}\), oder auf der einen oder anderen Seite jenseits dieser Strecke liegt. Der Kreis \(Q\) wird ein \Sp{Minimum}, \NFolio{S2}{405}wenn er \(M\) zum Mittelpunct und \(AA_{1} = 2\alpha\) zum Durchmesser hat; er wird um so grösser, je weiter sein Mittelpunct von \(M\) absteht. --- In beiden Fällen findet der Uebergang von den reell zu den imaginär berührenden Kreisen bei den Krümmungskreisen in den Scheiteln der respectiven Axen \(AA_{1}\) und \(BB_{1}\) statt.

b. \Sp{Bei der Hyperbel.} 1) Die Kreise \(P\) werden von der Hyperbel umschlossen. Die Mittelpuncte der reellen Kreise \(P\) liegen zu beiden Seiten jenseits der Strecke \(FF_{1}\), von deren Endpuncten an bis in's Unendliche, und jeder Kreis \(P\) berührt die Hyperbel reell oder imaginär, jenachdem sein Mittelpunct jenseits der Strecke \(\mathfrak{AA}_{1}\), oder in einer der beiden Strecken \(\mathfrak{A}F\) oder \(\mathfrak{A}_{1}F_{1}\) liegt; in den Grenzpuncten \(F\) und \(F_{1}\) wird der Radius des Kreises gleich \(0\), etc. 2) Die Kreise \(Q\) berühren die Hyperbel von Aussen, jeder berührt beide Zweige derselben, und alle berühren \Sp{reell}, so dass jeder Punct der unbegrenzten Axe \(Y\) Mittelpunct eines die Hyperbel reell und doppelt berührenden Kreises \(Q\) ist. Der Kreis \(Q\) wird ein Minimum, wenn er \(M\) zum Mittelpunct und \(AA_{1} = 2\alpha\) zum Durchmesser hat; er wird um so grösser, je weiter sein Mittelpunct von \(M\) entfernt ist.

c. \Sp{Bei der Parabel.} 1) Die Kreise \(P\) werden von der Parabel umschlossen. Die Mittelpuncte der reellen Kreise \(P\) liegen von \(F\) an nach dem Innern der Parabel bis in's Unendliche, und jeder Kreis \(P\) berührt die Parabel reell oder imaginär, jenachdem sein Mittelpunct jenseits \(\mathfrak{A}\), oder in der Strecke \(F\mathfrak{A}\) liegt; bei \(F\) wird der Radius des Kreises gleich \(0\), etc. 2) Hier ist die zweite Axe \(Y\) unendlich entfernt; als ihr entsprechende Kreise \(Q\) kann man die gesammten Tangenten der Parabel ansehen.

\Sp{Bemerkung} I. Die Radien der Kreise \(P\) und \(Q\), welche nach deren Berührungspuncten mit dem Kegelschnitte \(K\) gezogen werden, sind zugleich die Normalen des letzteren. Somit sind umgekehrt die beiden Kreisschaaren durch die Normalen des Kegelschnittes \(K\) bestimmt, nämlich dieselben, bis an die Axen \(X\) und \(Y\) genommen, sind die Radien der respectiven Kreise. Man erhält aber, wie aus dem Obigen ersichtlich, hierdurch nicht die ganze Kreisschaar \(P\), sondern nur diejenige Abtheilung derselben, welche mit \(K\) \Sp{reelle} Berührung haben. Ebenso verhält es sich mit der zweiten Kreisschaar \(Q\) im Falle, wo \(K\) eine Ellipse ist.~---

II. Von den zwei Kreisschaaren \(P\) und \(Q\), die einen Kegelschnitt \(K\) doppelt berühren, will ich hier beiläufig folgenden Satz angeben:

„\Sp{Die gemeinschaftliche Secante \(SS\) irgend zweier Kreise aus der nämlichen Schaar und ihre Berührungssehnen \(CC\) und \(C_{1}C_{1}\) mit dem Kegelschnitte \(K\) sind parallel, und die erstere liegt immer in der Mitte zwischen den beiden letzteren.}“ (Dabei können die genannten drei Geraden reell oder ideell sein.) Oder:

\NFolio{S2}{406}„\Sp{Werden zwei gegebene Kreise \(N\) und \(N_{1}\) von irgend einem Kegelschnitte \(K\) doppelt berührt, aber beide gleichartig, so sind die beiden Berührungssehnen \(CC\) und \(C_{1}C_{1}\) immer mit der gemeinschaftlichen Secante \(SS\) der Kreise parallel und stehen gleichweit von ihr ab.}“ --- Die zwei äusseren, sowie die zwei inneren gemeinschaftlichen Tangenten der Kreise \(N\) und \(N_{1}\) sind als ein solcher Kegelschnitt \(K\) anzusehen; und für diesen besonderen Fall ist der Satz bekannt. --- Uebrigens findet der Satz auch etwas allgemeiner statt, was ich bei einer anderen Gelegenheit nachzuweisen mir vorbehalte.

III. Die Kreise \(Q\) der zweiten Schaar haben unter anderen folgende besondere Eigenschaft:

„\Sp{Zieht man aus den Brennpuncten \(F\) und \(F_{1}\) nach allen Tangenten des Kegelschnittes \(K\) Strahlen unter demselben beliebigen Winkel \(\varphi\), so liegen ihre Fusspuncte allemal in einem solchen Kreise \(Q\), so dass durch Aenderung des Winkels \(\varphi\) die ganze Schaar von Kreisen \(Q\) erhalten wird.}“ Oder umgekehrt: „\Sp{Bewegt sich ein beliebiger gegebener Winkel \(\varphi\) so, dass der eine Schenkel stets einen festen Kegelschnitt \(K\) berührt, während der andere beständig durch einen der beiden Brennpuncte \(F\) oder \(F_{1}\) desselben geht, so beschreibt sein Scheitel einen solchen Kreis \(Q\), welcher den Kegelschnitt doppelt berührt (reell oder imaginär) und seinen Mittelpunct in der zweiten Axe \(Y\) des letzteren hat.} --- Für den besonderen Fall, wo \(\varphi = 90^{0}\), ist der Satz allgemein bekannt; ebenso für den Fall, wo \(K\) insbesondere eine Parabel, aber \(\varphi\) beliebig ist, und wobei der Kreis \(Q\) unendlich gross, d. h. eine Gerade, eine Tangente der Parabel wird. --- Zur weiteren Entwickelung dieses Satzes und seines Zusammenhanges mit anderen Eigenschaften ist hier nicht der geeignete Ort.

2. Der Kürze halber wollen wir die obige Annahme (1): „dass \(X\) die erste oder die Hauptaxe des gegebenen Kegelschnittes \(K\) sei“, für einen Augenblick aufheben, und vielmehr es unbestimmt lassen, ob \(X\) die erste oder zweite Axe, und ob die ihr zugehörige Kreisschaar \(P\) die erste oder zweite sei, wobei dann in gleicher Weise unbestimmt bleibt, ob die in \(X\) liegende Axe \(AA_{1} = 2\alpha\), sowie die Brennpuncte \(F\) und \(F_{1}\) und deren Abstand \(FF_{1} = 2\gamma\) u. s. w. reell oder imaginär seien. Alsdann braucht man nur von einer Kreisschaar \(P\) zu sprechen und kann doch die übereinstimmenden Eigenschaften beider Schaaren zugleich beschreiben.

Einige schon im Früheren angedeutete Sätze (\Go{or-II29-s1}{§ 1}, \Go{or-II29-s2}{2}. Auflösung) lauten nun vollständiger, wie folgt:

„\Sp{Werden in einer Schaar von Kreisen \(P\), welche einen gegebenen Kegelschnitt \(K\) doppelt berühren, nach beliebiger Richtung \(R\) parallele Durchmesser \(GG_{1}\) gezogen, so liegen deren Endpuncte} \NFolio{S2}{407}\Sp{\(G\) und \(G_{1}\) in irgend einem anderen Kegelschnitte \(K_{1}\), welcher \(FF_{1}\) zum Durchmesser hat, der mit den Brennpuncten \(F\) und \(F_{1}\) zugleich reell oder imaginär ist. Der diesem Durchmesser \(FF_{1}\) conjugirte Durchmesser \(G^{0}G_{1}^{0}\) in \(K_{1}\) ist der Richtung \(R\) parallel, nämlich er ist zugleich der Durchmesser \(GG_{1}\) desjenigen Kreises \(P\), dessen Mittelpunct in \(M\) liegt, und somit ist er auch gleich der anderen Axe \(BB_{1} = 2\beta\) des gegebenen Kegelschnittes \(K\)} (1) \Sp{und mit derselben zugleich reell oder imaginär. Daher ist die Summe der Quadrate dieser conjugirten Durchmesser \(FF_{1}\) und \(G^{0}G_{1}^{0}\) von \(K_{1}\) gleich dem Quadrat der Axe \(AA_{1} = 2\alpha\) von \(K\).}“ Werden diese conjugirten Durchmesser von \(K_{1}\), als solche, durch \(2f\) und \(2g\) bezeichnet, so ist \(f = \gamma\) und \(g = \beta\), und da in \(K\)
\[\beta^{2}+\gamma^{2} = \alpha^{2},\]
so ist auch, wie behauptet,
\[g^{2}+f^{2} = \alpha^{2}.\]
Ferner: \Sp{Der Kegelschnitt \(K_{1}\) berührt den gegebenen \(K\) in denjenigen zwei Puncten \(H\) und \(H_{1}\), in welchen die Normalen auf \(K\) der Richtung \(R\) parallel sind, somit in den Endpuncten eines gemeinsamen Durchmessers \(HH_{1} = 2h\). Die diesem Durchmesser in beiden Kegelschnitten \(K\) und \(K_{1}\) conjugirten Durchmesser \(LL = 2l\) und \(L_{1}L_{1} = 2l_{1}\) fallen also auf einander, und die Differenz ihrer Quadrate ist gleich dem Quadrat der anderen Axe \(BB_{1}\) des gegebenen Kegelschnittes \(K\).} Denn in Rücksicht auf \(K_{1}\) ist \(h^{2}+l_{1}^{2} = g^{2}+f^{2} = \alpha^{2}\), und in Bezug auf \(K\) ist \(h^{2}+l^{2} = \alpha^{2}+\beta^{2}\), folglich ist
\[l^{2}-l_{1}^{2} = \beta^{2}.\]

Wird die Richtung \(R\) so viel wie möglich geändert, so entsteht eine Schaar von Kegelschnitten \(K_{1}\), oder abgekürzt \(S.K_{1}\), welche insgesammt folgende Eigenschaften haben:

„\Sp{Die \(S.K_{1}\) haben \(FF_{1}\) zum gemeinsamen Durchmesser und sind daher unter sich und mit \(K\) concentrisch. Die diesem Durchmesser conjugirten Durchmesser \(G^{0}G_{1}^{0}\) in der \(S.K_{1}\) sind zugleich die gesammten Durchmesser desjenigen Kreises \(P\), welcher \(M\) zum Mittelpunct hat, also alle gleich und auch gleich der anderen Axe \(BB_{1}\) des \(K\). Daher ist für alle \(K_{1}\) die Summe der Quadrate conjugirter Durchmesser constant, und zwar gleich dem Quadrat der fixirten Axe \(AA_{1}\) des \(K\) (denn es ist \(g^{2}+f^{2} = \alpha^{2}\)). Der über der Axe \(AA_{1} = 2\alpha\), als Durchmesser, beschriebene Kreis \(M\) hat daher die Eigenschaft, dass die aus irgend einem Puncte \(m\) seines Umfanges an je einen \(K_{1}\) gelegten Tangenten allemal einen rechten Winkel bilden. Die \(S.K_{1}\) haben den gegebenen Kegelschnitt \(K\) zur gemeinsamen Enveloppe, \NFolio{S2}{408}nämlich jeder von jenen berührt diesen in den Endpuncten eines ihnen gemeinsamen Durchmessers \(HH_{1}\), und zwar in denjenigen Puncten, in welchen die Normalen der zugehörigen Richtung \(R\) parallel sind. Die diesem Durchmesser \(HH_{1}\) in dem jedesmaligen \(K_{1}\) und in \(K\) conjugirten Durchmesser \(L_{1}L_{1} = 2l_{1}\) und \(LL = 2l\) fallen auf einander, und die Differenz ihrer Quadrate ist constant, nämlich gleich dem Quadrat der anderen Axe \(BB_{1} = 2\beta\) des \(K\) (oder \(l^{2}-l_{1}^{2} = \beta^{2}\), oben).}“ --- „\Sp{Legt man aus irgend einem Puncte \(p\) des gemeinsamen Durchmessers \(FF_{1}\) oder seiner Verlängerung an jeden \(K_{1}\) zwei Tangenten \(pg\) und \(pg_{1}\), so liegen die Berührungspuncte \(g\) und \(g_{1}\) sämmtlich in einem der Kreise \(P\), die Berührungssehnen \(gg_{1}\) sind Durchmesser desselben und schneiden sich somit in einem Punct.}“ --- „\Sp{Die \(S.K_{1}\) sind unter sich und im Allgemeinen auch mit \(K\) von gleicher Art, nur wenn \(K\) eine Ellipse und \(X\) ausdrücklich die zweite oder kleine Axe derselben ist, sind die \(S.K_{1}\) anderer Art, nämlich Hyperbeln.}“

Gemäss einer früheren Bemerkung (1, I) kann man den ersten Satz auch so aussprechen:

„\Sp{Werden die Normalen eines Kegelschnittes \(K\) bis an eine seiner Axen \(X\) gezogen und um die Puncte, in welchen sie diese treffen, so herumbewegt, bis sie irgend einer gegebenen Richtung \(R\) parallel sind, so liegen ihre Endpuncte allemal in irgend einem anderen Kegelschnitte \(K_{1}\), welcher jenen ersten in den Endpuncten eines ihnen gemeinsamen Durchmessers \(HH_{1}\) berührt, und welcher allemal den Abstand \(FF_{1}\) der in der Axe \(X\) liegenden Brennpuncte des \(K\) von einander zum Durchmesser hat.}“ U. s. w.

\SecKey{II29-s3}3. Aus dem Vorhergehenden ergeben sich durch Umkehrung folgende Sätze:

„\Sp{Zieht man in einem gegebenen Kegelschnitte \(K_{1}\) ein System paralleler Sehnen \(GG_{1}\) nach beliebiger Richtung \(R\), so liegen ihre Mitten \(P\) in einem Durchmesser \(FF_{1} = 2f\) desselben; und beschreibt man über den Sehnen, als Durchmesser, Kreise \(P\), so haben diese irgend einen bestimmten anderen Kegelschnitt \(K\) zur Enveloppe, und zwar berühren sie ihn doppelt, jeder in zwei Puncten \(C\). Eine Axe \(AA_{1} = 2\alpha\) des \(K\) fällt auf den Durchmesser \(FF_{1}\) und die ihr zugehörigen Brennpuncte fallen in dessen Endpuncte \(F\) und \(F_{1}\), so dass also \(FF_{1} = 2\gamma\) die doppelte Excentricität des \(K\) und dieser mit \(K_{1}\) concentrisch ist. Die andere Axe \(BB_{1} = 2\beta\) des \(K\) ist dem zum System der Sehnen \(GG_{1}\) gehörigen, und dem \(FF_{1}\) conjugirten Durchmesser \(G^{0}G_{1}^{0} = 2g\) des} \NFolio{S2}{409}\Sp{\(K_{1}\) gleich. Daher ist das Quadrat jener Axe \(AA_{1}\) des \(K\) gleich der Summe der Quadrate der conjugirten Durchmesser \(FF_{1}\) und \(G^{0}G_{1}^{0}\) des \(K_{1}\). Die aus einem Scheitel \(A\) der Axe \(AA_{1}\) an \(K_{1}\) gelegten Tangenten \(A\mathfrak{G}\) und \(A\mathfrak{G}_{1}\) bilden einen rechten Winkel, und die Berührungssehne \(\mathfrak{GG}_{1}\) gehört mit zum System von Sehnen \(GG_{1}\), sie ist der Durchmesser des Krümmungskreises, oder ihre Mitte ist der Krümmungsmittelpunct \(\mathfrak{A}\) des Kegelschnittes \(K\) in jenem Scheitel \(A\)} (\Go{or-II29-s1}{§ 1}, \Go{or-II29-s2}{2}. Auflösung). --- \Sp{Der Kegelschnitt \(K\) berührt den gegebenen \(K_{1}\) in den Endpuncten eines ihnen gemeinsamen Durchmessers \(HH_{1}\), und zwar in denjenigen Puncten \(H\) und \(H_{1}\), in welchen die Normalen des \(K_{1}\) der Richtung \(R\) und somit auch den Tangenten in \(F\) und \(F_{1}\) an \(K_{1}\) parallel sind. Daher sind die Brennpuncte \(F\) und \(F_{1}\) und die Berührungspuncte \(H\) und \(H_{1}\) des \(K\) zugleich auch die Berührungspuncte der Seiten eines dem \(K_{1}\) umschriebenen Rechtecks. Die dem Durchmesser \(HH_{1} = 2h\) beiderseitig conjugirten Durchmesser \(2l\) und \(2l_{1}\) fallen auf einander und es ist}
\[l^{2}-l_{1}^{2} = \beta^{2} = g^{2}.\text{“}\]

Wird die Richtung \(R\) so viel wie möglich geändert, so entsteht auf diese Weise bei demselben gegebenen Kegelschnitte \(K_{1}\) eine Schaar von Kegelschnitten \(K\), oder \(S.K\), welche folgende gemeinsame Eigenschaft haben:

„\Sp{Die \(S.K\) haben mit \(K_{1}\) denselben Mittelpunct \(M\). Alle \(K\) haben eine gleiche Axe \(AA_{1}\), deren Quadrat der Summe der Quadrate je zweier conjugirten Durchmesser des \(K_{1}\) gleich ist; daher sind sämmtliche Axen \(AA_{1}\) Durchmesser eines Kreises \(M\), welcher in Bezug auf \(K_{1}\) der Ort der Scheitel der ihm umschriebenen rechten Winkel ist. Die in den Axen \(AA_{1}\) liegenden Brennpuncte \(F\) und \(F_{1}\) der \(S.K\) sind zugleich die Endpuncte je eines Durchmessers \(FF_{1}\) des \(K_{1}\), und somit ist \(K_{1}\) ihr geometrischer Ort. Der genannte Kreis \(M\) ist ferner für jeden Kegelschnitt \(K\) der Ort der Fusspuncte der aus seinen Brennpuncten \(F\) und \(F_{1}\) auf seine Tangenten gefällten Perpendikel.}“ --- „\Sp{Die anderen Axen \(BB_{1}\) der \(S.K\) sind respective den einzelnen Durchmessern des \(K_{1}\) gleich, nämlich je dem, der dem Durchmesser \(FF_{1}\) conjugirt ist. Der Ort der Endpuncte dieser Axen \(BB_{1}\) ist eine Curve vierten Grades}\Fn{Die Gleichung der genannten Curve ist \[(x^{2}+y^{2})(a^{2}x^{2}+b^{2}y^{2}+a^{2}b^{2}) = (a^{2}+b^{2})(a^{2}x^{2}+b^{2}y^{2}),\] wobei \(a\), \(b\) die Halbaxen des gegebenen Kegelschnittes \(K_{1}\) sind.}.“ --- „\Sp{Jeder Kegelschnitt \(K\) berührt den gegebenen \(K_{1}\) in den Endpuncten eines ihnen gemeinsamen Durchmessers \(HH_{1}\), in welchen Endpuncten} \NFolio{S2}{410}\Sp{nämlich die Normalen der jedesmaligen Richtung \(R\) parallel sind; die beiden Brennpuncte \(F\) und \(F_{1}\) und die beiden Berührungspuncte \(H\) und \(H_{1}\) jedes \(K\) sind immer zugleich die Berührungspuncte der zwei Paar Gegenseiten eines dem \(K_{1}\) umschriebenen Rechtecks, und es giebt allemal einen zweiten \(K\), welcher verwechselt \(H\) und \(H_{1}\) zu Brennpuncten und \(F\) und \(F_{1}\) zu Berührungspuncten hat.}“ Und umgekehrt: „\Sp{Die zwei Paar Berührungspuncte der Gegenseiten eines jeden dem \(K_{1}\) umschriebenen Rechtecks entsprechen in diesem Sinne zweien Kegelschnitten \(K\).}“ --- „\Sp{Die gemeinsame Enveloppe aller \(K\) besteht aus zwei Theilen, aus dem gegebenen Kegelschnitte \(K_{1}\) und aus dem genannten Kreise \(M\); letzterer berührt jeden \(K\) in den Endpuncten \(A\) und \(A_{1}\) seiner Axe \(AA_{1}\).}“ --- „\Sp{Das dem \(K_{1}\) eingeschriebene Viereck, dessen Ecken in den Berührungspuncten eines umschriebenen Rechtecks liegen, wie \(FHF_{1}H_{1}\), ist ein Parallelogramm, seine Seiten sind den Diagonalen des Rechtecks parallel, und von den sich anliegenden Seiten desselben ist die Summe oder der Unterschied constant, und zwar gleich der Diagonale des Rechtecks, also \(FH+F_{1}H = AA_{1} = 2\alpha\). Die im vorstehenden Satze genannte besondere Sehne \(\mathfrak{GG}_{1}\), Durchmesser des Krümmungskreises \(P_{0}\) im Scheitel \(A\) jedes \(K\), berührt oder hat zur Enveloppe einen bestimmten Kegelschnitt \(M_{1}\), nämlich die Polarfigur des Kreises \(M\) in Bezug auf den gegebenen Kegelschnitt \(K_{1}\); dieser Kegelschnitt \(M_{1}\) hat ebenfalls \(M\) zum Mittelpunct. Der Ort der Mitten der Sehnen \(\mathfrak{GG}_{1}\) oder der Krümmungsmittelpuncte \(\mathfrak{A}\) aller \(K\) in ihren Axen-Scheiteln \(A\) (und \(A_{1}\)) ist eine Curve vierten Grades}\Fn{Die Gleichung dieser Curve ist \[(a^{2}+b^{2})(a^{2}y^{2}+b^{2}x^{2})^{2} = a^{4}b^{4}(y^{2}+x^{2}),\] wo \(a\) und \(b\) die Halbaxen des \(K_{1}\) sind.}\Sp{, die \(M\) zum Mittelpunct und zudem die Eigenschaft hat, dass je zwei Durchmesser derselben, \(\mathfrak{AA}_{1}\) und \(\mathfrak{A}^{0}\mathfrak{A}_{1}^{0}\), welche auf irgend zwei conjugirte Durchmesser \(FF_{1}\) und \(G^{0}G_{1}^{0}\) von \(K_{1}\) fallen, constante Summe oder constanten Unterschied haben, und zwar so, dass \(\mathfrak{AA}_{1} \pm \mathfrak{A}^{0}\mathfrak{A}_{1}^{0} = AA_{1} = 2\alpha\) ist, und dass ferner die Durchmesser \(\mathfrak{A}^{0}\mathfrak{A}_{1}^{0}\) der Curve einzeln den Durchmessern \(\mathfrak{GG}_{1}\) der genannten Krümmungskreise \(P_{0}\) gleich sind.}“ Denn auf je zwei conjugirte Durchmesser \(FF_{1}\) und \(G^{0}G_{1}^{0}\) des \(K_{1}\) (Taf. XX \Go{or-fig-II29.4}{Fig. 4}) fallen immer die Diagonalen \(AA_{1}\) und \(A^{0}A_{1}^{0}\) eines umschriebenen Rechtecks \(AA^{0}A_{1}A_{1}^{0}\), und auch umgekehrt, und dabei sind die Seiten des zugehörigen eingeschriebenen Parallelogramms \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\) (gleichbedeutend mit dem genannten \(FHF_{1}H_{1}\)) den Diagonalen des Rechtecks parallel, so dass \NFolio{S2}{411}\(\mathfrak{AA}_{1} = \mathfrak{GG}_{3}\) und \(\mathfrak{A}^{0}\mathfrak{A}_{1}^{0} = \mathfrak{GG}_{1}\), und somit \(\mathfrak{AA}_{1}+\mathfrak{A}^{0}\mathfrak{A}_{1}^{0} = \mathfrak{GG}_{3}+\mathfrak{GG}_{1} = AA_{1} = 2\alpha\) ist. Uebrigens ist auch nach früherem (\Go{or-II29-s1}{§ 1}, \Go{or-II29-s2}{2}. Auflös.) \(M\mathfrak{A} = \frac{f^{2}}{\alpha}\) und \(M\mathfrak{A}^{0} = \frac{g^{2}}{\alpha}\), und somit \(M\mathfrak{A}+M\mathfrak{A}^{0} = \frac{f^{2}+g^{2}}{\alpha} = \alpha\).

\Figs{\OneFig{II29.4}{4}}
Es folgt ferner:

„\Sp{Die Tangenten jedes Kegelschnittes \(K\) schneiden alle den Kreis \(M\); und umgekehrt: jede Sehne \(mn\) des Kreises \(M\), die den gegebenen Kegelschnitt \(K_{1}\) nicht schneidet, berührt irgend zwei bestimmte Kegelschnitte \(K\), und zwar sind diese dadurch bestimmt, dass die auf die Sehne, in deren Endpuncten \(m\) und \(n\), errichteten Perpendikel \(mm_{1}\) und \(nn_{1}\) den \(K_{1}\) in den zwei Paar Brennpuncten \(F\) und \(F_{1}\) derselben schneiden. Wenn insbesondere die Sehne \(mn\) den gegebenen Kegelschnitt \(K_{1}\) berührt, in einem Puncte \(H\), so berühren ihn auch die Perpendikel \(mm_{1}\) und \(nn_{1}\) in einem Punctenpaar \(F\) und \(F_{1}\), und alsdann fallen die zwei \(K\) in einen zusammen, welcher die Sehne \(mn\) und den \(K_{1}\) in jenem Puncte \(H\) zugleich berührt; etc.}“

„\Sp{Die \(S.K\) sind im Allgemeinen mit \(K_{1}\) von gleicher Art; wenn jedoch \(K_{1}\) eine Hyperbel ist, so können die \(S.K\) sowohl Ellipsen als Hyperbeln sein, sowie auch imaginär werden.}“ --- Ueberhaupt treten bei den angegebenen Eigenschaften verschiedene Modificationen ein, wenn der gegebene Kegelschnitt \(K_{1}\) eine Parabel oder eine besondere Hyperbel (gleichseitig, oder mit stumpfem Asymptotenwinkel) ist.

Aus der Bestimmungsart und aus den angegebenen Eigenschaften des dem \(K_{1}\) eingeschriebenen Parallelogramms \(FHF_{1}H_{1}\) (oder \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\), Taf. XX \Go{or-fig-II29.4}{Fig. 4}.) geht hervor, dass seine Winkel durch die respectiven Normalen (und Tangenten) des \(K_{1}\) gehälftet werden, so dass daher, im Falle \(K_{1}\) eine Ellipse ist, sein Umfang ein Maximum sein muss\Fn{S. meine Abhandl. im \emph{Journal de Mathém.} de Mr. \Name{Liouville}, tome VI, oder im \emph{Journal f. Mathem} Bd. 24 S. 151 von \Name{Crelle}. Cf. Bd. II \Go{or-f-S2-241}{S. 241} dieser Ausgabe.}, was den interessanten Satz giebt:

„\Sp{Unter allen einer gegebenen Ellipse \(K_{1}\) eingeschriebenen Vierecken hat dasjenige den grössten Umfang, dessen Ecken in den Berührungspuncten der Seiten eines der Ellipse umschriebenen Rechtecks liegen; es giebt unendlich viele solche Vierecke, nämlich jeder Punct der Ellipse ist Ecke eines solchen Vierecks, dessen Umfang ein Maximum ist; aber alle diese grössten Umfänge sind einander gleich, und zwar gleich der doppelten Diagonale des genannten Rechtecks, oder gleich der vierfachen Sehne, welche zwei Axen-Scheitel der Ellipse} \NFolio{S2}{412}\Sp{verbindet, also gleich \(4\sqrt{(a^{2}+b^{2})} = 4\alpha\). Alle diese Vierecke von grösstem Umfange, die sämmtlich Parallelogramme, sind zugleich einer bestimmten anderen Ellipse \(M_{1}\) umschrieben, deren Axen \(2a_{1}\), \(2b_{1}\) auf die gleichnamigen Axen \(2a\), \(2b\) der gegebenen Ellipse \(K_{1}\) fallen, und welche mit letzterer confocal ist. Nämlich zwischen den Axen beider Ellipsen finden folgende Grössen-Relationen statt:}
\[\frac{a_{1}}{b_{1}} = \frac{a^{2}}{b^{2}}; \tag{1}\]
\[a_{1}^{2}-b_{1}^{2} = a^{2}-b^{2}; \tag{2}\]
\Sp{und daraus}
\[a_{1} = \frac{a^{2}}{\sqrt{a^{2}+b^{2}}} \text{ und } b_{1} = \frac{b^{2}}{\sqrt{a^{2}+b^{2}}}; \tag{3}\]
\[a^{2} = a_{1}(a_{1}+b_{1}) \text{ und } b^{2} = b_{1}(a_{1}+b_{1}); \tag{4}\]
\[(a_{1}+b_{1})^{2} = a^{2}+b^{2} = \alpha^{2}; \tag{5}\]
\[a_{1}b_{1} = \frac{a^{2}b^{2}}{a^{2}+b^{2}}; \tag{6}\]
\[ab = (a_{1}+b_{1})\sqrt{(a_{1}b_{1})}; \text{ etc.“} \tag{7}\]

Hierbei will ich noch eines interessanten Umstandes erwähnen. Aus einem Satze nämlich, der zu meinen Untersuchungen über Maximum und Minimum gehört, lässt sich leicht darthun, dass die nämlichen genannten Vierecke (\(FHF_{1}H_{1}\) oder \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\)) in Bezug auf die zweite Ellipse \(M_{1}\) zugleich auch die Eigenschaft haben, dass sie unter allen ihr umschriebenen Vierecken den kleinsten Umfang haben, so dass man mit dem vorstehenden zugleich den folgenden Satz hat:

„\Sp{Unter allen einer gegebenen Ellipse \(M_{1}\) umschriebenen Vierecken hat dasjenige den kleinsten Umfang, bei welchem die Normalen in den Berührungspuncten seiner Seiten eine Raute (gleichseitiges Viereck) bilden. Es giebt unendlich viele solche Vierecke, deren Umfang ein Minimum ist, jede Tangente der Ellipse ist Seite eines derselben, aber der Umfang ist bei allen gleich, und zwar gleich der doppelten Summe der Axen der Ellipse, also \(= 4a_{1}+4b_{1}\). Alle diese Vierecke, Parallelogramme, sind zugleich einer bestimmten anderen Ellipse \(K_{1}\) eingeschrieben und haben unter allen ihr eingeschriebenen Vierecken den grössten Umfang; etc.}“

Für je zwei Ellipsen, deren gleichnamige Axen auf einander liegen und nach Grösse den obigen Gleichungen (1) und (2) genügen, finden also die angegebenen Eigenschaften statt, nämlich, dass sich unendlich viele Parallelogramme der einen einschreiben und zugleich der anderen umschreiben lassen, und dass der Umfang derselben constant ist, und dass dieser \NFolio{S2}{413}Umfang bei der ersten Ellipse ein Maximum, dagegen bei der anderen ein Minimum ist in Bezug auf alle anderen Vierecke, welche jener eingeschrieben und dieser umschrieben sind. Auf je zwei conjugirte Durchmesser der inneren Ellipse \(M_{1}\) fallen die Diagonalen \(FF_{1}\) und \(HH_{1}\) eines der genannten Parallelogramme, sie werden durch die äussere Ellipse \(K_{1}\) begrenzt.

Der Inhalt der verschiedenen Parallelogramme (\(FHF_{1}H_{1}\)) ist nicht constant, so wenig als der Inhalt der zugehörigen (der Ellipse \(K_{1}\) umschriebenen) Rechtecke, „\Sp{vielmehr ist jener ein Maximum oder ein Minimum, und dieser gleichzeitig umgekehrt ein Minimum oder ein Maximum, wenn die Seiten des Parallelogramms beziehlich den gleichen conjugirten Durchmessern oder den Axen der Ellipse \(K_{1}\) parallel sind, oder wenn die Diagonalen des Rechtecks auf jene Durchmesser oder auf diese Axen fallen.}“ Wird der Inhalt des Rechtecks durch \(R\) und der Inhalt des zugehörigen Parallelogramms durch \(P\) bezeichnet, so ist stets
\[R.P = 8a^{2}b^{2} = 8a_{1}b_{1}(a_{1}+b_{1})^{2},\]
also das Product der Inhalte constant. Werden ferner die Maxima der Inhalte \(R\) und \(P\) durch \(R_{m}\) und \(P_{m}\) und die Minima durch \(R_{n}\) und \(P_{n}\) bezeichnet, so hat man
\[\begin{gathered} \begin{aligned} R_{m} &= 2(a^{2}+b^{2}) = 2(a_{1}+b_{1})^{2}, & \text{ und } R_{n} &= 4ab = 4(a_{1}+b_{1})\sqrt{a_{1}b_{1}}; \\ P_{n} &= \frac{4a^{2}b^{2}}{a^{2}+b^{2}} = 4a_{1}b_{1}, & \text{ und } P_{m} &= 2ab = 2(a_{1}+b_{1})\sqrt{a_{1}b_{1}}; \end{aligned} \\ R_{m} \pm R_{n} = 2(a \pm b)^{2}; \\ P_{m} \pm P_{n} = 2(\sqrt{a_{1}} \pm \sqrt{b_{1}})^{2}\sqrt{a_{1}b_{1}}; \text{ etc.} \end{gathered}\]

Ueber die der Ellipse \(K_{1}\) umschriebenen Rechtecke \(AA^{0}A_{1}A_{1}^{0}\) und die zugehörigen eingeschriebenen Parallelogramme \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\) (oder \(FHF_{1}H_{1}\)) will ich hier noch folgende Eigenschaften angeben. Man bezeichne die Brennpuncte der Ellipse \(K_{1}\) durch \(B\) und \(B_{1}\) und setze \(BB_{1} = 2b\).

„\Sp{Die vier Ecken jedes der genannten Rechtecke liegen mit den beiden Brennpuncten \(B\) und \(B_{1}\) in einer gleichseitigen Hyperbel \(\mathfrak{H}\), welche mit der Ellipse \(K_{1}\) concentrisch ist, nämlich \(AA_{1}\), \(A^{0}A_{1}^{0}\), \(BB_{1}\) zu Durchmessern und \(M\) zum Mittelpuncte hat; und ebenso liegen die Ecken des Parallelogramms \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\) mit den Brennpuncten \(B\) und \(B_{1}\) in einer anderen gleichseitigen Hyperbel \(\mathfrak{H}_{1}\), welche mit \(\mathfrak{H}\) den Durchmesser \(BB_{1}\) gemein hat, und also mit ihr und mit \(K_{1}\) concentrisch ist. Die Hauptaxen \(2a\) und \(2a_{1}\) dieser beiden zusammengehörigen, gleichseitigen Hyperbeln \(\mathfrak{H}\) und \(\mathfrak{H}_{1}\) bilden einen constanten Winkel von 45 Grad, und zudem ist die Summe der} \NFolio{S2}{414}\Sp{Biquadrate dieser Axen constant, und zwar dem Biquadrate jenes Durchmessers \(BB_{1}\) oder \(2b\) gleich, oder}
\[a^{4}+a_{1}^{4} = b^{4}.\]
\Sp{Die auf diese Weise bestimmten zwei Schaaren gleichseitige Hyperbeln, \(S(\mathfrak{H})\) und \(S(\mathfrak{H}_{1})\), sind im Ganzen nur eine und dieselbe Schaar, \(S(\mathfrak{H},\mathfrak{H}_{1})\), und als solche einfach dadurch bestimmt, dass sie den reellen Durchmesser \(BB_{1}\) gemein haben. Ihre Tangenten in den Scheiteln ihrer Hauptaxen berühren sämmtlich diejenige \(\mathfrak{H}_{0}\) unter ihnen, welche die grösste Axe, nämlich den Durchmesser \(BB_{1}\) zur Hauptaxe hat. Daher liegen die Hauptscheitel der \(S(\mathfrak{H},\mathfrak{H}_{1})\) in einer \emph{Lemniscate}, welche \(BB_{1}\) zur Axe und \(M\) zum Mittelpuncte hat.}“ In dem Gesagten ist somit auch der Satz enthalten: „\Sp{Die Lemniscate hat die Eigenschaft, dass die Summe der Biquadrate je zweier Durchmesser derselben, welche einen Winkel von 45 Grad einschliessen, constant, und zwar dem Biquadrat ihrer Axe gleich ist.}“

Durch Umkehrung folgt:

„\Sp{Jede gleichseitige Hyperbel \(\mathfrak{H}\) (oder \(\mathfrak{H}_{1}\)), welche mit einer gegebenen Ellipse \(K_{1}\) concentrisch ist und durch deren Brennpuncte \(B\), \(B_{1}\) geht, schneidet dieselbe in den Ecken (\(\mathfrak{G}\), \(\mathfrak{G}_{1}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{3}\)) irgend eines ihr eingeschriebenen Parallelogramms, oder in den Berührungspuncten der Seiten eines ihr umschriebenen Rechtecks.}“ Oder:

„\Sp{Die Schaar gleichseitiger Hyperbeln \(\mathfrak{H}\), welche einen nach Grösse und Lage gegebenen Durchmesser \(BB_{1}\) gemein haben, besitzen die Eigenschaft, dass die Tangenten in ihren Hauptscheiteln sämmtlich eine und dieselbe und zwar diejenige \(\mathfrak{H}_{0}\) unter ihnen berühren, welche jenen Durchmesser zur Hauptaxe hat; dass ihre Hauptscheitel in einer Lemniscate liegen, welche denselben Durchmesser \(BB_{1}\) zur Axe hat, und dass auch ihre Brennpuncte in einer Lemniscate liegen, etc.}“ Und ferner: „\Sp{Jeder mit den Hyperbeln concentrische Kreis \(M\), dessen Durchmesser grösser als \(BB_{1}\) ist, schneidet jede derselben in den Ecken eines Rechtecks \(AA^{0}A_{1}A_{1}^{0}\), und alle diese Rechtecke sind einer und derselben Ellipse \(K_{1}\), welche die Endpuncte \(B\) und \(B_{1}\) jenes Durchmessers zu Brennpuncten hat, umschrieben und berühren sie in solchen 4 Puncten etc.}“ Oder: „\Sp{Jede Ellipse \(K_{1}\), welche die Endpuncte des Durchmessers \(BB_{1}\) zu Brennpuncten hat, schneidet jede Hyperbel \(\mathfrak{H}\) in den Ecken eines Parallelogramms, alle diese Parallelogramme haben gleichen Umfang und sind zugleich einer anderen \NFolio{S2}{415}Ellipse \(M_{1}\) umschrieben, welche mit jener concentrisch ist}; u. s. w.~---

\SecKey{II29-s4}4. Die obige Betrachtung der beiden Kreisschaaren \(P\) und \(Q\) (1. u. f.), welche einen gegebenen Kegelschnitt \(K\) doppelt berühren, ist übrigens nur ein besonderer Fall von der allgemeinen Betrachtung, wo der gegebene Kegelschnitt \(K\) von solchen beliebigen anderen Kegelschnitten \(P\) und \(Q\) berührt werden soll, welche durch zwei gegebene Puncte \(a\) und \(b\) gehen. Denn unter dieser Bedingung finden bekanntlich gleicherweise zwei Kegelschnitt-Schaaren \(P\) und \(Q\) statt, welche die Eigenschaft haben, dass ihre Berührungssehnen \(\mathfrak{PP}_{1}\) und \(\mathfrak{QQ}_{1}\) mit \(K\) beziehlich durch zwei feste Puncte \(p\) und \(q\) in der Geraden \(ab\) gehen. Diese Puncte \(p\) und \(q\) sind auch dadurch bestimmt, dass sie sowohl zu den gegebenen Puncten \(a\) und \(b\), als auch zu den Schnitten \(s\) und \(t\) der Geraden \(ab\) und des Kegelschnittes \(K\) zugeordnete harmonische Puncte sind. In jenem speciellen Falle nun, wo bloss verlangt wird, die Kegelschnitte \(P\) und \(Q\) sollen Kreise sein, werden durch diese Bedingung die Puncte \(a\) und \(b\) stillschweigend gesetzt, aber sie sind imaginär und liegen auf der unendlich entfernten Geraden \(ab\) der Ebene; dagegen bleiben die genannten festen Puncte \(p\) und \(q\) reell und liegen nach den Richtungen der Axen \(X\) und \(Y\)\Sic{167} des Kegelschnitts \(K\) auf der unendlich entfernten Geraden \(ab\), so dass die Berührungssehnen \(\mathfrak{PP}_{1}\) und \(\mathfrak{QQ}_{1}\) beziehlich diesen Axen parallel laufen.

\SecKey{II29-s5}5. Wollte man die obige Betrachtung in der Art umkehren, dass man zwei beliebige Kreise \(M\) und \(N\) als gegeben annähme und sodann die sämmtlichen Kegelschnitte \(K\) berücksichtigte, welche dieselben doppelt berühren, so würde man zu neuen Resultaten gelangen, deren Entwickelung hier zu weit führen würde. Aber auch diese Betrachtung wäre wiederum nur ein besonderer Fall von derjenigen, wo statt der gegebenen Kreise zwei beliebige Kegelschnitte \(M\) und \(N\) angenommen werden, und worüber ich das Nähere bei einer anderen Gelegenheit mitzutheilen mir vorbehalte. Hier will ich mich auf folgende, darauf bezügliche Angaben beschränken.

Die Aufgabe:

„\Sp{Einen Kegelschnitt \(K\) zu finden, welcher jeden von drei gegebenen Kegelschnitten \(M\), \(N\), \(O\) doppelt berührt,}“

\noindent ist im Allgemeinen mehr als bestimmt, und nur unter gewissen beschränkenden Bedingungen möglich. Diese Bedingungen lassen sich, wie folgt, näher angeben.

Ein Kegelschnitt hat unendlich viele Trippel zugeordnete harmonische Pole \(x\), \(y\), \(z\) und zugeordnete harmonische Gerade \(X\), \(Y\), \(Z\). Je zwei (in derselben Ebene liegende) Kegelschnitte haben ein solches Trippel zugeordnete harmonische Pole \(x\), \(y\), \(z\) und Gerade \(X\), \(Y\), \(Z\) gemein, und zwar sind jene die Ecken und diese die Seiten eines und desselben Dreiecks, oder sie haben drei Paar sich zugehörige Pole und Polaren \(x\) und \(X\), \(y\) \NFolio{S2}{416}und \(Y\), \(z\) und \(Z\) gemein (Abhäng. geom. Gestalten § 44 S. 165 u. 166)\Fn{Cf. Bd. I. \Go{or-f-S1-351}{S. 351} dieser Ausgabe.}. Ferner haben die zwei Kegelschnitte drei Paar gemeinschaftliche Secanten \(\mathfrak{x}\) und \(\mathfrak{x}_{1}\), \(\mathfrak{y}\) und \(\mathfrak{y}_{1}\), \(\mathfrak{z}\) und \(\mathfrak{z}_{1}\) (reell oder imaginär), welche sich beziehlich in jenen Polen \(x\), \(y\), \(z\) schneiden.

Nun seien \(a\) und \(A\) irgend eins der drei Paare von sich zugehörigen gemeinschaftlichen Polen und Polaren der gegebenen Kegelschnitte \(M\) und \(N\); ein eben solches Paar seien \(b\) und \(B\) von den Kegelschnitten \(M\) und \(O\), und ein gleiches Paar seien \(c\) und \(C\) von den Kegelschnitten \(N\) und \(O\); ferner seien \(\alpha\) und \(\alpha_{1}\), \(\beta\) und \(\beta_{1}\), \(\gamma\) und \(\gamma_{1}\) die in den Polen \(a\), \(b\), \(c\) sich schneidenden gemeinschaftlichen Secanten der respectiven Kegelschnitte \(M\) und \(N\), \(M\) und \(O\), \(N\) und \(O\); und endlich seien \(A_{1}\), \(B_{1}\), \(C_{1}\) die Seiten \(bc\), \(ac\), \(ab\) des Dreiecks \(abc\), so wie \(a_{1}\), \(b_{1}\), \(c_{1}\) die Ecken des Dreiseits \(ABC\), so sind die genannten Bedingungen folgende:

„\Sp{Die Dreiecke \(abc\) und \(ABC\) (oder \(a_{1}b_{1}c_{1}\)) müssen perspectivisch sein,} d. h. \Sp{die drei Geraden \(aa_{1}\), \(bb_{1}\), \(cc_{1}\) durch ihre entsprechenden Ecken müssen sich in einem Puncte treffen, oder, was gleichbedeutend ist, die drei Schnittpuncte ihrer entsprechenden Seiten (\(A\) und \(A_{1}\), \(B\) und \(B_{1}\), \(C\) und \(C_{1}\)) müssen in einer Geraden liegen; und ferner müssen die Seiten \(B_{1}\) und \(C_{1}\) zu den Secanten \(\alpha\) und \(\alpha_{1}\), sowie die Seiten \(A_{1}\) und \(C_{1}\) zu den Secanten \(\beta\) und \(\beta_{1}\), und ebenso die Seiten \(A_{1}\) und \(B_{1}\) zu den Secanten \(\gamma\) und \(\gamma_{1}\) harmonisch sein.}“

Finden sich diese Bedingungen erfüllt, so giebt es einen Kegelschnitt \(K\), welcher die drei gegebenen Kegelschnitte \(M\), \(N\) und \(O\) doppelt berührt, und zwar sind dann die Seiten \(A_{1}\), \(B_{1}\), \(C_{1}\) des Dreiecks \(abc\) zugleich seine Berührungssehnen mit den respectiven Kegelschnitten \(M\), \(N\), \(O\)\Sic{168}; auch sind \(a\) und \(A\), \(b\) und \(B\), \(c\) und \(C\) drei Paar sich entsprechende Pole und Polaren in Bezug auf den Kegelschnitt \(K\), und dieser ist durch dieselben bestimmt. Und umgekehrt: wenn ein Kegelschnitt \(K\) irgend drei andere Kegelschnitte \(M\), \(N\), \(O\) doppelt berührt, so finden die genannten Eigenschaften statt. --- Lässt man jeden der drei Kegelschnitte \(M\), \(N\), \(O\) entweder 1) in zwei Puncte oder 2) in zwei Gerade übergehen, so resultiren aus den angegebenen Bedingungen die bekannten \Name{Pascal}'schen und \Name{Brianchon}'schen Sätze über das einem Kegelschnitte \(K\) eingeschriebene oder umschriebene Sechseck. Ferner erhält man andere specielle Sätze, wenn von den drei Kegelschnitten \(M\), \(N\), \(O\) entweder 3) zwei in zwei Paar Puncte und der dritte in ein Paar Gerade, oder 4) einer in zwei Puncte und jeder der beiden übrigen in zwei Gerade übergeht.

\SecKey{II29-s6}6. In Rücksicht auf bloss einfache Berührung der Kegelschnitte unter einander ist meines Wissens bis jetzt noch wenig geschehen. In älterer \NFolio{S2}{417}und selbst bis in die neueste Zeit hat man sich fast ausschliesslich nur mit dem sehr beschränkten Falle, mit dem Berührungsproblem bei Kreisen beschäftigt, aber nicht mit den entsprechenden Aufgaben bei den allgemeinen Kegelschnitten. Die letzteren sind aber auch in der That ungleich schwieriger. Um dies zu zeigen, wird es genügen, hier nur die folgende Hauptaufgabe hervorzuheben, nämlich:

„\Sp{Einen Kegelschnitt \(K\) zu finden, welcher irgend fünf gegebene Kegelschnitte berührt.}“

Beschränkt man sich darauf, nur die Anzahl der fraglichen Kegelschnitte \(K\), nicht diese selbst zu finden, so lässt sich schon an gewissen speciellen Fällen ermessen, dass dieselbe bedeutend grösser sein muss, als bei dem Problem über die Kreise, wo bekanntlich drei gegebene Kreise von 8 verschiedenen anderen Kreisen berührt werden können. Denn z. B. schon für den Fall, wo jeder der fünf gegebenen Kegelschnitte aus zwei Geraden besteht, giebt es 32 Kegelschnitte \(K\), welche der Aufgabe genügen; und eben so viele giebt es, wenn jeder der gegebenen Kegelschnitte aus zwei Puncten besteht. Und wenn ferner von den fünf gegebenen Kegelschnitten drei aus drei Paar Geraden und zwei aus zwei Paar Puncten bestehen, so finden schon 128 Auflösungen statt; und eben so viele finden statt, wenn zwei der gegebenen Kegelschnitte aus zwei Paar Geraden und die drei übrigen aus drei Paar Puncten bestehen. Diese respectiven 32 und 128 Kegelschnitte \(K\) sind übrigens auch selbst leicht zu finden, und zwar auf elementarem Wege, wie aus meinem kleinen Buche\Fn{Die geom. Constructionen ausgeführt mittelst der geraden Linie und eines festen Kreises. § 20, S. 97 u. 99. Berlin 1833, bei F. Dümmler. Cf. Bd. I S. 514 u. 515 dieser Ausgabe.} zu ersehen ist. Hiernach wird man um so mehr eine hohe Zahl von Lösungen zu gewärtigen haben, wenn die gegebenen fünf Kegelschnitte beliebig sind\Fn{Selbst bei den genannten besonderen Fällen lässt sich schon eine weit grössere Zahl von Lösungen nachweisen als die angegebene, wenn bemerkt wird, dass ein Kegelschnitt \(K\) einen anderen, welcher 1) aus zwei Geraden oder 2) aus zwei Puncten besteht, schon berührt, wenn er nur 1) durch den Schnittpunct der Geraden geht, oder 2) die durch die Puncte gezogene Gerade berührt.}.

Durch eine gewisse geometrische Betrachtung glaube ich nun gefunden zu haben:

„\Sp{Dass fünf beliebige gegebene Kegelschnitte im Allgemeinen (und höchstens) von 7776 anderen Kegelschnitten \(K\) berührt werden.}“

Mein Verfahren erhebt sich stufenweise bis zur vorgelegten Aufgabe. Nämlich zuerst stelle ich die Frage:

„\Sp{Wie viele Kegelschnitte \(K\) giebt es, welche durch vier gegebene Puncte gehen und einen gegebenen Kegelschnitt berühren?}“

\NFolio{S2}{418}Hier ist leicht zu beweisen, dass es im Allgemeinen 6 solche Kegelschnitte \(K\) giebt. Sodann ist die zweite Frage:

„\Sp{Wie viele Kegelschnitte \(K\) können durch drei gegebene Puncte gehen und zwei gegebene Kegelschnitte berühren?}“

Hier stellt sich heraus, dass es \(6.6 = 36\) solche Kegelschnitte giebt. Und wird auf diese Weise fortgefahren, so gelangt man zuletzt zu \(6^{5} = 7776\) Kegelschnitten \(K\), welche der obigen Aufgabe entsprechen.

\Head{\HeadMark{II29-h4964}{Bemerkung}Bemerkung.}
\SecKey{II29-s7}7. In Bezug auf den obigen Satz über die der Ellipse eingeschriebenen oder umschriebenen Vierecke von beziehlich \Sp{grösstem} oder \Sp{kleinstem} Umfange ist zu bemerken, dass derselbe nur ein einzelner Fall eines umfassenderen Satzes ist, welchen ich hier nebst noch einigen anderen Sätzen mittheilen will, die sämmtlich aus meinen anderweitigen Untersuchungen über Maximum und Minimum entnommen sind.

„\Sp{Einer gegebenen Ellipse lassen sich unendlich viele solche convexe \(n\)-Ecke einschreiben, deren Umfang ein Maximum ist, nämlich jeder Punct der Ellipse ist Ecke eines solchen \(n\)-Ecks. Alle diese \(n\)-Ecke sind zugleich einer bestimmten anderen Ellipse umschrieben, und in Rücksicht auf alle anderen derselben umschriebenen convexen \(n\)-Ecke ist ihr Umfang ein Minimum.}“ Oder auch umgekehrt:

„\Sp{Einer gegebenen Ellipse lassen sich unendlich viele solche convexe \(n\)-Ecke umschreiben, deren Umfang ein Minimum ist, nämlich jede Tangente der Ellipse ist Seite eines solchen \(n\)-Ecks; und alle diese \(n\)-Ecke sind zugleich einer bestimmten anderen Ellipse eingeschrieben und haben unter allen ihr eingeschriebenen convexen \(n\)-Ecken den grössten Umfang, und zwar haben alle denselben Umfang.}“

Dieser Satz gilt nicht allein für die gewöhnlichen \(n\)-Ecke von nur einem Umlaufe, sondern ebenso für diejenigen von \(2,\penalty300  3,\penalty300  4,\penalty300  \ldots u\) Umläufen, welche, trotzdem ihre Seiten einander durchkreuzen, dennoch convex sein können (so z. B. bilden die 5 Diagonalen eines regelmässigen Fünfecks ein convexes Fünfeck von zwei Umläufen). Nämlich etwas allgemeiner gefasst hat man statt des vorstehenden Satzes den folgenden:

„\Sp{Von irgend einem Puncte \(A\) eines gegebenen Kegelschnittes \(K\) gehe ein Lichtstrahl unter beliebigem Winkel \(\alpha\) aus und treffe den Kegelschnitt in einem zweiten Puncte \(B\), werde hier von demselben reflectirt, oder (falls der reflectirte Strahl den Kegelschnitt nicht trifft) so gebrochen, dass der gebrochene Strahl gerade die entgegengesetzte Richtung des reflectirten hat, ebenso geschehe es in allen folgenden Puncten \(C\), \(D\), \(E\), \(\ldots\),} \NFolio{S2}{419}\Sp{in welchen der Lichtstrahl den Kegelschnitt trifft, so berührt der Lichtstrahl fortwährend einen bestimmten anderen Kegelschnitt \(K_{1}\); und lässt man sodann ferner von einem beliebigen anderen Puncte \(A_{1}\) des ersten Kegelschnittes \(K\) einen neuen Lichtstrahl \(A_{1}B_{1}\) so ausgehen, dass er den zweiten Kegelschnitt \(K_{1}\) berührt, dann aber von dem ersten, ebenso wie der erste Lichtstrahl, wiederholt reflectirt oder gebrochen wird, so berührt er gleicherweise auch fortwährend den nämlichen zweiten Kegelschnitt \(K_{1}\).}“

Bei diesem Satze findet je einer von zwei verschiedenen Fällen statt, nämlich der Lichtstrahl kehrt entweder

\(a\)) nach einer bestimmten Anzahl, \(u\), von Umläufen in den Anfangspunct \(A\) zurück, oder

\(b\)) er kehrt nie (oder nur nach unendlich vielen Umläufen) dahin zurück.

Im ersten Falle (\(a\)) durchläuft der Lichtstrahl die Seiten eines geschlossenen Vielecks \(N\), etwa von \(n\) Seiten und \(u\) Umläufen, welches dem Kegelschnitte \(K\) eingeschrieben und zugleich dem Kegelschnitte \(K_{1}\) umschrieben ist; und dabei kehrt der Lichtstrahl unter gleichem Winkel \(\alpha\) nach dem Anfangspuncte \(A\) zurück, wie er von da ausgegangen ist, so dass er bei fortgesetzter Bewegung das nämliche \(n\)-Eck \(N\) wiederholt beschreibt. Und in diesem Falle beschreibt dann ferner auch jener genannte zweite Lichtstrahl \(A_{1}B_{1}\), der von einem beliebigen anderen Anfangspuncte \(A_{1}\) ausgeht, allemal ebenfalls ein geschlossenes, mit dem vorigen gleichnamiges Polygon \(N_{1}\), d. h. von gleicher Seitenzahl \(n\) und gleicher Umlaufszahl \(u\).

Ist nun der erste Kegelschnitt \(K\) eine \Sp{Ellipse}, und soll das Polygon \(N\) \Sp{convex} sein, so ist dann auch der zweite Kegelschnitt \(K_{1}\) eine Ellipse, und alsdann haben die verschiedenen \(n\)-Ecke \(N\), \(N_{1}\), \(\ldots\) die oben genannte Eigenschaft, \Sp{dass sie unter allen der Ellipse \(K\) eingeschriebenen oder der Ellipse \(K_{1}\) umschriebenen gleichartigen \(n\)-Ecken beziehlich den grössten oder kleinsten Umfang haben, und dass sie unter sich gleichen Umfang haben.}

Der Leitstrahl aus einem Brennpunct der Ellipse \(K\) nach jeder Ecke des \(n\)-Ecks \(N\) (oder \(N_{1}\), \(\ldots\)) theilt den zugehörigen Polygonwinkel in irgend zwei Theile \(x\) und \(y\); wird die Summe der Cosinusse aller dieser Winkeltheile \(x\), \(y\) mit der halben grossen Axe der Ellipse \(K\) multiplicirt, so erhält man den Umfang \(U\) des \(n\)-Ecks; oder in Zeichen
\[U = a\Sigma(\cos x+\cos y) = 2a\Sigma[\cos\frac{1}{2}(x+y)\cos\frac{1}{2}(x-y)].\]

In der oben citirten (3. Note) Abhandlung über Maximum und Minimum finden sich die Bedingungen angegeben, unter denen der Umfang eines geradlinigen Polygons \(N\), welches einem beliebigen Curven-Polygon \NFolio{S2}{420}\(P\) oder einer einzelnen Curve \(P\) oder einem anderen gleichnamigen geradlinigen Polygon \(P\) \Sp{eingeschrieben} ist, ein Minimum oder ein Maximum wird. Den dortigen Sätzen sind die nachfolgenden zur Seite zu stellen.

\(\alpha\). „\Sp{Unter allen einem gegebenen (geradlinigen) \(n\)-Eck \(N\) \emph{umschriebenen} \(n\)-Ecken kann der Umfang nur bei demjenigen, \(N_{1}\), ein Minimum sein, welches die Eigenschaft hat, dass in Betracht jeder Seite desselben das aus der in ihr liegenden Ecke des \(n\)-Ecks \(N\) auf sie errichtete Perpendikel mit den beiden Strahlen, welche die an dieser Seite liegenden Aussenwinkel des \(n\)-Ecks \(N_{1}\) hälften, in einem Puncte zusammentrifft.}

Mag auch die Construction des \(n\)-Ecks \(N_{1}\) schwierig sein, so ist dagegen, wenn umgekehrt dasselbe als gegeben angenommen wird, alsdann dasjenige \(n\)-Eck \(N\), welchem es mit kleinstem Umfange umschrieben ist, sehr leicht zu construiren, wie aus dem Satze selbst erhellt.

\(\beta\). „\Sp{Unter allen einem gegebenen Curven-Polygon \(P\) oder einer einzelnen gegebenen Curve \(P\) umschriebenen geradlinigen Polygonen \(P_{1}\) von gleicher Seitenzahl kann nur bei demjenigen der Umfang ein Minimum sein, welches die Eigenschaft hat, dass in Betracht jeder Seite desselben die Normale in ihrem Berührungspuncte mit den beiden Geraden, welche die der Seite anliegenden Aussenwinkel des Polygons \(P_{1}\) hälften, in irgend einem Puncte zusammentrifft.}“

Diese beiden Sätze (\(\alpha\). und \(\beta\).) finden übrigens auf analoge Weise auch für die sphärischen Figuren statt.

Für den speciellen Fall, wo das umzuschreibende Polygon \(P_{1}\) nur ein Dreieck sein soll, hat die angegebene Bedingung (\(\beta\).) zur Folge: „\Sp{dass die drei Normalen in den Berührungspuncten der Seiten des Dreiecks sich in einem und demselben Puncte treffen.}“ Und in Rücksicht des ersten Satzes (\(\alpha\).) folgt ebenso: „\Sp{dass die in den Ecken des Dreiecks \(N\) auf die Seiten des Dreiecks \(N_{1}\) errichteten drei Normalen in einem Puncte zusammentreffen.}“

\selectlanguage{german}\frenchspacing
\UnitStart{II30}{No. 30}{30. Das grösste Product der Theile (1850)}
\Source{\emph{J.~reine angew. Math.} 40 (1850), p.~208}
\PaperTitle{\NFolio{S2}{423}Ueber das grösste Product der Theile oder Summanden jeder Zahl.}
Wird eine gegebene Zahl \(a\) in zwei beliebige Theile zerlegt, so ist bekanntlich das Product der Theile am grössten, wenn dieselben gleich sind. Ebenso verhält es sich, wenn die Zahl \(a\) in \(3,\penalty300  4,\penalty300  5,\penalty300  \ldots n\) Theile zerlegt wird. Da aber die hierbei entstehenden grössten Producte unter sich verschieden sind, so entsteht die Frage: „\Sp{in wieviele gleiche Theile, oder in was für Theile die Zahl \(a\) zerlegt werden müsse, damit das Product derselben am allergrössten, ein Maximum Maximorum, werde?}“

Man findet leicht, dass jeder Theil gleich \(e\), d. h. gleich der Grundzahl der natürlichen Logarithmen, und somit die Anzahl der Theile gleich \(\frac{a}{e}\) sein muss, so dass also das verlangte grösste Product
\[= e^{\frac{a}{e}}\]
ist. Oder da \(\sqrt[e]{e} = 1,4446\ldots\), so ist das grösste Product der Summanden jeder Zahl \(a\)
\[= (1,4446\ldots)^{a}.\]

Wenn also \(xe = yz = a\), so ist immer
\[e^{x} > z^{y}.\]

Für \(a = 1\) wird \(x = \frac{1}{e}\), und da man dabei auch \(y = \frac{1}{z}\) annehmen kann, so hat man
\[\sqrt[e]{e} > \sqrt[z]{z}, \text{ oder } e^{z} > z^{e},\]
d. h. „\Sp{Wird jede Zahl durch sich selbst radicirt, so gewährt die Zahl \(e\) die allergrösste Wurzel;}“ oder: „\Sp{Die Zahl \(e\) hat die Eigenschaft, \NFolio{S2}{424}dass sie, mit jeder anderen Zahl \(z\) gegenseitig potenzirt, allemal die grössere Potenz giebt.}“

Verlangt man zwei Zahlen \(b\) und \(c\), für welche
\[\sqrt[b]{b} = \sqrt[c]{c}, \text{ oder } b^{c} = c^{b}\]
sein soll, so ist die eine, etwa \(b\), kleiner und die andere \(c\) grösser als \(e\); nämlich \(b\) hat den Spielraum von \(e\) bis \(1\), während \(c\) von \(e\) bis \(\infty\) wächst. Es giebt nur einen Fall, wo \(b\) und \(c\) ganze Zahlen sind, nämlich 2 und 4. Wenn \(d > c > e\), so ist immer
\[\sqrt[c]{c} > \sqrt[d]{d}, \text{ oder } c^{d} > d^{c}.\]

Berlin, im März 1850.

\selectlanguage{german}\frenchspacing
\UnitStart{II31a}{No. 31a}{31a. Lehrsätze (1852) (1852)}
\Source{\emph{J.~reine angew. Math.} 44 (1852), pp.~275--276}
\PaperTitle{\NFolio{S2}{427}Lehrsätze.}
\SecKey{II31a-s1}1. \(a\)) „\Sp{Werden einem vollständigen Vierseit irgend zwei Kegelschnitte eingeschrieben, so liegen die acht Puncte, in welchen sie die Seiten berühren, allemal in irgend einem dritten Kegelschnitte.}“

Und umgekehrt:

\(b\)) „\Sp{Legt man durch die vier Berührungspuncte eines dem Vierseit eingeschriebenen Kegelschnittes einen beliebigen anderen Kegelschnitt, so schneidet dieser die Seiten in vier solchen neuen Puncten, in welchen dieselben allemal von irgend einem dritten Kegelschnitte berührt werden können.}“

Ferner:

\(c\)) „\Sp{Die gegenseitigen vier Schnittpuncte je zweier demselben Vierseit eingeschriebenen Kegelschnitte liegen mit jedem der drei Paar Gegen-Ecken des Vierseits zusammen in einem Kegelschnitte.}“

Und ferner:

\(d\)) „\Sp{Von den acht Berührungspuncten je zweier demselben Vierseit eingeschriebenen Kegelschnitte liegen zwölf mal vier mit irgend zwei der vier gegenseitigen Schnitte der letzteren zusammen in einem neuen Kegelschnitte. Die dadurch bestimmten neuen zwölf Kegelschnitte ordnen sich in sechs Paare, welche einander doppelt berühren; nämlich durch je zwei der genannten vier Schnitte gehen zwei neue Kegelschnitte, die sich in denselben berühren.}“

Analoge Eigenschaften finden in Rücksicht des vollständigen Vierecks statt.

\SecKey{II31a-s2}2. „\Sp{Beim vollständigen Viereck im Kreise haben die Rechtecke unter den drei Paar Perpendikeln, welche aus irgend einem Puncte des Kreises auf die drei Paar Gegenseiten des Vierecks gefällt werden, jedesmal gleichen Inhalt.}“

\SecKey{II31a-s3}3. \(a\)) „\Sp{Werden einem Dreiseit \(ABC\) irgend vier Kegelschnitte eingeschrieben, so haben je zwei derselben (ausser} \NFolio{S2}{428}\Sp{den drei Seiten des Dreiseits) noch eine vierte gemeinschaftliche Tangente \(T\), was zusammen sechs \(T\) giebt; diese sechs \(T\) schneiden jede der drei Seiten \(A\), \(B\) und \(C\) in sechs solchen Puncten, welche Involution bilden.}“ (Nämlich die Tangente je zweier Kegelschnitte und die Tangente der jedesmaligen beiden anderen geben je ein Paar conjugirter Puncte.)

\(b\)) „\Sp{Wenn irgend vier Kegelschnitte einen Brennpunct und eine Tangente \(A\) gemein haben, so haben sie;\Sic{169} zu zwei und zwei, noch sechs Tangenten \(T\) gemein, welche jene Tangente \(A\) in sechs Involutionspuncten schneiden.}“

\(c\)) „\Sp{Haben vier Parabeln den Brennpunct gemein, so haben je zwei derselben nur eine gemeinschaftliche Tangente \(T\) (ausser der unendlich entfernten), was zusammen sechs \(T\) giebt. Die aus irgend einem Puncte \(p\) auf diese sechs \(T\) gefällten Perpendikel (sowie auch die durch \(p\) den sechs \(T\) parallel gezogenen Geraden) bilden jedesmal Involution.}“

\SecKey{II31a-s4}4. \(a\)) „\Sp{Sind in einer Ebene eine Parabel \(P^{2}\) und irgend ein System confocaler Kegelschnitte \(C^{2}\) in fester Lage gegeben, so hat die \(P^{2}\) mit jedem \(C^{2}\) vier Tangenten gemein, von welchen \(P^{2}\) in je vier Puncten \(a\), \(b\), \(c\) und \(d\) berührt wird. Das Product der aus dem Brennpunct der Parabel nach den je vier Berührungspuncten gezogenen Leitstrahlen ist constant, also}
\[fa.fb.fc.fd = \text{ constant.“}\]

Wird die Parabel von den aus den gemeinschaftlichen Brennpuncten der Kegelschnitte \(C^{2}\) an sie gezogenen zwei Paar Tangenten in den Puncten \(a_{1}\), \(b_{1}\), \(c_{1}\) und \(d_{1}\) berührt, so hat insbesondere anch\Sic{170} das Product
\[fa_{1}.fb_{1}.fc_{1}.fd_{1}\]
denselben constanten Werth.

\(b\)) „\Sp{Wird die Parabel in derselben Ebene um ihren festbleibenden Brennpunct \(f\) beliebig herumbewegt, wobei sich die durch jeden Kegelschnitt \(C^{2}\) bedingten vier Berührungspuncte \(a\), \(b\), \(c\), \(d\) ändern, so behält das Product}
\[fa.fb.fc.fd\]
\Sp{für alle Kegelschnitte \(C^{2}\) denselben constanten Werth.}“

Und ferner:

\(c\)) „\Sp{Für jede beliebige andere Parabel, welche nur denselben Brennpunct \(f\) hat, behält das genannte Product den nämlichen constanten Werth.}“

\(d\)) „\Sp{Die angegebenen Eigenschaften (\(a\), \(b\), \(c\)) bleiben in analoger Weise bestehen, wenn an die Stelle der confocalen Kegelschnitte \(C^{2}\) ein System concentrischer Kreise tritt.}“

Berlin, im Mai 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II31b}{No. 31b}{31b. Lehrsätze (1853) (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~177--180}
\PaperTitle{\NFolio{S2}{431}Lehrsätze.}
\SecKey{II31b-s1}1. „\Sp{Zieht man aus den Ecken \(a\), \(b\), \(c\) eines gegebenen Dreiecks durch einen in seiner Ebene liegenden unbestimmten Punct \(p\) Strahlen, welche die Gegenseiten beziehlich in den Puncten \(a_{1}\), \(b_{1}\), \(c_{1}\) treffen, und verlangt, es soll das Product}
\[ap.bp.cp = pa_{1}.pb_{1}.pc_{1}\]
\Sp{sein, so ist der Ort des Punctes \(p\) diejenige dem Dreieck \(abc\) umschriebene Ellipse, welche den Schwerpunct desselben zum Mittelpunct hat.}“

Ist also insbesondere das Dreieck gleichseitig, so ist der Ort von \(p\) der umschriebene Kreis.

\SecKey{II31b-s2}2. „\Sp{Werden durch irgend einen Punct \(p\) in der Ebene eines gegebenen Dreiseits \(ABC\) diejenigen drei Geraden \(rr_{1}\), \(ss_{1}\), \(tt_{1}\) gezogen, welche beziehlich von den Seiten \(A\) und \(B\), \(B\) und \(C\), \(C\) und \(A\) begrenzt und durch den Punct \(p\) gehälftet werden, so liegen ihre drei Paar Endpuncte \(r\), \(r_{1}\); \(s\), \(s_{1}\); \(t\), \(t_{1}\) allemal in irgend einem Kegelschnitte \(C^{2}\), welcher nothwendigerweise den Punct \(p\) zum Mittelpunct hat. Und zieht man ferner aus demselben Puncte \(p\) Strahlen \(\alpha\), \(\beta\), \(\gamma\) nach den Ecken \(a\), \(b\) \(c\) des Dreiseits und construirt in jeder Ecke zu den zwei anliegenden Seiten und dem jedesmaligen Strahle den vierten, dem letzteren zugeordneten, harmonischen Strahl, beziehlich \(\alpha_{1}\), \(\beta_{1}\) und \(\gamma_{1}\), so werden diese drei neuen Strahlen in den respectiven Ecken des Dreiecks allemal von einem solchen Kegelschnitte \(C_{1}^{2}\) berührt, welcher jenem Kegelschnitte \(C^{2}\) ähnlich ist und mit ihm ähnlich liegt, so dass die sich entsprechenden Axen beider Kegelschnitte parallel sind,, ebenso ihre Asymptoten, falls sie Hyperbeln sind.}“ --- „\Sp{Umgekehrt ist durch jeden dem Dreieck \(abc\) umschriebenen Kegelschnitt \(C_{1}^{2}\) der Punct \(p\),} \NFolio{S2}{432}\Sp{sowie der ihm zugehörige Kegelschnitt \(C^{2}\) bestimmt. Somit giebt es nur einen Pol \(p\), für welchen der zugehörige Kegelschnitt \(C^{2}\) ein Kreis wird, oder bei welchem die drei Geraden \(rr_{1}\), \(ss_{1}\), \(tt_{1}\) einander gleich werden; derselbe wird durch den dem Dreieck \(abc\) umschriebenen Kreis bestimmt.}“ Ferner:

„\Sp{Sollen die Kegelschnitte \(C^{2}\) und \(C_{1}^{2}\) insbesondere gleichseitige Hyperbeln sein, so ist der Ort des Poles \(p\) eine bestimmte Gerade \(H\); nämlich sind \(a_{1}\), \(b_{1}\), \(c_{1}\) die Fusspuncte der aus den Ecken \(a\), \(b\), \(c\) auf die Gegenseiten \(A\), \(B\), \(C\) gefällten Perpendikel, so liegen die drei Schnitte der Geraden \(a_{1}b_{1}\) und \(C\), \(a_{1}c_{1}\) und \(B\), \(b_{1}c_{1}\) und \(A\) in einer Geraden --- und diese ist die genannte Gerade \(H\).}“ Und

„\Sp{Soll insbesondere \(C_{1}^{2}\) eine Parabel sein, so zerfällt \(C^{2}\) in zwei Gerade, etwa \(rst\) und \(r_{1}s_{1}t_{1}\), welche jedesmal der Parabel-Axe parallel sind und gleich weit vom Pol \(p\) abstehen. Für diesen Fall ist der Ort des Poles \(p\) diejenige Ellipse, welche die Seiten des gegebenen Dreiecks in ihren Mitten berührt und somit den Schwerpunct desselben zum Mittelpunkt hat.}“ U. s. w.

\SecKey{II31b-s3}3. Bei allen einem Kegelschnitte \(C^{2}\) eingeschriebenen rechtwinkligen Dreiecken \(bac\), welche den Scheitel \(a\) des rechten Winkels gemein haben, gehen bekanntlich die Hypotenusen \(bc\) sämmtlich durch irgend einen bestimmten Punct \(p\). Somit entspricht jedem Puncte \(a\) in \(C^{2}\) auf diese Weise ein bestimmter Punct \(p\). Ueber den Punct \(p\) und dessen Beziehung zu dem Puncte \(a\) ist unter anderem folgendes Nähere anzugeben:

„\Sp{Der Ort des Punctes \(p\) ist ein Kegelschnitt \(C_{1}^{2}\), welcher dem gegebenen \(C^{2}\) ähnlich und mit ihm ähnlichliegend und concentrisch ist; und zwar sind \(a\) und \(p\) stets symmetrische, homologe Puncte beider Kegelschnitte in Bezug auf deren gemeinsame Hauptaxe \(X\);} d. h. \Sp{der Winkel zwischen den nach \(a\) und \(p\) gezogenen Halbmessern wird allemal durch die Axe \(X\) gehälftet.}“ --- Ferner: „\Sp{Sind \(\alpha\), \(\beta\) die Halb-Axen von \(\mathrm{C}^{2}\Sic{171}\) und \(\alpha_{1}\), \(\beta_{1}\) die Halb-Axen von \(C_{1}^{2}\), so ist}
\[\alpha_{1} = \alpha\frac{\alpha^{2}-\beta^{2}}{\alpha^{2}+\beta^{2}} \text{ und } \beta_{1} = \beta\frac{\alpha^{2}-\beta^{2}}{\alpha^{2}+\beta^{2}},\]
oder
\[\alpha = \alpha_{1}\frac{\alpha_{1}^{2}+\beta_{1}^{2}}{\alpha_{1}^{2}-\beta_{1}^{2}} \text{ und } \beta = \beta_{1}\frac{\alpha_{1}^{2}+\beta_{1}^{2}}{\alpha_{1}^{2}-\beta_{1}^{2}}.\text{“}\]
„\Sp{Die in jedem Puncte \(p\) an \(C_{1}^{2}\) gelegte Tangente bildet in \(C^{2}\) eine Sehne \(b_{1}c_{1}\), welche durch \(p\) gehälftet wird und gerade doppelt so gross wie die Gerade \(ap\) ist, so dass der über \(b_{1}c_{1}\) beschriebene Kreis den Kegelschnitt \(C^{2}\) im entsprechenden} \NFolio{S2}{433}\Sp{Puncte \(a\) berührt;} d. h. \Sp{die gesammten Tangenten des \(C_{1}^{2}\) geben in \(C^{2}\) alle diejenigen Sehnen \(b_{1}c_{1}\), welche Durchmesser solcher Kreise sind, die den \(C^{2}\) berühren, und jedesmal berühren jene Tangente und dieser Kreis die beiden Kegelschnitte \(C_{1}^{2}\) und \(C^{2}\) in einem Paar sich entsprechender Puncte \(p\) und \(a\).}“ --- Zieht man in \(C^{2}\) eine beliebige Sehne \(bc\), welche den \(C_{1}^{2}\) in irgend zwei Puncten \(p\) schneidet, so schneidet der über derselben beschriebene Kreis den \(C^{2}\) in den entsprechenden zwei Puncten \(a\).

\SecKey{II31b-s4}4. Die Mittelpuncte aller Kreise, welche in einer Ebene durch zwei feste Puncte \(a\) und \(a_{1}\) gehen, oder die Sehne \(aa_{1}\) gemein haben, liegen in einer die Sehne in ihrer Mitte, etwa \(a_{0}\), rechtwinklig durchschneidenden Geraden \(AA_{1}\). Die auf entgegengesetzten Seiten der Sehne liegenden Theile dieser Geraden bezeichne man durch \(A\) und \(A_{1}\), und demgemäss jeden Kreis durch \(A^{2}\) oder \(A_{1}^{2}\), jenachdem sein Mittelpunct in \(A\) oder \(A_{1}\) liegt; der besondere Kreis aber, dessen Mittelpunct in \(a_{0}\) liegt, oder welcher die Sehne \(aa_{1}\) zum Durchmesser hat, heisse \(A_{0}^{2}\). Ebenso unterscheide man in Rücksicht irgend zweier anderen festen Puncte \(b\) und \(b_{1}\) die durch dieselben gehenden Kreise durch \(B^{2}\) und \(B_{1}^{2}\) und bezeichne den besonderen Kreis, welcher \(bb_{1}\) zum Durchmesser hat, durch \(B_{0}^{2}\). Alsdann lässt sich ein Satz, wie folgt, aussprechen:

„\Sp{Sind in einer Ebene irgend zwei Sehnen \(aa_{1}\) und \(bb_{1}\) in beliebiger fester Lage gegeben, und beschreibt man über denselben je ein Paar solcher Kreise \(A^{2}\) und \(B^{2}\), oder \(A_{1}^{2}\) und \(B_{1}^{2}\), deren Centriwinkel über den respectiven Sehnen einander gleich sind, so geht die gemeinschaftliche Secante (die Linie der gleichen Potenzen) jedes dieser Kreispaare stets durch einen und denselben bestimmten Punct \(p\); und beschreibt man verwechselt je ein Paar solcher Kreise \(A^{2}\) und \(B_{1}^{2}\), oder \(A_{1}^{2}\) und \(B^{2}\), deren Centriwinkel über den Sehnen ebenfalls einander gleich sind, so geht die gemeinschaftliche Secante jedes dieser Kreispaare durch einen anderen bestimmten Punct \(q\); und diese beiden Puncte \(p\) und \(q\) liegen in der gemeinschaftlichen Secante der besonderen Kreise \(A_{0}^{2}\) und \(B_{0}^{2}\).}“

\SecKey{II31b-s5}5. Unter allen einem vollständigen Vierseit eingeschriebenen Kegelschnitten befindet sich nur eine Parabel \(P^{2}\); sei \(c\) ihr Brennpunct und seien \(p\), \(q\), \(r\), \(s\) ihre Berührungspuncte mit den Seiten des Vierseits. Seien ferner \(a\) und \(\alpha\) die Brennpuncte irgend eines anderen dem Vierseit eingeschriebenen Kegelschnittes \(A^{2}\), sowie \(p_{1}\), \(q_{1}\), \(r_{1}\), \(s_{1}\) die Berührungspuncte der aus denselben an die Parabel gezogenen zwei Paar Tangenten. In Bezug hierauf hat man folgenden Satz:

„\Sp{Das Rechteck unter den Abständen der beiden Brennpuncte \(a\), \(\alpha\) jedes dem Vierseit eingeschriebenen Kegelschnittes} \NFolio{S2}{434}\Sp{\(A^{2}\) vom Brennpuncte \(c\) der Parabel \(P^{2}\) ist constant (an Inhalt), und zwar gleich der Quadratwurzel aus dem Product der vier Leitstrahlen, welche aus dem Brennpuncte der Parabel nach ihren Berührungspuncten mit den Seiten des Vierseits gehen.}“ Und ferner: „\Sp{Legt man aus den beiden Brennpuncten \(a\), \(\alpha\) jedes eingeschriebenen Kegelschnittes \(A^{2}\) an die Parabel \(P^{2}\) die zwei Paar Tangenten, so ist das Product der vier Leitstrahlen, welche aus dem Brennpuncte \(c\) der Parabel nach den Berührungspuncten (\(p_{1}\), \(q_{1}\), \(r_{1}\), \(s_{1}\)) dieser Tangenten gehen, ebenfalls constant, und zwar gleich jenem vorgenannten Producte. Also ist}
\[\begin{aligned} ca.c\alpha &= \text{ const. } = \sqrt{cp.cq.cr.cs}, \\ cp_{1}.cq_{1}.cr_{1}.cs_{1} &= \text{ const. } = cp.cq.cr.cs.\text{“} \end{aligned}\]
Insbesondere sind also auch die Rechtecke unter den drei Paar Strahlen, welche aus dem Brennpuncte der Parabel nach den Gegenecken des Vierseits gezogen werden, an Inhalt einander gleich, und zwar auch gleich der genannten Quadratwurzel.

\SecKey{II31b-s6}6. Der vorige Satz ist übrigens nur eine specielle Folge des nachstehenden Satzes:

„\Sp{Sind \(a\) und \(\alpha\), \(b\) und \(\beta\), \(c\) und \(\gamma\) die Brennpuncte irgend dreier demselben Vierseit eingeschriebenen Kegelschnitte, so findet zwischen ihren gegenseitigen Abständen allemal die Relation statt, dass} z. B.
\[\frac{ac.\alpha c}{bc.\beta c} = \frac{a\gamma.\alpha\gamma}{b\gamma.\beta\gamma}\]
\Sp{ist.}“ Sind nun \(c\) und \(\gamma\) insbesondere die Brennpuncte der Parabel \(P^{2}\) und ist \(\gamma\) der unendlich entfernte, so wird der Bruch rechts gleich \(1\), und daher
\[ac.\alpha c = bc.\beta c = \text{ const.};\]
was dem vorigen Satze (5.) gemäss.

Berlin, im Mai 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II32}{No. 32}{32. Combinatorische Aufgabe (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~181--182}
\PaperTitle{\NFolio{S2}{437}Combinatorische Aufgabe.}
\(a\)) Welche Zahl, \(N\), von Elementen hat die Eigenschaft, dass sich die Elemente so zu dreien ordnen lassen, dass je zwei in \Sp{einer}, aber \Sp{nur in einer} Verbindung vorkommen? Wie viele wesentlich verschiedene Anordnungen, d. h. solche, die nicht durch eine blosse Permutation der Elemente aus einander hervorgehen, giebt es bei jeder Zahl?

\(b\)) Wenn ferner die Elemente sich so zu vieren verbinden lassen sollen, dass je drei freie Elemente, d. h. solche, welche nicht schon einen der vorigen Dreier (\(a\)) bilden, immer in \Sp{einem}, aber \Sp{nur in einem} Vierer vorkommen, und dass auch keine 3 Elemente eines solchen Vierers einem der vorigen Dreier angehören; entsteht daraus keine neue Bedingung für die Zahl \(N\)?

\(c\)) Sollen die Elemente sich weiter so zu Fünfern combiniren lassen, dass je vier unter sich noch freie Elemente, d. h. welche keinen der zuvor gebildeten Vierer (\(b\)) ausmachen, noch einen der früheren Dreier (\(a\)) enthalten, immer in einem, aber nur in einem Fünfer vorkommen, und dass ein solcher Fünfer keinen der schon gebildeten Dreier noch Vierer enthält: welche neue Modification erleidet dann die Zahl \(N\)?

\(d\)) Und sollen die Elemente sich ähnlicherweise so zu Sechsern verbinden lassen, dass zu je fünf unter sich noch freien Elementen ein bestimmtes sechstes gehört, aber keiner der so gebildeten Sechser einen der früheren Dreier oder Vierer oder Fünfer enthält; welche Beschränkung erleidet dann die Zahl \(N\)?

\(e\)) Ebenso sollen Siebner gebildet werden, so dass zu je sechs unter sich freien Elementen ein bestimmtes siebentes gehört, aber ein solcher Siebner weder einen der vorigen Dreier, noch Vierer, noch Fünfer, noch Sechser enthält. Und so soll fortgefahren werden, bis für die Zahl \(N\) die Unmöglichkeit höherer Verbindungen dieser Art eintritt. Zudem soll auf jeder Stufe die allgemeine Form der Zahl \(N\), für welche die geforderten Combinationen möglich sind, angegeben, sowie umgekehrt gezeigt \NFolio{S2}{438}werden, ob bei jeder Zahl von der aufgefundenen Form, die geforderten Verbindungen auch in der That möglich sind. --- Wenn z. B. in Rücksicht der ersten Bedingung (\(a\)) allein die Zahl \(N\) von der Form \(6n+1\) oder \(6n+3\) sein muss, so ist zu beweisen, dass für jede Zahl von einer dieser zwei Formen auch in der That die \(N\) Elemente sich auf die geforderte Art zu \(\frac{1}{6}N(N-1)\) Dreiern verbinden lassen. Nämlich aus den gestellten Bedingungen folgt leicht, dass
\[\begin{array}{ccclcl} \text{die} & \text{Zahl} & \text{der} & \text{Dreier} & = & \frac{N(N-1)}{2.3}, \\ \text{-} & \text{-} & \text{-} & \text{Vierer} & = & \frac{N(N-1)(N-3)}{2.3.4}, \\ \text{-} & \text{-} & \text{-} & \text{Fünfer} & = & \frac{N(N-1)(N-3)(N-7)}{2.3.4.5}, \\ \text{-} & \text{-} & \text{-} & \text{Sechser} & = & \frac{N(N-1)(N-3)(N-7)(N-15)}{2.3.4.5.6}, \\ \text{-} & \text{-} & \text{-} & \text{Siebner} & = & \frac{N(N-1)(N-3)(N-7)(N-15)(N-31)}{2.3.4.5.6.7} \end{array}\]
u. s. w. ist.

Auf die vorstehende Aufgabe wurde ich vor etwa sechs Jahren gelegentlich durch eine geometrische Betrachtung (bei Untersuchungen über die Doppeltangenten der Curven vierten Grades) geführt. Diese Betrachtung gab wohl einiges Licht über die Natur der verlangten Combinationen, aber sie genügte doch nicht, den Gegenstand vollständig aufzuklären. Der für die Mathematik leider zu früh verstorbene Dr. \Name{Eisenstein}, welchem die Aufgabe vor längerer Zeit mitgetheilt worden, sagte mir später, dass er aus dem Falle (\(a\)), den er vorerst allein in Betracht zog, einige Anwendungen auf Beispiele der Wahrscheinlichkeitsrechnung machen könne. --- Man kann die Aufgabe auch figürlich so stellen, dass man sich unter den \(N\) Elementen eben so viele in einer Ebene beliebig liegende Puncte denkt, welche unter analogen Bedingungen zu Dreiecken (\(a\)), Vierecken (\(b\)), Fünfecken (\(c\)), u. s. w. verbunden werden sollen.

Berlin, im November 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II33}{No. 33}{33. Aufgaben und Lehrsätze (1853, a) (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~183--185}
\PaperTitle{\NFolio{S2}{441}Aufgaben und Lehrsätze.}
\SecKey{II33-s1}1. \(a\)) „\Sp{Soll ein Kegelschnitt beschrieben werden, welcher eine gegebene Curve vierten Grades in irgend vier Puncten und nebstdem noch eine in derselben Ebene gegebene Gerade berührt, so ist die Zahl der Lösungen gleich 252.}“ Oder allgemeiner:

\(b\)) „\Sp{Soll ein Kegelschnitt eine gegebene Curve vierten Grades in irgend vier Puncten und zudem eine (in derselben Ebene) gegebene Curve \(n^{\text{ten}}\) Grades in irgend einem Puncte berühren, so ist die Zahl der Lösungen im Allgemeinen}
\[= 126n(n+1).\text{“}\]

\SecKey{II33-s2}2. „\Sp{Es giebt im Allgemeinen 126 Kegelschnitte, welche eine gegebene Curve vierten Grades in irgend vier Puncten berühren und nebstdem durch irgend einen gegebenen Punct gehen.}“

\SecKey{II33-s3}3. „\Sp{Es giebt im Allgemeinen 63 Kegelschnitte, welche eine beliebige Curve vierten Grades in irgend einem auf ihr gegebenen Puncte und nebstdem noch in irgend drei anderen Puncten berühren.}“

\SecKey{II33-s4}4. „\Sp{Es giebt im Allgemeinen 756 solche Kegelschnitte, welche eine beliebige Curve vierten Grades in irgend einem Puncte, \(a\), vierpunctig und zudem in irgend zwei anderen Puncten, \(b\) und \(c\), einfach (d. h. zweipunctig) berühren.}“ „\Sp{Die 756 Berührungspuncte \(a\) ordnen sich zu 12 und 12 in 63 bestimmte Gruppen und durch die 12 Puncte jeder Gruppe geht je eine Curve dritten Grades.}“ --- „\Sp{Welche Beziehung haben diese 63 Curven dritten Grades zu einander?}“

\SecKey{II33-s5}5. „\Sp{Wie viele solche Puncte, \(a\), giebt es in einer allgemeinen Curve vierten Grades, in welchen sie von einem Kegelschnitte sechspunctig berührt wird?}“

[Nach einer gewissen Betrachtung sollte die Zahl der verlangten Puncte gleich 324 sein; allein es fallen von denselben in jeden Wendungspunct \NFolio{S2}{442}der gegebenen Curve eine bestimmte gleiche Menge, denen keine eigentlichen Kegelschnitte entsprechen, sondern dieselben werden durch die doppelt gedachte Wendungstangente vertreten. Fielen nun in jeden Wendungspunct etwa 8 oder 9 der gedachten Puncte, so blieben noch 132 oder 108 eigentliche Lösungen übrig; wie viele fallen in jeden? Durch ein gleiches Verfahren habe ich früher die 27 Puncte, \(a\), bestimmt, in welchen die Curve dritten Grades von einem Kegelschnitte sechspunctig berührt wird (\Name{Crelle}'s Journal Bd. 32. S. 182)\Fn{Cf. Bd. II. \Go{or-f-S2-371}{S. 371} dieser Ausgabe.}. Dabei fielen von den 54 Puncten, welche die allgemeine Betrachtung anzeigt, in jeden Wendungspunct drei, so dass nur 27 blieben.]

\SecKey{II33-s6}6. \(a\)) Wie viele solche Puncte, \(a\), giebt es in einer Curve \(5^{\text{ten}}\), \(6^{\text{ten}}\), \(7^{\text{ten}}\), \(\ldots\) Grades, in welchen dieselbe von einem Kegelschnitte sechspunctig berührt wird?

\(b\)) Wie viele solche Puncte giebt es in einer Curve vierten Grades, in welchen sie von einer Curve dritten Grades 10punctig berührt wird? Und allgemein, wenn \(m > n\):

\(c\)) Wie viele solche Puncte giebt es in einer Curve \(m^{\text{ten}}\) Grades, in welchen sie von einer Curve \(n^{\text{ten}}\) Grades \(\frac{1}{2}(n+1)(n+2)\)punctig berührt wird?

\SecKey{II33-s7}7. \(a\)) Einen Kegelschnitt zu finden, welcher eine gegebene Curve fünften Grades in fünf Puncten berührt. Wie viele Lösungen giebt es? --- Dass die Zahl der Lösungen ansehnlich gross sein muss, erhellt aus dem obigen Satze (1, \(a\)), der als ein specieller Fall anzusehen ist, und wobei die Zahl der Lösungen schon 252 beträgt, aber gleichwohl bedeutend geringer sein wird, als für den allgemeinen Fall.

\(b\)) Wie viele Kegelschnitte giebt es, welche eine gegebene Curve \(6^{\text{ten}}\), \(7^{\text{ten}}\), \(\ldots\) \(m^{\text{ten}}\) Grades in fünf Puncten berühren?

\SecKey{II33-s8}8. „\Sp{Durch jeden beliebigen Punct \(p\) in der Ebene einer Curve \(n^{\text{ten}}\) Grades gehen im Allgemeinen \(3n(n-1)\) Krümmungskreise der letzteren.}“ \Sp{Liegt der Punct \(p\) insbesondere in der Curve selbst, so ist der ihm zugehörige Krümmungskreis dreifach zu zählen, oder die Zahl der durch ihn gehenden Krümmungskreise ist um 2 geringer.} --- So gehen also z. B. durch jeden Punct in der Ebene eines Kegelschnittes im Allgemeinen 6 Krümmungskreise, und wenn der Punct in ihm selbst liegt, nur 4.

\SecKey{II33-s9}9. „\Sp{Soll ein Kreis eine gegebene Curve in irgend zwei Puncten berühren und zudem durch einen in ihrer Ebene gegebenen Punct \(p\) gehen, so giebt es im Allgemeinen}
\[\frac{1}{2}n(n-1)[(n+1)(n+2)-8]\]
\Sp{Lösungen.}“ --- Ist also die gegebene Curve vom \(2^{\text{ten}}\), \(3^{\text{ten}}\), \(4^{\text{ten}}\), \(5^{\text{ten}}\), \(\ldots\) \NFolio{S2}{443}Grad, so ist die Zahl der Lösungen beziehlich 4, 36, 132, 340, \(\ldots\) --- „\Sp{Wenn der Punct \(p\) insbesondere in der gegebenen Curve selbst liegt, so wird letztere von}
\[n(n+1)-4\]
\Sp{lösenden Kreisen in \(p\) selbst berührt, und dann ist jeder von diesen Kreisen doppelt zu zählen, oder die Zahl der Lösungen wird um eben so viel verringert.}“

\SecKey{II33-s10}10. „\Sp{Soll ein Kreis durch zwei gegebene Puncte gehen und nebstdem eine gegebene Curve \(n^{\text{ten}}\) Grades berühren, so finden im Allgemeinen}
\[n(n+1)\]
\Sp{Lösungen statt.}“

Berlin, im November 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II34}{No. 34}{34. Neue Bestimmungs-Arten (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~189--211}
\PaperTitle{\NFolio{S2}{447}Ueber einige neue Bestimmungs-Arten der Curven zweiter Ordnung nebst daraus folgenden neuen Eigenschaften derselben Curven.}
\Head{\SecKey{II34-s1}§ 1.}
Die zwei hier zunächst folgenden Bestimmungs-Arten der Kegelschnitte sind den bekannten beiden Erzeugungsweisen derselben, nämlich durch die Brennpuncte oder durch den einen Brennpunct und die zugehörige Leitlinie, gewissermaassen analog und umfassen sie als besondere Fälle. Die erste Art besteht darin, dass, statt die Summe oder Differenz der nach den Brennpuncten gezogenen Leitstrahlen als gegeben anzunehmen, hier die Summe oder Differenz zweier Tangenten, welche aus dem beschreibenden Puncte an zwei feste Kreise gezogen werden, als gegeben angesehen wird. Bei der zweiten tritt an die Stelle der Leitlinie irgend eine Anzahl von beliebigen gegebenen Geraden, auf welche aus dem beschreibenden Puncte Perpendikel gefällt und mit dem Leitstrahl nach dem einen Brennpuncte, sowie mit dem aus diesem letzteren auf dieselben Geraden herabgelassenen Perpendikel in bestimmtes Verhältniss gesetzt werden. Die daraus hervorgehenden beiden Sätze lauten, wie folgt:

I. „\Sp{Sind in einer Ebene irgend zwei Kreise \(A^{2}\), \(B^{2}\) gegeben, und zieht man aus einem willkürlichen Puncte \(X_0\) an jeden Kreis eine Tangente \(\alpha\), \(\beta\) und verlangt, es soll entweder die Summe, (\(\alpha+\beta\)), oder der Unterschied, (\(\alpha-\beta\)) oder (\(\beta-\alpha\)), dieser Tangenten einer gegebenen Länge \(l\) gleich sein, so ist der Ort des Punctes \(X_0\) allemal irgend ein Kegelschnitt \(C^{2}\), welcher jeden der beiden Kreise doppelt berührt (reell oder imaginär), und von dessen Axen immer die eine oder andere auf der Mittelpunctslinie \(AB\) der Kreise liegt.}“ Und umgekehrt: „\Sp{Werden einem gegebenen Kegelschnitte \(C^{2}\) irgend zwei ihn doppelt berührende Kreise \(A^{2}\) und \(B^{2}\) eingeschrieben,} \NFolio{S2}{448}\Sp{deren Mittelpuncte \(A\) und \(B\) jedoch in der nämlichen Axe desselben liegen, so haben die aus jedem Puncte \(X_0\) des Kegelschnittes an die Kreise gezogenen Tangenten \(\alpha\), \(\beta\) stets irgend eine bestimmte Länge \(l\) entweder zur Summe oder zum Unterschied; und zwar findet im Allgemeinen beides statt, nämlich der Kegelschnitt wird durch die Berührungspuncte mit den Kreisen in vier Bogen getheilt und für zwei dieser Bogen findet Summe (\(\alpha+\beta = l\)), dagegen für die beiden anderen Unterschied (\(\alpha-\beta = l\) oder \(\beta-\alpha = l\)) statt.}“

II. „\Sp{Sind in einer Ebene \(n\) beliebige Gerade \(G_1\), \(G_2\), \(G_3\), \(\ldots\) \(G_n\) und irgend ein Punct \(A\) gegeben, und werden die aus einem willkürlichen Puncte \(X\) auf die Geraden gefällten Perpendikel \(x_1\), \(x_2\), \(x_3\), \(\ldots\) \(x_n\) beziehlich durch die aus dem festen Puncte \(A\) auf dieselben Geraden herabgelassenen Perpendikel \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_n\) dividirt, die erhaltenen Quotienten respective mit gegebenen Coefficienten \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\) multiplicirt, und wird verlangt, es soll die Summe dieser Producte gleich sein dem aus \(A\) nach \(X\) gezogenen Leitstrahl \(AX = x\) dividirt durch eine gegebene Länge \(a\), also es soll}
\[\alpha_1\frac{x_1}{a_1}+\alpha_2\frac{x_2}{a_2}+\alpha_3\frac{x_3}{a_3}+\cdots+\alpha_n\frac{x_n}{a_n} = \frac{x}{a}\]
\Sp{sein, so ist der Ort des Punctes \(X\) allemal irgend ein Kegelschnitt \(C^{2}\), welcher den Punct \(A\) zum Brennpunct hat, und von welchem der Krümmungshalbmesser \(r\) im Scheitel der Haupt-Axe durch die \(n\) Coefficienten und die Länge \(a\) unmittelbar bestimmt ist, nämlich es ist}
\[r = (\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n)a;\]
\Sp{ebenso hängt die dem Brennpuncte \(A\) zugehörige Leitlinie \(G\) des Kegelschnittes \(C^{2}\) nur von den \(n\) Coefficienten (und den festen Elementen) ab, so dass, wenn man die Länge \(a\) nach einander alle Werthe, von 0 bis \(\infty\), annehmen lässt, dann eine solche Schaar Kegelschnitte \(C^{2}\) entsteht, welche den Brennpunct \(A\) und die zugehörige Leitlinie \(G\) gemein haben, und bei welchen der genannte Krümmungshalbmesser \(r\) zu der zugehörigen Länge \(a\) constantes Verhältniss hat,}
\[\frac{r}{a} = \alpha_1+\alpha_2+\cdots+\alpha_n.\text{“}\]

Reduciren sich beim ersten Satze (I.) die gegebenen Kreise \(A^{2}\), \(B^{2}\) auf ihre Mittelpuncte \(A\), \(B\), und lässt man beim zweiten Satze (II.) alle gegebenen Geraden bis auf eine fort, so erhält man die Eingangs erwähnten zwei bekannten Sätze.

\NFolio{S2}{449}\Head{\SecKey{II34-s2}§ 2.}
Zunächst will ich hier in Rücksicht des zweiten Satzes nur einen Umstand kurz andeuten und sodann den ersten Satz einer ausführlicheren Erörterung unterwerfen.

Die genannte Leitlinie \(G\) ist nämlich dadurch bestimmt, dass sie in gewissem Sinne eine Axe \Sp{mittlerer} Entfernung ist, in Rücksicht der gegebenen \(n\) Geraden, deren zugehörigen Coefficienten und des Punctes \(A\), und zwar in dem Sinne dass, wenn \(a_0\) und \(x_0\) die aus den Puncten \(A\) und \(X\) auf die Linie \(G\) gefällten Perpendikel sind, dann für jeden Punct \(X\) der Ebene stets
\[\alpha_1\frac{x_1}{a_1}+\alpha_2\frac{x_2}{a_2}+\alpha_3\frac{x_3}{a_3}+\cdots+\alpha_n\frac{x_n}{a_n} = (\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n)\frac{x_0}{a_0}\]
ist. Die Leitlinie \(G\) ist jedoch hierdurch nicht absolut, sondern vieldeutig bestimmt. Denn da man in Rücksicht jeder der gegebenen \(n\) Geraden die beiden entgegengesetzten Seiten derselben durch die Zeichen \(+\) und \(-\) zu unterscheiden hat, und da man diese Zeichen nach Belieben wechseln kann, so entstehen durch diese Wechselung bei denselben gegebenen Elementen (d. h. bei denselben \(n\) Geraden \(G_1\), \(G_2\), \(\ldots\) \(G_n\), denselben \(n\) Coefficienten \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), demselben Puncte \(A\) und derselben Länge \(a\)) viele verschiedene Leitlinien \(G\) und zugehörige Kegelschnitte \(C^{2}\), und zwar ist ihre Zahl im Allgemeinen gleich \(2^{n-1}\).

So sind also z. B. bei nur zwei gegebenen Geraden \(G_1\) und \(G_2\) auch zwei verschiedene Leitlinien, etwa \(G\) und \(H\), möglich; dieselben gehen beide durch den Schnittpunct jener Geraden und sind zu ihnen zugeordnet harmonisch, u. s. w. Ich übergehe hier die weitere Entwickelung dieses Gegenstandes.

\Head{\SecKey{II34-s3}§ 3.}
I. Um nun den ersten Satz (\Go{or-II34-s1}{§ 1}, I.) umständlich zu erörtern, wollen wir mit dem bestimmten Falle beginnen, wo die gegebenen Kreise \(A^{2}\) und \(B^{2}\) ausser einander liegen, wie etwa in \Go{or-fig-II34.1}{Fig. 1} auf Taf. XXI die Kreise \(UaU_1a_1\) und \(VbV_1b_1\) über den Durchmessern \(UU_1\) und \(VV_1\) und um die Mittelpuncte \(A\) und \(B\).

\Figs{\OneFig{II34.1}{1}}
Es ist erforderlich, folgende Elemente näher zu fixiren, sowie auf gewisse Nebenumstände aufmerksam zu machen.

Man bezeichne die (Grösse der) Radien der Kreise \(A^{2}\), \(B^{2}\) durch \(a^{1}\), \(b^{1}\); den Abstand ihrer Mittelpuncte von einander, die Strecke \(AB\), durch \(2c\); sei \(M\) die Mitte der Strecke \(AB\), also \(MA = MB = c\). Die unbegrenzte Gerade \(UABN\) heisse \Sp{Axe} und werde durch \(X\) bezeichnet; \(U\) und \(U_1\), \(V\) und \(V_1\) seien die Endpuncte der in der Axe liegenden Durchmesser der Kreise. Man bezeichne ferner die Länge der aus den Puncten \(V\) und \(V_1\) \NFolio{S2}{450}an den Kreis \(A^{2}\) gezogenen Tangenten beziehlich durch \(v\) und \(v_1\) und eben so die aus den Puncten \(U\) und \(U_1\) an den Kreis \(B^{2}\) gehenden Tangenten durch \(u\) und \(u_1\). Ist Radius \(a^{1} > b^{1}\), so ist von den 4 Tangenten \(u\) die grösste und \(u_1\) die kleinste, nämlich ihre Folge ist: \(u > v_1 > v > u_1\). Die Gerade \(L\) sei die sogenannte Linie gleicher Potenzen der gegebenen Kreise, d. h. der Ort aller Puncte, aus denen die Tangenten \(\alpha\), \(\beta\) an beide Kreise einander gleich sind, \(\alpha = \beta\) oder \(\alpha-\beta = 0\). Ferner seien \(R\), \(R_1\) die äusseren gemeinschaftlichen Tangenten der Kreise, und \(a\) und \(b\), \(a_1\) und \(b_1\) ihre Berührungspuncte; ihr gegenseitiger Schnitt \(\mathfrak{x}\) ist der äussere Aehnlichkeitspunct der Kreise. Eben so seien \(S\), \(S_1\) die inneren gemeinschaftlichen Tangenten, \(\alpha\) und \(\beta\), \(\alpha_1\) und \(\beta_1\) ihre Berührungspuncte; ihr Schnitt \(\mathfrak{x}_1\) ist der innere Aehnlichkeitspunct der Kreise. Diese zwei Paar gemeinschaftlichen Tangenten werden durch die 8 Berührungspuncte, durch ihre gegenseitigen 4 Schnittpuncte \(\mathfrak{y}\), \(\mathfrak{z}\), \(\mathfrak{y}_1\), \(\mathfrak{z}_1\) und durch die 4 Schnitte \(m\), \(\mu\), \(\mu_1\), \(m_1\) der Linie \(L\) so begrenzt, dass die Abschnitte folgendermaassen einander gleich sind:
\[ab = a_1b_1 = \mathfrak{yz}_1 = \mathfrak{zy}_1, \text{ und } \alpha\beta = \alpha_1\beta_1 = \mathfrak{yz} = \mathfrak{y}_1\mathfrak{z}_1, \tag*{1)}\]
\[a\mathfrak{z} = b\mathfrak{y} = b_1\mathfrak{y}_1 = a_1\mathfrak{z}_1 = \alpha\mathfrak{z} = \beta_1\mathfrak{y} = \beta\mathfrak{y}_1 = \alpha_1\mathfrak{z}_1, \tag*{2)}\]
\[ma = mb = \mu\mathfrak{z} = \mu\mathfrak{y}_1 = \text{etc.}, \text{ und } m\mathfrak{z} = m\mathfrak{y} = \mu\alpha = \mu\beta = \text{etc.} \tag*{3)}\]
Daher stehen die Diagonalen \(\mathfrak{yy}_1\) und \(\mathfrak{zz}_1\) oder \(Y\) und \(Z\) des durch die vier gemeinschaftlichen Tangenten gebildeten vollständigen Vierseits \(RR_1SS_1\) gleichweit von der Linie \(L\) ab, sind mit dieser zu der (dritten Diagnole\Sic{172} \(\mathfrak{xx}_1\) oder der) Axe \(X\) senkrecht, und in Rücksicht der Puncte \(y\), \(z\) und \(m_0\), in welchen sie die letztere schneiden, ist \(m_0y = m_0z\). Die vier Berührungspuncte \(a\), \(b\), \(a_1\), \(b_1\) der äusseren Tangenten \(R\), \(R_1\) liegen in einem Kreise \(M^{2}\), welcher den vorgenannten Punct \(M\) zum Mittelpunct hat. Eben so liegen die vier Berührungspuncte \(\alpha\), \(\beta\), \(\alpha_1\), \(\beta_1\) der beiden inneren Tangenten \(S\), \(S_1\) in einem anderen Kreise \(M^{2}\); und gleicherweise liegen die vier Wechselschnitte \(\mathfrak{y}\), \(\mathfrak{y}_1\), \(\mathfrak{z}\), \(\mathfrak{z}_1\) der äusseren mit den inneren Tangenten nebst den Mittelpuncten \(A\), \(B\) der gegebenen Kreise in einem dritten Kreise \(M_0^{2}\) um denselben Mittelpunct \(M\), der somit \(c = MA\) zum Radius hat. Die aus dem Puncte \(M\) auf die Tangenten \(R\), \(R_1\), \(S\), \(S_1\) gefällten Perpendikel haben beziehlich \(m\), \(m_1\), \(\mu\), \(\mu_1\) zu Fusspuncten, also ihre Fusspuncte auf der Linie \(L\).

Endlich sei \(N\) die Mitte der Strecke \(\mathfrak{xx}_1\) zwischen den Aehnlichkeitspuncten \(\mathfrak{x}\) und \(\mathfrak{x}_1\). Der mit \(N\mathfrak{x} = N\mathfrak{x}_1 = n\) um den Punct \(N\) beschriebene Kreis \(N^{2}\) heisst der Aehnlichkeitskreis der gegebenen Kreise \(A^{2}\) und \(B^{2}\).

II. Lässt man die bestimmende Länge \(l\) nach einander alle Werthe, von 0 bis \(\infty\), durchlaufen, so entsteht die ganze Schaar Ortscurven \(C^{2}\) oder \(S(C^{2})\), welche der obige Satz (\Go{or-II34-s1}{§ 1}, I.) in sich begreift. Wie auch diese Curven die Ebene bedecken mögen, so ist doch klar, dass durch \NFolio{S2}{451}jeden Punct \(X_0\) der Ebene nur zwei derselben gehen; denn sind \(\alpha\), \(\beta\) die Tangenten aus \(X_0\) an \(A^{2}\), \(B^{2}\), so ist für die eine Curve \(l = \alpha+\beta\) und für die andere \(l = \alpha-\beta\) oder \(= \beta-\alpha\). Wie sich gleich nachher zeigen wird, ist für jede gegebene Länge \(l\) leicht zu entscheiden, ob die zugehörige Ortscurve \(C^{2}\) Ellipse \(E^{2}\), Hyperbel \(H^{2}\) oder Parabel \(P^{2}\) sei, und wie sich dieselbe näher gegen die Kreise \(A^{2}\), \(B^{2}\) verhalte. Nämlich die Curve \(C^{2}\) ist \(H^{2}\) oder \(E^{2}\), jenachdem die Länge \(l < AB\) oder \(l > AB\), und ist gerade \(l = AB = 2c\), so findet die einzige Parabel \(P^{2}\) statt. In Rücksicht ihres Verhaltens gegen die gegebenen Kreise zerfallen alle Hyperbeln in drei Gruppen, die durch \(Gr(H_1^{2})\), \(Gr(H_2^{2})\) und \(Gr(H_3^{2})\) bezeichnet werden sollen; von ihnen, sowie von der Gruppe Ellipsen, \(Gr(E^{2})\), sind folgende nähere Umstände anzugeben.

1) Für die Werthe von \(l = 0\) bis \(l = \alpha\beta\) (I.) entsteht die erste Gruppe Hyperbeln, \(Gr(H_1^{2})\), sie beginnt (für \(l = 0\)) mit der Linie \(L\) (die man sich als doppelt zu denken hat, als Hyperbel, deren beide Zweige in der zweiten Axe zusammmengefallen\Sic{173} sind) und endet mit dem Paar innerer Tangenten (\(SS_1\)) für \(l = \alpha\beta = \alpha_1\beta_1\). Von jeder \(H_1^{2}\) liegt die Haupt-Axe auf der Axe \(X\), und von ihren Zweigen umschliesst der eine den Kreis \(A^{2}\), der andere den Kreis \(B^{2}\); aber anfänglich berührt sie beide Kreise imaginär, bis \(l = u_1\) (I.) wird, wo sie den grösseren Kreis \(A^{2}\) in \(U_1\) berührt, und zwar vierpunctig, so dass er der Krümmungskreis in ihrem Scheitel \(U_1\) ist; von da ab berührt die \(H_1^{2}\) den Kreis \(A^{2}\) in zwei reellen Puncten, aber den Kreis \(B^{2}\) noch imaginär, bis \(l = v\) und damit \(B^{2}\) ihr Krümmungskreis im Scheitel \(V\) wird; von da ab berührt \(H_1^{2}\) beide Kreise reell bis zu ihrer Grenze (\(SS_1\)). Die reellen Berührungspuncte aller \(H_1^{2}\) liegen also längs der Kreisbogen \(\alpha U_1\alpha_1\) und \(\beta V\beta_1\).

2) Den Werthen von \(l = \alpha\beta\) bis \(l = ab\) entspricht die zweite Gruppe Hyperbeln, \(Gr(H_2^{2})\), sie beginnt mit dem Paar innerer Tangenten (\(SS_1\)) und endet mit dem Paar äusserer Tangenten (\(RR_1\)); von jeder \(H_2^{2}\) liegt die zweite Axe auf der Axe \(X\), und von ihren zwei Zweigen berührt jeder beide Kreise von Aussen; alle vier Berührungspuncte sind stets reell und liegen in den zwei Paar Kreisbogen \(a\alpha\) und \(a_1\alpha_1\), \(b\beta_1\) und \(b_1\beta\).

3) Hat \(l\) die Werthe von \(l = ab\) bis \(l = AB\), so entsteht die dritte Gruppe Hyperbeln, \(Gr(H_3^{2})\), beginnend mit den äusseren Tangenten (\(RR_1\)) und endend mit der Parabel \(P^{2}\), die, wie schon bemerkt, dem Werthe \(l = AB\) entspricht, und welche die Kreise etwa in den Puncten \(\mathfrak{a}\) und \(\mathfrak{a}_1\), \(\mathfrak{b}\) und \(\mathfrak{b}_1\) berühren soll. Von jeder \(H_3^{2}\) umschliesst der eine Zweig beide Kreise und berührt sie reell; ihre Haupt-Axe liegt auf \(X\), und die Berührungspunkte liegen in den Bogen \(a\mathfrak{a}\) und \(a_1\mathfrak{a}_1\), \(b\mathfrak{b}\) und \(b_1\mathfrak{b}_1\).

4) Hat endlich \(l\) die Werthe von \(l = AB\) bis \(l = \infty\), so entsteht die Gruppe Ellipsen, \(Gr(E^{2})\), die mit der Parabel \(P^{2}\) beginnt und mit einer ganz im Unendlichen liegenden Ellipse, \(= E_{\infty}^{2}\), endet. Jede \(E^{2}\) umschliesst \NFolio{S2}{452}beide Kreise, ihre Haupt-Axe liegt auf \(X\); anfänglich berührt sie jeden Kreis in zwei reellen Puncten, bis \(l = v_1\) wird, wobei sie den Kreis \(B^{2}\) im Puncte \(V_1\) vierpunctig berührt und ihn zum Krümmungskreise hat; von hier ab sind alle Berührungen imaginär. Die reellen Berührungspunkte aller \(E^{2}\) liegen in den Bogen \(\mathfrak{a}U\mathfrak{a}_1\) und \(\mathfrak{b}V\Sic{174}\mathfrak{b}_1\).

Bei diesem Durchlaufen der ganzen Schaar von Ortscurven durch stetiges Wachsen der Länge \(l\), durchläuft der Mittelpunct der Curve \(C^{2}\), der \(C\) heissen mag, die Axe \(X\) in unveränderter Richtung, und zwar durchziehen die Mittelpuncte der verschiedenen Gruppen folgende bestimmte Strecken der Axe \(X\). Bei der \(Gr(H_1^{2})\) rückt der Mittelpunkt \(C\) von \(m_0\) bis \(\mathfrak{x}_1\); bei der \(Gr(H_2^{2})\) von \(\mathfrak{x}_1\) bis \(\mathfrak{x}\); bei der \(Gr(H_3^{2})\) rückt \(C\) in gleicher Richtung von \(\mathfrak{x}\) bis ins Unendliche bis zum Mittelpuncte \(C_{\infty}\) der Parabel \(P^{2}\); und bei der \(Gr(E^{2})\) endlich kommt \(C\) aus dem Unendlichen, von \(C_{\infty}\), nach \(U\), \(A\), \(\ldots\) bis zuletzt nach \(M\) zurück, so dass dieser letzte Punct \(M\) gerade der Mittelpunct der letzten Ellipse \(E_{\infty}^{2}\) ist, die dem Werthe \(l = \infty\) entspricht und ganz im Unendlichen liegt. --- Hiernach durchläuft der Mittelpunct \(C\) die ganze Axe \(X\), bis auf die Strecke \(Mm_0\); in dieser Strecke liegen Mittelpuncte imaginärer Ortscurven.

Für jede gegebene Länge \(l\) sind die Berührungspuncte der zugehörigen Curve \(C^{2}\) mit den gegebenen Kreisen \(A^{2}\) und \(B^{2}\) unter anderen, wie folgt, leicht zu construiren. Um z. B. die Berührungspuncte mit dem Kreise \(A^{2}\) zu finden, trage man auf irgend einer Tangente des Kreises \(B^{2}\), etwa auf der Tangente \(R\), von deren Berührungspunct \(b\) aus die gegebene Länge \(l\) ab, nehme \(bb_0 = l\), so schneidet der mit \(Bb_0\) um den Punct \(B\) beschriebene Hülfskreis \(B_0^{2}\) den Kreis \(A^{2}\) in den verlangten Berührungspuncten; und im Falle er ihn nicht wirklich schneidet, so ist auch die Berührung imaginär, aber alsdann ist die Linie der gleichen Potenzen der Kreise \(B_0^{2}\) und \(A^{2}\) (d. h. ihre ideelle gemeinschaftliche Secante) zugleich die ideelle Berührungssehne von \(C^{2}\) und \(A^{2}\). Ebenso findet man die Berührungspuncte von \(B^{2}\) und \(C^{2}\). Danach sind also z. B. auch die vorerwähnten Berührungspuncte \(\mathfrak{a}\), \(\mathfrak{a}_1\), \(\mathfrak{b}\), \(\mathfrak{b}_1\) der Parabel \(P^{2}\) leicht zu finden, für welche man \(bb_0 = AB\) zu nehmen hat. Ebenso sind die Berührungspuncte jeder der beiden Curven \(C^{2}\), welche durch irgend einen gegebenen Punct \(X_0\) gehen, leicht zu erhalten; u. s. w.

III. Die Brennpuncte der \(S(C^{2})\) haben bemerkenswerthe Lage und sind insgesammt einem interessanten Gesetz unterworfen.

„\Sp{Die zweite Gruppe Hyperbeln, die \(Gr(H_2^{2})\), hat zum Ort ihrer Brennpuncte den Aehnlichkeitskreis \(N^{2}\), so dass die Endpuncte jeder zum Durchmesser \(\mathfrak{xx}_1\) senkrechten Sehne dieses Kreises zugleich die Brennpuncte einer \(H_2^{2}\) sind.}“

„\Sp{Von allen übrigen Ortscurven dagegen liegen die Brennpuncte in der Axe \(X\), aber je zwei zusammengehörige Brennpuncte \NFolio{S2}{453}sind zu den Aehnlichkeitspuncten \(\mathfrak{x}\) und \(\mathfrak{x}_1\) zugeordnet harmonisch.}“ Danach muss die Parabel \(P^{2}\) den Mittelpunct \(N\) des Aehnlichkeitskreises zum Brennpunct haben, weil der ihm in Bezug auf \(\mathfrak{x}\) und \(\mathfrak{x}_1\) zugeordnete harmonische Punct im Unendlichen liegt. Die mehrgenannte besondere Ellipse \(E_{\infty}^{2}\) hat die Mittelpuncte \(A\), \(B\) der gegebenen Kreise zu Brennpuncten, denn dieselben sind zu \(\mathfrak{x}\) und \(\mathfrak{x}_1\) harmonisch und stehen gleich weit vom Mittelpunct \(M\) der \(E_{\infty}^{2}\) ab\Fn{Bei jeder gewöhnlichen Ellipse reducirt sich der doppelt berührende Kreis, wenn sein Mittelpunct in einem Brennpuncte liegt, auf seinen Mittelpunct, d. h. sein Radius wird gleich 0 (s. Bd. 37 S. 175 des \Name{Crelle}'schen Journals, cf. Bd. II. \Go{or-f-S2-404}{S. 404} dieser Ausgabe); die obige besondere Ellipse \(E_{\infty}^{2}\), deren Umfang im Unendlichen liegt, macht also hierin eine Ausnahme.}. Ferner werden hierdurch auch die Brennpuncte jener besonderen ersten Hyperbel \(H_1^{2}\) bestimmt, welche aus der doppelten Linie \(L\) besteht (II. 1), denn da dieselbe offenbar \(m_0\) zum Mittelpunct hat, so sind \(y\) und \(z\) als ihre Brennpuncte anzusehen, indem sie zu \(\mathfrak{x}\) und \(\mathfrak{x}_1\) harmonisch sind und gleich weit von \(m_0\) abstehen, \(ym_0 = zm_0\) (I.).

Demnach sind die Brennpuncte aller Ortscurven folgendem gemeinsamen Gesetz unterworfen:

„\Sp{Das Rechteck unter den Abständen der beiden Brennpuncte, etwa \(f\) und \(f_1\), jeder Ortscurve \(C^{2}\) von dem Puncte \(N\) (dem Brennpunct der Parabel \(P^{2}\) oder Mittelpunct des Aehnlichkeitskreises \(N^{2}\)) ist constant, und zwar gleich \(n^{2}\), d. h. gleich dem Quadrat des Radius des Aehnlichkeitskreises, also stets \(fN.f_1N = n^{2}\).}“

Ist der Mittelpunct \(C\) einer Ortscurve \(C^{2}\) gegeben, so sind hiernach die Brennpuncte \(f\) und \(f_1\) derselben bestimmt und leicht zu finden. Nämlich liegt \(C\) im Durchmesser \(\mathfrak{xx}_1\), so sind (wie bereits angegeben) die Endpuncte der in \(C\) auf \(\mathfrak{xx}_1\) rechtwinkligen Sehne des Kreises \(N^{2}\) die verlangten Brennpuncte. Liegt dagegen \(C\) auf der Verlängerung des Durchmessers nach der einen oder anderen Seite hin, so ist die aus \(C\) an den Kreis \(N^{2}\) gezogene Tangente gleich der Excentricität der zugehörigen Curve \(C^{2}\), so dass der mit der Tangente um \(C\) beschriebene Kreis die Axe \(X\) in den verlangten Brennpuncten \(f\) und \(f_1\) schneidet. --- Darauf gestützt, sind nun weiter auch die Axen der Curve \(C^{2}\), sowie die ihr zugehörige Länge \(l\) zu finden. Nämlich setzt man die bereits gefundene Excentricität \(Cf = Cf_1 = \gamma\) und bezeichnet die halben Axen der Curve durch \(\alpha\) und \(\beta\), die Radien der Kreise \(A^{2}\) und \(B^{2}\) durch \(a\) und \(b\), statt wie oben (I.) durch \(a^{1}\) und \(b^{1}\), so ist im ersten Falle
\[\alpha:\gamma = a:Af = b:Bf,\]
dagegen im anderen Falle
\[\beta^{2}:\gamma^{2} = a^{2}:Af.Af_1 = b^{2}:Bf.Bf_1;\]
dort findet man \(\alpha\), hier zunächst \(\beta^{2}\); an beiden Orten findet man die \NFolio{S2}{454}jedesmalige andere Axe aus der bekannten Relation zwischen \(\alpha\), \(\beta\) und \(\gamma\). Die Länge \(l\) wird bestimmt durch
\[l:AB = \alpha:\gamma.\]

IV. Die Puncte, in welchen irgend eine Ortscurve \(C^{2}\) die Kreise \(A^{2}\), \(B^{2}\) berührt, mögen beziehlich \(p\) und \(p_1\), \(q\) und \(q_1\) heissen. „\Sp{Die Berührungssehnen \(pp_1\) und \(qq_1\) sind der Linie \(L\) parallel, stehen jedesmal gleich weit von ihr ab und sind, wie sie, zur Axe \(X\) senkrecht; (und zwar findet dies auch in dem Falle statt, wo die Berührung imaginär und die Sehnen ideell sind).}“\Fn{Dieser Satz befindet sich schon in einer früheren Abhandlung von mir, auf welche bereits vorhin verwiesen wurde (Bd. 37 S. 176 des \Name{Crelle}'schen Journal). Conf. Bd. II. \Go{or-f-S2-405}{S. 405} dieser Ausgabe.} Und umgekehrt: „\Sp{Je zwei mit der Linie \(L\) parallele und von ihr gleich weit abstehende Geraden sind die Berührungssehnen irgend einer Ortscurve \(C^{2}\) mit den gegebenen Kreisen \(A^{2}\) und \(B^{2}\).}“ --- Ferner: „\Sp{Die aus den Puncten \(p\) und \(p_1\) an den Kreis \(B^{2}\) gezogenen Tangenten \(\beta\) sind den aus den Puncten \(q\) und \(q_1\) an den Kreis \(A^{2}\) gehenden Tangenten \(\alpha\) gleich, und zwar sind beide gerade der der Curve \(C^{2}\) zugehörigen Länge \(l\) gleich.}“

„\Sp{Die vier Berührungspunte\Sic{175} \(p\), \(p_1\), \(q\), \(q_1\) liegen allemal in einem Kreise \(M^{2}\), der den oftgenannten Punct \(M\) zum Mittelpunct hat.}“ Und umgekehrt: „\Sp{Jeder um \(M\) beschriebene Kreis \(M^{2}\) schneidet die gegebenen Kreise \(A^{2}\), \(B^{2}\) in solchen zwei Paar Puncten, in welchen sie von irgend einer Ortscurve \(C^{2}\) berührt werden.}“

„\Sp{Die acht Puncte, in welchen die gegebenen Kreise von je zwei Ortscurven berührt werden, liegen jedesmal in irgend einem dritten Kegelschnitte, etwa \(D^{2}\).}“ So liegen also z. B. auch die acht Berührungspuncte \(a\), \(a_1\), \(b\), \(b_1\) und \(\alpha\), \(\alpha_1\), \(\beta\), \(\beta_1\) der zwei Paar gemeinschaftlichen Tangenten \(R\), \(R_1\) und \(S\), \(S_1\) in irgend einem Kegelschnitte \(D^{2}\).“ Und umgekehrt: „\Sp{Legt man durch die vier Berührungspuncte \(p\), \(p_1\), \(q\), \(q_1\) einer Curve \(C^{2}\) einen beliebigen Kegelschnitt \(D^{2}\), so schneidet dieser die Kreise \(A^{2}\), \(B^{2}\) in solchen vier neuen Puncten \(p^{0}\) und \(p_1^{0}\), \(q^{0}\) und \(q_1^{0}\), in welchen sie von irgend einer anderen Ortscurve, etwa \(C_1^{2}\), berührt werden.}“

„\Sp{Die gegenseitigen vier Schnittpuncte je zweier Ortscurven \(C^{2}\) und \(C_1^{2}\) liegen jedesmal in einem Kreise \(M^{2}\) um \(M\);}“ und umgekehrt: „\Sp{jeder um \(M\) beschriebene Kreis \(M^{2}\) schneidet jede Ortscurve \(C^{2}\) in vier solchen Puncten, durch welche allemal noch irgend eine andere Ortscurve \(C_1^{2}\) geht.}“ So schneidet also jede Curve \(C^{2}\) insbesondere auch die Tangenten \(R\) und \(R_1\) in 4 solchen Puncten, welche in einem Kreise \(M^{2}\) liegen, und zwar bilden die Tangenten \NFolio{S2}{455}gleiche Sehnen in der Curve; ebenso verhält es sich mit den inneren Tangenten \(S\) und \(S_1\); und noch mehr:

„\Sp{Die vier Tangenten \(R\), \(R_1\), \(S\), \(S_1\) bilden in jeder Ortscurve \(C^{2}\) vier gleiche Sehnen, und zwar sind diese Sehnen gerade der jedesmaligen zugehörigen Länge \(l\) gleich, und ihre Mitten liegen sämmtlich in der Linie \(L\) und sind die Puncte \(m\), \(m_1\), \(\mu\), \(\mu_1\).}“ Danach sind für jede gegebene Länge \(l\) sogleich diejenigen acht Puncte anzugeben, in welchen die vier Tangenten \(R\), \(R_1\), \(S\), \(S_1\) von der zugehörigen Ortscurve \(C^{2}\) geschnitten werden.

Werden die zwei Paar Berührungspuncte \(p\) und \(p_1\), \(q\) und \(q_1\) jeder Ortscurve \(C^{2}\) wechselseitig durch Gerade verbunden, denkt man sich die je vier Geraden \(pq\), \(pq_1\), \(p_1q\), \(p_1q_1\) gezogen, die „\Sp{Wechselsehnen}“ heissen sollen, so haben alle Wechselsehnen folgende gemeinsame Eigenschaft:

„\Sp{Jede Wechselsehne bildet in den gegebenen Kreisen gleiche Sehnen; d. h. schneidet z. B. die Gerade \(pq\) die Kreise \(A^{2}\) und \(B^{2}\) zum zweiten Mal, etwa in den Puncten \(p^{0}\) und \(q^{0}\), so ist stets die Sehne \(pp^{0} = qq^{0}\).}“ Ferner:

„\Sp{Die Mitte, etwa \(\mathfrak{m}\), jeder Wechselsehne liegt in der Linie \(L\), und das aus dem Puncte \(M\) auf dieselbe gefällte Perpendikel trifft sie in ihrer Mitte \(\mathfrak{m}\). Daher berühren alle Wechselsehnen insgesammt eine Parabel, etwa \(\mathfrak{P}^{2}\), welche \(M\) zum Brennpunct und die Linie \(L\) zur Tangente im Scheitel \(m_0\) der Axe hat, und welche namentlich mit den Kreisen \(A^{2}\) und \(B^{2}\) die 4 Tangenten \(R\), \(R_1\), \(S\), \(S_1\) gemein hat} (die selbst specielle Wechselsehnen sind).“

Die Berührungstangenten der Curve \(C^{2}\) und der Kreise \(A^{2}\) und \(B^{2}\), d. h. diejenigen Tangenten, welche in den Puncten \(p\) und \(p_1\), \(q\) und \(q_1\) zugleich die Curve und die respectiven Kreise berühren, sollen \(P\) und \(P_1\), \(Q\) und \(Q_1\) heissen. Diese 4 Tangenten haben analoge Eigenschaften, wie die 4 Puncte; indessen will ich hier nur einige davon angeben und die übrigen der späteren Betrachtung überlassen, wo statt der Kreise \(A^{2}\) und \(B^{2}\) beliebige Kegelschnitte gegeben sind.

Der Schnitt \(PP_1\), d. h. von \(P\) mit \(P_1\) heisse \(\mathfrak{p}\), und der Schnitt \(QQ_1\) heisse \(\mathfrak{p}_1\); ferner mögen die Wechselschnitte \(PQ\) und \(P_1Q_1\), \(PQ_1\) und \(P_1Q\) beziehlich durch \(\mathfrak{q}\) und \(\mathfrak{q}_1\), \(\mathfrak{r}\) und \(\mathfrak{r}_1\) bezeichnet werden, so dass also \(\mathfrak{p}\) und \(\mathfrak{p}_1\), \(\mathfrak{q}\) und \(\mathfrak{q}_1\) \(\mathfrak{r}\) und \(\mathfrak{r}_1\) die Gegenecken des vollständigen Vierseits \(PP_1QQ_1\) sind.

„\Sp{Die Puncte \(\mathfrak{p}\) und \(\mathfrak{p}_1\) liegen in der Axe \(X\) und sind stets zu den Aehnlichkeitspuncten \(\mathfrak{x}\) und \(\mathfrak{x}_1\) zugeordnet harmonisch.}“

„\Sp{Der Ort aller Wechselschnitte \(\mathfrak{q}\), \(\mathfrak{q}_1\), \(\mathfrak{r}\), \(\mathfrak{r}_1\) ist der Aehnlichkeitskreis \(N^{2}\).}“ Hierbei ist ein Nebenumstand zu bemerken. Die Tangenten \(P\) und \(P_1\) werden einmal die äusseren gemeinschaftlichen \NFolio{S2}{456}Tangenten der Kreise \(A^{2}\) und \(N^{2}\), wobei sie \(N^{2}\) in den Puncten \(\mathfrak{r}^{0}\) und \(\mathfrak{r}_1^{0}\) berühren, und ein andermal werden sie die inneren gemeinschaftlichen Tangenten derselben, wobei sie \(N^{2}\) in den Puncten \(\mathfrak{q}^{0}\) und \(\mathfrak{q}_1^{0}\) berühren, und \Sp{alsdann haben die Berührungssehnen \(\mathfrak{r}^{0}\mathfrak{r}_1^{0}\) und \(\mathfrak{q}^{0}\mathfrak{q}_1^{0}\) die Eigenschaft, dass sie den Kreis \(B^{2}\) in den Puncten \(V_1\) und \(V\) berühren,} indem dabei gleichzeitig die beiden Tangenten \(Q\) und \(Q_1\) auf die jedesmalige Sehne fallen und die Curve \(C^{2}\) den Kreis \(B^{2}\) im betreffenden Puncte \(V_1\) oder \(V\) vierpunctig berührt (II.). Umgekehrt: „\Sp{Legt man an zwei ausser einander liegende beliebige Kreise \(A^{2}\) und \(N^{2}\) die zwei Paar gemeinschaftlichen Tangenten und zieht in dem einen oder anderen Kreise, etwa in \(N^{2}\), die beiden Berührungssehnen \(\mathfrak{r}^{0}\mathfrak{r}_1^{0}\) und \(\mathfrak{q}^{0}\mathfrak{q}_1^{0}\) der Tangentenpaare, beschreibt über der Strecke \(V_1V\), welche diese Sehnen in der Axe \(X\) begrenzen, den dritten Kreis \(B^{2}\), so haben die Kreise \(B^{2}\) und \(A^{2}\) den Kreis \(N^{2}\) zum Aehnlichkeitskreis.}“

\Head{\SecKey{II34-s4}§ 4.}
Wenn die gegebenen Kreise \(A^{2}\) und \(B^{2}\) einander schneiden, oder der eine ganz innerhalb des anderen liegt, so treten in Rücksicht der angegebenen Eigenschaften (\Go{or-II34-s3}{§ 3}) gewisse Aenderungen ein oder neue Umstände hinzu, zu deren Verständniss die Bedingungen für den beschreibenden Punct \(X_0\) (\Go{or-II34-s1}{§ 1}, I.) etwas umfassender gestellt werden müssen. Der allgemeinere Begriff ist, dass man die Potenzen des Punctes \(X_0\) in Bezug auf die Kreise ins Auge fasst (S. Bd. 1 S. 163 des \Name{Crelle}'schen Journals)\Fn{Cf. Bd. I, \Go{or-f-S1-22}{S. 22} dieser Ausgabe.}. Da nun die Potenz eines Punctes \(X_0\) in Bezug auf einen Kreis \(A^{2}\) sowohl \Sp{äussere} als \Sp{innere} sein kann, und als solche entweder durch das Quadrat der aus ihm an den Kreis gezogenen Tangente \(\alpha\), oder durch das Quadrat der halben kleinsten Sehne, etwa \(\alpha_1\), die durch ihn geht, repräsentirt wird, jenachdem der Punct \Sp{ausserhalb} oder \Sp{innerhalb} des Kreises liegt, so kann also bei zwei gegebenen Kreisen \(A^{2}\) und \(B^{2}\) ebensowohl auch nach dem Orte des Punctes gefragt werden, für welchen die Summe, \(\alpha_1+\beta_1\), oder der Unterschied, \(\alpha_1-\beta_1\) oder \(\beta_1-\alpha_1\), der durch ihn gehenden halben kleinsten Sehnen der Kreise einer gegebenen Länge \(l\) gleich sein soll; und alsdann lässt sich diese Bedingung mit der obigen über die Tangenten \(\alpha\) und \(\beta\) in die umfassendere Forderung vereinigen: „\Sp{Den Ort des Punctes \(X_0\) anzugeben, für welchen die (Quadrat-) Wurzeln der gleichartigen Potenzen in Bezug auf die gegebenen Kreise \(A^{2}\) und \(B^{2}\) eine gegebene Länge \(l\) entweder zur Summe oder zum Unterschiede haben.}“ Wenn nun auch die Oerter für innere und äussere Potenz getrennt bleiben, und demselben \(l\) nach jeder Art ein besonderer \NFolio{S2}{457}Kegelschnitt entspricht, so stehen beide Arten doch in einem gewissen Zusammenhang und ergänzen einander auf naturgemässe Weise. --- Ferner kann man ebenso den Ort desjenigen Punctes \(Y_0\) verlangen, für welchen die Summe oder Differenz der Wurzeln der \Sp{ungleichartigen} Potenzen (d. h. der Tangente an den einen Kreis und der halben kleinsten Sehne im anderen Kreise) der gegebenen Länge \(l\) gleich sein soll. In diesem Falle ist jedoch der verlangte Ort im Allgemeinen eine Curve vierten Grades.

Mit Bezug hierauf erleiden die obigen Eigenschaften bei der angedeuteten veränderten gegenseitigen Lage der gegebenen Kreise nachstehende Modificationen.

\Head{\SecKey{II34-s5}§ 5.}
I. Man lasse die beiden Kreise \(A^{2}\) und \(B^{2}\) (Taf. XXI \Go{or-fig-II34.1}{Fig. 1}) einander näher rücken, bis sie mit den Puncten \(U_1\) und \(V\) an einander stossen und sich in einem Puncte (\(U_1V\)) berühren, so fallen beide inneren Tangenten \(S\) und \(S_1\) auf die Linie \(L\), und diese wird die Berührungstangente der Kreise im Puncte (\(U_1V\)); in diesen Punct rückt auch der innere Aehnlichkeitspunct \(\mathfrak{x}_1\), sowie viele andere Puncte. Damit verschwindet jene erste Gruppe Hyperbeln, die \(Gr(H_1^{2})\) (\Go{or-II34-s3}{§ 3}, II.), indem ihr Endglied (\(SS_1\)) sich mit ihrem Anfangsgliede \(L\) vereinigt, oder sie reducirt sich auf dieses einzige Glied \(L\), welches jetzt zugleich das Anfangsglied der zweiten Gruppe, \(Gr(H_2^{2})\), ist. Diese Gruppe endet, wie zuvor, mit dem Paar äusserer Tangenten (\(RR_1\)); ebenso bleibt bei den übrigen Gruppen alles unverändert.

II. Wenn die Kreise \(A^{2}\) und \(B^{2}\) einander schneiden, wie in \Go{or-fig-II34.2}{Fig. 2} auf Taf. XXII, so geht die Linie \(L\) durch ihre Schnitte \(r\) und \(s\), und auch der Aehnlichkeitskreis \(N^{2} = \mathfrak{x}r\mathfrak{x}_1s\) geht durch dieselben. Die \(Gr(H_2^{2})\) beginnt hier wieder mit der Linie \(L\) und endet mit (\(RR_1\)); aber ihre Brennpuncte erfüllen nicht mehr den ganzen Aehnlichkeitskreis \(N^{2}\), sondern nur den Bogen \(r\mathfrak{x}s\) desselben. Die \(Gr(H_3^{2})\), sowie die \(Gr(E^{2})\) behalten ihre früheren Eigenschaften (\Go{or-II34-s3}{§ 3}, II.). Dagegen kommt jetzt eine neue Gruppe Ellipsen, etwa \(Gr(E_1^{2})\), hinzu, die durch innere Potenz (durch die halben Sehnen \(\alpha_1\), \(\beta_1\)) bestimmt werden, und welche innerhalb beider Kreise in dem krummlinigen Zweieck \(rVsU_1r\) liegen, also von jedem Kreise umschlossen und doppelt berührt werden, so dass die zweite oder kleine Axe jeder \(E_1^{2}\) auf die Axe \(X\) fällt. Diese \(Gr(E_1^{2})\) ist in gewissem Sinne als Fortsetzung der \(Gr(H_2^{2})\) anzusehen; nämlich der Uebergang findet durch die Linie \(L\) statt, welche beiden Gruppen angehört, indem die Strecke \(rs\) als eine \(E_1^{2}\), dagegen die beiden unendlichen Strecken jenseits \(r\) und \(s\) als eine \(H_2^{2}\) zu betrachten sind; und zwar entsprechen beide demselben Werthe von \(l\), nämlich \(l = 0\) oder beziehlich \(\alpha_1 = \beta_1\) und \(\alpha = \beta\); auch sind für beide die Puncte \(r\) und \(s\) als Hauptscheitel und zugleich als Brennpuncte anzusehen. Dadurch stehen die Brennpuncts-Oerter \NFolio{S2}{458}beider Gruppen in innigem Zusammenhang; sowie die Brennpuncte der \(Gr(H_2^{2})\) in dem Bogen \(r\mathfrak{x}s\), liegen die Brennpuncte der \(Gr(E_1^{2})\) in dem anderen Bogen \(r\mathfrak{x}_1s\) des Aehnlichkeitskreises \(N^{2}\), so dass die Endpuncte jeder zu der Strecke \(m_0\mathfrak{x}_1\) senkrechten Sehne des Bogens \(r\mathfrak{x}_1s\) zugleich die Brennpuncte einer \(E_1^{2}\) sind. Die Mittelpuncte der \(Gr(E_1^{2})\) liegen somit in der Strecke \(m_0\mathfrak{x}_1\). Lässt man die Länge \(l\) von \(l = 0\) an wachsen, so rückt der Mittelpunct \(E_1\) der Ortscurve \(E_1^{2}\) von \(m_0\) bis \(\mathfrak{x}_1\); hier erreicht \(l(= \alpha_1+\beta_1)\) ein bestimmtes Grenzmaximum und die Curve reducirt sich auf ihren Mittelpunct \(\mathfrak{x}_1\). In diesem Falle, wo also der Ort des Punctes \(X_0\) auf die einzige Lage in \(\mathfrak{x}_1\) beschränkt ist, stellt sich das genannte Maximum auch nur in den durch \(\mathfrak{x}_1\) gehenden halben kleinsten Sehnen dar, die beide in der zur Axe \(X\) senkrechten Geraden \(\mathfrak{ax}_1\mathfrak{b}\) liegen, so dass \(\mathfrak{x}_1\mathfrak{a}+\mathfrak{x}_1\mathfrak{b} = \mathfrak{ab}\) das Grenzmaximum von \(l\) ist. Also: „\Sp{Unter allen innerhalb beider Kreise \(A^{2}\) und \(B^{2}\) liegenden Puncten hat der innere Aehnlichkeitspunct \(\mathfrak{x}_1\) die Eigenschaft, dass die Summe der durch ihn gehenden kleinsten Sehnen ein Maximum ist.}“

\Figs{\OneFig{II34.2}{2}}
Die Puncte \(p\) und \(p_1\), \(q\) und \(q_1\), in welchen die Kreise \(A^{2}\), \(B^{2}\) von je einer inneren Ortscurve \(E_1^{2}\) berührt werden, sind ebenso durch Hülfskreise zu construiren, wie oben (\Go{or-II34-s3}{§ 3}, II.), sobald die Länge \(l\) gegeben ist. Nämlich, wird z. B. im Kreise \(B^{2}\) eine Sehne gezogen, deren Länge gleich \(2l\) ist und deren Mitte \(b_0\) heissen mag, so schneidet der mit \(Bb_0\) um \(B\) beschriebene Kreis \(B_0^{2}\) den Kreis \(A^{2}\) in den verlangten Berührungspuncten \(p\) und \(p_1\). So sind ferner auch die Grenzen, wo die reelle Berührung aufhört, analogerweise anzugeben, wie oben. Wird die halbe kleinste Sehne, die im Kreise \(A^{2}\) durch den Punct \(V\) geht, durch \(v\), und die halbe kleinste Sehne, die im Kreise \(B^{2}\) durch den Punct \(U_1\) geht, durch \(u_1\) bezeichnet, so berührt die Curve \(E_1^{2}\) den Kreis \(A^{2}\) oder \(B^{2}\) nur so lange reell, als die Länge \(l\) beziehlich kleiner als \(u_1\) oder \(v\) ist, und ist gerade \(l = u_1\) oder \(l = v\), so werden die Kreise in den Puncten \(U_1\) oder \(V\) vierpunctig berührt und sind Krümmungskreise der Curve. Wenn Radius \(a > b\), so ist \(v > u_1\), und dann beginnt die imaginäre Berührung mit \(A^{2}\) früher als mit \(B^{2}\). --- Man denke sich eine Curve \(E_1^{2}\), welche die Kreise \(A^{2}\), \(B^{2}\) in reellen Puncten \(p\) und \(p_1\), \(q\) und \(q_1\) berührt, so findet für alle Puncte \(X_0\) in den beiden Bogen der \(E_1^{2}\), welche zwischen den Berührungspuncten verschiedener Kreise, also in den Bogen \(pq\) und \(p_1q_1\) liegen, stets Summe, \(\alpha_1+\beta_1 = l\), dagegen für die Bogen \(pp_1\) und \(qq_1\), welche von den Berührungspuncten des nämlichen Kreises begrenzt werden, stets Unterschied, beziehlich \(\beta_1-\alpha_1 = l\) und \(\alpha_1-\beta_1 = l\), statt. Werden die Puncte \(p\) und \(p_1\) imaginär, ist \(l > u_1\) und \(l < v\), so wird \(E_1^{2}\) durch die Puncte \(q\) und \(q_1\) in zwei Bogen getheilt, wovon demjenigen, welcher dem Puncte \(U_1\) näher liegt, Summe, \(\alpha_1+\beta_1\), dagegen dem anderen näher an \(V\) liegenden Unterschied, \(\alpha_1-\beta_1\), entspricht. Sind alle vier Berührungen imaginär, so \NFolio{S2}{459}findet für alle Puncte \(X_0\) in \(E_1^{2}\) nur Summe, \(\alpha_1+\beta_1 = l\), statt. Gleiches konnte auch oben (\Go{or-II34-s3}{§ 3}, II.) über die \(Gr(E^{2})\) bemerkt werden, und ebenso ist bei den verschiedenen Gruppen Hyperbeln das ungleiche Verhalten ihrer Bogen in dieser Hinsicht leicht näher anzugeben.

III. Dringt der Kreis \(B^{2}\) tiefer in den Kreis \(A^{2}\) hinein, bis der Punct \(V_1\) in \(U_1\) zu liegen kommt und die Kreise einander nur noch in einem Puncte (\(U_1V_1\)) berühren, so fallen die äusseren gemeinschaftlichen Tangenten \(R\) und \(R_1\) auf die Linie \(L\), und diese wird die Berührungstangente der Kreise im Puncte (\(U_1V_1\)), auch ist dieselbe als der letzte Rest der jetzt auch verschwundenen zweiten Gruppe Hyperbeln, \(Gr(H_2^{2})\), sowie zugleich als das Anfangsglied der dritten Gruppe, \(Gr(H_2^{2}\Sic{176})\), anzusehen. Nebst den Schnitten \(r\) und \(s\) rückt auch der äussere Aehnlichkeitspunct \(\mathfrak{x}\) in den Punct (\(U_1V_1\)), so dass der Aehnlichkeitskreis \(N^{2}\) sich mit den gegebenen Kreisen in demselben berührt. Die innere Gruppe Ellipsen, \(Gr(E_1^{2})\), wird hier vollständiger, ihre Brennpuncte erfüllen den ganzen Aehnlichkeitskreis und ihre Mittelpuncte dessen Durchmesser \(\mathfrak{xx}_1\). Das Anfangsglied der \(Gr(E_1^{2})\), entsprechend dem Werthe \(l = 0\), besteht aus dem Puncte (\(U_1V_1\)); ausser ihm kann keine andere \(E_1^{2}\) den Kreis \(A^{2}\) reell berühren, gleichwie der Kreis \(B^{2}\) von keiner äusseren Ortscurve reell berührt wird, ausser von der Linie \(L\). Ebenso reducirt sich das Endglied der \(Gr(E_1^{2})\) auf den Punct \(\mathfrak{x}_1\), wenn \(l\) sein Grenzmaximum erreicht, wie vorhin (II.).

IV. Befindet sich endlich der Kreis \(B^{2}\) ganz innerhalb des Kreises \(A^{2}\), wie in \Go{or-fig-II34.3}{Fig. 3} auf Taf. XXII, so liegt die Linie \(L\) in bestimmter Entfernung jenseits beider Kreise, wogegen die Aehnlichkeitspuncte \(\mathfrak{x}\) und \(\mathfrak{x}_1\), so wie der Aehnlichkeitskreis \(N^{2}\) innerhalb des Kreises \(B^{2}\) liegen. Hier beginnt die noch fortbestehende \(Gr(H_3^{2})\) mit der Linie \(L\) bei dem Werthe \(l = 0\), und endet bei \(l = AB\) mit der Parabel \(P^{2}\), welche zugleich der Anfang der \(Gr(E^{2})\) ist, die mit \(E_{\infty}^{2}\) endet, wie oben (\Go{or-II34-s3}{§ 3}, II.). Was dagegen die inneren Ortscurven betrifft, so beginnt die \(Gr(E_1^{2})\) mit dem äusseren Aehnlichkeitspunct \(\mathfrak{x}\), und zwar bei demjenigen Werthe von \(l\), welcher das Minimum der Differenz \(\alpha_1-\beta_1\) ist. Nämlich dies beruht auf dem folgenden Satze: „\Sp{Unter allen innerhalb des Kreises \(B^{2}\) liegenden Puncten \(X_0\) hat der äussere Aehnlichkeitspunct \(\mathfrak{x}\) die Eigenschaft, dass die Differenz der durch ihn gehenden kleinsten Sehnen \(2\alpha_1\) und \(2\beta_1\) ein Minimum ist.} Die in \(\mathfrak{x}\) zu der Axe \(X\) rechtwinkelige Gerade \(\mathfrak{abx}\) enthält diese zwei besonderen Sehnen, so dass also \(\mathfrak{xa}-\mathfrak{xb} = \mathfrak{ab}\) gerade der genannte Werth von \(l\) ist, für welchen die erste \(E_1^{2}\) sich auf den Punkt \(\mathfrak{x}\) reducirt. Eben so reducirt sich das Endglied der \(Gr(E_1^{2})\) auf den inneren Aehnlichkeitspunct \(\mathfrak{x}_1\) und entspricht demjenigen Werthe von \(l\), welcher das Maximum der Summe \(\alpha_1+\beta_1\) ist und sich in der in \(\mathfrak{x}_1\) zu \(X\) rechtwinkligen Geraden \(\mathfrak{a}_1\mathfrak{x}_1\mathfrak{b}_1\) unter \(\mathfrak{x}_1\mathfrak{a}_1+\mathfrak{x}_1\mathfrak{b}_1 = \mathfrak{a}_1\mathfrak{b}_1\) \NFolio{S2}{460}darstellt, wie oben (II.). Für die \(Gr(E_1^{2})\) hat somit die Länge \(l\) den Spielraum von \(l = \mathfrak{ab}\) bis \(l = \mathfrak{a}_1\mathfrak{b}_1\).

\Figs{\OneFig{II34.3}{3}}
Bei der gegenwärtigen Lage kann der Kreis \(A^{2}\) nur von den äusseren Ortscurven \(Gr(H_3^{2})\) und \(Gr(E^{2})\), hingegen der Kreis \(B^{2}\) nur von den inneren \(Gr(E_1^{2})\) reell berührt werden. Die Grenzen, wo beiderseits die reelle Berührung beginnt und aufhört, sind gleicherweise bestimmt, wie oben, und ebenso sind bei gegebener Länge \(l\), die Berührungspuncte durch das bereits angegebene Verfahren leicht zu construiren. Ein Nebenumstand, betreffend die äusseren Ortscurven, soll hier noch hervorgehoben werden.

Ob von der \(Gr(H_3^{2})\) ein Theil zu reeller Berührung mit dem Kreise \(A^{2}\) gelangt, oder nicht, hängt davon ab, ob \(u_1 < AB\) oder \(u_1 > AB\), d. h. ob die aus dem Puncte \(U_1\) (der von allen Puncten in \(A^{2}\) dem Kreise \(B^{2}\) am nächsten liegt) an den Kreis \(B^{2}\) gezogene Tangente \(u_1\) (\Go{or-II34-s3}{§ 3}, I.) kleiner oder grösser als \(AB\) ist. Ist gerade \(u_1 = AB\), so berührt allein das letzte Glied der \(Gr(H_3^{2})\), die Parabel \(P^{2}\), den Kreis \(A^{2}\) noch reell, und zwar in \(U_1\) vierpunctig. Ist hingegen \(u_1 < A\Sic{177}B\), so folgen nach der \(P^{2}\) auch noch eine bestimmte Abtheilung Ellipsen von der \(Gr(E^{2})\), welche nicht reell berühren, und die zur Unterscheidung durch \(Gr(E_{-}^{2})\) bezeichnet werden sollen. Für alle Puncte \(X_0\) in einer solchen Ellipse \(E_{-}^{2}\) findet nur Differenz \(\beta-\alpha = l\) statt (dasselbe gilt in diesem Falle auch von jeder \(H_3^{2}\)). Die \(Gr(E_{-}^{2})\) entsprechen den Werthen von \(l = AB\) bis \(l = u_1\). Im letzteren Falle, bei \(l = u_1\), entsteht diejenige Ellipse, welche den Kreis \(A^{2}\) in \(U_1\) vierpunctig berührt, und für deren ganzen Umfang wohl noch Differenz \(\beta-\alpha = l\) statt hat, aber die dennoch zugleich der Anfang der reell berührenden Ellipsen \(E^{2}\) ist. Von da ab, wenn \(l\) wächst, berüht\Sic{178} \(E^{2}\) den Kreis \(A^{2}\) in zwei reellen Puncten \(p\) und \(p_1\), durch welche sie in zwei Bogen getheilt wird, wovon demjenigen, der den Punct \(U_1\) umspannt, Summe \(\alpha+\beta\), dagegen dem anderen, über \(U\), Differenz \(\beta-\alpha\) entspricht. Wird \(l = u\) (Tangente aus \(U\) an \(B^{2}\)), so tritt die letzte reell berührende \(E^{2}\) ein, die den Kreis \(A^{2}\) in \(U\) vierpunctig berührt, und für deren ganzen Umfang nur Summe \(\alpha+\beta\) stattfindet. Von hier ab, wenn \(l\) fortwächst bis zu \(l = \infty\), entsteht in \(Gr(E^{2})\) eine neue Abtheilung von solchen Ellipsen, etwa \(Gr(E_{+}^{2})\), welche den Kreis \(A^{2}\) auch nicht reell berühren, aber für deren ganzen Umfang nur allein Summe \(\alpha+\beta\) vorkommt. Somit giebt es unter der Voraussetzung, dass \(u_1 > AB\), in der \(Gr(E^{2})\) zwei getrennte Abtheilungen, \(Gr(E_{-}^{2})\) und \(Gr(E_{+}^{2})\), welche beide den Kreis \(A^{2}\) umschliessen und imaginär berühren, aber dennoch darin sich wesentlich unterscheiden, dass für die ersten nur Unterschied \(\beta-\alpha\), hingegen für die anderen nur Summe \(\alpha+\beta\) vorkommt. Dieses verschiedene Verhalten wird durch folgende nähere Beziehung der beiden Kreise zu den respectiven Curven aufgeklärt. Man bezeichne allgemein die Brennpuncte einer Ellipse durch \(f\) und \(f_1\) und die Krümmungsmittelpuncte der Scheitel ihrer Haupt-Axe \NFolio{S2}{461}durch \(k\) und \(k_1\), so liegen die letzteren Puncte zwischen jenen, und zwar soll \(k\) näher an \(f\) und \(k_1\) näher an \(f_1\) liegen. Die Mittelpuncte aller Kreise, welche die Ellipse imaginär doppelt berühren, fallen in die Strecken \(fk\) und \(f_1k_1\) (S. Bd. 37 S. 175 des \Name{Crelle}'schen Journals)\Fn{Cf. Bd. II, \Go{or-f-S2-404}{S. 404} dieser Ausgabe.}. Hiernach lässt sich das Verhalten der \(Gr(E_{-}^{2})\) und \(Gr(E_{+}^{2})\) gegen die gegebenen Kreise \(A^{2}\) und \(B^{2}\), wie folgt, näher angeben:

„\Sp{Bei jeder Ellipse \(E_{-}^{2}\) liegen die Mittelpuncte \(A\) und \(B\) der Kreise beide in der nämlichen Strecke \(fk\) oder \(f_1k_1\), wogegen bei jeder Ellipse \(E_{+}^{2}\) dieselben in verschiedenen Strecken liegen, der eine in \(fk\) und der andere in \(f_1k_1\).}“

Auch ergiebt sich aus Allem der folgende Satz:

„\Sp{Zu zwei in einander liegenden gegebenen Kreisen \(A^{2}\) und \(B^{2}\) kann es nur dann solche Ortscurven \(E_{-}^{2}\) geben, für deren ganzen Umfang nur allein Differenz \(\beta-\alpha = l\) stattfindet, wenn \(u_1 > AB\) ist, und dabei hat alsdann die Länge \(l\) den Spielraum von \(l = AB\) bis \(l = u_1\).}“ Und umgekehrt: „\Sp{Beschreibt man in eine gegebene Ellipse zwei solche, sie imaginär doppelt berührende Kreise, deren Mittelpuncte beide in der nämlichen Strecke \(fk\) oder \(f_1k_1\) liegen, so findet für alle Puncte \(X_0\) in der Ellipse dieselbe constante Differenz \(\beta-\alpha = l\) statt, und es ist allemal \(u_1 > AB\), die Constante \(l\) aber grösser als \(AB\) und kleiner als \(u_1\).}“

\Head{\SecKey{II34-s6}§ 6.}
Aus der vorhergehenden Betrachtung ist leicht zu ermessen, dass, wenn in einer Ebene drei beliebige Kreise \(A^{2}\), \(B^{2}\) und \(D^{2}\), deren Mittelpuncte \(A\), \(B\) und \(D\) in derselben Geraden \(X\) liegen, gegeben sind, dann im Allgemeinen immer ein solcher Kegelschnitt \(C^{2}\) möglich ist, welcher in Rücksicht je zweier Kreise eine ihnen zugehörige Ortscurve ist, und welcher somit jeden Kreis doppelt berührt. Die jedem Kreispaar entsprechende Länge \(l\) ist unter anderem, wie folgt, zu bestimmen.

Sind \(a\), \(b\) und \(d\) die Radien der Kreise, werden die Abstände ihrer Mittelpuncte von einander, nämlich \(AB = 2\mathfrak{d}\), \(AD = 2\mathfrak{b}\) und \(BD = 2\mathfrak{a}\) gesetzt, und wird die Länge \(l\) für die Kreispaare \(A^{2}\) und \(B^{2}\), \(A^{2}\) und \(D^{2}\), \(B^{2}\) und \(D^{2}\) beziehlich durch \(2\lambda\), \(2\lambda_1\), \(2\lambda_2\) bezeichnet, so hat man, wenn \(B\) zwischen \(A\) und \(D\) liegt, die Relation
\[\begin{aligned} \lambda &= \frac{\mathfrak{d}}{\mathfrak{ab}}(\mathfrak{a}a^{2}-\mathfrak{b}b^{2}+\mathfrak{d}d^{2}+\mathfrak{abd}), \\ \lambda_1 &= \frac{\mathfrak{b}}{\mathfrak{ad}}(\mathfrak{a}a^{2}-\mathfrak{b}b^{2}+\mathfrak{d}d^{2}+\mathfrak{abd}), \\ \lambda_2 &= \frac{\mathfrak{a}}{\mathfrak{bd}}(\mathfrak{a}a^{2}-b\mathfrak{b}^{2}\Sic{179}+\mathfrak{d}d^{2}+\mathfrak{abd}). \end{aligned}\]

\NFolio{S2}{462}\Head{\SecKey{II34-s7}§ 7.}
Wird nun ferner in Rücksicht auf zwei gegebene Kreise \(A^{2}\) und \(B^{2}\) der Ort desjenigen Punctes \(Y_0\) verlangt, für welchen die Wurzeln der ungleichnamigen Potenzen eine gegebene Länge \(l\) entweder zur Summe (\(\alpha+\beta_1\) oder \(\beta+\alpha_1\)) oder zum Unterschiede (\(\alpha-\beta_1\), \(\beta_1-\alpha\) oder \(\beta-\alpha_1\), \(\alpha_1-\beta\)) haben soll (\Go{or-II34-s4}{§ 4}), wobei also der Punct \(Y_0\) nothwendigerweise jedesmal innerhalb des einen und ausserhalb des anderen Kreises liegen muss, so findet man, dass dieser Ort im Allgemeinen eine Curve vierten Grades ist, gleich \(C^{4}\), welche jeden der beiden Kreise in vier Puncten berührt (reell oder imaginär), die gleicherweise durch concentrische Hülfskreise (\(B_0^{2}\) und \(A_0^{2}\)) leicht zu construiren sind, wie bei der obigen Betrachtung (\Go{or-II34-s3}{§ 3}, II. und \Go{or-II34-s5}{§ 5}, II.).

Wenn jedoch hierbei insbesondere \(l = 0\) sein soll, d. h. wenn nur der Ort desjenigen Punctes \(Y_0\) verlangt wird, welcher in Rücksicht der beiden Kreise ungleichnamige aber gleiche Potenzen hat, \(\alpha = \beta_1\) oder \(\beta = \alpha_1\), so reducirt sich die Curve \(C^{4}\) auf einen doppelten Kreis, indem die beiden Theile, aus denen sie sonst besteht, für diesen Fall zusammenfallen und einen einzigen Kreis bilden, etwa \(C_0^{2}\). Dieser Kreis \(C_0^{2}\) ist auch dadurch bestimmt, dass er den oft genannten Punct \(M\), die Mitte von \(AB\), zum Mittelpunct und mit den gegebenen Kreisen die Linie \(L\) gemeinschaftlich zum Ort der gleichen Potenzen hat. Wenn daher die gegebenen Kreise \(A^{2}\) und \(B^{2}\) einander schneiden, wie in \Go{or-fig-II34.2}{Fig. 2} auf Taf. XXII, so geht auch \(C_0^{2}\) durch ihre Schnitte \(r\) und \(s\); befindet sich \(B^{2}\) ganz innerhalb \(A^{2}\), wie in \Go{or-fig-II34.2}{Fig. 2}\Sic{180} auf Taf. XXII, so liegt \(C_0^{2}\) in dem Raume zwischen \(B^{2}\) und \(A^{2}\); und liegen endlich \(A^{2}\) und \(B^{2}\) ausser einander, wie in \Go{or-fig-II34.1}{Fig. 1} auf Taf. XXI, aber so, dass \(M\) innerhalb \(A^{2}\) fällt, so kann der Kreis \(C_0^{2}\) auch noch reell sein und liegt dann ganz innerhalb \(A^{2}\). Aus diesen Angaben ergiebt sich der folgende Satz:

„\Sp{Der Ort der ungleichnamigen gleichen Potenzen zweier gegebenen Kreise \(A^{2}\) und \(B^{2}\) ist ein bestimmter dritter Kreis \(C_0^{2}\), dessen Mittelpunct \(M\) die Mitte der die Mittelpuncte der gegebenen Kreise verbindenden Geraden \(AB\) ist, und welcher mit diesen Kreisen den Ort der gleichen (und gleichnamigen) Potenzen, die Linie \(L\), gemein hat.}“ Oder unter anderer Auffassung auch so: „\Sp{Der Ort des Mittelpunctes \(Y_0\) desjenigen Kreises \(Y_0^{2}\), welcher von dem einen gegebenen Kreise, \(A^{2}\) oder \(B^{2}\), gleichviel von welchem, rechtwinklig und von dem jedesmaligen anderen im Durchmesser geschnitten wird, ist ein bestimmter Kreis \(C_0^{2}\), dessen Mittelpunct \(M\) die Mitte von \(AB\) ist, und welcher mit den gegebenen Kreisen eine (reelle oder ideelle) gemeinschaftliche Secante \(L\) hat.}“

\NFolio{S2}{463}Wenn ferner die gegebenen Kreise \(A^{2}\) und \(B^{2}\) insbesondere concentrisch sind, so zerfällt die Curve \(C^{4}\) bei jeder gegebenen Länge \(l\) in zwei mit jenen concentrische Kreise \(C^{2}\) und \(C_1^{2}\), deren Radien \(c\) und \(c_1\) dem Gesetz unterworfen sind, dass stets
\[c^{2}+c_1^{2} = a^{2}+b^{2}\]
ist, d. h., \Sp{dass die Summe der Quadrate dieser Radien constant, und zwar der Summe der Quadrate der Radien der gegebenen Kreise \(A^{2}\) und \(B^{2}\) gleich ist,} in welche letztere jene Kreise \(C^{2}\) und \(C_1^{2}\) auch in der That übergehen, wenn \(l = u = u_1\) wird (\Go{or-II34-s3}{§ 3}, I.). --- Für \(l = 0\) fallen die Kreise \(C^{2}\) und \(C_1^{2}\) auf einander, bilden den vorgenannten Kreis \(C_0^{2}\), für dessen Radius \(c_0\) man hat
\[2c_0^{2} = a^{2}+b^{2}.\]

\Head{\SecKey{II34-s8}§ 8.}
Die obige Betrachtung führte auf eine unendliche Schaar Curven zweiten Grades, \(S(C^{2})\), welche die zwei gegebenen Kreise \(A^{2}\) und \(B^{2}\) doppelt berühren; allein diese Schaar umfasst nicht alle Kegelschnitte, welche die Kreise doppelt berühren, vielmehr giebt es im Allgemeinen noch zwei andere Schaaren, die diese Eigenschaft auch besitzen. Ueber die beiden letzteren Kegelschnittschaaren sollen hier noch einige bemerkenswerthe Umstände angedeutet werden.

Die gegebenen Kreise haben (wie jede zwei in gleicher Ebene liegende Kegelschnitte) ein gemeinschaftliches Trippel zugeordneter Pole \(x\), \(y\) und \(z\), sowie auch ein gemeinschaftliches Trippel conjugirter Polaren \(X\), \(Y\) und \(Z\); jene sind die Ecken und diese die respectiven Gegenseiten des nämlichen Dreiecks. Einer der drei Pole, etwa \(x\), liegt im Unendlichen, und zwar nach der Richtung der Linie \(L\), als deren unendlich entfernter Punct er anzusehen ist; derselbe ist stets reell, wogegen die beiden anderen, \(y\) und \(z\), gleichzeitig \Sp{imaginär} oder \Sp{reell} sind, jenachdem die Kreise einander \Sp{schneiden} oder \Sp{nicht}, nämlich sie sind zugleich die Schnitte der Axe (oder Polare) \(X\) mit jedem Kreise, welcher die beiden gegebenen Kreise \(A^{2}\) und \(B^{2}\) rechtwinklig schneidet; oder wofern die letzteren Kreise ausser einanderliegen, wie in \Go{or-fig-II34.1}{Fig. 1} auf Taf. XXI, so sind die Pole \(y\) und \(z\) zugleich die Schnitte der Diagonale \(\mathfrak{xx}_1 = X\) mit den beiden anderen Diagonalen \(\mathfrak{zz}_1 = Z\) und \(\mathfrak{yy}_1 = Y\) des durch die vier gemeinschaftlichen Tangenten gebildeten Vierseits \(RR_1SS_1\). Zu diesen drei Polen haben nun die erwähnten drei Kegelschnittschaaren nachstehende wesentliche Beziehung.

Die obigen Ortscurven, \(S(C^{2})\), haben Bezug auf den Pol \(x\) und sollen daher durch \(S(C_x^{2})\) bezeichnet werden; nämlich die Berührungssehnen \(pp_1\) und \(qq_1\) jeder Curve \(C_x^{2}\) sind der Linie \(L\) parallel und gehen daher mit \NFolio{S2}{464}ihr nach dem Pole \(x\) (\Go{or-II34-s3}{§ 3}, IV.). --- Nun giebt es eine zweite Schaar Kegelschnitte, \(S(C_y^{2})\), welche die gegebenen Kreise doppelt berühren, und welche sich gleicherweise auf den Pol \(y\) beziehen, indem nämlich die Berührungssehnen \(pp_1\) und \(qq_1\) jeder Curve \(C_y^{2}\) durch diesen Pol gehen. Und ebenso giebt es eine dritte Kegelschnittschaar, \(S(C_z^{2})\), welche die gegebenen Kreise doppelt berühren, und bei welchen die Berührungssehnen \(pp_1\) und \(qq_1\) stets durch den Pol \(z\) gehen. Von den beiden letzteren Kegelschnittschaaren sind unter anderen folgende interessante Eigenschaften anzugeben:

1) „\Sp{Die Berührungssehnen \(pp_1\) und \(qq_1\) jeder Curve \(C_y^{2}\) sowie jeder Curve \(C_z^{2}\) sind stets zu einander rechtwinklig; und umgekehrt: zieht man durch den Pol \(y\) oder \(z\) irgend zwei zu einander rechtwinklige Secanten \(pp_1\) und \(qq_1\) beider Kreise \(A^{2}\) und \(B^{2}\), so werden diese in den zwei Paar Schnittpuncten \(p\) und \(p_1\), \(q\) und \(q_1\) allemal von einer Curve \(C_y^{2}\) oder \(C_z^{2}\) berührt.}“

2) „\Sp{Von den beiden Axen jeder Curve \(C_y^{2}\) oder \(C_z^{2}\) geht die eine durch den Mittelpunct \(A\) und die andere durch den Mittelpunct \(B\). Folglich ist der Ort der Mittelpuncte beider Schaaren, \(S(C_y^{2})\) und \(S(C_z^{2})\), ein und derselbe Kreis \(M_0^{2}\), welcher die Strecke \(AB\) zum Durchmesser hat (\Go{or-II34-s3}{§ 3}, I.), so dass also jeder Punct dieses Kreises zugleich der Mittelpunct sowohl einer Curve \(C_y^{2}\) als einer Curve \(C_z^{2}\) ist, und dass die Axen dieser beiden Curven auf einander fallen.}“

3) „\Sp{Die \(S(C_y^{2})\) sowohl als die \(S(C_z^{2})\) sind unter sich ähnlich; und zwar verhalten sich die Quadrate der Axen jeder \(C_y^{2}\), wie die Abstände des Pols \(y\) von den Mittelpuncten \(A\) und \(B\); und ebenso verhalten sich die Quadrate der Axen jeder \(C_z^{2}\), wie die Strecken \(zA\) und \(zB\). Nämlich so: sind \(\alpha\), \(\beta\) die halben Axen einer \(C_y^{2}\), und geht \(\alpha\) durch \(A\) und \(\beta\) durch \(B\), so ist}
\[\alpha^{2}:\beta^{2} = yA:yB;\]
\Sp{und sind ebenso \(\alpha_1\), \(\beta_1\) die halben Axen einer \(C_z^{2}\) und gehen dieselben beziehlich durch \(A\), \(B\), so ist}
\[\alpha_1^{2}:\beta_1^{2} = zA:zB.\]
\Sp{Da nun \(y\) und \(z\) conjugirte Pole in Rücksicht beider Kreise \(A^{2}\) und \(B^{2}\) sind, so dass}
\[Ay.Az = a^{2}, \text{ und } Bz.By = b^{2}\]
\Sp{ist, so ergiebt sich aus beiden vorstehenden Proportionen die folgende:}
\[\alpha\alpha_1:\beta\beta_1 = a:b,\]
\Sp{das heisst: In Rücksicht je zweier Curven \(C_y^{2}\) und \(C_z^{2}\) aus beiden Schaaren verhält sich das Rechteck unter den Axen, die durch \(A\) gehen, zum Rechteck unter den Axen, die durch \(B\) gehen, wie der Radius \(a\) des Kreises \(A^{2}\) zum Radius \(b\) des Kreises \(B^{2}\).}“

\NFolio{S2}{465}4) „\Sp{Der Ort der Brennpuncte jeder der beiden Schaaren, wie etwa der \(S(C_y^{2})\), besteht im Allgemeinen aus zwei Kreisen \(A_y^{2}\) und \(B_y^{2}\), welche mit den gegebenen Kreisen dieselben Mittelpuncte \(A\) und \(B\) haben, und welche entweder einander rechtwinklig schneiden, oder von denen der eine den anderen im Durchmesser schneidet. Geht die Haupt-Axe einer Curve \(C_y^{2}\) durch \(A\) oder \(B\), so liegen ihre Brennpuncte \(f\) und \(f_1\) beziehlich im Kreise \(B_y^{2}\) oder \(A_y^{2}\). Das Rechteck unter den Abständen jedes Paares Brennpuncte \(f\) und \(f_1\) von dem Puncte \(A\) sowohl als von dem Puncte \(B\) ist constant, und zwar gleich dem Quadrat des Radius \(a_y\) oder \(b_y\) des zugehörigen Kreises \(A_y^{2}\) oder \(B_y^{2}\), also}
\[Af.Af_1 = a_y^{2}, \text{ und } Bf.Bf_1 = b_y^{2}.\]
\Sp{Ebenso liegen die Brennpuncte der \(S(C_z^{2})\) in zwei Kreisen \(A_z^{2}\) und \(B_z^{2}\), mit denen es gleiche Bewandtniss hat.}“

5) „\Sp{Zieht man zwischen den zwei Paar Puncten \(p\) und \(p_1\), \(q\) und \(q_1\), in welchen jede Curve \(C_y^{2}\) die gegebenen Kreise \(A^{2}\), \(B^{2}\) berührt, die vier Wechselsehnen \(pq\), \(pq_1\), \(p_1q\) und \(p_1q_1\), so berühren alle diese Sehnen einen und denselben bestimmten Kegelschnitt, etwa \(Y^{2}\), welcher den Pol \(y\) zum Brennpunct und mit den Kreisen die vier (reellen oder imaginären) Tangenten \(R\), \(R_1\), \(S\) und \(S_1\) gemein hat, und dessen Brennpuncte \(y\) und (der noch unbekannte) \(y_1\) zu den Puncten \(A\) und \(B\) zugeordnet harmonisch sind. Jede Wechselsehne bildet in den Kreisen \(A^{2}\) und \(B^{2}\) zwei Sehnen, etwa \(s\) und \(s_1\); das Verhältniss dieser Sehnen ist für alle Wechselsehnen dasselbe, \(s:s_1 = k\) constant. --- Ebenso berühren die Wechselsehnen der \(S(C_z^{2})\) einen bestimmten Kegelschnitt \(Z^{2}\), welcher \(z\) zum Brennpunct und mit den Kreisen \(A^{2}\), \(B^{2}\) dieselben vier Tangenten gemein hat, und dessen Brennpuncte \(z\) und \(z_1\) zu den Puncten \(A\) und \(B\) zugeordnet harmonisch sind. Auch bilden die Wechselsehnen in den Kreisen solche Sehnen \(s\) und \(s_1\), deren Verhältniss constant, jedoch von dem vorigen verschieden ist, \(s:s_1 = k_1\) constant.}“

6) „\Sp{Sind \(P\) und \(P_1\), \(Q\) und \(Q_1\) die Berührungstangenten der Kreise \(A^{2}\), \(B^{2}\) mit einer Curve \(C_y^{2}\) (\Go{or-II34-s3}{§ 3}, IV.), so liegen die Schnitte \(PP_1 = \mathfrak{p}\) und \(QQ_1 = \mathfrak{p}_1\) allemal in der Polare \(Y\), und alle Paare \(\mathfrak{p}\) und \(\mathfrak{p}_1\) bilden ein Puncten-System (Involution). Dagegen ist der Ort der vier Wechselschnitte \(PQ\) und \(P_1Q_1\), \(PQ_1\) und \(P_1Q\), oder \(\mathfrak{q}\) und \(\mathfrak{q}_1\), \(\mathfrak{r}\) und \(\mathfrak{r}_1\) (\Go{or-II34-s3}{§ 3}, IV.) ein bestimmter Kreis \(N_y^{2}\), welcher durch dasselbe Paar Gegenecken \(\mathfrak{y}\) und \(\mathfrak{y}_1\) geht wie \(Y\), und welcher mit den Kreisen \(A^{2}\) und \(B^{2}\) die Linie \(L\) zur gemeinschaftlichen Secante hat, so dass sein Mittelpunct \NFolio{S2}{466}\(N_y\) auch in der Axe \(X\) liegt. --- Ganz analog verhält es sich in dieser Hinsicht mit der \(S(C_z^{2})\).}“

Um den Einfluss der verschiedenen gegenseitigen Lage der gegebenen Kreise auf die angegebenen Eigenschaften zu zeigen, wollen wir die Kreise in ihren wesentlichsten Lagen, nämlich wo sie ausser einander liegen, und wo \(B^{2}\) ganz innerhalb \(A^{2}\) liegt, noch etwas näher betrachten. Beim Zwischenfalle, wo die Kreise einander schneiden, sind \(S(C_y^{2})\) und \(S(C_z^{2})\) imaginär.

I. „\Sp{Liegen die Kreise ausser einander, wie in \Go{or-fig-II34.1}{Fig. 1} auf Taf. XXI, so bestehen beide Schaaren, \(S(C_y^{2})\) und \(S(C_z^{2})\), aus Hyperbeln \(S(H_y^{2})\) und \(S(H_z^{2})\), jede Schaar unter sich ähnlich. Die um die Puncte \(A\) und \(B\) beschriebenen Kreise \(A_y^{2}\) und \(B_y^{2}\), welche die Brennpuncte der \(S(H_y^{2})\) enthalten, schneiden einander in den Gegenecken \(\mathfrak{y}\) und \(\mathfrak{y}_1\) des Vierseits \(RR_1SS_1\) rechtwinklig; und ebenso schneiden sich andererseits die Kreise \(A_z^{2}\) und \(B_z^{2}\) in den Ecken \(\mathfrak{z}\) und \(\mathfrak{z}_1\) rechtwinklig. --- Liegt der Mittelpunct einer \(H_y^{2}\) in dem Bogen \(\mathfrak{yz}A\mathfrak{z}_1\mathfrak{y}_1\) des Kreises \(M_0^{2}\), so umschliesst dieselbe den Kreis \(B^{2}\), und somit geht ihre Haupt-Axe durch den Punct \(B\) und schneidet den Kreis \(A_y^{2}\) in ihren Brennpuncten \(f\) und \(f_1\). Liegt hingegen der Mittelpunct einer \(H_y^{2}\) in dem anderen Bogen \(\mathfrak{y}B\mathfrak{y}_1\), so umschliesst sie den Kreis \(A^{2}\); ihre Haupt-Axe geht durch \(A\), und ihre Brennpuncte liegen im Kreise \(B_y^{2}\). Der Uebergang von der einen Abtheilung zur anderen findet durch die Tangentenpaare (\(RS_1\)) und (\(R_1S\)) statt, welche specielle \(H_y^{2}\) sind und beziehlich \(\mathfrak{y}\) und \(\mathfrak{y}_1\) zu Mittelpuncten haben. Ganz ähnlich verhält es sich mit den Hyperbeln \(H_z^{2}\). --- Die Asymptoten jeder \(H_y^{2}\) gehen durch die festen Ecken \(\mathfrak{z}\) und \(\mathfrak{z}_1\); und ebenso gehen die Asymptoten jeder \(H_z^{2}\) durch die Ecken \(\mathfrak{y}\) und \(\mathfrak{y}_1\).}“

II. „\Sp{Liegt der Kreis \(B^{2}\) ganz innerhalb \(A^{2}\), wie in \Go{or-fig-II34.3}{Fig. 3} auf Taf. XXII, so bestehen beide Schaaren \(S(C_y^{2})\) und \(S(C_z^{2})\) aus Ellipsen, also \(S(E_y^{2})\) und \(S(E_z^{2})\). Jede \(E_y^{2}\) umschliesst den Kreis \(B^{2}\) und wird vom Kreise \(A^{2}\) umschlossen, so dass also ihre Haupt-Axe stets durch den Punct \(B\) geht, und ihre Brennpuncte \(f\) und \(f_1\) immer in demselben bestimmten Kreise \(A_y^{2}\) um \(A\) liegen; (hier wird der Kreis \(B_y^{2}\) um \(B\) vom Kreise \(A_y^{2}\) im Durchmesser geschnitten, aber ausser diesen Schnitten enthält er keine reellen Brennpuncte). Ebenso umschliesst jede \(E_z^{2}\) den Kreis \(B^{2}\) und wird von \(A^{2}\) umschlossen, so dass ihre Haupt-Axe nur durch \(B\) geht, und ihre Brennpuncte in einem bestimmten Kreise \(A_z^{2}\) um \(A\) liegen.}“

\NFolio{S2}{467}\Head{\SecKey{II34-s9}§ 9.}
\Sp{Bemerkung.} In dem Vorhergehenden kommen beiläufig drei Beispiele vor, wo eine Gerade (dort Wechselsehne genannt, \Go{or-II34-s3}{§ 3}, IV. und \Go{or-II34-s8}{§ 8}, \Go{or-II34-s5}{5}), welche in den gegebenen Kreisen \(A^{2}\) und \(B^{2}\) Sehnen \(s\) und \(s_1\) von constantem Verhältniss bildet, einen Kegelschnitt zum Ort hat. Diese Eigenschaft ist allgemein und gewährt folgenden Satz:

„\Sp{Der Ort einer Geraden \(G\), welche in zwei gegebenen festen Kreisen \(A^{2}\) und \(B^{2}\) solche Sehnen \(s\) und \(s_1\) bildet, deren Verhältniss irgend einen gegebenen Werth \(k\) hat, so dass \(s:s_1 = k\), ist allemal irgend ein bestimmter Kegelschnitt \(G^{2}\);}\Fn{Diesen Satz habe ich bereits im J. 1827 mit einer Reihe anderer Sätze dem Herausgeber der \emph{Annales de Mathématiques} nach Montpellier übersandt, welcher ihn später --- vielleicht durch Versehen --- unter dem Namen eines Anderen abdrucken liess.} \Sp{und alle auf diese Weise bestimmten Kegelschnitte, wofern der Werth \(k\) nach einander alle Grössen durchläuft, bilden einen Curven-Büschel, \(B(G^{2})\), mit vier (reellen oder imaginären) gemeinschaftlichen Tangenten (\(R\), \(R_1\), \(S\), \(S_1\)), und zwar gehören die gegebenen Kreise \(A^{2}\) und \(B^{2}\) selbst mit zu diesem Büschel, nämlich sie entsprechen beziehlich den Werthen \(k = 0\) und \(k = \infty\). Dem Werthe \(k = 1\) oder \(s = s_1\) entspricht, wie oben (\Go{or-II34-s3}{§ 3}, IV.), die Parabel \(\mathfrak{P}^{2}(= G^{2})\), welche den Punct \(M\) zum Brennpunct und die Linie \(L\) zur Tangente im Scheitel hat. Dem Werthe \(k = a:b\) entsprechen beide Aehnlichkeitspuncte \(\mathfrak{x}\) und \(\mathfrak{x}_1\), die zusammen eine specielle \(G^{2}\) sind; etc.}“ --- Und umgekehrt: „\Sp{Die Tangenten jedes Kegelschnittes \(G^{2}\), welcher mit zwei Kreisen \(A^{2}\) und \(B^{2}\) vier reelle oder imaginäre Tangenten gemein hat, bilden in diesen Kreisen solche Sehnen \(s\) und \(s_1\), deren Verhältniss constant ist, d. h. für alle Tangenten denselben bestimmten Werth \(k\) hat; etc.}“

Statt einer ausführlichen Erörterung dieses Gegenstandes, beschränke ich mich hier auf folgende Angaben.

Die Mittelpuncte der Ortscurven, \(B(G^{2})\), liegen sämmtlich in der Axe \(X\), auf welche zugleich auch je eine Axe von jeder Curve fällt. Ob die erste oder zweite Axe der Curve auf \(X\) fällt, hängt davon ab, ob ihr Mittelpunct jenseits der Strecke \(AB\), oder ob er in dieser Strecke liegt. Dadurch scheiden sich die Curven in zwei Abtheilungen, etwa \(Gr(G_1^{2})\) und \(Gr(G_2^{2})\). In Hinsicht der Brennpuncte dieser beiden Gruppen hat es folgende Bewandtniss:

„\Sp{Die Brennpuncte der \(Gr(G_1^{2})\) liegen in der Axe \(X\) und jedes Paar Brennpuncte \(f\) und \(f_1\) ist zu den Puncten \(A\) und \(B\)} \NFolio{S2}{468}\Sp{zugeordnet harmonisch. Dagegen liegen die Brennpuncte der \(Gr(G_2^{2})\) in dem Kreise \(M_0^{2}\), welcher die Strecke \(AB = 2c\) zum Durchmesser hat (\Go{or-II34-s3}{§ 3}, I.), so dass jedes Paar Brennpuncte zugleich die Endpuncte einer zu diesem Durchmesser senkrechten Sehne des Kreises sind.}“

Daraus geht hervor, dass hier gleicherweise, wie oben (\Go{or-II34-s3}{§ 3}, III. und \Go{or-II34-s8}{§ 8}, \Go{or-II34-s4}{4}), für beide Gruppen das gemeinschaftliche Gesetz stattfindet:

„\Sp{Dass das Rechteck unter den Abständen der Brennpuncte \(f\) und \(f_1\) jeder Curve \(G^{2}\) von dem Puncte \(M\), dem Brennpuncte der Parabel \(\mathfrak{P}^{2}\), constant und zwar gleich \(c^{2}\) ist.}“

Berlin, im October 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II35}{No. 35}{35. Doppelt berührende Kegelschnitte (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~212--224}
\PaperTitle{\NFolio{S2}{471}Allgemeine Betrachtung über einander doppelt berührende Kegelschnitte.}
\Head{\SecKey{II35-s10}§ 10.}
An die vorhergehende Abhandlung, namentlich an diejenige Betrachtung, wo das Verhalten der gesammten Kegelschnitte, welche zwei feste Kreise doppelt berühren, angegeben worden, erlaube ich mir, hier die etwas allgemeinere Betrachtung anzuschliessen, wo statt der Kreise irgend zwei Kegelschnitte, die gleichfalls durch \(A^{2}\) und \(B^{2}\) bezeichnet werden mögen, in fester Lage gegeben sind, und wobei ebenso die Eigenschaften aller sie doppelt berührenden Kegelschnitte berücksichtigt werden sollen.

I. Um einen bestimmten Fall (Figur) vor Augen zu haben, denke oder zeichne man zwei Ellipsen \(A^{2}\) und \(B^{2}\), welche einander in vier Puncten \(r\), \(s\), \(t\), \(u\) schneiden, und somit auch vier reelle gemeinschaftliche Tangenten \(R\), \(S\), \(T\), \(U\) haben; nämlich diejenige Tangente heisse \(R\), von deren Berührungspuncten aus zwei Bogen beider Ellipsen unmittelbar nach dem Schnitte \(r\) führen; ebenso die anderen. Die vier Schnitte bilden ein vollständiges Viereck \(rstu\) und die vier Tangenten ein vollständiges Vierseit \(RSTU\). In Betracht der drei Paar Gegenseiten des ersteren und deren Schnitte, sowie in Rücksicht der drei Paar Gegenecken des letzteren und dessen drei Diagonalen setze man:
\[\begin{array}{crcrcr} \text{Seite} & rs = \mathfrak{X} & \text{und} & tu = \mathfrak{X}_1; & \text{Schnitt} & \mathfrak{XX}_1 = x. \\ \text{-} & rt = \mathfrak{Y} & \text{und} & su = \mathfrak{Y}_1; & \text{-} & \mathfrak{YY}_1 = y. \\ \text{-} & ru = \mathfrak{Z} & \text{und} & st = \mathfrak{Z}_1; & \text{-} & \mathfrak{ZZ}_1 = z. \\ \text{Ecke} & RS = \mathfrak{x} & \text{und} & TU = \mathfrak{x}_1; & \text{Diagonale} & \mathfrak{xx}_1 = X. \\ \text{-} & RT = \mathfrak{y} & \text{und} & SU = \mathfrak{y}_1; & \text{-} & \mathfrak{yy}_1 = Y. \\ \text{-} & RU = \mathfrak{z} & \text{und} & ST = \mathfrak{z}_1; & \text{-} & \mathfrak{zz}_1 = Z. \end{array}\]

Die Schnitte \(x\), \(y\), \(z\) der drei Paar Gegenseiten des Vierecks sind das gemeinschaftliche Trippel conjugirter Pole, und die drei Diagonalen \(X\), \(Y\), \(Z\) \NFolio{S2}{472}des Vierseits sind das gemeinschaftliche Trippel conjugirter Polaren der beiden Ellipsen, so dass also auch
\[\text{Schnitt } XY = z, \quad XZ = y, \quad YZ = x\]
und
\[\text{Gerade } xy = Z, \quad xz = Y, \quad yz = X\]
ist. Ferner sind dabei einerseits \(x\), \(\mathfrak{z}\), \(y\) und \(\mathfrak{z}_1\); \(x\), \(\mathfrak{y}\), \(z\) und \(\mathfrak{y}_1\); \(y\), \(\mathfrak{x}\), \(z\) und \(\mathfrak{x}_1\) vier harmonische Puncte, sowie andererseits \(X\), \(\mathfrak{Z}\), \(Y\) und \(\mathfrak{Z}_1\); \(X\), \(\mathfrak{Y}\), \(Z\) und \(\mathfrak{Y}_1\); \(Y\), \(\mathfrak{X}\), \(Z\) und \(\mathfrak{X}_1\) vier harmonische Gerade.

Mit Bezug hierauf und mit Berücksichtigung anderer, im vorigen Aufsatze bereits angewandter Bezeichnungen und Benennungen lassen sich die erwähnten Eigenschaften, wie folgt, aussprechen.

II. Die gesammten Kegelschnitte \(C^{2}\), welche beide gegebenen Ellipsen \(A^{2}\) und \(B^{2}\) doppelt berühren, zerfallen vermöge ihrer Beziehung zu den drei Polen \(x\), \(y\) und \(z\) in drei verschiedene Schaaren \(S(C_x^{2})\), \(S(C_y^{2})\) und \(S(C_z^{2})\), (\Go{or-II34-s8}{§ 8}), welche sich jedoch im Allgemeinen gleich verhalten und gleiche Eigenschaften haben, so dass wir der Kürze halber nur von der einen Schaar, etwa von \(S(C_x^{2})\), zu sprechen brauchen.

1) „\Sp{Berührt eine Curve \(C_x^{2}\) die Ellipse \(A^{2}\) in den Puncten \(p\) und \(p_1\) und die Ellipse \(B^{2}\) in den Puncten \(q\) und \(q_1\), so gehen die Berührungssehnen \(pp_1\) und \(qq_1\) durch den Pol \(x\) und sind allemal zu den Gegenseiten \(\mathfrak{X}\) und \(\mathfrak{X}_1\) zugeordnet harmonisch.}“ Und umgekehrt: „\Sp{Zieht man durch den Pol \(x\) irgend zwei zu den Seiten \(\mathfrak{X}\) und \(\mathfrak{X}_1\) zugeordnete harmonische Gerade, etwa \(G\) und \(H\), so schneiden sie die Ellipsen \(A^{2}\) und \(B^{2}\) beziehlich in solchen Puncten \(p\), \(p_1\) und \(q\), \(q_1\), in welchen dieselben von einer Curve \(C_x^{2}\) berührt werden; und ferner schneiden sie verwechselt, \(H\) die \(A^{2}\) und \(G\) die \(B^{2}\), in solchen Puncten \(p^{0}\), \(p_1^{0}\) und \(q^{0}\), \(q_1^{0}\), in welchen \(A^{2}\) und \(B^{2}\) von einer anderen Curve \(C_x^{2}\) berührt werden.}“

2) „\Sp{Werden zwischen je zwei Paar zusammengehöriger Berührungspuncte \(p\) und \(p_1\), \(q\) und \(q_1\) die vier Wechselsehnen \(pq\), \(pq_1\), \(p_1q\) und \(p_1q_1\) gezogen (\Go{or-II34-s8}{§ 8}, \Go{or-II34-s5}{5}), so berühren dieselben insgesammt einen bestimmten Kegelschnitt, etwa \(X^{2}\), welcher dem Vierseit \(RSTU\) eingeschrieben ist und auch die zwei Gegenseiten \(\mathfrak{X}\) und \(\mathfrak{X}_1\) berührt (indem die letzteren, sowie die Tangenten \(R\), \(S\), \(T\), \(U\) specielle Wechselsehnen sind).}“ Und ferner: „\Sp{Die aus den zwei Schnitten der Polare \(X\) mit der Ellipse \(B^{2}\) (oder \(A^{2}\)) an den Kegelschnitt \(X^{2}\) gelegten zwei Paar Tangenten berühren ihn in den nämlichen Puncten, in welchen er von der anderen Ellipse \(A^{2}\) (oder \(B^{2}\)) geschnitten wird.}“

3) „\Sp{Legt man durch die vier Berührungspuncte \(p\) und \(p_1\),} \NFolio{S2}{473}\Sp{\(q\) und \(q_1\) irgend einen willkürlichen Kegelschnitt \(D^{2}\), so schneidet er die gegebenen Curven \(A^{2}\) und \(B^{2}\) in vier solchen neuen Puncten \(p^{0}\) und \(p_1^{0}\), \(q^{0}\) und \(q_1^{0}\), in welchen dieselben von einer anderen Curve \(C_x^{2}\) berührt werden.}“ Und umgekehrt: „\Sp{Die acht Berührungspuncte je zweier Curven \(C_x^{2}\) mit den Ellipsen \(A^{2}\) und \(B^{2}\) liegen jedesmal in irgend einem Kegelschnitte \(D^{2}\).}“ --- „\Sp{Alle Curven \(C_x^{2}\) haben gemeinschaftlich \(x\) und \(X\) zu Pol und Polaren. Von den gemeinschaftlichen Secanten je zweier Curven \(C_x^{2}\) geht immer ein Paar, etwa \(G\) und \(H\), durch den Pol \(x\), und sie sind allemal zu \(\mathfrak{X}\) und \(\mathfrak{X}_1\) zugeordnet harmonisch.}“

4) \Sp{Jede vier Berührungspuncte \(p\), \(p_1\), \(q\), \(q_1\) liegen einerseits mit den Ecken \(r\) und \(s\) in einem Kegelschnitte, etwa \(M^{2}\), und andererseits mit den Ecken \(t\) und \(u\) in einem Kegelschnitte \(M_1^{2}\). Die gesammten hierdurch bestimmten Kegelschnitte \(M^{2}\) berühren einander in den Puncten \(r\) und \(s\), so dass sie daselbst gemeinschaftliche Berührungstangenten, etwa \(\mathfrak{R}\) und \(\mathfrak{S}\), haben mit der gemeinschaftlichen Berührungssehne \(rs = \mathfrak{X}\) und somit einen speciellen Curven-Büschel, \(B(M^{2})\), bilden. Der Schnitt der Tangenten \(\mathfrak{R}\) und \(\mathfrak{S}\) heisse \(m\); er liegt in der Polare \(X\) und \(m\) und \(\mathfrak{X}\) sind Pol und Polare in Bezug auf alle \(M^{2}\), auf \(B(M^{2})\). Seien \(a\) und \(b\) die Pole der Seite \(\mathfrak{X}\) in Bezug auf \(A^{2}\) und \(B^{2}\), dieselben liegen auch in \(X\), und sei \(c\) der Schnitt von \(X\) mit \(\mathfrak{X}\), so sind die vier Puncte \(a\), \(m\), \(b\), \(c\) harmonisch, so dass also der Pol \(m\) durch die als gegeben anzusehenden drei Puncte \(a\), \(b\), \(c\) bestimmt ist; und durch ihn sind dann auch die Tangenten \(\mathfrak{R}\) und \(\mathfrak{S}\) (\(= mr\) und \(ms\)) bestimmt. Ganz ebenso berühren alle Kegelschnitte \(M_1^{2}\) einander in den Puncten \(t\) und \(u\), haben daselbst gemeinschaftliche Berührungstangenten \(\mathfrak{T}\) und \(\mathfrak{U}\) mit der Berührungssehne \(tu = \mathfrak{X}_1\) und bilden einen speciellen Curven-Büschel \(B(M_1^{2})\); und ferner liegen der Schnitt \(m_1\) von \(\mathfrak{T}\) mit \(\mathfrak{U}\) und die Pole \(a_1\) und \(b_1\) der Seite \(\mathfrak{X}_1\) in Bezug auf \(A^{2}\) und \(B^{2}\) in derselben Polare \(X\), und ist zudem \(c_1\) der Schnitt von \(X\) mit \(\mathfrak{X}_1\), so sind die vier Puncte \(a_1\), \(m_1\), \(b_1\), \(c_1\) harmonisch, also durch \(a_1\), \(b_1\) und \(c_1\) der Pol \(m_1\) und durch ihn die Tangenten \(\mathfrak{T}\) und \(\mathfrak{U}\) bestimmt.}“ --- „\Sp{Die auf diese Weise bestimmten zwei Paar Tangenten \(\mathfrak{R}\) und \(\mathfrak{S}\), \(\mathfrak{T}\) und \(\mathfrak{U}\) berühren auch den obigen Kegelschnitt \(X^{2}\), den Ort aller Wechselsehnen (2.), und zwar berühren ihn \(\mathfrak{R}\) und \(\mathfrak{S}\) in ihren Schnitten mit der Seite \(\mathfrak{X}_1\), und ebenso berühren ihn \(\mathfrak{T}\) und \(\mathfrak{U}\) in ihren Schnitten mit der Seite \(\mathfrak{X}\), so dass also in Bezug auf \(X^{2}\) verwechselt \(m\) der Pol von \(\mathfrak{X}_1\), und \(m_1\) der Pol von \(\mathfrak{X}\) ist.}“ Werden diese zwei Paar Tangenten \NFolio{S2}{474}vorausgesetzt, so kann man auch umgekehrt behaupten: „\Sp{Jeder Kegelschnitt \(M^{2}\), welcher die Geraden \(\mathfrak{R}\) und \(\mathfrak{S}\) in den Puncten \(r\) und \(s\) berührt, schneidet die gegebenen Curen\Sic{181} \(A^{2}\) und \(B^{2}\) in vier solchen Puncten \(p\) und \(p_1\), \(q\) und \(q_1\) (ausser in \(r\) und \(s\)), in welchen sie von einer Curve \(C_x^{2}\) berührt werden.}“ „\Sp{Die gegenseitigen vier Schnitte je zweier Curen\Sic{182} \(C_x^{2}\) liegen allemal in einem Kegelschnitte \(M^{2}\) (der \(\mathfrak{R}\) und \(\mathfrak{S}\) in \(r\) und \(s\) berührt); und umgekehrt: jeder Kegelschnitt \(M^{2}\) schneidet jede Curve \(C_x^{2}\) in solchen vier Puncten, durch welche allemal noch irgend eine andere Curve \(C_x^{2}\) geht.}“ \Sp{Gleiches gilt für die Kegelschnitte \(M_1^{2}\).}

III. 1) „\Sp{Sind \(P\) und \(P_1\), \(Q\) und \(Q_1\) die Berührungstangenten einer \(C_x^{2}\) mit den gegebenen Curven \(A^{2}\) und \(B^{2}\), so liegen die Schnitte \(PP_1 = p\Sic{183}\) und \(QQ_1 = p_1\Sic{184}\) stets in der Polare \(X\) und sind allemal zu den Ecken \(\mathfrak{x}\) und \(\mathfrak{x}_1\) zugeordnet harmonisch.}“ Und umgekehrt: „\Sp{Nimmt man in der Polare \(X\) irgend zwei zu den Gegenecken \(\mathfrak{x}\) und \(\mathfrak{x}_1\) zugeordnete harmonische Puncte, etwa \(g\) und \(h\), an, so sind die aus ihnen an die Curven \(A^{2}\) und \(B^{2}\) gezogenen Tangenten \(P\) und \(P_1\), \(Q\) und \(Q_1\) zugleich die Berührungstangenten dieser Curven mit irgend einer Curve \(C_x^{2}\); und ebenso sind die (verwechselt) aus \(h\) und \(g\) beziehlich an \(A^{2}\) und \(B^{2}\) gelegten Tangenten \(P^{0}\) und \(P_1^{0}\), \(Q^{0}\) und \(Q_1^{0}\) zugleich die Berührungstangenten einer \(C_x^{2}\) mit \(A^{2}\) und \(B^{2}\).}“

2) „\Sp{Je zwei Paar zusammengehöriger Berührungstangenten \(P\) und \(P_1\), \(Q\) und \(Q_1\) haben vier Wechselschnitte \(PQ\), und \(PQ_1\), \(P_1Q\) und \(P_1Q_1\); der Ort aller dieser Wechselschnitte ist ein bestimmter Kegelschnitt, etwa \(\mathfrak{X}^{2}\), welcher dem Viereck \(rstu\) umschrieben ist und zudem durch die Gegenecken \(\mathfrak{x}\) und \(\mathfrak{x}_1\) geht.}“ Und ferner: „\Sp{Die aus dem Pol \(x\) an die Ellipse \(B^{2}\) (oder \(A^{2}\)) gezogenen Tangenten schneiden den Kegelschnitt \(\mathfrak{X}^{2}\) in denselben Puncten, in denen er von den vier Tangenten berührt wird, welche er mit der anderen Ellipse \(A^{2}\) (oder \(B^{2}\)) gemein hat.}“

3) „\Sp{Werden die vier Berührungstangenten \(P\) und \(P_1\), \(Q\) und \(Q_1\) von einem willkürlichen anderen Kegelschnitte \(D^{2}\) berührt, so hat dieser mit den gegebenen Curven \(A^{2}\) und \(B^{2}\) noch zwei neue Paare Tangenten \(P^{0}\) und \(P_1^{0}\), \(Q^{0}\) und \(Q_1^{0}\) gemein, welche allemal die Berührungstangenten einer anderen Curve \(C_x^{2}\) mit \(A^{2}\) und \(B^{2}\) sind.}“ Und umgekehrt: „\Sp{Die acht Berührungstangenten irgend zweier Curven \(C_x^{2}\) mit den Curven \(A^{2}\) und \(B^{2}\) werden allemal von irgend einem Kegelschnitte \(D^{2}\) berührt.}“ --- „\Sp{Von den gegenseitigen Schnitten der gemeinschaftlichen Tangenten je zweier Curven \(C_x^{2}\) liegt immer ein Paar, etwa} \NFolio{S2}{475}\Sp{\(g\) und \(h\), auf der Polare \(X\), und diese Puncte sind allemal zu den Ecken \(\mathfrak{x}\) und \(\mathfrak{x}_1\) zugeordnet harmonisch.}“

4) „\Sp{Je vier Berührungstangenten \(P\), \(P_1\), \(Q\), \(Q_1\) werden einerseits mit den Tangenten \(R\) und \(S\) zusammen von einem Kegelschnitte \(\mathfrak{M}^{2}\), und andererseits mit den Tangenten \(T\) und \(U\) zusammen von einem Kegelschnitte \(\mathfrak{M}_1^{2}\) berührt. Alle hierdurch bestimmten Kegelschnitte \(\mathfrak{M}^{2}\) berühren die Tangenten \(R\) und \(S\) in den nämlichen Puncten, etwa \(\mathfrak{r}\) und \(\mathfrak{s}\), und somit auch einander selbst, so dass sie \(\mathfrak{rs} = \mathfrak{M}\) zur gemeinschaftlichen Berührungssehne, sowie \(\mathfrak{x}\) und \(\mathfrak{M}\) gemeinschaftlich zu Pol und Polare haben und einen speciellen Curven-Büschel, \(B(\mathfrak{M}^{2})\), bilden. Die Berührungssehne \(\mathfrak{M}\) geht durch den Pol \(x\); ebenso die Polaren von \(\mathfrak{x}\) in Bezug auf \(A^{2}\) und \(B^{2}\), die \(\mathfrak{A}\) und \(\mathfrak{B}\) heissen mögen; und wird noch die Gerade \(x\mathfrak{x} = \mathfrak{C}\) gesetzt, so sind die vier Geraden \(\mathfrak{A}\), \(\mathfrak{M}\), \(\mathfrak{B}\), \(\mathfrak{C}\) harmonisch; somit ist \(\mathfrak{M}\) durch die drei übrigen, die als gegeben anzusehen sind, bestimmt, und durch \(\mathfrak{M}\) sind dann auch die Puncte \(\mathfrak{r}\) und \(\mathfrak{s}\) bestimmt als ihre Schnitte mit \(R\) und \(S\). Ganz ebenso verhält es sich mit den Kegelschnitten \(M_1^{2}\Sic{185}\), mit \(B(M_1^{2}\Sic{186})\), welche die Tangenten \(T\) und \(U\) gleicherweise in zwei bestimmten Puncten \(\mathfrak{t}\) und \(\mathfrak{u}\) berühren, u. s. w.}“ --- „\Sp{Die auf diese Weise bestimmten zwei Paar Berührungspuncte \(\mathfrak{r}\) und \(\mathfrak{s}\), \(\mathfrak{t}\) und \(\mathfrak{u}\) liegen in dem obigen Kegelschnitte \(\mathfrak{X}^{2}\), dem Ort der Wechselschnitte (2.), und zwar gehen die in \(\mathfrak{r}\), \(\mathfrak{s}\) an \(\mathfrak{X}^{2}\) gelegten Tangenten beide durch die Ecke \(\mathfrak{x}\), und die in \(\mathfrak{t}\), \(\mathfrak{u}\) an denselben gelegten Tangenten beide durch die Ecke \(\mathfrak{x}_1\), so dass also in Bezug auf \(\mathfrak{X}^{2}\) verkehrt \(\mathfrak{M}\) die Polare von \(\mathfrak{x}_1\), und \(\mathfrak{M}_1\) die Polare von \(\mathfrak{x}\) ist.}“ Bei Voraussetzung der vier Puncte \(\mathfrak{r}\) und \(\mathfrak{s}\), \(\mathfrak{t}\) und \(\mathfrak{u}\) kann man umgekehrt sagen: „\Sp{Jeder Kegelschnitt \(\mathfrak{M}^{2}\) (oder \(\mathfrak{M}_1^{2}\)), welcher die Tangenten \(R\) und \(S\) (oder \(T\) und \(U\)) in den Puncten \(\mathfrak{r}\) und \(\mathfrak{s}\) (oder \(\mathfrak{t}\) und \(\mathfrak{u}\)) berührt, hat mit den gegebenen Curven \(A^{2}\) und \(B^{2}\) ausser jenen Tangenten noch zwei solche Paare Tangenten gemein, \(P\) und \(P_1\), \(Q\) und \(Q_1\), welche zugleich die Berührungstangenten derselben mit einer Curve \(C_x^{2}\) sind.}“ Und ferner: „\Sp{Die gemeinschaftlichen Tangenten je zweier Curven \(C_x^{2}\) berühren allemal zugleich einen der Kegelschnitte \(\mathfrak{M}^{2}\) sowohl, als auch einen der Kegelschnitte \(\mathfrak{M}_1^{2}\); und umgekehrt: jeder Kegelschnitt \(\mathfrak{M}^{2}\) oder \(\mathfrak{M}_1^{2}\) hat mit jeder Curve \(C_x^{2}\) solche vier Tangenten gemein, welche allemal auch noch von einer anderen Curve \(C_x^{2}\) berührt werden.}“

IV. „\Sp{Legt man an jede Curve \(C_x^{2}\), in ihren beiden Schnitten mit der Seite \(\mathfrak{Y}\) (I.), die Tangenten, so geht von diesen zwei} \NFolio{S2}{476}\Sp{Tangenten stets die eine durch die Ecke \(\mathfrak{z}\) und die andere durch die Ecke \(\mathfrak{z}_1\); und ebenso geht von den zwei Tangenten derselben Curve \(C_x^{2}\), in ihren Schnitten mit der Seite \(\mathfrak{Y}_1\), immer die eine durch \(\mathfrak{z}\) und die andere durch \(\mathfrak{z}_1\).}“ Oder umgekehrt: „\Sp{Zieht man aus der Ecke \(\mathfrak{z}\) oder \(\mathfrak{z}_1\) an eine Curve \(C_x^{2}\) die beiden Tangenten, so liegt allemal der Berührungspunct der einen Tangente in der Seite \(\mathfrak{Y}\) und der Berührungspunct der anderen in der Seite \(\mathfrak{Y}_1\).}“ --- „\Sp{Und gleicherweise geht von den zwei Tangenten jeder Curve \(C_x^{2}\), in ihren Schnitten mit der Seite \(\mathfrak{Z}\) oder \(\mathfrak{Z}_1\), allemal die eine durch die Ecke \(\mathfrak{y}\) und die andere durch die Ecke \(\mathfrak{y}_1\); oder umgekehrt: von den Berührungspuncten der aus der Ecke \(\mathfrak{y}\) und \(\mathfrak{y}_1\) an jede Curve \(C_x^{2}\) gezogenen zwei Tangenten liegt der eine in der Seite \(\mathfrak{Z}\) und der andere in der Seite \(\mathfrak{Z}_1\).}“

Alle vorstehenden, sich auf die \(S(C_x^{2})\) allein beziehenden Sätze finden analogerweise, wie schon bemerkt worden, auch für die beiden anderen Schaaren, \(S(C_y^{2})\) und \(S(C_z^{2})\), statt, so dass also jeder Satz dreifach vorhanden ist. Die jedesmaligen zusammengehörigen Elemente sind leicht zu erkennen. Z. B. beim Satze (IV.), wo ungleichnamige Elemente zusammengehören, ist die Verbindung:
\[S(C_x^{2}) \text{ mit } \left\{\begin{aligned} &\mathfrak{Y}, \mathfrak{Y}_1 \text{ und } \mathfrak{z}, \mathfrak{z}_1; \\ &\mathfrak{Z}, \mathfrak{Z}_1 \text{ und } \mathfrak{y}, \mathfrak{y}_1; \end{aligned}\right\}\]
und danach ist die Verbindung für die beiden anderen Fälle:
\[S(C_y^{2}) \text{ mit } \left\{\begin{aligned} &\mathfrak{X}, \mathfrak{X}_1 \text{ und } \mathfrak{z}, \mathfrak{z}_1; \\ &\mathfrak{Z}, \mathfrak{Z}_1 \text{ und } \mathfrak{x}, \mathfrak{x}_1; \end{aligned}\right\}; \text{ und } S(C_z^{2}) \text{ mit } \left\{\begin{aligned} &\mathfrak{X}, \mathfrak{X}_1 \text{ und } \mathfrak{y}, \mathfrak{y}_1; \\ &\mathfrak{Y}, \mathfrak{Y}_1 \text{ und } \mathfrak{x}, \mathfrak{x}_1. \end{aligned}\right\}\]
Es giebt aber auch Sätze, welche sich auf zwei Schaaren zugleich beziehen, wie z. B. die folgenden:

V. 1) „\Sp{Alle Pole der Seite \(\mathfrak{X}\) in Bezug auf die \(S(C_y^{2})\) sowohl als in Bezug auf die \(S(C_z^{2})\) nebst ihren beiden Polen \(a\) und \(b\) in Bezug auf \(A^{2}\) und \(B^{2}\) liegen insgesammt in einem und demselben Kegelschnitte \(M_x^{2}\), welcher mit zum obigen Büschel \(B(M^{2})\) (II, 4) gehört, daher durch die Ecken \(r\) und \(s\) geht und daselbst die Geraden \(\mathfrak{R}\) und \(\mathfrak{S}\) berührt, und welcher ferner auch durch die zwei Paar Gegenecken \(\mathfrak{y}\) und \(\mathfrak{y}_1\), \(\mathfrak{z}\) und \(\mathfrak{z}_1\) des Vierseits \(RSTU\) geht.}“ „\Sp{Gleicherweise liegen die gesammten Pole der Seite \(\mathfrak{X}_1\) in Bezug auf \(S(C_y^{2})\) und \(S(C_z^{2})\) nebst ihren Polen \(a_1\) und \(b_1\) in Bezug auf \(A^{2}\) und \(B^{2}\) in einem Kegelschnitte \(M_{1x}^{2}\), welcher zum obigen \(B(M_1^{2})\) (II, 4.) gehört, daher durch die Ecken \(t\) und \(u\) geht und daselbst die \(\mathfrak{T}\) und \(\mathfrak{U}\) berührt, und welcher ferner auch durch die nämlichen Gegenecken \(\mathfrak{y}\) und \(\mathfrak{y}_1\), \(\mathfrak{z}\) und \(\mathfrak{z}_1\) geht.}“ --- Auch dieser Satz findet dreifach statt; nämlich \NFolio{S2}{477}in Rücksicht auf jedes der drei Paar Gegenseiten des Vierecks \(rstu\) und der beiden mit dem jedesmaligen Paar ungleichnamiger Schaaren.

2) „\Sp{Alle Polaren der Ecke \(\mathfrak{x}\) in Bezug auf \(S(C_y^{2})\) und \(S(C_z^{2})\) nebst ihren Polaren \(\mathfrak{A}\) und \(\mathfrak{B}\) in Bezug auf \(A^{2}\) und \(B^{2}\) berühren insgesammt einen bestimmten Kegelschnitt \(\mathfrak{M}_x^{2}\), welcher zum obigen \(B(\mathfrak{M}^{2})\) (III, 4) gehört und daher die Tangenten \(R\) und \(S\) in den Puncten \(\mathfrak{r}\) und \(\mathfrak{s}\) berührt, und welcher ferner auch die zwei Paar Gegenseiten \(\mathfrak{Y}\) und \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) des Vierecks \(rstu\) zu Tangenten hat.}“ „\Sp{Und gleicherweise berühren alle Polaren der Ecke \(\mathfrak{x}_1\) in Bezug auf \(S(C_y^{2})\) und \(S(C_z^{2})\) nebst ihren Polaren \(\mathfrak{A}_1\) und \(\mathfrak{B}_1\) in Bezug auf \(A^{2}\) und \(B^{2}\) einen Kegelschnitt \(\mathfrak{M}_{1x}^{2}\), welcher zum obigen \(B(\mathfrak{M}_1^{2})\) gehört und daher die Tangenten \(T\) und \(U\) in den bestimmten Puncten \(\mathfrak{t}\) und \(\mathfrak{u}\), sowie ferner auch die Seiten \(\mathfrak{Y}\) und \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) berührt.}“

VI. \Sp{Bemerkung.} Die angegebenen Eigenschaften gelten für den vorausgesetzten Fall, dass sowohl die vier gegenseitigen Schnitte als die vier gemeinschaftlichen Tangenten der gegebenen Kegelschnitte \(A^{2}\) und \(B^{2}\) reell sind, wobei jedoch die letzteren nicht gerade Ellipsen sein müssen, sondern von beliebiger Art sein können. Von diesem Falle aus kann man zu den übrigen Fällen übergehen, bei welchen je ein Theil der genannten Elemente imaginär wird. Die wesentlichsten Fälle der Art sind folgende drei. Wenn die gegenseitige Lage der gegebenen, beliebigen Kegelschnitte \(A^{2}\) und \(B^{2}\) so beschaffen ist, dass entweder: 1) nur die vier Schnitte \(r\), \(s\), \(t\) und \(u\) reell, dagegen die vier gemeinschaftlichen Tangenten imaginär; oder 2) nur die vier gemeinschaftlichen Tangenten reell, dagegen die vier Schnitte imaginär; oder endlich 3) nur zwei Schnitte und nur zwei gemeinschaftliche Tangenten reell sind. Bei diesen drei Fällen wird dann auch von den übrigen, oben beschriebenen (I.) Elementen je ein Theil imaginär, wodurch in den angegebenen Eigenschaften und Sätzen entsprechende, wenig oder mehr erhebliche Aenderungen eintreten; ähnlich wie oben \Go{or-II34-s8}{§ 8}. So tritt z. B., wenn etwa die Gegenseiten \(\mathfrak{X}\) und \(\mathfrak{X}_1\) imaginär werden, aber ihr Schnitt, der Pol \(x\), reell bleibt, bei dem Satze (II, 1) die Aenderung ein, dass die sämmtlichen Paare Berührungssehnen \(pp_1\) und \(qq_1\) ein \Sp{elliptisches} Strahlen-System bilden, wogegen sie dort ein \Sp{hyperbolisches} bilden. U. s. w.

\Head{\SecKey{II35-s11}§ 11.}
I. In Rücksicht der vorstehenden allgemeinen Sätze (\Go{or-II35-s10}{§ 10}) sollen hier noch folgende, in denselben mit inbegriffene, specielle Sätze besonders herausgehoben werden.

1) „\Sp{Werden einem vollständigen Vierseit \(RSTU\) irgend zwei Kegelschnitte \(A^{2}\) und \(B^{2}\) eingeschrieben, so liegen die} \NFolio{S2}{478}\Sp{8 Puncte, in welchen sie die Seiten berühren, allemal in irgend einem dritten Kegelschnitte \(D^{2}\).}“ Und: „\Sp{Legt man durch die vier Puncte \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) und \(\mathfrak{u}\), in welchen ein beliebiger Kegelschnitt \(A^{2}\) die Seiten \(R\), \(S\), \(T\) und \(U\) des Vierseits berührt, einen willkürlichen Kegelschnitt \(D^{2}\), so schneidet dieser die Seiten in vier solchen neuen Puncten \(\mathfrak{r}_1\), \(\mathfrak{s}_1\), \(\mathfrak{t}_1\) und \(\mathfrak{u}_1\), in welchen dieselben allemal von irgend einem Kegelschnitte \(B^{2}\) berührt werden.}“\Fn{Die diesen zwei Sätzen analogen Sätze in Bezug auf das Dreiseit habe ich schon früher, 1828, in den \Name{Gergonne}'schen \emph{Annales de Mathématiques} t. XIX. bewiesen. Cf. Bd. I, \Go{or-f-S1-184}{S. 184} dieser Ausgabe.} --- Ferner: „\Sp{Die gegenseitigen vier Schnitte \(r\), \(s\), \(t\), \(u\) je zweier demselben Vierseit \(RSTU\) eingeschriebenen Kegelschnitte \(A^{2}\) und \(B^{2}\) liegen mit jedem Paar Gegenecken des Vierseits, also sowohl mit \(\mathfrak{x}\) und \(\mathfrak{x}_1\), als \(\mathfrak{y}\) und \(\mathfrak{y}_1\), und \(\mathfrak{z}\) und \(\mathfrak{z}_1\) zusammen in einem Kegelschnitte, beziehlich \(\mathfrak{X}^{2}\), \(\mathfrak{Y}^{2}\) und \(\mathfrak{Z}^{2}\).}“ Und ferner: „\Sp{Von den 8 Berührungspuncten (\(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), \(\mathfrak{u}\); \(\mathfrak{r}_1\), \(\mathfrak{s}_1\), \(\mathfrak{t}_1\), \(\mathfrak{u}_1\)) je zweier dem Vierseit eingeschriebenen Kegelschnitte \(A^{2}\) und \(B^{2}\) liegen 12mal 4 mit irgend zwei der vier Schnitte \(r\), \(s\), \(t\), \(u\) der letzteren zusammen in einem Kegelschnitte \(M^{2}\) (oder \(M_1^{2}\)), und diese 12 Kegelschnitte ordnen sich in 6 Paare, welche einander doppelt berühren; nämlich durch je zwei der vier Schnitte \(r\), \(s\), \(t\), \(u\) gehen zwei Kegelschnitte \(M^{2}\) und berühren sich in denselben. Die je 6 Puncte, welche zusammen in einem Kegelschnitte \(M^{2}\) liegen, sind:}
\[\left|\begin{array}{l} \mathfrak{r}, \mathfrak{s}, \mathfrak{r}_1, \mathfrak{s}_1 \\ \mathfrak{t}, \mathfrak{u}, \mathfrak{t}_1, \mathfrak{u}_1 \end{array}\right| \text{ mit } \left|\begin{array}{l} r, s \\ t, u \end{array}\right|; \left|\begin{array}{l} \mathfrak{r}, \mathfrak{t}, \mathfrak{r}_1, \mathfrak{t}_1 \\ \mathfrak{s}, \mathfrak{u}, \mathfrak{s}_1, \mathfrak{u}_1 \end{array}\right| \text{ mit } \left|\begin{array}{l} r, t \\ s, u \end{array}\right|; \left|\begin{array}{l} \mathfrak{r}, \mathfrak{u}, \mathfrak{r}_1, \mathfrak{u}_1 \\ \mathfrak{s}, \mathfrak{t}, \mathfrak{s}_1, \mathfrak{t}_1 \end{array}\right| \text{ mit } \left|\begin{array}{l} r, u \\ s, t \end{array}\right|,\]
\Sp{d. h. beide Gruppen von vier Puncten in der ersten Klammer liegen mit jedem Paar in der zweiten Klammer in einem \(M^{2}\).}“

2) „\Sp{Werden einem Viereck \(rstu\) zwei beliebige Kegelschnitte \(A^{2}\) und \(B^{2}\) umschrieben und in den vier Ecken an dieselben Tangenten gelegt, so berühren die 8 Tangenten allemal irgend einen dritten Kegelschnitt \(D^{2}\).}“ Und: „\Sp{Ist dem Viereck ein beliebiger Kegelschnitt \(A^{2}\) umschrieben und werden dessen Tangenten \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) und \(\mathfrak{U}\) in den Ecken \(r\), \(s\), \(t\) und \(u\) des Vierecks von einem willkürlichen Kegelschnitte \(D^{2}\) berührt, so gehen aus den Ecken an den letzteren noch vier solche neue Tangenten \(\mathfrak{R}_1\), \(\mathfrak{S}_1\), \(\mathfrak{T}_1\) und \(\mathfrak{U}_1\), welche in den Ecken allemal von irgend einem Kegelschnitte \(B^{2}\) berührt werden.}“ Ferner: „\Sp{Die vier gemeinschaftlichen Tangenten \(R\), \(S\), \(T\), \(U\) je zweier demselben Viereck \(rstu\) umschriebenen} \NFolio{S2}{479}\Sp{Kegelschnitte \(A^{2}\) und \(B^{2}\) werden mit jedem der drei Paar Gegenseiten des Vierecks, (mit \(\mathfrak{X}\) und \(\mathfrak{X}_1\), \(\mathfrak{Y}\) und \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\)), zusammen von einem Kegelschnitte (\(X^{2}\), \(Y^{2}\), \(Z^{2}\)) berührt.}“ Und ferner: „\Sp{Bei je zwei dem Viereck \(rstu\) umschriebenen Kegelschnitten \(A^{2}\) und \(B^{2}\) werden von ihren 8 Tangenten (\(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\), \(\mathfrak{U}\); \(\mathfrak{R}_1\), \(\mathfrak{S}_1\), \(\mathfrak{T}_1\), \(\mathfrak{U}_1\)) in den Ecken 12 mal 4 mit irgend zwei ihrer 4 gemeinschaftlichen Tangenten (\(R\), \(S\), \(T\), \(U\)) zusammen von irgend einem Kegelschnitte \(\mathfrak{M}^{2}\) berührt; und zwar ordnen sich diese 12 Kegelschnitte \(\mathfrak{M}^{2}\) in 6 einander doppelt berührende Paare, welche die vier gemeinschaftlichen Tangenten \(R\), \(S\), \(T\) und \(U\), paarweise genommen, zu Berührungstangenten haben.}“

II. Von der obigen Betrachtung (\Go{or-II35-s10}{§ 10}) kann man auch zu denjenigen besonderen Fällen übergehen, wobei die gegebenen Kegelschnitte \(A^{2}\) und \(B^{2}\), einzeln genommen, aus einem Paar Puncten oder Geraden bestehen. In dieser Hinsicht sind folgende fünf Fälle zu beachten:

1) Wenn etwa \(B^{2}\) aus zwei Geraden \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) besteht, so sind diese ein Paar Gegenseiten des Vierecks \(rstu\), und ihr gegenseitiger Schnitt ist der Pol \(z\). Die vier gemeinschaftlichen Tangenten \(R\), \(S\), \(T\) und \(U\) fallen paarweise zusammen, (\(RU\)) und (\(ST\)), und sind die aus dem Pol \(z\) an die Curve \(A^{2}\) gehenden zwei Tangenten. Dadurch vereinigen sich von den sechs Ecken des früheren Vierseits \(RSTU\) zwei Paar, nämlich \(\mathfrak{x}\) und \(\mathfrak{x}_1\), \(\mathfrak{y}\) und \(\mathfrak{y}_1\), mit dem Puncte \(z\), und die zwei übrigen, \(\mathfrak{z}\) und \(\mathfrak{z}_1\), sind die Berührungspuncte jener Tangenten (\(RU\)) und (\(ST\)), liegen in der Polare \(Z\) und sind zu den Polen \(x\) und \(y\) zugeordnet harmonisch. Hierbei artet die \(S(C_z^{2})\) in einen Strahlbüschel um den Mittelpunct \(z\) aus, d. h. jeder durch \(z\) gehende Strahl (Gerade), doppelt gedacht, ist als eine \(C_z^{2}\) anzusehen, seine Schnitte mit \(A^{2}\) sind zugleich seine Berührungspuncte mit \(A^{2}\), wogegen seine Berührungspuncte mit \(B^{2} = (\mathfrak{ZZ}_1)\) in \(z\) vereinigt liegen. Die Schaaren \(S(C_x^{2})\) und \(S(C_y^{2})\) bleiben eigentliche Curven und behalten ihre obigen Eigenschaften, jedoch zum Theil mit angemessenen Modificationen.

2) Wenn \(B^{2}\) aus zwei Puncten \(\mathfrak{z}\) und \(\mathfrak{z}_1\) besteht, so sind diese ein Paar Gegenecken des Vierseits \(RSTU\) und liegen in der Polare \(Z\). Die vier Schnitte \(r\), \(s\), \(t\) und \(u\) rücken paarweise zusammen, (\(ru\)) und (\(st\)), in die Schnitte von \(\mathfrak{zz}_1 = Z\) mit der Curve \(A^{2}\), so dass zwei Paar Gegenseiten des Vierecks \(rstu\), nämlich \(\mathfrak{X}\) und \(\mathfrak{X}_1\), \(\mathfrak{Y}\) und \(\mathfrak{Y}_1\), auf \(Z\) fallen, und das dritte Paar, \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\), die Tangenten an \(A^{2}\) in jenen Puncten (\(ru\)) und (\(st\)) werden, einander in \(z\) schneiden und zu den Polaren \(X\) und \(Y\) zugeordnet harmonisch sind. Hier besteht die \(S(C_z^{2})\) aus allen Paaren Tangenten der Curve \(A^{2}\), welche sich auf der Geraden \(Z\) schneiden. Dagegen enthalten \(S(C_x^{2})\) und \(S(C_y^{2})\) alle eigentlichen Kegelschnitte \(C^{2}\), welche \NFolio{S2}{480}durch die gegebenen Puncte \(\mathfrak{z}\), \(\mathfrak{z}_1\) gehen und die gegebene Curve \(A^{2}\) doppelt berühren.

3) Wenn \(A^{2}\) und \(B^{2}\) aus zwei Paar Geraden \(\mathfrak{Y}\) und \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) bestehen, so sind sie als zwei Paar Gegenseiten des Vierecks \(rstu\) anzusehen, ihre eigenen Schnitte als die Pole \(y\) und \(z\), ihre Wechselschnitte als die Schnitte \(r\), \(s\), \(t\) und \(u\). Die vier gemeinschaftlichen Tangenten \(R\), \(S\), \(T\) und \(U\) fallen alle auf die Gerade \(yz = X\). Die Schaaren \(S(C_y^{2})\) und \(S(C_z^{2})\) arten in Strahlbüschel um die Pole \(y\) und \(z\) aus, in gleichem Sinne wie oben (1.), und es bleiben nur die \(S(C_x^{2})\) als eigentliche Curven übrig, deren Berührungssehnen durch den Pol \(x\), deren Wechselsehen\Sic{187} dagegen paarweise durch die Pole \(y\) und \(z\) gehen (\Go{or-II35-s10}{§ 10}, II.).

4) Wenn \(A^{2}\) und \(B^{2}\) aus zwei Paar Puncten \(\mathfrak{y}\) und \(\mathfrak{y}_1\), \(\mathfrak{z}\) und \(\mathfrak{z}_1\) bestehen, so sind sie als Gegenecken des Vierseits \(RSTU\) anzusehen, die sie verbindenden Geraden \(\mathfrak{yy}_1\) und \(\mathfrak{zz}_1\) als die Polaren \(Y\) und \(Z\) und die beide Paare wechselseitig verbindenden Geraden als die gemeinschaftlichen Tangenten \(R\), \(S\), \(T\) und \(U\). Die vier Schnitte \(r\), \(s\), \(t\) und \(u\) liegen alle im Pol \(x = YZ\) vereint. Die \(S(C_y^{2})\) artet aus in alle Paare Gerade, welche durch die Puncte \(\mathfrak{z}\) und \(\mathfrak{z}_1\) gehen und sich auf \(Y\) schneiden; und ebenso besteht die \(S(C_z^{2})\) aus allen Paaren Geraden, welche durch \(\mathfrak{y}\) und \(\mathfrak{y}_1\) gehen und sich auf \(Z\) schneiden. Die \(S(C_x^{2})\) bleiben eigentliche Curven, die dem Viereck \(\mathfrak{yy}_1\mathfrak{zz}_1\) umschrieben sind.

5) Wenn endlich \(A^{2}\) aus zwei Puncten \(\mathfrak{z}\) und \(\mathfrak{z}_1\) und \(B^{2}\) aus zwei Geraden \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) besteht, so sind sie als die durch diese Bezeichnung angedeuteten Elemente anzusehen, so dass ferner die Gerade \(\mathfrak{zz}_1 = Z\) und der Schnitt \(\mathfrak{ZZ}_1 = z\) ist. Die vier gemeinschaftlichen Tangenten fallen paarweise auf die Geraden \(z\mathfrak{z}\) und \(z\mathfrak{z}_1\), nämlich \((RU) = z\mathfrak{z}\) und \((ST) = z\mathfrak{z}_1\), und daher liegen die zwei Paar Gegenecken \(\mathfrak{x}\) und \(\mathfrak{x}_1\), \(\mathfrak{y}\) und \(\mathfrak{y}_1\) in \(z\) vereint. Ebenso fallen die vier Schnitte \(r\), \(s\), \(t\), \(u\) paarweise (\(r\) und \(u\), \(s\) und \(t\)) zusammen in die Schnitte von \(Z\) mit \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\), so dass \((ru) = Z\mathfrak{Z}\) und \((st) = Z\mathfrak{Z}_1\); und daher fallen die beiden Paar Gegenseiten \(\mathfrak{X}\) und \(\mathfrak{X}_1\), \(\mathfrak{Y}\) und \(\mathfrak{Y}_1\) auf \(Z\), aber trotzdem bleiben ihre Schnitte, die Pole \(x\) und \(y\), dadurch bestimmt, dass sie sowohl zu \(\mathfrak{z}\) und \(\mathfrak{z}_1\) als zu den Schnitten \(Z\mathfrak{Z}\) und \(Z\mathfrak{Z}_1\) zugeordnet harmonisch sind. Die \(S(C_z^{2})\) arten in den Strahlbüschel um \(z\) aus. Dagegen enthalten die \(S(C_x^{2})\) und \(S(C_y^{2})\) eigentliche Curven, welche durch die Puncte \(\mathfrak{z}\) und \(\mathfrak{z}_1\) gehen und die Geraden \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) berühren.

III. Gestützt auf diese besonderen Fälle (II.), sowie auf den obigen allgemeinen Fall (\Go{or-II35-s10}{§ 10}), lassen sich folgende Aufgaben leicht behandeln und die Zahl ihrer Lösungen im Voraus bestimmen:

1) „\Sp{Eine Curve \(C^{2}\) zu finden, welche zwei gegebene Kegelschnitte \(A^{2}\) und \(B^{2}\) doppelt berührt und zudem noch entweder}

\NFolio{S2}{481}\(\alpha\). \Sp{eine gegebene Gerade \(G\) berührt; oder}

\(\beta\). \Sp{durch einen gegebenen Punct \(p\) geht.}“

\noindent Jede dieser beiden Aufgaben gestattet sechs Lösungen, und zwar bestehen die lösenden Curven aus zwei \(C_x^{2}\), zwei \(C_y^{2}\) und zwei \(C_z^{2}\). Die gegenseitigen vier Schnitte des Curvenpaares \(C_x^{2}\), etwa \(p\), \(p_1\), \(p_2\) und \(p_3\), liegen in einem der Kegelschnitte \(M^{2}\) (\Go{or-II35-s10}{§ 10}, II, 4), welcher durch den gegebenen Punct \(p\) bestimmt ist; die drei anderen Schnitte \(p_1\), \(p_2\), \(p_3\) sind dadurch bestimmt, dass einer derselben, etwa \(p_2\), in der Geraden \(xp\) liegt, und dass dann auch die Gerade \(p_1p_3\) durch \(x\) geht, und zudem beide Gerade \(pp_2\) und \(p_1p_3\) zu den Seiten \(\mathfrak{X}\) und \(\mathfrak{X}_1\) zugeordnet harmonisch sind.

2) „\Sp{Eine Curve \(C^{2}\) zu finden, welche eine gegebene Curve \(A^{2}\) doppelt berührt und nebstdem noch entweder}

\(\alpha\). \Sp{drei gegebene Gerade \(\mathfrak{Z}\), \(\mathfrak{Z}_1\) und \(G\) berührt; oder}

\(\beta\). \Sp{zwei gegebene Gerade \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) berührt und durch einen gegebenen Punct \(p\) geht; oder}

\(\gamma\). \Sp{eine gegebene Gerade \(G\) berührt und durch zwei gegebene Puncte \(\mathfrak{z}\) und \(\mathfrak{z}_1\) geht; oder endlich}

\(\delta\). \Sp{durch drei gegebene Puncte \(\mathfrak{z}\), \(\mathfrak{z}_1\) und \(p\) geht.}“

\noindent Bei jeder dieser vier Aufgaben finden im Allgemeinen sechs Lösungen statt, wie vorhin (1.).

3) „\Sp{Eine Curve \(C^{2}\) zu finden, welche entweder}

\(\alpha\). \Sp{drei gegebene Gerade \(\mathfrak{Z}\), \(\mathfrak{Z}_1\) und \(G\) berührt und durch zwei gegebene Puncte \(\mathfrak{z}\) und \(\mathfrak{z}_1\) geht; oder}

\(\beta\). \Sp{zwei gegebene Gerade \(\mathfrak{Z}\) und \(\mathfrak{Z}_1\) berührt und durch drei gegebene Puncte \(\mathfrak{z}\), \(\mathfrak{z}_1\) und \(p\) geht.}“

\noindent Beide Mal vier Lösungen.

4) „\Sp{Eine Curve \(C^{2}\) zu finden, welche entweder}

\(\alpha\). \Sp{vier gegebene Gerade berührt (II, 3) und durch einen gegebenen Punct \(p\) geht; oder}

\(\beta\). \Sp{durch vier gegebene Puncte geht (II, 4) und eine gegebene Gerade \(G\) berührt.}“

\noindent Beide Mal zwei Lösungen. Und endlich:

5) „\Sp{Eine Curve \(C^{2}\) zu finden, welche entweder}

\(\alpha\). \Sp{fünf gegebene Gerade berührt; oder}

\(\beta\). \Sp{durch fünf gegebene Puncte geht.}“

\noindent Beide Mal nur eine Lösung, oder \(C^{2}\) absolut bestimmt.

\Head{\SecKey{II35-s12}§ 12.}
\Sp{Bemerkung.} Die Aufgabe:

„\Sp{Eine Curve \(C^{2}\) zu finden, welche drei gegebene Curven \(A^{2}\), \(B^{2}\) und \(D^{2}\) doppelt berührt,}“ \NFolio{S2}{482}ist im Allgemeinen unmöglich, wie aus dem obigen (\Go{or-II35-s10}{§ 10}) leicht erhellt; sie wird erst dann möglich, wenn die gegebenen Curven eine gewisse nähere Beziehung zu einander haben, was bereits in der mehrerwähnten Abhandlung (Bd. 37 S. 187 des \Name{Crelle}'schen Journals)\Fn{Cf. Bd. II. \Go{or-f-S2-415}{S. 415} dieser Ausgabe.} angegeben worden, und wovon man sich, wie folgt, leicht überzeugen kann.

Denn angenommen die Curve \(C^{2}\) berühre jede der drei gegebenen Curven \(A^{2}\), \(B^{2}\) und \(D^{2}\) doppelt; seien etwa \(A\), \(B\) und \(D\) beziehlich die Berührungssehnen, und seien ferner \(x\), \(y\), \(z\); \(x'\), \(y'\), \(z'\); \(x''\), \(y''\), \(z''\) die gemeinschaftlichen Tripel conjugirter Pole, sowie \(X\), \(Y\), \(Z\); \(X'\), \(Y'\), \(Z'\); \(X''\), \(Y''\), \(Z''\) die gemeinschaftlichen Tripel conjugirter Polaren der Curvenpaare \(A^{2}\) und \(B^{2}\), \(A^{2}\) und \(D^{2}\), \(B^{2}\) und \(D^{2}\), so muss die Berührungssehne \(A\) sowohl durch einen Pol des ersten Tripels, etwa durch \(x\), als auch durch einen Pol des zweiten Tripels, etwa durch \(x'\), gehen (weil \(A^{2}\) zum ersten und zweiten Curvenpaar gehört) (\Go{or-II35-s10}{§ 10}, II, 1), und dann müssen auch die Berührungssehnen \(B\) und \(D\) beziehlich durch die nämlichen Pole \(x\) und \(x'\), sowie auch beide durch einen und denselben Pol des dritten Tripels, etwa durch \(x''\), gehen. Demnach müssen die drei Berührungssehnen \(A\), \(B\) und \(D\) allemal die Seiten eines solchen Dreiecks sein, welches irgend drei Pole, jedoch von jedem Tripel einen, zu Ecken hat, wie das Dreieck \(xx'x''\); die Combination gestattet 27 solche Dreiecke. Da nun ferner sowohl \(x\) und \(X\), als \(x'\) und \(X'\), sowie \(x''\) und \(X''\) Pol und Polare in Bezug auf die Curve \(C^{2}\) sind (\Go{or-II35-s10}{§ 10}, II, 3), so muss das Dreieck \(xx'x''\) mit dem Dreiseit \(XX'X''\) perspectivisch liegen; d. h. die drei Geraden, welche ihre Ecken in bestimmter Ordnung paarweise verbinden, treffen sich in irgend einem Puncte \(p\), und die drei Schnitte der entsprechenden Seitenpaare liegen in irgend einer Geraden \(P\); nämlich heissen die den Seiten \(X\), \(X'\), \(X''\) gegenüberliegenden Ecken des Dreiseits beziehlich \(a\), \(b\), \(d\) (sie sind zugleich die Pole der Seiten \(A\), \(B\), \(D\) des Dreiecks \(xx'x''\) in Bezug auf die Curve \(C^{2}\) sowohl als beziehlich in Bezug auf \(A^{2}\), \(B^{2}\), \(D^{2}\)), so treffen sich die drei Geraden \(ax\), \(bx'\), \(dx''\) in einem Puncte \(p\), und die drei Schnitte \(AX\), \(BX'\), \(DX''\) liegen in einer Geraden \(P\) (auch sind \(p\) und \(P\) Pol und Polare in Rücksicht auf \(C^{2}\)). --- Zu diesen Eigenschaften gesellen sich ferner noch folgende. Bezeichnet man die gegenseitigen vier Schnitte der drei Curvenpaare durch \(r\), \(s\), \(t\), \(u\); \(r'\), \(s'\), \(t'\), \(u'\); \(r''\), \(s''\), \(t''\), \(u''\) und ihre vier gemeinschaftlichen Tangenten durch \(R\), \(S\), \(T\), \(U\); \(R'\), \(S'\), \(T'\), \(U'\); \(R''\), \(S''\), \(T''\), \(U''\) und gleicherweise die übrigen Elemente, so gehen durch die Pole \(x\), \(x'\), \(x''\) beziehlich die Seitenpaare \(\mathfrak{X}\) und \(\mathfrak{X}_1\), \(\mathfrak{X}'\) und \(\mathfrak{X}_1'\), \(\mathfrak{X}''\) und \(\mathfrak{X}_1''\), und in den Polaren \(X\), \(X'\), \(X''\) liegen beziehlich die Eckenpaare \(\mathfrak{x}\) und \(\mathfrak{x}_1\), \(\mathfrak{x}'\) und \(\mathfrak{x}_1'\), \(\mathfrak{x}''\) und \(\mathfrak{x}_1''\); und alsdann schneiden sich von den ersteren viermal drei in einem Puncte, etwa \(\mathfrak{XX}'\mathfrak{X}''\), \(\mathfrak{XX}_1'\mathfrak{X}_1''\), \NFolio{S2}{483}\(\mathfrak{X}'\mathfrak{X}_1\mathfrak{X}_1''\) und \(\mathfrak{X}''\mathfrak{X}_1\mathfrak{X}_1'\), und von den letzteren liegen viermal drei in einer Geraden, \(\mathfrak{xx}'\mathfrak{x}''\), \(\mathfrak{xx}_1'\mathfrak{x}_1''\), \(\mathfrak{x}'\mathfrak{x}_1\mathfrak{x}_1''\) und \(\mathfrak{x}''\mathfrak{x}_1\mathfrak{x}_1'\).

Wenn also eine Curve \(C^{2}\) die drei gegebenen Curven \(A^{2}\), \(B^{2}\), \(D^{2}\) doppelt berührt, so müssen die den letzteren zugehörigen Elemente unter anderen die angegebenen Eigenschaften haben; da aber diese Eigenschaften einander bedingen, selbst von einander abhängig sind, so beschränkt sich die Bedingung für die Möglichkeit der Curve \(C^{2}\) nur auf je einen Theil derselben, nämlich:

\Sp{Die Curve \(C^{2}\), welche die drei gegebenen Curven \(A^{2}\), \(B^{2}\) und \(D^{2}\) doppelt berühren soll, ist möglich, sobald entweder}

1) \Sp{von den 27 Dreiecken, welche je drei Pole, jedoch von jedem Tripel einen, zu Ecken haben, irgend eines (wie \(xx'x''\)) mit dem ihm entsprechenden Dreiseit (\(XX'X''\)) perspectivisch liegt; oder}

2) \Sp{von den Seiten der drei Vierecke \(rstu\), \(r's't'u'\), \(r''s''t''u''\) irgend drei, worunter jedoch von jedem Viereck eine (wie etwa \(\mathfrak{X}\), \(\mathfrak{X}'\), \(\mathfrak{X}''\)), sich in einem Puncte \(p\) treffen; oder endlich}

3) \Sp{von den Ecken der drei Vierseite \(RSTU\), \(R'S'T'U'\), \(R''S''T''U''\) irgend drei, unter denen jedoch von jedem Vierseit eine (wie etwa \(\mathfrak{x}\), \(\mathfrak{x}'\), \(\mathfrak{x}''\)), in einer Geraden \(P\) liegen.}“

Berlin, im März 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II36}{No. 36}{36. Aufgaben und Lehrsätze (1853, b) (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~375--380}
\PaperTitle{\NFolio{S2}{487}Aufgaben und Lehrsätze.}
\SecKey{II36-s1}1. \Sp{Sind in einer Ebene zwei begrenzte Geraden \(AB\) und \(CD\) in beliebiger fester Lage gegeben, so besteht der Ort desjenigen Punctes, aus welchem dieselben unter gleichen Winkeln (oder auch unter Winkeln, die zwei Rechte betragen) gesehen werden, aus zwei Curven dritten Grades.}“ Beide Curven gehen durch die vier Endpuncte der gegebenen Geraden, sowie durch ihren gegenseitigen Schnittpunct. Ferner haben die Curven diejenigen zwei Puncte gemein, aus welchen beide Geraden unter rechten Winkeln erscheinen. Die zwei übrigen gemeinschaftlichen Puncte der Curven sind imaginär und liegen auf der unendlich entfernten Geraden. Der Satz umfasst viele, theils interessante specielle Fälle, welche unter besonderen Annahmen rücksichtlich der gegenseitigen Lage und der Grösse der beiden Geraden eintreten.

\SecKey{II36-s2}2. „\Sp{Hat man in einer Ebene zwei ähnliche Curven dritten Grades, \(C^{3}\) und \(C_{1}^{3}\), deren homologe Dimensionen sich verhalten wie \(2:1\), hält die eine, etwa \(C^{3}\), in ihrer Lage fest, so kann die andere auf 24 verschiedene Arten so gelegt werden, dass beide Curven direct (nicht symmetrisch) ähnlich liegen und einander in irgend einem Paar homologer Puncte \(m\) und \(m_{1}\) und nebstdem noch in irgend zwei nicht homologen Puncten \(n\) und \(q_{1}\) berühren.}“ „\Sp{Durch die 24 Puncte \(m\) in der Curve \(C^{3}\) können Curven achten Grades gehen; und ebenso durch die 24 \(m_{1}\) in \(C_{1}^{3}\).}“

\SecKey{II36-s3}3. „\Sp{In einer beliebigen Curve dritten Grades giebt es im Allgemeinen 36 Paare parallele, gleiche und gleichliegende Krümmungs-Halbmesser.}“ --- „\Sp{Wieviele Paare parallele, gleiche, aber ungleichliegende Krümmungs-Halbmesser giebt es in derselben Curve?}“

Wird eine Gerade \(AB\) von einer Curve dritten Grades, \(C^{3}\), im Puncte \(A\) berührt und im Puncte \(B\) geschnitten, so soll die Strecke \(AB\) schlechthin \Sp{die Tangente} der Curve und die Richtung von \(A\) nach \(B\) ihre \NFolio{S2}{488}\Sp{Richtung} genannt werden. Die Mitte der Tangente heisse \(M\). Zwei parallele Tangenten \(AB\) und \(A_{1}B_{1}\) heissen \Sp{gleichliegend} oder \Sp{ungleichliegend}, jenachdem ihre Richtungen \Sp{gleich} oder \Sp{entgegengesetzt} sind; die ihre Berührungspuncte verbindende Gerade oder Berührungssehne \(AA_{1}\) heisse \(\mathfrak{S}\) und ihre Mitte heisse \(N\). Jede Gerade, welche von der Curve \(C^{3}\) in drei solchen Puncten \(A\), \(B\), \(C\) geschnitten wird, dass der mittlere \(B\) gerade in der Mitte zwischen den äusseren \(A\) und \(C\) liegt, soll hier \Sp{Sehne} oder \(S\) heissen. Gleiche Sehnen, \(S=S_{1}\), sind solche, in denen die drei Schnittpuncte gleich weit von einander abstehen, so dass \(AB=BC=A_{1}B_{1}=B_{1}C_{1}\). Mit Bezug hierauf lassen sich folgende acht Sätze und Aufgaben (4. bis 11.) einfacher aussprechen:

\SecKey{II36-s4}4. „\Sp{Eine beliebige Curve dritten Grades, \(C^{3}\), hat im Allgemeinen 18 Paar parallele, gleiche, aber ungleichliegende Tangenten, und die Mitten \(N\) ihrer 18 Berührungssehnen \(\mathfrak{S}\) liegen in einem bestimmten Kegelschnitte \(E^{2}\).}“

\SecKey{II36-s5}5. „\Sp{Wieviele Paare parallele, gleiche und gleichliegende Tangenten hat dieselbe \(C^{3}\)?}“

\SecKey{II36-s6}6. „\Sp{Wieviele solche Paare Tangenten hat dieselbe Curve \(C^{3}\), welche gegenseitig einander hälften?}“

\SecKey{II36-s7}7. „\Sp{In derselben gegebenen Curve \(C^{3}\) giebt es im Allgemeinen 9 Paar parallele, gleiche Sehnen, \(S=S_{1}\) oder \(ABC=A_{1}B_{1}C_{1}\); und die Mitten, etwa \(N_{1}\), der 9 Geraden \(BB_{1}\), welche die mittleren Puncte der Sehnenpaare verbinden, liegen in dem nämlichen, vorgenannten (4.) Kegelschnitte \(E^{2}\).}“

\SecKey{II36-s8}8. „\Sp{In derselben Curve \(C^{3}\) giebt es ferner 9 solche besondere Sehnen \(ABC=S\), bei welchen die den Schnittpuncten \(A\), \(B\), \(C\) zugehörigen drei Tangenten \(A_{0}\), \(B_{0}\), \(C_{0}\) einander in irgend einem Puncte treffen; dabei ist die Tangente \(B_{0}\) im mittleren Puncte \(B\) zugleich ein Durchmesser der Curve \(C^{3}\), und zudem berühren alle 9 Tangenten \(B_{0}\) den nämlichen genannten Kegelschnitt \(E^{2}\).}“

\SecKey{II36-s9}9. „\Sp{Der Ort der Mitten \(M\) aller Tangenten \(AB\) einer beliebigen Curve \(C^{3}\) ist eine Curve fünfzehnten Grades, \(M^{15}\), welche die Basis \(C^{3}\) in ihren 9 Wendepuncten, sowie in ihren drei unendlich entfernten Puncten berührt, oder vielmehr, welche die 9 Wendepuncte sammt den zugehörigen Wendetangenten, sowie die drei Asymptoten mit \(C^{3}\) gemein, aber zudem die drei unendlich entfernten Puncte der letzteren zugleich zu fünffachen Puncten hat.}“ --- Nimmt man auf den Verlängerungen der Tangente \(AB\) einerseits den Punct \(M_{1}\) so, dass \(AB=BM_{1}\), und andererseits den Punct \(M_{2}\) so, dass \(BA=AM_{2}\) ist, \Sp{so sind die Oerter dieser beiden Puncte \(M_{1}\) und \(M_{2}\) ebenfalls Curven fünfzehnten Grades, \(M_{1}^{15}\)} \NFolio{S2}{489}\Sp{und \(M_{2}^{15}\), welche sich gegen die Basis \(C^{3}\) ähnlich verhalten, wie die Curve \(M^{15}\).}

\SecKey{II36-s10}10. „\Sp{Der Ort der Berührungssehne \(\mathfrak{S}\) aller Paare paralleler Tangenten einer beliebigen Curve \(C^{3}\) ist eine Curve neunter Classe \(\mathfrak{S}^{9}\) und sechsunddreissigsten Grades; und der Ort der Mitte \(N\) der Berührungssehne \(\mathfrak{S}\) ist eine Curve zwölften Grades \(N^{12}\).}“ Diese beiden Ortscurven haben gleichfalls eigenthümliche Beziehung zu der Basis \(C^{3}\), wie die vorigen. „\Sp{Es kann keine zwei Berührungssehnen \(\mathfrak{S}\) geben, die einander hälften.}“

\SecKey{II36-s11}11. „\Sp{Der Ort aller Sehnen \(S\) in der beliebigen Curve \(C^{3}\) ist eine Curve sechster Classe und achtzehnten Grades.}“

Bekannten Sätzen über die Kegelschnitte gewissermassen analog hat man rücksichtlich der Curven dritten Grades folgende zwei Sätze (12. und 13.):

\SecKey{II36-s12}12. I. „\Sp{Zieht man aus irgend einem festen Pol \(P\) in der Ebene einer gegebenen Curve dritten Grades, \(C^{3}\), beliebige Transversalen durch die letztere und legt in den je drei Schnittpuncten die Tangenten an \(C^{3}\), welche einander paarweise in irgend drei Puncten \(Q\) schneiden, so ist der Ort dieser Puncte \(Q\) eine Curve neunten Grades, \(Q^{9}\), welche unter anderen folgende interessante Eigenschaften hat. 1) Sie hat drei dreifache Puncte, \(Q_{3}\), die in einer Geraden \(A_{0}\) liegen; ihre 27 gemeinschaftlichen Puncte mit der Basis \(C^{3}\) bestehen: 2) in 6 Schnitten \(A\), welche in irgend einem Kegelschnitte \(A^{2}\) liegen; 3) in 6 Berührungspuncten \(B\) (die für 12 gemeinschaftliche Puncte zählen), durch welche irgend ein Kegelschnitt \(B^{2}\) geht; 4) in 9 Schnitten \(3D\), \(3E\) und \(3F\), die zu drei in drei Geraden \(D_{0}\), \(E_{0}\) und \(F_{0}\) liegen; 5) die genannten Kegelschnitte \(A^{2}\) und \(B^{2}\) berühren einander doppelt, und jene Gerade \(A_{0}\) (1) ist zugleich ihre Berührungssehne; und endlich 6) die vier Geraden \(A_{0}\), \(D_{0}\), \(E_{0}\) und \(F_{0}\) schneiden einander in einem und demselben Puncte.}“ \Sp{Ferner}: „\Sp{Bewegt sich der Pol \(P\) in einer beliebigen Geraden \(G\), so beschreiben die vier Geraden \(A_{0}\), \(D_{0}\), \(E_{0}\) und \(F_{0}\) beziehlich vier Kegelschnitte \(A_{0}^{2}\), \(D_{0}^{2}\), \(E_{0}^{2}\) und \(F_{0}^{2}\), wovon jeder der drei letzteren die Basis \(C^{3}\) in irgend drei Puncten berührt, u. s. w.}“

II. „\Sp{Liegt der Pol \(P\) insbesondere in der Basis \(C^{3}\) selbst, wobei also die Transversale in nur zwei veränderlichen Puncten schneidet, und somit nur der Schnitt \(Q\) von den zwei zugehörigen Tangenten in Betracht kommt, so ist der Ort dieses Schnittes \(Q\) nur noch eine Curve vierten Grades, \(Q^{4}\), welche drei Doppelpuncte hat, die in der Basis \(C^{3}\) liegen.}“ --- „\Sp{Bewegt sich der Punct \(P\) längs der ganzen Basis \(C^{3}\), so ist die} \NFolio{S2}{490}\Sp{entstehende Schaar Curven \(Q^{4}\) so beschaffen, dass jede beliebige Gerade in der Ebene von je 30 derselben berührt wird.}“

\SecKey{II36-s13}13. „\Sp{Aus jedem Puncte \(P\) in der Ebene einer Curve dritten Grades \(C^{3}\) gehen 6 Tangenten an dieselbe, deren Berührungspuncte, paarweise verbunden, 15 Berührungssehnen \(\mathfrak{S}\) bestimmen. Bewegt sich der Pol \(P\) in irgend einer Geraden \(G\), so berühren die 15 \(\mathfrak{S}\) stets irgend eine und dieselbe Curve neunter Classe \(\mathfrak{S}^{9}\), welche allemal mit der Basis \(C^{3}\) die 9 Wendepuncte und zugehörigen Wendetangenten gemein hat, u. s. w.}“ Wie man bemerken wird, ist dieser Satz im Grunde mit dem obigen (10.) identisch, indem durch Projection der eine in den anderen übergeht.

\SecKey{II36-s14}14. \Sp{Die den beiden vorstehenden Sätzen 12. und 13. analogen Sätze bei der Curve vierten Grades aufzufinden.}

\SecKey{II36-s15}15. „\Sp{Man denke sich in einer Ebene 6 beliebige Puncte \(p\) oder ein vollständiges Sechseck. Die Mitte jeder der 15 Seiten heisse \(a\), und der Mittelpunct des durch je 5 der 6 Puncte \(p\) bestimmten Kegelschnittes heisse \(b\). Durch je 4 der 6 Puncte \(p\) gehen zwei solche Kegelschnitte, deren Mittelpuncte in der durch die beiden übrigen Puncte \(p\) bestimmten Seite liegen; jeder dieser Mittelpuncte heisse \(c\). Die auf diese Weise bestimmten Puncte sammt den 6 Puncten \(p\), was zusammen \(6p+15a+6b+30c=57\) Puncte ausmacht, liegen allemal in irgend einer Curve fünften Grades.}“ „\Sp{Die Gleichung dieser Curve aufzustellen.}“ --- Wenn die gegebenen 6 Puncte \(p\) insbesondere in einem Kegelschnitte \(C^{2}\) liegen, so fallen die 6 Mittelpuncte \(b\) in einen zusammen, der dann ein Doppelpunct der Curve \(C^{5}\) ist. Welche Beziehung haben die beiden Tangenten in diesem Doppelpuncte zu jenem Kegelschnitte \(C^{2}\)?

\SecKey{II36-s16}16. „\Sp{Sind in einer Ebene 6 beliebige Puncte \(p\) gegeben, und legt man an den durch je 5 derselben gehenden Kegelschnitt aus dem jedesmaligen sechsten Puncte die beiden Tangenten und bezeichnet jeden Berührungspunct derselben durch \(a\); denkt sich ferner durch je 4 der 6 Puncte \(p\) diejenigen beiden Kegelschnitte beschrieben, welche die durch die zwei übrigen Puncte \(p\) gehende Gerade berühren und bezeichnet jeden dieser Berührungspuncte durch \(b\), so liegen die auf diese Weise bestimmten 42 Puncte, nämlich \(12a\) und \(30b\), allemal in irgend einer Curve sechsten Grades, welche die gegebenen 6 Puncte \(p\) zu Doppelpuncten hat.}“ „\Sp{Die Gleichung dieser Curve zu finden.}“

\SecKey{II36-s17}17. „\Sp{Sind in einer Ebene 7 beliebige Puncte \(p\) gegeben, und legt man durch je 5 derselben den durch sie bestimmten} \NFolio{S2}{491}\Sp{Kegelschnitt und bezeichnet dessen Schnitte mit der durch die jedesmaligen zwei übrigen Puncte \(p\) gehenden Geraden durch \(a\), so liegen die hierdurch bestimmten 42 Puncte \(a\) allemal in irgend einer Curve sechsten Grades, welche die gegebenen 7 Puncte \(p\) zu Doppelpuncten hat.}“ „\Sp{Die Gleichung dieser Curve aufzustellen.}“

\SecKey{II36-s18}18. „\Sp{Soll eine Curve dritten Grades durch 6 gegebene Puncte \(a\) gehen und einen Doppelpunct \(d\) haben, dessen zugehörige Tangenten beziehlich durch zwei andere gegebene Puncte \(b\) und \(c\) gehen, so finden im Allgemeinen 25 Lösungen statt.}“

\SecKey{II36-s19}19. „\Sp{Soll eine Curve dritten Grades durch 7 gegebene Puncte \(a\) gehen und einen Doppelpunct \(d\) haben, dessen eine Tangente durch einen gegebenen achten Punct \(b\) geht, so giebt es im Allgemeinen 18 Lösungen.}“

\SecKey{II36-s20}20. „\Sp{Soll eine Curve dritten Grades durch 6 gegebene Puncte \(a\) gehen und einen Rückkehrpunct \(r\) haben, dessen Tangente durch einen gegebenen siebenten Punct \(b\) geht, so finden im Allgemeinen 18 Lösungen statt.}“

\SecKey{II36-s21}21. „\Sp{Ueber einer gegebenen Grundlinie \(ab\), deren Endpuncte in einer gegebenen Curve dritten Grades liegen, lassen sich dieser Curve fünf Parallelogramme einschreiben. Die fünf Puncte, in denen die Diagonalen der einzelnen Parallelogramme sich kreuzen, liegen mit der Mitte der Grundlinie \(ab\) allemal in irgend einem Kegelschnitte.}“ Oder:

„\Sp{Zu jeder beliebig angenommenen Sehne \(ab\) in einer gegebenen Curve dritten Gerades\Sic{188} giebt es im Allgemeinen fünf andere Sehnen, die ihr gleich und parallel sind, und die Mitten solcher sechs Sehnen liegen allemal in irgend einem Kegelschnitte.}“ Jede der 6 Sehnen schneidet die gegebene Curve noch in einem dritten Puncte, und diese 6 Puncte liegen ebenfalls in einem Kegelschnitte, welcher zu dem eben genannten eigenthümliche Beziehung hat. Lässt man die Sehnen unendlich klein werden, d. h. in Tangenten übergehen, so geht der vorstehende Satz in einen bekannten Satz über.

\SecKey{II36-s22}22. Zieht man durch einen festen Punct \(p\) in einer gegebenen Curve dritten Grades \(C^{3}\) eine veränderliche Transversale, welche die Curve (ausser in \(p\)) in zwei Puncten \(a\) und \(b\) schneidet, und bezeichnet die Mitte der Strecke \(ab\) durch \(P\), so ist der Ort von \(P\) eine Curve dritten Grades \(P^{3}\), welche \(p\) zum Doppelpunct hat und durch die im Unendlichen liegenden drei Puncte \(a_{\infty}\) der gegebenen Curve \(C^{3}\) geht. Sind \(p\), \(p_{1}\) und \(p_{2}\) drei Puncte der Curve \(C^{3}\), welche in einer Geraden \(G\) liegen, \Sp{so schneiden die ihnen entsprechenden drei Curven \(P^{3}\), \(P_{1}^{3}\) und \(P_{2}^{3}\) einander} \NFolio{S2}{492}\Sp{zusammen (ausser in jenen 3 Puncten \(a_{\infty}\)) in solchen 6 Puncten \(Q\), welche in einem Kegelschnitte \(Q^{2}\) liegen. Wird die Gerade \(G\) sich selbst parallel bewegt, so ändern sich zwar mit den Puncten \(p\), \(p_{1}\), \(p_{2}\) und den Curven \(P^{3}\), \(P_{1}^{3}\), \(P_{2}^{3}\) auch zugleich die 6 Puncte \(Q\), aber der Kegelschnitt \(Q^{2}\), in welchem die letzteren stets liegen, bleibt unveränderlich fest.}

\SecKey{II36-s23}23. Durch 9 gegebene Puncte \(p\) ist die Curve dritten Grades, \(G^{3}\), im Allgemeinen absolut bestimmt; und ebenso die Curve dritter Classe, \(K^{3}\), durch 9 gegebene Tangenten \(g\).

Soll dagegen eine Curve \(G^{3}\) durch 8 gegebene Puncte \(p\) gehen und eine gegebene Gerade \(g\) berühren, so ist sie vierdeutig bestimmt, d. h. so finden 4 Lösungen statt; und gleicherweise ist die Curve \(K^{3}\), wenn sie 8 gegebene Geraden \(g\) berühren und durch einen gegebenen Punct \(p\) gehen soll, vierdeutig bestimmt.

Wie verhält es sich nun in dieser Hinsicht, wenn die Curve \(G^{3}\) durch 7, 6, 5, 4, 3, 2, 1, 0 gegebene Puncte \(p\) gehen und beziehlich 2, 3, 4, 5, 6, 7, 8, 9 gegebene Gerade \(g\) berühren soll? Wie steigt die Zahl der Lösungen? Für die Curve \(K^{3}\) findet in allem Analoges statt.

Berlin, im November 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II37}{No. 37}{37. Algebraische Curven (1854)}
\Source{\emph{J.~reine angew. Math.} 47 (1854), pp.~1--6}
\PaperTitle{\NFolio{S2}{495}Allgemeine Eigenschaften der algebraischen Curven.}
In der Gesammtsitzung der Akademie am 10. August 1848 wurde von Herrn \Name{Steiner} eine Abhandlung über „allgemeine Eigenschaften der algebraischen Curven“ vorgelegt.

Diese Curven werden darin nach Grad und Classe aufgefasst; das Wesen der Doppel- und Rückkehrpuncte, der Doppel- und Wendetangenten wird erläutert, und die gegenseitige Abhängigkeit dieser Elemente und des Grades und der Classe wird nachgewiesen. Bezeichnen \(g\) und \(k\) beziehlich den Grad und die Classe einer Curve, \(K^{g}=\mathfrak{K}^{k}\), ferner \(d\) und \(r\) die Zahl ihrer Doppel- und Rückkehrpuncte, sowie \(t\) und \(w\) die Zahl ihrer Doppel- und Wendetangenten, so hat man die drei Gleichungen
\[g(g-1)=k+2d+3r,\tag{1}\]
\[k(k-1)=g+2t+3w,\tag{2}\]
\[3g(g-2)=6d+8r+w,\tag{3}\]
aus denen, wenn von den darin enthaltenen 6 Grössen irgend drei gegeben sind, die drei übrigen gefunden werden; was somit auf 60 Formeln führt.

Bei Bestimmung der Curven durch gegebene Puncte ergiebt sich der folgende bekannte Satz als

\Head{\HeadMark{II37-h5222}{Erster Fundamentalsatz:}Erster Fundamentalsatz:}
„\Sp{Durch beliebige gegebene \(\frac{1}{2}n(n+3)-1\) Puncte \(a_{1}\) geht eine unzählige Schaar Curven \(n^{\text{ten}}\) Grades, \(A^{n}\), und alle diese Curven gehen nebstdem nothwendig noch durch andere \(\frac{1}{2}(n-1)(n-2)\) bestimmte Puncte \(a_{0}\), so dass sie ein Curvenbüschel \(B(A^{n})\) mit \(n^{2}\) gemeinschaftlichen Schnittpuncten \(a\) bilden.}“ Die Puncte \(a_{1}\) heissen die \Sp{bestimmenden}, die Puncte \(a_{0}\) die \Sp{nothwendigen}, und beide insgesammt, die \(n^{2}\) Puncte \(a\), heissen die \Sp{Grundpuncte} des Büschels \(B(A^{n})\).

\NFolio{S2}{496}Dieser Satz ist für die Betrachtung der Curven einer der wesentlichsten und fruchtbarsten, indem er zahlreiche Folgerungen gewährt. Dahin gehört unter anderen die Erzeugung der Curven durch Curvenbüschel niedrigen Grades, ganz analog, wie die Kegelschnitte durch projectivische Strahlbüschel erzeugt werden. Ferner eine grosse Reihe von Sätzen über gegenseitige Berührung der Curven, wobei sich insbesondere verschiedene merkwürdige Eigenschaften der 28 Doppeltangenten der Curven vierten Grades ergeben.

Ueber die Polaren werden einige neue weiter gehende Gesichtspuncte aufgestellt, die zu einer Menge neuer Resultate führen.

Werden aus einem beliebigen Puncte \(P\) an eine gegebene Curve \(A^{n}\) (die Basis) Tangenten gelegt, so liegen die \(n(n-1)\) Berührungspuncte in einer Curve \(A^{n-1}\); und werden aus demselben Punct \(P\) an diese neue Curve Tangenten gelegt, so liegen die \((n-1)(n-2)\) Berührungspuncte ebenso in einer Curve \(A^{n-2}\); und wird so fortgefahren, so erhält man die auf einander folgenden Curven \(A^{n-1}\), \(A^{n-2}\), \(A^{n-3}\), \(\ldots\) \(A^{2}\), \(A^{1}\), welche \Sp{die successiven Polaren} des Punctes \(P\) in Bezug auf die Basis \(A^{n}\), und zwar nach der Reihe die \(1^{\text{te}}\), \(2^{\text{te}}\), \(3^{\text{te}}\), \(\ldots\), \((n-2)^{\text{te}}\), \((n-1)^{\text{te}}\) Polare genannt, und die in Zeichen, wie folgt, dargestellt werden:
\[\begin{gathered}(P)_{1}:A^{n}=A^{n-1};\quad (P)_{2}:A^{n}=A^{n-2};\quad (P)_{x}:A^{n}=A^{n-x};\quad (P)_{n-2}:A^{n}=A^{2}\\ (P)_{n-1}:A^{n}=A^{1},\end{gathered}\]
wobei also z. B. \((P)_{x}:A^{n}=A^{n-x}\) heisst: die \(x^{\text{te}}\) Polare des Punctes \(P\) in Bezug auf die Basis \(A^{n}\) ist eine Curve vom \((n-x)^{\text{ten}}\) Grade, gleich \(A^{n-x}\). Die \((n-2)^{\text{te}}\) Polare \(A^{2}\) ist ein Kegelschnitt und die \((n-1)^{\text{te}}\) Polare \(A^{1}\) ist eine Gerade.

Bewegt sich der Pol \(P\) in irgend einer Linie \(L\) (Directrix), so wird jede seiner Polaren, wie etwa die \(x^{\text{te}}\), eine continuirliche Schaar Curven \(A^{n-x}\), oder \(S(A^{n-x})\), durchlaufen, die irgend eine Curve umhüllen, welche die \Sp{\(x^{\text{te}}\) Polar-Enveloppe \(E_{x}\) des bewegten Poles \(P\) oder schlechthin die \(x^{\text{te}}\) Polare der Leitlinie \(L\) in Bezug auf die Basis \(A^{n}\)} genannt wird. In Zeichen wird dies, wie folgt, ausgedrückt:
\[(L)_{x}:A^{n}=S(A^{n-x})=E_{x}.\tag{4}\]

Ist die Directrix \(L\) eine gegebene Curve, etwa vom \(r^{\text{ten}}\) Grade, gleich \(D^{r}\), so ist auch der Grad jeder ihrer Polaren \(E_{1}\), \(E_{2}\), \(\ldots\) \(E_{n-1}\) bestimmt, nämlich es ist allgemein
\[(D^{r})_{x}:A^{n}=E_{x}^{r(r+2x-3)(n-x)};\tag{5}\]
d. h.: „\Sp{Die \(x^{\text{te}}\) Polare der Curve \(D^{r}\) in Bezug auf die Basis \(A^{n}\) ist eine Curve \(E_{x}\) vom \(r(r+2x-3)(n-x)^{\text{ten}}\) Grade;}“ oder: „\Sp{Bewegt sich der Pol \(P\) in der Curve \(D^{r}\), so ist seine \(x^{\text{te}}\) Polar-Enveloppe \(E_{x}\) eine Curve vom genannten Grade.}“

\NFolio{S2}{497}Für die erste und letzte Polare, also für \(x=1\) und \(x=n-1\) hat man insbesondere
\[(D^{r})_{1}:A^{n}=E_{1}^{r(r-1)(n-1)};\tag{6}\]
und
\[(D^{r})_{n-1}:A^{n}=E_{n-1}^{r(r+2n-5)};\tag{7}\]
ist dagegen \(r=1\), also die Directrix eine Gerade \(D^{1}\), so hat man (5)
\[(D^{1})_{x}:A^{n}=E_{x}^{2(x-1)(n-x)},\tag{8}\]
und für \(x=1\) und \(x=n-1\) kommt
\[(D^{1})_{1}:A^{n}=E_{1}^{0};\tag{9}\]
und
\[(D^{1})_{n-1}:A^{n}=E_{n-1}^{2(n-2)}=\mathfrak{E}^{n-1},\tag{10}\]
d. h. „\Sp{Bewegt sich der Pol \(P\) auf einer Geraden \(D^{1}\) (9), so ist seine erste Polar-Enveloppe vom nullten Grad, \(E_{1}^{0}\), was anzeigt, dass die \(S(A^{n-1})\) sich in \((n-1)^{2}\) Puncten \(a\) schneiden, auf welche sich die Enveloppe reducirt, oder dass die Schaar Polaren \(A^{n-1}\) in ein Büschel \(B(A^{n-1})\) übergehen;}“ und (10) „\Sp{die \((n-1)^{\text{te}}\) Polare einer Geraden \(D^{1}\) in Bezug auf die Basis \(A^{n}\) ist eine Curve vom \(2(n-2)^{\text{ten}}\) Grad und von der \((n-1)^{\text{ten}}\) Classe \(\mathfrak{E}^{n-1}\).}“

Für die Betrachtung der Polaren dient der folgende, allgemein bekannte Satz als

\Head{\HeadMark{II37-h5231}{Zweiter Fundamentalsatz:}Zweiter Fundamentalsatz:}
„\Sp{Nimmt man in Bezug auf dieselbe Basis \(A^{n}\) von zwei beliebigen Puncten \(P\) und \(Q\) die ersten Polaren, seien diese \(P^{n-1}\) und \(Q^{n-1}\), und nimmt man sodann verwechselt die erste Polare von \(P\) in Bezug auf die Curve \(Q^{n-1}\) und die erste Polare von \(Q\) in Bezug auf \(P^{n-1}\), so sind diese beiden Polaren eine und dieselbe Curve \(R^{n-2}\); oder in Zeichen:}
\[(Q)_{1}:[(P)_{1}:A^{n}]=(P)_{1}:[(Q)_{1}:A^{n}]=R^{n-2}.\text{“}\tag{11}\]

Dieser Satz ist ebenso folgenreich, wie der obige. Durch wiederholte Anwendung desselben folgt zunächst, dass
\[(Q)_{y}:[(P)_{x}:A^{n}]=(P)_{x}:[(Q)_{y}:A^{n}]=R^{n-x-y}.\tag{12}\]
Eine andere Folgerung ist:

„\Sp{Liegt der Punct \(Q\) in der \(x^{\text{ten}}\) Polare von \(P\), also in \(P^{n-x}\), so geht die \((n-x)^{\text{te}}\) Polare von \(Q\), also \(Q^{x}\), durch den Punct \(P\).}“ Ebenso folgt daraus der schöne Reciprocitätssatz:

„\Sp{Hat die \(x^{\text{te}}\) Polare eines Punctes \(P\), also \(P^{n-x}\), einen Doppelpunct \(Q\), so hat auch umgekehrt die \((n-x-1)^{\text{te}}\) Polare des letzteren, d. i. \(Q^{x+1}\), jenen Punct \(P\) zum Doppelpunct.}“

Die Doppelpuncte der Polaren spielen eine wesentliche Rolle, wie aus dem folgenden Beispiel zu ersehen ist.

\NFolio{S2}{498}„\Sp{Der Ort desjenigen Punctes \(P\), dessen erste Polare, \(P^{n-1}\), einen Doppelpunct \(Q\) hat, ist eine Curve vom \(3(n-2)(n-2)^{\text{ten}}\) Grad}
\[=P_{0}^{3(n-2)^{2}},\]
\Sp{und der Ort des Doppelpunctes \(Q\) ist eine Curve vom \(3(n-2)^{\text{ten}}\) Grad}
\[=Q_{0}^{3(n-2)};\text{“}\]
diese letztere Curve \(Q_{0}\) ist also zugleich auch der Ort desjenigen Punctes \(Q\), dessen \((n-2)^{\text{te}}\) Polare, \(Q^{2}\), einen Doppelpunct \(P\) hat, und jene erste Curve \(P_{0}\) ist der Ort dieses Doppelpunctes. Die Polare \(Q^{2}\) ist somit ein Kegelschnitt, der aus zwei Geraden besteht, die sich in \(P\) schneiden. Die Curven \(P_{0}\) und \(Q_{0}\) werden nebst anderen \Sp{conjugirte Kern-Curven} der Basis \(A^{n}\) genannt. Sie haben unter anderen folgende Eigenschaften:

„\Sp{Die Curve \(Q_{0}\) geht durch die \(3n(n-2)\) Wendepuncte der Basis \(A^{n}\), wogegen die Curve \(P_{0}\) alle Wendetangenten derselben berührt.}“ --- „\Sp{Die Curve \(P_{0}\) ist von der \(3(n-1)(n-2)^{\text{ten}}\) Classe; und von gleicher Classe ist im Allgemeinen diejenige Curve \(R_{0}\), welche von der Geraden \(PQ\) umhüllt wird; diese Curve \(R_{0}\) berührt ebenfalls die Wendetangenten der Basis \(A^{n}\);}“ etc. --- „\Sp{Die \((n-1)^{\text{te}}\) Polare von jeder beliebigen Curve \(D^{r}\), d. i. \(D^{r(r+2n-5)}\) (7), berührt die Kerncurve \(P_{0}\) in \(3r(n-2)\) Puncten;}“ etc. --- „\Sp{Die Kerncurve \(P_{0}\) hat}

\(3(n-2)(4n-9)\) \Sp{Wendetangenten},

\(\frac{3}{2}(n-2)[(3n^{2}+1)(n-4)+28]\) \Sp{Doppeltangenten},

\(12(n-2)(n-3)\) \Sp{Rückkehrpuncte und}

\(\frac{3}{2}(n-2)[3(n-2)^{3}-14(n-2)+11]\) \Sp{Doppelpuncte.}“

„\Sp{Sind \(P_{1}\) und \(P_{2}\) irgend zwei solche Puncte, deren erste Polaren \(P_{1}^{n-1}\) und \(P_{2}^{n-1}\) einander in irgend einem Puncte \(X\) berühren sollen, so muss die Gerade \(P_{1}P_{2}\) allemal die Curve \(P_{0}\) in irgend einem Puncte \(P\) berühren, und so ist der Punct \(X\) der zu \(P\) reciproke Pol \(Q\), und die Gerade \(PQ\) ist die gemeinsame Tangente jener Polaren im Puncte \(X=Q\). Also können alle ersten Polaren \(P_{1}^{n-1}\), \(P_{2}^{n-1}\), \(\ldots\) einander nur in solchen Puncten \(Q\) berühren, welche in der Kerncurve \(Q_{0}\) liegen und somit zugleich Doppelpuncte von einzelnen derselben sind. Jeder Tangente \(PP_{1}\) der Curve \(P_{0}\) entspricht ein Büschel erster Polaren (9), \(B(P_{1}^{n-1})\), die sich in einem und demselben Puncte \(Q\) berühren, welcher der reciproke Pol zum Berührungspunct \(P\) der Tangente ist. Ist \(PP_{1}\) insbesondere eine Wendetangente der Kerncurve \(P_{0}\), so osculiren sich ihre Polaren \(B(P_{1}^{n-1})\) in \(Q\); und ist \(PP_{1}\) eine Doppeltangente von \(P_{0}\), so berühren sich die} \NFolio{S2}{499}\Sp{Polaren \(B(P_{1}^{n-1})\) in zwei verschiedenen Puncten \(Q\). Ist ferner insbesondere \(P\) ein Doppelpunct der Curve \(P_{0}\), so hat seine erste Polare \(P^{n-1}\) zwei Doppelpuncte \(Q\), und somit giebt es ebenso viele erste Polaren, welche zwei Doppelpuncte haben, als die Kerncurve \(P_{0}\) Doppelpuncte hat;}“ u. s. w.

Die gesammten ersten Polaren \(P^{n-1}\), \(P_{1}^{n-1}\), \(P_{2}^{n-1}\), \(\ldots\) bilden ein sogenanntes Netz, welches durch irgend drei derselben (die nicht zu einem Büschel gehören) bestimmt ist, und wodurch dann auch die Basis \(A^{n}\) bestimmt wird. Haben die drei gegebenen Curven gemeinschaftliche Puncte [1, 2, 3, \(\ldots\) bis höchstens \(\frac{1}{2}(n-1)(n+2)-2\)], so sind dieselben Doppelpuncte der Kerncurve \(Q_{0}\). \Sp{Daher ist} z. B. \Sp{der Ort der Doppelpuncte (oder der Berührungspuncte) aller Curven \(P^{x}\), welche durch dieselben gegebenen \(\frac{1}{2}x(x+3)-2\) Puncte \(d\) gehen, eine Curve \(Q^{3(x-1)}\), welche die Puncte \(d\) zu Doppelpuncten hat. Sollen die Curven \(P^{x}\) durch \(\frac{1}{2}x(x+3)-1\) Puncte \(d\) gehen, so bilden sie ein Büschel \(B(P^{x})\) und dann haben sie zusammen \(3(x-1)^{2}\) Doppelpuncte.}

Ueber die obigen Polaren (Polar-Enveloppen) wird bemerkt, dass wenn man eine derselben zur Directrix annimmt, ihr ebenfalls eine Reihe Polarcurven entsprechen, von denen die eine vorzugsweise ihre \Sp{reciproke Polare} genannt wird. Nämlich wird von der \(x^{\text{ten}}\) Polare einer Curve \(D^{r}\), also von (5)
\[E_{x}^{r(r+2x-3)(n-x)},\]
die \((n-x)^{\text{te}}\), d. i. die reciproke Polare genommen, so müsste diese die gegebene Curve \(D^{r}\) sein; nach der allgemeinen Formel (5) ist sie aber, wenn \(r(r+2x-3)(n-x)=s\) gesetzt wird, eine Curve vom \(s[s+2(n-x)-3]x^{\text{ten}}\) Grad. Hier ist also der scheinbare Widerspruch noch auffallender, als bei der gewöhnlichen Polarität, wo die Basis nur ein Kegelschnitt ist, ein Fall, für welchen er durch \Name{Poncelet} aufgeklärt worden. Hier wird das Paradoxon, wie folgt, erklärt.

Die erste Polare von \(D^{r}\) in Bezug auf die Basis \(A^{n}\) ist \(E_{1}^{r(r-1)(n-1)}\), und für die \((n-1)^{\text{te}}\) Polare von dieser giebt die Formel (7)
\[E_{n-1}^{r(r-1)(n-1)[r(r-1)(n-1)+2n-5]},\]
statt dass sie vermöge der Reciprocität bloss die ursprüngliche Curve \(D^{r}\) geben sollte. Dieses Wundersame klärt sich nun dadurch auf, dass die Curve \(E_{n-1}\)

1) aus \((n-1)^{2}\) Mal der Curve \(D^{r}\) nebst deren \(3r(r-2)\) Wendetangenten und \(\frac{1}{2}r(r-2)(r^{2}-9)\) Doppeltangenten, wobei noch jede Wendetangente als eine 3fache und jede Doppeltangente als eine 2fache Gerade zu zählen ist, also aus \((n-1)^{2}\times(D^{r}+2d+3w)\), und

\NFolio{S2}{500}2) aus den \(3r(r-1)(n-1)(n-2)\) gemeinschaftlichen Tangenten der Curve \(D^{r}\) und der Kerncurve \(P_{0}\)

\noindent besteht.

Eine gegebene Curve \(Q^{q}\) kann von den Curven eines in derselben Ebene gegebenen Büschels \(B(P^{p})\) in \(q(q+2p-3)\) Puncten \(R\) berührt werden, welche allemal mit den \(3(p-1)^{2}\) Doppelpuncten des Büschels \(B(P^{p})\) zusammen in einer Curve \(R^{q+2p-3}\) liegen. --- Sind in derselben Ebene irgend zwei Curvenbüschel \(B(P^{p})\) und \(B(Q^{q})\) gegeben, so ist der Ort des Punctes \(R\), in welchem sich je zwei Curven beider Büschel berühren, eine Curve vom \((2p+2q-3)^{\text{ten}}\) Grad; und die Anzahl derjenigen Puncte \(R_{1}\), in welchen sich zwei Curven \(P^{p}\) und \(Q^{q}\) beider Büschel osculiren, ist
\[=3[(p+q)(p+q-6)+2pq+5].\]
Sind in einer Ebene drei beliebige Curven-Büschel \(B(P^{p})\), \(B(Q^{q})\) und \(B(R^{r})\) gegeben, so ist die Zahl derjenigen Puncte, in welchen je drei dieser Curven einander berühren, im Allgemeinen
\[=4(pq+pr+qr)-6(p+q+r-1).\]

Für die Curven dritten und vierten Grades insbesondere ergeben sich aus der obigen allgemeinen Betrachtung viele, zum Theil ganz neue interessante Eigenschaften, wie leicht zu ermessen. Namentlich treten hier wiederum eigenthümliche Relationen der 28 Doppeltangenten der Curve vierten Grades hervor, ein Gegenstand, über welchen bisherige Bemühungen noch wenig ermittelt haben. Ueber die Curve dritten Grades bieten sich noch mehr specielle Fälle dar; dabei wird nachgewiesen, dass das eigentliche Wesen vieler ihrer Eigenschaften vornehmlich auf der sogenannten \Sp{Involution} beruht.

Durch verschiedene Correlationssysteme werden theils analoge Resultate, wie durch die Polarität, theils aber auch neue Sätze über Curven gewonnen.

\selectlanguage{german}\frenchspacing
\UnitStart{II38}{No. 38}{38. Curven mit einem Mittelpuncte (1854)}
\Source{\emph{J.~reine angew. Math.} 47 (1854), pp.~7--105}
\PaperTitle{\NFolio{S2}{503}Ueber solche algebraische Curven, welche einen Mittelpunct haben, und über darauf bezügliche Eigenschaften allgemeiner Curven, sowie über geradlinige Transversalen der letzteren.}
\Head{\SecKey{II38-s1}§ 1.}
Die Curven zweiten Grades haben schon an sich Mittelpuncte, es ist eine ihnen innewohnende Eigenschaft. Anders verhält es sich mit den Curven höherer Ordnung. Wohl besitzen noch die Curven dritten Grades die Eigenschaft, dass sie sich durch Projection in solche umwandeln lassen, welche Mittelpuncte haben; wogegen alle höheren Curven gewisse Beschränkungen zu erleiden haben, wenn ihnen die Eigenschaft eines Mittelpunctes zukommen soll.

Unter „\Sp{Mittelpunct}“ einer Curve \(m^{\text{ten}}\) Grades, \(C^{m}\), wird ein solcher in ihrer Ebene liegender Punct \(\mathfrak{M}\) verstanden, welcher die Eigenschaft hat, dass jede durch ihn gezogene unbegrenzte Gerade \(S\) die Curve in solchen \(m\) Puncten schneidet, welche paarweise gleichweit von ihm abstehen, so dass also die Schnittpuncte auf beiden Seiten von jenem Puncte \(\mathfrak{M}\) gleich vertheilt sind, und jedem Punct \(p\) auf der einen Seite ein anderer \(p_{1}\) auf der entgegengesetzten Seite in gleichem Abstande von \(\mathfrak{M}\) entsprechen muss und sein „\Sp{Gegenpunct}“ genannt wird. Hiernach möchte es scheinen, als könne eine Curve \(C^{m}\) nur dann einen Mittelpunct \(\mathfrak{M}\) haben, wenn ihr Gradexponent \(m\) eine gerade Zahl ist, etwa \(m=2\mu\), weil nur dann in jeder Transversalen \(S\) zu beiden Seiten von \(\mathfrak{M}\) gleichviel Schnitte liegen können, was dagegen, wenn \(m\) ungerade, \(m=2\nu-1\), nicht möglich ist. Indessen wird dieser scheinbare Einwand dadurch beseitigt, dass im letzteren Falle ein einzelner Schnittpunct im Mittelpuncte \(\mathfrak{M}\) selbst liegt, somit ein Zweig der Curve \(C^{2\nu-1}\) durch ihren Mittelpunct selbst geht, wobei alsdann auf jeder Seite von diesem noch \(\nu-1\) Schnitte liegen, die \NFolio{S2}{504}sich paarweise als Gegenpuncte entsprechen; jener besondere Punct aber muss nothwendig ein Wendepunct der Curve \(C^{2\nu-1}\) sein.

In besonderen Fällen kann die Curve \(C^{m}\) auch öfter durch ihren eigenen Mittelpunct \(\mathfrak{M}\) gehen, und zwar verhält es sich damit, wie folgt. Ist \(m=2\mu\), so können insbesondere gleichzeitig 2 oder 4 oder 6 etc. Zweige der Curve \(C^{2\mu}\) durch \(\mathfrak{M}\) gehen, d. h. sie kann ihren Mittelpunct \(\mathfrak{M}\) zugleich zum vielfachen Puncte haben, jedoch nur zum 2, 4, 6, \(\ldots\) \(2(\mu-1)\)fachen. Und ist \(m=2\nu-1\), so muss nothwendig ein Zweig der Curve \(C^{2\nu-1}\) durch ihren Mittelpunct \(\mathfrak{M}\) gehen, aber es können insbesondere auch 3, 5, 7, \(\ldots\) Zweige durch denselben gehen, wo er dann ein ebenso vielfacher Punct von ihr ist. In beiden Fällen sind die Tangenten im Mittelpuncte \(\mathfrak{M}\) höherer Art, nämlich sie sind zugleich Wendetangenten der respectiven Zweige und haben somit, wenn \(x\) Zweige durch \(\mathfrak{M}\) gehen, daselbst \(x+2\) Puncte mit der Curve gemein, was als eine \((x+2)\)punctige Berührung anzusehen ist.

\Head{\SecKey{II38-s2}§ 2.}
Zur Bestimmung solcher Curven \(C^{m}\), welche Mittelpuncte haben, durch gegebene Puncte kann entweder 1) der Mittelpunct \(\mathfrak{M}\) selbst gegeben werden und nebstdem noch eine genügende Anzahl anderer Puncte \(p\), durch welche die Curve gehen soll; oder es können 2) bloss solche beliebige Puncte \(p\), durch welche die Curve gehen soll, gegeben und dazu verlangt werden, dass dieselbe einen Mittelpunct \(\mathfrak{M}\) haben müsse, dessen Lage dann durch jene Puncte erst bedingt wird. Bei dieser Bestimmung, sowie schon vorhin (\Go{or-II38-s1}{§ 1}) und auch in der Folge macht sich der Umstand geltend, ob der Gradexponent \(m\) eine \Sp{gerade} oder eine \Sp{ungerade} Zahl, also ob \(\alpha\)) \(m=2\mu\), oder \(\beta\)) \(m=2\nu-1\) ist; denn danach scheiden sich die Sätze folgendermassen:

„\Sp{Ist der Mittelpunct \(\mathfrak{M}\) gegeben, so ist}

\(\alpha\)) \Sp{Die Curve \(C^{2\mu}\) bestimmt durch \((\mu+1)^{2}-1=\frac{1}{4}m(m+4)\),}

\(\beta\)) \Sp{Die Curve \(C^{2\nu-1}\) bestimmt durch \(\nu(\nu+1)-1=\frac{1}{4}[m(m+4)-1]\)}

\noindent \Sp{beliebige andere gegebene Puncte \(p\), durch welche sie gehen soll.}“\Fn{Zur Bestimmung der Curven, welche Mittelpuncte haben, bietet die Gleichung derselben ein anschauliches und bequemes Mittel dar. Wenn nämlich die in beliebig schiefwinkligen Coordinaten nach den Dimensionen der Veränderlichen (\(x\) und \(y\)) geordnete Gleichung einer Curve \(C^{m}\) von der höchsten Dimension abwärts nur die abwechselnden Dimensionen enthält, alle übrigen gleich Null sind, wenn somit die Gleichung von der Form \[D^{m}+D^{m-2}+D^{m-4}+\cdots+D^{m-2\alpha+2}+\cdots=0\] ist, so hat die Curve allemal den Anfangspunct zugleich zu ihrem Mittelpuncte \(\mathfrak{M}\). Werden die zwei Zahlformen von \(m\) unterschieden, so hat man folgende zwei Gleichungen: \[\begin{aligned}&\text{I.}&D^{2\mu}+D^{2\mu-2}+D^{2\mu-4}+\cdots+D^{2}+D^{0}&=0;\text{ für } C^{2\mu},\\&\text{II.}&D^{2\nu-1}+D^{2\nu-3}+D^{2\nu-5}+\cdots+D^{3}+D^{1}&=0;\text{ für } C^{2\nu-1}.\end{aligned}\] \NPar Jenachdem also der Gradexponent \Sp{gerad} oder \Sp{ungerad} ist, enthält die Mittelpuncts-Gleichung der Curve \(C^{m}\) auch nur die Glieder von \Sp{gerader} oder \Sp{ungerader} Dimension, indem alle übrigen gleich 0 sein müssen. In (I.) bezeichnet \(D^{0}\) das constante Glied. Dass die Curve \(C^{2\nu-1}\) nothwendig durch ihren eigenen Mittelpunct geht, ist aus (II.) ersichtlich. \NPar Da jede Dimension ein Glied mehr umfasst, als ihr Exponent anzeigt, z. B. da \(D^{\alpha}\) die \(\alpha+1\) Glieder \[y^{\alpha},\quad y^{\alpha-1}x,\quad y^{\alpha-2}x^{2},\quad \ldots\quad yx^{\alpha-1},\quad x^{\alpha},\] abgesehen von den Coefficienten, umfasst, so ist die Zahl aller Glieder in den beiden Gleichungen \[\begin{aligned}\text{in (I.): }&=(\mu+1)^{2}=\frac{1}{4}(m+2)^{2},\\\text{in (II.): }&=\nu(\nu+1)=\frac{1}{4}(m+1)(m+3).\end{aligned}\] Daraus ist zu entnehmen, durch wieviele gegebene Puncte \(p\) eine Curve \(C^{m}\) bestimmt wird, wenn sie durch dieselben gehen und einen anderen gegebenen Punct \(\mathfrak{M}\) zum Mittelpunct haben soll.}

\NFolio{S2}{505}Da im Allgemeinen eine Curve \(m^{\text{ten}}\) Grades durch
\[\gamma)\quad \frac{1}{2}m(m+3)\]
Puncte \(p\) bestimmt wird, so sieht man, wieviele bestimmende Puncte \(p\) durch den gegebenen Mittelpunct vertreten werden, nämlich

„\Sp{Der Mittelpunct \(\mathfrak{M}\) vertritt}
\[\begin{aligned}&\alpha^{0})\text{ bei } C^{2\mu}:&\mu(\mu+1)&=\frac{1}{4}m(m+2),\\&\beta^{0})\text{ bei } C^{2\nu-1}:&\nu^{2}&=\frac{1}{4}[m(m+2)+1]\end{aligned}\]
\Sp{bestimmende Puncte \(p\).}“

Aber der gegebene Mittelpunct bedingt noch mehr; denn mit ihm sind auch zugleich alle Gegenpuncte \(p_{1}\) zu den gegebenen Puncten \(p\) bestimmt oder als gegeben anzusehen, durch welche die Curve nothwendig ebenfalls geht, so dass also zusammen beziehlich (\(\alpha\) und \(\beta\))
\[\frac{1}{2}m(m+4)\text{ und }\frac{1}{2}[m(m+4)-1]\]
Puncte \(p\) und \(p_{1}\) gegeben sind, somit mehr, als die Bestimmung der Curve im Allgemeinen erheischt oder zulässt (\(\gamma\)), und zwar sind
\[\begin{aligned}&\text{für } C^{2\mu}:&\mu&=\frac{1}{2}m,\\&\text{für } C^{2\nu-1}:&\nu-1&=\frac{1}{2}(m-1)\end{aligned}\]
Puncte mehr gegeben, ohne dass dadurch die Curve überbestimmt wird. Den obigen Satz kann man danach auch so aussprechen:

„\Sp{Sind \(\mu(\mu+2)(=\frac{1}{4}m(m+4))\) oder \(\nu(\nu+1)-1(=\frac{1}{4}[m(m+4)-1])\) beliebige begrenzte Gerade oder Sehnen \(pp_{1}\) gegeben, die alle durch denselben Punct \(\mathfrak{M}\) gehälftet werden, so liegen ihre} \NFolio{S2}{506}\Sp{\(2\mu(\mu+2)\) oder \(2\nu(\nu+1)-2\) Endpuncte \(p\) und \(p_{1}\) allemal in einer durch sie bestimmten Curve \(C^{2\mu}\) oder \(C^{2\nu-1}\), welche den Punct \(\mathfrak{M}\) zum Mittelpunct hat.}“

\Head{\SecKey{II38-s3}§ 3.}
Lässt man von den genannten Sehnen \(pp_{1}\) eine weg, so ist die Curve durch die Endpuncte der übrigen nicht mehr bestimmt, aber durch jeden Punct \(p^{0}\), den man frei annimmt, und durch den sie gehen soll, wird sie bestimmt (weil dann nebst \(\mathfrak{M}\) wieder ebenso viele \(p\) gegeben sind, wie vorhin), so dass also unendlich viele Curven \(C^{m}\) durch diese übrigen Endpuncte möglich sind, die \(\mathfrak{M}\) zum Mittelpunct haben. Aber alle diese Curven schneiden einander ausser den Endpuncten der Sehnen noch in anderen bestimmten Puncten \(q\) und \(q_{1}\), deren Zahl beziehlich \(2(\mu-1)^{2}\) und \(2(\nu-1)(\nu-2)+1\) ist, so dass sie einen Curvenbüschel \(B(C^{m})\) mit \(m^{2}\) Grundpuncten bilden (vgl. die vorhergehende Abhandlung). Die neuen Puncte sind ebenso paarweise die Endpuncte von Sehnen \(qq_{1}\), welche ihre Mitten in \(\mathfrak{M}\) haben; und im zweiten Falle, wo \(m=2\nu-1\), liegt der ungerade oder einzelne Punct, etwa \(q_{0}\), in \(\mathfrak{M}\) selbst. Also:

„\Sp{Sind \(\mu(\mu+2)-1\) oder \(\nu(\nu+1)-2\) beliebige Sehnen \(pp_{1}\) gegeben, die alle durch denselben Punct \(\mathfrak{M}\) gehälftet werden, so gehen durch ihre Endpuncte die Curven eines Büschels \(B(C^{2\mu})\) oder \(B(C^{2\nu-1})\), welche alle den Punct \(\mathfrak{M}\) zum Mittelpunct haben, und deren übrige \(2(\mu-1)^{2}\) oder \(2(\nu-1)(\nu-2)+1\) gemeinschaftliche Schnittpuncte (\(q\) und \(q_{1}\)) ebenfalls paarweise die Endpuncte solcher Sehnen \(qq_{1}\) sind, die ihre Mitten in \(\mathfrak{M}\) haben. Im zweiten Falle liegt der einzelne Punct \(q_{0}\) im Mittelpuncte \(\mathfrak{M}\) selbst, so dass alle Curven des Büschels \(B(C^{2\nu-1})\) durch ihren gemeinsamen Mittelpunct gehen, der zugleich ein Wendepunct von jeder ist.}“

So gehen also z. B. durch die vier Endpuncte zweier Sehnen \(pp_{1}\) ein Kegelschnitt-Büschel \(B(C^{2})\), welche alle \(\mathfrak{M}\) zum Mittelpunct, die beiden Sehnen zu Durchmessern, aber weiter keinen Punct gemein haben, weil \(2(\mu-1)^{2}=0\), wenn \(\mu=1\) ist. Durch die 8 Endpuncte von 4 Sehnen \(pp_{1}\) gehen die Curven eines \(B(C^{3})\), die noch einen neunten Punct \(q_{0}\) gemein haben müssen, welcher der Mittelpunct \(\mathfrak{M}\) selbst und zugleich Wendepunct von jeder ist. Durch die 14 Endpuncte von 7 Sehnen \(pp_{1}\) gehen die Curven eines \(B(C^{4})\), welche \(\mathfrak{M}\) zum Mittelpunct haben und sich noch in den Endpuncten einer neuen Sehne \(qq_{1}\) schneiden, die gleichfalls ihre Mitte in \(\mathfrak{M}\) hat; u. s. w.

Einige andere Eigenschaften der obigen Curvenbüschel treten weiter unten gelegentlich hervor.

\NFolio{S2}{507}\Head{\SecKey{II38-s4}§ 4.}
Zum Behuf späterer Betrachtungen mag hier bemerkt werden, dass eine Curve \(C^{m}\), welche einen Mittelpunct hat, auch in solcher speciellen Form erscheinen kann, wo sie aus verschiedenen Theilen besteht. So kann z. B. der Kegelschnitt \(C^{2}\)

1) \Sp{Durch zwei sich schneidende Gerade \(A\) und \(B\) vertreten werden, deren Schnittpunct als Mittelpunct \(\mathfrak{M}\) anzusehen ist}; oder

2) \Sp{Durch zwei parallele Gerade, \(A\#B\), wo dann der Mittelpunct unbestimmt bleibt, nämlich jeder Punkt sein kann, welcher von \(A\) und \(B\) gleich weit absteht, also eine dritte Gerade \(C\) zum Ort hat, die mit \(A\) und \(B\) parallel und in der Mitte zwischen ihnen liegt.}

Gleicherweise kann eine Curve \(C^{3}\), welche einen Mittelpunct haben soll, insbesondere durch folgende Elemente vertreten werden.

1) \Sp{Durch einen Kegelschnitt \(C^{2}\) und irgend eine durch seinen Mittelpunct gehende Gerade \(C^{1}\), wobei der Mittelpunct \(\mathfrak{M}\) von \(C^{2}\) auch zugleich als Mittelpunct von \(C^{3}(=C^{2}+C^{1})\) anzusehen ist.} (Dies gilt also auch, wenn \(C^{2}\) eine Parabel und \(C^{1}\) irgend ein Durchmesser derselben ist.)

2) \Sp{Durch drei Gerade und zwar} a) \Sp{durch drei sich in einem Punct schneidende Gerade, wo dann dieser Punct selbst der Mittelpunct ist} (hierin sind auch die zwei besonderen Zustände inbegriffen, wo die drei Geraden parallel, oder zwei parallel und die dritte im Unendlichen); oder b) \Sp{durch zwei parallele und eine sie schneidende Gerade, wobei die Mitte des von jenen beiden auf der letzteren begrenzten Stückes der Mittelpunct ist; oder endlich} c) \Sp{durch drei parallele Gerade, wenn die eine gleich weit von den beiden anderen absteht, wobei dann jeder Punct in der mittleren Geraden als Mittelpunct anzusehen ist.}

Analogerweise kann die Curve \(C^{4}\) in Theile zerfallen; u. s. w.

\Head{\SecKey{II38-s5}§ 5.}
Die obige zweite Frage (\Go{or-II38-s2}{§ 2}) verlangt zu wissen: „\Sp{Wieviele beliebige Puncte \(p\) dürfen höchstens gegeben werden, wenn durch dieselben eine Curve \(C^{m}\) gehen soll, welche einen Mittelpunct hat, der aber nicht gegeben ist.}“

Man überzeugt sich leicht, dass unter dieser Bedingung nur zwei Puncte \(p\) mehr gegeben werden dürfen, als im obigen Falle (\Go{or-II38-s2}{§ 2}), wo der Mittelpunct \(\mathfrak{M}\) selbst mit gegeben war. Denn sobald nur \Sp{ein} Punct, \NFolio{S2}{508}etwa \(q\), mehr gegeben, so kann \(\mathfrak{M}\) schon nicht mehr beliebig liegen, sondern muss sich auf einen Ort beschränken, der irgend eine Curve \(\mathfrak{M}^{x}\) sein wird; und wenn man statt \(q\) einen anderen beliebigen Punct \(r\) als gegeben annimmt, so wird der Mittelpunct \(\mathfrak{M}\) der Curve \(C^{m}\) einen anderen Ort, etwa \(\mathfrak{M}_{1}^{x}\), haben; und soll nun eine Curve \(C^{m}\) durch beide Puncte \(q\) und \(r\) gehen, so kann ihr Mittelpunct \(\mathfrak{M}\) nur in einem den Ortscurven \(\mathfrak{M}^{x}\) und \(\mathfrak{M}_{1}^{x}\) gemeinsamen Puncte liegen. Da diese Ortscurven sich aber in mehreren Puncten schneiden, so wird die Curve \(C^{m}\) nicht absolut bestimmt sein, sondern die gestellten Bedingungen werden mehrere Lösungen gestatten. Also:

„\Sp{Soll eine Curve \(C^{m}\) einen Mittelpunct haben, so ist sie}

\(\alpha\)) als \(C^{2\mu}\) durch \(\mu(\mu+2)+2=\frac{1}{4}[m(m+4)+8]\),

\(\beta\)) als \(C^{2\nu-1}\) durch \(\nu(\nu+1)+1=\frac{1}{4}[m(m+4)+7]\)

\noindent \Sp{beliebig gegebene Puncte \(p\) bestimmt, jedoch nicht absolut bestimmt, sondern es finden im Allgemeinen mehrere Lösungen statt.}“

Wie es sich damit näher verhält, ist aus den nachfolgenden zwei einfachsten Beispielen zu ersehen.

\Head{\SecKey{II38-s6}§ 6.}
\Sp{Erstes Beispiel.} Soll ein Kegelschnitt \(C^{2}\) durch 4 gegebene Puncte \(3p\) und \(q\) gehen, so ist der Ort seines Mittelpunctes \(\mathfrak{M}\) ein bestimmter anderer Kegelschnitt \(\mathfrak{M}^{2}\); und soll \(C^{2}\) durch die \(3p\) und einen anderen gegebenen Punct \(r\) gehen, so ist der Ort seines Mittelpunctes ein neuer Kegelschnitt \(\mathfrak{M}_{1}^{2}\). Nun schneiden sich die beiden Oerter \(\mathfrak{M}^{2}\) und \(\mathfrak{M}_{1}^{2}\) zwar in 4 Puncten, aber von diesen 4 Puncten besitzt nur einer die Eigenschaft, dass er der Mittelpunct \(\mathfrak{M}\) eines Kegelschnittes \(C^{2}\) ist, welcher durch die 5 Puncte \(3p\), \(q\) und \(r\) geht; die drei übrigen haben diese Eigenschaft nicht, denn sie sind die Mitten der Seiten desjenigen Dreiecks, dessen Ecken die \(3p\) sind, und hängen somit von diesen \(3p\) allein ab. Nämlich bezeichnet man die \(3p\) durch \(a\), \(b\), \(c\), so geht bekanntlich der genannte Kegelschnitt \(\mathfrak{M}^{2}\) durch die Mitten der 6 Seiten des vollständigen Vierecks \(abcq\); und ebenso geht \(\mathfrak{M}_{1}^{2}\) durch die Mitten der 6 Seiten des vollständigen Vierecks \(abcr\); somit gehen beide durch die Mitten der 3 Seiten des Dreiecks \(abc\), aber jede dieser 3 Mitten ist Mittelpunct zweier verschiedenen Kegelschnitte \(C^{2}\), wovon der eine dem Viereck \(abcq\), der andere dem Viereck \(abcr\) umschrieben ist.

\Head{\SecKey{II38-s7}§ 7.}
\Sp{Zweites Beispiel.} I. Die Curve \(C^{3}\) ist durch den gegebenen Mittelpunct \(\mathfrak{M}\) und durch 5 Puncte \(p\), durch welche sie gehen soll, bestimmt; \NFolio{S2}{509}ist nun die Lage von \(\mathfrak{M}\) nicht gegeben, aber dagegen noch ein sechster Punct \(q\), durch welchen \(C^{3}\) gehen soll, so findet folgender Satz statt:

„\Sp{Soll eine Curve dritten Grades, \(C^{3}\), durch gegebene 6 Puncte \(5p\) und \(q\) gehen und einen Mittelpunct \(\mathfrak{M}\) haben, so ist der Ort des letzteren eine Curve fünften Grades, \(\mathfrak{M}^{5}\).}“

Von dieser Ortscurve \(\mathfrak{M}^{5}\) sind nachstehende 57 Puncte theils unmittelbar gegeben, theils leicht zu construiren, indem sie die Mittelpuncte specieller Curven \(C^{3}\) sind. Nämlich die Curve \(\mathfrak{M}^{5}\) geht

1) \Sp{Durch die gegebenen 6 Puncte selbst}; denn jeden derselben kann man als \(\mathfrak{M}\) annehmen und verlangen, die Curve \(C^{3}\) soll durch die 5 übrigen gehen (\Go{or-II38-s2}{§ 2}).

2) \Sp{Durch die Mitten \(\mu\) der 15 Geraden \(G\), welche die gegebenen 6 Puncte paarweise verbinden}; denn man kann die Mitte \(\mu\) einer solchen Geraden \(G\) als \(\mathfrak{M}\) annehmen und verlangen, die \(C^{3}\) soll durch den einen Endpunct von \(G\) und durch die 4 übrigen gegebenen Puncte gehen; so geht sie auch zugleich durch den anderen Endpunct von \(G\).

3) \Sp{Durch die Mittelpuncte \(m\) der 6 Kegelschnitte \(C^{2}\), welche einzeln durch je 5 der gegebenen 6 Puncte gehen.} Denn ein solcher \(C^{2}\) und sein durch den sechsten Punct gehender Durchmesser sind zusammen eine specielle \(C^{3}\), welche mit \(C^{2}\) den Mittelpunct gemein hat (\Go{or-II38-s4}{§ 4}).

4) \Sp{Durch die Mittelpuncte \(m_{1}\) der 30 Kegelschnitte \(C_{1}^{2}\), wovon jeder einzeln durch 4 der gegebenen 6 Puncte geht und seinen Mittelpunct in der die 2 übrigen verbindenden Geraden \(G\) hat.} Denn ein solcher \(C_{1}^{2}\) und die zugehörige \(G\) sind zusammen eine \(C^{3}\), welche durch alle 6 Puncte geht und mit \(C_{1}^{2}\) denselben Mittelpunct hat. In jeder Geraden \(G\) liegen 2 Mittelpuncte \(m_{1}\).

Dies sind zusammen 57 Puncte: 1) \(5p+q\); 2) \(15\mu\); 3) \(6m\); und 4) \(30m_{1}\).

In jeder der 15 Geraden \(G\) kennt man demnach alle ihre 5 Schnitte mit der Curve \(\mathfrak{M}^{5}\), nämlich ihre zwei Endpuncte (\(2p\), oder \(p\) und \(q\)), ihre Mitte \(\mu\) und die in ihr liegenden \(2m_{1}\).

Um die Bestimmung der 30 Mittelpuncte \(m_{1}\) deutlicher zu machen, bezeichne man die \(5p\) durch \(a\), \(b\), \(c\), \(d\), \(e\). Je 4 der gegebenen 6 Puncte, etwa \(a\), \(b\), \(c\) und \(d\), bestimmen \(6G\), deren Mitten, \(6\mu\), in einem Kegelschnitte \(\mathfrak{M}^{2}\) liegen, welcher der Ort der Mittelpuncte aller durch \(a\), \(b\), \(c\) und \(d\) gehenden Kegelschnitte (\(C_{1}^{2}\)) ist (\Go{or-II38-s6}{§ 6}), und welcher somit die durch \(e\) und \(q\) gehende \(G\) in den genannten \(2m_{1}\) schneidet; ferner geht \(\mathfrak{M}^{2}\) auch durch die Mittelpuncte, \(2m\), der beiden Kegelschnitte \(C^{2}\), welche beziehlich durch die 5 Puncte \(abcde\) und \(abcdq\) bestimmt werden (3); folglich kennt man auch alle Schnitte des Kegelschnittes \(\mathfrak{M}^{2}\) mit der Curve \(\mathfrak{M}^{5}\), nämlich die genannten \(6\mu\), \(2m_{1}\) und \(2m\), zusammen \(=10\) Schnitte. Es giebt im Ganzen 15 solche Kegelschnitte \(\mathfrak{M}^{2}\).

\NFolio{S2}{510}II. Durch das Vorstehende (I.) lässt sich nunmehr auch leicht entscheiden, wieviele Curven \(C^{3}\), welche Mittelpuncte haben, durch 7 gegebene Puncte \(5p\), \(q\) und \(r\) gehen. Denn soll die \(C^{3}\) nur durch die 6 Puncte \(5p\) und \(r\) gehen, so ist gleicherweise, wie vorhin (I.), der Ort ihres Mittelpunctes \(\mathfrak{M}\) eine neue Curve \(\mathfrak{M}_{1}^{5}\); und soll also \(C^{3}\) durch alle 7 Puncte zumal gehen, so muss ihr Mittelpunct in beiden Ortscurven \(\mathfrak{M}^{5}\) und \(\mathfrak{M}_{1}^{5}\) zugleich liegen, d. h. er muss einer ihrer gegenseitigen Schnitte sein. Nun ist die Zahl dieser Schnitte gleich 25; allein nach der obigen Auseinandersetzung befinden sich darunter 16 solche, welche der Forderung nicht genügen können, weil sie von den \(5p\) allein abhängen, nämlich dieselben sind 1) die \(5p\) selbst, 2) \(10\mu\), d. h. die Mitten der durch die \(5p\) bestimmten 10 Geraden \(G\), und 3) ein \(m\), der Mittelpunct des durch die \(5p\) gehenden Kegelschnittes \(C^{2}\); denn durch diese 16 Puncte gehen beide Ortscurven; daher bleiben für die Lage des Mittelpunctes \(\mathfrak{M}\) der Curve \(C^{3}\) nur 9 Schnittpuncte übrig. Dies begründet den folgenden Satz:

„\Sp{Durch 7 gegebene Puncte in einer Ebene gehen im Allgemeinen nur 9 solche Curven dritten Grades, welche Mittelpuncte haben.}“

Daraus schliesst man: \(a\)) \Sp{Dass unter den unendlich vielen Curven dritten Grades \(A^{3}\), welche durch beliebig gegebene 8 Puncte gehen, und somit einen Curvenbüschel \(B(A^{3})\) mit 9 gemeinschaftlichen Puncten bilden, sich im Allgemeinen keine befindet, welche einen Mittelpunct hat.} \(b\)) \Sp{Hat aber insbesondere eine der Curven einen Mittelpunct, so braucht deshalb von den übrigen keine einen Mittelpunct zu haben.} \(c\)) \Sp{Befinden sich insbesondere zwei darunter, welche Mittelpuncte haben, aber nicht concentrisch sind, so kann von den übrigen keine einen Mittelpunct haben, d. h.} „\Sp{durch die Schnittpuncte zweier Curven \(A^{3}\), welche Mittelpuncte haben, aber nicht concentrisch sind, kann keine dritte gehen, welche ebenfalls einen Mittelpunct hat.}“ \(d\)) \Sp{Weiss man von drei Curven \(A^{3}\), dass sie 8 Puncte gemein haben, und dass jede einen Mittelpunct hat, so folgt, dass sie concentrisch sein müssen, und dass alle zu ihrem Büschel gehörigen Curven ebenfalls Mittelpuncte haben und mit ihnen concentrisch sind, und dass jene 8 (oder 9) Puncte die oben (\Go{or-II38-s3}{§ 3}.) beschriebene besondere Lage haben müssen.} --- Analoges findet bei den höheren Curven statt.

\Head{\SecKey{II38-s8}§ 8.}
In Betracht der Ortscurve \(\mathfrak{M}^{5}\) (\Go{or-II38-s7}{§ 7}, I.) sind durch besondere Wahl der gegebenen 6 Puncte, \(5p\) und \(q\) oder \(a\), \(b\), \(c\), \(d\), \(e\) und \(q\), zahlreiche \NFolio{S2}{511}specielle Fälle möglich, von denen einige hier kurz angedeutet werden sollen.

I. \Sp{Wenn die gegebenen 6 Puncte in einem Kegelschnitte \(C_{0}^{2}\) liegen, dessen Mittelpunct \(\mathfrak{M}_{0}\) heissen mag}, so vereinigen sich die dort genannten 6 Kegelschnitte \(C^{2}\) (\Go{or-II38-s7}{§ 7}, I, 3) alle in \(C_{0}^{2}\) und ihre sechs Mittelpuncte \(m\) in \(\mathfrak{M}_{0}\). Da \(C_{0}^{2}\) mit jedem seiner Durchmesser \(C_{0}^{1}\) zusammen eine \(C^{3}\) vorstellt, welche durch die 6 Puncte geht und \(\mathfrak{M}_{0}\) zum Mittelpunct hat, so folgt, \Sp{dass \(\mathfrak{M}_{0}\) ein vielfacher Punct der Curve \(\mathfrak{M}^{5}\) sein muss.} --- Oder, wenn der durch die 5 Puncte \(a\), \(b\), \(c\), \(d\), \(e\) gehende Kegelschnitt \(C^{2}\) den sechsten Punct \(q\) zum Mittelpunct hat, so folgt ebenso, \Sp{dass dann die Curve \(\mathfrak{M}^{5}\) den Punct \(q\) zum Doppelpunct haben muss.}

II. \Sp{Liegen von den 6 Puncten drei, etwa \(d\), \(e\) und \(q\), in einer Geraden \(B\), so muss \(\mathfrak{M}^{5}\) in diese Gerade und in eine Curve \(\mathfrak{M}^{4}\) zerfallen, so dass \(\mathfrak{M}^{5}=B+\mathfrak{M}^{4}\).} Denn jeder beliebige Punct \(\mathfrak{N}\) in der Geraden \(B\) ist Mittelpunct eines Kegelschnittes \(\mathfrak{N}^{2}\), der durch die 3 Puncte \(a\), \(b\), \(c\) geht, und der also mit \(B\) zusammen eine Curve \(C^{3}\) repräsentirt, welche durch die 6 Puncte geht und ihren Mittelpunct \(\mathfrak{M}\) in \(\mathfrak{N}\) hat; so dass folglich \(B\) zum Ort der Mittelpuncte \(\mathfrak{M}\) gehört. --- Die Curve \(\mathfrak{M}^{4}\) geht durch folgende leicht angebbaren 39 Puncte. 1) Durch \(a\), \(b\) und \(c\); 2) durch die Mitten \(\mu\) sowohl der \(3G\), welche die Puncte \(a\), \(b\), \(c\) unter sich, als der \(9G\), welche \(a\), \(b\), \(c\) mit \(d\), \(e\), \(q\) verbinden, also durch \(12\mu\); 3) durch die Mittelpuncte \(m\) der \(3C^{2}\), welche beziehlich durch die dreimal 5 Puncte \(abcde\), \(abcdq\), \(abceq\) gehen; 4) durch 18 Puncte \(m_{1}\), in welchen die vorgenannten \(9G\) von den ihnen (wie oben \Go{or-II38-s7}{§ 7}, I.) entsprechenden Kegelschnitten \(\mathfrak{M}^{2}\) geschnitten werden; und ferner durch 3 Puncte \(m_{1}\), in welchen die vorgenannten \(3G\), d. i. \(ab\), \(ac\), \(bc\) beziehlich von 3 Geraden \(C_{1}\), \(B_{1}\), \(A_{1}\) geschnitten werden, die so bestimmt sind, dass z. B. \(C_{1}\) durch die Mitten \(\mu\) der 3 Geraden \(cd\), \(ce\) und \(cq\) geht und die \(ab\) in \(m_{1}\) trifft. Demnach kennt man die 4 Schnitte von jeder der 15 Geraden \(3G\), \(9G\), \(A_{1}\), \(B_{1}\) und \(C_{1}\) mit der Curve \(\mathfrak{M}^{4}\); ebenso die 8 Schnitte von jedem der 9 Kegelschnitte \(\mathfrak{M}^{2}\) mit \(\mathfrak{M}^{4}\).

III. \Sp{Liegen die 6 Puncte zu 3 und 3 in zwei Geraden, etwa \(a\), \(b\), \(c\) in \(A\), und \(d\), \(e\), \(q\) in \(B\), so muss die Ortscurve \(\mathfrak{M}^{5}\) aus diesen Geraden und aus einer Curve \(\mathfrak{M}^{3}\) bestehen, so dass \(\mathfrak{M}^{5}=A+B+\mathfrak{M}^{3}\).} Die Curve \(\mathfrak{M}^{3}\) geht durch folgende, leicht construirbare 27 Puncte. 1) Durch \(9\mu\), die Mitten der \(9G\), welche die Puncte in \(A\) mit denen in \(B\) verbinden; 2) durch die \(18m_{1}\), in welchen die \(9G\) von den zugehörigen \(9\mathfrak{M}^{2}\) geschnitten werden. Somit kennt man die 3 Schnitte jeder der \(9G\) mit \(\mathfrak{M}^{3}\). Jene \(9\mu\) liegen auch zu 3 und 3 in 6 Geraden, \(3A_{1}\) und \(3B_{1}\), wovon die \(3A_{1}\) mit \(A\) und die \(3B_{1}\) mit \(B\) parallel sind.

\NFolio{S2}{512}IV. Gehen von den \(15G\), welche die 6 Puncte paarweise verbinden, irgend \(3G\), die zusammen alle 6 Puncte enthalten, etwa die 3 Geraden \(ab\), \(cd\) und \(eq\), durch irgend einen Punct \(N\), so vertreten sie eine \(C^{3}\), deren Mittelpunct \(\mathfrak{M}\) in \(N\) liegt (\Go{or-II38-s4}{§ 4}). Sind insbesondere die 3 Geraden \(ab\), \(cd\), \(eq\) parallel, und liegt \(cd\) in der Mitte zwischen den beiden anderen, so zerfällt \(\mathfrak{M}^{5}\) in die Gerade \(cd\) und in eine Curve \(\mathfrak{M}^{4}\), von der 46 Puncte leicht anzugeben sind, nämlich ausser \(a\), \(b\), \(e\), \(q\) noch \(10\mu\), \(6m\) und \(26m_{1}\). Sind zum zweiten Mal drei Gerade parallel und die mittlere gleich weit von den äusseren entfernt, welche jedoch nur (wenn man sich bei jenen ersteren \(ab\), \(cd\), \(eq\) die Endpuncte \(a\), \(c\), \(e\) nach links und \(b\), \(d\), \(q\) nach rechts denkt) entweder \(\alpha\)) die Geraden \(ac\), \(be\), \(dq\) oder \(\beta\)) \(ae\), \(cq\), \(bd\) sein können, so müssen nothwendig zum dritten Mal 3 Gerade dieselbe Eigenschaft haben, und zwar beziehlich (\(\alpha\)) \(bd\), \(aq\), \(ce\) oder (\(\beta\)) \(bc\), \(be\), \(ce\). In beiden Fällen schneiden sich die 3 mittleren Geraden \(cd\), \(be\), \(aq\) oder \(cd\), \(cq\), \(be\) in einem und demselben Puncte \(N_{0}\); aber im Falle (\(\alpha\)) sind sie die Hauptdiagonalen eines Sechsecks \(abdqeca\), welches die 3 Paar äusseren Geraden zu Gegenseiten hat, wogegen im Falle (\(\beta\)) die 3 Geraden des dritten Systems, \(bc\), \(be\), \(ce\), in eine und dieselbe Gerade, \(bce\), fallen, und wobei \(N_{0}\) in \(c\) liegt. Für beide Figuren besteht \(\mathfrak{M}^{5}\) aus den drei mittleren Geraden \(cd\), \(be\), \(aq\) oder \(cd\), \(cq\), \(be\) und aus einem Kegelschnitte \(\mathfrak{M}^{2}\), welcher bei der ersten Figur die Seiten des genannten Sechsecks in ihren Mitten berührt und \(N_{0}\) zum Mittelpunct hat; etc. --- Die 6 Puncte können endlich auch solche specielle Lage haben, dass von den \(15G\) sich 10mal \(3G\), die zusammen alle 6 Puncte enthalten, in einem Puncte \(N\) treffen, wobei dann \(\mathfrak{M}^{5}\) in 5 Gerade \(\mathfrak{M}^{1}\) zerfällt. Die einfachste Figur, diesen Fall darzustellen, ist die, wo etwa \(a\), \(b\), \(c\), \(d\), \(e\) die Ecken eines regelmässigen Fünfecks sind und \(q\) der Mittelpunct des demselben umschriebenen Kreises. Die 5 Geraden \(\mathfrak{M}^{1}\) sind alsdann \(qa\), \(qb\), \(qc\), \(qd\) und \(qe\); die 10 Puncte \(N\) liegen paarweise in ihnen und sind, zu 5 und 5, die Ecken zweier neuen regelmässigen Fünfecke, welche gleichfalls \(q\) zum Centrum haben. In diesem Falle ist jedoch keine eigentliche Curve \(C^{3}\) mehr möglich, sondern jede besteht aus \(C^{2}+C^{1}\), und zwar ist \(C^{1}\) immer diejenige von den 5 Geraden \(\mathfrak{M}^{1}\), in welcher der Mittelpunct \(\mathfrak{M}\) von \(C^{2}\) liegt. Liegt \(\mathfrak{M}\) insbesondere in einem der \(10N\), so besteht \(C^{3}\) aus 3 Geraden, \(3C^{1}\).

\Head{\SecKey{II38-s9}§ 9.}
Die Curven, welche Mittelpuncte haben, besitzen in Bezug auf dieselben verschiedene wesentliche Eigenschaften, wovon einige hier näher angegeben werden sollen.

Zur Abkürzung soll dabei, so wie in der Folge

\NFolio{S2}{513}ein Doppelpunct durch \(dp\) oder \(\mathfrak{p}_{2}\),

eine Doppeltangente durch \(dt\) oder \(\mathfrak{T}_{2}\),

ein Wendepunct durch \(wp\) oder \(\mathfrak{w}\),

eine Wendetangente durch \(wt\) oder \(\mathfrak{W}\),

ein Rückkehrpunct durch \(rp\) oder \(\mathfrak{r}\),

eine Rückkehrtangente durch \(rt\) oder \(\mathfrak{R}\),

eine Asymptote durch \(A_{s}\) und

die unendlich entfernte Gerade der Ebene durch \(G_{\infty}\)

\noindent bezeichnet werden.

I. „\Sp{Hat eine Curve \(C^{m}\) einen Mittelpunct \(\mathfrak{M}\), so gehen ihre \(m\) Asymptoten \(A_{s}\) im Allgemeinen alle durch denselben. Jede andere durch den Mittelpunct gehende Tangente der Curve ist nothwendig eine Doppeltangente \(\mathfrak{T}_{2}\), und ihre zwei Berührungspuncte, etwa \(b\) und \(b_{1}\), sind Gegenpuncte. Die Zahl der durch \(\mathfrak{M}\) gehenden \(\mathfrak{T}_{2}\) ist gleich \(\frac{1}{2}m(m-2)\), und ihre \(m(m-2)\) Berührungspuncte, \(b\) und \(b_{1}\), liegen in einer neuen Curve \(C^{m-2}\), welche ebenfalls einen Mittelpunct, und zwar mit der gegebenen den nämlichen Punct \(\mathfrak{M}\) zum Mittelpunct hat. Von dieser neuen Curve gehen also ebenso alle \(A_{s}\) sowie eine ihrem Grad angemessene Zahl \(\mathfrak{T}_{2}\) durch den Mittelpunct \(\mathfrak{M}\), und die Berührungspuncte der \(\mathfrak{T}_{2}\) liegen in einer neuen Curve \(C^{m-4}\), welche gleicherweise denselben Punct \(\mathfrak{M}\) zum Mittelpunct hat}; u. s. w. Werden die zwei Zahlformen von \(m\) unterschieden, so entstehen auf diese Weise zwei Curvenreihen:
\[\begin{aligned}&\alpha)\ C^{2\mu},&&C^{2\mu-2},&&C^{2\mu-4},&&\ldots,&&C^{4},&&C^{2};\\&\beta)\ C^{2\nu-1},&&C^{2\nu-3},&&C^{2\nu-5},&&\ldots,&&C^{3},&&C^{1}.\end{aligned}\]
Bei (\(\alpha\)) hat die vorletzte Curve, \(C^{4}\), noch \(4\mathfrak{T}_{2}\) mit 8 Berührungspuncten, durch welche die letzte, \(C^{2}\), geht; und diese \(C^{2}\) hat nur noch \(2A_{s}\), aber keine \(\mathfrak{T}_{2}\) mehr. Da für \(C^{2\nu-1}\) die Zahl der durch ihren Mittelpunct gehenden \(\mathfrak{T}_{2}\) gleich \(2\nu(\nu-2)+\frac{3}{2}\) ist, so hat das vorletzte Glied bei (\(\beta\)), \(C^{3}\), nur \(\frac{3}{2}\mathfrak{T}_{2}\), was offenbar ihre Wendetangente im Mittelpuncte \(\mathfrak{M}\) bedeutet, und das letzte Glied \(C^{1}\) ist diese \(wt\) selbst. Uebrigens haben alle Curven der Reihe (\(\beta\)) diese nämliche \(C^{1}\) zur gemeinschaftlichen \(wt\), so dass dieselben in ihrem gemeinsamen Mittel- und Wendepunct \(\mathfrak{M}\) sich insgesammt dreipunctig berühren. Auch für die Curve \(C^{2\nu-1}\) bedeutet der Bruch \(\frac{3}{2}\) die Wendetangente im Punct \(\mathfrak{M}\) selbst, und die Zahl der eigentlichen Doppeltangenten ist gleich \(2\nu(\nu-2)\).

II. \Sp{Die Tangenten in je zwei Gegenpuncten \(p\) und \(p_{1}\) der Curve \(C^{m}\) sind parallel. Alle ausgezeichneten Elemente der Curve, als da sind \(dp\), \(wp\), \(rp\), \(dt\), \(wt\) und \(rt\), wofern sie nicht im Mittelpunct \(\mathfrak{M}\) oder im Unendlichen, in \(G_{\infty}\) liegen, müssen} \NFolio{S2}{514}\Sp{paarweise vorhanden und zwar Gegenelemente sein. D. h. die \(3m(m-2)\mathfrak{w}\) der Curve müssen paarweise Gegenpuncte, und die jedem Paar zugehörigen \(\mathfrak{W}\) müssen parallel sein; die nicht durch den Mittelpunct \(\mathfrak{M}\) gehenden \(\frac{1}{2}m(m-2)(m^{2}-10)\mathfrak{T}_{2}\) müssen paarweise parallel sein und gleich weit von \(\mathfrak{M}\) abstehen, auch sind die Berührungspuncte jedes Paares beziehlich Gegenpuncte; hat die Curve Doppelpuncte, \(\mathfrak{p}_{2}\), (die weder in \(\mathfrak{M}\) noch in \(G_{\infty}\) liegen), so müssen dieselben paarweise vorhanden und Gegenpuncte sein, auch müssen die zwei Tangenten in dem einen \(\mathfrak{p}_{2}\) denen in seinem Gegenpuncte beziehlich parallel sein; ebenso können auch die Rückkehrpuncte \(\mathfrak{r}\) nur paarweise und zwar als Gegenpuncte auftreten, und die zugehörigen Rückkehrtangenten müssen parallel sein. Hat dagegen die Curve einen Doppelpunct, der insbesondere im Unendlichen, in \(G_{\infty}\), (oder in \(\mathfrak{M}\)) liegt, so bedingt derselbe nicht gleicherweise einen zweiten, vielmehr bewirkt er umgekehrt sogar noch eine scheinbare Abweichung von dem obigen Satze (I.). Nämlich, liegt ein Doppelpunct in \(G_{\infty}\), so erscheinen die beiden Tangenten in demselben als zwei parallele Asymptoten, die, jenem Satze entgegen, nicht durch den Mittelpunct \(\mathfrak{M}\) gehen, wohl aber gleichweit von \(\mathfrak{M}\) abstehen; daher kann \(G_{\infty}\) selbst nie Tangente der Curve in einem Doppelpuncte sein. Und liegt ferner ein Rückkehrpunct in \(G_{\infty}\), so muss die Rückkehrtangente entweder auf \(G_{\infty}\) fallen oder durch \(\mathfrak{M}\) gehen, wo sie dann im letzteren Falle als zweifache (oder im weiteren Sinne als fünffache) Asymptote anzusehen ist.}

III. Zieht man durch den Mittelpunct \(\mathfrak{M}\) der Curve \(C^{m}\) irgend eine unbegrenzte Gerade, einen Durchmesser \(S\), so liegen in ihm \(\frac{1}{2}m\) Paare Gegenpuncte \(q\) und \(q_{1}\) oder \(\frac{1}{2}m\) Sehnen \(qq_{1}\), und die Tangenten in jedem dieser Punctepaare sind parallel, und zwar hat jedes Tangentenpaar im Allgemeinen eine besondere Richtung, so dass, wenn man diese Richtungen der Tangenten, wie beim Kegelschnitt, dem Durchmesser \(S\) (oder den respectiven Sehnen \(qq_{1}\)) „\Sp{conjugirt}“ nennen wollte, alsdann zu demselben Durchmesser \(\frac{1}{2}m\) verschiedene conjugirte Richtungen gehörten. Ebenso würden umgekehrt zu jeder bestimmten Richtung der Tangenten auch mehrere conjugirte Durchmesser gehören; denn nach jeder gegebenen Richtung \(R\), d. h. mit irgend einer gegebenen Geraden \(R\) parallel, sind im Allgemeinen \(m(m-1)\) Tangenten möglich, deren Berührungspuncte nothwendig paarweise Gegenpuncte oder Endpuncte von Sehnen \(qq_{1}\) sein müssen, so dass also einer und derselben Richtung \(R\) in dieser Hinsicht \(\frac{1}{2}m(m-1)\) verschiedene Durchmesser \(S\) (oder Sehnen \(qq_{1}\)) conjugirt sind. In diesem Sinne kann man also sagen: „\Sp{Zu jedem Durchmesser \(S\) gehören \(\frac{1}{2}m\)} \NFolio{S2}{515}\Sp{conjugirte Richtungen \(R\), und zu jeder Richtung \(R\) gehören \(\frac{1}{2}m(m-1)\) conjugirte Durchmesser \(S\) oder Sehnen \(qq_{1}\).}“\Fn{Hierbei entsteht die doppelte Frage: \NPar „\Sp{Welche Relation findet einerseits zwischen den \(\frac{1}{2}m\) conjugirten Richtungen \(R\) zu jedem Durchmesser \(S\), und andererseits zwischen den \(\frac{1}{2}m(m-1)\) conjugirten Durchmessern \(S\) zu jeder Richtung \(R\) statt?}“}

Nun liegen ferner die \(m(m-1)\) Berührungspuncte jedes Systems paralleler Tangenten bekanntlich in einer neuen Curve \(C^{m-1}\), welche die erste Polare des nach der Richtung der Tangenten im Unendlichen, in \(G_{\infty}\), gedachten Poles \(P_{\infty}\) heisst; und da die Berührungspuncte paarweise Gegenpuncte oder die Endpuncte von \(\frac{1}{2}m(m-1)\) Sehnen \(qq_{1}\) sind, so muss diese Curve ebenfalls den Punct \(\mathfrak{M}\) zum Mittelpunct haben. Gleicherweise müssen die zweite, dritte, \(\ldots\) \((m-1)^{\text{te}}\) Polare desselben Poles \(P_{\infty}\) in Bezug auf die gegebene Curve \(C^{m}\), welche nach der Reihe \(C^{m-2}\), \(C^{m-3}\), \(\ldots\) \(C^{2}\), \(C^{1}\) sind, den nämlichen Punct \(\mathfrak{M}\) zum Mittelpunct haben, wobei die letzte, \(C^{1}\), eine durch \(\mathfrak{M}\) gehende Gerade, ein Durchmesser von jeder der übrigen Polaren, sowie von \(C^{m}\) ist. Also:

„\Sp{Hat eine Curve \(C^{m}\) einen Mittelpunct \(\mathfrak{M}\), so haben auch alle successiven Polaren \(C^{m-1}\), \(C^{m-2}\), \(C^{m-3}\), \(\ldots\) \(C^{2}\), \(C^{1}\) jedes unendlich entfernten Poles \(P_{\infty}\) Mittelpuncte, und zwar sind sie alle mit der Basis \(C^{m}\) concentrisch.}“

„\Sp{Wird die Richtung \(R\) der Tangenten auf jede mögliche Weise geändert, oder lässt man den Pol \(P_{\infty}\) die Gerade \(G_{\infty}\) durchlaufen, so haben die zugehörigen ersten Polaren den Mittelpunct \(\mathfrak{M}\) gemein und bilden zudem einen Curvenbüschel \(B(C^{m-1})\) mit \((m-1)^{2}\) Grundpuncten \(p\) und \(p_{1}\),}\Fn{Diese \((m-1)^{2}\) Puncte sind als die erste Polar-Enveloppe der Geraden \(G_{\infty}\) in Bezug auf die gegebene Curve \(C^{m}\) anzusehen (vgl. die vorhergehende Abhandlung). Die übrigen Polar-Enveloppen, die zweite, dritte, \(\ldots\) \((m-1)^{\text{te}}\) haben alle den Punct \(\mathfrak{M}\) zum Mittelpunct und erscheinen überhaupt in specieller Form; so z. B. reducirt sich die letzte oder \((m-1)^{\text{te}}\) Polar-Enveloppe, die im allgemeinen Falle eine Curve von der \((m-1)^{\text{ten}}\) Classe und vom \(2(m-2)^{\text{ten}}\) Grade ist, hierbei auf den blossen Mittelpunct \(\mathfrak{M}\), indem nach obiger Angabe die letzte Polare, \(C^{1}\), stets durch \(\mathfrak{M}\) geht.} \Sp{welche paarweise Gegenpuncte oder Endpuncte von \(\frac{1}{2}(m-1)^{2}\) Sehnen \(pp_{1}\) sind (vergl. \Go{or-II38-s3}{§ 3}). Die Curven dieses Büschels haben im Ganzen \(3(m-2)^{2}\) Doppelpuncte \(\mathfrak{p}_{2}\), welche paarweise einzelnen Curven \(C^{m-1}\) angehören und Gegenpuncte sind; nur wenn ein \(\mathfrak{p}_{2}\) in \(\mathfrak{M}\) oder in \(G_{\infty}\) liegt, kann er vereinzelt dastehen. In \(G_{\infty}\) liegen \(2(m-2)\) Doppelpuncte \(\mathfrak{p}_{2}\), daher ist die Zahl jener Paare (oder die Zahl der Curven \(C^{m-1}\), welche \(2\mathfrak{p}_{2}\) haben) gleich \(\frac{1}{2}(m-2)(3m-8)\).}“ Werden hierbei die zwei Zahlformen von \(m\) berücksichtigt, \(m=2\mu\) und \(m=2\nu-1\), so hat man statt des \(B(C^{m-1})\) \NFolio{S2}{516}folgende zwei:
\[\alpha)\quad B(C^{2\mu-1})\text{ und }\beta)\quad B(C^{2\nu-2}).\]
\Sp{Bei (\(\alpha\)) gehört der Mittelpunct \(\mathfrak{M}\) mit zu den \((m-1)^{2}\) Grundpuncten} (weil jede \(C^{2\mu-1}\) durch ihren eigenen Mittelpunct geht); \Sp{bei (\(\beta\)) dagegen gehört \(\mathfrak{M}\) zu den \(3(m-2)^{2}=3(2\nu-3)^{2}\) Doppelpuncten \(\mathfrak{p}_{2}\), weil nothwendig eine der Curven, etwa \(C_{0}^{2\nu-2}\), durch \(\mathfrak{M}\) gehen und ihn daher zum \(\mathfrak{p}_{2}\) haben muss (\Go{or-II38-s1}{§ 1}). Diese besondere Curve \(C_{0}^{2\nu-2}\) entspricht derjenigen Richtung \(R\), welche durch die Wendetangente der Basis \(C^{m}=C^{2\nu-1}\) im Puncte \(\mathfrak{M}\) gegeben ist. In diesem Falle ist die Anzahl der Paare Doppelpuncte gleich \(2(\nu-2)(3\nu-4)+\frac{1}{2}\), wo der Bruch \(\frac{1}{2}\) den in \(\mathfrak{M}\) liegenden \(\mathfrak{p}_{2}\) anzeigt.}

Zu den zuletzt angegebenen Eigenschaften gesellen sich in besonderen Fällen noch andere Umstände, wie an folgenden einfachsten Beispielen zu sehen ist.

1. Ist die gegebene Curve \(C^{m}\) nur eine \(C^{3}\), so gehen nach jeder Richtung \(R\) je 6 Tangenten, deren 6 Berührungspuncte in einem mit \(C^{3}\) concentrischen Kegelschnitt \(C^{2}\) liegen und zugleich die Endpuncte dreier Durchmesser des letzteren sind. Für alle Richtungen \(R\) entsteht ein \(B(C^{2})\), die alle mit \(C^{3}\) concentrisch sind, und deren 4 Grundpuncte aus zwei Paar Gegenpuncten, etwa \(p\) und \(p_{1}\), \(r\) und \(r_{1}\), bestehen und somit die Ecken eines Parallelogramms sind. Die Curven \(B(C^{2})\) haben im Ganzen nur 3 Doppelpuncte \(\mathfrak{p}_{2}\), aber keine von ihnen kann hier \(2\mathfrak{p}_{2}\) haben, sondern die \(3\mathfrak{p}_{2}\) gehören drei verschiedenen speciellen \(C^{2}\) an, wovon die eine, \(C_{0}^{2}\), aus den Diagonalen, \(pp_{1}\) und \(rr_{1}\), und jede der zwei anderen, \(C_{a}^{2}\) und \(C_{b}^{2}\), aus einem Paar Gegenseiten des Parallelogramms besteht, so dass jene ihren \(\mathfrak{p}_{2}\) in \(\mathfrak{M}\) und jede von diesen ihren \(\mathfrak{p}_{2}\) in \(G_{\infty}\) zu liegen hat. Die \(C_{0}^{2}\) entspricht der Richtung der Wendetangente der Curve \(C^{3}\) im Puncte \(\mathfrak{M}\); und von \(C_{a}^{2}\) und \(C_{b}^{2}\) entspricht jede der Richtung der zwei Gegenseiten, aus welchen die andere besteht, so dass zwischen ihnen Reciprocität stattfindet.

2. Ist die gegebene Curve eine \(C^{4}\), so gehen nach jeder Richtung \(R\) je 12 Tangenten, deren 12 Berührungspuncte in einer mit \(C^{4}\) concentrischen Curve \(C^{3}\) liegen. Die allen Richtungen \(R\) entsprechenden \(C^{3}\) bilden ein \(B(C^{3})\) mit 9 Grundpuncten, wovon einer \(\mathfrak{M}\) selbst ist, die 8 übrigen dagegen 4 Paar Gegenpuncte \(p\) und \(p_{1}\) oder die Endpuncte von 4 Sehnen \(pp_{1}\) sind. Die Curven \(B(C^{3})\) haben im Ganzen 12 Doppelpuncte \(\mathfrak{p}_{2}\); nämlich es giebt unter ihnen 4 solche, \(C_{2}^{3}\), wovon jede zwei \(\mathfrak{p}_{2}\), und 4 solche, \(C_{1}^{3}\), wovon jede nur ein \(\mathfrak{p}_{2}\) hat. Jede der \(4C_{2}^{3}\) zerfällt in \(C^{2}+C^{1}\), nämlich \(C^{1}\) ist je eine der 4 Sehnen \(pp_{1}\), und \(C^{2}\) geht durch die Endpuncte der je 3 übrigen Sehnen. Die einzelnen Doppelpuncte der \(4C_{1}^{3}\) liegen im Unendlichen, in \(G_{\infty}\).

\NFolio{S2}{517}\Head{\SecKey{II38-s10}§ 10.}
Aus dem Bisherigen ist zu sehen, dass eine höhere Curve \(C^{m}\), welche einen Mittelpunct \(\mathfrak{M}\) hat, offenbar in ihrem ganzen Wesen der Art beschränkt wird, dass sie durch keine projectivische Umwandlung aus einer allgemeinen Curve gleichen Grades, etwa \(C_{1}^{m}\), entstanden sein, noch in eine solche übergehen kann. Denn wird \(C^{m}\) von irgend einem Puncte \(P\) des Raumes aus auf eine beliebige Ebene projicirt, so behält die neue Curve \(C_{1}^{m}\) immerhin die folgende, sie modificirende besondere Eigenschaft, nämlich (\Go{or-II38-s9}{§ 9}):

„\Sp{Dass es in ihrer Ebene einen solchen Punct \(\mathfrak{M}_{1}\) giebt, durch welchen \(\frac{1}{2}m(m-2)\) ihrer Doppeltangenten \(\mathfrak{T}_{2}\) gehen, deren \(m(m-1\Sic{189})\) Berührungspuncte, \(b\) und \(b_{1}\) von jeder \(\mathfrak{T}_{2}\), in einer neuen Curve \(C_{1}^{m-2}\) liegen; und dass die Berührungspuncte der noch übrigen, aus \(\mathfrak{M}_{1}\) an \(C_{1}^{m}\) gehenden \(m\) einfachen Tangenten in einer Geraden \(G\) liegen, welche jede \(\mathfrak{T}_{2}\) in demjenigen Puncte \(g\) schneidet, der mit \(\mathfrak{M}_{1}\) zu ihren beiden Berührungspuncten \(b\) und \(b_{1}\) harmonisch ist, also \(g\), \(b\), \(\mathfrak{M}_{1}\), \(b_{1}\) vier harmonische Puncte sind; dass ferner jede durch \(\mathfrak{M}_{1}\) gezogene Transversale \(S_{1}\) die Curve \(C_{1}^{m}\) in \(\frac{1}{2}m\) solchen Punctepaaren \(q\) und \(q_{1}\) schneidet, wovon jedes Paar zu \(\mathfrak{M}_{1}\) und dem Puncte \(g_{1}\), in welchem \(S_{1}\) jene Gerade \(G\) schneidet, harmonisch sind, also je 4 Puncte \(q\), \(\mathfrak{M}_{1}\), \(q_{1}\), \(g_{1}\) harmonisch sind, und dass die beiden Tangenten in jedem Punctepaar \(q\) und \(q_{1}\) sich auf \(G\) schneiden; und dass weiter, wenn man umgekehrt aus irgend einem Puncte \(P\) in der Geraden \(G\) die \(m(m-1)\) Tangenten an die Curve \(C_{1}^{m}\) legt, dann deren Berührungspuncte paarweise, \(q\) und \(q_{1}\), mit \(\mathfrak{M}_{1}\) in Geraden \(S_{1}\) liegen, wovon jede von \(G\) im vierten harmonischen Punct \(g_{1}\) geschnitten wird, also \(q\), \(\mathfrak{M}_{1}\), \(q_{1}\) und \(g_{1}\) harmonisch sind, und dass endlich die durch alle \(m(m-1)\) Berührungspuncte gehende Curve \(C_{1}^{m-1}\), d. i. die erste Polare des Poles \(P\) in Bezug auf die Basis \(C_{1}^{m}\), den Punct \(\mathfrak{M}_{1}\) und die Gerade \(G\) gleicherweise zum harmonischen Pol und zur harmonischen Geraden hat, wie die Basis selbst, und dass es sich mit der zweiten, dritten, \(\ldots\) Polaren auch ebenso verhält.}“

Auch in Rücksicht der übrigen obigen Sätze geht das eigentlich Wesentliche der Mittelpuncts-Eigenschaften bei gleicher perspectivischer Umwandlung nicht verloren, sondern es stellt sich nur in der neuen Figur in scheinbar allgemeinerer Form dar. So z. B. geht der Satz in \Go{or-II38-s3}{§ 3} verbunden mit \Go{or-II38-s9}{§ 9} durch solche Umwandlung in folgenden über:

\NFolio{S2}{518}„\Sp{Zieht man durch einen Punct \(\mathfrak{M}_{1}\)}
\[\alpha)\quad \mu(\mu+2)-1,\text{ oder }\beta)\quad \nu(\nu+1)-2\]
\Sp{unbegrenzte Gerade \(S_{1}\) nach beliebigen Richtungen; schneidet dieselben durch eine andere willkürliche Gerade \(G\) in Puncten \(g\) und bestimmt sodann in jeder Geraden \(S_{1}\) irgend ein Paar solche Puncte \(p\) und \(p_{1}\), die zu \(g\) und \(\mathfrak{M}_{1}\) zugeordnete harmonische Puncte sind, so gehen durch alle Puncte \(p\) und \(p_{1}\) die Curven eines Büschels \(B(C^{2\mu})\) oder \(B(C^{2\nu-1})\), welche nebstdem noch}
\[\alpha)\ 2(\mu-1)^{2},\text{ oder }\beta)\ 2(\nu-1)(\nu-2)+1\]
\Sp{andere Puncte \(q\) und \(q_{1}\) gemein haben, die gleichfalls paarweise in neuen durch \(\mathfrak{M}_{1}\) gehenden Geraden \(S_{1}\) liegen, welche von derselben Geraden \(G\) im vierten harmonischen Punct \(g_{1}\) geschnitten werden, so dass \(q\), \(\mathfrak{M}_{1}\), \(q_{1}\), \(g_{1}\) harmonisch sind. Dabei hat jede Curve des Büschels den Punct \(\mathfrak{M}_{1}\) und die Gerade \(G\), in gleichem Sinne wie vorhin, zum harmonischen Pol und zur harmonischen Geraden. Im Falle (\(\beta\)) gehen alle Curven \(C^{2\nu-1}\) durch den Punct \(\mathfrak{M}_{1}\), und von jeder liegt ein Wendepunct in ihm. In beiden Fällen haben die Curven (als \(B(C^{m})\) aufgefasst) im Ganzen \(3(m-1)^{2}\) Doppelpuncte \(\mathfrak{p}_{2}\), wovon \(2(m-1)\) auf die Gerade \(G\) fallen und im Allgemeinen einzeln ebenso vielen Curven angehören, wogegen die übrigen, zu \(\frac{1}{2}(m-1)(3m-5)\) Paaren, je derselben Curve angehören, und jedes Paar in einer neuen, durch \(\mathfrak{M}_{1}\) gehenden Geraden \(S_{1}\) liegt, welche gleicherweise von der Geraden \(G\) im vierten harmonischen Punct geschnitten wird. Im Falle (\(\alpha\)) hat eine der Curven \(C^{2\mu}\) den Punct \(\mathfrak{M}_{1}\) zum Doppelpunct \(\mathfrak{p}_{2}\).}“

Aus der tief eingreifenden Wirkung des Mittelpunctes im vorstehenden ersten Satze erkennt man, dass ausser der Curve zweiten Grades \(C^{2}\) nur noch die Curve dritten Grades \(C^{3}\) durch ihn keine ihr freies Wesen störende Modification erleidet, da sie keine eigentlichen Doppeltangenten hat. Und in der That kann auch jede gegebene Curve \(C_{1}^{3}\) durch Projection in eine solche andere Curve \(C^{3}\) umgewandelt werden, welche einen Mittelpunct \(\mathfrak{M}\) hat, und zwar im Allgemeinen auf mehrfache Art, wie aus Folgendem erhellen wird.

\Head{\SecKey{II38-s11}§ 11.}
Ist \(\mathfrak{M}_{1}\) ein Wendepunct, gleich \(\mathfrak{w}\), einer beliebigen Curve \(C_{1}^{3}\), so zerfällt seine erste Polare bekanntlich in die zugehörige Wendetangente \(\mathfrak{W}\) und in eine bestimmte andere Gerade \(H\); nämlich von den 6 Tangenten, welche von einem beliebigen Puncte aus an die Curve gehen, fallen hier 3 auf \(\mathfrak{W}\), und ihre 3 Berührungspuncte liegen also auch in \(\mathfrak{W}\), daher \NFolio{S2}{519}müssen die Berührungspuncte der 3 übrigen Tangenten ebenfalls in einer Geraden \(H\) liegen, welche mit \(\mathfrak{W}\) zusammen die erste Polare des Punctes \(\mathfrak{w}\) in Bezug auf \(C_{1}^{3}\) vorstellt. Diese Gerade \(H\) hat ferner die Eigenschaft: „\Sp{dass sie jede durch \(\mathfrak{w}\) gezogene Transversale \(S\) in demjenigen Puncte \(h\) schneidet, der zu den 3 Puncten \(p\), \(\mathfrak{w}\), \(p_{1}\), in welchem\Sic{190} \(S\) von der Curve \(C_{1}^{3}\) geschnitten wird, der vierte (stets dem \(\mathfrak{w}\) zugeordnete) harmonische Punct ist.}“ Demgemäss soll die Gerade \(H\) die „\Sp{Harmonische}“ des Wendepunctes \(\mathfrak{w}\) (dessen halbe Polare sie ist) genannt werden.

Diese Eigenschaft enthält das eigentliche Wesen des Mittelpunctes. Denn wird die Curve \(C_{1}^{3}\) auf eine andere Ebene so projicirt, dass die Harmonische \(H\) ins Unendliche geht, d. h. dass ihr in der neuen Ebene die unendlich entfernte Gerade \(G_{\infty}\) entspricht, so ist die Projection des Punctes \(\mathfrak{w}\) (\(\mathfrak{M}_{1}\)) der Mittelpunct \(\mathfrak{M}\) der neuen Curve \(C^{3}\).

Demnach kann die Curve \(C_{1}^{3}\) auf mehrfache Art so projicirt werden, dass die neue Curve \(C^{3}\) einen Mittelpunct \(\mathfrak{M}\) erhält, nämlich jeder \(\mathfrak{w}\) von jener kann in \(\mathfrak{M}\) von dieser übergehen. \Sp{Und somit ist eine Curve \(C^{3}\), welche einen Mittelpunct \(\mathfrak{M}\) hat, nur eine solche, bei welcher die Harmonische \(H\) eines ihrer Wendepuncte im Unendlichen liegt, gleich \(G_{\infty}\) ist.}

Hiernach finden bei der beliebigen Curve \(C_{1}^{3}\) in Rücksicht jedes Wendepunctes \(\mathfrak{w}\) und der zugehörigen Harmonischen \(H\) analoge Sätze statt, wie oben (\Go{or-II38-s9}{§ 9}, III, 1) und (\Go{or-II38-s10}{§ 10}), z. B.

„\Sp{Zieht man durch einen Wendepunct \(\mathfrak{w}\) der beliebigen Curve \(C_{1}^{3}\) irgend eine Transversale \(S\), so schneidet sie die Curve in zwei solchen Puncten \(q\) und \(q_{1}\), deren zugehörige Tangenten einander in irgend einem Puncte \(P\) auf der Harmonischen \(H\) von \(\mathfrak{w}\) treffen; auch schneiden die beiden Tangenten die Curve in zwei neuen Puncten \(r\) und \(r_{1}\), welche mit \(\mathfrak{w}\) in einer neuen Geraden \(S_{1}\) liegen.}“ Und umgekehrt: „\Sp{Werden bei einer beliebigen Curve \(C_{1}^{3}\) aus irgend einem Puncte \(P\) in der Harmonischen \(H\) eines ihrer Wendepuncte \(\mathfrak{w}\) die 6 Tangenten an die Curve gezogen, so liegen deren 6 Berührungspuncte paarweise, \(q\) und \(q_{1}\), in drei durch \(\mathfrak{w}\) gehenden Geraden \(qq_{1}\), und die durch alle 6 Berührungspuncte gehende Polare \(C^{2}\) hat den Punct \(\mathfrak{w}\) und die Gerade \(H\) zu Pol und Polare; und ferner: die 6 Tangenten schneiden die Curve in neuen 6 Puncten, welche ebenso paarweise (\(r\) und \(r_{1}\)) in drei durch \(\mathfrak{w}\) gehenden Geraden \(rr_{1}\) und zudem alle 6 in einer Curve \(C_{1}^{2}\) liegen, die gleichfalls \(\mathfrak{w}\) und \(H\) zu Pol und Polare hat, und die sich mit jener Polare \(C^{2}\) in zwei Puncten berührt. Ist \(P\) insbesondere der gemeinschaftliche Schnittpunct von 3 solchen Harmonischen \NFolio{S2}{520}\(H\), deren zugehörige \(3\mathfrak{w}\) in einer Geraden liegen, so müssen die Berührungspuncte der aus \(P\) an die Curve gelegten 6 Tangenten auch dreimal paarweise in drei Geraden \(qq_{1}\) liegen, welche beziehlich durch die \(3\mathfrak{w}\) gehen; ebenso die 6 Puncte \(r\) und \(r_{1}\), in welchen die 6 Tangenten die Curve schneiden.}“ U. s. w.

Von den 9 Wendepuncten \(\mathfrak{w}\) einer beliebigen Curve \(C_{1}^{3}\) sind im Allgemeinen 3 reell und 6 imaginär; ebenso verhält es sich mit den zugehörigen 9 Harmonischen \(H\), sowie auch mit den 9 Wendetangenten \(\mathfrak{W}\). Es ist von Interesse, das gegenseitige Verhalten dieser Elemente in folgenden besonderen Fällen näher zu betrachten.

Wenn die Curve \(C_{1}^{3}\) einen Doppelpunct \(\mathfrak{p}_{2}\) hat, so kann er unter drei verschiedenen Formen erscheinen, nämlich \Sp{erstens} als Schnitt zweier reellen Zweige, so dass ihm zwei reelle Tangenten, etwa \(\mathfrak{Q}\) und \(\mathfrak{S}\), zugehören; \Sp{zweitens} als Rückkehrpunct \(\mathfrak{r}\), der aus dem vorigen dadurch entsteht, dass die Schleife der Curve sich bis auf den Punct \(\mathfrak{p}_{2}\) zusammenzieht, wobei dann die Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\) in die Rückkehrtangente \(\mathfrak{R}\) zusammenfallen; \Sp{drittens} als sogenannter isolirter oder conjugirter Punct \(\pi_{2}\), durch den kein reeller Zweig mehr geht und dem daher auch keine reellen, eigentlichen Tangenten zugehören. Demgemäss ist nun auch das Verhalten der vorgenannten Elemente verschieden.

I. Hat die Curve \(C_{1}^{3}\) einen \(\mathfrak{p}_{2}\) mit zwei zugehörigen reellen Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\), so fallen von den 9 Wendepuncten 6 in \(\mathfrak{p}_{2}\), wovon 4 imaginär und 2, die \(\mathfrak{q}\) und \(\mathfrak{s}\) heissen mögen, reell sind. Von diesen zwei reellen Wendepuncten \(\mathfrak{q}\) und \(\mathfrak{s}\), in \(\mathfrak{p}_{2}\), sind jene Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\) als die zugehörigen Wendetangenten, sowie verwechselt zugleich als die zugehörigen Harmonischen (\(H\)) anzusehen, so dass also die Wendetangenten und Harmonischen zu diesen zwei Puncten verwechselt auf einander fallen. Von den noch übrigen 3 Wendepuncten, die nicht in \(\mathfrak{p}_{2}\) liegen, sind zwei imaginär, \(i\mathfrak{w}\), und einer reell, \(\mathfrak{w}\). Die aus \(\mathfrak{p}_{2}\) durch diesen reellen \(\mathfrak{w}\) gezogene Gerade heisse \(W\). Von den aus \(\mathfrak{w}\) an die Curve gehenden drei Tangenten, durch deren Berührungspuncte die Harmonische \(H\) bestimmt wird, fallen hier zwei auf die Gerade \(W\), und ihre zwei Berührungspuncte müssen als in \(\mathfrak{p}_{2}\) liegend gedacht werden, die dritte, eigentliche Tangente heisse \(\mathfrak{H}\) und ihr Berührungspunct \(b\), so ist also die Gerade \(\mathfrak{p}_{2}b\) die Harmonische \(H\) von \(\mathfrak{w}\), und folglich gehen alle drei reellen Harmonischen, \(\mathfrak{Q}\), \(\mathfrak{S}\) und \(H\), durch \(\mathfrak{p}_{2}\) (ebenso auch die imaginären).

Welche Modification hierbei die vorstehenden Sätze erleiden, ist leicht zu sehen. Ein neu hinzutretender Umstand ist der: „\Sp{Dass die Geraden \(W\) und \(H\) zu den Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\) harmonisch sind, d. h. dass \(\mathfrak{Q}\), \(W\), \(\mathfrak{S}\), \(H\) vier harmonische Strahlen sind.}“ Auch findet \NFolio{S2}{521}dabei ein umfassenderer Satz statt, der sich aus anderen Betrachtungen ergiebt, nämlich:

„\Sp{Zieht man aus dem Doppelpunct \(\mathfrak{p}_{2}\) irgend zwei zu \(\mathfrak{Q}\) und \(\mathfrak{S}\) zugeordnete harmonische Strahlen \(W_{1}\) und \(H_{1}\), welche die Curve \(C_{1}^{3}\) in zwei neuen Puncten, etwa \(\mathfrak{w}_{1}\) und \(b_{1}\), schneiden werden, so ist der Ort der diese Puncte verbindenden Geraden \(\mathfrak{w}_{1}b_{1}\) eine Curve \(C^{2}\), welche insbesondere sowohl die Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\) als auch die vorgenannte Tangente \(\mathfrak{H}\) (oder \(\mathfrak{w}b\)) berührt.}“

II. Hat die Curve \(C_{1}^{3}\) einen Rückkehrpunct \(\mathfrak{r}\), so sind 8 Wendepuncte als in ihm liegend zu denken (zu den 6 vorigen gesellen sich noch die genannten zwei \(i\mathfrak{w}\)); von denselben sind 6 imaginär und 2 reell, und zwar haben die letzteren, da sie von den vorigen Puncten \(\mathfrak{q}\) und \(\mathfrak{s}\) herkommen, die Rückkehrtangente \(\mathfrak{R}\) sowohl zur gemeinsamen Harmonischen als zur gemeinsamen Wendetangente (weil \(\mathfrak{Q}\) und \(\mathfrak{S}\) sich in \(\mathfrak{R}\) vereinigt haben), so dass sie also durch diese ihnen zugehörigen Elemente nicht mehr zu unterscheiden sind, nur etwa noch dadurch, dass man sie als den verschiedenen Zweigen der Curve angehörend auffasst; in manchem Betracht sind sie daher nur als ein Punct zu achten. Der neunte und eigentliche Wendepunct ist der vorige reelle, \(\mathfrak{w}\), aber die vorhin aus ihm an die Curve gehende Tangente \(\mathfrak{H}\) (\(=\mathfrak{w}b\)) fällt hier auch noch auf die Gerade \(W(=\mathfrak{rw})\), so dass jetzt alle 3 Tangenten, durch deren Berührungspuncte die Harmonische \(H\) von \(\mathfrak{w}\) geht, in \(W\) und ihre drei Berührungspuncte in \(\mathfrak{r}\) vereinigt sind, allein wenn nun auch hiedurch die \(H\) nicht mehr bestimmt wird, so folgt doch andererseits aus ihrer harmonischen Lage, dass sie mit \(\mathfrak{Q}\) und \(\mathfrak{S}\) zugleich in die Rückkehrtangente \(\mathfrak{R}\) übergehen muss. Demnach gehen in diesem Falle die drei reellen Harmonischen nicht allein alle durch den Rückkehrpunct \(\mathfrak{r}\), sondern sie fallen alle drei in die Rückkehrtangente \(\mathfrak{R}\) zusammen.

Aus den obigen Sätzen ergeben sich hier folgende specielle Sätze:

„\Sp{Jede durch den Wendepunct \(\mathfrak{w}\) gezogene Gerade \(S\) wird von der Curve \(C_{1}^{3}\) und deren Rückkehrtangente \(\mathfrak{R}\) in 4 harmonischen Puncten geschnitten; d. h. wird \(S\) von \(C_{1}^{3}\) in den Puncten \(q\), \(\mathfrak{w}\), \(q_{1}\) und von \(\mathfrak{R}\) im Puncte \(r\) geschnitten, so sind immer \(q\), \(\mathfrak{w}\), \(q_{1}\), \(r\) vier harmonische Puncte.}“ „\Sp{Die in den beiden Puncten \(q\) und \(q_{1}\) an die Curve gelegten Tangenten treffen sich allemal in irgend einem Puncte \(P\) auf der Rückkehrtangente \(\mathfrak{R}\); und umgekehrt: werden aus irgend einem Puncte \(P\) der Rückkehrtangente \(\mathfrak{R}\) die zwei nicht auf \(\mathfrak{R}\) fallenden Tangenten an die Curve gelegt, so liegen ihre Berührungspuncte \(q\) und \(q_{1}\) stets in einer durch den Wendepunct \(\mathfrak{w}\) gehenden Geraden \(S\).}“ Und ferner: „\Sp{Zieht man durch den} \NFolio{S2}{522}\Sp{Rückkehrpunct \(\mathfrak{r}\) irgend zwei zu \(\mathfrak{R}\) und \(W\) zugeordnete harmonische Strahlen \(Q\) und \(Q_{1}\), so schneiden diese die Curve in zwei neuen Puncten \(q\) und \(q_{1}\), welche jedesmal mit dem Wendepunct \(\mathfrak{w}\) in einer Geraden \(S\) liegen.}“ --- „\Sp{Wenn ferner die durch \(\mathfrak{w}\) gezogene Transversale \(S\) insbesondere der Rückkehrtangente \(\mathfrak{R}\) parallel ist, so stehen die Schnitte \(q\) und \(q_{1}\) gleich weit von \(\mathfrak{w}\) ab; und wenn \(S\) mit einer der drei Asymptoten der Curve parallel ist, so liegt einer der beiden Puncte \(q\) und \(q_{1}\), er heisse für einen Augenblick \(q_{0}\), in der Mitte zwischen \(\mathfrak{w}\) und \(r\); und daher auch umgekehrt: zieht man durch die Mitte der Geraden \(W\) (\(=\mathfrak{rw}\)) eine Gerade \(Q_{0}\) parallel zu \(\mathfrak{R}\), so schneidet sie die Curve in 3 Puncten \(q_{0}\), und die aus \(\mathfrak{w}\) durch dieselben gezogenen 3 Geraden \(\mathfrak{w}q_{0}\) sind den drei Asymptoten parallel, und die in den Puncten \(q_{0}\) an die Curve gelegten Tangenten treffen sich mit den respectiven Asymptoten auf der Rückkehrtangente \(\mathfrak{R}\).}“

III. Hat die Curve \(C_{1}^{3}\) einen isolirten Punct \(\pi_{2}\), so sind in demselben 6 imaginäre Wendepuncte zu denken, die übrigen drei Wendepuncte \(\mathfrak{w}\) sind reell und liegen in einer Geraden. Von den aus jedem dieser drei reellen \(\mathfrak{w}\) an die Curve zu legenden 3 Tangenten fallen, wie oben (I.), zwei auf die Gerade \(\mathfrak{w}\pi_{2}=W\), so dass ihre beiden Berührungspuncte in \(\pi_{2}\) liegen; die dritte Tangente heisse, wie dort, \(\mathfrak{H}\) und ihr Berührungspunct \(b\), so ist also die Gerade \(\pi_{2}b\) die Harmonische \(H\) zu \(\mathfrak{w}\), und folglich gehen auch hier die Harmonischen \(H\) der 3 reellen Wendepuncte \(\mathfrak{w}\) alle drei durch den Doppelpunct \(\pi_{2}\). Auch findet hierbei ein analoger Umstand statt, wie bei (I.), nämlich:

„\Sp{Die drei Paar Geraden \(W\) und \(H\) (aus dem Doppelpunct \(\pi_{2}\) durch die Wendepuncte \(\mathfrak{w}\) und durch die Berührungspuncte \(b\) der aus \(\mathfrak{w}\) gelegten Tangenten \(H\Sic{191}\) gezogen) sind 3 Paar conjugirte Strahlen eines elliptischen Strahlsystems oder bilden elliptische Involution. Construirt man irgend ein anderes Paar conjugirter Strahlen desselben Strahlsystems, etwa \(W_{1}\) und \(H_{1}\), so schneiden sie die Curve in zwei neuen Puncten \(\mathfrak{w}_{1}\) und \(b_{1}\), und der Ort der sie verbindenden Geraden \(\mathfrak{w}_{1}b_{1}\) ist eine Curve \(C^{2}\), welche nothwendig auch jene drei Tangenten \(\mathfrak{H}\) berührt.}“ „\Sp{Hier liegt \(\pi_{2}\) innerhalb der Curve \(C^{2}\); bei (I.) liegt \(\mathfrak{p}_{2}\) ausserhalb derselben, und bei (II.) reducirt sich dieselbe auf den Rückkehrpunct \(\mathfrak{r}\).}“

Uebrigens haben die 3 Paar Geraden \(W\) und \(H\) eine noch innigere Beziehung zu einander; nämlich jede Gerade \(H\) ist vierte harmonische zu den 3 Geraden \(W\), und umgekehrt jede Gerade \(W\) ist vierte harmonische zu den \(3H\). Dies Verhalten kann, wie folgt, klar gemacht werden. \NFolio{S2}{523}Soll zu drei durch einen Punct gehenden, gegebenen Geraden \(a\), \(b\), \(c\) eine vierte harmonische Gerade bestimmt werden, so sind 3 Lösungen möglich, indem sowohl \(ab\alpha c\), als \(abc\beta\), als \(a\gamma bc\) harmonisch sein können; und werden sodann die drei neuen Geraden \(\alpha\), \(\beta\), \(\gamma\) als gegeben angesehen, so sind umgekehrt jene ersteren Geraden \(a\), \(b\), \(c\) die ihnen entsprechenden vierten Harmonischen, so dass also zugleich auch \(\alpha\beta a\gamma\), \(\alpha\beta\gamma b\), \(\alpha c\beta\gamma\) harmonisch sind. Dabei ist, wie man sieht, jedes Paar conjugirter Geraden, wie etwa \(a\) und \(\alpha\), sowohl zu \(b\) und \(c\), als auch zu \(\beta\) und \(\gamma\) harmonisch. Diese nämliche Beziehung haben nun auch die 3 Paar Geraden \(W\) und \(H\), wenn man die \(3W\) als \(a\), \(b\), \(c\) und die \(3H\) als \(\alpha\), \(\beta\), \(\gamma\) ansieht. Wenn insbesondere zwei Paar conjugirter Geraden unter sich rechtwinklig sind, wenn etwa (\(a\alpha\)) und (\(b\beta\)) rechte Winkel sind, so ist auch (\(c\gamma\)) ein rechter Winkel, und alsdann bilden je zwei nach der Reihe \(a\gamma b\alpha c\beta a\) auf einander folgende Geraden einen Winkel von \(30^{0}\). Dabei ist das genannte Strahlsystem ein \Sp{rechtwinkliges}, so dass jeder Winkel (\(W_{1}H_{1}\)) ein rechter ist. --- Ein Theil des obigen Satzes ist bereits von \Name{Möbius} in seiner Abhandlung „über Linien \Sp{dritter Ordnung}“ bewiesen worden; ich bin jedoch nicht erst dadurch zu dem Satze gelangt.

Soll nun in Rücksicht auf die vorstehenden drei besonderen Fälle I., II. und III. die jedesmalige gegebene Curve \(C_{1}^{3}\) durch Projection in eine solche andere Curve \(C_{0}^{3}\) umgewandelt werden, welche einen (reellen) Mittelpunct \(\mathfrak{M}\) hat, so kann \(C_{1}^{3}\) auf folgende Weise projicirt werden.

\(A\). Bei I. auf zwei wesentliche\Sic{192} verschiedene Arten, nämlich entweder

\(\alpha\)) so, dass die Harmonische \(H\) des reellen Wendepunctes \(\mathfrak{w}\) in die Gerade \(G_{\infty}\) und dadurch \(\mathfrak{w}\) in \(\mathfrak{M}\) übergeht, wobei also auch der Doppelpunct \(\mathfrak{p}_{2}^{0}\) der neuen Curve in \(G_{\infty}\) zu liegen kommt, und daher die Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\) in zwei parallele, gleich weit von \(\mathfrak{M}\) abstehende Asymptoten \(\mathfrak{Q}_{0}\) und \(\mathfrak{S}_{0}\) übergehen, sowie \(\mathfrak{H}\) in die dritte, durch \(\mathfrak{M}\) selbst gehende Asymptote \(\mathfrak{H}_{0}\) übergeht; oder

\(\beta\)) so, dass die Tangente \(\mathfrak{Q}\) (oder \(\mathfrak{S}\)) in \(G_{\infty}\) und damit ihr Berührungspunct \(\mathfrak{q}\) in \(\mathfrak{M}\) übergeht, mithin auch \(\mathfrak{M}\) in \(G_{\infty}\) liegt und \(\mathfrak{M}_{\infty}\) heissen mag, wobei \(\mathfrak{S}\) in die einzige sichtbare Asymptote \(\mathfrak{S}_{0}\) der neuen Curve übergeht, indem die beiden anderen auf \(G_{\infty}\) fallen, wobei die 3 Geraden \(\mathfrak{S}_{0}\), \(W_{0}\), \(H_{0}\) parallel werden, \(\mathfrak{S}_{0}\) in der Mitte zwischen den beiden anderen liegt und daher durch die Mitte der Tangente \(H_{0}\Sic{193}=\mathfrak{w}_{0}b_{0}\) geht.

\(B\). Bei II. kann nur so projicirt werden, dass die Rückkehrtangente \(\mathfrak{R}\) in \(G_{\infty}\) übergeht, aber dadurch gehen der Wendepunct \(\mathfrak{w}\) und der Rückkehrpunct \(\mathfrak{r}\), wofern man die im letzteren vereinten zwei reellen Wendepuncte \(\mathfrak{q}\) und \(\mathfrak{s}\) nur für einen achtet, zumal in Mittelpuncte der neuen Curve \(C_{0}^{3}\) über, so dass diese also zwei Mittelpuncte hat, wovon der eine, \(\mathfrak{M}\), ihr eigentlicher Wendepunct \(\mathfrak{w}_{0}\), der andere, \(\mathfrak{M}_{\infty}\), ihr im Unendlichen \NFolio{S2}{524}liegender Rückkehrpunct \(\mathfrak{r}_{0}\) ist. Hier hat die Curve \(C_{0}^{3}\) keine eigentliche Asymptote, sondern alle drei Asymptoten fallen auf \(G_{\infty}\).

\(C\). Bei III. kann dreifach, aber auf gleichbedeutende Art projicirt werden, nämlich so, dass je eine der drei Harmonischen \(H\) in \(G_{\infty}\) und der ihr zugehörige Wendepunct \(\mathfrak{w}\) in \(\mathfrak{M}\) übergeht; dabei kommt also der Doppelpunct \(\pi_{2}^{0}\) der neuen Curve \(C_{0}^{3}\) jedesmal in \(G_{\infty}\) zu liegen, und die dem jedesmaligen \(\mathfrak{w}\) zugehörige Tangente \(\mathfrak{H}\) geht in die einzige reelle und eigentliche Asymptote \(\mathfrak{H}_{0}\) der Curve \(C_{0}^{3}\) über.

Aus diesem Verhalten der besonderen Elemente sind zu nachheriger Benutzung noch folgende zwei Sätze hervorzuheben:

\(1^{0}\). „\Sp{Soll eine Curve \(C^{3}\) einen Mittelpunct und zugleich auch einen (aber nur \emph{einen}) Doppelpunct haben, so muss der letztere nothwendig im Unendlichen, auf \(G_{\infty}\), liegen, dabei kann er aber, je nach Umständen, entweder \(\mathfrak{p}_{2}\), oder \(\mathfrak{r}\), oder \(\pi_{2}\) sein.}“

\(2^{0}\). „\Sp{Hat eine Curve \(C^{3}\) einen im Unendlichen liegenden Mittelpunct, \(\mathfrak{M}_{\infty}\), so ist derselbe nothwendig zugleich ein Doppelpunct und zwar ein Doppelpunct erster Art, \(\mathfrak{p}_{2}\) (I.), oder insbesondere ein Rückkehrpunct, \(\mathfrak{r}\) (II.), und so ist die Gerade \(G_{\infty}\) nothwendig Tangente in demselben (also \(\mathfrak{Q}\) oder \(\mathfrak{S}\), oder insbesondere \(\mathfrak{R}\)).}“

\Head{\SecKey{II38-s12}§ 12.}
Die eben betrachteten Eigenschaften besonderer Curven dritten Grades gewähren eine Ergänzung der Sätze in \Go{or-II38-s7}{§ 7}, sowie weitere Folgerungen aus denselben.

Da in Rücksicht derjenigen Schaar Curven dritten Grades, \(S(C^{3})\), welche durch gegebene 6 Puncte \(p\) gehen und Mittelpuncte \(\mathfrak{M}\) haben, der Ort dieser Mittelpuncte eine Curve fünften Grades \(\mathfrak{M}^{5}\) ist (\Go{or-II38-s7}{§ 7}, I.), die im Allgemeinen fünf Puncte im Unendlichen, auf \(G_{\infty}\), hat, so folgt, dass sich unter der \(S(C^{3})\) fünf solche \(C_{0}^{3}\) befinden, welche jene unendlich entfernten Puncte beziehlich zu Mittelpuncten (\(\mathfrak{M}_{\infty}\)) und somit zugleich zu Doppelpuncten \(\mathfrak{p}_{2}\) (oder insbesondere \(\mathfrak{r}\)) haben und in denselben von der Geraden \(G_{\infty}\) berührt werden (\Go{or-II38-s11}{§ 11}, \(2^{0}\).). Ausser diesen \(5C_{0}^{3}\) giebt es unter der \(S(C^{3})\) keine, welche nur \Sp{einen} Doppelpunct hat, wohl aber befinden sich unter denselben 36 solche, wovon jede zwei Doppelpuncte hat, indem sie aus \(C^{2}+C^{1}\) besteht, was bereits oben (\Go{or-II38-s7}{§ 7}, I.) nachgewiesen worden. Also:

„\Sp{Unter der Schaar Curven \(C^{3}\), welche durch gegebene 6 Puncte \(p\) gehen und Mittelpuncte \(\mathfrak{M}\) haben, giebt es im Allgemeinen fünf solche, \(C_{0}^{3}\), deren Mittelpuncte (\(\mathfrak{M}_{\infty}\)) im Unendlichen liegen, daher zugleich Doppelpuncte \(\mathfrak{p}_{2}\) (oder \(\mathfrak{r}\)) sind und die Gerade \(G_{\infty}\) zur zugehörigen Tangente haben.} \NFolio{S2}{525}\Sp{Die \(S(C^{3})\) haben im Ganzen 77 Doppelpuncte; jedoch giebt es bloss die genanten\Sic{194} \(5C_{0}^{3}\), wovon jede nur einen Doppelpunct hat, dagegen 36 solche, wovon jede in \(C^{2}+C^{1}\) zerfällt und daher zwei Doppelpuncte hat.}“

Durch Projection folgt:

„\Sp{Soll eine beliebige Curve \(C^{3}\) durch gegebene 6 Puncte \(p\) gehen und eine gegebene Gerade \(H\) zur Harmonischen eines ihrer Wendepuncte \(\mathfrak{w}\) haben, so ist der Ort dieses \(\mathfrak{w}\) eine Curve fünften Grades, \(\mathfrak{M}^{5}\), welche durch die \(6p\), sowie durch 51 andere, leicht construirbare Puncte geht (\Go{or-II38-s7}{§ 7}, I.). Unter dieser Schaar Curven \(C^{3}\) giebt es 36 solche, wovon jede aus \(C^{2}+C^{1}\) besteht und somit zwei Doppelpuncte hat; hingegen giebt es nur 5 solche \(C_{0}^{3}\), wovon jede bloss einen Doppelpunct \(\mathfrak{p}_{2}\) (oder \(\mathfrak{r}\)) hat, und zwar liegen diese 5 Doppelpuncte in der Geraden \(H\), sind ihre Schnitte mit der Ortscurve \(\mathfrak{M}^{5}\), und in jedem ist \(H\) Tangente an die zugehörige Curve \(C_{0}^{3}\).}“ Oder man kann auch sagen: „\Sp{Sind 6 Puncte \(p\) und eine Gerade \(H\) gegeben, so giebt es fünf solche Curven \(C_{0}^{3}\), welche durch die \(6p\) gehen und die \(H\) zur Tangente in einem Doppelpuncte \(\mathfrak{p}_{2}\) haben.}“ Hieraus und aus dem Umstande: „\Sp{Dass die Curve \(C_{0}^{3}\) bestimmt ist, wenn sie durch gegebene 6 Puncte \(p\) gehen und einen gegebenen siebenten Punct \(q\) zum Doppelpunct, oder wenn sie durch gegebene 5 Puncte \(p\) gehen, einen gegebenen sechsten Punct \(q\) zum Doppelpunct und in diesem eine gegebene Gerade \(\mathfrak{Q}\) zur Tangente haben soll,}“ können weiter folgende Sätze geschlossen werden:

I. „\Sp{Soll eine Curve \(C_{0}^{3}\) durch gegebene 6 Puncte \(p\) gehen und einen Doppelpunct \(\mathfrak{p}_{2}\) haben, dessen eine Tangente \(\mathfrak{Q}\) durch einen gegebenen siebenten Punct \(q\) geht, so ist der Ort des Doppelpunctes \(\mathfrak{p}_{2}\) eine Curve siebenten Grades, \(G^{7}\), welche sowohl den Punct \(q\) als die 6 Puncte \(p\) zu Doppelpuncten hat, und wobei die eine Tangente jedes Doppelpunctes \(p\) auf die Gerade \(pq\) fällt; --- und ferner ist der Ort der anderen Tangente \(\mathfrak{S}\) des Doppelpunctes \(\mathfrak{p}_{2}\) der Curve \(C_{0}^{3}\) eine Curve fünfundzwanzigster Classe, \(K^{25}\).}“ Von der Curve \(G^{7}\) sind viele andere specielle Puncte leicht zu construiren. Ferner: „\Sp{Unter der Schaar Curven \(C_{0}^{3}\) giebt es im Allgemeinen 18 solche, welche statt des Doppelpunctes \(\mathfrak{p}_{2}\) einen Rückkehrpunct \(\mathfrak{r}\) haben, dessen (Rückkehr-) Tangente \(\mathfrak{R}\) also ebenfalls durch den gegebenen Punct \(q\) geht und die Curve \(K^{25}\) berührt (indem \(\mathfrak{Q}\) und \(\mathfrak{S}\) in \(\mathfrak{R}\) vereinigt sind \Go{or-II38-s11}{§ 11}) und zudem auch die Curve \(G^{7}\) im Puncte \(\mathfrak{r}\) berührt.}“ Und ferner:

\NFolio{S2}{526}„\Sp{Soll eine Curve \(C_{0}^{3}\) durch gegebene 6 Puncte \(p\) gehen und einen Doppelpunct \(\mathfrak{p}_{2}\) haben, dessen Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\) beziehlich durch zwei andere gegebene Puncte \(q\) und \(s\) gehen, so finden im Allgemeinen 25 Lösungen statt.}“

II. „\Sp{Soll eine Curve \(C_{0}^{3}\) durch gegebene 7 Puncte \(p\) gehen und einen Doppelpunct \(\mathfrak{p}_{2}\) haben, so ist der Ort dieses Doppelpunctes eine Curve sechsten Grades, \(G^{6}\), welche die 7 Puncte \(p\) zu Doppelpuncten hat, und so ist der gemeinsame Ort seiner beiden Tangenten \(\mathfrak{Q}\) und \(\mathfrak{S}\) eine Curve achtzehnter Classe, \(K^{18}\).}“ Also:

„\Sp{Soll eine Curve \(C_{0}^{3}\) durch gegebene 7 Puncte \(p\) gehen und einen Doppelpunct \(\mathfrak{p}_{2}\) haben, dessen eine Tangente \(\mathfrak{Q}\) durch einen achten gegebenen Punct \(q\) geht, so finden im Allgemeinen 18 Lösungen statt.}“

III. „\Sp{Soll eine Curve \(C_{0}^{3}\) durch gegebene 6 Puncte \(p\) gehen und einen Rückkehrpunct \(\mathfrak{r}\) haben, so ist der Ort des letzteren eine Curve sechsten Grades, welche jene 6 Puncte \(p\) zu Doppelpuncten hat; und so ist der Ort der Rückkehrtangente \(\mathfrak{R}\) eine Curve achtzehnter Classe.}“ Daher:

„\Sp{Soll eine Curve \(C_{0}^{3}\) durch gegebene 6 Puncte \(p\) gehen und einen Rückkehrpunct \(\mathfrak{r}\) haben, dessen Tangente \(\mathfrak{R}\) durch einen gegebenen siebenten Punct \(r\) geht, so giebt es im Allgemeinen 18 Lösungen.}“

Hieran schliesse ich noch folgende Aufgabe.

IV. Wenn beliebige 6 Puncte \(p\) gegeben sind, so ist jeder andere Punct \(q\) der Ebene Doppelpunct einer durch jene 6 Puncte gehenden bestimmten Curve \(C_{0}^{3}\). Werden nun die Doppelpuncte nach den zwei Arten durch \(\mathfrak{p}_{2}\) und \(\pi_{2}\) unterschieden (\Go{or-II38-s11}{§ 11}), so kann man fragen: „\Sp{in welchen Theilen oder Regionen der Ebene der Punct \(q\) liegen müsse, damit er ein \(\mathfrak{p}_{2}\) oder ein \(\pi_{2}\) sei?}“ Bestehen die Grenzen dieser Regionen nur allein aus der vorgenannten Curve sechsten Grades (III.)?

\Head{\SecKey{II38-s13}\HeadMark{II38-h5377}{Vorkommen der Curven, welche Mittelpuncte haben, bei Betrachtung allgemeiner Curven. Innere Polaren. § 13}Vorkommen der Curven, welche Mittelpuncte haben, bei Betrachtung allgemeiner Curven.\NL Innere Polaren.\NL § 13.}
Durch jeden Punct \(P\) in der Ebene eines Kegelschnittes \(C^{2}\) lässt sich immer eine, aber im Allgemeinen nur eine solche (reelle oder imaginäre) Sehne \(aa_{1}\) ziehen, welche durch den Punct \(P\) gehälftet wird. Sobald zwei \NFolio{S2}{527}solche Sehnen durch denselben Punct \(P\) möglich sind, so finden zugleich unendlich viele statt, und dann ist \(P\) der Mittelpunct von \(C^{2}\).

Diese Betrachtung kann auch auf die höheren Curven ausgedehnt werden. Zieht man durch einen beliebigen Punct \(P\) in der Ebene einer gegebenen Curve \(C^{m}\) irgend eine Gerade \(S\), so schneidet sie die Curve in \(m\) Puncten; nun kann man verlangen, die Gerade soll so gezogen werden, dass von den \(m\) Schnittpuncten irgend zwei, etwa \(a\) und \(a_{1}\), gleichweit von \(P\) abstehen, und zwar auf entgegengesetzten Seiten von \(P\) liegen (nicht in einem Berührungspuncte vereinigt sind). Der Kürze halber soll jede Gerade \(S\), welche ein solches Paar Schnittpuncte enthält, schlechthin eine „\Sp{Sehne}“ und die Puncte \(a\) und \(a_{1}\) sollen die \Sp{Endpuncte} der Sehne heissen; und wenn eine Gerade zugleich zwei Paar solche Schnittpuncte enthält, etwa \(a\) und \(a_{1}\), \(b\) und \(b_{1}\), so soll sie „\Sp{Doppelsehne}“ genannt und durch \(S_{2}\) bezeichnet werden; solche \(S_{2}\) hat also auch zwei Paar Endpuncte. Gleicherweise können insbesondere auch dreifache, vierfache, etc. Sehnen vorkommen.

Ueber die Anzahl aller Sehnen \(S\), welche durch denselben Pol \(P\) gehen und über die Lage ihrer Endpuncte \(a\) und \(a_{1}\) hat man den folgenden Satz:

I. „\Sp{Durch jeden Punct \(P\) in der Ebene einer gegebenen Curve \(C^{m}\) gehen im Allgemeinen \(\frac{1}{2}m(m-1)\) Sehnen \(S\), und ihre \(m(m-1)\) Endpuncte (\(a\) und \(a_{1}\)) liegen allemal in einer um einen Grad niedrigeren Curve \(J^{m-1}\), welche nothwendigerweise den Pol \(P\) zum Mittelpunct hat.}“\Fn{Der Beweis dieses Satzes ergiebt sich unter anderen durch folgende geometrische Anschauung. Man denke sich die Curve \(C^{m}\) in ihrer Ebene um den festen Pol \(P\) um \(180^{0}\) herumbewegt und bezeichne sie in der neuen Lage durch \(C_{1}^{m}\) --- oder, was auf dasselbe hinauskommt, man denke sich zu \(C^{m}\) die ihr in Bezug auf den Punct \(P\) symmetrisch gleiche \(C_{1}^{m}\), so dass \(C^{m}+C_{1}^{m}\) als eine Curve \(C^{2m}\) anzusehen sind, welche \(P\) zum Mittelpunct hat, und wobei also jeder Punct \(p\) in \(C^{m}\) seinen Gegenpunct \(p_{1}\) in \(C_{1}^{m}\) hat und auch umgekehrt, --- so haben die Curven \(C^{m}\) und \(C_{1}^{m}\) parallele Asymptoten, von ihren \(m^{2}\) gegenseitigen Schnittpuncten liegen somit \(m\) in der Geraden \(G_{\infty}\), daher müssen die übrigen \(m(m-1)\) Schnitte in einer Curve \((m-1)^{\text{ten}}\) Grades \(J^{m-1}\) liegen, und zwar müssen sie paarweise Gegenpuncte in Bezug auf \(P\) sein (denn ist \(a\) ein Schnitt von \(C^{m}\) und \(C_{1}^{m}\), so muss auch sein Gegenpunct \(a_{1}\) in beiden Curven zugleich liegen), somit müssen diese Schnitte die Endpuncte von \(\frac{1}{2}m(m-1)\) Sehnen \(aa_{1}\) der Curve \(C^{m}\) (auch der \(C_{1}^{m}\)) sein, und folglich muss die Curve \(J^{m-1}\) den Pol \(P\) zum Mittelpunct haben.}

Die genannten Endpuncte machen gerade die volle Zahl Schnittpuncte beider Curven aus. Findet sich insbesondere, dass durch einen Pol \(P\) mehr als \(\frac{1}{2}m(m-1)\) Sehnen \(S\) gehen, ja sobald nur eine Sehne mehr durchgeht, so gehen alsdann unendlich viele hindurch, so dass die gegebene Curve \(C^{m}\) selbst den Punct \(P\) zum Mittelpunct hat.

Beachtet man von allen durch den Punct \(P\) gehenden Geraden nur \NFolio{S2}{528}diejenigen, \(T\), bei welchen von den \(m\) Schnitten mit der Curve \(C^{m}\) ebenfalls zwei gleichweit von \(P\) abstehen, aber auf derselben Seite von \(P\) liegen sollen, also zu einem Berührungspunct der Geraden \(T\) vereinigt sind, so finden bekanntlich \(m(m-1)\) solche Tangenten \(T\) statt, deren \(m(m-1)\) Berührungspuncte in einer Curve \(A^{m-1}\) liegen, welche die \Sp{erste Polare} des Poles \(P\) in Bezug auf die gegebene Curve \(C^{m}\) heisst (vgl. die vorhergehende Abhandlung).

Wegen Uebereinstimmung dieser letzten Bedingung mit der vorigen soll fortan die obige Curve \(J^{m-1}\) (wenn auch in anderer Hinsicht nicht ganz passend) die „\Sp{innere Polare}“, hingegen die Curve \(A^{m-1}\) die „\Sp{äussere}“ oder schlechthin nur die \Sp{erste Polare} des Pols \(P\) in Bezug auf die Basis \(C^{m}\) genannt werden. Beide Polaren sind also immer von gleichem Grad. Ausserdem haben sie unter anderen folgende wesentliche Beziehung zu einander.

II. „\Sp{Die beiden Polaren \(A^{m-1}\) und \(J^{m-1}\) jedes Punctes \(P\) in Bezug auf dieselbe gegebene Curve \(C^{m}\) haben \(m-1\) gegenseitige Schnittpuncte im Unendlichen, auf der Geraden \(G_{\infty}\), daher müssen ihre Asymptoten paarweise parallel und die zu jedem Paar gehörigen müssen gleichzeitig reell oder imaginär sein; und daher müssen ferner die noch übrigen \((m-1)(m-2)\) Schnitte beider Polaren in einer Curve vom \((m-2)^{\text{ten}}\) Grad, \(C^{m-2}\), liegen.}“

\Head{\SecKey{II38-s14}§ 14.}
In Rücksicht der inneren Polare sind zunächst verschiedene besondere Umstände zu erörtern, welche zum Theil zu interessanten Resultaten führen. Nämlich man kann fragen, welchen Einfluss es auf die Polare \(J^{m-1}\) habe, oder wie sie sich gegen die Basis \(C^{m}\) verhalte, wenn der Pol \(P\) in der letzteren selbst liegt, oder insbesondere ein singulärer Punct derselben ist; oder ferner, welche Bewandtniss es mit der Polare \(J^{m-1}\) habe, wenn die Basis von specieller Form ist, etwa in Theile zerfällt; oder ferner, ob es in der Ebene der Basis solche besondere Pole gebe, für welche die innere Polare eine eigenthümliche Form erhält, in Theile zerfällt; u. s. w. Die wesentlichsten Fälle der Art sollen im Folgenden kurz angedeutet werden.

\Head{\HeadMark{II38-h5388}{I. Verhalten der inneren Polare, wenn der Pol P in der Basis Cm selbst liegt}I. Verhalten der inneren Polare, wenn der Pol \(P\) in der Basis \(C^{m}\) selbst liegt.}
Hierbei sind wieder die beiden Zahlformen \(m = 2\mu\) und \(m = 2\nu-1\) zu unterscheiden, so dass man es mit den zwei inneren Polaren
\[J^{2\mu-1} \text{ und } J^{2\nu-2}\]
zu thun hat, wovon die erstere immer durch ihren eigenen Mittelpunct oder Pol \(P\) geht und auch sonst noch sich verschieden von der anderen verhält.

\NFolio{S2}{529}1. \Sp{Wenn der Pol \(P\) ein beliebiger Punct der Basis \(C^{m}\) ist:}

\begin{Facing}
\(\alpha\)) so hat \(J^{2\mu-1}\) die Tangente von \(C^{m}\) im Puncte \(P\) zur Wendetangente, \(wt\) (\Go{or-II38-s9}{§ 9}).

\Across
\(\beta\)) so hat \(J^{2\nu-2}\) im Puncte \(P\) einen Doppelpunct, \(dp\).

\end{Facing}

2. \Sp{Wenn \(P\) insbesondere ein Wendepunct der Basis \(C^{m}\) ist:}

\begin{Facing}
\(\alpha\)) so hat \(J^{2\mu-1}\) die zugehörige Wendetangente mit der Basis gemein.

\Across
\(\beta\)) so hat \(J^{2\nu-2}\) den \(P\) zum \(dp\) mit zwei \(wt\), wovon die eine auf die \(wt\) der Basis fällt.

\end{Facing}

3. \Sp{Wenn \(P\) insbesondere ein Doppelpunct der Basis ist:}

\begin{Facing}
\(\alpha\)) so hat \(J^{2\mu-1}\) in \(P\) einen dreifachen \(wp\) mit drei \(wt\), von welchen sie fünfpunctig berührt wird (\Go{or-II38-s1}{§ 1}).

\Across
\(\beta\)) so hat \(J^{2\nu-2}\) den \(P\) wiederum zum \(dp\) mit zwei \(wt\), welche auf die beiden Tangenten der Basis fallen.

\end{Facing}

4. \Sp{Wenn \(P\) insbesondere ein Rückkehrpunct der Basis ist:}

\begin{Facing}
\(\alpha\)) so hat \(J^{2\mu-1}\) in \(P\) einen dreifachen Wendepunct mit drei Wendetangenten, so dass sie von jeder der letzteren daselbst fünfpunctig berührt wird, wie vorhin (3).

\Across
\(\beta\)) so hat \(J^{2\nu-2}\) in \(P\) die \(rt\) der Basis zur doppelten \(rt\) und doppelten \(wt\), nämlich sie berührt daselbst die \(rt\) der Basis doppelt, mit zwei Zweigen, und somit auch sich selbst.

\end{Facing}

Ist die gegebene Basis z. B. nur vom vierten Grad, \(C^{4}\), so besteht die innere Polare \(J^{3}\) in den beiden Fällen (3. \(\alpha\)) und (4. \(\alpha\)) aus drei Geraden, \(3J^{1}\), die durch \(P\) gehen, nämlich aus drei Doppelsehnen \(aa_{1}\) oder \(S_{2}\), bei denen das eine Paar Endpuncte aus den in \(P\) vereinigten Puncten \(b\) und \(b_{1}\) besteht. Und dabei hat die äussere Polare \(A^{3}\) mit der Basis beziehlich den Doppel- oder Rückkehrpunct nebst den zugehörigen Tangenten (\(\mathfrak{Q}\) und \(\mathfrak{S}\) bei 3., oder \(\mathfrak{R}\) bei 4.) gemein. Vermöge des obigen Satzes (\Go{or-II38-s13}{§ 13}, II.) folgt: „\Sp{Dass die drei Geraden, \(3J^{1}\), aus denen die innere Polare besteht, oder die durch \(P\) gehenden drei Doppelsehnen \(S_{2} = aa_{1}\) beziehlich den drei Asymptoten, \(3A_{s}\), der äusseren Polare \(A^{3}\) parallel sein müssen; und dass umgekehrt, wenn man durch \(P\) mit einer Asymptote von \(A^{3}\) eine Gerade \(S\) parallel zieht, diese von der Basis \(C^{4}\) in zwei von \(P\) gleich weit abstehenden Puncten \(a\) und \(a_{1}\) geschnitten wird.}“

5. \Sp{Wenn endlich \(P\) insbesondere ein \((m-1)\)facher Punct der Basis \(C^{m}\) ist:}

„\Sp{so besteht sowohl die innere als äussere Polare, \(J^{m-1}\) sowohl als \(A^{m-1}\), aus den \(m-1\) Tangenten der Basis im Puncte \(P\).}“

\NFolio{S2}{530}\Head{\HeadMark{II38-h5405}{II. Verhalten der inneren Polaren, wenn die Basis aus Theilen besteht}II. Verhalten der inneren Polaren, wenn die Basis aus Theilen besteht.}
Die Basis \(C^{m}\) kann auf mannigfache Weise in Theile zerfallen, d. h. aus zwei oder mehreren Curven niedrigerer Grade oder selbst nur aus Geraden bestehen, wobei dann der obige Satz (\Go{or-II38-s13}{§ 13}) immerhin bestehen bleibt; was unter anderen zu folgenden speciellen Sätzen führt.

1. \Sp{Wenn die Basis \(C^{m}\) aus \(m\) Geraden \(G\) besteht:}

„\Sp{Sind in einer Ebene beliebige \(m\) Geraden \(G\) gegeben, und zieht man durch irgend einen Pol \(P\) zwischen je zwei Geraden diejenige Sehne \(S\) oder \(aa_{1}\), welche von \(P\) gehälftet wird, was im Ganzen \(\frac{1}{2}m(m-1)\) Sehnen \(aa_{1}\) giebt, so liegen ihre \(m(m-1)\) Endpuncte, \(a\) und \(a_{1}\), allemal in einer Curve \((m-1)^{\text{ten}}\) Grades, \(J^{m-1}\), welche \(P\) zum Mittelpunct hat.}“

2. \Sp{Wenn die Basis \(C^{m}\) aus zwei Curven \(C^{\alpha}\) und \(C^{\beta}\) besteht, wo \(\alpha+\beta = m\):}

„\Sp{Sind in einer Ebene irgend zwei Curven \(C^{\alpha}\) und \(C^{\beta}\) gegeben, und zieht man durch einen beliebigen Pol \(P\) die \(\frac{1}{2}\alpha(\alpha-1)\) Sehnen \(aa_{1}\) in der Curve \(C^{\alpha}\) sowie die \(\frac{1}{2}\beta(\beta-1)\) Sehnen \(bb_{1}\) in der Curve \(C^{\beta}\) und ferner die \(\alpha.\beta\) Sehnen \(ab\) zwischen beiden Curven, (d. h. solche Gerade \(ab\), die den einen Endpunct \(a\) in \(C^{\alpha}\), den anderen \(b\) in \(C^{\beta}\) und ihre Mitte in \(P\) haben), so liegen die Endpuncte aller dieser Sehnen, was zusammen}
\[\alpha(\alpha-1)+\beta(\beta-1)+2\alpha\beta = m(m-1)\]
\Sp{Endpuncte ausmacht, allemal in einer Curve \((\alpha+\beta-1)^{\text{ten}}\) oder \((m-1)^{\text{ten}}\) Grades \(J^{m-1}\), welche den Pol \(P\) zum Mittelpunct hat.}“

Darin ist der besondere Satz enthalten: „\Sp{Dass durch jeden Punct \(P\) in der Ebene zweier beliebigen Curven \(C^{\alpha}\) und \(C^{\beta}\) im Allgemeinen \(\alpha.\beta\) solche Sehnen \(ab\) möglich sind, welche den einen Endpunct in der einen, den anderen in der anderen Curve und ihre Mitte in jenem Puncte \(P\) haben.}“

Ferner ist daraus leicht der folgende Satz herzuleiten:

„\Sp{Sind in einer Ebene irgend zwei Curven \(C^{\alpha}\) und \(C^{\beta}\) gegeben, die einander in \(\alpha.\beta\) Puncten \(c\) schneiden, und zieht man durch einen beliebigen Pol \(P\) die \(\frac{1}{2}\alpha(\alpha-1)\) Sehnen \(aa_{1}\) in der Curve \(C^{\alpha}\), sowie die \(\frac{1}{2}\beta(\beta-1)\) Sehnen \(bb_{1}\) in der Curve \(C^{\beta}\), so liegen die Endpuncte beider Systeme Sehnen mit jenen Schnittpuncten \(c\), was zusammen}
\[\alpha(\alpha-1)+\beta(\beta-1)+\alpha\beta = m(m-1)-\alpha\beta\]
\Sp{Puncte ausmacht, allemal in einer Curve \((\alpha+\beta-1)^{\text{ten}}\) Grades, \(J^{m-1}\), welche den Pol \(P\) zum Mittelpunct hat.}“

\NFolio{S2}{531}\Head{\HeadMark{II38-h5414}{III. Lage oder Ort des Poles P, wenn die innere Polare in Theile zerfallen soll}III. Lage oder Ort des Poles \(P\), wenn die innere Polare in Theile zerfallen soll.}
Dieser Fall führt schon auf complicirte Untersuchungen, wenn die gegebene Basis nur von niedrigem Grade, nur vom dritten oder vierten Grad ist, wie aus nachstehenden Betrachtungen erhellen wird.

\Head{\SecKey{II38-s15}§ 15.}
I. Ist die gegebene Basis nur vom dritten Grad, \(C^{3}\), also die innere Polare jedes Pol\emph{q}\Sic{195}s \(P\) ein Kegelschnitt \(J^{2}\), so kann dieser möglicherweise nur in zwei Geraden zerfallen, und es ist die Frage, ob dieses Zerfallen wirklich stattfinden könne, und wo dabei der Pol \(P\) liegen müsse, oder welchen Ort er habe? In der That stellt sich heraus, dass dieses Zerfallen auf zwei verschiedene Arten geschehen kann, und demgemäss auch zwei verschiedene Oerter vorhanden sind, und zwar, wie folgt:

„\Sp{Der Ort des Poles, dessen innere Polare \(J^{2}\) in zwei Gerade zerfällt, besteht aus zwei getrennten Curven, nämlich:}

\(A\). \Sp{aus der gegebenen Basis \(C^{3}\) selbst, und}

\(B\). \Sp{aus einer bestimmten Curve zweiten Grades, \(E^{2}\), welche die zweite Polare der Geraden \(G_{\infty}\) in Bezug auf die Basis \(C^{3}\) ist (vgl. die vorhergehende Abhandlung), oder welche die Enveloppe aller Durchmesser von \(C^{3}\) ist.}“ --- Nämlich schneidet man die Curve \(C^{3}\) mit einer beliebigen Transversale \(\mathfrak{D}\) und bestimmt zu den drei Schnitten den Schwerpunct \(d\), so liegen alle Schwerpuncte \(d\) von je einem System paralleler Transversalen \(\mathfrak{D}\) in einer Geraden \(D\), welche \Sp{Durchmesser} der Curve \(C^{3}\) heisst, und wobei die Richtung der Transversalen die „\Sp{conjugirte Richtung}“ des Durchmessers genannt werden soll. Alle Durchmesser \(D\) der Curve \(C^{3}\), wozu insbesondere auch ihre Asymptoten \(A_{s}\) gehören, berühren nun den genannten Kegelschnitt \(E^{2}\). Sind die \(3A_{s}\) alle reell, so ist \(E^{2}\) diejenige dem Asymptotendreieck eingeschriebene Ellipse, welche dessen Seiten in ihren Mitten berührt; und schneiden sich insbesondere die \(3A_{s}\) in einem Puncte, so reducirt sich \(E^{2}\) auf diesen Punct, so dass alle Durchmesser durch denselben gehen. Ist dagegen nur eine \(A_{s}\) reell, so ist \(E^{2}\) im Allgemeinen eine Hyperbel, welche diese \(A_{s}\) in einem leicht zu construirenden Puncte berührt.

Ueber die beiden Oerter (\(A\).) und (\(B\).) sind die näheren Umstände folgende.

II. 1. Liegt der Pol \(P\) in der Basis \(C^{3}\) selbst (\(A\).), so fällt von den ihm zugehörigen drei Sehnen \(S\) oder \(aa_{1}\), \(bb_{1}\), \(cc_{1}\) die eine, etwa \(cc_{1}\), auf die ihm zugehörige Tangente, wobei ihre Endpuncte \(c\) und \(c_{1}\) sich mit \(P\) vereinigen, daher als in den beiden anderen Sehnen liegend anzusehen \NFolio{S2}{532}sind, etwa \(c\) in \(aa_{1}\) und \(c_{1}\) in \(bb_{1}\), so dass also der Kegelschnitt \(J^{2}\) in die beiden Sehnen \(aca_{1}\) und \(bc_{1}b_{1}\) übergeht, die wir zur Unterscheidung durch \(S_{1}\) oder auch nach Umständen durch \(S\) und \(S_{1}\) bezeichnen wollen. \Sp{Demnach entsprechen jedem in der Basis liegenden Pol \(P\) nur zwei eigentliche Sehnen \(S_{1}\), die dritte fällt auf die Tangente, wird unendlich klein, reducirt sich auf ihren Berührungspunct \(P\).} Denkt man sich nun zu demselben Pol zugleich auch die äussere Polare \(A^{2}\), so folgt (\Go{or-II38-s13}{§ 13}, II.):

„\Sp{Für jeden in der Basis \(C^{3}\) liegenden Pol sind die ihm entsprechenden zwei Sehnen \(S\) und \(S_{1}\) den Asymptoten seiner äusseren Polare \(A^{2}\) parallel.}“ „\Sp{Daher sind beide Sehnen reell oder imaginär, je nachdem die Polare \(A^{2}\) Hyperbel oder Ellipse ist, und auch umgekehrt; und wenn insbesondere \(A^{2}\) Parabel ist, so fallen die Sehnen \(S\) und \(S_{1}\) auf einander, und auch umgekehrt.}“ \Sp{Es giebt im Ganzen nur 6 solche besondere Pole \(P\), die \(P_{0}\) heissen sollen, für welche die Sehnen \(S\) und \(S_{1}\) in eine, \(ab\) oder \(S_{0}\), zusammenfallen, und womit zugleich die Polare \(A^{2}\) Parabel wird, und zwar sind die 6 Pole \(P_{0}\) die gegenseitigen Schnitte der Curven \(C^{3}\) und \(E^{2}\).}\Fn{In der vorhergehenden Abhandlung wird gezeigt: „\Sp{Dass die Curve \(E^{2}\) der Ort aller derjenigen Pole \(P\) ist, für welche die äussere Polare \(A^{2}\) Parabel wird; und dass überhaupt die Polare \(A^{2}\) Hyperbel, Ellipse oder Parabel ist, jenachdem der Pol \(P\) beziehlich ausserhalb, innerhalb oder in der Curve \(E^{2}\) liegt.}“ Dasselbe gilt also auch für die innere Polare \(J^{2}\), da sie stets mit \(A^{2}\) ähnlich und ähnlich liegend ist. „\Sp{Es giebt im Allgemeinen nur einen bestimmten Pol \(P\), dessen Polaren \(A^{2}\) und \(J^{2}\) Kreise sind.}“ „\Sp{Liegt der Pol \(P\) insbesondere im Mittelpuncte der Curve \(E^{2}\), so sind seine Polaren \(A^{2}\) und \(J^{2}\) der \(E^{2}\) ähnlich, mit ihr ähnlich liegend und concentrisch.}“ Das Nähere hierüber sehe man unten, Aufgaben und Sätze, welche sich auf die gegenwärtige Abhandlung beziehen.} \Sp{Jede der 6 Sehnen \(S_{0}\) hat die Eigenschaft, dass die in ihren Endpuncten \(a\), \(b\) an die Basis \(C^{3}\) gelegten Tangenten \(A\), \(B\) parallel sind. Liegt der Pol \(P\) insbesondere in einem Wendepunct \(\mathfrak{w}\) der Basis, so fällt eine der beiden Sehnen \(S\) und \(S_{1}\), etwa \(S\), auf die Wendetangente \(\mathfrak{W}\), und alsdann besteht auch \(A^{2}\) aus zwei Geraden, nämlich aus \(\mathfrak{W}\) und der Harmonischen \(H\) von \(\mathfrak{w}\) (\Go{or-II38-s11}{§ 11}), und es ist \(S_{1} \# H\), d. h., in diesem Falle besteht jede der beiden Polaren \(J^{2}\) und \(A^{2}\) aus zwei Geraden, wovon zwei auf \(\mathfrak{W}\) fallen und die beiden anderen, \(S_{1}\) und \(H\), parallel sind.}

Die Sehnenpaare \(S\) und \(S_{1}\) sind insgesammt dem folgenden Gesetz unterworfen:

„\Sp{Alle Sehnen \(S_{1}\), in welche die innere Polare \(J^{2}\) zerfällt,} \NFolio{S2}{533}\Sp{wenn der Pol \(P\) in der Basis \(C^{3}\) selbst liegt, oder was auf dasselbe hinauskommt, alle solche Sehnen \(aca_{1}\), deren Mitten, \(c\), in der Basis selbst liegen, berühren eine bestimmte Curve sechster Classe, \(S_{1}^{6}\), und achtzehnten Grades, \(G^{18}\).}“

Ueber das Verhalten dieser Curve gegen die Basis und über andere Eigenschaften derselben mag hier noch Folgendes hinzugefügt werden:

2. „\Sp{Die Curve \(S_{1}^{6}\) berührt die Basis \(C^{3}\) in ihren 9 Wendepuncten \(\mathfrak{w}\), sowie in ihren 3 unendlich entfernten Puncten \(a_{\infty}\), so dass sie also die 3 Asymptoten \(A_{s}\) mit ihr gemein hat; aber die \(S_{1}^{6}\) berührt jede dieser \(3A_{s}\) auch noch in einem bestimmten anderen Puncte, so dass sie dieselben zu Doppeltangenten hat. Da die Basis ebenfalls von der sechsten Classe ist, \(C^{3} = K^{6}\), so bestehen die 36 gemeinschaftlichen Tangenten beider Curven bloss aus den 9 Wendetangenten \(\mathfrak{W}\) und den 3 Asymptoten der \(C^{3}\), indem jede dieser 12 Geraden für 3 gemeinschaftliche Tangenten zu zählen ist.}“

3. „\Sp{Die Curve \(S_{1}^{6}\) berührt die oben genannten 6 besonderen Sehnen \(S_{0}\) in ihren Mitten \(P_{0}\) und schneidet somit daselbst die Basis \(C^{3}\). Von den \(3.18 = 54\) gemeinschaftlichen Puncten beider Curven kennen wir also bereits 30, nämlich die \(9\mathfrak{w}\) und \(3a_{\infty}\), jeden doppelt gezählt, und die \(6P_{0}\); die 24 übrigen haben die Eigenschaft, dass sie die einen Endpuncte \(a_{1}\) solcher besonderen Sehnen \(aca_{1}\) sind, die \(\mathfrak{S}_{0}\) heissen mögen, bei welchen die im anderen Endpuncte \(a\) und in der Mitte \(c\) an die Basis gelegten Tangenten \(A\) und \(C\) parallel sind, und welche die Curve \(S_{1}^{6}\) in den Puncten \(a_{1}\) selbst berühren. Durch die 24 Puncte \(a_{1}\) können Curven achten Grades gehen.}“

4. „\Sp{Die 12 gemeinschaftlichen Tangenten der Curven \(S_{1}^{6}\) und \(E^{2}\) bestehen: 1) aus den \(3A_{s}\) der Basis, jede doppelt gezählt, und 2) aus 6 solchen Sehnen \(S_{1}\), welche zugleich Durchmesser der Basis sind; die 6 Mitten \(c\) dieser 6 Sehnen liegen in irgend einem Kegelschnitte \(C^{2}\).}“

5. „\Sp{Die Curve \(S_{1}^{6}\) hat ferner die Gerade \(G_{\infty}\) zur dreifachen Tangente, berührt sie in 3 Puncten \(g_{\infty}\). Diese 3 Puncte sind dadurch bestimmt, dass sie zu den drei Puncten \(a_{\infty}\) (2.) die vierten harmonischen Puncte sind; d. h., wenn man durch irgend einen Punct drei Gerade \(A\), \(B\), \(C\) den \(3A_{s}\) der \(C^{3}\) parallel zieht und zu denselben die 3 vierten harmonischen Strahlen \(A_{1}\), \(B_{1}\), \(C_{1}\) bestimmt, so dass \(ABA_{1}C\), \(ABCB_{1}\), \(AC_{1}BC\) harmonisch sind, oder auch so, wenn man in dem Asymptoten-Dreieck \(3A_{s}\) aus den Ecken durch die Mitten der Gegenseiten die 3 Strahlen \(A_{1}\), \(B_{1}\), \(C_{1}\) zieht, so sind diese Strahlen nach jenen unendlich entfernten \NFolio{S2}{534}Berührungspuncten \(g_{\infty}\) gerichtet.}“ (Die auf diese Weise construirten 3 Strahlen sind dann auch beziehlich den Axen der 3 asymptotischen Parabeln parallel, welche die Curve \(S_{1}^{6}\) in den 3 Puncten \(g_{\infty}\) fünfpunctig berühren.) Da die Curve \(S_{1}^{6}\) vom achtzehnten Grad ist, so muss sie mit der Geraden \(G_{\infty}\) ausser den bereits angegebenen 9 Puncten (den \(3g_{\infty}\), doppelt gezählt, und den \(3a_{\infty}\)) noch 9 andere Puncte, \(d_{\infty}\), gemein haben. \Sp{Diese Puncte \(d_{\infty}\) sind dadurch bestimmt, dass die zugehörigen Tangenten oder Asymptoten, \(\mathfrak{D}_{0}\), der Curve durch diejenigen Puncte, \(d_{0}\), der Basis \(C^{3}\) gehen, in welchen letztere von einzelnen ihrer Durchmesser, \(D_{0}\), berührt wird, und dass dieselben die diesen Durchmessern conjugirte Richtung haben (I.).} Dass es 9 solche Durchmesser \(D_{0}\) giebt, erhellt daraus, dass sie gemeinschaftliche Tangenten der Curven \(C^{3}\) und \(E^{2}\) sind, welche 12 gemeinschaftliche Tangenten haben, aber wovon drei die Asymptoten \(A_{s}\) der \(C^{3}\) sind. Die 9 Asymptoten \(\mathfrak{D}_{0}\) sind zugleich solche eigenthümliche Sehnen \(ad_{0}a_{1}\) (\(= S_{1}\)), bei welchen die in den Endpuncten \(a\), \(a_{1}\) und in der Mitte \(d_{0}\) an die Basis \(C^{3}\) gelegten drei Tangenten \(A\), \(A_{1}\) und \(D_{0}\) sich in irgend einem Puncte \(Q\) treffen. Also: „\Sp{In einer Curve dritten Grades \(C^{3}\) giebt es im Allgemeinen 9 solche Transversalen \(\mathfrak{D}_{0}\), bei welchen von den drei Schnitten der eine, \(d_{0}\), in der Mitte zwischen den beiden anderen, \(a\) und \(a_{1}\), liegt, und wobei die zugehörigen drei Tangenten in irgend einem Puncte \(Q\) zusammentreffen, und wo zudem die Tangente \(D_{0}\) im mittelsten Schnittpuncte \(d_{0}\) zugleich ein Durchmesser der Curve ist.}“ --- Die Beziehungen, welche die Curve \(S_{1}^{6}\) rücksichtlich der 9 Geraden \(\mathfrak{D}_{0}\) und der 9 Puncte \(Q\) zu anderen, mit der Basis \(C^{3}\) innig zusammenhängenden Curven hat, werden hier übergangen und sollen bei einer anderen Gelegenheit näher in Betracht kommen.

6. „\Sp{Durch jeden beliebigen Punct \(Q\) gehen im Allgemeinen 6 Sehnen \(S_{1}\) oder \(aca_{1}\), und ihre 6 Mitten \(c\) liegen allemal in irgend einem Kegelschnitte. Liegt \(Q\) in der Basis \(C^{3}\) selbst, so wird diese in demselben von dem Kegelschnitte berührt.}“ Versetzt man \(Q\) ins Unendliche, so fallen von den 6 Sehnen \(S_{1}\) drei auf \(G_{\infty}\) und die drei übrigen laufen parallel, \Sp{und ihre Mitten \(c\) liegen in dem ihrer Richtung conjugirten Durchmesser \(D\), sind dessen Schnitte mit der Basis \(C^{3}\). Somit sind von den Tangenten der Curve \(S_{1}^{6}\), oder von den Sehnen \(S_{1}\), nur je 3 und 3 parallel, und ihre Mitten sind jedesmal die 3 Endpuncte des ihrer Richtung conjugirten Durchmessers \(D\) der Basis \(C^{3}\), und auch umgekehrt.}“

7. Der Berührungspunct \(s\) jeder Sehne \(aca_{1} = S_{1}\) mit ihrer Ortscurve \(S_{1}^{6}\) wird durch folgende einfache Construction gefunden. Man lege in ihren Endpuncten \(a\), \(a_{1}\) und in ihrer Mitte \(c\) an die Basis \(C^{3}\) die Tangenten \NFolio{S2}{535}\(A\), \(A_{1}\) und \(C\); ihre Schnitte \(AA_{1}\), \(AC\), \(CA_{1}\) mögen beziehlich \(p\), \(q\), \(q_{1}\) heissen. In \(A\) und \(A_{1}\) nehme man die Puncte \(\mathfrak{p}\) und \(\mathfrak{p}_{1}\) so, dass \(q\) und \(q_{1}\) die Mitten der Strecken \(p\mathfrak{p}\) und \(p\mathfrak{p}_{1}\) sind; ziehe sodann die Geraden \(a\mathfrak{p}_{1}\) und \(a_{1}\mathfrak{p}\), nenne ihren Schnitt \(r\), so geht die Gerade \(pr\) durch den gesuchten Berührungspunct \(s\) der Sehne \(aa_{1}\). --- Hierzu noch die Bemerkung. Die durch die Puncte \(\mathfrak{p}\) und \(\mathfrak{p}_{1}\) gezogene Gerade \(C_{1}\), --- die mit \(C\) parallel und mit ihr auf gleicher Seite von \(p\) liegt, aber doppelt so weit von \(p\) absteht, --- schneidet die Sehne \(aa_{1}\) in demjenigen Puncte \(s_{1}\), welcher mit \(s\) zu \(a\) und \(a_{1}\) harmonisch ist, d. h. \(asa_{1}s_{1}\) sind harmonisch. Geht \(C\) insbesondere durch \(p\), so fällt also \(C_{1}\) auf \(C\), \(s_{1}\) in \(c\), und \(s\) entfernt sich ins Unendliche.

8. Aus (2.\Sic{196}) folgt unter anderen der nachstehende Satz:

„\Sp{Denkt man sich in derselben Ebene zwei ähnliche Curven dritten Grades, \(C^{3}\) und \(C_{1}^{3}\), deren homologe Dimensionen sich verhalten, wie \(2:1\), hält die eine, etwa \(C^{3}\), in ihrer Lage fest, so kann die andere auf 24 verschiedene Arten so gelegt werden, dass beide Curven direct (nicht symmetrisch) ähnlich liegen, einander in irgend einem Paar homologer Puncte \(m\) und \(m_{1}\) und nebstdem noch in irgend zwei nicht homologen Puncten \(n\) und \(q_{1}\) berühren.}“ „\Sp{Durch die 24 Puncte \(m\) in der Curve \(C^{3}\) können Curven achten Grades gehen; ebenso durch die \(24m_{1}\) in \(C_{1}^{3}\).}“

III. Liegt der Pol \(P\) in der Curve \(E^{2}\) (I, \(B\).), so sind die ihm zugehörigen drei Sehnen \(S\) oder \(aa_{1}\), \(bb_{1}\), \(cc_{1}\) so beschaffen, dass etwa die drei Endpuncte \(a\), \(b\), \(c\) in einer Geraden \(J\), und somit auch die drei anderen \(a_{1}\), \(b_{1}\), \(c_{1}\) in einer Geraden \(J_{1}\) liegen, so dass also unter diesen Umständen die innere Polare \(J^{2}\) in die zwei Geraden \(J\) und \(J_{1}\) zerfällt, welche parallel sind und gleich weit vom Pol \(P\) abstehen, und zudem auch projectivisch gleich sind, indem \(ab = a_{1}b_{1}\), \(ac = a_{1}c_{1}\), \(bc = b_{1}c_{1}\) ist. In diesem Falle ist die äussere Polare jedesmal eine Parabel, deren Axe mit den Geraden \(J\) und \(J_{1}\) parallel ist (II, 1.). Von den in \(E^{2}\) liegenden Polen zeichnen sich zunächst folgende durch eigenthümliche Umstände aus. 1) Die schon oben genannten 6 Schnitte \(P_{0}\) der Curven \(C^{3}\) und \(E^{2}\). In jedem derselben wird die Sehne \(cc_{1}\) unendlich klein, und daher fallen die Geraden \(J\) und \(J_{1}\) zugleich mit den Sehnen \(aa_{1}\) und \(bb_{1}\) (oder oben \(S\) und \(S_{1}\)) auf einander, auf die dortige Sehne \(S_{0}\). 2) Ferner giebt es drei solche besondere Pole, die \(X\), \(Y\), \(Z\) heissen mögen, für welche (nicht allein die innere sondern) zugleich auch die äussere Polare \(A^{2}\) (die Parabel) in ein Paar paralleler Geraden \(A\) und \(A_{1}\) zerfällt, welche überdies mit den zugehörigen Geraden \(J\) und \(J_{1}\) parallel sind. Ausser diesen drei Puncten \(X\), \(Y\), \(Z\) giebt es in der ganzen Ebene keinen anderen Pol, dessen äussere Polare \(A^{2}\) in zwei \Sp{parallele} Gerade zerfällt.

\NFolio{S2}{536}Ueber die gesammten Geraden \(J\), \(J_{1}\) hat man folgenden Satz:

„\Sp{Alle Paare Geraden \(J\) und \(J_{1}\), in welche die innere Polare \(J^{2}\) zerfällt, wenn der Pol \(P\) in der Curve \(E^{2}\) liegt, berühren eine Curve sechster Classe, \(J^{6}\), und vierzehnten Grades, welche die 6 Sehnen \(S_{0}\) zu Asymptoten und die Gerade \(G_{\infty}\) zur vierfachen Tangente hat.}“ \Sp{Die Curve \(J^{6}\) berührt jedoch die Gerade \(G_{\infty}\) nicht \emph{in vier}, sondern \emph{in nur zwei} verschiedenen Puncten, aber in jedem \emph{doppelt}, so dass sie sich in jedem derselben \emph{selbst berührt}, und zwar sind diese zwei Puncte zugleich die gemeinschaftlichen Puncte der Curve \(E^{2}\) und der Geraden \(G_{\infty}\), oder die unendlich entfernten Puncte der Asymptoten von \(E^{2}\).} „\Sp{Wird durch den Pol \(P\) mit den zugehörigen Geraden \(J\) und \(J_{1}\) eine dritte Gerade, \(J_{0}\), parallel gezogen, so ist ihr Ort eine Curve dritter Classe \(J_{0}^{3}\) und vierten Grades, welche die Gerade \(G_{\infty}\) zur Doppeltangente hat und sie in den eben genannten zwei Puncten berührt.}“ „\Sp{Daher ist das ganze System der verschiedenen Paare \emph{Geraden} \(J\) und \(J_{1}\) auch so beschaffen, dass jeder Punct \(\mathfrak{P}\) der Ebene im Allgemeinen der Mittelpunct eines Kegelschnittes ist, welcher irgend drei der genannten Paare berührt, und zwar diejenigen drei Paare, welche den durch den Punct \(\mathfrak{P}\) gehenden drei Geraden \(J_{0}\) entsprechen.}“

„\Sp{Die 36 gemeinschaftlichen Tangenten der Curve \(J^{6}\) und der Basis \(C^{3}\) bestehen aus 18 Paar zusammengehörigen Geraden \(J\) und \(J_{1}\).}“

Wenn die Geraden \(J\) und \(J_{1}\) Tangenten der Basis \(C^{3}\) werden, so vereinigen sich von den obigen drei Puncten \(a\), \(b\), \(c\) in \(J\) irgend zwei, etwa \(b\) und \(c\), zu einem Berührungspuncte (\(bc\)) oder \(\alpha\); ebenso die Puncte \(b_{1}\) und \(c_{1}\) in \(J_{1}\) zu einem Berührungspuncte (\(b_{1}c_{1}\)) oder \(\alpha_{1}\); und damit fallen die Sehnen \(bb_{1}\) und \(cc_{1}\) in die Berührungssehne \(\alpha\alpha_{1}\) zusammen, die wir durch \(\mathfrak{S}_{1}\) und ihre Mitte, oder den zugehörigen Pol \(P\), durch \(P_{1}\) bezeichnen wollen. Die begrenzten gleichen Strecken \(a\alpha = a_{1}\alpha_{1}\) von \(J\) und \(J_{1}\) sollen schlechthin \Sp{gleiche parallele Tangenten} heissen, aber da ihre Richtungen, von \(\alpha\) nach \(a\) und von \(\alpha_{1}\) nach \(a_{1}\), gerade entgegengesetzt sind, so sollen sie \Sp{ungleichliegend} genannt werden. Mit Bezug hierauf bedingt der letzte Satz den folgenden:

„\Sp{Eine beliebige Curve dritten Grades, \(C^{3}\), hat im Allgemeinen 18 Paar paralleler gleicher, aber ungleichliegender Tangenten, \(\alpha a\) und \(\alpha_{1}a_{1}\), und die Mitten, \(P_{1}\), der 18 Berührungssehnen \(\mathfrak{S}_{1}\) (\(= \alpha\alpha_{1}\)) liegen in jenem (oben näher) bestimmten Kegelschnitte \(E^{2}\).}“

„\Sp{Von den 36 gemeinschaftlichen Tangenten der Curve \(J^{6}\)} \NFolio{S2}{537}\Sp{und der obigen Curve \(S_{1}^{6}\) (II.) fallen 12 auf die Gerade \(G_{\infty}\), 6 andere sind jene besonderen 6 Sehnen \(S_{0}\) (II, 1.), und die noch übrigen 18 bestehen aus 9 Paar zusammengehöriger Geraden \(J\) und \(J_{1}\).}“ Da die letzteren (als Tangenten der \(S_{1}^{6}\)) zugleich 9 Paar paralleler und projectivisch gleicher Sehnen \(S_{1}\), oder zur Unterscheidung \(S_{1}\) und \(S_{1}^{1}\), sind, so dass \(J = S_{1} = abc\), \(J_{1} = S_{1}^{1} = a_{1}b_{1}c_{1}\) und \(ab = bc = a_{1}b_{1} = b_{1}c_{1}\) ist, wofern \(b\) und \(b_{1}\) die mittleren Puncte, also die Mitten der Sehnen \(S_{1}\) und \(S_{1}^{1}\) sind, so hat man weiter, wenn der zugehörige Pol \(P\) oder die Mitte der Geraden \(bb_{1}\) durch \(P^{1}\) bezeichnet wird, den folgenden Satz:

„\Sp{In der beliebigen Curve \(C^{3}\) giebt es im Ganzen 9 Paar paralleler gleicher Sehnen \(S_{1}\) und \(S_{1}^{1}\), und die 9 Mitten \(P^{1}\) der ihre Mitten \(b\) und \(b_{1}\) verbindenden Geraden \(bb_{1}\) liegen in dem oft genannnten\Sic{197} Kegelschnitte \(E^{2}\).}“

Rücksichtlich der 42 gemeinschaftlichen Puncte der Curven \(J^{6}\) und \(C^{3}\) kann bemerkt werden, dass, wenn etwa \(a\) ein solcher Punct und \(J\) die zugehörige Tangente an \(J^{6}\) ist, und man sich das zugehörige Paar Geraden \(J\) und \(J_{1}\) nebst dessen (in \(E^{2}\) liegenden) Pol \(P\) denkt, \Sp{alsdann die in den Puncten \(P\) und \(a_{1}\) an die respectiven Curven \(E^{2}\) und \(C^{3}\) gelegten Tangenten allemal parallel sind.} Daraus schliesst man den folgenden Satz:

„\Sp{Denkt man sich die gegebene Curve \(C^{3}\) in ihrer Ebene um den Mittelpunct, \(E\), des Kegelschnittes \(E^{2}\) um \(180^{0}\) herumbewegt und bezeichnet sie in der neuen Lage durch \(C_{1}^{3}\), denkt sich ferner einen dem \(E^{2}\) ähnlichen und ähnlich liegenden Kegelschnitt \(E_{1}^{2}\) von doppelt so grossen Dimensionen, dessen Mittelpunct \(E_{1}\) in der Curve \(C_{1}^{3}\) liegt, und bewegt diesen Kegelschnitt \(E_{1}^{2}\) so, dass während sein Mittelpunct \(E_{1}\) die ganze Curve \(C_{1}^{3}\) durchläuft, er stets mit \(E^{2}\) ähnlich liegend ist, oder seine Axen stets sich selbst parallel bleiben, so wird die gegebene Curve \(C^{3}\) im Allgemeinen 42mal von dem auf diese Weise bewegten Kegelschnitte \(E_{1}^{2}\) berührt.}“

IV. In dem Vorstehenden kamen beiläufig solche einzelne Sehnen \(S_{0}\), \(\mathfrak{S}_{0}\) und \(\mathfrak{S}_{1}\) vor, bei welchen die Tangenten in ihren Endpuncten an die Basis \(C^{3}\) parallel waren, und zwar kamen \(6S_{0}\) (II, 1.), \(24\mathfrak{S}_{0}\) (II, 3.) und \(18\mathfrak{S}_{1}\) (III.) in Betracht. Fassen wir diese Eigenschaft für sich auf und bezeichnen jede Sehne, welche überhaupt die Berührungspuncte, \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), irgend zweier parallelen Tangenten, \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\), der Basis \(C^{3}\) verbindet, durch \(\mathfrak{S}\), so ergeben sich folgende Resultate:

„\Sp{Alle Sehnen \(\mathfrak{S}\), welche die Berührungspuncte je zweier parallelen Tangenten der gegebenen Basis \(C^{3}\) verbinden, berühren eine Curve neunter Classe, \(\mathfrak{S}^{9}\), und (höchstens) sechsunddreissigsten \NFolio{S2}{538}Grades.}“ Ferner: „\Sp{Die Curve \(\mathfrak{S}^{9}\) hat 6 dreifache Tangenten, \(\mathfrak{S}_{3}\), welche sich paarweise in den oben genannten, in der Curve \(E^{2}\) liegenden drei Puncten \(X\), \(Y\), \(Z\) (III.) schneiden, und welche nebstdem zu je 3 durch 4 Puncte \(q\), \(r\), \(s\) und \(t\) gehen, so dass sie die 6 Seiten eines vollständigen Vierecks \(rqst\) sind. Dieselbe Curve berührt auch die \(3A_{s}\) der \(C^{3}\), und zwar jede im Mittelpuncte derjenigen Hyperbel, welche die \(C^{3}\) in ihrem Berührungspuncte \(a_{\infty}\) (II, 2.) mit der jedesmaligen \(A_{s}\) fünfpunctig berührt.}“ Wird jede Tangente der \(C^{3}\), welche mit einer ihrer \(3A_{s}\) parallel ist, durch \(\mathfrak{A}_{0}\) und ihr Berührungspunct durch \(\mathfrak{a}_{0}\) bezeichnet, so giebt es im Ganzen \(12\mathfrak{A}_{0}\) und \(12\mathfrak{a}_{0}\). \Sp{Diese 12 Tangenten \(\mathfrak{A}_{0}\) sind zugleich besondere Sehnen \(\mathfrak{S}\) und berühren die Curve \(\mathfrak{S}^{9}\) in den nämlichen Puncten \(\mathfrak{a}_{0}\).} Wird ferner jede Tangente der \(C^{3}\), welche mit einer ihrer \(9\mathfrak{W}\) parallel ist, durch \(\mathfrak{V}\) und ihr Berührungspunct durch \(\mathfrak{v}\) bezeichnet, so giebt es im Ganzen 36 Puncte \(\mathfrak{v}\), und somit auch 36 Sehnen \(\mathfrak{wv} = \mathfrak{S}\), \Sp{welche die besondere Eigenschaft haben, dass sie die Curve \(\mathfrak{S}^{9}\) gerade in den Puncten \(\mathfrak{v}\) berühren}; zudem berühren auch die \(9\mathfrak{W}\) selbst, als specielle Sehnen \(\mathfrak{S}\), die Curve \(\mathfrak{S}^{9}\) in den zugehörigen Puncten \(\mathfrak{w}\). Hieraus und aus Früherem ergeben sich folgende Beziehungen der Curve \(\mathfrak{S}^{9}\) zu den Curven \(C^{3}\) und \(S_{1}^{6}\):

„\Sp{Die Curve \(\mathfrak{S}^{9}\) berührt die Basis \(C^{3}\) in ihren 9 Wendepuncten \(\mathfrak{w}\), sowie in den 12 Puncten \(\mathfrak{a}_{0}\). Die 54 gemeinschaftlichen Tangenten beider Curven bestehen: 1) aus den 9 Wendetangenten \(\mathfrak{W}\) der \(C^{3}\), jede dreifach gezählt, 2) aus den 12 Tangenten \(\mathfrak{A}_{0}\), jede doppelt gezählt, und 3) aus den 3 Asymptoten \(A_{s}\) der \(C^{3}\); was zusammen 54 ausmacht.}“

„\Sp{Die 54 gemeinschaftlichen Tangenten der Curven \(\mathfrak{S}^{9}\) und \(S_{1}^{6}\) bestehen: 1) aus den \(9\mathfrak{W}\) und \(3A_{s}\) der Basis \(C^{3}\), jede doppelt gezählt, 2) aus den obigen \(24\mathfrak{S}_{0}\) (II, 3.), und 3) aus den \(6S_{0}\) (II, 1.); was zusammen 54 beträgt.}“

Von den gemeinschaftlichen Puncten der Curven \(\mathfrak{S}^{9}\) und \(C^{3}\) kennen wir bereits 78, nämlich die \(9\mathfrak{w}\) und \(12\mathfrak{a}_{0}\), doppelt gezählt, und die \(36\mathfrak{v}\). Wofern nun der Grad der Curve \(\mathfrak{S}^{9}\) nicht geringer als 36 ist (was ich jedoch noch nicht genügend bewiesen habe), so fehlen noch 30 Puncte; jeder derselben ist der dritte Schnitt irgend einer Sehne \(\mathfrak{aa}_{1}\) (\(= \mathfrak{S}\)) mit der Basis \(C^{3}\) und zugleich der Berührungspunct dieser Sehne mit der Curve \(\mathfrak{S}^{9}\). Aus der Lage jener 78 Puncte schliesst man, \Sp{dass durch diese 30 Puncte Curven zehnten Grades gehen können.}

„\Sp{Der Berührungspunct, etwa \(\mathfrak{s}\), jeder beliebigen Sehne \(\mathfrak{aa}_{1} = \mathfrak{S}\) mit ihrer Ortscurve \(\mathfrak{S}^{9}\) ist einfach dadurch bestimmt, dass er mit den beiden Krümmungs-Mittelpuncten, etwa \(m\) und \(m_{1}\), der Basis \(C^{3}\) in den Endpuncten \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\) der Sehne} \NFolio{S2}{539}\Sp{in einer Geraden liegt, so dass die Gerade \(mm_{1}\) allemal die Sehne \(\mathfrak{aa}_{1}\) im verlangten Berührungspuncte \(\mathfrak{s}\) schneidet.}“ Daraus schliesst man, unter anderen:

„\Sp{Dass es in einer beliebigen Curve dritten Grades \(C^{3}\) im Allgemeinen 36 Paare paralleler gleicher und gleichliegender Krümmungsradien giebt.}“

Wird die Mitte jeder Sehne \(\mathfrak{aa}_{1} = \mathfrak{S}\) durch \(\mathfrak{M}\) bezeichnet, so folgt weiter:

„\Sp{Der Ort der Mitten \(\mathfrak{M}\) aller Sehnen \(\mathfrak{S}\), welche die Berührungspuncte paralleler Tangenten der gegebenen Basis \(C^{3}\) verbinden, ist eine Curve zwölften Grades, \(\mathfrak{M}^{12}\), und sechsundneunzigster Classe, welche die Basis \(C^{3}\) in ihren 9 Wendepuncten \(\mathfrak{w}\) berührt, in den 6 Puncten \(P_{0}\) schneidet und ihre drei unendlich entfernten Puncte \(a_{\infty}\) zu vierfachen Puncten hat; was zusammen die volle Zahl, gleich 36, gemeinschaftliche Puncte beider Curven ausmacht.}“ Die 3mal 4 Asymptoten der Curve \(\mathfrak{M}^{12}\), welche beziehlich den \(3A_{s}\) der \(C^{3}\) parallel sind, liegen respective in der Mitte zwischen jeder \(A_{s}\) und den mit ihr parallelen 4 Tangenten \(\mathfrak{A}_{0}\).

„\Sp{Die Curve \(\mathfrak{M}^{12}\) schneidet die Curve \(E^{2}\) in den nämlichen 6 Puncten \(P_{0}\) und nebstdem in den 18 Puncten \(P_{1}\) (III.).}“

Wenn man die Mitte \(\mathfrak{M}\) irgend einer Sehne \(\mathfrak{aa}_{1} = \mathfrak{S}\) als Pol \(P\) annimmt, so berührt dessen innere Polare \(J^{2}\) die Basis \(C^{3}\) in den Endpuncten \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\) der Sehne. Für keinen anderen Pol können sich \(J^{2}\) und \(C^{3}\) berühren, d. h. sie können sich nicht bloss in einem Puncte oder nur einmal berühren, sondern sobald sie sich in irgend einem Puncte \(\mathfrak{a}\) einfach berühren, so berühren sie einander nothwendig noch in einem anderen Puncte \(\mathfrak{a}_{1}\), und alsdann sind die zugehörigen Berührungstangenten, \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\), parallel, die Berührungssehne \(\mathfrak{aa}_{1}\) geht durch den jedesmaligen Pol \(P\) und wird durch ihn gehälftet. Also:

„\Sp{Der Ort des Poles, dessen innere Polare \(J^{2}\) die Basis \(C^{3}\) berühren soll, ist die nämliche obige Curve zwöften\Sic{198} Grades \(\mathfrak{M}^{12}\); dabei berühren sich die Curven \(J^{2}\) und \(C^{3}\) zugleich in zwei Puncten und die zugehörigen beiden Berührungstangenten sind stets parallel.}“ Daraus folgt weiter:

„\Sp{Dass es in der gegebenen Basis \(C^{3}\) keine zwei Sehnen \(\mathfrak{S}\) geben kann, welche einander hälften; und daher kann auch die Curve \(\mathfrak{M}^{12}\) ausser jenen drei vierfachen Puncten \(a_{\infty}\) keinen anderen vielfachen Punct haben.}“

\Head{\SecKey{II38-s16}§ 16.}
Die im Vorstehenden (\Go{or-II38-s15}{§ 15}) über die allgemeine Curve dritten Grades aufgestellten Sätze und Eigenschaften erleiden mehr oder weniger erhebliche \NFolio{S2}{540}Modificationen, wenn die Curve von specieller Art ist. Die wesentlichsten besonderen Arten sind etwa folgende:

I. Wenn die Curve \(C^{3}\) einen Doppelpunct hat; wobei auch noch die dreifache Art des Doppelpunctes zu berücksichtigen ist (\Go{or-II38-s11}{§ 11}).

II. Wenn die Curve zwei Doppelpuncte hat oder in einen Kegelschnitt und eine Gerade zerfällt.

III. Wenn die Curve drei Doppelpuncte hat oder in drei Gerade zerfällt.

Wiewohl diese Fälle zu mehreren nicht uninteressanten besonderen Sätzen führen, so muss ich hier doch die nähere Discussion derselben unterlassen.

\Head{\SecKey{II38-s17}§ 17.}
Ist nun ferner die gegebene Basis eine allgemeine Curve vierten Grades, \(C^{4}\), und somit die innere Polare jedes Pols eine Curve dritten Grades, \(J^{3}\), so kann letztere möglicherweise nur entweder in eine Curve zweiten Grades und in eine Gerade oder in drei Gerade zerfallen; und zwar kann dieses Zerfällen\Sic{199} nur dadurch geschehen, dass von den durch den jedesmaligen Pol \(P\) gehenden 6 Sehnen \(S\), oder \(aa_{1}\), \(bb_{1}\), \(cc_{1}\), \(dd_{1}\), \(ee_{1}\) und \(ff_{1}\), irgend zwei auf einander fallen und eine Doppelsehne \(S_{2}\) bilden; denn da alsdann durch die in \(S_{2}\) liegenden zwei Paar Endpuncte, etwa \(a\) und \(a_{1}\), \(b\) und \(b_{1}\), keine \Sp{eigentliche} Curve \(J^{3}\) gehen kann, so muss sie zerfallen, und zwar muss \(S_{2}\) selbst ein Bestandtheil von ihr sein. Der andere Bestandtheil geht dann durch die 8 Endpuncte der noch übrigen 4 Sehnen \(S\) und ist im Allgemeinen irgend ein Kegelschnitt \(J^{2}\), der den Pol \(P\) zum Mittelpunct hat, welcher jedoch in besonderen Fällen auch selbst noch in zwei Gerade zerfallen kann, und zwar auf zwei Arten. Nämlich 1) sobald es sich ereignet, dass von den übrigen 4 Sehnen auch noch ein Paar auf einander fällt, so fällt nothwendigerweise auch noch das dritte Paar auf einander, so dass dann \(J^{3}\) aus drei Doppelsehnen \(S_{2}\) besteht; oder 2) kann sich ereignen, dass von den Endpuncten der übrigen 4 Sehnen \(cc_{1}\), \(dd_{1}\), \(ee_{1}\) und \(ff_{1}\) irgend vier, jedoch von jeder Sehne einer, wie etwa \(c\), \(d\), \(e\) und \(f\), in einer Geraden \(J\) liegen, so liegen nothwendigerweise die vier anderen, \(c_{1}\), \(d_{1}\), \(e_{1}\) und \(f_{1}\), in einer anderen Geraden \(J_{1}\), so dass dann \(J^{3}\) aus drei Geraden \(S_{2}\), \(J\) und \(J_{1}\) besteht, wovon die zwei letzteren parallel sind und gleich weit vom Pol \(P\) abstehen. Demnach kann die innere Polare \(J^{3}\) möglicherweise bestehen:

\(A\). Aus \(J^{2}+S_{2}\), d. h. aus einem Kegelschnitte \(J^{2}\) und einer durch dessen Mittelpunct \(P\) gehenden Geraden oder Doppelsehne \(S_{2}\).

\(B\). \(a\)) Aus \(3S_{2}\), d. h. aus drei durch den Pol \(P\) gehenden Doppelsehnen \(S_{2}\); oder

\(b\)) Aus \(S_{2}+J+J_{1}\), d. h. aus einer durch den Pol \(P\) gehenden Doppelsehne \(S_{2}\) und aus zwei gleich weit von demselben abliegenden parallelen Geraden \(J\) und \(J_{1}\).

\NFolio{S2}{541}Der Fall (\(A\).) kommt am häufigsten vor, wogegen die Fälle unter (\(B\).) nur für einzelne bestimmte Pole eintreten. Nämlich Fall (\(B\), \(a\)): „\Sp{Es giebt im Ganzen nur 9 solche Pole, die \(P_{3}\) heissen sollen, für welche die innere Polare \(J^{3}\) in drei Doppelsehnen \(S_{2}\) zerfällt,}“ \Sp{und zwar sind dieselben zugleich die der Geraden \(\mathrm{G}_{\infty}\Sic{200}\) in Bezug auf die Basis entsprechenden 9 Pole, d. h. sie sind die gemeinschaftlichen Schnittpuncte aller äusseren ersten Polaren \(A^{3}\) in Bezug auf \(C^{4}\), deren Pole in der Geraden \(G_{\infty}\) liegen.} Die besonderen einzelnen Pole, für welche der Fall (\(B\), \(b\)) eintritt, sind schwieriger anzugeben, wie man weiter unten sehen wird.

Ueber den Ort des Poles, dessen innere Polare auf die angegebene Weise in Theile zerfällt, und über den Ort aller dabei vorkommenden Doppelsehnen sowie über andere damit in Beziehung stehende Umstände ergeben sich unter anderen folgende Sätze und Eigenschaften:

„\Sp{Der Ort des Poles \(P\), dessen innere Polare auf die angegebene Art in Theile zerfällt, ist eine Curve zehnten Grades, \(P^{10}\), und sechsunddreissigster Classe, welche die genannten besonderen 9 Pole \(P_{3}\) zu dreifachen Puncten hat, die Basis \(C^{4}\) in ihren 4 unendlich entfernten Puncten \(a_{\infty}\) berührt und somit deren \(4A_{s}\) auch selbst zu Asymptoten hat.}“ Die noch übrigen 32 gemeinschaftlichen Puncte der beiden Curven \(P^{10}\) und \(C^{4}\) sind solche besondere Pole, etwa \(P^{0}\), für welche die zugehörige Doppelsehne \(S_{2}\) in eine Tangente der Basis \(C^{4}\) übergeht, etwa \(S_{2}^{0}\), wobei nämlich das eine Paar Endpuncte, \(b\) und \(b_{1}\), sich zum Berührungspunct \(P^{0}\) vereinigt hat. Also:

„\Sp{Eine beliebige Curve vierten Grades \(C^{4}\) hat im Ganzen 32 solche Tangenten \(S_{2}^{0}\), welche von ihr in zwei vom Berührungspunct \(P^{0}\) gleich weit abstehenden Puncten \(a\) und \(a_{1}\) geschnitten werden.}“\Fn{Dieser Satz stimmt mit demjenigen überein, welchen Herr Professor \Name{Hesse} im 36. Bande S. 161 des \Name{Crelle}'schen Journals zuerst aufgestellt hat; denn beide Sätze gehen durch Projection in einander über; oder beide Sätze sind zugleich in dem folgenden Satze enthalten: \NPar „\Sp{Bestimmt man in jeder Tangente einer gegebenen Curve vierten Grades \(C^{4}\) den ihrem Berührungspuncte in Bezug auf ihre zwei Schnittpuncte mit der Curve zugeordneten vierten harmonischen Punct \(Q\), so ist dessen Ort eine Curve zweiunddreissigsten Grades, \(Q^{32}\), welche die gegebene Curve in ihren 24 Wendepuncten dreipunctig berührt (die Wendetangenten mit ihr gemein hat) und sie in den 56 Berührungspuncten ihrer 28 Doppeltangenten schneidet; was zusammen die volle Zahl gemeinschaftlicher Puncte beider Curven ausmacht, \(24.3+56 = 128\).}“ „\Sp{Die obigen besonderen 32 Tangenten \(S_{2}^{0}\) sind den 32 Asymptoten der} \Sp{Curve \(Q^{32}\) parallel.}“ Bei dieser Gelegenheit erlaube ich mir noch folgende Bemerkung. \NPar Die in der vorhergehenden Abhandlung durch \(Q_{0}^{3(n-2)}\) bezeichnete Kerncurve ist für die Basis \(C^{4}\) ein\Sic{201} bestimmte Curve sechsten Grades, \(Q_{0}^{6}\), welche durch die 24 Wendepuncte der Basis \(C^{4}\) geht. Da nun durch dieselben 128 Puncte, welche die Curve \(Q^{32}\) mit \(C^{4}\) gemein hat, unendlich viele andere Curven zweiunddreissigsten Grades gehen, und da, wenn eine niedrigere Curve \(Q^{x}\), \(x < 32\), durch \(4x\) der genannten 128 Puncte geht, dann ebenso durch die noch übrigen \(128-4x = 4(32-x)\) Puncte unzählige Curven \((32-x)^{\text{ten}}\) Grades, \(Q^{32-x}\), gehen können, so folgt also: „\Sp{Dass durch die 56 Berührungspuncte der 28 Doppeltangenten der Basis \(C^{4}\) unzählige Curven vierzehnten Grades, \(Q^{14}\), gehen können.}“ Denn denkt man sich die Kerncurve \(Q_{0}^{6}\) dreifach (oder nach Rechnungsart: ihre Gleichung in den Cubus erhoben), so ist sie als eine Curve achtzehnten Grades, \(Q_{0}^{18}\), anzusehen, und als solche geht sie durch die \(24.3\) oder \(4.18\) Puncte, welche \(Q^{32}\) und \(C^{4}\) in den 24 Wendepuncten gemein haben, und folglich können durch die 56 Berührungspuncte der 28 Doppeltangenten unzählige Curven \(Q^{14}\) gehen. --- Auf wie mannichfaltige Weise solche Curve \(Q^{14}\) selbst wieder in Theile zerfallen kann, werde ich an einem geeigneteren Orte nachweisen.} „\Sp{Durch die 32 Berührungspuncte \(P^{0}\) können Curven achten Grades gehen.}“

\NFolio{S2}{542}Von den 10 gemeinschaftlichen Puncten der Curve \(P^{10}\) und der Geraden \(G_{\infty}\) kennen wir erst vier, die \(4a_{\infty}\); allein von diesen sowie von den ihnen zugehörigen Asymptoten, \(4A_{s}\), hängen die noch übrigen 6 Puncte sowie die Richtungen ihrer zugehörigen Asymptoten ab. Bezeichnen wir für einen Augenblick die 4 Puncte \(a_{\infty}\) durch \(\alpha\), \(\beta\), \(\gamma\) und \(\delta\) und die 6 unbekannten Puncte durch \(x\) und \(x_{1}\), \(y\) und \(y_{1}\), \(z\) und \(z_{1}\), so ist jedes Paar der letzeren\Sic{202} immer zu den in zwei Paare geordneten ersteren zugleich harmonisch, so dass etwa
\[x\alpha x_{1}\beta \text{ und } x\gamma x_{1}\delta; \quad y\alpha y_{1}\gamma \text{ und } y\beta y_{1}\delta; \quad z\alpha z_{1}\delta \text{ und } z\beta z_{1}\gamma\]
harmonisch sind. Oder zieht man durch einen beliebigen Punct die 4 Geraden \(A\), \(B\), \(C\) und \(D\) den 4 Asymptoten \(A_{s}\) parallel, ordnet dieselben auf die möglichen drei Arten zu zwei Paaren, nämlich \(AB\) und \(CD\), \(AC\) und \(BD\), \(AD\) und \(BC\), und construirt zu diesen andere drei Strahlenpaare \(X\) und \(X_{1}\), \(Y\) und \(Y_{1}\), \(Z\) und \(Z_{1}\) so, dass zugleich
\[XAX_{1}B \text{ und } XCX_{1}D; \quad YAY_{1}C \text{ und } YBY_{1}D; \quad ZAZ_{1}D \text{ und } ZBZ_{1}C\]
harmonisch sind, so sind diese Strahlen \(X\), \(X_{1}\); \(Y\), \(Y_{1}\); \(Z\), \(Z_{1}\) den unbekannten 6 Asymptoten der Curve \(P^{10}\) parallel und somit nach jenen 6 Puncten \(x\), \(x_{1}\); \(y\), \(y_{1}\); \(z\), \(z_{1}\) gerichtet, welche die Curve mit \(G_{\infty}\) gemein hat. \Sp{Von diesen drei Punctepaaren sind immer zwei Paar reell und das dritte imaginär, und dem entsprechend sind auch von den 6 Asymptoten 4 reell und 2 imaginär}, wofern nämlich jene ersten 4 Asymptoten \(A_{s}\) reell sind.

\Sp{Die Curve \(P^{10}\) geht ferner insbesondere auch durch die Mitten der 28 Doppeltangenten der Basis \(C^{4}\).}

Was nun weiter die Doppelsehnen, \(S_{2}\), betrifft, so ist zwar die Curve \(P^{10}\) der Ort ihrer Mitten, \(P\), aber die Sehnen selbst umhüllen eine andere Curve, nämlich:

\NFolio{S2}{543}„\Sp{Der Ort aller Doppelsehnen \(S_{2}\), welche Bestandtheile der zerfallenden inneren Polaren \(J^{3}\), oder welche in der gegebenen Basis überhaupt möglich sind, ist eine Curve neunter Classe, \(S_{2}^{9}\), und vierunddreissigsten Grades, welche die Basis in ihren im Unendlichen liegenden 4 Puncten \(a_{\infty}\) vierpunctig berührt, somit deren \(4A_{s}\) ebenfalls zu Asymptoten hat, aber jede derselben noch in einem bestimmten anderen Puncte berührt, also dieselben zu Doppeltangenten hat; ferner berührt die Curve auch noch die 28 Doppeltangenten der Basis und hat die Gerade \(G_{\infty}\) zur sechsfachen Tangente, und zwar berührt sie diese in den nämlichen, vorhin näher bestimmten 6 Puncten \(x\) und \(x_{1}\), \(y\) und \(y_{1}\), \(z\) und \(z_{1}\).}“ Nämlich denkt man sich den Pol \(P\) in einem dieser 6 Puncte, etwa in \(x\), so fällt die ihm zugehörige Doppelsehne \(S_{2}\) auf die Gerade \(G_{\infty}\) und berührt die Curve im conjugirten Puncte \(x_{1}\), und auch umgekehrt; und ebenso verhält es sich mit den beiden anderen Punctepaaren. Diese Berührungen sind mit den respectiven Puncten gleichzeitig reell oder imaginär.

Da die Basis \(C^{4}\) im Allgemeinen von der zwölften Classe ist, so hat sie mit der Curve \(S_{2}^{9}\) im Ganzen \(12.9 = 108\) Tangenten gemein, und diese bestehen: 1) in den obigen 32 Tangenten \(S_{2}^{0}\); 2) in den 28 Doppeltangenten der Basis, jede doppelt gezählt; und 3) in den \(4A_{s}\), jede fünffach gezählt; was zusammen richtig \(32+28.2+4.5 = 108\) ausmacht.

Von den gemeinschaftlichen Puncten der Curve \(S_{2}^{9}\) und der Geraden \(G_{\infty}\) kennen wir bereits 16, nämlich die 6 Berührungspuncte \(x\), \(x_{1}\), \(y\), \(y_{1}\), \(z\) und \(z_{1}\), jeder doppelt gezählt, und die 4 Puncte \(a_{\infty}\). Da die Curve vom vierunddreissigsten Grad ist, so fehlen also noch 18 Puncte, welche durch folgende Betrachtung näher bestimmt werden, aus der zugleich noch einige andere Eigenschaften hervorgehen.

Durch jeden gegebenen Punct gehen im Allgemeinen 9 Doppelsehnen \(S_{2}\). Liegt der Punct in der Basis \(C^{4}\) selbst, er heisse \(a\), so ist er ein Endpunct von jeder der \(9S_{2}\), \Sp{und alsdann liegen die ihm zugehörigen anderen 9 Endpuncte \(a_{1}\) in einer Curve dritten Grades, \(a_{1}^{3}\), welche die Basis im Puncte \(a\) dreipunctig berührt; und ebenso liegen die Mitten \(P\) der \(9S_{2}\) in einer anderen Curve dritten Grades, \(P^{3}\), welche die Basis im Puncte \(a\) zweipunctig berührt.} Ist insbesondere der Punct \(a\) ein Wendepunkt der Basis, so \Sp{ist er dasselbe auch von jeder der beiden Curven \(a_{1}^{3}\) und \(P^{3}\).} Und ist \(a\) einer der obigen 32 Schnittpuncte \(P^{0}\) der Curven \(P^{10}\) und \(C^{4}\), \Sp{so wird die Basis in ihm von der Curve \(a_{1}^{3}\) vierpunctig und von der Curve \(P^{3}\) dreipunctig berührt, so dass diese beiden Curven einander daselbst auch dreipunctig berühren.}

Wiewohl durch jeden Punct 9 Doppelsehnen gehen, so sind dieselben \NFolio{S2}{544}doch nur zu 3 und 3 parallel, so dass es nach jeder gegebenen Richtung nur je \(3S_{2}\) giebt, oder mit anderen Worten: durch jeden Pnnct\Sic{203} \(Q\) in der Geraden \(G_{\infty}\) gehen nur 3 (nicht selbst im Unendlichen liegende) Doppelsehnen \(S_{2}\), indem die 6 übrigen auf die Gerade \(G_{\infty}\) selbst fallen. Die Mitten, \(P\), je dreier parallelen Doppelsehnen liegen nothwendigerweise in einem Durchmesser, \(D\), der Basis \(C^{4}\) (\Go{or-II38-s15}{§ 15}, I.) oder, was dasselbe ist, in der dritten äusseren Polare, \(D\), des Punctes \(Q\) in Bezug auf die Basis, und die drei Sehnen \(S_{2}\) haben die dem Durchmesser \(D\) \Sp{conjugirte Richtung}. Man denke sich ferner von demselben Puncte \(Q\) die erste äussere Polare \(A^{3}\) in Bezug auf die Basis, so geht dieselbe, wie schon bemerkt, durch jene 9 Pole \(P_{3}\), welche dreifache Puncte der Curve \(P^{10}\) sind, und daher kann sie die letzteren ausserdem nur noch in irgend drei Puncten \(P\) schneiden, welche (vermöge der Lage der \(9P_{3}\)) nothwendig zugleich in irgend einer Geraden liegen müssen. Diese Gerade ist aber gerade der genannte Durchmesser \(D\) und die drei Schnittpuncte \(P\) sind gerade die Mitten jener nach \(Q\) gerichteten \(3S_{2}\). Also:

„\Sp{Denkt man sich von irgend einem Puncte \(Q\) in der Geraden \(G_{\infty}\) die erste und dritte äussere Polare in Bezug auf die Basis \(C^{4}\), \(A^{3}\) und \(D\), so schneiden sich dieselben in denjenigen 3 Polen \(P\), deren zugehörige 3 Doppelsehnen \(S_{2}\) nach dem nämlichen Puncte \(Q\) gerichtet sind, oder welche die dem Durchmesser \(D\) conjugirte Richtung haben.}“ Und: „\Sp{Bewegt sich der Punct \(Q\) längs der Geraden \(G_{\infty}\), so ist der Ort der 3 Schnitte \(P\) seiner ersten und dritten äusseren Polare die nämliche Curve zehnten Grades \(P^{10}\), welche alle Pole enthält, deren innere Polaren \(J^{3}\) zerfallen.}“ Alle bei dieser Bewegung vorkommenden Polaren \(A^{3}\) bilden einen Curvenbüschel, \(B(A^{3})\), mit den 9 Grundpuncten \(P_{3}\).

Nun kann sich ereignen, dass von den genannten Polaren \(A^{3}\) irgend eine die Curve \(P^{10}\) berührt, wobei von den 3 Schnittpuncten \(P\) zwei sich zu einem Berührungspuncte, etwa \(\mathfrak{P}_{0}\), von \(P^{10}\), \(A^{3}\) und \(D\) vereinigen, und wobei also auch die zugehörigen beiden Doppelsehnen \(S_{2}\) in eine, etwa \(\mathfrak{S}_{2}^{0}\), zusammenfallen; alsdann berührt diese Sehne \(\mathfrak{S}_{2}^{0}\) die Curve \(S_{2}^{9}\) im entsprechenden Puncte \(Q\) oder für diesen Fall \(Q_{0}\) und ist somit eine Asymptote derselben, sowie \(Q_{0}\) einer ihrer, oben verlangten, gemeinschaftlichen Puncte mit der Geraden \(G_{\infty}\) ist. Da nun eine Curve \(P^{p}\) von den Curven eines Büschels \(B(Q^{q})\) in \(p(p+2q-3)\) Puncten berührt werden kann (vgl. die vorhergehende Abhandlung), so müsste danach die Curve \(P^{10}\) von dem Büschel Polaren \(B(A^{3})\) in \(10(10+2.3-3) = 130\) Puncten \(\mathfrak{P}_{0}\) berührt werden. Allein von diesen 130 Puncten werden 108 durch jene gemeinschaftlichen 9 Puncte \(P_{3}\) absorbirt, so dass nur noch 22 frei bleiben, unter welchen sich jedoch noch jene bereits bekannten 4 Puncte \NFolio{S2}{545}\(a_{\infty}\) befinden, so dass es also nur 18 zulässige Berührungspuncte \(\mathfrak{P}_{0}\) giebt: und diesen 18 Puncten \(\mathfrak{P}_{0}\) entsprechen somit auf der Geraden \(G_{\infty}\) die verlangten 18 Puncte \(Q_{0}\), sowie die zugehörigen 18 Asymptoten \(\mathfrak{S}_{2}^{0}\) der Curve \(S_{2}^{9}\). Das heisst: \Sp{Die oben noch fehlenden 18 gemeinschaftlichen Puncte \(Q_{0}\) der Curve \(S_{2}^{9}\) und der Geraden \(G_{\infty}\) haben die Eigenschaft, oder sind dadurch bestimmt, dass die erste und dritte Polare eines jeden derselben in Bezug auf die Basis sich in irgend einem Puncte \(\mathfrak{P}_{0}\) berühren, und dass die jenem Puncte zugehörige Asymptote \(\mathfrak{S}_{2}^{0}\) zugleich durch den letzteren Punct geht.} Dieselbe Eigenschaft besitzen übrigens auch jene 4 Puncte \(a_{\infty}\), jedoch mit dem Unterschiede, dass jeder \(Q_{0}\) und \(\mathfrak{P}_{0}\) zugleich ist, d. h. dass die erste und dritte Polare eines jeden sich mit der Curve \(P^{10}\) in ihm selbst berühren, und zwar ist seine dritte Polare die zugehörige Asymptote \(A_{s}\) der Basis, so dass also die 4 Asymptoten der Basis zugleich specielle Durchmesser derselben sind. Die 18 Asymptoten \(\mathfrak{S}_{2}^{0}\) haben als Doppelsehnen die besondere Eigenschaft, \Sp{dass die in ihren Endpuncten \(a\) und \(a_{1}\), \(b\) und \(b_{1}\) an die Basis \(C^{4}\) gelegten Tangenten-Paare \(A\) und \(A_{1}\), \(B\) und \(B_{1}\) sich auf dem zugehörigen Durchmesser \(D\) schneiden, so dass dieser Durchmesser eine Diagonale des vollständigen Vierseits \(AA_{1}BB_{1}\) ist, von dem die beiden anderen Diagonalen mit \(\mathfrak{S}_{2}^{0}\) parallel sind.}

Jeder Durchmesser \(D\) schneidet die Curve \(P^{10}\) ausser jenen 3 Puncten \(P\), die zugleich in der entsprechenden Polare \(A^{3}\) liegen, in noch 7 anderen Puncten \(P\); aber jene unterscheiden sich von diesen wesentlich dadurch, dass die ihnen zugehörigen Doppelsehnen \(S_{2}\) die dem Durchmesser conjugirte Richtung haben, wogegen die zu den 7 anderen gehörigen Doppelsehnen zu je einem anderen Durchmesser conjugirt sind. Also: „\Sp{Von den je 10 Polen \(P\), welche in irgend einem Durchmesser \(D\) liegen, gehören ihm 3 in der Art eigenthümlich an, dass die ihnen zugehörigen Doppelsehnen die dem Durchmesser conjugirte Richtung haben oder nach seinem in \(G_{\infty}\) liegenden Pol \(Q\) gerichtet sind.}“

Ueber die Durchmesser insgesammt hat man folgenden Satz:

„\Sp{Alle Durchmesser, \(D\), der gegebenen Basis \(C^{4}\) umhüllen eine bestimmte Curve dritter Classe, \(D^{3}\), und vierten Grades, welche drei Rückkehrpuncte, \(\mathfrak{r}\), und eine Doppeltangente, \(D_{2}\), hat; und namentlich berührt diese Curve jede der 4 Asymptoten \(A_{s}\) der Basis (als specielle Durchmesser) in demjenigen Puncte, welcher der Schwerpunct von ihren 3 Schnittpuncten mit den 3 anderen Asymptoten ist.}“ \Sp{Die Curve \(D^{3}\) heisst auch die dritte Polare der Geraden \(G_{\infty}\) in Bezug auf die Basis \(C^{4}\) (vgl. die vorhergehende Abhandlung).}

\NFolio{S2}{546}Danach gehen also durch jeden beliebigen Punct \(R\) in der Ebene im Allgemeinen je drei Durchmesser der \(C^{4}\); somit auch durch jeden Punct \(Q\) in \(G_{\infty}\) drei parallele Durchmesser, etwa \(D_{q}\), und zwar haben diese die conjugirte Richtung desjenigen Durchmessers \(D\), welcher dem Puncte \(Q\) entspricht (dessen dritte Polare ist); aber die den drei Durchmessern \(D_{q}\) conjugirten Richtungen sind unter sich, sowie auch im Allgemeinen von der Richtung des Durchmessers \(D\) verschieden. Nämlich:

„\Sp{Die Basis \(C^{4}\) hat im Ganzen nur drei Paar conjugirte Durchmesser, d. h. solche Durchmesser, wovon jeder die conjugirte Richtung des anderen hat, und zwar sind dieselben beziehlich nach den obigen Punctepaaren \(x\) und \(x_{1}\), \(y\) und \(y_{1}\), \(z\) und \(z_{1}\) in der Geraden \(G_{\infty}\) gerichtet und somit den dort construirten Strahlen-Paaren \(X\) und \(X_{1}\), \(Y\) und \(Y_{1}\), \(Z\) und \(Z_{1}\) parallel.}“ Denkt man sich den Punct \(Q\) in einem der 6 Puncte, etwa in \(x\), so geht der ihm entsprechende Durchmesser \(D\) durch den conjugirten Punct \(x_{1}\), und auch umgekehrt; und zwar ist dabei \(x_{1}\) zugleich einer der drei Puncte \(P\), die dem Durchmesser \(D\) eigenthümlich zugehören, oder in denen er von der entsprechenden Polare \(A^{3}\) geschnitten wird.

\Sp{Die 4 Asymptoten \(A_{s}\) sind diejenigen besonderen Durchmesser, welchen ihre eigene Richtung conjugirt ist.}

\Sp{Die Doppeltangente \(D_{2}\) der Curve \(D^{3}\) ist gewissermaassen ein doppelter Durchmesser, d. h. ein solcher, welchem zwei verschiedene Richtungen conjugirt sind, so dass ihm auch zwei verschiedene Pole auf der Geraden \(G_{\infty}\) entsprechen, etwa \(Q_{2}\) und \(Q_{2}^{1}\), welche nach den beiden Richtungen hin liegen; ebenso müssen ihm zweimal 3 Pole \(P\) eigenthümlich angehören, und die zu denselben gehörigen Doppelsehnen \(S_{2}\) müssen zu 3 und 3 die conjugirten Richtungen haben, also parallel oder nach den Puncten \(Q_{2}\) und \(Q_{2}^{1}\) gerichtet sein.}

\Sp{Die conjugirten Richtungen der drei Durchmesser, welche durch irgend einen gegebenen Punct \(R\) gehen, sind allemal durch die Asymptoten der beiden ersten Polaren \(A^{3}\) und \(J^{3}\) des nämlichen Punctes bestimmt, und auch umgekehrt.}

Jeder (in \(P^{10}\) liegende) Pol \(P\) gehört im Allgemeinen \Sp{nur einem} der durch ihn gehenden drei Durchmesser eigenthümlich an, nämlich demjenigen, welchem die zugehörige Doppelsehne \(S_{2}\) conjugirt ist. Nur von jenen besonderen 9 Polen \(P_{3}\) gehört jeder allen drei Durchmessern zugleich an, indem ihm auch drei Doppelsehnen zugehören, welche den Durchmessern beziehlich conjugirt sind.

„\Sp{Die durch jeden der 9 Pole \(P_{3}\) gehenden drei Durchmesser berühren die durch denselben gehenden drei Zweige der Curve \(P^{10}\) daselbst.}“

\NFolio{S2}{547}Ist der Pol \(P_{x}(= P)\) insbesondere einer der 40 gemeinschaftlichen Puncte der Curven \(P^{10}\) und \(D^{3}\), so fallen von den durch ihn gehenden drei Durchmessern zwei zusammen, nämlich auf die Tangente der Curve \(D^{3}\) im Pol \(P_{x}\), welche \(D_{t}\) heissen soll; der andere Durchmesser berührt die \(D^{3}\) in irgend einem anderen Puncte, etwa \(R_{0}\), und heisse \(D_{r}\). Nun sind hierbei zwei Fälle möglich, nämlich entweder gehört der Pol \(P_{x}\)

1) dem Durchmesser \(D_{t}\), oder

2) dem Durchmesser \(D_{r}\) eigenthümlich an;

\noindent und davon hängen sodann weiter folgende interessante Umstände ab:

I. „\Sp{Gehört der Pol \(P_{x}\) zum Durchmesser \(D_{t}\), so besteht seine innere Polare \(J^{3}\) aus \(J^{2}+S_{2}\), und zwar ist die Doppelsehne \(S_{2}\) zugleich eine Asymptote des Kegelschnittes \(J^{2}\);}“ und

II. „\Sp{Gehört der Pol \(P_{x}\) zum Durchmesser \(D_{r}\), so besteht seine innere Polare aus \(S_{2}+J+J_{1}\), wobei die Geraden \(J\) und \(J_{1}\) parallel sind und gleich weit vom Pol abstehen.}“

Hierbei entsteht die Frage:

„\Sp{Wieviele von den 40 Polen \(P_{x}\) gehören zu Durchmessern \(D_{t}\), und wieviele gehören zu Durchmessern \(D_{r}\)? oder wieviele in \(J^{2}+S_{2}\) zerfallende innere Polaren giebt es, bei welchen \(S_{2}\) Asymptote von \(J^{2}\) ist, und wieviele giebt es, welche in drei Geraden \(S_{2}+J+J_{1}\) zerfallen?}“

Diese Frage weiss ich vor der Hand noch nicht sicher zu beantworten und überlasse sie daher dem geneigten Leser.

Ueber die Curve \(D^{3}\) will ich noch Folgendes bemerken:

„\Sp{Die Curve \(D^{3}\) ist der Ort desjenigen Poles \(R_{0}\), dessen äussere Polare \(A^{3}\) die Gerade \(G_{\infty}\) berührt; und die dritte Polare des Berührungspunctes, \(Q\), ist gerade derjenige Durchmesser \(D\), welcher die Curve \(D^{3}\) in jenem Pole \(R_{0}\) berührt.}“ Da nun die innere Polare \(J^{3}\) desselben Poles \(R_{0}\) mit der Geraden \(G_{\infty}\) allemal die nämlichen drei Puncte gemein hat, wie die äussere \(A^{3}\) (\Go{or-II38-s13}{§ 13}, II.), so muss auch sie die Gerade \(G_{\infty}\) in \(Q\) berühren; allein nach dem Früheren (\Go{or-II38-s11}{§ 11}) ist diese Berührung nur dadurch möglich, dass \(Q\) ein Doppelpunct der Curve \(J^{3}\) ist. Daher kann man auch sagen:

„\Sp{Der Ort desjenigen Poles \(R_{0}\), dessen innere Polare \(J^{3}\) nur einen einzigen Doppelpunct \(Q\) (oder insbesondere auch drei Doppelpuncte) hat,}\Fn{Soll die Polare \(J^{3}\) zwei (und auch drei) Doppelpuncte haben, so muss sie aus \(J^{2}+S_{2}\) bestehen, somit der Ort ihres Poles die Curve \(P^{10}\) sein, und dann sind die Doppelpuncte die gegenseitigen Schnitte von \(J^{2}\) und \(S_{2}\), etwa \(\mathfrak{Q}\) und \(\mathfrak{Q}_{1}\). Dabei kann man fragen: „\Sp{In welcher Curve, \(\mathfrak{Q}^{n}\), liegen alle diese Doppelpuncte? Ist der Grad-Exponent, \(n\), etwa gleich der Zahl derjenigen Pole \(P_{x}\), welche zu Durchmessern \(D_{t}\) gehören? und sind die diesen Polen zugehörigen} \Sp{Doppelsehnen \(S_{2}\) zugleich Asymptoten der Curve \(\mathfrak{Q}^{n}\)?}“ Diese unbekannte Curve \(\mathfrak{Q}^{n}\) hat übrigens die 9 Pole \(P_{3}\) gleichfalls zu dreifachen Puncten, wie die Curve \(P^{10}\). Der Ort der Doppelpuncte aller inneren Polaren \(J^{3}\) insgesammt besteht also aus \(\mathfrak{Q}^{n}+G_{\infty}\).} \Sp{ist die Curve \(D^{3}\), und der Ort des Doppelpunctes \NFolio{S2}{548}ist die Gerade \(G_{\infty}\).}“ Bei denjenigen Polen \(P_{x}(= R_{0})\), deren innere Polaren aus \(S_{2}+J+J_{1}\) bestehen und somit drei Doppelpuncte haben, liegt nur einer der letzteren (der Schnitt von \(J\) und \(J_{1}\)) auf der Geraden \(G_{\infty}\); und bei denjenigen \(P_{x}\), deren innere Polaren aus \(J^{2}+S_{2}\) bestehen, fallen die zwei Doppelpuncte in einen zusammen, der als ein Rückkehrpunct anzusehen ist und in \(G_{\infty}\) liegt.

„\Sp{Liegt der Pol \(R_{0}\) insbesondere in einem der drei Rückkehrpuncte \(\mathfrak{r}\) der Curve \(D^{3}\), so ist der ihm entsprechende Punct \(Q\) zugleich ein Wendepunct seiner Polare \(A^{3}\) und ein Rückkehrpunct seiner Polare \(J^{3}\), und zwar ist die Gerade \(G_{\infty}\) beziehlich die zugehörige Wende- und Rückkehrtangente.}“

Liegt ein Pol \(R\) in dem Doppeldurchmesser (Doppeltangente der \(D^{3}\)) \(D_{2}\), so gehen seine beiden Polaren \(A^{3}\) und \(J^{3}\) durch die dem \(D_{2}\) entsprechenden beiden Puncte \(Q_{2}\) und \(Q_{2}^{1}\) auf \(G_{\infty}\); und bewegt sich \(R\) längs \(D_{2}\), so bleiben also zwei Paar Asymptoten der Polaren \(A^{3}\) und \(J^{3}\) sich selbst parallel, nämlich stets nach jenen Puncten \(Q_{2}\) und \(Q_{2}^{1}\) gerichtet.

\Head{\SecKey{II38-s18}§ 18.}
Hat die Basis \(C^{4}\) specielle Form, hat sie z. B. Doppel- oder Rückkehrpuncte, oder besteht sie aus Theilen, nämlich aus
\[\text{1) } C^{3}+C^{1}; \quad \text{2) } C^{2}+C_{1}^{2}; \quad \text{3) } C^{2}+2C^{1}; \quad \text{4) } 4C^{1},\]
so werden die vorigen Sätze und Eigenschaften (\Go{or-II38-s17}{§ 17}) auf entsprechende Weise verändert, sowie auch neue Sätze herbeigeführt. Eine umständliche Erörterung aller dieser Fälle würde hier zu weit führen; daher begnüge ich mich, nur Einiges kurz anzudeuten.

I. Besteht die Basis aus \(C^{2}+C_{1}^{2}\), d. h. aus irgend zwei gegebenen Curven zweiten Grades, so hat sie 4 Doppelpuncte, nämlich die gegenseitigen Schnittpuncte \(q\), \(r\), \(s\), \(t\) von \(C^{2}+C_{1}^{2}\), und es tritt zunächst die Hauptänderung ein:

„\Sp{Dass dabei die Curve \(P^{10}\) in zwei Theile \(P^{8}+P^{2}\) und ebenso die Curve \(S_{2}^{9}\) in zwei Theile \(S_{2}^{6}+S_{2}^{3}\) zerfällt.}“

Es kann nämlich dabei die Doppelsehne \(S_{2}\) von zweierlei Art sein. Sind \(a\), \(b\) ihre Schnittpuncte mit \(C^{2}\) und \(a_{1}\), \(b_{1}\) ihre Schnitte mit \(C_{1}^{2}\), so können entweder

\(A\). Die Sehnen \(ab\) und \(a_{1}b_{1}\) dieselbe Mitte \(P\) haben, wobei dann die Wechselsehnen paarweise gleich sind, \(aa_{1} = bb_{1}\), \(ab_{1} = ba_{1}\); oder

\NFolio{S2}{549}\(B\). Die Sehnen \(ab\) und \(a_{1}b_{1}\) sind gleich, und ein Paar Wechselsehnen, \(aa_{1}\) und \(bb_{1}\) oder \(ab_{1}\) und \(ba_{1}\), hat dieselbe Mitte \(P\) und das andere Paar ist gleich.

Gemäss diesen zwei Arten Doppelsehnen zerfallen die beiden Ortscurven in die genannten Theile, welche, wie folgt, gewissermaassen selbständig auftreten.

1. „\Sp{Im Falle (\(A\).) ist der Ort des Poles \(P\) ein bestimmter Kegelschnitt \(P^{2}\), und der Ort der Doppelsehne \(S_{2}\) ist eine bestimmte Curve dritter Classe \(S_{2}^{3}\) und vierten Grades, welche die Gerade \(G_{\infty}\) zur Doppeltangente (und drei Rückkehrpuncte \(\mathfrak{r}\)) hat.}“ Oder anders ausgesprochen: „\Sp{Der Ort der Transversale \(S_{2}\), welche in den zwei gegebenen Kegelschnitten \(C^{2}\), \(C_{1}^{2}\) solche Sehnen \(ab\), \(a_{1}b_{1}\) bildet, welche die nämliche Mitte \(P\) haben, ist eine Curve dritter Classe \(S_{2}^{3}\) und vierten Grades, und der Ort der Mitte \(P\) ist eine Curve zweiten Grades \(P^{2}\).}“ Zieht man in den gegebenen Kegelschnitten \(C^{2}\) und \(C_{1}^{2}\) irgend zwei parallele Durchmesser, etwa \(\alpha\) und \(\alpha_{1}\), und ferner die ihnen conjugirten Durchmesser \(\beta\) und \(\beta_{1}\): \Sp{so treffen sich die letzteren allemal in irgend einem der Pole \(P\), und die durch diesen mit den Durchmessern \(\alpha\) und \(\alpha_{1}\) parallel gezogene Gerade ist die ihm zugehörige Doppelsehne \(S_{2}\).} Tritt der besondere Fall ein, dass die Durchmesser \(\beta\) und \(\beta_{1}\) auch parallel werden, \Sp{so sind alsdann \(\alpha\), \(\alpha_{1}\) der einen und \(\beta\), \(\beta_{1}\) der anderen Asymptote der Curve \(P^{2}\) parallel.} Zieht man durch einen beliebigen Punct drei Paar Gerade \(A\) und \(B\), \(A_{1}\) und \(B_{1}\), \(X\) und \(X_{1}\) beziehlich den Asymptoten der drei Kegelschnitte \(C^{2}\), \(C_{1}^{2}\), \(P^{2}\) parallel, so sind
\[AXBX_{1} \text{ und } A_{1}XB_{1}X_{1}\]
zugleich harmonisch; und wenn \(\alpha\) und \(\beta\), \(\alpha_{1}\) und \(\beta_{1}\), \(x\) und \(x_{1}\) die im Unendlichen liegenden Puncte derselben Kegelschnitte sind, so sind \(\alpha x\beta x_{1}\) sowohl als \(\alpha_{1}x\beta_{1}x_{1}\) harmonisch. --- \Sp{Die Curve \(P^{2}\) schneidet jede der beiden gegebenen, etwa \(C^{2}\), in denjenigen 4 Puncten \(P^{0}\), bei welchen die zugehörige Tangente \(S_{2}^{0}\) (an \(C^{2}\)) von der anderen gegebenen Curve \(C_{1}^{2}\) in gleichen Abständen vom Puncte \(P^{0}\) begrenzt wird, so dass \(a_{1}P^{0} = b_{1}P^{0}\) ist. Ferner geht die Curve \(P^{2}\) durch die Mittelpuncte der gegebenen Curven \(C^{2}\) und \(C_{1}^{2}\), sowie durch die Mitten der 6 Seiten des vollständigen Vierecks \(qrst\) und durch die drei Schnittpuncte, etwa \(\mathfrak{a}\), \(\mathfrak{b}\) und \(\mathfrak{c}\), der drei Paar Gegenseiten desselben; demzufolge hat die Curve \(P^{2}\) die drei Geraden, welche die Mitten der Gegenseiten verbinden, zu Durchmessern und deren gemeinsamen Schnittpunct zum Mittelpunct, so dass also ihr Mittelpunct im Schwerpunct der 4 Puncte \(q\), \(r\), \(s\), \(t\) liegt.} --- Die Curve \(S_{2}^{3}\) berührt die Gerade \(G_{\infty}\) in den nämlichen beiden Puncten \(x\) und \(x_{1}\), in welchen letztere von der \NFolio{S2}{550}Curve \(P^{2}\) geschnitten wird; ferner berührt sie insbesondere die zwei Paar Asymptoten der gegebenen Curven \(C^{2}\) und \(C_{1}^{2}\) und auch jene zweimal 4 Tangenten \(S_{2}^{0}\) derselben, sowie ferner die 6 Seiten des vollständigen Vierecks \(qrst\) und die durch die Ecken des Dreiecks \(\mathfrak{abc}\) den Gegenseiten desselben parallel gezogenen drei Geraden.

Die angegebenen Eigenschaften haben noch eine weitere Ausdehnung. Denkt man sich den durch \(C^{2}\) und \(C_{1}^{2}\) bestimmten Kegelschnitt-Büschel, \(B(C^{2})\), mit den 4 Grundpuncten \(q\), \(r\), \(s\) und \(t\), d. h. alle Kegelschnitte, welche mit den beiden gegebenen die nämlichen vier (reellen oder imaginären) Puncte \(q\), \(r\), \(s\), \(t\) gemein haben; so kann man sagen: „\Sp{Die Curve \(P^{2}\) sei zugleich der Ort der Mittelpuncte aller dieser Kegelschnitte \(B(C^{2})\), so dass jeder Pol \(P\) allemal zugleich der Mittelpunct irgend eines derselben ist, und auch umgekehrt.}“ Und: „\Sp{Die Curve \(S_{2}^{3}\) sei zugleich der Ort der Asymptoten aller dieser Kegelschnitte \(B(C^{2})\), so dass jede Doppelsehne \(S_{2}\) zugleich eine Asymptote irgend eines derselben ist, und auch umgekehrt.}“ Und zwar ist dabei der jedesmalige Pol \(P\) nicht allein die Mitte der Sehnen \(ab\), \(a_{1}b_{1}\) der beiden gegebenen Kegelschnitte \(C^{2}\) und \(C_{1}^{2}\), \Sp{sondern er ist die gemeinsame Mitte aller Sehnen, welche die zugehörige \(S_{2}\) mit sämmtlichen Kegelschnitten \(B(C^{2})\) bildet, und welche in stetiger Folge alle Grössen, von 0 bis \(\infty\), enthalten.} Nämlich unter den Kegelschnitten giebt es jedesmal einen, etwa \(C_{2}^{2}\), welcher die \(S_{2}\) in \(P\) berührt, dessen Sehne \(a_{2}b_{2}\) somit gleich 0 ist; ferner einen anderen, etwa \(C_{n}^{2}\), welcher \(S_{2}\) zur Asymptote hat, dessen Sehne somit gleich \(\infty\) wird; und dazwischen liegen alle anderen (reellen) Sehnen. Der Mittelpunct des letzteren Kegelschnittes \(C_{n}^{2}\) ist derjenige Pol \(P_{n}(= P)\), in welchem \(S_{2}\) die Curve \(P^{2}\) zum zweiten Mal schneidet. Werden in allen Kegelschnitten, \(B(C^{2})\), nach irgend einer Richtung parallele Durchmesser \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) gezogen, so treffen sich die ihnen conjugirten Durchmesser \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) sämmtlich in irgend einem Pol \(P\), und auch umgekehrt. Bei demjenigen Kegelschnitte, etwa \(C_{m}^{2}\), welcher den jedesmaligen Pol \(P\) zum Mittelpunct hat, fällt der Durchmesser \(\alpha_{m}\) auf \(S_{2}\) und dessen conjugirter \(\beta_{m}\) auf die Tangente der Curve \(P^{2}\) im Pol \(P\). Also: „\Sp{Diejenigen Durchmesser \(\alpha_{m}\) in allen Kegelschnitten \(B(C^{2})\), deren conjugirte \(\beta_{m}\) die Curve \(P^{2}\) berühren, sind zugleich die gesammten Asymptoten derselben Kegelschnitte und umhüllen die Curve \(S_{2}^{3}\);}“ und ebenso: „\Sp{Die Tangenten (\(S_{2}^{0}\)) aller Kegelschnitte \(B(C^{2})\) in denjenigen Puncten, in welchen sie von ihrer Mittelpuncts-Curve \(P^{2}\) geschnitten werden, sind die nämlichen Asymptoten und umhüllen dieselbe Curve.}“ --- \Sp{Unter \(B(C^{2})\) befinden sich im Allgemeinen zwei Parabeln; dieselben berühren die Curve \(S_{2}^{3}\) in den vorgenannten Puncten \(x\) und \(x_{1}\), und ihre Axen sind den} \NFolio{S2}{551}\Sp{Asymptoten der Curve \(P^{2}\) parallel. --- Die Asymptoten jedes Kegelschnittes des \(B(C^{2})\) sind irgend einem Paar conjugirter Durchmesser der Curve \(P^{2}\) parallel, und auch umgekehrt.} U. s. w.

Da die drei Paar Gegenseiten des Vierecks \(qrst\) als specielle Kegelschnitte mit zum \(B(C^{2})\) gehören, so finden die angegebenen Eigenschaften mit einiger Modification auch für dieselben allein Anwendung, wodurch man mehrere, theils bekannte Sätze über das vollständige Viereck erhält.

2. „\Sp{Im Falle (\(B\).) ist der Ort des Poles \(P\) eine Curve achten Grades, \(P^{8}\), und zweiundzwanzigster Classe, und der Ort der Doppelsehne \(S_{2}\) ist eine Curve sechster Classe, \(S_{2}^{6}\), und achtzehnten Grades.}“ Oder bestimmter gesprochen: „\Sp{Der Ort derjenigen Transversale \(S_{2}\), welche in zwei gegebenen Kegelschnitten \(C^{2}\) und \(C_{1}^{2}\) gleiche Sehnen, \(ab = a_{1}b_{1}\), bildet, ist eine Curve sechster Classe und achtzehnten Grades, und der Ort des gemeinschaftlichen Schwerpunctes \(P\) beider Sehnen ist eine Curve achten Grades und zweiundzwanzigster Classe.}“ Von beiden Curven sind unter anderen folgende nähere Eigenschaften anzugeben.

Die Curve \(P^{8}\) hat die 4 Schnitte \(q\), \(r\), \(s\), \(t\) von \(C^{2}\) und \(C_{1}^{2}\) zu dreifachen Puncten; zudem hat sie noch 5 bestimmte Puncte \(p\) zu Doppelpuncten, welche zugleich in der vorigen Curve \(P^{2}\) (1.) liegen, so dass also diese 5 Puncte und jene 4 Schnitte zusammen die obigen 9 Pole \(P_{3}\) (\Go{or-II38-s17}{§ 17}) vertreten. Die Curve \(P^{8}\) geht auch durch die Mitten der 6 Seiten des vollständigen Vierecks \(qrst\), schneidet sich also daselbst mit der Curve \(P^{2}\), was mit jenen \(5p\) zusammen die volle Zahl gemeinschaftlicher Puncte beider Curven ausmacht. Ferner geht die Curve \(P^{8}\) durch die Mitten der 4 gemeinschaftlichen Tangenten der gegebenen Curven \(C^{2}\) und \(C_{1}^{2}\) und berührt diese in ihren im Unendlichen liegenden Puncten \(\alpha\) und \(\beta\), \(\alpha_{1}\) und \(\beta_{1}\), so dass sie mit denselben die zwei Paar Asymptoten gemein hat. Ihre übrigen 4 gemeinschaftlichen Puncte mit der Geraden \(G_{\infty}\) bestehen aus zwei Paaren, \(y\) und \(y_{1}\), \(z\) und \(z_{1}\), welche durch jene zwei Paare \(\alpha\) und \(\beta\), \(\alpha_{1}\) und \(\beta_{1}\) ebenso bestimmt werden, wie oben, nämlich dass
\[\alpha y\alpha_{1}y_{1} \text{ und } \beta y\beta_{1}y_{1}; \quad \alpha z\beta_{1}z_{1} \text{ und } \alpha_{1}z\beta z_{1}\]
harmonisch sind. Und gleicherweise werden die Richtungen der zugehörigen Asymptoten durch die obige Construction (\Go{or-II38-s17}{§ 17}) gefunden.

Die Curve \(S_{2}^{6}\) hat die Gerade \(G_{\infty}\) zur vierfachen Tangente und berührt sie in den nämlichen 4 Puncten \(y\), \(y_{1}\), \(z\) und \(z_{1}\), in welchen dieselbe von der Curve \(P^{8}\) geschnitten wird. Die Curve \(S_{2}^{6}\) berührt insbesondere auch die 6 Seiten des vollständigen Vierecks \(qrst\), sowie die vier gemeinschaftlichen Tangenten der gegebenen Curven \(C^{2}\) und \(C_{1}^{2}\); und diese Curven selbst berührt sie in deren unendlich entfernten Puncten \(\alpha\) und \(\beta\), \(\alpha_{1}\) und \NFolio{S2}{552}\(\beta_{1}\) vierpunctig, hat somit deren Asymptoten mit ihnen gemein, und zwar ist jede dieser Asymptoten für 4 gemeinschaftliche Tangenten der betreffenden Curven zu zählen, so dass also alle 12 Tangenten angegeben sind, welche \(S_{2}^{6}\) mit \(C^{2}\) oder \(C_{1}^{2}\) gemein hat. Von den 18 Puncten, welche die Curve \(S_{2}^{6}\) mit der Geraden \(G_{\infty}\) gemein hat, sind bereits 12 angegeben, nämlich die 4 Berührungspuncte \(y\), \(y_{1}\), \(z\) und \(z_{1}\), doppelt gezählt, und die 4 Puncte \(\alpha\), \(\beta\), \(\alpha_{1}\) und \(\beta_{1}\); die noch fehlenden 6 Puncte werden ähnlicherweise bestimmt, wie oben die 18 Puncte \(Q_{0}\) (\Go{or-II38-s17}{§ 17}).

II. Besteht die Basis aus \(4C^{1}\), d. h. aus vier beliebigen Geraden, etwa \(A\), \(B\), \(C\) und \(D\), so bilden dieselben ein vollständiges Vierseit \(ABCD\), dessen 6 Ecken als Doppelpuncte der Basis anzusehen sind. Dabei treten noch grössere Aenderungen ein, als vorhin, und zwar der Art:

„\Sp{Dass dabei die Curve \(P^{10}\) aus drei Kegelschnitten \(P^{2}\) und aus den gegebenen 4 Geraden selbst und die Curve \(S_{2}^{9}\) aus drei verschiedenen Curven \(S_{2}^{3}\) besteht.}“

Nämlich es sind hier dreierlei Doppelsehnen zu unterscheiden. Werden die Schnittpuncte der Transversale \(S_{2}\) mit den Geraden \(A\), \(B\), \(C\), \(D\) beziehlich durch \(a\), \(b\), \(c\), \(d\) bezeichnet, so sind folgende drei Fälle möglich; entweder haben:

\(\alpha\)) die Sehnen \(ab\) und \(cd\), oder

\(\beta\)) die Sehnen \(ac\) und \(bd\), oder

\(\gamma\)) die Sehnen \(ad\) und \(bc\)

\noindent die nämliche Mitte \(P\). Werden ferner die drei Paar Gegenecken des Vierseits \(ABCD\), nämlich \(AB\) und \(CD\), \(AC\) und \(BD\), \(AD\) und \(BC\) beziehlich durch \(e\) und \(e_{1}\), \(f\) und \(f_{1}\), \(g\) und \(g_{1}\), sowie dessen Diagonalen \(ee_{1}\), \(ff_{1}\), \(gg_{1}\) durch \(E\), \(F\), \(G\), deren Mitten durch \(e_{0}\), \(f_{0}\), \(g_{0}\) und deren gegenseitigen Schnittpuncte \(EF\), \(EG\), \(FG\) durch \(\mathfrak{g}\), \(\mathfrak{f}\), \(\mathfrak{e}\) bezeichnet, so lassen sich die drei Fälle auf die drei einfachen Vierecke beziehen, welche in dem vollständigen Vierseit \(ABCD\) enthalten sind, und dadurch folgendermassen bestimmter unterscheiden.

\(a\). Dem Falle (\(\alpha\).) entspricht das Viereck \(fgf_{1}g_{1}\), welches \(A\) und \(B\), \(C\) und \(D\) zu Gegenseiten und \(F\), \(G\) zu Diagonalen hat.

\(b\). Dem Falle (\(\beta\).) entspricht das Viereck \(ege_{1}g_{1}\), welches \(A\) und \(C\), \(B\) und \(D\) zu Gegenseiten und \(E\), \(G\) zu Diagonalen hat.

\(c\). Dem Falle (\(\gamma\).) entspricht das Viereck \(efe_{1}f_{1}\), welches \(A\) und \(D\), \(B\) und \(C\) zu Gegenseiten und \(E\), \(F\) zu Diagonalen hat.

\noindent Nach dieser Beziehung wird, wie man sieht, die Doppelsehne \(S_{2}\) durch die zwei einfachen Sehnen zwischen den beiden Paar Gegenseiten des betreffenden Vierecks bestimmt, und demgemäss zerfallen die beiden Ortscurven in die genannten Theile, und zwar, wie folgt:

„\Sp{In Rücksicht jedes der drei einfachen Vierecke \(fgf_{1}g_{1}\), \(ege_{1}g_{1}\) und \(efe_{1}f_{1}\), für sich betrachtet, ist der Ort des Poles \(P\)} \NFolio{S2}{553}\Sp{die nämliche Curve \(P^{2}\), in welcher die Mittelpuncte des dem Viereck umschriebenen Kegelschnitt-Büschels \(B(C^{2})\) liegen, und der Ort der zugehörigen Doppelsehne \(S_{2}\) ist die nämliche Curve \(S_{2}^{3}\), welche von den gesammten Asymptoten derselben Kegelschnitte umhüllt wird. Jede der drei Curven \(S_{2}^{3}\) hat die Gerade \(G_{\infty}\) zur Doppeltangente und berührt sie in den nämlichen Puncten, in welchen dieselbe von der zugehörigen Curve \(P^{2}\) geschnitten wird.}“ Ueberhaupt verhalten sich die jedesmaligen beiden Curven \(P^{2}\) und \(S_{2}^{3}\) zu dem zugehörigen Viereck gerade ebenso, wie vorhin (I, 1.) die gleichbenannten Curven zu dem Viereck \(qrst\). Nur ein Umstand betreffend das Verhalten der drei Curven \(P^{2}\) gegen einander mag hier noch besonders hervorgehoben werden. Zu diesem Zwecke unterscheide man die \(3P^{2}\) nach den Schnittpuncten der Diagonalen der respectiven Vierecke durch \(P_{\mathfrak{e}}^{2}\), \(P_{\mathfrak{f}}^{2}\) und \(P_{\mathfrak{g}}^{2}\). Alsdann findet (ausserdem, dass jede dieser Curven durch die Mitten der 4 Seiten und durch den Schnitt der Diagonalen des zugehörigen Vierecks geht) Folgendes statt:

\(a^{0}\). Die Curve \(P_{\mathfrak{e}}^{2}\) geht durch die Mitten \(f_{0}\), \(g_{0}\) der Diagonalen des Vierecks \(fgf_{1}g_{1}\), sowie durch die Schnitte \(e\), \(e_{1}\) seiner zwei Paar Gegenseiten, welche zugleich ein Paar Gegenecken des vollständigen Vierseits \(ABCD\) sind; ihr Mittelpunct liegt in der Mitte der Geraden \(f_{0}g_{0}\) und ist der Schwerpunct der vier Ecken \(f\), \(g\), \(f_{1}\), \(g_{1}\).

\(b^{0}\). Die Curve \(P_{\mathfrak{f}}^{2}\) geht durch die Mitten \(e_{0}\), \(g_{0}\) der Diagonalen des Vierecks \(ege_{1}g_{1}\) und durch die Schnitte \(f\), \(f_{1}\) seiner Gegenseiten; ihr Mittelpunct liegt in der Mitte der Geraden \(e_{0}g_{0}\), etc.

\(c^{0}\). Die Curve \(P_{\mathfrak{g}}^{2}\) geht durch die Mitten \(e_{0}\), \(f_{0}\) der Diagonalen und durch die Schnitte \(g\), \(g_{1}\) der Gegenseiten des Vierecks \(efe_{1}f_{1}\); ihr Mittelpunct liegt in der Mitte der Geraden \(e_{0}f_{0}\).

Demnach gehen die drei Curven \(P_{\mathfrak{e}}^{2}\), \(P_{\mathfrak{f}}^{2}\), \(P_{\mathfrak{g}}^{2}\) zusammen durch alle 6 Ecken des gegebenen vollständigen Vierseits \(ABCD\), jede durch ein Paar Gegenecken \(e\) und \(e_{1}\), \(f\) und \(f_{1}\), \(g\) und \(g_{1}\); zudem schneiden sie einander paarweise in den Mitten \(g_{0}\), \(f_{0}\), \(e_{0}\) der drei Diagonalen desselben und haben die Abstände dieser drei Mitten von einander zu Durchmessern (\(g_{0}f_{0}\), \(g_{0}e_{0}\), \(f_{0}e_{0}\)); und da nun diese drei Mitten bekanntlich in einer Geraden liegen, \Sp{so liegen also auch die Mittelpuncte der drei Curven in derselben Geraden.} --- Durch die drei Puncte, etwa \(3p\), in welchen sich irgend zwei der drei Curven ausserdem noch schneiden, \Sp{muss nothwendig auch die dritte Curve gehen, und die Puncte haben die besondere Eigenschaft, dass jedem drei Doppelsehnen \(S_{2}\) zugehören. Diese 3 Puncte \(p\) und die 6 Ecken \(efge_{1}f_{1}g_{1}\) des gegebenen Vierseits \(ABCD\) vertreten zusammen die obigen 9 Pole \(P_{3}\)} (\Go{or-II38-s17}{§ 17}). Unter den 11 Räumen, in welche die Ebene durch die vier Geraden \(A\), \(B\), \(C\), \(D\) getheilt wird, befinden sich \NFolio{S2}{554}im Allgemeinen drei ganz begrenzte, nämlich zwei Dreiecke und ein Viereck; \Sp{in jedem dieser drei Räume liegt einer der drei Pole \(p\).} Dieselben vier Geraden, zu je drei genommen, bilden vier Dreiecke. \Sp{Die Ecken und der Schwerpunct jedes dieser Dreiecke liegen mit den drei Polen \(p\) zusammen in irgend einem Kegelschnitte.} Jeder dieser vier Kegelschnitte ist nebstdem dadurch bestimmt, \Sp{dass seine Tangenten in den Ecken des Dreiecks durch die Mitten derjenigen Strecken gehen, welche von den die Ecken bildenden Geraden (Seiten) auf der jedesmaligen vierten Geraden begrenzt werden}; z. B. bei dem durch \(B\), \(C\), \(D\) gebildeten Dreieck \(e_{1}f_{1}g_{1}\) gehen die Tangenten des zugehörigen Kegelschnittes in den Ecken \(e_{1}\), \(f_{1}\), \(g_{1}\) beziehlich durch die Mitten der Strecken \(fg\), \(eg\), \(ef\) auf der Geraden \(A\).

Da für jeden der oben betrachteten Pole \(P\) die innere Polare \(J^{3}\) in Bezug auf das jedesmalige einfache Viereck aus \(J^{2}+S_{2}\) besteht, so kann man sagen: „\Sp{Soll ein Punct in der Ebene eines gegebenen einfachen Vierecks die Eigenschaft haben, dass die 8 Endpuncte der durch ihn zwischen je zwei auf einander folgenden Seiten des Vierecks gezogenen vier Sehnen \(S\) in irgend einem Kegelschnitte \(J^{2}\) liegen, so muss er ein Pol \(P\) sein, oder so ist sein Ort die nämliche obige Curve \(P^{2}\). Und werden durch denselben Punct ferner zwischen jeder Seite und jeder der beiden Diagonalen gleicherweise die durch den Punct gehälfteten Sehnen \(S\) gezogen, was 8 neue Sehnen giebt, so liegen die 24 Endpuncte aller 12 einfachen Sehnen \(S\) in irgend einer Curve vierten Grades \(J^{4}\), welche \(P\) zum Mittelpunct hat.}“

\Head{\SecKey{II38-s19}§ 19.}
In wiefern das Zerfallen der inneren Polaren auch bei den Basen höheren Grades stattfindet, welche Umstände dabei obwalten, und welche Eigenschaften und Sätze sich daraus ergeben, habe ich nicht untersucht; nur über die Basis fünften Grades habe ich einen flüchtigen Versuch gemacht und nebstdem den Ort der Doppelsehnen für jede Basis bestimmt, wobei sich unter anderen folgende Resultate herausstellten.

Ist die Basis eine allgemeine Curve fünften Grades, \(C^{5}\), so kann die innere Polare \(J^{4}\) irgend eines Poles \(P\) möglicherweise entweder

1) aus \(J^{3}+S_{2}\),

2) aus \(J^{2}+2S_{2}\),

3) aus \(4S_{2}\);

\noindent oder

4) aus \(J^{2}+J_{1}^{2}\)

\noindent bestehen. Nun zeigt sich zunächst, dass hierbei der Ort des Poles \(P\) nicht \NFolio{S2}{555}gleicherweise eine Curve sein kann, wie bei den vorhergehenden Beispielen, sondern dass vielmehr den drei ersten Fällen nur eine bestimmte Anzahl Pole entsprechen, und dass namentlich der Fall (3.) nur unter besonderen Umständen vorkommt.

Soll z. B. der Fall (1.) eintreten, so muss nothwendigerweise der Pol \(P\) in der Basis \(C^{5}\) selbst liegen, und zwar muss er einerseits nicht nur die Mitte, sondern zugleich der fünfte Schnitt der Doppelsehne \(S_{2}\) mit der Basis, und andererseits der Mittelpunct der durch ihn gehenden Curve \(J^{3}\) sein, wobei sodann in Rücksicht derjenigen unter den zugehörigen 10 Sehnen \(S\), welche auf die Tangente der Basis fällt, und deren Endpuncte im Berührungspuncte, in \(P\), vereint liegen, der eine dieser Endpuncte als in \(S_{2}\) und der andere als in \(J^{3}\) liegend anzusehen ist, so dass also die Curve \(J^{3}\) ausserdem noch durch die 14 Endpuncte von 7 anderen Sehnen \(S\) geht, und die beiden übrigen Sehnen in \(S_{2}\) liegen. Da nun offenbar nicht jeder Punct in der Basis diese Eigenschaft haben kann, so ist klar, dass der genannte Fall nur für einzelne bestimmte Pole eintreten wird. Die Anzahl dieser Pole wird durch folgenden Satz bedingt:

„\Sp{Der Ort aller Doppelsehnen \(S_{2}\), welche in der gegebenen Basis \(C^{5}\) überhaupt möglich sind, ist eine Curve fündundvierzigster\Sic{204} Classe, \(S_{2}^{45}\), und der Ort ihrer Mitten, \(P\), ist höchstens eine Curve fünfundvierzigsten Grades, \(P^{45}\).}“

Demnach können also dem Falle (1.) nur solche Pole genügen, welche gemeinschaftliche Puncte der beiden Curven \(C^{5}\) und \(P^{45}\) sind, und somit kann es höchstens \(5.45 = 225\) solche Pole geben. Darin sind nun aber auch die beiden Fälle (2.) und (3.) mit inbegriffen, wie leicht zu sehen, und es bleibt zu entscheiden, in wiefern dieselben möglich sind oder nicht; denn der Fall (2.) erfordert, dass der Pol \(P\) zugleich ein Doppelpunct der Curve \(P^{45}\) sein muss, der Fall (3.) dagegen erheischt, dass der Pol ein solcher Punct der Basis \(C^{5}\) sein muss, in welchem dieselbe von der zugehörigen Tangente vierpunctig berührt wird, oder dass er ein Doppelpunct derselben sein muss; so dass also dieser Fall im Allgemeinen gar nicht vorkommt.

Hieraus ergiebt sich durch Umkehrung und Projection der folgende Satz:

„\Sp{Zieht man durch einen Wendepunct \(\mathfrak{P}\) einer beliebigen gegebenen Curve dritten Grades \(\mathfrak{J}^{3}\) irgend 7 Secanten \(\mathfrak{S}\), welche dieselbe in 14 neuen Puncten schneiden, so geht jede durch diese 14 Puncte gelegte Curve fünften Grades \(\mathfrak{C}^{5}\) nothwendig auch durch jenen Wendepunct; oder jede \(\mathfrak{C}^{5}\), welche durch irgend 14 der genannten 15 Puncte geht, geht allemal auch durch den fünfzehnten.}“ \Sp{Auch giebt es dabei in jeder Curve \(\mathfrak{C}^{5}\) eine solche durch \(\mathfrak{P}\) gehende Secante \(\mathfrak{S}_{2}\), von welcher sie in zwei Paar Puncten \(a\) und \(a_{1}\), \(b\) und \(b_{1}\) geschnitten wird, die} \NFolio{S2}{556}\Sp{beide zu \(\mathfrak{P}\) und dem Schnitte, etwa \(\mathfrak{Q}\), der \(\mathfrak{S}_{2}\) mit der Harmonischen \(H\)} (\Go{or-II38-s11}{§ 11}) \Sp{von \(\mathfrak{P}\) in Bezug auf die Curve \(\mathfrak{J}^{3}\) zugeordnet harmonisch sind, d. h. sowohl \(a\mathfrak{P}a_{1}\mathfrak{Q}\) als \(b\mathfrak{P}b_{1}\mathfrak{Q}\) sind harmonisch.}

Dass weiter auch der Fall (4.) bei einer allgemeinen Basis \(C^{5}\) vorkommen kann, geht umgekehrt daraus hervor, dass man durch die 10 Endpuncte von 5 beliebigen Durchmessern eines gegebenen Kegelschnittes \(J^{2}\) immerhin eine solche Curve legen kann, ohne dass dieselbe etwas von ihrer Allgemeinheit einbüsst; aber alsdann muss deren innere Polare, welche dem Mittelpuncte \(P\) von \(J^{2}\) entspricht, nothwendig aus diesem Kegelschnitte und aus irgend einem anderen mit ihm concentrischen Kegelschnitte \(J_{1}^{2}\) bestehen. Es wäre daher zu untersuchen: „\Sp{Ob der Fall (4.) auch nur für einzelne bestimmte Pole eintrete, oder ob für ihn der Ort des Poles \(P\) irgend eine Curve sei und welche?}“ --- Bei diesem Falle kann sich möglicherweise auch das ereignen, dass für irgend einen Pol fünf Doppelsehnen \(S_{2}\) entstehen, deren Endpuncte jedoch immerhin in \(J^{2}+J_{1}^{2}\) liegen; ein solcher Pol würde alsdann ein fünffacher Punct der Curve \(P^{45}\) sein.

Uebrigens lässt sich der Ort der Doppelsehnen allgemein für jede beliebige Basis angeben, nämlich:

„\Sp{Der Ort aller Doppelsehnen \(S_{2}\), welche in einer gegebenen allgemeinen Curve \(m^{\text{ten}}\) Grades überhaupt möglich sind, ist eine Curve von der \(\frac{3}{8}m(m-1)(m-2)(m-3)^{\text{ten}}\) Classe.}“

\Head{\SecKey{II38-s20}§ 20.}
Ausser der gleich Anfangs namhaft gemachten Eigenschaft der beiden Polaren \(A^{m-1}\) und \(J^{m-1}\) jedes Poles \(P\) in Bezug auf eine gegebene Basis \(C^{m}\) (\Go{or-II38-s13}{§ 13}, II.) wären nun noch andere gegenseitige Beziehungen beider Polaren, sowie auch das Verhalten der inneren Polare \(J^{m-1}\) zu anderen, mit ihr in Verbindung stehenden Curven zu erforschen. Ich habe darüber ebenfalls nur einen schwachen Versuch gemacht, der indessen doch schon einige nicht ganz uninteressante Resultate geliefert hat, wie aus dem Folgenden erhellen wird. Eine vollständigere Behandlung dieses Gegenstandes überlasse ich Anderen.

I. Ist die gegebene Basis eine Curve dritten Grades, \(C^{3}\), so gehen durch jeden beliebigen Pol \(P\) drei Sehnen \(S\) oder \(aa_{1}\), \(bb_{1}\) und \(cc_{1}\), deren 6 Endpuncte, die fortan alle durch \(a\) bezeichnet werden sollen, also deren 6 Endpuncte \(a\) in der Polare \(J^{2}\) liegen. Die Basis wird von jeder der drei Sehnen noch in irgend einem dritten Puncte geschnitten, beziehlich \(\alpha\), \(\beta\) und \(\gamma\), oder wenn jeder dieser Schnitte durch \(\alpha\) bezeichnet wird, so wird sie von den \(3S\) noch in 3 Puncten \(\alpha\) geschnitten.

„\Sp{Die 3 Puncte \(\alpha\) liegen allemal in irgend einer Geraden,} \NFolio{S2}{557}\Sp{etwa \(R\).}“ Und: „\Sp{Diese Gerade \(R\) ist jedesmal eine (reelle oder ideelle) gemeinschaftliche Secante der beiden Polaren \(A^{2}\) und \(J^{2}\) des zugehörigen Poles \(P\) in Bezug auf die Basis \(C^{3}\), so dass also die Geraden \(G_{\infty}\) und \(R\) immer ein Paar sich entgegenstehende gemeinschaftliche Secanten der beiden Polaren sind.}“ Ferner: „\Sp{Die Gerade \(R\) ist stets der zweiten äusseren Polare \(A^{1}\) desselben Poles in Bezug auf die Basis parallel.}“ Liegt der Pol \(P\) insbesondere in der Basis selbst, so fallen \(R\) und \(A^{1}\) auf die zugehörige Tangente.

\Sp{Soll die Gerade \(R\) durch irgend einen in der Basis \(C^{3}\) gegebenen Punct \(\alpha\) gehen, so ist der Ort des ihr entsprechenden Poles \(P\) eine Curve dritten Grades, etwa \(P_{\alpha}^{3}\), welche in \(\alpha\) einen Doppelpunct und mit der Basis deren im Unendlichen liegende drei Puncte \(a_{\infty}\) gemein und folglich mit derselben parallele Asymptoten hat. Und soll die Gerade \(R\) durch zwei in der Basis gegebene Puncte \(\alpha\) und \(\beta\) gehen, wodurch sie und auch ihr dritter Schnitt \(\gamma\) mit der Basis bestimmt ist, so entsprechen ihr noch 6 verschiedene Pole \(P\), in welchen nämlich die den Puncten \(\alpha\), \(\beta\) und \(\gamma\) entsprechenden Ortscurven \(P_{\alpha}^{3}\), \(P_{\beta}^{3}\) und \(P_{\gamma}^{3}\) ausser in jenen drei Puncten \(a_{\infty}\) einander schneiden, und welche somit in irgend einem Kegelschnitte liegen (weil die \(3a_{\infty}\) sich in \(G_{\infty}\) befinden); und zwar ist dieser Kegelschnitt zugleich die erste äussere Polare, etwa \(A_{r}^{2}\), des nach der Richtung der Geraden \(R\) im Unendlichen liegenden Punctes \(r_{\infty}\) in Bezug auf die Basis.} Die zweiten Polaren, \(A^{1}\), der 6 Pole \(P\) sind alle der Geraden \(R\) parallel. \Sp{Wird die Gerade \(R\) sich selbst parallel bewegt, so ändern sich zwar die drei Ortscurven \(P_{\alpha}^{3}\), \(P_{\beta}^{3}\) und \(P_{\gamma}^{3}\) und mit ihnen zugleich auch ihre 6 Schnitte oder Pole \(P\); aber der Kegelschnitt \(A_{r}^{2}\), in welchem die letzteren liegen, bleibt unveränderlich fest.}

\Sp{Soll die Polare \(J^{2}\) durch einen in der Basis gegebenen Punct \(a\) gehen, so ist der Ort des zugehörigen Poles \(P\) ebenso irgend eine Curve dritten Grades, \(P_{a}^{3}\), welche die Basis in \(a\) berührt, ihr ähnlich und mit ihr ähnlichliegend ist, also mit ihr parallele Asymptoten oder die drei Puncte \(a_{\infty}\) gemein hat. Und soll \(J^{2}\) durch zwei in der Basis gegebene Puncte \(a\) und \(b\) gehen, so entsprechen ihr noch 6 verschiedene Pole \(P\), in welchen die Ortscurven \(P_{a}^{3}\) und \(P_{b}^{3}\) ausser in den \(3a_{\infty}\) einander schneiden, und welche somit in irgend einem Kegelschnitte liegen; und namentlich ist die Mitte der Geraden \(ab\) einer dieser 6 Pole.} Daraus schliesst man den folgenden speciellen Satz:

„\Sp{Ueber einer gegebenen Grundlinie \(ab\), deren Endpuncte} \NFolio{S2}{558}\Sp{in einer gegebenen Curve dritten Grades \(C^{3}\) liegen, lassen sich dieser Curve im Allgemeinen fünf verschiedene Parallelogramme einschreiben; und dabei liegen die fünf Puncte, in denen die Diagonalen der einzelnen Parallelogramme sich kreuzen, mit der Mitte der gemeinsamen Grundlinie zusammen in irgend einem Kegelschnitte.}“ Oder anders ausgesprochen: „\Sp{Zu jeder Sehne \(ab\) in einer gegebenen Curve dritten Grades giebt es im Allgemeinen fünf andere Sehnen, die ihr gleich und parallel sind. Die Mitten solcher sechs Sehnen liegen allemal in irgend einem Kegelschnitt.}“ Dieser Satz umfasst, wofern man die Sehne \(ab\) unendlich klein werden oder in eine Tangente übergehen lässt, auch den bekannten Satz: „\Sp{Dass die Tangenten einer Curve \(C^{3}\) zu 6 und 6 parallel sind, und dass die Berührungspuncte von je 6 solchen Tangenten in einem Kegelschnitte liegen, nämlich in der ersten Polare \(A_{0}^{2}\) des nach der Richtung der Tangenten im Unendlichen liegenden Punctes.}“ --- Hierbei bleiben noch viele Fragen zu erledigen, wie z. B. folgende. \Sp{Zu jeder Sehne \(ab\) gehören 6 Pole \(P\), und diesen entsprechen 6 Gerade \(R\): welche Eigenschaft haben diese 6 \(R\)?} Der durch die \(6P\) gehende Kegelschnitt heisse \(P^{2}\), und der durch die Mitte von \(ab\) und durch die Mitten der mit ihr zusammengehörigen 5 Sehnen gehende Kegelschnitt heisse \(A_{1}^{2}\); diese zwei Kegelschnitte berühren sich in der Mitte von \(ab\), sind ähnlich und ähnlichliegend, und ihre entsprechenden Dimensionen verhalten sich wie \(1:2\). Wird nun die Sehne \(ab\) sich selbst parallel bewegt, so entsteht eine Schaar Kegelschnitte \(P^{2}\), \(S(P^{2})\), und ebenso eine \(S(A_{1}^{2})\): welche Eigenschaft haben diese Kegelschnittschaaren? Und wenn man der Sehne \(ab\) nach einander alle Richtungen giebt: welche Beziehung haben dann alle \(S(P^{2})\) oder alle \(S(A_{1}^{2})\) zu einander? Unter jeder \(S(A_{1}^{2})\) befindet sich die vorgenannte Polare \(A_{0}^{2}\), und alle \(A_{0}^{2}\) bilden einen Büschel, \(B(A_{0}^{2})\). U. s. w.

II. Ist die Basis vom vierten Grad, \(C^{4}\), so gehen durch jeden Pol \(P\) im Allgemeinen 6 Sehnen \(S\), deren 12 Endpuncte \(a\) in der Polare \(J^{3}\) liegen, die durch den Pol geht und ihn zum Mittel- und Wendepunct hat. Jede Sehne \(S\) schneidet die Basis ausser in den \(2a\) in noch zwei anderen Puncten \(\alpha\), so dass im Ganzen 12 Puncte \(\alpha\) vorhanden sind. Auch die Curve \(J^{3}\) wird von jeder Sehne \(S\) noch in einem dritten Puncte, etwa \(p\), geschnitten, aber alle 6 Puncte \(p\) liegen im Pol \(P\).

„\Sp{Die 12 Puncte \(\alpha\) liegen allemal in irgend einer Curve dritten Grades, etwa \(R^{3}\), welche auch durch den Pol \(P\) geht, ihn zum Wendepunct und zwar in demselben mit der Polare \(J^{3}\) die Wendetangente, \(\mathfrak{W}\), gemein hat, so dass also beide Curven einander daselbst dreipunctig berühren, und dass} \NFolio{S2}{559}\Sp{folglich ihre übrigen 6 gemeinschaftlichen Puncte, etwa \(6q\), in irgend einem Kegelschnitte \(Q^{2}\) liegen.}“ --- Die beiden Polaren \(A^{3}\) und \(J^{3}\) desselben Poles \(P\) haben mit der Geraden \(G_{\infty}\) die nämlichen drei Puncte, etwa \(3q_{\infty}\), gemein, und daher liegen ihre übrigen 6 gemeinschaftlichen Puncte, \(q_{1}\), ebenfalls in irgend einem Kegelschnitte \(Q_{1}^{2}\) (\Go{or-II38-s13}{§ 13}, II.). Jene drei Puncte \(q_{\infty}\) sind zugleich die Berührungspuncte der Curve \(J^{3}\) mit ihren drei Asymptoten, und die Gerade \(G_{\infty}\) ist die Harmonische ihres Wendepunctes \(P\) (\Go{or-II38-s11}{§ 11}). In Rücksicht der Curve \(R^{3}\) bezeichne man die Harmonische ihres Wendepunctes \(P\) durch \(H\); dieselbe geht ebenso durch die drei Berührungspuncte, etwa \(3h\), der aus \(P\) an \(R^{3}\) gelegten drei Tangenten (\Go{or-II38-s11}{§ 11}); „\Sp{und durch diese 3 Puncte geht gleicherweise auch die Polare \(A^{3}\), so dass die übrigen 6 gemeinschaftlichen Puncte, \(q_{2}\), der beiden Curven \(R^{3}\) und \(A^{3}\) gleichfalls in irgend einem Kegelschnitte \(Q_{2}^{2}\) liegen.}“ Hieraus ist ersichtlich: „\Sp{Dass in projectivischer Hinsicht die beiden Curven \(J^{3}\) und \(R^{3}\) sich gegen die Polare \(A^{3}\) (sowie auch gegen die Basis \(C^{4}\)) völlig gleich verhalten, so dass sie ihre scheinbar verschiedene Rolle durch Projection (wobei \(H\) ins Unendliche kommt) vertauschen oder gänzlich verlieren und gegen \(A^{3}\) und \(C^{4}\) eine völlig gleiche Stellung einnehmen können.}“ [Hierbei entsteht die Frage: \Sp{Ob nicht die von jedem Pol \(P\) abhängigen drei Curven, nämlich die beiden Polaren \(A^{3}\), \(J^{3}\) und die Curve \(R^{3}\), alle durch dieselben 6 Puncte \(q\) gehen, welche in einem Kegelschnitte \(Q^{2}\) liegen?} Oder wenn dies nicht der Fall ist: \Sp{Welche Beziehung alsdann die genannten 3 Kegelschnitte \(Q^{2}\), \(Q_{1}^{2}\) und \(Q_{2}^{2}\) zu einander haben? und welche Beziehung ferner die zweite Polare \(A^{2}\) des nämlichen Poles in Bezug auf die Basis (d. i. die erste Polare in Bezug auf \(A^{3}\)) zu denselben habe?}] Es findet weiter Folgendes statt: „\Sp{Die Harmonische \(H\) des Wendepunctes \(P\) der Curve \(R^{3}\) ist stets der dritten Polare \(A_{1}\)\Sic{205} desselben Punctes in Bezug auf die Basis parallel.}“ \Sp{Daher geht die dem Puncte \(h_{\infty}\), der nach der Richtung von \(H\) im Unendlichen liegt, entsprechende erste Polare \(A_{h}^{3}\) in Bezug auf die Basis jedesmal durch den Pol \(P\); und umgekehrt: für alle in dieser Polare \(A_{h}^{3}\) liegenden Pole \(P\) sind die ihnen in Rücksicht der zugehörigen Curven \(R^{3}\) entsprechenden Harmonischen \(H\) sämmtlich parallel, nämlich alle nach dem Puncte \(h_{\infty}\) gerichtet; oder jedes System paralleler Geraden in der Ebene sind als solche Harmonische \(H\) anzusehen, deren zugehörige Pole \(P\) in derjenigen ersten Polare liegen, welche dem nach der Richtung der Geraden im Unendlichen gedachten Puncte entspricht.} [\Sp{Frage: Ist nicht die den Curven \(J^{3}\) und \(R^{3}\) gemeinsame \NFolio{S2}{560}Wendetangente \(\mathfrak{W}\) im Pol \(P\) mit den dem letzteren entsprechenden, vorgenannten Geraden \(H\) und \(A^{1}\) parallel?} und wenn es so ist: \Sp{wie verhalten sich dann die Abstände der drei Geraden \(H\), \(A^{1}\) und \(\mathfrak{W}\) von einander? liegt etwa \(\mathfrak{W}\) in der Mitte zwischen den beiden anderen, so dass alsdann die vier Geraden \(H\mathfrak{W}A^{1}G_{\infty}\) harmonisch sind?}]

„\Sp{Liegt der Pol \(P\) in der Basis \(C^{4}\) selbt\Sic{206}, so zerfällt \(R^{3}\) in \(R^{2}+R\), und zwar ist die Gerade \(R\) die Tangente der Basis im Pol \(P\), somit zugleich die Wendetangente der Polare \(J^{3}\) daselbst} (\Go{or-II38-s14}{§ 14}, I, 1); \Sp{und der Kegelschnitt \(R^{2}\) berührt die Basis in \(P\) dreipunctig.}“ Nämlich von den obigen 12 Puncten \(\alpha\) fallen hierbei 5 in \(P\), und von denselben kommen 2 auf die Berührung von \(R\) und \(C^{4}\) und die 3 anderen auf die Berührung von \(R^{2}\) und \(C^{4}\). „\Sp{Ist der Pol \(P\) insbesondere ein Wendepunct der Basis, so zerfällt auch noch der Kegelschnitt \(R^{2}\) in zwei Geraden, \(\mathfrak{W}+\mathfrak{R}\), nämlich in die zugehörige Wendetangente \(\mathfrak{W}\) der Basis und in irgend eine andere Gerade \(\mathfrak{R}\), und da auch schon \(R\) auf der Tangente liegt, so muss also in diesem Falle \(R^{3}\) aus der doppelten Wendetangente \(\mathfrak{W}\) und aus einer (nicht durch \(P\) gehenden) Geraden \(\mathfrak{R}\) bestehen.}“ „\Sp{Ist ferner der Pol insbesondere einer jener 32 Schnitte \(P^{0}\) der Basis und der obigen Curve \(P^{10}\)} (\Go{or-II38-s17}{§ 17}), \Sp{so besteht \(R^{3}\) wiederum aus der doppelten zugehörigen Tangente \(S_{2}^{0}\)} (\Go{or-II38-s17}{§ 17}) \Sp{und aus irgend einer Geraden \(\mathfrak{R}\).}“ Nämlich von den 12 Puncten \(\alpha\) fallen hier 6 in \(P\), zwei andere sind die äusseren Endpuncte von \(S_{2}^{0}\), und die vier übrigen liegen in der Geraden \(\mathfrak{R}\). „\Sp{Bei diesen beiden besonderen Fällen ist die Gerade \(\mathfrak{R}\) der jedesmaligen Tangente \(\mathfrak{W}\) oder \(S_{2}^{0}\) der Basis, welche zugleich die dritte Polare des Poles in Bezug auf die Basis ist, parallel.}“

„\Sp{Liegt der Pol \(P\) in der Curve \(P^{10}\), wobei die Polare \(J^{3}\) aus \(J^{2}+S_{2}\) besteht} (\Go{or-II38-s17}{§ 17}), \Sp{so zerfällt auch die Curve \(R^{3}\) in \(R^{2}+S_{2}\), so dass also in diesem Falle \(J^{3}\) und \(R^{3}\) die Doppelsehne \(S_{2}\) zum gemeinsamen Bestandtheil haben; ferner ist dabei die Polare des Poles \(P\) in Bezug auf den Kegelschnitt \(R^{2}\), etwa \(R^{1}\), mit der dritten Polare \(A^{1}\) desselben Pols in Bezug auf die Basis parallel; und zwar sind beide, \(R^{1}\) und \(A^{1}\), mit der Doppelsehne \(S_{2}\) parallel.}“

III. Bei der Basis \(C^{5}\) gehen durch jeden Pol \(P\) je 10 Sehnen \(S\), deren 20 Endpuncte \(a\) in der Polare \(J^{4}\) liegen, die den Pol zum Mittelpunct hat. Nun wird die Basis von den 10 \(S\) in noch \(10.3 = 30\) anderen Puncten \(\alpha\) und die Polare \(J^{4}\) wird von denselben in noch \(10.2 = 20\) neuen Puncten \(a_{1}\) geschnitten, und zwar sind die letzteren ebenso paarweise Gegenpuncte in Rücksicht des Mittelpunctes \(P\), wie jene 20 Puncte \(a\).

\NFolio{S2}{561}„\Sp{Durch die 30 Puncte \(\alpha\) können unzählige Curven sechsten Grades, \(R^{6}\), gehen.}“ Jede solche Curve schneidet die \(10S\), ausser in den \(30\alpha\), in \(10.3 = 30\) neuen Puncten \(\alpha_{1}\).

„\Sp{Solche 30 Puncte \(\alpha_{1}\) liegen jedesmal mit jenen festen 20 Puncten \(a_{1}\) zusammen in irgend einer Curve fünften Grades, etwa \(C_{1}^{5}\).}“ Demnach gehen durch die 20 Puncte \(a_{1}\) gerade ebenso viele Curven \(C_{1}^{5}\), wie durch jene 30 Puncte \(\alpha\) Curven \(R^{6}\) möglich sind; mittelst der 30 Puncte \(\alpha_{1}\) bestimmen sie einander gegenseitig, so dass jeder durch die \(30\alpha\) gehenden Curve \(R^{6}\) eine durch die \(20a_{1}\) gehende bestimmte Curve \(C_{1}^{5}\) entspricht, und auch umgekehrt. \Sp{Die Curve \(R^{6}\) hat zu der ihr entsprechenden Curve \(C_{1}^{5}\) und zu der Basis \(C^{5}\) völlig gleiche Beziehung. Die inneren Polaren des Poles \(P\) in Bezug auf die Curven \(C^{5}\) und \(C_{1}^{5}\) sind eine und dieselbe Curve \(J^{4}\).} Aus einem früheren Satze (\Go{or-II38-s14}{§ 14}. II, 2) kann man schliessen: \Sp{Dass durch die 25 gemeinschaftlichen Puncte der beiden Curven \(C^{5}\) und \(C_{1}^{5}\) allemal noch eine solche dritte Curve gleichen Grades, etwa \(C_{0}^{5}\), geht, welche den Pol \(P\) zum Mittelpunct und somit zugleich zum Wendepunct hat. Und dass ferner, wenn man sich zwischen denselben zwei Curven \(C^{5}\) und \(C_{1}^{5}\) die durch den Pol \(P\) gehenden 25 Wechselsehnen \(bb_{1}\) denkt, von deren Endpuncten nämlich der eine in der einen und der andere in der anderen Curve, die Mitte der Sehne aber in \(P\) liegt, alsdann die 50 Endpuncte dieser Sehnen ebenfalls in einer solchen Curve fünften Grades, etwa \(B^{5}\), liegen, welche \(P\) zum Mittelpunct hat.}

IV. Bei der Basis \(C^{6}\) gehen durch jeden beliebigen Pol \(P\) je 15 Sehnen \(S\), deren 30 Endpuncte \(a\) in der Polare \(J^{5}\) liegen, welche den Pol zum Mittelpunct und zugleich zum Wendepunct hat. Die Basis wird von den 15 \(S\) noch in anderen \(15.4 = 60\) Puncten \(\alpha\) und die Polare \(J^{5}\) wird von denselben, ausser in \(P\) selbst, noch in \(15.2 = 30\) neuen Puncten \(a_{1}\) geschnitten, welche paarweise Gegenpuncte in Rücksicht des Mittelpunctes \(P\) sind.

„\Sp{Durch die 60 Puncte \(\alpha\) können Curven zehnten Grades \(R^{10}\) gehen.}“ Jede dieser Curven schneidet die 15 \(S\) in neuen \(15.6 = 90\) Puncten \(\alpha_{1}\).

„\Sp{Solche 90 Puncte \(\alpha_{1}\) liegen jedesmal mit jenen festen 30 Puncten \(a_{1}\) zusammen in irgend einer Curve neunten Grades \(R_{1}^{9}\), welche mit der Polare \(J^{5}\) den Wendepunct \(P\) sammt der zugehörigen Wendetangente gemein hat.}“ --- [Berühren die Curven \(R_{1}^{9}\) und \(J^{5}\) einander im Pol \(P\) nicht höher als dreipunctig? Kann die Curve \(R_{1}^{9}\) nicht in \(C_{1}^{6}+C^{3}\) zerfallen? Oder können durch die 30 Puncte \(a_{1}\) nicht auch Curven sechsten Grades, \(C_{1}^{6}\), gehen? Jede solche \(C_{1}^{6}\) schnitte alsdann \NFolio{S2}{562}die 15 \(S\) in neuen 60 Puncten \(\alpha'\), und diese \(60\alpha'\) lägen mit den festen \(60\alpha\) in einer Curve \(R^{10}\), welche die 15 \(S\) in noch \(15.2 = 30\) anderen Puncten \(\alpha''\) schnitte, und diese \(30\alpha''\) müssten sodann in einer Curve \(C^{3}\) liegen, welche mit \(J^{5}\) den Wendepunct \(P\) nebst der zugehörigen Wendetangente gemein hätte oder sie noch höher berührte.]

V. Bei der Basis \(C^{7}\) gehen durch jeden Pol \(P\) je 21 Sehnen \(S\), deren 42 Endpuncte \(a\) in der Polare \(J^{6}\) liegen, die den Pol zum Mittelpunct hat. Die Basis wird von den 21 \(S\) noch in \(21.5 = 105\) Puncten \(\alpha\) und die Polare wird von denselben noch in \(21.4 = 84\) Puncten \(a_{1}\) geschnitten. Die in jeder Sehne \(S\) liegenden 4 Puncte \(a_{1}\) bestehen aus zwei Paar Gegenpuncten in Rücksicht der Polare \(J^{6}\) und ihres Mittelpunctes \(P\).

„\Sp{Durch die 105 Puncte \(\alpha\) können Curven funfzehnten Grades, \(R^{15}\), gehen.}“ Jede dieser Curven schneidet die 21 \(S\) in neuen \(21.10 = 210\) Puncten \(\alpha_{1}\), und

„\Sp{Solche 210 Puncte \(\alpha_{1}\) liegen jedesmal mit jenen festen 84 Puncten \(a_{1}\) zusammen in irgend einer Curve vierzehnten Grades \(R_{1}^{14}\).}“ In Rücksicht dieser Curven und des Poles findet das Eigenthümliche statt: „\Sp{Dass die innere Polare, \(J_{1}^{13}\), des Poles \(P\) in Bezug auf jede Curve \(R_{1}^{14}\) in zwei Theile zerfällt, wovon der eine allemal die vorgenannte Polare \(J^{6}\), der andere aber irgend eine Curve \(J^{7}\) ist, welche gleichfalls den Pol zum Mittelpunct (und zugleich zum Wendepunct) hat.}“ --- [Können hierbei nicht auch an die Stelle der Curve \(R_{1}^{14}\) zwei solche Curven siebenten Grades, etwa \(C_{1}^{7}+C_{2}^{7}\), treten, wovon die eine in Rücksicht der zwei Paar Gegenpuncte \(a_{1}\) in jeder Sehne \(S\) je durch das eine und die andere durch das jedesmalige andere Paar geht? Welche Paare in Betracht aller 21 Sehnen gehören zusammen, oder wieviele Aenderungen sind dabei möglich? U. s. w.]

Analoge Eigenschaften, wie bei den beiden letzten Beispielen (IV) und (V), finden auch bei den allgemeinen Basen \(C^{2\mu}\) und \(C^{2\nu-1}\) statt.

\Head{\SecKey{II38-s21}\HeadMark{II38-h5576}{Innere Panpolaren. § 21}Innere Panpolaren.\NL § 21.}
I. Ist in einer Ebene ein Curven-Büschel \(m^{\text{ten}}\) Grades, \(B(C^{m})\), mit \(m^{2}\) Grundpuncten \(p\) gegeben (vgl. die vorhergeh. Abhandlung), so gehen durch jeden in der Ebene beliebig gewählten Pol \(P\) rücksichtlich jeder einzelnen Curve \(C^{m}\) ein bestimmtes System von \(\frac{1}{2}m(m-1)\) Sehnen \(S\), deren \(m(m-1)\) Endpuncte \(a\) in der zugehörigen inneren Polare \(J^{m-1}\) liegen.

„\Sp{Alle inneren Polaren, die demselben Pol \(P\) in Bezug auf die einzelnen Curven des gegebenen Curven-Büschels \(B(C^{m})\) entsprechen, bilden unter sich gleicherweise einen Curven-Büschel \(B(J^{m-1})\) mit \((m-1)^{2}\) Grundpuncten \(q\) und haben den Pol zum gemeinsamen \NFolio{S2}{563}Mittelpunct; zudem sind ihre Grundpuncte \(q\) paarweise Gegenpuncte, etwa \(q\) und \(q_{1}\), in Rücksicht des Mittelpunctes \(P\), so dass also die Polaren sämmtlich \(\frac{1}{2}(m-1)^{2}\) Sehnen \(qq_{1}\) gemein haben.}“ In dem Falle, wo \(m-1\) und damit auch \((m-1)^{2}\) ungerade ist, liegt der unpaare oder einzelne Punct \(q\), der \(q_{0}\) heissen mag, im Pol \(P\) selbst, und die Zahl der Sehnen \(qq_{1}\) wird dabei nur durch die in dem Ausdrucke \(\frac{1}{2}(m-1)^{2}\) enthaltene ganze Zahl angezeigt.

„\Sp{Die gesammten Asymptoten \(A_{s}\) aller gegebenen Curven \(B(C^{m})\) umhüllen eine Curve \((2m-1)^{\text{ter}}\) Classe \(A_{s}^{2m-1}\) und \(4(m-1)^{\text{ten}}\) Grades, welche die Gerade \(G_{\infty}\) zur \(2(m-1)\)fachen Tangente hat; so dass also durch jeden gegebenen Pol \(P\) im Allgemeinen \(2m-1\) Asymptoten \(A_{s}\) gehen, dagegen aber nach jedem in \(G_{\infty}\) liegenden Puncte \(Q\) oder nach jeder gegebenen Richtung nur je eine Asymptote \(A_{s}\) geht, somit keine zwei parallel sein können.}“\Fn{„\Sp{Werden die gegebenen Curven \(B(C^{m})\) von einer beliebigen Geraden \(G\) geschnitten, und denkt man sich in den Schnittpuncten an dieselben Tangenten \(A\) gelegt, so umhüllen diese Tangenten gleicherweise eine Curve \((2m-1)^{\text{ter}}\) Classe \(A^{2m-1}\) und \(4(m-1)^{\text{ten}}\) Grades, welche die Gerade \(G\) zur \(2(m-1)\)fachen Tangente hat.}“ Dieser Satz ist einer in der Akademie der Wissenschaften zu Berlin gelesenen Abhandlung entnommen. (Vgl. die vorhergehende Abhandlung, S. 495.)}

Werden die Endpuncte aller jener Systeme Sehnen, welche demselben Pol in Bezug auf alle gegebenen Curven entsprechen, zusammengefasst, so ergiebt sich der folgende Satz:

„\Sp{Die Endpuncte \(a\) aller Systeme Sehnen \(S\), die irgend einem und demselben Pol \(P\) in Betracht aller einzelnen Curven des gegebenen Curven-Büschels \(B(C^{m})\) zugehören, liegen zusammen in einer Curve \((2m-1)^{\text{ten}}\) Grades, \(J^{2m-1}\), welche den Pol \(P\) zum Mittelpunct und die durch denselben gehenden \(2m-1\) Asymptoten \(A_{s}\) von einzelnen der gegebenen Curven auch selbst zu Asymptoten hat, so dass sie diese Curven in den unendlich entfernten Puncten \(a_{\infty}\) der respectiven Asymptoten berührt, und welche ferner sowohl durch die \(m^{2}\) Grundpuncte \(p\) des gegebenen Curven-Büschels, als auch durch die \((m-1)^{2}\) Grundpuncte \(q\) des Büschels innerer Polaren, \(B(J^{m-1})\), desselben Poles in Bezug auf jenen gegebenen Curven-Büschel geht.}“ Diese Curve \(J^{2m-1}\) soll „\Sp{innere Panpolare}“ des Poles \(P\) in Bezug auf den gegebenen Curven-Büschel \(B(C^{m})\) genannt werden. Da dieselbe immer von \Sp{ungeradem} Grad ist, \(2m-1\), so geht sie stets durch ihren eigenen Mittelpunct \(P\) und hat ihn zugleich zum Wendepunct.

Unter den unendlich vielen Sehnen \(S\), welche in Betracht aller gegebenen Curven durch den jedesmaligen Pol \(P\) gehen, giebt es allemal \NFolio{S2}{564}einzelne solche besondere Sehnen, welche in ihrem einen Endpuncte die zugehörige Curve berühren, statt schneiden. Jede solche Tangenten-Sehne soll durch \(S_{0}\) und ihre Endpuncte durch \(a\) und \(a_{0}\), nämlich der genannte Berührungspunct durch \(a_{0}\) bezeichnet werden. (In speciellem Falle können beide Endpuncte Berührungspuncte werden.) Ist \(S_{0}\) insbesondere eine Asymptote \(A_{s}\) der zugehörigen Curve \(C^{m}\), so ist \(a_{0}\) nicht mehr allein als Berührungspunct anzusehen, sondern in diesem Falle hat man sich auch \(a\) in dem unendlich entfernten Berührungspuncte \(a_{\infty}\) der \(A_{s}\) zu denken, und zwar \(a_{0}\) nach der einen und \(a\) nach der entgegengesetzten Richtung, so dass beide vereint den Berührungspunct \(a_{\infty}\) bilden, und dennoch gleich weit vom Pol \(P\) abstehen. \Sp{Demnach ist jede Asymptote \(A_{s}\) einer Curve \(C^{m}\) in Rücksicht jedes in ihr angenommenen Poles \(P\) allemal als eine Tangenten-Sehne \(S_{0}\) anzusehen, deren beide Endpuncte \(a\) und \(a_{0}\) jedoch als in ihrem Berührungspuncte \(a_{\infty}\) vereinigt, aber als nach entgegengesetzten Richtungen liegend zu betrachten sind.}

„\Sp{Durch jeden Pol \(P\) gehen im Allgemeinen \(3m(m-2)+2m-1\) Tangenten-Sehnen \(S_{0}\), die jedoch von zweierlei Art sind; nämlich: 1) \(2m-1\) derselben bestehen aus den vorgenannten, durch den Pol \(P\) gehenden Asymptoten \(A_{s}\) einzelner gegebenen Curven (den Asymptoten der Panpolare), so dass ihre Endpuncte in den respectiven Berührungspuncten \(a_{\infty}\) vereint liegen; 2) dagegen sind die \(3m(m-2)\) übrigen eigentliche Tangenten-Sehnen \(S_{0}\), deren Endpuncte \(a\) und \(a_{0}\) verschieden und nicht im Unendlichen liegen; die \(3m(m-2)\) Berührungspuncte \(a_{0}\) der letzteren liegen allemal mit den \(m^{2}\) Grundpuncten \(p\) des gegebenen Curven-Büschels zusammen in irgend einer Curve \(2(m-1)^{\text{ten}}\) Grades, \(A_{0}^{2m-2}\), welche die zugehörige Panpolare \(J^{2m-1}\) in ihrem Mittelpuncte \(P\) berührt.}“ \Sp{Die Curven \(A_{0}^{2m-2}\) und \(J^{2m-1}\) schneiden einander in den \(3m(m-2)\) Puncten \(a_{0}\) sowie in den \(m^{2}\) Puncten \(p\) und berühren sich in \(P\) zweipunctig; was zusammen gerade die volle Zahl ihrer gemeinschaftlichen Puncte \(2(m-1)(2m-1)\) ausmacht.}

Eine gegebene Curve \(C^{m}\) werde von einer Tangente \(S_{0}\) im Puncte \(a_{0}\) berührt und nebstdem in \(m-2\) Puncten \(a\) geschnitten; man bezeichne die Mitte jeder Strecke \(aa_{0}\) durch \(\mathfrak{M}\), so hat man in jeder Tangente \(m-2\) Puncte \(\mathfrak{M}\) und der Ort aller dieser Puncte wird irgend eine Curve \(x^{\text{ten}}\) Grades, \(\mathfrak{M}^{x}\), sein, welche jedoch aus den \(m\) Asymptoten \(A_{s}\) der gegebenen Curve \(C^{m}\) und aus einer eigentlichen Curve \((x-m)^{\text{ten}}\) Grades, \(\mathfrak{M}^{x-m}\), besteht, so dass, wenn man \(x-m = y\) setzt,
\[\mathfrak{M}^{x} = \mathfrak{M}^{y}+m.A_{s}\]
ist. So gehört also zu jeder Curve \(C^{m}\) eine Ortscurve \(\mathfrak{M}^{y}\).

\NFolio{S2}{565}„\Sp{Die zu allen Curven eines gegebenen Curven-Büschels \(B(C^{m})\) gehörige Schaar Ortscurven \(S(\mathfrak{M}^{y})\) bedecken die ganze Ebene dergestalt, dass durch jeden Pol \(P\) im Allgemeinen \(3m(m-2)\) derselben gehen.}“ Es gehen nämlich ebenso viele Tangenten-Sehnen durch jeden Pol, ausser den \(2m-1\) Asymptoten. In dem speciellen Falle, wo \(m = 3\), ist \(y = 15\), und: \Sp{Bei einem gegebenen Curven-Büschel dritten Grades, \(B(C^{3})\), gehen von der Schaar zugehöriger Ortscurven \(S(\mathfrak{M}^{15})\) durch jeden Pol \(P\) je 9}, sowie nebstdem je 5 Asymptoten \(A_{s}\) von einzelnen der gegebenen Curven. [1. Den Grad, \(y\), der Ortscurve \(\mathfrak{M}^{y}\) allgemein zu bestimmen. 2. Die Enveloppe der \(S(\mathfrak{M}^{y})\) zu finden.]

Unter den durch irgend einen Pol \(P\) gehenden unendlich vielen Sehnen \(S\) der gegebenen Curven \(B(C^{m})\) giebt es ferner auch solche besondere, die \(\mathfrak{S}\) statt \(S\) heissen sollen, in deren Endpuncten \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\) die Tangenten \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\) der zugehörigen Curve \(\mathfrak{C}^{m}\) (statt \(C^{m}\)) parallel sind, und wobei also diese Curve in den Endpuncten der Sehne sowohl von ihrer inneren Polare \(\mathfrak{J}^{m-1}\) (statt \(J^{m-1}\)) als auch von der Panpolare \(J^{2m-1}\) berührt wird. Es giebt für jeden Pol \(P\) im Allgemeinen \((3m-1)(m-2)+\frac{1}{2}\) solche besondere Sehnen \(\mathfrak{S}\), oder im engeren Sinne nur \((3m-1)(m-2)\), indem der Bruch \(\frac{1}{2}\) die Tangente der durch \(P\) gehenden Curve \(C^{m}\) anzeigt, bei welcher \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\) sich in \(P\) vereinigt haben und die genannten drei Curven einander nur noch in diesem \Sp{einen} Puncte \(P\) berühren. Als dergleichen uneigentliche Sehnen \(\mathfrak{S}\) machen sich ferner auch die durch \(P\) gehenden \(2m-1\) Asymptoten \(A_{s}\) geltend, in deren Puncten \(a_{\infty}\) die zugehörigen beiden Curven \(C^{m}\) und \(J^{m-1}\) einander ebenfalls berühren und zugleich von der Panpolare berührt werden. Ausserdem berührt die Panpolare \(J^{2m-1}\) in jedem der \(m^{2}\) Grundpuncte \(p\) irgend eine Curve \(C^{m}\), aber nicht auch zugleich deren Polare \(J^{m-1}\); und ebenso berührt dieselbe in jedem der \((m-1)^{2}\) Puncte \(q\) irgend eine der Polaren \(B(J^{m-1})\), aber nicht auch deren Basis \(C^{m}\). Also:

„\Sp{Durch jeden Pol \(P\) gehen im Allgemeinen \((3m-1)(m-2)\) eigentliche Sehnen \(\mathfrak{S}\), in deren Endpuncten \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\) die Tangenten \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\) parallel sind und die jedesmalige Curve \(\mathfrak{C}^{m}\) sowohl von ihrer inneren Polare \(\mathfrak{J}^{m-1}\) als auch von der Panpolare \(J^{2m-1}\) berührt wird.}“ Oder: „\Sp{Unter den jedem Pol \(P\) entsprechenden inneren Polaren \(B(J^{m-1})\) giebt es je \((3m-1)(m-2)\) solche, \(\mathfrak{J}^{m-1}\), welche ihre Basis, \(\mathfrak{C}^{m}\), in zwei Puncten berühren.}“ Oder: „\Sp{Die Panpolare \(J^{2m-1}\) jedes Poles \(P\) berührt je \((3m-1)(m-2)\) der gegebenen Curven \(B(C^{m})\) in je zwei Puncten \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\), welche stets Gegenpuncte in Rücksicht des Poles sind, und sobald dieselbe eine der gegebenen Curven in irgend einem Puncte \(\mathfrak{a}\) berührt, der weder in der Geraden \(G_{\infty}\) liegt, noch einer der \(m^{2}\)} \NFolio{S2}{566}\Sp{Puncte \(p\) ist, so berührt sie dieselbe nothwendig noch in einem anderen Puncte \(\mathfrak{a}_{1}\), und zwar im Gegenpuncte von jenem in Rücksicht auf den Pol \(P\).}“ Dabei kann in Betracht einer einzelnen gegebenen Curve auch noch das bemerkt werden: „\Sp{Liegt der Pol \(P\) in einer Asymptote \(A_{s}\) einer Curve \(C^{m}\), so berührt seine innere Polare \(J^{m-1}\) die letztere im unendlich entfernten Puncte \(a_{\infty}\) der \(A_{s}\).}“

In jeder einzelnen Curve \(C^{m}\) müssen alle solche Sehnen \(\mathfrak{S}\), in deren Endpuncten \(\mathfrak{a}\) und \(\mathfrak{a}_{1}\) die Tangenten \(\mathfrak{A}\) und \(\mathfrak{A}_{1}\) parallel sind, irgend eine Curve \(y^{\text{ter}}\) Classe, \(\mathfrak{S}^{y}\), umhüllen, und ebenso muss, wenn man die Mitte jeder Sehne \(\mathfrak{S}\) durch \(\mathfrak{N}\) bezeichnet, der Ort aller \(\mathfrak{N}\) irgend eine Curve \(x^{\text{ten}}\) Grades, \(\mathfrak{N}^{x}\), sein. In dieser Hinsicht gehören alsdann zu den Curven des gegebenen Büschels \(B(C^{m})\) zwei Schaaren Ortscurven, \(S(\mathfrak{S}^{y})\) und \(S(\mathfrak{N}^{x})\).

„\Sp{Die Schaar Ortscurven \(S(\mathfrak{N}^{x})\), welche zu dem gegebenen Curven-Büschel \(B(C^{m})\) gehören, überziehen die ganze Ebene dergestalt, dass durch jeden beliebigen Pol \(P\) im Allgemeinen je \((3m-1)(m-2)\) derselben gehen.}“ Für den speciellen Fall, wo \(m = 3\), sind nach dem Obigen (\Go{or-II38-s15}{§ 15}) die Curven \(\mathfrak{S}^{y}\) und \(\mathfrak{N}^{x} = \mathfrak{S}^{9}\) und \(\mathfrak{N}^{12}\), und in Rücksicht des Curven-Büschels \(B(C^{3})\) gehen durch jeden Punct \(P\) der Ebene je 8 Ortscurven \(\mathfrak{N}^{12}\). [1. Die Classe \(y\) und den Grad \(x\) der beiden Ortscurven allgemein zu bestimmen. 2. Die Enveloppen von \(S(\mathfrak{S}^{y})\) und \(S(\mathfrak{N}^{x})\) zu finden.]

Wird mit der inneren Panpolare zugleich auch die äussere Panpolare \(A^{2m-1}\) (vergl. d. vorhergeh. Abhandl.) desselben Poles in Bezug auf den nämlichen gegebenen Curven-Büschel betrachtet, so findet sich folgende gegenseitige Beziehung derselben (vergl. \Go{or-II38-s13}{§ 13}, II.):

„\Sp{Die beiden Panpolaren \(A^{2m-1}\) und \(J^{2m-1}\) jedes Poles \(P\) in Bezug auf den gegebenen Curven-Büschel \(B(C^{m})\) haben mit der Geraden \(G_{\infty}\) die nämlichen \(2m-1\) Puncte \(a_{\infty}\) gemein, so dass ihre Asymptoten paarweise parallel sind; ferner berühren sie einander im Pol \(P\) und ihre übrigen gemeinschaftlichen Puncte bestehen aus den \(m^{2}\) Grundpuncten \(p\) und aus den obigen \(3m(m-2)\) Berührungspuncten \(a_{0}\) der sogenannten Tangenten-Sehnen \(S_{0}\); was zusammen richtig die volle Zahl ihrer gemeinschaftlichen Puncte, \((2m-1)(2m-1)\), beträgt.}“ \Sp{Wird der Pol \(P\) insbesondere in einem der Grundpuncte \(p\) angenommen, so wird er ein dreifacher Punct von jeder der beiden Panpolaren, und zwar berühren die durch ihn gehenden beiderseitigen drei Curven-Zweige einander paarweise in ihm.}“

II. Rücksichtlich des Büschels innerer Polaren \(B(J^{m-1})\) sind unter anderen noch folgende Umstände beachtenswerth.

\NFolio{S2}{567}Da die Curven irgend eines Büschels \(x^{\text{ten}}\) Grades, \(B(C_{x}\Sic{207})\), insgesammt \(3(x-1)^{2}\) Doppelpuncte haben, und da sich unter denselben je \(2(x-1)\) solche befinden, welche irgend eine gegebene Gerade \(G\) berühren (vergl. d. vorhergeh. Abhandl.), \Sp{so müssen also auch die Polaren \(B(J^{m-1})\) jedes Poles \(P\) in Bezug auf den gegebenen Curven-Büschel \(B(C^{m})\) allemal im Ganzen \(3(m-2)^{2}\) Doppelpuncte enthalten, und es müssen je \(2(m-2)\) derselben jede gegebene Gerade, also namentlich auch die Gerade \(G_{\infty}\) berühren.}

Daraus ist zunächst zu entnehmen, dass es in Betracht jeder einzelnen Curve \(C^{m}\) auch solche Pole \(P\) geben muss, deren innere Polaren \(J^{m-1}\) Doppelpuncte haben; und zwar müssen diese Doppelpuncte im Allgemeinen paarweise vorhanden sein, nämlich als Gegenpuncte in Rücksicht des Poles oder Mittelpunctes \(P\) der jedesmaligen Polare \(J^{m-1}\) (\Go{or-II38-s9}{§ 9}, II.); nur wenn ein Doppelpunct insbesondere im Mittelpunct \(P\) selbst, oder wenn er in der Geraden \(G_{\infty}\) liegt, steht er als einzeln da. Von jeder Curve, etwa \(J_{1}^{m-1}\), welche einen Doppelpunct \(\mathfrak{p}_{\infty}\) auf der Geraden \(G_{\infty}\) hat, kann man sagen, sie berühre diese Gerade in demselben; und wenn die Curve einen Mittelpunct \(P_{1}\) hat, so kann man umgekehrt behaupten, sie könne die Gerade \(G_{\infty}\) im Allgemeinen nur in diesem Sinne berühren, dass sie einen auf derselben liegenden Doppelpunct hat. Da nun aber mit der inneren Polare \(J_{1}^{m-1}\) auch zugleich die äussere Polare \(A_{1}^{m-1}\) desselben Poles \(P_{1}\) die Gerade \(G_{\infty}\) im nämlichen Puncte berührt, so folgt also:

„\Sp{Dass der Ort desjenigen Poles \(P_{1}\), dessen innere Polare \(J_{1}^{m-1}\) in Bezug auf die gegebene Basis \(C^{m}\) die Gerade \(G_{\infty}\) berührt und somit einen auf ihr liegenden einzelnen Doppelpunct \(\mathfrak{p}_{\infty}\) hat, eine bestimmte Curve \(2(m-2)^{\text{ten}}\) Grades \(P_{1}^{2m-4}\) und \((m-1)^{\text{ter}}\) Classe \(D^{m-1}\) ist; nämlich diese Curve ist die \((m-1)^{\text{te}}\) Polare der Geraden \(G_{\infty}\) in Bezug auf die Basis \(C^{m}\), oder die Enveloppe aller Durchmesser \(D\) der letzteren.}“

In den Mittelpunct oder Pol \(P\) kommt vornehmlich dann ein einzelner Doppelpunct der Polare zu liegen, wenn \(m\) ungerade, gleich \(2\nu-1\) ist, und \(P\) in der Basis \(C^{m} = C^{2\nu-1}\) selbst liegt, so dass also für diesen Fall die Basis als Hauptbestandtheil seines Ortes anzusehen ist. Dabei sind alsdann die gegenseitigen Schnitte der beiden Curven \(P_{1}^{2m-4}\) und \(C^{m}\) solche besondere Pole \(P\), deren Polaren zwei vereinzelte Doppelpuncte, \(\mathfrak{p}_{\infty}\) und \(P\), haben. Uebrigens kann der Mittelpunct \(P\) insbesondere auch ein mehr als zweifacher Punct der Polare \(J^{m-1}\) werden, jedoch nur nach Maassgabe der zwei Zahlformen von \(m\), nur so, wie bereits oben (\Go{or-II38-s1}{§ 1}) angegeben worden.

Ausser diesen speciellen Fällen, wobei die Polare einen vereinzelten Doppelpunct hat, muss es nun in Bezug auf die gegebene Basis \(C^{m}\) auch \NFolio{S2}{568}solche Pole geben, die \(P_{2}\) heissen sollen, deren innere Polaren \(J_{2}^{m-1}\) ein Paar (oder insbesondere auch mehrere Paare) Doppelpuncte, \(\mathfrak{p}_{2}\) und \(\mathfrak{p}_{2}'\), haben, welche dann stets Gegenpuncte in Rücksicht des Poles \(P_{2}\) sind; und zwar muss der Ort aller solcher Pole irgend eine Curve \(x^{\text{ten}}\) Grades \(P_{2}^{x}\) sein.

Hiernach gehören also zu der gegebenen Curve \(C^{m}\) im Allgemeinen zwei solche Ortscurven \(P_{1}^{2m-4}\) und \(P_{2}^{x}\), wovon die erste alle diejenigen Pole \(P_{1}\) enthält, deren Polaren \(J_{1}^{m-1}\) einen auf der Geraden \(G_{\infty}\) liegenden einzelnen Doppelpunct haben, die andere, unbekannte Curve dagegen alle diejenigen Pole \(P_{2}\) enthält, deren Polaren \(J_{2}^{m-1}\) Paare von Doppelpuncten haben. Die \(2(m-2)\times x\) gemeinschaftlichen Puncte beider Ortscurven sind solche besondere Pole, welche beide Eigenschaften zugleich besitzen. In dem Falle, wo \(m=2\nu-1\), hat ferner auch jede innere Polare, deren Pol in der Basis \(C^{2\nu-1}\) selbst liegt, in diesem Pol einen einzelnen Doppelpunct.

In dieser Hinsicht gehören demnach zu allen Curven eines gegebenen Curven-Büschels \(B(C^{m})\) im Allgemeinen sowohl eine Schaar Ortscurven \(P_{1}^{2m-4}\) oder \(S(P_{1}^{2m-4})\), als auch eine Schaar Ortscurven \(P_{2}^{x}\) oder \(S(P_{2}^{x})\).

Da nun unter dem Büschel Polaren \(B(J^{m-1})\) jedes Poles \(P\) in Bezug auf den gegebenen Curven-Büschel \(B(C^{m})\) sich \(2(m-2)\) solche befinden, welche die Gerade \(G_{\infty}\) berühren, also \(2(m-2)\) solche Polaren \(J_{1}^{m-1}\), welche einzelne Doppelpuncte \(\mathfrak{p}_{\infty}\) auf \(G_{\infty}\) haben; und da der Büschel \(B(J^{m-1})\) im Ganzen \(3(m-2)^{2}\) Doppelpuncte enthält, so bleiben also noch
\[3(m-2)^{2}-2(m-2)=(m-2)(3m-8)\]
solche Doppelpuncte übrig, welche nicht im Unendlichen liegen, und welche somit paarweise einzelnen Polaren \(J_{2}^{m-1}\) angehören müssen. Die Anzahl dieser Polaren \(J_{2}^{m-1}\) ist daher
\[=\frac{1}{2}(m-2)(3m-8),\]
insofern nämlich diejenigen unter ihnen, welche insbesondere mehrere Paare Doppelpuncte haben, ebenso oft gezählt werden, als sie Paare enthalten. Für den Fall, wo \(m=2\nu-1\), ist die Zahl der Polaren \(J_{2}^{m-1}\)
\[=2(\nu-2)(3\nu-4)+\frac{1}{2},\]
wo der Bruch \(\frac{1}{2}\) diejenige besondere Polare, etwa \(J_{0}^{m-1}\), anzeigt, welche einen einzelnen Doppelpunct im Pol \(P\) selbst hat, und welche der durch \(P\) gehenden Curve \(C^{2\nu-1}(=C^{m})\) zugehört.

Diesen Angaben gemäss ist nun auch bestimmt, wieviele von jenen genannten Ortscurven durch den jedesmaligen Pol gehen, nämlich:

„\Sp{Die zu dem gegebenen Curven-Büschel \(B(C^{m})\) gehörigen zwei Schaaren Ortscurven, \(S(P_{1}^{2m-4})\) und \(S(P_{2}^{x})\), bedecken die ganze Ebene in der Art, dass durch jeden beliebigen Punct \(P\) im Allgemeinen}
\[2(m-2)\text{ Curven }P_{1}^{2m-4}\text{ und }\frac{1}{2}(m-2)(3m-8)\text{ Curven }P_{2}^{x}\] \NFolio{S2}{569}\Sp{gehen.}“ Wenn \(m=2\nu-1\) und danach die letzte Zahl gleich \(2(\nu-2)(3\nu-4)+\frac{1}{2}\) ist, so gehen \(2(\nu-2)(3\nu-4)\) Curven \(P_{2}^{x}\) durch \(P\) und der Bruch \(\frac{1}{2}\) zeigt diejenige unter den gegebenen Curven an, welche durch \(P\) geht.

Es wird zur Erläuterung dienen und auch an sich nicht ohne Interesse sein, wenn wir die ausgesprochenen allgemeinen Eigenschaften bei den einfachsten Beispielen, wo der gegebene Curvenbüschel nur vom dritten, vierten und fünften Grad ist, etwas näher betrachten.

\emph{A.} Bei einem gegebenen Curven-Büschel dritten Grades, \(B(C^{3})\), finden keine Ortscurven \(P_{2}^{x}\) statt, was auch der Ausdruck \(2(\nu-2)(3\nu-4)\) richtig anzeigt, indem er gleich 0 wird, wenn \(\nu=2\) ist; wogegen der Bruch \(\frac{1}{2}\) bleibt und die durch den Pol \(P\) gehende Curve \(C^{3}\) anzeigt. Jede der anderen Ortscurven \(P_{1}^{2m-4}\) wird hier ein Kegelschnitt \(P_{1}^{2}\), und zwar derselbe, welcher schon oben (\Go{or-II38-s15}{§ 15}) betrachtet und durch \(E^{2}\) bezeichnet worden. Die inneren Polaren jedes Poles \(P\) in Bezug auf den gegebenen Curven-Büschel \(B(C^{3})\) bilden einen Kegelschnitt-Büschel \(B(J^{2})\) mit 4 Grundpuncten \(q\); dieselben enthalten im Ganzen \(3(3-2)^{2}=3\) Doppelpuncte, von welchen \(2(3-2)=2\) auf der Geraden \(G_{\infty}\) liegen, und einzelne Doppelpuncte zweier besonderen Polaren \(J_{1}^{2}\) sind, der dritte dagegen liegt im Pol \(P\) selbst und ist Doppelpunct der besonderen Polare \(J_{0}^{2}\), welche der durch \(P\) gehenden Curve \(C^{3}\) entspricht. Jede der beiden Polaren \(J_{1}^{2}\) besteht aus zwei parallelen Geraden \(J\) und \(J_{1}\), die gleich weit vom Pol \(P\) abstehen, und die Polare \(J_{0}^{2}\) besteht aus zwei sich in \(P\) schneidenden Geraden (Sehnen) \(S\) und \(S_{1}\) (\Go{or-II38-s15}{§ 15}). \Sp{Demnach sind die 4 Grundpuncte \(q\) des Büschels Polaren \(B(J^{2})\) allemal die Ecken eines Parallelogramms, welches die Geraden \(S\) und \(S_{1}\) zu Diagonalen und die zwei Paar Geraden \(J\) und \(J_{1}\) zu Gegenseiten hat; und die zu dem gegebenen Curven-Büschel \(B(C^{3})\) gehörige Schaar Orts-Kegelschnitte \(S(P_{1}^{2})\) erfüllt die ganze Ebene doppelt, so dass durch jeden Punct \(P\) je zwei Kegelschnitte \(P_{1}^{2}\) gehen.}

\emph{B.} Bei einem gegebenen Curven-Büschel \(B(C^{4})\) sind die zugehörigen Ortscurven \(P_{2}^{x}\) vom zehnten Grad und sechsunddreissigster Classe (\Go{or-II38-s17}{§ 17}), also \(P_{2}^{x}=P_{2}^{10}\); die anderen Ortscurven \(P_{1}^{2m-4}=D^{m-1}\) sind vom vierten Grad \(P_{1}^{4}\) und dritter Classe \(D^{3}\). Die irgend einem Pol \(P\) entsprechenden inneren Polaren bilden einen Büschel \(B(J^{3})\) mit 9 Grundpuncten \(q\) und haben im Ganzen \(3(4-2)^{2}=12\) Doppelpuncte. Von den 9 Puncten \(q\) liegt einer, etwa \(q_{0}\), im Pol \(P\) selbst und die 8 übrigen bestehen aus 4 Paar Gegenpuncten \(q\) und \(q_{1}\) rücksichtlich des Poles, so dass sie die Endpuncte von 4 gemeinschaftlichen Sehnen \(S\) der Polaren \(B(J^{3})\) sind. Von den 12 Doppelpuncten liegen 4 auf der Geraden \(G_{\infty}\) und sind einzelne Doppelpuncte von 4 besonderen Polaren \(J_{1}^{3}\), dagegen sind die 8 übrigen paarweise Doppelpuncte, \(\mathfrak{p}_{2}\) und \(\mathfrak{p}_{2}'\), von vier besonderen Polaren \NFolio{S2}{570}\(J_{2}^{3}\) und zugleich Gegenpuncte in Rücksicht des Poles \(P\). Jede der 4 letzteren Polaren \(J_{2}^{3}\) muss aus \(J^{2}+S_{2}\) bestehen (\Go{or-II38-s17}{§ 17}), und zwar muss der Kegelschnitt \(J^{2}\) durch je drei Paar Grundpuncte \(q\) und \(q_{1}\) und die Doppelsehne \(S_{2}\) muss durch das jedesmalige vierte Paar gehen, also auf eine der 4 Sehnen \(S\) fallen; und da nun das zugehörige Paar Doppelpuncte aus den gegenseitigen Schnitten von \(J^{2}\) und \(S_{2}\) besteht, so liegen also in jeder der 4 Doppelsehnen \(S_{2}\) (oder auch der \(4S\)) sowohl ein Paar Doppelpuncte \(\mathfrak{p}_{2}\) und \(\mathfrak{p}_{2}'\), als auch ein Paar Grundpuncte \(q\) und \(q_{1}\) des \(B(J^{3})\), sowie auch jede derselben durch den neunten Grundpunct \(q_{0}\) (oder Pol \(P\)) geht. \Sp{Von den zu dem gegebenen Curven-Büschel \(B(C^{4})\) gehörigen zwei Schaaren Ortscurven, \(S(P_{1}^{4})\) und \(S(P_{2}^{10})\), bedeckt jede die ganze Ebene vierfach, d. h. durch jeden Punct \(P\) der Ebene gehen sowohl 4 Curven \(P_{1}^{4}\) als auch 4 Curven \(P_{2}^{10}\).} Jede Ortscurve \(P_{2}^{10}\) hat 9 dreifache Puncte \(P_{3}\) (\Go{or-II38-s17}{§ 17}); \Sp{der Ort dieser Puncte rücksichtlich aller Ortscurven \(S(P_{2}^{10})\) ist eine Curve sechsten Grades \(P_{3}^{6}\), welche insbesondere auch durch die zu dem gegebenen Curven-Büschel \(B(C^{4})\) gehörigen 27 Doppelpuncte geht.}

\emph{C.} Bei dem gegebenen Curven-Büschel \(B(C^{5})\) bilden die Polaren jedes Poles \(P\) einen Büschel \(B(J^{4})\) mit 16 Grundpuncten \(q\) und im Ganzen mit \(3(5-2)^{2}=27\) Doppelpuncten; es befinden sich unter denselben \(2(5-2)=6\) solche, \(J_{1}^{4}\), welche einen einzelnen Doppelpunct \(\mathfrak{p}_{\infty}\) auf der Geraden \(G_{\infty}\) haben, und ferner \(2(3-2)(3.3-4)=10\) solche, \(J_{2}^{4}\), welche ein Paar Doppelpuncte \(\mathfrak{p}_{2}\) und \(\mathfrak{p}_{2}'\) haben, die Gegenpuncte rücksichtlich des Poles \(P\) sind, und endlich noch eine solche, \(J_{0}^{4}\), welche einen einzelnen Doppelpunct im Pol \(P\) selbst hat, was zusammen die 27 Doppelpuncte ausmacht. Dem entsprechend gehen also von den zu dem gegebenen Curven-Büschel gehörigen Ortscurven \(S(P_{1}^{6})\) und \(S(P_{2}^{x})\) durch jeden Pol \(P\) einerseits je 6 Curven \(P_{1}^{6}(=D^{4})\) und andererseits je 10 Curven \(P_{2}^{x}\).

Die 16 Grundpuncte \(q\) des Büschels \(B(J^{4})\) bestehen aus 8 Paar Gegenpuncten \(q\) und \(q_{1}\), oder sie sind die Endpuncte von 8 gemeinschaftlichen Sehnen \(S\) dieses Büschels. Die besondere Polare \(J_{0}^{4}\) kann möglicherweise aus \(J^{3}+S_{2}\) bestehen (\Go{or-II38-s19}{§ 19}), wobei sie alsdann drei Doppelpuncte hat, die gegenseitigen Schnitte von \(J^{3}\) und \(S_{2}\), wovon der eine, als einzelner, in \(P\) liegt und die zwei anderen ein Paar Gegenpuncte sind; ferner geht dabei die Curve \(J^{3}\) durch 6 der 8 Paar Grundpuncte \(q\) und \(q_{1}\), und die beiden übrigen Paare liegen in der Doppelsehne \(S_{2}\), so dass also die letztere zugleich eine gemeinschaftliche Doppelsehne aller Polaren \(B(J^{4})\) ist. Diese specielle Polare \(J^{3}+S_{2}\) vertritt zugleich eine der 10 Polaren \(J_{2}^{4}\). Es kann ferner möglicherweise eine der 10 Polaren \(J_{2}^{4}\) aus \(J^{2}\) und \(J_{1}^{2}\) bestehen (\Go{or-II38-s19}{§ 19}), wobei sodann von diesen zwei Kegelschnitten der eine durch irgend 4 Paar Grundpuncte \(q\) und \(q_{1}\) und der andere durch die \NFolio{S2}{571}übrigen 4 Paare geht, und wobei die gegenseitigen 4 Schnitte von \(J^{2}\) und \(J_{1}^{2}\) zwei Paar Doppelpuncte \(\mathfrak{p}_{2}\) und \(\mathfrak{p}_{2}'\) sind, so dass also diese specielle Polare für zwei Polaren \(J_{2}^{4}\) zählt, und dass die ihr entsprechende Ortscurve \(P_{2}^{x}\) den Pol \(P\) zum Doppelpunct haben muss. --- Hierbei kann gefragt werden: \emph{a.} Welches ist in Bezug auf den gegebenen Curven-Büschel \(B(C^{5})\) der Ort des Poles, für welchen die besondere Polare \(J_{0}^{4}\) aus \(J^{3}+S_{2}\) besteht? (höchstens vom fünfzigsten Grad). \emph{b.} Welches ist der Ort des Poles, für welchen eine der 10 Polaren \(J_{2}^{4}\) aus \(J^{2}+J_{1}^{2}\) besteht? oder welches ist der Ort der Doppelpuncte aller Ortscurven \(S(P_{2}^{x})\)?

In Betreff der obigen allgemeinen Betrachtung sind unter anderen folgende Aufgaben zu stellen:

1. \Sp{Den Grad \(x\) der Ortscurve \(P_{2}^{x}\) allgemein zu bestimmen,} d. h. \Sp{für jede Basis \(C^{m}\).}

2. \Sp{Die Enveloppe der zu einem gegebenen Curven-Büschel \(B(C^{m})\) gehörigen Schaar Ortscurven \(S(P_{2}^{x})\) zu finden; und}

3. \Sp{Die Enveloppe der zu demselben Curven-Büschel gehörigen Schaar Ortscurven \(S(P_{1}^{2m-4})=S(D^{m-1})\) zu finden.} Hierbei will ich bemerken, dass diese Curvenschaar in der Hinsicht, dass sie \((m-1)^{\text{ter}}\) Classe ist und durch jeden Punct \(P\) der Ebene je \(2(m-2)\) derselben gehen, auffallende Uebereinstimmung mit einem Curven-Büschel gleicher Classe \(B(K^{m-1})\) und mit \((m-1)^{2}\) gemeinschaftlichen Tangenten hat, indem auch hier durch jeden Punct der Ebene je \(2(m-2)\) Curven \(K^{m-1}\) gehen; dagegen sind diese Curven \(K^{m-1}\) vom \((m-1)(m-2)^{\text{ten}}\) Grad, während jene \(D^{m-1}\) nur vom \(2(m-2)^{\text{ten}}\) Grad, gleich \(P_{1}^{2m-4}\), sind. Der \(B(K^{m-1})\) ist durch \(\frac{1}{2}m(m+1)-2\) gegebene Tangenten bestimmt.

\Head{\SecKey{II38-s22}§ 22.}
I. Die innere Panpolare kann unter geeigneten Umständen auch in Theile zerfallen, wie aus Folgendem erhellen wird.

Befindet sich unter den Curven des gegebenen Büschels \(B(C^{m})\) insbesondere eine solche, etwa \(C_{0}^{m}\), welche einen Mittelpunkt \(C_{0}\) hat, und wird dieser Mittelpunct als Pol angenommen, so zerfällt die innere Panpolare nothwendig in die Curve \(C_{0}^{m}\) und in eine bestimmte Curve \(J_{0}^{m-1}\), so dass \(J^{2m-1}\) aus \(C_{0}^{m}+J_{0}^{m-1}\) besteht, und zwar ist dabei die Curve \(J_{0}^{m-1}\) eine gemeinsame innere Polare aller gegebenen Curven \(B(C^{m})\) mit Ausnahme der Curve \(C_{0}^{m}\), mit welcher sie concentrisch ist. Ein solcher Pol \(C_{0}(=P)\) bedingt aber auch in Rücksicht der ihm entsprechenden äusseren Polaren, \(B(A^{m-1})\), eine besondere Eigenschaft, nämlich: \Sp{Dass alle diese Polaren parallele Asymptoten haben, und zwar parallel den Asymptoten jener gemeinsamen inneren Polare \(J_{0}^{m-1}\), weil sie mit dieser die Gerade \(G_{\infty}\) in den nämlichen \(m-1\) Puncten \(a_{\infty}\)} \NFolio{S2}{572}\Sp{schneiden.} Die \((m-1)(m-2)\) übrigen gemeinschaftlichen Puncte (Grundpuncte) \(p\) des Büschels \(B(A^{m-1})\) müssen daher in einer Curve \(A^{m-2}\) liegen, welche mit \(G_{\infty}\) zusammen eine Curve \(A_{0}^{m-1}\) dieses Büschels vertritt, und zwar ist dieselbe die äussere Polare von jener besonderen Curve \(C_{0}^{m}\). Befindet sich unter den gegebenen Curven \(B(C^{m})\) zugleich noch eine andere, etwa \(C_{00}^{m}\), welche einen Mittelpunct \(C_{00}\) hat, so kommen ihr und ihrem Mittelpuncte gleiche Eigenschaften zu. Bewegt sich sodann der Pol \(P\) in der durch beide Mittelpuncte gehenden Geraden \(C_{0}C_{00}\), so entspricht ihm in jedem Moment ein Büschel äusserer Polaren \(B(A^{m-1})\) mit \((m-1)^{2}\) Grundpuncten \(p\), \Sp{und der Ort aller dieser Puncte \(p\) ist eine Curve \(2(m-1)^{\text{ten}}\) Grades \(A^{2m-2}\), deren Asymptoten mit den Asymptoten der beiden gemeinsamen inneren Polaren \(J_{0}^{m-1}\) und \(J_{00}^{m-1}\) parallel sind, oder welche mit diesen zwei Curven die Gerade \(G_{\infty}\) in den nämlichen zweimal \(m-1\) Puncten \(a_{\infty}\) schneidet.}

Durch Umkehrung ergeben sich folgende Sätze:

\emph{a.} \Sp{Giebt es in der Ebene zweier gegebenen Curven \(m^{\text{ten}}\) Grades, \(C_{1}^{m}\) und \(C_{2}^{m}\), irgend einen solchen Pol \(C_{0}(=P)\), dessen innere Polaren in Bezug auf dieselben in eine zusammenfallen, \(J_{0}^{m-1}\), so haben alle Curven des durch die zwei gegebenen bestimmten Büschels \(B(C^{m})\) für den gleichen Pol die nämliche innere Polare gemein, und so enthält dieser Büschel allemal eine solche besondere Curve \(C_{0}^{m}\), welche den Pol \(C_{0}\) zum Mittelpunct hat.}

\emph{b.} \Sp{Hat eine gegebene Curve \(m^{\text{ten}}\) Grades \(C_{0}^{m}\) einen Mittelpunct \(C_{0}\), und nimmt man in derselben \(\frac{1}{2}m(m+3)-1\) Puncte \(p\) beliebig an, so gehen durch diese Puncte unzählige Curven desselben Grades, \(B(C^{m})\), welchen rücksichtlich jenes Mittelpunctes, als Pol, eine und dieselbe innere Polare \(J_{0}^{m-1}\) entspricht.}

\emph{c.} \Sp{Sind in einer Ebene zwei Curven \(m^{\text{ten}}\) Grades \(C_{0}^{m}\) und \(C_{00}^{m}\) gegeben, die Mittelpuncte \(C_{0}\) und \(C_{00}\) haben, so gehen durch ihre \(m^{2}\) gemeinschaftlichen Puncte \(p\) unzählige andere Curven gleichen Grades, ein \(B(C_{1}^{m})\), welche für jeden jener zwei Mittelpuncte die innere Polare \(J_{0}^{m-1}\) und \(J_{00}^{m-1}\) gemein haben, aber keine dieser Curven kann ebenfalls einen Mittelpunct haben; sind jedoch die gegebenen Curven concentrisch, so hat auch jede dieser anderen Curven einen Mittelpunct und zwar sind alle mit den gegebenen concentrisch.} Nur für \(m=2\) oder für den Kegelschnitt-Büschel \(B(C^{2})\) findet hierbei Abweichung statt.

II. In Betracht des allgemeinen Curven-Büschels \(B(C^{m})\) gehen durch jeden Pol \(P\) in Rücksicht jeder einzelnen Curve ein bestimmtes System von je \(\frac{1}{2}m(m-1)\) Sehnen \(S\), die durch \(\Sigma(S)\) bezeichnet werden mögen, so dass also ebenso viele solche Systeme stattfinden, als der Büschel Curven \NFolio{S2}{573}enthält. Da nun die innere Panpolare desselben Poles vom \((2m-1)^{\text{ten}}\) Grad ist, so fallen in jede durch \(P\) gezogene Gerade \(G\) je \(m-1\) Sehnen \(S\), welche im Allgemeinen ebenso vielen verschiedenen Curven oder Systemen \(\Sigma(S)\) angehören werden. Bezeichnet man irgend eine Curve des Büschels durch \(C_{1}^{m}\), ihre Sehnen durch \(\Sigma(S_{1})\) und jede der \(\frac{1}{2}m(m-1)\) Geraden, in welchen die Sehnen liegen, durch \(G_{1}\), so fallen in jede \(G_{1}\) noch \(m-2\) andere Sehnen \(S\), die ebenso vielen anderen Curven \(C^{m}\) angehören, und es entsieht\Sic{208} die Frage: \Sp{Ob in Rücksicht aller \(\frac{1}{2}m(m-1)\) Geraden \(G_{1}\) die je \(m-2\) anderen Sehnen \(S\) zu den nämlichen \(m-2\) anderen Curven \(C^{m}\), oder ob dieselben im Ganzen zu \(\frac{1}{2}m(m-1)\times(m-2)\) verschiedenen Curven \(C^{m}\) gehören.} Z. B. bei einem gegebenen \(B(C^{3})\) fällt in jede der 3 Geraden \(G_{1}\), in denen die 3 Sehnen \(S_{1}\) der Curve \(C_{1}^{3}\) liegen, noch je eine andere Sehne \(S'\), und es ist die Frage, ob diese \(3S'\) einer und derselben, etwa \(C_{2}^{3}\), oder ob sie drei verschiedenen anderen Curven \(C^{3}\) angehören. Gehörten sie derselben Curve \(C_{2}^{3}\) an, so wären alle Curven des Büschels \(B(C^{3})\) einander paarweise zugeordnet. Es kann ferner gefragt werden: Welche Relation findet zwischen den \(\frac{1}{2}m(m-1)\) Sehnen jedes Systemes \(\Sigma(S)\) statt? oder wenn eine derselben gegeben ist, wie sind die übrigen zu finden? Welche Relation findet zwischen verschiedenen Sehnen-Systemen statt?

Hat insbesondere eine der gegebenen Curven \(B(C^{m})\), etwa \(C_{0}^{m}\), einen Mittelpunct \(C_{0}\), und wird dieser als Pol \(P\) angenommen, wobei die Panpolare \(J^{2m-1}=C_{0}^{m}+J_{0}^{m-1}\) wird, so liegen in jeder Geraden \(G\) je \(\frac{1}{2}m\) Sehnen \(S_{0}\) der Curve \(C_{0}^{m}\), sowie je \(\frac{1}{2}(m-1)\) Sehnen \(S\), welche einzeln anderen Curven \(C^{m}\) angehören; dabei sind in den Zahlen \(\frac{1}{2}m\) und \(\frac{1}{2}(m-1)\) nur die Ganzen zu zählen. Welche Resultate erhält man, wenn die eben aufgestellten Fragen auf diesen besonderen Fall angewendet werden?

\Head{\SecKey{II38-s23}\HeadMark{II38-h5621}{§ 23. Allgemeine Bemerkung}§ 23.\NL Allgemeine Bemerkung.}
Die Resultate der vorstehenden Untersuchung lassen sich durch Projection in andere, scheinbar allgemeinere umwandeln; was bereits schon oben gelegentlich an einigen Stellen geschehen, an anderen nur bemerkt worden ist. Auch kann fast durchgängig eine entgegenstehende Reihe von Sätzen und Eigenschaften nach dem Princip der Dualität der Raumgestalten gleicherweise entwickelt oder durch Polarisation mittelst eines Hülfs-Kegelschnittes aus dem Obigen hergeleitet werden; welches alles zur Genüge bekannt ist. Eine eigentliche Weiterführung des Gegenstandes gedenke ich später mitzutheilen, wofern mein kränkelnder Zustand mir die zur Ausarbeitung nöthige Kraft und Anstrengung gestattet.

\NFolio{S2}{574}\Head{\SecKey{II38-s24}\HeadMark{II38-h5623}{Einiges über geradlinige Transversalen bei algebraischen Curven. § 24}Einiges über geradlinige Transversalen bei algebraischen Curven.\NL § 24.}
In den obigen Betrachtungen kommen bereits viele Sätze über solche Geraden vor, welche eine gegebene Curve unter irgend welchen bestimmten Bedingungen schneiden, und zwar wurde dabei in den meisten Fällen entweder der Ort der Geraden selbst, oder irgend eines in ihr fixirten Punctes, oder es wurden beide Oerter zugleich berücksichtigt, sowie auch andere, davon abhängige Eigenschaften beobachtet. Einige der früheren Fälle sollen hier etwas allgemeiner behandelt und nebstdem noch andere analoge Beispiele hinzugefügt werden. Eine umfassendere Untersuchung über Transversalen bei algebraischen Curven, aus welcher nicht nur alle diese Beispiele, sondern auch ein grosser Theil der obigen Betrachtungen entnommen ist, behalte ich mir für eine andere Gelegenheit vor.

\Head{\SecKey{II38-s25}§ 25.}
Eine gegebene Curve \(m^{\text{ten}}\) Grades \(C^{m}\) wird von jeder in ihrer Ebene liegenden Geraden oder Transversale \(S\) in \(m\) Puncten \(a\) (reell oder imaginär) geschnitten. Der gemeinsame Schwerpunct solcher \(m\) Schnitte (alle gleich schwer gedacht) heisse \(A\); so hat man in Rücksicht dieses Schwerpunctes zunächst folgende Sätze (wovon der erste I. \emph{a.} allgemein bekannt ist):

I. \emph{a.} „\Sp{Wird die Transversale \(S\) sich selbst parallel bewegt, so beschreibt ihr Schwerpunct \(A\)} (d. h. \Sp{der Schwerpunct ihrer veränderlichen \(m\) Schnitte \(a\)) irgend eine bestimmte Gerade \(D\), nämlich den der Richtung von \(S\) conjugirten Durchmesser der Basis \(C^{m}\).}“

\emph{b.} „\Sp{Giebt man der Transversale \(S\) nach einander alle Richtungen, so entstehen alle Durchmesser \(D\) der Basis, wozu insbesondere auch ihre \(m\) Asymptoten \(A_{s}\) gehören, und zwar als diejenigen eigenthümlichen Durchmesser, welche ihrer eigenen Richtung conjugirt sind; daher liegt der Schwerpunct \(A\) jeder Transversale \(S\), welche einer \(A_{s}\) parallel ist, in dem unendlich entfernten Puncte \(a_{\infty}\) der letzteren; der Schwerpunct der Geraden \(G_{\infty}\) aber, diese als Transversale angesehen, ist unbestimmt, liegt in jedem Durchmesser, also nach jeder Richtung. Alle Durchmesser insgesammt berühren eine bestimmte Curve \((m-1)^{\text{ter}}\) Classe \(D^{m-1}\) und \(2(m-2)^{\text{ten}}\) Grades \(\mathfrak{D}^{2m-4}\), und zwar berührt jede \(A_{s}\) namentlich in demjenigen Puncte, etwa \(a_{0}\), welcher der Schwerpunct ihrer \(m-1\) Schnitte} \NFolio{S2}{575}\Sp{mit den \(m-1\) übrigen Asymptoten ist; diese Curve hat im Allgemeinen \(\frac{1}{2}(m-1)(m-2)\Sic{209}\) Doppeltangenten, welche solche Durchmesser der Basis sind, \(D_{2}\), denen zwei verschiedene conjugirte Richtungen entsprechen.}“ \Sp{Demnach gehen durch jeden Punct \(P\) der Ebene im Allgemeinen \(m-1\) Durchmesser \(D\) der Basis, oder jeder Punct \(P\) ist der Schwerpunct \(A\) von \(m-1\) durch ihn gehenden Transversalen \(S\), welche nämlich jenen Durchmessern beziehlich conjugirt sind; liegt der Punct \(P\) insbesondere in einer \(A_{s}\), so ist diese selbst einer der \(m-1\) Durchmesser, und so fällt die ihr conjugirte Transversale \(S\) auf sie, und da diese Transversale mit den übrigen, wie zuvor, ihren Schwerpunct in \(P\) haben muss, so kann also jeder Punct \(P\) in der Asymptote \(A_{s}\) als Schwerpunct einer auf ihr liegenden Transversale \(S\) angesehen werden; wird \(P\) in den im Unendlichen liegenden Punct \(a_{\infty}\) der \(A_{s}\) versetzt, so sind die übrigen \(m-2\) Durchmesser \(D\) alle mit \(A_{s}\) parallel, die ihnen conjugirten \(m-2\) Transversalen fallen sämmtlich auf \(G_{\infty}\) und die der \(A_{s}\) conjugirte liegt auf dieser, wie zuvor; liegt endlich \(P\) nach beliebiger Richtung in der Geraden \(G_{\infty}\), so sind ebenso alle \(m-1\) Durchmesser nach dieser Richtung parallel und die ihnen conjugirten Transversalen fallen alle auf \(G_{\infty}\).}

\emph{c.} Da die Basis \(C^{m}\) von der \(m(m-1)^{\text{ten}}\) Classe ist, so hat sie mit der Curve \(D^{m-1}\) im Ganzen \(m(m-1)\times(m-1)\) Tangenten gemein, d. h. „\Sp{Die Basis wird im Allgemeinen von \(m(m-1)(m-1)\) ihrer Durchmesser berührt;}“ zu diesen besonderen Durchmessern gehören namentlich die \(m\) Asymptoten \(A_{s}\), deren Berührungspuncte \(a_{\infty}\) auf \(G_{\infty}\) liegen; die \(m^{2}(m-2)\) übrigen sollen durch \(D_{0}\) und ihre Berührungspuncte mit der Basis durch \(d_{0}\) bezeichnet werden.

II. \emph{a.} „\Sp{Wird eine beliebige Transversale \(S\) um irgend einen in ihr liegenden Pol \(P\) herumbewegt, so beschreibt ihr Schwerpunct \(A\) eine Curve \(m^{\text{ten}}\) Grades, \(A^{m}\), und \(2(m-1)^{\text{ter}}\) Classe, welche den Pol zum \((m-1)\)-fachen Punct und in demselben diejenigen \(m-1\) Transversalen, von denen er der Schwerpunct ist} (I. \emph{b.}), \Sp{zu Tangenten hat, und deren \(m\) Asymptoten \(\mathfrak{A}_{s}\) beziehlich den \(m\) \(A_{s}\) der Basis \(C^{m}\) parallel sind, und zwar sind die beiden vollständigen \(m\)-Seite, \(m\mathfrak{A}_{s}\) und \(mA_{s}\), ähnlich und ähnlichliegend, haben den Pol \(P\) zum Aehnlichkeitspunct und ihre homologen Dimensionen verhalten sich wie \(1:m\).}“ \Sp{Somit haben alle solche Curven \(A^{m}\), welchen Polen \(P\) sie entsprechen mögen, congruente Asymptoten-\(m\)-Seite, \(m\mathfrak{A}_{s}\); und denkt man sich nebst der gegebenen Basis \(C^{m}\) beliebige} \NFolio{S2}{576}\Sp{andere Curven \(C_{1}^{m}\), \(C_{2}^{m}\), \(\ldots\), welche mit ihr die \(m\) \(A_{s}\) gemein haben, so muss jedem Pol \(P\) in Rücksicht aller dieser Curven eine und dieselbe Curve \(A^{m}\) entsprechen, und ebenso haben dieselben alle Durchmesser \(D\) und deren Enveloppe \(D^{m-1}\) gemein. Unter den Curven \(C_{1}^{m}\), \(\ldots\), welche mit \(C^{m}\) die \(m\) Asymptoten \(A_{s}\) gemein haben, giebt es insbesondere eine solche, etwa \(C_{p}^{m}\), welche den Pol \(P\) zum \((m-1)\)-fachen Punct hat, und zwar hat dieselbe in diesem Puncte mit der Curve \(A^{m}\) die genannten \(m-1\) Tangenten gemein, so dass ihre respectiven Zweige einander daselbst berühren, oder mit einem Worte: die Curven \(C_{p}^{m}\) und \(A^{m}\) sind ähnlich und ähnlichliegend, haben \(P\) zum Aehnlichkeitspunct und ihre entsprechenden Dimensionen verhalten sich wie \(m:1\).} --- Denkt man sich den Pol \(P\) nach irgend einer Richtung ins Unendliche versetzt, so zerfällt die Curve \(A^{m}\) in den der Richtung conjugirten Durchmesser \(D\) und in einen anderen Theil, welcher ganz im Unendlichen liegt.

\emph{b.} Da die Ortscurve \(A^{m}\) durch die im Unendlichen, in \(G_{\infty}\), liegenden \(m\) Puncte \(a_{\infty}\) der Basis \(C^{m}\) geht (vermöge der Parallelität der Asymptoten), so müssen die übrigen \(m(m-1)\) gemeinschaftlichen Puncte, etwa \(A_{1}\), beider Curven in einer Curve \((m-1)^{\text{ten}}\) Grades, \(A_{1}^{m-1}\), liegen. Oder: „\Sp{Durch jeden Pol \(P\) gehen je \(m(m-1)\) solche besondere Transversalen \(S_{1}(=S)\), deren Schwerpuncte \(A_{1}\) in der Basis selbst liegen, und zwar ihre Schnitte mit irgend einer Curve \((m-1)^{\text{ten}}\) Grades, \(A_{1}^{m-1}\), sind.}“ \Sp{Liegt der Pol \(P\) in der Basis selbst, so wird diese in demselben von der Curve \(A_{1}^{m-1}\) \((m-1)\)-punctig berührt; die Berührung wird \(m\)-punctig, wenn eine jener \(m-1\) Transversalen, welche \(P\) zum Schwerpunct haben, auf die Tangente der Basis in \(P\) fällt, was jedoch nur für eine bestimmte Zahl (nämlich für \(m(m-1)^{2}\)) Pole eintreten kann. Versetzt man den Pol \(P\) nach irgend einer Richtung ins Unendliche, so bleiben von den \(m(m-1)\) Transversalen \(S_{1}\) nur noch \(m\) wahrnehmbar; sie gehen nach derselben Richtung parallel und ihre \(m\) Schwerpuncte \(A_{1}\) liegen in dem der Richtung conjugirten Durchmesser \(D\) und sind dessen Schnitte mit der Basis; die \(m(m-2)\) übrigen Transversalen \(S_{1}\) fallen auf die Gerade \(G_{\infty}\) und ihre Schwerpuncte liegen zu je \(m-2\) in den \(m\) Puncten \(a_{\infty}\) der Basis, so dass also in diesem Falle die Curve \(A_{1}^{m-1}\) aus \(D+(m-2)G_{\infty}\) besteht.} --- Bei dem besonderen Falle, in welchem sich die vorgenannten beiden Curven \(C_{p}^{m}\) und \(A^{m}\) befinden (\emph{a.}), liegen ihre \(m(m-1)\) gemeinschaftlichen Puncte \(A_{1}\) sämmtlich im Pol \(P\), und die Curve \(A_{1}^{m-1}\) zerfällt in ihre \(m-1\) Berührungstangenten in demselben.

\Sp{Wenn insbesondere die Curve \(A^{m}\) die Basis \(C^{m}\) in irgend} \NFolio{S2}{577}\Sp{einem Puncte berührt, so berührt auch die zugehörige Curve \(A_{1}^{m-1}\) im nämlichen Puncte.}

\emph{c.} Bewegt sich der Pol \(P\) in irgend einer festen Geraden \(G\), so bilden die ihm in Bezug auf die gegebene Basis \(C^{m}\) in obigem Sinne (\emph{a.}) entsprechenden Curven \(A^{m}\) eine solche Curven-Schaar \(S(A^{m})\), welche ausser den \(m\) Puncten \(a_{\infty}\) der Basis auch noch den Schwerpunct, etwa \(A_{g}\), der Geraden \(G\) gemein haben, und welche nebstdem die ganze Ebene dergestalt durchziehen, dass durch jeden beliebigen Punct \(\mathfrak{P}\) im Allgemeinen je \(m-1\) derselben gehen, und dass die Basis in jedem ihrer \(m\) Puncte \(a_{\infty}\) von je einer derselben zweipunctig, in ihren \(m\) Schnitten mit der Geraden \(G\) aber von je einer derselben \((m-1)\)-punctig und \Sp{ausserdem noch von \(m(m^{2}-3)\) derselben in je einem anderen Puncte berührt wird.} „\Sp{Zudem haben die \(S(A^{m})\) die obige Curve \(D^{m-1}\)} (I. \emph{b.}) \Sp{zur gemeinsamen Enveloppe, und zwar wird diese von jeder Curve \(A^{m}\) im Allgemeinen in \(2m-3\) verschiedenen Puncten berührt; insbesondere giebt es unter denselben \(4(m-2)\) solche, welche die Curve \(D^{m-1}\) in irgend einem Puncte vierpunctig (also nebstdem nur noch in \(2m-5\) Puncten) berühren.}“ „\Sp{Ferner ist diese Schaar Curven \(S(A^{m})\) so beschaffen, dass irgend eine gegebene Curve \(q^{\text{ten}}\) Grades von \(q(q+1)(m-1)\) derselben berührt wird;}“ also wird insbesondere jede gegebene Gerade von je \(2(m-1)\) derselben berührt.\Fn{\Sp{Bewegt sich der Pol \(P\) statt in der Geraden \(G\) in irgend einer Curve \(n^{\text{ten}}\) Grades \(G^{n}\), so hat die ihm entsprechende Curven-Schaar \(S(A^{m})\) folgende Eigenschaften: \(1^{0}\). Sie haben die \(m\) Puncte \(a_{\infty}\) der Basis gemein. \(2^{0}\). Durch jeden Punct \(P\) der Ebene gehen im Allgemeinen \(n(m-1)\) Curven \(A^{m}\). \(3^{0}\). Die Basis \(C^{m}\) wird in jedem der \(m\) Puncte \(a_{\infty}\) von \(n\) derselben einfach, in ihren \(mn\) Schnitten mit der Curve \(G^{n}\) von je einer derselben \((m-1)\)-punctig und ausserdem von \(nm(m^{2}-3)\) derselben in anderen bestimmten Puncten einfach berührt. \(4^{0}\). Irgend eine gegebene Curve \(q^{\text{ten}}\) Grades \(Q^{q}\) wird im Allgemeinen von \(nq(q+1)(m-1)\) Curven \(A^{m}\) berührt. \(5^{0}\). Die Enveloppe der \(S(A^{m})\) besteht im Ganzen: \(\alpha\)) aus den \(m\) Puncten \(a_{\infty}\); \(\beta\)) aus der Curve \(D^{m-1}\) und zwar wird diese, wie oben, von jeder \(A^{m}\) in \(2m-3\) Puncten berührt, insbesondere giebt es \(4n(m-2)\) solche Curven \(A^{m}\), welche dieselbe in irgend einem Puncte vierpunctig berühren; \(\gamma\)) aus der \((m-1)(m-2)\)-fachen gegebenen Curve \(G^{n}\); und endlich \(\delta\)) aus einer bestimmten Curve \(mn^{\text{ten}}\) Grades, die jedoch von jeder Curve \(A^{m}\) im Allgemeinen in nur einem Puncte berührt wird.} \NPar \Sp{Bewegt sich der Pol \(P\) in der Basis \(C^{m}\) selbst, so wird diese} (abgesehen davon, dass sie im jedesmaligen Pol von den zugehörigen Curven \(A^{m}\) und \(A_{1}^{m-1}\) (\emph{b.}) schon \((m-1)\)-punctig berührt wird, ausserdem) \Sp{von \(m(m^{3}-m^{2}-m-1)\) Curven \(A^{m}\) (und zugehörigen \(A_{1}^{m-1}\)) berührt, und zwar wird sie von \(m(m-1)^{2}\) derselben im jedesmaligen Pol selbst} (also \(m\)-punctig), \Sp{dagegen von \(m(m-2)(m^{2}+1)\) derselben in anderen bestimmten Puncten berührt.}}

\NFolio{S2}{578}Beachtet man, während der Pol \(P\) sich in der Geraden \(G\) bewegt, die je \(m-1\) Transversalen, von welchen er der Schwerpunct ist (I. \emph{b.}), so sind dieselben zusammen alle Transversalen, deren Schwerpuncte in \(G\) liegen; wird jede derselben durch \(S_{g}\) bezeichnet, so hat man den Satz:

„\Sp{Der Ort aller Transversalen \(S_{g}\), deren Schwerpuncte \(A\) in irgend einer gegebenen Geraden \(G\) liegen, ist eine Curve \(m^{\text{ter}}\) Classe \(S_{g}^{m}\) und \(2(m-1)^{\text{ten}}\) Grades, welche die Gerade \(G_{\infty}\) zur \((m-1)\)-fachen Tangente hat, und welche namentlich die Asymptoten \(A_{s}\) der Basis, sowie auch die Gerade \(G\), und zwar diese in ihrem Schwerpuncte \(A_{g}\) berührt.}“

Dieser und der obige erste Satz (\emph{a.}) sind gewissermassen einander entgegenstehend. Durch Hülfe derselben folgen leicht alle nachstehenden Sätze.

III. \emph{a.} „\Sp{Soll die durch die feste Basis \(C^{m}\) gezogene Transversale \(S\) irgend eine andere gegebene Curve \(n^{\text{ter}}\) Classe \(K^{n}\) berühren, so ist der Ort ihres Schwerpunctes \(A\) eine Curve \(mn^{\text{ten}}\) Grades, \(A^{mn}\), welche die \(m\) Puncte \(a_{\infty}\) der Basis zu \(n\)-fachen Puncten und daher mit jeder \(A_{s}\) der Basis je \(n\) parallele Asymptoten \(\mathfrak{A}_{s}\) hat, welche den nach gleicher Richtung gehenden \(n\) Tangenten \(T\) der Basis\Sic{210} in der Art entsprechen, dass die Abstände je zweier zusammengehörigen \(\mathfrak{A}_{s}\) und \(T\) von \(A_{s}\) sich verhalten wie \(m-1:m\).}“

\emph{b.} „\Sp{Soll der Schwerpunct \(A\) der Transversale \(S\) in irgend einer gegebenen Curve \(n^{\text{ten}}\) Grades \(G^{n}\) liegen, so ist ihr Ort eine Curve \(mn^{\text{ter}}\) Classe \(S^{mn}\) und \(n(n-1)(m-1)+2n(m-1)=(m-1)n(n+1)^{\text{ten}}\) Grades, welche die \(m\) Asymptoten \(A_{s}\) der Basis zu \(n\)-fachen und die Gerade \(G_{\infty}\) zur \(n(m-1)\)-fachen Tangente hat; ihre \(n(m-1)\) Berührungspuncte mit der letzteren sind durch die conjugirten Richtungen derjenigen \(n\)-mal \(m-1\) Durchmesser \(D\) der Basis bestimmt, welche beziehlich den \(n\) Asymptoten der gegebenen Curve \(G^{n}\) parallel sind; ihre \(n(n-1)(m-1)\) geradlinigen Asymptoten \(\mathfrak{A}_{s}\) aber haben die conjugirten Richtungen derjenigen Durchmesser der Basis, welche die Curve \(G^{n}\) berühren, und gehen beziehlich durch deren Berührungspuncte, so dass sie dadurch vollkommen bestimmt sind.}“

IV. „\Sp{Der Ort derjenigen Transversale \(S_{1}\), deren Schwerpunct \(A_{1}\) in der Basis \(C^{m}\) selbst liegt} (II. \emph{b.}), \Sp{also mit einem ihrer \(m\) Schnitte \(a\), der \(a_{1}\) heissen soll, zusammmenfällt\Sic{211}, ist eine Curve \(m(m-1)^{\text{ter}}\) Classe \(S_{1}^{m(m-1)}\) und \(m(m^{2}-3)^{\text{ten}}\) Grades, welche die Gerade \(G_{\infty}\) zur \(m(m-2)\)-fachen Tangente und mit der Basis deren \(m\) Asymptoten \(A_{s}\) gemein, jedoch dieselben zugleich zu \((m-1)\)-fachen Tangenten hat, und welche nebstdem} \NFolio{S2}{579}\Sp{die Basis in \(m^{2}(m-2)\) bestimmten anderen Puncten berührt.}“ Ferner: „\Sp{Die \(m(m-2)\) Berührungspuncte der Curve \(S_{1}^{m(m-1)}\) mit der Geraden \(G_{\infty}\) werden durch die conjugirten Richtungen derjenigen Durchmesser der Basis angezeigt, welche zu je \(m-2\) mit ihren \(m\) Asymptoten \(A_{s}\) parallel sind} (I. \emph{b.}); \Sp{die \(m(m-1)^{2}\) geradlinigen Asymptoten der ersteren (worunter jene \(m\) \(A_{s}\) mit inbegriffen) gehen durch diejenigen Puncte \(d_{0}\) der Basis, in welchen diese von einzelnen ihrer Durchmesser \(D_{0}\) berührt wird} (I. \emph{c.}), \Sp{und zwar hat jede Asymptote die dem jedesmaligen Durchmesser conjugirte Richtung, so dass sie bestimmt ist.}“

Die Curve \(S_{1}^{m(m-1)}\) hat mit der Basis \(C^{m}\) im Ganzen
\[m(m-1)\times m(m-1)\]
Tangenten gemein; daraus könnte man schliessen, dass die Basis ebenso viele solche Tangenten, etwa \(S_{1}^{0}\), habe, deren Schwerpuncte \(A_{1}\) in ihr selbst liegen; allein es verhält sich nicht genau so. Sondert man zunächst die \(m\) Asymptoten \(A_{s}\) der Basis, wovon jede für \(m\), also alle für \(m^{2}\) gemeinschaftliche Tangenten zählen, ab, so bleiben noch
\[(m-2)m^{3}\]
solche gemeinschaftliche Tangenten \(S_{1}^{0}\) übrig, deren Berührungspuncte, etwa \(a_{2}\), mit der Basis nicht im Unendlichen liegen, und in Rücksicht dieser entsteht nun die Frage: „\Sp{Bei wievielen derselben fällt der Schwerpunct \(A_{1}\) mit dem Berührungspuncte \(a_{2}\), und bei wievielen fällt er mit einem der \(m-2\) Schnitte \(a\), mit \(a_{1}\), zusammen?}“ Da im Berührungspuncte \(a_{2}\) zwei der \(m\) Schnitte \(a\) vereinigt sind, so habe ich die Wahrscheinlickkeit\Sic{212} beider Fälle nach dem Verhältniss von
\[2:m-2\]
angenommen,\Fn{Einen strengen Beweis für die Richtigkeit oder Unrichtigkeit dieser Annahme überlasse ich Anderen. Für \(m=3\) und \(m=4\), d. h. für die Basen \(C^{3}\) und \(C^{4}\) stimmt die Annahme mit der Wahrheit überein.} woraus sich ergiebt, \Sp{dass von den \((m-2)m^{3}\) Tangenten \(S_{1}^{0}\) der Schwerpunct \(A_{1}\)}
\[(1)\quad 2(m-2)m^{2}\text{-mal in }a_{2};\text{ und }(2)\quad (m-2)^{2}m^{2}\text{-mal in einem }a_{1}\]
\Sp{liegen muss.} Wenn aber der Schwerpunct \(A_{1}\) im Berührungspunct \(a_{2}\) liegt, \Sp{so muss die Curve \(S_{1}^{m(m-1)}\) daselbst nothwendig die \(S_{1}^{0}\) und somit auch die Basis \(C^{m}\) berühren,} so dass also \(S_{1}^{0}\) in diesem Falle (als Berührungs-Tangente) für zwei gemeinschaftliche Tangenten zählt, im Sinne von \Go{or-II38-s17}{§ 17} eine \(S_{2}^{0}\) ist, \Sp{und folglich der Schwerpunct \(A_{1}\) nur halb so oft, als eben angegeben worden (1), also nur}
\[(m-2)m^{2}\text{-mal in }a_{2}\tag{1*}\] \NFolio{S2}{580}\Sp{fällt.} Danach reduciren sich die \((m-2)m^{3}\) Tangenten \(S_{1}^{0}\) auf
\[(m-2)(m-1)m^{2},\]
und mit diesen verhält es sich so:

„\Sp{Die gegebene Basis \(C^{m}\) hat im Allgemeinen ausser den Asymptoten}

\emph{a}) \Sp{\((m-2)m^{2}\) solche Tangenten, deren Schwerpunct \(A_{1}\) mit dem Berührungspunct \(a_{2}\) zusammenfällt; und}

\emph{b}) \Sp{\((m-2)^{2}m^{2}\) solche Tangenten, deren Schwerpunct \(A_{1}\) in einem ihrer \(m-2\) Schnitte \(a\), in \(a_{1}\), liegt.}“\Fn{Wahrscheinlich können durch die \(m^{2}(m-2)\) Puncte \(a_{2}\) Curven \(m(m-2)^{\text{ten}}\) Grades gehen; und alsdann gehen auch durch die \((m-2)^{2}m^{2}\) Puncte \(a_{1}\) Curven \((m-2)^{2}m^{\text{ten}}\) Grades. Für die Basen dritten und vierten Grades ist es der Fall.}

\noindent Uebrigens verhält es sich mit den \(m\) Asymptoten \(A_{s}\) ebenso. Da jede \(A_{s}\) für \(m\) gemeinschaftliche Tangenten zählt, so müssen auch \(m\) Schwerpuncte \(A_{1}\) in ihr und zugleich in der Basis \(C^{m}\) liegen; und zwar vertheilen sich dieselben nach dem Verhältniss von \(2:m-2\), nämlich 2 sind im Berührungspuncte \(a_{2}(=a_{\infty})\) vereinigt, woselbst sich zugleich die beiden Curven berühren, und die \(m-2\) anderen fallen in die \(m-2\) Schnitte \(a\) von \(A_{s}\) und \(C^{m}\).

\Sp{Somit findet für die gesammten \(m(m-1).m(m-1)\) gemeinschaftlichen Tangenten \(S_{1}^{0}\) dieselbe Reduction und Vertheilung statt; nämlich sie reduciren sich auf}
\[m(m-1)^{3},\]
\Sp{und von diesen liegt der Schwerpunct \(A_{1}\)}
\[(\alpha.)\quad m(m-1)^{2}\text{-mal in }a_{2};\text{ und }(\beta.)\quad m(m-2)(m-1)^{2}\text{-mal in }a_{1}.\]

Hierbei und mehr noch oben (I. \emph{b.}) stellt sich für die Asymptote \(A_{s}\) das Eigenthümliche heraus, dass ihr Schwerpunct, d. h. der Schwerpunct ihrer \(m\) gemeinschaftlichen Puncte \(a\) mit der Basis \(C^{m}\), \Sp{unbestimmt} ist, in ihr liegen kann, wo man will; wogegen bei jeder mit \(A_{s}\) parallelen Transversale \(S\) der Schwerpunct \Sp{bestimmt}, nämlich im Unendlichen, in \(a_{\infty}\), liegt. Dies erklärt sich einfach aus dem Umstande, dass man sich bei \(A_{s}\) die zwei in ihrem Berührungspuncte \(a_{2}\) vereinigten Puncte, etwa \(a_{\infty}\) und \(a_{\infty}'\), nach entgegengesetzten Richtungen im Unendlichen denken kann, wobei sodann jeder beliebige Punct in \(A_{s}\) als in der Mitte zwischen ihnen liegend, also als ihr Schwerpunct anzusehen ist, was somit auch den Schwerpunct aller \(m\) Puncte \(a\) unbestimmt macht. Ebenso ist der Schwerpunct der Asymptote \(A_{s}\) \Sp{bestimmt} oder \Sp{unbestimmt}, wenn sie die Basis im Puncte \(a_{\infty}\) beziehlich \Sp{dreipunctig} oder \Sp{vierpunctig} berührt.

V. „\Sp{Der Ort der Schwerpuncte \(A_{0}\) aller Tangenten \(S_{0}\) der Basis \(C^{m}\), dieselben als Transversalen \(S\) angesehen, ist eine Curve \(m(m^{2}-m-1)^{\text{ten}}\) Grades, \(A_{0}^{m(m^{2}-m-1)}\), welche die \(m\) Puncte} \NFolio{S2}{581}\Sp{\(a_{\infty}\) der Basis zu \((m^{2}-m-1)\)-fachen Puncten hat, und zwar mit dem einen Zweige daselbst die Basis berührt, dagegen mit den \(m^{2}-m-2\) übrigen schneidet, und welche ferner die Basis in den nämlichen vorgenannten \((m-2)m^{2}\) Puncten \(a_{2}\) berührt und in den \((m-2)^{2}m^{2}\) Puncten \(a_{1}\) schneidet} (IV.). \Sp{Danach hat die Ortscurve mit der Basis deren \(m\) Asymptoten \(A_{s}\) gemein, aber mit jeder \(A_{s}\) noch \(m^{2}-m-2\) andere Asymptoten \(\mathfrak{A}_{s}\) parallel, welche den mit derselben \(A_{s}\) parallelen \(m^{2}-m-2\) Tangenten \(T\) der Basis so entsprechen, dass die Abstände der zusammengehörigen \(\mathfrak{A}_{s}\) und \(T\) von \(A_{s}\) sich verhalten wie \(m-1:m\).}“

VI. „\Sp{Der Ort der Schwerpuncte \(A_{d}\) aller Durchmesser \(D\) der gegebenen Basis \(C^{m}\), dieselben als \(S\) angesehen, ist (ausser den Asymptoten der Basis) eine Curve \(m(m-2)^{\text{ten}}\) Grades, \(A_{d}^{m(m-2)}\), welche die \(m\) Puncte \(a_{\infty}\) der Basis zu \((m-2)\)-fachen Puncten und daher mit jeder \(A_{s}\) der letzteren je \(m-2\) parallele Asymptoten \(\mathfrak{A}_{s}\) hat, die den mit derselben \(A_{s}\) parallelen \(m-2\) Durchmessern \(D\)} (I. \emph{b.}) \Sp{in der Art entsprechen, dass die Abstände der zusammengehörigen \(\mathfrak{A}_{s}\) und \(D\) von \(A_{s}\) sich verhalten wie \(m-1:m\); und welche ferner die Enveloppe aller Durchmesser, die Curve \(D^{m-1}\), in denselben Puncten \(a_{0}\) berührt, in welchen diese von den \(m\) Asymptoten \(A_{s}\) der Basis berührt wird} (I. \emph{b.}).“ Die \(m(m-2)\times m\) gemeinschaftlichen Puncte der Curven \(A_{d}^{m(m-2)}\) und \(C^{m}\) sind die Schwerpuncte \(A_{d}\) ebenso vieler Durchmesser der letzteren; und da \(m(m-2)\) derselben in die \(m\) Puncte \(a_{\infty}\) fallen, so zeigen die \(m(m-1)(m-2)\) übrigen die Zahl derjenigen Durchmesser an, deren Schwerpuncte in der Basis, aber nicht im Unendlichen liegen. Dasselbe Resultat ergiebt sich auch, wenn man die \(m(m-1)^{2}\) gemeinschaftlichen Tangenten der Curven \(S_{1}^{m(m-1)}\) (IV.) und \(D^{m-1}\) berücksichtigt; denn werden von diesen die \((m-1)\)-fach gezählten Asymptoten \(A_{s}\) weggelassen, so sind die \(m(m-1)(m-2)\) übrigen gerade die genannten Durchmesser. Also:

„\Sp{Die gegebene Basis \(C^{m}\) hat im Allgemeinen \(m(m-1)(m-2)\) solche Durchmesser, deren Schwerpuncte in ihr selbst, aber nicht im Unendlichen liegen, und durch diese Schwerpuncte können Curven \((m-1)(m-2)^{\text{ten}}\) Grades gehen.}“

In Betracht der Durchmesser \(D\) und ihrer Enveloppe \(D^{m-1}\) ist noch der folgende Satz hinzuzufügen:

„\Sp{Wird durch denjenigen Punct \(a_{0}\), in welchem jeder Durchmesser \(D\) der Basis \(C^{m}\) die Enveloppe \(D^{m-1}\) berührt, die dem Durchmesser conjugirte Transversale \(\mathfrak{S}(=S)\) gezogen, so ist ihr Ort eine Curve \((2m-3)^{\text{ter}}\) Classe, \(\mathfrak{S}^{2m-3}\), und \(4(m-2)^{\text{ten}}\)} \NFolio{S2}{582}\Sp{Grades, welche die Gerade \(G_{\infty}\) zur \(2(m-2)\)-fachen Tangente hat und namentlich auch die \(m\) Asymptoten der Basis berührt.}“

VII. Werden die vorstehenden Sätze auf die einfachsten Basen, \(C^{3}\) und \(C^{4}\), bezogen, so ergeben sich noch viele Folgerungen aus denselben; wie z. B. die nachstehenden.

\emph{a.} Für die Basis \(C^{3}\) sind die meisten Sätze bereits schon oben (\Go{or-II38-s15}{§ 15}) unter anderem Gesichtspuncte betrachtet worden; hier soll nur noch Einiges bemerkt werden. Nach (IV.) soll die Ortscurve \(\mathrm{S}_{1}^{6}\Sic{213}\) die Basis \(C^{3}\) in \((3-2)3^{2}=9\) Puncten \(a_{2}\) berühren, welche zugleich die Schwerpuncte \(A_{1}\) der zugehörigen Tangenten \(S_{1}^{0}\) sind; und ferner soll von \((3-2)^{2}.3^{2}=9\) anderen Tangenten \(S_{1}^{0}\) der Schwerpunct \(A_{1}\) zugleich im (einzigen) Schnittpuncte \(a_{1}\) derselben liegen. Diese 2 mal 9 Tangenten \(S_{1}^{0}\) reduciren sich aber auf die 9 Wendetangenten \(\mathfrak{W}\) der \(C^{3}\), so dass in jedem Wendepunct \(\mathfrak{w}\) ein \(a_{2}\) und ein \(a_{1}\) zugleich liegen (vergl. \Go{or-II38-s15}{§ 15}, II. 2) --- Nach (V.) ist der Ort der Schwerpuncte \(A_{0}\) aller Tangenten \(S_{0}\) eine Curve fünfzehnten Grades \(A_{0}^{15}\), welche die drei Puncte \(a_{\infty}\) der Basis \(C^{3}\) zu fünffachen Puncten hat und daselbst mit je einem Zweige die Basis berührt, so dass sie mit dieser daselbst 18 Puncte gemein hat und sie nebstdem in ihren \(9\mathfrak{w}\) dreipunctig berührt, also mit ihr die \(9\mathfrak{W}\) gemein hat. Der Schwerpunct \(A_{0}\) jeder Tangente \(S_{0}\) liegt im ersten Drittels-Punct vom Berührungspuncte aus. Die Mitte jeder Tangente \(S_{0}\) heisse \(M\). \Sp{Der Ort aller \(M\) ist ebenfalls eine Curve fünfzehnten Grades \(M^{15}\), welche die 3 Puncte \(a_{\infty}\) zu fünffachen Puncten hat, mit dem einen Zweige daselbst die \(C^{3}\) berührt und mit dieser nebstdem die \(9\mathfrak{w}\) und zugehörigen \(9\mathfrak{W}\) gemein hat.} Daher folgt: „\Sp{In der Ebene einer Curve dritten Grades \(C^{3}\) giebt es im Allgemeinen 120 solche Puncte \(P\) (ausser den \(3a_{\infty}\) und \(9\mathfrak{w}\)), wovon jeder \(A_{0}\) und \(M\) zugleich,} d. h. \Sp{der Drittels- oder Schwerpunct einer und die Mitte einer anderen Tangente zugleich ist.}“ --- Nach (VI.) ist der Ort der Schwerpuncte \(A_{d}\) aller Durchmesser \(D\) eine Curve dritten Grades \(A_{d}^{3}\), welche mit \(C^{3}\) parallele Asymptoten hat; daher sind die Asymptoten-Dreiecke, \(3\mathfrak{A}_{s}\) und \(3A_{s}\), beider Curven ähnlich und ähnlichliegend, \Sp{und zwar haben sie den Schwerpunct gemein, somit zugleich zum Aehnlichkeitspunct, und zudem verhalten sich ihre entsprechenden Seiten wie \(1:3\); und ferner berührt die Curve \(A_{d}^{3}\) die Seiten des Asymptoten-Dreiecks der Basis in ihren Mitten \(a_{0}\) und hat ihre eigenen Asymptoten zugleich zu Wendetangenten.} U. s. w.

\emph{b.} Bei der Basis \(C^{4}\) kann unter anderem Folgendes hervorgehoben werden. Nach (IV.) ist der Ort aller \(S_{1}\), deren Schwerpuncte \(A_{1}\) in \(C^{4}\) selbst liegen, eine Curve zwölfter Classe \(S_{1}^{12}\) und zweiundfünfzigsten Grades, \NFolio{S2}{583}welche mit der Basis ausser deren Asymptoten \((4-2)4^{3}=128\) Tangenten \(S_{1}^{0}\) gemein hat, aber von denen 32 Paare zusammenfallen, nur 32 Tangenten \(S_{2}^{0}\) bilden, bei welchen der Schwerpunct \(A_{1}\) im Berührungspuncte \(a_{2}\) liegt, und über welche das Weitere bereits oben (\Go{or-II38-s17}{§ 17}) steht; wogegen bei den \((4-2)^{2}.4^{2}=64\) übrigen \(S_{1}^{0}\) der Schwerpunct \(A_{1}\) sich in einem der zwei Schnitte, \(a\) oder \(a_{1}\), befindet. Bezeichnet man den Berührungspunct jeder der letzteren Tangenten durch \(\alpha\) und die zwei Schnitte durch \(\beta\) und \(\gamma\) und nimmt an, der Schwerpunct \(A_{1}\) liege in \(\beta\), so muss \(\beta\) zwischen \(\alpha\) und \(\gamma\) liegen, und zwar muss die Strecke \(\beta\gamma=2\beta\alpha\) sein. Also: „\Sp{Eine beliebige Curve vierten Grades \(C^{4}\) hat im Allgemeinen 64 solche Tangenten, bei denen die beiden Schnitte \(\beta\) und \(\gamma\) auf gleicher Seite vom Berührungspuncte \(\alpha\) liegen, und wobei der eine Schnitt gerade dreimal so weit vom Berührungspunct abliegt, wie der andere, \(\alpha\gamma=3\alpha\beta\).}“ \Sp{Durch die 64 Puncte \(a_{1}\) (oder \(\beta\)) können Curven sechzehnten Grades gehen.} --- Die Schwerpuncte \(A_{0}\) aller Tangenten \(S_{0}\) der \(C^{4}\) liegen in einer Curve vierundvierzigsten Grades (V.). Der Ort der Schwerpuncte \(A_{d}\) aller Durchmesser \(D\) ist eine Curve achten Grades \(A_{d}^{8}\), welche die 4 Puncte \(a_{\infty}\) und die drei Schnitte der drei Paar conjugirten Durchmesser der Basis (\Go{or-II38-s17}{§ 17}) zu Doppelpuncten hat. Es giebt (ausser den \(4A_{s}\)) 24 solche Durchmesser \(D\), deren Schwerpuncte \(A_{d}\) in \(C^{4}\) selbst liegen, und durch die 24 \(A_{d}\) können Curven sechsten Grades gehen (VI.).

\Sp{Bemerkung.} Durch Projection erhalten die vorstehenden Sätze ein allgemeineres Ansehen; nämlich an die Stelle des betrachteten Schwerpunctes tritt ein „\Sp{mittlerer harmonischer Punct}“, welcher übrigens auf die Art zu bestimmen ist, wie bereits \Name{Poncelet} in seiner interessanten Abhandlung „\emph{sur les centres de moyennes harmoniques}“ (Bd. 3. S. 213 d. \Name{Crelle}'schen Journ.) gezeigt hat.

\Head{\SecKey{II38-s26}§ 26.}
I. Die \(m\) Schnitte \(a\), \(b\), \(c\), \(d\), \(\ldots\) der Basis \(C^{m}\) und irgend einer Transversalen \(S\) begrenzen in der letzteren \(\frac{1}{2}m(m-1)\) Strecken \(ab\), \(ac\), \(ad\), \(\ldots\), \(bc\), \(bd\), \(\ldots\), \(cd\), \(\ldots\); die Mitte jeder Strecke heisse \(Q\). Jede Strecke ist rücksichtlich ihrer Mitte eine einfache Sehne, etwa \(s\) (statt \(S\)) (\Go{or-II38-s13}{§ 13}), und somit liegen in jeder Transversale \(S\) im Allgemeinen \(\frac{1}{2}m(m-1)\) einfache Sehnen \(s\) und ebenso viele Mitten \(Q\). Wenn insbesondere \(S\) die Basis berührt, so liegt eine Mitte \(Q\) im Berührungspunct, etwa \((ab)\), und \(m-2\) Paare fallen zusammen. Ist ferner insbesondere \(S\) einer Asymptote \(A_{s}\) der Basis parallel, so hat man sich \(m-1\) Puncte \(Q\) als in \(a_{\infty}\) liegend zu denken; und fällt \(S\) auf \(A_{s}\), so liegen \(2(m-2)\) Puncte \(Q\) in \(a_{\infty}\), ein anderer Punct \(\mathrm{Q}\Sic{214}\) aber, nämlich die Mitte der im Berührungspuncte \(a_{\infty}\) vereinigten \NFolio{S2}{584}zwei Puncte \(a\) und \(b\), bleibt hierbei unbestimmt, er kann jeder beliebige Punct in \(A_{s}\) sein (vergl. \Go{or-II38-s25}{§ 25}, IV.); die noch übrigen \(\frac{1}{2}(m-2)(m-3)\) Puncte \(Q\) sind bestimmt, wie zuvor. Wird \(S\) ins Unendliche versetzt, soll \(S=G_{\infty}\) sein, so sind die Puncte \(Q\) unbestimmt, weil die Richtung von \(G_{\infty}\) unbestimmt ist; sobald aber die Richtung von \(G_{\infty}\) festgestellt wird, so sind auch alle \(\frac{1}{2}m(m-1)\) Puncte \(Q\) bestimmt, nämlich durch Hülfe der \(m\) Asymptoten \(A_{s}\) der Basis. Diese Unbestimmtheit der Richtung von \(G_{\infty}\) bewirkt, dass jeder nach irgend einer gegebenen Richtung in \(G_{\infty}\) liegende Punct \(Q_{\infty}\) nach Belieben als die Mitte von jeder durch die Puncte \(a_{\infty}\), \(b_{\infty}\), \(c_{\infty}\), \(d_{\infty}\), \(\ldots\) begrenzten \(\frac{1}{2}m(m-1)\) Strecken angesehen werden kann. --- Mit Bezug auf alle diese Umstände hat man folgende Sätze:

II. \emph{a.} „\Sp{Wird die beliebige Transversale \(S\) sich selbst parallel bewegt, so beschreiben ihre \(\frac{1}{2}m(m-1)\) Mitten \(Q\) insgesammt eine Curve \(\frac{1}{2}m(m-1)^{\text{ten}}\) Grades, \(Q^{\frac{1}{2}m(m-1)}\), und \(m(m-1)(m-2)^{\text{ter}}\) Classe, welche \(\frac{1}{8}m(m-1)(m-2)(m-3)\) Doppelpuncte \(Q_{2}\), sowie \(m(m-1)\) auch die Basis berührende \((m-2)\)-fache Tangenten hat, und deren Asymptoten \(\mathfrak{A}_{s}\) beziehlich durch die \(\frac{1}{2}m(m-1)\) gegenseitigen Schnitte der \(m\) Asymptoten \(A_{s}\) der Basis gehen und zu diesen mit der Richtung von \(S\) zugeordnet harmonisch sind, so dass, wenn etwa \(A_{s}\) und \(B_{s}\) zwei Asymptoten der Basis sind, welche dieselbe in \(a_{\infty}\) und \(b_{\infty}\) berühren und irgend eine der parallelen Transversalen \(S\) in \(a_{1}\) und \(b_{1}\) schneiden, dass dann die aus dem Schnitte \(A_{s}B_{s}\) durch die Mitte \(Q_{1}\) der Strecke \(a_{1}b_{1}\) gezogene Gerade \(\mathfrak{A}_{s}\) eine Asymptote der Ortscurve ist und sie in der Mitte \(Q_{\infty}\) der Strecke \(a_{\infty}b_{\infty}\) berührt.}“ Uebrigens werden alle anderen Tangenten der Ortscurve durch eine gleiche Construction erhalten. \Sp{Denkt man sich in irgend zwei Schnitten, etwa \(a\) und \(b\), von \(S\) und \(C^{m}\) die Tangenten \(A\) und \(B\) der letzteren, so berührt die aus dem Schnitt \(AB\) durch die Mitte \(Q\) der Strecke \(ab\) gehende Gerade \(\mathfrak{A}\) die Ortscurve in \(Q\).}

„\Sp{Bewegt sich die Transversale \(S\) insbesondere einer Asymptote \(A_{s}\) der Basis parallel, so wird die Ortscurve um einen Grad niedriger, oder vielmehr so besteht sie aus der Asymptote \(A_{s}\) und aus einer Curve \(\frac{1}{2}m(m-1)-1=\frac{1}{2}(m+1)(m-2)^{\text{ten}}\) Grades, welche die \(A_{s}\) zur \((m-2)\)-fachen Asymptote hat, und zwar dieselbe im Puncte \(a_{\infty}\) mit \(m-2\) Zweigen berührt, die somit einander daselbt\Sic{215} ebenfalls berühren.}“

\emph{b.} „\Sp{Giebt man der Transversale \(S\) nach einander alle Richtungen, so entsteht eine Curven-Schaar, \(S(Q^{\frac{1}{2}m(m-1)})\), welche die ganze Ebene so bedecken, dass durch jeden Punct \(P\) im Allgemeinen \NFolio{S2}{585}je \(\frac{1}{2}m(m-1)\) derselben gehen.}“\Fn{Diejenigen Puncte \(P\), durch welche eine Curve weniger geht, liegen in der Enveloppe \(E^{z}\) der Curven-Schaar, welche von jeder der letzteren in \(\frac{1}{4}m^{2}(m-1)^{2}\) Puncten berührt wird. \Sp{Woraus besteht diese Enveloppe \(E^{z}\), oder welche Eigenschaften hat dieselbe?} --- Besteht sie nicht aus zwei getrennten Theilen, nämlich 1) aus dem Ort aller Doppelpuncte \(Q_{2}\) der Curven-Schaar, etwa aus einer Curve \(x^{\text{ten}}\) Grades \(Q_{2}^{x}\), und zwar diese doppelt genommen; und 2) aus dem Ort der Mitten \(Q_{0}\) aller derjenigen einfachen Sehnen \(\mathfrak{S}\) der Basis, welche die Berührungspuncte paralleler Tangenten der letzteren verbinden (vergl. \Go{or-II38-s15}{§ 15}, IV. u. \Go{or-II38-s21}{§ 21}, I.), [welchen Ort ich als vom \(m(m+1)(m-2)^{\text{ten}}\) Grade, als \(Q_{0}^{m(m+1)(m-2)}\) gefunden habe]? Demnach bestände die Enveloppe \(E^{z}\) aus \(2Q_{2}^{x}+Q_{0}^{m(m+1)(m-2)}\), und jede Curve \(Q^{\frac{1}{2}m(m-1)}\) der obigen Schaar hätte \(\frac{1}{8}m(m-1)(m-2)(m-3)\) Doppelpuncte \(Q_{2}\) in \(Q_{2}^{x}\), was für \[\frac{1}{4}m(m-1)(m-2)(m-3)\] Berührungen zählte, und somit müsste der andere Theil, \(Q_{0}^{m(m+1)(m-2)}\), von jeder Curve \(Q^{\frac{1}{2}m(m-1)}\) in \(\frac{1}{2}m(m-1)(2m-3)\) Puncten berührt werden. \NPar Für die Basis \(C^{3}\) bestände \(E^{z}\) nur allein aus \(Q_{0}^{12}\) (\Go{or-II38-s15}{§ 15}, IV.) und diese würde von jeder \(Q^{3}\) in 9 Puncten \(Q_{0}\) berührt. \NPar Für die Basis \(C^{4}\), wo \(Q_{2}^{z}\Sic{216}=Q_{2}^{10}\) (\Go{or-II38-s17}{§ 17}), wäre \(E^{z}=2Q_{2}^{10}+Q_{0}^{40}\), und jede Curve \(Q^{6}\) hätte 3 Doppelpuncte \(Q_{2}\) in \(Q_{2}^{10}\) und berührte die Curve \(Q_{0}^{40}\) in 30 Puncten \(Q_{0}\).} Während die Transversale \(S\) ihre Richtung ändert, drehen sich die \(\frac{1}{2}m(m-1)\) Asymptoten \(\mathfrak{A}_{s}\) der veränderlichen Curve \(Q^{\frac{1}{2}m(m-1)}\) um die festen Schnittpuncte der \(m\) Asymptoten \(A_{s}\) der Basis und bilden ebenso viele unter sich projectivische Strahlenbüschel, welche theils perspectivisch, theils schief liegen, also theils perspectivische Durchschnitte \(G\) haben und theils Kegelschnitte \(K^{2}\) erzeugen; nämlich jeder Strahlbüschel ist mit \(2(m-2)\) anderen perspectivisch und mit \(\frac{1}{2}(m-2)(m-3)\) befindet er sich in schiefer Lage. Die genannten \(G\) und \(K^{2}\) haben unter sich ebenfalls mannigfaltige Beziehungen, welche jedoch hier ausser Acht gelassen werden.

III. \emph{a.} „\Sp{Wird die Transversale \(S\) um einen in ihr beliebig gewählten Pol \(P\) herumbewegt, so beschreiben die \(\frac{1}{2}m(m-1)\) Mitten \(Q\) eine Curve \(m(m-1)^{\text{ten}}\) Grades \(Q^{m(m-1)}\) und \((m-1)^{2}m^{\text{ter}}\) Classe, welche den Pol \(P\) zum \(\frac{1}{2}m(m-1)\)-fachen Punct und nebstdem noch \(\frac{3}{8}m(m-1)(m-2)(m-3)\) Doppelpuncte \(Q_{2}\) hat, sowie ferner in jedem der \(m\) Puncte \(a_{\infty}\) der Basis \(C^{m}\) sich selbst \((m-1)\)-mal berührt, so dass sie nur \(m\) Asymptoten \(\mathfrak{A}_{s}\) hat, aber jede derselben \((m-1)\)-fach zu zählen ist, und zwar sind diese Asymptoten beziehlich den Asymptoten \(A_{s}\) der Basis parallel und liegen halb so weit vom Pol ab wie diese, so dass also die beiden Asymptoten-\(m\)-Seite, \(m\mathfrak{A}_{s}\) und \(mA_{s}\), ähnlich sind, den Pol \(P\) zum Aehnlichkeitspunct haben und ihre entsprechenden Dimensionen sich verhalten wie \(1:2\).}“ „\Sp{Liegt der Pol \(P\) insbesondere in der Basis selbst, so zerfällt die Ortscurve in zwei Theile \(Q^{m}+Q^{m(m-2)}\). Die Curve} \NFolio{S2}{586}\Sp{\(Q^{m}\) ist der Basis ähnlich und mit ihr ähnlich liegend; beide berühren einander im Pol \(P\), der ihr Aehnlichkeitspunct ist, und ihre entsprechenden Dimensionen verhalten sich wie \(1:2\); so dass also ihre Asymptoten parallel sind und nach diesem Verhältniss vom Pol abstehen. Die andere Curve \(Q^{m(m-2)}\) hat den Pol zum \(\frac{1}{2}(m+1)(m-2)\)-fachen Punct, sowie die \(m\) Asymptoten \(\mathfrak{A}_{s}\) der ersten Curve \(Q^{m}\) zu \((m-2)\)-fachen Asymptoten; und nebstdem hat sie noch}
\[\frac{1}{8}(3m+1)(m-2)(m-3)(m-4)\]
\Sp{Doppelpuncte \(Q_{2}\).}“

\emph{b.} \Sp{Soll die Ortscurve \(Q^{m(m-1)}\) durch irgend einen gegebenen Punct \(\mathfrak{P}\) gehen und ihren Pol \(P\) in einer gegebenen Geraden \(G\) haben, so finden \(\frac{1}{2}m(m-1)\) Lösungen statt.} Oder: \Sp{Bewegt sich der Pol \(P\) in einer festen Geraden \(G\), so ist die ihm entsprechende Curven-Schaar \(S(Q^{m(m-1)})\) so beschaffen, dass durch jeden Punct \(\mathfrak{P}\) der Ebene im Allgemeinen je \(\frac{1}{2}m(m-1)\) derselben gehen, und dass jede gegebene Gerade \(G\) von je \(m(m^{2}-3)\) derselben berührt wird.} Die Enveloppe dieser Curven-Schaar enthält dieselben Bestandtheile, wie die vorige (II. \emph{b.} Note), aber ausserdem noch verschiedene andere Theile.

IV. Die in den vorstehenden Sätzen genannten Doppelpuncte \(Q_{2}\) (II. \emph{a.} u. III. \emph{a.}) zeigen diejenigen Transversalen \(S\) an, in welchen von den \(\frac{1}{2}m(m-1)\) Strecken irgend zwei, etwa \(ad\) und \(bc\), dieselbe Mitte \(Q_{2}\) haben, und somit nach der früheren Erklärung und Bezeichnung eine durch den jedesmaligen Pol \(P\) gehende Doppelsehne \(S_{2}\) bilden. Daher:

\emph{a.} „\Sp{Der Ort aller Doppelsehnen \(S_{2}\) einer gegebenen Curve \(m^{\text{ten}}\) Grades \(C^{m}\) ist eine Curve \(\frac{3}{8}m(m-1)(m-2)(m-3)^{\text{ter}}\) Classe}
\[S_{2}^{\frac{3}{8}m(m-1)(m-2)(m-3)},\]
\Sp{welche die Gerade \(G_{\infty}\) zur \(\frac{1}{4}m(m-1)(m-2)(m-3)\)-fachen, sowie auch jede Asymptote der Basis zur vielfachen Tangente hat,}\Fn{Zu wievielfachen Tangenten hat sie jede Asymptote \(A_{s}\) der Basis? Etwa zu \((m-2)(m-3)\)-fachen? und berührt sie jede \(\frac{1}{2}(m-2)(m-3)\)-mal im Puncte \(a_{\infty}\), so dass sie dieselbe zugleich zur \(\frac{1}{2}(m-2)(m-3)\)-fachen Asymptote hat, und nebstdem in ebenso vielen, nicht im Unendlichen liegenden Puncten berührt?} \Sp{und welche namentlich auch die \(\frac{1}{2}m(m-2)(m^{2}-9)\) Doppeltangenten der Basis berührt.}“ Die Richtungen, nach welchen die \(\frac{1}{4}m(m-1)(m-2)(m-3)\) Berührungspuncte der Ortscurve und der Geraden \(G_{\infty}\) liegen, werden erhalten, wenn man zu je 4 der \(m\) Asymptoten \(A_{s}\) der Basis \(C^{m}\) gleicherweise drei Paar harmonische Strahlen \(X\) und \(X_{1}\), \(Y\) und \(Y_{1}\), \(Z\) und \(Z_{1}\) construirt, wie oben zu den \(4A_{s}\) der Basis \(C^{4}\) (\Go{or-II38-s17}{§ 17}, S. 48). Durch jeden beliebigen Pol \(P\) gehen im Allgemeinen \NFolio{S2}{587}\(\frac{3}{8}m(m-1)(m-2)(m-3)\) Doppelsehnen \(S_{2}\); liegt der Pol in \(G_{\infty}\), so sind nur noch ein Drittel derselben wahrnehmbar, indem die übrigen auf \(G_{\infty}\) fallen. \Sp{Liegt der Pol \(P\) irgendwo in der Basis, so ist er selbst ein Endpunct, etwa \(a\), von \(\frac{1}{2}(2m+1)(m-2)(m-3)\) Doppelsehnen, deren Mitten \(Q_{2}\) in der obigen Ortscurve \(Q^{m}\) liegen} (III, \emph{a.}), \Sp{sowie auch in einer anderen Curve \((m-1)(m-3)^{\text{ten}}\) Grades, welche die \(Q^{m}\) im Pol \(\frac{1}{2}(m+2)(m-3)\)-punctig berührt.}

\emph{b.} „\Sp{Der Ort der Mitten \(Q_{2}\) aller Doppelsehnen \(S_{2}\) der gegebenen Basis \(C^{m}\) ist eine Curve \(\frac{1}{4}m(m+1)(m-2)(m-3)^{\text{ten}}\) Grades}
\[Q_{2}^{\frac{1}{4}m(m+1)(m-2)(m-3)},\]
\Sp{welche die Asymptoten \(A_{s}\) der Basis zu vielfachen}
\[[\frac{1}{2}(m-2)(m-3)\text{-fachen?}]\]
\Sp{Asymptoten hat und die Gerade \(G_{\infty}\) nebstdem in denselben Puncten schneidet, in denen diese von der Ortscurve der \(S_{2}\) berührt wird, und welche ferner insbesondere auch durch die Mitten der Doppeltangenten der Basis geht.}“

Liegt von den \(\frac{1}{2}m(m-1)\) Mitten \(Q\) einer Transversale \(S\) irgend eine, die \(Q_{1}\) heissen soll, in der Basis selbst (ohne dass die zugehörige Strecke gleich 0 ist), z. B. liegt die Mitte \(Q_{1}\) der Strecke \(ac\) im Schnitt \(b\), und wird dabei, wie früher (\Go{or-II38-s15}{§ 15}, II.), die Transversale oder die einfache Sehne \(ac\) durch \(S_{1}\) bezeichnet, so ergiebt sich durch die obigen Sätze ferner leicht der folgende Satz:

\emph{c.} „\Sp{Der Ort aller einfachen Sehnen \(S_{1}\) der gegebenen Basis \(C^{m}\), deren Mitten \(Q_{1}\) in der Basis selbst liegen, ist eine Curve \(m(m-1)(m-2)^{\text{ter}}\) Classe}
\[S_{1}^{m(m-1)(m-2)},\]
\Sp{welche die Gerade \(G_{\infty}\) zur \(\frac{1}{2}m(m-1)(m-2)\)-fachen Tangente, sowie auch die \(m\) Asymptoten \(A_{s}\) der Basis zu \(2(m-2)\)-fachen Tangenten und zu \((m-2)\)-fachen Asymptoten hat, und welche die Basis in ihren \(3m(m-2)\) Wendepuncten berührt.}“ Die Richtungen, nach welchen die Berührungspuncte dieser Curve und der Geraden \(G_{\infty}\) liegen, sind gleicherweise durch die Asymptoten der Basis bestimmt, wie früher bei der Basis \(C^{3}\) (\Go{or-II38-s15}{§ 15}, II. 5); nämlich die in jedem durch irgend drei Asymptoten der Basis \(C^{m}\) gebildeten Dreiecke aus den Ecken durch die Mitten der Gegenseiten gezogenen drei Strahlen sind nach drei jener Berührungspuncte gerichtet. Ebenso ist der Berührungspunct, \(s\), jeder Sehne \(S_{1}\) mit der Ortscurve hier auch durch dieselbe einfache Construction zu finden, wie dort (\Go{or-II38-s15}{§ 15}, II. 7). --- Durch jeden beliebigen Pol \(P\) gehen \(m(m-1)(m-2)\) Sehnen \(S_{1}\); \Sp{ihre \(m(m-1)(m-2)\) Mitten \(Q_{1}\) liegen allemal in irgend einer Curve \((m-1)(m-2)^{\text{ten}}\)} \NFolio{S2}{588}\Sp{Grades \(Q_{1}^{(m-1)(m-2)}\).} Liegt der Pol \(P\) in der Basis selbst, so ist er \Sp{einerseits die Mitte \(b=Q_{1}\) von \(\frac{1}{2}(m+1)(m-2)\) Sehnen \(ac=S_{1}\) und andererseits ein Endpunct \(a\) von \((m+1)(m-2)\) anderen Sehnen \(S_{1}\); die \((m+1)(m-2)\) Mitten der letzteren liegen in der obigen Curve \(Q^{m}\)} (III. \emph{a.}), welche die Basis in \(P\) berührt. Liegt ferner der Pol \(P\) im Unendlichen, in \(G_{\infty}\), so sind nur noch \(\frac{1}{2}m(m-1)(m-2)\) Sehnen \(S_{1}\) wahrnehmbar (indem ebenso viele auf \(G_{\infty}\) fallen), \Sp{und durch ihre Mitten \(Q_{1}\) können Curven \(Q_{1}^{\frac{1}{2}(m-1)(m-2)}\) gehen.} Bewegt sich \(P\) in der Geraden \(G_{\infty}\), so entsteht eine Curven-Schaar \(S(Q_{1}^{\frac{1}{2}(m-1)(m-2)})\). \Sp{So oft eine dieser Curven die Basis berührt, wobei zwei der genannten Sehnen \(S_{1}\) in eine, \(S_{1}^{0}\), zusammenfallen, ist diese eine Asymptote der Curve \(S_{1}^{m(m-1)(m-2)}\) und berührt sie im entsprechenden Pol \(P\); zudem hat jede solche Sehne \(S_{1}^{0}\) die Eigenschaft, dass die in ihren Endpuncten \(a\), \(c\) und in ihrer Mitte \(b\) an die Basis gelegten Tangenten \(A\), \(C\) und \(B\) sich in irgend einem Puncte \(\mathfrak{P}\) treffen.} --- 1) \Sp{Welche Enveloppe hat die Curven-Schaar \(S(Q_{1}^{\frac{1}{2}(m-1)(m-2)})\)?} 2) \Sp{Von welchem Grade ist die Curve \(S_{1}^{m(m-1)(m-2)}\)?}

V. Es folgt weiter:

\emph{a.} „\Sp{Der Ort aller Transversalen \(S\) in Bezug auf die gegebene Basis \(C^{m}\), welche eine ihrer Mitten \(Q\) in einer gegebenen Geraden \(G\) haben, oder schlechthin, der Ort aller einfachen Sehnen \(ab=S\), deren Mitten in der gegebenen Geraden \(G\) liegen, ist eine Curve \(m(m-1)^{\text{ter}}\) Classe}
\[S^{m(m-1)}\]
\Sp{und \(m(m^{2}-3)^{\text{ten}}\) Grades, welche die Geraden \(G\) und \(G_{\infty}\) zu \(\frac{1}{2}m(m-1)\)-fachen Tangenten, sowie zudem noch}
\[\frac{1}{4}m(m+1)(m-2)(m-3)\]
\Sp{Doppeltangenten hat, und welche insbesondere auch die \(m\) Asymptoten der Basis nebst deren \(m\) Tangenten in ihren Schnitten mit \(G\), sowie ferner auch die Basis selbst in \(m(m+2)(m-2)\) bestimmten Puncten berührt.}“ \Sp{Nämlich die genannten Doppeltangenten bestehen aus denjenigen Doppelsehnen \(S^{2}\Sic{217}\) der Basis, deren Mitten \(Q^{2}\Sic{218}\) in \(G\) liegen, und die Ortscurve berührt die Basis in den Berührungspuncten \(a_{0}\) aller derjenigen Tangenten-Sehnen \(ba_{0}\)} (\Go{or-II38-s21}{§ 21}, I.), \Sp{welche ihre Mitte gleichfalls in \(G\) haben. Die Ortscurve berührt die Gerade \(G\) in \(\frac{1}{2}m(m-1)\) Puncten und schneidet sie also noch in \(m(m+1)(m-2)\) anderen Puncten \(Q_{0}\); ihre Tangenten in diesen Puncten \(Q_{0}\) sind solche besondere Sehnen \(ab=\mathfrak{S}(=S)\), in deren Endpuncten \(a\), \(b\) die Tangenten \(A\), \(B\) an die Basis parallel sind und sich in einem Puncte auf \(G_{\infty}\) treffen; und gleicherweise \NFolio{S2}{589}sind die Tangenten der Ortscurve in ihren}
\[m(m+1)(m-2)\]
\Sp{Schnitten mit der Geraden \(G_{\infty}\), also ihre geradlinigen Asymptoten, solche Sehnen \(ab\), in deren Endpuncten die Tangenten an die Basis sich auf der Geraden \(G\) treffen, so dass also in diesem Betracht zwischen \(G\) und \(G_{\infty}\) Reciprocität stattfindet.}

\emph{b.} „\Sp{Der Ort aller derjenigen Transversalen \(S\) der gegebenen Basis \(C^{m}\), welche eine ihrer Mitten \(Q\) in einer gegebenen Curve \(n^{\text{ten}}\) Grades \(G^{n}\) haben, ist eine Curve \(nm(m-1)^{\text{ter}}\) Classe, welche die Gerade \(G_{\infty}\) zur \(\frac{1}{2}nm(m-1)\)-fachen Tangente hat, und von welcher ferner angegeben werden kann, wieviele Doppeltangenten sie habe, wie oft sie die Curven \(C^{m}\) und \(G^{n}\) berühre,} u. s. w.“

\emph{c.} „\Sp{Der Ort der \(\frac{1}{2}m(m-1)\) Mitten \(Q\) derjenigen Transversale \(S\) der Basis \(C^{m}\), welche eine gegebene Curve \(n^{\text{ter}}\) Classe \(K^{n}\) berührt, ist eine Curve \(nm(m-1)^{\text{ten}}\) Grades, welche mit jeder der \(m\) Asymptoten der Basis \(n\) parallele, aber zugleich \((m-1)\)-fache Asymptoten hat,} u. s. w.“

\emph{d.} „\Sp{Der Ort der Mitten \(Q_{0}\) aller solchen einfachen Sehnen \(ab=\mathfrak{S}\) der Basis \(C^{m}\), in deren Endpuncten \(a\), \(b\) die Tangenten \(A\), \(B\) parallel sind, oder der Ort desjenigen Poles \(Q_{0}\), dessen innere Polare \(J^{m-1}\) die Basis in irgend zwei Puncten \(a\), \(b\) berührt} (\Go{or-II38-s21}{§ 21}, I.), \Sp{ist eine Curve \(m(m+1)(m-2)^{\text{ten}}\) Grades}
\[Q_{0}^{m(m+1)(m-2)},\]
\Sp{welche die Basis in ihren \(3m(m-2)\) Wendepuncten berührt und ihre \(m\) Puncte \(a_{\infty}\) zu \((m+1)(m-2)\)-fachen Puncten, also mit jeder \(A_{s}\) der Basis ebenso viele parallele Asymptoten hat, die beziehlich in der Mitte zwischen \(A_{s}\) und den mit ihr parallelen Tangenten der Basis liegen.}“ Demzufolge giebt es im Allgemeinen \(m(m-2)(m^{2}-7)\) solche Sehnen \(\mathfrak{S}\), welche ihre Mitte \(Q_{0}\) in der Basis selbst, aber weder in einem der Puncte \(a_{\infty}\) noch in einem Wendepunct derselben haben. (Für \(m=3\) kommt \(6\mathfrak{S}\) oder \(6Q_{0}\), wie \Go{or-II38-s15}{§ 15}, IV.) Hier entsteht die Frage: \Sp{Welches ist der Ort, \(\mathfrak{S}^{x}\), aller Sehnen \(\mathfrak{S}\)?}\Fn{Bei einem Versuch, diesen Ort zu bestimmen, fand ich \(x=\frac{1}{2}m(m-1)(2m-3)\).} Der Berührungspunct jeder Sehne \(\mathfrak{S}\) mit der Ortscurve \(\mathfrak{S}^{x}\) ist übrigens durch dieselbe einfache Bedingung bestimmt, wie oben (\Go{or-II38-s15}{§ 15}, IV.) bei der Basis \(C^{3}\).

VI. Der Ort der Mitten \(Q\) aller Transversalen \(S\), welche die Basis \(C^{m}\) berühren, also aller Tangenten der letzteren, zerfällt in drei Theile, wovon der eine die Basis selbst ist und nur die im Berührungspunct, etwa \(a_{0}\), liegende eine Mitte enthält; dagegen enthält ein anderer Theil \NFolio{S2}{590}die Mitten, etwa \(T_{0}\) (statt \(Q\)), derjenigen \(m-2\) Strecken, welche zwischen dem Berührungspunct \(a_{0}\) und den \(m-2\) Schnitten \(b\), \(c\), \(d\), \(\ldots\) liegen [wobei eigentlich in jedem \(T_{0}\) ein Paar \(Q\) vereint sind (I.)]; und der dritte Theil enthält die Mitten \(T(=Q)\) der von diesen \(m-2\) Schnitten begrenzten Strecken. Somit liegen in jeder Tangente \(m-2\) Mitten \(T_{0}\) und \(\frac{1}{2}(m-2)(m-3)\) Mitten \(T\); ihre respectiven Oerter aber sind folgende:

\(\alpha\). „\Sp{Der Ort der Mitten \(T_{0}\) rücksichtlich aller Tangenten der gegebenen Basis \(\mathrm{C}^{m}\Sic{219}\) ist eine Curve \(m(m+2)(m-2)^{\text{ten}}\) Grades}
\[T_{0}^{m(m^{2}-4)},\]
\Sp{welche die \(m\) Puncte \(a_{\infty}\) der Basis zu \(m(m-1)\)-fachen Puncten und jede \(A_{s}\) derselben zur \((m-2)\)-fachen Asymptote hat,} d. h., \Sp{welche jede \(A_{s}\) der Basis in deren Punct \(a_{\infty}\) mit \(m-2\) Zweigen berührt und mit \((m+1)(m-2)\) anderen Zweigen schneidet, und welche ferner mit der Basis deren \(3m(m-2)\) Wendepuncte und Wendetangenten gemein hat, sowie jede Doppeltangente derselben in ihrer Mitte berührt.}“ Daraus folgt: „\Sp{Eine beliebige Curve \(C^{m}\) hat im Allgemeinen \(m(m+4)(m-2)(m-3)\) solche Tangenten, bei welchen ein Schnittpunct \(b\) in der Mitte zwischen dem Berührungspunct \(a_{0}\) und einem anderen Schnittpunct \(c\) liegt.}“

\(\beta\). „\Sp{Der Ort der Mitten \(T\) aller Tangenten der Basis \(C^{m}\) ist eine Curve \(m(m+1)(m-2)(m-3)^{\text{ten}}\) Grades}
\[T^{m(m+1)(m-2)(m-3)},\]
\Sp{welche die \(m\) Puncte \(a_{\infty}\) der Basis zu \((m+1)(m-2)(m-3)\)-fachen Puncten hat, durch die Berührungspuncte ihrer \(\frac{1}{2}m(m-2)(m^{2}-9)\) Doppeltangenten geht und nebstdem jede dieser Doppeltangenten in \(2(m-4)\) Puncten berührt.}“ Folgerung: „\Sp{Eine beliebige Curve \(C^{m}\) hat im Allgemeinen \(m(m-2)(m-3)(m^{2}-m-4)\) solche Tangenten, bei welchen von den \(m-2\) Schnitten irgend zwei, \(c\) und \(d\), gleich weit von einem dritten, \(b\), oder vom Berührungspunct, \(a_{0}\), abstehen; wobei jedoch der letztere Fall für 2 zu zählen ist.}“

Für die Basis \(C^{3}\) hat man als Ort der Mitten \(T_{0}\) aller Tangenten eine Curve \(T_{0}^{12}\), wie oben (\Go{or-II38-s15}{§ 15}, IV.).

Bei der Basis \(C^{4}\) sind die Ortscurven \(T_{0}^{48}\) und \(T^{40}\), und es folgt:

(\(\alpha^{0}\).) „\Sp{Eine beliebige Curve vierten Grades \(C^{4}\) hat im Allgemeinen 64 solche Tangenten, bei welchen einer der beiden Schnitte, etwa \(b\), in der Mitte zwischen dem anderen \(c\) und dem Berührungspuncte \(a_{0}\) liegt.}“ Und

(\(\beta^{0}\).) „\Sp{Dieselbe Curve muss \(64:2=32\) solche Tangenten haben, bei welchen die beiden Schnitte \(b\) und \(c\) gleich weit vom} \NFolio{S2}{591}\Sp{Berührungspunct \(a_{0}\) abstehen (wie \Go{or-II38-s17}{§ 17}).}“ Also: \Sp{Die Ortscurve \(T^{40}\) hat die 4 Puncte \(a_{\infty}\) der Basis \(C^{4}\) zu zehnfachen Puncten, geht durch die 56 Berührungspuncte ihrer 28 Doppeltangenten und berührt dieselbe in den oben näher beschriebenen 32 Puncten \(P^{0}\)} (\Go{or-II38-s17}{§ 17}).

Ist \(m>4\), so wird die Basis \(C^{m}\) von der Ortscurve der \(T\) (ausser den im Satze (\(\beta\).) namhaft gemachten Puncten noch) in \(x\) Puncten berührt und in \(y\) Puncten geschnitten, wobei
\[2x+y=m(m-2)(m-3)(m^{2}-m-4)\]
sein muss: \Sp{Wie sind diese zwei Zahlen \(x\) und \(y\) zu finden?} [Ist nicht \(y=(m-4)x\)? wie ein gewisser Wahrscheinlichkeits-Grund es erheischt. Dann wäre
\[x=m(m-3)(m^{2}-m-4)\text{ und }y=m(m-3)(m-4)(m^{2}-m-4),\]
\Sp{und die Basis \(C^{m}\) hätte \(m(m-3)(m^{2}-m-4)\) solche Tangenten, bei welchen zwei Schnitte \(c\) und \(d\) gleich weit vom Berührungspunct \(a_{0}\) abständen, und ferner \(m(m-3)(m-4)(m^{2}-m-4)\) solche Tangenten, bei welchen ein Schnitt \(b\) in der Mitte zwischen zwei anderen \(c\) und \(d\) läge.}]

VII. In der gegebenen Basis \(C^{m}\) giebt es auch solche besondere Transversalen, bei welchen der Schwerpunct \(A\) ihrer \(m\) Schnitte (\Go{or-II38-s25}{§ 25}) mit einer ihrer \(\frac{1}{2}m(m-1)\) Mitten \(Q\) zusammenfällt. Jede solche Transversale heisse \(S_{a}\) und ihr Schwerpunct \(Q_{a}\); so sind die respectiven Oerter derselben
\[S_{a}^{\frac{1}{2}m(m-1)^{2}}\text{ und }Q_{a}^{\frac{1}{2}m(m+1)(m-2)},\]
d. h.: „\Sp{Bei einer beliebigen Curve \(C^{m}\) ist der Ort derjenigen Transversale \(S_{a}\), deren Schwerpunct \(Q_{a}\) in der Mitte zwischen irgend zwei Schnitten liegt, eine Curve \(\frac{1}{2}m(m-1)(m-1)^{\text{ter}}\) Classe und der Ort des Schwerpunctes ist eine Curve}
\[\frac{1}{2}m(m+1)(m-2)^{\text{ten}}\]
\Sp{Grades.}“

Für die Basis \(C^{3}\) sind danach die Ortscurven: \(S_{a}^{6}\) und \(Q_{a}^{6}\); die erste ist die obige Curve \(S_{1}^{6}\) (\Go{or-II38-s15}{§ 15}, II.), und die andere bedeutet die doppelte Basis \(C^{3}\), indem in der That jeder Punct in \(C^{3}\) die Mitte \((=Q_{a})\) zweier Sehnen \(S_{1}\) ist (\Go{or-II38-s15}{§ 15}).

Bei der Basis \(C^{4}\) sind die Ortscurven: \(S_{a}^{18}\) und \(Q_{a}^{20}\); aber jede ist eine doppelte Curve, indem hier jede Transversale \(S_{a}\) eine Doppelsehne \(S_{2}\) ist, und daher zwei Mitten \(Q\) im Schwerpuncte \(Q_{a}\) liegen; die einfachen Oerter sind somit nur \(S_{a}^{9}\) und \(Q_{a}^{10}\), wie wir sie bereits aus \Go{or-II38-s17}{§ 17} kennen. --- Für \(m>4\) hören diese Reductionen der Ortscurven auf.

Bei der Basis \(C^{5}\) hat man: \(S_{a}^{40}\) und \(Q_{a}^{45}\). Die Basis hat mit der ersten 800 Tangenten \(S_{a}^{0}(=S_{a})\) und mit der anderen 225 Puncte \(Q_{a}^{0}\) \NFolio{S2}{592}\((=Q_{a})\) gemein. Nimmt man an, \(Q_{a}\) liege in der Mitte zwischen den Schnitten \(a\) und \(b\), so ist er zugleich der Schwerpunct der drei übrigen Schnitte \(c\), \(d\) und \(e\); und wird der Berührungspunct jeder \(S_{a}^{0}\) mit \(C^{5}\) durch \(B_{0}\) bezeichnet, so können folgende verschiedene Umstände stattfinden.

\emph{A.} In Betreff der 800 \(S_{a}^{0}\) sind drei Fälle möglich, entweder liegen:

\(\alpha\)) etwa \(c\) und \(d\) (oder \(ce\) oder \(de\)) in \(B_{0}\), oder

\(\beta\)) etwa \(a\) und \(e\) (oder \(ac\), \(ad\), \(bc\), \(bd\), \(be\)) in \(B_{0}\), oder

\(\gamma\)) \(a\) und \(b\) in \(B_{0}\) und somit auch \(Q_{a}^{0}\) in \(B_{0}\); und

\emph{B.} In Betracht der 225 \(Q_{a}^{0}\) sind 2 Fälle möglich; entweder liegt:

\(\delta\)) \(Q_{a}^{0}\) in \(e\) (oder \(c\), \(d\)) und ist nicht allein die Mitte von \(ab\), sondern auch von \(cd\), so dass die zugehörige \(S_{a}=S_{2}\) wird, oder

\(\varepsilon\)) \(Q_{a}^{0}\) in \(a\) und \(b\) vereint, also in \(B_{0}\), wie Fall (\(\alpha\Sic{220}\).), so dass die zugehörige \(S_{a}=S_{a}^{0}\) wird, d. h. die \(C^{5}\) in \((ab)=Q_{a}^{0}\) berührt.

\noindent Dabei entsteht die Frage: \Sp{Wie oft tritt jeder dieser Fälle ein?} und namentlich: \Sp{Wieviele der 225 Puncte \(Q_{a}^{0}\) gehören dem Falle (\(\delta\)) und wieviele dem Falle (\(\varepsilon\)) an?} Der Fall (\(\delta\)) enthält die oben (\Go{or-II38-s19}{§ 19}) verlangten Puncte und bestätigt die dortige Angabe über ihre Anzahl. --- Analoge Fragen sind bei der allgemeinen Basis \(C^{m}\) zu stellen.

\Head{\SecKey{II38-s27}§ 27.}
Durch Projection gehen die vorigen Sätze (\Go{or-II38-s26}{§ 26}) in solche andere Sätze über, bei welchen die betrachteten Mitten \(Q\) durch gewisse harmonische Puncte \(N\) vertreten werden, nämlich bei welchen nebst der Basis \(C^{m}\) noch irgend eine Gerade \(G\) gegeben ist (dort war es \(G_{\infty}\)), und wobei dann zu dem Schnitt \(R\) der Transversale \(S\) und dieser Geraden \(G\) in Bezug auf je zwei der \(m\) Schnitte \(a\), \(b\), \(c\), \(d\), \(\ldots\) von \(S\) und \(C^{m}\) der vierte harmonische Punct \(N\) genommen wird.

Es können aber in der Transversale ferner auch harmonische Puncte auf andere Weise bestimmt werden, wie z. B. so, dass man zu je drei ihrer \(m\) Schnitte \(a\), \(b\), \(c\), \(d\), \(\ldots\) mit \(C^{m}\) die drei vierten harmonischen Puncte \(N\) nimmt (\Go{or-II38-s11}{§ 11}, III.), wodurch man in jeder Transversale im Ganzen \(\frac{1}{2}m(m-1)(m-2)\) Puncte \(N\) erhält. Und wird sodann die Transversale geeigneten Bedingungen unterworfen, so gelangt man zu neuen Curven, sowie zu neuen Eigenschaften der Basis \(C^{m}\). Ich muss mich jedoch darauf beschränken, hier nur einige leichtere Resultate kurz mitzutheilen.

I. Es kann verlangt werden, dass von den \(m\) Schnitten \(a\), \(b\), \(c\), \(d\), \(\ldots\) irgend vier unter sich harmonisch sein sollen. Dies führt zu dem folgenden Satze:

\NFolio{S2}{593}„\Sp{Der Ort derjenigen Transversale \(S\), welche eine gegebene Curve \(m^{\text{ten}}\) Grades \(C^{m}\) in irgend 4 harmonischen Puncten schneidet, ist eine Curve \(\frac{1}{4}m(m-1)(m-2)(m-3)^{\text{ter}}\) Classe,}
\[S^{\frac{1}{4}m(m-1)(m-2)(m-3)},\]
\Sp{welche die Basis in jedem ihrer Wendepuncte mit je \(m-3\) Zweigen, sowie nebstdem (wenn \(m>4\)) noch in vielen anderen Puncten berührt.}“ Der Berührungspunct jeder \(S\) mit der Ortscurve ist durch Hülfe der in den vier harmonischen Schnittpuncten an die Basis gelegten vier Tangenten leicht zu construiren. Aufgabe: \Sp{Den Grad der Ortscurve zu bestimmen.}

\Sp{Bei der Basis \(C^{4}\) ist demnach der Ort der Geraden \(S\), welche dieselbe in 4 harmonischen Puncten \(abcd\) schneidet, eine Curve sechster Classe \(S^{6}\), welche die Basis in ihren 24 Wendepuncten berührt.} Die \(12.6=72\) gemeinschaftlichen Tangenten beider Curven bestehen daher nur aus den 24 Wendetangenten der Basis, indem jede für 3 zählt. \Sp{Die Curve \(S^{6}\) ist vom dreissigsten Grad; sie hat daher mit der Basis ausser jenen 24 Berührungspuncten noch 72 Puncte (Schnitte) \(a_{0}(=a)\) gemein, und ihre Tangente \(S\) in jedem dieser \(a_{0}\) schneidet die Basis ausser daselbst in drei solchen Puncten \(b\), \(c\), \(d\), (die mit \(a_{0}\) harmonisch sind und) deren zugehörige Tangenten \(B\), \(C\), \(D\) sich in irgend einem Puncte \(p\) treffen. Durch die 72 Puncte \(a_{0}\) können Curven achtzehnten Grades gehen.} „\Sp{Welche Lage haben die 72 Puncte \(p\)?}“ --- Besteht insbesondere die Basis \(C^{4}\) aus 4 Geraden \(A\), \(B\), \(C\) und \(D\), so zerfällt die Ortscurve \(S^{6}\) in die dem Vierseit \(ABCD\) eingeschriebenen drei harmonischen Kegelschnitte. (Entwickelung der Abhängigkeit geometrischer Gestalten von einander. § 43.) Gleicherweise ergeben sich specielle Resultate, wenn die Basis \(C^{4}\) aus \(C^{2}+2C^{1}\) oder \(C^{2}+C_{1}^{2}\) oder \(C^{3}+C^{1}\) besteht.

\Sp{Bei der Basis \(C^{5}\) ist die Ortscurve \(=S^{30}\); sie berührt die Basis in jedem ihrer 45 Wendepuncte mit zwei Zweigen, und nebstdem berührt sie dieselbe noch in 165 anderen Puncten \(a\).} Daher:

„\Sp{Eine beliebige Curve fünften Grades hat im Allgemeinen 165 solche harmonische Tangenten, bei welchen der Berührungspunct \(a\) und die drei Schnittpuncte \(b\), \(c\), \(d\) harmonisch sind.}“

Bei der Basis \(C^{m}\) findet man auf diese Weise ausser den Wendetangenten
\[\frac{1}{4}m(m-2)(m-3)[m(m-1)^{2}-36]\]
solche Tangenten, bei welchen von den \(m-1\) Puncten, nämlich dem Berührungspunct \(a\) und den \(m-2\) Schnitten \(b\), \(c\), \(d\), \(\ldots\), irgend 4 harmonisch \NFolio{S2}{594}sind, wobei jedoch jeder Fall, wo sich \(a\) unter den harmonischen Puncten befindet, für 2 zu zählen ist, so dass, wenn die Zahl der Fälle, welche \(a\) enthalten, durch \(x\) und die ohne \(a\) durch \(y\) bezeichnet werden, dann \(2x+y\) der vorstehenden Zahl gleich ist. Dabei wird die Basis von der Ortscurve in den \(x\) Puncten \(a\) berührt. --- \Sp{Diese Zahlen \(x\) und \(y\) zu bestimmen.}

II. Wird die gegebene Basis \(C^{4}\) von einer Tangente \(S\) in \(a\) berührt und in \(b\), \(c\) geschnitten, und denkt man sich zu diesen 3 Puncten die 3 vierten harmonischen Puncte \(\alpha\), \(\beta\), \(\gamma\) und zwar so, dass
\[ab\alpha c;\quad abc\beta;\quad a\gamma bc\]
harmonisch sind:

„\Sp{So ist der Ort des Punctes \(\alpha\) eine Curve zweiunddreissigsten Grades, welche die Basis in ihren Wendepuncten dreipunctig berührt und durch die Berührungspuncte ihrer Doppeltangenten geht} (s. S. 541 Note).“ Und

„\Sp{So ist der gemeinsame Ort der beiden Puncte \(\beta\) und \(\gamma\) eine Curve vierundsechzigsten Grades, welche die Basis in jedem ihrer 24 Wendepuncte mit zwei Zweigen dreipunctig, sowie in jedem der 56 Berührungspuncte ihrer 28 Doppeltangenten (zweipunctig) berührt.}“ Daraus folgt ferner:

„\Sp{Dass die Curve vierten Grades \(C^{4}\) im Allgemeinen 64 solche Tangenten hat, bei welchen der eine Schnittpunct, \(b\), in der Mitte zwischen dem anderen, \(c\), und dem Berühungspunct\Sic{221}, \(a\), liegt (wie \Go{or-II38-s26}{§ 26}, VI. \(\alpha^{0}\)), und dass diese besonderen Tangenten den Asymptoten der genannten Curve vierundsechzigsten Grades parallel sind.}“

Wird die gegebene Basis \(C^{5}\) von einer Tangente \(S\) in \(a\) berührt und in \(b\), \(c\), \(d\) geschnitten und bestimmt man die drei Puncte \(\delta\), \(\gamma\), \(\beta\) so, dass
\[ab\delta c;\quad ab\gamma d;\quad ac\beta d\]
harmonisch sind:

„\Sp{So ist der gemeinsame Ort der 3 Puncte \(\beta\), \(\gamma\), \(\delta\) eine Curve \(x^{\text{ten}}\) Grades, welche die Basis in jedem ihrer 45 Wendepuncte mit zwei Zweigen dreipunctig berührt und dieselbe in den \(165.3=495\) Schnitten (\(b\), \(c\), \(d\)) der vorgenannten 165 harmonischen Tangenten} (I.), \Sp{sowie in den 240 Berührungspuncten ihrer 120 Doppeltangenten schneidet, und welche ferner auch diese Doppeltangenten doppelt berührt. Jede Tangente der Basis, bei welcher irgend zwei der drei Schnitte \(b\), \(c\) und \(d\) gleich weit vom Berührungspunct \(a\) abstehen, ist einer Asymptote der genannten Ortscurve parallel.}“ --- \Sp{Den Grad \(x\) zu bestimmen.}

III. Durch jede 4 in einer Geraden liegenden Puncte, nach ihrer \NFolio{S2}{595}Reihenfolge \(a\), \(b\), \(c\) und \(d\), sind drei verschiedene (von mir sogenannte) Puncten-Systeme (Involutions-Systeme) bestimmt, indem man dieselben auf drei Arten als zwei Paar conjugirte Puncte ansehen kann, nämlich
\[1.\quad ab\text{ und }cd;\quad 2.\quad ad\text{ und }bc;\quad 3.\quad ac\text{ und }bd.\]
Die zu beiden Paaren jedes Systems gehörigen harmonischen Puncte, beziehlich \(x\) und \(x_{1}\), \(y\) und \(y_{1}\), \(z\) und \(z_{1}\), wobei \(axbx_{1}\) und \(cxdx_{1}\), \(aydy_{1}\) und \(bycy_{1}\), \(azcz_{1}\) und \(bzdz_{1}\) harmonisch sind (\Go{or-II38-s17}{§ 17}), habe ich „\Sp{Asymptoten-Puncte}“ und die beiden ersten Systeme, bei denen die Asymptoten-Puncte reell sind, „\Sp{hyperbolisch}“, dagegen das dritte (3.), bei welchem dieselben imaginär sind, „\Sp{elliptisch}“ genannt.

Denkt man sich zu je 4 der \(m\) Puncte \(a\), \(b\), \(c\), \(d\), \(\ldots\), welche die gegebene Basis \(C^{m}\) mit irgend einer Transversale \(S\) gemein hat, die drei Paar Asymptoten-Puncte \(x\) und \(x_{1}\), \(y\) und \(y_{1}\), \(z\) und \(z_{1}\), so hat man im Ganzen
\[\frac{1}{8}m(m-1)(m-2)(m-3)=\mu\text{ Paare, oder }\frac{1}{4}m(m-1)(m-2)(m-3)=2\mu\]
einzelne Asymptoten-Puncte, von denen jeder durch \(X\) bezeichnet werden soll.

„\Sp{Wird die Transversale \(S\) um einen in ihr beliebig gewählten Pol \(P\) herumbewegt, so beschreiben die \(2\mu\) Puncte \(X\) insgesammt eine Curve \(3\mu^{\text{ten}}\) Grades}
\[X^{\frac{3}{8}m(m-1)(m-2)(m-3)},\]
\Sp{welche den Pol \(P\) zum \(\mu\)-fachen Punct hat,} u. s. w.“

Es kann solche besondere Transversalen \(S_{x}(=S)\) geben, bei welchen ein Asymptoten-Punct mit einem ihrer \(m\) Schnittpuncte zusammenfällt, z. B. der Schnitt \(e\) kann \(x\) sein, so dass \(aebx_{1}\) und \(cedx_{1}\) harmonisch sind, also das durch die Paare \(a\) und \(b\), \(c\) und \(d\) bestimmte Puncten-System den Schnitt \(e\) zum Asymptoten-Punct hat, oder diese 5 Schnitte Involution bilden.

„\Sp{Der Ort derjenigen Transversale \(S_{x}\), bei welcher ein Asymptoten-Punct \(X\) in der Basis \(C^{m}\) selbst liegt, oder von deren \(m\) Schnitten irgend 5 Involution bilden, ist eine Curve}
\[S_{x}^{\frac{3}{8}m(m-1)(m-2)(m-3)(m-4)}.\text{“}\]

Rücksichtlich aller dieser Transversalen \(S_{x}\), welche einen Asymptoten-Punct \(x\) in einem Schnitt \(e\) (aber nicht in einem Berührungspunct) der Basis haben, kann gefragt werden: „\Sp{Welchen Ort hat der dem \(x(=e)\) zugehörige andere Asymptoten-Punkt \(x_{1}\)?}“ Dieser Ort wird irgend eine Curve \(n^{\text{ten}}\) Grades \(X_{1}^{n}\) sein; ihre Schnitte mit der Basis \(C^{m}\) bestimmen diejenigen \Sp{einzelnen} Transversalen \(S_{xx_{1}}\), welche ein Paar conjugirter Asymptoten-Puncte \(x\) und \(x_{1}\) in der Basis haben. Die Beantwortung der Aufgabe wird erleichtert, wenn zuvor die folgende gelöst ist: \NFolio{S2}{596}\Sp{Wenn in jeder Tangente \(S\) der Basis \(C^{m}\) zu dem Berührungspunct \(a\) in Bezug auf je zwei der \(m-2\) Schnitte \(b\), \(c\), \(d\), \(\ldots\) der vierte harmonische Punct \(\alpha\) gedacht wird, so soll der gemeinsame Ort aller dieser Puncte \(\alpha\) bestimmt werden.}

\Sp{Bemerkung.} Ich will hier noch bemerken, dass ich einige in dieser Abhandlung aufgestellten Sätze nicht genügend bewiesen habe, so dass dieselben möglicherweise fehlerhaft sein können. Sollte dies der Fall sein, so mag die Neuheit und Schwierigkeit des Gegenstandes, zumal im Vergleich mit der von mir befolgten synthetischen Betrachtungsweise, mich einigermaassen entschuldigen. Namentlich in den drei letzten Paragraphen habe ich mir einige gewagte Schlüsse erlaubt; so z. B. um den Satz (V. \emph{d.}) in \Go{or-II38-s26}{§ 26} zu erhalten. Ist dieser Satz nicht allgemein wahr, so sind auch mehrere ihm vorhergehende Sätze nicht in allen Theilen richtig.

\selectlanguage{german}\frenchspacing
\UnitStart{II39}{No. 39}{39. Aufgaben zur vorstehenden Abhandlung (1854)}
\Source{\emph{J.~reine angew. Math.} 47 (1854), pp.~106--108}
\PaperTitle{\NFolio{S2}{599}Aufgaben und Sätze, bezüglich auf die vorstehende Abhandlung.}
Zu den in der Abhandlung bereits gelegentlich aufgeworfenen zahlreichen Fragen mögen hier noch folgende hinzugefügt werden.

\SecKey{II39-s1}1. Wenn eine Curve vierten Grades einen Mittelpunct \(\mathfrak{M}\) haben und durch gegebene 9 Puncte \(p\) gehen soll: welches ist dann der Ort von \(\mathfrak{M}\)? Und: Wieviele Curven vierten Grades, welche Mittelpuncte haben, gehen durch 10 gegebene Puncte \(p\)? (\Go{or-II39-s5}{§ 5} und vergl. \Go{or-II39-s7}{§ 7}). --- Die analogen Fragen bei höheren Curven.

\SecKey{II39-s2}2. Wieviele Durchmesser \(D\) hat die Curve vierten Grades, welche mit ihrer conjugirten Richtung irgend einen gegebenen Winkel \(\alpha\) bilden? Wieviele, wo \(\alpha=90^{0}\)? Für \(\alpha=0\) sind es die 4 Asymptoten (\Go{or-II38-s17}{§ 17}).

\SecKey{II39-s3}3. Wieviele Paare conjugirter Durchmesser hat die Curve \(m^{\text{ten}}\) Grades \(C^{m}\)? Der Kegelschnitt \(C^{2}\) hat unendlich viele; die \(C^{3}\) hat ein Paar; die \(C^{4}\) hat 3 Paar (\Go{or-II38-s17}{§ 17}); wie geht es weiter?

\SecKey{II39-s4}4. Welches ist in Bezug auf eine gegebene Basis dritten Grades \(C^{3}\) der Ort desjenigen Poles \(P\), dessen beide Polaren \(A^{2}\) und \(J^{2}\) einander berühren (\Go{or-II38-s15}{§ 15})? --- Die entsprechende Frage bei höheren Basen.

\SecKey{II39-s5}5. Werden aus einem festen Punct \(P\) beliebige Transversalen \(S\) durch eine gegebene Curve \(m^{\text{ten}}\) Grades \(C^{m}\) gezogen, und an diese in den \(m\) Schnitten \(a\), \(b\), \(c\), \(\ldots\) die Tangenten \(A\), \(B\), \(C\), \(\ldots\) gelegt, die einander in \(\frac{1}{2}m(m-1)\) Puncten \(Q\) schneiden, so ist der Ort dieser Puncte irgend eine Curve \(x^{\text{ten}}\) Grades \(Q^{x}\). Und werden aus jedem Puncte \(P\) einer festen Geraden \(G\) an dieselbe gegebene Curve \(C^{m}\) die \(m(m-1)\) Tangenten gezogen, deren Berührungspuncte im Ganzen \(\frac{1}{2}m(m-1)[m(m-1)-1]\) Berührungssehnen \(\mathfrak{S}\) bestimmen, so ist der Ort dieser Sehnen eine Curve \(x^{\text{ter}}\) Classe \(\mathfrak{S}^{x}\). In beiden Fällen hat \(x\) denselben Werth. Die Zahl \(x\) zu finden. --- Für \(m=3\) ist \(x=9\) (\Go{or-II38-s15}{§ 15}).

\SecKey{II39-s6}\NFolio{S2}{600}6. Den Ort derjenigen Transversale \(S\) zu finden, welche eine gegebene Curve \(m^{\text{ten}}\) Grades in irgend drei Paar Puncten schneidet, die zu einem Puncten-System gehören (Involution bilden).

\SecKey{II39-s7}7. In \Go{or-II38-s15}{§ 15}, II S. 532 Note wurde bemerkt, dass die beiden Polaren \(A^{2}\) und \(J^{2}\) desselben Poles \(P\) in Bezug auf die gegebene Basis \(C^{3}\) Kegelschnitte jeder Art sein können, je nach der Lage des Poles gegen den dort näher beschriebenen Kegelschnitt \(E^{2}\). In der That können dieselben nicht allein Ellipsen, Hyperbeln oder Parabeln sein, sondern als solche auch jede beliebige Form haben; und zwar verhält es sich damit näher, wie folgt.

\emph{a.} \Sp{Sollen die Polaren \(A^{2}\) und \(J^{2}\) Parabeln sein, so ist der Ort des Poles \(P\) die Curve \(E^{2}\).} \emph{b.} \Sp{Sollen dieselben gleichseitige Hyperbeln sein, so ist der Ort des Poles eine bestimmte Gerade \(H\).} \emph{c.} \Sp{Sollen dieselben Kreise sein, so giebt es nur einen einzigen Pol \(P_{0}(=P)\), der genügt; derselbe ist zugleich der Pol der Geraden \(H\) in Bezug auf den Kegelschnitt \(E^{2}\).} \emph{d.} \Sp{Sollen \(A^{2}\) und \(J^{2}\) irgend einem gegebenen Kegelschnitte \(C^{2}\) ähnlich sein, so ist der Ort des Poles \(P\) jedesmal ein solcher Kegelschnitt \(P^{2}\), welcher den Kegelschnitt \(E^{2}\) (imaginär) doppelt berührt, und zwar mit ihm jene Gerade \(H\) zur (ideellen) Berührungssehne hat. --- Giebt man also dem Kegelschnitte \(C^{2}\) nach einander alle verschiedenen Formen, so entstehen für den Pol \(P\) eine Schaar Ortscurven \(P^{2}\), oder vielmehr ein Büschel \(B(P^{2})\), welche sich insgesammt in denselben zwei Puncten berühren, die Gerade \(H\) zur Berührungssehne und dieselbe mit jenem Pol \(P_{0}\) gemeinsam zu Polare und Pol haben, und zu welchen insbesondere auch die Curve \(E^{2}\), sowie die Gerade \(H\) und der Pol \(P_{0}\) selbst als Uebergangs- und Grenzglieder gehören, nämlich \(E^{2}\) als Uebergang der Polaren \(A^{2}\) und \(J^{2}\) von Hyperbeln zu Ellipsen, dagegen \(H\) als Grenze der Hyperbeln und \(P_{0}\) als Grenze der Ellipsen.}

Hat die gegebene Curve \(C^{3}\) drei reelle Asymptoten \(A\), \(B\) und \(C\), so sind die Gerade \(H\) und der Pol \(P_{0}\), wie folgt, zu finden. Sind \(\alpha\), \(\beta\), \(\gamma\) die Fusspuncte der aus den Ecken \(a\), \(b\), \(c\) des Dreiseits \(ABC\) auf die Gegenseiten \(A\), \(B\), \(C\) gefällten Perpendikel, so liegen die Schnitte der 3 Paar Geraden \(\alpha\beta\) und \(C\), \(\alpha\gamma\) und \(B\), \(\beta\gamma\) und \(A\) auf der verlangten Geraden \(H\); oder diese Gerade ist auch die Linie der gleichen Potenzen der den Dreiecken \(abc\) und \(\alpha\beta\gamma\) umschriebenen Kreise. Und legt man in den Ecken des Dreiecks \(abc\) an den ihm umschriebenen Kreis die Tangenten, die ein neues Dreieck \(a_{1}b_{1}c_{1}\) bilden, so schneiden sich die drei Geraden \(aa_{1}\), \(bb_{1}\) \(cc_{1}\) in dem verlangten Pol \(P_{0}\). --- Ist insbesondere das Asymptoten-Dreieck \(ABC=abc\) \Sp{gleichseitig}, also \(E^{2}\) der ihm eingeschriebene Kreis, so \NFolio{S2}{601}sind alle Ortscurven, \(B(P^{2})\), mit demselben concentrische Kreise, \(P_{0}\) ist ihr gemeinsamer Mittelpunct, und die Gerade \(H\) ist \(=G_{\infty}\). Daher: \Sp{Bei einer Curve dritten Grades, deren Asymptoten ein gleichseitiges Dreieck \(abc\) bilden, liegen die Berührungspuncte von je 6 parallelen Tangenten in einer gleichseitigen Hyperbel. Werden aus einem Puncte des dem Dreieck \(abc\) umschriebenen Kreises 6 Tangenten an die Curve gelegt, so liegen die Berührungspuncte in einer Hyperbel, deren Asymptoten-Winkel \(=60^{0}\) ist; und werden aus dem Mittelpuncte \(P_{0}\) dieses Kreises die 6 Tangenten an die Curve gelegt, so liegen die Berührungspuncte in irgend einem Kreise.}

Wie muss das Asymptoten-Dreieck \(abc\) beschaffen sein, damit der Pol \(P_{0}\) Brennpunct des Kegelschnittes \(E^{2}\) (und damit zugleich auch aller Kegelschnitte \(P^{2}\)) wird?

Für alle Curven dritten Grades, welche mit der gegebenen gemeinschaftliche Asymptoten haben (mögen diese reell oder imaginär sein), bleiben die Ortscurven \(B(P^{2})\) die nämlichen (\Go{or-II38-s22}{§ 22}); was zu weiteren Folgerungen führt, wenn die speciellen Curven dritten Grades berücksichtigt werden.

\SecKey{II39-s8}8. „\Sp{Alle Curven dritten Grades, welche durch folgende 7 Puncte eines gegebenen Dreiecks gehen, nämlich 1) durch den Schwerpunct, 2) durch die Ecken und 3) durch die im Unendlichen liegenden Puncte der Seiten, haben congruente Asymptoten-Dreiecke, und zwar sind dieselben dem gegebenen Dreieck ähnlich, mit ihm ähnlichliegend, und ihre Seiten verhalten sich zu den entsprechenden Seiten des letzteren wie \(2:3\).}“ --- Es giebt einen analogen Satz über das vollständige \(m\)-Seit und die Curven \(m^{\text{ten}}\) Grades. Z. B. beim vollständigen Vierseit müssen die Curven vierten Grades ausser durch die 6 Ecken und durch die im Unendlichen liegenden Puncte der 4 Seiten auch noch durch die oben (\Go{or-II38-s18}{§ 18}, II (S. 553)) beschriebenen 3 Puncte \(p\), also im Ganzen durch 13 gegebene Puncte gehen.

\selectlanguage{german}\frenchspacing
\UnitStart{II40}{No. 40}{40. Doppeltangenten vierten Grades (1855)}
\Source{\emph{J.~reine angew. Math.} 49 (1855), pp.~265--272}
\PaperTitle{\NFolio{S2}{605}Eigenschaften der Curven vierten Grades rücksichtlich ihrer Doppeltangenten.\Fn{Einen kurzen Auszug dieses Aufsatzes habe ich bereits am 25. Juli 1853 der Akademie der Wissenschaften zu Paris vorgelegt; s. Comptes rendus hebdomadaires von jenem Datum.}}
Seitdem \Name{Poncelet} zuerst auf das Vorhandensein der Doppeltangenten bei algebraischen Curven aufmerksam gemacht\Fn{\Name{Crelle}'s Journal f. d. Mathem. Bd. VIII, S. 401--406.}, ist bis jetzt noch wenig geschehen, die wesentlichsten Eigenschaften derselben zu erforschen. Es gelang leicht, ihre Zahl aus derjenigen der Wendepuncte zu schliessen durch Hülfe der Theorie der reciproken Polaren, welche man demselben grossen Geometer verdankt. In diesem Betracht habe ich die drei Gleichungen aufgestellt, welche zwischen dem Grad, der Classe, der Zahl der Doppel- und Rückkehrpuncte, und der Zahl der Doppel- und Wendetangenten jeder algebraischen Curve stattfinden\Fn{Monatsbericht der Akademie der Wissenschaften zu Berlin, August 1848; und \Name{Crelle}'s Journal Bd. XLVII, S. 1. (Conf. Bd. II, \Go{or-f-S2-495}{S. 495} dieser Ausgabe.)}. Nicht ohne Anstrengung gelang es \Name{Jacobi}, die Zahl der Doppeltangenten \Sp{direct} und analytisch zu beweisen\Fn{\Name{Crelle}'s Journal Bd. XL, S. 237.}. Noch schwerer mag es sein, die allgemeinen Eigenschaften derselben zu erforschen, was diejenigen Mathematiker am besten wissen werden, welche sich bereits damit beschäftigt haben. Ich habe vor mehreren Jahren versucht, auf synthetischem Wege die gegenseitige Beziehung der 28 Doppeltangenten der allgemeinen Curve vierten Grades zu finden, und bin zu Resultaten gelangt, welche sowohl den Grund der dem Gegenstande innewohnenden Schwierigkeit aufdecken, als auch zugleich die geeigneten Angriffspuncte für die zweckmässige Behandlung desselben leicht erkennen lassen. Die Resultate beruhen auf eigenthümlich verschlungenen, theils ungewöhnlichen Combinationen der gegebenen Elemente. Die wenigen von Anderen über denselben Gegenstand bereits veröffentlichten Versuche stimmen mit meiner Arbeit wenig überein. Die nachstehenden Angaben \NFolio{S2}{606}mögen eine ohngefähre Vorstellung meiner Resultate gewähren, sowie auch den Weg und die Mittel eröffnen, die zu ihrem Beweis führen, welcher für die gewöhnliche, analytische Behandlung ohne Zweifel schwierig war, aber nunmehr durch Hülfe der in meinem schon citirten Aufsatze enthaltenen Hauptsätze über Polar-Enveloppen bei algebraischen Curven leicht zu führen ist.

I. Man denke sich eine allgemeine Curve vierten Grades, \(C^{4}\). Ihre 28 Doppeltangenten \(t\), paarweise zusammengefasst, geben 378 Paare; jedes Paar heisse \(\pi\), und der gegenseitige Schnittpunct jedes Paares heisse \(p\), so giebt es ebenso 378 Puncte \(p\). Seien \(m\) und \(n\), \(m_{1}\) und \(n_{1}\) die Berührungspuncte eines Tangentenpaares \(\pi\) mit der Curve; man verbinde sie wechselseitig durch zwei Paar Gerade \(mm_{1}\) und \(nn_{1}\), \(mn_{1}\) und \(nm_{1}\) und nenne deren gegenseitige Schnittpuncte \(q\), \(r\). Dann gehören zu jedem Tangentenpaar \(\pi\) drei Puncte \(p\), \(q\), \(r\).

II. Die 378 Puncte \(p\) und mit ihnen zugleich auch die 378 Paare \(\pi\) ordnen sich nach einem bestimmten Gesetz zu 6 und 6 in Gruppen, \(G\), so dass 63 Gruppen \(G\) entstehen, wovon keine zwei einen Punct \(p\) oder ein Paar \(\pi\) gemein haben.

„\Sp{Die 6 Puncte \(p\) jeder Gruppe \(G\) liegen in irgend einem Kegelschnitte, \(G^{2}\), was im Ganzen 63 Kegelschnitte \(G^{2}\) giebt.}“

Die zu einer Gruppe gehörigen \(6p\) hängen von 12 verschiedenen Tangenten \(t\) ab, also von 6 Paaren \(\pi\), welche keine Tangente gemein haben, so dass von den je \(6p\) keine zwei in der nämlichen Tangente liegen.

III. Die 8 Berührungspuncte je zweier zu einerlei Gruppe gehörigen Tangentenpaare \(\pi\) liegen allemal in irgend einem Kegelschnitte, \(B^{2}\), so dass zu jeder Gruppe \(\frac{1}{2}6.5=15\) Kegelschnitte \(B^{2}\) gehören. Danach sollte es für die 63 Gruppen \(63.15=945\) Kegelschnitte \(B^{2}\) geben; allein dabei wird jeder dreimal gezählt, und somit giebt es im Ganzen nur 315 verschiedene Kegelschnitte \(B^{2}\). Das heisst:

„\Sp{Unter den 28 Doppeltangenten \(t\) einer Curve vierten Grades \(C^{4}\) giebt es im Allgemeinen 315-mal 4 solche, deren 8 Berührungspuncte zusammen in irgend einem Kegelschnitte \(B^{2}\) liegen.}“

IV. „\Sp{Die zu jeder Gruppe \(G\) gehörigen 18 Puncte, nämlich die \(6p\), \(6q\) und \(6r\)} (I.) \Sp{liegen zusammen in irgend einer Curve dritten Grades \(G^{3}\), so dass es 63 Curven \(G^{3}\) giebt.}“

Jede Curve \(G^{3}\) schneidet die gegebene Curve \(C^{4}\) in 12 Puncten \(a\), was im Ganzen \(63.12=756\) bestimmte Puncte \(a\) giebt. Jeder Punct \(a\) hat die Eigenschaft, \Sp{dass irgend ein Kegelschnitt \(A^{2}\) die gegebene Curve \(C^{4}\) in demselben vierpunctig und nebstdem noch in irgend zwei anderen bestimmten Puncten \(b\) und \(c\) einfach} (d. h. \Sp{zweipunctig) berühren kann.} Also:

\NFolio{S2}{607}„\Sp{Soll ein Kegelschnitt \(A^{2}\) eine gegebene Curve vierten Grades \(C^{4}\) in irgend einem Puncte, \(a\), vierpunctig und zudem noch in irgend zwei anderen Puncten, \(b\) und \(c\), einfach berühren, so finden im Allgemeinen 756 Lösungen statt.}“

Werden zwischen je drei zusammengehörigen Puncten \(a\), \(b\) und \(c\) die Geraden \(ab\), \(ac\) und \(bc\) gezogen, und im Puncte \(a\) an die Curven \(C^{4}\) und \(G^{3}\) die Tangenten \(A\) und \(A_{1}\) gelegt, \Sp{so sind die vier Geraden \(ab\), \(A\), \(ac\), \(A_{1}\) harmonisch, also \(A_{1}\) durch die drei anderen bestimmt, und so liegt der Schnittpunct, \(d\), der Geraden \(A\) und \(bc\) auf der Curve \(G^{3}\), so dass man von dieser 12 neue Puncte \(d\) erhält.}

„\Sp{Die zu jeder Gruppe \(G\) gehörigen 84 Geraden, nämlich die 6 Tangentenpaare \(\pi\) (\(=12\) Gerade \(t\)), die 6-mal 4 Geraden \(mm_{1}\), \(nn_{1}\), \(mn_{1}\) und \(nm_{1}\), die 12 Tangenten \(A\) und endlich die 12-mal 3 Geraden \(ab\), \(ac\) und \(bc\) werden zusammen von irgend einer Curve dritter Classe \(K^{3}\) (und sechsten Grades) berührt; und zwar berührt sie die Geraden \(ab\) und \(ac\) in den Puncten \(b\) und \(c\) selbst, so dass also die \(12b\) und \(12c\) zugleich ihre 24 Schnittpuncte mit der gegebenen Curve \(C^{4}\) sind.}“ „\Sp{Es giebt im Ganzen 63 Curven \(K^{3}\).}“

Die zu jeder Gruppe gehörigen zwei Curven \(G^{3}\) und \(K^{3}\) haben eine interessante innige Beziehung zu einander, wovon ich hier nur Einiges kurz andeuten will. Jeder der 9 Wendepuncte der Curve \(G^{3}\) werde durch \(w\) und die Wendetangente durch \(W\) bezeichnet; aus jedem \(w\) gehen drei Tangenten \(Q\), \(Q_{1}\), \(Q_{2}\) an die Curve, deren Berührungspuncte \(q\), \(q_{1}\), \(q_{2}\) in einer Geraden \(R_{1}\) liegen; der Schnitt von \(W\) und \(R_{1}\) heisse \(p\). Jede der 9 Rückkehrtangenten der Curven \(K^{3}\) werde durch \(R\) und der Rückkehrpunct durch \(r\) bezeichnet; jede \(R\) schneidet die Curve in drei Puncten \(q\), \(q'\), \(q''\), deren zugehörige Tangenten \(Q\), \(Q'\), \(Q''\) sich in einem Puncte \(w_{1}\) treffen; die Gerade \(rw_{1}\) heisse \(P\). \Sp{Nun stehen die Curven \(G^{3}\) und \(K^{3}\) in solcher Verbindung, dass sie einander in den 9 Puncten \(q\) berühren, also die \(9Q\) zu Berührungstangenten haben, dass ferner sowohl die 9 Paar Puncte \(w\) und \(w_{1}\) als die 9 Paar Geraden \(R\) und \(R_{1}\) zusammenfallen, und dass zudem sowohl die 4 Geraden \(WQ'QQ''\) als die 4 Puncte \(rq_{1}qq_{2}\) harmonisch sind, und dass somit auch die 4 Puncte \(pq'qq''\) sowie die 4 Geraden \(PQ_{1}QQ_{2}\) harmonisch sind.} --- Die weiteren Beziehungen der beiden Curven behalte ich mir vor, bei einer geeigneteren Gelegenheit umständlicher zu erörtern.

V. Die 63 Gruppen \(G\) (II.) ordnen sich nach einem gewissen Gesetz zu 3 und 3 zu Systemen, \(S\), so nämlich, dass zu je zwei Gruppen \Sp{allemal irgend eine, aber nur eine bestimmte} dritte Gruppe gehört, \NFolio{S2}{608}welche mit ihnen ein System \(S\) bildet. Die Zahl der Systeme ist daher \(=651\), und jede Gruppe kommt in 31 Systemen vor.

Aus einem gewissen Grunde kann man die Systeme in zwei Abtheilungen bringen und sie demgemäss durch \(S_{1}\) und \(S_{2}\) unterscheiden. Dann enthält die erste Abtheilung 315 Systeme \(S_{1}\) und die zweite 336 Systeme \(S_{2}\), und dann kommt jede Gruppe in 15 Systemen \(S_{1}\) und in 16 Systemen \(S_{2}\) vor. Die Systeme beider Abtheilungen unterscheiden sich unter anderen, wie folgt:

\SecKey{II40-s1}1. Die drei Gruppen jedes Systems \(S_{1}\) haben allemal vier, und zwar vier solche Doppeltangenten \(t\) gemein, welche in jeder Gruppe zwei Paare \(\pi\) bilden, nämlich sind z. B. \(u\), \(x\), \(y\) und \(z\) die vier gemeinschaftlichen Tangenten \(t\), so müssen etwa \(ux\) und \(yz\) Paare der ersten, \(uy\) und \(xz\) Paare der zweiten und \(uz\) und \(xy\) Paare der dritten Gruppe sein. Durch die 8 Berührungspuncte solcher vier Tangenten \(u\), \(x\), \(y\), \(z\) geht also immer ein Kegelschnitt \(B^{2}\) (III.). Die drei Gruppen umfassen zusammen alle 28 Doppeltangenten \(t\) und nehmen vier derselben, \(u\), \(x\), \(y\) und \(z\), dreifach in Anspruch.

\SecKey{II40-s2}2. Dagegen enthalten die drei Gruppen jedes Systems \(S_{2}\) zusammen nur je 18 Doppeltangenten \(t\), indem jede der letzteren zu je zwei Gruppen gehört, also je zwei Gruppen sechs Tangenten gemein haben; oder, wenn man die 18 Tangenten durch \(a\), \(a_{1}\), \(a_{2}\), \(a_{3}\), \(a_{4}\), \(a_{5}\); \(b\), \(b_{1}\), \(\ldots\) \(b_{5}\); \(c\), \(c_{1}\), \(\ldots\) \(c_{5}\) bezeichnet, dass etwa
\[\begin{aligned}&ab, a_{1}b_{1}, a_{2}b_{2}, a_{3}b_{3}, a_{4}b_{4}, a_{5}b_{5}\text{ Paare der ersten,}\\&ac, a_{1}c_{1}, a_{2}c_{2}, a_{3}c_{3}, a_{4}c_{4}, a_{5}c_{5}\text{ Paare der zweiten,}\\&bc, b_{1}c_{1}, b_{2}c_{2}, b_{3}c_{3}, b_{4}c_{4}, b_{5}c_{5}\text{ Paare der dritten}\end{aligned}\]
Gruppe sind.

Abgesehen von diesem Unterschiede haben alle Systeme folgende gemeinsame Eigenschaft:

„\Sp{Wählt man aus jeder der drei Gruppen eines Systems \(S\) ein beliebiges Tangentenpaar \(\pi\), so liegen die 12 Berührungspuncte derselben allemal in irgend einer Curve dritten Grades, \(B^{3}\).}“

Nach blosser Combination müssten hiernach zu jedem System \(S\)
\[6.6.6=216\]
Curven \(B^{3}\) gehören, uud\Sic{222} im Ganzen sollte es
\[651.216=140616\]
Curven \(B^{3}\) geben. Allein dabei ist eine und dieselbe Curve mehr oder weniger oft gezählt, so dass die Zahl der von einander verschiedenen Curven \(B^{3}\) bedeutend geringer ist. Zudem ist \(B^{3}\) nicht immer eine Curve von allgemeiner Form, vielmehr besteht sie in der Mehrzahl der Fälle aus einem Kegelschnitte und einer Geraden, oder aus drei Geraden; \NFolio{S2}{609}und zwar sind diese Kegelschnitte keine anderen als die obigen 315 Kegelschnitte \(B^{2}\) (III.), und die Geraden bestehen nur aus den 28 Doppeltangenten \(t\) selbst. Nämlich es verhält sich damit, wie folgt.

Bei jedem System \(S_{1}\), wo jede der vier gemeinschaftlichen Tangenten \(u\), \(x\), \(y\), \(z\) durch \(t_{0}\) und der durch ihre 8 Berührungspuncte gehende Kegelschnitt \(B^{2}\) durch \(B_{0}^{2}\) bezeichnet werden mag, bestehen von den 216 Curven \(B^{3}\):

\emph{a}) 4 aus drei Geraden, nämlich aus \(uxy\), \(uxz\), \(uyz\) und \(xyz\);

\emph{b}) 4 aus \(B_{0}^{2}+t_{0}\), d. h. aus \(B_{0}^{2}\) und je einer Geraden \(u\), \(x\), \(y\) oder \(z\);

\emph{c}) 48 aus \(B^{2}+t_{0}\), aus je einer Geraden \(u\), \(x\), \(y\), \(z\) und je einem Kegelschnitte \(B^{2}\); und

\emph{d}) 160 aus eigentlichen Curven \(B^{3}\).

\noindent Bei jedem System \(S_{2}\) dagegen bestehen die 216 \(B^{3}\):

\emph{e}) 6 aus je drei Geraden, nämlich aus \(abc\), \(a_{1}b_{1}c_{1}\), \(\ldots\), \(a_{5}b_{5}c_{5}\);

\emph{f}) 90 aus \(B^{2}+t\), nämlich aus je einem \(B^{2}\) und je einer der 18 Geraden \(a\), \(a_{1}\), \(\ldots\), \(a_{5}\); \(b\), \(b_{1}\), \(\ldots\) \(b_{5}\); \(c\), \(c_{1}\), \(\ldots\), \(c_{5}\); und

\emph{g}) 120 sind eigentliche Curven \(B^{3}\).

\noindent Hiernach gäbe es im Ganzen:

\(\alpha\). Solche \(B^{3}\), welche aus drei Geraden bestehen (\emph{a} und \emph{e}):
\[315\times 4+336\times 6=3276,\]
was gerade der Zahl der Combinationen der 28 Doppeltangenten \(t\) zu je dreien gleich ist, \(=28.27.26:6=3276\).

\(\beta\). Solche \(B^{3}\), welche aus \(B_{0}^{2}+t_{0}\) bestehen, wobei der Kegelschnitt \(B_{0}^{2}\) durch die Berührungspuncte der Tangente \(t_{0}\) geht (\emph{b}):
\[315\times 4=1260.\]

\(\gamma\). Solche \(B^{3}\), welche aus \(B^{2}+t\) bestehen, wo \(B^{2}\) nicht durch die Berührungspuncte von \(t\) geht (\emph{c} und \emph{f}):
\[315\times 48+336\times 90=45360.\]

\(\delta\). Eigentliche, nicht in Theile zerfallende Curven \(B^{3}\) (\emph{d} und \emph{g}):
\[315\times 160+336\times 120=90720,\]
was zusammen die obige Zahl 140616 ausmacht.

\(\gamma^{0}\). Da es nun nur 315 Kegelschnitte \(B^{2}\) giebt (III.), in (\(\gamma\).) aber 45360 vorkommen, so muss jeder derselben 144-mal in Anspruch genommen sein, und da er dabei jedesmal mit einer der 24 Tangenten \(t\), durch deren Berührungspuncte er \Sp{nicht} geht, verbunden ist, so muss er mit jeder dieser Tangenten \(144:24=6\)-mal vorkommen, so dass also unter (\(\gamma\).) nur
\[45360:6=7560\]
verschiedene \(B^{2}+t\) enthalten sind, von denen noch je 24 den nämlichen Kegelschnitt \(B^{2}\) haben und sich nur durch die Tangente \(t\) von einander unterscheiden.

\NFolio{S2}{610}\(\delta^{0}\). Da ferner in (\(\delta\).) jede Curve \(B^{3}\) durch die Berührungspuncte von 6 Tangenten \(t\) geht, welche 15-mal als 3 Paare \(\pi\) auftreten, so wird dieselbe auch 15-mal wiederholt, so dass es also nur
\[90720:15=6048\]
verschiedene eigentliche Curven \(B^{3}\) giebt.

Somit giebt es von einander verschiedene Curven \(B^{3}\)
\[\begin{array}{ll}{}[\alpha.]&3276,\text{ bestehend aus je }3t;\\{}[\beta.]&1260,\text{ bestehend aus }B_{0}^{2}+t_{0};\\{}[\gamma^{0}.]&7560,\text{ bestehend aus }B^{2}+t,\text{ und }\\{}[\delta^{0}.]&6048\text{ eigentliche Curven }B^{3};\end{array}\]
also zusammen \(=18144\).

Das Hauptresultat ist in (\(\delta^{0}\).) enthalten, nämlich:

„\Sp{Unter den 28 Doppeltangenten \(t\) einer Curve vierten Grades giebt es im Allgemeinen 6048-mal 6 solche, deren 12 Berührungspuncte zusammen in irgend einer eigentlichen, nicht in Theile zerfallenden Curve dritten Grades \(B^{3}\) liegen.}“

VI. Die 63 Gruppen \(G\) (II.) ordnen sich nun ferner zu 4 und 4 zu Systemen, \(S[4]\), und zwar dergestalt, dass zu je drei Gruppen, welche nicht schon im Vorigen (V.) ein System \(S\) bilden, allemal \Sp{eine, aber nur eine} bestimmte vierte Gruppe gehört, die mit ihnen ein System \(S[4]\) bildet. Dabei darf also auch die vierte Gruppe mit keinen zweien der drei ersten Gruppen ein System \(S\) bilden. Es giebt im Ganzen 9765 Systeme \(S[4]\). Dieselben haben unter anderen folgende gemeinsame Eigenschaft:

„\Sp{Wählt man aus jeder der vier Gruppen eines Systems \(S[4]\), ein beliebiges Tangentenpaar \(\pi\), so liegen die 16 Berührungspuncte derselben allemal in einer Curve vierten Grades \(B^{4}\).}“

VII. Gleicherweise ordnen sich die 63 Gruppen zu 5 und 5 zu Systemen, \(S[5]\), dergestalt, dass zu jeden vier Gruppen, welche weder ein System \(S\) (V.) noch ein System \(S[4]\) (VI.) bilden, \Sp{allemal eine, aber nur eine bestimmte} fünfte Gruppe gehört, die mit ihnen ein System \(S[5]\) bildet, und wobei dann auch diese fünfte Gruppe weder mit zweien noch dreien von jenen vier Gruppen eines der vorhergehenden Systeme bildet. Es giebt 109368 Systeme \(S[5]\). Sie haben folgende Eigenschaft:

„\Sp{Wählt man aus jeder der fünf Gruppen eines solchen Systems \(S[5]\) ein beliebiges Tangentenpaar \(\pi\), so liegen die 20 Berührungspuncte derselben allemal in einer Curve fünften Grades \(B^{5}\).}“

\NFolio{S2}{611}VIII. Ebenso ordnen sich die 63 Gruppen weiter zu 6 und 6 zu Systemen \(\mathrm{S}\Sic{223}[6]\), so dass zu je fünf Gruppen, welche unter sich keines der bisherigen Systeme bilden, \Sp{allemal eine, aber nur eine} bestimmte sechste Gruppe gehört, die dann auch weder mit 2 noch 3 noch 4 von jenen 5 Gruppen eines der vorhergehenden Systeme bildet. Die Zahl der Systeme \(S[6]\) ist \(= 874944\).

„\Sp{Wählt man bei einem solchen System \(S[6]\) sechs Tangentenpaare \(\pi\) beliebig, jedoch aus jeder Gruppe eines, so liegen ihre 24 Berührungspuncte allemal in einer Curve sechsten Grades \(B^{6}\).}“

IX. Endlich ordnen sich die 63 Gruppen auch noch in Systeme \(S[7]\) von 7 und 7 Gruppen, so dass zu je sechs Gruppen, die unter sich keines der bisherigen Systeme bilden, allemal \Sp{eine bestimmte} siebente Gruppe gehört, welche ebenso mit keinen 2 noch 3 noch 4 noch 5 von jenen 6 Gruppen eines der früheren Systeme bildet. Die Zahl der Systeme \(S[7]\) ist \(= 3999744\).

„\Sp{Wählt man aus den sieben Gruppen eines solchen Systems \(S[7]\) sieben Tangentenpaare beliebig, aus jeder Gruppe eines, so liegen ihre 28 Berührungspuncte allemal in einer Curve siebenten Grades \(B^{7}\).}“

Weitere Systeme zu 8, 9, \(\ldots\) Gruppen giebt es nicht.

\Sp{Bemerkung.} Wenn oben (VI, VII, VIII und IX.) gesagt wird: die 16, 20, 24, 28 Berührungspuncte liegen in einer Curve \(B^{4}\), \(B^{5}\), \(B^{6}\), \(B^{7}\), so ist darunter nicht zu verstehen, es seien diese Curven dadurch bestimmt (wie dies in (V.) der Fall war), --- vielmehr gehen unendlich viele Curven desselben Grades durch die nämlichen Puncte, --- sondern es ist damit nur gemeint: die Puncte haben die besondere Eigenschaft, dass solche Curven durch sie gehen können. Denn werden in der gegebenen Curve \(C^{4}\) eine gleiche Zahl Puncte willkührlich angenommen, so gehen durch sie keine Curven von den respective angegebenen Graden, weil nämlich von den \(4n\) Schnittpuncten, welche eine Curve \(n^{\text{ten}}\) Grades \(B^{n}\) mit der gegebenen Curve \(C^{4}\) haben kann, bekanntlich nur \(4n-3\) willkürlich angenommen werden dürfen, indem durch diese die 3 übrigen schon bestimmt sind.

X. Das Vorstehende giebt unter anderen Anlass zu folgenden Fragen oder Aufgaben.

1. \Sp{Welche Resultate erhält man, wenn die Systeme in} (VI.), (VII.) (VIII.) \Sp{und} (IX.) \Sp{ebenso umständlich discutirt werden, wie es oben} (V.) \Sp{mit den Systemen \(S\) geschehen ist?} Oder insbesondere kann man fragen: „\Sp{Wie oft giebt es unter den 28 Doppeltangenten \(t\) 8, 10, 12 oder 14 solche, deren 16, 20,} \NFolio{S2}{612}\Sp{24 oder 28 Berührungspuncte beziehlich in einer eigentlichen Curve \(B^{4}\), \(B^{5}\), \(B^{6}\) oder \(B^{7}\) liegen?}“

2. \Sp{Wie verhalten sich die 63 Kegelschnitte \(G^{2}\)} (II.) \Sp{rücksichtlich ihrer Lage zu einander?}

\SecKey{II40-s3}3. \Sp{Welche Beziehung haben die 63 Curven dritten Grades \(G^{3}\)} (IV.) \Sp{zu einander?} Und

\SecKey{II40-s4}4. \Sp{Welche Beziehung haben die 63 Curven dritter Classe \(K^{3}\)} (IV.) \Sp{rücksichtlich ihrer Lage zu einander?}

Berlin, im October 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II41}{No. 41}{41. Aufgaben und Lehrsätze (1855) (1855)}
\Source{\emph{J.~reine angew. Math.} 49 (1855), pp.~273--278}
\PaperTitle{\NFolio{S2}{615}Aufgaben und Lehrsätze.}
\SecKey{II41-s1}1. „\Sp{Soll ein Kegelschnitt beschrieben werden, welcher durch drei gegebene Puncte geht und eine gegebene Curve \(n^{\text{ten}}\) Grades in irgend einem Puncte osculirt (dreipunctig berührt), so finden im Allgemeinen}
\[3n(n-1)\]
\Sp{Lösungen statt.}“ --- Kommen die gegebenen drei Puncte insbesondere in die gegebene Curve selbst zu liegen, so verringert sich die Zahl der Lösungen, und zwar mit jedem Punct, der in die Curve tritt, um 2, so dass also, wenn alle drei in derselben liegen, die Zahl der Lösungen nur \(= 3n(n-1)-6 = 3(n+1)(n-2)\) ist.

\SecKey{II41-s2}2. \Sp{Wie viele solche Kegelschnitte giebt es, welche eine gegebene Curve \(n^{\text{ten}}\) Grades in irgend einem Puncte osculiren und zudem entweder}

\(a\). \Sp{durch zwei gegebene Puncte gehen und eine gegebene Gerade berühren; oder}

\(b\). \Sp{durch einen gegebenen Punct gehen und zwei gegebene Gerade berühren; oder}

\(c\). \Sp{drei gegebene Gerade berühren?}

\SecKey{II41-s3}3. „\Sp{Soll ein Kegelschnitt beschrieben werden, welcher durch drei gegebene Puncte geht und eine gegebene Curve \(n^{\text{ten}}\) Grades in irgend zwei Puncten berührt, so finden im Allgemeinen}
\[\frac{1}{2}(n-1)n(n+1)(n+2)-4(n-1)n = \frac{1}{2}(n^{4}+2n^{3}-9n^{2}+6n)\]
\Sp{Lösungen statt.}“ --- Kommen von den gegebenen Puncten, die \(a\), \(b\), \(c\) heissen mögen, einer oder zwei oder alle drei in die gegebene Curve zu liegen, so vermindert sich die Zahl der Lösungen stufenweise; nämlich \NFolio{S2}{616}alsdann befinden sich unter den lösenden Kegelschnitten auch solche, welche die Curve in den gegebenen Puncten selbst berühren, und dann fallen mit jeder solchen Berührung zwei der genannten Kegelschnitte in einen zusammen. Liegt z. B. der erste Punct \(a\) in der Curve, so wird sie von \(n^{2}+n-4\) der genannten Kegelschnitte in \(a\) selbst berührt, und somit vermindert sich die Zahl der Lösungen ebenfalls um \(n^{2}+n-4\). Oder zählt man dabei bloss diejenigen Kegelschnitte, welche nicht in \(a\) berühren, so ist ihre Anzahl um
\[2(n^{2}+n-4)\]
geringer, als die obige Gesammtzahl. Und tritt nun ferner auch der zweite Punct \(b\) in die gegebene Curve, so verringert sich die Anzahl derjenigen Kegelschnitte, welche weder in \(a\) noch \(b\) berühren, auf's Neue um
\[2(n^{2}+n-6);\]
und gelangt auch noch der dritte Punct \(c\) in die Curve, so vermindert sich die Zahl der Kegelschnitte, welche weder in \(a\) noch \(b\) noch \(c\) berühren, abermals um
\[2(n^{2}+n-8),\]
so dass also nur noch
\[\frac{1}{2}(n^{4}+2n^{3}-21n^{2}-6n+72) = \frac{1}{2}(n-3)(n-2)(n+3)(n+4)-2(n-3)n\]
solche Kegelschnitte übrig bleiben, indem die Verminderungen zusammen
\[6(n^{2}+n-6)\]
betragen. Die anderen Kegelschnitte reduciren sich auf je \(n^{2}+n-8\), welche beziehlich im Puncte \(a\) oder \(b\) oder \(c\) berühren, und ferner auf drei, welche beziehlich in \(a\) und \(b\), \(a\) und \(c\), \(b\) und \(c\) berühren; zählt man die ersteren doppelt und die letzteren vierfach, so kommt richtig
\[3(n^{2}+n-8)\times 2+3\times 4 = 6(n^{2}+n-6).\]
Werden aber diese (in \(a\), \(b\), \(c\) berührenden) Kegelschnitte auch nur einfach gezählt, was \(= 3(n^{2}+n-7)\) ausmacht, so beträgt die Zahl aller Kegelschnitte nur noch
\[\frac{1}{2}(n^{4}+2n^{3}-15n^{2}+30) = \frac{1}{2}nn(n-3)(n+5)+15,\]
und dann sind
\[3(n^{2}+n-5)\]
Kegelschnitte als verschwunden anzusehen.

Wie man bemerken wird, ist in dem obigen Satze unter anderen auch der bekannte besondere Satz enthalten: „\Sp{Dass durch drei gegebene Puncte im Allgemeinen vier Kegelschnitte gehen, welche einen gegebenen Kegelschnitt doppelt berühren (oder welche zwei gegebene Gerade berühren).}“

\SecKey{II41-s4}\NFolio{S2}{617}4. Aus der vorstehenden Auseinandersetzung (3.) ergeben sich folgende specielle Sätze:

I. „\Sp{Soll ein Kegelschnitt eine gegebene Curve \(n^{\text{ten}}\) Grades in einem (auf ihr) gegebenen Puncte, \(a\), osculiren und dieselbe nebstdem noch in irgend zwei anderen Puncten berühren, so finden im Allgemeinen}
\[\frac{1}{2}(n^{4}+2n^{3}-21n^{2}-6n+72)\]
\Sp{Lösungen statt.}“ Und

II. „\Sp{Soll der Kegelschnitt die gegebene Curve in einem gegebenen Puncte \(a\) vierpunctig und nebstdem noch in irgend einem anderen Puncte (einfach) berühren, so giebt es im Allgemeinen}
\[n(n+1)-8\]
\Sp{Lösungen.}“

\SecKey{II41-s5}5. Aehnlicherweise ergiebt sich aus dem Satze (1.) der folgende specielle Satz:

„\Sp{Soll ein Kegelschnitt eine gegebene Curve \(n^{\text{ten}}\) Grades in einem gegebenen Puncte \(a\) und noch in irgend einem anderen Puncte osculiren, so finden}
\[3n(n-1)-9\]
\Sp{Lösungen statt.}“

\SecKey{II41-s6}6. \Sp{Wie viele solche Kegelschnitte giebt es, welche eine gegebene Curve \(n^{\text{ten}}\) Grades doppelt berühren und zudem entweder}

\(a\). \Sp{durch zwei gegebene Puncte gehen und eine gegebene Gerade berühren; oder}

\(b\). \Sp{durch einen gegebenen Punct gehen und zwei gegebene Gerade berühren; oder}

\(c\). \Sp{drei gegebene Gerade berühren?}

\SecKey{II41-s7}7. In Rücksicht der obigen Sätze (1.) und (3.) mögen noch folgende besondere Fälle hervorgehoben werden:

I. „\Sp{Hat eine Curve \(2n^{\text{ten}}\) Grades drei \(n\)-fache Puncte, aber ausserdem keine anderen vielfachen Puncte, und soll ein Kegelschnitt durch jene drei Puncte gehen und zudem die Curve entweder}

\(a\)) \Sp{in irgend einem anderen Puncte osculiren, so ist die Zahl der Lösungen \(= 3n(n-2)\); oder}

\(b\)) \Sp{in irgend zwei anderen Puncten berühren, so ist die Zahl der Lösungen \(= \frac{1}{2}n(n-2)(n-3)(n+3)\).}“

II. „\Sp{Hat eine Curve \(2n^{\text{ten}}\) Grades zwei \(n\)-fache und einen \((n-1)\)-fachen Punct, aber sonst keine vielfachen Puncte, und} \NFolio{S2}{618}\Sp{soll ein Kegelschnitt durch dieselben gehen und zudem die Curve entweder}

a) \Sp{in irgend einem anderen Puncte osculiren, so ist die Zahl der Lösungen \(= 3(n+1)(n-1)\); oder}

b) \Sp{in irgend zwei anderen Puncten berühren, so ist die Zahl der Lösungen \(= \frac{1}{2}(n+1)(n-1)(n-2)(n+4)\).}“

III. „\Sp{Hat eine Curve \((2n-1)^{\text{ten}}\) Grades drei \((n-1)\)-fache Puncte, aber sonst keinen vielfachen Punct, und soll ein Kegelschnitt durch dieselben gehen und nebstdem die Curve entweder}

a) \Sp{in irgend einem anderen Puncte osculiren, so ist die Zahl der Lösungen \(= 3(n+1)(n-1)\); oder}

b) \Sp{in irgend zwei anderen Puncten berühren, so ist die Zahl der Lösungen \(= \frac{1}{2}(n+1)(n-1)(n-2)(n+4)\).}“

IV. „\Sp{Hat eine Curve \((2n-1)^{\text{ten}}\) Grades einen \(n\)-fachen und zwei \((n-1)\)-fache Puncte, aber ausserdem keinen vielfachen Punct, und soll ein durch dieselben gehender Kegelschnitt die Curve entweder}

a) \Sp{in irgend einem anderen Puncte osculiren, so ist die Zahl der Lösungen \(= 3n(n-2)\); oder}

b) \Sp{in irgend zwei anderen Puncten berühren, so ist die Zahl der Lösungen \(= \frac{1}{2}n(n-2)(n-3)(n+3)\).}“

\SecKey{II41-s8}8. \Sp{Wenn irgend zwei Krümmungskreise eines Kegelschnittes der Grösse und Lage nach gegeben sind, den Ort seines Mittelpunctes zu finden.} --- „\Sp{Der Ort der Geraden, welche durch die je zwei Puncte geht, in denen die Kreise vom Kegelschnitte osculirt werden, ist eine Curve sechster Classe.}“

\SecKey{II41-s9}9. „\Sp{Die einer Ellipse eingeschriebenen \(n\)-Ecke von grösstem Umfange haben gleichen Umfang} (s. Bd. 37. S. 189--191 d. \Name{Crelle}schen Journals)\Fn{Cf. Bd. II, \Go{or-f-S2-418}{S. 418} dieser Ausgabe.}. \Sp{Diesen Umfang zu finden, wenn die Ellipse gegeben ist.}“

\SecKey{II41-s10}10. I. \Sp{Unter allen einer gegebenen Ellipse eingeschriebenen Dreiecken von grösstem Inhalte dasjenige zu bestimmen, dessen Umfang ein Maximum oder ein Minimum ist.}

II. \Sp{Unter allen einer gegebenen Ellipse eingeschriebenen Dreiecken vom grössten Umfange dasjenige zu finden, dessen Inhalt ein Maximum oder ein Minimum ist.} Oder allgemeiner:

\SecKey{II41-s11}\NFolio{S2}{619}11. 1.\Sic{224} \Sp{Unter allen einer gegebenen Ellipse eingeschriebenen \(n\)-Ecken von grösstem Inhalte dasjenige zu finden, dessen Umfang ein Maximum oder ein Minimum ist.} Und

II. \Sp{Unter allen einer gegebenen Ellipse eingeschriebenen \(n\)-Ecken von grösstem Umfange dasjenige zu finden, dessen Inhalt ein Maximum oder ein Minimum ist.}

In Betreff des Vierecks findet sich die letzte Frage (II.) in meiner schon citirten Abhandlung (s. Bd. 37. S. 184 d. \Name{Crelle}'schen Journals)\Fn{Cf. Bd. II, \Go{or-f-S2-413}{S. 413} dieser Ausgabe.} bereits beantwortet, nämlich „\Sp{der Inhalt des Vierecks ist ein Maximum oder ein Minimum, je nachdem seine Seiten den gleichen conjugirten Durchmessern oder den Axen der Ellipse parallel sind.}“ Aber auch die erste Frage (I.) ist für das Viereck leicht zu beantworten, und zwar fast gleichlautend, nämlich:

„\Sp{Unter allen einer Ellipse eingeschriebenen Vierecken von grösstem Inhalte ist der Umfang desjenigen ein Maximum, etwa \(= u\), welches die Axen der Ellipse zu Diagonalen hat (oder dessen Seiten den gleichen conjugirten Durchmessern parallel sind); dagegen ist der Umfang desjenigen ein Minimum, \(= u_{1}\), welches die gleichen conjugirten Durchmesser der Ellipse zu Diagonalen hat (oder dessen Seiten den Axen parallel sind).}“ Dabei ist, wenn \(a\) und \(b\) die Halbaxen der Ellipse sind,
\[u = 4\sqrt{a^{2}+b^{2}}; \quad u_{1} = 2(a+b)\sqrt{2},\]
und daher
\[u^{2}-u_{1}^{2} = 8(a-b)^{2}.\]

\SecKey{II41-s12}12. „\Sp{Sind \(a\) und \(b\), \(a_{1}\) und \(b_{1}\) die Axen zweier confocalen Kegelschnitte, etwa zweier Ellipsen \(E^{2}\) und \(E_{1}^{2}\), und sind dieselben so beschaffen, dass}
\[\frac{a_{1}}{a}+\frac{b_{1}}{b} = 1, \tag*{I.}\]
\Sp{so giebt es unendlich viele solche Dreiecke, welche der Curve \(E^{2}\) eingeschrieben und zugleich der Curve \(E_{1}^{2}\) umschrieben sind.}“ „\Sp{Und sind die Axen so beschaffen, dass}
\[a^{2}:b^{2} = a_{1}:b_{1}, \tag*{II.}\]
\Sp{so giebt es unendlich viele solche Vierecke, welche der \(E^{2}\) eingeschrieben und zugleich der \(E_{1}^{2}\) umschrieben sind.}“

\SecKey{II41-s13}13. „\Sp{Welche Relation muss zwischen den Axen zweier confocalen Kegelschnitte \(E^{2}\) und \(E_{1}^{2}\) stattfinden, damit sich ein \(n\)-Eck dem einen einschreiben und zugleich dem anderen umschreiben lässt?} --- Sobald sich nämlich nur irgend ein \(n\)-Eck auf die \NFolio{S2}{620}geforderte Art beschreiben lässt, so lassen sich zufolge eines schönen Satzes von \Name{Poncelet} unendlich viele andere \(n\)-Ecke ebenso beschreiben. Und alsdann haben alle diese \(n\)-Ecke gleichen Umfang, und zwar unter allen der Curve \(E^{2}\) eingeschriebenen \(n\)-Ecken den \Sp{grössten} und unter allen der Curve \(E_{1}^{2}\) umschriebenen \(n\)-Ecken den \Sp{kleinsten} Umfang (\Name{Crelle}'s Journal, Bd. 37, S. 189. Conf. Bd. II. \Go{or-f-S2-418}{S. 418} dieser Ausgabe).

Berlin, im November 1852.

\selectlanguage{german}\frenchspacing
\UnitStart{II42}{No. 42}{42. Algebraische Curven und Flächen (1855)}
\Source{\emph{J.~reine angew. Math.} 49 (1855), pp.~333--348}
\PaperTitle{\NFolio{S2}{623}Ueber algebraische Curven und Flächen.}
\Head{\HeadMark{II42-h5823}{Zahl der Normalen aus einem Puncte auf eine algebraische Curve, und Eigenschaften der Evolute der letzteren}Zahl der Normalen aus einem Puncte auf eine algebraische Curve, und Eigenschaften der Evolute der letzteren.}
I. Die Frage: „\Sp{Wieviele Normalen einer gegebenen allgemeinen algebraischen Curve \(n^{\text{ten}}\) Grades \(C^{n}\) gehen durch irgend einen in ihrer Ebene gegebenen Punct \(P\)?}“ ist gleichbedeutend mit der Frage: „\Sp{Von der wievielten Classe ist die Evolute der gegebenen Curve?}“ Dieselbe lässt sich unter anderen auf folgende drei Arten leicht beantworten.

\(1^{0}\). Wird die gegebene Curve \(C^{n}\) in ihrer Ebene um den gegebenen Punct \(P\) beliebig herumbewegt und in der neuen Lage durch \(C_{1}^{n}\) bezeichnet, so schneiden sich beide Curven in \(n^{2}\) Puncten \(Q\); und bewegt man nun die Curve \(C_{1}^{n}\) wieder zurück, bis sie im Begriff ist, auf die anfängliche Curve \(C^{n}\) zu fallen, so ändern sich die \(n^{2}\) Schnittpuncte \(Q\) und im letzten Moment sind sie gerade die Fusspuncte der aus dem Pol \(P\) auf die Curve \(C^{n}\) zu fällenden Normalen, deren Zahl somit gleich \(n^{2}\) ist, und durch deren Fusspuncte, da sie als die Schnitte von \(C^{n}\) und \(C_{1}^{n}\) anzusehen sind, unendlich viele andere Curven \(n^{\text{ten}}\) Grades, ein Büschel Curven \(n^{\text{ten}}\) Grades, gehen. Durch \(\frac{1}{2}n(n+3)-1\) der \(n^{2}\) Fusspuncte \(Q\) sind daher die \(\frac{1}{2}(n-1)(n-2)\) übrigen bestimmt.

\(2^{0}\). Denkt man sich in der Ebene der gegebenen Curve \(C^{n}\) irgend einen Kegelschnittbüschel \(B(C^{2})\), d. h. alle Kegelschnitte, welche irgend 4 reelle oder imaginäre Puncte gemein haben, so giebt es unter denselben \(n(n+2.2-3) = n(n+1)\), welche die Curve \(C^{n}\) berühren\Fn{S. Monatsbericht der Berliner Akad. d. Wissenschaften vom August 1848; oder \Name{Crelle}'s Journal Bd. 47, S. 6. (Conf. Bd. II, \Go{or-f-S2-500}{S. 500} dieser Ausgabe.)}. Lässt man von den 4 Grundpuncten dieses Büschels zwei und zwei zusammenfallen, so dass sich die Kegelschnitte in zwei Puncten (reell oder imaginär) berühren, so ist die Berührungssehne, doppelt gedacht, als ein zum Büschel \NFolio{S2}{624}\(B(C^{2})\) gehöriger Kegelschnitt anzusehen, sowie jeder ihrer \(n\) Puncte, in welchen sie die Curve \(C^{n}\) trifft, als einer jener \(n(n+1)\) Berührungspuncte, so dass also die Curve \(C^{n}\) nur noch von \(n^{2}\) der übrigen, eigentlichen Kegelschnitte berührt wird. Da nun, wie \Name{Poncelet} zuerst gezeigt hat, ein System concentrischer Kreise als ein Büschel sich in zwei Puncten berührender Kegelschnitte anzusehen ist, welche die im Unendlichen liegende Gerade \(G_{\infty}\) zur ideellen Berührungssehne haben; so folgt also: \Sp{dass es unter allen um den gegebenen Punct \(P\) beschriebenen Kreisen im Allgemeinen \(n^{2}\) solche giebt, welche die gegebene Curve \(C^{n}\) berühren. Die nach den Berührungspuncten gezogenen Radien der Kreise sind die durch den Punct \(P\) gehenden Normalen der Curve \(C^{n}\).}

\(3^{0}\). Aus den Untersuchungen, auf welche der citirte Monatsbericht sich bezieht, namentlich aus der daselbst bereits erwähnten Eigenschaft (S. 496 d. Bd.): „\Sp{dass die algebraischen Curven durch projectivische Curven-Büschel niedrigeren Grades erzeugt werden,}“ ergiebt sich die dritte Art, die vorgelegte Frage zu beantworten, aus der zugleich noch einige interessante Umstände hervorgehen, die ich kurz andeuten will.

Mit der Curve \(C^{n}\) in gleicher Ebene sei noch irgend ein Kegelschnitt \(P^{2}\) gegeben. Von einem beliebigen Pol \(R\) seien die erste Polare in Bezug auf \(C^{n}\) und die Polare in Bezug auf \(P^{2}\) beziehlich \(C^{n-1}\) und \(P^{1}\); diese Polaren schneiden einander in \(n-1\) Puncten \(Q\), und die reciproken Polaren jedes dieser Puncte \(Q\) gehen durch jenen Pol \(R\), d. h. die \((n-1)^{\text{te}}\) Polare in Bezug auf \(C^{n}\) und die Polare in Bezug auf \(P^{2}\), beziehlich \(C^{1}\) und \(P_{1}^{1}\), von jedem der \(n-1\) Puncte \(Q\) gehen durch \(R\). Bewegt sich der Pol \(R\) in einer Geraden \(G\), so bilden seine Polaren \(C^{n-1}\) und \(P^{1}\) zwei Büschel \(B(C^{n-1})\) und \(B(P^{1})\) mit beziehlich \((n-1)^{2}\) Grundpuncten \(C\) und 1 Grundpunct \(P\); diese Puncte sind zugleich die Pole der Geraden \(G\) in Bezug auf die gegebenen Curven \(C^{n}\) und \(P^{2}\), nämlich \(G\) ist die \((n-1)^{\text{te}}\) Polare jedes der \((n-1)^{2}\) Puncte \(C\) in Bezug auf \(C^{n}\), sowie die Polare von \(P\) in Bezug auf \(P^{2}\). Die Büschel \(B(C^{n-1})\) und \(B(P^{1})\) sind, wenn man die demselben Pol \(R\) entsprechenden Glieder \(C^{n-1}\) und \(P^{1}\) als einander entsprechend annimmt, projectivisch und erzeugen eine Curve \(n^{\text{ten}}\) Grades, d. h. der Ort der \(n-1\) Schnitte \(Q\) je zweier entsprechenden Glieder \(C^{n-1}\) und \(P^{1}\) ist eine Curve \(n^{\text{ten}}\) Grades \(Q^{n}\), welche namentlich auch durch die genannten Grundpuncte \((n-1)^{2}C\) und \(1P\) geht. Jeder der \(n\) Schnitte der Curve \(Q^{n}\) mit der Geraden \(G\) soll \(Q_{1}\) heissen; (dieselben werden unter anderen durch eine metrische Relation bestimmt, die zwischen ihnen und den Puncten stattfindet, in welchen die Gerade \(G\) von den beiden Basen \(C^{n}\) und \(P^{2}\) geschnitten wird). Da nach der schon genannten Reciprocität umgekehrt von jedem Puncte \(Q\) in der Curve \(Q^{n}\) die polaren Geraden \(C^{1}\) und \(P_{1}^{1}\) in Bezug auf die Basen \(C^{n}\) und \(P^{2}\) durch \NFolio{S2}{625}den correspondirenden Pol \(R\) in der Geraden \(G\) gehen, so wird also jedes Paar Polaren \(C^{1}\) und \(P_{1}^{1}\) aus zwei parallelen Geraden bestehen, wenn die Gerade \(G\) ins Unendliche versetzt, wenn sie \(G_{\infty}\) wird; und wird dabei noch der Kegelschnitt \(P^{2}\) als Kreis angenommen, so stehen \(C^{1}\) und \(P_{1}^{1}\) auf der Geraden \(QP\) senkrecht, da \(P\), als Pol von \(G_{\infty}\), nunmehr der Mittelpunct von \(P^{2}\) ist. Unter diesen Annahmen wird also, wie man sieht, die Ortscurve \(Q^{n}\), oder zur Unterscheidung \(Q_{0}^{n}\), durch die Basis \(C^{n}\) und durch den Mittelpunct \(P\) des Kreises \(P^{2}\) allein bestimmt, und zwar, wie folgt:

„\Sp{Der Ort desjenigen Poles \(Q\), dessen \((n-1)^{\text{te}}\) Polare \(C^{1}\) in Bezug auf die gegebene Basis \(C^{n}\) auf der aus dem Pol nach einem gegebenen festen Puncte \(P\) gezogenen Geraden \(QP\) senkrecht steht, ist eine Curve \(n^{\text{ten}}\) Grades \(Q_{0}^{n}\), welche namentlich auch durch diesen festen Punct \(P\), sowie durch die \((n-1)^{2}\) Pole \(C\) der Geraden \(G_{\infty}\) in Bezug auf die Basis \(C^{n}\) geht.}“ „\Sp{Aendert der Punct \(P\) seine Lage, während die Basis \(C^{n}\) fest bleibt, so ändert sich auch die Curve \(Q_{0}^{n}\), aber sie geht stets durch die festen \((n-1)^{2}\) Pole \(C\) und hat auch mit der Geraden \(G_{\infty}\) unveränderliche \(n\) Schnitte \(Q_{1}\), so dass also ihre \(n\) Asymptoten constante Richtung behalten, sich selbst parallel bleiben.}“ (Die Unveränderlichkeit der \(n\) Puncte \(Q_{1}\) in der Geraden \(G_{\infty}\) wird dadurch bewirkt, dass nach einem \Name{Poncelet}'schen Satze „\Sp{alle Kreise \(P^{2}\) in der Ebene diese Gerade \(G_{\infty}\) zur gemeinschaftlichen ideellen Secante haben.}“) Die auf diese Weise bestimmte Curve \(Q_{0}^{n}\) schneidet die Basis \(C^{n}\) in \(n^{2}\) Puncten \(Q_{0}\) (\(= Q\)); die Polare \(C^{1}\) jedes dieser Puncte ist zugleich Tangente der Basis \(C^{n}\) in demselben, und somit die Gerade \(Q_{0}P\) die zugehörige Normale, woraus wiederum hervorgeht, \Sp{dass aus jedem Punct \(P\) je \(n^{2}\) Normalen \(PQ_{0}\) auf die Basis \(C^{n}\) gehen.} Alle Umstände zusammengefasst geben folgenden Satz:

„\Sp{Aus jedem Puncte \(P\) in der Ebene einer gegebenen Curve \(n^{\text{ten}}\) Grades \(C^{n}\) gehen \(n^{2}\) Normalen \(PQ_{0}\) auf die letztere; die \(n^{2}\) Fusspuncte \(Q_{0}\) derselben sammt dem Pol \(P\) liegen allemal in irgend einer anderen bestimmten Curve \(n^{\text{ten}}\) Grades \(Q_{0}^{n}\), so dass es also ebenso viele solche Curven giebt, als die Ebene Puncte enthält, indem jedem Pol \(P\) eine ihm eigenthümlich zugehörige Curve \(Q_{0}^{n}\) entspricht; und zwar haben alle diese Curven \(n^{2}-n+1\) bestimmte feste Puncte gemein, nämlich die \((n-1)^{2}\) Pole \(C\) der Geraden \(G_{\infty}\) in Bezug auf die Basis \(C^{n}\) und \(n\) bestimmte Puncte \(Q_{1}\) in dieser Geraden selbst; vermöge dieser letzteren Puncte \(Q_{1}\) haben die Asymptoten aller Curven \(Q_{0}^{n}\) die nämlichen bestimmten Richtungen.}“ Und umgekehrt: „\Sp{Jede durch die genannten \(n^{2}-n+1\) Puncte \(C\) und \(Q_{1}\) gehende Curve \(n^{\text{ten}}\) Grades ist eine der genannten Curven \(Q_{0}^{n}\) und schneidet die gegebene} \NFolio{S2}{626}\Sp{Basis \(C^{n}\) in solchen \(n^{2}\) Puncten \(Q_{0}\), deren zugehörige Normalen in einem Puncte \(P\) jener Curve sich treffen, der ihr entsprechender Pol ist.}“ „\Sp{Diejenigen unter allen diesen Curven \(Q_{0}^{n}\), welche durch einen gegebenen Punct \(Q\) gehen, bilden einen Curvenbüschel \(B(Q_{0}^{n})\) mit \(n^{2}\) Grundpuncten, nämlich ausser jenen \(n^{2}-n+1\) Puncten \(C\) und \(Q_{1}\) und dem gegebenen Puncte \(Q\) haben sie noch andere bestimmte \(n-2\) Puncte \([Q]\) gemein, welche mit dem gegebenen \(Q\) in derjenigen Geraden, etwa \(L\), liegen, die aus dem letzteren auf seine polare Gerade \(C^{1}\) senkrecht gezogen wird; durch jeden dieser neuen \(n-2\) Puncte \(Q\) wird der nämliche Curvenbüschel \(B(Q_{0}^{n})\) bestimmt, und die Polare \(C^{1}\) eines jeden derselben steht auf der Geraden \(L\) senkrecht; in dieser Geraden \(L\) liegen zugleich auch die allen diesen Curven, \(B(Q_{0}^{n})\), entsprechenden Pole \(P\), so dass der \(n^{\text{te}}\) Schnitt jeder dieser Curven mit \(L\) (ausser den \(n-1\) Schnitten \(Q\)) gerade ihr Pol \(P\) ist; diejenigen \(n-1\) Curven \(Q_{0}^{n}\), deren Pole \(P\) respective in die \(n-1\) Puncte \(Q\) fallen, berühren daselbst die Gerade \(L\); wird in jedem Pol \(P\) an die ihm zugehörige Curve \(Q_{0}^{n}\) die Tangente \(T\) gelegt, so ist der Ort aller dieser Tangenten eine Curve \(n^{\text{ter}}\) Classe \(T^{n}\), welche die Gerade \(L\) zur \((n-1)\)-fachen Tangente hat; ferner liegen die \(n-1\) Puncte \(Q\) allemal mit den \((n-1)^{2}\) festen Polen \(C\) zusammen in einer Curve \((n-1)^{\text{ten}}\) Grades \(C^{n-1}\), welche die erste Polare des im Unendlichen liegenden Punctes der genannten Polare \(C^{1}\) in Bezug auf die Basis \(C^{n}\) ist.}“ Umgekehrt: „\Sp{Liegen mehrere Pole \(P\) in irgend einer gegebenen Geraden \(L\), so schneiden sich die ihnen entsprechenden Curven \(Q_{0}^{n}\) in bestimmten \(n-1\) Puncten \(Q\) auf derselben Geraden, etc.}“ „\Sp{Soll eine der Curven \(Q_{0}^{n}\) durch irgend zwei gegebene Puncte \(Q\) gehen, so ist sie im Allgemeinen absolut bestimmt; denn die aus den zwei Puncten \(Q\) auf ihre respectiven polaren Geraden \(C^{1}\) senkrecht gezogenen Geraden \(L\) schneiden sich im Pol \(P\) der verlangten Curve \(Q_{0}^{n}\).}“

Dieser Satz mag noch in folgender Hinsicht ergänzt werden. Die gegebene Basis \(C^{n}\) wird von der im Unendlichen liegenden Geraden \(G_{\infty}\) in \(n\) Puncten \(A\) geschnitten. Man denke alle möglichen Curven \(n^{\text{ten}}\) Grades, welche die gegebene in jedem der \(n\) Puncte \(A\) \(n\)-punctig berühren, so hat man einen speciellen Curvenbüschel \(B(C^{n})\), dessen \(n^{2}\) Grundpuncte nur in den \(n\) Puncten \(A\) liegen (so dass insbesondere auch die \(n\)-fache Gerade \(G_{\infty}\) als ein Glied desselben anzusehen ist). Dabei haben alle diese Curven jene mehrgenannten \(n^{2}-n+1\) Puncte \(C\) und \(Q_{1}\) im obigen Sinne gemein, und die jedem Pol \(Q\) in Bezug auf alle Curven entsprechenden \NFolio{S2}{627}Polaren \(C^{1}\) sind jedesmal unter sich parallel. Dadurch wird bewirkt: „\Sp{dass, wenn aus irgend einem Pol \(P\) auf alle Curven \(B(C^{n})\) Normalen gezogen werden, nämlich auf jede Curve \(n^{2}\) Normalen, dann die sämmtlichen Fusspuncte \(Q_{0}\) in einer und derselben Curve \(Q_{0}^{n}\) liegen und zwar sie ganz erfüllen;}“ \Sp{oder mit anderen Worten:} „\Sp{dass jede beliebige Gerade \(N\) im Allgemeinen auf je \(n-1\) der gegebenen Curven \(B(C^{n})\) normal steht, also \(n-1\) Fusspuncte \(Q_{0}\) hat, und dass, wenn sich dieselbe um irgend einen in ihr angenommenen Pol \(P\) herumbewegt, dann jene \(n-1\) Puncte \(Q_{0}\) die diesem Pol \(P\) entsprechende Curve \(Q_{0}^{n}\) beschreiben; und dass umgekehrt jede durch die \(n^{2}-n+1\) festen Puncte \(C\) und \(Q_{1}\) gehende Curve \(n^{\text{ten}}\) Grades \(Q_{0}^{n}\) die gegebenen Curven \(B(C^{n})\) so schneidet, dass die Normalen der letzteren in ihren respectiven Schnittpuncten sämmtlich in irgend einem und demselben Puncte \(P\) sich treffen, der allemal in jener Curve \(Q_{0}^{n}\) liegt.}“ „\Sp{Wird in jedem Puncte \(Q_{0}\), in welchem die Transversalcurve \(Q_{0}^{n}\) eine der gegebenen Curven \(B(C^{n})\) schneidet, an letzteren die Tangente \(T\) gelegt, so umhüllen alle diese Tangenten eine Curve \((2n-1)^{\text{ter}}\) Classe \(T^{2n-1}\), welche die Gerade \(G_{\infty}\) zur \(n\)-fachen Tangente hat.}“

Es wird nicht uninteressant sein, wenn wir die vorstehenden Sätze für den einfachsten Fall kurz wiederholen, wo \(n = 2\), also die angegebene Basis \(C^{n}\) nur ein Kegelschnitt \(C^{2}\) ist, und ebenso alle Curven \(Q_{0}^{n}\) nur Kegelschnitte \(Q_{0}^{2}\) sind. Für diesen Fall reduciren sich die \((n-1)^{2}\) Pole \(C\) auf einen einzigen, auf den Mittelpunkt \(C\) von \(C^{2}\); die 2 (\(= n\)) Puncte \(Q_{1}\) auf der Geraden \(G_{\infty}\), sind die im Unendlichen liegenden Puncte der Axen \(X\) und \(Y\) der Basis \(C^{2}\); und da nun jede Curve \(Q_{0}^{2}\) durch diese 2 Puncte \(Q_{1}\) geht, so folgt, \Sp{dass dieselben sämmtlich gleichseitige Hyperbeln sind, deren Asymptoten den Axen \(X\), \(Y\) der Basis \(C^{2}\) parallel laufen.} Danach hat man folgenden, zum Theil bekannten, speciellen Satz:

„\Sp{Aus jedem Punct \(P\) in der Ebene eines gegebenen Kegelschnittes \(C^{2}\) gehen 4 Normalen \(PQ_{0}\) auf den letzteren (reell oder imaginär); die 4 Fusspuncte \(Q_{0}\) derselben und der Pol \(P\) liegen allemal mit dem Mittelpunct \(C\) des Kegelschnittes und den unendlich entfernten Puncten, \(2Q_{1}\), seiner Axen \(X\), \(Y\) zusammen in einer gleichseitigen Hyperbel \(Q_{0}^{2}\), so dass also alle auf diese Weise bestimmten gleichseitigen Hyperbeln die drei Puncte \(C\) und \(2Q_{1}\) gemein und vermöge der \(2Q_{1}\) ihre Asymptoten den Axen \(X\), \(Y\) parallel haben.}“ Und umgekehrt: „\Sp{Jede gleichseitige Hyperbel \(Q_{0}^{2}\), welche durch den Mittelpunct \(C\)} \NFolio{S2}{628}\Sp{und durch die im Unendlichen liegenden Puncte, \(2Q_{1}\), der Axen des gegebenen Kegelschnittes \(C^{2}\) geht, schneidet den letzteren in 4 solchen Puncten \(Q_{0}\), deren zugehörige Normalen in irgend einem Puncte \(P\) der Hyperbel sich treffen. Bewegt sich der Pol \(P\) in irgend einer gegebenen Geraden \(L\), so geht die ihm entsprechende gleichseitige Hyperbel \(Q_{0}^{2}\) stets durch einen bestimmten Punct \(Q\) in dieser Geraden; und umgekehrt: alle gleichseitigen Hyperbeln \(Q_{0}^{2}\), welche ausser durch jene drei festen Puncte \(C\) und \(2Q_{1}\) noch durch irgend einen gegebenen vierten Punct \(Q\) gehen, und somit einen Büschel \(B(Q_{0}^{2})\) bilden, haben ihre Pole \(P\) auf derjenigen Geraden \(L\), welche durch den Punct \(Q\) geht und auf dessen Polare \(C^{1}\) (in Bezug auf die Basis \(C^{2}\)) senkrecht steht.}“ „\Sp{Soll die gleichseitige Hyperbel \(Q_{0}^{2}\) durch irgend zwei gegebene Puncte \(Q\) gehen, so ist sie bestimmt, und die aus diesen Puncten auf deren respective Polaren \(C^{1}\) gefällten Perpendikel \(L\) treffen sich im Pol \(P\) derselben.}“ --- Ferner: „\Sp{Denkt man sich statt der einzelnen Basis \(C^{2}\) einen Kegelschnitt-Büschel \(B(C^{2})\), welche einander in zwei (reellen oder imaginären) Puncten \(A\) auf der Geraden \(G_{\infty}\) berühren, oder, was dasselbe ist, alle Kegelschnitte, die dem gegebenen \(C^{2}\) ähnlich und mit ihm ähnlich liegend und concentrisch sind, und fällt aus irgend einem Pol \(P\) Normalen auf dieselben, so liegen sämmtliche Fusspuncte \(Q_{0}\) dieser Normalen in einer der genannten gleichseitigen Hyperbeln \(Q_{0}^{2}\) und erfüllen sie ganz; und umgekehrt: jede durch die drei Puncte \(C\) und \(2Q_{1}\) gehende gleichseitige Hyperbel \(Q_{0}^{2}\) schneidet sämmtliche gegebenen Kegelschnitte \(B(C^{2})\) in solchen Puncten \(Q_{0}\), deren zugehörige Normalen durch einen und denselben Punct \(P\) der nämlichen Hyperbel gehen.}“ „\Sp{Liegt der Pol \(P\), aus welchem die Normalen auf die gegebenen Curven \(B(C^{2})\) gefällt werden, insbesondere in einer der beiden Axen \(X\) oder \(Y\), so zerfällt die entsprechende gleichseitige Hyperbel \(Q_{0}^{2}\) in zwei Geraden, wovon die eine jene Axe selbst ist, und die andere auf ihr senkrecht steht. Ebenso zerfällt \(Q_{0}^{2}\) in zwei Geraden, wenn der Pol \(P\) in der Geraden \(G_{\infty}\) liegt, wovon die eine diese Gerade selbst ist, und die andere durch den Mittelpunct \(C\) geht.}“ --- Einen wesentlichen Theil dieser die Kegelschnitte betreffenden Eigenschaften hat \Name{Poncelet} zuerst gegeben (Traité des propriétés projectives des figures p. 288 art. 492), und denselben Theil hat auch \Name{Joachimsthal} behandelt (\Name{Crelle}'s Journ. für Mathem. Bd. 26, Heft II). Mit den vorstehenden Sätzen steht auch noch der folgende in unmittelbarer Beziehung, nämlich:

\NFolio{S2}{629}„\Sp{Werden in den je 4 Fusspuncten \(Q_{0}\) der aus irgend einem Puncte \(P\) auf die gegebene Basis \(C^{2}\) gefällten Perpendikel an die Basis Tangenten \(T\) gelegt, so berühren diese 4 Tangenten \(T\) mit den beiden Axen \(X\) und \(Y\) zusammen allemal irgend eine Parabel, deren Leitlinie durch den Mittelpunct \(C\) der Basis geht; und umgekehrt: jede Parabel, welche die Axen der Basis \(C^{2}\) berührt, hat mit dieser 4 solche Tangenten \(T\) gemein, welche die Basis in 4 Puncten \(Q_{0}\) berühren, deren zugehörige Normalen allemal in irgend einem Puncte \(P\) zusammentreffen. Danach entspricht also jedem Puncte \(P\) in der Ebene eine bestimmte, die beiden Axen \(X\) und \(Y\) der Basis \(C^{2}\) berührende Parabel, und auch umgekehrt; bewegt sich der Punct \(P\) in einer gegebenen Geraden \(L\), so berührt die ihm entsprechende Parabel stets irgend eine bestimmte andere Gerade, und auch umgekehrt; liegt der Punct \(P\) insbesondere in der Evolute der Basis \(C^{2}\), so berührt die Parabel die Basis, und auch umgekehrt.}“

II. Die gesammten Normalen jeder Curve \(C_{0}\) sind Tangenten einer anderen Curve \(E_{0}\), welche die \Sp{Evolute} von \(C_{0}\) heisst. Durch die vorstehende Betrachtung haben wir bereits die Classe der Evolute \(E_{0}\) gefunden; nämlich sie ist von der \((n^{2})^{\text{ten}}\) Classe, wenn die gegebene Basis \(C_{0}\) vom \(n^{\text{ten}}\) Grad \(= C^{n}\) ist. Durch die eigenthümliche Beziehung, welche beide Curven zu einander haben, werden auch ihre Eigenschaften, namentlich ihre singulären Elemente (Puncte und Tangenten) in gegenseitige Abhängigkeit gesetzt, und zwar, wie folgt.

\(a\). Jedem Wendepunct der Basis \(C^{n}\) entspricht ein im Unendlichen liegender Punct der Evolute \(E_{0}\), oder die Normale im Wendepunct der ersteren ist eine Asymptote der letzteren, und auch umgekehrt, so dass also \(E_{0}\) ebenso viele geradlinige Asymptoten hat und die Gerade \(G_{\infty}\) in ebenso vielen Puncten \(B\) schneidet, als die Basis \(C^{n}\) Wendepuncte hat, also im Allgemeinen \(3n(n-2)\).

\(b\). Jedem der im Unendlichen liegenden \(n\) Puncte \(A\) der Basis \(C^{n}\) entspricht ein Rückkehrpunct \(R_{1}\) der Evolute \(E_{0}\), der ebenfalls im Unendlichen, auf der Geraden \(G_{\infty}\) liegt, indem diese die zugehörige Rückkehrtangente ist; demnach ist also die Gerade \(G_{\infty}\) eine \(n\)-fache Rückkehrtangente der Evolute \(E_{0}\). Die Tangenten der Basis in den \(n\) Puncten \(A\) sind ihre Asymptoten; nach den zu diesen Asymptoten senkrechten Richtungen liegen die \(n\) Rückkehrpuncte \(R_{1}\), d. h. die aus irgend einem Punct auf die Asymptoten gefällten Perpendikel gehen durch die correspondirenden Rückkehrpuncte \(R_{1}\) auf der Geraden \(G_{\infty}\). --- Da die Gerade \(G_{\infty}\) in jedem der \(n\) Puncte \(R_{1}\) mit der Curve \(E_{0}\) drei Puncte gemein hat, was mit den vorgenannten \(3n(n-2)\) Puncten \(B\) (\(a\)) zusammen
\[3n+3n(n-2) = 3n(n-1)\] \NFolio{S2}{630}gemeinschaftliche Puncte der \(G_{\infty}\) mit \(E_{0}\) ausmacht, so folgt also, \Sp{dass die Evolute \(E_{0}\) vom \(3n(n-1)^{\text{ten}}\) Grad ist.}

\(c\). Jedem Scheitel \(S\), d. h. jedem solchen Punct der Basis \(C^{n}\), in welchem sie von einem Kreise vierpunctig berührt wird, entspricht abermals ein Rückkehrpunct \(R\) der Evolute \(E_{0}\), und auch umgekehrt. Daraus geht hervor, dass die vorigen \(n\) Puncte \(A\) ebenfalls als solche Scheitel \(S\) anzusehen sind, die sich jedoch von diesen dadurch unterscheiden, dass der zugehörige, vierpunctig berührende Kreis unendlich gross ist, und zwar aus der doppeltgedachten entsprechenden Asymptote besteht.

\(d\). Steht eine Gerade in zwei verschiedenen Puncten auf der Basis \(C^{n}\) normal, so dass sie eine Doppelnormale ist, so ist sie auch eine Doppeltangente der Evolute \(E_{0}\), und auch umgekehrt. Da nun die Gerade \(G_{\infty}\) eine \(n\)-fache Tangente der \(E_{0}\) ist (\(b\).), so kann man sie, wenn es die Umstände erheischen, auch als eine \(n\)-fache Normale der \(C^{n}\) ansehen.

\(e\). Einem Rückkehrpunct der Basis \(C^{n}\) entspricht ein Wendepunct der Evolute \(E_{0}\), und auch umgekehrt. Wenn aber die Basis eine allgemeine freie Curve \(n^{\text{ten}}\) Grades ist, so hat sie keinen Rückkehrpunct, und in diesem Falle hat dann auch die Evolute \(E_{0}\) keinen \Sp{eigentlichen} Wendepunct.

Hieraus und mit Hülfe der im oben citirten Monatsbericht gegebenen Formeln ergiebt sich folgender Satz:

„\Sp{Die Evolute \(E_{0}\) einer allgemeinen Curve \(n^{\text{ten}}\) Grades \(C^{n}\) ist eine Curve}
\[(n^{2})^{\text{ter}} \text{ Classe und } 3n(n-1)^{\text{ten}} \text{ Grades;} \tag*{\(1^{0}\).}\]
\Sp{dieselbe hat im Allgemeinen keinen eigentlichen Wendepunct und nur}
\[3n(n-2) \tag*{\(2^{0}\).}\]
\Sp{geradlinige Asymptoten, die zugleich die Normalen der Curve \(C^{n}\) in ihren Wendepuncten sind; die übrigen \(3n\) Asymptoten fallen auf die im Unendlichen liegende Gerade \(G_{\infty}\), indem diese eine \(n\)-fache Rückkehrtangente der Curve \(E_{0}\) ist, und zwar liegen die \(n\) Rückkehrpuncte \(R_{1}\) nach den zu den Asymptoten der Basis \(C^{n}\) senkrechten Richtungen. Im Ganzen hat die Evolute \(E_{0}\)}
\[3n(2n-3) \tag*{\(3^{0}\).}\]
\Sp{Rückkehrpuncte \(R_{1}\) und \(R\), nämlich ausser den genannten \(n\) Puncten \(R_{1}\) noch \(2n(3n-5)\) solche Rückkehrpuncte \(R\), welche die Mittelpuncte derjenigen Kreise sind, welche die Basis in den correspondirenden Puncten \(S\) vierpunctig berühren, so dass also die gegebene Basis \(C^{n}\)}
\[2n(3n-5) \tag*{\(4^{0}\).}\] \NFolio{S2}{631}\Sp{solche Scheitel \(S\) hat, in denen sie von einem nicht unendlich grossen Kreise vierpunctig berührt wird. Ferner hat die Evolute \(E_{0}\) im Ganzen}
\[\frac{1}{2}n(n-1)(n^{2}+n-3) \tag*{\(5^{0}\).}\]
\Sp{Doppeltangenten, oder die \(C^{n}\) hat so viele Doppelnormalen; dabei ist jedoch die Gerade \(G_{\infty}\) für \(\frac{1}{2}n(n-1)\) Doppeltangenten mitgezählt, so dass ohne dieselbe und im engeren Sinne nur}
\[\frac{1}{2}n(n-1)(n^{2}+n-4) \tag*{\(6^{0}\).}\]
\Sp{Doppeltangenten der \(E_{0}\) oder Doppelnormalen der \(C^{n}\) stattfinden.}“

Ist die gegebene Basis insbesondere nur vom zweiten oder dritten Grad, so ergeben sich gemäss diesem Satze folgende Eigenschaften.

\(A\). Die Evolute \(E_{0}\) eines allgemeinen Kegelschnittes \(C^{2}\) ist eine Curve vierter Classe und sechsten Grades (\(1^{0}\).), wie bekannt; dieselbe hat keinen eigentlichen Wendepunct und auch keine Asymptote (\(2^{0}\).); dagegen hat sie die Gerade \(G_{\infty}\) zur doppelten Rückkehrtangente, und im Ganzen hat sie 6 Rückkehrpuncte (\(3^{0}\).), nämlich \(2R_{1}\) (auf \(G_{\infty}\)) und \(4R\), die letzteren sind die Mittelpuncte derjenigen nicht unendlich grossen 4 Kreise, welche den Kegelschnitt \(C^{2}\) in den entsprechenden 4 Scheiteln \(S\) (\(4^{0}\).) vierpunctig berühren; ferner hat \(E_{0}\) im Ganzen 3 Doppeltangenten (\(5^{0}\).), die zugleich Doppelnormalen der \(C^{2}\) sind; und zwar bestehen dieselben aus der Geraden \(G_{\infty}\) und aus den beiden Axen \(X\) und \(Y\) (\(6^{0}\).) von \(C^{2}\), also aus den 3 Axen von \(C^{2}\), indem auch \(G_{\infty}\) als Axe anzusehen ist;\Fn{Auch bei allgemeiner Betrachtung der Brennpuncte des Kegelschnittes \(C^{2}\) tritt die Gerade \(G_{\infty}\) als dritte Axe desselben auf, indem man findet, dass \(C^{2}\) in seiner Ebene 3 Paar Brennpuncte hat, beziehlich in den 3 Axen \(X\), \(Y\) und \(G_{\infty}\), die aber in zwei Axen imaginär und nur in einer reell sind.} hier sind jedoch \(X\) und \(Y\) nicht gewöhnliche Doppeltangenten der \(E_{0}\); sondern sie sind (wie \(G_{\infty}\)) doppelte Rückkehrtangenten in 2 und 2 der genannten \(4R\), so dass also die Scheitel dieser Axen \(X\) und \(Y\) die genannten 4 Scheitel \(S\) der Curve \(C^{2}\) sind. Oder kurz gefasst kann man so sagen: Die drei Axen \(X\), \(Y\) und \(G_{\infty}\) des Kegelschnittes \(C^{2}\) sind zugleich Axen seiner Evolute \(E_{0}\); dieselben sind Doppelnormalen von \(C^{2}\) und doppelte Rückkehrtangenten von \(E_{0}\); ihre 3 Paar Scheitel sind diejenigen 6 Puncte (\(4S\) und \(2A\)), in denen \(C^{2}\) von einem Kreise vierpunctig berührt wird, und die in ihnen liegenden 3 Paar Rückkehrpuncte (\(4R\) und \(2R_{1}\)) der \(E_{0}\) sind die Mittelpuncte dieser Kreise; in je einer Axe (\(Y\) oder \(G_{\infty}\)) ist das Paar Rückkehrpuncte und Scheitel imaginär, in den beiden anderen reell. Die Puncte \(2R_{1}\) auf \(G_{\infty}\) liegen nach den zu den Asymptoten von \(C^{2}\) senkrechten Richtungen.

\NFolio{S2}{632}\(B\). Die Evolute \(E_{0}\) einer allgemeinen Curve dritten Grades \(C^{3}\) ist eine Curve neunter Classe und achtzehnten Grades (\(1^{0}\).); sie hat nur 9 Asymptoten, wovon 3 reell und 6 imaginär sind, aber dazu hat sie die Gerade \(G_{\infty}\) zur dreifachen Rückkehrtangente, was die fehlenden 6\Sic{225} Asymptoten vertritt; ferner hat sie ausser den 3 Rückkehrpuncten \(R_{1}\) auf \(G_{\infty}\) noch 24 Rückkehrpuncte \(R\), und diesen entsprechend hat die Basis \(C^{3}\) 24 solche Scheitel \(S\) (\(4^{0}\).), in denen sie von Kreisen vierpunctig berührt wird, welche die respectiven Puncte \(R\) zu Mittelpuncten haben; ferner hat \(E_{0}\) ausser der Geraden \(G_{\infty}\) noch 24 Doppeltangenten, die zugleich die sämmtlichen Doppelnormalen der \(C^{3}\) sind (\(6^{0}\).); etc. --- Da die Basis \(C^{3}\) von der \(3.2 =\) sechsten Classe ist, so hat sie mit ihrer Evolute \(E_{0}\) im Ganzen \(6\times 9 = 54\) Tangenten \(T\) gemein, also:

„\Sp{Die allgemeine Curve dritten Grades \(C^{3}\) hat im Ganzen 54 solche Normalen \(T\), welche zugleich Tangenten derselben sind;}“ d. h. eine solche \(T\) steht in irgend einem Puncte \(Q\) normal auf der Curve und berührt sie in einem anderen Puncte \(A\). Sei \(U\) die Tangente der Curve in \(Q\), so ist der rechte Winkel (\(TU\)) der Curve umschrieben, und sein Scheitel \(Q\) liegt in derselben und ist zugleich der Berührungspunct des einen Schenkels. „\Sp{Es giebt andere bestimmte 54 Puncte \(Q_{1}\) in der Curve \(C^{3}\), in welchen der Scheitel eines ihr umschriebenen rechten Winkels liegen kann, aber wobei sie von dessen Schenkeln in anderen Puncten berührt wird.}“ Nämlich: „\Sp{Der Ort der Scheitel aller der gegebenen Curve \(C^{3}\) umschriebenen rechten Winkel (\(TU\)) ist eine Curve sechsunddreissigsten Grades}\Fn{Der allgemeine Satz heisst: „\Sp{Der Ort der Scheitel aller rechten Winkel, welche einer gegebenen Curve \(k^{\text{ter}}\) Classe umschrieben sind, ist eine Curve \((k^{2})^{\text{ten}}\) Grades.}“ --- Der Widerspruch, in welchen dieser Satz mit dem bekannten Satze über den Kegelschnitt tritt, ist \Sp{nur scheinbar}.}, \Sp{und die \(3\times 36 = 108\) gegenseitigen Schnittpuncte beider Curven bestehen aus den genannten \(54Q\) und \(54Q_{1}\).}“

Ein anderer Lehrsatz ist der:

„\Sp{Bewegt sich der Scheitel eines rechten Winkels (\(TU\)) in der gegebenen Curve \(C^{3}\), während der eine Schenkel \(U\) dieselbe stets berührt, so beschreibt der andere Schenkel \(T\) (als Tangente) eine Curve achtzehnter Classe \(T^{18}\) und dreiunddreissigsten Grades, welche mit der Evolute \(E_{0}\) die 9 Asymptoten gemein hat; ihre übrigen 24 Asymptoten fallen auf die Gerade \(G_{\infty}\), und zwar berührt sie diese in den 3 Rückkehrpuncten \(R_{1}\) der Evolute \(E_{0}\) mit je 4 Zweigen, so dass sie die \(G_{\infty}\) zur zwölffachen Tangente hat; etc.}“

Mit Berücksichtigung der Eigenschaften der in meiner früheren Abhandlung \NFolio{S2}{633}(Bd. 47 S. 43 d. \Name{Crelle}'schen Journals, cf. Bd. II, S. 537 d. Ausg.) durch \(\mathfrak{S}^{9}\) bezeichneten Curve, schliesst man:

„\Sp{Dass die allgemeine Curve dritten Grades \(C^{3}\) im Ganzen 33 solche Normalen hat, von welchen sie ausser in dem Fusspuncte \(Q\) in zwei anderen Puncten \(A\) und \(B\) geschnitten wird, deren zugehörige Tangenten parallel sind.}“

\Head{\HeadMark{II42-h5851}{Ueber die Normalen aus einem Puncte auf eine algebraische Fläche}Ueber die Normalen aus einem Puncte auf eine algebraische Fläche.}
III. Die Zahl der Normalen, welche aus irgend einem Puncte auf eine gegebene Fläche \(n^{\text{ten}}\) Grades gehen, kann durch analoges Verfahren gefunden werden, wie oben für die Curven (I.), und namentlich gewährt auch hier die dritte Verfahrungsart (entsprechend I. \(3^{0}\).) umfassendere interessante Resultate, auf deren kurze nähere Andeutung ich mich hier beschränke.

\Sp{Hülfssatz 1. Irgend zwei in derselben Ebene liegende Curven \(n^{\text{ten}}\) und \(p^{\text{ten}}\) Grades, \(C^{n}\) und \(D^{p}\), haben im Allgemeinen}
\[(n+p-2)^{2}-(n-1)(p-1)\]
\Sp{Paare gemeinschaftlicher Pole \(Q_{1}\) und polarer Geraden \(L^{1}\), d. h. es giebt in der Ebene die genannte Zahl solcher Pole \(Q_{1}\), deren \((n-1)^{\text{te}}\) und \((p-1)^{\text{te}}\) Polaren rücksichtlich der Basen \(C^{n}\) und \(D^{p}\), beziehlich \(C^{1}\) und \(D^{1}\), auf einander fallen, eine Gerade \((C^{1}D^{1}) = L^{1}\) sind. Ist insbesondere \(p = 2\), also \(D^{p} = D^{2}\) nur ein Kegelschnitt, so reducirt sich die Zahl der Pole \(Q_{1}\) auf}
\[n^{2}-n+1,\]
\Sp{und diese Zahl bleibt, wenn der Kegelschnitt insbesondere ein Kreis oder selbst ein imaginärer Kreis wird.}

\Sp{Hülfssatz 2. Jeder Ebene \(E\) entsprechen in Bezug auf eine gegebene Fläche \(n^{\text{ten}}\) Grades \(F^{n}\) je \((n-1)^{3}\) verschiedene Pole \(F\), d. h. die Ebene ist für jeden dieser Pole die \((n-1)^{\text{te}}\) Polare in Bezug auf die Fläche \(F^{n}\), oder kurz gesagt: sie ist die \emph{Polar-Ebene} jedes dieser Pole \(F\). Nämlich jedem beliebigen Pol \(Q\) entspricht nur eine bestimmte Polar-Ebene \(F^{1}\), aber dieser entsprechen umgekehrt \((n-1)^{3}\) verschiedene Pole \(Q\). Die der im Unendlichen liegenden Ebene \(E_{\infty}\) in Bezug auf die gegebene Fläche \(F^{n}\) entsprechenden \((n-1)^{3}\) Pole sollen durch \(F_{0}\) bezeichnet werden.}

Auf diese Hülfssätze und Erklärungen gestützt, lassen sich die erwähnten Resultate, wie folgt, angeben:

\NFolio{S2}{634}„\Sp{In Bezug auf eine gegebene allgemeine Fläche \(n^{\text{ten}}\) Grades \(F^{n}\) und in Rücksicht auf irgend einen beliebig gewählten festen Punct \(P\) ist der Ort desjenigen Poles \(Q\), dessen Polar-Ebene \(F^{1}\) in Bezug auf die Fläche auf der Geraden, die ihn mit dem festen Puncte verbindet, d. i. auf der jedesmaligen Geraden \(QP\) senkrecht steht, eine Raumcurve (Curve doppelter Krümmung) \((n^{2}-n+1)^{\text{ten}}\) Grades,}
\[Q^{n^{2}-n+1},\]
\Sp{welche auch durch den Punct \(P\) geht und in demselben das aus ihm auf seine Polar-Ebene gefällte Perpendikel zur Tangente hat; für diejenigen Pole \(Q_{0}\) (\(= Q\)), in welchen diese Curve die Fläche trifft, wird die entsprechende Polar-Ebene \(F_{0}^{1}\) zugleich die Berührungs-Ebene der Fläche in demselben, und somit die Gerade \(PQ_{0}\) die zugehörige Normale, und folglich gehen aus jedem beliebigen Puncte \(P\) im Allgemeinen}
\[n\times (n^{2}-n+1)\]
\Sp{Normalen \(PQ_{0}\) auf die gegebene Fläche \(F^{n}\) und die \(n(n^{2}-n+1)\) Fusspuncte \(Q_{0}\) derselben sammt dem Puncte \(P\) liegen in der genannten Raumcurve \(Q^{n^{2}-n+1}\).}“ Noch mehr: „\Sp{Diese Curve geht auch allemal durch die \((n-1)^{3}\) Pole \(F_{0}\) der im Unendlichen liegenden Ebene \(E_{\infty}\) (2.), sowie durch \(n^{2}-n+1\) bestimmte Puncte \(Q_{1}\) in dieser Ebene, und zwar sind diese Puncte \(Q_{1}\) nach dem Sinne des ersten Hülfssatzes (1.) die gemeinschaftlichen Pole derjenigen zwei Curven \(C_{\infty}^{n}\) und \(D_{\infty}^{2}\), in welchen die Ebene \(E_{\infty}\) von der gegebenen Fläche \(F^{n}\) und von irgend einer Kugel \(F_{0}^{2}\) geschnitten wird,}\Fn{Nach \Name{Poncelet}'s Satz haben alle Kugeln mit der Ebene \(E_{\infty}\) den nämlichen imaginären Kreis gemein.} \Sp{wobei also \(D_{\infty}^{2}\) ein imaginärer Kreis ist (1.). Demnach gehen also die allen Puncten \(P\) des Raumes auf diese Weise entsprechenden Curven \(Q^{n^{2}-n+1}\) sämmtlich durch die genannten festen}
\[(n-1)^{3} \text{ Pole } F_{0} \text{ und } (n^{2}-n+1) \text{ Puncte } Q_{1},\]
\Sp{und vermöge der letzteren Puncte, \(Q_{1}\), haben die Asymptoten aller Curven dieselben bestimmten Richtungen, nämlich sie sind nach diesen Puncten gerichtet, so dass die Asymptoten einer jeden mit den Asymptoten jeder anderen parallel sind.}“ Da die aus irgend einem Puncte \(Q\) der Curve \(Q^{n^{2}-n+1}\) nach allen anderen Puncten derselben gezogenen Geraden in einer Kegelfläche \(n(n-1)^{\text{ten}}\) Grades liegen, welche jenen Punct \(Q\) zum Scheitel (Mittelpunct) hat; so kann man auch sagen:

\NFolio{S2}{635}„\Sp{Die aus irgend einem Puncte \(P\) auf die gegebene Fläche \(F^{n}\) gefällten \(n(n^{2}-n+1)\) Normalen \(PQ_{0}\), nebst den aus \(P\) nach jenen festen Puncten, \(F_{0}\) und \(Q_{1}\), gezogenen respective \((n-1)^{3}\) Geraden \(PF_{0}\) und \(n^{2}-n+1\) Geraden \(PQ_{1}\), alle diese, zusammen \(= n(2n^{2}-3n+3)\) Geraden, sammt dem aus \(P\) auf seine Polar-Ebene gefällten Perpendikel, liegen allemal in einer Kegelfläche \(n(n-1)^{\text{ten}}\) Grades; und ebenso liegen die aus jedem der genannten Puncte (\(Q_{0}\), \(F_{0}\) und \(Q_{1}\)) nach allen übrigen (und nach \(P\)) gezogenen Geraden in einer Kegelschnittfläche\Sic{226} desselben Grades, die für die Puncte \(Q_{1}\) insbesondere in einen Cylinder übergeht.}“

Auch hier findet eine analoge Ergänzung statt, wie oben (I. \(3^{0}\).). Man denke sich alle Flächen \(n^{\text{ten}}\) Grades, welche die gegebene Fläche \(F^{n}\) längs ihrer Schnittcurve \(C_{\infty}^{n}\) mit der Ebene \(E_{\infty}\) überall \(n\)-punctig berühren, d. h. man denke sich den besonderen Flächenbüschel \(B(F^{n})\), dessen Grundcurve (gemeinschaftliche Schnittcurve, die im Allgemeinen eine Raumcurve \((n^{2})^{\text{ten}}\) Grades ist) aus der \(n\)-fach gedachten Curve \(C_{\infty}^{n}\) besteht, so dass die \(n\)-fach gedachte Ebene \(E_{\infty}\) als ein Glied dieses Büschels anzusehen ist, so haben alle diese Flächen, \(B(F^{n})\), die vorgenannten \((n-1)^{3}\) Pole \(F_{0}\) der Ebene \(E_{\infty}\), sowie die in dieser Ebene liegenden \(n^{2}-n+1\) Puncte \(Q_{1}\) gemein, und die jedem beliebigen Pol \(Q\) in Rücksicht auf alle Flächen entsprechenden Polar-Ebenen, \(F^{1}\), sind jedesmal unter sich parallel. Daraus folgt:

„\Sp{Fällt man aus irgend einem Puncte \(P\) auf alle Flächen des eben beschriebenen besonderen Flächenbüschels \(B(F^{n})\) Normalen, auf jede Fläche \(n(n^{2}-n+1)\) Normalen \(PQ_{0}\), so liegen alle diese Normalen in einer und derselben Kegelfläche \(n(n-1)^{\text{ten}}\) Grades, und ihre sämmtlichen Fusspuncte \(Q_{0}\) liegen in einer Raumcurve \((n^{2}-n+1)^{\text{ten}}\) Grades, \(Q^{n^{2}-n+1}\), die sie ganz erfüllen und die allemal (sowie auch der genannte Kegel) durch die mehr genannten \(n(n^{2}-2n+2)\) festen Puncte \(F_{0}\) und \(Q_{1}\) geht.}“ „\Sp{Versetzt man den Punct \(P\) ins Unendliche, in die Ebene \(E_{\infty}\), so zerfällt die Kegelfläche, sowie auch die Raumcurve \(Q^{n^{2}-n+1}\) in bestimmte Theile.}“

In Betreff des obigen Satzes ist zu bemerken, dass für den Fall, wo die gegebene Fläche \(F^{n}\) nur vom \(2^{\text{ten}}\) Grad, \(= F^{2}\), ist, Herr \Name{Terquem} irgendwo zuerst bewiesen hat: „\Sp{dass aus jedem Puncte im Allgemeinen je 6 Normalen auf dieselbe gehen, und dass solche 6 Normalen jedesmal in einer Kegelfläche zweiten Grades liegen.}“ Gemäss dem Vorstehenden erhält nun aber dieser Satz folgende Erweiterung. Der Ebene \(E_{\infty}\) entspricht für diesen Fall nur ein einziger Pol \(F_{0}\), da \((2-1)^{3} = 1\) ist, und zwar ist derselbe der Mittelpunct der \NFolio{S2}{636}gegebenen Fläche \(F^{2}\); die in \(E_{\infty}\) liegenden \(n^{2}-n+1\) Puncte \(Q_{1}\) reduciren sich auf \(3Q_{1}\), und zwar sind sie die im Unendlichen liegenden Puncte der 3 Axen \(X\), \(Y\) und \(Z\) der Fläche \(F^{2}\). Danach lautet der vollständige Satz, wie folgt:

„\Sp{Auf eine gegebene allgemeine Fläche \(2^{\text{ten}}\) Grades \(F^{2}\) gehen aus jedem beliebigen Puncte \(P\) je 6 Normalen \(PQ_{0}\) (reell oder imaginär); die 6 Fusspuncte \(Q_{0}\) derselben nebst dem Puncte \(P\) liegen allemal mit dem Mittelpuncte \(F_{0}\) der Fläche und mit den im Unendlichen liegenden 3 Puncten \(Q_{1}\) ihrer 3 Axen \(X\), \(Y\) und \(Z\) zusammen in einer Raumcurve \(3^{\text{ten}}\) Grades \(Q^{3}\)}\Fn{Die Raumcurve dritten Grades ist durch sechs Puncte bestimmt.}; \Sp{alle auf diese Weise bestimmten Curven \(Q^{3}\) haben also die 4 festen Puncte \(F_{0}\) und \(3Q_{1}\) gemein, und vermöge dieser \(3Q_{1}\) haben ihre Asymptoten dieselben constanten Richtungen, nämlich sie sind sämmtlich den drei Axen der Fläche parallel; und ferner: die 6 Normalen \(PQ_{0}\) aus jedem Puncte \(P\) nebst den 4 Geraden, die aus demselben nach dem Mittelpunct \(F_{0}\) und nach den 3 Puncten \(Q_{1}\), d. i. den drei Axen parallel, gezogen werden, sammt dem aus \(P\) auf seine Polar-Ebene gefällten Perpendikel, was zusammen 11 durch \(P\) gehende Gerade sind, liegen allemal zusammen in irgend einer Kegelfläche \(2^{\text{ten}}\) Grades; und ebenso liegen die aus dem Mittelpuncte \(F_{0}\) oder die aus einem der 6 Fusspuncte \(Q_{0}\) nach den jedesmaligen übrigen 10 Puncten gezogenen 10 Geraden in einer Kegelfläche \(2^{\text{ten}}\) Grades, und insbesondere liegen die aus einem der 3 Puncte \(Q_{1}\) nach den übrigen 10 Puncten gezogenen Geraden oder die durch die Puncte \(6Q_{0}\), \(F_{0}\) und \(P\) mit einer der 3 Axen \(X\), \(Y\), \(Z\) parallel gezogenen 8 Geraden zusammen in einem gleichseitigen hyperbolischen Cylinder; d. h. werden die 8 Puncte, \(6Q_{0}\), \(F_{0}\) und \(P\), nach der Richtung einer der drei Axen (etwa \(X\)) auf eine zu dieser Axe senkrechte Ebene (etwa auf die Ebene \(YZ\)) projicirt, so liegen die neuen 8 Puncte in einer gleichseitigen Hyperbel, deren Asymptoten den jedesmaligen beiden anderen Axen (\(Y\) und \(Z\)) parallel sind.}“ --- „\Sp{Durch jeden gegebenen Punct \(Q\) gehen unendlich viele der genannten Raumcurven \(Q^{3}\), und die ihnen entsprechenden Pole \(P\) liegen sämmtlich in dem aus jenem Puncte \(Q\) auf seine Polar-Ebene \(F^{1}\) gefällten Perpendikel.}“ --- Es folgt ferner:

„\Sp{Denkt man sich einen solchen besonderen Flächenbüschel \(2^{\text{ten}}\) Grades \(B(F^{2})\), welche einander längs eines in der Ebene \(E_{\infty}\) liegenden (reellen oder imaginären) Kegelschnittes \(C_{\infty}^{2}\) berühren, \NFolio{S2}{637}oder, mit} \Name{Poncelet} \Sp{zu sprechen, denkt man sich ein System ähnlicher, ähnlichliegender und concentrischer Flächen zweiten Grades und fällt aus irgend einem Puncte \(P\) Normalen auf dieselben, auf jede Fläche 6 Normalen \(PQ_{0}\), so liegen deren sämmtliche Fusspuncte \(Q_{0}\) in einer und derselben Raumcurve \(3^{\text{ten}}\) Grades \(Q^{3}\), welche allemal durch den Mittelpunct \(F_{0}\) der Flächen und durch die im Unendlichen liegenden 3 Puncte \(Q_{1}\) ihrer gemeinschaftlichen Axen \(X\), \(Y\) und \(Z\) geht, so dass also die 3 Asymptoten der Curve stets diesen Axen parallel sind; und ferner liegen die gesammten Normalen \(PQ\), wozu insbesondere namentlich auch die aus \(P\) nach dem Mittelpuncte \(F_{0}\) und nach den 3 Puncten \(Q_{1}\) oder den Axen parallel gezogenen vier Geraden gehören, allemal in irgend einer Kegelfläche \(2^{\text{ten}}\) Grades \(F_{0}^{2}\).}“ Liegt der Pol \(P\) insbesondere in einer der drei Axen-Ebenen \(XY\), \(XZ\) und \(YZ\), so zerfällt die Raumcurve \(Q^{3}\) in einen in dieser Ebene liegenden Kegelschnitt \(Q^{2}\) und in eine auf derselben senkrecht stehende Gerade \(Q^{1}\), und demgemäss zerfällt die Kegelfläche \(F_{0}^{2}\) in zwei Ebenen, wovon die eine die genannte Axen-Ebene selbst ist und die andere darauf senkrecht steht, durch \(P\) und die Gerade \(Q^{1}\) geht; und liegt ferner der Pol \(P\) in einer der drei Axen \(X\), \(Y\) und \(Z\), so besteht \(Q^{3}\) aus drei Geraden, wovon die eine die Axe selbst ist, die beiden anderen auf ihr senkrecht stehen und beziehlich den beiden anderen Axen parallel sind, so dass dabei die Kegelfläche \(F_{0}^{2}\) aus zwei Axen-Ebenen besteht. Ganz ähnlich verhält es sich, wenn der Pol \(P\) insbesondere in der Ebene \(E_{\infty}\) oder in einer der drei Geraden \(X_{1}\), \(Y_{1}\), \(Z_{1}\) liegt, in welchen dieselbe beziehlich von den Axen-Ebenen \(ZY\), \(ZX\), \(YX\) geschnitten wird; denn im gegenwärtigen (sowie in manchem anderen) Betracht ist die Ebene \(E_{\infty}\) als vierte Axen-Ebene anzusehen, so dass ein Axen-Tetraëder stattfindet, dessen 6 Kanten \(X\), \(Y\), \(Z\), \(X_{1}\), \(Y_{1}\) und \(Z_{1}\) als Axen der gegebenen Flächen, \(B(F^{2})\), zu betrachten sind.

Berlin, im April 1854.

\selectlanguage{german}\frenchspacing
\UnitStart{II43}{No. 43}{43. Eine Curve dritter Classe (1857)}
\Source{\emph{J.~reine angew. Math.} 53 (1857), pp.~231--237}
\PaperTitle{\NFolio{S2}{641}Ueber eine besondere Curve dritter Classe (und vierten Grades).}
Die Curve tritt schon beim geradlinigen Dreieck ein. \Sp{Fällt man aus jedem Puncte in der dem Dreieck umschriebenen Kreislinie auf die Seiten Perpendikel, so liegen die je drei Fusspuncte allemal in irgend einer Geraden \(G\), und die Enveloppe aller dieser Geraden ist eine Curve dritter Classe, \(G^{3}\), und vierten Grades, welche die im Unendlichen liegende Gerade, \(G_{\infty}\), zur ideellen Doppeltangente hat; ferner hat sie drei Rückkehrpuncte und die drei Rückkehrtangenten schneiden sich in einem und demselben Punct.} Die Curve berührt namentlich auch die Seiten des Dreiecks, sowie dessen drei Höhen, d. h. die aus den Ecken auf die Gegenseiten gefällten Lothe.

Sei \(abc\) das gegebene Dreieck; \(\delta\) der Mittelpunct des ihm umschriebenen Kreises \(\delta^{2}\); ferner \(a\mathfrak{a}\), \(b\mathfrak{b}\), \(c\mathfrak{c}\) seine drei Höhen und \(d\) der gemeinsame Schnittpunct derselben; seien ferner \(\alpha\), \(\beta\), \(\gamma\) die Mitten der Seiten und \(m\) der Mittelpunct des durch diese Mitten und zugleich auch durch die Fusspuncte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) der Höhen gehenden Kreises \(m^{2}\); endlich sei \(r\) der Radius dieses Kreises, derselbe ist halb so gross als der Radius des Kreises \(\delta^{2}\). Da der Punct \(m\) in der Mitte zwischen \(\delta\) und \(d\) liegt, so ist \(d\) der äussere Aehnlichkeitspunct beider Kreise. \Sp{Wird von den über den Seiten des Dreiecks liegenden Bogen des Kreises \(m^{2}\), \(\alpha\mathfrak{a}\), \(\beta\mathfrak{b}\), \(\gamma\mathfrak{c}\), von den Mitten der Seiten aus mittelst der Puncte \(u\), \(v\), \(w\) je ein Drittel abgeschnitten, so dass Bogen \(\alpha u = \frac{1}{3}\alpha\mathfrak{a}\), \(\beta v = \frac{1}{3}\beta\mathfrak{b}\), \(\gamma w = \frac{1}{3}\gamma\mathfrak{c}\), so theilen diese Puncte die ganze Kreislinie in drei gleiche Theile, so dass sie die Ecken eines gleichseitigen Dreiecks \(uvw\) sind.}

Ist \(p\) ein beliebiger Punct in der Kreislinie \(\delta^{2}\) und \(G\) die ihm zugehörige Fusspuncten-Linie, \Sp{so hat der aus dem Höhenschnitt \(d\) nach \(p\)} \NFolio{S2}{642}\Sp{gezogene Strahl \(dp\) seine Mitte, etwa \(\mu\), allemal in \(G\) und zugleich auch im Kreise \(m^{2}\);} dieser Kreis werde von \(G\) zum zweiten Mal in \(s\) geschnitten; der Punct \(\mu\) wird \Sp{Mittelpunct} und \(s\) \Sp{Scheitel} der Fusspuncten-Linie \(G\) genannt. Im Kreise \(\delta^{2}\) sei \(p_{1}\) der Gegenpunct von \(p\), \Sp{so steht dessen Fusspuncten-Linie \(G_{1}\) jedesmal auf \(G\) senkrecht,} und zwar haben beide den Scheitel \(s\) gemein und ihre Mittelpuncte \(\mu\) und \(\mu_{1}\) sind gleicherweise Gegenpuncte im Kreise \(m^{2}\), und die Durchmesser \(pp_{1}\) und \(\mu\mu_{1}\) sind parallel. \Sp{Demnach sind die Fusspuncten-Linien, oder die Tangenten der Curve \(G^{3}\), paarweise zu einander rechtwinklig, auf jeder steht eine --- aber nur eine einzige --- bestimmte andere rechtwinklig, und der Ort der Scheitel \(s\) aller dieser rechten Winkel ist die Kreislinie \(m^{2}\).} Diese Eigenschaft hat also die Curve mit den Kegelschnitten gemein. Solche rechtwinklige Tangenten-Paare sind namentlich auch die Seiten und zugehörigen Höhen des gegebenen Dreiecks. Jede zwei zu einander rechtwinklige Fusspuncten-Linien heissen schlechthin ein \Sp{Paar}.

\Sp{Jede Fusspuncten-Linie \(G_{2}\) (\(= G\)) wird von jedem Paar in zwei solchen Puncten geschnitten, welche gleich weit von ihrem Mittelpuncte \(\mu_{2}\) abstehen; eine Folge davon ist, dass \(G_{2}\) von der Curve \(G^{3}\) in demjenigen Puncte \(t_{2}\) berührt wird, welcher von ihrem Mittelpunct ebenso weit absteht als ihr Scheitel \(s_{2}\), also \(\mu_{2}t_{2} = \mu_{2}s_{2}\).} Es folgen ferner nachstehende interessante Eigenschaften. \Sp{Die Gerade, welche durch die Berührungspuncte \(t\), \(t_{1}\) irgend eines Paares \(GG_{1}\) geht, ist stets auch eine Fusspuncten-Linie \(G_{2}\), und diejenige, die mit ihr ein Paar bildet, geht jedesmal durch den Scheitel jenes Paares; zudem hat die Berührungs-Sehne \(tt_{1}\) constante Länge, nämlich sie ist dem vierfachen Radius des Kreises \(m^{2}\) gleich, \(tt_{1} = 4r\).} Oder umgekehrt: \Sp{die Curve \(G^{3}\) schneidet jede ihrer Tangenten \(G_{2}\) in zwei solchen Puncten \(t\) und \(t_{1}\), deren Abstand von einander constant, und zwar dem Durchmesser des Kreises \(\delta^{2}\) oder dem doppelten Durchmesser des Kreises \(m^{2}\) gleich ist; und die Tangenten in solchen zwei Schnittpuncten sind je ein Paar \(GG_{1}\). Die in den Schnitten \(t\), \(t_{1}\) und in dem Berührungspuncte \(t_{2}\) jeder Tangente \(G_{2}\) auf die Curve \(G^{3}\) errichteten drei Normalen treffen sich allemal in irgend einem Puncte \(q\) und der Ort dieses Punctes ist ein Kreis \([m]^{2}\), der mit dem Kreise \(m^{2}\) concentrisch ist und einen dreimal so grossen Radius hat als dieser. Die Curve \(G^{3}\) berührt den Kreis \(m^{2}\) in den oben genannten drei Puncten \(u\), \(v\), \(w\) und hat dieselben zu Scheiteln. In diesen Puncten bilden die zugehörigen Tangenten, etwa \(U\), \(V\), \(W\), und die Kreisdurchmesser} \NFolio{S2}{643}\Sp{\(U_{1}\), \(V_{1}\), \(W_{1}\) mit einander Paare; jene sind die einzigen drei Fusspuncten-Linien, bei welchen der Scheitel (\(s\)), Mittelpunct (\(\mu\)) und Berührungspunct (\(t\)) vereint sind, die anderen haben die Puncte \(u\), \(v\), \(w\) zu Scheiteln, deren Gegenpuncte \(u_{1}\), \(v_{1}\), \(w_{1}\) (im Kreise \(m^{2}\)) zu Mittelpuncten und um die Länge des Durchmessers über diese hinaus ihre Berührungspuncte \(u_{2}\), \(v_{2}\), \(w_{2}\). Diese letzteren Puncte sind die drei Rückkehrpuncte der Curve \(G^{3}\) und \(U_{1}\), \(V_{1}\), \(W_{1}\) sind die Rückkehrtangenten, die also alle drei durch den Mittelpunct \(m\) des Kreises gehen, gleich lang sind, nämlich \(mu_{2} = mv_{2} = mw_{2} = 3r\), und mit einander gleiche Winkel (\(= 120^{0}\)) bilden, so dass die drei Rückkehrpuncte \(u_{2}\), \(v_{2}\), \(w_{2}\) im oben genannten Kreise \([m]^{2}\) liegen und die Ecken eines gleichseitigen Dreiecks sind, das \(m\) zum Schwerpunct hat; auch sind die drei Rückkehrtangenten zugleich Normalen der Curve in ihren Scheiteln \(u\), \(v\), \(w\), und es ist \(uu_{2} = vv_{2} = ww_{2} = 4r\).} Der reelle Theil der Curve \(G^{3}\) besteht nur aus einem regelmässigen Curvendreieck \(u_{2}v_{2}w_{2}\), das innerhalb des geradlinigen Dreiecks \(u_{2}v_{2}w_{2}\) liegt, aber den Kreis \(m^{2}\) umschliesst; seine drei gleichen Seiten \(u_{2}wv_{2}\), \(v_{2}uw_{2}\), \(w_{2}vu_{2}\) sind nach Innen convex und \Sp{berühren den Kreis mit ihren Mitten (Scheiteln) \(u\), \(v\), \(w\); die Länge jeder Seite ist gleich \(5\frac{1}{3}r\), somit der ganze Umfang gleich \(16r\); der Inhalt des Curvendreiecks ist gleich \(2\pi r^{2}\), also gerade zweimal so gross als die Kreisfläche \(m^{2}\), so dass jeder der drei gleichen, zwischen dem Kreise und der Curve liegenden Arbelen gleich \(\frac{1}{3}\pi r^{2}\) ist. Jede Tangente der Curve \(G^{3}\) berührt je einen ihrer drei Zweige und schneidet die beiden anderen; ein Paar \(GG_{1}\), d. h. die Schenkel eines ihr umschriebenen rechten Winkels berühren immer verschiedene Zweige.}

Sind \(GG_{1}\) und \(HH_{1}\) irgend zwei Paare, wird \(G\) von \(H\) und \(H_{1}\) beziehlich in \(a_{1}\), \(d_{1}\) und \(G_{1}\) von denselben in \(b_{1}\), \(c_{1}\) geschnitten, so sind die Geraden \(a_{1}c_{1}\), \(b_{1}d_{1}\) allemal ein drittes Paar, etwa \(JJ_{1}\), d. h. sie sind auch zu einander rechtwinklige Fusspuncten-Linien oder Tangenten der Curve \(G^{3}\). Ein eben solches Trippel von drei Paaren \(GG_{1}\), \(HH_{1}\), \(JJ_{1}\) mit einem Quadrupel von vier Schnittpuncten \(a\), \(b\), \(c\), \(d\) bilden auch die Seiten und zugehörigen Höhen des gegebenen Dreiecks; beiderseits hat man ein vollständiges Viereck (\(a_{1}b_{1}c_{1}d_{1}\) oder \(abcd\)), dessen drei Paar Gegenseiten zu einander senkrecht sind, oder vier solche Puncte, von denen jeder der Höhenschnitt des durch die drei übrigen bestimmten Dreiecks ist. \Sp{Bei allen diesen Vierecken ist die Summe der Quadrate der Gegenseiten constant, und zwar gleich \(16r^{2}\); also \(ad^{2}+bc^{2} = ac^{2}+bd^{2} = ab^{2}+cd^{2} = 16r^{2}\). Alle Quadrupel \(abcd\), deren vier Puncte sämmtlich reell sind, liegen innerhalb des Curvendreiecks \NFolio{S2}{644}\(G^{3}\);} und umgekehrt, \Sp{durch jeden innerhalb dieses Dreiecks liegenden Punct \(d\) ist ein reelles Quadrupel bestimmt,} denn es gehen immer drei relle\Sic{227} Tangenten \(G_{1}\), \(H_{1}\), \(J_{1}\) durch denselben, und die zu diesen senkrechten Tangenten \(G\), \(H\), \(J\) sind ihre Gegenseiten in einem vollständigen Viereck \(abcd\). \Sp{Liegt hingegen der gegebene Punct \(d\) ausserhalb des Curvendreiecks \(G^{3}\), so geht nur eine reelle Tangente, etwa \(G\), durch ihn, und alsdann ist von den anderen drei Puncten nur einer, etwa \(a\), reell, der gleichfalls in \(G\) und auf der anderen Seite ausserhalb der Curve liegt; die conjugirte Tangente \(G_{1}\) ist auch reell und enthält die zwei imaginären Puncte \(b\) und \(c\); die beiden anderen Paare \(HH_{1}\) und \(JJ_{1}\) sind imaginär. Die den vier Dreiecken \(abc\), \(abd\), \(acd\), \(bcd\) umschriebenen Kreise, deren Mittelpuncte beziehlich \(\delta\), \(\gamma\), \(\beta\), \(\alpha\) heissen sollen, sind gleich und bei allen Quadrupeln von gleicher Grösse, nämlich der Radius eines jeden ist dem Durchmesser des Kreises \(m^{2}\) gleich, also gleich \(2r\). Das Viereck \(\alpha\beta\gamma\delta\) ist dem Viereck \(abcd\) gleich und liegt so, dass die vier Geraden \(a\alpha\), \(b\beta\), \(c\gamma\), \(d\delta\) alle durch den Mittelpunct \(m\) gehen und durch ihn gehälftet werden; daher haben umgekehrt die den vier Dreiecken \(\alpha\beta\gamma\), \(\alpha\beta\delta\), \(\alpha\gamma\delta\), \(\beta\gamma\delta\) umschriebenen Kreise ihre Mittelpuncte in \(d\), \(c\), \(b\), \(a\), und ihre Radien sind ebenfalls gleich \(2r\); und ferner sind die Gegenseiten \(\alpha\delta\) und \(\beta\gamma\), \(\alpha\gamma\) und \(\beta\delta\), \(\alpha\beta\) und \(\gamma\delta\) zu einander rechtwinklig oder bilden drei Paare \(\mathfrak{GG}_{1}\), \(\mathfrak{HH}_{1}\), \(\mathfrak{JJ}_{1}\), deren Scheitel im nämlichen Kreise \(m^{2}\) liegen, und deren Enveloppe eine der vorigen, \(G^{3}\), gleiche Curve \(\mathfrak{G}^{3}\) ist, aber um den Mittelpunct \(m\) um \(180^{0}\) herumbewegt, so dass sie den Kreis in den oben erwähnten Puncten \(u_{1}\), \(v_{1}\), \(w_{1}\) berührt. Alle reellen Quadrupel \(\alpha\beta\gamma\delta\) liegen innerhalb des Curvendreiecks \(\mathfrak{G}^{3}\). Enthält das Quadrupel \(abcd\) zwei imaginäre Puncte \(b\) und \(c\), so sind die den Dreiecken \(adc\) und \(adb\) umschriebenen Kreise \(\beta^{2}\) und \(\gamma^{2}\), sowie ihre Mittelpuncte \(\beta\) und \(\gamma\) imaginär, wogegen die den Dreiecken \(abc\) und \(bcd\) umschriebenen Kreise \(\delta^{2}\) und \(\alpha^{2}\) sammt ihren Mittelpuncten \(\delta\) und \(\alpha\) reell bleiben, diese letzteren jedoch jetzt ausserhalb des Curvendreiecks \(\mathfrak{G}^{3}\) liegen.}

Durch jedes Quadrupel \(abcd\) geht ein Büschel gleichseitiger Hyperbeln, \(B(H^{2})\); \Sp{die verschiedenen Paare Asymptoten derselben bestehen aus den gesammten vorgenannten Paaren \(GG_{1}\) und sind somit Tangenten der nämlichen Curve \(G^{3}\).} Oder in Bezug auf das Dreieck \(abc\) kann man sagen: \Sp{jede Fusspuncten-Linie \(G\) sei Asymptote einer ihm umschriebenen gleichseitigen Hyperbel \(H^{2}\), welche nothwendig auch durch den Höhenschnitt \(d\) geht und} \NFolio{S2}{645}\Sp{und\Sic{228} den Scheitel \(s\) von \(G\) zum Mittelpunct hat.} In Betracht aller Quadrupel \(abcd\) hat man auf diese Weise eine Schaar-Schaar gleichseitiger Hyperbeln, \(SS(H^{2})\). Denkt man sich in Bezug auf jedes Paar \(GG_{1}\) alle Hyperbeln, welche dasselbe zu Asymptoten haben, so hat man die nämliche \(SS(H^{2})\). \Sp{Je zwei dieser Hyperbeln schneiden sich in irgend einem Quadrupel, also nur innerhalb des Curvendreiecks \(G^{3}\), wofern ihre Schnittpuncte alle vier reell sind; berühren sich dieselben, indem etwa \(a\) und \(d\) sich vereinen, so berühren sie zugleich auch die Gerade \(ad = G\) in deren Mittelpunct \(\mu\), und alsdann liegen die beiden anderen Schnitte \(b\) und \(c\) in der Curve \(G^{3}\) selbst und sind die Berührungspuncte eines Paares \(HH_{1}\), dessen Scheitel in jenem Puncte \(\mu\) liegt. Je zwei Quadrupel liegen in einer und derselben Hyperbel \(H^{2}\) oder insbesondere in einem und demselben Paar \(GG_{1}\).} Die Rechtecke unter den je zwei Perpendikeln, welche aus den einzelnen Puncten irgend eines Quadrupels auf ein beliebiges Paar \(GG_{1}\) gefällt werden, haben jedesmal unter sich gleichen Inhalt. \Sp{Sind in einer Ebene zwei rechte Winkel \(GG_{1}\) und \(HH_{1}\) gegeben, und sollen zwei Hyperbeln die Schenkel derselben beziehlich zu Asymptoten haben und einander berühren, so ist der Ort ihres Berührungspunctes \(\mu\) ein bestimmter Kreis \(m^{2}\), welcher durch die Scheitel der Winkel und durch die Mitten der Strecken geht, welche auf den Schenkeln jedes Winkels durch die Schenkel des anderen begrenzt werden.}

Das System Paare \(GG_{1}\) kann insbesondere auch, wie folgt, bestimmt werden. Wird in der Kreislinie \(m^{2}\) irgend ein Punct \(p\) und nebstdem eine beliebige Gerade \(\mathfrak{Q}\) angenommen, und werden sodann aus jedem Puncte \(s\) des Kreises zwei unbegrenzte Gerade \(P\) und \(Q\) beziehlich durch \(p\) und parallel \(\mathfrak{Q}\) gezogen und die von denselben gebildeten Nebenwinkel mittelst zweier Geraden \(G\) und \(G_{1}\) gehälftet, \Sp{so sind alle diese Geraden-Paare \(GG_{1}\) ein dem obigen gleiches System, so dass sie eine gleiche Curve \(G^{3}\) umhüllen.}

In dem Kreise \(m^{2}\) ziehe man eine fortlaufende Reihe Sehnen unter folgender Bedingung. Aus dem Anfangspunct \(s\) ziehe man die erste Sehne \(ss_{1}\) willkührlich; sodann aus \(s_{1}\) die zweite Sehne \(s_{1}s_{2}\) senkrecht auf den durch \(s\) gehenden Durchmesser; ferner aus \(s_{2}\) die dritte Sehne \(s_{2}s_{3}\) senkrecht zu dem durch \(s_{1}\) gehenden Durchmesser und so durch jeden neuen Punct diejenige Sehne, welche zu dem durch den vorhergehenden Punct gezogenen Durchmesser senkrecht ist, so entsteht --- wenn nicht zufällig der über der ersten Sehne liegende Bogen mit dem Kreisumfange commensurabel ist --- eine unbegrenzte Reihe von Sehnen, welche sämmtlich eine der obigen gleiche Curve \(G^{3}\) berühren. Wird auf jeder Sehne in ihrem \NFolio{S2}{646}zweiten Endpuncte eine Senkrechte errichtet, so berühren auch diese Senkrechten alle die nämliche Curve und bilden mit den respectiven Sehnen die obigen Paare \(GG_{1}\). Ist dagegen der Bogen über der ersten Sehne mit dem Kreisumfange commensurabel, verhält er sich zu diesem, wie \(n:m\), wo \(n\) und \(m\) ganze und relative Primzahlen sind, \Sp{so schliesst sich die Reihe Sehnen jedesmal, so dass ein geschlossenes Polygon entsteht;} jedoch kehrt die Reihe nicht immer in den Anfangspunct \(s\) zurück, sondern sie kann auch in \(s_{1}\), \(s_{2}\), \(\ldots\) zurückkehren, jenachdem die Zahl \(m\) beschaffen ist. Ferner sind in diesem Falle die Endpuncte \(s\), \(s_{1}\), \(s_{2}\), \(\ldots\) der Sehnen immer Ecken eines regelmässigen \(m\)-Ecks, und die Sehnen selbst sind Seiten verschiedener Ordnung desselben (oder Seiten und Diagonalen). \Sp{Das Sehnen-Polygon nimmt nur dann alle Ecken des \(m\)-Ecks in Anspruch und ist selbst ein \(m\)-Eck, wenn \(m\) eine Potenz der Zahl 3 ist; seine Seiten sind alsdann zu drei und drei einander gleich, und zwar sind sie Seiten des regelmässigen, vollständigen \(m\)-Ecks von allen denjenigen Ordnungen, welche nicht durch 3 theilbar sind.} Nämlich bei einem regelmässigen, vollständigen \((2\mu+1)\)-Eck hat man (nach Grösse) Seiten von erster, zweiter, dritter, \(\ldots\) bis \((\mu-1)^{\text{ter}}\Sic{229}\) Ordnung zu unterscheiden. --- \Sp{Hierbei berühren alle Sehnen gleicherweise eine Curve \(G^{3}\), so dass das Sehnen-Polygon dieser Curve umschrieben und zugleich dem Kreise eingeschrieben ist.} Es folgen daraus noch mehrere specielle Sätze, die hier übergangen werden.

In Bezug auf das Obige ist die Curve \(G^{3}\) unter anderem auch noch, wie folgt, bestimmt. Denkt man sich rücksichtlich irgend eines der oben beschriebenen Quadrupel \(abcd\) die Schaar Kegelschnitte, welche durch einen der vier Puncte, etwa durch \(d\), gehen und dem durch die drei übrigen bestimmten Dreieck \(abc\) eingeschrieben sind, ferner in jedem Kegelschnitt den durch den Punct \(d\) gehenden Durchmesser \(dd_{1}\) und in dessen anderem Endpuncte \(d_{1}\) die Tangente \(G\) des Kegelschnittes, \Sp{so ist die Enveloppe aller dieser Tangenten die dort betrachtete Curve \(G^{3}\), und zwar für alle unzähligen Quadrupel stets die nämliche Curve.} Auf diese Eigenschaft wurde der Verfasser durch seinen Freund, den Professor \Name{Schläfli} in Bern, aufmerksam gemacht. --- Die Curve \(G^{3}\) wird ferner auch durch rollende Bewegung erzeugt.

Analogerweise gelangt man zu etwas allgemeineren Sätzen, wobei der obige Kreis \(m^{2}\) durch einen beliebigen Kegelschnitt vertreten wird, und wobei die Gegenseiten der vollständigen Vierecke \(abcd\) nicht mehr zu einander rechtwinklig sind. Folgendes Beispiel möge hier genügen.

\Sp{Sind \(ms\) und \(m\mu\) zwei beliebige Halbmesser einer gegebenen Ellipse \(m^{2}\) und bewegen sich dieselben gleichzeitig um den Mittelpunct \(m\) nach entgegengesetzten Richtungen so, dass der} \NFolio{S2}{647}\Sp{vom Halbmesser \(ms\) beschriebene Sector in jedem Moment doppelt so gross ist als der vom anderen, \(m\mu\), beschriebene Sector, so ist die Enveloppe der durch die Endpuncte der Halbmesser gehenden Geraden, \(s\mu = G\), eine Curve dritter Classe \(G^{3}\) und vierten Grades, welche die Gerade \(G_{\infty}\) zur ideellen Doppeltangente hat, und deren reeller Theil nur aus einem krummlinigen Dreieck \(u_{2}v_{2}w_{2}\) besteht, welches die Ellipse umschliesst und sie mit seinen drei Seiten (Bogen) in drei solchen Puncten \(u\), \(v\), \(w\) berührt, welche die Ecken eines der Ellipse eingeschriebenen grössten Dreiecks sind; die Ecken jenes Dreiecks \(u_{2}v_{2}w_{2}\) sind Rückkehrpuncte der Curve \(G^{3}\), die Rückkehrtangenten gehen alle drei durch den Mittelpunct der Ellipse und respective durch die genannten Berührungspuncte \(u\), \(v\), \(w\); bis zu diesen Puncten genommen sind sie gerade doppelt so gross, als die auf ihnen liegenden Durchmesser der Ellipse. Der Inhalt des Curvendreiecks ist zweimal so gross als die Fläche der Ellipse, und jeder der drei Arbelen zwischen beiden Curven ist einem Drittel der Ellipsen-Fläche gleich.}

\selectlanguage{german}\frenchspacing
\UnitStart{II44}{No. 44}{44. Die Flächen dritten Grades (1857)}
\Source{\emph{J.~reine angew. Math.} 53 (1857), pp.~133--141}
\PaperTitle{\NFolio{S2}{651}Ueber die Flächen dritten Grades.}
Die höheren algebraischen Flächen sind rücksichtlich ihrer charakteristischen geometrischen Eigenschaften noch wenig erforscht. Aus den langjährigen Untersuchungen über diesen Gegenstand wird ein Theil derjenigen Resultate mitgetheilt, die sich auf die Flächen dritten Grades beziehen. Es ist daraus zu sehen, dass diese Flächen fortan fast ebenso leicht und einlässlich zu behandeln sind, als bisher die Flächen zweiten Grades. Von den schönen Eigenschaften der ersteren mögen hier in gedrängter Kürze nachstehende angeführt werden.

Zuerst werden mehrere verschiedene Erzeugungsarten der Flächen dritten Grades gezeigt, aus welchen die wesentlichsten Eigenschaften dieser Flächen unmittelbar hervortreten, und wovon folgende die beachtenswerthesten sind.

I. \Sp{Durch die 9 Geraden, \(g\), in welchen die Flächen zweier beliebigen gegebenen Trieder einander gegenseitig schneiden und durch irgend einen gegebenen Punct, \(P\), ist eine Fläche dritten Grades, \(f^{3}\), bestimmt.} Nämlich jede durch den Punct gelegte Ebene schneidet die 9 Geraden in 9 Puncten, welche mit jenem zusammen irgend eine Curve dritten Grades bestimmen, und der Ort aller dieser Curven ist die genannte Fläche. --- Unter den 9 Geraden \(g\) giebt es sechsmal drei solche, welche einander nicht schneiden, und welche also ein Hyperboloid bestimmen; jedes dieser 6 Hyperboloide schneidet die Fläche \(f^{3}\) noch in drei neuen Geraden, so \Sp{dass also dieselbe 27 Geraden enthält.} Rücksichtlich der zwei Schaaren Geraden, die jedes Hyperboloid enthält, gehören die je drei bestimmenden Geraden zur einen und die drei neuen Geraden zur anderen Schaar, diese drei schneiden also jene, aber einander nicht.

II. \Sp{Werden ein gegebener Flächenbüschel zweiten Grades, \(B(f^{2})\), und ein gegebener Ebenenbüschel \(B(E)\), projectivisch auf einander bezogen, so erzeugen sie irgend eine Fläche} \NFolio{S2}{652}\Sp{dritten Grades, \(f^{3}\), welche durch die Grundcurve, \(R^{4}\),}\Fn{Das heisst, die Raumcurve vierten Grades, die der gemeinsame Schnitt aller Flächen des \(B(f^{2})\) ist.} \Sp{des ersten, sowie durch die Axe, \(g\), des anderen Büschels geht;} d. h. alle Kegelschnitte, \(C^{2}\), in welchen die einzelnen Flächen zweiten Grades, \(f^{2}\), von den ihnen entsprechenden Ebenen, \(E\), geschnitten werden,\Fn{Die projectivische Beziehung der gegebenen Büschel geschieht unter anderem dadurch, dass man in irgend einem Puncte \(P\) der Curve \(R^{4}\) an alle Glieder des Flächenbüschels \(B(f^{2})\) Berührungsebenen \(E_{1}\) legt, die einen Ebenenbüschel \(B(E_{1})\) bilden, diesen sodann mit dem gegebenen Ebenenbüschel \(B(E)\) durch willkürliche Annahme von drei Paar sich entsprechender Ebenen, \(E\) und \(E_{1}\), projectivisch bezieht und nachher an Stelle jeder Ebene \(E_{1}\) diejenige Fläche \(f^{2}\) nimmt, welche sie berührt.} liegen in einer Fläche dritten Grades. \Sp{Dabei giebt es fünf Ebenen \(E\), welche die ihnen entsprechenden Flächen \(f^{2}\) berühren, so dass der zugehörige Kegelschnitt \(C^{2}\) in zwei Geraden, \(g\), zerfällt,} u. s. w.

III. \Sp{Ist ein Flächenbüschel zweiten Grades, \(B(f^{2})\), gegeben, so ist die Pampolare jedes beliebigen Poles, \(P\), in Bezug auf denselben irgend eine Fläche dritten Grades \(f^{3}\), welche stets durch die Grundcurve \(R^{4}\) des Büschels und auch durch den Pol \(P\) geht.} Das heisst, der aus dem Pol \(P\) jeder Fläche, \(f^{2}\), des gegebenen Büschels umschriebene Kegel berührt sie längs eines Kegelschnittes \(C^{2}\) und alle diese Kegelschnitte liegen in einer Fläche dritten Grades \(f^{3}\); die Ebenen der Kegelschnitte, als Polarebenen des Poles in Bezug auf die respectiven Flächen des Büschels, gehen sämmtlich durch eine bestimmte Gerade, \(g\), welche auch in der Fläche \(f^{3}\) liegt. Der gegebene Flächenbüschel enthält insbesondere vier Kegel, wie \Name{Poncelet} zuerst gezeigt hat, für jeden derselben zerfällt der genannte Kegelschnitt \(C^{2}\) in zwei Geraden, \(g_{1}\), die sich im Scheitel des Kegels kreuzen und mit jener Geraden \(g\) ein Dreieck bilden; auch bei derjenigen Fläche des Büschels, welche durch den Pol \(P\) geht und daher daselbst von ihrer Polarebene berührt wird, zerfällt der Kegelschnitt \(C^{2}\) in zwei Geraden, \(g_{2}\), die sich im Pol kreuzen und gleichfalls mit jener Geraden \(g\) ein Dreieck bilden; dies sind zusammen bereits 11 in der Fläche \(f^{3}\) liegende Geraden. Durch jede der beiden zuletzt genannten Geraden \(g_{2}\) lassen sich vier solche Ebenen legen, welche die Grundcurve \(R^{4}\) des Büschels berühren, und jede dieser Ebenen schneidet die Fläche \(f^{3}\) in zwei neuen Geraden, die sich im Berührungspunct (der Ebene mit der Curve) kreuzen, was mit jenen zusammen 27 in der Fläche \(f^{3}\) liegende Geraden ausmacht.

IV. \Sp{Sind irgend drei Flächen zweiten Grades gegeben, so schneiden sich die drei Polarebenen jedes Poles \(P\) in Bezug auf dieselben im Allgemeinen in je einem anderen Puncte} \NFolio{S2}{653}\Sp{\(P_{1}\); bewegt sich der Pol \(P\) in einer beliebigen gegebenen Ebene, so beschreibt der Punct \(P_{1}\) irgend eine Fläche dritten Grades.} Oder: \Sp{Denkt man sich alle Flächen zweiten Grades, welche durch beliebig gegebene sieben Puncte gehen, so liegen die irgend einer gegebenen Ebene in Bezug auf dieselben entsprechenden Pole sämmtlich in einer Fläche dritten Grades.} Die vielen weiteren interessanten Umstände, welche dabei noch stattfinden, müssen hier übergangen werden.

Aus diesen Entstehungsarten --- und weiterhin durch Hülfe einiger Polaritäts-Sätze --- ergeben sich nachstehende merkwürdige Haupteigenschaften der Flächen dritten Grades:

„\Sp{Eine allgemeine Fläche dritten Grades \(f^{3}\) enthält 27 gerade Linien \(g\) (reelle oder imaginäre); jede derselben wird von 10 der übrigen geschnitten, und zwar von fünf Paaren, die einander selbst schneiden, so dass sie mit jener fünf Dreiecke bilden. Alle 27 Geraden \(g\) schneiden sonach einander zu zweien in 135 Puncten \(\delta\) und bilden im Ganzen 45 Dreiecke \(\triangle\). Die fünf Paar Schnittpuncte, \(\delta\), in jeder Geraden, \(g\), gehören zu einem Involutions-Punctensystem; ist dasselbe hyperbolisch, so enthält es zwei Asymptotenpuncte (Doppelpuncte) \(\pi\). Die Seiten jedes Dreiecks \(\triangle\) enthalten entweder \(1^{0}\) alle drei hyperbolisches, oder \(2^{0}\) nur eine hyperbolisches und zwei elliptisches Puncten-System.}“ Oder umfassender:

„\Sp{Es giebt 27 verschiedene Systeme von solchen Ebenen, \(E\), welche die Fläche \(f^{3}\) in Kegelschnitten, \(C^{2}\), schneiden, und zwar bestehen dieselben aus 27 Ebenenbüscheln, \(B(E)\), welche die 27 Geraden \(g\) respective zu Axen haben;} und umgekehrt, \Sp{jede Ebene, welche die Fläche \(f^{3}\) in einem Kegelschnitte schneidet, schneidet dieselbe nothwendig noch in einer der 27 Geraden und gehört zu einem der Ebenenbüschel. Die Schaar Kegelschnitte, \(C^{2}\), die den Ebenen eines und desselben Ebenenbüschels angehören, schneiden dessen Axe, \(g\), in dem genannten Puncten-System; jede Ebene ist als eine die Fläche \(f^{3}\) doppelt berührende anzusehen, und die Schnitte ihres Kegelschnittes mit der Axe als die Berührungspuncte; unter den Kegelschnitten giebt es insbesondere zwei, \(C_{0}^{2}\), welche die Axe berühren, und zwar in den genannten Asymptotenpuncten \(\pi\); ferner giebt es fünf Kegelschnitte, die in je zwei Geraden \(g\) zerfallen, so dass die zugehörige Ebene die Fläche \(f^{3}\) in drei Puncten berührt, nämlich in den Ecken des in ihr liegenden Dreiecks \(\triangle\).} Die Ebenen der 45 Dreiecke \(\triangle\) sind die einzigen, welche die Fläche \(f^{3}\) in drei Puncten berühren.

\NFolio{S2}{654}\Sp{Es giebt ferner 45 Systeme von solchen Flächen zweiten Grades, \(f^{2}\), welche die Fläche dritten Grades \(f^{3}\) in je drei Kegelschnitten \(C^{2}\) schneiden; jedem Dreieck \(\triangle\) entspricht ein solches System, nämlich jede drei Ebenen, die beziehlich durch dessen drei Seiten gehen, enthalten drei solche Kegelschnitte \(C^{2}\), durch welche allemal irgend eine Fläche zweiten Grades geht;} und umgekehrt: \Sp{Hat eine Fläche zweiten Grades \(f^{2}\) mit der Fläche dritten Grades \(f^{3}\) irgend drei Kegelschnitte gemein, so gehen die Ebenen derselben jedesmal durch die drei Seiten eines der 45 Dreiecke \(\triangle\);} oder \Sp{geht eine Fläche \(f^{2}\) durch zwei in der Fläche \(f^{3}\) liegende Kegelschnitte, so schneiden sich beide Flächen allemal noch in irgend einem dritten Kegelschnitt und die Ebenen der drei Kegelschnitte gehen durch die drei Seiten eines und desselben Dreiecks \(\triangle\).} Die Seiten jedes Dreiecks \(\triangle\) werden von den vorgenannten besonderen Kegelschnitten \(C_{0}^{2}\) in ihren Asymptoten-Puncten \(\pi\) berührt; \Sp{die drei Paar oder sechs Asymptoten-Puncte liegen zu drei und drei in vier Geraden, \(l\), und durch die je drei zugehörigen Kegelschnitte \(C_{0}^{2}\) geht ein Kegel zweiten Grades, \(f_{0}^{2}\), welcher die Ebene des Dreiecks längs der zugehörigen Geraden \(l\) berührt, und die Scheitel aller vier Kegel liegen in einer Geraden.} Ausserdem enthält das dem Dreieck entsprechende Flächensystem zweiten Grades, \(f^{2}\), noch unendlich viele Kegel; \Sp{ihre Scheitel liegen sämmtlich in einer Fläche vierten Grades.}

Die drei Kegelschnitte \(C^{2}\), durch welche je eine Fläche zweiten Grades \(f^{2}\) geht, können insbesondere auch aus drei Paar Geraden \(g\) bestehen, wobei dann die Fläche ein einfaches Hyperboloid, \(h^{2}\), ist. \Sp{Nimmt man von den 27 Geraden \(g\) irgend drei, welche einander nicht schneiden, so bestimmen sie ein solches Hyperboloid, denn dasselbe schneidet die Fläche \(f^{3}\) allemal noch in drei anderen Geraden \(g\), welche jene drei treffen, aber einander nicht.} „\Sp{Es giebt im Ganzen 360 solche Hyperboloide \(h^{2}\); jedes der 45 Systeme Flächen zweiten Grades enthält 48 derselben, und jedes Hyperboloid kommt in 6 verschiedenen Systemen vor.}“

Wählt man von den 45 Dreiecken \(\triangle\) zwei solche, welche keine Gerade \(g\) gemein haben, deren Ebenen sich also in einer anderen Geraden, etwa \(k\), schneiden, die ihre \Sp{Kante} heisst, so treffen sich die Seiten beider Dreiecke paarweise auf dieser Kante, in drei Puncten \(\delta\). Bezeichnet man die Dreiecke durch \(A\) und \(B\), ihre Seiten (die Geraden \(g\) sind) beziehlich durch \(a\), \(a_{1}\), \(a_{2}\) und \(b\), \(b_{1}\), \(b_{2}\), so schneiden sich etwa die Paare \(a\) und \(b\), \(a_{1}\) und \(b_{1}\), \(a_{2}\) und \(b_{2}\) auf der Kante \(k\), und sodann sind diese Paare Seiten von drei anderen Dreiecken \(\triangle\): \(abc\), \(a_{1}b_{1}c_{1}\), \(a_{2}b_{2}c_{2}\) oder \(A_{1}\), \(B_{1}\), \(C_{1}\), \NFolio{S2}{655}deren dritte Seiten \(c\), \(c_{1}\), \(c_{2}\), für sich, die Seiten eines sechsten Dreiecks \(\triangle\) oder \(C\) sind. Die Ebenen der Dreiecke \(A\), \(B\), \(C\) bilden ein Trieder, \(T\), auf dessen drei Kanten \(k\) ihre Seiten einander paarweise schneiden, und ebenso bilden die Ebenen der Dreiecke \(A_{1}\), \(B_{1}\), \(C_{1}\) ein Trieder, \(T_{1}\), auf dessen Kanten ihre Seiten einander treffen; jene Dreiecke, wie diese, haben die nämlichen 9 Geraden \(g\) oder \(aa_{1}a_{2}bb_{1}b_{2}cc_{1}c_{2}\) zu Seiten, und die Flächen beider Trieder schneiden einander gegenseitig in denselben (wie oben I.). Zwei solche Trieder heissen \Sp{conjugirte Trieder}.

„\Sp{Die Ebenen der 45 Dreiecke \(\triangle\) bilden auf diese Weise im Ganzen 240 Trieder, oder 120 Paare conjugirter Trieder \(T\) und \(T_{1}\).}“ Diese Paare ordnen sich zu drei und drei in 40 Gruppen, wovon jede Gruppe alle 27 Geraden \(g\) enthält.

„\Sp{Jedes Dreieck \(\triangle\) kommt in 16 verschiedenen Triedern vor, so dass also 16 Trieder-Scheitel in seine Ebene fallen; diese 16 Scheitel liegen allemal in einer Curve vierten Grades, welche die Seiten des Dreiecks zu Doppeltangenten hat, und zwar dieselben in ihren Asymptotenpuncten \(\pi\) berührt.}“

Die 240 Trieder haben zusammen 720 verschiedene Kanten \(k\); \Sp{also liegen die 135 Schnittpuncte \(\delta\) der 27 Geraden \(g\) zu drei und drei in 720 Geraden \(k\), welche sich zu drei und drei in 240 neuen Puncten \(T\) (Scheiteln der Trieder) treffen.} Durch jeden Schnittpunct \(\delta\) gehen je 16 Gerade \(k\), wovon jede noch durch zwei andere Schnittpuncte, etwa \(\delta_{1}\) und \(\delta_{2}\) (statt \(\delta\)), geht; nimmt man in jeder derselben einen vierten Punct, \(\lambda\), so, dass \(\delta\delta_{1}\lambda\delta_{2}\) harmonisch sind, so \Sp{liegen die 16 Puncte \(\lambda\) zweimal zu vier und vier in vier Geraden, und diese 8 Geraden sammt den zwei Geraden \(g\), deren Schnitt jener erste Punct \(\delta\) ist, liegen in einem Hyperboloid.}

Wird durch irgend einen in der Fläche \(f^{3}\) liegenden Kegelschnitt \(C^{2}\) eine beliebige Fläche zweiten Grades, \(f^{2}\), gelegt, \Sp{so schneidet sie jene Fläche im Allgemeinen noch in einer Raumcurve vierten Grades, \(R^{4}\), durch welche allemal unzählige andere Flächen zweiten Grades gehen, oder ein Flächenbüschel zweiten Grades geht; unter diesen Flächen befinden sich 5 solche, welche die gegebene Fläche \(f^{3}\) in je einem Puncte berühren, und die Berührungsebenen in diesen fünf Puncten sammt der Ebene jenes Kegelschnittes \(C^{2}\) gehen durch eine und dieselbe Gerade \(g\); zudem enthält jede der 5 Berührungsebenen noch zwei andere Gerade \(g\), die sich im Berührungspunct kreuzen, so dass also jede ein Dreieck \(\triangle\) enthält.} --- Legt man durch irgend zwei einander nicht schneidende Gerade \(g\) ein beliebiges Hyperboloid, \Sp{so schneidet dasselbe die Fläche \(f^{3}\) ausserdem noch in einer solchen Raumcurve vierten Grades, \(R_{1}^{4}\), durch welche keine andere Fläche} \NFolio{S2}{656}\Sp{zweiten Grades geht;} diese Curve ist also wesentlich verschieden von der vorigen \(R^{4}\), welche als der Schnitt irgend zweier Flächen zweiten Grades anzusehen ist, und \Sp{welche man bisher für die einzige Raumcurve vierten Grades hielt.} Die beiden Curven unterscheiden sich namentlich noch in folgenden Eigenschaften. „\Sp{Die Tangentenfläche der Curve \(R_{1}^{4}\) (d. h. die Fläche, in welcher alle ihre Tangenten liegen) ist vom sechsten Grad und von der sechsten Classe; wogegen die Tangentenfläche der Curve \(R^{4}\) vom achten Grad und von der zwölften Classe ist.}“ Ferner: „\Sp{Von den zwei Schaaren Geraden, welche in dem durch die Curve \(R_{1}^{4}\) gehenden einzigen Hyperboloid liegen, schneidet jede Gerade der einen Schaar die Curve in drei und jede Gerade der anderen Schaar nur in einem Punct; wogegen bei jedem Hyperboloid, welches durch die Curve \(R^{4}\) geht, jede Gerade aus der einen oder anderen Schaar dieselbe in zwei Puncten trifft.}

„\Sp{Somit giebt es zwei wesentlich verschiedene Arten von Raumcurven vierten Grades, \(R^{4}\) und \(R_{1}^{4}\).}“

Wird der gegebenen Fläche dritten Grades, \(f^{3}\), aus irgend einem Puncte oder Pol \(P\) ein Kegel umschrieben, so ist derselbe vom sechsten Grad und berührt die Fläche längs einer Raumcurve sechsten Grades, durch die jedesmal irgend eine Fläche zweiten Grades, \(f^{2}\), geht, welche die \Sp{erste Polare} des Poles \(P\) in Bezug auf die gegebene Fläche \(f^{3}\) heisst. Es giebt unendlich viele solche besondere Pole, deren erste Polare je ein Kegel zweiten Grades, \(f_{0}^{2}\), ist, und es findet das Gesetz statt: „\Sp{dass, wenn \(P_{1}\) der Scheitel dieses Kegels ist, dann auch seine erste Polare gleichfalls ein Kegel ist, und dass der Scheitel desselben in jenem ersten Pol liegt.}“ Solche zwei Puncte \(P\) und \(P_{1}\) heissen \Sp{reciproke Pole} in Bezug auf die Fläche \(f^{3}\).

„\Sp{Der gemeinsame Ort aller reciproken Pole ist eine bestimmte Fläche vierten Grades, \(P^{4}\),}“ welche die \Sp{Kernfläche} der gegebenen Fläche dritten Grades \(f^{3}\) genannt wird.

„\Sp{Die Kernfläche \(P^{4}\) geht namentlich auch durch die Scheitel der obigen 240 Trieder, und zwar sind die Scheitel jedes der 120 Paar conjugirter Trieder \(T\) und \(T_{1}\) auch ein Paar reciproke Pole.}“ Dabei findet noch der nähere Umstand statt, \Sp{dass der Polarkegel \(f_{0}^{2}\) des Scheitels \(T\) dem conjugirten Trieder \(T_{1}\) umschrieben ist, d. h. durch dessen drei Kanten \(k\) geht, und ebenso auch umgekehrt.}

„\Sp{Ferner sind auch die zwei Asymptotenpuncte \(\pi\) in jeder der 27 Geraden \(g\) ein Paar reciproker Pole \(P\) und \(P_{1}\), und zwar wird die Gerade in denselben von der Kernfläche \(P^{4}\) berührt.}“~---

\NFolio{S2}{657}„\Sp{Es giebt im Ganzen 10 solche specielle Pole \(P\), oder \(P_0\), deren Polarkegel \(f_0^2\) in zwei Ebenen, \(F\) und \(F_1\), zerfällt (so dass auch der aus dem Pol der Fläche \(f^3\) umschriebene Kegel in zwei Kegel dritten Grades und ebenso die Berührungscurve in zwei \emph{ebene} Curven dritten Grades zerfällt); dabei ist dann der reciproke Pol, \(P_1\), nicht mehr absolut bestimmt, sondern er liegt längs der Schnittlinie oder Kante, \(p_1\), der beiden Ebenen überall, so dass für jeden in dieser Kante liegenden Punct \(P_1\) die erste Polare ein Kegel \(f_0^2\) ist, und dass die Scheitel aller dieser Kegel in jenem Pol \(P_0\) vereinigt sind.}“ „\Sp{Den 10 Polen \(P_0\) entsprechen demnach 10 reciproke Geraden \(p_1\).}“ „\Sp{Die 10 Pole sind Knotenpuncte der Kernfläche \(P^4\) und die 10 Geraden liegen ganz in derselben.}“ Die gegenseitige Lage dieser Pole und Geraden ist der Art, \Sp{dass in jeder Kante \(p_1\) je drei der 10 Pole liegen, und dass auch durch jeden Pol \(P_0\) je drei der 10 Kanten gehen.} Oder genauer: „\Sp{Die 10 Pole \(P_0\) und die 10 Geraden \(p_1\) sind die Ecken und Kanten eines vollständigen Pentaeders, d. h. es giebt 5 bestimmte Ebenen, \(E_0\), die sich paarweise in den 10 Geraden und zu je drei in den 10 Polen schneiden, wobei die Schnittlinie je zweier Ebenen und der Schnittpunct der jedesmaligen drei anderen reciprok sind.}“ \Sp{Die Kernfläche \(P^4\) wird hiernach von jeder der 5 Ebenen \(E_0\) in je vier Geraden \(p_1\) geschnitten. Die durch jede Kante \(p_1\) gehenden, vorgenannten zwei Ebenen \(F\) und \(F_1\) sind zu den zugehörigen zwei Ebenen \(E_0\) zugeordnet harmonisch.} Die \Sp{zehn Ebenenpaare} \(F\) und \(F_1\) haben auch noch interessante gegenseitige Beziehungen unter sich.

Es giebt nun ferner auch noch solche Pole \(P\), deren Polarkegel \(f_0^2\) insbesondere Cylinder sind. „\Sp{Der Ort dieser Pole ist eine auf der Kernfläche liegende Raumcurve sechsten Grades, \(R^6\), welche durch die 10 Knotenpuncte \(P_0\) derselben geht}“ (da deren Polaren, \(F\) und \(F_1\), auch als Cylinder anzusehen sind). „\Sp{Die Axe, \(a\), jedes Cylinders schneidet die Curve \(R^6\) in drei Puncten, und durch jeden Punct der Curve gehen je drei Axen.}“ \Sp{Der gemeinschaftliche Ort aller Cylinder-Axen \(a\) ist eine (geradlinige) Fläche achten Grades, \(a^8\), welche die Curve \(R^6\) zur dreifachen Linie hat, und in welcher namentlich auch die 10 Kanten \(p_1\) des vorgenannten Pentaeders liegen.}“ Mehrere merkwürdige Eigenschaften dieser Fläche können hier nicht entwickelt werden.

Die Kernfläche \(P^4\) schneidet die gegebene Fläche \(f^3\) längs einer Raumcurve zwölften Grades, \(R^{12}\), welches\Sic{230} für die letztere Fläche sehr charakteristisch ist. \Sp{Zunächst geht diese Curve durch die} \NFolio{S2}{658}\Sp{54 Asymptotenpuncte \(\pi\) der 27 Geraden \(g\) und berührt sie in denselben, so dass sie also jede Gerade zur Doppeltangente hat.}

„\Sp{Sodann scheidet die Curve \(R^{12}\) auf der Fläche \(f^3\) diejenigen Regionen von einander ab, wo das Krümmungsmaass positiv und wo dasselbe negativ ist; längs der Curve selbst ist dasselbe Null.}“

„\Sp{Ferner ist die Curve \(R^{12}\) der Ort aller derjenigen Puncte auf der Fläche \(f^3\), in welchen die zugehörige Berührungsebene die Fläche mit Rückkehrpunct schneidet, d. h. in einer solchen Curve dritten Grades \(C^3\) schneidet, welche den Punct zum Rückkehrpunct hat, so dass also die Rückkehrtangente, \(t\), der Curve \(C^3\) die Fläche \(f^3\) in demselben Puncte osculirt oder dreipunctig berührt.}“

„\Sp{Der Ort aller dieser Rückkehrtangenten \(t\) ist eine abwickelbare Fläche dreissigsten Grades, \(t^{30}\), welche die Fläche \(f^3\) längs der Curve \(R^{12}\) osculirt und die 27 Geraden \(g\) zu Doppellinien hat, so dass also die Schnittcurve beider Flächen, \(t^{30}\) und \(f^3\), die vom neunzigsten Grad sein muss, aus der dreifachen Curve \(R^{12}\) und aus den doppelt zu zählenden 27 Geraden \(g\) besteht.}“ U. s. w.

Eine beliebige Ebene, \(E\), schneidet die gegebene Fläche \(f^3\) in einer Curve dritten Grades; \Sp{die der Fläche längs dieser Curve umschriebene abwickelbare Fläche, \(\Phi\), ist vom zwölften Grad und von der sechsten Classe, und ihre Rückkehrlinie (arête de rebroussement) ist vom achtzehnten Grad.} Die zweite Polare irgend eines Poles \(P\) in Bezug auf die gegebene Fläche \(f^3\) ist eine Ebene, etwa \(e\). „\Sp{Bewegt sich der Pol \(P\) in jener festen Ebene \(E\), so ist die Enveloppe seiner Polarebene \(e\) eine Fläche dritten Grades \(e^3\) und nur vierter Classe}\Fn{Eine allgemeine Fläche dritten Grades ist von der zwölften Classe; im obigen Fall wird die Classe durch jeden Knotenpunct um 2 erniedrigt, ebenso wie nach \Name{Poncelet}'s Satz bei den ebenen Curven die Klasse durch jeden Doppelpunct um 2 verringert wird.}\Sp{, welche vier Knotenpuncte, \(Q_0\), hat, und jener abwickelbaren Fläche \(\Phi\) eingeschrieben ist; auch ist die Fläche \(e^3\) allemal der Kernfläche \(P^4\) eingeschrieben und berührt dieselbe längs einer Raumcurve sechsten Grades \(R^6\), in welcher namentlich auch die 4 Knotenpuncte \(Q_0\) sich befinden, so dass also letztere jedesmal in der Kernfläche \(P^4\) liegen.}“ Die Fläche \(e^3\) heisst die \Sp{zweite Polare} der Ebene \(E\) in Bezug auf die gegebene Fläche \(f^3\). Dieselbe hat (vor anderen Flächen gleichen Grades) die merkwürdige besondere Eigenschaft: \Sp{dass der aus} \NFolio{S2}{659}\Sp{irgend einem in ihr liegenden Puncte ihr umschriebene Kegel (der für andere Puncte vom sechsten Grad ist) in zwei Kegel zweiten Grades und in die zugehörige Berührungsebene zerfällt; letztere berührt beide Kegel, und diese gehen stets beide durch die vier Knotenpuncte \(Q_0\). Versetzt man die Ebene \(E\) ins Unendliche, so ist ihre zweite Polare \(e^3\) die Enveloppe aller Durchmesser-Ebenen der gegebenen Fläche \(f^3\); dieselbe behält alle angegebenen Eigenschaften, sie ist den Flächen \(P^4\) und \(\Phi\) eingeschrieben, etc.}, die letztere, \(\Phi\), ist in diesem Falle eine Art asymptotischer Fläche der gegebenen Fläche \(f^3\).

Bewegt sich der Pol \(P\) in irgend einer festen Geraden \(D\), \Sp{so ist die Enveloppe seiner Polarebene \(e\) ein Kegel zweiten Grades, etwa \(d^2\)}, welcher die \Sp{zweite Polare} der Geraden \(D\) in Bezug auf die gegebene Fläche \(f^3\) heisst.

„\Sp{Es giebt im Ganzen 100 solche besondere Geraden \(D\), deren zweite Polare sich auf eine Gerade \(d\) reducirt, d. h. wobei jener Kegel \(d^2\) sich auf seine Axe \(d\) reducirt, so dass alle Polarebenen \(e\) einen Büschel um dieselbe bilden.}“ Den 100 Geraden \(D\) entsprechen jedoch zusammen nur 25 Geraden \(d\), indem jede der letzteren je vier von jenen entspricht. \Sp{Die 25 Geraden \(d\) bestehen aus den 10 Kanten \(p_1\) des obigen Pentaeders und aus den 15 Diagonalen desselben.}

\selectlanguage{german}\frenchspacing
\UnitStart{II45}{No. 45}{45. Vermischte Sätze und Aufgaben (1858)}
\Source{\emph{J.~reine angew. Math.} 55 (1858), pp.~356--378}
\PaperTitle{\NFolio{S2}{663}Vermischte Sätze und Aufgaben.}
\Head{I.}
\SecKey{II45-s1}1. Zieht man durch irgend einen Punct, \(p\), in der Ebene einer allgemeinen Curve \(n^{\text{ten}}\) Grades, \(C^n\), beliebige Geraden \(A\), \(B\), \(C\), \(\ldots\) und bezeichnet ihre Schnittpuncte mit der Curve durch \(a\), \(a_1\), \(\ldots\) \(a_{n-1}\); \(b\), \(b_1\), \(\ldots\) \(b_{n-1}\); \(c\), \(c_1\), \(\ldots\) \(c_{n-1}\); etc., und bildet die Producte aus den Abschnitten jeder Geraden von diesen Schnitten bis zu dem Puncte \(p\) genommen, also die Producte \(pa\), \(pa_1\), \(\ldots\) \(pa_{n-1}\); \(pb\), \(pb_1\), \(\ldots\) \(pb_{n-1}\); etc., so bleibt bekanntlich das Verhältniss dieser Producte constant, wenn die Geraden sammt ihrem gemeinsamen Puncte \(p\) unter Beibehaltung ihrer Richtungen, also jede sich selbst parallel bleibend, in der Ebene der festen Curve beliebig verschoben werden.

\Sp{Denkt man sich alle möglichen Geraden durch den Punct \(p\), den Strahlbüschel, so giebt es unter denselben im Allgemeinen je \(2n\) Gerade, deren Abschnitte gleich grosse Producte geben. Und insbesondere giebt es unter denselben \(n\) solche Gerade, deren Producte relative Minima sind. An die Stelle eines solchen Minimums tritt so oft ein Maximum, als die Curve ein Paar imaginärer Asymptoten hat. --- Bei paralleler Verschiebung des Strahlbüschels behalten die nämlichen Geraden die angegebene Eigenschaft.}

\SecKey{II45-s2}2. Nimmt man in jeder durch denselben Punct \(p\) gehenden Geraden \(A\) denjenigen Punct \(q\), dessen Abstand vom Puncte \(p\) der mittlere Factor zwischen den vorgenannten \(n\) Abschnitten der Geraden ist, so dass
\[pq^{n} = pa.pa_1.pa_2 \ldots pa_{n-1},\]
\Sp{so ist der Ort dieses Punctes \(q\) eine Curve \(2n^{\text{ten}}\) Grades, \(Q^{2n}\), welche \(n\) durch den Punct \(p\) gehende Doppelasymptoten hat, und welche die gegebene Curve im Endlichen in \(2n(n-1)\) Puncten \(r\) schneidet, wo in jedem der Punct \(q\) mit einem der} \NFolio{S2}{664}\Sp{\(n\) Schnittpuncte \(a\), \(a_1\), \(\ldots\) \(a_{n-1}\), etwa mit \(a\), vereinigt ist, so dass also durch den beliebigen Punct \(p\) im Allgemeinen \(2n(n-1)\) solche Geraden \(A\) gehen, in denen einer der \(n\) Abschnitte der mittlere Factor zwischen den \(n-1\) übrigen Abschnitten ist, also}
\[pr^{n-1} = pa^{n-1} = pa_1.pa_2 \ldots pa_{n-1}.\]
\Sp{Durch die \(2n(n-1)\) Puncte \(r\) können Curven \((2n-2)^{\text{ten}}\) Grades gehen.}

In den vorgenannten besonderen \(n\) Geraden, für welche das Product der \(n\) Abschnitte ein Minimum ist (1.), \Sp{ist auch der Abstand des Punctes \(q\) vom Puncte \(p\) ein Minimum, so dass die Gerade im Puncte \(q\) auf dessen Ortscurve \(Q^{2n}\) normal steht.} Und zwar ist solche Gerade eine \Sp{Doppelnormale} der Curve, weil der Punct \(q\) in jeder Geraden \(A\) immer doppelt vorhanden ist, zu beiden Seiten vom Puncte \(p\) in gleichem Abstande, so dass also die Curve \(Q^{2n}\) den Punct \(p\) zum Mittelpunct und zugleich zum vielfachen singulären Punct hat.

\SecKey{II45-s3}3. Die in (1.) und (2.) angegebenen Eigenschaften finden gleicherweise statt, wenn die gegebene Curve \(C^n\) durch beliebige \(n\) Gerade vertreten wird. Seien z. B. drei Gerade gegeben, so haben die durch einen beliebigen Punct \(p\) gehenden Geraden oder Transversalen zu je 6 und 6 gleiche Producte, und insbesondere giebt es drei Transversalen, deren Producte relative Minima sind. Welche weitere Beziehung haben diese drei Transversalen unter sich und zu den drei gegebenen Geraden? und welche Relation haben jede der erstgenannten sechs Transversalen unter sich?

\SecKey{II45-s4}4. Ist die gegebene Curve nur ein Kegelschnitt, \Sp{so verhalten sich die Producte (hier Rechtecke) der Abschnitte der durch irgend einen und denselben Punct \(p\) gehenden Transversalen wie die Quadrate der den Transversalen parallelen Durchmesser des Kegelschnittes. Demzufolge verhalten sich die aus dem Puncte \(p\) an den Kegelschnitt gelegten Tangenten wie die ihnen parallelen Durchmesser. Die Transversalen haben im Allgemeinen zu je vier gleiche Producte; diejenigen zwei Transversalen insbesondere, welche den Axen des Kegelschnittes parallel sind, enthalten die Minima des Productes.} Diese Eigenschaften gestalten sich jedoch nach der Art des Kegelschnittes verschieden, und zwar, wie folgt.

a. Ist der Kegelschnitt \Sp{Ellipse}, so haben die Transversalen nur zu je zwei gleiche Producte. Die der kleinen Axe parallele Transversale enthält das \Sp{Minimum}, während die der grossen Axe parallele das \Sp{Maximum} des Productes enthält. Je zwei Transversalen, welche gleiche Producte enthalten, bilden mit jeder Axe gleiche Winkel, oder die den Axen parallelen Transversalen hälften die Winkel zwischen jedem solchen \NFolio{S2}{665}Paar, so dass also alle diese Paare leicht zu finden sind. Jedes Paar bildet in der Ellipse zwei Sehnen (reell oder ideell); \Sp{die durch die Mitten dieser Sehnen gehende Gerade hat constante Richtung, d. h. alle solche Geraden sind parallel.} Die vier Schnittpuncte jedes Paares mit der Ellipse liegen in einem Kreise; \Sp{welchen Ort haben die Mittelpuncte aller dieser Kreise? und welche Enveloppe haben die letzteren?}

b. Ist hingegen der Kegelschnitt \Sp{Hyperbel}, so haben von den Transversalen je vier gleiche Producte. In der That sind auch die Durchmesser der Hyperbel zu je vier gleich gross, wofern man die imaginären Durchmesser auch als reell annimmt, oder die conjugirte Hyperbel mit in Betracht zieht. Ein mit den conjugirten Hyperbeln concentrischer Kreis schneidet dieselben in den Endpuncten von je vier gleichen Durchmessern. Demgemäss ordnen sich nun auch jede vier Transversalen, welche gleiche Producte enthalten, in zwei Paare, wovon das eine den zwei reellen und das andere den zwei imaginären Durchmessern parallel ist; zudem sind die beiden Paare darin verschieden, dass bei dem einen die Schnittpuncte mit der Hyperbel auf gleicher, dagegen beim anderen auf entgegengesetzten Seiten des Punctes \(p\) liegen; die Paare wechseln jedoch diese Eigenschaft, jenachdem der Punct \(p\) innerhalb oder ausserhalb der gegebenen Hyperbel liegt. Jedes Paar bildet mit jeder Axe der Hyperbel gleiche Winkel, oder die den Axen parallelen Transversalen hälften die Winkel zwischen jedem Paar und enthalten die beiden \Sp{Minima} des Productes. \Sp{Die Geraden, welche beziehlich durch die Mitten der in den einzelnen Paaren liegenden zwei Sehnen gehen, sind sämmtlich parallel.} Die vier Schnittpuncte jedes Paares mit der Hyperbel liegen in einem Kreis. \Sp{Welches ist der Ort der Mittelpuncte dieser Kreise? und welche Enveloppe haben die letzteren?} --- Ist die Hyperbel \Sp{gleichseitig}, so ist von den je zwei zusammengehörigen Paaren, welche gleiche Producte enthalten, jede Transversale des einen Paares zu einer des anderen Paares rechtwinklig; oder jede zwei zu einander rechtwinkligen Durchmesser der gleichseitigen Hyperbel sind gleich gross. Daher der folgende bekannte Satz: „\Sp{Zieht man aus einem beliebigen Punct \(p\) zwei zu einander rechtwinklige Transversalen durch eine gleichseitige Hyperbel, so enthalten dieselben allemal gleiche Producte.}“ Die Schnittpuncte solcher zwei Transversalen haben verschiedene Lage gegen den Punct \(p\) und liegen nicht in einem Kreise; dagegen ist jeder der Höhenschnitt des durch die drei übrigen bestimmten Dreiecks, u. s. w.

Durch Umkehrung ergiebt sich unter anderem folgendes:

Wird ein beliebiger Kegelschnitt von einem Kreise in vier Puncten \(a\), \(b\), \(c\), \(d\) geschnitten, die ein vollständiges Viereck bestimmen, \Sp{so sind von den drei Paar Strahlen, welche die Winkel zwischen den} \NFolio{S2}{666}\Sp{drei Paar Gegenseiten} (\(ab\) und \(cd\), \(ac\) und \(bd\), \(ad\) und \(bc\)) \Sp{des Vierecks hälften, drei und drei parallel, und zwar den Axen des Kegelschnittes parallel.} Bleibt der Kegelschnitt und eine Seite des Vierecks, etwa \(ab\), fest, während der Kreis sich ändert, so bewegt sich die Gegenseite, \(cd\), sich selbst parallel; u. s. w.

Ist einem vollständigen Viereck ein Kreis umschrieben, so sind von den Strahlen, welche die Winkel zwischen dessen drei Paar Gegenseiten hälften, drei und drei parallel, und mit denselben sind auch die Axen aller dem Viereck umschriebenen Kegelschnitte parallel.

\SecKey{II45-s5}5. \Sp{Werden aus einem beliebigen Puncte \(p\) Transversalen durch einen gegebenen Kegelschnitt gezogen und über den Sehnen, als Durchmessern, Kreise beschrieben, so haben diese Kreise in Bezug auf irgend einen anderen bestimmten Punct \(q\) gleiche Potenzen, so dass jeder einen bestimmten anderen Kreis, der diesen Punct \(q\) zum Mittelpunct hat, entweder rechtwinklig oder im Durchmesser schneidet.}

Der Punct \(q\) wird durch irgend drei der genannten Kreise gefunden; nebstdem wird seine Lage auch, wie folgt, bestimmt. Nimmt man die Polare des Punctes \(p\) in Bezug auf den Kegelschnitt und errichtet in ihrer Mitte, d. i. in dem Puncte, in welchem sie von dem ihr conjugirten Durchmesser getroffen wird, die zu ihr Senkrechte, so geht diese durch den Punct \(q\). Und wählt man unter den genannten Sehnen zwei solche, welche mit einer Axe des Kegelschnittes gleiche Winkel bilden, legt durch ihre Mitten eine Gerade und fällt auf letztere aus dem Puncte \(p\) das Perpendikel, so geht auch dieses durch den Punct \(q\). --- Ist der Kegelschnitt Hyperbel, und nimmt man die den Asymptoten parallelen Transversalen, etwa \(pa\) und \(pb\), errichtet auf denselben in ihren Schnittpuncten \(a\), \(b\) mit der Hyperbel Perpendikel, so treffen sich diese im Puncte \(q\). Also: \Sp{Zieht man aus irgend einem Puncte \(p\) zwei Geraden \(pa\), \(pb\) den Asymptoten der Hyperbel parallel und errichtet in ihren Schnittpuncten \(a\), \(b\) mit der Hyperbel Perpendikel auf denselben, so treffen sich diese mit der auf die Polare des Punctes \(p\) in deren Mitte errichteten Senkrechten in einem Puncte \(q\).} Ist der Kegelschnitt Parabel und errichtet man auf der der Axe parallelen Transversale, \(pa\), in ihrem Schnittpunct, \(a\), mit der Parabel die Senkrechte, so geht dieselbe durch den Punct \(q\). --- Besteht der Kegelschnitt aus zwei Geraden \(S\) und \(T\), die einander in einem Puncte \(r\) schneiden, und nimmt man die ihnen parallelen Transversalen \(pt\) und \(ps\), nämlich \(pt \# S\) und \(ps \# T\), errichtet auf denselben in ihren Schnittpuncten \(t\) und \(s\) mit den ihnen nicht parallelen Geraden Perpendikel, so schneiden sich diese im fraglichen Puncte \(q\). Hierbei ist also der Punct \(q\) zugleich der Höhenschnitt des Dreiecks \(rst\).

\NFolio{S2}{667}Jedem Puncte \(p\) in der Ebene eines gegebenen Kegelschnittes entspricht also auf die angegebene Weise irgend ein bestimmter anderer Punct \(q\); \Sp{aber der letztere entspricht in gleichem Sinne vier verschiedenen Puncten \(p\), welche die Ecken eines Parallelogramms sind, dessen Seiten den Asymptoten des Kegelschnittes parallel laufen.}

Wenn der Punct \(p\) sich in einer Geraden bewegt, während der Kegelschnitt fest bleibt, welche Curve durchläuft dann der ihm entsprechende Punct \(q\)? In dem besonderen Falle, wo der Kegelschnitt aus zwei Geraden besteht, \Sp{durchläuft der Punct \(q\) eine Hyperbel, deren Asymptoten beziehlich auf den Geraden senkrecht stehen.}

\Head{II.}
1. \Sp{Sind in gleicher Ebene irgend zwei Curven, die eine vom \(p^{\text{ten}}\), die andere vom \(q^{\text{ten}}\) Grad, in fester Lage gegeben, und bewegen sich die Endpuncte einer constanten Strecke \(ab\) einer Geraden \(S\) beziehlich in denselben, so umhüllt die Gerade eine Curve \(4pq^{\text{ter}}\) Classe, welche die im Unendlichen liegende Gerade \(G_{\infty}\) zur \(2pq\)-fachen Tangente hat.}

2. \Sp{Bewegen sich die beiden Endpuncte der constanten Strecke \(ab\) in einer festen Curve \(n^{\text{ten}}\) Grades, \(C^n\), so umhüllt die Gerade \(S\) eine Curve \(2n(n-1)^{\text{ter}}\) Classe, welche die gegebene Curve in jedem ihrer im Unendlichen liegenden \(n\) Puncte vierpunctig berührt, und welche die Gerade \(G_{\infty}\) zur \(n(n-1)\)-fachen Tangente hat.} Demzufolge giebt es in der gegebenen Curve nach jeder bestimmten Richtung nur je \(n(n-1)\) Sehnen von irgend einer gegebenen Länge \(ab\). \Sp{Die Mitten solcher \(n(n-1)\) gleichen und parallelen Sehnen liegen allemal in irgend einer Curve \((n-1)^{\text{ten}}\) Grades,} und in gleichen Curven liegen auch die nach gleicher Seite hin liegenden Endpuncte der Sehnen.

3. Ist die gegebene Curve vom vierten Grad, \(C^4\), so umhüllt die constante Sehne \(ab\), oder ihre Gerade \(S\), eine Curve vierundzwanzigster Classe. Beide Curven haben \(12 \times 24 = 288\) gemeinschaftliche Tangenten, wovon 16 auf die vier Asymptoten der gegebenen Curve fallen, d. h. jede Asymptote zählt für vier gemeinschaftliche Tangenten; von den 272 übrigen soll jede durch \(S_1\) bezeichnet werden. Berührt eine der letzteren die gegebene Curve etwa im Puncte \(\alpha\) und schneidet sie in den Puncten \(\beta\) und \(\gamma\), so liegt die constante Sehne entweder zwischen diesen Schnittpuncten, oder zwischen einem derselben und dem Berührungspunct, also entweder ist \(\beta\gamma = ab\), oder es ist \(\alpha\beta\) oder \(\alpha\gamma = ab\). Im letzteren Falle berühren sich die Curven im Puncte \(\alpha\) und dann zählt \(S_1\) für zwei gemeinschaftliche Tangenten. Bezeichnet man die Zahl der Fälle, wo \NFolio{S2}{668}wo\Sic{231} \(\alpha\beta\) oder \(\alpha\gamma = ab\), durch \(x\) und die Zahl der Fälle, wo \(\beta\gamma = ab\), durch \(y\), so ist
\[2x+y = 272.\]
Die Zahlen \(x\) und \(y\) zu finden.

4. Bewegt sich die constante Sehne \(ab\) in einer festen Curve dritten Grades, \(C^3\), so umhüllt sie eine Curve zwölfter Classe, welche mit jener \(6 \times 12 = 72\) gemeinschaftliche Tangenten hat, wovon 12 auf die drei Asymptoten der Curve \(C^3\) fallen, und daneben noch 60 gemeinschaftliche Tangenten \(S_1\) bleiben. Jede von diesen berührt die angegebene Curve in einem Puncte \(\alpha\) und schneidet sie in einem anderen Puncte \(\beta\), und es ist \(\alpha\beta = ab\); aber dabei berühren sich die beiden Curven im Puncte \(\alpha\), so dass also \(S_1\) für zwei gemeinschaftliche Tangenten zählt, und folglich nur 30 solche \(S_1\) stattfinden, d. h.

\Sp{Eine beliebige Curve dritten Grades hat im Allgemeinen je 30 solche Tangenten, welche vom Berührungspunct \(\alpha\) bis zum Schnittpunct \(\beta\) genommen irgend eine gegebene Länge \(ab\) haben.}

Betrachtet man bei derselben gegebenen Curve dritten Grades zwei Ortscurven zugleich, welche zwei verschiedenen Sehnen \(ab\) und \(a_1b_1\) entsprechen, so ergiebt sich der folgende Satz:

\Sp{In einer beliebigen Curve dritten Grades sind je 60 Transversalen \(S\) möglich, welche dieselbe in solchen drei Puncten \(\alpha\), \(\beta\), \(\gamma\) schneiden, dass die Strecken \(\alpha\beta\), \(\alpha\gamma\) beziehlich die gegebenen Längen \(ab\), \(a_1b_1\) haben.}

Bei wie vielen von diesen 60 Transversalen liegen die Puncte \(\beta\) und \(\gamma\) auf gleicher und bei wie vielen auf entgegengesetzter Seite vom Puncte \(\alpha\)?

5. Bewegt sich eine constante Sehne \(ab\) in einem festen Kegelschnitt, so umhüllt sie eine Curve vierter Classe. Durch jeden Punct \(p\) in der Ebene des Kegelschnittes gehen also im Allgemeinen je vier Sehnen von irgend einer gegebenen Länge.

\Sp{Die Mitten solcher vier gleichen Sehnen liegen allemal in einem Kreise, und wenn die Sehne ihre Grösse ändert, während der Punct \(p\) fest bleibt, so haben alle zugehörigen Kreise den nämlichen Mittelpunct \(q\).}

Gleiten die Endpuncte der constanten Sehne \(ab\) beziehlich auf zwei sich schneidenden festen Geraden \(S\) und \(T\), so umhüllt dieselbe eine Curve vierter Classe, \Sp{welche einer bestimmten Hypocycloide parallel ist.} Hierin ist die einst berühmte Aufgabe inbegriffen, nämlich:

„Wenn in einer Ebene zwei sich schneidende Geraden \(S\), \(T\) und ein Punct \(p\) gegeben sind, durch letzteren eine Transversale so zu ziehen, dass sie zwischen den Geraden eine Strecke von gegebener Länge \(ab\) hat.“

\NFolio{S2}{669}Für jede Länge der Strecke giebt es im Allgemeinen vier Lösungen, \Sp{und die Mitten der vier Strecken liegen in einem Kreise, und alle Kreise, die entstehen, wenn die Länge sich ändert, aber der Punct \(p\) fest bleibt, haben einen und denselben Mittelpunct \(q\).}

Der hier betrachtete Punct \(q\) ist übrigens der nämliche wie der oben (I. 5.) gleichbenannte Punct und wird also nach den daselbst angegebenen verschiedenen Arten gefunden.

\Head{III.}
1. Jeder Punct \(p\) in der Ebene eines beliebigen gegebenen Dreiecks \(ABC\) ist zugleich der Mittelpunct eines dem Dreieck \Sp{umschriebenen} Kegelschnittes \(P^2\) und eines demselben \Sp{eingeschriebenen} Kegelschnittes \(P_1^2\). Die Kegelschnitte sind jedesmal von gleicher Art, entweder beide Ellipsen, oder beide Hyperbeln, oder beide Parabeln.

„\Sp{Sollen die beiden Kegelschnitte gleichen Inhalt haben, oder sollen die Producte ihrer Halbaxen gleich sein, so besteht der Ort ihres gemeinsamen Mittelpunctes \(p\) aus zwei verschiedenen Curven dritten Grades \(P^3\) und \(P_1^3\).}“

„\Sp{Die eine dieser Curven, \(P^3\), ist in der Art speciell, dass ihre drei Asymptoten sich in einem Puncte und zwar im Schwerpunct des Dreiecks schneiden, und dass dieselben zugleich Wendetangenten (Wendeasymptoten) und zudem den Seiten des Dreiecks parallel sind. Die drei hyperbelartigen Zweige der Curve liegen in den drei Räumen über den Seiten des Dreiecks und berühren die respectiven Seiten in ihren Mitten. Für jeden Punct \(p\) in dieser Curve sind die zugehörigen Kegelschnitte Hyperbeln.}“

„\Sp{Die andere Curve, \(P_1^3\), besteht aus zwei getrennten Theilen, der eine ist ein sogenanntes Oval und der andere hat drei hyperbelartige Zweige; das Oval liegt innerhalb des Dreiecks und berührt dessen Seiten in ihren Mitten; der andere Theil hat die Seiten des dem gegebenen Dreieck parallel umschriebenen Dreiecks zu Asymptoten und seine drei Zweige liegen in den Scheitelwinkeln dieses Dreiecks. Für jeden Punct \(p\) in diesem dreizweigigen Theil sind die Kegelschnitte Ellipsen, dagegen für jeden Punct des Ovals sind dieselben Hyperbeln.}“

Das Oval liegt ganz innerhalb derjenigen Ellipse, welche mit ihm die Seiten des gegebenen Dreiecks \(ABC\) ebenfalls in ihren Mitten \(A_1\), \(B_1\), \(C_1\) berührt. Die drei Segmente des Ovals über den Sehnen \(A_1B_1\), \(A_1C_1\), \(B_1C_1\) sind gleich gross, ebenso wie die Segmente der Ellipse; aber wie \NFolio{S2}{670}verhalten sich jene Segmente zu diesen? oder wie gross ist die Fläche des ganzen Ovals?

Welchen Ort hat der Punct \(p\), wenn die beiden Kegelschnitte \(P^2\), \(P_1^2\) einander ähnlich sein sollen? (Besteht der Ort aus vier Geraden und einer Curve vierten Grades?)

Wie viele Puncte \(p\) giebt es, wenn beide Kegelschnitte irgend einem gegebenen Kegelschnitte ähnlich sein sollen? Giebt es im Allgemeinen weniger als 16 Lösungen?

2. Wenn zwei Kegelschnitte \(P^2\) und \(P_1^2\) den nämlichen Mittelpunct \(p\) haben, so kann möglicherweise nur dann ein Dreieck dem einen eingeschrieben und zugleich dem anderen umschrieben sein (1.), wenn dieselben gleichartig sind; ist also insbesondere einer derselben ein Kreis, so muss der andere eine Ellipse (oder er kann auch ein Kreis) sein. Sobald aber irgend ein Dreieck \(ABC\) etwa dem Kegelschnitt \(P^2\) eingeschrieben und zugleich dem Kegelschnitt \(P_1^2\) umschrieben ist, so findet alsdann nach \Name{Poncelet}'s Satz allemal eine Schaar solcher Dreiecke statt, die alle dem \(P^2\) eingeschrieben und zugleich dem \(P_1^2\) umschrieben sind. Nehmen wir an, die Kegelschnitte befinden sich in diesem Falle und bezeichnen wir ihre Halbaxen beziehlich durch \(a\) und \(b\), \(a_1\) und \(b_1\), sowie ferner jeden Kreis, der einem der Dreiecke umschrieben ist, durch \(K^2\), seinen Mittelpunct durch \(m\) und seinen Radius durch \(r\), so hat man unter anderen folgende Sätze:

a. \Sp{Werden aus dem Mittelpuncte \(p\) auf die Seiten jedes der genannten Dreiecke \(ABC\) Perpendikel \(\alpha\), \(\beta\), \(\gamma\) gefällt, so ändern sich zwar die vier Grössen \(\alpha\), \(\beta\), \(\gamma\) und \(r\) von einem Dreieck zum anderen, aber ihr Product bleibt constant, und zwar ist es stets dem halben Product der Halbaxen beider Kegelschnitte gleich, also}
\[r\alpha\beta\gamma = \frac{1}{2}aba_1b_1.\]

\Sp{Und fällt man aus dem Puncte \(p\) auf die Seiten derjenigen Dreiecke \(A_1B_1C_1\), welche die Mitten der Seiten der Dreiecke \(ABC\) zu Ecken haben, Lothe \(\alpha_1\), \(\beta_1\), \(\gamma_1\), so geben auch diese Lothe mit dem zugehörigen Radius \(r\) ein constantes Product, nämlich es ist}
\[r\alpha_1\beta_1\gamma_1 = \frac{1}{4}a_1^2b_1^2;\]
\Sp{und somit haben die Producte der Perpendikel aus \(p\) auf die Seiten der zusammengehörigen Dreiecke \(ABC\) und \(A_1B_1C_1\) constantes Verhältniss zu einander, nämlich}
\[\frac{\alpha\beta\gamma}{\alpha_1\beta_1\gamma_1} = \frac{2ab}{a_1b_1}.\]

b. Ist der den Dreiecken \(ABC\) umschriebene Kegelschnitt \(P^2\) insbesondere ein Kreis und somit der andere, \(P_1^2\), eine Ellipse, so ist der \NFolio{S2}{671}Radius des ersteren der Summe oder dem Unterschied der Halbaxen der letzteren gleich, also
\[a = b = r = a_1 \pm b_1,\]
und so ist das Product der aus dem Mittelpunct \(p\) auf die Seiten jedes Dreiecks \(ABC\) gefällten Perpendikel constant, nämlich
\[\alpha\beta\gamma = \frac{1}{2}ra_1b_1 = \frac{1}{2}(a_1 \pm b_1)a_1b_1.\]
Also: \Sp{Beschreibt man aus dem Mittelpuncte \(p\) einer gegebenen Ellipse \(P_1^2\) mit der Summe oder dem Unterschied ihrer Halbaxen einen Kreis \(P^2\), so giebt es eine Schaar Dreiecke, welche dem Kreis eingeschrieben und zugleich der Ellipse umschrieben sind, und sodann ist das Product der aus dem Mittelpunct auf die Seiten jedes Dreiecks gefällten drei Perpendikel gleich dem halben Product aus den Halbaxen der Ellipse in deren Summe oder Unterschied.} Im Falle, wo der Radius \(\alpha\Sic{232} = a_1-b_1\) genommen wird, werden die Dreiecke imaginär, wenn nicht \(\alpha\Sic{233} > b_1\) oder \(a_1 > 2b_1\) ist. \Sp{Ferner ist auch das Product der aus dem Puncte \(p\) auf die Seiten der vorgenannten Dreiecke \(A_1B_1C_1\) gefällten Lothe \(\alpha_1\), \(\beta_1\), \(\gamma_1\) constant, nämlich}
\[\alpha_1\beta_1\gamma_1 = \frac{a_1^2b_1^2}{4(a_1 \pm b_1)};\]
\Sp{und für je zwei zusammengehörige Dreiecke \(ABC\) und \(A_1B_1C_1\) hat man demnach}
\[\alpha\beta\gamma\alpha_1\beta_1\gamma_1 = \frac{1}{8}a_1^3b_1^3\]
\Sp{und}
\[\frac{\alpha\beta\gamma}{\alpha_1\beta_1\gamma_1} = \frac{2(a_1 \pm b_1)^2}{a_1b_1}.\]

\Sp{Die den Dreiecken \(ABC\) umschriebenen Kreise sind gleich, und ihre Mittelpuncte stehen gleich weit vom Puncte \(p\) ab; ebenso hat der Höhenschnitt jedes Dreiecks \(ABC\) constanten Abstand vom Puncte \(p\) und ebenso sein Schwerpunct;} u. s. w.

c. Ist hingegen der den Dreiecken \(ABC\) eingeschriebene Kegelschnitt \(P_1^2\) ein Kreis und also der andere, \(P^2\), eine Ellipse, \Sp{so ist der Radius von jenem die erste Proportionale zu den beiden Halbaxen der letzteren und deren Summe oder Unterschied, also}
\[a_1 = b_1 = \frac{ab}{a \pm b},\]
\Sp{und so sind die den Dreiecken umschriebenen Kreise \(K^2\) alle gleich, also \(r\) constant, und zwar}
\[r = \frac{ab}{2a_1} = \frac{1}{2}(a \pm b);\]
\Sp{auch ist der Abstand der Mittelpuncte \(m\) dieser Kreise vom} \NFolio{S2}{672}\Sp{Mittelpuncte \(p\) constant, nämlich wenn man \(mp = d\) setzt, so ist}
\[d^2 = r^2 \pm 2ra_1 = r^2 \pm ab;\]
\Sp{endlich ist auch das Product der drei Lothe \(\alpha_1\), \(\beta_1\), \(\gamma_1\) constant, welche aus dem Mittelpuncte \(p\) auf die Seiten derjenigen Dreiecke \(A_1B_1C_1\) gefällt werden, welche den Dreiecken \(ABC\) parallel eingeschrieben sind, und zwar ist}
\[\alpha_1\beta_1\gamma_1 = \frac{a_1^5}{2ab} = \frac{a^4b^4}{2(a \pm b)^5},\]
\Sp{und die Mittelpuncte der den Dreiecken \(A_1B_1C_1\) umschriebenen Kreise stehen gleich weit vom Puncte \(p\) ab; ebenso haben die Höhenschnitte der Dreiecke \(ABC\) gleichen Abstand vom Puncte \(p\), desgleichen ihre Schwerpuncte.}

Durch \(d^2-r^2\) oder \(r^2-d^2\) wird die Potenz des Punctes \(p\) in Bezug auf jeden der Kreise \(K^2\) ausgedrückt, jenachdem \(p\) ausser- oder innerhalb \(K^2\) liegt, und wird beziehlich die aus \(p\) an den Kreis gelegte Tangente oder die durch \(p\) gehende halbe kleinste Sehne desselben durch \(t\) bezeichnet, so drückt auch \(t^2\) dieselbe Potenz aus. Da nun nach Vorstehendem
\[ab = \pm(d^2-r^2),\]
so ist also auch das Rechteck unter den Halbaxen der Ellipse \(P^2\) derselben Potenz gleich; zudem sind diese Halbaxen einzeln
\[a = d+r, \text{ und } b = \pm(d-r).\]

Sollen die Inhalte der Ellipse \(P^2\) und des Kreises \(P_1^2\) ein gegebenes Verhältniss zu einander haben, so wird die Form der Ellipse näher bestimmt, sowie auch das Verhältniss der Kreise \(P_1^2\) und \(K^2\) zu einander, und auch umgekehrt. Soll z. B. die Ellipse \(P^2\) mit dem Kreise \(P_1^2\) gleichen Inhalt haben, so ist
\[a:b = 3+\sqrt{5}:2, \text{ und } a_1 = 2r,\]
und alle Kreise \(K^2\) schneiden den Kreis \(P^2\Sic{234}\) rechtwinklig. Soll die Ellipse \(P^2\) doppelt so gross als der Kreis \(P_1^2\) sein, so ist
\[a = b(2+\sqrt{3}), \text{ und } a_1 = r,\]
also alle Kreise \(K^2\) sind dem Kreise \(P_1^2\) gleich. Diese Fälle kommen nachher noch in Betracht.

d. \Sp{Sollen der Ellipse \(P^2\) und dem mit ihr concentrischen Kreise \(P_1^2\) nicht allein die vorgenannte Schaar Dreiecke \(ABC\) beziehlich eingeschrieben und umschrieben sein, sondern soll zugleich noch eine andere Schaar Dreiecke umgekehrt dem Kreise \(P_1^2\) eingeschrieben und der Ellipse \(P^2\) umschrieben sein, so müssen sich die Axen der Ellipse wie \(3+\sqrt{5}\) zu 2 verhalten, \NFolio{S2}{673}und ihr Inhalt muss dem des Kreises gleich sein, oder der Radius des letzteren muss die mittlere Proportionale zu den Halbaxen der ersteren sein, also muss}
\[a:b = 3+\sqrt{5}:2, \text{ und } a_1^2 = ab,\]
oder
\[a_1 = \frac{1}{2}a(-1+\sqrt{5}) = \frac{1}{2}b(1+\sqrt{5}) = a-\mathrm{b}\Sic{235}\]
\Sp{sein, und alsdann ist \(a_1 = 2r\), und alle Kreise \(K^2\) schneiden den Kreis \(P_1^2\) rechtwinklig.}

e. Sieht man bei der obigen Betrachtung (c.) den Kreis \(P_1^2\) und einen der Kreise \(K^2\) als gegeben an, so ist nicht nur das dort betrachtete \Sp{eine} Dreieck \(ABC\) dem ersten um- und dem anderen eingeschrieben, sondern es findet eine neue Schaar solcher Dreiecke statt, welche gleicherweise dem Kreise \(P_1^2\) um- und dem Kreise \(K^2\) eingeschrieben sind. Oder allgemein:

\Sp{Befinden sich zwei gegebene Kreise \(K^2\) und \(P_1^2\) in solcher Lage, dass zwischen ihren Radien, \(r\) und \(a_1\), und dem Abstande, \(d\), ihrer Mittelpuncte, \(m\) und \(p\), von einander die Gleichung}
\[d^2 = r^2 \pm 2ra_1\]
\Sp{besteht, so findet eine Schaar Dreiecke \(ABC\) statt, welche dem Kreise \(K^2\) eingeschrieben und zugleich dem Kreise \(P_1^2\) umschrieben sind.} Und dann folgt ferner:

\Sp{Die Schaar Ellipsen \(P^2\), welche den Dreiecken \(ABC\) respective umschrieben sind und mit dem Kreise \(P_1^2\) den Mittelpunct \(p\) gemein haben, sind alle gleich (congruent), ihre Halbaxen sind \(d+r\) und \(\pm(d-r)\), so dass das Rechteck unter denselben der Potenz \(t^2\) des Punctes \(p\) in Bezug auf den Kreis \(K^2\) gleich ist, oder dass derjenige Kreis um den Punct \(p\), welcher von dem Kreise \(K^2\) entweder rechtwinklig oder im Durchmesser geschnitten wird, mit den Ellipsen gleichen Inhalt hat.}

Zieht man aus dem Mittelpuncte \(p\) des eingeschriebenen Kreises \(P_1^2\) Strahlen nach den Ecken jedes Dreiecks \(ABC\) und errichtet auf denselben im Puncte \(p\) Lothe, so treffen diese die den Ecken gegenüberliegenden Seiten in solchen drei Puncten, welche in einer Geraden \(H\) liegen: \Sp{diese Gerade ist für alle Dreiecke eine und dieselbe; sie steht auf der Axe \(pm\) senkrecht, ihr Abstand vom Puncte \(p\) ist gleich \((r^2-a_1^2-d^2):2d\), und ihr Abstand von der Linie der gleichen Potenzen der Kreise \(K^2\) und \(P_1^2\) ist gleich \(a_1^2:2d\). --- Schneidet ein durch \(p\) gehender Strahl den Kreis \(K^2\) in zwei Puncten, so sind} \NFolio{S2}{674}\Sp{sie Ecken zweier verschiedenen Dreiecke \(ABC\), und die ihnen gegenüberliegenden Seiten treffen einander allemal auf derselben genannten Geraden \(H\).} Nämlich jeder Punct des Kreises \(K^2\) ist Ecke eines Dreiecks \(ABC\); liegt er aber innerhalb des Kreises \(P_1^2\) (falls dieser jenen schneidet), so sind die anliegenden Seiten nebst den beiden anderen Ecken imaginär, und nur die ihm gegenüberstehende Seite ist auch reell.

\Sp{Der Ort der Höhenschnitte der Schaar Dreiecke \(ABC\) ist ein Kreis, dessen Mittelpunct, \(q\), in der Axe \(mp\) liegt, ebenso ist der Ort ihrer Schwerpuncte ein Kreis, dessen Mittelpunct, \(s\), in der Axe liegt; die vier Puncte \(m\), \(s\), \(p\), \(q\) liegen harmonisch, und zwar im bestimmten Verhältniss}
\[ms:sp:mq:qp = 2:1:6:3.\]

Die Seiten jedes Dreiecks \(ABC\) berühren den Kreis \(P_1^2\) in je drei Puncten \(A_0\), \(B_0\), \(C_0\); \Sp{die Schaar Dreiecke \(A_0B_0C_0\) haben den Höhenschnitt gemein, und derselbe liegt in der Axe \(mp\).}

\Sp{Schneiden die gegebenen Kreise einander rechtwinklig, so muss \(a_1 = 2r\) sein, und dann haben die genannten Ellipsen mit dem Kreise \(P_1^2\) gleichen Inhalt.}

\Sp{Sind insbesondere die Kreise gleich, so ist der Abstand ihrer Mittelpuncte von einander, \(d\), der Seite des gleichseitigen Dreiecks gleich, welches einem derselben eingeschrieben ist, und alsdann haben die Ellipsen gerade doppelt so grossen Inhalt als jeder Kreis.} --- Dieser Fall zeichnet sich noch dadurch aus, \Sp{dass er der einzig mögliche ist, wo zu den zwei gegebenen Kreisen zwei verschiedene Schaaren Dreiecke gehören;} nämlich hierbei giebt es eine zweite Schaar Dreiecke, welche dem Kreise \(K^2\) um- und dem Kreise \(P_1^2\) eingeschrieben sind.

f. Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) die Seiten und \(\Delta\) der Inhalt eines beliebigen Dreiecks \(ABC\), ist \(r\) der Radius des ihm umschriebenen Kreises \(K^2\), sind \(p\), \(p_1\), \(p_2\), \(p_3\) die Mittelpuncte und \(\mathfrak{r}\), \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) die Radien der ihm eingeschriebenen Kreise, sind ferner \(a\) und \(b\), \(a_1\) und \(b_1\), \(a_2\) und \(b_2\), \(a_3\) und \(b_3\) die Halbaxen der mit diesen Kreisen concentrischen und dem Dreieck umschriebenen vier Ellipsen, und sind endlich \(t^2\), \(t_1^2\), \(t_2^2\), \(t_3^2\) die Potenzen der Puncte \(p\), \(p_1\), \(p_2\), \(p_3\) in Bezug auf den Kreis \(K^2\), so ist
\[aba_1b_1a_2b_2a_3b_3 = t^2t_1^2t_2^2t_3^2 = 16r^4\mathfrak{r}\mathfrak{r}_1\mathfrak{r}_2\mathfrak{r}_3 = r^2\mathfrak{a}^2\mathfrak{b}^2\mathfrak{c}^2 = 16r^4\Delta^2.\]

g. Wenn ein convexes Viereck einem Kreise eingeschrieben und zugleich einem Kreise umschrieben ist, \Sp{so wird jede Seite desselben durch ihren Berührungspunct mit dem letzteren Kreise so getheilt, dass sich die Abschnitte wie die ihnen anliegenden Seiten} \NFolio{S2}{675}\Sp{verhalten.} Sind \(\alpha\) und \(\alpha_1\), \(\beta\) und \(\beta_1\), \(\gamma\) und \(\gamma_1\), \(\delta\) und \(\delta_1\) die Abschnitte der Seiten \(a\), \(b\), \(c\), \(d\) nach ihrer Folge, so ist \(\alpha\gamma = \alpha_1\gamma_1 = \beta\delta = \beta_1\delta_1 = r^2\), wo \(r\) der Radius des eingeschriebenen Kreises ist. --- Bleiben die Seiten des Vierecks constant und eine derselben in ihrer Lage fest, während das Viereck verschoben wird, so ändert sich der eingeschriebene Kreis \Sp{und sein Mittelpunct durchläuft einen neuen Kreis, dessen Mittelpunct in der festen Seite liegt, und dessen Radius \(\frac{\sqrt{abcd}}{a+c}\)} ist. Dieser neue Kreis behält also dieselbe Grösse, mag von den vier Seiten fest bleiben, welche man will.

h. Welche Eigenschaft müssen zwei Kegelschnitte im Allgemeinen haben, damit jedem solche Dreiecke umschrieben werden können, welche zugleich dem anderen eingeschrieben sind? --- Ist die Aufgabe auch für Vierecke, Fünfecke etc. möglich?

Können zwei Kegelschnitte so beschaffen sein, dass dem einen Dreiecke umschrieben, welche dem anderen eingeschrieben, und zugleich diesem Vierecke umschrieben, welche jenem eingeschrieben sind?

3. Unter den gesammten Kegelschnitten, welche einem gegebenen Dreieck umschrieben sind, giebt es je eine Schaar von Kegelschnitten, die unter sich ähnlich, oder die irgend einem gegebenen Kegelschnitte ähnlich sind.

\Sp{Die Mittelpuncte jeder Schaar unter sich ähnlicher und dem gegebenen Dreieck umschriebener Kegelschnitte liegen in einer Curve vierten Grades, welche die Mitten der Dreiecksseiten zu Doppelpuncten hat, und die Schaar Kegelschnitte umhüllen eine andere Curve vierten Grades, welche die Ecken des Dreiecks zu Doppelpuncten und nur vier Doppeltangenten hat.} --- In solcher Kegelschnittschaar giebt es keine zwei, welche \Sp{ähnlichliegend} sind.

Welches ist der Ort der Brennpuncte von solcher Kegelschnittschaar, und welche Curve wird von ihren Axen umhüllt?

Ist der gegebene Kegelschnitt, dem die Schaar ähnlich sein soll, sehr specieller Art, wie Kreis, gleichseitige Hyperbel oder Parabel, so modificiren sich die beiden genannten Curven vierten Grades wesentlich.

4. \Sp{Jede Schaar unter sich ähnlicher und einem gegebenen Dreieck \(ABC\) eingeschriebener Kegelschnitte hat ihre Mittelpuncte in irgend einer Curve vierten Grades. Sind die Kegelschnitte ähnliche Ellipsen, so besteht die Ortscurve ihrer Mittelpuncte aus vier getrennten Theilen, und zwar aus vier Ovalen. Sind dieselben Parabeln, so besteht die Ortscurve aus vier Geraden, nämlich aus \(G_{\infty}\) und den drei Seiten des} \NFolio{S2}{676}\Sp{dem gegebenen Dreieck parallel eingeschriebenen Dreiseits \(A_1B_1C_1\).}

Welche Curve wird von solcher Schaar Kegelschnitte umhüllt? In welcher Curve liegen ihre Brennpuncte, und welche Curve wird von ihren Axen umhüllt?

\Sp{Die Glieder solcher Schaar Kegelschnitte sind zu vier und vier ähnlich liegend, d. h. es giebt im Allgemeinen je vier dem gegebenen Dreieck eingeschriebene Kegelschnitte, welche irgend einem gegebenen Kegelschnitte ähnlich und mit ihm ähnlichliegend sind.}

\Sp{Sind die vier Kegelschnitte Ellipsen, so sind ihre Mittelpuncte allemal die Ecken eines vollständigen Vierecks, dessen drei Paar Gegenseiten sich in den Ecken des gegebenen Dreiecks schneiden.} Und umgekehrt: \Sp{schneiden sich die Gegenseiten eines vollständigen Vierecks in den Ecken des gegebenen Dreiecks und liegt eine Ecke desselben innerhalb desjenigen Dreiecks, welches diesem parallel eingeschrieben ist, so sind seine Ecken die Mittelpuncte von vier Ellipsen genannter Art.} --- Ist eine Ecke des Vierecks gegeben, so sind die drei anderen bestimmt und leicht zu finden; denn die Gegenseiten sind zu den Dreiecksseiten, welche ihrem Schnittpuncte anliegen, zugeordnet harmonisch.

\Sp{Das Product der Halbaxen solcher vier Ellipsen, die dem gegebenen Dreieck eingeschrieben und ähnlich und ähnlichliegend sind, ist constant und zwar der vierten Potenz der Dreiecksfläche gleich. Oder sind \(\mathfrak{r}\), \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) die Radien derjenigen vier Kreise, welche mit den Ellipsen gleichen Inhalt haben, so ist \(\mathfrak{r}\mathfrak{r}_1\mathfrak{r}_2\mathfrak{r}_3 = \triangle^2\).}

Jede Seite des Dreiecks, wie etwa \(AB\), wird von den Ellipsen in vier Puncten \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\) berührt, wovon zwei, etwa \(\mathfrak{B}\) und \(\mathfrak{C}\), zwischen \(A\) und \(B\), dagegen die zwei anderen \(\mathfrak{A}\) und \(\mathfrak{D}\) beziehlich jenseits \(A\) und \(B\) liegen; ihre Abstände von den Ecken \(A\) und \(B\) sind, in gewisser Ordnung genommen, paarweise gleich, nämlich es ist
\[A\mathfrak{A} = B\mathfrak{D} \text{ und } A\mathfrak{D} = B\mathfrak{A}, \quad A\mathfrak{B} = B\mathfrak{C} \text{ und } A\mathfrak{C} = B\mathfrak{B}.\]

Bezeichnet man diese Abstände durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) und die aus den Mittelpuncten der Ellipsen auf die Seite \(AB\) gefällten Perpendikel durch \(c\), \(c_1\), \(c_2\), \(c_3\), \Sp{so ist das Product dieser acht Grössen constant und zwar der vierten Potenz der Dreiecksfläche gleich,} also
\[\mathfrak{abcd}cc_1c_2c_3 = \triangle^4.\]

\Sp{Denkt man sich diejenigen vier Ellipsen, welche mit den vorigen die Ecken desselben Vierecks zu Mittelpuncten haben,} \NFolio{S2}{677}\Sp{aber dem Dreieck umschrieben sind, und ferner diejenige Ellipse, welche durch die Mitten der sechs Seiten des Vierecks (und durch die Ecken des Dreiecks) geht, so ist das Product der Halbaxen der vier ersteren, dividirt durch das Product der Quadrate der Halbaxen der letzteren, constant und zwar gleich \(16\triangle^2\).}

Die vorstehenden Sätze, die einfachheitshalber nur für die Ellipsen ausgesprochen sind, gelten analogerweise auch für Hyperbeln.

\Sp{Seien \(A_1\), \(B_1\), \(C_1\) die Mitten der Seiten des gegebenen Dreiecks \(ABC\). Fällt man aus den Ecken irgend eines vollständigen Vierecks, dessen Gegenseiten sich in den Ecken des Dreiecks \(ABC\) schneiden, auf die Seiten desselben die Perpendikel \(a\), \(a_1\), \(a_2\), \(a_3\); \(b\), \(b_1\), \(b_2\), \(b_3\); \(c\), \(c_1\), \(c_2\), \(c_3\) und ebenso auf die Seiten des Dreiecks \(A_1B_1C_1\) die Perpendikel \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\alpha_3\); \(\beta\), \(\beta_1\), \(\beta_2\), \(\beta_3\); \(\gamma\), \(\gamma_1\), \(\gamma_2\), \(\gamma_3\): so ist allemal}
\[\begin{gathered} \frac{(aa_1a_2a_3bb_1b_2b_3cc_1c_2c_3)^2}{\alpha\alpha_1\alpha_2\alpha_3\beta\beta_1\beta_2\beta_3\gamma\gamma_1\gamma_2\gamma_3} \\ = 4^4\frac{\triangle^4}{r^2} \cdot \frac{(a+a_1+a_2+a_3)^4(b+b_1+b_2+b_3)^4(c+c_1+c_2+c_3)^4}{(\alpha+\alpha_1+\alpha_2+\alpha_3)^2(\beta+\beta_1+\beta_2+\beta_3)^2(\gamma+\gamma_1+\gamma_2+\gamma_3)^2} \\ = \frac{a_0^4b_0^4c_0^4}{\alpha_0^2\beta_0^2\gamma_0^2} \cdot \frac{\mathfrak{a}^4\mathfrak{b}^4\mathfrak{c}^4}{r^6}, \end{gathered}\]
\Sp{wo \(a_0\), \(b_0\), \(c_0\) und \(\alpha_0\), \(\beta_0\), \(\gamma_0\) die Perpendikel aus dem Schwerpuncte der vier Ecken des Vierecks auf die Seiten der beiden Dreiecke sind, \(r\) der Radius des dem Dreieck \(ABC\) umschriebenen Kreises und \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) dessen Seiten.} Die Vorzeichen in den Klammern werden nach Umständen bestimmt.

5. \Sp{Die Mittelpuncte aller gleichseitigen Hyperbeln, welche einem gegebenen Dreieck \(ABC\) eingeschrieben sind, liegen in einem Kreise, welcher den Höhenschnitt des Dreiecks zum Mittelpunct hat, und welcher der äussere Potenzkreis der beiden Kreise \(ABC\) und \(A_1B_1C_1\) ist.}

So viel mir bekannt, ist dieser Satz neu, nur habe ich ihn schon vor zwölf Jahren gefunden. Es ist auffallend, dass derselbe so lange verborgen bleiben konnte, trotzdem dass der analoge Satz über die dem Dreieck \Sp{umschriebenen} gleichseitigen Hyperbeln längst allgemein bekannt war.

\Sp{Einem spitzwinkligen Dreieck kann keine (reelle) gleichseitige Hyperbel eingeschrieben sein.}

\SecKey{II45-s6}6. \Sp{Die Axen aller einem gegebenen Dreieck eingeschriebenen Parabeln umhüllen eine specielle Curve dritter Classe} \NFolio{S2}{678}\Sp{und vierten Grades, welche die Gerade \(G_{\infty}\) zur ideellen Doppeltangente und drei Rückkehrpuncte hat; nämlich die Curve ist eine bestimmte dreispitzige oder dreibogige Hypocycloide; ihre drei Rückkehrtangenten treffen sich im Mittelpuncte des dem Dreieck umschriebenen Kreises unter gleichen Winkeln, \(= 120^{0}\), und sind gleich lang, und zwar dem dreifachen Radius des Kreises gleich; die drei Rückkehrpuncte liegen daher in einem mit dem letzteren concentrischen Kreise; derselbe ist die Basis der Hypocycloide, und der sie erzeugende rollende Kreis ist gerade dem erstgenannten Kreise gleich.} --- Die weiteren merkwürdigen Eigenschaften dieser Cycloide sind bereits in einem früheren Aufsatze (\Name{Borchardt}'s Journal Bd. 53)\Fn{Conf. Bd. II, S. 639 d. Ausg.} angegeben.

\SecKey{II45-s7}7. Wenn in einer Ebene irgend zwei Dreiecke \(ABC\) und \(\mathfrak{ABC}\) gegeben sind, so ist jeder Punct \(p\) der Ebene zugleich der Mittelpunct von zwei Kegelschnitten \(P^2\) und \(P_1^2\), die dem ersten, und von zwei Kegelschnitten \(\mathfrak{P}^2\) und \(\mathfrak{P}_1^2\), die dem anderen Dreieck beziehlich um- und eingeschrieben sind.

\Sp{Sollen entweder die beiden Kegelschnitte}
\[P^2 \text{ und } \mathfrak{P}^2, \text{ oder } P_1^2 \text{ und } \mathfrak{P}_1^2, \text{ oder } P^2 \text{ und } \mathfrak{P}_1^2\]
\Sp{gleichen Inhalt oder gleiches Axenproduct haben, so ist der Ort des Punctes \(p\) beziehlich eine Curve neunten, dritten, sechsten Grades.}

\Sp{Soll eines derselben drei Paare ein gegebenes Axenproduct haben, so ist die Zahl der Lösungen beziehlich 36, 9, 18.}

\Sp{Welches ist der Ort des Punctes \(p\), wenn die Kegelschnitte eines der nämlichen drei Paare ähnlich sein sollen?}

\Sp{Und wie gross ist die Zahl der Lösungen, wenn die Kegelschnitte eines der drei Paare ähnlich und ähnlichliegend sein sollen?}

\SecKey{II45-s8}8. Einem beliebigen Viereck \(ABCD\) sind eine einfache Schaar oder ein Büschel Kegelschnitte, \(B(P^2)\), umschrieben, deren Mittelpuncte in irgend einem bestimmten anderen Kegelschnitte \(M^2\) liegen. Die Form des Vierecks bedingt zum Theil die Art der Kegelschnitte \(P^2\), sowie des Kegelschnittes \(M^2\), nämlich wie folgt.

\(1^{0}\). Ist das Viereck convex, schneiden sich zwei Paar Gegenseiten desselben in ihren Verlängerungen, so ist der Kegelschnitt \(M^2\) \Sp{Hyperbel} und die Kegelschnitte \(B(P^2)\) bestehen aus einer Gruppe Hyperbeln und einer Gruppe Ellipsen und aus zwei Parabeln; \Sp{die Mittelpuncte der Hyperbeln liegen in dem einen und die Mittelpuncte der Ellipsen liegen in dem anderen Zweige der Hyperbel \(M^2\)}; die drei \NFolio{S2}{679}Schnittpuncte der drei Paar Gegenseiten des Vierecks liegen also immer im gleichen Zweige der Hyperbel \(M^2\), nämlich im erstgenannten. Unter der Gruppe Hyperbeln ist allemal eine, aber \Sp{nur eine} gleichseitig.

\(2^{0}\). Ist das Viereck so beschaffen, dass der Schnittpunct jedes Paares Gegenseiten in der Verlängerung bloss einer Seite liegt, oder dass von den vier Puncten \(A\), \(B\), \(C\), \(D\) einer innerhalb des durch die drei übrigen bestimmten Dreiecks liegt, so ist die Mittelpunctscurve \(M^2\) \Sp{Ellipse}, und dann sind die Kegelschnitte \(B(P^2)\) sämmtlich Hyperbeln, von denen im Allgemeinen wieder nur eine gleichseitig ist; sind insbesondere zwei derselben gleichseitig, so sind es auch alle übrigen, und alsdann sind alle Paare von Gegenseiten des Vierecks zu einander rechtwinklig, und auch umgekehrt.

\(3^{0}\). Liegt insbesondere einer der vier Eckpuncte des Vierecks im Unendlichen, so ist \(M^2\) \Sp{Parabel} und \(B(P^2)\) besteht aus Hyperbeln und einer einzigen Parabel; von den ersteren ist wieder nur \Sp{eine} gleichseitig. --- Liegen zwei der vier Puncte im Unendlichen, so besteht \(B(P^2)\) aus ähnlichen und ähnlichliegenden Hyperbeln, deren Mittelpuncte in einer Geraden liegen. --- Sind zwei der vier Puncte imaginär, etwa \(C\) und \(D\), so ist \(M^2\) entweder Ellipse oder Hyperbel, jenachdem die ideelle Sekante \(CD\) zwischen den Puncten \(A\) und \(B\) durchgeht oder nicht, und dem entsprechend besteht dann \(B(P^2)\) nur aus Hyperbeln, oder aus einer Gruppe Hyperbeln, einer Gruppe Ellipsen und zwei Parabeln. Sind alle vier Puncte imaginär, so ist \(M^2\) Hyperbel und \(B(P^2)\) enthält eine Gruppe Hyperbeln, eine Gruppe Ellipsen und zwei Parabeln. --- Zur obigen ersten Form des Vierecks (\(1^{0}\).) gehören auch noch die zwei besonderen Fälle, wo ein Paar Seiten und wo zwei Paar Seiten unter sich parallel sind, und wobei \(M^2\) in zwei Gerade zerfällt.

Beachtet man der Kürze halber bloss die beiden ersten Formen (\(1^{0}\). und \(2^{0}\).), so sind folgende Angaben zu machen.

a. \Sp{Die dem Viereck umschriebenen Kegelschnitte sind paarweise einander ähnlich} (aber keine zwei sind ähnlich und ähnlichliegend). \Sp{Es giebt unter denselben zwei einzelne, welche keinem anderen ähnlich sind; der eine derselben ist die gleichseitige Hyperbel, und der andere ist beim Viereck (\(1^{0}\).) diejenige Ellipse, welche dem Kreise am nächsten kommt, und beim Viereck (\(2^{0}\).) diejenige Hyperbel, welche am meisten von der gleichseitigen abweicht. Die Geraden, welche durch die Mittelpuncte der sich ähnlichen Paare gelegt werden, sind sämmtlich parallel, und mit ihnen sind auch die in den Mittelpuncten der zwei einzelnen Kegelschnitte an die Mittelpunctscurve \(M^2\) gelegten Tangenten parallel. Die Mittelpuncte der beiden einzelnen Kegelschnitte sind somit die Endpuncte eines Durchmessers \NFolio{S2}{680}des Kegelschnittes \(M^2\).} Da nun der Mittelpunct des Kegelschnittes \(M^2\), sowie der Mittelpunct der genannten gleichseitigen Hyperbel leicht zu finden ist, so gelangt man also auch leicht zum Mittelpunct der am meisten von der gleichseitigen abweichenden Hyperbel oder der dem Kreise am nächsten kommenden Ellipse. Diese Ellipse war schon früher der Gegenstand einer von \Name{Gergonne} gestellten Frage, welche ich im zweiten Bande des \Name{Crelle}'schen Journals, pag. 64\Fn{Conf. Bd. I, S. 121 d. Ausg.} beantwortet habe. Durch die dortigen und gegenwärtigen Angaben wird die Lage dieser Ellipse vollkommen bestimmt.

b. \Sp{Von den dem Viereck umschriebenen Kegelschnitten haben im Allgemeinen je sechs gleichen Inhalt oder gleiches Axenproduct. Es giebt unter denselben drei solche, deren Axenproducte relative Maxima oder Minima sind. Nämlich beim Viereck (\(1^{0}\).) giebt es eine Ellipse, deren Inhalt ein Minimum ist, und zwei Hyperbeln, deren Axenproducte relative Maxima sind; und beim Viereck (\(2^{0}\).) giebt es drei Hyperbeln, deren Axenproducte Maxima sind.} --- Die Mittelpuncte dieser drei ausgezeichneten Kegelschnitte zu finden. Welches ist ihr Schwerpunct? Und welches ist ihr Schwerpunct, wenn ihnen Gewichte beigelegt werden, die sich verhalten wie die zugehörigen Axenproducte?

\Sp{Unter der Schaar einem beliebigen Dreieck umschriebener gleichseitiger Hyperbeln giebt es drei, deren Axen Maxima sind.} Welche Lage haben ihre Mittelpuncte?

\SecKey{II45-s9}9. Einem beliebigen vollständigen Vierseit \(\mathfrak{ABCD}\) ist eine einfache Schaar Kegelschnitte, \(B(\mathfrak{P}^2)\), eingeschrieben; die Mittelpuncte derselben liegen in einer Geraden \(\mathfrak{M}\), welche durch die Mitten \(\alpha\), \(\beta\), \(\gamma\) der drei Diagonalen des Vierseits geht. Der im Unendlichen liegende Punct der Geraden \(\mathfrak{M}\) heisse \(\delta\). Die Kegelschnitte ordnen sich nach der Lage ihrer Mittelpuncte in zwei Gruppen Ellipsen und in zwei Gruppen Hyperbeln. Die Strecken \(\alpha\beta\) und \(\gamma\delta\) der Geraden \(\mathfrak{M}\) enthalten beziehlich die Mittelpuncte der beiden Gruppen Ellipsen, und in den Strecken \(\beta\gamma\) und \(\delta\alpha\) liegen die Mittelpuncte der beiden Gruppen Hyperbeln. Die Grenzpuncte \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) sind als die Mittelpuncte von vier Parabeln anzusehen.

a. \Sp{Die dem Vierseit eingeschriebenen Kegelschnitte sind im Allgemeinen zu je vier einander ähnlich, und jede vier ähnliche gehören paarweise den beiden betreffenden Gruppen an, so dass man also auch sagen kann, die Kegelschnitte jeder Gruppe, für sich betrachtet, seien paarweise ähnlich. In jeder Gruppe giebt es einen einzelnen Kegelschnitt, welcher keinem} \NFolio{S2}{681}\Sp{anderen derselben Gruppe ähnlich ist, sein Mittelpunct liegt zwischen den Mittelpuncten jedes Paares und sein Axenverhältniss, \(b:a\), ist ein Maximum. In jeder Gruppe Ellipsen befindet sich also eine solche, welche unter allen dem Kreise am nächsten kommt} (oder insbesondere selbst ein Kreis ist), \Sp{und in jeder Gruppe Hyperbeln giebt es eine, deren Axenverhältniss ein Maximum oder ein Minimum ist.} --- Diese vier besonderen Kegelschnitte zu finden oder die Lage ihrer Mittelpuncte anzugeben.

\Sp{Unter den gesammten Kegelschnitten \(B(\mathfrak{P}^2)\) giebt es im Allgemeinen keine zwei, welche ähnlich und ähnlichliegend sind; wenn es aber insbesondere ein solches Paar giebt, so sind alsdann alle übrigen auch paarweise ähnlich und ähnlichliegend; nämlich von den genannten je vier ähnlichen Kegelschnitten, die paarweise zweien gleichartigen Gruppen angehören, ist alsdann jeder von der einen Gruppe einem von der anderen Gruppe ähnlich liegend. Dieser besondere Fall findet statt, wenn zwei Diagonalen des Vierseits parallel sind.}

\Sp{Jedes Paar conjugirter Durchmesser eines der Kegelschnitte \(B(\mathfrak{P}^2)\) ist im Allgemeinen mit einem Paar conjugirter Durchmesser irgend eines der übrigen parallel; daher haben also die Kegelschnitte auch paarweise parallele Axen. Jeder der Kegelschnitte hat aber ein besonderes Paar conjugirter Durchmesser, welches mit keinem Paar conjugirter Durchmesser irgend eines der übrigen parallel ist, und es giebt im Allgemeinen zwei Kegelschnitte, deren Axen dieses besondere Paar sind. --- Beim genannten Falle, wo zwei Diagonalen des Vierseits parallel sind, hat jeder Kegelschnitt ein Paar conjugirter Durchmesser, wovon der eine diesen Diagonalen und der andere der dritten Diagonale parallel ist.}

b. \Sp{Die dem Vierseit eingeschriebenen Kegelschnitte haben zu je drei gleichen Inhalt oder gleiches Axenproduct; es giebt unter denselben zwei, eine Ellipse und eine Hyperbel, welchen ein Maximum des Axenproductes zukommt;} auf welche Weise die Mittelpuncte dieser zwei Kegelschnitte gefunden werden, habe ich schon 1844 in einem ins Italienische übersetzten Aufsatze angegeben (s. Bd. 30 d. \Name{Crelle}'schen Journals, pag. 97)\Fn{Conf. Bd. II. S. 327 d. Ausg.}.

\Sp{Unter der Schaar von Parabeln, welche einem gegebenen Dreiseit eingeschrieben sind, befinden sich drei, deren Parameter \NFolio{S2}{682}Maxima sind.} Welche Lage haben diese drei Parabeln, oder welche Lage haben ihre Axen oder ihre Brennpuncte?

\SecKey{II45-s10}10. a. \Sp{Sind in gleicher Ebene zwei beliebige Vierecke \(ABCD\) und \(A_1B_1C_1D_1\) gegeben, so giebt es in den ihnen umschriebenen Kegelschnittbüscheln \(B(P^2)\) und \(B(P_1^2)\) im Allgemeinen nur ein Paar, \(P^2\) und \(P_1^2\), welche ähnlich und ähnlichliegend sind; giebt es im besonderen Falle zwei solche Paare, so sind dann alle übrigen Glieder der beiden Büschel auch paarweise ähnlich und ähnlichliegend, und alsdann sind auch die beiden Mittelpunctscurven \(M^2\) und \(M_1^2\)} (8.) \Sp{ähnlich und ähnlichliegend; und umgekehrt, sobald diese letzteren ähnlich und ähnlichliegend sind, ist auch jedes Glied des einen Büschels mit irgend einem Gliede des anderen Büschels ähnlich und ähnlichliegend, aber dabei brauchen die Vierecke selbst einander nicht ähnlich zu sein.}

b. \Sp{Sind in einer Ebene zwei beliebige Vierseite \(\mathfrak{ABCD}\) und \(\mathfrak{A}_1\mathfrak{B}_1\mathfrak{C}_1\mathfrak{D}_1\) gegeben, so giebt es in den ihnen beziehlich eingeschriebenen Kegelschnittschaaren \(B(\mathfrak{P}^2)\) und \(B(\mathfrak{P}_1^2)\) im Allgemeinen vier Paare \(\mathfrak{P}^2\) und \(\mathfrak{P}_1^2\), welche unter sich ähnlich und ähnlichliegend sind. Sind im besonderen Falle fünf Paare ähnlich und ähnlichliegend, so ist jedes Glied der einen Schaar mit irgend einem Gliede der anderen Schaar ähnlich und ähnlichliegend, und dann sind auch die drei Diagonalen und die durch ihre Mitten gehende Gerade \(M\Sic{236}\)} (9.) \Sp{des einen Vierseits beziehlich denen des anderen Vierseits parallel; und umgekehrt, sind die Diagonalen und die Geraden \(M\) und \(M_1\)\Sic{237} beider Vierseite beziehlich parallel, so sind die Kegelschnitte \(B(\mathfrak{P}^2)\) und \(B(\mathfrak{P}_1^2)\) paarweise ähnlich und ähnlichliegend.} Müssen bei diesem besonderen Falle die Vierseite einander ähnlich sein?

c. \Sp{Sind in gleicher Ebene ein Viereck \(ABCD\) und ein Vierseit \(\mathfrak{ABCD}\) gegeben, so giebt es zwei Paar unter sich ähnliche und ähnlichliegende Kegelschnitte, \(P^2\) und \(\mathfrak{P}^2\), welche denselben beziehlich um- und eingeschrieben sind.}

\Head{IV.}
1. Durch fünf gegebene Elemente oder durch fünf Bedingungen ist im Allgemeinen ein Kegelschnitt bestimmt, nämlich entweder absolut oder mehr oder weniger vieldeutig bestimmt. Bestehen die fünf Elemente nur aus Puncten und Tangenten des Kegelschnittes, so sind die Lösungen bekanntlich nicht zahlreich und geometrisch construirbar. Wählt man aber \NFolio{S2}{683}unter die gegebenen Elemente auch Normalen des Kegelschnittes, so werden die Lösungen schwieriger und ihre Zahl vermehrt sich mit der Zahl der Normalen, so dass sie bis 102 ansteigt. Setzt man die Zahlen der gegebenen Puncte, Tangenten, Normalen beziehlich unter die Buchstaben \(P\), \(T\), \(N\) und die Zahl der Lösungen unter \(L\), so hat man für die 21 Fälle, welche mit diesen dreierlei Elementen möglich sind, folgende Tabelle:
\[\begin{array}{rcccr} & P & T & N & L \\ \hline 1. & 5 & \cdot & \cdot & 1 \\ 2. & \cdot & 5 & \cdot & 1 \\ 3. & 4 & 1 & \cdot & 2 \\ 4. & 1 & 4 & \cdot & 2 \\ 5. & 3 & 2 & \cdot & 4 \\ 6. & 2 & 3 & \cdot & 4 \\ 7. & 4 & \cdot & 1 & 3 \\ 8. & \cdot & 4 & 1 & 3 \\ 9. & 3 & 1 & 1 & 6 \\ 10. & 1 & 3 & 1 & 6 \\ 11. & 2 & 2 & 1 & 8 \\ 12. & 3 & \cdot & 2 & 9 \\ 13. & \cdot & 3 & 2 & 9 \\ 14. & 2 & 1 & 2 & 14 \\ 15. & 1 & 2 & 2 & 14 \\ 16. & 2 & \cdot & 3 & 23 \\ 17. & \cdot & 2 & 3 & 23 \\ 18. & 1 & 1 & 3 & 28 \\ 19. & 1 & \cdot & 4 & 51 \\ 20. & \cdot & 1 & 4 & 51 \\ 21. & \cdot & \cdot & 5 & 102. \end{array}\]

2. Werden die Ecken \(A\), \(B\), \(C\), \(D\) einer gleichseitigen, an der Spitze rechtwinkligen, dreiseitigen Pyramide nach irgend einer Richtung auf eine beliebige Ebene projicirt, so ist die Frage, welche Relation zwischen den gegenseitigen Abständen der Projectionen \(A_1\), \(B_1\), \(C_1\), \(D_1\) stattfinde?

3. Das Viereck zu bilden, dessen vier Seiten nebst der Geraden, welche die Mitten des einen Paares Gegenseiten verbindet, der Grösse nach gegeben sind. --- Ebenso, wenn die vier Seiten und die Gerade, welche die Mitten der Diagonalen verbindet, gegeben sind.

4. Wenn in einer Ebene drei Geraden \(A\), \(B\), \(C\) in fester Lage gegeben sind, so soll eine vierte \(D\) so gezogen werden, dass die beiden \NFolio{S2}{684}Dreiseite \(ACD\) und \(BCD\) gleichen gegebenen Inhalt haben. --- Diese Aufgabe ist geometrisch lösbar; die Zahl der reellen Lösungen ist grösser oder kleiner, jenachdem der gegebene Inhalt sich zum Inhalte des gegebenen Dreiseits \(ABC\) verhält. Giebt es im günstigsten Falle sechs reelle Lösungen?

5. Sind in einer Ebene vier beliebige Geraden \(A\), \(B\), \(C\), \(D\) in fester Lage gegeben, so soll eine solche fünfte \(E\) gefunden werden, dass die drei Dreiseite \(EDC\), \(EDB\), \(EDA\) gleichen Inhalt haben. --- Werden die gegebenen Geraden verwechselt, so findet die Aufgabe vierfach statt, aber jedesmal giebt es nur eine Lösung.

\selectlanguage{german}\frenchspacing
\Center{Nachlass}
\UnitStart{II46}{No. 46}{46. Betrachtungen und Lehrsätze (1866) (1866)}
\Source{\emph{J.~reine angew. Math.} 66 (1866), pp.~237--266}
\PaperTitle{\NFolio{S2}{689}Geometrische Betrachtungen und Lehrsätze.}
Gehen in einer Ebene drei beliebige begrenzte Gerade \(a\alpha\), \(b\beta\), \(c\gamma\) durch den nämlichen Punct \(m\) und ist dieser die Mitte jener Geraden, so schneiden sich sowohl die vier Kreise \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) in irgend einem Puncte \(d\), als auch die vier Kreise \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\) in irgend einem Puncte \(\delta\). Die Gerade \(d\delta\) geht durch den Punct \(m\) und wird in ihm gehälftet; ferner liegen die acht Endpuncte der vier Geraden in irgend einem Kegelschnitte \(m^2\), welcher die Geraden zu Durchmessern und \(m\) zum Mittelpuncte hat. Zieht man umgekehrt in einem Kegelschnitte \(m^2\) drei beliebige Durchmesser \(a\alpha\), \(b\beta\), \(c\gamma\) und legt durch je drei Endpuncte verschiedener Durchmesser Kreise, so schneiden sich einerseits die Kreise \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) in einem Puncte \(d\), und andererseits die vier Kreise \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\) in einem Puncte \(\delta\). Beide Puncte liegen auf dem Kegelschnitte und sind Endpuncte eines Durchmessers desselben. Durch je drei gegebene Durchmesser ist also nicht nur der Kegelschnitt, sondern es ist auf diese Weise allemal noch ein vierter, ihnen zugehöriger Durchmesser bestimmt, und zwar ist von solchen vier Durchmessern jeder von den anderen dreien in der angegebenen Weise abhängig. Aus diesem Satze lassen sich nachstehende Folgerungen ziehen:

Werden in einem gegebenen Kegelschnitte irgend ein Punct \(c\) und zwei beliebige Durchmesser \(a\alpha\) und \(b\beta\) angenommen, so schneiden sich die zwei Kreise \(abc\) und \(\alpha\beta c\) allemal in irgend einem neuen Puncte \(d\) des Kegelschnittes. Lässt man nun die Durchmesser zusammenfallen, so folgt ferner: Beschreibt man zwei Kreise, welche durch den nämlichen Punct \(c\) des Kegelschnittes gehen und diesen nebstdem in den Endpuncten \(a\) und \(\alpha\) irgend eines Durchmessers beziehlich berühren, so liegt auch der zweite Schnittpunct \(d\) der Kreise auf dem Kegelschnitte, und umgekehrt, legt man an zwei gegebene Kreise irgend ein Paar paralleler Tangenten, an jeden eine, so giebt es immer einen Kegelschnitt, welcher die Kreise \NFolio{S2}{690}mit den Tangenten in den nämlichen Puncten \(a\) und \(\alpha\) berührt, und zudem durch die beiden Schnittpuncte \(c\) und \(d\) der Kreise geht; \(a\alpha\) ist einer seiner Durchmesser. Aus dem vorigen Satze zieht man leicht durch Umkehrung:

Sind zwei gleiche parallele Gerade \(ab\) und \(\alpha\beta\) gegeben, und legt man durch ihre Endpuncte beziehlich irgend zwei Kreise, so liegen deren zwei Schnittpuncte \(c\) und \(d\) mit den Endpuncten der Geraden in einem und demselben Kegelschnitte. Oder: Zieht man in zwei gegebenen Kreisen zwei parallele gleiche Sehnen, in jedem eine, so liegen ihre Endpuncte mit den zwei gemeinschaftlichen Puncten der Kreise in irgend einem Kegelschnitte.

Betrachtet man in Ansehung der drei Geraden oder Durchmesser \(a\alpha\), \(b\beta\), \(c\gamma\) etwa die zwei Kreise \(abc\) und \(\alpha\Sic{238}\beta\gamma\) und lässt die Durchmesser \(b\beta\) und \(c\gamma\) dem festen Durchmesser \(a\alpha\) so nahe rücken, dass die Endpuncte \(b\) und \(c\) als mit \(a\), sowie \(\beta\) und \(\gamma\) als mit \(\alpha\) vereinigt anzusehen sind, so osculirt der erste Kreis den Kegelschnitt in \(a\), der andere Kreis berührt ihn in \(\alpha\), und beide Kreise müssen sich immer, ausser in \(\alpha\Sic{239}\) noch in irgend einem anderen Puncte \(d\) des Kegelschnittes treffen. Da der zweite Kreis durch die Bedingung, dass er durch \(a\) gehen und den Kegelschnitt in \(\alpha\) berühren soll, bestimmt ist, so ergiebt sich folgende einfache Construction des Krümmungskreises des Kegelschnittes \(m^2\) in einem gegebenen Puncte \(a\): durch den Punct \(a\) ziehe man den Durchmesser \(a\alpha\), lege durch seine Endpuncte einen Kreis, welcher den gegebenen Kegelschnitt \(m^2\) in \(\alpha\) berührt und ihn noch in irgend einem neuen Puncte \(d\) schneidet, durch diesen Punct denjenigen Kreis, welcher \(m^2\) in \(a\) berührt, so ist dies der gesuchte Krümmungskreis. Durch Umkehrung hat man ferner: Schneiden sich zwei gegebene Kreise in zwei Puncten \(a\), \(d\), und legt man in \(a\) an den einen Kreis die Tangente, und an den anderen Kreis eine parallele Tangente, deren Berührungspunct \(\alpha\) heissen soll, so giebt es allemal einen Kegelschnitt, welcher den ersten Kreis in \(a\) osculirt, den zweiten Kreis in \(\alpha\) berührt und zudem durch den zweiten Schnittpunct der Kreise geht; auch hat derselbe die Gerade \(a\alpha\) zum Durchmesser. Da zwei Tangenten an den zweiten Kreis möglich sind, welche der genannten Tangente des ersten Kreises parallel sind, so entsprechen ihnen auch zwei Kegelschnitte, welche einander in \(a\) osculiren und nebstdem noch in \(d\) schneiden.

\Head{II.}
Werden die drei Durchmesser \(a\alpha\), \(b\beta\), \(c\gamma\) insbesondere so angenommen, dass ihre gemeinsame Mitte \(m\) zugleich der Schwerpunct des Dreiecks \(abc\) ist, so ist der Kegelschnitt \(m^2\) nothwendig eine Ellipse, und das Dreieck gehört zu den ihr eingeschriebenen Dreiecken von grösstem Inhalt, so \NFolio{S2}{691}dass also die Tangenten der Ellipse in den Ecken des Dreiecks den resp. Gegenseiten parallel sind; zugleich sind also auch die Tangenten der Ellipse in den anderen Endpuncten \(\alpha\), \(\beta\), \(\gamma\) der Durchmesser beziehlich den Seiten \(bc\), \(ca\), \(ab\) parallel. Der Kreis \(abc\) schneidet die Ellipse noch in irgend einem vierten Puncte \(d\). Nach einem Satze von \Name{Poncelet} hat jeder durch die Endpuncte der Sehne \(ad\) gehende Kreis mit der Ellipse eine Sehne gemein, welche der Sehne \(bc\) parallel ist; und somit auch umgekehrt: die Endpuncte jeder mit \(bc\) parallelen Sehne der Ellipse liegen mit den zwei festen Puncten \(a\) und \(d\) in einem Kreise. Da nun die Tangente im Puncte \(\alpha\) der Sehne \(bc\) parallel ist, so berührt der durch \(a\), \(d\) und \(\alpha\) gelegte Kreis die Ellipse in \(\alpha\) und demzufolge geht der die Ellipse in \(a\) osculirende Kreis durch den Punct \(d\). Gleicherweise folgt, dass die Krümmungskreise der Ellipse in \(b\) und \(c\) ebenfalls durch den nämlichen Punct gehen. Also:

Die drei Krümmungskreise der Ellipse in den Ecken eines ihr eingeschriebenen grössten Dreiecks \(abc\) schneiden dieselbe in einem und demselben Puncte \(d\) der Ellipse, welcher allemal mit den drei Ecken zusammen in einem Kreise liegt. Und umgekehrt: durch jeden Punct \(d\) der Ellipse gehen je drei Krümmungskreise derselben, welche sie in den Ecken eines ihr eingeschriebenen grössten Dreiecks osculiren, und zwar liegen diese Ecken mit jenem Puncte allemal in einem Kreise. Diesem Satze kann man noch folgendes hinzufügen: In Bezug auf jeden Punct der Ellipse giebt es je drei solche Durchmesser derselben, \(a\alpha\), \(b\beta\), \(c\gamma\), welche von dem Puncte aus unter Winkeln gesehen werden, die beziehlich denen gleich sind, welche die Durchmesser mit den ihnen conjugirten Durchmessern bilden. Die nämlichen drei Durchmesser entsprechen in gleichem Sinne zugleich auch dem Puncte \(\delta\), dem anderen Endpunct des durch \(d\) gehenden Ellipsendurchmessers, und ihre Endpuncte, in gehöriger Ordnung genommen, sind allemal die Ecken zweier grössten Dreiecke \(abc\), \(\alpha\beta\gamma\) in der Ellipse, deren umschriebene Kreise beziehlich durch die Puncte \(d\), \(\delta\) gehen. Nämlich das Dreieck \(\alpha\beta\gamma\) hat mit dem ersten, \(abc\), den Punct \(m\) zugleich zum Schwerpunct, und alles, was vom Dreiecke \(abc\) und dem ihm entsprechenden Puncte \(d\) gesagt worden, gilt gleicherweise vom Dreieck \(\alpha\beta\gamma\) und dem Puncte \(\delta\).

\Head{III.}
Da die Tangenten der Ellipse \(m^2\) in den Ecken jedes ihr eingeschriebenen grössten Dreiecks \(abc\) den resp. Gegenseiten parallel sind, so sind die Normalen in den Ecken zugleich die Höhen des Dreiecks und treffen sich deshalb in einem Puncte \(p\). Die durch diesen Punct gehende vierte Normale der Ellipse hat gerade den vorhin genannten Punct \(\delta\) zum Fusspunct, was übrigens schon \Name{Joachimsthal} bemerkt hat. Wie ferner bekannt, \NFolio{S2}{692}liegen die Fusspuncte aller vier Normalen \(abc\delta\) sammt dem Puncte \(p\) und dem Mittelpuncte \(m\) der Ellipse in einer gleichseitigen Hyperbel, etwa \(h^2\), deren Asymptoten den Ellipsenaxen \(X\), \(Y\) parallel sind. Dazu kommt nun noch, dass die Hyperbel den Ellipsenhalbmesser \(m\delta\) zum Durchmesser hat, so dass ihr Mittelpunct \(h\) in seiner Mitte liegt. In diesem Betracht ergiebt sich, alles zusammengefasst, folgendes:

Die je drei Normalen der Ellipse \(m^2\) in den Ecken jedes ihr eingeschriebenen grössten Dreiecks \(abc\) treffen sich in einem Puncte \(p\), und die durch diesen Punct gehende vierte Normale hat denjenigen Punct \(\delta\) zum Fusspuncte, welcher mit den Ecken des Gegendreiecks \(\alpha\beta\gamma\) in einem Kreise liegt, oder dessen Gegenpunct \(d\) mit \(abc\) in einem Kreise liegt. Durch die fünf Puncte \(abc\delta p\) und durch den Mittelpunct \(m\) der Ellipse geht eine gleichseitige Hyperbel \(h^2\), deren Asymptoten allemal den Ellipsenaxen \(X\), \(Y\) parallel sind, und welche den Ellipsenhalbmesser \(m\delta\) zum Durchmesser, also ihren Mittelpunct \(h\) in dessen Mitte hat. Die allen grössten Dreiecken auf diese Weise entsprechenden gleichseitigen Hyperbeln haben demnach zum Ort ihrer Mittelpuncte eine zweite Ellipse, etwa \(m_1^2\), welche der gegebenen \(m^2\) ähnlich, mit ihr ähnlich liegend und concentrisch ist und halb so grosse Dimensionen hat als dieselbe; auch sind sämmtliche grössten Dreiecke \(abc\) dieser zweiten Ellipse umschrieben, und zwar sind sie die kleinsten ihr umschriebenen Dreiecke, indem die Seiten derselben in ihren Mitten berührt werden, so dass also \(m_1^2\) zugleich der Ort der Mitten der Seiten aller grössten Dreiecke in \(m^2\) ist; und umgekehrt:

Zieht man durch die Mitte \(h\) irgend eines Halbmessers \(m\delta\) der gegebenen Ellipse \(m^2\) zwei ihren Axen parallele Gerade und denkt sich die gleichseitige Hyperbel \(h^2\), welche dieselben zu Asymptoten und jenen Halbmesser zum Durchmesser hat, so schneidet sie die Ellipse ausser im Puncte \(\delta\) allemal noch in den Ecken \(abc\) eines derselben eingeschriebenen grössten Dreiecks. Hieraus ist ersichtlich, auf welche Weise zu jedem gegebenen Puncte \(\delta\) oder \(d\) das demselben im obigen Sinne zugehörige Dreieck \(abc\) bestimmt und zu finden ist.

Jeder Punct \(x\) in der gegebenen Ellipse \(m^2\) ist einerseits Ecke eines einzigen grössten Dreiecks, und andererseits ist er je einmal \(\delta\) oder \(d\) im obigen Sinne genommen, d. h. er ist der vierte Fusspunct \(\delta\) zu den Ecken \(abc\) eines bestimmten grössten Dreiecks und er liegt (als \(d\)) mit den Ecken eines bestimmten anderen grössten Dreiecks in einem Kreise. Die Normale der Ellipse im Puncte \(x\) schneidet in der That den Ort der Höhenpuncte der Dreiecke \(abc\), welcher eine Ellipse (\(m_2\)) ist, in zwei Puncten \(p\), welche den zwei verschiedenen Umständen \(x = \delta\) und \(x = d\Sic{240}\) beziehlich entsprechen.

Die der Ellipse \(m^2\) eingeschriebenen grössten Dreiecke sind zu vier und vier einander congruent. Die Mittelpuncte der vier solchen Dreiecken \NFolio{S2}{693}entsprechenden gleichseitigen Hyperbeln sind die Ecken eines der Ellipse \(m_1^2\) eingeschriebenen Rechtecks, dessen Seiten auf den Asymptoten der vier Hyperbeln liegen. Wenn insbesondere eine Ecke des Dreiecks \(abc\) in einen Axenscheitel der Ellipse \(m^2\) fällt, so fallen die vier Dreiecke paarweise zusammen, so dass nur zwei gleiche Gegendreiecke stattfinden, und dabei geht die dem einen oder dem anderen derselben zugehörige gleichseitige Hyperbel in zwei Gerade, ihre Asymptoten, über.

\Sp{Anmerkung.} Man vergleiche mit den Sätzen dieses und des vorigen Paragraphen: \Name{Crelle}'s Journal Band 30, „Lehrsätze und Aufgaben“ No. 6 (Band II dieser Ausgabe S. 343); Band 32, „Sätze über Curven zweiter und dritter Ordnung“ No. 1 (Band II dieser Ausgabe S. 375) und Band 49, „Ueber algebraische Curven und Flächen“ I, 3 (Band II dieser Ausgabe S. 624).

\Head{IV.}
So weit die obigen Sätze die gleichseitige Hyperbel betreffen, lassen sich aus ihnen folgende, etwas allgemeinere ableiten:

Der durch die Endpuncte irgend eines Halbmessers etwa \(me\) der gegebenen Ellipse \(m^2\) und durch die Ecken irgend eines derselben eingeschriebenen grössten Dreiecks \(abc\) bestimmte Kegelschnitt ist jedesmal eine solche Hyperbel, deren Asymptoten je einem Paar conjugirter Durchmesser der Ellipse parallel sind, und welche allemal jenen Halbmesser zum Durchmesser und somit dessen Mitte \(h\) zum Mittelpunct hat. Verbindet man in diesem Sinne nach einander alle grössten Dreiecke mit demselben Halbmesser \(me\), so entsteht eine Schaar concentrischer Hyperbeln, die \(me\) zum gemeinsamen Durchmesser haben, und deren Asymptoten respective den gesammten Paaren conjugirter Durchmesser der Ellipse parallel sind. Und werden alle Halbmesser mit demselben Dreieck \(abc\) verbunden, so entsteht ein Büschel von Hyperbeln, welche die vier Puncte \(abcm\) gemein haben, und deren Mittelpuncte in der Ellipse \(m_1^2\) liegen, mit deren conjugirten Durchmessern ihre Asymptoten beziehlich parallel sind. Umgekehrt: Zieht man durch die Mitte \(h\) eines beliebigen Halbmessers \(me\) der gegebenen Ellipse mit irgend einem Paar conjugirter Durchmesser derselben zwei Gerade parallel und sieht dieselben als Asymptoten einer durch die Endpuncte des Halbmessers gehenden Hyperbel an, so schneidet dieselbe die Ellipse ausser im Puncte \(e\) allemal noch in den Ecken eines ihr eingeschriebenen grössten Dreiecks \(abc\); werden die Asymptoten nach einander allen Paaren conjugirter Durchmesser parallel angenommen, so erhält man alle grössten Dreiecke, jedes einmal, aber nur einmal.

Alle durch die Ecken und den Schwerpunct \(m\) eines beliebigen gegebenen Dreiecks gehenden Kegelschnitte sind Hyperbeln; ihre Mittelpuncte liegen in derjenigen Ellipse \(m_1^2\), welche durch die Mitten der drei \NFolio{S2}{694}Seiten geht und den Schwerpunct zum Mittelpunct hat, und ihre Asymptoten sind einzeln den verschiedenen Paaren conjugirter Durchmesser dieser Ellipse parallel.

\Head{V.}
Für den besonderen Fall, wo die gegebene Ellipse \(m^2\) in einen Kreis übergeht, wobei alle grössten Dreiecke gleichseitig und congruent sind, modificiren sich einige der vorstehenden Sätze.

Ein gegebener Kreis \(m^2\) wird von jeder gleichseitigen Hyperbel \(h^2\), welche irgend einen Radius \(me\) desselben zum Durchmesser hat, allemal in den Ecken eines gleichseitigen Dreiecks \(abc\) geschnitten; oder: die Ecken jedes dem Kreise eingeschriebenen gleichseitigen Dreiecks liegen mit den Endpuncten \(me\) jedes beliebigen Radius desselben in einer gleichseitigen Hyperbel, welche den Radius zum Durchmesser hat. Und umgekehrt: zieht man in einer gegebenen gleichseitigen Hyperbel irgend einen Durchmesser \(me\) und beschreibt mit demselben um einen seiner Endpuncte \(m\) einen Kreis \(m^2\), so schneidet dieser die Hyperbel ausser im Puncte \(e\) allemal noch in den Ecken eines gleichseitigen Dreiecks, welches den Punct \(m\) zum Schwerpunct hat.

Von den drei Ecken jedes der gleichseitigen Hyperbel eingeschriebenen gleichseitigen Dreiecks liegen immer zwei mit dem Schwerpunct \(m\) im nämlichen Hyperbelzweig, und die dritte Ecke und der Punct \(e\) liegen im anderen Zweig.

Jeder in der gegebenen Hyperbel beliebig gewählte Punct \(x\) ist:

1) Der Schwerpunct von nur einem einzigen eingeschriebenen gleichseitigen Dreieck;

2) ist er nur einmal Punct \(e\), d. h. er liegt mit den Ecken nur eines einzigen solchen Dreiecks in einem Kreise.

Dagegen ist er

3) Ecke von drei verschiedenen solchen Dreiecken, und zwar liegt bei dem einen Dreieck der Schwerpunct \(m\) (und noch eine andere Ecke) mit ihm im nämlichen Zweige, wogegen bei den beiden anderen Dreicken\Sic{241} der Punct \(e\) mit ihm im gleichen Zweige der Hyperbel liegt.

Die drei Dreiecke des letzten Falls sind elementar zu bestimmen; nämlich ihre Schwerpuncte \(m\) liegen mit dem anderen Endpunct \(x_1\) des durch \(x\) gehenden Hyperbeldurchmessers zusammen in einem Kreise, dessen Mittelpunct \(\mu\) in diesem Durchmesser \(xx_1\) so liegt, dass \(x_1\mu = \frac{1}{3}x_1x\). Daraus ist leicht zu sehen, dass die beiden letzten Dreiecke imaginär werden, wenn der Punkt \(x\) in einem bestimmt begrenzten Bogen des einen oder des anderen Hyperbelzweiges liegt; diese Bogen werden durch die Scheitel gehälftet und für ihre Endpuncte berührt der genannte Hülfskreis \(\mu^2\) den zugehörigen Hyperbelzweig.

\NFolio{S2}{695}\Head{VI.}
Hält man rücksichtlich der anfänglich betrachteten Geraden oder Durchmesser \(a\alpha\), \(b\beta\), \(c\gamma\) etwa die drei Endpuncte \(abc\) in ihrer Lage fest, während der Mittelpunct \(m\) sich immer weiter, und zuletzt ins Unendliche entfernt, wobei zugleich auch die drei anderen Endpuncte \(\alpha\beta\gamma\) der Durchmesser ins Unendliche fallen, die Durchmesser parallel werden und der Kegelschnitt \(m^2\) in eine Parabel übergeht, so bleibt noch von den dortigen vier Kreisen \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) nur der erste als eigentlicher Kreis bestehen, wogegen jeder der drei anderen in zwei Gerade zerfällt, wovon die eine ganz im Unendlichen liegt, die andere aber durch den ihr zugehörigen der Puncte \(abc\) geht, und zwar schneiden sich diese drei Geraden mit dem Kreise \(abc\) zusammen in einem Puncte \(d\) der Parabel. Die drei Geraden \(ad\), \(bd\), \(cd\) als Repräsentanten der drei Kreise haben die Eigenschaft (und sind dadurch bestimmt), dass sie die Durchmesser unter gleichen Winkeln schneiden wie die ihnen beziehlich gegenüberliegenden Seiten des Dreiecks \(abc\), d. h. dass die Gerade \(ad\) und die Seite \(bc\) mit jedem Durchmesser ein gleichschenkliges Dreieck bilden, dessen Grundlinie im letzteren liegt, ebenso \(bd\) und \(ac\), \(cd\) und \(ab\). Daher ist von den zwei Strahlen, welche die Winkel zwischen jeder Geraden und ihrer Gegenseite hälften, der eine zu den Durchmessern senkrecht, und der andere denselben parallel. Daraus ergeben sich folgende Sätze:

Nimmt man in einer gegebenen Parabel irgend ein Dreieck \(abc\) an, und zieht durch dessen Ecken drei Gerade \(ad\), \(bd\), \(cd\) so, dass sie und die resp. Gegenseiten \(bc\), \(ac\), \(ab\) mit den Parabeldurchmessern gleiche Gegenwinkel bilden, so treffen sich die drei Geraden jedesmal in irgend einem Puncte \(d\) der Parabel, durch welchen zugleich auch der dem Dreiecke \(abc\) umschriebene Kreis geht. Durch Umkehrung folgt:

Liegen die Ecken eines vollständigen Vierecks \(abcd\) in einem Kreise, so sind von den drei festen Paaren von Strahlen, welche die Winkel zwischen den drei Paar Gegenseiten hälften, drei und drei parallel, und zwar sind sie beziehlich den Axen (oder Durchmessern) der dem Viereck umschriebenen beiden Parabeln parallel, so dass also diese Axen zu einander senkrecht sind wie jedes Strahlenpaar. Ferner findet noch ein bemerkenswerther Umstand statt, dass die beiden Parabelaxen einander im Schwerpunct der vier Ecken des Vierecks schneiden; oder: der Schwerpunct der je vier Puncte, welche eine gegebene Parabel mit irgend einem Kreise gemein hat, fällt immer in die Parabelaxe. Auch wenn von den vier Puncten zwei, oder alle vier imaginär sind, besteht der Satz gleicherweise; der Schwerpunct bleibt reell und ist geometrisch zu bestimmen. Insbesondere folgt daraus:

Osculirt ein Kreis die Parabel im Puncte \(a\) und schneidet sie nächstdem \NFolio{S2}{696}im Puncte \(b\), so wird die Sehne \(ab\) von der Parabelaxe stets im ersten Viertelspuncte \(e\) von \(a\) aus geschnitten, so dass \(ae = \frac{1}{3}eb\) ist; oder:

Zieht man von einem beliebigen Puncte \(a\) der Parabel diejenige Sehne \(ab\), welche die Axe unter gleichem Winkel schneidet wie die zugehörige Tangente, so ist die Sehne allemal viermal so lang als die bis an die Axe genommene Tangente, oder, so wird die Sehne von der Axe im ersten Viertelspuncte geschnitten. Es folgt weiter:

Befindet sich unter den Gliedern eines Kegelschnittbüschels ein Kreis, mögen übrigens von den Grundpuncten des Büschels alle vier, oder nur zwei, oder gar keiner reell sein, so sind die Axen sämmtlicher Kegelschnitte in zwei Abtheilungen parallel, und zwar beziehlich den Axen der zwei zum Büschel gehörigen Parabeln parallel; und die Mittelpuncte aller Kegelschnitte liegen in einer gleichseitigen Hyperbel, welche die Axen der beiden Parabeln zu Asymptoten hat. Sind alle vier Grundpuncte reell, so sind die drei Paar Gegenseiten des durch sie bestimmten Vierecks als specielle Glieder des Büschels anzusehen, sowie die ihre Winkel hälftenden Strahlen als ihre Axen, was mit dem Vorstehenden stimmt; die Gegenseiten heissen conjugirte gemeinschaftliche Sehnen der Kegelschnitte; sind zwei oder vier Grundpuncte imaginär, so bleibt immer ein Paar conjugirter Sehnen reell.

Sind \(ab\) und \(cd\) ein Paar conjugirter gemeinschaftlicher Sehnen eines Kreises und irgend eines anderen Kegelschnittes, so bilden sie mit jeder Axe des letzteren ein gleichschenkliges Dreieck, dessen Grundlinie in der Axe liegt; und denkt man sich den ganzen Kreisbüschel, welcher mit dem Kegelschnitt die erste Sehne \(ab\) gemein hat, so müssen demzufolge alle zweiten Sehnen \(cd\) unter sich parallel sein, was der oben citirte Satz von \Name{Poncelet} ist. Wenn insbesondere \(ab\) Tangente des Kegelschnitts ist, diesen etwa in \(a\) berührt, so ist es danach leicht, unter den Kreisen denjenigen zu bestimmen, welcher den Kegelschnitt in \(a\) osculirt; nämlich man zieht aus \(a\) diejenige Sehne \(ad\), welche die eine oder die andere Axe des Kegelschnitts unter gleichem Winkel schneidet wie die Tangente, so liegt ihr anderer Endpunct \(d\) im verlangten Kreise.

\Head{VII.}
Die bisherige Betrachtung ist nur ein interessanter specieller Fall einer allgemeinen Auffassung, welche hier kurz angedeutet werden mag. Nämlich zunächst bleiben alle Sätze unverändert, wenn die Kreise durch irgend welche ähnliche und ähnlich gelegene Kegelschnitte ersetzt werden. Sodann ist auch dies nur ein specieller Fall der folgenden Betrachtung:

Zieht man in einer Ebene durch einen Punct \(\mathfrak{m}\) drei Gerade \(a\alpha\), \(b\beta\), \(c\gamma\) beliebig, schneidet dieselben mit einer vierten Geraden \(M\) beziehlich in \NFolio{S2}{697}den Puncten \(\mathfrak{abc}\) und bestimmt sodann ihre Endpuncte \(a\) und \(\alpha\), \(b\) und \(\beta\), \(c\) und \(\gamma\) so, dass die je vier Puncte \(a\mathfrak{m}\alpha\mathfrak{a}\), \(b\mathfrak{m}\beta\mathfrak{b}\), \(c\mathfrak{m}\gamma\mathfrak{c}\) harmonisch sind, (gleichviel ob \(\mathfrak{m}\) oder \(\mathfrak{a}\) zwischen \(a\) und \(\alpha\) etc. liege) so liegen die sechs Endpuncte allemal in irgend einem Kegelschnitte \(abc\alpha\beta\gamma = m^2\), in Bezug auf welchen der Punct \(\mathfrak{m}\) und die Gerade \(M\) sich als Pol und Polare entsprechen. Und ferner: Wählt man auf der Geraden \(M\) ein Paar Puncte \(r\) und \(s\) beliebig, jedoch beide reell oder beide imaginär, so schneiden sich sowohl die vier Kegelschnitte \(rsabc\), \(rsa\beta\gamma\), \(rsb\gamma\alpha\), \(rsc\alpha\beta\) in einem Puncte \(d\) als auch die vier Kegelschnitte \(rs\alpha\beta\gamma\), \(rs\alpha bc\), \(rs\beta ca\), \(rs\gamma ab\) in einem Puncte \(\delta\), und beide Puncte liegen im vorgenannten Kegelschnitt \(m^2\), und die durch sie gelegte Gerade \(d\delta\) geht durch den Punct \(\mathfrak{m}\) und wird von der Geraden \(M\) in einem Puncte \(\mathfrak{d}\) so geschnitten, dass \(d\mathfrak{m}\delta\mathfrak{d}\) vier harmonische Puncte sind. Und umgekehrt:

Sind in einer Ebene ein Kegelschnitt \(m^2\) und irgend zwei Puncte \(r\) und \(s\) gegeben, und zieht man durch den Pol \(\mathfrak{m}\) der durch die Puncte gehenden Geraden \(rs\) drei beliebige Sehnen \(a\alpha\), \(b\beta\), \(c\gamma\) des Kegelschnitts, legt sodann durch je drei Endpuncte verschiedener Sehnen und durch die zwei gegebenen Puncte einen Kegelschnitt, was im Ganzen acht Kegelschnitte giebt, so schneiden sich dieselben zu vier und vier in zwei Puncten \(d\) und \(\delta\), welche im gegebenen Kegelschnitte liegen und zwar die Endpuncte einer vierten durch denselben Pol \(\mathfrak{m}\) gehenden Sehne sind. Von solchen vier Sehnen ist jede gleicherweise durch die anderen drei bestimmt.

Dieser Satz lässt sich noch mehrfach umkehren und anders aussprechen, und gewährt wie der beschränktere in I. zahlreiche Folgerungen.

Beachtet man z. B. von den acht Kegelschnitten nur die beiden \(rsabc = A^2\) und \(rsc\alpha\beta = B^2\), und lässt den Endpunct \(c\) sich ändern, während die Sehnen \(a\alpha\), \(b\beta\) sowie die gegebenen Elemente fest bleiben, so kann man sagen: Gehen zwei Kegelschnitte \(A^2\), \(B^2\) beziehlich durch \(rsab\), \(rs\alpha\beta\) und zudem beide noch durch irgend einen Punct \(c\) des gegebenen Kegelschnittes \(m^2\), so liegt auch ihr vierter Schnittpunct \(d\) stets in diesem Kegelschnitt. Oder: Jeder durch \(rsab\) gehende Kegelschnitt \(A^2\) schneidet den gegebenen Kegelschnitt \(m^2\) in zwei solchen Puncten \(c\) und \(d\), welche mit den vier Puncten \(rs\alpha\beta\) in irgend einem Kegelschnitt \(B^2\) liegen. Da aber vermöge der erwähnten harmonischen Eigenschaft die Sehnen \(ab\) und \(\alpha\beta\) sowohl als \(a\beta\) und \(b\alpha\) sich auf der Geraden \(M\) (\(= rs\)) schneiden, etwa beziehlich in den Puncten \(p\) und \(q\), so kann man auch sagen:

Sind \(a\) und \(\alpha\), \(b\) und \(\beta\), \(p\) und \(q\) die drei Paar Gegenecken irgend eines gegebenen vollständigen Vierseits, und nimmt man in einer der drei Diagonalen, etwa in \(pq\) zwei Puncte \(rs\) willkürlich an, so haben die drei Vierecke \(rsab\), \(rs\alpha\beta\), \(ab\alpha\beta\), sowie auch die drei Vierecke \(rsa\beta\), \(rsb\alpha\), \(ab\alpha\beta\) die Eigenschaft, dass jede zwei Kegelschnitte, die je zweien derselben beziehlich umschrieben sind, sich in zwei solchen neuen Puncten \(c\) und \(d\) \NFolio{S2}{698}schneiden, durch welche allemal auch ein dem dritten Viereck umschriebener Kegelschnitt geht; oder dass jede drei den Vierecken resp. umschriebene und durch irgend einen gegebenen Punct \(c\) gehende Kegelschnitte immer noch einen bestimmten anderen Punct \(d\) gemein haben. Oder, was im Grunde dasselbe ist: Ist ein beliebiges Dreieck \(\mathfrak{amb}\) gegeben, und bestimmt man in zwei Seiten desselben, etwa in \(\mathfrak{ma}\) und \(\mathfrak{mb}\), in jeder irgend ein Paar zu ihren Endpuncten zugeordnete harmonische Puncte, resp. \(a\), \(\alpha\) und \(b\), \(\beta\), und nimmt in der dritten Seite \(\mathfrak{ab}\) ein Paar Puncte \(rs\) willkürlich an, so haben die zweimal drei Vierecke \(rsab\), \(rs\alpha\beta\), \(ab\alpha\beta\) und \(rsa\beta\), \(rsb\alpha\), \(ab\alpha\beta\) die nämliche genannte Eigenschaft.

Wenn vorhin, wo der Kegelschnitt \(m^2\) gegeben, die Sehne \(b\beta\) der Sehne \(a\alpha\) unendlich nahe rückt, so folgt:

Gehen zwei Kegelschnitte \(A^2\) und \(B^2\) durch die gegebenen Puncte \(r\) und \(s\), sowie durch irgend einen Punct \(c\) des gegebenen Kegelschnittes \(m^2\), und berühren sie diesen beziehlich in den Endpuncten \(a\), \(\alpha\) irgend einer durch den Pol \(\mathfrak{m}\) der Geraden \(rs\) gehenden Sehne \(a\alpha\), so fällt ihr vierter Schnittpunct \(d\) stets in den gegebenen Kegelschnitt. Da die Tangenten in den Berührungspuncten \(a\), \(\alpha\) sich in irgend einem Puncte \(p\) auf der gegebenen Geraden \(rs\) treffen, so folgt umgekehrt:

Sind zwei beliebige Kegelschnitte \(A^2\), \(B^2\) gegeben, und legt man aus irgend einem Puncte \(p\) eine\Sic{242} ihrer gemeinschaftlichen Sehnen, etwa \(rs\), an jeden eine Tangente, die sie beziehlich in den Puncten \(a\) und \(\alpha\) berühren, so giebt es allemal einen dritten Kegelschnitt \(m^2\), welcher sie in denselben Puncten berührt und zudem durch ihre anderen beiden gemeinschaftlichen Puncte \(c\) und \(d\) geht.

Wenn im obigen Falle die drei durch den Pol \(\mathfrak{m}\) gehenden Sehnen \(a\alpha\), \(b\beta\), \(c\gamma\) des gegebenen Kegelschnittes \(m^2\) einander unendlich nahe rücken, so dass die Endpuncte \(b\) und \(c\) als mit \(a\), \(\beta\) und \(\gamma\) als mit \(\alpha\) vereint anzusehen, so wird der Kegelschnitt \(m^2\) von dem Kegelschnitte \(A^2\) osculirt, und vom Kegelschnitte \(B^2\) in \(\alpha\) berührt und in \(a\) geschnitten, und nebstdem gehen alle Kegelschnitte noch durch einen und denselben Punct \(d\). Hieraus ergiebt sich die Lösung der Aufgabe: Sind ein Kegelschnitt \(m^2\), in demselben irgend ein Punct \(a\) und nebstdem zwei beliebige Puncte \(r\), \(s\) gegeben, so soll derjenige Kegelschnitt \(A^2\) gefunden werden, welcher durch die drei Puncte geht und im ersten Puncte den gegebenen Kegelschnitt osculirt. Nämlich man construirt zuerst den der Geraden \(rs\) in Bezug auf den Kegelschnitt entsprechenden Pol \(\mathfrak{m}\), zieht durch ihn aus dem gegebenen Puncte \(a\) die Sehne \(a\alpha\), legt sodann durch \(rsa\alpha\) denjenigen Kegelschnitt \(B^2\), welcher den gegebenen in \(\alpha\) berührt, so wird er ihn noch in irgend einem anderen Puncte \(d\) schneiden; endlich legt man durch \(d\) und \(rsa\) denjenigen Kegelschnitt, welcher den gegebenen in \(a\) berührt, so osculirt er ihn daselbst und ist der verlangte Kegelschnitt \(A^2\). (Der Punct \NFolio{S2}{699}\(d\) kann übrigens noch einfacher gefunden werden, indem man die Geraden \(ra\), \(sa\) zieht, die den Kegelschnitt \(m^2\) zum zweiten Male etwa in \(e\), \(f\) schneiden, ferner die Gerade \(ef\), die der Geraden \(rs\) etwa in \(q\) begegnet, so trifft die Gerade \(qa\) den Kegelschnitt \(m^2\) im Punct \(d\).)

Irgend drei Puncte \(a\), \(b\), \(c\) des gegebenen Kegelschnittes \(m^2\) und die Tangenten \(A\), \(B\), \(C\) in denselben bestimmen ein Paar zusammengehörige eingeschriebene und umschriebene Dreiecke \(abc\) und \(a_1b_1c_1\) (\(=\) Dreiseit \(ABC\)), deren einander gegenüberstehende Seiten \(ab\) und \(C\) (\(= a_1b_1\)) \(ac\) und \(B\), \(bc\) und \(A\) sich in drei Puncten \(u\), \(v\), \(w\) einer Geraden \(M\) schneiden, und durch deren entsprechende Ecken \(c\) und \(c_1\), \(b\) und \(b_1\), \(a\) und \(a_1\) drei sich in einem Puncte \(\mathfrak{m}\) treffende Geraden \(U\), \(V\), \(W\) gehen, welche beziehlich die Polaren jener Puncte sind, sowie auch \(\mathfrak{m}\) der Pol der Geraden \(M\) ist. Die drei Geraden schneiden den Kegelschnitt zum zweiten Mal in drei Puncten \(\gamma\), \(\beta\), \(\alpha\), welche mit den zugehörigen Tangenten gleicherweise ein Paar zusammengehörige Dreiecke \(\alpha\beta\gamma\), \(\alpha_1\beta_1\gamma_1\) bestimmen, deren entsprechende Seiten sich in denselben Puncten \(u\), \(v\), \(w\) auf der Geraden \(M\) schneiden, und deren entsprechende Ecken in den nämlichen durch den Punct \(\mathfrak{m}\) gehenden drei Geraden \(U\), \(V\), \(W\) liegen.

Auf diese Weise gehört also zu jedem dem Kegelschnitt \(m^2\) eingeschriebenen Dreieck \(abc\) ein bestimmter Pol \(\mathfrak{m}\) nebst dessen Polaren \(M\), aber nicht umgekehrt, denn sind \(\mathfrak{m}\) und \(M\) gegeben, so gehören sie in diesem Sinne nicht allein zu dem einen Dreieck \(abc\) und seinem Gegendreieck \(\alpha\beta\gamma\) (nebst den zugehörigen umschriebenen Dreiecken \(a_1b_1c_1\), \(\alpha_1\beta_1\gamma_1\)), sondern sie gehören zugleich zu unendlich vielen solchen Dreieckspaaren, welche insgesammt folgende Eigenschaften haben:

Zu jedem Pol \(\mathfrak{m}\) und zu seiner Polaren \(M\) rücksichtlich des gegebenen Kegelschnittes \(m^2\) gehören im angegebenen Sinne eine Schaar dem Kegelschnitte eingeschriebener Dreiecke \(abc\), jeder Punct des Kegelschnittes ist Ecke eines solchen Dreiecks, aber nur eines einzigen. Die sämmtlichen Dreiecke sind zugleich einem bestimmten anderen Kegelschnitte \(m_1^2\) umschrieben, welcher den gegebenen in zwei auf der Geraden \(M\) liegenden Puncten berührt, so dass diese Gerade die (reelle oder ideelle) Berührungssehne beider Kegelschnitte ist. Liegt der Pol \(\mathfrak{m}\) innerhalb des gegebenen Kegelschnittes, so sind die Berührungspuncte imaginär, also \(M\) die ideelle Berührungssehne der Kegelschnitte, aber in diesem Falle sind alle Theile jedes Dreiecks reell; liegt hingegen der Pol \(\mathfrak{m}\) ausserhalb der Kegelschnitte, so berühren sich diese reell, und \(M\) schneidet sie in beiden Berührungspuncten, aber alsdann ist von jedem Dreieck nur eine Ecke und deren Gegenseite reell, dagegen die anderen Ecken und Seiten imaginär. (Hieraus folgt noch für die Hyperbel, dass bei den ihr eingeschriebenen Dreiecken vom grössten Inhalt gleicherweise nur je eine Ecke und deren Gegenseite reell, dagegen die zwei anderen Ecken und Seiten imaginär sind. Die \NFolio{S2}{700}reellen Seiten berühren sämmtlich eine zweite Hyperbel, welche die gegebene umschliesst, mit ihr die Asymptoten gemein, aber nur halb so grosse Axen als dieselbe hat.) Die Seiten jedes Dreiecks \(ab\), \(ac\), \(bc\) werden von dem zweiten Kegelschnitt \(m_1^2\) in denjenigen Puncten \(u_1\), \(v_1\), \(w_1\) berührt, in welchen sie von den correspondirenden Geraden \(U\), \(V\), \(W\) geschnitten werden, so dass also der Berührungspunct jeder Seite und ihr Schnitt mit der Geraden \(M\) zu ihren Endpuncten zugeordnet harmonisch sind, d. h. \(uau_1b\), \(vav_1c\), \(wbw_1c\) sind je vier harmonische Puncte; oder die Berührungspuncte sind auch in den Geraden \(U\), \(V\), \(W\) harmonisch bestimmt, nämlich werden diese von der Geraden \(M\) in \(\mathfrak{c}\), \(\mathfrak{b}\), \(\mathfrak{a}\) geschnitten, so sind \(\mathfrak{cm}u_1\gamma\), \(\mathfrak{bm}v_1\beta\), \(\mathfrak{am}w_1\alpha\) je vier harmonische Puncte. Die den Dreiecken \(abc\) zugehörigen umschriebenen Dreiecke \(a_1b_1c_1\) sind insgesammt einem dritten Kegelschnitt \(m_2^2\) eingeschrieben, welcher sich mit den beiden ersten in den nämlichen zwei Puncten auf der Geraden \(M\) berührt.

Nach diesen Angaben ist nunmehr dasjenige Dreieck \(abc\), welches einen gegebenen Punct, etwa \(a\) zur Ecke hat, leicht zu finden. Nämlich man legt in \(a\) an den gegebenen Kegelschnitt \(m^2\) die Tangente \(A\), construirt zu ihrem Schnittpuncte \(w\) mit der gegebenen Geraden \(M\) die Polare \(W\), welche durch den Pol \(\mathfrak{m}\) geht, den Kegelschnitt zum zweiten Male in \(\alpha\) und die Gerade \(M\) in \(\mathfrak{a}\) schneidet, sucht sodann zu den drei Puncten \(\mathfrak{am}\alpha\) den vierten, \(\mathfrak{a}\) zugeordneten harmonischen Punct \(w_1\), so schneidet die Gerade \(ww_1\) den Kegelschnitt in den beiden anderen Ecken \(bc\) des verlangten Dreiecks.

\Head{\HeadMark{II46-h6062}{VIII}VIII.}
Wählt man in der gegebenen Geraden \(M\) zwei Puncte \(r\), \(s\) beliebig, so bestimmen sie mit den Ecken jedes der genannten Dreiecke \(abc\) je einen Kegelschnitt (\(D^2\)), welcher den gegebenen Kegelschnitt \(m^2\) noch in einem vierten Puncte \(d\) schneidet, und sodann giebt es allemal drei Kegelschnitte \(A^2\), \(B^2\), \(C^2\), welche sämmtlich durch die drei Puncte \(rsd\) gehen und einzeln den gegebenen Kegelschnitt in den Ecken des Dreiecks \(abc\) osculiren. Oder: Fixirt man eines der genannten Dreiecke \(abc\) nebst irgend einem vierten Puncte \(d\) des gegebenen Kegelschnittes \(m^2\), so schneiden die drei Kegelschnittbüschel \(B(A^2)\), \(B(B^2)\), \(B(C^2)\), welche durch \(d\) gehen und den gegebenen Kegelschnitt beziehlich in \(a\), \(b\), \(c\) osculiren, die gegebene Gerade \(M\) im nämlichen Punctsystem (Involution), d. h. durch die Puncte \(r\) und \(s\), in welchen je ein Glied des einen Büschels die Gerade \(M\) schneidet, geht auch je ein Glied der beiden anderen Büschel, und im gleichen Punctsystem wird die Gerade \(M\) ferner auch von dem durch alle vier Puncte \(abcd\) gehenden vierten Kegelschnittbüschel \(B(D^2)\) geschnitten.

Und umgekehrt:

Sind irgend ein Kegelschnitt \(m^2\), in demselben irgend ein Punct \(d\), \NFolio{S2}{701}und nebstdem zwei willkürliche Puncte \(r\), \(s\) gegeben, so giebt es im Allgemeinen drei reelle Kegelschnitte \(A^{2}\), \(B^{2}\), \(C^{2}\), welche durch die drei Puncte gehen und den gegebenen Kegelschnitt einzeln in drei Puncten \(a\), \(b\), \(c\) osculiren, und zwar liegen diese drei Puncte allemal mit den gegebenen in einem Kegelschnitte \(D^{2}\); ferner sind die drei Osculationspuncte die Ecken eines dem gegebenen Kegelschnitte eingeschriebenen solchen Dreiecks \(abc\), welches die durch die Puncte \(rs\) gehende Gerade \(M\) zur zugehörigen Polaren hat, so dass seine Seiten und die Tangenten in den Gegenecken sich auf dieser Geraden schneiden. Bleiben die Puncte \(rs\) fest, während der Punct \(d\) den gegebenen Kegelschnitt \(m^{2}\) durchläuft, so entsteht eine Schaar Dreiecke \(abc\), welche sämmtlich die Gerade \(M\) zur Polaren haben und welche alle einem neuen Kegelschnitt \(m_{1}^{2}\) umschrieben sind, der den gegebenen Kegelschnitt in zwei auf der Geraden \(M\) liegenden Puncten berührt. Dabei entspricht also jedem Punct \(d\) ein bestimmtes Dreieck \(abc\) und auch umgekehrt. Aendern aber die Puncte \(r\), \(s\) ihre Lage auf der festen Geraden \(M\) (wobei die Schaar der Dreiecke unverändert bleibt), so entspricht im Allgemeinen jedem Puncte \(d\) ein anderes Dreieck \(abc\) als zuvor; bleibt insbesondere einem Puncte \(d\) dasselbe Dreieck entsprechend, so findet dasselbe für alle statt, und zwar tritt dieser Fall dann ein, wenn das neue Punctenpaar mit dem ersten zu dem Punctsystem gehört, in welchem die Gerade \(M\) von dem Kegelschnittbüschel \(B(D^{2})\) der durch irgend einen Punct \(d\) und die Ecken des ihm zuvor entsprechenden Dreiecks \(abc\) geht, geschnitten wird.

Sind die Puncte \(r\), \(s\) und \(d\) gegeben, so ist das entsprechende Dreieck \(abc\), in dessen Ecken der gegebene Kegelschnitt \(m^{2}\) von den genannten drei Kegelschnitten \(A^{2}\), \(B^{2}\), \(C^{2}\) osculirt wird, wie folgt, zu bestimmen: Durch den Pol \(\mathfrak{m}\) der Geraden \(M(=rs)\) ziehe man die Gerade \(d\mathfrak{m}\), die den gegebenen Kegelschnitt \(m^{2}\) zum zweiten Male in \(\delta\) und die Gerade \(M\) in \(\mathfrak{d}\) schneidet, und nehme auf ihr den Punct \(h\) so an, dass \(\mathfrak{dm}hd\Sic{243}\) vier harmonische Puncte sind (dieser Punct \(h\) liegt allemal in dem oben erwähnten Kegelschnitte \(m_{1}^{2}\)). Ferner suche man auf der Geraden \(M\) dasjenige Paar Puncte \(x\) und \(y\), welche einerseits zu den Puncten \(r\), \(s\) zugeordnet harmonisch (also \(rxsy\) harmonisch) und andererseits zugleich conjugirte Pole in Bezug auf den gegebenen Kegelschnitt sind (so dass die Polare \(X\) von \(x\) durch \(y\), und die Polare \(Y\) von \(y\) durch \(x\) geht), und ziehe sodann die Geraden \(hx\) und \(hy\); so giebt es einen Kegelschnitt \(h^{2}\), welcher diese Geraden in den Puncten \(x\) und \(y\) berührt, zudem durch die Puncte \(\mathfrak{m}\) und \(\delta\) geht, und welcher den gegebenen Kegelschnitt ausser in \(\delta\) in den Ecken des gesuchten Dreiecks \(abc\) schneidet. --- Beachtet man in der Geraden \(M\) alle Paare conjugirter Pole \(x\) und \(y\) in Bezug auf den gegebenen Kegelschnitt \(m^{2}\) und zieht durch jedes Paar aus demselben Puncte \(h\) die Geraden \(hx\) und \(hy\), denen je ein Kegelschnitt \(h^{2}\) entspricht, \NFolio{S2}{702}so entsteht eine Schaar Kegelschnitte \(h^{2}\), welche die Puncte \(\mathfrak{m}\), \(\delta\) gemein haben, und welche den gegebenen Kegelschnitt einzeln in den Ecken der vorgenannten Dreiecke schneiden. U. s. w.

\Head{IX.}
Schliesslich ist zu bemerken, dass auch die vorstehende Betrachtung selbst nur ein specieller Fall einer allgemeinen ist, wobei statt des Kegelschnittes und der Geraden eine Curve dritten Grades mit einem Doppelpuncte zu Grunde gelegt wird.

Einer Curve dritten Grades \(m^{3}\), welche einen Doppelpunct \(d\) hat, sind unendlich viele vollständige Vierseite eingeschrieben, jede beliebige Gerade ist Seite eines solchen Vierseits, aber nur eines einzigen. Wir wollen jedes solche Vierseit durch \(S^{4}\), seine drei Paar Gegenecken durch \(a\) und \(\alpha\), \(b\) und \(\beta\), \(c\) und \(\gamma\) bezeichnen und annehmen, es liegen die drei Ecken \(abc\), \(a\beta\gamma\), \(b\alpha\gamma\), \(c\alpha\beta\) in je einer Seite; alsdann enthält das Vierseit die vier Dreiecke \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\). In den drei Ecken jedes solchen Dreiecks wird die Curve von irgend einem Kegelschnitte berührt; und umgekehrt, jeder der Curve eingeschriebene Kegelschnitt berührt sie in den Ecken eines solchen Dreiecks, und das zugehörige Vierseit \(S^{4}\) ist dadurch bestimmt. Die zwei Tangenten der Curve in einem Paar Gegenecken je eines Vierseits treffen sich in irgend einem dritten Puncte der Curve; umgekehrt gehen durch jeden Punct der Curve nur je zwei Tangenten, welche sie anderwärts berühren, aber die beiden Berührungspuncte sind Gegenecken von unendlichen\Sic{244} vielen Vierseiten \(S^{4}\).

Wählt man in der gegebenen Curve \(m^{3}\) zwei Puncte \(r\), \(s\) beliebig, legt durch sie und beziehlich die Ecken der vier Dreiecke \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ac\), \(\gamma ab\) irgend eines eingeschriebenen Vierseits \(S^{4}\) vier Kegelschnitte, so treffen sich diese allemal in einem Puncte \(\delta\) der gegebenen Curve, und zwar bleibt dieser Punct für alle Vierseite der nämliche; und legt man ferner durch die Puncte \(r\), \(s\) und durch den Doppelpunct \(d\) der Curve und beziehlich durch die drei Paar Gegenecken \(a\) und \(\alpha\), \(b\) und \(\beta\), \(c\) und \(\gamma\) je eines eingeschriebenen Vierseits \(S^{4}\) drei Kegelschnitte \(drsa\alpha\), \(drsb\beta\), \(drsc\gamma\), so schneiden sich diese in irgend einem (nicht in der Curve liegenden) Puncte \(m\), der gleichfalls für alle Vierseite derselbe bleibt, oder legt man durch die drei festen Puncte \(r\), \(s\) und \(d\) und beziehlich durch je zwei solche Puncte der Curve, deren zugehörige Tangenten sich in einem dritten Puncte derselben schneiden, je einen Kegelschnitt, so schneiden sich diese Kegelschnitte insgesammt in einem vierten Puncte \(m\). Die den angenommenen Puncten \(r\) und \(s\) solchergestalt entsprechenden zwei Puncte \(\delta\) und \(m\) liegen allemal mit dem Doppelpunct \(d\) in einer Geraden, welche von der Geraden \(rs\) im vierten harmonischen Puncte \(\mu\) geschnitten wird, nämlich so, dass \NFolio{S2}{703}\(dm\delta\mu\) harmonisch liegen. Legt man aus dem Punct \(r\) die beiden Tangenten, etwa \(r\mathfrak{r}\) und \(r\mathfrak{r}_{1}\), an die Curve, und zieht aus demselben die Strahlen \(rd\) und \(rm\); so sind \(rd\), \(r\mathfrak{r}\), \(rm\), \(r\mathfrak{r}_{1}\) vier harmonische Strahlen; gleicherweise sind die Tangenten \(s\sigma\) und \(s\sigma_{1}\) und die Strahlen \(sd\), \(sm\) aus dem Puncte \(s\) zugeordnet harmonisch. Danach sind also die Strahlen \(rm\) und \(sm\) durch die jedesmaligen drei übrigen zu finden, und durch sie findet man den Punct \(m\); sodann wird durch die drei Puncte \(d\), \(\mu\) und \(m\) auch der Punct \(\delta\) gefunden, als vierter, \(d\) zugeordneter harmonischer Punct; oder \(\delta\) ist der einzige Schnittpunct der Geraden \(dm\) mit der Curve ausser \(d\). Ferner ist der Punct \(\delta\) auch dadurch bestimmt, dass die Curve von einem Kegelschnitte in \(r\), \(s\) und \(\delta\) berührt wird, oder wenn \(t\) der dritte Schnitt der Geraden \(rs\) mit der Curve ist, dass die Tangenten in \(t\) und \(\delta\) die Curve im nämlichen Puncte schneiden. Sind \(\mathfrak{r}\), \(\mathfrak{r}_{1}\) und \(\sigma\), \(\sigma_{1}\) die Berührungspuncte der aus \(r\) und \(s\) an die Curve gelegten Tangenten, so haben die Kegelschnitte \(drs\mathfrak{rr}_{1}\) und \(drs\sigma\sigma_{1}\) den Punct \(m\) zu ihrem vierten Schnittpunct. Hat man auf die eine oder andere Art den zu den gegebenen Puncten \(r\), \(s\) gehörigen Punct \(m\) gefunden, so kann man umgekehrt sagen: Jeder durch die vier Puncte \(d\), \(r\), \(s\), \(m\) gehende Kegelschnitt schneidet die Curve \(m^{3}\) noch in je zwei solchen Puncten, deren zugehörige Tangenten sich in irgend einem dritten Puncte der Curve treffen.

Wird nebst den Puncten \(r\), \(s\) noch ein beliebiger dritter Punct \(t\) in der gegebenen Curve \(m^{3}\) angenommen, so giebt es im Allgemeinen drei reelle Kegelschnitte, welche durch die drei Puncte gehen und die Curve in irgend drei anderen Puncten, etwa \(a\), \(b\), \(c\), beziehlich osculiren, und zwar liegen diese drei Puncte allemal mit \(r\), \(s\), \(t\) zusammen in irgend einem Kegelschnitte. Legt man durch den Doppelpunct \(d\) und durch zwei der drei angenommenen Puncte \(r\), \(s\) und \(t\), etwa durch \(r\) und \(s\), das Paar Kegelschnitte \(A^{2}\) und \(A_{0}^{2}\), wovon der erste durch \(bc\) geht, und der andere die Curve \(m^{3}\) in \(a\) berührt, so berühren sich dieselben im Puncte \(d\); und legt man ebenso durch die drei festen Puncte \(drs\) die zwei Paar Kegelschnitte \(B^{2}\) und \(B_{0}^{2}\), \(C^{2}\) und \(C_{0}^{2}\), wovon \(B^{2}\) und \(C^{2}\) beziehlich durch die Puncte \(a\) und \(c\), \(a\) und \(b\) gehen und \(B_{0}^{2}\), \(C_{0}^{2}\) die Curve beziehlich in \(b\), \(c\) berühren, so berühren sich dieselben gleichfalls im Puncte \(d\). Bleiben die Puncte \(r\), \(s\) fest, während der Punct \(t\) die Curve \(m^{3}\) durchläuft, so ändern sich gleichzeitig die drei Osculationspuncte \(a\), \(b\), \(c\), sowie auch die eben genannten drei Kegelschnitte \(A^{2}\), \(B^{2}\), \(C^{2}\), aber alle diese Kegelschnitte umhüllen insgesammt eine neue Curve dritten Grades \(m_{1}^{3}\), welche mit der gegebenen die Puncte \(r\) und \(s\), sowie den Doppelpunct \(d\) und in diesem die beiden Tangenten gemein hat. Der Berührungspunct jedes dieser umhüllenden Kegelschnitte mit der Curve \(m_{1}^{3}\) ist durch harmonische Eigenschaften bestimmt und zu finden.

\Sp{Anmerkung.} In der bereits citirten Abhandlung im 32. Bande des \NFolio{S2}{704}\Name{Crelle}'schen Journals\Fn{Band II dieser Ausgabe S. 375.} finden sich Andeutungen, wie für ganz beliebige Curven dritten Grades sich die hier angegebenen Sätze gestalten. Hierher gehört auch noch, wie man leicht erkennt, folgender Satz: Sind ein vollständiges Vierseit \(S^{4}\) und irgend zwei Puncte \(r\), \(s\) in einer Ebene beliebig gegeben, so schneiden sich die vier Kegelschnitte \(rs\alpha\beta\gamma\), \(rs\alpha bc\), \(rs\beta ca\), \(rs\gamma ab\) allemal in irgend einem Puncte \(\delta\), und jede durchdie\Sic{245} acht Puncte \(rsabc\alpha\beta\gamma\) gelegte Curve dritten Grades geht gleichfalls durch den Punct \(\delta\). Ein specieller Fall hiervon findet sich in \Name{Gergonne}'s Annalen Bd. 19 (Band I dieser Ausgabe S. 221, \(1^{0}\).): Die den vier Dreiecken \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ac\), \(\gamma ab\) umschriebenen Kreise schneiden sich in einem Puncte \(\delta\).

\Head{X.}
Wenn auch die am Anfange der vorhergehenden Betrachtung stehenden elementaren Sätze durch Polarisiren sich nicht in solche andere umwandeln lassen, bei welchen den dortigen acht Kreisen wiederum Kreise entsprechen, so finden gleichwohl gewisse entgegenstehende Sätze statt, bei denen zwar die Kreise in viel grösserer Anzahl vorkommen, aber aus denen sich rücksichtlich des zu Grunde gelegten Kegelschnittes analoge Folgerungen ziehen lassen, wie dort. Der hier an die Spitze zu stellende Elementarsatz ist folgender:

Sind in einer Ebene drei Paar parallele Gerade, \(A\) und \(\mathfrak{A}\), \(B\) und \(\mathfrak{B}\), \(C\) und \(\mathfrak{C}\) gegeben, wovon jedes Paar, für sich betrachtet, von einem und demselben Puncte \(m\) gleichweit absteht, so berühren alle sechs Geraden irgend einen Kegelschnitt \(m^{2}\), welcher den Punct \(m\) zum Mittelpunct hat. Fasst man zunächst die vier Dreiseite \(ABC\), \(A\mathfrak{BC}\), \(B\mathfrak{CA}\), \(C\mathfrak{AB}\) ins Auge, und bezeichnet jeden der vier Kreise, welche dem ersten eingeschrieben sind, durch \(K^{2}\), ebenso jeden der vier Kreise, welche den übrigen Dreiseiten eingeschrieben sind, durch \(K_{1}^{2}\), \(K_{2}^{2}\), \(K_{3}^{2}\), so hat jeder der vier Kreise \(K^{2}\) mit dem Kegelschnitte \(m^{2}\) ausser \(A\), \(B\), \(C\) noch eine vierte Tangente \(D\) gemein, und sodann berührt diese Tangente allemal zugleich noch je einen der vier Kreise aus jeder der drei übrigen Gruppen \(K_{1}^{2}\), \(K_{2}^{2}\), \(K_{3}^{2}\), so dass also von den vier Gruppen von Kreisen im Ganzen vier mal vier, aus jeder Gruppe je einer, eine gemeinschaftliche Tangente \(D\) haben, welche zugleich auch den Kegelschnitt \(m^{2}\) berührt. Gleicherweise haben die den vier Dreiseiten \(\mathfrak{ABC}\), \(\mathfrak{A}BC\), \(\mathfrak{B}CA\), \(\mathfrak{C}AB\) eingeschriebenen Gruppen von je vier Kreisen, zu vier und vier, je aus jeder Gruppe einer, eine gemeinschaftliche Tangente \(\mathfrak{D}\), die zugleich auch den Kegelschnitt \(m^{2}\) berührt. Jeder der vier Tangenten \(D\) entspricht eine der vier Tangenten \(\mathfrak{D}\) in der Art, dass sie parallel sind, und gleich weit vom Puncte \(m\) abstehen.

Um hierbei diejenigen Kreise anzugeben, welche sich in der Hinsicht entsprechen, dass sie eine Tangente \(D\) (oder \(\mathfrak{D}\)) gemein haben, dienen folgende Merkmale:

\NFolio{S2}{705}Die einem Dreiseit eingeschriebenen vier Kreise unterscheiden sich in einen inneren und drei äussere, und die letzteren unterscheiden sich näher dadurch, dass jeder unter einer bestimmten Seite liegt.

Fixirt man nun irgend zwei der erstgenannten vier Dreiseite, etwa \(ABC\) und \(A\mathfrak{BC}\), welche die Gerade \(A\) gemein haben, so entspricht in jedem derselben der unter der Seite \(A\) liegende Kreis dem inneren Kreis im anderen Dreiseit, und sodann entsprechen sich die übrigen Kreise verwechselt, d. h. dem Kreise unter \(B\) entspricht der Kreis unter \(\mathfrak{C}\), und der unter \(C\) entspricht dem unter \(\mathfrak{B}\). Diese Regel gilt gleicherweise für je zwei zusammengehörige Dreiseite.

Oder: bezeichnet man für einen Augenblick bloss den inneren Kreis im Dreiseit \(ABC\) durch \(K^{2}\), dagegen die unter den Seiten \(A\), \(B\), \(C\) liegenden Kreise beziehlich durch \(A^{2}\), \(B^{2}\), \(C^{2}\), ferner ebenso den inneren Kreis im Dreiseit \(A\mathfrak{BC}\) durch \(K_{1}^{2}\) und die unter den Seiten \(A\), \(\mathfrak{B}\), \(\mathfrak{C}\) liegenden durch \(A_{1}^{2}\), \(\mathfrak{B}_{1}^{2}\), \(\mathfrak{C}_{1}^{2}\), so haben die Kreise \(A^{2}\) und \(K_{1}^{2}\), \(K^{2}\) und \(A_{1}^{2}\), \(B^{2}\) und \(\mathfrak{C}_{1}^{2}\), \(C^{2}\) und \(\mathfrak{B}_{1}^{2}\) je eine neue Tangente \(D\) mit dem Kegelschnitte \(m^{2}\) gemein. Und wenn man weiter auch die Kreise in den beiden Dreiseiten \(B\mathfrak{AC}\) und \(C\mathfrak{AB}\) gleicherweise durch \(K_{2}^{2}\), \(B_{2}^{2}\), \(\mathfrak{C}_{2}^{2}\), \(\mathfrak{A}_{2}^{2}\) und \(K_{3}^{2}\), \(C_{3}^{2}\), \(\mathfrak{A}_{3}^{2}\), \(\mathfrak{B}_{3}^{2}\) bezeichnet, so haben die je vier Kreise \(K^{2}A_{1}^{2}B_{2}^{2}C_{3}^{2}\), \(K_{1}^{2}A^{2}\mathfrak{B}_{3}^{2}\mathfrak{C}_{2}^{2}\), \(K_{2}^{2}\mathfrak{A}_{3}^{2}B^{2}\mathfrak{C}_{1}^{2}\), \(K_{3}^{2}\mathfrak{A}_{2}^{2}\mathfrak{B}_{1}^{2}C^{2}\) mit dem Kegelschnitt \(m^{2}\) eine Tangente \(D\) gemein.

Dabei haben je zwei sich entsprechende Kreise irgend eine der sechs gegebenen Geraden \(ABC\mathfrak{ABC}\) zur gemeinschaftlichen Tangente, und alsdann ist \(D\) allemal die derselben conjugirte gemeinschaftliche Tangente der Kreise, d. h. sie sind entweder die beiden äusseren oder die beiden inneren gemeinschaftlichen Tangenten der letzteren. Daher kann man im Einzelnen auch sagen:

Haben zwei Dreiseite \(ABC\) und \(A\mathfrak{BC}\) die Gerade \(A\) gemein und sind ihre übrigen Seiten beziehlich parallel, also die Dreiseite ähnlich, und legt man an jedes der vier Kreispaare \(K^{2}\) und \(A_{1}^{2}\), \(A^{2}\) und \(K_{1}^{2}\), \(B^{2}\) und \(\mathfrak{C}_{1}^{2}\), \(C^{2}\) und \(\mathfrak{B}_{1}^{2}\), wovon jedes \(A\) zur gemeinschaftlichen Tangente hat, die dieser Tangente conjugirte gemeinschaftliche Tangente \(D\), was vier verschiedene Gerade \(D\) giebt, so berühren diese vier Gerade und die Seiten beider Dreiseite zusammen irgend einen Kegelschnitt \(m^{2}\), dessen Mittelpunct \(m\) in derjenigen Geraden liegt, welche die Gegenecken der Seite \(A\) in beiden Dreiseiten verbindet.

\Head{XI.}
Die Folgerungen aus diesem Satze sind noch zahlreicher als diejenigen aus dem Satze in I., es mögen aber von denselben nur wenige hier Platz finden.

Sieht man den Kegelschnitt \(m^{2}\) als gegeben an, bezeichnet die Berührungspuncte \NFolio{S2}{706}der sechs Tangenten \(A\mathfrak{A}B\mathfrak{B}C\mathfrak{C}\) durch \(a\alpha b\beta c\gamma\) und fasst etwa die beiden Dreiseite \(ABC\) und \(B\mathfrak{AC}\) ins Auge, deren Ecken beziehlich \(a_{1}b_{1}c_{1}\) und \(b_{2}\alpha_{1}\gamma_{1}\) heissen sollen, so sind zunächst folgende zwei Grenzfälle zu betrachten:

1) Bleiben die Tangenten \(A\), \(B\) fest, also auch die ihnen parallelen \(\mathfrak{A}\), \(\mathfrak{B}\), während die Tangente \(C\) sich \(A\) nähert, bis sie auf dieselbe fällt, und gleichzeitig auch \(\mathfrak{C}\) auf \(\mathfrak{A}\), so reduciren sich die Kreise \(K^{2}\), \(B^{2}\) beide auf die Ecke \(c_{1}\), ebenso \(K_{2}^{2}\), \(B_{2}^{2}\) auf die Ecke \(\gamma_{1}\), und die Kreise \(A^{2}\), \(C^{2}\) berühren beide die Tangente \(A\) nebst dem Kegelschnitte \(m^{2}\) im Puncte \(a\), und ebenso berühren die Kreise \(\mathfrak{A}_{2}^{2}\), \(\mathfrak{C}_{2}^{2}\) die Tangente \(\mathfrak{A}\) und den Kegelschnitt im Puncte \(\alpha\). In diesem Falle sind aber die auf einander liegenden Seiten \(A\) und \(C\), \(\mathfrak{A}\) und \(\mathfrak{C}\) nicht mehr zu unterscheiden, also auch nicht die unter ihnen liegenden Kreise \(A^{2}\) und \(C^{2}\), \(\mathfrak{A}_{2}^{2}\) und \(\mathfrak{C}_{2}^{2}\); indessen sind die letzteren dadurch zu erkennen, dass jenachdem die beiden Berührungspuncte \(a\), \(\alpha\) auf gleichen oder auf entgegengesetzten Seiten der Tangente \(B\) liegen, dann auch die sich entsprechenden Kreise \(A^{2}\) und \(\mathfrak{C}_{2}^{2}\), \(C^{2}\) und \(\mathfrak{A}_{2}^{2}\) beziehlich auf gleicher oder auf entgegengesetzter Seite in Rücksicht der parallelen Tangenten \(A\), \(\mathfrak{A}\) liegen; und zwar findet das Eine oder das Andere statt, jenachdem der Kegelschnitt Ellipse oder Hyperbel ist.

2) Bleiben dagegen die Tangenten \(A\), \(C\) fest, also auch \(\mathfrak{A}\), \(\mathfrak{C}\), während die Tangente \(B\) sich der \(A\) nähert, bis sie mit ihr zusammenfällt, so reducirt sich jeder der Kreise \(K^{2}\), \(C^{2}\) auf die Ecke \(b_{1}\), und die Kreise \(A^{2}\), \(B^{2}\) berühren beide die Tangente \(A\) und den Kegelschnitt im Puncte \(a\); zugleich werden andererseits die Kreise \(\mathfrak{B}_{2}^{2}\Sic{246}\), \(\mathfrak{A}_{2}^{2}\) unendlich gross, und die Kreise \(K_{2}^{2}\), \(\mathfrak{C}_{2}^{2}\) einander gleich. Auch in diesem Falle sind weder die Kreise \(A^{2}\) und \(B^{2}\) noch \(K_{2}^{2}\) und \(\mathfrak{C}_{2}^{2}\) zu unterscheiden, indessen sind die sich entsprechenden Kreise \(B^{2}\) und \(K_{2}^{2}\), \(A^{2}\) und \(\mathfrak{C}_{2}^{2}\) dadurch bestimmt, dass sie in Bezug auf die sich kreuzenden Geraden \(A\) und \(C\), \(\mathfrak{A}\) und \(\mathfrak{C}\) entweder in einander entsprechenden oder nicht entsprechenden Winkeln (\(AC\)) und (\(\mathfrak{AC}\)), oder wofern die Winkel nicht gerade Rechte sind, in gleichen oder ungleichen Winkeln liegen, jenachdem der Berührungspunct \(a\) rücksichtlich des Parallelogramms \(AC\mathfrak{AC}\) beziehlich in der eigentlichen Seite \(A\) oder in ihrer Verlängerung liegt, oder jenachdem der Kegelschnitt \(m^{2}\) Ellipse oder Hyperbel ist.

Also auch umgekehrt:

\(1^{\mathrm{a}}\)) Legt man an einen gegebenen Kegelschnitt \(m^{2}\) irgend zwei parallele Tangenten \(A\), \(\mathfrak{A}\), sowie eine beliebige dritte Tangente \(B\), berühren ihn die ersteren in den Puncten \(a\) und \(\alpha\), und beschreibt man diejenigen vier Kreise, \(A^{2}\) und \(C^{2}\), \(\mathfrak{A}_{2}^{2}\) und \(\mathfrak{C}_{2}^{2}\), wovon die zwei ersten die \(A\) im Puncte \(a\), die zwei anderen die \(\mathfrak{A}\) im Puncte \(\alpha\), und zudem alle vier die \(B\) berühren, so hat bei gehöriger Annahme jedes der beiden Kreispaare \(A^{2}\) und \(\mathfrak{C}_{2}^{2}\), \(C^{2}\) und \(\mathfrak{A}_{2}^{2}\) mit dem \NFolio{S2}{707}Kegelschnitte eine neue Tangente \(D\) gemein, wofern jedes Paar, in Rücksicht der parallelen Tangenten \(A\) und \(\mathfrak{A}\) entweder gleichliegend oder ungleichliegend ist, jenachdem die Puncte \(a\) und \(\alpha\) beziehlich auf gleichen oder auf verschiedenen Seiten der Tangente \(B\) liegen. --- Oder: Sind zwei parallele Gerade \(A\) und \(\mathfrak{A}\), in jeder irgend ein Punct \(a\) und \(\alpha\), sowie eine sie schneidende beliebige dritte Gerade \(B\) gegeben, und beschreibt man diejenigen vier Kreise, von denen zwei die \(A\) im Puncte \(a\), die zwei anderen die \(\mathfrak{A}\) im Puncte \(\alpha\) und zudem alle vier die Gerade \(B\) berühren, und legt sodann, jenachdem die Puncte \(a\), \(\alpha\) auf gleicher oder auf verschiedenen Seiten von \(B\) liegen, beziehlich an je zwei auf gleicher oder auf ungleichen Seiten der Parallelen \(A\), \(\mathfrak{A}\) liegende, nicht zusammengehörige Kreise die der \(B\) conjugirte gemeinschaftliche Tangente \(D\), was zwei \(D\) giebt, so giebt es allemal irgend einen Kegelschnitt \(m^{2}\), welcher \(A\) und \(\mathfrak{A}\) in den gegebenen Puncten \(a\) und \(\alpha\), und nebstdem auch \(B\) sowie die beiden \(D\) berührt. --- Oder: Legt man an zwei gegebene Kreise (etwa \(A^{2}\), \(\mathfrak{C}_{2}^{2}\)) ein Paar conjugirte gemeinschaftliche Tangenten \(B\) und \(D\), sowie irgend ein Paar parallele Tangenten \(A\) und \(\mathfrak{A}\), an jeden eine, die sie in den Puncten \(a\) und \(\alpha\) berühren, so giebt es jedesmal einen Kegelschnitt, welcher die Kreise in diesen Puncten \(a\), \(\alpha\) und nebstdem auch die beiden gemeinschaftlichen Tangenten berührt.

\(2^{a}\)) Ist einem gegebenen Kegelschnitte irgend ein Parallelogramm \(AC\mathfrak{AC}\) umschrieben, ist \(a\) der Berührungspunct der Seite \(A\), und beschreibt man diejenigen zwei Kreise \(A^{2}\) und \(B^{2}\), welche \(A\) im Puncte \(a\) und zudem auch \(C\) berühren, sowie ferner diejenigen zwei Kreise \(K_{2}^{2}\) und \(\mathfrak{C}_{2}^{2}\), welche die drei Seiten \(A\mathfrak{AC}\) berühren, so hat jedes der beiden Kreispaare \(A^{2}\) und \(\mathfrak{C}_{2}^{2}\), \(B^{2}\) und \(K_{2}^{2}\) mit dem Kegelschnitte eine neue Tangente \(D\) gemein, wofern nämlich diese Paare rücksichtlich der sich kreuzenden Geraden \(A\) und \(C\), \(\mathfrak{A}\) und \(\mathfrak{C}\) in einander entsprechenden oder nicht entsprechenden Winkeln liegen, d. h. jenachdem der Kegelschnitt beziehlich Ellipse oder Hyperbel ist. --- Auch dieser Satz kann noch auf zwei Arten umgekehrt werden, wie der vorige.

\Head{XII.}
Lässt man nun weiter im ersten Falle (1) oder \(1^{a}\))) die Tangente \(B\) der festen Tangente \(A\) sich nähern, bis sie mit ihr zusammenfällt, so reducirt sich auch noch einer der Kreise \(A^{2}\) oder \(C^{2}\), etwa \(C^{2}\) auf den Punct \(a\), wogegen der andere \(A^{2}\) den Kegelschnitt in diesem Puncte osculirt; zugleich wird der dem Kreise \(C^{2}\) entsprechende Kreis \(\mathfrak{A}^{2}\) unendlich gross, nämlich er zerfällt in die Geraden \(\mathfrak{A}\) und \(G_{\infty}\), während der Kreis \(\mathfrak{C}^{2}\) immerhin, wie zuvor, die Tangente \(\mathfrak{A}\) sammt dem Kegelschnitt im Puncte \(\alpha\) berührt; dabei behalten die Kreise \(A^{2}\) und \(\mathfrak{C}^{2}\) mit dem Kegelschnitte \NFolio{S2}{708}die vorgenannte Tangente \(D\) gemein. Daraus ergiebt sich also ein dem obigen analoges Verfahren, den Krümmungskreis des Kegelschnittes in irgend einem gegebenen Puncte \(a\) desselben zu finden. Nämlich: man lege im gegebenen Punct \(a\) und im anderen Endpunct \(\alpha\) des durch ihn gehenden Durchmessers Tangenten \(A\), \(\mathfrak{A}\) an den Kegelschnitt, beschreibe hierauf den Kreis, welcher die Tangente \(\mathfrak{A}\) im Puncte \(\alpha\) und zugleich auch die Tangente \(A\) berührt, so hat derselbe noch irgend eine vierte Tangente \(D\) mit dem Kegelschnitte gemein, und beschreibe sodann denjenigen Kreis, welcher die Tangente \(D\) und nebstdem die Gerade \(A\) im Puncte \(a\) berührt, so osculirt er hier den Kegelschnitt und ist der verlangte Krümmungskreis.

Und umgekehrt: Sind \(A\) und \(D\) zwei conjugirte gemeinschaftliche Tangenten zweier gegebenen Kreise \(A^{2}\) und \(\mathfrak{A}^{2}\), berührt \(A\) den ersten Kreis in \(a\), und legt man an den zweiten Kreis die mit \(A\) parallele Tangente, welche ihn in \(\alpha\) berührt, und beschreibt sodann den Kegelschnitt, welcher die Kreise in den genannten Puncten \(a\), \(\alpha\) und zudem auch noch die Gerade \(D\) berührt, so osculirt derselbe den Kreis \(A^{2}\) im Puncte \(a\). Der Kegelschnitt ist Ellipse oder Hyperbel, jenachdem \(A\) und \(D\) äussere oder innere gemeinschaftliche Tangenten der Kreise sind.

\Head{\HeadMark{II46-h6093}{XIII}XIII.}
Einem beliebigen Kegelschnitte können insbesondere solche Dreiecke umschrieben sein, deren Seiten von ihm und von drei dem Dreieck eingeschriebenen Kreisen in den nämlichen Puncten berührt werden. Und ist umgekehrt ein beliebiges Dreiseit gegeben, so giebt es vier ihm eingeschriebene Kegelschnitte, welche seine Seiten mit je drei der ihm eingeschriebenen vier Kreise in den gleichen Puncten berühren. Behalten wir die vorige Bezeichnung der vier Kreise, die einem beliebigen Dreiseit \(ABC\) eingeschrieben sind, in gleichem Sinne rücksichtlich ihrer Lage bei und nehmen an,
\[\begin{array}{rclcccl} & & \text{es werden die Seiten} & A & B & C & \\ \text{vom Kreise} & K^{2} & \text{in den Puncten} & k & k_{1} & k_{2}, & \\ \text{- -} & A^{2} & \text{- - -} & a & a_{1} & a_{2}, & \\ \text{- -} & B^{2} & \text{- - -} & b & b_{1} & b_{2}, & \\ \text{- -} & C^{2} & \text{- - -} & c & c_{1} & c_{2} & \text{berührt,} \\ \text{so berührt sie ein Kegelschnitt} & E^{2} & \text{in den Puncten} & a & b_{1} & c_{2}, & \\ \text{- -} & H^{2} & \text{- - -} & k & c_{1} & b_{2}, & \\ \text{- -} & H_{1}^{2} & \text{- - -} & c & k_{1} & a_{2}, & \\ \text{- -} & H_{2}^{2} & \text{- - -} & b & a_{1} & k_{2}, & \end{array}\]
und zwar ist von diesen vier Kegelschnitten, wie schon durch ihre Bezeichnung angedeutet, der erste Ellipse und die drei anderen sind Hyperbeln. \NFolio{S2}{709}Die Ellipse liegt innerhalb des Dreiseits; von jeder Hyperbel liegt ein Zweig in einem Scheitelwinkel des Dreiseits und berührt dessen Schenkel, also die Verlängerungen der betreffenden beiden Seiten, der andere Zweig liegt unter der jedesmaligen dritten Seite und berührt sie. Um die je drei Puncte, in welchen die Seiten von einem der vier Kegelschnitte berührt werden, leicht und sicher zu erkennen, dient folgendes Merkmal:

Die vier Puncte, in welchen jede Seite berührt wird, liegen paarweise gleich weit von ihrer Mitte ab. Sind \(\alpha\), \(\beta\), \(\gamma\) die Mitten der Seiten \(A\), \(B\), \(C\), so ist
\[\begin{gathered} \alpha k = \alpha a \text{ und } \alpha b = \alpha c; \quad \beta k_{1} = \beta b_{1} \text{ und } \beta a_{1} = \beta c_{1}; \\ \gamma k_{2} = \gamma c_{2} \text{ und } \gamma a_{2} = \gamma b_{2}. \end{gathered}\]

Geht man nun von den drei Berührungspuncten eines der Kreise aus, und nimmt diejenigen Puncte, welche mit ihnen gleich weit von den Mitten abstehen, so hat man die drei Berührungspuncte eines der vier Kegelschnitte, so dass also in dieser Hinsicht jedem Kreis ein bestimmter Kegelschnitt entspricht, und zwar entsprechen sich
\[K^{2} \text{ und } E^{2}, \quad A^{2} \text{ und } H^{2}, \quad B^{2} \text{ und } H_{1}^{2}, \quad C^{2} \text{ und } H_{2}^{2}.\]

Aus dieser gegenseitigen Lage der Berührungspuncte, verbunden mit dem Umstande, dass die in den Mitten \(\alpha\), \(\beta\), \(\gamma\) auf die Seiten errichteten Lothe sich im Mittelpunct \(N\) des dem Dreiseite umschriebenen Kreises \(N^{2}\) treffen, folgt zugleich, dass auch die Normalen jedes Kegelschnittes in dessen drei Berührungspuncten sich in einem Puncte treffen müssen, welcher allemal mit dem Mittelpuncte des entsprechenden Kreises und mit dem Puncte \(N\) in einer Geraden liegt, und zwar jene beiden gleich weit von diesem abstehend. Werden die Mittelpuncte der Kreise \(K^{2}\), \(A^{2}\), \(B^{2}\), \(C^{2}\) durch \(K_{0}\), \(A_{0}\), \(B_{0}\), \(C_{0}\) und die Treffpuncte der je drei Normalen der Kegelschnitte \(E^{2}\), \(H^{2}\), \(H_{1}^{2}\), \(H_{2}^{2}\) durch \(\mathfrak{K}_{0}\), \(\mathfrak{A}_{0}\), \(\mathfrak{B}_{0}\), \(\mathfrak{C}_{0}\) bezeichnet, so gehen also die vier Geraden \(K_{0}\mathfrak{K}_{0}\), \(A_{0}\mathfrak{A}_{0}\), \(B_{0}\mathfrak{B}_{0}\), \(C_{0}\mathfrak{C}_{0}\) durch den Punct \(N\), und jede wird durch ihn gehälftet. Somit sind die Vierecke \(K_{0}A_{0}B_{0}C_{0}\) und \(\mathfrak{K}_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\) gleich und haben \(N\) zum Symmetralpunct. Da jede der 12 Normalen zugleich auch zu je einem Kreise normal ist, so gehen sie zu drei durch die Mittelpuncte der Kreise, oder mit einem Worte: die Normalen fallen auf die 12 Geraden, welche die einander nicht entsprechenden Ecken der Vierecke paarweise verbinden. Diese 12 Geraden sind alle gleich lang, daher ist jede Ecke des einen Vierecks der Mittelpunct des Kreises, welcher durch die drei ihr nicht entsprechenden Ecken des anderen Vierecks geht, und die auf diese Weise bestimmten 8 Kreise sind gleich, und zwar ist ihr Radius dem Durchmesser des Kreises \(N^{2}\) gleich.

Man bezeichne die Ecken des gegebenen Dreiseits \(ABC\) durch \(\mathfrak{abc}\), \NFolio{S2}{710}nämlich so, dass die gleichnamigen Seiten und Ecken einander gegenüberliegen. Die drei Paar Strahlen, welche die inneren und äusseren Winkel des Dreiecks hälften, und wovon jedes Paar sich rechtwinklig schneidet, sind die drei Paar Gegenseiten des vollständigen Vierecks \(A_{0}B_{0}C_{0}K_{0}\), dessen Ecken die Mittelpuncte der vier dem Dreieck eingeschriebenen Kreise sind. Die Strahlen bilden zu drei und drei vier Dreiecke \(A_{0}B_{0}C_{0}\), \(A_{0}B_{0}K_{0}\), \(C_{0}A_{0}K_{0}\), \(B_{0}C_{0}K_{0}\), die alle dem Dreieck \(\mathfrak{abc}\) umschrieben sind, und wovon jedes die Ecken des letzteren zu Fusspuncten seiner Höhen, sowie die jedesmalige vierte Ecke des Vierecks, beziehlich \(K_{0}\), \(C_{0}\), \(B_{0}\), \(A_{0}\) zum Höhenschnitt hat. Jedem der vier Dreiecke kann demnach ein Kegelschnitt eingeschrieben werden, welcher seine Seiten in den Puncten \(\mathfrak{abc}\) berührt, und dessen Normalen in diesen Puncten auf die Höhen des jedesmaligen Dreiecks fallen. Wir wollen diese Kegelschnitte, die zugleich alle dem Dreieck \(\mathfrak{abc}\) umschrieben sind, beziehlich mit \(\mathfrak{E}^{2}\), \(\mathfrak{H}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}_{2}^{2}\)\Sic{247} bezeichnen; sie sind der Bezeichnung gemäss eine Ellipse und drei Hyperbeln und entsprechen nach der Reihe den obigen Kegelschnitten \(E^{2}\), \(H^{2}\), \(H_{1}^{2}\), \(H_{2}^{2}\) zunächst in der Hinsicht, dass die beiderseitigen Treffpuncte der je drei Normalen einander entsprechende Ecken der sich gleichen Vierecke \(K_{0}A_{0}B_{0}C_{0}\) und \(K_{0}\Sic{248}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{E}_{0}\Sic{249}\) sind; so z. B. treffen sich die Normalen von \(\mathfrak{E}^{2}\) in \(K_{0}\) und die von \(E^{2}\) in \(\mathfrak{K}_{0}\).

\Head{XIV.}
Aus allen diesen Angaben folgt: das Dreieck \(\mathfrak{abc}\) (\(=\) Dreiseit \(ABC\)) hat in Bezug auf die ihm eingeschriebene Ellipse \(E^{2}\) die Eigenschaft, dass die Normale der Ellipse im Berührungspuncte jeder Seite mit den beiden Strahlen, welche die der Seite anliegenden Aussenwinkel des Dreiecks hälften, in einem Puncte zusammentrifft (resp. in \(A_{0}\), \(B_{0}\), \(C_{0}\)), so dass also das Dreieck zufolge eines früher publicirten Satzes unter allen der Ellipse umschriebenen Dreiecken zu denen gehört, deren Umfang ein Minimum ist. Und in Bezug auf die ihm umschriebene Ellipse \(\mathfrak{E}^{2}\) hat das Dreieck die Eigenschaft, dass die Normalen derselben in seinen Ecken seine Winkel hälften, so dass es daher unter allen dieser Ellipse eingeschriebenen Dreiecken zu denjenigen gehört, deren Umfang ein Maximum ist. Aus ähnlichen Gründen folgt, dass das Dreieck \(\mathfrak{abc}\) unter allen der Hyperbel umschriebenen Dreiecken zu denjenigen gehört, bei welchen die Differenz der Summe zweier Seiten \(B+C\) und der dritten Seite \(A\) ein Maximum ist, und dass dasselbe unter allen der Hyperbel \(\mathfrak{H}^{2}\) eingeschriebenen Dreiecken zu denen gehört, bei denen dieselbe Differenz ein Minimum ist. Gleiche Beziehung hat das Dreieck sowohl zu den Hyperbeln \(H_{1}^{2}\) und \(\mathfrak{H}_{1}^{2}\), sowie zu den Hyperbeln \(H_{2}^{2}\) und \(\mathfrak{H}_{2}^{2}\), bei denen beziehlich die Differenzen \(A+C-B\) und \(A+B-C\) in Betracht kommen. Nämlich die Differenz wird so bestimmt: Jede der drei eingeschriebenen Hyperbeln \(H^{2}\), \(H_{1}^{2}\), \NFolio{S2}{711}\(H_{2}^{2}\) berührt je zwei der Seiten des Dreiecks in ihren Verlängerungen und die dritte zwischen ihren Endpuncten, die Summe jener weniger dieser ist die zu beachtende Differenz. Und bei jeder der drei umschriebenen Hyperbeln \(\mathfrak{H}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}_{2}^{2}\) geht der eine Zweig durch zwei Ecken des Dreiecks, und der andere Zweig durch die dritte Ecke; die zwischen jenen zwei Ecken liegende Seite, von der Summe der beiden anderen Seiten abgezogen, giebt die fragliche Differenz.

Wenn nun aber das Dreieck \(\mathfrak{abc}\), als der Ellipse \(E^{2}\) umschrieben, kleinsten Umfang, als der Ellipse \(\mathfrak{E}^{2}\) eingeschrieben, grössten Umfang hat, so müssen die Ellipsen nothwendig confocal sein, und es giebt eine Schaar Dreiecke, die ihnen gleicherweise beziehlich um- und eingeschrieben sind, und welche mit dem gegebenen Dreieck gleichen Umfang haben, der rücksichtlich der ersten Ellipse ein Minimum, rücksichtlich der zweiten hingegen ein Maximum ist. Aus gleichen Gründen muss jedes der drei Paar Hyperbeln \(H^{2}\) und \(\mathfrak{H}^{2}\), \(H_{1}^{2}\) und \(\mathfrak{H}_{1}^{2}\), \(H_{2}^{2}\) und \(\mathfrak{H}_{2}^{2}\) confocal sein, und es giebt rücksichtlich jedes Paares eine Schaar Dreiecke, die ihnen in gleicher Art wie das gegebene um- und eingeschrieben sind, und deren Seiten, in entsprechender Ordnung verbunden, dieselbe Differenz geben, wie die Seiten des gegebenen Dreiecks, und wo diese Differenz in Betracht der ersten Hyperbel ein Maximum, dagegen in Betracht der zweiten ein Minimum ist.

\Sp{Anmerkung.} Man vergleiche die Abhandlung: Elementare Lösung einer geometrischen Aufgabe, und über einige damit in Beziehung stehende Eigenschaften der Kegelschnitte. (Monatsbericht der Berliner Akademie vom April 1847, \Name{Crelle}'s Journal Band 37, Band II. d. Ausg. S. 389.)

\Head{XV.}
Die wesentlichsten Resultate, welche aus dieser Betrachtung hervorgehen, sind in etwas veränderter Ordnung folgende:

1) Ist ein beliebiges Dreieck \(\mathfrak{abc}\) oder Dreiseit \(ABC\) gegeben, so gieb\Sic{250} es allemal vier Paare confocaler Kegelschnitte, wovon der eine dem Dreieck eingeschrieben und der andere umschrieben ist; das eine Paar besteht aus Ellipsen, \(E^{2}\) und \(\mathfrak{E}^{2}\), die drei anderen Paare aus Hyperbeln, \(H^{2}\) und \(\mathfrak{H}^{2}\), \(H_{1}^{2}\) und \(\mathfrak{H}_{1}^{2}\), \(H_{2}^{2}\) und \(\mathfrak{H}_{2}^{2}\). Rücksichtlich jedes Paares giebt es eine Schaar Dreiecke, zu denen das gegebene jedesmal mitgehört, welche demselben zugleich um- und eingeschrieben sind; bei dem Paar Ellipsen haben alle Dreiecke gleichen Umfang, und zwar ist derselbe in Bezug auf die eingeschriebene Ellipse \(E^{2}\) ein Minimum und in Bezug auf die umschriebene \(\mathfrak{E}^{2}\) ein Maximum, bei jedem Paar Hyperbeln haben alle Dreiecke gleiche Differenz zwischen der Summe zweier Seiten und der dritten Seite, und zwar ist diese Differenz in Betracht der eingeschriebenen Hyperbel ein Maximum und in Betracht der umschriebenen ein Minimum.

\NFolio{S2}{712}2) Die vier eingeschriebenen Kegelschnitte \(E^{2}\), \(H^{2}\), \(H_{1}^{2}\), \(H_{2}^{2}\) berühren die Seiten des Dreiecks \(\mathfrak{abc}\) mit den ihm eingeschriebenen vier Kreisen \(K^{2}\), \(A^{2}\), \(B^{2}\), \(C^{2}\) in den gleichen zwölf Puncten. Die drei Normalen jedes der vier Kegelschnitte in seinen drei Berührungspuncten treffen sich in einem Puncte, beziehlich in \(\mathfrak{K}_{0}\), \(\mathfrak{A}_{0}\), \(\mathfrak{B}_{0}\), \(\mathfrak{C}_{0}\); alle zwölf Normalen, anders combinirt, treffen sich auch zu drei und drei in den Mittelpuncten \(K_{0}\), \(A_{0}\), \(B_{0}\), \(C_{0}\) der vier Kreise und zwischen den beiderseitigen Treffpuncten sind alle zwölf Normalen gleich lang; daher ist jeder der letzteren vier Puncte der Mittelpunct eines neuen Kreises, welcher durch je drei der ersteren vier Puncte geht, sowie jeder von diesen Mittelpunct eines Kreises ist, welcher durch je drei von jenen geht, und diese acht Kreise sind gleich. Zudem sind auch die Vierecke \(K_{0}A_{0}B_{0}C_{0}\) und \(\mathfrak{K}_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\) gleich und haben den Mittelpunct \(N\) des dem gegebenen Dreiecke umschriebenen Kreises \(N^{2}\) zum Symmetralpuncte, so dass die ihre entsprechenden Ecken verbindenden vier Geraden \(K_{0}\mathfrak{K}_{0}\), \(A_{0}\mathfrak{A}_{0}\), \(B_{0}\mathfrak{B}_{0}\), \(C_{0}\mathfrak{C}_{0}\) durch diesen Punct \(N\) gehen und durch ihn gehälftet werden; die drei Paar Gegenseiten jedes der beiden Vierecke schneiden einander rechtwinklig, die des ersten schneiden sich in den Ecken des gegebenen Dreiecks \(\mathfrak{abc}\), die des anderen in den Ecken eines gleichen Dreiecks \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\), das mit jenem in Bezug auf den Punct \(N\) symmetrisch liegt; ferner schneidet jede der sechs Seiten des einen Vierecks je eine Seite des anderen rechtwinklig, und der Schnittpunct \(\mathfrak{d}\) und die sechs Ecken der beiden Dreiecke \(\mathfrak{abc}\) und \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) liegen zusammen im Kreise \(N^{2}\), dessen Durchmesser dem Radius der genannten acht gleichen Kreise gleich ist.

3) Die vier umschriebenen Kegelschnitte \(\mathfrak{E}^{2}\), \(\mathfrak{H}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}_{2}^{2}\) haben in den Ecken des Dreiecks \(\mathfrak{abc}\) die drei Paar Strahlen, welche die Winkel derselben hälften, zu Tangenten und Normalen, so dass jede zwei Kegelschnitte sich in je einer Ecke berühren und in den beiden anderen Ecken rechtwinklig schneiden. Die drei Normalen jedes der vier Kegelschnitte treffen sich in einem Puncte, beziehlich in den Mittelpuncten \(K_{0}\), \(A_{0}\), \(B_{0}\), \(C_{0}\) der dem Dreieck eingeschriebenen vier Kreise; oder die drei Normalen eines jeden treffen sich in einem dieser vier Puncte, und jede Normale trifft mit den Tangenten in den beiden anderen Ecken in je einem der drei übrigen Puncte zusammen.

4) Werden für jedes der vier Paare confocaler Kegelschnitte in 1) die Halbaxen des dem Dreieck eingeschriebenen Kegelschnitts mit \(\alpha\), \(\beta\), die des umschriebenen mit \(a\), \(b\) und die Excentricität mit \(e\) bezeichnet, so hat man für die Ellipsen \(E^{2}\) und \(\mathfrak{E}^{2}\) folgende zwei Gleichungen:
\[a^{2}-b^{2} = \alpha^{2}-\beta^{2} = e^{2} \text{ und } \frac{\alpha}{a}+\frac{\beta}{b} = 1,\]
durch welche jede der beiden Ellipsen bestimmt wird, wenn die andere gegeben ist. Für den constanten Umfang \(u\) der Schaar Dreiecke, welche \NFolio{S2}{713}zu den Ellipsen gehören, findet man
\[u = 2\frac{b+\beta}{a-\alpha}\sqrt{a^{2}-\alpha^{2}} = 2\frac{a+\alpha}{b-\beta}\sqrt{b^{2}-\beta^{2}}.\]
Unter diesen Dreiecken hat dasjenige den grössten Inhalt, welches eine Ecke im Scheitel der grossen Axe der Ellipse \(\mathfrak{E}^{2}\) hat, hingegen dasjenige den kleinsten Inhalt, von welchem eine Ecke im Scheitel der kleinen Axe liegt, und zwar ist das
\[\text{Maximum } = \frac{b}{a}(a+\alpha)\sqrt{a^{2}-\alpha^{2}} = \frac{a+\alpha}{a-\alpha}\beta\sqrt{a^{2}-\alpha^{2}}\]
und das
\[\text{Minimum } = \frac{a}{b}(b+\beta)\sqrt{b^{2}-\beta^{2}} = \frac{b+\beta}{b-\beta}\alpha\sqrt{b^{2}-\beta^{2}}.\]
Für jedes der drei Paare confocaler Hyperbeln hat man die zwei Gleichungen
\[a^{2}+b^{2} = \alpha^{2}+\beta^{2} = e^{2} \text{ und } \frac{\alpha}{a}-\frac{\beta}{b} = 1,\]
und für die constante Differenz \(d\) rücksichtlich der Seiten der zugehörigen Schaar Dreiecke hat man
\[d = 2\frac{b-\beta}{\alpha-a}\sqrt{\alpha^{2}-a^{2}} = 2\frac{\alpha+a}{\beta+b}\sqrt{b^{2}-\beta^{2}}.\]

5) Von den beiden gleichen Vierecken \(K_{0}A_{0}B_{0}C_{0}\) und \(\mathfrak{K}_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\) (in 2)) soll noch eine Eigenschaft erwähnt werden:

Je zwei sich entsprechende Ecken beider Vierecke sind die Brennpuncte eines Kegelschnittes, der den beiden Dreiecken eingeschrieben ist, welche durch die beiderseitigen übrigen drei Ecken der Vierecke bestimmt werden; die Hauptaxe des Kegelschnittes ist allemal ein Durchmesser des Kreises \(N^{2}\), so dass alle vier Kegelschnitte mit diesem Kreise concentrisch sind, und jeder von ihm in den Scheiteln seiner Hauptaxe berührt wird. Nämlich die Ecken \(K_{0}\) und \(\mathfrak{K}_{0}\) sind die Brennpuncte einer Ellipse, welche den Dreiecken \(A_{0}B_{0}C_{0}\) und \(\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\) eingeschrieben ist, dagegen sind die Eckenpaare \(A_{0}\) und \(\mathfrak{A}_{0}\), \(B_{0}\) und \(\mathfrak{B}_{0}\), \(C_{0}\) und \(\mathfrak{C}_{0}\) die Brennpuncte dreier Hyperbeln, welche resp. den betreffenden je zwei Dreiecken eingeschrieben sind.

Lässt man eine Ecke des anfänglich gegebenen Dreiecks \(\mathfrak{abc}\), etwa \(\mathfrak{a}\) sich in's Unendliche entfernen, während die Seite \(A\) und ihre Endpuncte \(\mathfrak{b}\) und \(\mathfrak{c}\) fest bleiben, so werden die Seiten \(B\) und \(C\) parallel, und von den eingeschriebenen vier Kreisen bleiben nur zwei, \(K^{2}\) und \(A^{2}\), und ebenso von den vier Paaren confocaler Kegelschnitte nur zwei Paar, nämlich \(E^{2}\) und \(\mathfrak{E}^{2}\), \(H^{2}\) und \(\mathfrak{H}^{2}\) übrig, und zwar sind beide Paare in Parabeln übergegangen. Und noch mehr: die eingeschriebenen Parabeln \(E^{2}\), \(H^{2}\) haben sich auf ihre Axen reducirt; die beiden umschriebenen Parabeln \(\mathfrak{E}^{2}\), \(\mathfrak{H}^{2}\) schneiden sich in den Ecken \(\mathfrak{b}\) und \(\mathfrak{c}\) rechtwinklig, sie sind gleich, ihre \NFolio{S2}{714}Axen sind parallel, und zwar den Seiten \(B\) und \(C\) parallel, aber sie liegen verkehrt, erstrecken sich nach entgegengesetzten Seiten hin, ihre Brennpuncte liegen beziehlich in den Berührungspuncten \(a\), \(k\) der Seite \(A\) mit den Kreisen \(A^{2}\) und \(K^{2}\), und ihre Leitlinien gehen durch die Mittelpuncte dieser Kreise.

Also: Bei allen einer gegebenen Parabel eingeschriebenen Dreiecken von grösstem Umfange geht die eine Seite \(A\) durch den Brennpunct der Parabel und die beiden anderen Seiten \(B\) und \(C\) sind der Axe parallel. --- Einer eigentlichen, nicht auf ihre Axe reducirten Parabel kann kein Dreieck umschrieben sein, dessen Umfang ein Minimum ist.

\Sp{Bemerkung.} Sind zwei ungleichartige Kegelschnitte confocal, so kann niemals ein Dreieck dem einen um- und zugleich dem anderen eingeschrieben sein. Hingegen sind Vierecke auf diese Weise möglich.

Sind eine Ellipse \(E^{2}\) und eine Hyperbel \(\mathfrak{H}^{2}\) confocal, sind \(a\) und \(b\), \(\alpha\) und \(\beta\) beziehlich ihre Halbaxen und \(e\) ihre Excentricität, so dass
\[a^{2}-b^{2} = \alpha^{2}+\beta^{2} = e^{2},\]
und sollen Vierecke der Ellipse umschrieben werden können, welche zugleich der Hyperbel eingeschrieben sind, so muss zwischen den Axen folgende fernere Relation statthaben:
\[\frac{a}{b} = \frac{\alpha^{2}}{\beta^{2}} \text{ und } \frac{a^{2}}{\alpha^{2}}-\frac{b^{2}}{\beta^{2}} = 1,\]
oder
\[\alpha^{2} = a(a-b), \quad \beta^{2} = b(a-b)\]
und
\[a^{2} = \frac{\alpha^{4}}{\alpha^{2}-\beta^{2}}, \quad b^{2} = \frac{\beta^{4}}{\alpha^{2}-\beta^{2}}.\]
Sollen dagegen die Vierecke der Ellipse eingeschrieben und der Hyperbel umschrieben sein, so muss sein
\[a^{2} = e(e+\beta); \quad b^{2} = e\beta,\]
oder
\[\alpha^{2} = \frac{a^{2}}{e^{2}}(e^{2}-b^{2}), \quad \beta = \frac{b^{2}}{e}.\]

In beiden Fällen findet eine Schaar Vierecke statt; im ersten Falle sind dieselben convex, im anderen überschlagen. Im ersten Falle ist die Differenz \(d\) zwischen den Summen der Gegenseiten jedes Vierecks constant, und zwar ist dieselbe in Bezug auf den einen Kegelschnitt ein Maximum und in Bezug auf den anderen ein Minimum. Im anderen Falle ist der Umfang der Vierecke constant, und auch rücksichtlich des einen Kegelschnittes ein Maximum und rücksichtlich des anderen ein Minimum. Für jene Differenz und diesen Umfang hat man
\[d = 4(a-b)\]
und
\[u = 4(e+\beta).\]

\NFolio{S2}{715}\Head{XVI.}
Gleichwie im ersten Theile der vorliegenden Entwicklungen die anfängliche Betrachtung später allgemeiner aufgefasst wurde, so können auch hier die unter X.---XIII. enthaltenen Sätze verallgemeinert werden; auch lassen sich aus den beiderseitigen Sätzen durch Polarisation viele neue ableiten. Aus der grossen Anzahl von Sätzen, zu denen man auf diese Weise gelangen kann, sollen hier nur folgende hervorgehoben werden.

Werden einem gegebenen Kegelschnitte \(m^{2}\) irgend drei Winkel \(A\mathfrak{A}\), \(B\mathfrak{B}\), \(C\mathfrak{C}\) umschrieben, deren Scheitel in einer gegebenen Geraden \(M\) liegen, und werden in dieser Geraden zwei beliebige Puncte \(r\), \(s\) gewählt, so giebt es vier Gruppen von je vier Kegelschnitten, welche beziehlich den vier Dreiseiten \(ABC\), \(A\mathfrak{BC}\), \(B\mathfrak{CA}\), \(C\mathfrak{AB}\) eingeschrieben sind und sämmtlich durch die beiden Puncte \(r\) und \(s\) gehen, und von diesen Kegelschnitten haben vier mal vier, je aus jeder Gruppe einer, mit dem gegebenen Kegelschnitte \(m^{2}\) zusammen irgend eine Tangente \(D\) gemein. Ebenso giebt es vier Gruppen von je vier Kegelschnitten, welche den vier Dreiseiten \(\mathfrak{ABC}\), \(\mathfrak{A}BC\), \(\mathfrak{B}AC\), \(\mathfrak{C}AB\) eingeschrieben und sämmtlich durch die beiden Puncte \(r\), \(s\) gehen, und von denen vier mal vier mit dem Kegelschnitte \(m^{2}\) zusammen eine Tangente \(\mathfrak{d}\) gemein haben. Die vier Tangenten \(\mathfrak{d}\) entsprechen nach bestimmter Ordnung den vier Tangenten \(D\), und die sich entsprechenden schneiden einander auf der Geraden \(M\). Ferner giebt es zu jeder der acht Gruppen von vier Kegelschnitten, welche beziehlich den genannten acht Dreiseiten eingeschrieben sind, allemal noch einen solchen fünften Kegelschnitt, welcher alle vier Glieder der Gruppe berührt und gleichfalls durch die Puncte \(r\), \(s\) geht.

Ist \(\mathfrak{m}\) der Pol der Geraden \(M\) in Bezug auf den gegebenen Kegelschnitt \(m^{2}\), und zieht man durch denselben irgend zwei Gerade \(R\) und \(S\), so haben die vier Kegelschnitte, welche beide Gerade berühren und beziehlich den vier Dreiseiten \(ABC\), \(A\mathfrak{BC}\), \(B\mathfrak{CA}\), \(C\mathfrak{AB}\) eingeschrieben sind, mit dem gegebenen Kegelschnitte zusammen eine Tangente \(D\) gemein, und gleicherweise haben die vier Kegelschnitte, welche dieselben Geraden berühren und beziehlich den vorgenannten anderen vier Dreiseiten eingeschrieben sind, mit dem Kegelschnitte \(m^{2}\) zusammen eine Tangente \(\mathfrak{d}\) gemein, und beide Tangenten \(D\) und \(\mathfrak{d}\) schneiden sich auf der Geraden \(M\).

Gehen drei Sehnen, \(a\alpha\), \(b\beta\), \(c\gamma\) des gegebenen Kegelschnittes \(m^{2}\) durch irgend einen Punct \(\mathfrak{m}\), und zieht man durch diesen Punct zwei beliebige Gerade \(R\) und \(S\), so giebt es vier Gruppen von je vier Kegelschnitten, welche beziehlich den vier Dreiecken \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) umschrieben und sämmtlich dem Winkel \(RS\) eingeschrieben sind, und von diesen Kegelschnitten haben vier mal vier, je aus jeder Gruppe einer, mit dem gegebenen Kegelschnitte zusammen einen Punct \(d\) gemein; ebenso giebt es \NFolio{S2}{716}vier Gruppen von je vier Kegelschnitten, welche den vier Dreiecken \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\) umschrieben und sämmtlich dem Winkel \(RS\) eingeschrieben sind, und von denen vier mal vier mit dem Kegelschnitte \(m^{2}\) zusammen einen Punct \(\delta\) gemein haben; jeder der vier letzteren Puncte \(\delta\) entspricht einem der vier ersteren Puncte \(d\) derart, dass die sie verbindende Gerade durch den Punct \(\mathfrak{m}\) geht. Auch giebt es zu jeder der acht Gruppen von vier Kegelschnitten, die demselben Dreieck umschrieben sind, einen solchen fünften Kegelschnitt, welcher alle vier Glieder der Gruppe berührt und gleichfalls dem Winkel \(RS\) eingeschrieben ist.

\selectlanguage{german}\frenchspacing
\UnitStart{II47}{No. 47}{47. Die Fläche durch neun Puncte (1868)}
\Source{\emph{J.~reine angew. Math.} 68 (1868), pp.~191--192}
\PaperTitle{\NFolio{S2}{719}Construction der durch neun gegebene Puncte gehenden Fläche zweiten Grades.}
Die Aufgabe, eine Fläche zweiten Grades durch neun im Raume beliebig gegebene Puncte zu legen, ist bekanntlich durch die Herren \Name{Hesse} (Bd. 24 des \Name{Crelle}'schen Journals), \Name{Seydewitz} (Bd. 9 des \Name{Grunert}'schen Archivs) und \Name{Schröter} (Bd. 62 des \Name{Borchardt}'schen Journals) gelöst worden. In den hinterlassenen Manuscripten \Name{Steiner}'s ist nun ein mit kurzen Notizen versehenes Quartblatt vorhanden, welches zeigt, dass \Name{Steiner} bereits im Jahre 1836 zwei verschiedene Constructionen dieser Fläche gefunden hatte, die er aber nicht veröffentlichte, weil die zugehörigen Beweise nicht vollständig und einfach genug und die Constructionen nicht linear waren. Während, wie es scheint, die von \Name{Steiner} als zweite dieser Lösungen bezeichnete Construction nicht auf die nöthige Einfachheit gebracht werden kann und sich deshalb zur Veröffentlichung nicht eignet, ist es gelungen, mit einigen Abänderungen und Vervollständigungen die erste derselben in eine Form zu bringen, welche, trotzdem die gesuchte Fläche \Sp{nicht linear} hergestellt wird, doch mit so geringen Mitteln zum Ziele führt, als man überhaupt bei der complicirten Aufgabe erwarten darf. Ihrer Darstellung ist die nachfolgende kurze Mittheilung gewidmet.

Wenn den neun gegebenen Puncten in einer beliebigen Reihenfolge die Zahlen (1) bis (9) zugefügt werden, so lege man zuerst die Ebenen (123), (456), (789), die man resp. mit I, II, III bezeichne; ihr gemeinschaftlicher Durchschnittspunct heisse \(S\). Die Schnittgeraden von II und III, III und I, I und II, welche \(A\), \(B\), \(C\) heissen sollen, stehen nun zu der gesuchten Fläche \(f_{2}\) in der nachstehenden Beziehung: Jede der Ebenen I, II, III hat mit \(f_{2}\) einen Kegelschnitt gemein, und für diese Kegelschnitte, zu je zweien genommen, sind die Geraden \(A\), \(B\), \(C\) gemeinschaftliche (reelle oder ideelle) Sehnen; kann man umgekehrt durch die Puncte 123, \NFolio{S2}{720}456, 789 drei Kegelschnitte legen, für welche \(A\), \(B\), \(C\) gemeinschaftliche Sehnen sind, so liegen diese drei Kegelschnitte auf \(f_{2}\).

Man betrachte zunächst nur die Puncte (1) bis (8). Die Gerade (23) trifft \(B\) und \(C\) resp. in Puncten \(b\) und \(c\), von denen \(c\) mit (4), (5) und (6) einen Kegelschnittbüschel bestimmt. Ein willkürlicher Kegelschnitt desselben schneidet auf \(C\) ausser \(c\) einen Punct \(c'\) aus, ferner ergiebt dieser Kegelschnitt (\(456cc'\)) auf \(A\) zwei Puncte \(a\) und \(a'\), welche mit (7), (8) und \(b\) einen neuen Kegelschnitt in der Ebene III bestimmen, der die Gerade \(B\) ausser in \(b\) noch in einem Puncte \(b'\) schneidet. Der Punct \(b'\) ist durch den Punct \(c'\) bestimmt; wenn \(c'\) auf der Geraden \(C\) sich bewegt, so durchläuft \(b'\) die Gerade \(B\), und da zu jedem \(c'\) stets ein, aber nur ein \(b'\) gehört, und umgekehrt, so sind \(B\) und \(C\) hinsichtlich der Puncte \(b'\) und \(c'\) projectivisch. Aber \(b'\) und \(c'\) gehen gleichzeitig durch \(S\), d. h. \(B\) und \(C\) sind zugleich perspectivisch, und alle Verbindungsgeraden entsprechender \(b'\) und \(c'\) laufen durch einen und denselben in der Ebene I gelegenen Punct \(M\). Fassen wir jetzt die Geraden (23) und (\(M1\)) als Kegelschnitt \(K_{1}\) auf, der ganz in der Ebene I liegt, und welcher einen bestimmten Punct \(c'\) auf \(C\) ergiebt, so erhält man in der angegebenen Weise zu diesem einen Kegelschnitt \(K_{2}\) in der Ebene II und einen Kegelschnitt \(K_{3}\) in der Ebene III. Diese drei Kegelschnitte haben die Geraden \(A\), \(B\), \(C\) zu gemeinschaftlichen Sehnen, und gehören demzufolge einer Fläche zweiten Grades \(F_{2}\) an, welche durch die Puncte (1) bis (8) geht.

Wiederholt man dieses ganze Verfahren, indem man statt von der Geraden (23) nun von der Geraden (31) ausgeht, so erhält man in den Ebenen I, II, III drei neue Kegelschnitte \(K_{1}'\), \(K_{2}'\), \(K_{3}'\), die wieder auf einer Fläche \(F_{2}'\) liegen, welche die Puncte (1) bis (8) enthält. Die Flächen \(F_{2}\) und \(F_{2}'\) schneiden sich in einer durch die Puncte (1) bis (8) gehenden Raumcurve, durch welche unendlich viele Flächen zweiten Grades gehen, unter denen sich auch \(f_{2}\) befindet, welche die Puncte (1) bis (9) enthält. Diese Schnittcurve hat mit jeder der Ebenen I, II, III vier Puncte gemein, welche resp. die Durchschnitte von \(K_{1}\) und \(K_{1}'\), \(K_{2}\) und \(K_{2}'\), \(K_{3}\) und \(K_{3}'\) sind. Schneiden sich nun \(K_{3}\) und \(K_{3}'\) ausser in (7) und (8) noch in \(\gamma\) und \(\gamma'\), so gehört der Kegelschnitt (\(78\gamma\gamma'9\)) der gesuchten Fläche \(f_{2}\) an, von welcher natürlich sofort noch zwei andere Kegelschnitte zu finden sind. Damit darf die gestellte Aufgabe als gelöst betrachtet werden, und es ist nur noch hinzuzufügen, dass diese Lösung zugleich die Construction derjenigen Raumcurve vierten Grades ergiebt, welche der Durchschnitt zweier Flächen zweiten Grades ist und durch acht gegebene Puncte im Raume geht.

\selectlanguage{german}\frenchspacing
\UnitStart{II48}{No. 48}{48. Zwei Flächen vierter Ordnung (1882)}
\Source{After what he told Weierstrass, 1882}
\PaperTitle{\NFolio{S2}{723}Zwei specielle Flächen vierter Ordnung.}
\Head{I.}
„\Sp{Zieht man durch einen festen Punct (\(A\)) einer gegebenen Fläche zweiter Ordnung (\(F_{0}^{2}\)) irgend drei Gerade, welche drei conjugirten Durchmessern einer anderen Fläche (\(F^{2}\)) zweiter Ordnung parallel sind, und legt durch die drei Puncte, in denen diese Geraden die erste Fläche ausser dem Puncte \(A\) schneiden, eine Ebene, so geht dieselbe stets durch einen Punct \(P\), dessen Lage durch die beiden Flächen und den auf der ersten angenommenen Punct völlig bestimmt ist, und welcher der Pol von \(F^{2}\) in Beziehung auf die Fläche \(F_{0}^{2}\) und den Punct \(A\) heissen möge.}“

Dieser synthetisch leicht zu beweisende Satz führt zur geometrischen Erzeugung einer merkwürdigen Fläche vierter Ordnung.

Man betrachte, nachdem eine Fläche \(F_{0}^{2}\) und in derselben ein Punct \(A\) beliebig angenommen worden, die Gesammtheit derjenigen Flächen \(F^{2}\), die durch \Sp{sieben} feste Puncte gehen, und denke sich zu jeder von ihnen den Pol \(P\) in Beziehung auf \(F_{0}^{2}\) und \(A\) construirt; \Sp{der Ort des Punctes \(P\) ist dann eine Fläche vierter Ordnung, welche die charakteristische Eigenschaft besitzt, dass sie von jeder ihrer Tangential-Ebenen in einem Kegelschnittpaare geschnitten wird.}

Untersucht man nämlich zunächst eine Schaar solcher Flächen \(F^{2}\), welche eine gemeinschaftliche Schnittlinie haben, so ergiebt sich, \Sp{dass der Ort ihrer Pole ein Kegelschnitt ist.}

Nun lassen sich aber die Flächen \(F^{2}\), die durch sieben gegebene Puncte gehen, den Puncten einer Ebene \(\mathfrak{E}_{0}\) in der Art zuordnen, dass je drei Puncten der letzteren, die in einer geraden Linie liegen, drei Flächen mit einer gemeinschaftlichen Schnittlinie entsprechen. Dann entspricht jedem Puncte der Ebene \(\mathfrak{E}_{0}\) auch ein Punct \(P\), jeder ihrer Geraden \NFolio{S2}{724}ein Kegelschnitt, und jedem in ihr enthaltenen Strahlbüschel die definirte Fläche, \Sp{welche also unendlich viele Schaaren von Kegelschnitten enthält oder --- was dasselbe besagt --- auf unendlich viele Arten durch Bewegung eines veränderlichen Kegelschnittes erzeugt werden kann.}

Fasst man ferner diejenigen Puncte dieser Fläche, welche sie mit irgend einer Ebene \(\mathfrak{E}\) gemeinsam hat, in's Auge, so lässt sich zeigen, dass die denselben entsprechenden Puncte in \(\mathfrak{E}_{0}\) eine Curve zweiter Ordnung bilden, woraus sich ergiebt, dass die definirte Fläche von jeder Geraden in vier Puncten geschnitten wird, \Sp{also von der vierten Ordnung ist.}

In dem Falle, wo \(\mathfrak{E}\) einen der angegebenen, die Fläche erzeugenden Kegelschnitte enthält, ist die genannte Curve zweiter Ordnung in \(\mathfrak{E}_{0}\) ein System zweier geraden Linien, und \Sp{es besteht demgemäss der Durchschnitt von \(\mathfrak{E}\) und der Fläche aus zwei Kegelschnitten.} Diese Kegelschnitte haben vier gemeinsame Puncte; \Sp{in einem derselben berührt \(\mathfrak{E}\) die Fläche, und die drei anderen liegen in drei festen Geraden, welche Doppelpunctslinien der Fläche sind und sich in einem dreifachen Puncte derselben schneiden.}

Endlich ergiebt sich noch leicht, \Sp{dass die in Rede stehende Fläche von der dritten} Classe ist.

\Head{\HeadMark{II48-h6134}{II. Aufgabe}II.\NL Aufgabe.}
Unter den Tangenten-Kegeln einer Fläche zweiter Ordnung giebt es stets Rotationskegel; der Ort ihrer Scheitel ist bekanntlich eine \Sp{Linie.}

Dem Rotationskegel, welcher von allen Ebenen, die einer von seinen Haupt-Diametralebenen parallel sind, in Kreisen geschnitten wird, steht in ähnlicher Weise, wie die gleichseitige Hyperbel dem Kreise, gegenüber ein besonderer Kegel zweiter Ordnung, welcher von allen Ebenen, die einer von seinen Haupt-Diametralebenen parallel sind, in gleichseitigen Hyperbeln geschnitten wird. Unter den Tangential-Kegeln einer Fläche zweiter Ordnung giebt es stets auch Kegel dieser Art; der Ort ihrer Scheitel ist aber eine \Sp{Fläche}, und zwar im Allgemeinen eine Fläche vierter Ordnung. \Sp{Wie wird dieselbe geometrisch construirt?}

\selectlanguage{german}\frenchspacing
\UnitStart{II49}{No. 49}{49. Anmerkungen zum zweiten Bande (1882)}
\Source{Weierstrass and his helpers, 1882}
\PaperTitle{\NFolio{S2}{727}Anmerkungen und Zusätze zu den Abhandlungen des zweiten Bandes.}
\Head{\HeadMark{II49-h6137}{Ein neuer Satz über die Primzahlen}Ein neuer Satz über die Primzahlen.}
\textbf{1)} \Go{or-f-S2-12}{S. 12}, Z. 7. Hier ist eingeschaltet: „vom Zeichen abgesehen“.

\textbf{2)} \Go{or-f-S2-16}{S. 16}, Z. 24. Im Original steht
\[\sum \frac{(2+x)^{-(2+y)}}{(2+x)^{-(2+y)}-1} \text{ statt } \sum \frac{(2+x)^{-(2+y)}}{(2+x)^{2+y}-1}.\]

\Head{\HeadMark{II49-h6140}{Einfache Construction der Tangente an die allgemeine Lemniskate}Einfache Construction der Tangente an die allgemeine Lemniskate.}
Es musste gesetzt werden

\textbf{3)} \Go{or-f-S2-21}{S. 21}, Z. 23 \(ME\) statt \(MC\),

\textbf{4)} \Go{or-f-S2-21}{S. 21}, letzte Z. \(d+c\) statt \(d+b\),

\textbf{5)} \Go{or-f-S2-22}{S. 22}, Z. 13 \(h^{2}<c^{2}\) statt \(h^{2}>c^{2}\).

\Head{\HeadMark{II49-h6145}{Aufgaben und Lehrsätze. (S. 27.)}Aufgaben und Lehrsätze. (S. 27.)}
\textbf{6)} Die Aufgaben (2, 3) sind in der Abhandlung No. 12, die Aufgaben (4, 5, 6, 7) in der Abhandlung No. 16 dieses Bandes erledigt.

\Head{\HeadMark{II49-h6147}{Aufgaben und Lehrsätze. (S. 35.)}Aufgaben und Lehrsätze. (S. 35.)}
\textbf{7)} Der Beweis der Lehrsätze (6, 7, 8) findet sich in den späteren Abhandlungen über Maximum und Minimum (No. 16 und 17 dieses Bandes).

\Head{\HeadMark{II49-h6149}{Aufgaben und Lehrsätze. (S. 43.)}Aufgaben und Lehrsätze. (S. 43.)}
\textbf{8)} Auch in Betreff dieser Sätze und Aufgaben ist auf die in (7) genannten Abhandlungen zu verweisen.

Der auf \Go{or-f-S2-44}{S. 44} gegebenen, auf das Dreieck sich beziehenden Tabelle hat \Name{Steiner} eine analoge, handschriftlich erhaltene und von Herrn \Name{Geiser} mir mitgetheilte Tabelle für das ebene Viereck hinzugefügt:

\NFolio{S2}{728}„Im ebenen Viereck \(ABCD\) (Taf. XXIII \Go{or-fig-II49.1}{Fig. 1}) seien 1, 2, 3, 4 die Seitenlängen, (12), (23), (34), (41) die von ihnen eingeschlossenen Winkel; man frägt nach den Bedingungen, unter denen der Flächeninhalt zu einem Maximum wird, wenn gegeben sind:
\[\begin{array}{rlcl} 1) & 1, 2, 3, 4. & \text{Lösung:} & (12)+(34) = (23)+(41) \\ 2) & 1+2+3+4 & \text{„} & (12) = (23) = (34) = (41); 1 = 2 = 3 = 4 \\ 3) & \left.\begin{aligned} & (12), (23), (34); [(41)] \\ & \text{und } 1+2+3+4 \end{aligned}\right\} & \text{„} & 1+3 = 2+4 \\ 4) & 1, 2+3+4 & \text{„} & (12) = (41), (23) = (34); 2 = 3 = 4 \\ 5) & (12), 1+2+3+4 & \text{„} & 1 = 2, 3 = 4; (23) = (34) = (41) \\ 6) & 1, (41), 2+3+4 & \text{„} & 2 = 3, (23) = (34) \\ 7) & 1, 2, (34), 3+4 & \text{„} & (12)+\frac{1}{2}(34) = \frac{\pi}{2} \\ 8) & 1, 3, (12), 2+4 & \text{„} & (23) = (34) \\ 9) & 1, 4, (12), 2+3 & \text{„} & (34) = \angle ACB+\angle CAD\text{\FnM{or16}} \\ 10) & 1, (12)+(41), 2+3+4 & \text{„} & (12) = (41), 2 = 4 \\ 11) & (14), 2+3+4 & \text{„} & (34) = (23) = 2(12), 2 = 3.\text{“} \end{array}\]\FnT{or16}{Man denke sich in der Figur die Diagonale \(AC\) gezogen.}

\Figs{\OneFig{II49.1}{1}}
Zu Aufgabe (7) in vorstehender Tabelle findet sich noch folgendes Beiblatt:

„Die Rechnung gehörig angewandt ergiebt folgende Auflösung. Damit ein Viereck (Taf. XXIII, \Go{or-fig-II49.2}{Fig. 2}) mit \(a\), \(b\), \(s = x+y\), \(\alpha\), \(\varphi\) möglich sei, muss \(\varphi\) zwischen zwei Grenzen \(\varphi_{1}\) und \(\varphi_{2}\) eingeschlossen sein, d. h. es muss \(\varphi_{1}<\varphi<\varphi_{2}\) sein. Was diese von \(a\), \(b\), \(s\), \(\alpha\) abhängigen Grenzen \(\varphi_{1}\) und \(\varphi_{2}\) betrifft, so ergeben sich dieselben ebenso leicht durch Rechnung als durch constructive Betrachtungen, weshalb ich mich bei der Bestimmung derselben nicht aufhalte.

\Figs{\OneFig{II49.2}{2}}
Dies vorausgesetzt, kommt bei der Maximumsfrage alles darauf an, ob \(\frac{\pi}{2}-\frac{\alpha}{2}\) unter \(\varphi_{1}\), zwischen \(\varphi_{1}\) und \(\varphi_{2}\), oder über \(\varphi_{2}\) liegt.
\[\begin{array}{ccccccccl} \text{Im} & \text{ersten} & \text{Falle} & \text{findet} & \text{das} & \text{Maximum} & \text{statt} & \text{für} & \varphi = \varphi_{1}, \\ \text{„} & \text{zweiten} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \varphi = \frac{\pi}{2}-\frac{\alpha}{2}, \\ \text{„} & \text{dritten} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \varphi = \varphi_{2}. \end{array}\]

Nimmt man z. B. \(s = 2a\), \(a = b\), \(\alpha = \frac{\pi}{2}\), so ist \(\varphi_{1} = \frac{\pi}{2}\), \(\varphi_{2} = \pi\), und da \(\frac{\pi}{2}-\frac{\alpha}{2} = \frac{\pi}{4}\) unter \(\varphi_{1}\) liegt, so findet das Maximum für \(\varphi = \varphi_{1} = \frac{\pi}{2}\) statt.“

Für den auf \Go{or-f-S2-45}{Seite 45}, No. 7 in der Klammer als bekannt angeführten, das ebene Dreieck betreffenden Satz hat \Name{Steiner} gelegentlich folgenden directen Beweis mitgetheilt:

„Man klappe das Dreieck \(ABC\) um die Seite \(BC\), so dass es zu \(A_{1}BC\) wird, im Weitern \(A_{1}BC\) um \(CA_{1}\), so dass \(A_{1}B_{1}C\) entsteht, und fahre mit dem Umklappen in cyklischer Reihenfolge fort, bis noch die Dreiecke \(A_{1}B_{1}C_{1}\), \(A_{2}B_{1}C_{1}\), \(A_{2}B_{2}C_{1}\), \(A_{2}B_{2}C_{2}\) zum Vorschein kommen, von denen je zwei auf einander folgende eine Seite gemein haben und in Bezug auf dieselbe symmetrisch liegen. Das Dreieck \(\alpha\beta\gamma\) der Höhenfusspuncte gelangt bei diesem Umklappen successive in die Positionen \(\alpha\beta_{1}\gamma_{1}\), \(\alpha_{1}\beta_{1}\gamma_{2}\), \(\alpha_{2}\beta_{2}\gamma_{2}\), \(\alpha_{2}\beta_{3}\gamma_{3}\), \(\alpha_{3}\beta_{3}\gamma_{4}\), \(\alpha_{4}\beta_{4}\gamma_{4}\), und zwar liegen die Puncte \(\alpha\beta_{1}\gamma_{2}\alpha_{2}\beta_{3}\gamma_{4}\alpha_{4}\) in einer Geraden, so dass die Strecke \(\alpha \ldots \alpha_{4}\) gleich dem doppelten \NFolio{S2}{729}Umfange des Dreiecks \(\alpha\beta\gamma\) ist. Wenn nun \(abc\) irgend ein anderes, dem Dreieck \(ABC\) eingeschriebenes Dreieck ist, das bei den auf einander folgenden Umklappungen successive die Lagen \(ab_{1}c_{1}\), \(a_{1}b_{1}c_{2}\), \(a_{2}b_{2}c_{2}\), \(a_{2}b_{3}c_{3}\), \(a_{3}b_{3}c_{4}\), \(a_{4}b_{4}c_{4}\) annimmt, so ist die aus geradlinigen Strecken zusammengesetzte gebrochene Linie \(ab_{1}c_{2}a_{2}b_{3}c_{4}a_{4}\) dem doppelten Umfange von \(abc\) gleich. Da aber \(BC\) und \(B_{2}C_{2}\) parallel und die Strecken \(a\alpha+a_{4}\Sic{251}\alpha_{4}\) einander gleich sind, so ist der doppelte Umfang von \(\alpha\beta\gamma\) der Geraden \(aa_{4}\) gleich und demzufolge kleiner als der Zug \(ab_{1}c_{2}a_{2}b_{3}c_{4}a_{4}\), oder kleiner als der doppelte Umfang von \(abc\).“

\Head{\HeadMark{II49-h6159}{Maximum und Minimum des Bogens einer beliebigen Curve im Verhältniss zur Abscisse oder Ordinate}Maximum und Minimum des Bogens einer beliebigen Curve im Verhältniss zur Abscisse oder Ordinate.}
\textbf{9)} Hier musste gesetzt werden:

\Go{or-f-S2-55}{S. 55}, Z. 10 \Sp{spitz} statt stumpf,

\Go{or-f-S2-57}{S. 57}, Z. 9 v. u. \(s_{1}\) statt \(s\),

\Go{or-f-S2-57}{S. 57}, Z. 2 v. u. \(s_{2}\) statt \(s_{1}\),

\Go{or-f-S2-57}{S. 57}, Z. 1 v. u. \(C\mathfrak{C}_{1}:s_{2}\) statt \(C\mathfrak{C}:s_{1}\).

\Head{\HeadMark{II49-h6165}{Aufgaben und Lehrsätze. (S. 65.)}Aufgaben und Lehrsätze. (S. 65.)}
\textbf{10)} In Betreff dieser Aufgaben und Lehrsätze ist auf die Abhandlung No. 12 d. B. zu verweisen, in der sie grösstentheils erledigt werden.

\Go{or-f-S2-71}{S. 71}. Die unter No. 13 gegebenen Sätze enthalten wesentliche Unrichtigkeiten. Vgl. die Schlussbemerkung.

\Go{or-f-S2-73}{S. 73}, Z. 18 ist in dem Ausdruck von \(T\)
\[+x(2a-x)(\pi-2\alpha) \text{ statt } -x(2a-x)(\pi-2\alpha)\]
gesetzt.

\Head{\HeadMark{II49-h6169}{Einfache Beweise der isoperimetrischen Hauptsätze}Einfache Beweise der isoperimetrischen Hauptsätze.}
\Go{or-f-S2-80}{S. 80}, Z. 2 ist \Sp{Inhalt} statt \Sp{Umfang},

\Go{or-f-S2-80}{S. 80}, Z. 3 \(\triangle BAD = \triangle BCD\) statt \(BA+AD = BC+CD\)

\noindent gesetzt worden, welche Veränderungen von \Name{Steiner} selbst herrühren.

\Head{\HeadMark{II49-h6173}{Ueber den Punct der kleinsten Entfernung}Ueber den Punct der kleinsten Entfernung.}
\textbf{11)} Zu dieser Abhandlung findet sich in den hinterlassenen Papieren \Name{Steiner}'s die folgende Notiz:

„Um die Eigenschaften des Punctes \(M\), dessen Abstände \(a\), \(b\), \(c\) von drei gegebenen Puncten \(A\), \(B\), \(C\) zusammen ein Minimum sind, zu erforschen, hat man das gleichseitige Dreieck zu betrachten.

Es sei (Taf. XXIII \Go{or-fig-II49.3}{Fig. 3}) \(\mathfrak{ABC}\) ein gleichseitiges Dreieck. Aus einem beliebigen innerhalb desselben liegenden Puncte \(M\) fälle man Perpendikel \(MA = a\), \(MB = b\), \(MC = c\) auf die Seiten, so ist bekanntlich die Summe dieser Perpendikel constant, jener Punct \(M\) mag sein, welcher er will, so dass also, wenn aus irgend einem anderen Puncte \(N\) die Perpendikel \(\alpha\), \(\beta\), \(\gamma\) gefällt werden, immer
\[a+b+c = \alpha+\beta+\gamma\]
ist. Zieht man nun aus \(N\) nach den Fusspuncten \(A\), \(B\), \(C\) der ersten Perpendikel die Strahlen \(a_{1}\), \(b_{1}\), \(c_{1}\), so sind diese beziehlich grösser als die Perpendikel \(\alpha\), \(\beta\), \(\gamma\), daher ist auch stets
\[a+b+c<a_{1}+b_{1}+c_{1}.\]

\Figs{\OneFig{II49.3}{3}}
Daraus wird geschlossen: Sieht man die Puncte \(A\), \(B\), \(C\) als gegeben an, \NFolio{S2}{730}so ist \(M\) ihr Punct kleinster Entfernung, d. h. so ist die Summe der Entfernungen des Punctes \(M\) von jenen drei festen Puncten kleiner als die Summe der Abstände jedes anderen Punctes \(N\) von denselben.

Da die Strahlen \(abc\) auf den Seiten des gleichseitigen Dreiecks \(\mathfrak{ABC}\) senkrecht stehen, so bilden sie miteinander gleiche Winkel, so dass
\[\angle (ab) = (bc) = (ca) = \frac{4}{3}R = \frac{2}{3}\pi.\]
Und da der Punct \(M\) innerhalb des Dreiecks \(ABC\) liegt, so ist also jeder Winkel des letzteren kleiner als \(\frac{4}{3}R\). Aus allem folgt der nachstehende Satz:

\Sp{Der Punct kleinster Entfernung \(M\) von drei gegebenen Puncten \(A\), \(B\), \(C\), den Ecken eines Dreiecks, von dessen Winkeln jeder kleiner als \(\frac{4}{3}R\) ist, hat die Eigenschaft, dass die aus ihm nach den drei Puncten gezogenen Strahlen \(a\), \(b\), \(c\) mit einander gleiche Winkel bilden, so dass jeder \(\frac{4}{3}R\) ist.} Und umgekehrt:

\Sp{Laufen aus einem Puncte \(M\) drei Strahlen \(a\), \(b\), \(c\), die mit einander gleiche Winkel, jeder \(\frac{4}{3}R\), bilden, und nimmt man in diesen Strahlen drei beliebige Puncte \(A\), \(B\), \(C\) an, so ist jener Punct \(M\) allemal Punct kleinster Entfernung von diesen drei Puncten.}

Der Beweis folgt indirect aus der vorangehenden Betrachtung, durch Herstellung des gleichseitigen Dreiecks \(\mathfrak{ABC}\). Auch ist für den ersten Theil des Satzes der Punct \(M\) leicht zu construiren. Beschreibt man über den Seiten des gegebenen Dreiecks \(ABC\) Kreisbogen, deren Peripheriewinkel über den resp. Seiten \(= \frac{4}{3}R\) sind, so schneiden sich dieselben im Puncte \(M\).

Ist insbesondere ein Winkel des gegebenen Dreiecks \(ABC\), etwa Winkel \(A\), \(= \frac{4}{3}R\), so fällt der Punct \(M\) mit dessen Scheitel \(A\) zusammen, was auch noch aus der vorstehenden Betrachtung folgt, wenn nämlich der Punct \(M\) in der Seite \(\mathfrak{BC}\) des gleichseitigen Dreiecks \(\mathfrak{ABC}\) angenommen wird. --- Wie aber gestaltet sich der Satz, wenn ein Winkel des durch die drei gegebenen Puncte \(A\), \(B\), \(C\) bestimmten Dreiecks grösser ist als \(\frac{4}{3}R\)? Auch in diesem Falle ist der Scheitel des stumpfen Winkels zugleich der Punct kleinster Entfernung. Indessen ist der Charakter des Minimums nicht mehr im strengen Sinne vorhanden. Da dieser Fall meines Wissens sich nirgends gehörig erörtert findet, so mögen hier noch einige Bemerkungen folgen, die zu seiner Erläuterung beitragen werden.

Wird in Rücksicht der obigen Betrachtung der Punct \(M\) ausserhalb des gleichseitigen Dreiecks \(\mathfrak{ABC}\), z. B. über der Seite \(\mathfrak{AB}\) angenommen und wird für diesen Fall der Punct durch \(M_{2}\), werden ferner die aus ihm auf die Seiten des Dreiecks gefällten Perpendikel durch \(a_{2}\), \(b_{2}\), \(c_{2}\) und deren Fusspuncte durch \(A_{2}\), \(B_{2}\), \(C_{2}\) bezeichnet, so hat man
\[a_{2}+b_{2}-c_{2} = a+b+c.\]

Dass unter diesen Umständen \(M_{2}\) nicht Punct kleinster Entfernung von den drei Fusspuncten \(A_{2}\), \(B_{2}\), \(C_{2}\) sein kann, fällt in die Augen. Ebensowenig hat er die Eigenschaft, dass die Differenz \(a_{2}+b_{2}-c_{2}\) seiner Abstände von jenen Puncten ein Minimum ist, was man nach der Analogie leicht vermuthen möchte. In diesem Falle hat aber das Dreieck \(A_{2}B_{2}C_{2}\) einen Winkel \(C_{2}\), welcher grösser als \(\frac{4}{3}R\) ist.

Wird ferner der Punct \(M_{2}\) in einem der drei Winkelräume ausserhalb des gleichseitigen Dreiecks \(\mathfrak{ABC}\), etwa im Raume \(\mathfrak{C}_{1}\) angenommen, so ist
\[c_{2}-a_{2}-b_{2} = a+b+c,\]
und der Punct \(M_{2}\) hat die Eigenschaft, dass die Differenz \(c_{2}-a_{2}-b_{2}\) ein Minimum ist, wenn man die Fusspuncte \(A_{2}B_{2}C_{2}\) als gegeben annimmt. Dabei schneiden die Strahlen \(a_{2}\), \(b_{2}\), \(c_{2}\) einander ebenfalls unter gleichen Winkeln von \(\frac{4}{3}R\) oder \(\frac{2}{3}R\); das Dreieck \(A_{2}B_{2}C_{2}\) aber ist spitzwinklig und namentlich ist dessen Winkel \(C_{2}<\frac{2}{3}R\).

\NFolio{S2}{731}Zur Verallgemeinerung des gefundenen Resultates dient der

\Sp{Hülfssatz.} Fällt man aus irgend einem Puncte \(P\) in der Fläche eines beliebigen, aber gleichseitigen Vielecks auf dessen Seiten Lothe, so ist die Summe der letzteren constant, wo man auch jenen Punct annehmen mag; sie ist gleich dem Inhalte\Sic{252} des Vielecks, dividirt durch eine Seite desselben.

Man zieht aus ihm die

\Sp{Folgerungen:} 1) Der Punct \(P\) ist in Beziehung auf die Fusspuncte der aus ihm gefällten Perpendikel der Punct der kleinsten Entfernungen von diesen letzteren. Denn für jeden anderen Punct \(P_{1}\) ist die Summe der Lothe gleich gross, mithin die Summe der Schrägen von \(P_{1}\) nach den ersten Fusspuncten grösser, weil jede Schräge als Hypotenuse grösser ist als das zugehörige Loth aus \(P_{1}\).

2) Da ferner die Winkel, welche die Seiten des Vielecks mit einer beliebigen Geraden \(G\) bilden, so beschaffen sind, dass die Summen ihrer Sinus sowohl als der Cosinus gleich 0 ist, so findet dasselbe für die Winkel statt, welche die Gerade \(G\) mit den Lothen aus \(P\) bildet. Es gilt also der Satz:

\Sp{Sind in einer Ebene \(n\) Puncte gegeben, so ist der Punct der kleinsten Entfernung von ihnen so beschaffen, dass die Strahlen, welche ihn mit jenen \(n\) Puncten verbinden, mit jeder beliebigen Geraden solche Winkel bilden, von welchen die Summen sowohl der Sinus als der Cosinus \(= 0\) ist.}

Der Satz kann auf den Raum ausgedehnt werden (wobei Polyeder mit Seitenflächen gleichen Inhalts auftreten), desgleichen auf die Kugelfläche, und ausserdem ist es möglich, ihn von einer scheinbaren Beschränkung der Gültigkeit zu befreien.“

\Head{\HeadMark{II49-h6193}{Vom Krümmungsschwerpunct ebener Curven}Vom Krümmungsschwerpunct ebener Curven.}
\textbf{12)} \Go{or-f-S2-127}{S. 127}, Formel (61.) müsste
\[\frac{1}{4}(U_{1}+U_{2}+\cdots+U_{n}) \text{ statt } U_{1}+U_{2}+\cdots+U_{n}\]
stehen.

\Go{or-f-S2-137}{S. 137} Z. 2 ist
\[+s^{2} \text{ statt } -s^{2}\]
gesetzt worden.

\Head{\HeadMark{II49-h6196}{Ueber Maximum und Minimum u. s. w. Erste Abhandlung}Ueber Maximum und Minimum u. s. w.\NL Erste Abhandlung.}
\textbf{13)} \Go{or-f-S2-187}{S. 187} Anmerkung.

Diese Anmerkung findet sich ebenfalls in der im \Name{Liouville}'schen Journal veröffentlichten französischen Uebersetzung der \Name{Steiner}'schen Abhandlung, fehlt aber in der späteren Reproduction derselben im \Name{Crelle}'schen Journal, die vielmehr an ihrer Stelle die folgende Notiz enthält, durch welche das Historische über den Hülfsatz (9.) des §. 8 richtig gestellt wird:

„Voyez le Tome II, \Go{or-f-S2-45}{p. 45} du Journal de Mr. \Name{Crelle}\Fn{Band I, S. 101 dieser Ausgabe.}. --- L'histoire de ce théorème présente une singularité assez remarquable. Du\Sic{253} à \Name{Lexell}, ce théorème n'a été généralement connu que par les \Sp{Eléments de géométrie} de \Name{Legendre} qui, tout en l'attribuant à \Name{Lexell} ne le donne que d'une manière incomplète et paraît avoir été suivi par tous les auteurs qui en ont parlé après lui. Ayant été conduit dans le mémoire cité à reconnaître, \Sp{que le petit cercle, lieu des sommets de tous les triangles équivalents construits sur la même base, passe toujours par les deux points diamétralement opposés aux extrémités} \NFolio{S2}{732}\Sp{de la base}, je devais donc croire que ce complément indispensable pour les applications que j'avais en vue, n'était pas connu, et je fus confirmé dans cette erreur par tous ceux qui s'occupèrent plus tard du même sujet. Ce n'est que récemment que Mr. \Name{Liouville}, qui avait rendu compte du présent mémoire à l'académie des sciences de Paris, ayant eu l'idée de recourir au mémoire original de \Name{Lexell} (Acta Petropolitana, 1781, I, \Go{or-f-S2-112}{p. 112}) a reconnu que la proposition dont il s'agit y est énoncée d'une manière complète, et démontrée de deux manières différentes. On ne saurait deviner ce qui a pu porter \Name{Legendre} à mutiler le théorème donné par \Name{Lexell} et l'on doit être d'autant plus surpris que cette circonstance soit restée si longtemps inapperçue, que la même proposition a fait le sujet d'un mémoire d'\Name{Euler} (Nova acta Tom. X.) où elle se trouve démontrée d'une manière très élégante et purement géométrique. J'ajouterai que la démonstration donnée par cet illustre géomètre a beaucoup d'analogie avec celle que j'ai indiquée lors de la première publication du présent mémoire dans le Journal de Mr. \Name{Liouville} et qui est fondée sur des considérations qui appartiennent à la géométrie à trois dimensions.“

\textbf{14)} \Go{or-f-S2-203}{S. 203}, Z. 18 v. u. Wenn der Inhalt kleiner wird als die Kreisfläche, deren Umfang gleich dem gegebenen Bogen ist, so giebt es nur noch ein spitzwinkliges Segment, wonach die Bemerkung (I) etwas zu modificiren ist.

\Head{\HeadMark{II49-h6201}{Ueber Maximum und Minimum u. s. w. Zweite Abhandlung}Ueber Maximum und Minimum u. s. w.\NL Zweite Abhandlung.}
\textbf{15)} \Go{or-f-S2-249}{S. 249}, IV, 2. Statt „kleinsten Inhalt“ steht sowohl in \Name{Steiner}'s Manuscript als in der französischen Uebersetzung „grössten Inhalt“. Dies beruht aber auf einem Irrthum, indem ein Dreieck unter den im Satze angegebenen Bedingungen einen beliebig grossen Inhalt haben kann.

Es seien \(a\), \(b\), \(c\) die Seiten des Dreiecks, \(\gamma\) der gegebene, der Seite \(c\) gegenüberliegende Winkel desselben, und \(d\) der gegebene Werth der Differenz \((a+b)-c\). Dann ist
\[\begin{gathered} c^{2} = a^{2}+b^{2}-2ab\cos\gamma = (a+b)^{2}-4ab\cos^{2}\frac{\gamma}{2} = (c+d)^{2}-4ab\cos^{2}\frac{\gamma}{2}, \\ 4ab = \frac{(c+d)^{2}-c^{2}}{\cos^{2}\frac{\gamma}{2}} = \frac{(2c+d)d}{\cos^{2}\frac{\gamma}{2}}, \\ a+b = c+d, \quad (a-b)^{2} = \frac{c^{2}-(c+d)^{2}\sin^{2}\frac{\gamma}{2}}{\cos^{2}\frac{\gamma}{2}}. \end{gathered}\]

Hiernach muss
\[\begin{gathered} c \geqq (c+d)\sin\frac{\gamma}{2}, \text{ also } \\ c \geqq \frac{d\sin\frac{\gamma}{2}}{1-\sin\frac{\gamma}{2}} \end{gathered}\]
sein. Der kleinste Werth, den \(c\) annehmen kann, ist also derjenige, für den \(a\), \(b\) einander gleich werden; und da der Inhalt des Dreiecks gleich \(\frac{1}{2}ab\sin\gamma\) ist, so sieht man aus dem Ausdruck von \(ab\), dass diesem kleinsten Werthe von \(c\) auch der kleinste \NFolio{S2}{733}Inhalt des Dreiecks entspricht, und dass ein Maximum dieses Inhalts gar nicht stattfindet.

Setzt man in dem Ausdrucke von \(c^{2}\)
\[c = a+b-d,\]
so ergiebt sich
\[4ab\cos^{2}\frac{\gamma}{2}-2d(a+b)+d^{2} = 0,\]
oder, wenn
\[k = \frac{1}{2}\frac{d}{\cos^{2}\frac{\gamma}{2}}, \quad l = \frac{1}{2}\frac{d\sin\frac{\gamma}{2}}{\cos^{2}\frac{\gamma}{2}}\]
gesetzt wird,
\[(a-k)(b-k) = l^{2}.\]

Unter den dieser Relation genügenden Werthsystemen \(a\), \(b\) giebt es nun zwei, in denen \(a = b\) ist, nämlich
\[a = k+l, \quad b = k+l\]
und
\[a = k-l, \quad b = k-l,\]
wobei zu beachten, dass \(k>l\) ist. Hat man nun gefunden, dass unter den in Rede stehenden Dreiecken das gleichschenklige den kleinsten Werth von \(c\), also auch den kleinsten Werth von \(a+b\) giebt, so kann man zu dem Schlusse verleitet werden, dass die den Winkel \(\gamma\) einschliessenden Seiten des genannten Dreiecks gleich \((k-l)\) seien. Es ist aber
\[ab = a\left(k+\frac{l^{2}}{a-k}\right) = l^{2}+ka+\frac{l^{2}k}{a-k};\]
die erste Ableitung dieses Ausdruckes von \(ab\) verschwindet für \(a = k-l\), und die zweite ist für denselben Werth von \(a\) negativ, der Werth von \(ab\) also für \(a = l-k\), \(b = l-k\)\Sic{254} ein \Sp{Maximum.} Daraus würde dann folgen, dass für das Dreieck, in welchem \(a = k-l\), \(b = k-l\), nicht nur die dritte Seite ein Minimum, sondern zugleich der Inhalt ein Maximum sei, wie im \Name{Steiner}'schen Texte steht. Der Widerspruch zwischen diesem Resultat und dem vorher festgestellten klärt sich dadurch auf, dass die beiden Gleichungen
\[\begin{gathered} a+b-c = d, \\ c^{2} = a^{2}+b^{2}-2ab\cos\gamma, \end{gathered}\]
wenn man \(a = k-l\), \(b = k-l\) nimmt, nur dann mit einander zu vereinigen sind, wenn man der Grösse \(c\) einen negativen Werth giebt. Denn es ist
\[2(k-l) = \frac{d\left(1-\sin\frac{\gamma}{2}\right)}{\cos^{2}\frac{\gamma}{2}},\]
und daher
\[c = a+b-d = -\frac{d\left(1-\sin\frac{\gamma}{2}\right)\sin\frac{\gamma}{2}}{\cos^{2}\frac{\gamma}{2}},\] \NFolio{S2}{734}durch welchen Werth von \(c\) zugleich die zweite der vorstehenden Gleichungen befriedigt wird. Das Dreieck, in welchem \(a = k-l\), \(b = k-l\), genügt also nicht der Bedingung, dass die Differenz zwischen der Summe der Seiten \(a\), \(b\) und der dritten Seite des Dreiecks gleich \(d\) sein soll.

Möglicherweise ist \Name{Steiner} durch den angegebenen oder einen ähnlichen fehlerhaften Schluss zu der falschen Aussage seines Satzes verleitet worden.

Uebrigens findet sich diese Aussage bereits an einer früheren Stelle, \Go{or-f-S2-44}{S. 44} d. B. in der Tabelle unter Nr. 19, so dass sie in der That auf einem wirklichen Versehen zu beruhen scheint.

\textbf{16)} \Go{or-f-S2-253}{S. 253}, Z. 20 v. o. Hier hatte \Name{Steiner} im Manuscript einen Satz (III.) stehen, der folgendermaassen lautet.

„III. Ist ferner insbesondere \(C = 2\pi\), so fallen die Seiten \(CA\) und \(CT\) auf einander und der Satz heisst:

Sind alle Seiten \(a\), \(b\), \(c \ldots\) eines Vielecks gegeben, so ist sein Inhalt ein Maximum, wenn alle Ecken von einem Puncte \(C\) gleichweit abstehen, d. h. wenn es einem Kreise eingeschrieben ist.“

\Name{Steiner} hat nachträglich diesen Satz, obwohl er richtig ist, gestrichen, mit der Bemerkung: „Dies folgt, streng genommen, nicht, denn \(A\) und \(T\) brauchen nicht auf einander zu fallen.“ Mir scheint gleichwohl \Name{Steiner}'s Schlussweise wohl begründet zu sein.

\textbf{17)} \Go{or-f-S2-253}{S. 253}, Z. 6 v. u. Hier steht in Steiner's Manuscript noch der von ihm aus demselben Grunde, wie der vorstehende, gestrichene Satz:

III. \Sp{Ist der Umfang \(s\) eines \(m\)-Ecks gegeben, so ist der Inhalt ein Maximum, wenn es gleichseitig und einem Kreise eingeschrieben, d. h. wenn es regelmässig ist.}“ Dagegen ist

\textbf{18)} \Go{or-f-S2-254}{S. 254}, Z. 16 v. o. der hieraus abgeleitete Satz (8, III.) stehen geblieben, zu dem sich die folgende Randbemerkung \Name{Steiner}'s findet:

„Da die vorigen Sätze gestrichen sind, so fehlt diesem der Grund. Man hilft sich aber durch den Satz (I.), indem gezeigt wird, dass keine Linie \(L = s\) die Schenkel von \(C\) verbinden und so grossen Inhalt begrenzen kann wie der Kreisbogen. Oder, wird in \(L\) ein Punct \(P\) angenommen, so muss immer
\[CP = CA-C\Sic{255}T\]
sein. Dann folgt der Satz (II.) und weiter der Satz (III.).“

\textbf{19)} \Go{or-f-S2-254}{S. 254}, Z. 8 v. u. An dieser Stelle findet sich in \Name{Steiner}'s Manuscript die später hinzugefügte Randbemerkung:

„Auf diese Weise scheint sich der Hauptsatz durch den Fundamentalsatz vom rechtwinkligen Dreieck allein ableiten zu lassen, wofern zunächst aus ihm der Satz über das Viereck, dessen Seiten gegeben sind, abgeleitet wird.“ (Dabei wird in Betreff des Beweises des letzteren Satzes auf \Name{R. Simson} verwiesen.)

\textbf{20)} \Go{or-f-S2-277}{S. 277}, Z. 2 v. o. Hier hat \Name{Steiner} seinem Manuscript die folgende (vom 16. Juli 1847 datirte) Bemerkung hinzugefügt:

„Heute erscheint mir diese Darstellung schlecht. Der Satz, dass die Seitenfläche \(S\) jedes schiefen Prismas gleich \(\alpha\beta.P\) ist, ist wichtig, muss hervorgehoben und unterstrichen werden. Der Beweis ist, wie ich jetzt einsehe, so zu führen:

Sei die Säule auf \(A\) senkrecht. Aus den Mitten der Seiten (\(b\)) von \(B\) seien Perpendikel gefällt auf \(A\), oder auf die Seiten (\(a\)) von \(A\). Dann ist die Seitenfläche
\[S = \Sigma(pa).\] \NFolio{S2}{735}Nun ist \(\alpha\) der Schwerpunct der Mitten von \(a\) mit Gewichten \(a\). Daher ist die aus \(\alpha\) mit den Geraden \(p\) parallel gezogene Gerade \(\alpha\beta\), multiplicirt mit der Summe aller \(a\), d. h. mit \(P\), gleich \(\Sigma(pa)\) gleich \(S\), oder
\[\alpha\beta.\Sigma(a) = \Sigma(pa).\]
Mag sich daher \(B\) um den festen Punct \(\beta\) drehen, wie es will, so bleibt \(S\) constant. Und wird \(B\) auf einen Augenblick senkrecht zu der Säule angenommen und \(A\) um \(\alpha\) gedreht, so bleibt \(S\) wieder constant, daher auch wenn \(A\) und \(B\) beide schief sind.“

\textbf{21)} \Go{or-f-S2-305}{S. 305}. Zu der die No. 72 begleitenden Note findet sich in \Name{Steiner}'s Nachlass die folgende Ausführung:

„Zu diesen Ausnahmen gehören z. B., wie ich bereits an einem andern Orte angegeben habe\Fn{Einfache Beweise der isoperimetrischen Lehrsätze (\Go{or-f-S2-91}{S. 91} dieses Bandes).}, folgende zwei: 1) wenn von den drei Winkeln \(\alpha\), \(\beta\), \(\gamma\) zwei rechte sind, und 2) wenn der eine gleich \(\frac{\pi}{2}\) und jeder der übrigen gleich \(\frac{\pi}{3}\) ist. Ausser diesen zwei Fällen hat nun Herr Stud. \Name{Clausius} noch zwei andere gefunden und zugleich gezeigt, dass weiter keine anderen möglich sind. Seine Fälle sind: 3) wenn die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\), und 4) wenn sie \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\) betragen.

In diesen vier Fällen ist die Zahl der Symmetralebenen und ihre Beziehung zu einander folgende:

1) Es seien von den drei Winkeln \(\alpha\), \(\beta\), \(\gamma\) zwei rechte, etwa \(\alpha = \beta = \frac{\pi}{2}\) und der dritte \(\gamma\) beliebig. Ist dann 1) \(\gamma\) mit \(\pi\) commensurabel, \(\gamma:\pi = 1:m\), so finden im Ganzen \(m+1\) Symmetralebenen statt, nämlich \(Z\) und ausserdem \(m\), die durch die Gerade \(z\) gehen. Und ist 2) \(\gamma\) mit \(\pi\) incommensurabel, so ist jede durch \(z\) gehende Ebene eine Symmetralebene, so dass \(z\) eine Symmetralaxe ist und \(Z\) noch eine besondere Symmetralebene. Im Falle 1) ist der Körper in seiner einfachsten Gestalt ein regelmässiges \(m\)-seitiges Prisma oder eine regelmässige symmetrische \(m\)-seitige Doppelpyramide, und im Falle 2) ein gerader Cylinder oder ein gerader symmetrischer Doppelkegel.

2) Wenn die Winkel \(\alpha\), \(\beta\), \(\gamma\) beziehlich \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{3}\) sind, so hat der Körper im Ganzen 6 Symmetralebenen, die sich zusammen in einem Puncte \(C\) und einzeln zu zweien in 3 Geraden \(G_{2}\) unter Winkeln \(\frac{\pi}{2}\), und zu dreien in 4 Geraden \(G_{3}\) unter Winkeln \(\frac{\pi}{3}\) schneiden. Die einfachste Gestalt des Körpers ist ein regelmässiges Tetraëder. Denkt man sich um den gemeinschaftlichen Punct \(C\) der sechs Symmetralebenen eine Kugelfläche beschrieben, so wird diese von jener\Sic{256} in 24 gleiche Dreiecke zerlegt, deren jedes die gegebenen Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{3}\) hat; um 6 Puncte \(P_{2}\) liegen um jeden 4, und um 8 Puncte \(P_{3}\) liegen um jeden 6 Dreiecke; die Puncte rühren beziehlich von den 3 Geraden \(G_{2}\) und den 4 Geraden \(G_{3}\) her.

3) Wenn die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) sind, hat der Körper im Ganzen 9 Symmetralebenen, die sich zu 2 in 6 Geraden \(G_{2}\), zu 3 in 4 Geraden \(G_{3}\) und \NFolio{S2}{736}zu 4 in 3 Geraden \(G_{4}\) schneiden. Die einfachsten Formen des Körpers sind der Würfel und das regelmässige Oktaeder Die um den Durchschnittspunct \(C\) der Ebenen beschriebene Kugelfläche wird von denselben in 48 gleiche Dreiecke getheilt, welche die gegebenen Winkel haben. Sie bilden ein Netz von 26 Puncten; um 12 derselben liegen um jeden 4 Dreiecke, um 8 um jeden 6, und um 6 um jeden 8 Dreiecke.

4) Wenn die Winkel \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\) sind, so hat der Körper im Ganzen 15 Symmetralebenen, die sich zu 2 in 15 Geraden \(A_{2}\), zu 3 in 10 Geraden \(A_{3}\) und zu 5 in 6 Geraden \(A_{5}\)\Sic{257} schneiden. In seiner einfachsten Form kann der Körper ein regelmässiges Dodekaeder oder ein Ikosaeder sein. Die Kugelfläche \(C\) wird von den 15 Symmetralebenen in 120 gleiche Dreiecke mit den gegebenen Winkeln zerschnitten, die ein Netz von 62 Puncten bilden, welche von den Geraden \(G_{2}\), \(G_{3}\), \(G_{5}\) herrühren; nämlich um 30 Puncte \(P_{2}\) liegen die Dreiecke zu 4, um 20 Puncte \(P_{3}\) zu 6, und um 12 Puncte \(P_{5}\) zu 10.

Ueber die drei Systeme (2), (3) und (4) sind ferner folgende Eigenschaften anzugeben:

\Sp{System 2.} Wird hier irgend ein Punct \(a\) angenommen, so entsprechen ihm zunächst vermöge der 6 Symmetralebenen 6 Puncte; diesen wieder, vermöge derselben Ebenen, 18 Puncte (mit Einschluss von \(a\)), so dass also im Ganzen 24 Puncte \(a\) in Betracht kommen, welche in Rücksicht der sechs Ebenen einander entsprechen. Die 24 Puncte haben solche Lage:

\(\alpha\)) dass sie in einer Kugelfläche \(C\) liegen und zwar homologe Puncte in den oben genannten 24 Dreiecken sind;

\(\beta\)) dass 8-mal 6 in einer Ebene liegen; die 8 Ebenen bilden ein regelmässiges Oktaeder und zerfallen in zwei Abtheilungen von 4 und 4. Die 4 Ebenen jeder Abtheilung enthalten zusammen alle 24 Puncte und bilden ein reguläres Tetraeder. Ferner liegen die Puncte zu 4 und 4 in 6 Ebenen, und diese bilden einen Würfel; die durch je 4 der Puncte bestimmten Vierecke sind Rechtecke; diese 6 und die vorigen 8 Ebenen begrenzen einen Körper, der die 24 Puncte zu Ecken hat, und dessen Flächen 6 Rechtecke und 8 Sechsecke sind. Die 8 Sechseckebenen sind paarweise zu den 4 Geraden \(G_{3}\) senkrecht und somit unter sich parallel, die 6 Rechteckebenen sind paarweise zu den 3 Geraden \(G_{2}\) senkrecht und mithin ebenfalls unter sich parallel.

Eine Ebene schneidet das ganze Symmetralsystem in einem vollständigen Viereck. Die Ecken desselben (\(P_{3}\)) stammen von den 4 Axen \(A_{3}\Sic{258}\), und die Durchschnittspuncte der Gegenseiten (\(P_{2}\)) von den drei Axen \(G_{3}\Sic{259}\) her. Die Ebene wird durch die Seiten des Vierecks in 18 Theile getheilt, wovon 6 begrenzt sind. Die 24 Puncte \(a\) liegen in 12 durch \(C\) gehenden Strahlen, diese treffen die Ebene in 12 Puncten \(\alpha\); in jedem der 6 begrenzten Theile liegt einer, und die andern fallen in 6 der 18\Sic{260} unbegrenzten Theile. Die 12 Puncte \(\alpha\) haben bestimmte harmonische Abhängigkeit von einander in Rücksicht der 6 Seiten des Vierecks, so dass mit dem einen die 11 anderen gegeben sind; die Construction ergiebt sich z. B. mittelst der 6 Puncte \(\beta\), in welchen die Ebene von den 6 Strahlen \(b\) geschnitten wird, die in \(C\) auf den 6 Symmetralebenen senkrecht stehen. Diese sechs Strahlen sind den Kanten des regelmässigen Tetraeders, welches durch das System bestimmt wird, parallel; sie liegen also zu 3 in 4 Ebenen (sind deren Durchschnitte) und schneiden sich unter Winkeln \(\frac{\pi}{3}\) und ausserdem noch paarweise unter Winkeln \(\frac{\pi}{2}\). Im Ferneren sind die Strahlen \(b\) identisch mit den Kantenaxen des Würfels und des Oktaeders, auch sind sie die \NFolio{S2}{737}Polarlinien der 6 Symmetralebenen, auf denen sie senkrecht stehen; ebenso sind die 6 Puncte \(\beta\) (oder das vollständige Vierseit, dessen Ecken sie sind) die Pole der Seiten des vorgenannten Vierecks. Die 4 Ebenen, in welchen die 6 Strahlen \(b\) zu 3 liegen, stehen auf den obigen 4 Axen oder Geraden \(G_{3}\) senkrecht; letztere sind beim Würfel die Eckaxen und beim Tetraeder\Sic{261} die Flächenaxen; die 3 Geraden \(G_{2}\) sind beziehlich das Umgekehrte.

\Sp{System 3.} Eine Kugel um \(C\) wird hier in 48 gleiche Dreiecke mit den gegebenen Winkeln \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\) getheilt; um 6 Puncte \(P_{4}\) liegen die Dreiecke zu 8, um 8 Puncte \(P_{3}\) zu 6 und um 12 Puncte \(P_{2}\) zu 4; diese Puncte kommen von den Geraden \(G_{2}\), \(G_{3}\), \(G_{4}\) her. Jeder angenommene Punct \(a\) gehört zu einem System von 48 Puncten, welche einander in Bezug auf die 9 Symmetralebenen entsprechen, allemal in einer Kugelfläche liegen und homologe Puncte in den 48 Dreiecken sind. Gemäss den 26 Puncten \(P_{4}\), \(P_{3}\), \(P_{2}\) liegen von den 48 Puncten \(a\): \(\alpha\)) 6-mal 8, \(\beta\)) 8-mal 6 und \(\gamma\)) 12-mal 4 in einer Ebene. Die 6 Ebenen (\(\alpha\)) bilden einen Würfel, die 8 Ebenen (\(\beta\)) ein Oktaeder und die 12 Ebenen (\(\gamma\)) ein Rhombendodekaeder. Ferner: die (\(\alpha\)) bilden mit den (\(\beta\)) einen 14-Flächner, begrenzt von 6 Quadraten und 8 regelmässigen Dreiecken, die (\(\alpha\)) mit den (\(\gamma\)) einen 18-Flächner (6 Quadrate und 12 Sechsecke), die (\(\beta\)) mit den (\(\gamma\)) einen 20-Flächner (8 Dreiecke und 12 Sechsecke) und endlich die (\(\alpha\)), (\(\beta\)), (\(\gamma\)) zusammengenommen einen 26-Flächner (6 Achtecke, 8 Sechsecke und 12 Vierecke). Damit hat man 7 verschiedene Polyeder erhalten.

Die Ebenen (\(\beta\)) und (\(\gamma\)) können abwechselnd und nur zur Hälfte genommen werden (Hemiedrie). 4 Ebenen (\(\beta_{1}\)) bilden das Tetraeder, 6 Ebenen (\(\gamma_{1}\)) das Hexaeder; die 4 Ebenen (\(\beta_{1}\)) mit den 6 Ebenen (\(\alpha\)) eine vorkommende Krystallgestalt, ebenso (\(\gamma_{1}\)) mit (\(\alpha\)); (\(\gamma_{1}\)) mit (\(\beta_{1}\)); (\(\beta_{1}\)), (\(\gamma_{1}\)) und (\(\alpha\)); (\(\beta_{1}\)) mit (\(\gamma\)); (\(\beta\)) mit (\(\gamma_{1}\)); (\(\beta_{1}\)) mit (\(\alpha\)) und (\(\gamma\)); (\(\gamma_{1}\)) mit (\(\beta\)) und (\(\alpha\)).

Die 9 Symmetralebenen zerfallen in 2 Abtheilungen von 3 Ebenen \(A\) und 6 Ebenen \(B\). Wird insbesondere der Punct \(a\) in einer Ebene \(A\) angenommen, so entstehen nur 24 Puncte \(a\); gemäss den Puncten \(P_{4}\), \(P_{3}\) liegen 6-mal 4 und 8-mal 6 in einer Ebene \(\alpha\) oder \(\beta\); diese Ebenen bilden einen Körper, begrenzt von 6 Quadraten \(\alpha\) und 8 Sechsecken \(\beta\). Wird \(\alpha\Sic{262}\) in einer Ebene \(B\) angenommen, so kann es auf zwei Arten geschehen: zwischen \(P_{3}\) und \(P_{2}\) oder zwischen \(P_{3}\) und \(P_{4}\); in beiden Fällen giebt es 24 Puncte \(a\). Im ersten Falle liegen 6-mal 8 in einer Ebene \(\alpha\) und 8-mal 3 in \(\beta\), die 12 Ebenen \(\gamma\) verschwinden wie vorhin. Im zweiten Falle liegen 6-mal 4 in \(\alpha\), 8-mal 3 in \(\beta\) und 12-mal 4 in \(\gamma\). Fällt endlich \(a\) in \(P_{2}\), so giebt es nur 12 Puncte \(a\), und sie liegen 6-mal 4 in \(\alpha\) und 8-mal 3 in \(\beta\); diese \(6+8\) Ebenen \(\alpha\), \(\beta\) bilden einen Körper, der ein \Sp{enteckter} Würfel oder ein entecktes Oktaeder ist.

Die unter den 48 sphärischen Dreiecken liegenden ebenen Dreiecke bilden den 48-Flächner (Hexakisoktaeder). An jeder Kante \(P_{3}P_{4}\) liegen zwei Dreiecke, die zwei Puncte \(P_{2}\) zu Spitzen haben; lässt man die beiden \(P_{2}\) sich gleichmässig heben, bis die Dreiecke in einer Ebene liegen, so bilden sie ein gleichschenkliges Viereck \(P_{3}P_{2}P_{4}P_{2}\); die kleineren Schenkel liegen an \(P_{3}\), die grösseren an \(P_{4}\). Dadurch entsteht ein Krystall mit 6, 8 und 12 Ecken \(P_{4}\), \(P_{3}\) und \(P_{2}\) und mit 24 Flächen \(g\), welche gleichschenklige Vierecke sind; er ist nicht mehr einer Kugel eingeschrieben, wohl aber umschrieben. Das System der 24 Grenzflächen \(g\), mit den früheren combinirt, giebt verschiedene vorkommende Krystallformen.

Lässt man ferner je zwei Dreiecke, die an eine Kante \(P_{2}P_{4}\) stossen, in eine Ebene fallen (in \Sp{ein} Dreieck übergehen), so kommen die Ecken \(P_{2}\) in Kanten zu \NFolio{S2}{738}liegen und verschwinden, so dass der Krystall \(6+8\) Ecken und 24 Dreiecke als Flächen hat (Tetrakishexaeder). Fallen je zwei Dreiecke an den Kanten \(P_{2}P_{3}\) in eine Ebene (in \Sp{ein} Dreieck), so verschwinden wieder die Ecken \(P_{2}\) und es entsteht das Triakisoktaeder mit 6 sechskantigen\Sic{263} und 8 dreikantigen Ecken und 24 dreieckigen Flächen. --- Fixirt man von den 8 dreikantigen Ecken 4 abwechselnde und hält ihre 12 Flächen fest, so werden diese gleichschenklige Vierecke, und der Krystall ist das Trapezoiddodekaeder mit 14 Ecken (4 und 4 dreikantige und 6 vierkantige).

\Sp{System 4.} In diesem System sind von den 15 Axen \(G_{2}\) 5-mal 3 zu einander senkrecht. Nämlich die Kanten des Dodekaeders stehen sich paarweise gegenüber und sind parallel; dabei giebt es 5-mal 3 Paare, die zu einander rechtwinklig sind, und ebenso die ihnen zugehörigen 3 Axen \(G_{2}\). Also lassen sich dem Dodekaeder 5 Oktaeder einschreiben, deren Ecken in den Mitten der Kanten liegen.

An jeder Kante \(K\) des Dodekaeders liegen 4 Flächen; zwei haben sie zu Seiten. Die der Kante zunächst liegenden Ecken oder Diagonalen in den 4 Flächen bilden ein Quadrat; die 6 Quadrate der 3 Paar zugeordneten Kanten bilden einen Würfel. Folglich lassen sich dem Dodekaeder 5 Würfel einschreiben, deren Ecken in den seinigen liegen; und folglich bilden die 10 Diagonalen des Dodekaeders 5-mal die 4 Diagonalen des Würfels.

Jede der 6 Axen \(G_{5}\) steht auf zwei gegenüberliegenden parallelen Flächen senkrecht; die Mittelebene zwischen den letzteren geht durch die Mitten von 5 Paar Gegenkanten, also durch 5 Axen \(G_{2}\), auf denen somit jene Axe \(G_{5}\) senkrecht steht. Also liegen die 15 \(G_{2}\) zu 5 in 6 Ebenen und sind senkrecht zu den 6 Axen \(G_{5}\). (Da das regelmässige 5-Eck keinen eigentlichen Mittelpunct hat, so sind auch die \(G_{5}\) keine eigentlichen Axen. --- Sollte hierin vielleicht der Grund liegen, warum das Dodekaeder und Ikosaeder keine Krystallformen sind?!). --- Wird das ganze System von Ebenen und Axen als Büschel von einer Ebene geschnitten, so geben die genannten 6 Ebenen 6 Gerade, die sich in 15 Puncten \(P_{2}\) schneiden, welche den 15 Geraden \(G_{2}\) entsprechen. In Bezug auf ein elliptisches Involutionsnetz sind von diesen 15 Puncten \(P_{2}\) 5-mal 3 einander polar zugeordnet, so wie die 15 Strahlen \(G_{2}\). Die 6 Axen \(G_{5}\) geben 6 Puncte \(P_{5}\), welche die Pole jener 6 Geraden sind. In jedem elliptischen Involutionsnetz muss es demnach unendlich viele solcher geschlossenen Systeme von 5-mal 3 zugeordneten Puncten geben, wovon jedes mit dem Dodekaeder oder Ikosaeder übereinstimmt, resp. seine Natur andeutet und die gegenseitige Lage seiner Axen angiebt. Daher sind auch durch je drei zugeordnete Puncte die 4-mal drei übrigen bestimmt, oder es finden nur \Sp{zwei} verschiedene Systeme statt, was man am Dodekaeder leicht anschauen kann, indem die Kanten den Axen \(G_{2}\) parallel sind. Die Kante im Endpuncte einer Axe kann also in der That nur zweierlei Richtung haben, die der einen oder anderen zugeordneten Axe parallel sein muss. (Wie sind aber die 4-mal drei übrigen Puncte zu finden? ---)

\Head{\HeadMark{II49-h6242}{Ueber einige stereometrische Sätze}Ueber einige stereometrische Sätze.}
\textbf{22)} \Go{or-f-S2-316}{S. 316}, Gl. (14) muss es heissen
\[H\gamma \text{ statt } \frac{2}{3}H\gamma.\]

\Go{or-f-S2-317}{S. 317}, Z. 3 v. o. muss der Formel für \(k\) noch hinzugefügt werden
\[+\frac{2}{3}H\gamma.\]

\Head{\HeadMark{II49-h6245}{Geometrische Lehrsätze}Geometrische Lehrsätze.}
\textbf{23)} \Go{or-f-S2-371}{S. 371}, Z. 7 v. o. Nach \Name{Hesse} (\Name{Crelle}'s Journal, XXVI, S. 175) liegen von den 27 Puncten \(P\) nicht 108-mal drei, sondern nur 81-mal drei in einer geraden Linie.

\NFolio{S2}{739}\Head{\HeadMark{II49-h6247}{Sätze über Curven zweiter und dritter Ordnung}Sätze über Curven zweiter und dritter Ordnung.}
\textbf{24)} \Go{or-f-S2-377}{S. 377}, Z. 12 v. o. Die Gruppirung der 9 Osculationspuncte, \(3R+6J\), ist keine andere wie der neun Wendepuncte einer Curve dritter Ordnung; die vier Systeme \(K_{1}\) entsprechen den syzygetischen Dreiecken, und von diesen hat bekanntlich eines drei, eines nur eine, und die beiden anderen gar keine reellen Seiten. Hiernach würden die \Name{Steiner}'schen Behauptungen einer Berichtigung bedürfen. Dasselbe gilt von den \Go{or-f-S2-380}{S. 380} unter (III) stehenden Sätzen, sowie von der Behauptung, dass der Schlusssatz (2) auch umgekehrt gelte.

\Head{\HeadMark{II49-h6249}{Elementare Lösung einer geometrischen Aufgabe u. s. w}Elementare Lösung einer geometrischen Aufgabe u. s. w.}
\textbf{25)} \Go{or-f-S2-417}{S. 417}, Z. 8 v. u. Die hier angegebene Zahl (7776) von Kegelschnitten, welche fünf gegebene Kegelschnitte berühren, ist nicht richtig, da uneigentliche Lösungen mitgezählt sind; sie ist vielmehr 3264. (Vgl. \Name{Clebsch-Lindemann}, Vorlesungen über analyt. Geometrie, Band 1, \Go{or-f-S1-403}{S. 403}.)

Zu dieser Abhandlung findet sich in \Name{Steiner}'s Nachlass der folgende Zusatz:

„§. II, 7, \(\alpha\). Mit diesem Satze stehen die nachfolgenden Aufgaben im Zusammenhange.

1) Der Winkel \(a\) an der Spitze eines Dreiecks (Taf. XXIII \Go{or-fig-II49.4}{Fig. 4}) ist in fester Lage gegeben und ein Punct \(\alpha\) in der Grundlinie \(bc\); letztere so zu bestimmen, dass der Umfang ein \Sp{Minimum} wird.

\Figs{\OneFig{II49.4}{4}}
Lösung: \Sp{Die Halbirungslinien der Winkel \(b\) und \(c\) und das Perpendikel in \(\alpha\) auf \(bc\) müssen sich in einem Puncte \(A\) treffen.}

2) Um ein gegebenes Dreieck \(\alpha\beta\gamma\) ein anderes \(abc\) vom kleinsten Umfange zu beschreiben.

3) Ist ein beliebiges Dreieck \(abc\) gegeben, so giebt es ein bestimmtes anderes \(\alpha\beta\gamma\), dem es umschrieben ist, so dass es unter allen demselben umschriebenen den kleinsten Umfang hat, und dieses Dreieck \(\alpha\beta\gamma\) ist leicht zu finden.

4) Wenn die Grundlinie \(bc\) eines Dreiecks \(abc\) (Taf. XXIII \Go{or-fig-II49.5}{Fig. 5}) in einer festen Geraden \(G\), die Spitze in einer festen Geraden \(H\) liegen und die Schenkel \(ab\) und \(ac\) resp. durch zwei feste Puncte \(\gamma\) und \(\beta\) gehen sollen, unter welchen Bedingungen ist dann der Umfang ein Minimum?

\Figs{\OneFig{II49.5}{5}}
Lösung: Die Halbirungsstrahlen der Aussenwinkel bei \(a\) und \(b\) müssen sich mit dem Perpendikel in \(\gamma\) auf \(ab\) in einem und demselben Puncte treffen; ebenso verhält es sich für die andere Seite \(ac\). Denn dadurch ist auch in der Grundlinie \(bc\) ein Punct \(\alpha\) bestimmt, so dass \(abc\) als dem \(\alpha\beta\gamma\) umschrieben überhaupt den kleinsten Umfang hat. --- (Die Lösung ist allerdings nicht allgemein, weil durch Annahme von \(G\), \(H\) und \(\beta\) der Punct \(\gamma\) schon bestimmt wird.)“

\Head{\HeadMark{II49-h6259}{Aufgaben und Lehrsätze}Aufgaben und Lehrsätze.}
\textbf{26)} \Go{or-f-S2-442}{S. 442}, Z. 3. Hier heisst es in \Name{Steiner}'s Manuscript: „Fielen nur in jeden Wendepunct 8 der gedachten Puncte, so blieben noch 132 eigentliche Lösungen übrig; fallen aber 9 oder 10 in jeden, so finden nur 108 oder 84 eigentliche Lösungen statt.“

\Head{\HeadMark{II49-h6261}{Neue Bestimmungsarten der Curven zweiter Ordnung}Neue Bestimmungsarten der Curven zweiter Ordnung.}
\textbf{27)} \Go{or-f-S2-454}{S. 454}, Z. 3 v. o. Auch hier wären die beiden Fälle zu unterscheiden gewesen. Im ersten Falle wird \(l\) bestimmt durch die Proportion
\[l:AB = \beta:\gamma,\] \NFolio{S2}{740}während man im anderen Falle
\[l:AB = \gamma:\alpha\Sic{264}\]
hat.

\Go{or-f-S2-461}{S. 461}, §. 6. Die Formeln für \(\lambda\), \(\lambda_{1}\), \(\lambda_{2}\) sind nicht richtig; sie müssen lauten:
\[\begin{aligned} \lambda^{2} &= \frac{\mathfrak{d}}{2\mathfrak{ab}}(2\mathfrak{abd}-\mathfrak{a}a^{2}+\mathfrak{b}b^{2}-\mathfrak{d}d^{2}), \\ \lambda_{1}^{2} &= \frac{\mathfrak{b}}{2\mathfrak{ad}}(2\mathfrak{abd}-\mathfrak{a}a^{2}+\mathfrak{b}b^{2}-\mathfrak{d}d^{2}), \\ \lambda_{2}^{2} &= \frac{\mathfrak{a}}{2\mathfrak{bd}}(2\mathfrak{abd}-\mathfrak{a}a^{2}+\mathfrak{b}b^{2}-\mathfrak{d}d^{2}). \end{aligned}\]

\Go{or-f-S2-464}{S. 464} (Nr. 3). Diese Proportion muss heissen
\[\alpha^{2}:\beta^{2} = yB:yA,\]
wonach auch die übrigen zu berichtigen sind.

\Go{or-f-S2-466}{S. 466} Z. 6 v. u. Der Kreis \(B_{y}^{2}\) ist gar nicht reell, da er von allen Geraden, die durch \(A\) gehen, in imaginären (Brenn-) Puncten geschnitten wird.

\Head{\HeadMark{II49-h6266}{Allgemeine Betrachtungen über einander doppelt berührende Kegelschnitte}Allgemeine Betrachtungen über einander doppelt berührende Kegelschnitte.}
\textbf{28)} \Go{or-f-S2-473}{S. 473}, Z. 5 v. u. Gegen das hier Gesagte ist zu bemerken, dass der ausserhalb \(X_{1}\) liegende Punct \(m\) nicht Pol von \(X_{1}\) in Bezug auf \(X\) sein kann, weil \(X_{1}\) Tangente von \(X^{2}\) ist (vgl. \Go{or-f-S2-472}{S. 472}, II, 2). Aus ähnlichen Gründen kann auch der Satz auf

\Go{or-f-S2-475}{S. 475}, Z. 19 v. u. nicht richtig sein.

\Go{or-f-S2-481}{S. 481}, Nr. (2). Auch hier giebt es wie in 3) nur vier Lösungen, wenn man in beiden Fällen die degenerirenden Kegelschnitte nicht mitzählt.

\Head{\HeadMark{II49-h6270}{Allgemeine Eigenschaften der algebraischen Curven}Allgemeine Eigenschaften der algebraischen Curven.}
\textbf{29)} \Go{or-f-S2-495}{S. 495}, Formel (3). Hier musste
\[3g(g-2) \text{ statt } 3g(g-1)\]
gesetzt werden.

\Head{\HeadMark{II49-h6272}{Ueber algebraische Curven, die einen Mittelpunct haben}Ueber algebraische Curven, die einen Mittelpunct haben.}
\textbf{30)} \Go{or-f-S2-504}{S. 504}, Z. 11 v. u. Hier ist
\[\nu(\nu+1)-1 \text{ statt } \nu(\nu+1)\]
gesetzt worden, sowie

\Go{or-f-S2-505}{S. 505}, Z. 13 v. o.
\[\frac{1}{2}m(m+4) \text{ statt } \frac{1}{2}m(m+2)\]
und
\[\frac{1}{2}[m(m+4)-1] \text{ statt } \frac{1}{2}[m(m+2)+1].\]
(Die unrichtigen Formeln scheinen auf einem blossen Schreibfehler zu beruhen, die Ausdrücke in den Zeilen 16 und 17 auf \Go{or-f-S2-505}{S. 505} sind wieder richtig.)

\Go{or-f-S2-521}{S. 521}, Z. 9 v. u. ist
\[\mathfrak{R} \text{ statt } R\]
gesetzt.

\Go{or-f-S2-537}{S. 537}, Z. 15 v. o. musste
\[J^{9} \text{ in } J^{6}\]
geändert werden.

\NFolio{S2}{741}\Go{or-f-S2-557}{S. 557}, Z. 10 v. u. Hier ist gesetzt worden:

\Center{welche die Basis in \(a\) (statt in \(P\)) berührt.}
\Head{\HeadMark{II49-h6279}{Ueber die Doppeltangenten der Curve vierten Grades}Ueber die Doppeltangenten der Curve vierten Grades.}
\textbf{31)} \Go{or-f-S2-610}{S. 610}, VII. Da durch 20 Puncte stets eine Curve fünften Grades gelegt werden kann, so ist der hier aufgestellte Satz nichtssagend. Dasselbe gilt von den Sätzen (VIII, IX) auf \Go{or-f-S2-611}{S. 611}.

\Head{\HeadMark{II49-h6281}{Zwei specielle Flächen vierter Ordnung}Zwei specielle Flächen vierter Ordnung.}
\textbf{32)} Die unter (I.) besprochene Fläche ist diejenige, welche man gegenwärtig die „\Sp{\Name{Steiner}'sche Fläche}“ zu nennen gewohnt ist. \Name{Steiner} hatte sich mit derselben besonders während seines Aufenthalts in Rom (1844) beschäftigt, und pflegte deshalb von ihr als seiner „Römerfläche“ zu reden, hat aber niemals etwas darüber veröffentlicht. Es waren ihm nämlich Zweifel darüber geblieben, ob die Fläche, wie er durch Betrachtungen, die ihm selbst nicht genügten, gefunden hatte, wirklich vom vierten, und nicht etwa vom sechsten Grade sei. Möglicherweise nämlich, meinte er, könne der Durchschnitt der Fläche mit jeder ihrer Tangentialebenen aus zwei reellen und einem beständig imaginär bleibenden Kegelschnitt bestehen, so dass die Fläche, wie er sich ausdrückte, von einem „Gespenst“ begleitet wäre. Dass er über diesen Punct mit den ihm gewohnten Betrachtungsweisen nicht in's Klare zu kommen vermochte, verdross ihn so sehr, dass er lange Zeit sich nicht entschliessen konnte, einem Analytiker die Sache zur Prüfung vorzulegen. Erst etwa ein Jahr vor seinem Tode sprach er mit mir über seine Fläche und ersuchte mich, was er darüber gefunden, analytisch zu verificiren. Dies war nicht schwierig. Sind
\[\varphi_{1} = 0, \quad \varphi_{2} = 0, \quad \varphi_{3} = 0\]
die Gleichungen dreier Flächen zweiter Ordnung, die durch sieben gegebene Puncte gehen, in gewöhnlichen Coordinaten, so hat jede andere, durch dieselben Puncte gehende Fläche gleicher Ordnung die Gleichung
\[\lambda\varphi_{1}+\mu\varphi_{2}+\nu\varphi_{3} = 0,\]
wo \(\lambda\), \(\mu\), \(\nu\) veränderliche Parameter bedeuten. Nach dem Satze, von welchen\Sic{265} \Name{Steiner} ausgeht --- der übrigens schon früher von \Name{O. Hesse} (\Name{Crelle}'s Journal Band 18, Seite 110) gefunden und analytisch bewiesen worden war --- gehört nun zu jeder solchen Fläche in Beziehung auf eine gegebenen\Sic{266} Fläche \(F_{0}^{2}\) und einen auf dieser angenommenen festen Punct \(A\) ein Pol; für die Coordinaten (\(x\), \(y\), \(z\)) desselben ergeben sich Ausdrücke von der Form
\[x = \frac{F_{1}(\lambda, \mu, \nu)}{F(\lambda, \mu, \nu)}, \quad y = \frac{F_{2}(\lambda, \mu, \nu)}{F(\lambda, \mu, \nu)}, \quad z = \frac{F_{3}(\lambda, \mu, \nu)}{F(\lambda, \mu, \nu)},\]
wo \(F\), \(F_{1}\), \(F_{2}\), \(F_{3}\) ganze und homogene Functionen zweiten Grades von \(\lambda\), \(\mu\), \(\nu\) bedeuten, und es lassen sich dann aus diesen Ausdrücken die im Text angegebenen Eigenschaften der \Name{Steiner}'schen Fläche mit Leichtigkeit ableiten.

\Name{Steiner} hat von dem, was ich damals für ihn aufschrieb, keinen Gebrauch gemacht. Als aber nicht lange nachher mein Freund \Name{Kummer} bei einer Untersuchung „über Flächen vierten Grades, auf welchen Schaaren von Kegelschnitten liegen“ die in Rede stehende merkwürdige Fläche ebenfalls entdeckt hatte, theilte ich ihm mit, was ich von \Name{Steiner} darüber erfahren. Hierauf sich beziehend hat Herr \Name{Kummer}, als er (am 16. Juli 1863) die genannte Abhandlung in der Akademie las, die Fläche als eine von \Name{Steiner} entdeckte bezeichnet, wodurch ich veranlasst \NFolio{S2}{742}wurde, was ich von \Name{Steiner}'s auf dieselbe sich beziehenden Untersuchungen wusste, noch in derselben Akademie-Sitzung vollständig mitzutheilen. Seitdem haben sich die Geometer vielfach mit der \Name{Steiner}'schen Fläche beschäftigt, ausser \Name{Kummer} namentlich \Name{Schröter}, \Name{Cremona}, \Name{Clebsch}. Die kurze Notiz, welche ich über dieselbe in diese Ausgabe der \Name{Steiner}'schen Werke aufnehmen zu müssen geglaubt habe, stimmt im Wesentlichen mit der in dem Monatsbericht der Berliner Akademie vom Jahre 1863 (\Go{or-f-S2-337}{S. 337}) von mir gegebenen überein; die geringen Abweichungen haben ihren Grund darin, dass ich damals aus der Erinnerung referirte, jetzt aber mich genau an die erwähnte, für \Name{Steiner} gemachte Aufzeichnung halten konnte.

Die unter (II.) mitgetheilte Aufgabe wurde mir von \Name{Steiner} bei Gelegenheit einer von ihm unternommenen Untersuchung über confocale Flächen zweiten Grades vorgelegt (1860). Indem ich die Gleichung der definirten Fläche herleitete, fand ich, dass sie in dem Falle, wo sie wirklich vom vierten Grade ist, nämlich, wenn die gegebene Fläche zweiten Grades einen Mittelpunct hat, ohne eine Kegelfläche zu sein, mit Hülfe einer zweiten Fläche desselben Grades, die zu der gegebenen in naher Beziehung steht, ebenso geometrisch construirt werden kann wie die \Name{Fresnel}sche Wellenfläche durch Vermittelung eines Ellipsoides. Hat die gegebene Fläche zweiten Grades keinen Mittelpunct, oder ist sie eine Kegelfläche, so ist die von \Name{Steiner} definirte Fläche von niedrigerem als dem vierten Grade.

Um alle Fälle zu umfassen, werde die Gleichung der gegebenen Fläche, bezogen auf ein orthogonales Axensystem, in der Form
\[F = Ax^{2}+By^{2}+Cz^{2}+2A_{1}x+2B_{1}y+2C_{1}z+D = 0\]
angenommen. Setzt man dann
\[\begin{aligned} G &= (B+C)(Ax^{2}+2A_{1}x)+(C+A)(By^{2}+2B_{1}y)+(A+B)(Cz^{2}+2C_{1}z) \\ &\quad +(A+B+C)D-A_{1}^{2}-B_{1}^{2}-C_{1}^{2}, \\ H &= BC(Ax^{2}+2A_{1}x)+CA(By^{2}+2B_{1}y)+AB(Cz^{2}+2C_{1}z) \\ &\quad +(BC+CA+AB)D-(B+C)A_{1}^{2}-(C+A)B_{1}^{2}-(A+B)C_{1}^{2}, \\ K &= ABCD-BCA_{1}^{2}-CAB_{1}^{2}-ABC_{1}^{2}; \end{aligned}\]
so ist die Gleichung der gesuchten Fläche:
\[GH-KF = 0.\]

In dem angegebenen allgemeinen Falle kann man
\[A_{1} = B_{1} = C_{1} = 0, \quad D = -1\]
annehmen; setzt man dann
\[\alpha = \frac{1}{B}+\frac{1}{C}, \quad \beta = \frac{1}{C}+\frac{1}{A}, \quad \gamma = \frac{1}{A}+\frac{1}{B},\]
so erhält die Gleichung der Fläche die Form:
\[(x^{2}+y^{2}+z^{2})(\alpha x^{2}+\beta y^{2}+\gamma z^{2})-\alpha(\beta+\gamma)x^{2}-\beta(\gamma+\alpha)y^{2}-\gamma(\alpha+\beta)z^{2}+\alpha\beta\gamma = 0;\]
die Fläche ist also, wenn \(A\), \(B\), \(C\) alle drei positiv sind, eine \Name{Fresnel}'sche Wellenfläche, und lässt sich auch in den übrigen Fällen in ähnlicher Weise, wie diese, construiren.

\ShortRule
\Head{\HeadMark{II49-h6288}{Schlussbemerkung}Schlussbemerkung.}
In den Abhandlungen des vorliegenden zweiten Bandes findet sich eine solche Ueberfülle ohne Beweis ausgesprochener Sätze, dass bei der Revision, wenn dieselbe nicht eine unverhältnissmässig lange Zeit in Anspruch nehmen sollte, von vornherein auf eine eingehende Prüfung ihrer Richtigkeit verzichtet werden musste. Namentlich \NFolio{S2}{743}gilt dies in Betreff der auf die allgemeine Theorie der algebraischen Curven und Flächen sich beziehenden Untersuchungen, von deren Ergebnissen \Name{O. Hesse} gesagt hat, dass sie gleich den \Name{Fermat}'schen Sätzen für die Mit- und Nachwelt Räthsel seien. Aber selbst in den am sorgfältigsten ausgearbeiteten Abhandlungen, von denen ich die auf den Krümmungsschwerpunct ebener Curven sich beziehende und die über das Maximum und Minimum handelnden hervorhebe, haben sich an zahlreichen Stellen gegen einzelne Sätze Bedenken geltend gemacht, die in den vorstehenden Anmerkungen, wenn aus denselben nicht ein ausführlicher Commentar werden sollte, nicht alle zur Sprache gebracht werden konnten. Der Leser möge z. B. aus der Note (15) ersehen, welche Erörterungen ein Irrthum bei einem sehr einfachen Satze, wenn derselbe vollständig aufgeklärt werden sollte, nöthig machte. Ebenso hatten mir die auf \Go{or-f-S2-71}{S. 71} unter Nr. 13 gegebenen Sätze, welche die wesentlichsten Irrthümer enthalten, zu einer Note Veranlassung gegeben, die ich zurückgelegt habe, weil daraus ein kleiner Aufsatz über Fusspunctencurven geworden war. Welche Arbeit aber die Revision der in diesem Bande enthaltenen Abhandlungen trotz der angegebenen Beschränkung gemacht hat, möge man daraus entnehmen, dass allein die von Herrn \Name{Kiepert} mir zugestellten Notizen 34 Folio-Seiten umfassen. Von den bemerkten Ungenauigkeiten beruhten die meisten allerdings auf blossem Versehen, oder waren nur stylistische, und sind deshalb die gemachten Aenderungen in den Anmerkungen nicht angegeben worden, was vielmehr, wie im ersten Bande, nur da geschehen ist, wo eine Vergleichung des ursprünglichen Textes mit dem Neudruck den Grund der Aenderung nicht sofort würde erkennen lassen. Konnte ein bemerkter Irrthum --- wie z. B. der in Note 23) bezeichnete --- durch Hinweisung auf eine spätere Arbeit eines anderen Geometers berichtigt werden, so ist dies geschehen.

\Right{W.}
\ShortRule
\Head{\HeadMark{II49-h6292}{Nachträgliche Berichtigungen zum ersten Bande}Nachträgliche Berichtigungen zum ersten Bande.}
\Go{or-f-S2-11}{S. 11}, VIII. Hier müsste es heissen:

\noindent „besteht aus drei Curven zweiten Grades“ statt „ist eine ebene Curve zweiten Grades“. Darauf hat schon \Name{Magnus} (Sammlung von Aufgaben und Lehrsätzen aus der analytischen Geometrie des Raumes, \Go{or-f-S2-332}{S. 332}\Sic{267} aufmerksam gemacht.

S. 14, Z. 5. Es ist zu lesen

\Center{\Go{or-f-S2-271}{S. 271} statt 270.}
\Go{or-f-S2-103}{S. 103}, Z. 6 ist fälschlich (nach \Name{Legendre}) Nova acta Petropolitana statt Acta Petropol. 1781, I, \Go{or-f-S2-112}{S. 112} citirt worden, wie bereits \Name{Baltzer} (Elemente der Mathematik, II, fünftes Buch, Sphärik) angemerkt hat.

\Go{or-f-S2-128}{S. 128}, 10. Lehrsatz. Hier hätte auf \Go{or-f-S2-454}{S. 454} verwiesen werden müssen, wegen der dort von \Name{Steiner} unter (78) angegebenen Correctur des Satzes.

\Go{or-f-S2-527}{S. 527}, Anmerkung 25) ist zu lesen

\Center{musste statt muss.}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Steiner-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}\VolumeStart{I0}{Volume I, 1826--1833}
\UnitStart{I0}{PREFACE}{Preface}
\Source{Weierstrass, preface to volume I, 1881}
\PaperTitle{\NFolio{S1}{VII}Editor's Preface.}
This first volume of the collected works of \Name{Jacob Steiner}, which I undertook to edit at the request of the Academy of Sciences\Fn{Cf. the preface to the first volume of \Name{Jacobi}'s works, appearing at the same time.}, contains the great geometer's papers published in the years 1826--1833, in chronological order; the second volume will contain those published later.

Each paper was carefully revised before printing and, where the manuscript was still available, compared with it. The errors found in the process, whether slips in printing or writing, lapses of grammar or style, or even errors of substance, were corrected without comment wherever this could be done without materially altering the text. In the notes at the end of the volume, however, the reader will find all the passages that seemed to call for a correction of substance or an explanation.

Professor \Name{Schröter} revised the ``Systematische Entwickelung'' and the ``Geometrische Constructionen''; \NFolio{S1}{VIII}Professor \Name{Kiepert} revised the remaining papers in this volume. I owe both gentlemen my warmest thanks for the readiness with which they took on this by no means easy task and the extraordinary care with which they carried it out, and also for the substantial help they gave me in correcting the proofs and preparing the plates of figures, most of which were newly drawn.

\Sp{Berlin}, November 28, 1880.

\Right{\Name{Weierstrass.}}
\selectlanguage{english}\frenchspacing
\UnitStart{I1}{No. 1}{1. Some Geometric Theorems (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~38--52}
\PaperTitle{\NFolio{S1}{3}Some Geometric Theorems.}
\Head{\SecKey{I1-s1}1.}
The following theorem is proved in \Name{Gergonne}'s Annalen der Mathematik:

``If the three straight lines \(Aa\), \(Bb\), \(Cc\) (\Go{en-fig-I1.1}{Fig. 1}) that join the vertices of two triangles \(ABC\), \(abc\) lying in the same plane in pairs meet at one and the same point \(S\), then the three points of intersection \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\), at which the corresponding sides \(AB\) and \(ab\), \(BC\) and \(bc\), \(CA\) and \(ca\) cross in pairs, lie on a straight line.'' And conversely:

\Figs{\OneFig{I1.1}{1}}
``If the points of intersection \(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\), at which the sides of two triangles \(ABC\), \(abc\) lying in the same plane cross in pairs, lie on a straight line, then the three straight lines \(Aa\), \(Bb\), \(Cc\) that join the corresponding vertices of the two triangles in pairs meet at one and the same point \(S\).''

\Head{\SecKey{I1-s2}2.}
There is an analogous theorem in space, from which several interesting consequences can be drawn, namely:

``If the four straight lines \(Aa\), \(Bb\), \(Cc\), \(Dd\) (\Go{en-fig-I1.2}{Fig. 2}) that join the vertices of any two tetrahedra \(ABCD\), \(abcd\) in pairs meet at one and the same point \(S\), then the four lines in which the corresponding faces of the two solids intersect in pairs, or the six points \(\alpha\beta\), \(\alpha\gamma\), \(\alpha\delta\), \(\beta\gamma\), \(\beta\delta\), \(\gamma\delta\) at which the corresponding edges (\(AB\) and \(ab\), \(AC\) and \(ac\), \(AD\) and \(ad\), \(BC\) and \(bc\), \(BD\) and \(bd\), \(CD\) and \(cd\)) intersect, lie in one and the same plane (\(E\)).'' And conversely:

\Figs{\OneFig{I1.2}{2}}
``If the four straight lines in which the faces of any two tetrahedra intersect in pairs all lie in the same plane (\(E\)), then the four straight lines \(Aa\), \(Bb\), \(Cc\), \(Dd\) that join \NFolio{S1}{4}the corresponding vertices of the solids (that is, the vertices opposite the paired faces) in pairs meet at one and the same point \(S\).''

For in the first case of this theorem, the assumption that the vertices of the two solids lie in pairs on straight lines through the point \(S\) implies at once that any two corresponding edges of the two given solids lie in a plane with the point \(S\). For example, the two edges \(AB\), \(ab\) obviously lie in the plane \(ASB\). Two such edges therefore meet at a point \(\alpha\beta\), and so the corresponding edges of the two solids intersect at the six points \(\alpha\beta\), \(\alpha\gamma\), \(\alpha\delta\), \(\beta\gamma\), \(\beta\delta\), \(\gamma\delta\). Any two corresponding faces (for example, \(ABC\), \(abc\)) contain three pairs of corresponding edges (\(AB\) and \(ab\), \(BC\) and \(bc\), \(CA\) and \(ca\)). The three points of intersection (\(\alpha\beta\), \(\alpha\gamma\), \(\beta\gamma\)) of these three pairs of edges must therefore lie on the line of intersection of the two faces, and hence on a straight line. But since there are four pairs of corresponding faces, four triples of the six points of intersection of the six pairs of corresponding edges lie on straight lines, from which it follows that all six points lie in one and the same plane (\(E\)).

The proof of the second case of the theorem above follows of itself from this. We can also see that the proof of theorem \Go{en-I1-s1}{No. 1} follows at once from the present one if we assume that the faces \(ABC\) and \(abc\) of the two solids lie in the same plane.

\Head{\SecKey{I1-s3}3.}
Since the plane (\(E\)) that contains the six points of intersection of the six pairs of corresponding edges, or the four lines of intersection of the four pairs of corresponding faces of the two solids, is determined by the line of intersection (\(\beta\gamma\delta\)) of the two faces \(BCD\), \(bcd\) and the point of intersection (\(\alpha\beta\)) of the two edges \(AB\), \(ab\), it retains the same property in relation to the two solids even if the other vertices \(D\), \(C\), \(d\), \(c\) change their positions arbitrarily, provided they stay in their respective planes \(BCD\), \(bcd\) and continue to lie in pairs on straight lines (\(SdD\), \(ScC\)) through the point \(S\). The following results:

``Suppose any two planes \(bcd\), \(BCD\) and three arbitrary points \(S\), \(a\), \(A\) lying on a straight line are given. If through one of the three points, say \(S\), we draw an arbitrary line \(SdD\) that cuts the two planes at the points \(d\) and \(D\), and join these two points \(d\) and \(D\) to the other two given points \(a\), \(A\) by the lines \(da\), \(DA\), then the locus of the point of intersection (\(\alpha\delta\)) of these two lines is a fixed plane (\(E\)) that passes through the line of intersection (\(\beta\gamma\delta\)) of the two given planes.'' And conversely:

\NFolio{S1}{5}``Suppose three arbitrary planes \(BCD\), \(bcd\), and (\(E\)) that intersect in a straight line (\(\beta\gamma\delta\)) are given, together with two arbitrary points \(A\), \(a\). If from an arbitrary point (\(\alpha\delta\)) of the one plane (\(E\)) we draw two lines through the two given points, cutting the other two planes at the points \(D\), \(d\), then these two points \(D\), \(d\) always lie on a straight line with one and the same point \(S\), and this point \(S\) also lies on a straight line with the two given points \(A\), \(a\); or:

``If we take an arbitrary line (\(\alpha\gamma\delta\)) in the plane (\(E\)) and pass through it and the two given points (\(A\), \(a\)) two planes that cut the other two given planes \(BCD\), \(bcd\) in the lines \(DC\), \(dc\), then these two lines of intersection lie in a plane, and this plane always passes through a fixed point \(S\) that lies on a straight line with the two given points (\(A\), \(a\)).''

\Head{\SecKey{I1-s4}4.}
It follows, further, that theorem \Go{en-I1-s2}{No. 2} above holds more generally still: it holds not just for two tetrahedra but for any two many-sided pyramids. We infer the following theorem:

``If the straight lines that join the vertices of any two \(n\)-sided pyramids in pairs meet at one and the same point \(S\), then the lines of intersection of the corresponding faces of the two solids, as well as the points of intersection of the corresponding edges (these points of intersection lie on those lines of intersection), all lie in one and the same plane.'' And conversely:

``If the lines in which the faces of two \(n\)-sided pyramids intersect in pairs, or the points in which the edges of two \(n\)-sided pyramids intersect in pairs, all lie in one and the same plane, then the straight lines that join the corresponding vertices of the two solids in pairs meet at one and the same point \(S\).''

\Head{\SecKey{I1-s5}5.}
We can also put the preceding theorems in other words, as follows:

``If \(A\), \(a\) are the vertices of two arbitrary given cones (of degree \(n\)) whose bases lie in the planes \(BCD\), \(bcd\), and the two bases also lie on a cone whose vertex \(S\) is on a straight line with the vertices \(A\), \(a\) of the given cones, then the two given cones (extended beyond their bases if necessary) intersect in a plane curve whose plane (\(E\)) passes through the line of intersection (\(\beta\gamma\delta\)) of the bases of the two given cones.'' Or, what is the same thing:

\NFolio{S1}{6}``If the vertices \(S\), \(a\), \(A\) of three cones (of degree \(n\)) lie on a straight line \(SaA\), and two of these cones cut the third in two plane curves, then those two cones also intersect each other in a plane curve, and the planes of these three curves of intersection all intersect in one and the same straight line.'' And conversely:

``If the lateral surfaces of any two given cones (of degree \(n\)) intersect in a plane curve whose plane also passes through the line of intersection of the two bases of the cones, then the two bases of the given cones lie together on a third cone whose vertex lies on a straight line with the vertices of the two given cones.'' Or, what amounts to the same thing:

``If any two given cones (\(A\), \(a\)) intersect in a plane curve, and we take an arbitrary line (\(\beta\gamma\delta\)) in the plane (\(E\)) of this curve and pass through this line two arbitrary planes that cut the given cones in two plane curves, one from each cone, then these last two curves always lie together on a cone whose vertex \(S\) always lies on the straight line (\(Aa\)) through the vertices of the two given cones.''

\Head{\SecKey{I1-s6}6.}
Since a cylinder can be regarded as a cone whose vertex is infinitely distant, the preceding theorems hold in the same sense for cylinders as well, and in this special case they read as follows:

``If the edges of three given cylinders (of degree \(n\)) are parallel to a plane, and each of two of the cylinders cuts the third in a plane curve, then these two cylinders also intersect in a plane curve, and the planes of the three curves just mentioned intersect in one and the same straight line.'' And conversely:

``If any two cylinders (of degree \(n\)) intersect in a plane curve, and we take an arbitrary line (\(\beta\gamma\delta\)) in the plane (\(E\)) of this curve and pass through this line two arbitrary planes that cut the given cylinders in two plane curves, one from each cylinder, then these last two curves lie together on a third cylinder, and its edges, along with those of the two given cylinders, are always parallel to one and the same plane.''

\Head{\SecKey{I1-s7}7.}
Another special case is the one in which we restrict the cones just considered to the second degree. In this case several more interesting circumstances arise in the preceding considerations.

To begin with, we can make the following observation:

\NFolio{S1}{7}I. ``If each of two cones of the second degree touches both faces of one and the same dihedral angle, then the two cones intersect in two plane curves (of the second degree).''

For imagine two cones \(A\), \(a\) and two planes \(E\), \(e\), each of which touches both cones. The plane \(E\), for example, touches each of the two cones \(A\), \(a\) along a straight line, and at the point \(P\) where these two lines meet, it touches both cones at once. In the same way, the other plane \(e\) touches both cones at once at a point \(p\). Now imagine a plane \(E_1\) passed through these two points \(P\), \(p\) and through any point \(q\) that lies in the intersection of the two conical surfaces. The two conical surfaces \(A\), \(a\) cut this plane \(E_1\) in two curves of the second degree \(C\), \(c\), and the two planes \(E\), \(e\) cut it in two straight lines \(L\), \(l\). The line \(L\) must touch both curves \(C\), \(c\) at once at the point \(P\), just as the line \(l\) touches them both at once at the point \(p\), and both curves \(C\), \(c\) must also pass through the point \(q\). But it is well known that two curves of the second degree \(C\), \(c\) cannot touch one another at two points \(P\), \(p\) and also intersect at a point \(q\). It follows that the two curves \(C\), \(c\) we supposed are one and the same curve, in which the two conical surfaces \(A\), \(a\) part.

But the intersection of the two conical surfaces, as one can see by looking at them, consists of two parts. Each of them is therefore a plane curve, and so under the assumed conditions the two cones \(A\), \(a\) intersect in two plane curves of the second degree.

The following theorem follows directly from the present one:

II. ``If any two cones of the second degree intersect in a plane curve \(C\), then in general they also intersect in a second plane curve.''

For if two cones of the second degree intersect in a plane curve \(C\), then in general we can always pass two planes through the line joining the vertices of the cones, each of which touches the plane curve of intersection \(C\) just mentioned, and thus both cones. The truth of the present theorem then follows directly from the preceding one. But if the line joining the vertices of the cones passes through the region enclosed by the curve \(C\), so that no plane can touch both cones at once, the present theorem can still be proved just as simply and in full generality by means of harmonic proportion, as we will show elsewhere in connection with other considerations of the same kind.

It follows that if the three cones in the theorems of \Go{en-I1-s5}{No. 5} are of the second degree, then under the \NFolio{S1}{8}conditions given there they intersect in pairs in six plane curves. To help the imagination follow the further consequences of these theorems, suppose that \Go{en-fig-I1.3}{Fig. 3} shows the section of three cones of the second degree by a plane, the cones having their vertices on a straight line and intersecting one another in six plane curves. Let \(S\), \(a\), \(A\) be the vertices, and let the three angles \(BSE\), \(\beta a\delta\), \(\beta A\varepsilon\) be the intersections of the plane with the three cones. Then the planes of the two curves in which the cones \(S\) and \(a\) intersect pass through the two lines \(bc\) and \(de\); likewise the planes of the two curves in which the cones \(S\) and \(A\) intersect pass through the two lines \(BC\) and \(DE\); and in the same way the planes of the two curves in which the cones \(a\) and \(A\) intersect pass through the lines \(\beta\gamma\) and \(\delta\varepsilon\).

\Figs{\OneFig{I1.3}{3}}
Now, by the preceding theorem (\Go{en-I1-s5}{No. 5}), the three planes \(bc\), \(BC\), and \(\beta\gamma\) (that is, the planes just named, which pass respectively through the lines \(bc\), \(BC\), and \(\beta\gamma\) drawn in the figure) intersect in a line \(L_1\) (which meets the plane of the figure at the point \(L_1\)). By the same theorem, the three planes \(bc\), \(DE\), and \(\varepsilon\delta\) also intersect in a line \(L_2\); likewise the three planes \(de\), \(BC\), and \(\delta\varepsilon\) intersect in a straight line \(L_3\), and the three planes \(ed\), \(ED\), and \(\beta\gamma\) intersect in a straight line \(L_4\).

Note further that if, for example, the two lines \(L_1\), \(L_2\), which lie in the same plane \(bc\), meet at a point \(P\), then the five planes \(bc\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\) must pass through this very point \(P\), and so the sixth plane \(de\), as well as the other two lines \(L_3\), \(L_4\), must pass through the same point \(P\). We conclude that the six planes \(bc\), \(de\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\) and the four lines \(L_1\), \(L_2\), \(L_3\), \(L_4\) in general always meet at one and the same point \(P\), and are parallel to one and the same straight line only in the special case where this point moves off to infinity.

Taking all this together, we get the following theorem\Fn{For the figure formed by the section we infer the following theorem from this: \NPar ``If the vertices \(S\), \(a\), \(A\) of three rectilinear angles \(BSE\), \(\beta a\delta\), \(\beta A\varepsilon\) lying in the same plane lie on a straight line \(SaA\), then of the six diagonals \(bc\), \(de\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\) of the three quadrilaterals \(bdce\), \(BDCE\), \(\beta\delta\gamma\varepsilon\) that those angles form in pairs, four triples meet at a point, giving the four points \(L_1\), \(L_2\), \(L_3\), \(L_4\).''}:

III. ``If the vertices \(S\), \(a\), \(A\) of three given cones \(BSE\), \(\beta a\delta\), \(\beta A\varepsilon\) of the second degree that intersect one another in plane curves lie on a straight line \(SaA\), then of the six planes (\(bc\), \(de\), \(BC\), \(DE\), \(\beta\gamma\), \(\delta\varepsilon\)) of the six curves of intersection, four triples intersect in straight lines (\(L_1\), \(L_2\), \(L_3\), \(L_4\)), and all six planes, as well \NFolio{S1}{9}as these four lines \(L_1\), \(L_2\), \(L_3\), \(L_4\), intersect at one and the same point \(P\) (or are all parallel to one and the same straight line).''

\Head{\SecKey{I1-s8}8.}
The theorems on cones of the second degree contained in the foregoing (\Go{en-I1-s7}{No. 7}) are only special cases of the following more general theorems on surfaces of the second degree. We add them without proof; they will be \Sp{proved} elsewhere by equally simple geometric considerations.

I. ``If any two surfaces of the second degree intersect in a plane curve, then in general they also intersect in a second plane curve.'' (Theorem II of \Go{en-I1-s7}{No. 7}.)

II. ``If from a point \(S\) we draw all possible straight lines that touch a given surface of the second degree, then all these lines lie on a conical surface of the second degree, and together they touch the given surface along a plane curve of the second degree.''

Or in other words:

``If from a point \(S\) chosen arbitrarily outside a given surface of the second degree we draw a tangent cone to that surface, then this cone is of the second degree and touches the given surface along a plane curve of the second degree.''

III. ``If any two surfaces of the second degree touch one another at more than two points, then they touch one another along a plane curve of the second degree.''

IV. ``If any two surfaces of the second degree touch a third such surface along plane curves, then they intersect in plane curves.''

Since two planes taken together can be regarded as a surface of the second degree, the first theorem of \Go{en-I1-s7}{No. 7} is a special case of the present one. Here is another special case:

``Any two cylinders of the second degree that both lie either between or outside two parallel planes (and so are elliptic or hyperbolic cylinders) and touch these planes intersect in two plane curves of the second degree.''

V. ``Any two plane curves lying on one and the same surface of the second degree together determine two cones of the second degree; that is, the two curves lie together on two fixed cones of the second degree.'' Or in other words: ``If we move a plane that touches two plane curves lying on one and the same surface of the second degree so that it keeps touching both curves, then this plane always passes through a fixed point \(S\), and this point \(S\) is the vertex of a cone (of the second degree) that passes through the two curves just mentioned and that the plane always touches.'' But since the \NFolio{S1}{10}plane can be made to touch the two curves in two different ways, the two curves lie together on two fixed cones.

In particular, it follows that:

``If we make two arbitrary plane sections in any given cone of the second degree, then the two curves of intersection also lie together on another cone of the second degree.''

The following theorem can also be derived from the preceding one:

``If through an arbitrary point \(P\) on a surface of the second degree we pass a tangent plane (\(E\)), and from the same point \(P\) draw cones through arbitrary plane curves lying on the surface, then every plane parallel to the tangent plane (\(E\)) cuts all these cones (together with the given surface) in similar curves of the second degree.'' Or in other words:

``If from an arbitrary point \(P\) on a given surface of the second degree we project arbitrary plane curves lying on the same surface onto a plane parallel to the tangent plane to the surface at the point \(P\), then the projections are all similar curves of the second degree.''

VI. ``If, of three arbitrary given surfaces of the second degree, every two intersect in plane curves, then of the six planes of the six curves of intersection [any two surfaces intersect in two plane curves (I.)], four triples intersect in straight lines, and all six planes, or these four straight lines, intersect at one and the same point \(P\).''

The proof of this theorem follows from (V. and \Go{en-I1-s7}{No. 7}. III.).

The following theorem can easily be derived from the present one.

VII. ``If any two curves of the second degree are given in a plane, and we pass an arbitrary surface of the second degree through each of them, but in such a way that the two surfaces intersect in two plane curves, then the planes of these two curves of intersection cut the given plane in two fixed lines \(L\), \(l\).''

These two lines \(L\), \(l\) have, in relation to the two given curves, one of the most remarkable properties of any two conic sections in the same plane. Namely, take an arbitrary point \(P\) on one of the two lines \(L\), \(l\) (e.g., \Go{en-fig-I1.4}{Fig. 4}), draw from this point two tangents to each of the two given curves, touching the curves at the four points \(A\), \(B\) and \(a\), \(b\), and then join these four points \(A\), \(B\), \(a\), \(b\) in pairs by six straight lines, of which \(Aa\) and \(Bb\) intersect at a point \(S\), \(Ab\) and \(Ba\) at a point \(T\), and \(AB\) and \(ab\) at a point \(Q\). Then the points \(S\) and \(T\) remain fixed however the chosen point \(P\) changes its position under the stipulated condition, whereas the locus of the point \(Q\) is the same \NFolio{S1}{11}straight line \(L\) or \(l\) on which the point \(P\) lies. If the point \(P\) lies at the intersection (\(D\)) of the two lines \(L\), \(l\), then the four points of contact \(A_1\), \(B_1\), \(a_1\), \(b_1\) of the tangents drawn from it to the two curves lie on a straight line through the two points \(S\) and \(T\); this property belongs to the point \(D\) alone.

\Figs{\OneFig{I1.4}{4}}
Further, if we draw the four common tangents to the two given curves (that is, the four straight lines each of which touches both curves at once), then two of them intersect at the point \(S\) just named and the other two at the point \(T\). Thus, with the help of the two lines \(L\), \(l\), the problem:

``To draw a common tangent to two given conic sections lying in the same plane,'' can easily be solved, a problem that to my knowledge has not yet been solved.

Finally, we can add that if the given curves intersect at four points \(A\), \(B\), \(C\), \(D\), there are three systems of two such associated lines \(L\), \(l\). Namely, any two of the six common chords of the two curves that together pass through all four points of intersection \(A\), \(B\), \(C\), \(D\) (thus \(AB\) and \(CD\), \(AC\) and \(BD\), \(AD\) and \(BC\)) form such a pair of lines \(L\), \(l\).

VIII. ``If a surface of the second degree is given in size and position, then the locus of the vertex of a right cone of the second degree that touches it along a plane curve is a plane curve of the second degree.''

If, for example, the given surface is an ellipsoid, then the locus of the vertex of the right cone that touches this surface along a plane curve is a hyperbola. This hyperbola has the following remarkable relations to the ellipsoid:

\(\alpha\). The hyperbola lies in the plane (\(AC\)) of the shortest (\(C\)) and longest axis (\(A\)) of the ellipsoid; its principal axis lies on the longest axis (\(A\)) of the ellipsoid, and its center coincides with the center of the ellipsoid.

\(\beta\). The lengths of the axes of the hyperbola are equal to the eccentricities of the two ellipses in which the two planes of the axes (\(AB\)), (\(BC\)) cut the ellipsoid. So if \(a\), \(b\), \(c\) are the semi-axes of the ellipsoid, the equation of the hyperbola is:
\[(a^{2}-b^{2})z^{2}-(b^{2}-c^{2})x^{2} = -(a^{2}-b^{2})(b^{2}-c^{2}),\]
where the coordinates \(x\), \(z\) are parallel to the axes \(A\), \(C\) of the ellipsoid, respectively.

\(\gamma\). The hyperbola intersects the surface of the ellipsoid at the four points where this surface is touched by four planes parallel to planes that cut the ellipsoid in circles.

Another very remarkable property of these four points, where the hyperbola intersects the surface of the ellipsoid and which \NFolio{S1}{12}\Name{Monge} calls ``\emph{Ombilics},''\Qm{1}\Qt{1}{``Umbilics''} is proved by him (\emph{Application de l'Analyse à la Géométrie}\Qm{2}\Qt{2}{``Application of Analysis to Geometry''}, § XVI, \emph{p.} 121).

A given ellipsoid, then, can be touched along plane curves by only two right cylinders (of the second degree); the axes of these two cylinders form the asymptotes of the hyperbola just mentioned.

IX. As is well known, every circle on the surface of a sphere, together with the center of the sphere, determines a right cone; and conversely, every right cone whose vertex lies at the center of a sphere cuts the surface of the sphere in two circles. But this theorem holds not only for the sphere; it holds more generally, as follows.

``If we revolve any curve of the second degree about its principal axis (which contains the foci), then it describes a surface of the second degree with the same foci as the curve that describes it, and any plane curve lying on this surface determines a right cone with each of the two foci. Conversely, every right cone whose vertex lies at one of the two foci cuts the surface just mentioned in two plane curves.''

If the generating curve is a parabola, then one of its foci is infinitely distant. Thus every plane curve we take on the surface in this case lies on a right cylinder (of the second degree) whose axis is parallel to the axis of revolution; and conversely, every right cylinder of the second degree whose axis is parallel to the axis of revolution cuts the surface just mentioned in a plane curve.

X. ``If two planes are given in position, and in one of them a curve of the second degree is given in position and size, then the locus of the vertex of the cone \(k\) of the second degree that passes through this curve and whose section by the other plane is a circle is a plane curve of the second degree.''

If, for example, the given curve is an ellipse, then the locus of the vertex of the cone \(k\) just mentioned is a hyperbola; conversely, if the given curve is a hyperbola, then the locus of the vertex of the cone \(k\) is an ellipse; and finally, if the given curve is a parabola, then the locus of the vertex of the cone \(k\) is also a parabola.

Here is something further to note:

``The centers \(m\), \(M \ldots\) of the circles \(m\), \(M \ldots\) (\Go{en-fig-I1.5}{Fig. 5}) in which the cone \(k\) just mentioned cuts the second plane always lie on a straight line \(AD\) perpendicular to the line of intersection \(PD\) of the two given planes (\(ADP\), \(EDP\)); and if from any point \(P\) on the line of intersection \(PD\) we draw tangents \(Pn\), \(PN\) to the circles \(m\), \(M \ldots\), then all these tangents are equal, that is,
\[Pn = PN = \ldots\text{“}\]
''

\Figs{\OneFig{I1.5}{5}}
\NFolio{S1}{13}``If we draw two tangents \(BB_1\), \(bb_1\) to the given curve (\(C\)) parallel to the line of intersection \(DP\) of the two given planes, then the two points of contact \(B\), \(b\) of these tangents determine a diameter \(Bb\) that meets the line \(AD\) just mentioned at the point \(D\). The curve just mentioned, which is the locus of the vertex of the cone \(k\), always lies in the plane \(ADE\) and has the diameter \(Bb\) in common with the given curve (\(C\)).

XI. ``If two planes are given in position, and in one of them an arbitrary curve (\(C\)) of the second degree is given in position and size, then the locus of the vertex of the cone (\(K\)) that passes through this curve and whose section by the other plane is an equilateral hyperbola is a surface (\(F\)) of the second degree.'' Specifically:

\(a\)) If the given curve \(C\) is an ellipse, then the surface \(F\) is the surface of an ellipsoid with the same center as the given ellipse.

\(b\)) If (\(C\)) is a hyperbola, then (\(F\)) is a hyperbolic surface of the second degree, namely:

\(\alpha\)) If the line of intersection (\(PD\)) of the two given planes cuts only one branch (or neither branch) of the given hyperbola (\(C\)), then the surface (\(F\)) is a two-sheeted hyperbolic surface of the second degree (\emph{hyperboloïde à deux nappes}\Qm{3}\Qt{3}{``hyperboloid of two sheets''}).

\(\beta\)) If the line of intersection (\(PD\)) just mentioned cuts both branches of the given hyperbola, then the surface (\(F\)) is a simple hyperbolic surface of the second degree (\emph{hyperboloïde à une nappe}\Qm{4}\Qt{4}{``hyperboloid of one sheet''}).

\(c\)) If (\(C\)) is a parabola, then (\(F\)) is an elliptic-parabolic surface of the second degree (\emph{paraboloïde elliptique}\Qm{5}\Qt{5}{``elliptic paraboloid''}).

\(d\)) If (\(C\)) consists of two intersecting straight lines (which together can be regarded as a hyperbola), then (\(F\)) is a conical surface of the second degree.

\(e\)) If (\(C\)) consists of two parallel straight lines, then \(F\) is the surface of an elliptic cylinder.

In the last two cases (\(d\) and \(e\)), however, the required equilateral hyperbola is replaced by two straight lines that intersect at right angles and can be regarded as an equilateral hyperbola.

The surfaces of the second degree just named are those that a plane can cut in a circle. In fact, in each of the cases above, a plane parallel to the second given plane (\(ADP\)) cuts the surface (\(F\)) in a circle.

We may also note here that not every surface of the second degree can be cut by a plane in a circle or, \NFolio{S1}{14}as one says, be generated by the motion of a (varying) circle. Besides the hyperbolic and parabolic cylinders and the system of two planes, the hyperbolic-parabolic surface of the second degree (\emph{paraboloïde hyperbolique}\Qm{6}\Qt{6}{``hyperbolic paraboloid''}) is an exception, although \Name{Biot} does not exclude this surface in his work ``\emph{Essai de Géométrie analytique},''\Qm{7}\Qt{7}{``Essay on Analytic Geometry''} p. 271, and although \Name{Monge} expressly says in his work ``\emph{Application de l'Analyse à la Géométrie},'' p. 45, that this surface too can be generated by the motion of a varying circle. Our claim can be justified briefly as follows.

The equation of the surface in question (in rectangular coordinates) is, as is well known,
\[Pz^{2}-py^{2} = -pPx. \tag{A}\]
If the surface (A) is cut by an arbitrary plane given by the equation
\[x = ay+bz+c, \tag{B}\]
then the projection of the curve of intersection onto the (\(yz\)) plane is
\[Pz^{2}-py^{2} = -pP(ay+bz+c), \tag{C}\]
which, since \(z^{2}\) and \(y^{2}\) carry different signs, is the equation of a hyperbola. Thus the curve of intersection itself is also a hyperbola. Clearly, the curve (C), and hence the curve of intersection as well, is always a hyperbola if in the equation (B) of the cutting plane we set either \(y\) or \(z\) or both \(y\) and \(z\) equal to \(0\), that is, if the cutting plane (B) is parallel either to \(y\) or to \(z\) or to both \(y\) and \(z\). If, on the other hand, we assume that the cutting plane is parallel to \(x\), so that its equation is
\[ay+bz+c = 0, \tag{D}\]
then for the projection of the curve of intersection onto the (\(xz\)) plane we have
\[Pz^{2}-p\left(-\frac{bz+c}{a}\right)^{2} = -pPx, \tag{E}\]
which, as we can see, is the equation of a parabola; and thus the curve of intersection itself is also a parabola.

Thus a plane cuts the surface (A) in general in a hyperbola (including two straight lines), and only in the special case where the cutting plane is parallel to the axis of \(x\) is the curve of intersection a parabola.

\Head{\SecKey{I1-s9}9.}
In the fourteenth volume (pp. 280, 286) of \Name{Gergonne}'s Annalen der Mathematik, \Name{Querret} and \Name{Sturm} prove the following theorem:

\NFolio{S1}{15}``If from any point on the circumference of a circle concentric with the circle circumscribed about a given triangle we drop perpendiculars to the sides of the triangle, then the area of the triangle whose vertices are the feet of these perpendiculars is constant.''

In the fifteenth volume of the same work, the following theorem is proved on p. 45 by a subscriber and on p. 250 by \Name{Sturm}:

``If from any point on the circumference of a circle with the same center as a given regular polygon we drop perpendiculars to the sides of this polygon, then the area of the polygon whose vertices are the feet of these perpendiculars is constant''; a theorem that \Sp{L'Huilier} made known in the \emph{Bibliothèque universelle}\Qm{8}\Qt{8}{``Universal Library''} (March 1824, p. 169).

But these two theorems are only special cases of the following more general theorem:

``If from any point \(P\) lying in the plane of an arbitrary given polygon \(ABCDE\) (\Go{en-fig-I1.6}{Fig. 6}) we drop perpendiculars \(PA_1\), \(PB_1\), \(PC_1 \ldots\) to the sides of the polygon and join the feet of these perpendiculars in order by straight lines, forming a polygon \(A_1B_1C_1D_1E_1\) inscribed in the given one, then, if the area of this inscribed polygon is to remain constant, the locus of the point \(P\) is the circumference of a circle. The center of this circle is independent of the area of the inscribed polygon and of the position of the point \(P\) originally chosen. If we suppose that forces act in parallel directions at the vertices of the given polygon and are proportional to the sines of twice the respective angles of the given polygon, then this center is the center (center of gravity) of those forces.

\Figs{\OneFig{I1.6}{6}}
\Head{\HeadMark{I1-h107}{Proof}Proof.}
Join the point \(P\) to the vertices of the given polygon by the straight lines \(a\), \(b\), \(c\), \(d\), \(e\). Then, for example,
\[\left\{\begin{aligned} PA_1 &= a\cdot \sin\alpha \text{ and } PE_1 = a\cdot \sin(A-\alpha) \\ AA_1 &= a\cdot \cos\alpha \text{ and } AE_1 = a\cdot \cos(A-\alpha). \end{aligned}\right. \tag{1}\]
If we denote the area of the triangle \(A_1PE_1\) by \(\triangle\) and the area of the quadrilateral \(AA_1PE_1\) by \(\square\), we have
\[2\triangle = PA_1 \times PE_1\cdot \sin A_1PE_1. \tag{2}\]
\[\square = \frac{AA_1 \times AE_1\cdot \sin A}{2}+\frac{PA_1 \times PE_1}{2}\cdot \sin A_1PE_1. \tag{3}\]
Substituting the values of \(PA_1\), \(PE_1\), \(AA_1\), \(AE_1\) from (1) in these equations, and noting that
\[\sin A = \sin A_1PE_1,\]
since the angles \(A\) and \(A_1PE_1\) together amount to two right angles, we then subtract \NFolio{S1}{16}equations (2) and (3) from one another and find
\[\left\{\begin{aligned} \square-2\triangle &= \frac{a^{2}\cdot \sin A}{2}[\cos\alpha\cos(A-\alpha)-\sin\alpha\sin(A-\alpha)] \\ &= \frac{a^{2}\cdot \sin A\cos A}{2} = \frac{a^{2}\cdot \sin 2A}{4}. \end{aligned}\right. \tag{4}\]
A similar equation holds between the quadrilateral \(BB_1PA_1\) and the triangle \(B_1PA_1\), between the quadrilateral \(CC_1PB_1\) and the corresponding triangle \(C_1PB_1\), and so on. But the sum of all the quadrilaterals is equal to the area of the \Sp{given} polygon \(ABCDE\), and the sum of all the triangles is equal to the area of the \Sp{inscribed} polygon \(A_1B_1C_1D_1E_1\); so if we denote the area of the given polygon by \(J\) and the area of the inscribed polygon by \(J_1\), we have by equation (4):
\[J-2J_1 = \frac{a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+d^{2}\sin 2D+e^{2}\sin 2E}{4}. \tag{5}\]
Now if the area \(J_1\) of the inscribed polygon is to remain constant, then \(J-2J_1\) is a constant quantity, say \(K\), so that
\[a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+d^{2}\sin 2D+e^{2}\sin 2E = 4K. \tag{6}\]
In this equation all the quantities are constant except \(a\), \(b\), \(c\), \(d\), \(e\), which express the distances of the undetermined point \(P\) from the given points \(A\), \(B\), \(C\), \(D\), \(E\). But it is well known that

``if any number of points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\) are given in a plane, and we take an arbitrary point \(P\) in the same plane, draw straight lines \(a\), \(b\), \(c\), \(d\), \(e\), \(\ldots\) from it to those given points, multiply the squares of these lines by arbitrary quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\ldots\), and set the sum of these products equal to a constant, then the locus of the chosen point \(P\) is the circumference of a circle whose center lies at the common center of gravity if we regard the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\ldots\) as forces acting in parallel at the given points \(A\), \(B\), \(C\), \(D\), \(E\), \(\ldots\).''

The general theorem above now follows at once. It is easy to see that the two theorems cited at the beginning are special cases of the present one.

Berlin, November 1825.

\selectlanguage{english}\frenchspacing
\UnitStart{I2}{No. 2}{2. Some Geometric Considerations (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~161--184 and 252--288}
\PaperTitle{\NFolio{S1}{19}Some Geometric Considerations.}
The considerations begun in the following sections lay the foundation for a geometric investigation of the \Sp{intersection of circles}. From them we can work out solutions to nearly all problems about the intersection and contact of circles, and in most cases do so very simply. They also often reveal a connection between several problems that at first sight seem to have nothing in common. Two other subjects that are just as fruitful, especially for curves and surfaces of the second degree, for the so-called porisms, and for most of the theorems usually proved by the theory of transversals, are \Sp{harmonic proportion} and \Sp{perspective projection}.

About three years ago, chance prompted the author of this paper to take up 1) the problem of describing a circle that touches three other, given circles; 2) \Name{Malfatti}'s problem (\Go{en-I2-s14}{No. 14}); 3) Theorem XV in Book IV of \Name{Pappus}'s \emph{Collect. mathem.}\Qm{9}\Qt{9}{``Mathematical Collection''}; and 4) various porisms and the purely geometric study of curves and surfaces of the second degree. He knew Pappus's theorem but not its proof, and likewise \Name{Malfatti}'s problem but not its solution; for the first (1), however, he knew \Sp{Viète}'s geometric solution.

As a rule, the author does not read further about a problem or a subject until he has found a solution or some theorems of his own, so that he can then compare his results with those already known.

He did the same with the subjects just mentioned. For example, in solving the various \NFolio{S1}{20}problems about the contact of circles, the author set out to find the common \Sp{connection} underlying them.

The author had already found the theorem (\Go{en-I2-s3}{No. 3}) ``that the locus of the equal tangents of two given circles is a straight line'' in an earlier geometric investigation. He came to recognize the significance of the \Sp{centers of similitude} (\Go{en-I2-s7}{No. 7}) and the common \Sp{power} (\Go{en-I2-s11}{No. 11}) of two circles, traces of which can already be found in \Name{Pappus} and \Sp{Viète}, through the many uses he himself found for them. By applying these three theorems he now saw the connection he had been looking for among the various problems on the contact of circles that he had set himself, together with a host of related theorems.

When the author thought he had more or less exhausted his subject, he also looked to see what others had done. He found that the French not only already had a large share of the theorems he had proved and the problems he had solved, but had used almost everywhere the same means for their proofs and solutions as he had. As for applying harmonic proportion and perspective projection to a great many geometric subjects (especially curves and surfaces of the second degree, porisms, etc.), he found in \Name{Poncelet} in particular (\emph{Traité des propriétés projectives des figures}\Qm{10}\Qt{10}{``Treatise on the Projective Properties of Figures''}\Fn{Cf. \Name{Crelle}'s Journal, vol. I, p. 96.}) both many of his own theorems and the same line of thought.

The author hopes that his assurance that he had not previously known what the French had done in this direction will be borne out not only by those of his acquaintances who saw him daily and watched his work take shape and develop. For anyone who knows the subject, the more comprehensive, more general way in which he develops the investigations will itself bear witness to it, since not only all those considerations but also a great many new results follow from it of themselves. For example, he has generalized the investigations of circles and spheres by considering the \Sp{angles} at which they intersect, so that \Sp{contact} is only a special case of intersection, namely the one in which the angle of intersection is equal to \(0\) or to \(180^{0}\). And with the help of the theorems developed in the following sections (I. II. III), he solves not only all the various (Apollonian) problems about the contact of circles and straight lines, etc., but also far more problems about the \Sp{intersection} of circles, such as the following:

\NFolio{S1}{21}``To describe a circle that intersects three circles \(\mathrm{K}_{1}\), \(\mathrm{K}_{2}\), \(\mathrm{K}_{3}\), given in size and position, at the given angles \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), respectively.''

``To describe a circle that intersects four circles given in size and position at one and the same angle.'' Etc.

All these problems are solved for circles lying in the same plane as well as for circles lying on the same spherical surface. Analogous problems are also solved for spheres in space, for example:

``To describe a sphere that intersects four spheres \(\mathrm{K}_{1}\), \(\mathrm{K}_{2}\), \(\mathrm{K}_{3}\), \(\mathrm{K}_{4}\), given in size and position, at the given angles \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\alpha_4\), respectively.''

``To describe a sphere that intersects five spheres given in size and position at one and the same angle.'' Etc.

Under the author's earlier plan, his geometric investigations were to make up a single connected work; but as he worked it out, he found that it would grow too long. On the other hand, he has not yet been able to set a definite goal for his investigations, because they are still expanding daily and can be applied to new subjects, so that definite limits would only hamper the free development of the subject. The author will therefore first publish just a part of them, which is to contain

``The intersection (including \Sp{contact}) of circles in the plane, the intersection of spheres in space, and the intersection of circles on the surface of a sphere''

\noindent ---investigations that were completed two years ago and are now almost ready for the press---in a volume of about 25 to 30 sheets, and if this first part attracts some interest, he will follow it with the remaining investigations.

\ShortRule
\Head{\SecKey{I2-s1}\HeadMark{I2-h128}{§ I. On Power for Circles Lying in the Same Plane. 1}§ I. On Power for Circles Lying in the Same Plane.\NL 1.}
If the straight lines \(Mm\) and \(PG\) (\Go{en-fig-I2.1}{Fig. 1}) are perpendicular to each other, then for any point \(P\) on the perpendicular \(PG\), taking the points \(m\), \(M\) as given, we have
\[MP^{2}-mP^{2} = MG^{2}-mG^{2},\]
that is:

\Figs{\OneFig{I2.1}{1}}
``The difference between the squares of the distances of all points \(P\) on the perpendicular \(PG\) from two given points \(M\), \(m\) is a constant \NFolio{S1}{22}quantity, namely the difference between the squares of the distances \(MG\), \(mG\) of the perpendicular \(PG\) from the given points \(M\), \(m\).'' It follows:

``That the locus of a point \(P\) for which the difference between the squares of its distances from two given points \(M\), \(m\) is equal to a given quantity \(u^{2}\) is a straight line \(PG\) perpendicular to the straight line (\(Mm\)) joining the given points.''

Let \(a\) be the distance between the given points \(Mm\). Then
\[MG+mG = a \text{ and } MG^{2}-mG^{2} = u^{2}.\]
It follows that
\[MG = \frac{a^{2}+u^{2}}{2a} \text{ and } mG = \frac{a^{2}-u^{2}}{2a}.\]

\Head{\SecKey{I2-s2}2.}
The following theorem is proved in geometry textbooks:

``If straight lines \(PAB\), \(PCD \ldots\) are drawn from a point \(P\) chosen arbitrarily in the plane of a circle \(M\) (\Go{en-fig-I2.2}{Fig. 2}) to cut the circle, then the product (rectangle) of the distances from the point to the points where the secants cut the circle is constant; that is,
\[PA \times PB = PC \times PD = \ldots\text{“}\]
''

\Figs{\OneFig{I2.2}{2}}
For a fixed point and a given circle, let us call this product

``\Sp{power of the point with respect to the circle},''

\noindent or, conversely,

``\Sp{power of the circle with respect to the point}\Fn{The ancients called the constant area of the parallelogram drawn between the hyperbola and its asymptotes the ``\Sp{power of the hyperbola}.''}.''

Let us also say that the power of a point with respect to a circle is \Sp{external} or \Sp{internal}, depending on whether the point lies outside or inside the circle.

If the point \(P\) lies outside the circle \(M\) (\Go{en-fig-I2.2}{Fig. 2}), its power is equal to the square of the tangent \(PT\) drawn from it to the circle. The power of a point \(Q\) (\Go{en-fig-I2.3}{Fig. 3}) lying inside the circle \(M\) is equal to the square of \(QC\), half the shortest chord through the given point. If we denote the radius \(MT\), \(MC\) of the circle \(M\) (\Go{en-fig-I2.2}{Fig. 2}, \Go{en-fig-I2.3}{3}) by \(R\), then by the right-angled triangles \(MTP\), \NFolio{S1}{23}\(MQC\), the power of the point \(P\) outside the circle is
\[PT^{2} = PM^{2}-R^{2},\]
and the power of the point \(Q\) inside the circle is
\[QC^{2} = R^{2}-MQ^{2}.\]

\Figs{\OneFig{I2.3}{3}}
It follows that points equally far from the center of a circle have equal powers with respect to it. If a point falls on the circumference of a circle, its power is equal to \(0\); and conversely, every point whose power with respect to a given circle is equal to \(0\) lies on the circumference of the circle.

\Head{\SecKey{I2-s3}3.}
If \(M\), \(m\) (\Go{en-fig-I2.1}{Fig. 1}) are the centers of two circles \(M\), \(m\) whose radii we denote by \(R\), \(r\), and \(P\) is a point that has equal powers of the same kind with respect to both circles, that is, powers that are both external or both internal, then either (\Go{en-I2-s2}{No. 2})
\[MP^{2}-R^{2} = mP^{2}-r^{2}, \tag{a}\]
or
\[R^{2}-MP^{2} = r^{2}-mP^{2}. \tag{b}\]
In either case we have
\[MP^{2}-mP^{2} = R^{2}-r^{2},\]
that is: ``Under the assumed condition, the difference between the squares of the distances of the point \(P\) is a constant quantity (\(R^{2}-r^{2}\)), namely the difference between the squares of the radii of the given circles \(M\), \(m\).''

By \Go{en-I2-s1}{No. 1} it follows:

``That the locus of a point \(P\) whose powers with respect to two given circles \(M\), \(m\) are of the same kind and equal is a straight line \(PG\) perpendicular to the axis \(Mm\) of the circles.''

Because the straight line \(PG\) has this property, we will call it from now on

``\Sp{the line of equal powers of the circles \(M\), \(m\)}.''

From the above it further follows that:

``First, the common chord of two circles, and

``Second, the line that touches two circles at one and the same point, are each also their line of equal powers.''

Since by \Go{en-I2-s2}{No. 2} the power of a point outside a circle is equal to the square of the tangent drawn from the point to the circle, it further follows:

``That the locus of a point \(P\) from which the tangents to two given circles \(M\), \(m\) are equal is a straight line \(PG\) perpendicular to the axis \(Mm\) of the circles.''

\NFolio{S1}{24}If we describe a circle \(P\) using one of the four tangents from the point \(P\) to the two given circles as its radius, then this circle cuts both given circles at right angles, and it further follows:

``That the locus of the center \(P\) of a circle \(P\) that cuts two given circles \(M\), \(m\) at right angles is a straight line \(PG\) perpendicular to the axis \(Mm\) of the given circles.''

\Head{\SecKey{I2-s4}4.}
Let \(M_1\), \(M_2\), \(M_3\) (\Go{en-fig-I2.4}{Fig. 4}) be the centers of three circles \(M_1\), \(M_2\), \(M_3\) given in size and position. By \Go{en-I2-s3}{No. 3} there is a line of equal powers for each pair of the given circles. We will use the numbers assigned to the circles to denote these three lines by \(l(12)\), \(l(13)\), \(l(23)\); that is, \(l(12)\) denotes the line of equal powers of the two given circles \(M_1\), \(M_2\), etc.

\Figs{\OneFig{I2.4}{4}}
The point where, for example, the two lines \(l(12)\), \(l(13)\) intersect, which we will denote by \(p(123)\), has equal powers with respect to the two circles \(M_1\), \(M_2\) by virtue of the first line \(l(12)\), and with respect to the two circles \(M_1\), \(M_3\) by virtue of the other line \(l(13)\). So it has equal powers with respect to all three given circles \(M_1\), \(M_2\), \(M_3\), and consequently the third line \(l(23)\) also passes through that point \(p(123)\). This gives the following theorem:

``The three lines of equal powers belonging to three given circles taken in pairs intersect at one and the same point \(p(123)\).'' From now on we will call this point \(p(123)\) the

``\Sp{point of equal powers of the three circles \(M_1\), \(M_2\), \(M_3\)}''

\noindent .

If the point \(p(123)\) lies outside the three given circles \(M_1\), \(M_2\), \(M_3\), then by \Go{en-I2-s3}{No. 3} the tangents drawn from it to the circles are equal, and in this case it is the center of a circle that cuts the three given circles at right angles.

Since by \Go{en-I2-s3}{No. 3} the common chord of two circles is also their line of equal powers, it further follows:

``That if any three circles \(M_1\), \(M_2\), \(M_3\) (\Go{en-fig-I2.5}{Fig. 5}) intersect one another, then the three chords \(AB\), \(CD\), \(EF\) that they have in common in pairs intersect at one and the same point \(p(123)\), namely the point of equal powers of the three circles.'' And:

\Figs{\OneFig{I2.5}{5}}
``That if any three circles touch one another, then the tangents drawn to the circles at the three points of contact meet at one and the same point.''

The following theorems also follow from this:

\NFolio{S1}{25}``If two circles \(M_1\), \(M_2\) (\Go{en-fig-I2.6}{Fig. 6}) given in size and position are cut by an arbitrary circle \(M_3\), then the locus of the point of intersection \(P\) of the two chords \(EF\), \(CD\) that the last circle has in common with the first two is a straight line perpendicular to the axis \(M_1M_2\) of the given circles.''

\Figs{\OneFig{I2.6}{6}}
Namely, the locus of the point of intersection \(P\) just mentioned is the line of equal powers \(l(12)\) of the two given circles. It is easy to see how one can use this to find the line of equal powers \(l(12)\) of two given circles \(M_1\), \(M_2\). Further:

``If two circles \(M_1\), \(M_2\) (\Go{en-fig-I2.7}{Fig. 7}) given in position and size are touched by an arbitrary circle \(M_3\), and we draw tangents \(AP\), \(BP\) to the circles at the two points of contact \(A\), \(B\), then the locus of the point of intersection \(P\) of the two tangents is a straight line \(PG\) perpendicular to the axis \(M_1M_2\) of the given circles, namely the line of equal powers \(l(12)\) of the two given circles \(M_1\), \(M_2\).''

\Figs{\OneFig{I2.7}{7}}
By taking the converse of this last theorem we get the following theorems:

``If from a point \(P\) chosen arbitrarily on the line of equal powers (\(PG\)) of two given circles \(M_1\), \(M_2\) (\Go{en-fig-I2.7}{Fig. 7}) we draw a tangent to each circle, then these tangents touch the circles at two points at which a particular circle can also touch them.'' Thus if from the point \(P\) we draw the four tangents \(PA\), \(PB\), \(PC\), \(PD\), which touch the two given circles \(M_1\), \(M_2\) at the points \(A\), \(B\), \(C\), \(D\), then the circles \(M_1\), \(M_2\) can be touched by a particular circle (\(M_3\)) at the points \(A\), \(B\), by another circle at the points \(C\), \(D\), by a third circle at the points \(A\), \(C\), and finally by a fourth circle at the points \(B\), \(D\). Or, what is the same thing:

``Every circle \(P\) (e.g., \(ABCD\)) that cuts two given circles \(M_1\), \(M_2\) at right angles cuts them at four points \(A\), \(B\), \(C\), \(D\) at which four particular circles can touch them; that is, each of the four circles touches the given circles at two of the four points of intersection just named.''

\Head{\SecKey{I2-s5}5.}
Imagine all possible circles \(P_1\), \(P_2\), \(P_3 \ldots\) each of which cuts two given circles \(M_1\), \(M_2\) (\Go{en-fig-I2.8}{Fig. 8}) at right angles. Then by \Go{en-I2-s3}{No. 3} any two of them have the axis \(M_1\), \(M_2\) of the latter circles as their line of equal powers, so all the circles \(P_1\), \(P_2\), \(P_3 \ldots\) have the axis \(M_1M_2\) as their common line of equal powers. That is (\Go{en-I2-s3}{No. 3}), the locus of the center of a circle (\(M_1\), \NFolio{S1}{26}\(M_2\), \(M_3 \ldots\)) that cuts all the circles \(P_1\), \(P_2\), \(P_3 \ldots\) at right angles is the axis \(M_1M_2\) of the given circles \(M_1\), \(M_2\).

\Figs{\OneFig{I2.8}{8}}
The two groups of circles \(P_1\), \(P_2\), \(P_3 \ldots\) and \(M_1\), \(M_2\), \(M_3 \ldots\) thus stand in such a relation to each other that every circle of one family cuts every circle of the other family at right angles, and so the circles of either family have the axis of the other as their line of equal powers.

Since the circles \(P_1\), \(P_2\), \(P_3 \ldots\) have the axis \(M_1\), \(M_2\), \(M_3 \ldots\) as their line of equal powers, it follows that if any two of them intersect, then all of them intersect at the same two points \(A\), \(B\), and their common chord \(AB\) is the axis \(M_1\), \(M_2\), \(M_3 \ldots\) just mentioned. But if the circles of one family \(P_1\), \(P_2\), \(P_3 \ldots\) intersect, then no circle of the other family \(M_1\), \(M_2\), \(M_3 \ldots\) can intersect another. Thus:

``All the circles \(P_1\), \(P_2\), \(P_3 \ldots\), each of which cuts two given circles \(M_1\), \(M_2\) or \(M_1\), \(M_3\) at right angles, the given circles lying outside one another or one inside the other, intersect at two fixed points \(A\), \(B\).'' And:

``Of all the circles \(M_1\), \(M_2\), \(M_3 \ldots\) that cut two given intersecting circles \(P_1\), \(P_2\) at right angles, none can intersect another.''

Since by \Go{en-I2-s4}{No. 4} the chords that the circle \(M_1\) has in common with any two circles of the family \(P_1\), \(P_2\), \(P_3 \ldots\) meet the axis \(M_1M_2\) (as the line of equal powers of the latter circles \(P_1\), \(P_2 \ldots\)) at a single point, it follows that all the chords \(DC\), \(EF \ldots\) that the circle \(M_1\) has in common with the circles \(P_1\), \(P_2\), \(P_3 \ldots\) taken one by one meet at a fixed point \(M\) on the axis \(M_1M_2\). For the same reason, all the chords \(DC\), \(HI\), \(\ldots\) that the circle \(P_1\) has in common with the circles \(M_1\), \(M_2\), \(M_3 \ldots\) taken one by one meet at a fixed point \(P\) on the axis \(P_1P_2\). Note also that, since the circles \(P_1\), \(P_2\), \(P_3 \ldots\) cut the circle \(M_1\) at right angles, the radii \(P_1C\), \(P_1D\), \(P_2E\), \(\ldots\) drawn to the points of intersection touch the circle \(M_1\), and likewise the radii \(M_1C\), \(M_1D\), \(M_2H\), \(\ldots\) touch the circle \(P_1\). From the above we then have the following familiar theorems:

``If from arbitrary points \(M_1\), \(M_2 \ldots\) (\Go{en-fig-I2.9}{Fig. 9}) on a given straight line \(M_1M_2\) that cuts a given circle \(P_1\) we draw tangents to the circle, then the chords \(CD\), \(HI \ldots\) that join the points of contact of the tangents from each point pass through one and the same point \(P\) outside the circle.'' And:

\Figs{\OneFig{I2.9}{9}}
``If from arbitrary points \(P_1\), \(P_2 \ldots\) (\Go{en-fig-I2.10}{Fig. 10}) on a straight line \(P_1P_2\) we draw two tangents apiece to a given circle \(M_1\) that this line does not cut, then the chords \(CD\), \(EF \ldots\) \NFolio{S1}{27}that join the points of contact of the tangents from each point pass through a fixed point \(M\) inside the circle.''

\Figs{\OneFig{I2.10}{10}}
And conversely:

``If from a point \(P\) or \(M\) chosen arbitrarily in the plane of a given circle (\(P_1\) \Go{en-fig-I2.9}{Fig. 9} or \(M_1\) \Go{en-fig-I2.10}{Fig. 10}) we draw an arbitrary straight line (\(PCD\) or \(CMD\)) that cuts the circle, and draw tangents to the circle at the points of intersection (\(C\), \(D\)), then the locus of the point of intersection (\(M_1\) or \(P_1\)) of these two tangents is a straight line (\(M_1M_2 \ldots\) or \(P_1P_2 \ldots\)) perpendicular to the diameter (\(PP_1\) or \(MM_1\)) through the chosen point (\(P\) or \(M\)).''

It is easy to see where the chosen point \(P\) or \(M\) and the locus line \(M_1M_2\) or \(P_1P_2\) lie relative to one another and to the given circle (\(P_1\) or \(M_1\)), and how to determine them. Namely, the tangents \(PA\), \(PB\) drawn from the given point \(P\) (\Go{en-fig-I2.9}{Fig. 9}) to the given circle \(P_1\) necessarily touch the circle at the very points \(A\), \(B\) where the locus line \(M_1M_2\) cuts it, etc.

As is well known, these theorems hold in much the same way for every curve of the second degree. Analogous theorems hold for all surfaces of the second degree as well.

\Head{\SecKey{I2-s6}\HeadMark{I2-h186}{§ II. On Centers and Lines of Similitude for Circles Lying in the Same Plane. 6}§ II. On Centers and Lines of Similitude for Circles Lying in the Same Plane.\NL 6.}
If any three points \(M\), \(m\), \(A\) (\Go{en-fig-I2.11}{Fig. 11}) lying on a straight line are given, and through the point \(A\) we draw an arbitrary straight line \(AnN\), and from the points \(M\), \(m\) two arbitrary parallels \(MN\), \(mn\) as far as that line \(AnN\), then
\[MN:mn = MA:mA.\]

\Figs{\OneFig{I2.11}{11}}
``Conversely, if from the points \(M\), \(m\) we draw any two parallels \(MN_1\), \(mn_1\) of such lengths that
\[MN_1:mn_1 = MA:mA,\]
then their endpoints \(N_1\), \(n_1\) lie on a straight line with the point \(A\).''

A similar result holds if in place of the point \(A\) we take a point \(I\) lying \Sp{between} the two points \(M\), \(m\) (\Go{en-fig-I2.12}{Fig. 12}); only then the parallels \(MN\), \(mn\) or \(MN_1\), \(mn_1\) lie on \Sp{opposite} sides of the given straight line \(MIm\).

\Figs{\OneFig{I2.12}{12}}
\Head{\SecKey{I2-s7}7.}
If we draw two circles \(M\), \(m\) about the given points \(M\), \(m\) (\Go{en-fig-I2.11}{Fig. 11}, \Go{en-fig-I2.12}{12}) with two specified radii \(MN\), \(mn\), the following theorems follow directly from \Go{en-I2-s6}{No. 6}:

\NFolio{S1}{28}``For any two circles \(M\), \(m\) (\Go{en-fig-I2.11}{Fig. 11}), the endpoints \(N\), \(n\) of any two parallel radii \(MN\), \(mn\) on the same side of the axis \(Mm\) lie on a straight line with one and the same fixed point \(A\).'' And:

``For any two circles \(M\), \(m\) (\Go{en-fig-I2.12}{Fig. 12}), the endpoints \(N\), \(n\) of any two parallel radii \(MN\), \(mn\) on opposite sides of the axis lie on a straight line with one and the same fixed point \(I\).'' Further:

``If any straight line \(An_1N_1\) or \(N_1In_1\) (\Go{en-fig-I2.13}{Fig. 13}) passes through one of those fixed points \(A\) or \(I\), and we draw to it from the centers \(M\), \(m\) any two segments \(MN_1\), \(mn_1\) parallel to each other, these segments are in the same ratio as the radii of the circles; that is,
\[MN_1:mn_1 = MN:mn.\text{“}.\]
'' And conversely:

\Figs{\OneFig{I2.13}{13}}
``If from the centers \(M\), \(m\) of the given circles we draw any two parallel segments \(MN_1\), \(mn_1\) that are in the same ratio as the radii of the circles, their endpoints \(N_1\), \(n_1\) lie on a straight line with either \(A\) or \(I\), according as the segments are drawn on the same side or on opposite sides of the axis \(Mm\).''

We will call the two points \(A\), \(I\) belonging to two given circles \(M\), \(m\)

``\Sp{centers of similitude} of the two circles \(M\), \(m\),''

\noindent with \(A\) the \Sp{external} and \(I\) the \Sp{internal} center of similitude. Further, any such straight line \(An_1N_1\), \(n_1IN_1\) passing through either of the two centers of similitude \(A\) or \(I\) is to be called

``a \Sp{line of similitude} of the two circles \(M\), \(m\),''

\noindent again \Sp{external} or \Sp{internal} according as it passes through the external or the internal center of similitude.

If we denote the radii \(MN\), \(mn\) of the circles \(M\), \(m\) by \(R\), \(r\), \Go{en-I2-s6}{No. 6} gives the following equations for the positions of the two centers of similitude \(A\), \(I\):
\[R:r = MA:mA = MI:mI.\]

It follows that if, for example, \(R\) equals \(MA\), then \(r\) also equals \(mA\), and so the two circles touch each other internally at the point \(A\); or if \(R\) equals \(MI\), then \(r\) also equals \(mI\), and the given circles necessarily touch each other externally at the point \(I\). Conversely:

``If any two circles \(M\), \(m\) touch each other externally, the point of contact is also their internal center of similitude (\(I\)).'' And:

``If any two circles (\(M\), \(m\)) touch each other internally, the point of contact is also their external center of similitude (\(A\)).''

\NFolio{S1}{29}Since the endpoints of parallel radii of the two circles \(M\), \(m\) lie on a straight line with one of the two centers of similitude \(A\) or \(I\), it follows further, by taking the converse, that every straight line that passes through one of the two centers of similitude and intersects one circle must also intersect the other, and that the radii drawn to the points of intersection are parallel in pairs. If, then, the line touches one circle, it also touches the other. It follows further:

``If two given circles \(M\), \(m\) (\Go{en-fig-I2.14}{Fig. 14}) lie outside each other, the two external common tangents \(Bb\) and \(B_1b_1\) meet at the external center of similitude \(A\), and the two internal common tangents \(Cc\) and \(C_1c_1\) meet at the internal center of similitude \(I\).''

\Figs{\OneFig{I2.14}{14}}
This makes it easy to draw a common tangent to two given circles.

Finally, note that, as the equation above shows, when one circle lies inside the other, the centers of similitude lie inside both circles.

\Head{\SecKey{I2-s8}8.}
Let \(M_1\), \(M_2\), \(M_3\) (\Go{en-fig-I2.15}{Fig. 15}) be the centers of three arbitrary circles \(M_1\), \(M_2\), \(M_3\) given in size and position. By \Go{en-I2-s7}{No. 7}, each pair among these three circles has two centers of similitude. Let \(A_3\) and \(I_3\), \(A_2\) and \(I_2\), \(A_1\) and \(I_1\) be the centers of similitude of the pairs of circles \(M_1M_2\), \(M_1M_3\), \(M_2M_3\).

\Figs{\OneFig{I2.15}{15}}
Since the straight line \(A_3A_2\) passing through the centers of similitude \(A_3\) and \(A_2\) is, by virtue of the first point, an external line of similitude of the circles \(M_1\), \(M_2\) and, by virtue of the second, of the circles \(M_1\), \(M_3\) (\Go{en-I2-s7}{No. 7}), it is also an \Sp{external} line of similitude of the circles \(M_2\), \(M_3\), and so passes through their \Sp{external} center of similitude \(A_1\); that is, the three centers of similitude \(A_3\), \(A_2\), \(A_1\) lie on a straight line. By much the same reasoning we conclude that the three centers of similitude \(A_3\), \(I_1\), \(I_2\), the three \(A_2\), \(I_1\), \(I_3\), and the three \(A_1\), \(I_2\), \(I_3\) also lie on straight lines. We thus find the following theorem:

``Of the six centers of similitude belonging to any three given circles taken in pairs, there are four sets of three that lie on a straight line: the three external centers lie on one straight line, and each external center lies on a straight line with the two internal centers of similitude that belong to the other pairs of circles.''

We will call these four straight lines, each of which passes through three centers of similitude of the given circles and is thus similarly situated with respect to all three circles,

``\Sp{lines of similitude of the three circles \(M_1\), \(M_2\), \(M_3\)},'' \NFolio{S1}{30}with the line \(A_3A_2A_1\) as the \Sp{external} line of similitude and the three lines \(A_3I_1I_2\), \(A_2I_1I_3\), \(A_1I_2I_3\) as the \Sp{internal} lines of similitude.

Since the two external common tangents of two circles lying outside each other meet at the external center of similitude of the circles, whereas the two internal common tangents meet at their internal center of similitude (\Go{en-I2-s7}{No. 7}, \Go{en-fig-I2.14}{Fig. 14}), the preceding theorem gives the following at once:

``If we draw both pairs of common tangents (that is, the two external and the two internal tangents) to each pair among three circles \(M_1\), \(M_2\), \(M_3\) (\Go{en-fig-I2.16}{Fig. 16}) given in size and position and lying outside one another, then the three points of intersection (\(A_3\), \(A_2\), \(A_1\)) of the three pairs of external tangents\Fn{M. \Name{Hirsch} proves this first case on p. 368 of the second volume of his ``Sammlung geometrischer Sätze etc.''} lie on a straight line, and so does the point of intersection of each pair of external tangents with the two points of intersection of the two pairs of internal tangents belonging to the other pairs of circles (that is, \(A_3I_1I_2\), \(A_2I_1I_3\), \(A_1I_2I_3\)).''

\Figs{\OneFig{I2.16}{16}}
Since by \Go{en-I2-s7}{No. 7} the point of contact of two circles is also one of their centers of similitude, this fact and the theorem above give the further result:

``If any circle \(M_3\) touches two given circles \(M_1\), \(M_2\), the two points of contact lie on a straight line with one of the two centers of similitude of the given circles.''

For the points at which the circle \(M_3\) touches the two given circles \(M_1\), \(M_2\) are also two of the four centers of similitude \(A_1\), \(I_1\), \(A_2\), \(I_2\) that this circle has with those two. The points of contact are thus either
\[\begin{array}{rcccccl} \text{1)} & \text{the} & \text{two} & \text{centers of similitude} & A_1 & \text{and} & A_2, \\ \text{or 2)} & \text{-} & \text{-} & \text{-} & I_1 & \text{-} & I_2, \\ \text{or 3)} & \text{-} & \text{-} & \text{-} & A_1 & \text{-} & I_2, \\ \text{or 4)} & \text{-} & \text{-} & \text{-} & I_1 & \text{-} & A_2, \end{array}\]
and therefore in the first two cases (1, 2) lie on a straight line with the external center of similitude \(A_3\) of the given circles \(M_1\), \(M_2\), and in the last two cases (3, 4) with their internal center of similitude \(I_3\). We can therefore state the theorem more precisely as follows:

``If any circle \(M_3\) touches two circles \(M_1\), \(M_2\) given in size and position in like manner (that is, either both internally (1) or both externally (2)), the two points of contact lie on a straight line with the \Sp{external} center of similitude \(A_3\); but if it touches them in unlike manner (that is, one externally and the other internally (3, 4)), the two points of contact lie on a straight line with the \Sp{internal} center of similitude (\(I_3\)) of the given circles.''

\NFolio{S1}{31}\Head{\SecKey{I2-s9}\HeadMark{I2-h221}{§ III. On the Common Power of Circles in the Same Plane. 9}§ III. On the Common Power of Circles in the Same Plane.\NL 9.}
By § I. \Go{en-I2-s4}{No. 4}, two given circles \(M_1\), \(M_2\) can be touched by four definite circles at the very points \(A\), \(B\), \(C\), \(D\) where any circle \(P\) intersects them at right angles. For example, if the circle \(P\) (\Go{en-fig-I2.17}{Fig. 17}) intersects the two given circles \(M_1\), \(M_2\) at right angles at the points \(A\), \(D\), \(C\), \(B\), one definite circle can touch them in like manner at the points \(A\), \(B\), and a second at the points \(D\), \(C\), whereas a third circle can touch them in unlike manner at the points \(A\), \(C\), and finally a fourth at the points \(D\), \(B\).

\Figs{\OneFig{I2.17}{17}}
By § II. \Go{en-I2-s8}{No. 8}, however, the two points of contact at which any circle touches two given circles \(M_1\), \(M_2\) in like manner lie on a straight line with their external center of similitude (\(A_3\)), whereas the points of contact at which any circle touches the given circles in unlike manner lie on a straight line with their internal center of similitude (\(I_3\)). Consequently the four points just named \(A\), \(D\), \(C\), \(B\), at which any circle \(P\) intersects two given circles \(M_1\), \(M_2\) at right angles, lie in pairs on straight lines with both the external (\(A_3\)) and the internal center of similitude (\(I_3\)) of the latter circles. That is, each triple of points \(A_3AB\), \(A_3DC\), \(AI_3C\), \(DI_3B\) lies on a straight line. We thus find the following theorem:

``If any circle \(P\) intersects two given circles \(M_1\), \(M_2\) at right angles, the four points of intersection \(A\), \(D\), \(C\), \(B\) lie in pairs on straight lines with both the external center of similitude (\(A_3\)) and the internal center of similitude (\(I_3\)) of the given circles.'' Or, what comes to the same thing:

``If from any point \(P\) on the line of equal powers (\(PG\)) of two given circles \(M_1\), \(M_2\) we draw four tangents \(PA\), \(PD\), \(PC\), \(PB\) to those circles and join their four points of contact \(A\), \(B\), \(C\), \(D\) in pairs by six straight lines, then two of these lines \(BA\) and \(CD\) meet at a fixed point \(A_3\) (the external center of similitude), and two others \(AC\) and \(BD\) meet at a fixed point \(I_3\) (the internal center of similitude). The locus of the point of intersection \(P_1\) of the third pair of lines \(DA\) and \(CB\), on the other hand, is the line \(PG\) itself (§ I. \Go{en-I2-s4}{No. 4}), and finally each of the latter two lines \(DA\), \(CB\) passes through a fixed point (\(Q_1\), \(Q_2\)) (§ I. \Go{en-I2-s5}{No. 5})''\Fn{This theorem is a special case of the general theorem on p. 10, No. VII, of the preceding paper. The present line \(PG\) corresponds to the line \(L\) there, and the line \(l\) there is infinitely distant in the present case.}.

\NFolio{S1}{32}\Head{\SecKey{I2-s10}10.}
Since all possible circles \(P\) that intersect two given circles \(M_1\), \(M_2\) at right angles have the axis \(A_3M_1I_3M_2\) of the latter circles as their common line of equal powers (§ I. \Go{en-I2-s5}{No. 5}), and since, as we have just proved (\Go{en-I2-s9}{No. 9}), the four points at which such a circle \(P\) intersects the two given circles lie in pairs on straight lines with both the external and the internal center of similitude of the latter circles, it follows that both
\[A_3A \times A_3B = A_3D \times A_3C, \text{ and } I_3A \times I_3C = I_3D \times I_3B\]
are constant products, however the intersecting circle may change in size and position under the given condition. For the first product equals the power of the point \(A_3\) with respect to the circle \(P\), and the latter product equals the power of the point \(I_3\) with respect to the same circle. Both products are therefore constant, because, as we have already noted, all the circles \(P\) have the line \(A_3I_3\) as their line of equal powers.

If we apply this property to the two given circles \(M_1\), \(M_2\), we get the following theorem:

``If from a center of similitude \(A_3\) or \(I_3\) of two given circles \(M_1\), \(M_2\) we draw any straight line \(A_3AB\) or \(AI_3C\) that intersects the circles, the product \(A_3A \times A_3B\) or \(AI_3 \times CI_3\) of the distances from the center of similitude to two points of intersection \(A\) and \(B\) or \(A\) and \(C\) of that line with the two circles, for which the corresponding radii \(M_1A\) and \(M_2B\) or \(M_1A\) and \(M_2C\) are not parallel, has a constant value.''

By the

``\Sp{common power of the two given circles \(M_1\), \(M_2\) with respect to their center of similitude \(A_3\) or \(I_3\)}''

\noindent we will mean this constant product.

\Head{\SecKey{I2-s11}11.}
Now when the given circles \(M_1\), \(M_2\) lie outside each other, as in \Go{en-fig-I2.17}{Fig. 17}, the power of the point \(A_3\) with respect to the circle \(P\) equals the square of the tangent \(A_3E\) drawn from the point to the circle \(P\), so this tangent has the same length for every circle \(P\). If, then, we use it as the radius of a circle \(A_3\) about the point \(A_3\), this circle intersects every circle \(P\) at right angles. The power of the point \(I_3\), on the other hand, which lies inside the circle \(P\), equals the square of half the shortest chord of the circle \(P\) through that point (§ I. \Go{en-I2-s2}{No. 2}), so this half chord has the same length for every circle \(P\). In other words, a circle \(I_3\) drawn about the point \(I_3\) with this half chord as radius is intersected by every circle \(P\) at the ends of a diameter; that is, the points \NFolio{S1}{33}at which any circle \(P\) intersects the circle \(I_3\) are also the endpoints of a diameter of the latter circle.

These two circles \(A_3\), \(I_3\), drawn about the centers of similitude \(A_3\) and \(I_3\) as just described, whose radii when squared equal the common powers of the given circles \(M_1\), \(M_2\) with respect to the points \(A_3\), \(I_3\), are to be

called ``\Sp{power circles of the two given circles \(M_1\), \(M_2\)},''

\noindent with the circle \(A_3\) as the \Sp{external} power circle and the circle \(I_3\) as the \Sp{internal} power circle.

Note also that when the given circles lie one inside the other (as in \Go{en-fig-I2.7}{Fig. 7}), the reverse holds: in this case the \Sp{internal} power circle \(I_3\) intersects every circle \(P\) at right angles, while the \Sp{external} power circle \(A_3\) is intersected by every circle \(P\) at the ends of a diameter. And if the two given circles \(M_1\), \(M_2\) intersect each other, both the external and the internal power circle intersect every circle \(P\) at right angles.

\Head{\SecKey{I2-s12}12.}
Since the two points \(A\) and \(B\) or \(D\) and \(C\) (\Go{en-fig-I2.17}{Fig. 17}), for which, by \Go{en-I2-s10}{No. 10}, the product \(A_3A \times A_3B\), equal to \(A_3D \times A_3C\), is constant, or which determine the power with respect to the center of similitude \(A_3\), lie on the same side of the latter point (\(A_3\)), we will express this by saying: ``\Sp{the power belonging to the center of similitude \(A_3\) is external}; and if the points \(A\) and \(C\) or \(D\) and \(B\), which determine the common power of the given circles \(M_1\), \(M_2\) with respect to the center of similitude \(I_3\), lie on opposite sides of the point \(I_3\), we will say: \Sp{the common power of the given circles belonging to the center of similitude \(I_3\) is internal}.''

More generally, of any two points \(X\) and \(Y\) that lie on a straight line with the point \(A_3\) and on the same side of it, at such distances from it that the product \(A_3X \times A_3Y\) equals the common power of the given circles belonging to \(A_3\), we will say: ``\Sp{they are power-holding with respect to the center of similitude \(A_3\)}.'' Likewise, any two points \(X\) and \(Y\) that lie on a straight line with the point \(I_3\) but on opposite sides of it, at such distances from it that the product \(I_3X \times I_3Y\) equals the corresponding common power, are to be called ``\Sp{power-holding points with respect to the center of similitude \(I_3\)}.''

Finally, of any circle \(K\) whose power with respect to one of the two centers of similitude \(A_3\) or \(I_3\) is of the same kind (external or internal) as, and equal to, the common power of the given circles \(M_1\), \(M_2\) belonging to that same point, we will say: ``\Sp{it is} \NFolio{S1}{34}\Sp{power-holding with respect to the center of similitude in question}.''

It is then clear that every circle through any two \Sp{power-holding} points is also \Sp{power-holding}; and further, that every circle \(K\) that is \Sp{power-holding} with respect to the center of similitude \(A_3\) intersects the power circle \(A_3\) \Sp{at right angles}, and that every circle \(K\) that is \Sp{power-holding} with respect to the center of similitude \(I_3\) intersects the power circle \(I_3\) \Sp{at the ends of a diameter}.

Now the circle that touches the two given circles at the points \(A\) and \(B\) (or \(D\) and \(C\)) in like manner (\Go{en-I2-s9}{No. 9}) is, by virtue of these points, power-holding with respect to the external center of similitude \(A_3\). Likewise, the circle that touches the given circles at the points \(A\) and \(C\) in unlike manner is, by virtue of these points, power-holding with respect to the internal center of similitude \(I_3\). Hence the following theorem:

``Every circle \(K\) that touches two given circles \(M_1\), \(M_2\) lying outside each other in like manner (that is, either touches both externally or touches and encloses both) is power-holding with respect to their external center of similitude \(A_3\) and intersects their external power circle \(A_3\) at right angles.'' And:

``Every circle \(K\) that touches two given circles \(M_1\), \(M_2\) lying outside each other in unlike manner is power-holding with respect to their internal center of similitude \(I_3\) and intersects their internal power circle \(I_3\) at the ends of a diameter.''

Something similar holds when the given circles, instead of lying outside each other, either lie one inside the other or intersect each other.

\Head{\SecKey{I2-s13}13.}
By \Go{en-I2-s12}{No. 12}, every circle \(K\) that touches two given circles \(M_1\), \(M_2\) in like manner is power-holding with respect to their external center of similitude \(A_3\), and every circle \(K\) that touches them in unlike manner is power-holding with respect to their internal center of similitude \(I_3\). Hence the following theorems:

``All circles that each touch the two given circles \(M_1\), \(M_2\) in like manner have the external center of similitude \(A_3\) of the latter circles as a common point of equal powers.'' And:

``All circles that each touch two given circles \(M_1\), \(M_2\) in unlike manner have the internal center of similitude of the latter circles as a common point of equal powers.'' Or again:

``If each of any two circles \(N_1\), \(N_2\) touches two given circles \(M_1\), \(M_2\) in like manner, the line of equal powers of the former pair of circles passes through the external center of similitude \(A_3\) of the latter pair.'' And:

\NFolio{S1}{35}``If each of any two circles \(N_1\), \(N_2\) touches two given circles \(M_1\), \(M_2\) in unlike manner, the line of equal powers of the former pair of circles passes through the internal center of similitude of the latter pair.'' It follows further:

``If each of the two circles \(M_1\), \(M_2\) touches several circles \(N_1\), \(N_2\), \(N_3 \ldots\) in like manner, the line of equal powers of the first two circles passes through the external center of similitude of every pair of the latter circles; or, the family of circles \(N_1\), \(N_2\), \(N_3 \ldots\) has that line as a common line of similitude.'' Or more generally:

``All circles \(N_1\), \(N_2\), \(N_3 \ldots\) that each touch two given circles \(M_1\), \(M_2\) in like manner have the line of equal powers \(l(12)\) of the latter circles as their common line of similitude.'' And:

``All circles \(N_1\), \(N_2\), \(N_3 \ldots\) that each touch two given circles \(M_1\), \(M_2\) in unlike manner have the line of equal powers of the latter circles as their common line of similitude.''

\ShortRule
\Head{\HeadMark{I2-h258}{§ IV. Generalization and Geometric Solution of Malfatti’s Problem}§ IV. Generalization and Geometric Solution of Malfatti's Problem.}
To show by a suitable example how fruitful the theorems set out in sections (I, II, III) are, we add the geometric solution and at the same time the generalization of \Name{Malfatti}'s problem\Fn{See ``Sammlung mathematischer Aufsätze von \Name{Crelle}, vol. I, p. 133''; \Name{Lehmus}, Lehrbuch der Geometrie, vol. 2; and \Name{Gergonne}, \emph{Annales de Mathématiques}, vols. I, II.}, but without proof:

\Head{\SecKey{I2-s14}\HeadMark{I2-h260}{14. Problem}14.\NL Problem.}
``In a given triangle \(ABC\) (\Go{en-fig-I2.18}{Fig. 18}), inscribe three circles \(a\), \(b\), \(c\) that touch one another and each touch two sides of the triangle, so that the circle \(a\) touches the sides \(AB\) and \(AC\), the circle \(b\) the sides \(BA\) and \(BC\), and the circle \(c\) the sides \(CA\) and \(CB\).''

\Figs{\OneFig{I2.18}{18}}
\Head{\HeadMark{I2-h262}{Solution}Solution.}
1) Bisect the angles of the given triangle with the three lines \(AM\), \(BM\), \(CM\). As we know, these three lines meet at one and the same point \(M\).

2) In the triangle \(AMB\) inscribe the circle \(c_1\), which touches the side \(AB\) at the point \(C_1\), and in the triangle \(BMC\) inscribe the circle \(a_1\).

\NFolio{S1}{36}3) From the point \(C_1\) draw the tangent \(C_1A_2\) to the circle \(a_1\), and inscribe

4) the circle \(b\) in the triangle \(C_1A_2B\). This is one of the three required circles.

The other two required circles \(a\), \(c\) are found in much the same way. The tangent \(C_1B_2A_2\) just mentioned touches not only the circle \(a_1\) but also the circle \(b_1\) inscribed in the triangle \(AMC\), so the circle \(a\) inscribed in the triangle \(C_1B_2A\) is likewise one of the three circles sought. Similarly, from the point \(B_1\) where the circle \(b_1\) touches the side \(AC\) we can draw a line that touches not only the two circles \(a_1\) and \(c_1\) but also the two required circles \(a\) and \(c\); and likewise a line through the point \(A_1\) where the circle \(a_1\) touches the side \(BC\) touches each of the four circles \(b_1\), \(c_1\), \(b\), \(c\).

Since the two circles \(a\) and \(b\) touch each other and each touches the line \(C_1B_2A_2\), it is easy to see that they touch it at one and the same point. Likewise the two circles \(a\) and \(c\) touch the line just mentioned through the point \(B_1\) at one and the same point, and the two circles \(b\) and \(c\) likewise touch the line just mentioned through the point \(A_1\) at one and the same point. Thus the three straight lines just mentioned, which pass through the points \(C_1\), \(B_1\), \(A_1\), meet at one and the same fixed point (§ I. \Go{en-I2-s4}{No. 4}).

The problem by no means has only one solution. The three required circles can also lie outside the given triangle and touch its sides extended, for example above the side \(BC\) in the region \(M_1\), or above the side \(CA\) in the region \(M_2\), or above the side \(AB\) in the region \(M_3\). For if we bisect each of the six angles (the interior and the exterior angles) of the given triangle, the bisectors meet three at a time at four different points. These are the four points \(M\), \(M_1\), \(M_2\), \(M_3\). Each of these four points, for example the point \(M\), forms with the vertices of the given triangle \(ABC\) the three triangles \(AMB\), \(BMC\), \(CMA\). The three sides of each of these triangles can be touched by four definite circles, so these three triangles have twelve definite circles associated with them, including the three circles \(a_1\), \(b_1\), \(c_1\) named above. With these twelve circles, at least eight different solutions seem possible along the lines of the preceding solution. And since the same holds for each of the other three points \(M_1\), \(M_2\), \(M_3\), the problem admits at least 32 different solutions, all similar to the solution above.

\NFolio{S1}{37}These 32 solutions do not include the special cases in which two of the three required circles touch a side of the given triangle at one and the same point; there are another 48 such special cases. For example, among the 32 solutions of the problem above listed in vol. I, p. 348, of \Name{Gergonne}'s Annales de Mathématiques, twenty-four belong to the 48 cases excluded here.

The present problem can also be viewed as a special case of the following, more general problem.

\Head{\SecKey{I2-s15}\HeadMark{I2-h272}{15. Problem}15.\NL Problem.}
``Three arbitrary circles in the same plane are given in size and position. Draw three other circles that touch one another and each touch two of the given circles, but in such a way that each of the three given circles also touches two of the circles to be found.''

For example, if the three circles \(M_1\), \(M_2\), \(M_3\) (\Go{en-fig-I2.19}{Fig. 19}) are given, we are to find three circles \(m_1\), \(m_2\), \(m_3\) that touch one another at the points \(b_1\), \(b_2\), \(b_3\), and such that at the same time the circle \(m_1\) touches the circles \(M_2\) and \(M_3\), the circle \(m_2\) touches the circles \(M_1\) and \(M_3\), and the circle \(m_3\) touches the circles \(M_1\) and \(M_2\).

\Figs{\OneFig{I2.19}{19}}
\Head{\HeadMark{I2-h275}{Solution}Solution.}
1) Find the three \Sp{external centers of similitude} \(A_3\), \(A_2\), \(A_1\) belonging to the three given circles \(M_1\), \(M_2\), \(M_3\) taken in pairs (§ II. \Go{en-I2-s7}{No. 7}), and construct the power circles \(A_3\), \(A_2\), \(A_1\) belonging to these centers of similitude (§ III. \Go{en-I2-s11}{No. 11}). Their radii are \(A_3C_3\), \(A_2C_2\), \(A_1C_1\), respectively, and the circles will meet at a definite point \(D\).

2) Then draw the three circles \(\mu_1\), \(\mu_2\), \(\mu_3\), the first touching the three circles \(M_1\), \(A_2\), \(A_3\), the second the three circles \(M_2\), \(A_3\), \(A_1\), and the third the three circles \(M_3\), \(A_2\), \(A_1\).

3) Next draw a circle whose circumference \(b_1B_1\beta_1\) passes through the point of contact \(B_1\) of the circles \(M_1\) and \(\mu_1\), and which touches the circles \(\mu_2\), \(\mu_3\), but in such a way that it touches and encloses the circle \(\mu_3\), which depends on the smaller (\(M_3\)) of the two circles \(M_2\), \(M_3\):

4) Finally, the circle \(m_2\) drawn so as to touch the circles \(M_1\), \(M_3\) and the circle (\(b_1B_1\beta_1\)) is one of the three required circles.

\NFolio{S1}{38}The other two required circles \(m_1\), \(m_3\) are found in a similar way. For example, the circle \(m_3\) can be found directly from the preceding construction if, in place of the circle \(m_2\) (4), we draw a circle \(m_3\) that touches the circles \(M_1\), \(M_2\) and the circle (\(b_1B_1\beta_1\)). Note that both circles \(m_2\) and \(m_3\) touch the auxiliary circle (\(b_1B_1\beta_1\)) at one and the same point \(b_1\).

The many different solutions this problem admits are in the main similar to the one above. Even when the given circles \(M_1\), \(M_2\), \(M_3\), instead of lying outside one another as in \Go{en-fig-I2.19}{Fig. 19}, intersect one another or lie one inside another, the solutions remain entirely similar to one another.

Suppose that the three given circles \(M_1\), \(M_2\), \(M_3\) intersect one another so as to form several curvilinear triangles. If we then keep the vertices \(A\), \(B\), \(C\) of one such triangle fixed and let the circles grow without bound until they become straight lines, the present problem and solution give us the problem and solution in \Go{en-I2-s14}{No. 14}. For the present power circles \(A_1\), \(A_2\), \(A_3\) then become the straight lines \(AM\), \(BM\), \(CM\) there, etc., so in this respect the problem in \Go{en-I2-s14}{No. 14} can, as we said above, be viewed as a special case of the present one.

But the preceding problem can itself be viewed as a special case of the following one.

\Head{\SecKey{I2-s16}\HeadMark{I2-h284}{16. Problem}16.\NL Problem.}
``On a spherical surface three arbitrary circles \(M_1\), \(M_2\), \(M_3\) are given in size and position. Find three other circles \(m_3\), \(m_2\), \(m_1\) on the same spherical surface that touch one another, and such that the circle \(m_3\) also touches the circles \(M_1\) and \(M_2\), the circle \(m_2\) the circles \(M_1\) and \(M_3\), and the circle \(m_1\) the circles \(M_2\) and \(M_3\).'' Or, what comes to the same thing:

``If three arbitrary right cones with a common vertex are given in size and position, draw three other right cones from the same vertex that touch one another and each touch two of the given cones.''

The solution of this problem is exactly like the one in (15). The theorems developed in sections (I, II, III) for circles in the same \Sp{plane} hold in much the same way for circles on the same \Sp{spherical surface}, as we will prove elsewhere. We mention just one example: ``Just as two circles in the same plane have two centers of similitude, each the center of a power circle, \NFolio{S1}{39}so any two circles on the same spherical surface have two centers of similitude (four, strictly speaking, for each occurs twice), each the \Sp{pole} of a definite circle that in a certain respect takes the place of the power circle.'' And just as all the lemmas about circles in the same \Sp{plane} that were needed for the solution in \Go{en-I2-s15}{No. 15} hold analogously for circles on the same \Sp{spherical surface}, so the solution of the present problem is exactly like the one in \Go{en-I2-s15}{No. 15}, which is thus contained in the present solution.

If we let the spherical surface become a \Sp{plane} by moving its center infinitely far away, the present problem at the same time becomes the problem in \Go{en-I2-s15}{No. 15}. In this respect the latter, as we said in \Go{en-I2-s15}{No. 15}, can be viewed as a special case of the former.

Another special case of the present problem is the one in which the three given circles on the spherical surface become great circles, that is, the following problem.

\Head{\SecKey{I2-s17}\HeadMark{I2-h290}{17. Problem}17.\NL Problem.}
``In a given spherical triangle inscribe three circles that touch one another and each touch two sides of the triangle.'' Or, what comes to the same thing:

``In a given three-edged solid angle inscribe three right cones that touch one another and each touch two faces of the solid angle.''

The solution of this special problem is similar to the one in \Go{en-I2-s14}{No. 14}. In place of the auxiliary lines \(AM\), \(BM\), \(CM\) there, which bisect the angles of the given triangle, we have arcs of great circles that bisect the angles of the given spherical triangle, etc.

The following problem is more general still than \Go{en-I2-s16}{No. 16} and in a certain sense includes all the previous problems as special cases.

\Head{\SecKey{I2-s18}\HeadMark{I2-h295}{18. Problem}18.\NL Problem.}
``If three arbitrary plane curves (of the second degree) on any surface of the second degree are given in size and position, find three other plane curves on the same surface that touch one another and each touch two of the given curves.''

In form, the solution of this problem is quite similar to the solutions of the earlier problems, especially \Go{en-I2-s16}{No. 16}. For the \NFolio{S1}{40}means used in the earlier solutions apply in much the same way to plane curves on the same surface of the second degree, as we will show elsewhere. For example, any two plane curves on such a surface have, just as two circles on a spherical surface do (\Go{en-I2-s16}{No. 16}), two (strictly speaking, four) centers of similitude. These are poles of two definite plane curves (lying on the same surface) that in a certain sense take the place, for the two given curves, of the power circles for two circles on a spherical surface. Thus the solution of the present problem, too, is exactly like the one in \Go{en-I2-s16}{No. 16} or in \Go{en-I2-s15}{No. 15}, so that the latter is contained in the present one.

\Head{\SecKey{I2-s19}19.}
Finally, note that the problem posed in the note on p. 196 of vol. I of \Name{Gergonne}'s Annales de Mathématiques, then repeated in vol. II, p. 287, and finally brought up again in the note on p. 298 of vol. X:

``In a given four-faced solid inscribe four spheres that touch one another and each of which also touches three faces of the given solid,'' \Sp{is overdetermined}, as is easy to see.

In place of this problem, which can be solved only in restricted special cases, we can pose the following problem:

``In a given solid bounded by four plane surfaces inscribe three spheres that touch one another and each of which also touches three faces of the solid.''

This problem is just \Sp{determinate}. It can always be solved.

\Head{\SecKey{I2-s20}\HeadMark{I2-h304}{§ V. Further Consequences of the Common Power of Circles in the Same Plane. 20}§ V. Further Consequences of the Common Power of Circles in the Same Plane.\NL 20.}
When a straight line intersects two circles given in size and position and passes through one of their two centers of similitude, the radii drawn to the points of intersection are parallel in pairs by \Go{en-I2-s7}{No. 7}, and by \Go{en-I2-s10}{No. 10} the product of the distances from that center of similitude to two such points of intersection whose corresponding radii are not parallel is a constant, which we have called the common power of the circles with respect to the center of similitude. For example, if from the external center of similitude \(A\) of the two given circles \NFolio{S1}{41}\(m\), \(M\) (\Go{en-fig-I2.20}{Fig. 20}) we draw the straight line \(Ab_1bBB_1\), which intersects the circles at the points \(b_1\), \(b\), \(B\), \(B_1\), the radii \(mb_1\) and \(MB\) are parallel, as are \(mb\) and \(MB_1\). On the other hand, both the points \(b\) and \(B\) and the points \(b_1\) and \(B_1\) are power-holding with respect to the center of similitude \(A\); that is, the product \(Ab \times AB\), equal to \(Ab_1 \times AB_1\), is a constant \(a^2\), however the intersecting line may change its position.

\Figs{\OneFig{I2.20}{20}}
It is clear that to a given point \(b\) or \(b_1\) there corresponds only a single point \(B\) or \(B_1\) such that the two together are power-holding with respect to the center of similitude \(A\); that is, both points lie on the same side of \(A\) (in the present case), and the product \(Ab \times AB\) or \(Ab_1 \times AB_1\) equals a given quantity \(a^2\). Thus every point \(B\) that is power-holding with respect to the center of similitude \(A\) together with any point \(b\) on the circumference of the circle \(m\) necessarily lies on the circumference of the circle \(M\). Hence the following theorem:

``Given any point \(A\) in a plane and a circle \(m\) given in position and size, draw from the point a straight line that intersects the circle at the points \(b\), \(b_1\). Choose the points \(B\), \(B_1\) on this line so that they lie on the same side of \(A\) as the corresponding points \(b\), \(b_1\), and the product \(Ab \times AB\), equal to \(Ab_1 \times AB_1\), equals a given quantity \(a^2\). The locus of the points \(B\), \(B_1\) is then the circumference of a definite circle \(M\). The given point \(A\) is a center of similitude of this circle and the given circle \(m\), and the quantity \(a^2\) is their common power with respect to that point.''

Something similar holds with respect to the internal center of similitude \(I\) (\Go{en-I2-s7}{No. 7}) of two circles \(m\), \(M\) lying outside each other, and also for two circles lying one inside the other or intersecting each other.

\Head{\SecKey{I2-s21}21.}
If the two pairs of circles \(m\), \(M\) and \(m_1\), \(M_1\) (\Go{en-fig-I2.21}{Fig. 21}) have the same point \(A\) as a center of similitude and, with respect to it, have equal common powers of the same kind (\Go{en-I2-s12}{No. 12}), then the points at which, for example, the circles \(M\), \(M_1\) intersect each other form power-holding pairs with the points at which the circles \(m\), \(m_1\) intersect each other, with respect to the center of similitude \(A\). For if the circles \(M\), \(M_1\) intersect each other at the points \(B\) and \(C\), it follows (\Go{en-I2-s20}{No. 20}) that, for example, the point \(b\) that is power-holding with the point \(B\) with respect to the center of similitude \(A\) lies, by the assumption and by virtue of the pair of circles \(m\), \(M\), on the circumference of the circle \(m\), and by virtue of the pair of circles \(m_1\), \(M_1\), on the circumference of the circle \(m_1\). Consequently \NFolio{S1}{42}it lies on both circles \(m\), \(m_1\) at once; that is, it is one of their points of intersection. Hence:

\Figs{\OneFig{I2.21}{21}}
``If two pairs of circles \(m\), \(M\) and \(m_1\), \(M_1\) have one and the same point \(A\) as a center of similitude and, with respect to it, have equal common powers of the same kind, then the points of intersection of the circles \(M\), \(M_1\) lie in pairs with those of the circles \(m\), \(m_1\) on straight lines through the center of similitude \(A\), as do the points of intersection of the circles \(M\), \(m_1\) with those of the circles \(m\), \(M_1\); that is, \(AbB\), \(AcC\), \(AdD\), \(AeE\) are straight lines.''

It is clear that if, for example, the points \(B\), \(C\) at which the circles \(M\), \(M_1\) intersect each other coincide, then the two points of intersection \(b\), \(c\) of the circles \(m\), \(m_1\) must also coincide. From this we get the following as a special case of the present theorem:

``If two pairs of circles \(m\), \(M\) and \(m_1\), \(M_1\) have one and the same point \(A\) as a center of similitude and, with respect to it, have equal common powers of the same kind, and two of these circles that do not form a pair (for example, \(M\), \(M_1\)) touch each other, the two remaining circles (\(m\), \(m_1\)) also touch each other, and the two points of contact lie on a straight line with the center of similitude \(A\) and are power-holding with respect to it.''

If we suppose the two circles \(m_1\), \(M_1\) coincide in a single circle \(M_1\), it follows further:

``If the power of a circle \(M_1\) with respect to the center of similitude \(A\) of two given circles \(m\), \(M\) is equal to and of the same kind as the common power of the latter circles with respect to the same point, then if the circle \(M_1\) touches one of the two circles \(m\), \(M\), it also touches the other, and the two points of contact lie on a straight line with the point \(A\) and are power-holding with respect to it.''

\Head{\SecKey{I2-s22}22.}
From what precedes we can draw, among others, the following remarkable consequences.

Let there be given, for example, two arbitrary circles \(n\), \(N\) lying one inside the other (that is, the circles \(cdDC\) and \(feEF\)) (\Go{en-fig-I2.22}{Fig. 22}). Let \(AG\) be their line of equal powers (\Go{en-I2-s3}{No. 3}), and let each of the two arbitrary circles \(m\), \(M\) touch the two given circles in unlike manner. It follows (\Go{en-I2-s13}{No. 13}) that the external center of similitude \(A\) of the two circles \(m\), \(M\) lies on the line \(GA\). It follows further (\Go{en-I2-s12}{No. 12}) that the power of each of the two given circles \(n\), \(N\) with respect to the center of similitude \(A\) is equal to and of the same kind as the common power of the circles \(m\), \(M\) with respect to the same point. Hence, if the circle \(m_1\) \NFolio{S1}{43}touches the three circles \(n\), \(N\), \(m\), the circle \(M_1\)---which has the point \(A\) as a center of similitude with the circle \(m_1\) and with respect to it has a common power equal to and of the same kind as that of the pair of circles \(m\), \(M\)---also touches the three circles \(n\), \(N\), \(M\) (\Go{en-I2-s21}{No. 21}). Clearly the same holds for a subsequent pair of circles \(m_2\), \(M_2\) that follows on from the pair of circles \(m_1\), \(M_1\), and so on. We draw the following theorems from this:

\Figs{\OneFig{I2.22}{22}}
``If we draw any two circles \(m\), \(M\) each of which touches in unlike manner two circles \(n\), \(N\) given in size and position and lying one inside the other, their external center of similitude \(A\) lies on the line of equal powers (\(GA\)) of the given circles. And if we then draw in the same way the pairs of circles \(m_1\), \(M_1\); \(m_2\), \(M_2\); \(m_3\), \(M_3\); \(\ldots\), which follow on from one another, that is, touch one another in order, then each of these pairs of circles has the same point \(A\) as its external center of similitude.''

Imagine continuing the sequence of circles \(M\), \(M_1\), \(M_2\), \(M_3\), \(\ldots\), each of which touches the two given circles \(n\), \(N\) in unlike manner and which touch one another in order, until we come back around to the first circle \(M\), and then on around the ring. The following different cases are possible: either the sequence closes on itself or it does not. That is, 1) either the first time we come back around to the circle \(M\) we already reach a circle \(M_{\mathrm{x}}\) that joins up with the circle \(M\), so that the next circle \(M_{\mathrm{x}+1}\) coincides with the circle \(M\), or only the second, third, fourth, \(\ldots\) time we come back around to the first member of the sequence do we reach a circle \(M_{\mathrm{x}}\) that joins up exactly with the circle \(M\); or 2) however far we continue the sequence, we never reach a circle that joins up with the circle \(M\), so that the region in which the sequence lies is incommensurable for it. Now by the preceding theorem the circles \(m\), \(m_1\), \(m_2\), \(\ldots\) and the corresponding circles \(M\), \(M_1\), \(M_2\), \(\ldots\) have the point \(A\) as their external center of similitude. It follows that if in the latter sequence of circles we reach, after one or more revolutions, a circle \(M_{\mathrm{x}}\) that joins up with the circle \(M\) (touches it), then in the former sequence the circle \(m_{\mathrm{x}}\) in the same place also joins up with the first member (\(m\)) of that sequence, and the sequence \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\mathrm{x}}\) makes as many revolutions as the sequence \(M\), \(M_1\), \(M_2\), \(\ldots\) \(M_{\mathrm{x}}\). From this we infer the following remarkable theorem:

``If the gap between two circles \(n\), \(N\) given in size and position and lying one inside the other is, for a particular sequence of circles \(M\), \(M_1\), \(M_2\), \(\ldots\) \(M_{\mathrm{x}}\) that each touch the given circles in unlike manner and touch one another in order, \NFolio{S1}{44}\Sp{commensurable}---that is, if the sequence consists of \(x+1\) members making \(u\) revolutions and the last circle \(M_{\mathrm{x}}\) touches the first \(M\) again---then the same gap is commensurable for any sequence of circles \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\mathrm{x}}\), wherever we choose the first member \(m\). The latter sequence likewise consists of \(x+1\) members making \(u\) revolutions, just as the former sequence does.''

It follows at once from this theorem ``that if the gap in question is incommensurable for any particular sequence of circles \(M\), \(M_1\), \(M_2\), \(\ldots\), then it is also incommensurable for every other sequence of circles \(m\), \(m_1\), \(m_2\), \(\ldots\).''

Note also that if the sequence closes on itself, that is, is commensurable, and \(u\) denotes its number of revolutions, the number of members in the sequence cannot be less than \(2u+1\).

From the above it follows further ``that if, for example, the circle \(q\) touches the three circles \(m\), \(m_1\), \(N\), then the circle \(Q\)---which has the point \(A\) as its external center of similitude with it, and with respect to that point has a common power equal to and of the same kind as those of the pairs of circles \(m\), \(M\) and \(m_1\), \(M_1\)---also touches the three circles \(M\), \(M_1\), \(N\). Or conversely, the two circles \(q\), \(Q\) that we inscribe in the two corresponding arbeloi (curvilinear triangles) \(bcd\), \(BCD\) share with the pairs of circles \(m\), \(M\) and \(m_1\), \(M_1\) one and the same point \(A\) as a center of similitude and, with respect to it, have equal common powers of the same kind. Likewise, the two circles \(o\), \(O\) that we inscribe in the arbeloi \(bef\) and \(BEF\) have the same point \(A\) as their external center of similitude and, with respect to it, have a common power equal to and of the same kind as that of each of the pairs just mentioned. And if we then inscribe two circles \(r\), \(R\) in two newly formed corresponding arbeloi---for example, in the arbelos \(bhk\) between the three circles \(m\), \(m_1\), \(q\) and in the corresponding arbelos \(BHK\) between the three circles \(M\), \(M_1\), \(Q\)---they too have the same point \(A\) as their external center of similitude, and so on, from generation to generation, to infinity.''

All the preceding theorems hold in exactly the same way if, instead of the two circles \(n\), \(N\) lying \Sp{one inside the other}, two circles lying \Sp{outside each other} are given, as is easy to see.

Further, similar theorems hold for circles on one and the same spherical surface, and in general for plane curves on one and the same surface of the second degree. Finally, analogous theorems hold for spheres in space. We will discuss all this, and more, in greater detail elsewhere.

\NFolio{S1}{45}\Head{\SecKey{I2-s23}23.}
Since the points of contact \(d\), \(D\) at which the given circle \(N\) touches the two circles \(m\), \(M\) lie on a straight line with the external center of similitude \(A\) of the latter circles (\Go{en-I2-s8}{No. 8}), it follows that if at the point \(d\) we draw the tangent \(da\) to the two circles \(m\), \(N\) (\Go{en-fig-I2.23}{Fig. 23}), which meets the line of equal powers \(AG\) of the given circles \(n\), \(N\) at the point \(a\), then the circle \(m\) cannot have the point \(a\) as a center of similitude with any other circle \(M\) or \(\mu\) that touches the given circles \(n\), \(N\) in unlike manner. Instead, the external center of similitude that the circle \(m\) has with any of those circles lies either above or below the point \(a\) (on the line \(AG\)), according as the latter circle (\(M\) or \(\mu\)) is on one side or the other of the circle \(m\). For example, the external center of similitude \(A\) of the circles \(m\), \(M\) lies above the point \(a\), and the external center of similitude \(\alpha\) of the circles \(m\), \(\mu\) lies below it.

\Figs{\OneFig{I2.23}{23}}
Every straight line \(ApP\) through the external center of similitude \(A\) of the two circles \(m\), \(M\) is an external line of similitude of these circles (\Go{en-I2-s7}{No. 7}). That is, the parallel segments \(mp\), \(MP\) drawn from the centers \(m\), \(M\) to that line are in the same ratio as the radii of the circles \(m\), \(M\), or, if we denote these radii by \(r\), \(R\), as \(r\) to \(R\). Hence
\[\frac{mp}{r} = \frac{MP}{R}.\]

Likewise, if we draw the parallel segments \(mp\), \(\mu\pi\) to the line \(\alpha\pi p\) passing through the external center of similitude \(\alpha\) of the circles \(m\), \(\mu\), and denote the radius of the circle \(\mu\) by \(\rho\), we have
\[\frac{mp}{r} = \frac{\mu\pi}{\rho}.\]

Now if we draw the straight line \(a\pi_1pP_1\), it plainly cuts off the portions \(\pi\pi_1\), \(PP_1\) from the lines \(\mu\pi\), \(MP\), so the quotient \(\frac{mp}{r}\) is greater than either of the two quotients \(\frac{\mu\pi_1}{\rho}\) and \(\frac{MP_1}{R}\). It follows that the quotient of the circle \(m\) (the quotient belonging to the circle \(m\)) is a greatest value (a maximum). That is:

``If from any point \(a\) on the line of equal powers (\(AG\)) of two given circles \(n\), \(N\) lying one inside the other we draw any straight line \(ap\), and then from the centers \(m\), \(\mu\), \(M\), \(\ldots\) of any circles \(m\), \(\mu\), \(M\), \(\ldots\) that each touch the given circles in unlike manner we draw, in any direction, the parallel segments \(mp\), \(\mu\pi_1\), \(MP_1\), \(\ldots\) to that line \(ap\) and divide them by the radii \(r\), \(\rho\), \(R\), \(\ldots\) of the respective circles \(m\), \(\mu\), \(M\), \(\ldots\), then the greatest of all the quotients is that of the particular circle \(m\) \NFolio{S1}{46}(that is, the quotient belonging to this circle) which the tangent \(ad\) touches, together with the circle \(N\), at one and the same point \(d\).''

For exactly the same reasons, on the other side of the line \(ap\): ``the greatest among the quotients of all circles lying on this side is that of the particular circle \(m_1\) which the tangent \(ad_1\) touches, together with the circle \(N\), at one and the same point \(d_1\).''

If we take the side of the line \(ap\) considered first as positive and the latter side as negative, then: ``the quotient of the circle \(m\) with respect to the line \(ap\) is the greatest positive quotient, and the quotient of the circle \(m_1\) is the greatest negative quotient.''

But with respect to another line that does not intersect the two given circles \(n\), \(N\) as the line \(ap\) does, one of the quotients of the two circles \(m\), \(m_1\) is the greatest of all and the other the least. Specifically, with respect to any line \(ap_1\) that divides the angle \(Aam\), the quotient of the circle \(m\) is the least of all and that of the circle \(m_1\) the greatest of all; whereas with respect to any line \(ap_2\) that divides the angle \(Gam_1\), the quotient of the circle \(m\) is the greatest of all and that of the circle \(m_1\) the least of all.

With what we have shown, the following problem can now be solved easily and elegantly.

\Head{\HeadMark{I2-h337}{Problem}Problem.}
``Given any two circles \(n\), \(N\) lying one inside the other, with their size and position specified, find among all the circles \(m\), \(m_1\), \(\mu\), \(M\), \(\ldots\) that each touch the two given circles in unlike manner the circle whose quotient with respect to a given straight line (\(ap\) or \(ap_1\) or \(ap_2\)) is a maximum or a minimum. That is, if from the centers \(m\), \(m_1\), \(\mu\), \(M\), \(\ldots\) of those circles we draw parallel segments in any direction to the given straight line and divide them by the radii of the respective circles, the greatest or the least of these quotients is to belong to the circle sought.''

\Head{\HeadMark{I2-h339}{Solution}Solution.}
1) Draw an arbitrary circle \(K\) that intersects the given circles \(n\), \(N\) at the points \(b\), \(b_1\), \(B\), \(B_1\), and draw the chords \(bb_1\), \(BB_1\) that it has in common with those circles. These chords meet at a definite point \(C\).

2) From the point \(C\) drop the perpendicular \(CGa\) to the axis \(nN\) of the given circles. This perpendicular meets the given straight line (\(ap\) or \(ap_1\) or \(ap_2\)) at the point \(a\) and is the line of equal powers of the two given circles \(n\), \(N\) (\Go{en-I2-s4}{No. 4}).

\NFolio{S1}{47}3) From the point \(a\) draw the tangents \(ae\), \(ae_1\), \(ad\), \(ad_1\) to the given circles \(n\), \(N\), touching them at the points \(e\), \(e_1\), \(d\), \(d_1\), and draw

4) the two circles \(m\), \(m_1\), the first touching the given circles \(n\), \(N\) at the points \(e\), \(d\), and the second at \(e_1\), \(d_1\) (\Go{en-I2-s1}{§ 1} \Go{en-I2-s4}{No. 4}). As we have shown, these solve the problem.

If we then draw the two circles \(\nu\), \(\nu_1\), the first touching the given circles \(n\), \(N\) at the points \(e_1\), \(d\), and the second at \(e\), \(d_1\), it follows for much the same reasons that these circles solve the problem when, among all the circles \(\nu\), \(\nu_1 \ldots\) that touch the given circles \Sp{in like manner} (instead of in unlike manner), we seek those whose quotients with respect to the given straight line are a maximum or a minimum.

Note also that everything said above (\Go{en-I2-s23}{No. 23}) about the two circles \(n\), \(N\) lying one inside the other holds in much the same way for two circles lying outside each other. Further, analogous theorems hold for spheres in space. If, for example, instead of the circles \(n\), \(N\) we were given two spheres, and instead of the straight line \(ap\) (or \(ap_1\) or \(ap_2\)) any plane, and we were to find, among all the spheres touching the two given spheres, those whose quotients with respect to the given plane are a maximum or a minimum, the solution would be quite similar to the one given here for circles. The planes \(bb_1\) and \(BB_1\) of the circles of intersection of an arbitrary sphere \(K\) with the given spheres \(n\), \(N\) meet along a definite straight line \(C\). The plane \(CGa\) through this line \(C\) and perpendicular to the axis \(NnG\) meets the given plane \(pa\) in a definite line \(a\), and the tangent planes drawn through this line \(a\) to the given spheres touch them at the very points \(e\), \(e_1\), \(d\), \(d_1\) at which they are touched by the required spheres \(m\), \(m_1\), \(\nu\), \(\nu_1\).

\Head{\SecKey{I2-s24}\HeadMark{I2-h346}{§ VI. Generalization of an (Old) Theorem Handed Down by Pappus. 24}§ VI. Generalization of an (Old) Theorem Handed Down by Pappus.\NL 24.}
\Name{Pappus} (\emph{Collectiones mathematicae, libr.} IV, from Theorem XII to Theorem XVIII) proves the following theorem, which, as he says, is \Sp{old}\Fn{``\emph{Circumfertur in quibusdam libris antiqua propositio huiusmodi.}''\Qm{11}}\Qt{11}{``An old proposition of the following kind is in circulation in certain books.''}:

``If we draw a sequence of circles \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\) \(m_{\mathrm{x}}\) (\Go{en-fig-I2.24}{Fig. 24}, \Go{en-fig-I2.25}{25}) in which the circles each touch the two given circles \(M_1\), \(M_2\) that touch each other at \(B\), and touch one another in order (externally), \NFolio{S1}{48}then the quotients we get by dividing the perpendiculars \(m_1P_1\), \(m_2P_2\), \(m_3P_3\), \(\ldots\) \(m_{\mathrm{x}}P_{\mathrm{x}}\) dropped from the centers \(m_1\), \(m_2\), \(m_3\), \(\ldots\) \(m_{\mathrm{x}}\) to the axis \(M_1M_2\) by the radii \(r_1\), \(r_2\), \(r_3\), \(\ldots\) \(r_{\mathrm{x}}\) of the respective circles \(m_1\), \(m_2\), \(m_3\), \(\ldots\) \(m_{\mathrm{x}}\) form the following arithmetic progression:

\Figs{\OneFig{I2.24}{24}}
a) If the center \(m_1\) of the first circle \(m_1\) in the sequence lies on the axis \(M_1M_2\) of the given circles, we have (\Go{en-fig-I2.24}{Fig. 24})
\[\begin{array}{lcccccc} & \frac{m_1P_1}{r_1}, & \frac{m_2P_2}{r_2}, & \frac{m_3P_3}{r_3}, & \frac{m_4P_4}{r_4}, & \ldots & \frac{m_{\mathrm{x}}P_{\mathrm{x}}}{r_{\mathrm{x}}} \\ \text{equal to} & 0, & 2, & 4, & 6, & \ldots & (x-1)\cdot 2. \end{array}\]

b) If the first circle \(m_1\) in the sequence touches the axis \(M_1M_2\) of the given circles, we have (\Go{en-fig-I2.25}{Fig. 25}):
\[\begin{array}{lcccccc} & \frac{m_1P_1}{r_1}, & \frac{m_2P_2}{r_2}, & \frac{m_3P_3}{r_3}, & \frac{m_4P_4}{r_4}, & \ldots & \frac{m_{\mathrm{x}}P_{\mathrm{x}}}{r_{\mathrm{x}}} \\ \text{equal to} & 1, & 3, & 5, & 7, & \ldots & 2x-1.\text{“} \end{array}.\]
''

\Figs{\OneFig{I2.25}{25}}
Or rather, the theorem itself, of which these two cases (a, b) are merely consequences, is the following (\emph{Theorem} XV. \emph{libr.} IV.):

c) ``Suppose two circles \(M_1\), \(M_2\) (\Go{en-fig-I2.26}{Fig. 26}) touching each other at \(B\) are given in size and position, and we draw any two circles \(m_1\), \(m_2\) that touch each other at \(b\) (externally) and each touch both of the given circles. If we then drop the perpendiculars \(m_1P_1\), \(m_2P_2\) from the centers \(m_1\), \(m_2\) to the axis \(M_1M_2\) of the given circles and divide these perpendiculars by the radii \(r_1\), \(r_2\) of the respective circles \(m_1\), \(m_2\), the quotient for the latter circle (\(m_2\)) is greater than the former by 2; that is,
\[\frac{m_1P_1}{r_1}+2 = \frac{m_2P_2}{r_2}\]
or, as \Name{Pappus} puts it: the perpendicular \(m_1P_1\), plus the diameter of its circle \(m_1\), is to this diameter as the perpendicular \(m_2P_2\) is to the diameter of the circle \(m_2\); that is,
\[\frac{m_1P_1+2r_1}{2r_1} = \frac{m_2P_2}{2r_2}.\text{“}.\]
''

\Figs{\OneFig{I2.26}{26}}
With the tools and technical terms in the preceding sections (I, II, III), the theorem can be proved as follows.

A. The straight line \(AB\) (\Go{en-fig-I2.26}{Fig. 26}) that touches the two given circles \(M_1\), \(M_2\) at the point \(B\) is also their line of equal powers. (§ I. \Go{en-I2-s3}{No. 3}.)

B. Since each of the two circles \(M_1\), \(M_2\) touches the two circles \(m_1\), \(m_2\) in like manner, it follows:

\NFolio{S1}{49}\(\alpha\)) that the line \(BA\) (as the line of equal powers of the circles \(M_1\), \(M_2\)) passes through the external center of similitude of the circles \(m_1\), \(m_2\) (\Go{en-I2-s13}{No. 13}), and that the point \(A\) at which the axis \(m_1m_2\) meets the tangent \(BA\) is therefore the external center of similitude of the circles \(m_1\), \(m_2\);

\(\beta\)) that the parallel segments drawn from the centers \(m_1\), \(m_2\) to the line \(AB\) are furthermore in the same ratio as the radii \(r_1\), \(r_2\) of the respective circles \(m_1\), \(m_2\) (\Go{en-I2-s7}{No. 7}), so that, for example,
\[Am_2:Am_1 = r_2:r_1;\]
and since \(AB\), \(m_2P_2\), \(m_1P_1\) are perpendicular to the axis \(BM_1M_2\), and therefore parallel to one another, we also have
\[BP_2:BP_1 = r_2:r_1;\]

\(\gamma\)) finally, that each of the two circles \(M_1\), \(M_2\) is power-holding with respect to the external center of similitude \(A\) of the circles \(m_1\), \(m_2\), so that the square of the tangent \(AB\) equals the common power of the circles \(m_1\), \(m_2\) with respect to their external center of similitude \(A\) (\Go{en-I2-s12}{No. 12}).

C. Moreover, the square of the line \(Ab\) also equals the common power of the circles \(m_1\), \(m_2\) with respect to the point \(A\) (since two power-holding points (\Go{en-I2-s12}{No. 12}) coincide at the point of contact \(b\)). It follows (\(\gamma\)) that \(AB^2\) equals \(Ab^2\), and hence that \(AB\) also equals \(Ab\).

D. By hypothesis the radii \(m_2C\) and \(m_1D\) of the circles \(m_1\), \(m_2\) are parallel (perpendicular to the axis \(BM_1M_2\)), so the three points \(DbC\) lie on a straight line (\Go{en-I2-s7}{No. 7}). And since \(AB\) equals \(Ab\) and \(m_2b\) equals \(m_2C\) (both being radii of the circle \(m_2\)), and since \(AB\) and \(m_2C\) are also parallel, the three points \(BCb\) also lie on a straight line. Hence \(BCbD\) is a straight line.

E. If we now also draw the straight line \(Bm_2E\), we have:
\[ED:m_2C = BP_1:BP_2 = r_1:r_2 \quad \text{(B, \(\beta\)),}\]
or, since \(m_2C\) equals \(r_2\),
\[ED:r_2 = r_1:r_2\]
and hence
\[ED = r_1.\]
And since \(m_1D\) also equals \(r_1\),
\[m_1E = 2r_1.\]
Further,
\[EP_1:m_2P_2 = BP_1:BP_2 = r_1:r_2 \quad \text{(B, \(\beta\)),}\]
or, since
\[EP_1 = m_1P_1+m_1E = m_1P_1+2r_1,\]
we have
\[m_1P_1+2r_1:m_2P_2 = r_1:r_2\]
\NFolio{S1}{50}and hence
\[\frac{m_1P_1}{r_1}+2 = \frac{m_2P_2}{r_2},\]
which is the theorem (c) above.

[If the circles \(M_1\), \(M_2\) touch each other externally, one of the circles \(m_1\), \(m_2\), for example \(m_2\), can also touch and enclose all three others. Then the equation
\[2-\frac{m_1P_1}{r_1} = \frac{m_2P_2}{r_2}\]
holds, and is proved in much the same way as the preceding one.]

If we now imagine a sequence of circles \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\) \(m_{\mathrm{x}}\) that each touch the two given circles \(M_1\), \(M_2\) and touch one another in order (externally), this theorem gives:
\[\begin{aligned} \frac{m_2P_2}{r_2} &= \frac{m_1P_1}{r_1}+2, \\ \frac{m_3P_3}{r_3} &= \frac{m_2P_2}{r_2}+2 = \frac{m_1P_1}{r_1}+4, \\ \frac{m_4P_4}{r_4} &= \frac{m_3P_3}{r_3}+2 = \frac{m_1P_1}{r_1}+6, \\ &\ldots \\ \frac{m_{\mathrm{x}}P_{\mathrm{x}}}{r_{\mathrm{x}}} &= \cdots = \frac{m_1P_1}{r_1}+2(x-1). \end{aligned}\]

Or, if for brevity we set \(\frac{m_1P_1}{r_1}\) equal to \(q\), and set
\[m_2P_2 = p_2, \quad m_3P_3 = p_3, \quad \ldots, \quad m_{\mathrm{x}}P_{\mathrm{x}} = p_{\mathrm{x}},\]
then
\[\frac{p_2}{r_2} = q+2; \quad \frac{p_3}{r_3} = q+4; \quad \frac{p_4}{r_4} = q+6; \quad \ldots \quad \frac{p_{\mathrm{x}}}{r_{\mathrm{x}}} = q+2(x-1).\]

If we set \(q\) equal to 0, that is, if we assume the center \(m_1\) of the first circle lies on the axis \(M_1M_2\) of the given circles (\Go{en-fig-I2.24}{Fig. 24}), we have
\[\frac{p_2}{r_2} = 2; \quad \frac{p_3}{r_3} = 4; \quad \frac{p_4}{r_4} = 6; \quad \ldots \quad \frac{p_{\mathrm{x}}}{r_{\mathrm{x}}} = 2(x-1),\]
which is the special case (a) of the theorem above.

And if we set \(q\) equal to 1, that is, if we assume the first circle \(m_1\) touches the axis \(M_1M_2\) of the given circles (\Go{en-fig-I2.25}{Fig. 25}), we have
\[\frac{p_1}{r_1} = 1; \quad \frac{p_2}{r_2} = 3; \quad \frac{p_3}{r_3} = 5; \quad \frac{p_4}{r_4} = 7; \quad \ldots \quad \frac{p_{\mathrm{x}}}{r_{\mathrm{x}}} = 2x-1,\]
which is the special case (b) of the theorem above.

Clearly the main theorem (c) remains true without change even if the circle \(M_2\) expands more and more until it finally becomes the straight \NFolio{S1}{51}line \(BA\); and it still holds when the circle \(M_2\) has passed through the straight line \(BA\) and appears on the other side as a circle proper again, so that now the two circles \(M_1\) and \(M_2\) touch each other externally. For anyone not satisfied by these deductions, we point out that the proof for the cases derived in this way is quite similar to the one above. \Name{Pappus} proves each case separately.

\Head{\SecKey{I2-s25}25.}
Although at first sight of the interesting theorem above we suspected that it must be possible to extend it further, we did not immediately see a way to reach that goal easily. The following procedure, by which we partly achieved our ultimate aim, is fairly simple, but perhaps it can also be proved by a different, shorter route, especially now that the law is known. The main result we found, and will prove below, is the definite law relating the quotients we get if from the centers \(m_1\), \(m_2\) of the two circles \(m_1\), \(m_2\) (\Go{en-fig-I2.26}{Fig. 26}) we drop perpendiculars to any diameter of either of the two given circles \(M_1\), \(M_2\) (instead of to the axis \(BM_1M_2\) (\Go{en-I2-s24}{No. 24})) and divide them by the radii \(r_1\), \(r_2\) of the respective circles \(m_1\), \(m_2\).

We note here in passing that the following, more general problem still remains to be solved:

``Find a law relating the two quotients formed by dropping perpendiculars from the centers \(m_1\), \(m_2\) of the two circles \(m_1\), \(m_2\) to any straight line \(L\) and dividing them by the radii \(r_1\), \(r_2\) of the respective circles \(m_1\), \(m_2\) (\Go{en-I2-s24}{No. 24} c).''

\Head{\SecKey{I2-s26}26.}
If the two given circles \(M_1\), \(M_2\) (\Go{en-fig-I2.27}{Fig. 27}) touch at \(B\), if each of the two circles \(m\), \(M\) touches both given circles, and if the center \(M\) of the latter lies on the axis \(M_1M_2\), then, denoting the radii of the four circles \(M_1\), \(M_2\), \(M\), \(m\) by \(R_1\), \(R_2\), \(R\), \(r\) respectively, we have
\[AC = BC-BA \text{ or } 2R = 2R_2-2R_1,\]
or
\[R = R_2-R_1,\]
and on the other hand we also have
\[BM = R_2+R_1.\]
Further, we have
\[BP:BM = r:R \quad \text{(No. 24, B, \(\beta\)),}\]
\NFolio{S1}{52}or
\[BP:R_2+R_1 = r:R_2-R_1,\]
and consequently
\[BP = \frac{R_2+R_1}{R_2-R_1} \cdot r. \tag{1}\]

\Figs{\OneFig{I2.27}{27}}
To shorten the notation, set the perpendicular \(mP\) dropped from the center \(m\) to the axis \(M_1M_2M\) equal to \(p\), and set \(M_1P\) equal to \(U\), \(M_2P\) equal to \(u\), \(M_1m\) equal to \(L\), and \(M_2m\) equal to \(l\). We readily find the following equations:
\[L = R_1+r; \quad R_2 = l+r; \quad BP = R_1+U = R_2+u. \tag{2}\]
Now the right-angled triangle \(M_2Pm\) gives
\[l^2 = p^2+u^2,\]
or, substituting for \(u\) from (2) and (1),
\[\begin{aligned} l^2 &= p^2+(BP-R_2)^2 \\ &= p^2+\left(\frac{R_2+R_1}{R_2-R_1} \cdot r-(l+r)\right)^2 \\ &= p^2+\left(\frac{2R_1}{R_2-R_1} \cdot r-l\right)^2, \end{aligned}\]
whence
\[l = \frac{\frac{p^2}{r^2}+\left(\frac{2R_1}{R_2-R_1}\right)^2}{2 \cdot \frac{2R_1}{R_2-R_1}} \cdot r.\]
Or, if we set the quotient \(\frac{p}{r}\) equal to \(q\) and \(\frac{R_1}{R_2-R_1}\) equal to \(\pi\), it follows that
\[l = \frac{q^2+4\pi^2}{4\pi} \cdot r. \tag{3}\]
In the same way we find
\[L = \frac{q^2+4(\pi+1)^2}{4(\pi+1)} \cdot r. \tag{4}\]

From the equation \(l^2 = p^2+u^2\) above we further find
\[\begin{aligned} u^2 &= l^2-p^2 = (l+p)(l-p) \\ &= \left(\frac{q^2+4\pi^2}{4\pi} \cdot r+qr\right)\left(\frac{q^2+4\pi^2}{4\pi} \cdot r-qr\right) \\ &= \left(\frac{q^2-4\pi^2}{4\pi}\right)^2 \cdot r^2, \end{aligned}\]
and consequently
\[u = \frac{q^2-4\pi^2}{4\pi} \cdot r, \tag{5}\]
and likewise
\[U = \frac{q^2-4(\pi+1)^2}{4(\pi+1)} \cdot r. \tag{6}\]

\NFolio{S1}{53}Finally, (2) and (3) give the following values directly for the radii of the two given circles \(M_1\), \(M_2\):
\[R_2 = \frac{q^2+4\pi(\pi+1)}{4\pi} \cdot r, \tag{7}\]
\[R_1 = \frac{q^2+4(\pi+1)\pi}{4(\pi+1)} \cdot r. \tag{8}\]

We see from (3) and (5) that the two lines \(l\) and \(u\) are always commensurable with the radius \(r\) whenever the ratios of \(p\) to \(r\) (that is, \(q\)) and of \(R_1\) to \(R_2-R_1\) (that is, \(\pi\)) are both ratios of commensurable magnitudes. Before we go on with our main subject, let us first look at a few cases in which the magnitudes just named are respectively commensurable. For example:

a) If we take \(\pi\) equal to 1, that is, \(R_2\) equal to \(2R_1\), we have (Eqs. (3) to (6))
\[\begin{aligned} \frac{l}{r} &= \frac{q^2+4}{4} \text{ and } \frac{L}{r} = \frac{q^2+16}{8}, \\ \frac{u}{r} &= \frac{q^2-4}{4} \text{ and } \frac{U}{r} = \frac{q^2-16}{8}. \end{aligned}\]
Apply these expressions to a series of circles \(m_1\), \(m_2\), \(m_3\), \(\ldots\) (\Go{en-fig-I2.28}{Fig. 28}) that join one another in succession, with the center \(m_1\) of the first lying on the axis \(M_1M_2\) of the given circles. Then \(q\) takes the values (\Go{en-I2-s24}{No. 24}, a) 0, 2, 4, 6, 8, \(\ldots\) \(2(n-1)\) in order, and so \(\frac{l}{r}\) takes the values 1, 2, 5, 10, \(\ldots\) \((n-1)^2+1\); \(\frac{L}{r}\) the values 2, \(\frac{5}{2}\), 4, \(\frac{13}{2}\), \(\ldots\) \(\frac{(n-1)^2+4}{2}\); \(\frac{u}{r}\) the values \(-1\), 0, 3, 8, \(\ldots\) \((n-1)^2-1\); and finally \(\frac{U}{r}\) the values \(-2\), \(-\frac{3}{2}\), 0, \(\frac{5}{2}\), \(\ldots\) \(\frac{(n-1)^2-4}{2}\). This gives the following table:
\[\begin{array}{|r|r|r|r|r|r|c|c|} \hline \text{Circles.} & m_1 & m_2 & m_3 & m_4 & m_5 & \ldots & m_{\mathrm{n}} \\ \hline p:r = q = & 0 & 2 & 4 & 6 & 8 & \ldots & 2(n-1) \\ \hline l:r = & 1 & 2 & 5 & 10 & 17 & \ldots & (n-1)^2+1 \\ \hline L:r = & 2 & \frac{5}{2} & 4 & \frac{13}{2} & 10 & \ldots & \frac{(n-1)^2+4}{2} \\ \hline u:r = & -1 & 0 & 3 & 8 & 15 & \ldots & (n-1)^2-1 \\ \hline U:r = & -2 & -\frac{3}{2} & 0 & \frac{5}{2} & 6 & \ldots & \frac{(n-1)^2-4}{2} \\ \hline \end{array}\]

\Figs{\OneFig{I2.28}{28}}
\NFolio{S1}{54}We see from this that the four centers \(M_1\), \(M_2\), \(m_2\), \(m_3\) determine a rectangle whose sides \(M_2m_2\) and \(M_2M_1\) are in the ratio \(4:3\).

b) If we take \(R_2\) equal to \(3R_1\), then
\[\pi = \frac{R_1}{R_2-R_1} = \frac{1}{2}\]
and
\[\begin{aligned} \frac{l}{r} &= \frac{q^2+1}{2}, \quad \frac{L}{r} = \frac{q^2+9}{6}, \\ \frac{u}{r} &= \frac{q^2-1}{2}, \quad \frac{U}{r} = \frac{q^2-9}{6}. \end{aligned}\]

From this we get the following table for a series of circles \(m_1\), \(m_2\), \(m_3\), \(\ldots\) (\Go{en-fig-I2.29}{Fig. 29}) that touch one another in order, the first, \(m_1\), touching the axis \(M_1M_2\) of the given circles, so that \(q\) takes the values 1, 3, 5, 7, \(\ldots\) \(2n-1\) in order (\Go{en-I2-s24}{No. 24}, b):
\[\begin{array}{|r|r|r|r|r|r|c|c|} \hline \text{Circles.} & m_1 & m_2 & m_3 & m_4 & m_5 & \ldots & m_{\mathrm{n}} \\ \hline p:r = q = & 1 & 3 & 5 & 7 & 9 & \ldots & 2n-1 \\ \hline l:r = & 1 & 5 & 13 & 25 & 41 & \ldots & \frac{(2n-1)^2+1}{2} \\ \hline L:r = & \frac{5}{3} & \frac{9}{3} & \frac{17}{3} & \frac{29}{3} & \frac{45}{3} & \ldots & \frac{(2n-1)^2+9}{6} \\ \hline u:r = & 0 & 4 & 12 & 24 & 40 & \ldots & \frac{(2n-1)^2-1}{2} \\ \hline U:r = & -\frac{4}{3} & 0 & \frac{8}{3} & \frac{20}{3} & \frac{36}{3} & \ldots & \frac{(2n-1)^2-9}{6} \\ \hline \end{array}\]

\Figs{\OneFig{I2.29}{29}}
c) Suppose the circle \(M_2\) is enlarged without limit until it becomes the straight line \(AB\) (\Go{en-fig-I2.30}{Fig. 30}), a tangent to the circle \(M_1\). Then \(R_2\) is equal to \(\infty\), so that \(\pi\) is equal to \(\frac{R_1}{\infty-R_1}\), which is equal to 0, and therefore
\[\begin{aligned} \frac{l}{r} &= \frac{q^2}{0} = \infty, \quad \frac{L}{r} = \frac{q^2+4}{4} \\ \frac{u}{r} &= \frac{q^2}{0} = \infty, \quad \frac{U}{r} = \frac{q^2-4}{4} \\ \frac{R_2}{r} &= \frac{q^2}{0} = \infty, \quad \frac{R_1}{r} = \frac{q^2}{4} \quad \text{((7) and (8)).} \end{aligned}.\]

\Figs{\OneFig{I2.30}{30}}
For a series of circles \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\) that touch one another in order, and of which the first, \(m_1\), is the straight line \(CD\) perpendicular to the axis \(BC\), \NFolio{S1}{55}we get the following table, since \(q\) takes the values 0, 2, 4, 6, \(\ldots\) \(2(n-1)\) in order (\Go{en-I2-s24}{No. 24}, a):
\[\begin{array}{|r|r|r|r|r|r|r|c|c|} \hline \text{Circles.} & m_1 & m_2 & m_3 & m_4 & m_5 & m_6 & \ldots & m_{\mathrm{n}} \\ \hline p:r = q = & 0 & 2 & 4 & 6 & 8 & 10 & \ldots & 2(n-1) \\ \hline L:r = & 1 & 2 & 5 & 10 & 17 & 26 & \ldots & (n-1)^2+1 \\ \hline U:r = & -1 & 0 & 3 & 8 & 15 & 24 & \ldots & (n-1)^2-1 \\ \hline R_1:r = & 0 & 1 & 4 & 9 & 16 & 25 & \ldots & (n-1)^2 \\ \hline \end{array}\]
As we can see, the series of values of \(\frac{R_1}{r}\) is the most striking here.

\Head{\SecKey{I2-s27}27.}
Let \(AC\) (\Go{en-fig-I2.31}{Fig. 31}) be any diameter of one of the two given circles \(M_1\), \(M_2\) that touch at \(B\), say of the circle \(M_2\). We will denote the angle \(AM_2M_1\) that it makes with the axis \(M_1M_2\) by \(\alpha\), and the perpendicular \(M_1H\) dropped from the center \(M_1\) to the diameter \(AC\) by \(h\).

\Figs{\OneFig{I2.31}{31}}
Of the circles \(m\), \(m_1\), each of which touches both given circles, let the latter be quite arbitrary, but let the center \(m\) of the former lie on the diameter \(AC\) just named. From the centers \(m\), \(m_1\) drop the perpendiculars \(mP\), equal to \(p\), and \(m_1P_1\), equal to \(p_1\), to the axis \(M_1M_2\); from the center \(m_1\) also drop the perpendicular \(m_1H_1\), equal to \(h_1\), to the diameter \(AC\). As above, we denote the radii of the circles \(M_1\), \(M_2\), \(m\), \(m_1\) by \(R_1\), \(R_2\), \(r\), \(r_1\), and set, for short,
\[\frac{M_1H}{R_1} \text{ or } \frac{h}{R_1} = Q, \text{ and } \frac{R_1}{M_1M_2} \text{ or } \frac{R_1}{R_2-R_1} = \pi,\]
so that
\[\sin\alpha = \frac{M_1H}{M_1M_2} = \frac{h}{R_2-R_1} = \pi\cdot Q. \tag{1}\]
If we further denote the angles \(H_1M_2m_1\) and \(P_1M_2m_1\) by \(\beta\) and \(\gamma\), then, as we know,
\[\sin\beta = \sin(\alpha-\gamma) = \sin\alpha\cdot \cos\gamma-\cos\alpha\cdot \sin\gamma,\]
or
\[\frac{h_1}{m_1M_2} = \frac{P_1M_2}{m_1M_2} \cdot \sin\alpha-\frac{m_1P_1}{m_1M_2} \cdot \cos\alpha,\]
and consequently
\[h_1 = P_1M_2\cdot \sin\alpha-m_1P_1\cdot \cos\alpha. \tag{2}\]
Or if, following \Go{en-I2-s26}{No. 26}, where \(P_1M_2\) and \(m_1P_1\) are denoted by \(u\) \NFolio{S1}{56}and \(p\), we substitute their values \(\frac{q_1^2-4\pi^2}{4\pi} \cdot r_1\) and \(q_1r_1\), we get
\[h_1 = \frac{q_1^2-4\pi^2}{4\pi} \cdot r_1\cdot \sin\alpha-q_1r_1\cdot \cos\alpha. \tag{3}\]
This equation holds for any circle \(m_1\) that touches the two given circles \(M_1\), \(M_2\). For the circle \(m\), however, the perpendicular \(h\) is equal to 0, so we have
\[0 = \frac{q^2-4\pi^2}{4\pi} \cdot r\cdot \sin\alpha-qr\cdot \cos\alpha,\]
and hence
\[\cos\alpha = \frac{q^2-4\pi^2}{4\pi q} \cdot \sin\alpha, \tag{4}\]
where
\[q = \frac{mP}{r} = \frac{p}{r}.\]

Substituting this value of \(\cos\alpha\) into equation (3), we get
\[\frac{h_1}{r_1} = \left(\frac{q_1^2-4\pi^2}{4\pi}-q_1 \cdot \frac{q^2-4\pi^2}{4\pi q}\right)\sin\alpha. \tag{5}\]
If in this equation we put \(\pi\cdot Q\) in place of \(\sin\alpha\) by (1), and \(q+2n\) in place of \(q_1\), where \(n\) gives the position of the circle \(m_1\) after the circle \(m\), we get
\[\begin{aligned} \frac{h_1}{r_1} &= \left(\frac{(q+2n)^2-4\pi^2}{4\pi}-(q+2n)\frac{q^2-4\pi^2}{4\pi q}\right)\pi\cdot Q \\ &= Q\cdot n^2+Q \cdot \frac{q^2+4\pi^2}{4q} \cdot 2n. \end{aligned}\]

But if we note that by \Go{en-I2-s26}{No. 26}, Eq. (3), the line
\[mM_2 = l = \frac{q^2+4\pi^2}{4\pi} \cdot r \text{ and } mP = p = qr,\]
so that
\[\sin\alpha = \frac{mP}{mM_2} = p:l = qr:\frac{q^2+4\pi^2}{4\pi} \cdot r = \frac{4q\pi}{q^2+4\pi^2},\]
and that by Eq. (1) we also have
\[\sin\alpha = \pi\cdot Q,\]
hence
\[\pi Q = \frac{4q\pi}{q^2+4\pi^2},\]
or
\[Q\frac{q^2+4\pi^2}{4q} = 1,\]
\NFolio{S1}{57}then the equation at hand becomes
\[\frac{h_1}{r_1} = Qn^2+2n, \tag{6}\]
that is:

``For any circle \(m_1\) that touches the two given circles \(M_1\), \(M_2\), we find the quotient (\(h_1:r_1\)) relative to the chosen diameter \(AC\) from the position \(n\) of that circle \(m_1\), counted from the circle \(m\), and from the quotient \(\frac{M_1H}{R_1}\), equal to \(Q\), of the circle \(M_1\) relative to that same diameter \(AC\).''

If the circle \(m_1\) lies on the other side of the circle \(m\), as the circle \(\mu_1\) does, for example, then \(n\) is to be taken as negative, and for this case we have
\[\frac{h_1}{r_1} = Qn^2-2n. \tag{7}\]

The two formulas (6) and (7) hold in just the same way if, instead of the diameter \(AC\), we take any diameter of the circle \(M_1\); only in that case the quotient \(Q\) would refer to the circle \(M_2\).

The \Sp{old} theorem above (\Go{en-I2-s24}{No. 24}, c) is a special case of the present theorem (Eqs. (6) and (7)); we get the former by setting \(Q\) equal to 0 in the latter, that is, by letting the chosen diameter \(AC\) coincide with the axis \(M_1M_2\).

If we denote the quotient \(\frac{h_1}{r_1}\) by \(Q_1\) and the quotient \(h_{\mathrm{x}}:r_{\mathrm{x}}\) of a circle \(m_{\mathrm{x}}\) occupying the \((x-1)\)th place after the circle \(m_1\) by \(Q_{\mathrm{x}}\), then by Eq. (6) we have
\[\begin{aligned} Q_1 &= Qn^2+2n, \\ Q_{\mathrm{x}} &= Q(n+x-1)^2+2(n+x-1). \end{aligned}\]
Eliminating \(n\) from these two equations, we find
\[Q_{\mathrm{x}} = Q(x-1)^2 \pm 2(x-1)\sqrt{1+Q\cdot Q_1}+Q_1. \tag{8}\]

``This equation shows how, from the given quotient \(Q_1\) of a specified circle \(m_1\), from the quotient \(Q\) of the given circle \(M_1\), and from the number \(x-1\), which tells us how many places after the circle \(m_1\) any specified circle \(m_{\mathrm{x}}\) comes, we can find the quotient \(Q_{\mathrm{x}}\) of the circle \(m_{\mathrm{x}}\) relative to the same diameter \(AC\).''

If we set \(x\) equal to 2, we have
\[Q_2 = Q \pm 2\sqrt{1+QQ_1}+Q_1. \tag{9}\]

``This formula shows how, from the quotient \(Q\) of the given circle \(M_1\) relative to the diameter \(AC\), and from the quotient \NFolio{S1}{58}\(Q_1\) of any specified circle \(m_1\) relative to that same diameter, we find the quotient \(Q_2\), relative to the same diameter, of the circle \(m_2\) that joins the circle \(m_1\) (that is, touches it).''

Let, for example,
\[Q = \frac{M_1H}{M_1B} = 12 \text{ and } Q_1 = \frac{m_1H_1}{r_1} = 24;\]
then
\[\begin{aligned} \frac{m_2H_2}{r_2} &= Q_2 = 12 \pm 2\sqrt{1+12\cdot 24}+24 \\ &= 70 \text{ or } = 2. \end{aligned}\]

To bring out the meaning of the formulas (6), (7), (8), (9) we have found, let us also apply them to a few particular series of circles. For example:

a) Suppose the given circle \(M_1\) (\Go{en-fig-I2.32}{Fig. 32}) touches the chosen diameter \(AM_2C\) just named. Then \(Q\) is equal to 1, and so for a series of circles \(\ldots\) \(\mu_3\), \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\), that is, for a series of circles that join up with the circle \(m\) mentioned above on both sides and touch one another in order, we get the following quotients (by dividing the perpendiculars dropped from the centers \(\ldots\) \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(\ldots\) to the diameter \(AC\) by the radii \(\ldots\) \(\rho_2\), \(\rho_1\), \(r\), \(r_1\), \(r_2\), \(\ldots\) of the respective circles \(\ldots\) \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(\ldots\)):
\[\begin{array}{|c|c|c|c|c|c|c|c|c|c|c|c|} \hline \text{Circles.} & \mu_{\mathrm{n}} & \ldots & \mu_3 & \mu_2 & \mu_1 & m & m_1 & m_2 & m_3 & \ldots & m_{\mathrm{n}} \\ \hline \frac{h}{r} = & n^2-2n & \ldots & 3 & 0 & -1 & 0 & 3 & 8 & 15 & \ldots & n^2+2n \\ \hline \end{array}\]

\Figs{\OneFig{I2.32}{32}}
b) If we set \(Q\) equal to 2, we find the following quotients for a series of circles \(\ldots\) \(\mu_2\), \(\mu_1\), \(m\), \(m_1\), \(m_2\), \(\ldots\) (\Go{en-fig-I2.33}{Fig. 33}):
\[\begin{array}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|} \hline \text{Circles.} & \mu_{\mathrm{n}} & \ldots & \mu_4 & \mu_3 & \mu_2 & \mu_1 & m & m_1 & m_2 & m_3 & m_4 & \ldots & m_{\mathrm{n}} \\ \hline \frac{h}{r} = & 2n^2-2n & \ldots & 24 & 12 & 4 & 0 & 0 & 4 & 12 & 24 & 40 & \ldots & 2n^2+2n \\ \hline \end{array}\]

\Figs{\OneFig{I2.33}{33}}
u. s. w.

We may add that the theorems and formulas we have set out so far for the two internally touching circles \(M_1\), \(M_2\) apply in much the same way to two externally touching circles, and that they still apply \NFolio{S1}{59}if one of the circles (\(M_2\)), on being enlarged without limit, becomes a straight line.

\Head{\SecKey{I2-s28}28.}
Among other things, the \Sp{old} theorem above (\Go{en-I2-s24}{No. 24}, c) gives the following interesting consequences.

If the centers of any three circles \(M_1\), \(M_2\), \(m\) (\Go{en-fig-I2.34}{Fig. 34}) that touch one another in pairs at the three points \(B\), \(A\), \(C\) lie on a straight line, then, by the \Sp{old} theorem, the perpendicular \(m_1P\) dropped from the center \(m_1\) of the circle \(m_1\) that touches those three circles to the axis \(M_1M_2m\) is twice the radius \(m_1D\) of the circle \(m_1\). Thus
\[PD = Dm_1.\]

\Figs{\OneFig{I2.34}{34}}
It is clear that the same holds if we take \Sp{spheres} in place of the circles \(M_1\), \(M_2\), \(m\), \(m_1\) just named. It is also easy to see that any sphere that touches the three given spheres \(M_1\), \(M_2\), \(m\), wherever it may be, is equal to the sphere \(m_1\); and further, that the locus of the center of such a sphere touching the three given spheres \(M_1\), \(M_2\), \(m\) is a circle whose radius is equal to \(Pm_1\) and whose plane, which we will denote by \(E\), is perpendicular to the axis \(M_1M_2m\) at the point \(P\). Now imagine a series of spheres \(m_1\), \(m_2\), \(m_3\), \(\ldots\) that touch one another in order and each touch the three given spheres \(M_1\), \(M_2\), \(m\). Since \(PD\) is equal to \(m_1D\), it plainly follows that the plane \(E\) cuts those spheres (\(m_1\), \(m_2\), \(m_3\), \(\ldots\)) in a figure just like \Go{en-fig-I2.35}{Fig. 35}. But it is easy to see that around a given circle \(P\) (\Go{en-fig-I2.35}{Fig. 35}) we can place exactly six circles \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(m_5\), \(m_6\), each equal to the circle \(P\) (\(PD\) equal to \(Dm_1\)), so that each touches the circle \(P\) and they touch one another in order. Hence the following theorem:

\Figs{\OneFig{I2.35}{35}}
``If any three spheres \(M_1\), \(M_2\), \(m\) (\Go{en-fig-I2.34}{Fig. 34}) whose centers lie on a straight line touch one another in pairs at the three points \(B\), \(A\), \(C\), then six equal spheres \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(m_5\), \(m_6\) can be constructed in the space between the three spherical surfaces, so that they touch one another in order (the sphere \(m_6\) touches the sphere \(m_1\)) and each touches the three given spheres \(M_1\), \(M_2\), \(m\).''

With the help of a certain theorem about spheres, analogous to a theorem about circles (\Go{en-I2-s22}{No. 22}), we can easily deduce this very remarkable theorem from the one just given:

``\Sp{If any three spheres touch one another and we construct a series of spheres \(m_1\), \(m_2\), \(m_3\), \(\ldots\) that touch one another \NFolio{S1}{60}in order and each touch those three spheres, then the sixth sphere of the series always comes around to touch the first exactly, wherever we choose to put the first. And further, the centers of this series of spheres always lie in one and the same plane, and indeed on one and the same curve of the second degree.}''

For example: ``If the three given spheres \(M_1\), \(M_2\), \(\mu\) (\Go{en-fig-I2.34}{Fig. 34}) touch one another in pairs, then in the space between these three spherical surfaces we can construct a series of six spheres \(\mu_1\), \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\), \(\mu_6\), wherever we choose to put the first sphere, or first member of the series, so that they touch one another in order and each touches the three given spheres; and the centers of these six spheres lie on a certain ellipse.''

Of the other special cases that belong here, we will mention only the following:

``If three equal spheres touch one another (externally) in pairs, there are two definite parallel planes \(A\), \(B\), each of which touches the three given spheres. Now construct a series of spheres in the space between the three spheres, with the first touching the plane \(A\) and the three given spheres, and each subsequent sphere touching the preceding one and the three given spheres. Then the fourth sphere of this series will exactly touch the other plane \(B\).''

For the two planes \(A\), \(B\) are to be taken as two infinitely large spheres that touch one another (since they are parallel) and that, since they too touch the three given spheres, take the places of the fifth and sixth spheres in the series just described.

\Head{\SecKey{I2-s29}29.}
The \Sp{old} theorem also makes it easy to find the radius of the circle that touches three given circles which touch one another, from the radii of those circles.

Let the three circles \(M_1\), \(M_2\), \(M_3\) (\Go{en-fig-I2.36}{Fig. 36}), which touch one another, be given. Let the circle \(m\) touch them externally and the circle \(M\) touch them while enclosing them. We will denote the radii of the five circles \(M_1\), \(M_2\), \(M_3\), \(M\), \(m\) by \(R_1\), \(R_2\), \(R_3\), \(R\), \(r\) respectively.

\Figs{\OneFig{I2.36}{36}}
If we drop from the centers \(M_1\), \(m\) to the axis \(M_2M_3\) the perpendiculars \(M_1H_1\), equal to \(h_1\), and \(mn_1\), equal to \(p_1\), then by (\Go{en-I2-s24}{No. 24}, c) we have
\[\frac{p_1}{r} = \frac{h_1}{R_1}+2,\]
\NFolio{S1}{61}from which it follows that
\[\frac{p_1}{h_1} = \frac{r}{R_1}+\frac{2r}{h_1}.\]

Since we get a similar equation by dropping perpendiculars from the centers \(M_2\) and \(m\) to the axis \(M_1M_3\), or from the centers \(M_3\) and \(m\) to the axis \(M_1M_2\), we have altogether the following three equations:
\[\begin{aligned} \frac{p_1}{h_1} &= \frac{r}{R_1}+\frac{2r}{h_1}, \\ \frac{p_2}{h_2} &= \frac{r}{R_2}+\frac{2r}{h_2}, \\ \frac{p_3}{h_3} &= \frac{r}{R_3}+\frac{2r}{h_3}, \end{aligned}\]
which on addition give
\[\frac{p_1}{h_1}+\frac{p_2}{h_2}+\frac{p_3}{h_3} = r\left(\frac{1}{R_1}+\frac{1}{R_2}+\frac{1}{R_3}+\frac{2}{h_1}+\frac{2}{h_2}+\frac{2}{h_3}\right).\]
Now the left-hand side of this equation is equal to 1 by a familiar theorem: ``If we divide the perpendiculars \(p_1\), \(p_2\), \(p_3\) dropped from an arbitrary point \(m\) to the sides of a triangle \(M_1M_2M_3\) by the corresponding altitudes \(h_1\), \(h_2\), \(h_3\) of the triangle, the sum of the three quotients is always equal to 1.'' The equation at hand therefore becomes
\[\frac{1}{r} = \frac{1}{R_1}+\frac{1}{R_2}+\frac{1}{R_3}+\frac{2}{h_1}+\frac{2}{h_2}+\frac{2}{h_3}.\]

Note further that an altitude of a triangle can be expressed in terms of its sides, and that the lengths of the sides of the triangle \(M_1M_2M_3\) are \(R_1+R_2\); \(R_2+R_3\); \(R_3+R_1\). We have, for example,
\[\begin{aligned} h_1 &= \frac{\sqrt{2(R_1+R_2+R_3)\cdot 2R_1\cdot 2R_2\cdot 2R_3}}{2(R_2+R_3)} \\ &= \frac{2\sqrt{R_1R_2R_3(R_1+R_2+R_3)}}{R_2+R_3}. \end{aligned}\]
Substituting these values for \(h_1\), \(h_2\), \(h_3\) in the equation above and simplifying, we get the following equation:
\[\frac{1}{r} = \frac{1}{R_1}+\frac{1}{R_2}+\frac{1}{R_3}+2\sqrt{\frac{R_1+R_2+R_3}{R_1R_2R_3}}. \tag{1}\]
This equation shows how to find the radius \(r\) of the circle \(m\) that touches three given, mutually externally touching circles \(M_1\), \(M_2\), \(M_3\) externally, from the radii \(R_1\), \(R_2\), \(R_3\) of the latter circles.

\NFolio{S1}{62}For the circle \(M\), which touches the three given circles while enclosing them, we similarly have the following equations (Addition to \Go{en-I2-s24}{No. 24}, c), if we denote the perpendiculars \(MN_1\), \(MN_2\), \(MN_3\) dropped from its center \(M\) to the axes \(M_2M_3\); \(M_3M_1\); \(M_1M_2\) by \(P_1\), \(P_2\), \(P_3\):
\[-\frac{P_1}{R}+2 = \frac{h_1}{R_1}; \quad -\frac{P_2}{R}+2 = \frac{h_2}{R_2}; \quad -\frac{P_3}{R}+2 = \frac{h_3}{R_3},\]
or
\[\begin{aligned} \frac{P_1}{h_1} &= \frac{2R}{h_1}-\frac{R}{R_1}, \\ \frac{P_2}{h_2} &= \frac{2R}{h_2}-\frac{R}{R_2}, \\ \frac{P_3}{h_3} &= \frac{2R}{h_3}-\frac{R}{R_3}. \end{aligned}\]
The sum of these three equations is
\[\frac{P_1}{h_1}+\frac{P_2}{h_2}+\frac{P_3}{h_3} = R\left(\frac{2}{h_1}+\frac{2}{h_2}+\frac{2}{h_3}-\frac{1}{R_1}-\frac{1}{R_2}-\frac{1}{R_3}\right).\]

Noting that by the theorem cited above the left-hand side of this equation is equal to 1, and putting the values given above in place of the quantities \(h_1\), \(h_2\), \(h_3\) (altitudes of the triangle \(M_1M_2M_3\)), we get, after simplifying, the following equation:
\[\frac{1}{R} = -\frac{1}{R_1}-\frac{1}{R_2}-\frac{1}{R_3}+2\sqrt{\frac{R_1+R_2+R_3}{R_1R_2R_3}}. \tag{2}\]
It shows how to find the radius \(R\) of the circle \(M\) that touches and encloses the three given circles \(M_1\), \(M_2\), \(M_3\) that touch one another, from the radii \(R_1\), \(R_2\), \(R_3\) of the latter circles.

Combining equations (1) and (2) gives, for example, the following equations:
\[\frac{1}{r}+\frac{1}{R} = 4\sqrt{\frac{R_1+R_2+R_3}{R_1R_2R_3}} = 4\sqrt{\frac{1}{R_2R_3}+\frac{1}{R_1R_3}+\frac{1}{R_1R_2}}, \tag{\(\alpha\)}\]
\[\frac{1}{r}-\frac{1}{R} = \frac{2}{R_1}+\frac{2}{R_2}+\frac{2}{R_3}, \tag{\(\beta\)}\]
\[\frac{1}{rR} = -\frac{1}{R_1^2}-\frac{1}{R_2^2}-\frac{1}{R_3^2}+2\frac{R_1+R_2+R_3}{R_1R_2R_3}, \text{ u. s. w.} \tag{\(\gamma\)}\]

If one of the given circles, say the circle \(M_3\), becomes a straight line, then \(R_3\) is equal to \(\infty\), and so equations (1) and (2) become
\[\frac{1}{r} = \frac{1}{R_1}+\frac{1}{R_2}+2\sqrt{\frac{1}{R_1R_2}}, \tag{3}\]
\[\frac{1}{R} = -\frac{1}{R_1}-\frac{1}{R_2}+2\sqrt{\frac{1}{R_1R_2}}. \tag{4}\]

\NFolio{S1}{63}``These equations show how the radius (\(r\) or \(R\)) of a circle (\(m\) or \(M\)) that touches two externally touching circles \(M_1\), \(M_2\) and their common tangent is found from the radii of the latter two circles.''

Suppose the three given circles \(M_1\), \(M_2\), \(M_3\) are equal, so that \(R_1\) is equal to \(R_2\) and to \(R_3\). Then equations (1) and (2) become
\[\frac{1}{r} = \frac{3+2\sqrt{3}}{R_1} \text{ or } r = \frac{1}{3+2\sqrt{3}} \cdot R_1, \tag{5}\]
\[\frac{1}{R} = \frac{-3+2\sqrt{3}}{R_1} \text{ or } R = \frac{1}{-3+2\sqrt{3}} \cdot R_1, \tag{6}\]
from which it follows that
\[r\cdot R = \frac{1}{3}R_1^2. \tag{7}\]

If further \(R_3\) is equal to \(\infty\) and \(R_1\) is equal to \(R_2\), it follows from (1) that
\[\frac{1}{r} = \frac{4}{R_1} \text{ or } \frac{R_1}{r} = 4,\]
which agrees with (\Go{en-I2-s26}{No. 26}, c).

To see more readily the symmetry among the four quantities \(r\), \(R_1\), \(R_2\), \(R_3\) that occur in equation (1), we set
\[\frac{1}{r} = q; \quad \frac{1}{R_1} = q_1; \quad \frac{1}{R_2} = q_2; \quad \frac{1}{R_3} = q_3,\]
so that by equation (1) we have
\[q = q_1+q_2+q_3+2\sqrt{q_1q_2+q_1q_3+q_2q_3}.\]
It follows that
\[(q-q_1-q_2-q_3)^2 = 4(q_1q_2+q_1q_3+q_2q_3),\]
or, on working this out,
\[q^2+q_1^2+q_2^2+q_3^2-2(qq_1+qq_2+qq_3+q_1q_2+q_1q_3+q_2q_3) = 0. \tag{8}\]

If we further set \(\frac{1}{R}\) equal to \(Q\), we find in much the same way from equation (2) that
\[Q^2+q_1^2+q_2^2+q_3^2+2(Qq_1+Qq_2+Qq_3-q_1q_2-q_1q_3-q_2q_3) = 0. \tag{9}\]

\Head{\SecKey{I2-s30}30.}
A great many more considerations can be added to those above. Among others, we will add the following:

A. If three arbitrary circles \(M\), \(M_1\), \(M_2\) (\Go{en-fig-I2.37}{Fig. 37}) that touch one another in pairs at the points \(B\), \(C\), \(A\), and whose centers lie on a straight line, are given in size and position, \NFolio{S1}{64}then, as follows from the \Sp{old} theorem (\Go{en-I2-s24}{No. 24}), the circle \(\mu\) that touches those three circles is easily found as follows:

\Figs{\OneFig{I2.37}{37}}
``From the centers \(M\), \(M_1\) draw the two straight lines \(MG\) and \(M_1H\) perpendicular to the axis \(M_1M_2M\). Take \(MG\) equal to \(AC\), equal to \(2R\), and \(M_1H\) equal to \(BC\), equal to \(2R_1\), and draw the straight lines \(BG\) and \(AH\). They intersect at the center \(\mu\) of the required circle \(\mu\) (\Go{en-I2-s24}{No. 24}, E).''

B. Let each of the arbitrary circles \(m\), \(m_1\), \(m_2\) touch the two given circles \(M_1\), \(M_2\); let the straight lines \(MD\), \(mP\), \(m_1P_1\), \(m_2P_2\) be perpendicular to the axis \(M_1M_2\), and likewise the straight line \(B_1B\), which touches the given circles \(M_1\), \(M_2\) at \(B\); and finally let the radii of the circles \(M\), \(m\), \(m_1\), \(m_2\) be denoted by \(R\), \(r\), \(r_1\), \(r_2\) respectively.

Since the circles \(M\), \(m\), \(m_1\), \(m_2\) have as their common line of similitude the line of equal powers \(BB_1\) of the two given circles \(M_1\), \(M_2\) (\Go{en-I2-s13}{No. 13}), that is, since the parallel segments drawn from the centers \(M\), \(m\), \(m_1\), \(m_2\) to the line \(BB_1\) are proportional to the radii of the respective circles \(M\), \(m\), \(m_1\), \(m_2\), we have (as in \Go{en-I2-s24}{No. 24}, B, \(\beta\))
\[\frac{BM}{R} = \frac{BP}{r} = \frac{BP_1}{r_1} = \frac{BP_2}{r_2}. \tag{a}\]

If from \(B\) we draw the straight lines \(BmD\), \(Bm_1D_1\), \(Bm_2D_2\) through the centers \(m\), \(m_1\), \(m_2\), it follows further, since the straight lines \(MD_2\), \(PE_2\), \(P_1F_2\), \(P_2m_2\) are parallel, that
\[\frac{MD_2}{R} = \frac{PE_2}{r} = \frac{P_1F_2}{r_1} = \frac{P_2m_2}{r_2}. \tag{b}\]
Likewise,
\[\frac{MN}{R} = \frac{Pn}{r} = \frac{P_1n_1}{r_1} = \frac{P_2n_2}{r_2}, \tag{c}\]
and hence, if \(MN\) is equal to \(R\), we also have
\[Pn = r; \quad P_1n_1 = r_1; \quad P_2n_2 = r_2. \tag{d}\]
Further,
\[\frac{D_1D_2}{R} = \frac{E_1E_2}{r} = \frac{m_1F_2}{r_1}. \tag{e}\]

If we suppose that the circles \(m_1\), \(m_2\) touch one another, then \(m_1F_2\) is equal to \(2r_1\) (\Go{en-I2-s24}{No. 24}, E.), and consequently in this case
\[m_1F_2 = 2r_1; \quad E_1E_2 = 2r; \quad D_1D_2 = 2R. \tag{f}\]
If from \(B\) we draw the straight line \(Bbf_2e_2d_2\) through the point of contact \(b\) of the two circles \(m_1\), \(m_2\), then further (\Go{en-I2-s24}{No. 24}, E.)
\[m_1f_2 = f_2F_2 = r_1; \quad E_1e_2 = e_2E_2 = r; \quad D_1d_2 = d_2D_2 = R. \tag{g}\]

\NFolio{S1}{65}Among other things, the preceding argument gives the following:

\(\alpha\)) If the quotient\Fn{For brevity, from now on we take the expression ``quotient of a circle relative to a straight line'' in the narrower sense of ``the perpendicular dropped from the center of the circle to the straight line, divided by the radius of the circle.''} of an unknown circle \(m_1\) relative to the axis \(M_1M_2\) is given, then by (b) we can find a straight line \(BE_1D_1\) on which the center of the unknown circle lies. For if the given quotient is equal to \(q_1\), take \(MD_1\) equal to \(q_1\cdot R\) and draw the line \(BD_1\), or, if the circle \(m\) is given, take \(PE_1\) equal to \(q_1\cdot r\) and draw the line \(BE_1\). The center \(m_1\) of the required circle \(m_1\) then lies on this line (\(BE_1D_1\)).

\(\beta\)) If we take any two points \(E_1\), \(E_2\) on the line \(Pm\) so that \(E_1E_2\) is equal to \(2r\), and draw the straight lines \(BE_1\), \(BE_2\), then on these two lines lie the centers \(m_1\), \(m_2\) of two definite circles \(m_1\), \(m_2\) that touch one another and the two given circles \(M_1\), \(M_2\). Moreover, if \(e_2\) is the midpoint of the line \(E_1E_2\) (g), the straight line \(Be_2\) passes through the point of contact \(b\) of those two circles \(m_1\), \(m_2\). The same holds if, instead of taking the two points on the line \(Pm\), we take them at a suitable distance apart on the line \(MD\). This makes it easy to draw a series of circles \(m_1\), \(m_2\), \(m_3\), \(m_4\), \(\ldots\) that touch one another in order and each touch the two given circles \(M_1\), \(M_2\).

C. Draw tangents \(AD\) and \(BC\) to a given circle \(M\) (\Go{en-fig-I2.38}{Fig. 38}) at the endpoints of its diameter \(AB\), draw the two straight lines \(AEC\) and \(BED\) through an arbitrary point \(E\) on the circumference, and draw the tangent \(FEG\) to the circle at the point \(E\). Then the triangle \(BEC\) is right-angled at \(E\), and the tangents \(GB\) and \(GE\) are equal; consequently
\[GE = GB = GC.\]
Likewise,
\[FA = FD.\]
That is:

\Figs{\OneFig{I2.38}{38}}
``Draw two parallel tangents \(AD\) and \(BC\) to a given circle \(M\), touching the circle at \(A\) and \(B\). Draw, say from the point of contact \(A\), any straight line \(AC\) that intersects the circle at \(E\), and at this point of intersection draw a tangent \(FEG\) to the circle. This last tangent bisects the tangent \(BC\) at \(G\).''

Further, since the two right-angled triangles \(ABC\) and \(DAB\) are similar, we have
\[AD \times BC = AB \times AB,\]
that is:

\NFolio{S1}{66}``Draw two tangents to a given circle \(M\) at the endpoints of a diameter \(AB\), and from those same points \(A\), \(B\) draw two straight lines \(AEC\), \(BED\) through any point \(E\) on the circumference of the circle. The rectangle formed by the segments \(BC\), \(AD\) that the latter two lines cut off on those tangents is equal to the square on the diameter \(AB\) of the circle.''

But since, as we saw before, \(BG\) is equal to \(GC\) and \(AF\) is equal to \(FD\), we have, if we denote the radius of the circle by \(R\),
\[BG \times AF = \frac{1}{4}AB \times AB = R^2,\]
that is:

``If we draw two parallel tangents \(BG\), \(AF\) and an arbitrary tangent \(GEF\) to a given circle \(M\), the latter cuts off from the former two the segments \(BG\), \(AF\), whose rectangle is equal to the square on the radius of the circle\Fn{On another occasion we will show that the familiar theorems proved here (C.) for the circle hold in an analogous way for every other curve of the second degree, so that the following more general theorems hold: \NPar 1) ``Draw any two parallel tangents \(AD\) and \(BC\) to any given curve of the second degree, touching the curve at the points \(A\) and \(B\). Draw, say from the point \(A\), the straight line \(AEC\), which intersects the curve at \(E\) and cuts off the tangent \(BC\) at \(C\), and draw a third tangent \(GEF\) to the curve at the point \(E\). This last tangent bisects the tangent \(BC\) at \(G\).'' \NPar As is easy to see, this gives a very simple way to draw a tangent to any curve of the second degree at a given point \(E\), provided just one of its two axes is given. For example, let \(AB\) (\Go{en-fig-I2.41}{Fig. 41}) be an axis of any curve of the second degree, and let \(E\) be any given point on the curve at which a tangent is to be drawn. At the endpoint \(B\) draw the straight line \(BC\) perpendicular to the axis \(AB\), draw the line \(AE\), which meets that perpendicular at \(C\), and bisect the segment \(BC\) at \(G\). The straight line \(GE\) is the required tangent. \NPar 2) ``Draw any two parallel tangents \(BG\), \(AF\) and an arbitrary third tangent \(GEF\) to any given curve of the second degree. The latter cuts off from the former two the segments \(BG\) and \(AF\), whose rectangle is equal to the square on the radius of the curve that is parallel to the first two tangents.'' \NPar From (1) it further follows: \NPar 3) ``Imagine any number of curves of the second degree, each touching two given parallels \(AD\) and \(BC\) at the same points \(A\) and \(B\). Draw from \(A\) any line \(AC\) that intersects the curves at the respective points \(E\), \(E_1\), \(E_2\), \(\ldots\), and draw tangents to the curves at these points \(E\), \(E_1\), \(E_2\), \(\ldots\). All these tangents intersect at the midpoint \(G\) of the tangent \(BC\). Conversely, draw tangents to those curves from any point \(G\) on the tangent \(BC\): the points of contact \(E\), \(E_1\), \(E_2\), \(\ldots\) of all these tangents lie on a straight line with the point \(A\).'' \NPar From this theorem (3) we easily infer the following: \NPar 4) ``Imagine, in place of the curve \(M\) (\Go{en-fig-I2.38}{Fig. 38}), any surface of the second degree, in place of the tangent \(BC\) a plane touching that surface at \(B\), and in place of the point \(G\) any straight line lying in the plane \(BC\). Then draw any straight line \(GEH\) that intersects the line \(G\) and the diameter \(BA\) of the surface and at the same time touches the surface at \(E\). The locus of the point of contact \(E\) is a plane curve (of the second degree), and the plane (\(EA\)) of this curve passes through the point \(A\) and intersects the plane \(BC\) in a definite straight line \(C\) that is parallel to the line \(G\) and twice as far from the point \(B\) as the line \(G\) is.'' Etc. \NPar We add only that in the same simple way we can draw a tangent plane at any given point \(E\) to any surface of the second degree as soon as any two of its three axes are given, just as we have shown for the analogous case of curves of the second degree.}.''

\Figs{\OneFig{I2.41}{41}}
\NFolio{S1}{67}D. Let the two circles \(M_1\), \(M_2\) (\Go{en-fig-I2.39}{Fig. 39}) that touch one another at \(B\) be given. Let an arbitrary circle \(m\) touch the given circles at the points \(d\), \(c\), let the circle \(M\) whose center lies on the axis \(M_1M_2\) touch them at the points \(D\), \(C\), and finally let the straight line \(AB\) touch them at the point \(B\). It follows from what came before that the three straight lines \(Mm\), \(Dd\), \(Cc\) intersect at a definite point \(A\) that lies on the line \(BA\) (the line of equal powers of the given circles \(M_1\), \(M_2\)) and is the external center of similitude of the two circles \(M\), \(m\) (\Go{en-I2-s8}{No. 8}, \Go{en-I2-s13}{No. 13}). It follows further that the points \(D\) and \(d\), as well as \(C\) and \(c\), are power-holding relative to the center of similitude \(A\) (\Go{en-I2-s21}{No. 21}), so that
\[Ad \times AD = Ac \times AC,\]
and consequently the four points \(D\), \(C\), \(c\), \(d\) lie on the circumference of a definite circle \(\mu\).

\Figs{\OneFig{I2.39}{39}}
If we draw the tangent \(Gd\) to the circle \(M_2\) at the point \(d\), it bisects \(AB\) at \(G\) (C.); and for the same reasons the tangent \(Gc\) drawn to the circle \(M_1\) at the point \(c\) passes through the midpoint \(G\) of the tangent \(AB\). Since the two tangents \(Gd\) and \(Gc\) also touch the circle \(m\), the straight line \(Gm\) is perpendicular to the chord \(dc\) and bisects it, and since the circles \(m\) and \(\mu\) have this chord in common, the three points \(G\), \(m\), \(\mu\) lie on a straight line.

If we also draw the straight lines \(BmN\) and \(M\mu N\), then, since \(BG\) is equal to \(GA\), the two lines \(M\mu\) and \(BA\) are parallel, and the three lines \(BN\), \(G\mu\), \(AM\) intersect at one and the same point \(m\), it follows that
\[M\mu = \mu N.\]

Now if \(R\), \(r\) denote the radii of the circles \(M\), \(m\), and \(mP\) is parallel to \(NM\) and thus perpendicular to the axis \(M_1M_2\), then, as we see from (B, b),
\[\frac{NM}{R} = \frac{mP}{r} = q,\]
\NFolio{S1}{68}so that
\[NM = q\cdot R,\]
and consequently
\[M\mu = \frac{1}{2}MN = \frac{1}{2}q\cdot R.\]

With this, the following problem is very easily solved.

\Head{\HeadMark{I2-h451}{Problem}Problem.}
``To construct a circle \(m\) that touches two given circles \(M_1\), \(M_2\) which touch one another at \(B\), and whose quotient relative to the axis \(M_1M_2\) (that is, the ratio of the perpendicular \(mP\) dropped from its center \(m\) to the axis \(M_1M_2\) to its radius) is given.''

\Head{\HeadMark{I2-h453}{Solution}Solution.}
Let the given quotient \(\frac{mP}{r}\) be equal to \(q\). From the midpoint \(M\) of the line \(CD\) draw the line \(M\mu_1\) perpendicular to the axis \(M_1M_2CD\), take \(M\mu\) equal to \(\frac{1}{2}q\cdot MD\), equal to \(\frac{1}{2}q\cdot R\), and then draw a circle \(\mu\) about the point \(\mu\) through the points \(D\), \(C\). This circle also intersects the given circles \(M_1\), \(M_2\) at the two points \(c\), \(d\) at which the required circle \(m\) touches them, so that the straight lines \(M_2d\) and \(M_1c\) intersect at the center \(m\) of the required circle.

The preceding argument also gives a very simple way to draw a series of circles \(m\), \(m_1\), \(m_2\), \(\ldots\), each of which touches the two given circles \(M_1\), \(M_2\), and which touch one another in order. For among the quotients \(q\), \(q_1\), \(q_2\), \(\ldots\) belonging respectively to this series of circles relative to the axis \(M_1M_2\), each is greater than the preceding one by two (\Go{en-I2-s24}{No. 24}, c). The centers \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) of the circles \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) are therefore spaced apart by the radius \(MD\), equal to \(R\), since, for example,
\[M\mu = \frac{1}{2}q\cdot R \text{ and } M\mu_1 = \frac{1}{2}q_1\cdot R = \frac{1}{2}(q+2)\cdot R,\]
and hence
\[M\mu_1-M\mu = \mu\mu_1 = R.\]

``To construct the series of circles just described, then, take the points \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) so that
\[\mu\mu_1 = \mu_1\mu_2 = \cdots = R = MD,\]
and draw about these points circles \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\), each passing through the two points \(D\), \(C\). The first of these circles intersects the given circles \(M_1\), \(M_2\) at the points \(c\), \(d\) where the circle \(m\) touches them; the second circle \(\mu_1\) intersects the given circles \NFolio{S1}{69}at the points \(c_1\), \(d_1\) where the second circle \(m_1\) of the series touches them; etc.''

E. If we draw the tangent \(DF\) to the circle \(M_2\) at the point \(D\), it is easy to see that the centers \(M_2\), \(\mu\) of the two circles \(M_2\), \(\mu\), which intersect at the points \(D\), \(d\), lie on a straight line \(M_2\mu F\) with the point \(F\) at which the tangents \(DF\), \(dF\) drawn to the circle \(M_2\) at the points \(D\), \(d\) intersect. Likewise the three points \(M_2\), \(\mu_1\), \(F_1\), and also \(M_2\), \(\mu_2\), \(F_2\), etc., lie on straight lines \(M_2\mu_1F_1\), \(M_2\mu_2F_2\), \(\ldots\), if the circle \(\mu_1\) intersects the circle \(M_2\) at the same point \(d_1\) at which the tangent \(F_1d_1\) touches it; etc. If further we draw tangents \(CE\), \(cE\), \(c_1E_1\), \(c_2E_2\), \(\ldots\) to the circle \(M_1\) at the points \(C\) and \(c\), \(c_1\), \(c_2\), \(\ldots\) at which the circles \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\) intersect it, then for the same reasons the three points \(M_1\), \(E\), \(\mu\), as well as \(M_1\), \(E_1\), \(\mu_1\), etc., lie on straight lines.

Now the distances between successive centers \(\mu\), \(\mu_1\), \(\mu_2\), \(\ldots\), when they correspond to a series of circles \(m\), \(m_1\), \(m_2\), \(\ldots\) that join one another in succession, are equal (D.), that is,
\[\mu\mu_1 = \mu_1\mu_2 = \cdots = R.\]
So, since the lines \(M\mu\), \(DF\) and \(CE\) are parallel, we also have
\[EE_1 = E_1E_2 = E_2E_3 = \cdots \tag{a}\]
and
\[FF_1 = F_1F_2 = F_2F_3 = \cdots. \tag{b}\]
Further,
\[M_2M:M_2D = \mu\mu_1:FF_1,\]
or, if we denote the radii of the circles \(M_1\), \(M_2\) by \(R_1\), \(R_2\) and note that
\[M_2D = R_2, \quad M_2M = R_1 \text{ and } \mu\mu_1 = R = MD = R_2-R_1,\]
we have
\[R_1:R_2 = R_2-R_1:FF_1,\]
and consequently
\[FF_1 = \frac{R_2}{R_1}(R_2-R_1). \tag{c}\]

For similar reasons,
\[EE_1 = \frac{R_1}{R_2}(R_2-R_1). \tag{d}\]

Stated in words, the meaning of the theorems (\(a\), \(b\), \(c\), \(d\)) is as follows:

``Construct a series of circles \(m\), \(m_1\), \(m_2\), \(\ldots\), each of which touches two given circles \(M_1\), \(M_2\) that touch one another at \(B\), and \NFolio{S1}{70}which touch one another in order. At the points \(d\), \(d_1\), \(d_2\), \(\ldots\) where they touch the circle \(M_2\), draw tangents \(dF\), \(d_1F_1\), \(d_2F_2\), \(\ldots\) to that circle. These tangents intersect the tangent \(DF\) drawn to the same circle \(M_2\) at the endpoint \(D\) of the diameter \(BD\) in such a way that the segments \(FF_1\), \(F_1F_2\), \(F_2F_3\), \(\ldots\) are all equal, each equal to the definite quantity \(\frac{R_2}{R_1}(R_2-R_1)\). Likewise, the tangents \(cE\), \(c_1E_1\), \(c_2E_2\), \(\ldots\) drawn to the circle \(M_1\) at the points \(c\), \(c_1\), \(c_2\), \(\ldots\) divide the tangent \(CE\) drawn to that circle at the point \(C\) into segments \(EE_1\), \(E_1E_2\), \(E_2E_3\), \(\ldots\), each equal to the definite quantity \(\frac{R_1}{R_2}(R_2-R_1)\), where \(c\), \(c_1\), \(c_2\), \(\ldots\) are the points of contact of the circles \(m\), \(m_1\), \(m_2\), \(\ldots\) with the circle \(M_1\).''

The preceding argument also gives a way to construct this series of circles \(m\), \(m_1\), \(m_2\), \(\ldots\) that join one another in succession. For if we take the points \(F\), \(F_1\), \(F_2\), \(\ldots\) on the tangent \(DF\) so that
\[FF_1 = F_1F_2 = \cdots = \frac{R_2}{R_1}(R_2-R_1),\]
and draw circles \(F\), \(F_1\), \(F_2\), \(\ldots\) about them with radii \(FD\), \(F_1D\), \(F_2D\), \(\ldots\) respectively, intersecting the given circle \(M_2\) a second time at the points \(d\), \(d_1\), \(d_2\), \(\ldots\), these are the points at which the required circles \(m\), \(m_1\), \(m_2\), \(\ldots\) touch the circle \(M_2\). Etc.

Since, as shown above, \(M_2\mu F\) and \(M_2\mu_1F_1\) are straight lines, it follows further that
\[DF:DF_1 = M\mu:M\mu_1,\]
or, since (D.) \(M\mu\) is equal to \(\frac{1}{2}q\cdot MD\) and \(M\mu_1\) is equal to \(\frac{1}{2}q_1\cdot MD\), we have
\[\frac{DF}{DF_1} = \frac{q}{q_1}. \tag{e}\]

F. Draw tangents \(AD\), \(BC\) to a given circle \(M\) (\Go{en-fig-I2.40}{Fig. 40}) at the endpoints of its diameter \(AB\), and from an arbitrary point \(G\) on the tangent \(BC\) draw a third tangent \(GE_1\), which touches the circle at \(E_1\). From the same point \(G\) draw any secant \(GE_2E\), which intersects the circle at the points \(E_2\), \(E\), and finally draw tangents \(E_2F_2\), \(EF\) to the circle at the latter points \(E_2\), \(E\). The last two tangents then intersect at the point \(N\) on the line \(BE_1\) (\Go{en-I2-s5}{No. 5}). If further the line \(ONP\) through the point \(N\) is parallel to \(AD\) and \(BC\), then the triangles \(BHE_2\) and \(ONE_2\) are similar, and since the sides \(HB\) and \(HE_2\) are equal as tangents \NFolio{S1}{71}to the circle, we also have
\[NE_2 = NO.\]

\Figs{\OneFig{I2.40}{40}}
Likewise, from the similarity of the triangles \(BCE\) and \(PNE\) and the equality of the sides \(BC\) and \(CE\), it follows that
\[NE = NP;\]
consequently, since \(NE\) and \(NE_2\) are equal as tangents to the circle, we also have
\[NO = NP.\]

Now draw the straight lines \(BED\), \(BE_1D_1\), \(BE_2D_2\), which intersect the tangent \(AD\) at the points \(D\), \(D_1\), \(D_2\). Since \(NO\) is equal to \(NP\) and the lines \(OP\) and \(AD\) are parallel, it follows that
\[DD_1 = D_1D_2. \tag{a}\]

And since by (C.)
\[AF = FD, \quad AF_1 = F_1D_1 \text{ and } AF_2 = F_2D_2,\]
it follows further that
\[FF_1 = F_1F_2. \tag{b}\]
From these two theorems (a, b) we get at once
\[2AD_1 = AD+AD_2, \tag{c}\]
\[2AF_1 = AF+AF_2. \tag{d}\]

Stated in words, these four theorems (a, b, c, d) read as follows:

``Draw two parallel tangents \(BC\), \(AD\) to a given circle \(M\), take any point \(G\) on the first, and from it draw the tangent \(GE_1F_1\), which touches the circle at \(E_1\), and any secant \(GE_2E\), which intersects the circle at the points \(E_2\), \(E\). Draw also from the point of contact \(B\) the straight lines \(BED\), \(BE_1D_1\), \(BE_2D_2\), which intersect the tangent \(AD\) at the points \(D\), \(D_1\), \(D_2\). Then the point \(D_1\) is always midway between the two points \(D\) and \(D_2\), however the secant \(GE_2E\) may change its direction from the point \(G\). And if we further draw the tangents \(EF\), \(E_2F_2\) to the circle at the points \(E\), \(E_2\), then the point \(F_1\) likewise always lies midway between the points \(F\) and \(F_2\), whatever position the secant \(GE_2E\) through the chosen point \(G\) may have. It follows that both the sum of the two segments \(AD\) and \(AD_2\) and the sum of the two segments \(AF\) and \(AF_2\) remain constant as long as the secant \(GE_2E\) passes through the same point \(G\), no matter how its direction changes\Fn{Elsewhere we will show that all these properties belong not only to the circle but also to the other conic sections; that is, the following more general theorems hold. (To make them easier to picture, look at \Go{en-fig-I2.40}{Fig. 40}, but in place of the circle \(M\) imagine any curve of the second degree of which \(AB\) is an arbitrary diameter.) \NPar ``Draw two tangents \(BC\) and \(AD\) at the endpoints of an arbitrary diameter \(AB\) of any curve of the second degree. Then from any point \(G\) chosen on the first tangent (\(BC\)), draw a third tangent \(GE_1F_1\), which touches the curve at \(E_1\) and intersects the tangent \(AD\) at \(F_1\), and from that same point \(G\) draw any secant \(GE_2E\), which intersects the curve at the points \(E_2\), \(E\). From the point of contact \(B\) of the first tangent \(BC\), also draw the straight lines \(BE\), \(BE_1\), \(BE_2\), which intersect the second tangent \(AD\) at the points \(D\), \(D_1\), \(D_2\). Then the point \(D_1\) always lies midway between the points \(D\) and \(D_2\), whatever position the secant \(GE_2E\), on which the points \(D_2\) and \(D\) depend, may have. And if we further draw a fourth and fifth tangent \(EF\) and \(E_2F_2\) to the curve at the points \(E\), \(E_2\), intersecting the second tangent \(AD\) at the points \(F\), \(F_2\), then the point \(F_1\) is always midway between the two points \(F\) and \(F_2\), whatever position the secant \(GE_2E\) drawn from the fixed point \(G\) may have. It further follows that both the sum of the two segments \(AD\) and \(AD_2\) and the sum of the two segments \(AF\) and \(AF_2\) remain constant as long as the secant \(GE_2E\) passes through the same point \(G\).'' \NPar Not only the line \(AD\), but also any other line (such as \(OP\)) parallel to the tangent \(BG\), is intersected by the three lines \(BE\), \(BE_1\), \(BE_2\) in such a way that, if \(d\), \(d_1\), \(d_2\) are the respective points of intersection, \(dd_1\) is equal to \(d_1d_2\). With the help of this property and a theorem on the projection of a plane curve lying on a surface of the second degree, which we gave in the first paper, pp. 9 and 10 (V), we can easily deduce the following interesting general theorems about surfaces of the second degree: \NPar To make them easier to understand, imagine in place of the curve \(M\) (\Go{en-fig-I2.40}{Fig. 40}) any surface of the second degree; in place of the tangents \(BG\), \(AD\), two planes that touch the surface at the endpoints of an arbitrary diameter \(AB\) and hence are parallel; in place of the arbitrary third tangent \(GE_1\), an arbitrary plane that touches the surface at the point \(E_1\) and intersects the plane \(BG\) in a definite straight line \(G\); in place of the secant \(GE_2E\), a plane that passes through the line \(G\) and intersects the surface in a curve \(EE_2\); in place of the tangents \(NE\), \(NE_2\), all possible tangents from the point \(N\) to the surface \(M\), that is, the cone \(N\) that touches the surface along the curve \(EE_2\); and finally, in place of the straight lines \(BE\), \(BE_2\), all possible lines from \(B\) through the circumference of the curve \(EE_2\), that is, a cone whose vertex is \(B\) and which passes through the curve \(EE_2\) and intersects the plane \(AD\) in a definite curve \(DD_2\). The theorems in question can then be stated as follows: \NPar ``Draw any two parallel tangent planes \(BG\), \(AD\) and an arbitrary third tangent plane \(GE_1\) to any given surface \(M\) of the second degree, touching it at the points \(B\), \(A\) and \(E_1\) respectively. Through the line of intersection \(G\) of the first (\(BG\)) and third tangent planes (\(GE_1\)), draw an arbitrary plane \(GE_2E\) that intersects the surface in a certain curve \(EE_2\). From the point of contact \(B\) (as vertex), pass a cone through the curve \(EE_2\), intersecting the plane \(AD\) in a definite curve \(DD_2\). Finally, draw through the two points of contact \(B\), \(E_1\) the straight line \(BE_1D_1\), which meets the plane \(AD\) at the point \(D_1\). \Sp{The point \(D_1\) is then always the center of the curve \(DD_2\) just described}. More than that: if we imagine the plane \(GE_2E\) changing position by turning about the straight line \(G\), the different curves \(DD_2\) that arise in succession in the plane \(AD\) are all similar, similarly situated, and concentric; that is, \(D_1\) is their common center. As is well known, the vertex \(N\) of the cone \(N\) that touches the surface \(M\) along the curve \(EE_2\) then also moves along the fixed straight line \(BE_1N\). It follows at once that not only the plane \(AD\), but also any other plane parallel to the plane \(BG\), intersects the cones just described, drawn from the point \(B\) through the curves \(EE_2\) that arise in succession, in similar, similarly situated concentric curves, and that the straight line \(BE_1\) always passes through the common center of these curves.'' We may also single out the following special theorem: \NPar ``If from any point \(B\) on any given surface \(M\) of the second degree we project an arbitrary plane curve \(EE_2\) lying on the same surface onto a plane (for example, \(DD_2\)) parallel to the tangent plane \(BG\) drawn to the surface at the point \(B\), then the line \(BN\) joining that point \(B\) to the vertex of the cone \(N\) that touches the surface along the curve \(EE_2\) always passes through the center of the projection (that is, through the center of the curve formed by the projection).''}.''

\NFolio{S1}{72}We should also note that the two theorems above (c, d) always hold, even if one point of intersection \(E\) of the secant \(GE_2E\) falls in the other semicircle, below the diameter \(AB\). Only in this case the segments \(AD\) and \(AF\) in question must be taken as negative, so that
\[2AD_1 = AD_2-AD, \tag{\(\gamma\)}\]
\[2AF_1 = AF_2-AF. \tag{\(\delta\)}\]

G. From the preceding sections (\(E\)) and (\(F\)) we can at once deduce the following as well.

Suppose the two given circles \(M_1\), \(M_2\) (\Go{en-fig-I2.42}{Fig. 42}) that touch one another at \(B\) are touched \NFolio{S1}{73}by any two circles \(m\), \(m_2\), and that the line \(BG\) touches the given circles at \(B\), that is, it is their line of equal powers. Then, as we have noted several times above, the external center of similitude \(G\) of the circles \(m\), \(m_2\) lies on that line \(BG\), and the points \(E\), \(E_2\) at which the circle \(M_2\) touches the circles \(m\), \(m_2\) lie on the straight line \(GE_2E\) with the center of similitude \(G\). Suppose further that the circle \(m_1\) touches the given circles in such a way that, for example, the tangent \(F_1E_1G\) it has in common with the circle \(M_2\) at the point of contact \(E_1\) also passes through the point \(G\) just named. Let the straight line \(AF\) touch the circle \(M_2\) at the endpoint \(A\) of the diameter \(BA\), and the straight lines \(EF\), \(E_2F_2\) touch it at the points \(E\), \(E_2\) just named. Finally, let the quotients of the circles \(m\), \(m_1\), \(m_2\) relative to the axis \(M_1M_2\), that is, the perpendiculars dropped from the centers \(m\), \(m_1\), \(m_2\) to the axis \(M_1M_2\) and divided by the radii \NFolio{S1}{74}of the respective circles \(m\), \(m_1\), \(m_2\), be denoted by \(q\), \(q_1\), \(q_2\). Then by (E, e) we have
\[\frac{AF}{AF_1} = \frac{q}{q_1} \text{ and } \frac{AF_2}{AF_1} = \frac{q_2}{q_1},\]
and consequently
\[\frac{AF+AF_2}{AF_1} = \frac{q+q_2}{q_1}.\]

\Figs{\OneFig{I2.42}{42}}
But if we take into account (F, d), by which the left-hand side of this equation is equal to 2, it follows that
\[2 = \frac{q+q_2}{q_1},\]
or
\[2q_1 = q+q_2.\]

The meaning of this equation, or theorem, is as follows:

``Take any point \(G\) on the line of equal powers \(BG\) of two given circles \(M_1\), \(M_2\) that touch one another at \(B\), draw from this point any line \(Gm_2m\), and construct the two circles \(m\), \(m_2\) whose centers lie on this line and each of which touches both given circles. Then the sum of the quotients (\(q\), \(q_2\)) of the two circles \(m\), \(m_2\) relative to the axis \(M_1M_2\) is constant as long as the line \(Gm_2m\) passes through the same point \(G\), however it may otherwise change its position. More precisely, the sum of the quotients is equal to \(2q_1\), twice the quotient of the circle \(m_1\) that touches, say, the circle \(M_2\) at the same point \(E_1\) at which this latter circle is touched by the tangent \(GE_1\) drawn to it from the chosen point \(G\).''

We should also bear in mind that if the circle \(m\) falls below the axis \(BM_1M_2A\), its quotient is to be taken as negative, so that in this case
\[2q_1 = q_2-q.\]

Finally, we mention the special case in which the line just described passes from the point \(G\) through the midpoint \(M\) of the line \(CA\). In this case the centers \(M\), \(m_3\) of two circles \(M\), \(m_3\) that touch the given circles lie on the line \(Gm_3M\). Their quotients relative to the axis \(M_1M_2\) are 0, \(2q_1\) respectively, so that the quotient of the circle \(m_3\) is exactly twice that of the circle \(m_1\).

\Head{\SecKey{I2-s31}31.}
Among other things, the preceding discussion gives us the means to solve the following problem easily.

\NFolio{S1}{75}\Head{\HeadMark{I2-h480}{Problem}Problem.}
``Given any two circles \(M_1\), \(M_2\) (\Go{en-fig-I2.43}{Fig. 43}) that touch one another at \(B\), and any diameter of one of these two circles, say the diameter \(DE\) of the circle \(M_2\), construct a circle \(m_1\) that touches the two given circles \(M_1\), \(M_2\) and whose quotient relative to the given diameter \(DE\) (that is, the perpendicular \(m_1P_1\) dropped from the center \(m_1\) to the diameter \(DE\), divided by the radius of the circle \(m_1\)) is given.''

\Figs{\OneFig{I2.43}{43}}
\Head{\HeadMark{I2-h482}{Solution}Solution.}
The quotient of the given circle \(M_1\) relative to the given diameter \(DE\) is to be taken as known; let it be equal to \(Q\). Further, let the given quotient of the required circle \(m_1\) be equal to \(q\). Then by \Go{en-I2-s27}{No. 27}, Eq. (6),
\[q = Qx^2+2x,\]
where \(x\) tells us what place the circle \(m_1\), among the circles that touch the given circles, occupies after the circle \(m\) whose center \(m\) lies on the given diameter \(DE\). That is, the quotient of the circle \(m_1\) relative to the axis \(M_1M_2\) exceeds by \(2x\) the quotient, relative to the same axis \(M_1M_2\), of the circle \(m\) that touches the two given circles \(M_1\), \(M_2\) and whose center lies on the given diameter \(DE\). From this equation we find
\[x = -\frac{1}{Q}\pm\sqrt{\frac{q}{Q}+\frac{1}{Q^2}}.\]

Now let \(\mu\) be the center of the circle \(\mu\) that passes through the four points \(A\), \(C\), \(D\), \(d\), that is, through the two points \(A\), \(C\) at which the axis \(M_1M_2\) intersects the circles \(M_2\), \(M_1\), and through the two points \(D\), \(d\) at which the circle \(m\) just named touches the given circles \(M_2\), \(M_1\). If further \(\mu_1\) is the center of the circle \(\mu_1\) that passes through those same two points \(A\), \(C\) and through the two points \(D_1\), \(d_1\) at which the required circle \(m_1\) touches the two given circles \(M_2\), \(M_1\), then by \Go{en-I2-s30}{No. 30}, D. we have
\[\mu\mu_1 = M\mu_1-M\mu = x\cdot MA = \left(-\frac{1}{Q}+\sqrt{\frac{q}{Q}+\frac{1}{Q^2}}\right)\times MA.\]

``First, then, draw a circle \(\mu\) through the three given points \(A\), \(C\) and \(D\). Then take the point \(\mu_1\) on the line \(M\mu\mu_1\) perpendicular to the axis \(M_1M_2\) so that
\[\mu\mu_1 = \left(-\frac{1}{Q}+\sqrt{\frac{q}{Q}+\frac{1}{Q^2}}\right)\times MA,\]
\NFolio{S1}{76}and draw about this point a circle \(\mu_1\) passing through the points \(A\), \(C\). This circle \(\mu_1\) also intersects the two given circles \(M_1\), \(M_2\) at the two points \(d_1\), \(D_1\) where the required circle \(m_1\) touches them.''

In closing, we note that all the considerations and theorems just given (\Go{en-I2-s30}{No. 30}, \Go{en-I2-s31}{31}) hold in the same way if, in place of the internally touching circles \(M_1\), \(M_2\) on which they are based, we take two externally touching circles.

Berlin, March 1826.

\selectlanguage{english}\frenchspacing
\UnitStart{I3}{No. 3}{3. Division of the Plane and of Space (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~349--364}
\PaperTitle{\NFolio{S1}{79}Some Laws on the Division of the Plane and of Space.}
Inspired by \Name{Pestalozzi}'s theory of forms, several recent geometry textbooks have indeed posed the problem ``to determine how many parts of the plane can be completely bounded and closed off into figures by means of a given number of straight lines and circles.'' But they have by no means treated the problem in such a way that their solution properly brings out the general laws underlying the count. Still less, as far as the author of this paper knows, has anyone yet succeeded in laying down general laws for the formation of \Sp{solids} by means of arbitrary given planes and spherical surfaces, by analogy with that problem. Without wishing to claim any special interest for this subject here, we would for now only draw attention to the fact that the question every geometer asks, ``How many plane surfaces does it take to form this or that solid?'' can also be turned around, giving the question, ``How many solids can be formed at once by a specified number of planes?'' Now, for example, in giving the unavoidable explanation ``that at least four planes are needed to form a solid,'' one cannot help noticing ``that four planes, however combined, can never form more than \Sp{one} solid.'' It is therefore striking that this necessity has not led anyone to ask, ``How many solids can be bounded at once by 4, 5, 6, 7, \(\ldots\) etc. planes?''

In this paper, then---after first developing the general laws for the division of the plane by any number of straight lines and circles, showing how they arise and how they are connected---``we will develop the general laws for determining the number of parts of space formed by any combination of planes and spherical surfaces.'' The count of the completely bounded parts will then follow of itself, first \NFolio{S1}{80}for the \Sp{plane} parts and later for the \Sp{solid} parts.

These theorems, which can be understood on their own, are taken from a system of geometry the author has already outlined, in which solid geometry is considerably enlarged and treated by a method quite different from the one used up to now. It goes without saying, then, that in that system their many relations bring out how necessarily they belong together.

\Head{\SecKey{I3-s1}\HeadMark{I3-h491}{§ I. Some Laws on the Division of the Plane by Straight Lines and Circles. 1}§ I.\NL Some Laws on the Division of the Plane by Straight Lines and Circles.\NL 1.}
It is clear that a straight line\Fn{By a straight line or plane we always mean here an infinite straight line or plane.} is divided by \(n\) arbitrary points on it into \(n+1\) parts\Fn{Here and in what follows, when we speak of parts of the plane or of space, we mean only the individual simple parts, not composite parts made up of two or more individual parts.}, of which \(n-1\) are finite or bounded and the other two infinite or unbounded; and further, that the circle is divided by \(n\) arbitrary points on it into \(n\) parts.

\Head{\SecKey{I3-s2}2.}
The plane is divided into two parts by a straight line lying in it. A second line intersecting the first increases the number of parts of the plane by 2; a third line intersecting the first two at two points increases it by 3; a fourth line intersecting the first three at three points, by 4, and so on. That is, each successive line increases the number of parts of the plane by as many parts as the existing lines divide it into. \Sp{The plane is therefore divided by \(n\) arbitrary lines lying in it into at most}
\[2+2+3+4+5+\cdots+(n-1)+n = 1+\frac{n(n+1)}{2} = 1+n+\frac{n(n-1)}{1\cdot 2} \tag{1}\]
\Sp{parts.}

If we want only the number of completely bounded parts of the plane, note that it takes the third line to produce the first such part, after which the fourth line increases the number of such parts by 2, the fifth by 3, and so on. That is, each succeeding line increases the number of completely bounded parts of the plane by as many \NFolio{S1}{81}bounded parts (\Go{en-I3-s1}{No. 1}) as the preceding lines form on it, \Sp{and so \(n\) arbitrary lines can completely bound at most}
\[\left\{\begin{aligned} &0+0+1+2+3+4+\cdots+(n-3)+(n-2) \\ =&\frac{(n-1)(n-2)}{2} = 1-n+\frac{n(n-1)}{1\cdot 2} \end{aligned}\right. \tag{2}\]
\Sp{parts of the plane.}

Subtracting expression (2) from (1) leaves the number of \Sp{unbounded} parts of the plane, namely
\[2n. \tag{3}\]
Or, conversely, we can look first for the number of unbounded parts. We find it by noting that each line increases that number by 2, so that there must be \(2n\) of them; then, by subtracting \(2n\) from (1), we find the number of completely bounded parts (2).

\Head{\SecKey{I3-s3}3.}
A group of \(a\) parallel straight lines divides the plane into \(1+a\) parts. A second group of \(b\) parallel straight lines intersecting them increases the number of parts of the plane by \(b(1+a)\). A third group of \(c\) parallel straight lines intersecting the first two groups so that nowhere do three lines meet at one and the same point increases the number of parts of the plane by \(c(1+a+b)\). If, under similar conditions, we add a fourth group of \(d\) parallel straight lines to the existing lines, the number of parts increases by \(d(1+a+b+c)\): each of the \(d\) lines is divided by the existing \(a\), \(b\), \(c\) lines into \(1+a+b+c\) parts (\Go{en-I3-s1}{No. 1}), so it divides just as many parts of the plane and thus likewise increases their number by \(1+a+b+c\), and so on. It follows:

``\Sp{That \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) parallel straight lines, with a distinct direction for each group, can divide the plane into at most}
\[\left\{\begin{aligned} &1+a \\ &+b(1+a) \\ &+c(1+a+b) \\ &+d(1+a+b+c) \\ &\ldots \\ &+z(1+a+b+c+d+\cdots+y) \\ =&1 \\ &+a+b+c+d+\cdots+y+z \\ &+ab+ac+\cdots+bc+bd+\cdots+yz \end{aligned}\right. \tag{4}\]
\Sp{parts.}'' If we denote the sum (unions) \NFolio{S1}{82}of the quantities \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) by \(U\), and the sum of their products two at a time (ambs) by \(A\), formula (4) can be written more simply as
\[1+U+A. \tag{5}\]

That the number of unbounded parts of the plane in this case is again twice the total number of lines follows from the same observation as before (\Go{en-I3-s2}{No. 2}), namely, that each line increases the number of such parts by 2. Or imagine a circle that intersects all the given lines in such a way that all their points of intersection with one another fall inside the circle. Then the circumference of this circle is divided into as many parts as the plane has unbounded parts. Now since each line intersects the circle at 2 points, the circle is divided into twice as many parts as there are lines (\Go{en-I3-s1}{No. 1}), that is, into \(2U\) parts, \Sp{and consequently the number of unbounded parts of the plane} is equal to
\[2U. \tag{6}\]

We now get the number of completely bounded parts of the plane by subtracting the number of unbounded parts (6) from the total number of parts (5). Thus at most
\[1-U+A \tag{7}\]
\Sp{parts of the plane are completely bounded} by the combination of lines just described. This expression (7) can also be found directly in the same way as (5), or as (2) in \Go{en-I3-s2}{No. 2}.

\Head{\SecKey{I3-s4}4.}
Suppose that in the combination of lines (\Go{en-I3-s3}{No. 3}) the \(a\) lines of the first group are nonparallel instead of parallel. They divide the plane into
\[1+\frac{a(a+1)}{1\cdot 2} \quad \text{(Eq. 1),}\]
instead of \(1+a\) parts, that is, into
\[\frac{a(a-1)}{1\cdot 2}\]
more parts than if they were parallel. This change, however, has no effect on the other groups. It follows:

``\Sp{That \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) parallel straight lines in different directions, together with \(a\) nonparallel lines, divide the plane into at most}
\[1+U+A+\frac{a(a-1)}{1\cdot 2} \tag{8}\]
\Sp{parts, of which}
\[2U \tag{9}\]
\NFolio{S1}{83}\Sp{are unbounded, and hence}
\[1-U+A+\frac{a(a-1)}{1\cdot 2} \tag{10}\]
\Sp{are completely bounded}, where \(U\) and \(A\), just as in (\Go{en-I3-s3}{No. 3}), denote the unions and ambs of the quantities \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\).''

\Head{\SecKey{I3-s5}5.}
One circle divides the plane into 2 parts. A second circle intersecting the first increases the number of parts of the plane by 2; a third circle intersecting the first two at 4 points increases it by 4, and so on. That is, each succeeding circle increases the number of parts of the plane by as many as the number of points at which it can intersect the existing circles, hence by twice the number of preceding circles. It follows:

``\Sp{That \(\mathfrak{n}\) arbitrary circles can divide the plane into at most}
\[2+2+4+6+8+\cdots+2(\mathfrak{n}-1) = 2+\mathfrak{n}(\mathfrak{n}-1) \tag{11}\]
\Sp{parts, of which}
\[1+\mathfrak{n}(\mathfrak{n}-1) \tag{12}\]
\Sp{are completely bounded, and only \emph{one} part is unbounded.}''

\Head{\SecKey{I3-s6}6.}
Any number \(\mathfrak{a}\) of parallel circles divides the plane into \(1+\mathfrak{a}\) parts. A second group of \(\mathfrak{b}\) parallel circles that intersect the first increases the number of parts of the plane by \(1-\mathfrak{a}+2\mathfrak{ab}\) (the first of these circles increases it by \(1+\mathfrak{a}\), and each succeeding one by \(2\mathfrak{a}\)). A third group of \(\mathfrak{c}\) parallel circles that intersect the earlier ones increases that number by \(2\mathfrak{c}(\mathfrak{a}+\mathfrak{b})\), a fourth group of \(\mathfrak{d}\) parallel circles by \(2\mathfrak{d}(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})\), and so on. That is, each circle of a new group increases the number of parts of the plane by exactly as many parts as the circles already present divide it into. (The only exception is the first circle of the second group.)

``\Sp{Accordingly, \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) parallel circles, each group having its own center, divide the plane into at most}
\[\left\{\begin{aligned} &1+\mathfrak{a} \\ &+1-\mathfrak{a}+2\mathfrak{ab} \\ &+2\mathfrak{c}(\mathfrak{a}+\mathfrak{b}) \\ &+2\mathfrak{d}(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}) \\ &+\cdots \\ &+2\mathfrak{z}(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\mathfrak{d}+\cdots+\mathfrak{y}) \\ =&2+2\mathfrak{A} \end{aligned}\right. \tag{13}\]
\NFolio{S1}{84}\Sp{parts, of which}
\[1+2\mathfrak{A} \tag{14}\]
\Sp{are completely bounded, and only one is unbounded; here \(\mathfrak{A}\) denotes the sum of the ambs, that is, the sum of all the products formed by multiplying the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) together two at a time.}''

\Head{\SecKey{I3-s7}7.}
If the \(\mathfrak{a}\) circles of the first group are not parallel, the number of parts of the plane is increased by at most the number of intersections of these \(\mathfrak{a}\) circles, that is, by \(\mathfrak{a}(\mathfrak{a}-1)\), \Sp{and consequently \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) parallel circles and \(\mathfrak{a}\) arbitrary circles divide the plane into at most}
\[2+2\mathfrak{A}+\mathfrak{a}(\mathfrak{a}-1) \tag{15}\]
\Sp{parts, of which}
\[1+2\mathfrak{A}+\mathfrak{a}(\mathfrak{a}-1) \tag{16}\]
\Sp{are completely bounded.}

\Head{\SecKey{I3-s8}8.}
By \Go{en-I3-s3}{No. 3}, (5), groups of \(a\), \(b\), \(c\), \(\ldots\) \(y\), \(z\) parallel straight lines divide the plane into \(1+U+A\) regions. If all these lines are now cut by \(\mathfrak{a}\) parallel circles, the number of regions of the plane increases by
\[2\mathfrak{a}(a+b+c+\cdots+z) = 2\mathfrak{a}U;\]
a second group of \(\mathfrak{b}\) parallel circles increases this number by \(2\mathfrak{b}(U+\mathfrak{a})\), a third group of \(\mathfrak{c}\) parallel circles by \(2\mathfrak{c}(U+\mathfrak{a}+\mathfrak{b})\), and so on. For each circle of a new group increases the number of regions of the plane by just the number of points at which it intersects the circles and straight lines already present. It follows:

``\Sp{That groups of \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) parallel straight lines and groups of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) parallel circles divide the plane into at most}
\[\left\{\begin{aligned} &1+U+A+2\mathfrak{a}U \\ &+2\mathfrak{b}(U+\mathfrak{a}) \\ &+2\mathfrak{c}(U+\mathfrak{a}+\mathfrak{b}) \\ &+2\mathfrak{d}(U+\mathfrak{a}+\mathfrak{b}+\mathfrak{c}) \\ &+\cdots \\ &+2\mathfrak{z}(U+\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots+\mathfrak{y}) \\ =&1+U+A+2U\mathfrak{U}+2\mathfrak{A} \end{aligned}\right. \tag{17}\]
\Sp{regions, of which, by} \Go{en-I3-s3}{No. 3}, (6),
\[2U \tag{18}\]
\NFolio{S1}{85}\Sp{are unbounded and consequently}
\[1-U+A+2U\mathfrak{U}+2\mathfrak{A} \tag{19}\]
\Sp{are completely bounded. Here \(U\) and \(A\) are the unions and ambs of the numbers \(a\), \(b\), \(c\), \(\ldots\) \(z\), and \(\mathfrak{U}\) and \(\mathfrak{A}\) are the unions and ambs of the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\).}''

\Head{\SecKey{I3-s9}9.}
If, in the arrangement of straight lines and circles described above (\Go{en-I3-s8}{No. 8}), neither the \(a\) straight lines nor the \(\mathfrak{a}\) circles are parallel within their own group, the number of regions of the plane increases by just the number of points at which the \(a\) lines intersect one another and the \(\mathfrak{a}\) circles intersect one another. The increase is therefore at most \(\frac{a(a-1)}{1\cdot 2}+\mathfrak{a}(\mathfrak{a}-1)\), and so it follows:

``\Sp{That groups of \(b\), \(c\), \(d\), \(\ldots\) \(z\) parallel straight lines and \(a\) arbitrary straight lines, and groups of \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{y}\), \(\mathfrak{z}\) parallel circles and \(\mathfrak{a}\) arbitrary circles, can together divide the plane into at most}
\[1+U+A+2U\mathfrak{U}+2\mathfrak{A}+\frac{a(a-1)}{1\cdot 2}+\mathfrak{a}(\mathfrak{a}-1) \tag{20}\]
\Sp{regions, of which}
\[2U \tag{21}\]
\Sp{are incompletely bounded, whereas}
\[1-U+A+2U\mathfrak{U}+2\mathfrak{A}+\frac{a(a-1)}{1\cdot 2}+\mathfrak{a}(\mathfrak{a}-1) \tag{22}\]
\Sp{are completely bounded.}''

\Head{\SecKey{I3-s10}10.}
If, in this arrangement of straight lines and circles, we set both
\[b = c = d = \cdots = z = 0\]
and
\[\mathfrak{b} = \mathfrak{c} = \mathfrak{d} = \cdots = \mathfrak{z} = 0,\]
we find:

``\Sp{That \(a\) arbitrary straight lines and \(\mathfrak{a}\) arbitrary circles divide the plane into at most}
\[1+a+2a\mathfrak{a}+\frac{a(a-1)}{1\cdot 2}+\mathfrak{a}(\mathfrak{a}-1) \tag{23}\]
\Sp{regions, of which}
\[2a \tag{24}\]
\NFolio{S1}{86}\Sp{are only incompletely bounded, whereas}
\[1-a+2a\mathfrak{a}+\frac{a(a-1)}{1\cdot 2}+\mathfrak{a}(\mathfrak{a}-1) \tag{25}\]
\Sp{are completely bounded.}''

\Head{\SecKey{I3-s11}11.}
It is easy to see that expressions (11), (13), and (15) apply just as well to the surface of a sphere as to the plane, namely:

``\Sp{That \(\mathfrak{n}\) arbitrary circles lying on the surface of a sphere can divide it into at most}
\[2+\mathfrak{n}(\mathfrak{n}-1) \tag{26}\]
\Sp{regions;}'' and further:

``\Sp{That the surface of a sphere can be divided by groups of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{z}\) parallel circles into at most}
\[2+2\mathfrak{A} \tag{27}\]
\Sp{regions, and by groups of \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) \(\mathfrak{z}\) parallel circles and \(\mathfrak{a}\) arbitrary circles into at most}
\[2+2\mathfrak{A}+\mathfrak{a}(\mathfrak{a}-1) \tag{28}\]
\Sp{regions.}''

\Head{\SecKey{I3-s12}\HeadMark{I3-h526}{§ II. Some Laws on the Division of Space by Planes and Spherical Surfaces. 12}§ II.\NL Some Laws on the Division of Space by Planes and Spherical Surfaces.\NL 12.}
A group of \(a\) parallel planes divides space into \(1+a\) regions. A second group of \(b\) parallel planes that intersect the first increases the number of regions of space by \(b(1+a)\), and a third group of \(c\) parallel planes that intersect the first two groups increases it by at most \(c(1+a+b+ab)\). For each of the \(c\) planes increases the number of regions of space by just the number of regions into which the planes already present divide it. Now each of the \(c\) planes is divided by the \(a\) and \(b\) planes, by \Go{en-I3-s3}{No. 3}, (5), into \(1+a+b+ab\) regions, and so it increases the number of regions of space by just that much. For the same reasons, a fourth group of \(d\) parallel planes that intersect the planes already present in the requisite way increases the number of regions of space by \(d(1+a+b+c+ab+ac+bc)\), and so on. It follows:

``\Sp{That groups of \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\) parallel planes, each group having a direction of its own, can divide space} \NFolio{S1}{87}\Sp{into at most}
\[\left\{\begin{aligned} &1+a \\ &+b(1+a) \\ &+c(1+a+b+ab) \\ &+d(1+a+b+c+ab+ac+bc) \\ &+\cdots \\ &+z(1+a+b+\cdots+y+ab+ac+\cdots+ay+bc+\cdots+xy) \\ =&1+U+A+T \end{aligned}\right. \tag{29}\]
\Sp{regions,}'' where \(U\), \(A\), and \(T\) stand for the unions, ambs, and terns of the numbers \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(y\), \(z\), that is, the sum of the numbers, the sum of all their products two at a time, and the sum of all their products three at a time, without repetition.

To find how many of these regions are only incompletely bounded and how many are completely bounded, imagine a spherical surface enclosing all the completely bounded regions of space. The planes already present divide this surface into just as many regions as there are unbounded regions of space. But by (27) the planes divide the spherical surface into \(2+2A\) regions (where \(A\) stands for the ambs of the numbers \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(z\)), \Sp{so the number of incompletely bounded regions of space is also equal to}
\[2+2A, \tag{30}\]
\Sp{and consequently the number of completely bounded regions, or solids,} (subtracting (30) from (29)) is equal to
\[-1+U-A+T. \tag{31}\]

The two expressions (30) and (31) can also be found in much the same way as formula (29).

\Head{\SecKey{I3-s13}13.}
Suppose that each of the groups just mentioned (\Go{en-I3-s12}{No. 12}) consists of only \Sp{one} plane and that there are \(n\) groups; that is, suppose that
\[a = b = c = \cdots = z = 1\]
and at the same time
\[a+b+c+\cdots+z = n.\]
Then clearly
\[U = n, \quad A = \frac{n(n-1)}{1\cdot 2} \text{ and } T = \frac{n(n-1)(n-2)}{1\cdot 2\cdot 3}.\]
Thus (29) gives:

``\Sp{That \(n\) arbitrary planes can divide space into at most}
\[1+n+\frac{n(n-1)}{1\cdot 2}+\frac{n(n-1)(n-2)}{1\cdot 2\cdot 3} \tag{32}\]
\NFolio{S1}{88}\Sp{regions, of which,} by (30),
\[2+n(n-1) \tag{33}\]
\Sp{are incompletely bounded and,} by (31),
\[-1+n-\frac{n(n-1)}{1\cdot 2}+\frac{n(n-1)(n-2)}{1\cdot 2\cdot 3} = \frac{(n-1)(n-2)(n-3)}{1\cdot 2\cdot 3} \tag{34}\]
\Sp{are completely bounded.}''

As we see, the last formula (34) shows, quite rightly, that no fewer than 4 planes bound a solid, and that these can bound \Sp{only one} solid. It also tells us that 5 planes can bound 4 solids at once, 6 planes 10 at once, 7 planes 20, and, for example, 100 planes 156849 at once, \Sp{and this always happens if no three of the planes are parallel to one and the same line, and no four pass through one and the same point.}

\Head{\SecKey{I3-s14}14.}
Suppose that only some groups contain a single plane, for example that
\[q = r = s = \cdots = z = 1 \text{ and } q+r+s+\cdots+z = m,\]
and denote the unions, ambs, and terns of the numbers \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(p\), which give the numbers of planes in the remaining groups, by \(U_1\), \(A_1\), and \(T_1\). Then
\[\begin{gathered} U = U_1+m; \quad A = A_1+mU_1+\frac{m(m-1)}{1\cdot 2}; \\ T = T_1+mA_1+\frac{m(m-1)}{1\cdot 2}U_1+\frac{m(m-1)(m-2)}{1\cdot 2\cdot 3}, \end{gathered}\]
from which it follows:

``\Sp{That groups of \(a\), \(b\), \(c\), \(\ldots\) parallel planes, each group having a direction of its own, and \(m\) arbitrary planes divide space into at most}
\[\left\{\begin{aligned} &1+U_1+A_1+T_1+\frac{m(m+1)}{1\cdot 2}U_1+mA_1 \\ &+m+\frac{m(m-1)}{1\cdot 2}+\frac{m(m-1)(m-2)}{1\cdot 2\cdot 3} \end{aligned}\right. \tag{35}\]
\Sp{regions, of which}
\[2+2A_1+2mU_1+m(m-1) \tag{36}\]
\NFolio{S1}{89}\Sp{are only partly bounded, whereas}
\[\left\{\begin{aligned} &-1+U_1-A_1+T_1+\frac{m(m-3)}{1\cdot 2}U_1+mA_1 \\ &+m-\frac{m(m-1)}{1\cdot 2}+\frac{m(m-1)(m-2)}{1\cdot 2\cdot 3} \end{aligned}\right. \tag{37}\]
\Sp{are completely bounded.}''

\Head{\SecKey{I3-s15}15.}
If the various groups of \(a\), \(b\), \(c\), \(\ldots\) \(z\) parallel planes (\Go{en-I3-s12}{No. 12}) are cut by \(\mathfrak{a}\) parallel spherical surfaces (concentric spherical surfaces), the number of regions of space increases by \(\mathfrak{a}(2+2A)\). For each spherical surface increases the number by just the number of regions into which the planes already present divide it, hence by \(2+2A\) (\Go{en-I3-s12}{No. 12}). A second group of \(\mathfrak{b}\) parallel spherical surfaces that intersect both the planes already present and the \(\mathfrak{a}\) spherical surfaces increases the number of regions of space by \(\mathfrak{b}(2+2A+2\mathfrak{a}U)\). For by (27) the planes and spherical surfaces already present divide each of the \(\mathfrak{b}\) spherical surfaces into \(2+2A+2\mathfrak{a}U\) regions, and it therefore increases the number of regions of space by just that much. For the same reasons, a third group of \(\mathfrak{c}\) parallel spherical surfaces that intersect all the planes and spherical surfaces already present increases the number of regions of space by at most \(\mathfrak{c}[2+2A+2(\mathfrak{a}+\mathfrak{b})U+2\mathfrak{ab}]\), and likewise a fourth group of \(\mathfrak{d}\) parallel spherical surfaces increases it by
\[\mathfrak{d}[2+2A+2(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})U+2\mathfrak{ab}+2\mathfrak{ac}+2\mathfrak{bc}], \text{ u. s. w.}\]
From this it follows (\Go{en-I3-s12}{No. 12}):

``\Sp{That groups of \(a\), \(b\), \(c\), \(\ldots\) \(z\) parallel planes, combined with groups of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{z}\) parallel spherical surfaces, divide space into at most}
\[\left\{\begin{aligned} &1+U+A+T \\ &+\mathfrak{a}(2+2A) \\ &+\mathfrak{b}(2+2A+2\mathfrak{a}U) \\ &+\mathfrak{c}[2+2A+2(\mathfrak{a}+\mathfrak{b})U+2\mathfrak{ab}] \\ &+\mathfrak{d}[2+2A+2(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})U+2\mathfrak{ab}+2\mathfrak{ac}+2\mathfrak{bc}] \\ &+\cdots \\ &+\mathfrak{z}[2+2A+2(\mathfrak{a}+\mathfrak{b}+\cdots+\mathfrak{y})U+2\mathfrak{ab}+2\mathfrak{ac}+\cdots+2\mathfrak{xy}] \\ =&1+U+A+T+2\mathfrak{U}A+2\mathfrak{A}U+2\mathfrak{U}+2\mathfrak{T} \end{aligned}\right. \tag{38}\]
\Sp{regions, of which} (\Go{en-I3-s12}{No. 12})
\[2+2A \tag{39}\]
\NFolio{S1}{90}\Sp{are only partly bounded, whereas the remaining}
\[-1+U-A+T+2\mathfrak{U}A+2\mathfrak{A}U+2\mathfrak{U}+2\mathfrak{T} \tag{40}\]
\Sp{are completely bounded.}'' Here \(U\), \(A\), \(T\) stand for the unions, ambs, and terns of the numbers \(a\), \(b\), \(c\), \(\ldots\) \(z\), and \(\mathfrak{U}\), \(\mathfrak{A}\), \(\mathfrak{T}\) for the unions, ambs, and terns of the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{z}\).

\Head{\SecKey{I3-s16}16.}
From the general expressions (\Go{en-I3-s15}{No. 15}) we can derive the following special ones:

If we set
\[a = b = c = \cdots = z = 1 \text{ and } a+b+c+\cdots+z = n,\]
and likewise
\[\mathfrak{a} = \mathfrak{b} = \mathfrak{c} = \cdots = \mathfrak{z} = 1 \text{ and } \mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots+\mathfrak{z} = \mathfrak{n},\]
then
\[\begin{gathered} U = n; \quad A = \frac{n(n-1)}{1\cdot 2}; \quad T = \frac{n(n-1)(n-2)}{1\cdot 2\cdot 3}, \\ \mathfrak{U} = \mathfrak{n}; \quad \mathfrak{A} = \frac{\mathfrak{n}(\mathfrak{n}-1)}{1\cdot 2}; \quad \mathfrak{T} = \frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1\cdot 2\cdot 3}, \end{gathered}\]
and from (38) it follows:

``\Sp{That \(n\) arbitrary planes, combined with \(\mathfrak{n}\) arbitrary spherical surfaces, divide space into at most}
\[\left\{\begin{aligned} &1+n+\frac{n(n-1)}{1\cdot 2}+\frac{n(n-1)(n-2)}{1\cdot 2\cdot 3} \\ &+\mathfrak{n}n(n-1)+n\mathfrak{n}(\mathfrak{n}-1)+2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1\cdot 2\cdot 3} \end{aligned}\right. \tag{41}\]
\Sp{regions, of which}
\[2+n(n-1) \tag{42}\]
\Sp{are only partly bounded, and}
\[\left\{\begin{aligned} &-1+n-\frac{n(n-1)}{1\cdot 2}+\frac{n(n-1)(n-2)}{1\cdot 2\cdot 3} \\ &+\mathfrak{n}n(n-1)+n\mathfrak{n}(\mathfrak{n}-1)+2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1\cdot 2\cdot 3} \end{aligned}\right. \tag{43}\]
\Sp{are completely bounded.}''

\Head{\SecKey{I3-s17}17.}
If only some of the groups of planes and spherical surfaces are reduced to a single plane or spherical surface, for example so that
\[q = r = s = \cdots = z = 1 \text{ and } q+r+s+\cdots+z = m,\]
\NFolio{S1}{91}and likewise
\[\mathfrak{q} = \mathfrak{r} = \mathfrak{s} = \cdots = \mathfrak{z} = 1 \text{ and } \mathfrak{q}+\mathfrak{r}+\mathfrak{s}+\cdots+\mathfrak{z} = \mathfrak{m},\]
then, denoting the unions, ambs, and terns of the (remaining) numbers \(a\), \(b\), \(c\), \(\ldots\) \(p\) by \(U_1\), \(A_1\), and \(T_1\), and those of the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) by \(\mathfrak{U}_1\), \(\mathfrak{A}_1\), and \(\mathfrak{T}_1\), we have
\[\begin{aligned} &U = U_1+m; \quad A = A_1+mU_1+\frac{m(m-1)}{1\cdot 2}; \\ &T = T_1+mA_1+\frac{m(m-1)}{1\cdot 2}U_1+\frac{m(m-1)(m-2)}{1\cdot 2\cdot 3}; \\ &\mathfrak{U} = \mathfrak{U}_1+\mathfrak{m}; \quad \mathfrak{A} = \mathfrak{A}_1+\mathfrak{m}\mathfrak{U}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1\cdot 2}; \\ &\mathfrak{T} = \mathfrak{T}_1+\mathfrak{m}\mathfrak{A}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1\cdot 2}\mathfrak{U}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1\cdot 2\cdot 3}. \end{aligned}\]
Substituting these values in the formulas of \Go{en-I3-s15}{No. 15}, we find:

``\Sp{That groups of \(a\), \(b\), \(c\), \(\ldots\) \(p\) parallel planes and \(m\) arbitrary planes, combined with groups of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) parallel spherical surfaces and \(\mathfrak{m}\) arbitrary spherical surfaces, can divide space into at most}
\[\left\{\begin{aligned} &1+U_1+A_1+T_1+2\mathfrak{U}_1A_1+2\mathfrak{A}_1U_1+2\mathfrak{U}_1+2\mathfrak{T}_1 \\ &+\left(\frac{m(m+1)}{1\cdot 2}+\mathfrak{m}(\mathfrak{m}-1)+2m\mathfrak{m}\right)U_1+(m+2\mathfrak{m})A_1 \\ &+2(m+\mathfrak{m})\mathfrak{U}_1U_1+(m+\mathfrak{m})(m+\mathfrak{m}-1)\mathfrak{U}_1+2(m+\mathfrak{m})\mathfrak{A}_1 \\ &+m+\frac{m(m-1)}{1\cdot 2}+\frac{m(m-1)(m-2)}{1\cdot 2\cdot 3} \\ &+2\mathfrak{m}+m\mathfrak{m}(m+\mathfrak{m}-2)+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1\cdot 2\cdot 3} \end{aligned}\right. \tag{44}\]
\Sp{regions, of which}
\[2+2A_1+2mU_1+m(m-1) \tag{45}\]
\Sp{are only partly bounded, and}
\[\left\{\begin{aligned} &-1+U_1-A_1+T_1+2\mathfrak{U}_1A_1+2\mathfrak{A}_1U_1+2\mathfrak{U}_1+2\mathfrak{T}_1 \\ &+\left(\frac{m(m-3)}{1\cdot 2}+\mathfrak{m}(\mathfrak{m}-1)+2m\mathfrak{m}\right)U_1+(m+2\mathfrak{m})A_1 \\ &+2(m+\mathfrak{m})\mathfrak{U}_1U_1+(m+\mathfrak{m})(m+\mathfrak{m}-1)\mathfrak{U}_1+2(m+\mathfrak{m})\mathfrak{A}_1 \\ &+m-\frac{m(m-1)}{1\cdot 2}+\frac{m(m-1)(m-2)}{1\cdot 2\cdot 3} \\ &+m\mathfrak{m}(m+\mathfrak{m}-2)+2\mathfrak{m}+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1\cdot 2\cdot 3} \end{aligned}\right. \tag{46}\]
\Sp{are completely bounded.}''

\NFolio{S1}{92}Or if we denote the unions, ambs, and terns of the numbers \(a\), \(b\), \(c\), \(\ldots\) \(p\) and the number \(m\) by \(U_2\), \(A_2\), \(T_2\), and likewise those of the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) and the number \(\mathfrak{m}\) by \(\mathfrak{U}_2\), \(\mathfrak{A}_2\), \(\mathfrak{T}_2\), then
\[\begin{gathered} U = U_2; \quad A = A_2+\frac{m(m-1)}{1\cdot 2}; \quad T = T_2+\frac{m(m-1)}{1\cdot 2}U_2-2\frac{(m-1)m(m+1)}{1\cdot 2\cdot 3}; \\ \mathfrak{U} = \mathfrak{U}_2; \quad \mathfrak{A} = \mathfrak{A}_2+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1\cdot 2}; \quad \mathfrak{T} = \mathfrak{T}_2+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1\cdot 2}\mathfrak{U}_2-2\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1\cdot 2\cdot 3}, \end{gathered}\]
so that expressions (44), (45), and (46) become the following:
\[\left\{\begin{aligned} &1+U_2+A_2+T_2+2\mathfrak{U}_2A_2+2\mathfrak{A}_2U_2+2\mathfrak{U}_2+2\mathfrak{T}_2 \\ &+\left(\frac{m(m-1)}{1\cdot 2}+\mathfrak{m}(\mathfrak{m}-1)\right)U_2+(m(m-1)+\mathfrak{m}(\mathfrak{m}-1))\mathfrak{U}_2 \\ &+\frac{m(m-1)}{1\cdot 2}-2\frac{(m-1)m(m+1)}{1\cdot 2\cdot 3}-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1\cdot 2\cdot 3}; \end{aligned}\right. \tag{47}\]
\[2+2A_2+m(m-1); \tag{48}\]
\[\left\{\begin{aligned} &-1+U_2-A_2+T_2+2\mathfrak{U}_2A_2+2\mathfrak{A}_2U_2+2\mathfrak{U}_2+2\mathfrak{T}_2 \\ &+\left(\frac{m(m-1)}{1\cdot 2}+\mathfrak{m}(\mathfrak{m}-1)\right)U_2+(m(m-1)+\mathfrak{m}(\mathfrak{m}-1))\mathfrak{U}_2 \\ &-\frac{m(m-1)}{1\cdot 2}-2\frac{(m-1)m(m+1)}{1\cdot 2\cdot 3}-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1\cdot 2\cdot 3}. \end{aligned}\right. \tag{49}\]

\Head{\SecKey{I3-s18}18.}
If, in the arrangement of planes and spherical surfaces (\Go{en-I3-s15}{No. 15}), we remove the planes one by one until only a single plane is left, formula (38) reduces to
\[1+1+2\mathfrak{A}+2\mathfrak{U}+2\mathfrak{T}.\]

Now the spherical surfaces already present divide the plane we have kept into \(2+2\mathfrak{A}\) regions (13), so removing it in turn reduces the number of regions of space by \(2+2\mathfrak{A}\). It follows:

``\Sp{That groups of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{z}\) parallel spherical surfaces, each group having a center of its own, divide space into at most}
\[2\mathfrak{U}+2\mathfrak{T} \tag{50}\]
\Sp{regions, of which, as one sees at a glance, only \emph{one} is infinite, so that}
\[-1+2\mathfrak{U}+2\mathfrak{T} \tag{51}\]
\Sp{regions are completely bounded.}''

\NFolio{S1}{93}\Head{\SecKey{I3-s19}19.}
If we set
\[\mathfrak{a} = \mathfrak{b} = \mathfrak{c} = \cdots = \mathfrak{z} = 1\]
and at the same time
\[\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots+\mathfrak{z} = \mathfrak{n},\]
then
\[\mathfrak{U} = \mathfrak{n} \text{ and } \mathfrak{T} = \frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1\cdot 2\cdot 3},\]
and it follows (\Go{en-I3-s18}{No. 18}):

``\Sp{That \(\mathfrak{n}\) arbitrary spherical surfaces can divide space into at most}
\[2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1\cdot 2\cdot 3} \tag{52}\]
\Sp{regions, of which}
\[-1+2\mathfrak{n}+2\frac{\mathfrak{n}(\mathfrak{n}-1)(\mathfrak{n}-2)}{1\cdot 2\cdot 3} \tag{53}\]
\Sp{are completely bounded.}''

\Head{\SecKey{I3-s20}20.}
If only some groups are reduced to a single spherical surface, for example so that
\[\mathfrak{q} = \mathfrak{r} = \mathfrak{s} = \cdots = \mathfrak{z} = 1\]
and at the same time
\[\mathfrak{q}+\mathfrak{r}+\mathfrak{s}+\cdots+\mathfrak{z} = \mathfrak{m},\]
then, denoting the unions, ambs, and terns of the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) by \(\mathfrak{U}_1\), \(\mathfrak{A}_1\), and \(\mathfrak{T}_1\), we have
\[\mathfrak{U} = \mathfrak{U}_1+\mathfrak{m}; \quad \mathfrak{T} = \mathfrak{T}_1+\mathfrak{m}\mathfrak{A}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1\cdot 2}\mathfrak{U}_1+\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1\cdot 2\cdot 3},\]
from which it follows (\Go{en-I3-s18}{No. 18}):

``\Sp{That groups of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) parallel spherical surfaces, combined with \(\mathfrak{m}\) arbitrary spherical surfaces, can divide space into at most}
\[2\mathfrak{U}_1+2\mathfrak{T}_1+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_1+2\mathfrak{m}\mathfrak{A}_1+2\mathfrak{m}+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1\cdot 2\cdot 3} \tag{54}\]
\Sp{regions, of which}
\[-1+2\mathfrak{U}_1+2\mathfrak{T}_1+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_1+2\mathfrak{m}\mathfrak{A}_1+2\mathfrak{m}+2\frac{\mathfrak{m}(\mathfrak{m}-1)(\mathfrak{m}-2)}{1\cdot 2\cdot 3} \tag{55}\]
\Sp{are completely bounded.}''

\NFolio{S1}{94}Or if we denote the unions and terns of the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) \(\mathfrak{p}\) and \(\mathfrak{m}\) by \(\mathfrak{U}_2\) and \(\mathfrak{T}_2\), then
\[\mathfrak{U} = \mathfrak{U}_2 \text{ and } \mathfrak{T} = \mathfrak{T}_2+\frac{\mathfrak{m}(\mathfrak{m}-1)}{1\cdot 2}\mathfrak{U}_2-2\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1\cdot 2\cdot 3},\]
which gives us the following two formulas in place of (54) and (55):
\[2\mathfrak{U}_2+2\mathfrak{T}_2+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_2-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1\cdot 2\cdot 3}, \tag{56}\]
\[-1+2\mathfrak{U}_2+2\mathfrak{T}_2+\mathfrak{m}(\mathfrak{m}-1)\mathfrak{U}_2-4\frac{(\mathfrak{m}-1)\mathfrak{m}(\mathfrak{m}+1)}{1\cdot 2\cdot 3}. \tag{57}\]

\selectlanguage{english}\frenchspacing
\UnitStart{I4}{No. 4}{4. A Theorem of Euler on Solids (1826)}
\Source{\emph{J.~reine angew. Math.} 1 (1826), pp.~364--367}
\PaperTitle{\NFolio{S1}{97}An Easy Proof of a Theorem of Euler in Solid Geometry, with an Addition to Proposition X on Page 12.}
As is well known, \Name{Euler} was the first to state and prove the following theorem, important and fruitful in the theory of polyhedra:

``\Sp{That in every solid bounded by plane faces, the number of vertices \(E\) and the number of faces \(F\) together are always greater by 2 than the number of edges \(K\), so that}
\[E+F = K+2.\]
''

Later, with the help of the theorem on the area of spherical polygons, \Name{Legendre} gave a simpler proof of \Name{Euler}'s theorem, which, for example, \Name{M. Hirsch} also included in his Sammlung geometrischer Aufgaben. Ingenious as this proof is, it did not satisfy the author of this paper for the work on geometry he is writing, because for his purposes he could not include it among the first considerations on solids bounded by plane faces. He suspected that so simple a law must admit of a simpler proof, and his suspicion was borne out: not only did he find a satisfactory proof himself, but he later learned\Fn{\Name{Crelle's} Journal, vol. I, p. 228.} that \Name{Cauchy} (in the \emph{XVI. Cahier} of the journal of the \emph{École Polytechnique}) had already given two very simple and elementary proofs of the same theorem, and that Professor \Name{Rothe}, in \Name{Kastner}'s Archiv der gesammten Naturlehre, vol. IV, had likewise published a proof of the very same theorem which he takes to be new. It is not really new, however, but rests in the main on the same grounds as \Name{Cauchy}'s, only it lacks its brevity \NFolio{S1}{98}and simplicity. Finally the author found that \Name{Gergonne}, in an extract from a paper by \emph{L'Huilier}, had given a proof of his own, which agrees in essentials with the author's proof that follows. This proof is given here because its simplicity makes it deserve to be generally known.

Let any solid bounded by plane faces be given in space. From any point outside it and not in the plane of any of its faces, project the surface of the solid onto any plane. This gives a net in that plane, such as the one in \Go{en-fig-I4.1}{Fig. 1}, with as many polygons of the same kinds, as many straight lines, and as many points (\(A\), \(B\), \(C\), \(\ldots\) \(a\), \(b\), \(c\), \(\ldots\) \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\)) as the solid has faces, edges, and vertices, respectively.

\Figs{\OneFig{I4.1}{1}}
If we now denote the faces, edges, and vertices of the solid, as above, by \(F\), \(K\), and \(E\), respectively, we can express the sum of the angles \(\Sigma\) of all the polygons in the net in two ways:

\Sp{First.} Each line of the figure is a side of two polygons, and the sum of the angles of each polygon is \(2\mathrm{R}\) (2 right angles) times the number of its sides, minus \(4\mathrm{R}\). So the angle sum of all the polygons together is \(4\mathrm{R}\) times the number of lines in the figure, minus \(4\mathrm{R}\) times the number of polygons. It follows that
\[\Sigma = K\cdot 4\mathrm{R}-F\cdot 4\mathrm{R}. \tag{1}\]

\Sp{Second.} The angles at the boundary points \(A\), \(B\), \(C\), \(D\), \(\ldots\), which together make up twice the angles of the boundary polygon \(ABCD\ldots\), amount to \(4\mathrm{R}\) times the number of boundary points, minus \(8\mathrm{R}\). Moreover, the angle sum around each point \(a\), \(b\), \(c\), \(d\), \(\ldots\) \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) in the interior of the figure is exactly \(4\mathrm{R}\). So all the angles to be added together amount to \(4\mathrm{R}\) times the number of points \(A\), \(B\), \(C\), \(\ldots\) \(a\), \(b\), \(c\), \(\ldots\) \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), minus \(8\mathrm{R}\), and thus
\[\Sigma = E\cdot 4\mathrm{R}-8\mathrm{R}. \tag{2}\]

From (1) and (2) it follows that
\[K\cdot 4\mathrm{R}-F\cdot 4\mathrm{R} = E\cdot 4\mathrm{R}-8\mathrm{R},\]
or
\[K-F = E-2,\]
or
\[K+2 = E+F,\]
which is \Name{Euler}'s theorem.

\NFolio{S1}{99}Since each polygon of the net comes from a face of the solid that is a polygon of the same kind, the angle sum of all the polygons of the net equals the angle sum of all the faces of the solid. So from (2) it also follows:

``\Sp{That the angle sum of all the faces of a solid taken together is \(4\mathrm{R}\) times the number of its vertices, minus \(8\mathrm{R}\).}''

This theorem, as we see, is remarkably analogous to the one on the angle sum of a polygon in the plane.

A great many remarkable consequences of the theorem above, along with other theorems about polyhedra, can be found in two papers of \Name{Euler} in the \emph{Novi Commentarii acad. scient. Petrop. Tom. IV. p.} 109 and 140; in \Name{Legendre}'s Elemente der Geometrie (pp. 380 and 409 of \Name{Crelle}'s translation); in the second part of \Name{M. Hirsch}'s Sammlung geometrischer Aufgaben (pp. 89--100); and in \Name{Gergonne}'s \emph{Annales de Mathématiques}, \emph{Tom. III. p.} 169, \emph{Tom. IX. p.} 321, and \emph{Tom. XV. p.} 157.~---

\ShortRule
I close this paper with the further remark that the following proposition is easily derived from Proposition X on page 12:

``If an ellipse is given in size and position in a plane, and the glass plate stands perpendicular to the plane but can otherwise vary its position at will, the locus of the eye from which the ellipse appears as a circle on the glass plate is a surface of the fourth degree. If \(a\), \(b\) are the semi-axes of the ellipse, and we take as coordinate planes the given plane and the two planes perpendicular to it that pass through the axes of the ellipse, the equation of this interesting surface is
\[a^2b^2z^2(a^2y^2+b^2x^2)-(a^4y^2+b^4x^2)(a^2y^2+b^2x^2) = -a^2b^2(a^4y^2+b^4x^2).\text{“}. \tag{A}\]
''

If \(a\) is set equal to \(b\), that is, if instead of an ellipse we are given a circle whose radius is equal to \(a\), the surface reduces to the second degree, namely to
\[z^2-y^2-x^2 = -a^2, \tag{B}\]
that is, \Sp{to the surface of the second degree described by an equilateral hyperbola revolving about its second axis.}

Conversely, then, the following theorem follows:

``If an equilateral hyperbola revolves about its second axis, it describes a simple hyperbolic surface of the second degree, and the vertices of the first axis describe a \NFolio{S1}{100}circle lying on that surface. Now any cone whose vertex lies on the surface and which passes through the circle has the property that the planes of the circular sections antiparallel to this circle are parallel to the said axis of revolution, so that the planes of any two antiparallel circular sections of this cone are perpendicular to each other.''

If a hyperbola, likewise with semi-axes \(a\), \(b\), is given above in place of the ellipse, we get the following surface in place of (A):
\[a^2b^2z^2(b^2x^2-a^2y^2)+(b^4x^2+a^4y^2)(b^2x^2-a^2y^2) = a^2b^2(b^4x^2+a^4y^2). \tag{C}\]

Each of the two surfaces (A) and (C) has the property that it is generated by the motion of a variable curve of the second degree: every plane through the \(z\)-axis cuts the surface in such a curve.

\selectlanguage{english}\frenchspacing
\UnitStart{I5}{No. 5}{5. Spherical Figures (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~45--63}
\PaperTitle{\NFolio{S1}{103}Transformation and Division of Spherical Figures by Construction.}
\Head{\SecKey{I5-s1}1.}
In Elemente der Geometrie (Note X), \Name{Legendre} proves the remarkable theorem:

``that the vertices of all spherical triangles on the same base and of equal area lie on a certain small circle,''

\noindent a theorem first discovered by \Name{Lexell} (\emph{Nova acta Petropolitana}, vol. V, part I).

The complicated expressions found for the radius of this circle and for the position of its center do little to make the actual position of the circle apparent, much less to make it easy to construct. But various investigations can be based on this theorem, such as the transformation and division of spherical figures, so a more precise description of the circle, as well as a simpler proof, was much to be desired. In fact, the locus circle can be constructed directly, without the help of any calculation, and the theorem itself can be proved by an entirely elementary argument.

In what follows, then, we will complete \Name{Lexell}'s theorem by showing:

``that the locus of the vertices of all spherical triangles on the same base and of equal area is a certain small circle \Sp{that passes through the two opposite points of the endpoints of the base.}''

This makes the locus circle easy to construct and lets us use the theorem to \NFolio{S1}{104}solve a series of problems on the transformation and division of spherical figures analogous to those for rectilinear figures in the plane. That is, by construction alone we can successively transform any spherical polygon into a triangle or lune, or even into a spherical square, and likewise divide any given spherical triangle (or polygon) from a given point into two equal parts, or according to other conditions.

\Head{\SecKey{I5-s2}2.}
Let every circle on the surface of a sphere whose plane passes through the center of the sphere be called a \Sp{great circle}, and every other circle a \Sp{spherical circle}, or simply a \Sp{circle}. Let the arc of a great circle from the pole of a spherical circle to any point on its circumference be called its spherical radius. Let a part of the surface of the sphere bounded by 2, 3, 4, \(\ldots\) arcs of great circles be called a spherical lune, triangle, quadrilateral, \(\ldots\), as usual. Let a great circle that touches another circle be called a spherical tangent to it.

The propositions ``that the spherical tangents to a spherical circle are perpendicular to the corresponding spherical radii''; ``that the point of intersection of two spherical tangents touching the same circle is equally far from both points of contact''; and ``that the base angles of an isosceles spherical triangle are equal, and conversely'' are easy to prove and are known from elementary geometry.

\Head{\SecKey{I5-s3}3.}
Let a spherical quadrilateral \(ABCD\) be inscribed in any spherical circle with pole \(M\) (\Go{en-fig-I5.1}{Fig. 1}). Draw the spherical radii \(MA\), \(MB\), \(MC\), \(MD\) to the vertices of the quadrilateral. Being equal, they form with its sides four isosceles triangles \(AMB\), \(BMC\) \(\ldots\), whose base angles are equal (\Go{en-I5-s2}{No. 2}), so that
\[\alpha = \beta; \quad \gamma_1 = \beta_1; \quad \gamma = \delta; \quad \alpha_1 = \delta_1,\]
and consequently
\[\alpha+\alpha_1+\gamma+\gamma_1 = \beta+\beta_1+\delta+\delta_1,\]
or
\[A+C = B+D,\]
that is: ``\Sp{in every spherical quadrilateral inscribed in a circle, the sums of the two pairs of opposite angles are equal}''\Fn{This theorem is only a special case of the more general theorem: ``\Sp{In every spherical \(2n\)-gon inscribed in a circle, if we number the angles in order, the sum of the even-numbered angles equals} \Sp{the sum of the others,}'' which can be proved in the same way. Its counterpart is another theorem: ``\Sp{In every spherical \(2n\)-gon circumscribed about a circle, the sum of the even-numbered sides equals the sum of the others,}'' which is just as easy to prove.}.

\Figs{\OneFig{I5.1}{1}}
\NFolio{S1}{105}\Head{\SecKey{I5-s4}4.}
If we draw the spherical diagonal \(AC\) in the spherical quadrilateral \(ABCD\) (\Go{en-fig-I5.2}{Fig. 2}) inscribed in the circle, the theorem just proved gives
\[a+c-B = D-\alpha-\gamma.\]
Likewise we have
\[a_1+c_1-B_1 = D-\alpha-\gamma,\]
and hence
\[a+c-B = a_1+c_1-B_1,\]
that is: ``\Sp{In all spherical triangles \(ABC\), \(AB_1C\), \(\ldots\) inscribed in a spherical circle on the same spherical chord \(AC\) and on the same side of it, the difference between the angle (\(B\), \(B_1\), \(\ldots\)) at the vertex and the sum of the angles (\(a+c\), \(a_1+c_1\), \(\ldots\)) at the base is constant.}'' And conversely:

\Figs{\OneFig{I5.2}{2}}
``\Sp{The locus of the vertices (\(B\), \(B_1\), \(\ldots\)) of all spherical triangles \(ABC\), \(AB_1C\), \(\ldots\) on the same base \(AC\) for which the difference between the angle at the vertex and the sum of the angles at the base equals a given quantity is a certain spherical circle through the endpoints \(A\), \(C\) of the base.}''

If we suppose the base \(AC\) passes through the pole \(M\) of the circle, the isosceles triangles \(AMB\) and \(BMC\) give
\[B = a+c,\]
that is:

``In every spherical triangle inscribed in a spherical circle with the spherical diameter of the circle as its base, the angle at the vertex equals the sum of the angles at the base''; and conversely: ``the locus of the vertices of all spherical triangles on the same base for which the angle at the vertex equals the sum of the angles at the base is the circumference of the spherical circle with that base as its spherical diameter.''

\Head{\SecKey{I5-s5}5.}
Let \(ABC\) (\Go{en-fig-I5.3}{Fig. 3}) be any spherical triangle. Let \(A_1\), \(B_1\) be the opposite points of \(A\), \(B\), so that the arcs \(ACA_1\), \(BCB_1\) are great semicircles. The angles of the two spherical triangles \NFolio{S1}{106}\(ACB\) and \(A_1CB_1\) then have the following relations:
\[c = c_1; \quad \alpha = a_1; \quad \beta = b_1,\]
and since
\[a+\alpha = b+\beta = 2\mathrm{R} \text{ (2 right angles),}\]
we also have
\[a+a_1 = b+b_1 = 2\mathrm{R},\]
and consequently
\[a+b+c = c_1-(a_1+b_1)+4\mathrm{R},\]
that is, ``if the sum \(a+b+c\) stays constant, the difference \(c_1-(a_1+b_1)\) also stays constant.''

\Figs{\OneFig{I5.3}{3}}
Now it follows from the well-known theorem that gives the area of a spherical triangle from the sum of its three angles that, for all spherical triangles \(ABC\) on the same base \(AB\) and of equal area, the sum of the three angles (\(a+b+c\)) stays constant. Hence in the corresponding triangles \(A_1CB_1\) the difference \(c_1-(a_1+b_1)\), that is, the difference between the angle (\(c_1\)) at the vertex and the sum (\(a_1+b_1\)) of the angles at the base, also stays constant. Consequently the locus of the vertex \(C\) is the circumference of a spherical circle through the points \(A_1\), \(B_1\) (\Go{en-I5-s4}{No. 4}). This gives the following remarkable and fruitful theorem:

``\Sp{The locus of the vertices of all spherical triangles \(ABC\) on the same base \(AB\) and of equal area is the circumference of a certain spherical circle that passes through the opposite points \(A_1\), \(B_1\) of the endpoints \(A\), \(B\) of the common base.}''

\Head{\SecKey{I5-s6}6.}
Thus if the base \(AB\) of the spherical triangle \(ABC\) stays fixed while its vertex \(C\) moves along the circumference of the circle \(A_1CB_1\), its area stays constant. As the vertex \(C\) approaches one of the two points \(A_1\), \(B_1\), say \(B_1\), until it finally coincides with it, the arc \(AC\) coincides with \(AB_1\), and since \(CB_1\) becomes zero, \(BC\) becomes the great semicircle \(BDB_1\) that touches the circle \(A_1CB_1\) at \(B_1\). \Sp{Hence the area of the triangle \(ABC\) equals the area of the lune \(BAB_1DB\) or \(ABA_1EA\), whose side \(BDB_1\) or \(AEA_1\) touches the locus circle \(A_1CB_1\) at \(B_1\) or \(A_1\).}

We may also note that when the base \(AB\) and the area of the spherical triangle \(ABC\) are given, there are actually two locus circles for the vertex \(C\), since we can place the triangle \NFolio{S1}{107}on either side of the base. But the two locus circles are necessarily equal and intersect at the points \(A_1\), \(B_1\), and their planes make equal angles with the plane of the great circle \(ABA_1B_1\). The straight line joining their poles is perpendicular to the latter plane. In the special case where the sum of the angles of the triangle is equal to four right angles, that is, where
\[a+b+c = 4\mathrm{R},\]
\(c_1\) equals \(a_1+b_1\) (\Go{en-I5-s5}{No. 5}), so \(A_1B_1\) is a spherical diameter of each of the two locus circles (\Go{en-I5-s4}{No. 4}). The two locus circles therefore coincide in a single circle whose plane is perpendicular to the plane of the great circle \(ABA_1B_1\).

\Head{\SecKey{I5-s7}7.}
Let \(P\) (\Go{en-fig-I5.4}{Fig. 4}) be the pole of the great circle \(ABA_1B_1\), and let \(EPF\) be the great circle with poles \(B\), \(B_1\). Draw the quadrant \(B_1MG\) from \(B_1\) through the pole \(M\) of the locus circle \(A_1CB_1\), and with this quadrant draw the great circle \(B_1DB\) about the pole \(G\). Since this great circle touches the circle \(A_1CB_1\) at \(B_1\), because \(GMB_1\) is perpendicular to \(DB_1\) (\Go{en-I5-s2}{No. 2}), the lune \(BDB_1AB\) has the same area as the triangle \(ABC\). Now the arc \(DE\) is a direct measure of the area of the lune \(BAB_1DB\), and since the quadrants \(PE\) and \(GD\) are equal, so are \(DE\) and \(PG\). Thus the arc \(PG\) is also a direct measure of the area of the lune \(BAB_1DB\) or the triangle \(ABC\). That is, the corresponding arc changes in the same ratio as the area of the triangle, and conversely, so that a triangle of twice the area has an arc twice as long. If, for example, two triangles \(ABC\) and \(ABC_1\) on the same base \(AB\) have areas in the ratio \(n:m\), and their corresponding points are \(G\), \(G_1\), respectively, then also
\[PG:PG_1 = n:m,\]
and conversely.

\Figs{\OneFig{I5.4}{4}}
Thus if we can divide the arc \(PG\) at \(G_1\) so that \(PG:PG_1\) equals any given ratio \(n:m\), we can also find a triangle \(ABC_1\) on the same base as the given triangle \(ABC\), with the areas in that same given ratio.

\Head{\SecKey{I5-s8}8.}
Among the first consequences of what precedes are the solutions of the following problems:

\NFolio{S1}{108}I. \Sp{Problem.} ``On the base \(AB\) of a given spherical triangle \(ABC\), construct an isosceles triangle with the same area.''

Draw the locus circle \(A_1CB_1\) through the vertex \(C\) of the given triangle and the opposite points \(A_1\), \(B_1\) of the endpoints of its base, and erect a spherical perpendicular to the base at its midpoint. By what we have shown, the point of intersection of this perpendicular and the locus circle is the vertex of the isosceles triangle to be constructed.

II. \Sp{Problem.} ``On the base \(AB\) of a given spherical triangle \(ABC\), construct another triangle with the same area and with either (case 1) a right angle or any given angle \(\alpha\) at the base, or (case 2) a given side.''

The solution and proof are easy to find. In case (2) a solution is not always possible.

III. \Sp{Problem.} ``Find a spherical triangle that has the same base \(AB\) and the same area as a given spherical triangle \(ABC\), and whose vertex lies on a given great circle \(K\).''

Construct the locus circle \(A_1CB_1\). It intersects the given great circle \(K\) at the only two points where the vertex of the triangle to be constructed can lie. If the circles do not meet, the problem has no solution.

IV. \Sp{Problem.} ``Transform a given spherical triangle \(ABC\) into a lune, that is, find a lune with the same area as the triangle.''

Find the pole \(M\) of the locus circle \(A_1CB_1\) (\Go{en-fig-I5.4}{Fig. 4}), draw the spherical radius \(MB_1\), and erect \(B_1DB\) perpendicular to \(MB_1\). Then \(BDB_1AB\) is the required lune (\Go{en-I5-s7}{No. 7}).

V. \Sp{Problem.} ``Construct a spherical triangle whose base is given and which has an angle in common with a given spherical triangle \(ABC\) and the same area as that triangle.''

Let \(AD\) (\Go{en-fig-I5.5}{Fig. 5}) be the given base of the triangle to be constructed, and let \(A\) be the angle common to the two triangles. Draw the great circle \(CD\), and by (III) construct the triangle \(CDE\) with the same area as the given triangle \(CDB\) and the same base \(CD\), and with its vertex \(E\) on the given great circle \(AC\). Then \(ADE\) is the triangle sought. For if
\[\triangle CDB = \triangle CDE,\]
then also
\[\triangle CFE = \triangle DFB,\]
\NFolio{S1}{109}and consequently
\[\triangle ABC = \triangle ADE.\]

\Figs{\OneFig{I5.5}{5}}
VI. \Sp{Problem.} ``Construct a spherical triangle with the same area as a given spherical triangle \(ABC\) and with two of its sides given in length.''

This problem can be solved either by applying (II, 2) repeatedly or by using (V) to reduce it to (II, 2). If the area exceeds a certain limit, the problem has no solution.

VII. \Sp{Problem.} ``Construct a spherical triangle with the same area as a given spherical triangle \(ABC\) and with one side and one angle given in magnitude.''

Like the preceding problem, this one can be solved with the help of (II, 1) and (V).

VIII. \Sp{Problem.} ``Transform a given spherical quadrilateral into a spherical triangle, that is, construct a triangle that has a side and an angle in common with the quadrilateral and the same area.''

Let \(ABCD\) (\Go{en-fig-I5.6}{Fig. 6}) be the given quadrilateral. Draw a spherical diagonal \(DB\) and at one of its endpoints extend a side of the quadrilateral, for example, extend \(AB\) at \(B\) toward \(E\). Then by (III) construct the triangle \(DBE\) on the same base \(DB\) as the triangle \(DBC\), with the same area and with its vertex \(E\) on the extension of the side \(AB\). Then \(AED\) is the triangle sought: it has the same area as the quadrilateral \(ABCD\) and shares with it the angle \(A\) and the side \(AD\).

\Figs{\OneFig{I5.6}{6}}
IX. \Sp{Problem.} ``Transform any given spherical polygon into another with one fewer side.''

This problem is solved in much the same way as the preceding one.

It follows:

``\Sp{That by construction alone we can transform any given spherical polygon into a spherical polygon of any kind with fewer sides, and consequently can transform any given spherical polygon into a triangle or lune.}''

\Head{\SecKey{I5-s9}9.}
The preceding considerations also give the solutions of the following problems.

I. \Sp{Problem.} ``Divide a given spherical triangle into two equal parts by a great circle through one of its vertices.''

Let \(ABC\) (\Go{en-fig-I5.7}{Fig. 7}) be the given triangle. Construct the locus circle \(A_1CB_1\), whose pole is \(M\). Draw the great circle \(EPGF\) with pole \(B\). Then draw the great circle \(DPMD_1\) so that it is \NFolio{S1}{110}perpendicular to the base \(AB\) and bisects it at \(D\); then \(P\) is the pole of the great circle \(ABA_1B_1\). Finally draw the quadrant \(B_1MG\), bisect \(PG\) at \(G_1\), draw the quadrant \(G_1M_1B_1\), which cuts the great circle \(DPMD_1\) at \(M_1\), and draw the spherical circle \(B_1baA_1\) about the pole \(M_1\) with spherical radius \(M_1B_1\). Then by \Go{en-I5-s7}{No. 7}, each of the spherical triangles \(ABa\) and \(ABb\) is half the area of the given triangle \(ABC\), and consequently each of the two great circles \(Aa\) and \(Bb\) solves the problem.

\Figs{\OneFig{I5.7}{7}}
Let \(Cc\) be the third great circle that bisects the given triangle \(ABC\) as required, and let \(C_1\) be the opposite point of the vertex \(C\). Then by the solution just given, the four points \(A_1\), \(B_1\), \(b\), \(a\) lie on a circle, as do \(B_1\), \(C_1\), \(c\), \(b\), and likewise \(C_1\), \(A_1\), \(a\), \(c\). Since the planes of these three circles intersect in general at a point \(O\), the three straight lines \(A_1a\), \(B_1b\), \(C_1c\), in which the same planes intersect one another, also meet at that point \(O\). Hence the planes of the three great circles \(AaA_1\), \(BbB_1\), \(CcC_1\) intersect in one and the same diameter \(SQO\) of the sphere, which passes through the point \(O\), so that the three great circles \(Aa\), \(Bb\), \(Cc\) intersect at one and the same point \(Q\). This gives the following remarkable theorem:

``\Sp{The three great circles (\(Aa\), \(Bb\), \(Cc\)) that each pass through a vertex of a given spherical triangle (\(ABC\)) and bisect its area meet at one and the same definite point \(Q\).}''

Thus any two of the three great circles immediately give the third.

As is well known, the corresponding theorem holds for a rectilinear triangle, in which the point (\(Q\)) where the three bisecting lines meet is also the center of gravity of the area of the triangle.

II. \Sp{Problem.} ``Divide a given spherical triangle into two equal parts by a great circle through any point lying on one of its sides.''

Let \(ABC\) (\Go{en-fig-I5.8}{Fig. 8}) be the given triangle and \(D\) the given point. Divide the triangle into two equal parts from a vertex, say from \(A\), by the great circle \(Aa\) (I), and by (\Go{en-I5-s8}{No. 8}, III) transform the spherical triangle \(ADa\) into \(DaE\). Then the great circle \(DE\) divides the given triangle into two equal parts.

\Figs{\OneFig{I5.8}{8}}
III. \Sp{Problem.} ``Divide a given spherical quadrilateral into two equal parts by a great circle through one of its vertices.''

Let \(ABCD\) (\Go{en-fig-I5.9}{Fig. 9}) be the given quadrilateral. It is to be divided, say from the vertex \(A\), by a great circle \NFolio{S1}{111}into two equal parts. Extend the side \(BC\) toward \(E\), make the triangle \(ACE\) equal in area to \(ACD\) by (\Go{en-I5-s8}{No. 8}, III), and divide the triangle \(AEB\) into two equal parts by the great circle \(AF\) (I). Then \(\triangle AFB\) is also equal to the quadrilateral \(AFCD\), so the great circle \(AF\) solves the problem. If instead of extending \(BC\) we had extended the side \(DC\) toward \(E_1\), made \(\triangle ACE_1\) equal to \(\triangle ACB\), and bisected the triangle \(ADE_1\) by the great circle \(AF_1\), we would still have to transform the triangle \(ACF_1\) into \(ACF\) to find the great circle \(AF\) that meets the requirement of the problem.

\Figs{\OneFig{I5.9}{9}}
Once we have found one great circle \(AF\), we can easily find from it, with the help of (\Go{en-I5-s8}{No. 8}, III), the other three great circles that bisect the quadrilateral from the other three vertices \(B\), \(C\), \(D\).

IV. \Sp{Problem.} ``Divide a given spherical quadrilateral into two equal parts by a great circle through a point given on one of its sides.''

Let \(ABCD\) (\Go{en-fig-I5.10}{Fig. 10}) be the given quadrilateral and \(E\) the given point. Divide the quadrilateral into two equal parts from a vertex, say \(A\), by the great circle \(AF\) (III), and then transform the triangle \(EFA\) into \(EFG\). The great circle \(EG\) then divides the given quadrilateral into two equal parts.

\Figs{\OneFig{I5.10}{10}}
V. \Sp{Problem.} ``Divide a given spherical polygon into two equal parts by a great circle through one of its vertices.''

Let us take, for example, the given pentagon \(ABCDE\) (\Go{en-fig-I5.11}{Fig. 11}), which is to be divided into two equal parts from the vertex \(A\) by a great circle \(AH\).

\Figs{\OneFig{I5.11}{11}}
Transform the given pentagon into the quadrilateral \(AFDE\), divide this quadrilateral into two equal parts by the great circle \(AG\) (III), and transform the triangle \(ADG\) into \(ADH\) (\Go{en-I5-s8}{No. 8}, III). Then the great circle \(AH\) divides the given pentagon into two equal parts.

If the given polygon has more than five sides, we proceed in much the same way.

VI. \Sp{Problem.} ``Divide a given spherical polygon into two equal parts by a great circle through a point given on one of its sides.''

This problem is solved with the help of (V) in just the same way as Problem IV is solved with the help of (III).

VII. \Sp{Problem.} ``Divide a given spherical triangle into 4, 8, 16, \(\ldots\) equal parts by great circles through (case 1) one of its vertices or (case 2) a point given on one of its sides.''

Case (1) requires only repeated application of Problem (I). Case (2), on the other hand, requires applying (I) and (III). For example, if the triangle \(ABC\) (\Go{en-fig-I5.8}{Fig. 8}) is to be divided from the point \(D\) into \NFolio{S1}{112}four equal parts, first divide it into two equal parts by the great circle \(DE\), and then divide both the triangle \(DEC\) and the quadrilateral \(DEBA\) into two equal parts from \(D\) (I and III). This solves the problem.

The quadrilateral, and so on, can be divided in the same way.

Since a given angle or a given arc of a circle cannot be divided into three equal parts by construction, neither can the spherical triangle be divided into three equal parts by construction alone (\Go{en-I5-s7}{No. 7}) and (I). Conversely, however, a given spherical triangle can be multiplied as often as desired by construction alone (\Go{en-I5-s7}{No. 7}).

VIII. \Sp{Problem.} ``Cut off from a given spherical triangle a piece with the same area as another given spherical triangle.''

Suppose, for example, that we are to cut off from the triangle \(ABC\) (\Go{en-fig-I5.12}{Fig. 12}) a piece with the same area as the triangle \(ADE\). Extend \(AE\) toward \(F\) and transform the triangle \(BED\) into \(BEF\) (\Go{en-I5-s8}{No. 8}, III), and likewise the triangle \(ABF\) into \(ABG\). This triangle \(ABG\) is the piece to be cut off (cf. \Go{en-I5-s8}{No. 8}, VII).

\Figs{\OneFig{I5.12}{12}}
In much the same way we can cut off a piece of given area from a given spherical polygon.

\Head{\SecKey{I5-s10}10.}
To divide a spherical triangle, or a spherical polygon in general, into two equal parts from an arbitrary point on the surface of the sphere, we need a few lemmas. We will present and prove them together elsewhere, and will therefore only sketch them here. To make them easier to understand, though, we will first give the analogous considerations for rectilinear figures in the plane, since the two lines of reasoning agree in a striking way.

\Head{\SecKey{I5-s11}11.}
I. If two rectilinear triangles \(ABC\) and \(ADE\) (\Go{en-fig-I5.13}{Fig. 13}) share an angle \(A\) and have equal area, then, as is well known,
\[AB\cdot AC = AD\cdot AE.\]

\Figs{\OneFig{I5.13}{13}}
If one of the triangles is isosceles, for example if \(AD\) equals \(AE\), then
\[AB\cdot AC = AD^2 = AE^2.\]

If we take \(AB_1\) equal to \(AB\) and draw any circle \(M\) through the points \(B_1\) and \(C\), the power of this circle (cf. \NFolio{S1}{113}p. 22) with respect to the point \(A\) equals \(AB_1\times AC\), which equals \(AD^2\). But the same power also equals the square of the tangent \(AT\) drawn from \(A\) to the circle, that is, \(AT^2\), and consequently
\[AT = AD = AE.\]

II. It is also well known that the bases \(BC\), \(DE\), \(\ldots\) of all triangles \(ABC\), \(ADE\), \(\ldots\) that share an angle \(A\) and have equal area are touched by a certain hyperbola with the sides \(AD\), \(AC\) of the angle \(A\) as its asymptotes, and that each base is touched at its midpoint. Hence the principal axis of the hyperbola bisects the angle \(A\), and one of its vertices lies at the midpoint \(G\) of the base \(DE\) of the isosceles triangle \(ADE\). It follows further that the circle \(DFET\), drawn about the center \(A\) with radius \(AD\) equal to \(AE\) and to \(AT\), meets the axis \(AG\) at the focus \(F\) of the hyperbola. Thus if the triangle \(ABC\) is given, the circle \(M\) makes it easy to find the vertex \(G\) and the focus \(F\) of the hyperbola that touches the base \(BC\) and has the sides \(AB\), \(AC\) as its asymptotes.

\Head{\SecKey{I5-s12}12.}
The properties in \Go{en-I5-s11}{No. 11} give, among others, the solutions of the following problems.

I. \Sp{Problem.} ``Construct an isosceles triangle that has the same area as a given triangle and shares its angle at the vertex.''

The solution of this problem follows very easily from (\Go{en-I5-s11}{No. 11}, I).

II. \Sp{Problem.} ``Construct a triangle that has the same area as a given triangle and shares its angle at the vertex, and whose base passes through a given point.'' Or, what amounts to the same thing:

``Draw a straight line from a given point so that it forms a triangle of given area with two given straight lines lying in the same plane as the point.''

Let \(ABC\) (\Go{en-fig-I5.14}{Fig. 14}) be the given triangle and \(P\) the given point.

\Figs{\OneFig{I5.14}{14}}
By (\Go{en-I5-s11}{No. 11}, II) this is the same problem as the following:

``From a given point \(P\), draw a tangent to a hyperbola whose asymptotes \(AC\), \(AB\) and one tangent \(BC\) are given.''

\NFolio{S1}{114}The problem is therefore solved as follows.

Take \(AB_1\) equal to \(AB\), draw any circle \(B_1TC\) through the points \(B_1\), \(C\), draw the tangent \(AT\) to it from \(A\), and with this tangent as radius draw the circle \(TEFDF_1\) about \(A\). This circle cuts the principal axis \(F_1F\) of the hyperbola at its foci \(F\), \(F_1\), and its chord \(DE\) meets that axis at the vertex \(G\). With the principal axis \(G_1G\) equal to \(2AG\) as radius, draw the circle \(QQ_1Q_2\) about \(F_1\), and draw the circle \(FQQ_1\) about \(P\). Join the point of intersection \(Q\) of the two circles to the focus \(F\), and drop the perpendicular \(PO\) from \(P\) to the straight line \(QF\). This perpendicular is the tangent sought and so solves the problem above: it cuts off a triangle \(HIA\) with the same area as the given triangle \(ABC\). Likewise, the perpendicular \(PO_1H_1I_1\) dropped from \(P\) to the straight line \(FQ_1\) is a tangent to the hyperbola and cuts off a triangle \(AH_1I_1\) with the same area as the given triangle \(ABC\).

III. \Sp{Problem.} ``Given a triangle and any point in a plane, draw a straight line from the point that divides the area of the triangle into two equal parts.''

From the vertices of the given triangle \(ABC\) (\Go{en-fig-I5.15}{Fig. 15}), draw the straight lines \(AA_1\), \(BB_1\), \(CC_1\) to the midpoints of the opposite sides. As is well known, each bisects the triangle, and they intersect at one and the same point \(S\) and divide the plane into 6 infinite angular regions. Now if the given point lies, for example, in the angular region \(ASC_1\), as \(P\) does, draw the straight line \(PDE\) so that the triangle \(DEB\) has the same area as the triangle \(BCC_1\) (II). This solves the problem.

\Figs{\OneFig{I5.15}{15}}
If the given point \(P\) lies outside the given triangle, the problem admits \Sp{only one} solution. But if it lies inside, \Sp{one}, \Sp{two}, or at most \Sp{three} solutions are possible. For it follows from (\Go{en-I5-s11}{No. 11}, II) that every straight line that bisects the triangle touches one of three particular hyperbolas that have the sides of the triangle as their asymptotes.

IV. \Sp{Problem.} ``From an arbitrary point in the plane of a given triangle, draw a straight line that divides the area of the triangle in a given ratio.''

Like the preceding problem, this one can be reduced to (II).

V. \Sp{Problem.} ``Given a quadrilateral and any point in a plane, draw a straight line from the point that (case 1) bisects the quadrilateral, or (case 2) divides it in any given \NFolio{S1}{115}ratio, or (case 3) cuts off a piece of given size.''

Let \(ABCD\) (\Go{en-fig-I5.16}{Fig. 16}) be the given quadrilateral and \(P\) the given point. In case (1), bisect the quadrilateral from its vertex \(C\) by the straight line \(CC_1\), then draw the straight line \(PFG\) so that the triangle \(FGE\) has the same area as the triangle \(C_1CE\) (II). This line solves the problem. If we had divided the quadrilateral into two equal parts by the straight line \(AA_1\) (instead of \(CC_1\)), we would first have to cut off by the straight line \(PIH\) a triangle \(IDH\) with the same area as \(ADA_1\), and then also transform the triangle \(PCH\) into the triangle \(PCG\), for which we would have to draw \(HG\) parallel to \(PC\).

\Figs{\OneFig{I5.16}{16}}
Thus the choice of the vertex from which we first divide the quadrilateral makes a difference to how easy the construction is. To avoid this difficulty, and to decide in advance which two sides of the quadrilateral the dividing line (\(PG\)) will meet, first draw from the vertices of the quadrilateral the four straight lines \(AA_1\), \(BB_1\), \(CC_1\), \(DD_1\), each of which divides it into two equal parts. Then, just as in Problem III, we can see which of the four divisions to choose and which two sides the dividing line \(PG\) will meet.

In cases (2) and (3) we proceed in much the same way.

Problems of this kind can be extended to polygons as well, and the solution follows in much the same way.

\Head{\SecKey{I5-s13}13.}
Now, as already remarked above (\Go{en-I5-s10}{No. 10}), the considerations for rectilinear figures in the plane (\Go{en-I5-s11}{Nos. 11} and \Go{en-I5-s12}{12}) apply in much the same way to spherical figures, as follows:

I. If two spherical triangles \(ABC\), \(ADE\) have equal area and share an angle \(A\), then, as is well known (\emph{Legendre, élémens de géom.} Note X),
\[\operatorname{tg}\frac{1}{2}AB\cdot \operatorname{tg}\frac{1}{2}AC = \operatorname{tg}\frac{1}{2}AD\cdot \operatorname{tg}\frac{1}{2}AE.\]

If one triangle is isosceles, for example if \(AD\) equals \(AE\), then
\[\operatorname{tg}\frac{1}{2}AB\cdot \operatorname{tg}\frac{1}{2}AC = (\operatorname{tg}\frac{1}{2}AD)^2 = (\operatorname{tg}\frac{1}{2}AE)^2.\]

Take \(AB_1\) equal to \(AB\) (\Go{en-fig-I5.13}{Fig. 13}, where every straight line is to be understood as a great circle of the sphere), draw any spherical circle \(M\) through the points \(B_1\) and \(C\), and draw the tangent \(AT\) to it from \(A\). Then --- since the theorem on the power of circles in the \NFolio{S1}{116}plane (\Go{en-I5-s11}{No. 11}, I) applies in much the same way to circles on the surface of the sphere, namely that for all spherical secants \(AB_1C\) drawn from the same point \(A\) through the circle \(M\) the product \(\operatorname{tg}\frac{1}{2}AB_1\cdot \operatorname{tg}\frac{1}{2}AC\) stays constant\Fn{In the same way, the property of two circles in the plane that we have called their \Sp{common power} (p. 32) also holds, by analogy, for two circles on the sphere.}, a fact we will prove elsewhere and which, incidentally, is easy to prove --- we have
\[\operatorname{tg}\frac{1}{2}AB_1\cdot \operatorname{tg}\frac{1}{2}AC = (\operatorname{tg}\frac{1}{2}AT)^2 = (\operatorname{tg}\frac{1}{2}AD)^2,\]
and consequently
\[AT = AD = AE,\]
that is: ``the spherical tangent \(AT\) from the angle \(A\) to the circle \(M\) equals the side \(AD\) or \(AE\) of the isosceles triangle \(ADE\), which has the same area as the triangle \(ABC\).''

II. We will also prove elsewhere that the bases \(BC\), \(DE\), \(\ldots\) (\Go{en-fig-I5.17}{Fig. 17}) of all spherical triangles \(ABC\), \(ADE\), \(\ldots\) that have equal area and share an angle \(A\) are touched by a spherical conic section (the curve of intersection of the spherical surface with the surface of a cone of the second degree whose vertex lies at the center of the sphere), and that each base is touched at its midpoint. We will prove further that the principal axis \(AG\) of the spherical conic section bisects the common angle \(A\), and one of its vertices lies at the midpoint \(G\) of the base \(DE\) of the isosceles triangle \(ADE\); that the spherical circle \(DFEF_1\), drawn about \(A\) with the side \(AD\) of this triangle as radius, meets the axis at the foci \(F\), \(F_1\) of the conic section; that if \(f\) is the opposite point of \(F_1\), so that \(A_1f\) equals \(AF\), the conic section has hyperbolic properties with respect to the two foci \(F\), \(F_1\) but elliptic properties with respect to the two foci \(F\), \(f\), that is, for every point \(I\) on the circumference of the conic section both the difference of the two arcs \(IF_1-IF\) and the sum of the two arcs \(IF+If\) are constant, the former equal to \(2AG\), which is equal to \(GG_1\), and the latter equal to \(Gg\); and finally, that the tangent \(BIC\) bisects the angle \(FIF_1\) between the focal radii, and that in general the procedure for drawing a tangent to a spherical conic section is entirely analogous to the one for \Sp{plane} conic sections.

\Figs{\OneFig{I5.17}{17}}
Since the property just given of the two great circles \(ACA_1\) and \(ABA_1\) in relation to the spherical conic section agrees with the analogous property of the \NFolio{S1}{117}asymptotes of a hyperbola (\Go{en-I5-s11}{No. 11}, II), we can call them \Sp{spherical asymptotes of the spherical conic section}\Fn{We briefly add the following results, which are connected with the theorems above but lie outside the purpose of this paper. \NPar I. ``The polar figure of a spherical conic section is also a spherical conic section. That is, if at a point \(I\) on the circumference of the given spherical conic section we draw the spherical normal \(IK\) and take \(IK\) equal to a quadrant, the locus of the point \(K\) is also the circumference of a certain conic section, and \(IK\) is at the same time the spherical normal to it at \(K\). Further, the two spherical conic sections have the following relations to each other. If they are both taken as spherical ellipses, they have the same center \(S\), and their spherical axes lie in the same great circles \(ASA_1\), \(LSL_1\). In fact, the minor axis of one spherical ellipse lies on the same great circle as the major axis of the other, and the sum of two such corresponding axes equals a great semicircle. Finally, the foci of one spherical conic section are the poles of the asymptotes of the other.'' \NPar In other words, this theorem gives the following: \NPar II. ``If from an arbitrary point \(K_1\) we drop perpendiculars to the planes that touch a given cone \(K\) of the second degree, all the perpendiculars together lie on another conical surface \(K_1\) of the same degree. If \(2a\) and \(2b\) are the greatest and least angles at the vertex of the cone \(K\) (the axial angles), and \(2a_1\), \(2b_1\) are the corresponding angles for the cone \(K_1\), then
\[2a+2b_1 = 2a_1+2b = 2\mathrm{R},\]
and the two axial angles \(2a\), \(2b_1\) lie in one and the same plane, as do \(2b\), \(2a_1\). If we take these two axial planes as coordinate planes, then the equation of the cone \(K\), with its vertex \(K\) as origin, is
\[y^2\operatorname{tg}^2a+x^2\operatorname{tg}^2b = z^2\operatorname{tg}^2a\operatorname{tg}^2b,\]
and the equation of the cone \(K_1\), with its vertex \(K_1\) taken as origin, is
\[\frac{y^2}{\operatorname{tg}^2a}+\frac{x^2}{\operatorname{tg}^2b} = \frac{z^2}{\operatorname{tg}^2a\operatorname{tg}^2b}.\text{“}.\]
'' \NPar From the well-known theorem (\emph{Correspondance sur l'école polytechnique Tom. I. p.} 179) ``that the locus of the line of intersection of two planes that are perpendicular to each other and pass through the sides of a fixed angle is a conical surface of the second degree with the fixed angle as its smaller axial angle''; or, in other words, ``that the locus of the vertices of all spherical triangles on the same base whose angles at the vertex are right angles is a spherical conic section with the base as its minor elliptic axis,'' we have by (I) the following theorem: \NPar III. ``That all the quadrants, such as \(BC\) (\Go{en-fig-I5.17}{Fig. 17}), that can be drawn between two given fixed great semicircles \(ABA_1\), \(ACA_1\) are touched by a certain spherical conic section \(GIhgH\)''; or, in other words, ``that all possible planes that each pass through a given point \(K\) on the line of intersection of two given fixed planes and cut them so that the two lines of intersection form a right angle touch a certain cone \(K\) of the second degree whose vertex lies at the said point \(K\) and which also touches the two fixed planes.''}.

\NFolio{S1}{118}\Head{\SecKey{I5-s14}14.}
The theorems and properties sketched in \Go{en-I5-s13}{No. 13} give the solutions of many spherical problems, for example the following:

I. \Sp{Problem}. ``Transform a given spherical triangle into an isosceles one that shares its angle at the vertex.''

The solution follows from (\Go{en-I5-s13}{No. 13}, I).

II. \Sp{Problem}. ``Transform a given spherical triangle into another that shares its angle at the vertex and whose base passes through a given point.''

The solution of this problem rests on (\Go{en-I5-s13}{No. 13}, II) and is entirely analogous to the one in (\Go{en-I5-s12}{No. 12}, II), so that the latter can be carried over word for word to the present problem.

III. \Sp{Problem}. ``Divide a given spherical triangle into two equal parts by a great circle drawn from a given point on the sphere.''

The solution of this problem is entirely analogous to the one in (\Go{en-I5-s12}{No. 12}, III), except that in the spherical triangle the great circles that bisect it from its vertices do not pass through the midpoints of the opposite sides as in the rectilinear triangle, but must be constructed by (\Go{en-I5-s9}{No. 9}, I).

IV. \Sp{Problem}. ``Cut off from a given spherical triangle, by a great circle passing through a given point, a piece with the same area as another given spherical triangle.''

With the help of (\Go{en-I5-s8}{No. 8}, VII), this problem can be reduced to (II).

V. \Sp{Problem}. ``Divide a given spherical quadrilateral into two equal parts by a great circle passing through a given point.''

The solution of this problem is entirely analogous to the one in (\Go{en-I5-s12}{No. 12}, V).

U. s. w.

\Head{\SecKey{I5-s15}15.}
The following two problems, together with a few remarks connected with (\Go{en-I5-s13}{No. 13}), may also find a place here.

``\Sp{If on the sphere two great circles \(ABA_1\), \(ACA_1\)} (\Go{en-fig-I5.17}{Fig. 17}) \Sp{and any point \(I\) are given, find the} \NFolio{S1}{119}\Sp{arc \(BIC\) for which, first, \(IB\) equals \(IC\), or, second, the spherical triangle \(ABC\) is a minimum or the spherical triangle \(A_1BC\) a maximum.}''

One and the same arc meets the requirements of both problems. Suppose that the arc \(AI<A_1I\). Take \(IN\) equal to \(IA\), make the angle \(INC\) equal to \(IAB\), and draw the arc \(CIB\) from the intersection \(C\) of the arcs \(NC\) and \(AC\). This arc then solves both problems at once. For the two spherical triangles \(AIB\) and \(NIC\) are congruent, since the sides \(AI\) and \(NI\) and the angles adjacent to them are equal, and so \(IB\) equals \(IC\). It follows just as easily that any other triangle, such as \(AB_1C_1\), is greater than the spherical triangle \(ABC\). For the two spherical triangles \(IBB_1\) and \(ICC_2\) are congruent, since the sides \(IB\) and \(IC\) and the angles adjacent to them are equal. But clearly the spherical triangle \(ICC_1>ICC_2\), so the spherical triangle \(ICC_1>IBB_1\) as well, and consequently the spherical \(\triangle AB_1C_1>\triangle ABC\).

Note further that, by (\Go{en-I5-s13}{No. 13}, II), the arc \(BC\) just found is touched at its midpoint \(I\) by a certain spherical conic section that has the given great circles \(ABA_1\) and \(ACA_1\) as asymptotes. It follows ``that the present solution also shows how to construct a tangent \(BC\) to a spherical conic section at a given point \(I\), if only its two asymptotes are given.'' ``And that one can then also find at once, by construction alone, the tangent \(DE\) that touches the conic section at its vertex \(G\), and hence the vertex itself, and finally the foci \(F\), \(F_1\) or \(f\) (\Go{en-I5-s13}{No. 13}).'' Etc. As is well known, all of this applies in the same way to the hyperbola and its asymptotes.

In closing, we may also note that the following familiar theorem (\Name{Legendre}, Book VII, Proposition 26):

``namely, that of all spherical triangles with two given sides, the greatest is the one in which the angle between the given sides is as great as the sum of the other two angles,''

\noindent is very easily proved from what precedes. For let \(AB\) and \(AC\) (\Go{en-fig-I5.3}{Fig. 3}) be the given sides. Take \(AB\) as the fixed base, draw the circle \(A\) about \(A\) with radius \(AC\), and imagine the circle \(M\) drawn through the opposite points \(A_1\), \(B_1\) of the endpoints of the base so that it touches the circle \(A\) at \(C\). Then, as follows easily from what precedes, the triangle \(ABC\) is the greatest possible with the given sides \(AB\) and \(AC\). Further, since the point of contact \(C\) lies on a great circle with the poles of the two circles \(A\), \(M\), in this case the pole \NFolio{S1}{120}\(M\) lies on the great circle \(ACA_1\), and so we have (\Go{en-I5-s4}{No. 4})
\[b_1=a_1+c_1=a_1+c,\]
and since
\[a+a_1=b+b_1,\]
it follows that
\[a=b+c,\]
as was to be proved.

Berlin, March 1827.

\selectlanguage{english}\frenchspacing
\UnitStart{I6}{No. 6}{6. A Problem from Gergonne’s Annales (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~64--65}
\PaperTitle{\NFolio{S1}{123}Solution of a Geometrical Problem from Gergonne's Annales de Mathém., vol. XVII, p. 284.}
\Sp{Problem}. ``Quelle est l'ellipse la plus approchante du cercle que l'on puisse circonscrire à un quadrilatère donné?''\Qm{12}\Qt{12}{``What is the ellipse closest to a circle that can be circumscribed about a given quadrilateral?''}

\Sp{Solution}. 1. Ellipses can be drawn through four points in a plane only if each point lies outside the triangle determined by the other three.

2. All conic sections that pass through the same four points have a common system of conjugate diameters parallel to one another.

3. Of all pairs of conjugate diameters of an ellipse, the two \Sp{equal} ones make the \Sp{smallest} angle with each other, and

4. An ellipse comes closer to a circle the closer the ratio of its axes comes to unity, or the closer the angle between its equal conjugate diameters comes to a right angle. For if \(\alpha\) is the angle between those diameters and \(a\), \(b\) are the axes of the ellipse,
\[\frac{b}{a}=\operatorname{tg}\frac{1}{2}\alpha.\]

5. It follows ``\Sp{that the ellipse sought is the one whose equal conjugate diameters belong to the system of parallel diameters} (2).'' For in any other ellipse, in which the two conjugate diameters belonging to the parallel system are unequal, the two equal conjugate diameters make a smaller angle than those two (3), and consequently the ellipse departs further from a circle (4) than the one just named.

We take this opportunity to add the following to the familiar theorem just cited on parallel conjugate diameters:

\NFolio{S1}{124}All conic sections that pass through four given points have a system of parallel conjugate diameters, and their centers lie on the circumference of another particular conic section \(K\). This is well known.

Now if the four points are situated as specified in (1), there are always two parabolas among the family of conic sections that pass through them. And since one of any two conjugate diameters of a parabola is always parallel to its axis, the axes of these two parabolas are parallel to the conjugate diameters belonging to the parallel system. Since the center of a parabola is infinitely distant, it follows further that the conic section \(K\) must be a hyperbola, whose asymptotes must be parallel to the axes of the two parabolas. Hence:

``\Sp{All conic sections that pass through four given points situated as specified in} (1) \Sp{have a system of parallel conjugate diameters, and their centers lie on a particular hyperbola whose asymptotes are likewise parallel to those conjugate diameters.}''

Berlin, May 1827.

\selectlanguage{english}\frenchspacing
\UnitStart{I7}{No. 7}{7. Problems and Theorems (1827) (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~96--98}
\PaperTitle{\NFolio{S1}{127}Problems and Theorems,}
\Center{the former to be solved, the latter to be proved.}
\SecKey{I7-s1}1. \Sp{Problem}. If three arbitrary circles in a plane intersect at a point, draw a line through that point so that, if \(A\), \(B\), \(C\) are its other intersections with the circles, the segments \(AB\), \(BC\) of the line are in a given ratio.

\SecKey{I7-s2}2. \Sp{Problem}. If four arbitrary spheres intersect at a point in space, draw a line through that point so that, if \(A\), \(B\), \(C\), \(D\) are the points where it meets the surfaces of the spheres again, its segments \(AB\), \(BC\), \(CD\) are in given ratios to one another.

\SecKey{I7-s3}3. \Sp{Problem}. If a given (irregular) polygon (\(n\)-gon) is such that a circle can be inscribed in it and another circumscribed about it, find an equation relating the radii (\(r\), \(R\)) of the two circles and the distance (\(a\)) between their centers. For the triangle this equation, first found by \Name{Euler}, is, as is well known,
\[a^{2}=R^{2}-2rR.\]

\SecKey{I7-s4}4. \Sp{Problem}. If two arbitrary circles in a plane, one inside the other, are so situated that a chain of \(n\) circles can be drawn between them, each touching both of those circles and each touching the next in order, find an equation relating the radii of the two circles and the distance between their centers. (See p. 43.)

\SecKey{I7-s5}\NFolio{S1}{128}5. \Sp{Problem}. Any point in the plane of a given rectilinear triangle can be one of the foci of a conic section that touches all three sides of the triangle. Now where must the point lie in relation to the triangle for the conic section to be a parabola, an ellipse, or a hyperbola?

\SecKey{I7-s6}6. \Sp{Problem}. If perpendiculars are dropped to the sides of a given triangle from any point \(P\) on the circumference of its circumscribed circle, the feet of the three perpendiculars, as is well known, always lie on a line \(G\). Find the point \(P\) for which its corresponding line \(G\) is parallel to a given line.

\SecKey{I7-s7}7. \Sp{Theorem}. Bisect both the angles between the diagonals of a quadrilateral inscribed in a circle and the angles between its opposite sides. \Sp{Then the six lines that bisect these angles are parallel in groups of three.}

\SecKey{I7-s8}8. \Sp{Theorem}. Four arbitrary lines in a plane, taken three at a time, form four triangles. In each of these triangles, the three perpendiculars from the vertices to the opposite sides meet at a point, \Sp{and these four points always lie on a line.}

\SecKey{I7-s9}9. \Sp{Theorem}. Four arbitrary points on the circumference of a given circle, taken three at a time, determine four triangles. The four points where the perpendiculars from the vertices of these four triangles to the opposite sides meet \Sp{always lie on the circumference of a circle equal to the given circle.}

\SecKey{I7-s10}10. \Sp{Theorem}. If perpendiculars are dropped from the vertices of any (irregular) tetrahedron to the planes of the opposite faces, these four perpendiculars do \Sp{not} in general meet one another. But if, in a particular case, any two of them meet, all four meet at one and the same point. In general, however, the four perpendiculars have the remarkable property that any line that meets any three of them also meets the fourth; that is, through any point chosen on one of the four perpendiculars, a line can always be drawn that meets the other three.

\SecKey{I7-s11}11. \Sp{Theorem}. Four spheres given in size and position can in general be touched by 16 definite spheres. But if they grow without limit into four planes that \NFolio{S1}{129}form a tetrahedron (an arbitrary triangular pyramid), then in general only 8 of those 16 spheres remain; that is, there are in general 8 spheres each of which touches the four faces of a given tetrahedron. Of these 8 spheres, \(a\)) one is inscribed in the tetrahedron; \(b\)) each of four others touches the outside of one face and the extensions of the other three; and \(c\)) each of the remaining three spheres touches all the faces in their extensions, two of them on the outside.

Now denote the radius of sphere (\(a\)) by \(R\), the radii of spheres (\(b\)), in order of size, by \(R_1\), \(R_2\), \(R_3\), \(R_4\), the last being the greatest, and the radii of spheres (\(c\)), in order of size, by \(R_5\), \(R_6\), \(R_7\). Then, among other relations between these radii, we have the following remarkable ones:
\[\frac{1}{R}=\frac{1}{R_4}+\frac{1}{R_3}+\frac{1}{R_5}=\frac{1}{R_4}+\frac{1}{R_2}+\frac{1}{R_6}=\frac{1}{R_4}+\frac{1}{R_1}\pm\frac{1}{R_7}\tag{I}\]
\[\frac{1}{R}-\frac{1}{R_1}-\frac{1}{R_2}-\frac{1}{R_3}+\frac{1}{R_4}+\frac{1}{R_5}+\frac{1}{R_6}\pm\frac{1}{R_7}=0\tag{II}\]
\[\frac{1}{R_1^{2}}+\frac{1}{R_2^{2}}+\frac{1}{R_3^{2}}+\frac{1}{R_4^{2}}=\frac{1}{R^{2}}+\frac{1}{R_5^{2}}+\frac{1}{R_6^{2}}+\frac{1}{R_7^{2}},\quad\text{u. s. w.}\tag{III}\]

If three of the faces of the tetrahedron are perpendicular to one another, we have, for example, the following equations as well:
\[\frac{1}{R_4-R}=\frac{1}{R_1\pm R_7}+\frac{1}{R_2+R_6}+\frac{1}{R_3+R_5}\tag{IV}\]
\[\frac{1}{RR_4}=\pm\frac{1}{R_1R_7}+\frac{1}{R_2R_6}+\frac{1}{R_3R_5}.\tag{V}\]

\SecKey{I7-s12}12. \Sp{Theorem}. If a chain of spheres is inscribed in an arbitrary trihedral solid angle, each sphere touching its three faces and each touching the next in order, the radii of the spheres, in order of size, form a geometric progression. If, for example, \(a\), \(b\), \(c\) are the angles the edges of the solid angle make with one another, and we denote the radii of two successive spheres by \(R_1\) and \(R_2\) and set, for short,
\[a+b+c=2s,\]
then the common ratio of the progression is
\[\frac{R_2}{R_1}=\left\{\begin{aligned}&\sqrt{\frac{\sin(s-a)\sin(s-b)\sin(s-c)}{\sin s}}\\+&\sqrt{1+\frac{\sin(s-a)\sin(s-b)\sin(s-c)}{\sin s}}\end{aligned}\right\}^{2}.\tag{I}\]

\NFolio{S1}{130}Or, if \(A\), \(B\), \(C\) are the three dihedral angles of the solid angle and we set, for short,
\[A+B+C=2S,\]
then
\[\frac{R_2}{R_1}=\left\{\begin{aligned}&\sqrt{\frac{-\cos S\cos(S-A)\cos(S-B)\cos(S-C)}{4\cos^{2}\frac{1}{2}A\cos^{2}\frac{1}{2}B\cos^{2}\frac{1}{2}C}}\\+&\sqrt{1+\frac{-\cos S\cos(S-A)\cos(S-B)\cos(S-C)}{4\cos^{2}\frac{1}{2}A\cos^{2}\frac{1}{2}B\cos^{2}\frac{1}{2}C}}\end{aligned}\right\}^{2}.\tag{II}\]

\selectlanguage{english}\frenchspacing
\UnitStart{I8}{No. 8}{8. Geometric Theorems (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~190--193}
\PaperTitle{\NFolio{S1}{133}Geometrical Theorems.}
\SecKey{I8-s1}1. \Sp{Theorem}. If three arbitrary circles are given on the surface of a sphere, there are in general 8 points such that the \Sp{stereographic} projections of the three circles from any one of them are equal.

\SecKey{I8-s2}2. \Sp{Theorem}. If four arbitrary circles are given in a plane, a sphere can in general be placed so that, when the four circles are projected onto it by \Sp{stereographic} projection, all the projections are equal.

\SecKey{I8-s3}3. \Sp{Theorem}. \Name{Pappus}'s `old' theorem holds in the same way on the surface of a sphere. Namely, let \(M\), \(M_1\) (\Go{en-fig-I8.1}{Fig. 1}) be two arbitrary circles on a sphere that touch at \(B\), and draw any two other circles \(m\), \(m_1\), each of which touches the first two and which touch each other. If we drop spherical perpendiculars \(p\), \(p_1\) from the poles \(m\), \(m_1\) to the great circle \(BMM_1\) through the poles \(M\), \(M_1\), and denote the spherical radii of the circles \(m\), \(m_1\) by \(r\), \(r_1\), we always have
\[\frac{\sin p_1}{\sin r_1}=\frac{\sin p}{\sin r}+2.\]

\Figs{\OneFig{I8.1}{1}}
\SecKey{I8-s4}4. \Sp{Theorem}. If any spherical triangle \(ABC\) (\Go{en-fig-I8.2}{Fig. 2}) is given, and we draw from its vertices through any point \(P\) the great circles (largest circles) \(APA_1\), \(BPB_1\), \(CPC_1\), which meet the opposite sides at the points \(A_1\), \(B_1\), \(C_1\), then, with \(M\) the pole and \(R\) the radius of the circle circumscribed about the given triangle, we have
\[\frac{\sin PA_1}{\sin AA_1}+\frac{\sin PB_1}{\sin BB_1}+\frac{\sin PC_1}{\sin CC_1}=\frac{\cos MP}{\cos R}.\]
Thus if the sum of the three quotients on the left is to remain constant, the locus of the point \(P\) is the circumference of a circle parallel to that circumscribed circle.

\Figs{\OneFig{I8.2}{2}}
\SecKey{I8-s5}\NFolio{S1}{134}5. \Sp{Theorem}. The directrices of all parabolas that touch the three sides of a triangle meet at one and the same point, namely the point where the perpendiculars dropped from the vertices of the triangle to the opposite sides meet.

\SecKey{I8-s6}6. \Sp{Theorem}. If any parabola touches the three sides of an equilateral triangle, the three lines from the vertices of the triangle to the points of contact on the opposite sides meet at the focus of the parabola.

\SecKey{I8-s7}7. \Sp{Theorem}. If two arbitrary conic sections each touch the three sides of a given triangle, the six points of contact always lie on a third conic section.

\SecKey{I8-s8}8. \Sp{Theorem}. \(a\)) If any surface of the second degree touches the six edges of a triangular pyramid, or their extensions, the three lines through the points of contact on opposite edges always meet at a point; and conversely.

\(b\)) If two arbitrary surfaces of the second degree each touch the six edges of a triangular pyramid, or their extensions, the twelve points of contact always lie on a third surface of the same degree.

\SecKey{I8-s9}9. \Sp{Theorem}. Any point in the plane of a given triangle \(ABC\) (\Go{en-fig-I8.3}{Fig. 3}) can be one of the foci of a conic section that touches the three sides of the triangle, or their extensions. The conic section is \(a\)) a parabola, \(b\)) an ellipse, or \(c\)) a hyperbola, according as the point lies \(a\)) on the circumference of the circle circumscribed about the triangle, \(b\)) in one of the four regions \(E\), \(E_1\), \(E_2\), \(E_3\), or \(c\)) in one of the six regions \(H_1\), \(H_2\), \(H_3\), \(h_1\), \(h_2\), \(h_3\). (See p. 128, Problem 5.)

\Figs{\OneFig{I8.3}{3}}
If in case (\(c\)), for example, the given focus lies in the region \(h_1\), the other focus lies in the corresponding region \(H_1\); etc.

\SecKey{I8-s10}10. \Sp{Theorem}. 1) If two straight lines \(G\) (\Go{en-fig-I8.4}{Fig. 4}) intersect in a plane, there are two other lines \(G_1\) that bisect their angles.

\Figs{\OneFig{I8.4}{4}}
2) If three lines \(G\) (\Go{en-fig-I8.5}{Fig. 5}) are given, each is intersected at two points by the two lines \(G_1\) that belong (by 1) to the other two. Thus there are six such points of intersection in all, and these six points lie three at a time on four lines \(G_2\).

\Figs{\OneFig{I8.5}{5}}
\NFolio{S1}{135}3) If four lines \(G\) are given, each is intersected at four points by the four lines \(G_2\) that belong to the other three (2). Thus there are sixteen such points in all, and these sixteen points lie four at a time on eight lines \(G_3\).

4) If five lines \(G\) are given, each is intersected at eight points by the eight lines \(G_3\) that belong to the other four (3). This makes forty points in all, and these forty points lie five at a time on sixteen lines; etc. In general, given \(n\) lines \(G\), each is intersected at \(2^{n-2}\) points by the \(2^{n-2}\) lines \(G_{n-2}\) that belong to the other \(n-1\). This makes \(n\cdot 2^{n-2}\) points in all, and these points lie \(n\) at a time on \(2^{n-1}\) lines \(G_{n-1}\).

This theorem is only a special case of a far more general one.

\SecKey{I8-s11}11. \Sp{Theorem}. If two arbitrary circles \(K\), \(K_1\) (\Go{en-fig-I8.6}{Fig. 6}) are given in a plane, there is a family of infinitely many other circles \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\), all touching those two in the same way, and the centers of this family of circles lie on a conic section. If each circle in this family is turned about one of its diameters, we get a family of spheres \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\). There is then a second family of spheres \(M\), \(M_1\), \(M_2\), \(M_3\), \(\ldots\), each of which touches all the spheres of the first family, and whose centers likewise lie on a conic section. The plane of the latter conic section is perpendicular to the given plane and intersects it in the line \(KK_1\). The two conic sections are also so related that the foci of each coincide with the principal vertices of the other, so that necessarily either both conic sections are congruent parabolas, or one is an ellipse and the other a hyperbola.

\Figs{\OneFig{I8.6}{6}}
Now take from the first family a chain of spheres \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\), each touching the next in order. If the chain is commensurable, that is, if it returns to itself after one or more revolutions, then, as was proved on p. 43, the same always happens wherever the first member \(m\) of the chain is chosen.

Now the remarkable law holds ``\Sp{that if a commensurable chain \(m\), \(m_1\), \(m_2\), \(m_3\), \(\ldots\) is possible in the first family of spheres, there is always a commensurable chain \(M\), \(M_1\), \(M_2\), \(M_3\), \(\ldots\) in the second family as well},'' and both chains are subject to the following most peculiar law, common to the two:

\NFolio{S1}{136}``\Sp{If we denote the number of revolutions of the first chain by \(u\) and the number of its members (spheres) by \(n\), and the numbers of revolutions and members of the second chain by \(U\) and \(N\), then we always have}
\[\frac{u}{n}+\frac{U}{N}=\frac{1}{2}.\text{“}.\]
'' This is one of the most remarkable theorems in geometry.

A special case of this theorem appears on p. 59, where in fact we have
\[u=1,\quad n=3,\quad U=1\text{ and }N=6.\]

\selectlanguage{english}\frenchspacing
\UnitStart{I9}{No. 9}{9. Two Theorems on Polygons (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~263--267}
\PaperTitle{\NFolio{S1}{139}Two Polygonometrical Theorems.}
\textbf{I. Theorem.} ``\Sp{If from a point \(P\) chosen arbitrarily in the plane of a given polygon we draw lines to the sides of the polygon, parallel respectively to given lines, then, if the area of the polygon whose vertices are at the feet of those lines (and which is thus inscribed in the given polygon) is to remain constant, the locus of the point \(P\) is the circumference of a particular conic section. The shape of this conic section and the position of its center remain unchanged whether the area of the inscribed polygon is taken smaller or greater; that is, changing this area gives similar, similarly situated, and concentric conic sections.}''

\Sp{Proof}. Let the polygon \(ABCDE\) (\Go{en-fig-I9.1}{Fig. 1}), for example, be given. From an arbitrary point \(P\) draw in the given directions to the sides of the polygon the lines \(PA_1\), \(PB_1\), \(PC_1\), \(\ldots\) or \(a_1\), \(b_1\), \(c_1\), \(\ldots\), whose feet determine a polygon \(A_1B_1C_1D_1E_1\) inscribed in the given polygon.

\Figs{\OneFig{I9.1}{1}}
Since, for example, the area of the triangle \(C_1PD_1\) equals \(\frac{1}{2}c_1d_1\sin\alpha\), if we denote the area of the polygon \(A_1B_1C_1D_1E_1\) by \(I_1\), we have
\[2I_1=c_1d_1\sin\alpha+d_1e_1\sin\beta+e_1a_1\sin\gamma+a_1b_1\sin\delta+b_1c_1\sin\varepsilon.\tag{1}\]

Now let \(x\), \(y\) be the coordinates of the point \(P\) with respect to arbitrary mutually perpendicular coordinate axes \(OY\), \(OX\); let \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\delta_1\), \(\varepsilon_1\) be the angles the lines \(a_1\), \(b_1\), \(\ldots\) make with the respective sides of the given polygon, and \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(\ldots\) the angles the axis of abscissas \(OX\) makes with those same sides; and finally let \(a\), \(b\), \(c\), \(d\), \(e\) be the perpendiculars dropped from the origin \(O\) to the \NFolio{S1}{140}same sides. Then, as is well known,
\[\left\{\begin{aligned}a_1&=\frac{\cos\alpha_2}{\sin\alpha_1}\cdot y-\frac{\sin\alpha_2}{\sin\alpha_1}\cdot x+\frac{a}{\sin\alpha_1},\\b_1&=\frac{\cos\beta_2}{\sin\beta_1}\cdot y-\frac{\sin\beta_2}{\sin\beta_1}\cdot x+\frac{b}{\sin\beta_1},\\c_1&=\frac{\cos\gamma_2}{\sin\gamma_1}\cdot y-\frac{\sin\gamma_2}{\sin\gamma_1}\cdot x+\frac{c}{\sin\gamma_1},\\&\ldots\end{aligned}\right..\tag{2}\]

Substituting these values in (1) gives
\[\left\{\begin{aligned}2I_1=&y^{2}\left(\frac{\cos\gamma_2\cos\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\frac{\cos\delta_2\cos\varepsilon_2}{\sin\delta_1\sin\varepsilon_1}\cdot\sin\beta+\cdots+\frac{\cos\beta_2\cos\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\+&x^{2}\left(\frac{\sin\gamma_2\sin\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\frac{\sin\delta_2\sin\varepsilon_2}{\sin\delta_1\sin\varepsilon_1}\cdot\sin\beta+\cdots+\frac{\sin\beta_2\sin\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\-&xy\left(\frac{\sin(\gamma_2+\delta_2)}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\frac{\sin(\delta_2+\varepsilon_2)}{\sin\delta_1\sin\varepsilon_1}\cdot\sin\beta+\cdots+\frac{\sin(\beta_2+\gamma_2)}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\+&y\left(\frac{d\cos\gamma_2+c\cos\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\cdots+\frac{c\cos\beta_2+b\cos\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\-&x\left(\frac{d\sin\gamma_2+c\sin\delta_2}{\sin\gamma_1\sin\delta_1}\cdot\sin\alpha+\cdots+\frac{c\sin\beta_2+b\sin\gamma_2}{\sin\beta_1\sin\gamma_1}\cdot\sin\varepsilon\right)\\+&\frac{cd\sin\alpha}{\sin\gamma_1\sin\delta_1}+\frac{de\sin\beta}{\sin\delta_1\sin\varepsilon_1}+\frac{ea\sin\gamma}{\sin\varepsilon_1\sin\alpha_1}+\frac{ab\sin\delta}{\sin\alpha_1\sin\beta_1}+\frac{bc\sin\varepsilon}{\sin\beta_1\sin\gamma_1},\end{aligned}\right.\tag{3}\]
or, in simpler notation,
\[Ay^{2}+Bx^{2}+Cxy+Dy+Ex+F=0.\tag{4}\]

This equation gives the locus of the point \(P\) when \(I_1\) is taken as constant. \Sp{It represents, as we see, a curve of the second order, as the theorem claims.}

Since the shape of this curve (that is, the ratio of its axes) and the position of its center are determined by the coefficients \(A\), \(B\), \(C\), \(D\), \(E\) alone and do not depend on the constant term \(F\), and since this term alone contains the quantity \(I_1\), it follows \Sp{that the different curves obtained by giving the quantity \(I_1\) different values in succession are all similar, similarly situated, and concentric.}

If the curve is to be a circle, the coefficients \(A\) and \(B\) must be equal and the coefficient \(C\) must be zero. Hence: \Sp{If all but two of the directions in which the lines \(a_1\), \(b_1\), \(c_1\), \(\ldots\) are drawn from the point \(P\) are given, these two directions can always be chosen so that the locus curve} \NFolio{S1}{141}\Sp{is then a circle.}'' For these two directions are determined precisely by the two equations
\[A=B\text{ and }C=0.\]

If the lines \(a_1\), \(b_1\), \(c_1\), \(\ldots\) are all perpendicular to the respective sides of the given polygon, the curve is always a circle, which gives the following special theorem.

\textbf{II. Theorem.} ``\Sp{If perpendiculars are dropped to the sides of a given polygon from a point \(P\) chosen arbitrarily in its plane, then, if the area of the polygon whose vertices are at the feet of the perpendiculars is to remain constant, the locus of the point \(P\) is the circumference of a particular circle. The center of this circle is a certain fixed point, that is, it remains the same whether the area of the inscribed polygon is taken smaller or greater. It is, namely, the center} (center of gravity) \Sp{of forces acting in parallel directions on the vertices of the given polygon, in the ratios of the sines of twice its respective angles.}''

\Sp{First Proof}. Under the new condition, the angles at \(C_1\) and \(D_1\) in the quadrilateral \(AC_1PD_1\), for example, are right angles. Hence \(A+\alpha\) equals two right angles, and so
\[\left\{\begin{aligned}\sin\alpha&=\sin A,\\\sin\beta&=\sin B,\\\sin\gamma&=\sin C,\\&\ldots\end{aligned}\right..\tag{5}\]
Further, under the new condition,
\[\sin\alpha_1=\sin\beta_1=\sin\gamma_1=\cdots=1.\tag{6}\]
Equations (5) and (6) reduce equation (3) above to
\[\left\{\begin{aligned}2I_1=&y^{2}(\cos\gamma_2\cos\delta_2\sin A+\cos\delta_2\cos\varepsilon_2\sin B+\cdots+\cos\beta_2\cos\gamma_2\sin E)\\+&x^{2}(\sin\gamma_2\sin\delta_2\sin A+\sin\delta_2\sin\varepsilon_2\sin B+\cdots+\sin\beta_2\sin\gamma_2\sin E)\\-&xy[\sin(\gamma_2+\delta_2)\sin A+\sin(\delta_2+\varepsilon_2)\sin B+\cdots+\sin(\beta_2+\gamma_2)\sin E]\\+&y[(d\cos\gamma_2+c\cos\delta_2)\sin A+\cdots+(c\cos\beta_2+b\cos\gamma_2)\sin E]\\-&x[(d\sin\gamma_2+c\sin\delta_2)\sin A+\cdots+(c\sin\beta_2+b\sin\gamma_2)\sin E]\\+&cd\sin A+de\sin B+ea\sin C+ab\sin D+bc\sin E,\end{aligned}\right.\tag{7}\]
or
\[A_1y^{2}+B_1x^{2}+C_1xy+D_1y+E_1x+F_1=0.\tag{8}\]

\NFolio{S1}{142}Now, from what was noted above, we have to show both that the coefficients \(A_1\) and \(B_1\) are equal and that the coefficient \(C_1\) is zero. That is, we have to show that both
\[\begin{aligned}&\cos\gamma_2\cos\delta_2\sin A+\cos\delta_2\cos\varepsilon_2\sin B+\cdots+\cos\beta_2\cos\gamma_2\sin E\\=&\sin\gamma_2\sin\delta_2\sin A+\sin\delta_2\sin\varepsilon_2\sin B+\cdots+\sin\beta_2\sin\gamma_2\sin E,\end{aligned}\]
or
\[\cos(\gamma_2+\delta_2)\sin A+\cos(\delta_2+\varepsilon_2)\sin B+\cdots+\cos(\beta_2+\gamma_2)\sin E=0,\tag{I}\]
and
\[\sin(\gamma_2+\delta_2)\sin A+\sin(\delta_2+\varepsilon_2)\sin B+\cdots+\sin(\beta_2+\gamma_2)\sin E=0\tag{II}\]
hold.

And these two conditions do in fact hold. For if we note, for example, that since \(\alpha_3=\gamma_2-\delta_2\),
\[\sin A=\sin\alpha_3=\sin(\gamma_2-\delta_2),\]
expressions (I) and (II) become
\[\begin{gathered}\cos(\gamma_2+\delta_2)\sin(\gamma_2-\delta_2)+\cos(\delta_2+\varepsilon_2)\sin(\delta_2-\varepsilon_2)+\cdots+\cos(\beta_2+\gamma_2)\sin(\beta_2-\gamma_2),\\\sin(\gamma_2+\delta_2)\sin(\gamma_2-\delta_2)+\sin(\delta_2+\varepsilon_2)\sin(\delta_2-\varepsilon_2)+\cdots+\sin(\beta_2+\gamma_2)\sin(\beta_2-\gamma_2).\end{gathered}\]

And if we further note that, by familiar trigonometric formulas,
\[\cos(m+n)\sin(m-n)=\frac{1}{2}\sin 2m-\frac{1}{2}\sin 2n\]
and
\[\sin(m+n)\sin(m-n)=\sin^{2}m-\sin^{2}n,\]
the preceding expressions become
\[\begin{gathered}\frac{1}{2}(\sin 2\gamma_2-\sin 2\delta_2)+\frac{1}{2}(\sin 2\delta_2-\sin 2\varepsilon_2)+\cdots+\frac{1}{2}(\sin 2\beta_2-\sin 2\gamma_2),\\(\sin^{2}\gamma_2-\sin^{2}\delta_2)+(\sin^{2}\delta_2-\sin^{2}\varepsilon_2)+\cdots+(\sin^{2}\beta_2-\sin^{2}\gamma_2).\end{gathered}\]
Each of these is plainly zero, since all its terms cancel. \Sp{Thus, as the theorem claims, the locus of the point \(P\) is the circumference of a circle when \(I_1\) is held constant.}

The following proof shows that the center of this circle is the center of gravity specified in the theorem.

\Sp{Second Proof}. If we denote the areas of the triangles \(A_1DB_1\) and \(A_1PB_1\) by \(\triangle\) and \(\triangle_1\), we have
\[\triangle=\frac{1}{2}DA_1\cdot DB_1\cdot \sin D\text{ and }\triangle_1=\frac{1}{2}a_1b_1\sin D,\]
or, noting that
\[\begin{aligned}DA_1&=PD\cdot \cos\nu\text{ and }&DB_1&=PD\cdot \cos\mu,\\a_1&=PD\cdot \sin\nu\text{ and }&b_1&=PD\cdot \sin\mu,\end{aligned}\]
we have
\[\triangle=\frac{1}{2}PD^{2}\cdot \cos\nu\cos\mu\sin D,\text{ and }\triangle_1=\frac{1}{2}PD^{2}\cdot \sin\nu\sin\mu\sin D,\]
\NFolio{S1}{143}and hence
\[\begin{aligned}\triangle-\triangle_1&=\frac{1}{2}PD^{2}(\cos\nu\cos\mu-\sin\nu\sin\mu)\sin D\\&=\frac{1}{2}PD^{2}\cdot \cos D\sin D=\frac{1}{4}PD^{2}\cdot \sin 2D.\end{aligned}\]

In the same way we find a similar equation for the areas of the corresponding triangles \(B_1EC_1\) and \(B_1PC_1\), and likewise for the triangles \(C_1AD_1\) and \(C_1PD_1\), etc. Thus if we denote the areas of the polygons \(ABCDE\) and \(A_1B_1C_1D_1E_1\) by \(I\) and \(I_1\), we have
\[I-2I_1=\frac{1}{4}(PA^{2}\cdot \sin 2A+PB^{2}\cdot \sin 2B+PC^{2}\cdot \sin 2C+PD^{2}\cdot \sin 2D+PE^{2}\cdot \sin 2E).\]

Now if the area (\(I_1\)) of the inscribed polygon is to remain constant, \(I-2I_1\) is also constant. Thus in this case, if we multiply the squares of the distances from the point \(P\) to the vertices of the given polygon \(ABCDE\) by the sines of twice its respective angles, the sum of the products equals a constant, namely \(4(I-2I_1)\). By a familiar theorem (\Name{M. Hirsch}, Sammlung geom. Aufg., vol. II, p. 339), the theorem above follows at once.

Apart from a few shortenings, the latter proof is the same as the one we first gave on pp. 15 and 16.

\selectlanguage{english}\frenchspacing
\UnitStart{I10}{No. 10}{10. A Problem on the Hyperboloid (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~268--275}
\PaperTitle{\NFolio{S1}{147}Solution of a Problem from Mr. Gergonne's Annales de Mathématiques.}
\Head{I.}
The following problem appears on p. 83 of vol. XVII of Mr. \Name{Gergonne}'s \emph{Annales de Mathématiques}:

``\Sp{Construire rigoureusement la droite qui coupe à la fois quatre droites données dans l'espace, non comprises deux à deux dans un même plan.}''\Qm{13}\Qt{13}{``Construct rigorously the straight line that intersects all four given straight lines in space, no two of which lie in the same plane.''}

The solution that follows calls for a few lemmas and considerations, some of which will be developed here, others merely indicated.

\Head{II.}
The following propositions are easy to see:

1) Through any given point there is a single line parallel to a line given in position.

2) All lines that intersect a given line \(A\) and are parallel to another given line \(B\) lie together in a plane parallel to the latter line; or, through a given line \(A\) there is always \Sp{a single} plane parallel to another given line \(B\), provided that the two lines \(A\), \(B\) are not parallel.

3) If any two lines \(A\), \(B\) are given in space, there is a plane through each parallel to the other line (2), and the two planes are therefore parallel to each other.

4) If any two lines and a point are given in space, there is always \Sp{one} and \Sp{only one} plane through the point parallel to both lines.

\NFolio{S1}{148}\Head{III.}
``If any two lines \(A\), \(B\) and any point \(P\) are given in space, there is always a single third line through the point that either 1) intersects both lines or, if the point \(P\) has a particular position, 2) intersects one and is parallel to the other.'' For imagine a plane drawn through the point \(P\) and each of the two lines separately. Any third line that is to pass through the point and intersect both given lines must lie in both planes at once, so there is only one such line, namely the line of intersection of the two planes. If the given point \(P\) lies either in the plane that passes through \(A\) and is parallel to \(B\) or in the plane that passes through \(B\) and is parallel to \(A\) (II, 3), case (2) of the theorem occurs; that is, the third line intersects only one given line and is parallel to the other.

\Head{IV.}
``If any three lines \(A\), \(B\), \(C\) are given in space, there is always \Sp{one} and \Sp{only one} fourth line \(C_1\) that intersects two of them, say \(A\), \(B\), and is parallel to the third, \(C\).'' For imagine a plane through \(A\) parallel to \(C\), and likewise a plane through \(B\) parallel to \(C\). The line of intersection of the two planes is the only possible line \(C_1\) that intersects the lines \(A\), \(B\) and is parallel to the line \(C\) (II, 2). Thus we find the line \(C_1\) if, for example, we draw through \(A\) a plane parallel to \(C\), and then through the point \(b\) where it intersects \(B\) draw a line \(C_1\) parallel to \(C\).

\Head{V.}
``If any three lines \(A\), \(B\), \(C\) are given in space (no two lying in a plane), a fourth line \(A_1\) can be moved so that it always intersects all three and passes in turn through every point on any one of them.'' For through any point \(c\) chosen, for example, on the line \(C\), a line \(A_1\) can be drawn by (III) that intersects the lines \(A\), \(B\), and hence all three lines \(A\), \(B\), \(C\). And if we now imagine the point \(c\) moving along the line \(C\), the line \(A_1\) will move too, gradually sliding along the whole of the line \(C\).

Or, to find any line \(A_1\) that intersects the three given lines \(A\), \(B\), \(C\), draw, for example, through \(C\) an arbitrary \NFolio{S1}{149}plane. It will intersect the lines \(A\), \(B\) at two points \(a\), \(b\), and the line \(ab\) then meets the requirement. That is, it has the property required of the line \(A_1\), since it must also intersect the line \(C\), being in the same plane. ``If we therefore imagine this plane turning about the line \(C\), the line \(ab\) or \(A_1\) will move so that it continues to intersect all three given lines \(A\), \(B\), \(C\), and the points of intersection \(a\), \(b\), \(c\) move continuously along them.''

\Head{VI.}
In other words, it follows ``that the three given lines \(A\), \(B\), \(C\) can be intersected by a family of infinitely many other lines \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\), and that no two lines of this family, however closely they follow one another, can intersect, for otherwise they, and hence those 3 lines as well, would have to lie in one plane.''

If we fix any three lines of that family, say the three lines \(A_1\), \(B_1\), \(C_1\), and take them as three given lines, it follows that they can be intersected not only by the three lines \(A\), \(B\), \(C\), but by a second family of infinitely many lines \(A\), \(B\), \(C\), \(D\), \(\ldots\).

Now, as is well known, the two families of lines lie together on a surface of the second order, namely the simple hyperboloid\Fn{Vol. I, p. 340 of \Name{Crelle}'s Journal.}; and further, not only do the three lines \(A\), \(B\), \(C\) intersect all the lines of the family \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\), but each line of one family intersects each line of the other, so that, for example, the line \(D\) must intersect the line \(D_1\) or be parallel to it\Fn{P. 342 in the same place.}. That is:

``If three arbitrary lines \(A\), \(B\), \(C\) in space are intersected by any three other lines \(A_1\), \(B_1\), \(C_1\), then the line that moves across the first three (V) describes the same surface of the second order as the line that moves across the last three, and this surface is the simple hyperboloid.'' And further: ``Of the two families of lines on such a surface, no two lines belonging to the same family can intersect; but each line of one family intersects each line of the other, except for a single line to which it is parallel.''

\NFolio{S1}{150}\Head{VII.}
For as the line \(A_1\) moves across the three lines \(A\), \(B\), \(C\), it will at some point be parallel to \(A\), namely in the particular case where its point of intersection with \(A\) is infinitely distant. This position of \(A_1\) is found by (IV). Hence:

``\Sp{For each line of either of the two families, there is a line of the other family parallel to it.}''

Let the lines \(A\) and \(A_1\) be parallel. Then \(A_1\) intersects each of the other lines \(B\), \(C\), \(D\), \(\ldots\) of the first family (VI), and the planes through \(A_1\) and \(B\), through \(A_1\) and \(C\), through \(A_1\) and \(D\), etc. are all parallel to \(A\). But since through each of the lines \(B\), \(C\), \(D\), \(\ldots\) separately there is only \Sp{one} plane parallel to \(A\) (II, 2), it follows conversely:

``\Sp{If through arbitrary lines \(B\), \(C\), \(D\), \(\ldots\) lying on a simple hyperboloid and belonging to the same family we draw planes parallel to a line \(A\) of that family, all these planes intersect in a line \(A_1\) that belongs to the second family and is parallel to the line \(A\) singled out from the first family.}''

In general, every plane through a line of either family necessarily passes through a line of the other family as well. For if, for example, a plane passes through \(A\), it will intersect the lines \(B\), \(C\) at two points \(b\), \(c\). The line \(bc\) then intersects all three lines \(A\), \(B\), \(C\) (V), so it belongs to the second family and lies in that plane. Thus: ``Every plane that intersects the simple hyperboloid in one line also intersects it in a second line, and the two lines necessarily belong to different families\Fn{We add in passing the following remarks: \NPar 1. Draw through \(A\) a plane parallel to \(B\), through \(B\) a plane parallel to \(C\), and through \(C\) a plane parallel to \(A\), and take these three planes as coordinate planes. The equation of the hyperboloid \(H\) is then
\[(x-a)(y-b)(z-c)=xyz.\]
If we set
\[a=2\alpha,\quad b=2\beta,\quad c=2\gamma,\]
this equation can be put in the form
\[(x-\alpha)(y-\beta)(z-\gamma)=(x+\alpha)(y+\beta)(z+\gamma),\]
which is the equation of the surface when its center is the origin of the coordinates and the coordinate directions are parallel to any three lines \(A\), \(B\), \(C\) lying on the surface and belonging to the same family of lines. From this equation we can easily derive the equation given by \Name{Binet} (\Name{Crelle's} Journal, vol. I, p. 347). \NPar 2. If we take the axes of the hyperboloid as coordinate axes, its equation is, as is well known,
\[b^{2}c^{2}x^{2}-a^{2}c^{2}y^{2}-a^{2}b^{2}z^{2}=-a^{2}b^{2}c^{2}.\tag{\(\alpha\)}\]
If the following equation
\[b^{2}c^{2}x^{2}-a^{2}c^{2}y^{2}-a^{2}b^{2}z^{2}=0\tag{\(\beta\)}\]
refers to the same coordinate system, it is the equation of a cone (of the second order) that has the same center as the surface (\(\alpha\)) and is its \Sp{asymptotic cone}. \NPar Now draw a plane that touches the cone (\(\beta\)) along any edge, which we may call \(K\). We find that this plane always intersects the surface (\(\alpha\)) in two lines, say \(A\), \(A_1\), that are parallel to one another and to the edge \(K\), and that this edge lies midway between the two lines. Consequently every line on the surface (\(\alpha\)) is parallel to an edge of the cone (\(\beta\)), and conversely. Hence the following theorems: \NPar I. ``All lines that lie on the surface of a simple hyperboloid are parallel to the edges of a particular cone of the second order; that is, if through an arbitrary point \(P\) we draw a parallel to each line that lies on the surface of a given simple hyperboloid, all these parallels lie together on a particular conical surface of the second order.'' Or: \NPar II. ``If any three lines \(A\), \(B\), \(C\) are given in space, and a fourth line \(A_1\) that intersects them moves in every possible way without ever ceasing to intersect the three, it is always parallel to some edge of a particular cone. Or if another line \(a_1\), which always passes through a fixed point \(P\), moves so that it is always parallel to the line \(A_1\), it describes a particular conical surface of the second order that has the point \(P\) as its center (vertex).'' \NPar III. ``If any two lines \(A\), \(B\) and an arbitrary cone \(P\) of the second order are given in space, all possible lines \(A_1\), \(B_1\), \(C_1\), \(\ldots\) that intersect both lines and are parallel to an edge of the cone \(P\) lie together on a particular simple hyperboloid. Or if a line \(A_1\) moves so that it is always parallel to an edge of the cone \(P\) and continues to intersect both lines \(A\), \(B\), it describes a simple hyperboloid.'' \NPar IV. ``If any two conic sections \(A\), \(B\) lying on a surface of the second order are given, together with an arbitrary cone \(P\) of the same order, and a line \(A_1\) moves so that it is always parallel to an edge of the cone \(P\) and continues to pass through the circumferences of both conic sections \(A\), \(B\), it describes a simple hyperboloid.'' \NPar If the cone is a right cone, the hyperboloid is the one that can be generated by revolution; and if \Sp{one} or \Sp{two} planes take the place of the cone, the \Sp{hyperbolic paraboloid} takes the place of the simple hyperboloid.}.''

\NFolio{S1}{151}\Head{\HeadMark{I10-h810}{VIII}VIII.}
Thus any three given lines \(A\), \(B\), \(C\) in space that are not parallel to one plane always \Sp{determine} a simple hyperboloid; that is, there is always \Sp{one} and \Sp{only one} such surface on which all three lines lie. The center of this surface is found as follows, \NFolio{S1}{152}as can easily be proved, and as \Name{Hachette}, for example, proved in the first volume of \Name{Crelle}'s Journal:

1) ``Find the three lines \(A_1\), \(B_1\), \(C_1\) that are parallel respectively to the given lines \(A\), \(B\), \(C\) and intersect the other two, respectively \(B\) and \(C\), \(A\) and \(C\), \(A\) and \(B\) (IV). Then draw a plane through each pair of parallels, that is, through \(A\) and \(A_1\), \(B\) and \(B_1\), \(C\) and \(C_1\). The point of intersection of these three planes is the center sought.''

Or, then, the simplest way to find this center is as follows:

2) ``Through one of the three given lines, say \(A\), draw a plane parallel to \(B\), which will intersect \(C\) at a point \(c\). Further, through \(A\) draw a plane parallel to \(C\), which will intersect \(B\) at a point \(b\). Then the midpoint \(M\) of the line \(bc\) joining these two points is the center sought.''

\Head{IX.}
After these preliminary considerations, let us turn to the problem above (I). It asks us:

``\Sp{To construct with full rigor the line that intersects all four given lines, no two of which lie in a plane.}''

Let the four given lines be called \(A\), \(B\), \(C\), \(D\).

If we consider only the three lines \(A\), \(B\), \(C\) at first, they lie on a particular simple hyperboloid (VIII), which we may call \(H\), and there is a family of lines \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\), each of which intersects those three lines and lies on the surface \(H\) (VI). The line sought therefore necessarily belongs to this family: it is the line that passes through one of the points at which the fourth given line \(D\) intersects the hyperboloid \(H\). So once we know such a point of intersection, we have found the line sought, for through any point on the surface \(H\) there is only \Sp{a single} line belonging to the family \(A_1\), \(B_1\), \(C_1\), \(D_1\), \(\ldots\). Thus there are as many lines that solve the problem as there are points where the line \(D\) and the hyperboloid \(H\) intersect, hence in general \Sp{two}.

\Head{X.}
The points where the line \(D\) intersects the surface \(H\), and then the line sought, are found as follows:

\NFolio{S1}{153}1) Find by (VIII) the center of the hyperboloid \(H\) on which the three lines \(A\), \(B\), \(C\) lie. Let it be \(M\) (\Go{en-fig-I10.1}{Fig. 1}).

\Figs{\OneFig{I10.1}{1}}
2) Through the line \(A\) draw a plane \(E\) parallel to \(D\). It will intersect the lines \(B\), \(C\) at two points \(b\), \(c\) and the hyperboloid in the two lines \(A\) and \(bc\) (VII). Let \(a\) be the point of intersection of the two lines \(A\), \(bc\).

3) Through the line \(D\) draw a plane \(E_1\) parallel to \(A\), this being the plane of the figure. The two planes \(E\), \(E_1\) are then parallel (II, 3); consequently they intersect the hyperboloid \(H\) in similar and similarly situated conic sections, whose centers \(a\), \(m\) lie on a line with the center \(M\) of the surface. Now the section by the plane \(E\) consists of the two lines \(A\), \(bc\), which can be taken as a hyperbola with center \(a\). So the section by the other plane \(E_1\) will also be a hyperbola \(h\), whose asymptotes \(md\), \(md_1\) are parallel to the lines \(A\), \(bc\) and whose center \(m\) lies on a line with the points \(a\), \(M\).

4) If, then, we draw two planes through the point \(M\), one through the line \(A\) and the other through the line \(bc\), they intersect the plane \(E_1\) in the asymptotes \(md\), \(md_1\) of the hyperbola \(h\). Further, if \(b_1\), \(c_1\) are the points at which the lines \(B\), \(C\) intersect the plane \(E_1\), they necessarily lie on the circumference of the hyperbola \(h\). Thus we know the asymptotes \(md\), \(md_1\) and two points \(b_1\), \(c_1\) of the hyperbola \(h\), and it remains to find the two points \(\alpha\), \(\beta\) at which the line \(D\) intersects it.

5) To this end draw, for example, through the point \(b_1\) a line \(pq\) parallel to \(D\), that is, to \(dd_1\). Then by a familiar property of the hyperbola,
\[pb_1\cdot b_1q=d\alpha\cdot \alpha d_1=d\beta\cdot \beta d_1.\]
To find the points \(\alpha\), \(\beta\) from this, draw the circle \(\mu\), that is, \(dp_1q_1d_1\), on \(dd_1\) as diameter, place in it a chord \(p_1q_1\) equal to \(pq\), and take \(p_1b_2\) equal to \(pb_1\). Then by the power of the circle,
\[p_1b_2\cdot b_2q_1=\delta b_2\cdot b_2\delta_1.\]
Now take
\[\mu\alpha=\mu\beta=\mu b_2,\]
and \(\alpha\), \(\beta\) are the two points sought, at which the line \(D\) intersects the hyperbola \(h\) and hence also the hyperboloid \(H\).

\NFolio{S1}{154}6) If, finally, we draw through each of the two points \(\alpha\), \(\beta\) a line \(A_1\), \(B_1\) that intersects, for example, the two lines \(A\), \(B\) (III), then each must also intersect the line \(C\), and so each solves the problem posed.

If the line \(dd_1\) were shorter than \(pq\), we would have to draw a circle in (5) on the diameter \(pq\) instead of \(dd_1\), and would then find the two points \(\alpha\), \(\beta\) by a similar construction.

\selectlanguage{english}\frenchspacing
\UnitStart{I11}{No. 11}{11. Theorems Proposed (1827)}
\Source{\emph{J.~reine angew. Math.} 2 (1827), pp.~287--292}
\PaperTitle{\NFolio{S1}{157}Proposed Theorems.}
\SecKey{I11-s1}1. \Sp{Theorem}. ``\Sp{If two triangles in a plane are so situated that, when perpendiculars are dropped from the vertices of one to the sides of the other taken in any order, these three perpendiculars meet at a point, then the three perpendiculars dropped in the corresponding order from the vertices of the second triangle to the sides of the first always meet at a point as well.}'' Or:

I) ``From an arbitrary point \(D\) (\Go{en-fig-I11.1}{Fig. 1}) in the plane of a triangle \(ABC\), drop perpendiculars \(Da\), \(Db\), \(Dc\) to its sides, choose any three points \(a\), \(b\), \(c\) on these perpendiculars as the vertices of another triangle \(abc\), and from the vertices of the given triangle, taken in the proper order, drop perpendiculars \(Ad\), \(Bd\), \(Cd\) to the sides of this second triangle. These perpendiculars always meet at a point \(d\).'' And further:

\Figs{\OneFig{I11.1}{1}}
II) ``If in the same way we take a third triangle \(a_1b_1c_1\) whose vertices lie on the same three original perpendiculars, it will likewise have a corresponding point \(d_1\) (I). The three points of intersection of the three pairs of corresponding sides of the second and third triangles, that is, the points of intersection \(\alpha\), \(\beta\), \(\gamma\) of the pairs of sides \(bc\) and \(b_1c_1\), \(ca\) and \(c_1a_1\), \(ab\) and \(a_1b_1\), then always lie on a line \(\alpha\beta\gamma\); and

III) this line \(\alpha\beta\gamma\) is always perpendicular to the line \(dd_1\) through the two points \(d\), \(d_1\).''

\SecKey{I11-s2}2. \Sp{Theorem}. ``\Sp{If two spherical triangles on the same sphere are so situated that,} \NFolio{S1}{158}\Sp{when perpendiculars are dropped from the vertices of one to the sides of the other taken in any order, these perpendiculars meet at a point, then the three perpendiculars dropped in the corresponding order from the vertices of the second triangle to the sides of the first always meet at a point as well.}'' Or:

I) ``From an arbitrary point \(D\) on the sphere, drop spherical perpendiculars \(Da\), \(Db\), \(Dc\) to the sides \(BC\), \(CA\), \(AB\) of a given spherical triangle \(ABC\), choose any three points \(a\), \(b\), \(c\) on these perpendiculars as the vertices of a second spherical triangle \(abc\), and from the vertices of the first triangle, taken in the proper order, drop spherical perpendiculars \(Ad\), \(Bd\), \(Cd\) to its sides \(bc\), \(ca\), \(ab\). These perpendiculars always meet at a point \(d\).'' And further:

II) ``A third spherical triangle \(a_1b_1c_1\) whose vertices are chosen on the same three original perpendiculars \(Daa_1\), \(Dbb_1\), \(Dcc_1\) will likewise have a corresponding point \(d_1\). The three points of intersection \(\alpha\), \(\beta\), \(\gamma\) of the three pairs of corresponding sides, namely the pairs of sides \(bc\) and \(b_1c_1\), \(ca\) and \(c_1a_1\), \(ab\) and \(a_1b_1\) of the second and third triangles, then always lie on a great circle \(\alpha\beta\gamma\); and

III) this great circle \(\alpha\beta\gamma\) is always perpendicular to the great circle \(dd_1\) through the two points \(d\), \(d_1\).''

\SecKey{I11-s3}3. \Sp{Theorem}. ``\Sp{If two} (irregular) \Sp{tetrahedra are so situated that, when perpendiculars are dropped from the vertices of one to the planes of the faces of the other taken in any order, these four perpendiculars meet at a point, then the four perpendiculars dropped in the corresponding order from the vertices of the second tetrahedron to the planes of the faces of the first always meet at a point as well.}'' Or:

I) ``From an arbitrarily chosen point \(E\), drop perpendiculars \(Ea\), \(Eb\), \(Ec\), \(Ed\) to the planes of the faces \(BCD\), \(CDA\), \(DAB\), \(ABC\) of a given tetrahedron \(ABCD\), choose any four points \(a\), \(b\), \(c\), \(d\) on these perpendiculars as the vertices of a second tetrahedron \(abcd\), and from the vertices \(A\), \(B\), \(C\), \(D\) of the first tetrahedron drop perpendiculars \(Ae\), \(Be\), \(Ce\), \(De\) to its face planes \(bcd\), \(cda\), \(dab\), \(abc\). These perpendiculars always meet at a point \(e\).'' And further:

II) ``If in the same way we choose four other points \(a_1\), \(b_1\), \(c_1\), \(d_1\) on the four original perpendiculars as the vertices of a third tetrahedron, \NFolio{S1}{159}it will have a corresponding point \(e_1\) in the same relation. The four lines of intersection \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of the four pairs of corresponding face planes of the second and third tetrahedra, namely the lines of intersection of the four pairs of face planes \(bcd\) and \(b_1c_1d_1\), \(cda\) and \(c_1d_1a_1\), \(dab\) and \(d_1a_1b_1\), \(abc\) and \(a_1b_1c_1\), then always lie in a plane \(\alpha\beta\gamma\delta\)\Fn{See p. 3, \Go{en-I11-s2}{No. 2}.}; and

III) this plane \(\alpha\beta\gamma\delta\) is always perpendicular to the line \(ee_1\) through the two points \(e\), \(e_1\).''

\SecKey{I11-s4}4. \Sp{Theorem}. ``Let any irregular polygon be such that one circle can be drawn \Sp{in} it and another \Sp{around} it. If the radii of the circles are denoted by \(r\), \(R\), and the distance between their centers by \(a\), we have

I) for a triangle (see Problem 3, p. 127),
\[R^{2}-a^{2}=2rR,\]

II) for a quadrilateral
\[(R^{2}-a^{2})^{2}=2r^{2}(R^{2}+a^{2}),\tag{1}\]
or
\[(R+r+a)(R+r-a)(R-r+a)(R-r-a)=r^{4},\tag{2}\]

III) for a pentagon
\[r(R-a)=(R+a)\sqrt{(R-r+a)(R-r-a)}+(R+a)\sqrt{(R-r-a)2R},\]

IV) for a hexagon
\[3(R^{2}-a^{2})^{4}=4r^{2}(R^{2}+a^{2})(R^{2}-a^{2})^{2}+16r^{4}a^{2}R^{2},\]

V) for an octagon
\[\begin{gathered}8r^{2}[(R^{2}-a^{2})^{2}-r^{2}(R^{2}+a^{2})]\{(R^{2}+a^{2})[(R^{2}-a^{2})^{4}+4r^{4}a^{2}R^{2}]-8r^{2}a^{2}R^{2}(R^{2}-a^{2})^{2}\}\\=[(R^{2}-a^{2})^{4}-4r^{4}a^{2}R^{2}]^{2}.\text{“}\end{gathered}.\]
''

\SecKey{I11-s5}5. \Sp{Theorem}. If any spherical quadrilateral is such that one circle can be drawn \Sp{in} it and another \Sp{around} it, then, if the spherical radii of the two circles are denoted by \(r\), \(R\), and the spherical distance between their poles by \(a\), we have the following equation:
\[[\cos^{2}(r+a)-\cos^{2}R][\cos^{2}(r-a)-\cos^{2}R]=\sin^{4}r\cos^{4}R,\tag{1}\]
or
\[\sin(R+r+a)\sin(R+r-a)\sin(R-r+a)\sin(R-r-a)=\sin^{4}r\cos^{4}R.\tag{2}\]

\SecKey{I11-s6}\NFolio{S1}{160}6. \Sp{Theorem}. Imagine a plane \(AB\) (\Go{en-fig-I11.2}{Fig. 2}) and an arbitrary sphere \(m\) in space. Let \(r\) denote the radius of this sphere and \(h\) the perpendicular \(mA\) from its center to the plane. Further, let \(m_1\) be any sphere that touches the plane and the sphere from the outside. Then there are infinitely many possible spheres that touch the plane and both spheres \(m\), \(m_1\) at once, such as the spheres \(\mu\), \(\mu_1\). Now imagine a chain of such spheres \(\mu_1\), \(\mu_2\), \(\mu_3\ldots\mu_x\), each touching the next in order, with its first member \(\mu_1\) chosen anywhere. If the chain is continued around the ring until we come back to its first member \(\mu_1\), the last sphere may touch not only the next-to-last but also the first \(\mu_1\). Whether this happens depends solely on the ratio of the two quantities \(r\), \(h\), and not at all on the size or position of the sphere \(m_1\) or on the position of the first member \(\mu_1\) of the chain. Specifically, the first sphere \(\mu_1\) of the chain is always touched as follows:
\[\begin{array}{rclcccl}\text{I)}&\text{the}&\text{third}&\mu_3&\text{touches,}&\text{when}&h=5r,\\\text{II)}&\text{-}&\text{fourth}&\mu_4&\text{-}&\text{-}&h=3r,\\\text{III)}&\text{-}&\text{fifth}&\mu_5&\text{-}&\text{-}&h^{2}-4hr-16r^{2}=0,\\\text{IV)}&\text{-}&\text{sixth}&\mu_6&\text{-}&\text{-}&h=r,\\\text{V)}&\text{-}&\text{eighth}&\mu_8&\text{-}&\text{-}&h^{2}-6hr+r^{2}=0.\end{array}\]

\Figs{\OneFig{I11.2}{2}}
\Center{u. s. w.}
\SecKey{I11-s7}7. \Sp{Theorem}. ``If four spheres are such that every two of them touch each other externally, there are always two definite other spheres \(m\), \(M\), each of which touches all four. Either \(\alpha\)) each touches them externally, or \(\beta\)) one touches them externally and the other touches them while enclosing them. If the radii of these two spheres \(m\), \(M\) are denoted by \(r\), \(R\), and the distance between their centers by \(a\), we always have
\[a^{2}=R^{2}+r^{2}+10rR,\tag{\(\alpha\)}\]
or
\[a^{2}=R^{2}+r^{2}-10rR.\text{“}.\tag{\(\beta\)}\]
''

\SecKey{I11-s8}8. \Sp{Theorem}. ``If \(r\), \(R\) are the radii and \(a\) is the distance between the centers of two spheres \(m\), \(M\), one inside the other, and if the three quantities satisfy the equation
\[a^{2}=R^{2}+r^{2}-6rR,\]
then 6 other spheres can be drawn in the space between the two spherical surfaces in an arbitrary way such that each touches 4 of the others and both spheres \(m\), \(M\). That is, if we imagine \NFolio{S1}{161}a sphere \(\mu_1\) anywhere in that intervening space, touching the spheres \(m\), \(M\), then four other spheres \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\) can be placed around it in an arbitrary way, each touching the next in order and each touching the first three spheres \(m\), \(M\), \(\mu_1\). Then there is always another possible sphere \(\mu_6\) that touches all six spheres \(m\), \(M\), \(\mu_2\), \(\mu_3\), \(\mu_4\), \(\mu_5\).''

\SecKey{I11-s9}9. \Sp{Theorem}. ``Let an arbitrary number of points \(A\), \(B\), \(C\), \(\ldots\) be given in arbitrary positions on a sphere, and suppose that another point \(P\) is to be found on it such that, when the cosines of the great-circle arcs \(AP\), \(BP\), \(CP\), \(\ldots\) joining this point to the given points are multiplied respectively by given numbers \(a\), \(b\), \(c\), \(\ldots\), the sum of these products equals a given quantity \(K\), that is,
\[a\cos AP+b\cos BP+c\cos CP+\cdots=K.\]
Then the locus of the point \(P\) is always the circumference of a circle. If the quantity \(K\) is taken \Sp{smaller} or \Sp{greater} while the points \(A\), \(B\), \(C\), \(\ldots\) remain fixed and the numbers \(a\), \(b\), \(c\), \(\ldots\) remain constant, the pole of the locus circle also remains unchanged; that is, the different locus circles so obtained are all parallel to one another.''

\SecKey{I11-s10}10. \Sp{Theorem}. ``Let any number \(n\) of arbitrary points be given in space and arrange them in any order. Draw the line \(A\) from the first point to the second; the line \(B\) from the midpoint of the line \(A\) to the third point; the line \(C\) from the point that cuts off the first third of the line \(B\), measured from its beginning, to the fourth point; the line \(D\) from the point that cuts off the first quarter of \(C\) to the fifth point; the line \(E\) from the point that cuts off the first fifth of \(D\) to the sixth point, etc. Then multiply the squares of these lines in order by the fractions
\[\frac{1}{2},\quad\frac{2}{3},\quad\frac{3}{4},\quad\frac{4}{5},\quad\frac{5}{6},\quad\ldots\quad\frac{n-1}{n}.\]
The sum of all these products, namely the sum
\[\frac{1}{2}A^{2}+\frac{2}{3}B^{2}+\frac{3}{4}C^{2}+\frac{4}{5}D^{2}+\frac{5}{6}E^{2}+\cdots+\frac{n-1}{n}Z^{2},\]
always has the same value, no matter in what order the given points are taken.''

\SecKey{I11-s11}11. \Sp{Theorem}. ``If \(a\), \(b\), \(c\), \(d\) are the sides and \(e\), \(f\) the diagonals of a spherical quadrilateral, and \(g\) is the great-circle arc that joins the midpoints of the two diagonals, then we always have
\[\cos a+\cos b+\cos c+\cos d=4\cos\frac{1}{2}e\cos\frac{1}{2}f\cos g.\text{“}.\]
''

\NFolio{S1}{162}(For a rectilinear quadrilateral we have, as is well known, the corresponding equation
\[a^{2}+b^{2}+c^{2}+d^{2}=e^{2}+f^{2}+4g^{2}.).\]
)

\SecKey{I11-s12}12. \Sp{Theorem}. ``If any two fixed lines are given in space, and two mutually perpendicular planes are moved so that each continues to pass through one of those lines, the line of intersection of the two planes describes a \Sp{simple hyperboloid} on which the two given lines also lie, \Sp{and which is intersected in a circle by every plane perpendicular to either one of these lines.}''

\selectlanguage{english}\frenchspacing
\UnitStart{I12}{No. 12}{12. On a Problem in Crelle’s Journal (1828)}
\Source{\emph{J.~reine angew. Math.} 3 (1828), pp.~201--204}
\PaperTitle{\NFolio{S1}{165}Remarks on a Problem in Crelle's Journal, vol. III, pp. 197--198.}
Mr. \Name{Clausen} treats the following problem in \Name{Crelle}'s Journal, vol. III, pp. 197--198:

1) ``In a triangle \(ABC\) (\Go{en-fig-I12.1}{Fig. 1}), let
\[AF=k\cdot AB,\quad BD=k\cdot BC,\quad CE=k\cdot CA.\]
Find the areas of the various triangles (and quadrilaterals) formed by the intersections of the lines \(AD\), \(BE\), \(CF\).''

\Figs{\OneFig{I12.1}{1}}
This problem belongs to a class of elementary problems to which the \Name{Pestalozzi} school paid close attention for their various merits in teaching. The director of the trade school in Berlin, Mr. \Name{Kloeden}, in particular, has developed them extensively and uses them with the greatest success in his teaching. By this elementary method the problem above can be solved without the aid of trigonometric functions. It can also be stated more generally, so that the problem above appears as just one case, as follows:

2) ``Let the sides of the given triangle \(ABC\) (\Go{en-fig-I12.1}{Fig. 1}) be divided in any way, for example so that
\[AF=\alpha\cdot AB;\quad BD=\beta\cdot BC;\quad CE=\gamma\cdot CA.\]
Find the area of each of the seven pieces into which the triangle is divided by the three lines \(AD\), \(BE\), \(CF\).''

If the line \(EG\) is parallel to \(AB\), then
\[CE:CA=EG:AF,\]
so
\[EG=\gamma\cdot AF=\gamma\frac{\alpha}{1-\alpha}BF,\]
and since for the same reasons
\[EG:BF=EH:HB,\]
we likewise have
\[EH=\gamma\frac{\alpha}{1-\alpha}HB,\]
\NFolio{S1}{166}and hence
\[EB = EH+HB = \left(1+\gamma\frac{\alpha}{1-\alpha}\right)HB = \frac{1-\alpha+\alpha\gamma}{1-\alpha}HB.\]
Consequently
\[\frac{EH}{EB} = \frac{\alpha\gamma}{1-\alpha+\alpha\gamma},\]
and since the triangles \(c\) and \(CEB\) are in the ratio of their bases \(EH\), \(EB\), we have
\[c = \frac{\alpha\gamma}{1-\alpha+\alpha\gamma}CEB.\]

Now if we denote the area of the given triangle by \(\triangle\), then
\[CEB = \gamma\cdot \triangle,\]
and hence
\[c = \frac{\alpha\gamma^{2}}{1-\alpha+\alpha\gamma}\triangle. \tag{1}\]
In the same way we have
\[b = \frac{\gamma\beta^{2}}{1-\gamma+\gamma\beta}\triangle \tag{2}\]
and
\[a = \frac{\beta\alpha^{2}}{1-\beta+\beta\alpha}\triangle. \tag{3}\]

Since, for example, the quadrilateral has area
\[d = AFC-c-a,\]
we have further (since \(AFC\) equals \(\alpha\triangle\))
\[d = \alpha\left(1-\frac{\gamma^{2}}{1-\alpha+\alpha\gamma}-\frac{\beta\alpha}{1-\beta+\beta\alpha}\right)\triangle, \tag{4}\]
and likewise
\[e = \beta\left(1-\frac{\alpha^{2}}{1-\beta+\beta\alpha}-\frac{\gamma\beta}{1-\gamma+\gamma\beta}\right)\triangle \tag{5}\]
and
\[f = \gamma\left(1-\frac{\beta^{2}}{1-\gamma+\gamma\beta}-\frac{\alpha\gamma}{1-\alpha+\alpha\gamma}\right)\triangle. \tag{6}\]

Finally the triangle has area
\[g = \triangle-AFC-BDA-CEB+a+b+c,\]
and hence
\[\left\{\begin{aligned} g &= \left(1-\alpha-\beta-\gamma+\frac{\beta\alpha^{2}}{1-\beta+\beta\alpha}+\frac{\gamma\beta^{2}}{1-\gamma+\gamma\beta}+\frac{\alpha\gamma^{2}}{1-\alpha+\alpha\gamma}\right)\triangle \\ &= \left(1-\frac{(1-\alpha)\gamma}{1-\alpha+\alpha\gamma}-\frac{(1-\beta)\alpha}{1-\beta+\alpha\beta}-\frac{(1-\gamma)\beta}{1-\gamma+\beta\gamma}\right)\triangle. \end{aligned}\right. \tag{7}\]

If the three lines \(AD\), \(BE\), \(CF\) meet at a point, then \(g = 0\), and so for this case we have the condition
\[\frac{(1-\alpha)\gamma}{1-\alpha+\alpha\gamma}+\frac{(1-\beta)\alpha}{1-\beta+\alpha\beta}+\frac{(1-\gamma)\beta}{1-\gamma+\beta\gamma} = 1, \tag{8}\]
\NFolio{S1}{167}or equivalently
\[\alpha\beta\gamma = (1-\alpha)(1-\beta)(1-\gamma). \tag{9}\]

3) The proposition cited follows from the preceding one if we set
\[\alpha = \beta = \gamma.\]
For this special case we have
\[a = b = c = \frac{\alpha^{3}}{1-\alpha+\alpha^{2}}\triangle \quad ((1), (2), (3)) \tag{10}\]
\[d = e = f = \frac{\alpha(1-\alpha-\alpha^{2})}{1-\alpha+\alpha^{2}}\triangle \quad ((4), (5), (6)) \tag{11}\]
\[\left\{\begin{aligned} g &= \left(1-3\alpha+3\frac{\alpha^{3}}{1-\alpha+\alpha^{2}}\right)\triangle \quad (7) \\ &= \frac{1-4\alpha+4\alpha^{2}}{1-\alpha+\alpha^{2}}\triangle. \end{aligned}\right. \tag{12}\]

\ShortRule
4) Recently, in vol. XVIII of Mr. \Name{Gergonne}'s \emph{Annales de Mathématiques}, some problems were investigated that are similar to the foregoing and can be solved just as easily. I will give the principal results here.

If inside a triangle we draw three lines parallel to its sides\Fn{If instead of drawing three lines parallel to the sides we drew them so as to intersect the sides in any given ratios, that case would include both the present case and the one above as special cases, and could easily be solved in the same way as the latter.}, dividing its area into seven pieces, namely a triangle \(\triangle\) similar to the given triangle and similarly situated, three parallelograms \(a\), \(b\), \(c\), and three trapezoids \(\alpha\), \(\beta\), \(\gamma\) lying respectively opposite them, then Mr. \Name{Vallès} finds the following equations:
\[\left\{\begin{aligned} a &= 2(\sqrt{\triangle+\beta}-\sqrt{\triangle})(\sqrt{\triangle+\gamma}-\sqrt{\triangle}), \\ b &= 2(\sqrt{\triangle+\gamma}-\sqrt{\triangle})(\sqrt{\triangle+\alpha}-\sqrt{\triangle}), \\ c &= 2(\sqrt{\triangle+\alpha}-\sqrt{\triangle})(\sqrt{\triangle+\beta}-\sqrt{\triangle}), \end{aligned}\right. \tag{1}\]
\[\left\{\begin{aligned} 2a\alpha &= bc+2\sqrt{2abc\triangle}, \\ 2b\beta &= ca+2\sqrt{2abc\triangle}, \\ 2c\gamma &= ab+2\sqrt{2abc\triangle}, \end{aligned}\right. \tag{2}\]
\[4(\sqrt{\triangle+\alpha}-\sqrt{\triangle})(\sqrt{\triangle+\beta}-\sqrt{\triangle})(\sqrt{\triangle+\gamma}-\sqrt{\triangle}) = \sqrt{2abc} \tag{3}\]
\[a(\sqrt{\triangle+\alpha}-\sqrt{\triangle}) = b(\sqrt{\triangle+\beta}-\sqrt{\triangle}) = c(\sqrt{\triangle+\gamma}-\sqrt{\triangle}) \tag{4}\]
\[2a\alpha-bc = 2b\beta-ca = 2c\gamma-ab. \tag{5}\]

\NFolio{S1}{168}If we set \(\triangle\) equal to \(0\), that is, if we suppose the three lines meet at a point, we have, for example,
\[a^{2} = 4\beta\gamma; \quad b^{2} = 4\gamma\alpha; \quad c^{2} = 4\alpha\beta \tag{6}\]
and
\[abc = 8\alpha\beta\gamma. \tag{7}\]

If in the same way we draw four planes inside a triangular pyramid parallel to its faces so that the pyramid is divided into 15 parts, namely 1) a pyramid \(p\) similar to the given one and similarly situated; 2) four parallelepipeds \(a\), \(b\), \(c\), \(d\); 3) four triangular pyramids opposite the latter respectively and truncated parallel to their bases, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); and finally 4) six truncated parallelepipeds that we will denote by \([ab]\), \([ac]\), \([ad]\), \([bc]\), \([bd]\), \([cd]\) according to their positions between the parallelepipeds (2), then we have:
\[\left\{\begin{aligned} & a = 6(\sqrt[3]{p+\beta}-\sqrt[3]{p})(\sqrt[3]{p+\gamma}-\sqrt[3]{p})(\sqrt[3]{p+\delta}-\sqrt[3]{p}), \\ & \text{for } b, c, d \text{ similarly.} \end{aligned}\right. \tag{I}\]
\[\left\{\begin{aligned} & [ab] = 3(\sqrt[3]{p+\gamma}-\sqrt[3]{p})(\sqrt[3]{p+\delta}-\sqrt[3]{p})(\sqrt[3]{p+\gamma}+\sqrt[3]{p+\delta}), \\ & \text{for } [ac], [ad], \ldots \text{ similarly.} \end{aligned}\right. \tag{II}\]
\[\left\{\begin{aligned} & 12a^{2}\alpha = 2bcd+6\sqrt[3]{6a^{2}b^{2}c^{2}d^{2}p}+6a\sqrt[3]{36abcdp^{2}}, \\ & \text{for } \beta, \gamma, \delta \text{ similarly. From this we find } \alpha, \beta, \gamma, \delta. \end{aligned}\right. \tag{III}\]
\[\left\{\begin{aligned} & 2ab[cd] = cd(a+b)+2\sqrt[3]{6a^{2}b^{2}c^{2}d^{2}p}, \\ & \text{for } [ab], [ac], \ldots \text{ similarly.} \end{aligned}\right. \tag{IV}\]
\[\left\{\begin{aligned} & 36(\sqrt[3]{p+\alpha}-\sqrt[3]{p})(\sqrt[3]{p+\beta}-\sqrt[3]{p})(\sqrt[3]{p+\gamma}-\sqrt[3]{p})(\sqrt[3]{p+\delta}-\sqrt[3]{p}) \\ & \quad = \sqrt[3]{36abcd}. \end{aligned}\right. \tag{V}\]
\[\left\{\begin{aligned} & a(\sqrt[3]{p+\alpha}-\sqrt[3]{p}) = b(\sqrt[3]{p+\beta}-\sqrt[3]{p}) = c(\sqrt[3]{p+\gamma}-\sqrt[3]{p}) \\ & \quad = d(\sqrt[3]{p+\delta}-\sqrt[3]{p}). \end{aligned}\right. \tag{VI}\]
\[ab[cd]+cd[ab] = ac[bd]+bd[ac] = ad[bc]+bc[ad]. \tag{VII}\]

If we set \(p\) equal to \(0\), that is, if we suppose the four planes meet at a point, so that \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) become pyramids similar to the given one, we have, for example:
\[a^{3} = 216\beta\gamma\delta; \quad b^{3} = 216\alpha\gamma\delta; \quad c^{3} = 216\alpha\beta\delta; \quad d^{3} = 216\alpha\beta\gamma. \tag{VIII}\]
\[[ab] = 3(\sqrt[3]{\gamma}+\sqrt[3]{\delta})\sqrt[3]{\gamma\delta}, \quad \text{similarly for the others.} \tag{IX}\]
\[abcd = 1296\alpha\beta\gamma\delta. \tag{X}\]
\[6a^{2}\alpha = bcd; \quad 6b^{2}\beta = acd; \quad \text{etc.} \tag{XI}\]
\[a^{3}\alpha = b^{3}\beta = c^{3}\gamma = d^{3}\delta. \tag{XII}\]

\selectlanguage{english}\frenchspacing
\UnitStart{I13}{No. 13}{13. On a Paper in Crelle’s Journal (1828)}
\Source{\emph{J.~reine angew. Math.} 3 (1828), pp.~205--206}
\PaperTitle{\NFolio{S1}{171}Remarks on a Paper in Crelle's Journal, vol. III, pp. 199--200.}
An unnamed author has proved the following theorem in \Name{Crelle}'s Journal, vol. III, pp. 199--200:

``\Sp{All surfaces of the second order that pass through seven vertices of an eight-vertex solid bounded by six planes} (\emph{Hexaëdre-Octogone}\Qm{14}\Qt{14}{``six-faced, eight-vertex solid''}) \Sp{also pass through the eighth vertex of that solid.}''

From this theorem one infers the following analogous theorem, namely:

``\Sp{That every surface of the second order that touches seven faces of a six-vertex solid bounded by eight planes also touches the eighth face.}''

For by a certain rule that the French geometers call ``\emph{théorie des polaires réciproques}''\Qm{15}\Qt{15}{``theory of reciprocal polars''} (which I will discuss elsewhere), and by which one infers the duality of such theorems, this theorem too follows directly from the first. But it can also be derived from the first as follows.

Four faces meet at each vertex of the solid in question. Let the faces that meet at any one vertex be denoted in order by \(A_1\), \(A_2\), \(A_3\), \(A_4\), and the faces opposite them by \(A_5\), \(A_6\), \(A_7\), \(A_8\). The vertices of the solid can thus be denoted, according to the faces that meet at them, by \(E(1234)\), \(E(1278)\), \(E(2358)\), \(E(3465)\), \(E(4176)\), \(E(5678)\). Finally, let \(p_1\), \(p_2\), \(p_3\), \(p_4\), \(p_5\), \(p_6\), \(p_7\) be the points at which any surface \(F\) of the second order touches, for example, the seven faces \(A_1\), \(A_2\), \(A_3\), \(A_4\), \(A_5\), \(A_6\), \(A_7\).

We know that the points of contact of all planes that pass through one and the same point and touch a surface of the second order are confined to the circumference of a conic section, and that \NFolio{S1}{172}conversely all planes whose points of contact with a surface of the second order are confined to a conic section meet at one and the same point.

It follows, then, from the vertices \(E(1234)\), \(E(3465)\), \(E(4176)\) that the four points \(p_1\), \(p_2\), \(p_3\), \(p_4\), the four \(p_3\), \(p_4\), \(p_6\), \(p_5\), and the four \(p_4\), \(p_1\), \(p_7\), \(p_6\) each lie in a plane (in a plane section of the surface \(F\)). By the theorem cited above, there is therefore a definite eighth point \(p_8\) that also lies on the surface \(F\), and that lies in a plane section of the surface with each of the three triples \(p_1\), \(p_2\), \(p_7\); \(p_2\), \(p_3\), \(p_5\); and \(p_5\), \(p_6\), \(p_7\). From this last fact it follows in turn, by the preceding lemma, that the tangent plane to the surface \(F\) at \(p_8\) must pass through the point of intersection of the three planes \(A_1\), \(A_2\), \(A_7\), as well as through those of \(A_2\), \(A_3\), \(A_5\) and \(A_5\), \(A_6\), \(A_7\). That is, it must pass through the vertices \(E(1278)\), \(E(2358)\), \(E(5678)\), so it coincides with the face \(A_8\), and consequently this face \(A_8\) too is touched by the surface \(F\), as was to be proved.

I will take this opportunity to mention two more interesting theorems, which Mr. \Name{Bobillier} proved in vol. XVII of Mr. \Name{Gergonne}'s mathematical annals by a very simple calculation, skillfully carried out, namely:

I. ``\Sp{The centers of all surfaces of the second order that touch seven given planes lie in a definite plane.}''

II. ``\Sp{The centers of all surfaces of the second order that touch eight given planes lie on a definite line.}''

In a later paper by the same author (vol. XVIII, p. 253) these theorems follow as very special cases of more general theorems on algebraic surfaces of all orders. Mr. \Name{Bobillier}'s investigations are preceded by a memoir by Mr. \Name{Gergonne}, entitled ``\emph{Recherches sur quelques lois générales qui régissent les lignes et surfaces algébriques de tous les ordres}''\Qm{16}\Qt{16}{``Investigations into Some General Laws That Govern Algebraic Lines and Surfaces of All Orders''} (vol. XVII, pp. 214 and 229). Owing to their generality and simplicity, these works are of great interest for the skillful analytic treatment of geometric subjects, and they therefore deserve special attention.

\selectlanguage{english}\frenchspacing
\UnitStart{I14}{No. 14}{14. Problems and Theorems Proposed (1828)}
\Source{\emph{J.~reine angew. Math.} 3 (1828), pp.~207--212}
\PaperTitle{\NFolio{S1}{175}Proposed Problems and Theorems.}
\SecKey{I14-s1}1. \Sp{Theorem.} If for brevity we write
\[z(z+1)(z+2)\ldots(z+r-1) = z^{r|1},\]
we have the following expressions for the sum of powers of the natural numbers with the same exponent\Fn{Professor \Name{Schweins} gives \Sp{eleven} different ways of summing this series in his Analysis; the present way of summing it, too, follows from the very general method of summation that the ingenious author uses there.}:
\[\left\{\begin{aligned} & \quad 1^{2n+1}+2^{2n+1}+3^{2n+1}+\cdots+x^{2n+1} = {}^{1}\Sigma x^{2n+1} \\ & = \frac{1}{2n+2}(x-n)^{2n+2|1}+\frac{1}{2n}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n|1} \\ & +\frac{1}{2n-2}[1^{2}\cdot 1^{2}+1^{2}\cdot 2^{2}+1^{2}\cdot 3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n-2|1} \\ & +\frac{1}{2n-4}[1^{2}\cdot 1^{2}\cdot 1^{2}+1^{2}\cdot 1^{2}\cdot 2^{2}+\cdots+(n-2)^{2}(n-2)^{2}(n-2)^{2}](x-n+3)^{2n-4|1} \\ & + \cdots \\ & +\frac{1}{4}[(1^{2})^{n-1}+(1^{2})^{n-2}\cdot (2^{2})^{1}+(1^{2})^{n-3}(2^{2})^{2}+\cdots+(2^{2})^{n-1}](x-1)^{4|1}+\frac{1}{2}(1^{2})^{n}x^{2|1}; \end{aligned}\right. \tag{I}\]
and
\[\left\{\begin{aligned} & \quad 1^{2n+2}+2^{2n+2}+3^{2n+2}+\cdots+x^{2n+2} = {}^{1}\Sigma x^{2n+2} \\ & = \frac{2x+1}{2}\left\{\frac{1}{2n+3}(x-n)^{2n+2|1}+\frac{1}{2n+1}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n|1}\right. \\ & \quad +\frac{1}{2n-1}[1^{2}\cdot 1^{2}+1^{2}\cdot 2^{2}+1^{2}\cdot 3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n-2|1} \\ & \quad + \cdots \\ & \quad +\frac{1}{5}[(1^{2})^{n-1}+(1^{2})^{n-2}(2^{2})^{1}+(1^{2})^{n-3}(2^{2})^{2}+\cdots+(2^{2})^{n-1}](x-1)^{4|1} \\ & \quad \left.+\frac{1}{3}(1^{2})^{n}(x)^{2|1}\right\}. \end{aligned}\right. \tag{II}\]

\NFolio{S1}{176}If we form new series of sums from the given series (I) and (II), then for the sum of the \(r^{\text{th}}\) derived series we have:
\[\left\{\begin{aligned} & \quad {}^{r}\Sigma x^{2n+1} \\ & = \frac{1}{(2n+2)^{r|1}}(x-n)^{2n+r+1|1}+\frac{1}{(2n)^{r|1}}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n+r-1|1} \\ & +\frac{1}{(2n-2)^{r|1}}[1^{2}\cdot 1^{2}+1^{2}\cdot 2^{2}+1^{2}\cdot 3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n+r-3|1} \\ & + \cdots \\ & +\frac{1}{(4)^{r|1}}[(1^{2})^{n-1}+(1^{2})^{n-2}\cdot (2^{2})^{1}+\cdots+(2^{2})^{n-1}](x-1)^{r+3|1}+\frac{1}{(2)^{r|1}}(1^{2})^{n}x^{r+1|1}; \end{aligned}\right. \tag{III}\]
and
\[\left\{\begin{aligned} & \quad {}^{r}\Sigma x^{2n+2} \\ & = \frac{2x+r}{2}\left\{\frac{1}{(2n+3)^{r|1}}(x-n)^{2n+r+1|1}+\frac{1}{(2n+1)^{r|1}}[1^{2}+2^{2}+3^{2}+\cdots+n^{2}](x-n+1)^{2n+r-1|1}\right. \\ & +\frac{1}{(2n-1)^{r|1}}[1^{2}\cdot 1^{2}+1^{2}\cdot 2^{2}+1^{2}\cdot 3^{2}+\cdots+(n-1)^{2}(n-1)^{2}](x-n+2)^{2n+r-3|1} \\ & + \cdots \\ & \left.+\frac{1}{(5)^{r|1}}[(1^{2})^{n-1}+(1^{2})^{n-2}\cdot (2^{2})^{1}+\cdots+(2^{2})^{n-1}](x-1)^{r+3|1}+\frac{1}{(3)^{r|1}}(1^{2})^{n}x^{r+1|1}\right\}. \end{aligned}\right. \tag{IV}\]

The quantities \(n\), \(r\) are assumed to be positive integers.

\SecKey{I14-s2}2. \Sp{Theorem.} ``Draw chords in a given circle, all parallel, and describe a circle on each chord as diameter. Then every one of these circles (including the given circle) is enclosed by a definite ellipse and touched by it at two points. The ellipse has as its minor axis the diameter \(AB\) of the given circle parallel to the chords, and the square of its minor axis is exactly half the square of its major axis. Those circles, however, whose diameters are less than \(AB\sqrt{\frac{1}{2}}\) lie inside the ellipse without touching it.''

\SecKey{I14-s3}3. \Sp{Theorem.} ``If any line \(AB\) is drawn to meet a pair of opposite edges of a given triangular pyramid, and through any point \(P\) of this line \(AB\) two other lines \(CD\), \(EF\) are drawn to meet respectively the other two pairs of opposite edges, then the plane of the latter lines \(CD\), \(EF\) always passes through a definite line \(A_1B_1\) that also meets the first pair of edges, however the point \(P\) may move along the fixed line \(AB\)''; and further: ``If any plane is passed through \(AB\), and its points of intersection with the second and third pairs of edges are called \(C_1\), \(D_1\) and \(E_1\), \(F_1\), then the point of intersection of the lines \(C_1D_1\), \(E_1F_1\) always lies on the line \(A_1B_1\), however the plane may turn about the fixed line \(AB\).''

\SecKey{I14-s4}\NFolio{S1}{177}4. \Sp{Theorem.} ``If any six points \(A\), \(B\), \(C\), \(D\), \(E\), \(F\) (\Go{en-fig-I14.1}{Fig. 1}) are taken on the circumference of a conic section, they can be regarded in three ways as lying opposite one another in groups of three, namely \(A\), \(B\), \(C\) and \(F\), \(E\), \(D\); \(B\), \(C\), \(D\) and \(A\), \(F\), \(E\); \(C\), \(D\), \(E\) and \(B\), \(A\), \(F\). In each case, if they are taken in pairs as they lie opposite one another, they determine three quadrilaterals, for example in the first case \(ABEF\), \(ACDF\), \(BCDE\). The points of intersection (\(G\), \(H\), \(I\)) of the diagonals of these three quadrilaterals lie on one line (\(GHI\)), and the three lines \(GHI\), \(KLM\), \(NOP\) that arise in this way meet at a single point \(Q\).''

\Figs{\OneFig{I14.1}{1}}
This theorem is only part of a more comprehensive theorem.

\SecKey{I14-s5}5. \Sp{Theorem.} If all possible diagonals are drawn in a convex polygon and all the sides are extended, so that all these lines intersect one another in pairs wherever possible, then in general there are exactly half as many points of intersection inside the polygon as outside. In a 20-gon, for example, there are 4845 inside and 9690 outside.

\SecKey{I14-s6}6. \Sp{Theorem.} As is well known, the sides of a triangle or their extensions can be touched by four circles. If the triangle is right-angled, the radius of the circle beyond the hypotenuse is as great as the sum of the radii of the other three circles. Further, in the familiar Pythagorean triangle whose sides, measured in a given unit of length, are 3, 4, 5, the radii of those circles, measured in the same unit, are 1, 2, 3, 6.

\SecKey{I14-s7}7. \Sp{Theorem.} Let \(A\), \(B\), \(C\) be the three circles each of which touches one side of a given triangle and the extensions of the other two (sides), and describe three other circles \(a\), \(b\), \(c\) so that each touches two of the first three externally and the third internally (enclosing it). Then the last three circles meet at a definite point \(P\), and the lines joining this point to the centers of the first three circles are perpendicular to the respective sides of the triangle.

\SecKey{I14-s8}8. \Sp{Theorem.} Let \(A\), \(B\), \(C\), \(D\) be the four spheres each of which touches one face of a given triangular pyramid and the extensions of the other three, and describe four other spheres \(a\), \(b\), \(c\), \(d\) so that each touches three of the first four externally and the fourth internally. Then the last four spheres meet at a definite point \(P\), and the lines joining this point to the centers of the first four spheres (\(A\), \(B\), \(C\), \(D\)) are perpendicular to the respective faces of the pyramid.

This theorem and the preceding one are only parts of more comprehensive theorems.

\SecKey{I14-s9}\NFolio{S1}{178}9. \Sp{Theorem.} Let \(M_2\), \(M_1\) (\Go{en-fig-I14.2}{Fig. 2}) be any two circles with diameters \(AB\), \(CD\); let \(EF\) be their line of equal powers (see p. 23), and \(M\) the midpoint of their greatest distance \(AD\) from one another. If we describe any circle \(M\), that is, \(GHI\) or \(G_1H_1I_1\), and then two other circles \(m_2\), \(m_1\) so that both lie inside the circle \(M\) or both outside it, and touch it, and also touch the line \(EF\) and the given circles \(M_2\), \(M_1\), respectively, then the two circles \(m_2\), \(m_1\) are always equal to one another\Fn{\Name{Archimedes} proved the special case of this theorem in which the given circles \(M_2\), \(M_1\) touch one another at (\(B\), \(C\)), and in which \(AD\) is taken as the diameter of the circle \(M\). An Arabic scholiast, \emph{al-Qūhī}, generalized Archimedes' theorem far enough to remove the first restriction (see \Name{Archimedes} Werke, translated by \Name{Nizze}, p. 256, Lemma 5). In the latter case the following special property holds: ``If \(K\) (\Go{en-fig-I14.3}{Fig. 3}) is the external center of similitude of the given circles \(M_2\), \(M_1\), then both the circle \(m\) whose diameter is \(MK\) and the circle \(M(G_1H_1I_1)\) that touches the external common tangent \(KN_1N_2\) of the given circles touch the two circles \(m_2\), \(m_1\).''}.

\Figs{\OneFig{I14.2}{2}\FigGap \OneFig{I14.3}{3}}
\SecKey{I14-s10}10. \Sp{Theorem.} Three infinite lines enclosing a triangle \(ABC\) divide the plane in which they lie into \Sp{seven} parts: the region \(E\) of the triangle, three angular regions \(E_1\), \(E_2\), \(E_3\), and three regions \(H_1\), \(H_2\), \(H_3\) lying beyond the sides of the triangle. If from the vertices of the triangle we draw three lines \(APA_2\), \(BPB_2\), \(CPC_2\) through any point \(P\) to meet the opposite sides at \(A_2\), \(B_2\), \(C_2\), then these three points \(A_2\), \(B_2\), \(C_2\) always lie on a conic section together with the midpoints \(A_1\), \(B_1\), \(C_1\) of the sides. This conic section is an ellipse, a hyperbola, or a parabola, according as the point \(P\) lies in one of the four regions \(E\), \(E_1\), \(E_2\), \(E_3\), lies in one of the three regions \(H_1\), \(H_2\), \(H_3\), or is infinitely distant. In the last case the lines \(AA_2\), \(BB_2\), \(CC_2\) are parallel.

This theorem is a special case of a more general theorem. There is also a theorem opposite to this one.

\SecKey{I14-s11}11. \Sp{Theorem.} If the sides of any triangle touch a given parabola, the three lines joining the points of contact to the opposite vertices meet at a point \(P\). The centers of gravity of all triangles to which one and the same point \(P\) belongs in this way lie on a definite line, and the ellipses circumscribed about the triangles, with their respective centers of gravity as centers, are similar, similarly situated, and intersect one another at the point \(P\).''

\SecKey{I14-s12}12. \Sp{Theorem.} Circumscribe any conic section about a given triangle \(ABC\) (\Go{en-fig-I14.4}{Fig. 4}), and draw from the vertices of the former through \NFolio{S1}{179}any point \(D\) on the circumference of the latter the lines \(ADA_1\), \(BDB_1\), \(CDC_1\), which meet the opposite sides at \(A_1\), \(B_1\), \(C_1\). Then the three points \(\alpha\), \(\beta\), \(\gamma\) at which the corresponding sides of the two triangles \(ABC\), \(A_1B_1C_1\) intersect always lie on a line, \Sp{and this line \(\alpha\beta\gamma\) always passes through a definite fixed point \(Q\)}; if we further draw from the vertices of the given triangle \(ABC\) through the midpoints \(a\), \(b\), \(c\) of the sides of the triangle \(A_1B_1C_1\) the lines \(Aa\), \(Bb\), \(Cc\), these always meet at a point \(P\), \Sp{and the locus of this point is a definite line.}

\Figs{\OneFig{I14.4}{4}}
\SecKey{I14-s13}13. \Sp{Theorem.} Describe any conic section \(DEF\) (\Go{en-fig-I14.5}{Fig. 5}) touching the sides of a given triangle, draw any tangent \(A_1B_1C_1\) to it, meeting the sides of the triangle at \(A_1\), \(B_1\), \(C_1\), and draw the lines \(AA_1\), \(BB_1\), \(CC_1\), which form the triangle \(\alpha\beta\gamma\). Then the three lines \(A\alpha\), \(B\beta\), \(C\gamma\) always meet at a point \(Q\), \Sp{and the locus of this point is a definite line}; if we further draw from the vertices of the triangle \(\alpha\beta\gamma\) through the midpoints \(a\), \(b\), \(c\) of the sides of the given triangle \(ABC\) the lines \(\alpha a\), \(\beta b\), \(\gamma c\), these meet at a point \(P\), and the locus of this point is a definite conic section passing through the three points of contact \(D\), \(E\), \(F\).

\Figs{\OneFig{I14.5}{5}}
\SecKey{I14-s14}14. \Sp{Theorem.} If we cut the three diagonals \(AB\), \(CD\), \(EF\) of a given complete quadrilateral formed by the four lines \(AE\), \(AF\), \(ED\), \(CF\) (\Go{en-fig-I14.6}{Fig. 6}) with any line \(ace\) (or \(bdf\)) at the points \(a\), \(c\), \(e\) (or \(b\), \(d\), \(f\)), and then find on each diagonal the \Sp{corresponding} harmonic point \(b\), \(d\), \(f\) (or \(a\), \(c\), \(e\)), that is, so that, for example,
\[Aa:aB = Ab:Bb,\]
then these three new points always lie on a line \(bdf\) (or \(ace\)). If the cutting line \(ace\) turns about any point \(P\), the corresponding (harmonic) line \(bdf\) moves so that it always touches a definite conic section that is also touched by the three diagonals \(AB\), \(CD\), \(EF\); and conversely.

\Figs{\OneFig{I14.6}{6}}
\SecKey{I14-s15}15. \Sp{Theorem.} A complete quadrangle formed by four points \(A\), \(B\), \(C\), \(D\) (\Go{en-fig-I14.7}{Fig. 7}) has three pairs of opposite sides (or diagonals), \(AB\) and \(CD\), \(AC\) and \(DB\), \(AD\) and \(CB\), which meet at the points \(a\), \(b\), \(c\), respectively. If from any point \(p\) we draw the lines \(pa\), \(pb\), \(pc\) to those points \(a\), \(b\), \(c\) and then determine at each point (\(a\), \(b\), \(c\)) the corresponding fourth harmonic line \(aq\), \(bq\), \(cq\), that is, a line such that the four lines through the same point (for example, \(aA\), \(ap\), \(aD\), \(aq\)) form a harmonic \NFolio{S1}{180}system (so that they divide harmonically every line they intersect), then these three lines \(aq\), \(bq\), \(cq\) always meet at a point \(q\). If the point \(p\) moves along any line, the point \(q\) describes a conic section that always passes through the three points \(a\), \(b\), \(c\); and conversely.

\Figs{\OneFig{I14.7}{7}}
\SecKey{I14-s16}16. \Sp{Problem.} Find a relation among the radii of five spheres, any two of which touch. (See pp. 61, 62.)

\SecKey{I14-s17}17. \Sp{Problem.} If four given points in a plane lie so that all conic sections passing through them are hyperbolas [as do, for example, the points \(A\), \(E\), \(F\), \(B\) (\Go{en-fig-I14.6}{Fig. 6})], then of all these hyperbolas find the one that departs most from the equilateral hyperbola.

\selectlanguage{english}\frenchspacing
\UnitStart{I15}{No. 15}{15. Proofs of Some Theorems (1828)}
\Source{\emph{Annales de Math\'ematiques} 19 (1828), pp.~1--8}
\PaperTitle{\NFolio{S1}{183}Proof of Some Theorems in Geometry}
\Head{\SecKey{I15-s1}§ 1.}
1. It is generally known that if, through any point \(P\) in the plane of a triangle \(ABC\) and through its vertices, we draw three lines \(AP\), \(BP\), \(CP\) meeting the lines of the sides \(BC\), \(CA\), \(AB\) of the triangle at \(A'\), \(B'\), \(C'\), respectively, we will have the equation
\[AB'\cdot BC'\cdot CA' = BA'\cdot CB'\cdot AC';\]
and that, conversely, if three points \(A'\), \(B'\), \(C'\) lie on the lines of the sides of a triangle \(ABC\) in such a way that this equation holds, the lines \(AA'\), \(BB'\), \(CC'\) will concur at a single point \(P\), provided, however (Annales, vol. XVII, p. 144), that an odd number of these points lie on the sides of the triangle themselves and not on their extensions. We know that otherwise the three points \(A'\), \(B'\), \(C'\) would lie on a single line.

\SecKey{I15-s2}2. Draw a circle through the three points \(A'\), \(B'\), \(C'\), meeting the lines of the sides \(BC\), \(CA\), \(AB\) again at \(A''\), \(B''\), \(C''\). By the property of chords or secants through a common point we have
\[\begin{aligned} AB'\cdot AB'' &= AC'\cdot AC'', \\ BC'\cdot BC'' &= BA'\cdot BA'', \\ CA'\cdot CA'' &= CB'\cdot CB''; \end{aligned}\]
multiplying the corresponding sides of these equations and simplifying by means of the preceding equation (1), we get
\[AB''\cdot BC''\cdot CA'' = BA''\cdot CB''\cdot AC'';\]
this proves, by (1), that the lines \(AA''\), \(BB''\), \(CC''\) also concur at a single point \(P'\).

\SecKey{I15-s3}3. Because this property is projective in nature, it will hold equally well if we substitute any curve of the second \NFolio{S1}{184}order for the circle. Then, by appealing to the theory of reciprocal polars, we obtain the following two theorems:

\begin{Facing}
\Sp{Theorem.} Let the three vertices of a triangle be \(A\), \(B\), \(C\), and let \(P\) be any point in its plane. If \(A'\), \(B'\), \(C'\) are the points where the lines \(AP\), \(BP\), \(CP\) meet the lines of the sides \(BC\), \(CA\), \(AB\), respectively, and if a curve of the second order is drawn through these three points \(A'\), \(B'\), \(C'\), meeting the same sides again at \(A''\), \(B''\), \(C''\), respectively, the lines \(AA''\), \(BB''\), \(CC''\) will likewise all concur at a single point \(P'\)\FnM{en17}.

And conversely, if two points \(P\), \(P'\) are taken arbitrarily in the plane of a triangle whose vertices are \(A\), \(B\), \(C\), and we draw the lines \(AP\) and \(AP'\), \(BP\) and \(BP'\), \(CP\) and \(CP'\), meeting the lines of the sides \(BC\), \(CA\), \(AB\) at \(A'\) and \(A''\), \(B'\) and \(B''\), \(C'\) and \(C''\), respectively, these six points will lie on a single curve of the second order.

\Across
\Sp{Theorem.} Let the three sides of a triangle be \(A\), \(B\), \(C\), and let \(P\) be any line drawn in its plane. If \(A'\), \(B'\), \(C'\) are the lines joining the vertices \(BC\), \(CA\), \(AB\) to the points \(AP\), \(BP\), \(CP\), respectively, and if any curve of the second order is drawn touching the three lines \(A'\), \(B'\), \(C'\), then, on drawing the tangents \(A''\), \(B''\), \(C''\) to this curve through the same vertices, the points \(AA''\), \(BB''\), \(CC''\) will likewise all lie on a single line \(P'\).

And conversely, if two lines \(P\), \(P'\) are drawn arbitrarily in the plane of a triangle whose sides are \(A\), \(B\), \(C\), and we join the points \(AP\) and \(AP'\), \(BP\) and \(BP'\), \(CP\) and \(CP'\) to the vertices \(BC\), \(CA\), \(AB\) by the lines \(A'\) and \(A''\), \(B'\) and \(B''\), \(C'\) and \(C''\), respectively, these six lines will be tangent to a single curve of the second order.

\end{Facing}\FnT{en17}{By replacing the curve of the second order with the system of two lines, we would obtain some already known porisms.}

\SecKey{I15-s4}4. We know that when a curve of the second order touches the three sides of a triangle, the lines joining the points of contact to the respective opposite vertices all meet at a single point; and that, conversely, three lines drawn through the vertices of a triangle so as to meet at a single point meet the respective opposite sides at points where those sides can be touched by a single curve of the second order. From this, by (3) and the theory of reciprocal polars, we can deduce these two theorems:

\begin{Facing}
\Sp{Theorem.} The six points of contact of the three sides of a triangle with any two curves of the \NFolio{S1}{185}second order inscribed in it lie on a third curve of the second order.

\Across
\Sp{Theorem.} The six tangents drawn through the three vertices of a triangle to any two curves \NFolioR{S1}{185}of the second order circumscribed about it touch a third curve of the second order.

\end{Facing}

\Head{§ 2.}
\SecKey{I15-s5}5. From the preceding theorems we can easily deduce others like them, concerning surfaces of the second order in relation to the tetrahedron.

Let \(ABCD\) be any tetrahedron. Through any point \(P\) in space and through each edge of the tetrahedron, imagine a plane meeting the respective opposite edge. Let \(a\), \(b\), \(c\) be the points where the edges \(BC\), \(CA\), \(AB\) are met by the planes \(APD\), \(BPD\), \(CPD\), respectively, and let \(\alpha\), \(\beta\), \(\gamma\) be the points where the opposite edges \(AD\), \(BD\), \(CD\) are met by the planes \(BPC\), \(CPA\), \(APB\), respectively. Our six planes will meet in pairs along the three lines \(a\alpha\), \(b\beta\), \(c\gamma\); it is also clear
\[\text{that the lines } \left\{\begin{array}{lll} B\gamma, & C\beta, & Da \\ C\alpha, & A\gamma, & Db \\ A\beta, & B\alpha, & Dc \\ Aa, & Bb, & Cc \end{array}\right\} \text{ will meet at a single point } \left\{\begin{array}{l} A' \\ B' \\ C' \\ D' \end{array}\right\};\]
and that the lines \(AA'\), \(BB'\), \(CC'\), \(DD'\) will all meet at the point \(P\).

It is easy to see that, conversely, if six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) are taken on the edges \(BC\), \(CA\), \(AB\), \(AD\), \(BD\), \(CD\) of a tetrahedron \(ABCD\), respectively, in such a way
\[\text{that the lines } \left\{\begin{array}{lll} B\gamma, & C\beta, & Da \\ C\alpha, & A\gamma, & Db \\ A\beta, & B\alpha, & Dc \\ Aa, & Bb, & Cc \end{array}\right\} \text{ meet at a single point } \left\{\begin{array}{l} A' \\ B' \\ C' \\ D' \end{array}\right\},\]
the lines \(AA'\), \(BB'\), \(CC'\), \(DD'\) will likewise all meet at a single point \(P\), through which the three lines \(a\alpha\), \(b\beta\), \(c\gamma\) will also pass.

Thus, when six points lie on the lines of the edges of a tetrahedron in such a way that in each face the lines drawn through the points lying in that face and through its respective opposite vertices all meet at a single point, the three lines joining in pairs the points on the lines of opposite edges also meet at a single point, and conversely.

Notice that the six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) are so closely linked that any three of them, chosen so \NFolio{S1}{186}as not to lie in the same face, determine the point \(P\) and hence the other three points, as well as the lines \(a\alpha\), \(b\beta\), \(c\gamma\).

\SecKey{I15-s6}6. Through the six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) imagine any surface of the second order, meeting the same edges of the tetrahedron again at \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\). The intersections of this surface with the planes of the faces of the tetrahedron will be curves of the second order meeting the sides of those faces at three points such that the lines joining them to the respective opposite vertices meet at a single point. Therefore, by (3), the lines joining the other three intersections in the same face to the same vertices also meet at a single point; and consequently, by (5), the points \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) will have the properties we have just seen for the points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), so that the three lines \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) will concur at a single point \(P'\). From this, and by the theory of reciprocal polars, we deduce these two theorems:

\begin{Facing}
\Sp{Theorem.} If any surface of the second order is so situated relative to a tetrahedron that it meets its edges at six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), such that the three lines \(a\alpha\), \(b\beta\), \(c\gamma\) joining the points of intersection on opposite edges all concur at a single point \(P\), it will meet these same edges again at six other points \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\), such that the three lines \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) joining the points of intersection on opposite edges will likewise all concur at a single point \(P'\)\FnM{en18}.

\Across
\Sp{Theorem.} If any surface of the second order is so situated relative to a tetrahedron that six tangent planes \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) to this surface, drawn through the edges of the tetrahedron, are such that the three lines of intersection \(a\alpha\), \(b\beta\), \(c\gamma\) of the tangent planes through opposite edges all lie in a single plane \(P\), the six other tangent planes \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) drawn to this surface through these same edges will be such that the three lines of intersection \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) of the tangent planes through opposite edges will likewise all lie in a single plane \(P'\).

\end{Facing}\FnT{en18}{By replacing the surface of the second order with the system of two planes, we will obtain porisms analogous to those we pointed out in the preceding note.}

\begin{Facing}
And conversely, if a point \(P\) is placed anywhere in space and we draw planes through this point and the edges \NFolio{S1}{187}of a tetrahedron to meet the respective opposite edges, we will thus get six points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\) on these edges, such that the three lines \(a\alpha\), \(b\beta\), \(c\gamma\) joining the points on opposite edges all concur at the point \(P\); and if, for another equally arbitrary point \(P'\), we determine six new points \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) on the same edges, such that the three lines \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) joining the points on opposite edges likewise all concur at that very point \(P'\), the twelve points \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) will all lie on a single surface of the second order.

\Across
And conversely, if a plane \(P\) is placed anywhere in space and we draw a plane through each edge of a tetrahedron and through the point \NFolioR{S1}{187}where this plane \(P\) meets the opposite edge, we will thus get six planes \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), such that the three lines \(a\alpha\), \(b\beta\), \(c\gamma\) along which the planes through opposite edges meet all lie in the plane \(P\); and if, for another equally arbitrary plane \(P'\), we draw six new planes \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) through the same edges, such that the three lines \(a'\alpha'\), \(b'\beta'\), \(c'\gamma'\) along which the planes through opposite edges meet likewise all lie in that very plane \(P'\), the twelve planes \(a\), \(b\), \(c\), \(\alpha\), \(\beta\), \(\gamma\), \(a'\), \(b'\), \(c'\), \(\alpha'\), \(\beta'\), \(\gamma'\) will all be tangent to a single surface of the second order.

\end{Facing}

\SecKey{I15-s7}7. If we imagine any surface of the second order touching the six edges of a given tetrahedron, its intersections with the planes of the faces of the tetrahedron will be curves of the second order touching the three sides of those faces. If, in those same faces, we draw lines from the three vertices to the points of contact on the respective opposite sides, these lines will meet at a single point by (4); it follows by (5) that the three lines joining in pairs the points of contact on opposite edges will all meet at a single point.

It is easy to see that, conversely, if six points are taken, one on each edge of a tetrahedron, in such a way that the three lines joining in pairs the points on opposite edges all concur at a single point, we can always find a surface of the second order that touches the edges of the tetrahedron at those six points.

From this, using (5) and (6) and then the theory of reciprocal polars, we can deduce the following two theorems:

\begin{Facing}
\Sp{Theorem.} If two surfaces of the second order each touch all six edges of a tetrahedron, the twelve points of contact, lying in pairs on these edges, will lie \NFolio{S1}{188}on a third surface of the second order\FnM{en19}.

\Across
\Sp{Theorem.} If two surfaces of the second order each touch all six edges of a tetrahedron, the twelve planes tangent to these surfaces, drawn in pairs through \NFolioR{S1}{188}these edges, will touch a third surface of the second order\FnAgain{}.

\end{Facing}\FnT{en19}{Here are two more theorems which, if they are true, as they seem to be, will form a very natural complement to this theory; we leave their examination to the sagacity of Mr. \Name{Steiner}. \NoteCols{\NPar \Sp{Theorem.} If three surfaces of the second order are inscribed in the same tetrahedron, the twelve points where they touch its faces will lie on a fourth surface of the second order.}{\NPar \Sp{Theorem.} If three surfaces of the second order are circumscribed about the same tetrahedron, their twelve tangent planes through its vertices will touch a fourth surface of the second order.} \NPar Theorems of this sort are of great interest, as they may lead us to discover either the relation between ten points on a surface of the second order or the relation between ten planes tangent to such a surface; the solution of this problem could only do great honor to the geometer to whom the science would owe it. \Right{\Name{J. D. Gergonne.}}}

\selectlanguage{english}\frenchspacing
\UnitStart{I16}{No. 16}{16. Theorems on Conic Sections (1828)}
\Source{\emph{Annales de Math\'ematiques} 19 (1828), pp.~37--64}
\PaperTitle{\NFolio{S1}{191}Development of a Series of Theorems on Conic Sections}
\Head{\SecKey{I16-s1}1.}
If from any point \(P\) in the plane of a triangle \(ABC\) (\Go{en-fig-I16.1}{Fig. 1}) we drop the perpendiculars \(PA'\), \(PB'\), \(PC'\) to the lines of its sides \(BC\), \(CA\), \(AB\), respectively, and join this same point to its vertices by straight lines, we have
\[\begin{aligned} \overline{BA'}^{2}-\overline{CA'}^{2} &= \overline{BP}^{2}-\overline{CP}^{2}, \\ \overline{CB'}^{2}-\overline{AB'}^{2} &= \overline{CP}^{2}-\overline{AP}^{2}, \\ \overline{AC'}^{2}-\overline{BC'}^{2} &= \overline{AP}^{2}-\overline{BP}^{2}; \end{aligned}\]
hence, by adding, simplifying, and transposing,
\[\overline{AB'}^{2}+\overline{BC'}^{2}+\overline{CA'}^{2} = \overline{BA'}^{2}+\overline{CB'}^{2}+\overline{AC'}^{2};\]\Fn{For a spherical triangle we would have
\[\cos AB'\cdot \cos BC'\cdot \cos CA' = \cos BA'\cdot \cos CB'\cdot \cos AC',\]
from which analogous consequences could be drawn.}

\noindent this, then, is the necessary and sufficient condition for the perpendiculars to the three sides \(BC\), \(CA\), \(AB\) of a triangle \(ABC\) at \(A'\), \(B'\), \(C'\), respectively, to concur at a single point \(P\).

\Figs{\OneFig{I16.1}{1}}
It follows at once 1\(^{\text{o}}\). that the perpendiculars to the sides of a triangle through their midpoints all concur at a single point; 2\(^{\text{o}}\). that the perpendiculars dropped from the respective opposite vertices to the lines of these same sides likewise all concur at a single point.

\Head{\SecKey{I16-s2}2.}
Through the feet \(A'\), \(B'\), \(C'\) of the three perpendiculars imagine a circle with center \(O\), which will meet the same sides \NFolio{S1}{192}of the triangle again at the points \(A''\), \(B''\), \(C''\). Draw a line through the points \(P\) and \(O\), and extend it beyond the point \(O\) by a length \(OP'\) equal to \(OP\). Because the perpendiculars that we would drop from the point \(O\) to the lines of the three sides of the triangle would fall at the midpoints of the intercepted chords \(A'A''\), \(B'B''\), \(C'C''\), it follows that the perpendiculars to these same sides through the points \(A''\), \(B''\), \(C''\) must all concur at the point \(P'\). So we have this theorem:

\Sp{If from any point \(P\) in the plane of a triangle \(ABC\) we drop the perpendiculars \(PA'\), \(PB'\), \(PC'\) to the lines of the sides \(BC\), \(CA\), \(AB\) of this triangle, and if through the feet \(A'\), \(B'\), \(C'\) of these perpendiculars we draw a circle with center \(O\) that meets the lines of these same sides again at \(A''\), \(B''\), \(C''\), the perpendiculars to the same sides through these last three points, respectively, will all meet at a single point \(P'\), such that the point \(O\) is the midpoint of the segment \(PP'\).}

\Head{\SecKey{I16-s3}3.}
Let the lines \(B'C'\), \(C'A'\), \(A'B'\) be drawn, as well as \(B''C''\). The angles \(AB'C'\) and \(AC''B''\) are equal, since their vertices lie on the circle and they subtend the same arc \(B''C'\); but since the quadrilaterals \(B'PC'A\), \(C''P'B''A\) can be inscribed in circles, these angles are respectively equal to the angles \(APC'\), \(AP'B''\), so the latter are equal to one another as well. On the other hand, the angles \(B'PC'\), \(B''P'C''\), being supplements of the same angle \(A\), are equal to one another. Thus by subtraction the angles \(APB'\) and \(AP'C''\) are also equal, and so must be their complements \(PAB'\) and \(P'AC''\). But since the quadrilateral can be inscribed in a circle, we may replace \(PAB'\) by its equal \(PC'B'\); hence the latter equals \(P'AC''\). Since, then, the sides \(C'P\) and \(AC''\) of these two angles are perpendicular to one another, their sides \(C'B'\) and \(AP'\) will also be perpendicular to one another, and the same must hold for the lines \(C'A'\), \(A'B'\) when compared with the lines \(P'B\), \(P'C\), respectively.

Let \(a\) be the midpoint of the chord \(B'C'\); the line \(Oa\) must be perpendicular to \(B'C'\) and hence parallel to \(P'A\). For the same reasons, if \(b\) and \(c\) are the midpoints of \(C'A'\) and \(A'B'\), the lines \(Ob\) and \(Oc\) will be perpendicular to those chords, respectively. So we have this theorem:

\Sp{If from any point \(P\) in the plane of a triangle \(ABC\) we drop the perpendiculars \(PA'\), \(PB'\), \(PC'\) to the lines of the sides \(BC\), \(CA\), \(AB\), and from the vertices of the triangle we drop further perpendiculars to the lines of the sides \(B'C'\), \(C'A'\), \(A'B'\) of the triangle \(A'B'C'\), respectively, these last three} \NFolio{S1}{193}\Sp{will concur at a single point \(P'\)}\Fn{This theorem is only a particular case of another that we proposed for proof under n\(^{\text{o}}\) 1 (p. 157), where its analogues will also be found under n\(^{\text{os}}\) 2 and 3.}. \Sp{Moreover, if from this last point we drop the perpendiculars \(P'A''\), \(P'B''\), \(P'C''\) to the lines of the same sides of the triangle \(ABC\), the six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) will lie on a single circle with its center \(O\) at the midpoint of the segment \(PP'\).}

From this we can easily deduce the solution to the following problem:

\Sp{Given the lines \(PA\), \(PB\), \(PC\) drawn from any point \(P\) in the plane of a triangle \(ABC\) to its three vertices, how can we inscribe in this triangle another triangle \(A'B'C'\) whose three sides \(B'C'\), \(C'A'\), \(A'B'\) are perpendicular to these lines, respectively?}

\Head{\SecKey{I16-s4}4.}
We have just shown that the angles \(PAC\) and \(P'AB\) are equal. Now, since the circumstances are the same at the three vertices of the triangle \(ABC\), we must have
\[\begin{aligned} \operatorname{ang} PAC &= \operatorname{ang} P'AB, \\ \operatorname{ang} PBA &= \operatorname{ang} P'BC, \\ \operatorname{ang} PCB &= \operatorname{ang} P'CA, \end{aligned}\]
from which this theorem follows:

\Sp{Let the lines \(PA\), \(PB\), \(PC\) be drawn from any point \(P\) in the plane of a triangle \(ABC\) to its vertices. If through the same vertices we draw three new lines making angles with the sides \(AB\), \(BC\), \(CA\) equal to the angles \(PAC\), \(PBA\), \(PCB\), respectively, these last three lines will concur at a single point \(P'\); and if from the points \(P\), \(P'\) we drop the perpendiculars \(PA'\), \(PB'\), \(PC'\), \(P'A''\), \(P'B''\), \(P'C''\) to the lines of the sides \(BC\), \(CA\), \(AB\) of the triangle, their feet \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) will all six lie on a single circle with its center \(O\) at the midpoint of the segment \(PP'\).}

\Head{\SecKey{I16-s5}5.}
Extend the perpendicular \(PA'\) beyond \(A'\) by a length \(A'Q\) equal to \(A'P\), and draw \(QP'\), meeting \(BC\) at \(M\), then \(OA'\), which will be parallel to \(P'Q\) and half as long, and finally \(PM\). By this construction we have
\[MP = MQ,\]
and hence
\[MP+MP' = P'Q = 2OA';\]
\NFolio{S1}{194}moreover, the angles \(P'MB\), \(PMC\), both equal to the angle \(QMC\), are therefore equal to one another. It follows from all this that the points \(P\), \(P'\) are the two foci of an ellipse tangent at \(M\) to the side \(BC\), with its center at \(O\) and its major axis equal to the diameter of the circle whose center is \(O\). Thus it touches this circle at the two ends of its major axis; and since what we have just proved for the side \(BC\) of the triangle could be proved in the same way for the other two, we have the following theorems:

1\(^{\text{o}}\). \Sp{Every point in the interior of a triangle can be taken as one of the foci of an ellipse inscribed in the triangle;}

2\(^{\text{o}}\). \Sp{The feet of the perpendiculars dropped from the two foci of an ellipse to its tangents all lie on a single circle whose diameter is the major axis of the ellipse;}

3\(^{\text{o}}\). \Sp{If an angle is circumscribed arbitrarily about an ellipse, the lines drawn from its two foci to the vertex of this angle make respectively equal angles with its two sides.}

As a consequence of this last property and of the equality of the angles \(B'PC'\), \(B''P'C''\), the right triangles \(P'C''A\), \(P'B''A\) are similar to the right triangles \(PB'A\), \(PC'A\), respectively. This gives
\[\begin{aligned} P'B'':PC' &= AP':AP \\ PB':P'C'' &= AP:AP' \end{aligned}\]
and hence
\[PB'\cdot P'B'' = PC'\cdot P'C'',\]
that is,

4\(^{\text{o}}\). \Sp{The rectangle contained by the perpendiculars dropped from the two foci of an ellipse to any one of its tangents is constant, and hence equal to the square of the minor semi-axis of the ellipse.}

\Head{\SecKey{I16-s6}6.}
Of the various special cases we will single out only the following:

Suppose that the point \(P\) (\Go{en-fig-I16.2}{Fig. 2}) is the center of the circle circumscribed about the triangle \(ABC\). The feet \(A'\), \(B'\), \(C'\) of the perpendiculars \(PA'\), \(PB'\), \(PC'\) dropped from this point to the lines of the sides \(BC\), \(CA\), \(AB\) will be their respective midpoints, so the lines \(B'C'\), \(C'A'\), \(A'B'\) will be parallel to the sides \(BC\), \(CA\), \(AB\), respectively. Since, for example, the line \(AP'\) is perpendicular to \(B'C'\) by (3), it will also be perpendicular to \(BC\), and the point \(P'\) will therefore be the point where the perpendiculars dropped from the vertices of the triangle \(ABC\) to the lines of the respective opposite sides meet. So we have this theorem:

\Figs{\OneFig{I16.2}{2}}
\NFolio{S1}{195}\Sp{The midpoints \(A'\), \(B'\), \(C'\) of the sides of a triangle \(ABC\) and the feet \(A''\), \(B''\), \(C''\) of the perpendiculars dropped from its vertices to the lines of these same sides are six points on one and the same circle, whose center \(O\) is at the midpoint of the segment \(PP'\) joining the center \(P\) of the circle circumscribed about the triangle \(ABC\) to the point \(P'\) where the perpendiculars dropped from its vertices to the lines of the opposite sides meet. These two points \(P\), \(P'\) are the foci of an ellipse inscribed in the triangle \(ABC\). This ellipse is concentric with the circle circumscribed about the triangle \(A'B'C'\) and has its major axis equal to the diameter of this circle, or, what comes to the same thing (since the sides of the triangle \(A'B'C'\) are half those of the triangle \(ABC\)), to the radius of the circle circumscribed about the triangle \(ABC\). Moreover, the three radii \(PA\), \(PB\), \(PC\) will be perpendicular to the sides \(B''C''\), \(C''A''\), \(A''B''\) of the triangle \(A''B''C''\), respectively. Finally, these radii will be so directed that the angles \(PAB\), \(PBC\), \(PCA\) are respectively equal to the angles \(P'AC\), \(P'BA\), \(P'CB\), or \(A''AC\), \(B''BA\), \(C''CB\).}

On the line \(PP'\) there is a fourth point \(G\) (\Name{Carnot}), the intersection of the lines \(AA'\), \(BB'\), \(CC'\) that join the vertices of the triangle \(ABC\) to the midpoints of the respective opposite sides; and the four points \(P\), \(G\), \(O\), \(P'\) are arranged harmonically, that is, so that we have
\[GO:GP = P'O:P'P,\]
which comes to
\[1:2 = 3:6.\]
Moreover, the points \(P'\), \(G\) are the centers of similitude of the two circles whose centers are \(O\) and \(P\); therefore the circle with center \(O\) passes through the midpoints of the segments \(P'A\), \(P'B\), \(P'C\); and the points \(A''\), \(B''\), \(C''\) are the respective midpoints of the segments \(P'A'''\), \(P'B'''\), \(P'C'''\), which are the segments \(P'A''\), \(P'B''\), \(P'C''\) extended until they meet the circumference of the circle with center \(P\)\Fn{From this, in particular, we can easily deduce the following theorem: \NPar \Sp{If four points \(A\), \(B\), \(C\), \(D\) are taken arbitrarily on the circumference of the circle with center \(P\), these four points, taken three at a time, will be the vertices of four inscribed triangles, to which there will correspond four points \(P'\), four points \(O\), and four points \(G\). Now the four points of each kind will lie on a single circle whose radius, for the four points \(P'\), will equal that of the given circle, for the four points \(O\) will be half that radius, and for the four points \(G\) will be only a third of it. Moreover, the centers of these three new circles, together with the point \(P\), will be arranged harmonically on one line, as the four points \(P'\), \(O\), \(G\), \(P\) are; so that the center \(P\) will be the common center of similitude of these three new circles.}}.

\NFolio{S1}{196}The circle with center \(O\) has, in particular, this property well worthy of notice: \Sp{it touches each of the four circles inscribed in or escribed to the triangle \(ABC\); that is, each of the four circles that can touch all three sides of this triangle at once.}

\Head{\SecKey{I16-s7}7.}
Since the properties of the ellipse proved above (5) hold in an analogous way for all the other conics, as can be proved by similar considerations, we can state this more general theorem:

\Sp{Any point chosen at will in the plane of a given triangle is the focus of a conic inscribed in or escribed to that triangle, a conic whose other focus, center, and principal axis can be determined by a simple construction.}

Let us first try to discover what relation there may be between the kind of conic and the position, relative to the triangle, of the point chosen arbitrarily as a focus.

\Head{\SecKey{I16-s8}8.}
Let \(ABC\) (\Go{en-fig-I16.3}{Fig. 3}) be the given triangle, and let \(P\) be a point chosen arbitrarily in its plane as the focus of a conic touching all three sides of this triangle.

\Figs{\OneFig{I16.3}{3}}
From this point \(P\) draw the lines \(PA\), \(PB\) to the two vertices \(A\), \(B\) of the triangle. To determine the other focus \(P'\) of the curve, we must, by (5), draw through the points \(A\), \(B\) two lines \(AP'\), \(BP'\) making with \(CA\), \(CB\) or their extensions angles equal to \(PAB\), \(PBA\), respectively, and the point \(P'\) where these two lines meet will be the second focus we seek. So for the curve to be a parabola, this second focus must be infinitely distant from the first, or, what comes to the same thing, the two lines \(AP'\), \(BP'\) must be parallel; and conversely, whenever these two lines are parallel, the curve will be a parabola.

If we then imagine a line through the vertex \(C\) parallel to these two lines, it will divide the angle \(ACB\) into two parts respectively equal to the angles that \(AP\) and \(BP\) make with the extensions of \(CA\) and \(CB\). So the sum of these last two angles equals the angle \(C\), and hence the sum of the two angles \(PAB\) and \(PBA\), respectively equal to those two, must also equal the angle \(ACB\). But the angle \(APB\) is the supplement of the sum of the two angles \(PAB\) and \(PBA\), so it must also be the supplement of the angle \(ACB\). It follows that the four points \(A\), \(B\), \(C\), \(P\) lie on a single circle, so we have this theorem:

\NFolio{S1}{197}\Sp{All parabolas that touch the three sides of a single triangle have their foci on the circumference of its circumscribed circle; and conversely, every point on the circumference of the circle circumscribed about a triangle is the focus of a parabola touched by all three sides of the triangle.}

From what was proved above (5, \(2^{0}\).), the feet of the perpendiculars dropped from the focus of a parabola to its tangents all lie on the tangent at the vertex of the curve and hence on a straight line. By combining this proposition with the one just proved, we arrive at this familiar theorem\Fn{See Annales, vol. IV, p. 251. \Right{\Name{J. D. Gergonne.}}}:

\Sp{The feet of the perpendiculars dropped to the lines of the three sides of a triangle from any point on the circumference of the circumscribed circle all lie on a single line.}

It will not be difficult to arrive by the same considerations at this more general theorem:

\Sp{If from any point on the circumference of the circle circumscribed about a triangle we draw oblique lines to the lines of its sides, making arbitrary equal angles in the same sense with those sides, the feet of these oblique lines will all lie on a single line. Moreover, all the lines we get by varying the angle of the oblique lines will envelop a parabola whose focus is the point from which the oblique lines are drawn.}

\Head{\SecKey{I16-s9}9.}
Let us return to the problem we set ourselves (7). First notice that the three sides of the triangle \(ABC\), considered as lines extended indefinitely, and the circumference of the circle together divide the plane of the figure into \Sp{ten} regions, four bounded and six unbounded. The four bounded regions are the triangle itself, which we will denote by \(T\), and the three circular segments, which we will denote by \(S_a\), \(S_b\), \(S_c\), respectively. The six unbounded regions are those opposite the vertices of the three angles of the triangle, which we will denote by \(A'\), \(B'\), \(C'\), respectively, and three others, each bounded by an arc of the circle and by the extensions of two sides of the triangle. We will denote these last regions by \(T_a\), \(T_b\), \(T_c\).

When we supposed the two lines \(AP'\), \(BP'\) parallel, the angle \(ACB\) equaled the sum of the two angles \(PAB\) and \(PBA\); but if the sum of these two angles increases until it is greater than the angle \(ACB\), the lines \(AP'\), \(BP'\) will converge at a point \(P'\) in the \NFolio{S1}{198}region \(T_c\), and the point \(P\) will also pass into that same region; so that \Sp{the conic can only be an ellipse.}

If, on the contrary, the sum of the angles \(PAB\) and \(PBA\) decreases, the point \(P\) will pass into the region or segment \(S_c\), while the point \(P'\) will pass into the region \(C'\); from this it is easy to conclude that \Sp{the conic can only be a hyperbola.}

Thus, by (8), we have the following theorem:

\Sp{Any point \(P\) chosen arbitrarily in the plane of a triangle \(ABC\) is the focus of a conic touching all three sides of this triangle; now,}

1\(^{\text{o}}\). \Sp{this conic will be a} \emph{parabola} \Sp{if the point \(P\) lies on the circumference of the circle circumscribed about the triangle;}

2\(^{\text{o}}\). \Sp{it will be an} \emph{ellipse} \Sp{if the point \(P\) lies inside the triangle, or if it lies outside the circle and in the region bounded by any one side of this triangle and the extensions of the other two;}

3\(^{\text{o}}\). \Sp{finally, the curve will be a} \emph{hyperbola} \Sp{if the point \(P\) lies both inside the circle and outside the triangle, or if it lies in the region opposite the vertex of one of the triangle's angles}\Fn{This is theorem 9, which we had proposed for proof on p. 134.}.

And conversely,

\Sp{Given a conic touching all three sides of a triangle \(ABC\),}

1\(^{\text{o}}\). \Sp{if this conic is a} \emph{parabola}, \Sp{its focus will lie on the circumference of the circumscribed circle;}

2\(^{\text{o}}\). \Sp{if this conic is an} \emph{ellipse}, \Sp{it will either have both its foci inside the triangle, or they will both lie outside the circle and in the region bounded by one side of this triangle and the extensions of the other two;}

3\(^{\text{o}}\). \Sp{finally, if this conic is a} \emph{hyperbola}, \Sp{one of its foci will lie in one of the three segments of the circumscribed circle outside the triangle, while the other will lie in the region opposite the vertex of the corresponding opposite angle of this triangle.}

What we said above (5, 3\(^{\text{o}}\).) lets us specify still more precisely the relative positions of the two foci in the case of the ellipse and in that of the hyperbola. For it follows that if two tangents are drawn to the curve from one point, and if the two lines bisecting the four angles formed by these two tangents are drawn, the two foci will always lie on the same side of one of these lines and on different sides of the other.

\NFolio{S1}{199}\Head{\SecKey{I16-s10}10.}
We have already noted (p. 184) that if through a point \(P\) chosen arbitrarily in the plane of a triangle \(ABC\) and through each of its vertices we draw three lines \(AP\), \(BP\), \(CP\) meeting the lines of the respective opposite sides at \(A'\), \(B'\), \(C'\), there is always a conic that touches the three sides of the triangle at these three points. Let us now see \Sp{where the point \(P\) must lie in the plane of the triangle for the curve to be a parabola, an ellipse, or a hyperbola.} Let us begin with the case of the parabola, which presents no difficulty.

Let \(P\) (\Go{en-fig-I16.4}{Fig. 4}) be the focus of a parabola, and let \(AB\) be any tangent to the curve with its point of contact at \(C'\). Take any point \(C\) on the line \(PC'\) and draw through it the line \(CDP'\), parallel to the axis of the parabola and meeting the tangent \(AB\) at \(D\); then the lines \(CC'P\) and \(CDP'\) will meet the tangent \(AB\) at the same angle, so that the triangle \(DCC'\) will be isosceles.

\Figs{\OneFig{I16.4}{4}}
Through the point \(C\) draw two further tangents \(CA\), \(CB\) to the curve. By (8) they will make respectively equal angles with the lines \(CP\), \(CP'\), from which we conclude that the triangle \(ACB\) is isosceles. Thus:

\Sp{If a parabola touches the three sides of an isosceles triangle, the line drawn through the vertex of the triangle and the point of contact on its base will always pass through the focus of the curve.}

From this theorem we deduce at once the following one:

\Sp{If a parabola touches the three sides of an equilateral triangle, the lines joining the points of contact on the sides of the triangle to the respective opposite vertices will all concur at the focus of the curve}; and consequently, by (8):

\Sp{If a parabola touches the three sides of an equilateral triangle, the lines drawn through the vertices and the points of contact on the respective opposite sides all meet at a single point, and the locus of that point is the circumference of the circumscribed circle.}

Let \(ABC\) (\Go{en-fig-I16.4}{Fig. 4}), then, be an equilateral triangle, and through its vertices and any point \(P\) on the circumference of its circumscribed circle draw the lines \(AP\), \(BP\), \(CP\), meeting the lines of the respective opposite sides at \(A'\), \(B'\), \(C'\). The conic that touches the three sides of the triangle at \(A'\), \(B'\), \(C'\) will therefore be a parabola with the point \(P\) as its focus, and the lines \(AA''\), \(BB''\), \(CC''\) drawn through the vertices of the triangle and through the midpoints \(A''\), \(B''\), \(C''\) of the chords of contact \(B'C'\), \(C'A'\), \(A'B'\) are known to be parallel to the axis and will thus be parallel to one another.

\NFolio{S1}{200}Suppose now that the point \(P\) moves along the line \(CP\) and that, for example, it moves to \(p\) inside the circle. The points of contact \(A'\), \(B'\) will move to \(a'\), \(b'\), respectively; the chords of contact \(C'A'\), \(C'B'\) will become \(C'a'\), \(C'b'\), with midpoints at \(b''\) and \(a''\); and the lines \(Aa''\), \(Bb''\) will necessarily meet within the angle \(A'CB'\), as is easy to see by considering that \(AA''\) and \(BB''\) are parallel, as are \(A''a''\) and \(B'b'\), and \(B''b''\) and \(A'a'\). The point \(k\) where these two lines meet will be the center of the conic, from which it is easy to see that \Sp{this curve can then only be an ellipse.} If, instead, we suppose that the point \(P\) moves outside the circle, the same two lines \(Aa''\), \(Bb''\) will meet in the region opposite the vertex of the angle \(A'CB'\), from which we conclude that \Sp{the curve can then only be a hyperbola.} Thus:

\Sp{If through any point \(P\) in the plane of an equilateral triangle \(ABC\) and through its vertices we draw the lines \(AP\), \(BP\), \(CP\) meeting the lines of the respective opposite sides at \(A'\), \(B'\), \(C'\), the conic touching the sides of the triangle at these three points will be an ellipse, a hyperbola, or a parabola according as the point \(P\) lies inside the circumscribed circle, outside this circle, or on its circumference, and} \emph{vice versa}.

This theorem can be generalized and applied in various ways, which we will now consider.

\Head{\SecKey{I16-s11}11.}
Under a parallel projection onto any plane, the figure whose properties we have just been considering changes as follows:

1\(^{\text{o}}\). The equilateral triangle \(ABC\) becomes a triangle of any kind;

2\(^{\text{o}}\). The circumscribed circle becomes the smallest ellipse circumscribed about the new triangle, that is, the one whose center coincides with the triangle's center of gravity, the point where the lines joining its vertices to the midpoints of the respective opposite sides meet.

3\(^{\text{o}}\). The conics touching the three sides of the triangle change in shape but retain their character; that is, they remain ellipses, hyperbolas, or parabolas, as in the figure being projected.

Conversely, any given triangle can be viewed as a parallel projection of a certain equilateral triangle. Accordingly, the theorem proved in (10) can be generalized as follows:

\Sp{If through any point \(P\) in the plane of any triangle \(ABC\) and through its vertices we draw lines \(AP\), \(BP\), \(CP\) meeting the lines of the respective opposite sides at \(A'\), \(B'\), \(C'\), the conic touching the three sides of the triangle at these three points will be an ellipse, a hyperbola, or} \NFolio{S1}{201}\Sp{a parabola according as the point \(P\) lies inside the smallest ellipse circumscribed about the triangle \(ABC\), outside this ellipse, or on its perimeter itself, and} \emph{vice versa}.

\Head{\SecKey{I16-s12}12.}
From this theorem we can deduce a still more general one:

Under a central or perspective projection onto any plane, the figure we have just been discussing changes as follows:

1\(^{\text{o}}\). The given triangle becomes any triangle \(ABC\) (\Go{en-fig-I16.5}{Fig. 5}); the smallest circumscribed ellipse becomes any conic \(S\) circumscribed about the new triangle; the tangents to the ellipse through the vertices of the triangle, which are parallel to the respective opposite sides, become tangents to the conic \(S\) through the vertices of the new triangle. These tangents meet the lines of the respective opposite sides of this triangle at three points \(A'\), \(B'\), \(C'\) on a single line, which together with the sides of the triangle \(ABC\) forms a complete quadrilateral whose diagonals are these three tangents.

\Figs{\OneFig{I16.5}{5}}
2\(^{\text{o}}\). All parabolas touching the three sides of the given triangle become conics inscribed in this complete quadrilateral;

3\(^{\text{o}}\). The lines \(Aa\), \(Bb\), \(Cc\) joining the vertices \(A\), \(B\), \(C\) of the inscribed triangle to the respective opposite vertices \(a\), \(b\), \(c\) of the circumscribed triangle, formed by the tangents at the vertices of the first triangle (the diagonals of the complete quadrilateral), all meet at a single point \(S\), the pole of the line \(A'B'C'\) with respect to the conic circumscribed about the triangle \(ABC\). Finally, the polars of this point \(S\) with respect to the conics inscribed in the complete quadrilateral envelop this same conic circumscribed about the triangle \(ABC\). Thus:

1\(^{\text{o}}\). \Sp{Given a complete quadrilateral, its sides taken three at a time form four triangles, and infinitely many different conics can be inscribed in this quadrilateral;}

2\(^{\text{o}}\). \Sp{the lines \(A\alpha\), \(B\beta\), \(C\gamma\) drawn through the points of contact of one of these conics with the sides of one of these four triangles, \(ABC\), and through the respective opposite vertices all meet at a single point \(D\), and the locus of this point \(D\) is a certain conic circumscribed about this triangle \(ACB\) and at the same time inscribed in the triangle \(abc\) formed by the three diagonals of the complete quadrilateral, so that it touches the sides of the latter triangle at the vertices of the first triangle \(ABC\);}

3\(^{\text{o}}\). \Sp{the lines \(Aa\), \(Bb\), \(Cc\) joining the respective opposite vertices of these two triangles all meet at a single point \(S\), the pole of the fourth side \(A'B'C'\) of the complete quadrilateral, and the polars of this point with respect to the conics inscribed in the complete quadrilateral envelop the conic} \NFolio{S1}{202}\Sp{circumscribed about the triangle \(ABC\); moreover, the three points \(\alpha'\), \(\beta'\), \(\gamma'\) where the corresponding sides of the two triangles \(ABC\), \(\alpha\beta\gamma\) meet lie on a single line, which always passes through the point \(S\);}

4\(^{\text{o}}\). \Sp{finally, the conics circumscribed about the four triangles formed by taking the sides of the complete quadrilateral three at a time, and at the same time inscribed in the triangle formed by its diagonals, touch one another in pairs at the six vertices \(A\), \(B\), \(C\), \(A'\), \(B'\), \(C'\) of this complete quadrilateral, and are touched at these same points of contact by its three diagonals.}

\Head{\SecKey{I16-s13}13.}
And conversely,

\Sp{If any conic is circumscribed about any given triangle \(ABC\), and if through a point \(D\) chosen arbitrarily on the perimeter of this conic and through each vertex of the triangle we then draw three lines \(AD\), \(BD\), \(CD\) meeting the respective opposite sides at three points \(\alpha\), \(\beta\), \(\gamma\) where these sides are touched by a second conic, this conic and all the others determined by the same construction will be touched by a single line \(A'B'C'\) determined by the respective intersections of the lines of the sides of the triangle \(ABC\) with the tangents drawn to the first conic at its respective opposite vertices.}

\Head{\SecKey{I16-s14}14.}
Suppose that, with the triangle \(ABC\), the point \(D\), and the inscribed conic touching its sides at \(\alpha\), \(\beta\), \(\gamma\) remaining fixed, the conic through the four points \(A\), \(B\), \(C\), \(D\) varies in every possible way. The line \(A'B'C'\) will then roll, by (13), on the fixed conic, from which we get the following theorem:

1\(^{\text{o}}\). \Sp{Given any quadrilateral \(ABCD\), infinitely many different conics can be circumscribed about it, and they will also be circumscribed about each of the four triangles formed by taking the vertices of the quadrilateral three at a time;}

2\(^{\text{o}}\). \Sp{the tangents \(AA'\), \(BB'\), \(CC'\) drawn to any one of these conics at the vertices of any one of the four triangles, say \(ABC\), meet the lines of the respective opposite sides of this same triangle at points \(A'\), \(B'\), \(C'\) lying on a single line, and the envelope of this line is a certain conic passing through the three points \(\alpha\), \(\beta\), \(\gamma\) of intersection of the three pairs of lines joining the four vertices of the quadrilateral \(ABCD\) in pairs and touching the sides of the triangle \(ABC\) at these three points;}

\NFolio{S1}{203}\(3^{0}\). \Sp{the points \(\alpha'\), \(\beta'\), \(\gamma'\) of intersection of the corresponding sides of the two triangles \(ABC\), \(\alpha\beta\gamma\) all lie on a single line \(\alpha'\beta'\gamma'\), the polar of the fourth vertex \(D\) with respect to the conic through the three points \(\alpha\), \(\beta\), \(\gamma\); moreover, the poles of this line with respect to all the conics that can be circumscribed about this same quadrilateral lie on the perimeter of the conic that is the envelope of the line \(A'B'C'\);}

\(4^{0}\). \Sp{finally, the conics inscribed in the four triangles formed by taking the vertices of the quadrilateral \(ABCD\) three at a time, and at the same time circumscribed about the triangle \(\alpha\beta\gamma\), touch one another in pairs at the three points \(\alpha\), \(\beta\), \(\gamma\), so that each of these points is the point of contact of two different pairs of conics, and at the same time these conics are touched in pairs at their point of contact by the six lines that join the four vertices of the given quadrilateral \(ABCD\) in pairs.}

By the theory of \Sp{reciprocal polars} we could have deduced this theorem from the one we proved earlier (12).

\Head{\SecKey{I16-s15}15.}
From the theorem proved earlier (6), we can deduce many others by considering projections. If we notice, for example, that the perpendiculars dropped from any point on the circumference of the circle circumscribed about the triangle \(ABC\) (\Go{en-fig-I16.2}{Fig. 2}) to the lines containing the sides of the triangle are parallel, respectively, to the three altitudes \(AA''\), \(BB''\), \(CC''\), and also to the three perpendiculars \(PA'\), \(PB'\), \(PC'\) dropped from the center of the circle to those same sides, we arrive at the following theorems:

I. \Sp{Let any conic be circumscribed about a given triangle \(ABC\), and draw the lines \(PA'\), \(PB'\), \(PC'\) through its center \(P\) and the midpoints \(A'\), \(B'\), \(C'\) of the sides of the triangle. The lines \(AA''\), \(BB''\), \(CC''\), drawn through the vertices of the same triangle parallel to those lines, will all three meet at the same point \(P'\); the six points \(A'\), \(B'\), \(C'\); \(A''\), \(B''\), \(C''\) will lie on a second conic similar to the first and similarly situated (homothetic); the point \(P'\), the two centers \(P\), \(O\), and the center of gravity \(G\) of the given triangle will lie on one line and will be arranged harmonically, so that we have}
\[OG:GP:OP':PP' = 1:2:3:6;\]
\Sp{furthermore} (8), \Sp{if from any point \(D\) on the conic circumscribed about the triangle \(ABC\) we draw oblique lines to the lines containing its sides, parallel respectively to \(PA'\), \(PB'\), \(PC'\), their feet will lie on one line.}

\NFolio{S1}{204}And conversely,

II. \Sp{If through any point \(P'\) in the plane of a given triangle \(ABC\) and through its vertices we draw the lines \(AP'\), \(BP'\), \(CP'\), there will be infinitely many points \(D\) such that, when we draw from one of them oblique lines to the sides of the triangle parallel respectively to those lines, their feet will all three lie on one line; and all these points \(D\) will lie on one conic circumscribed about the given triangle. The center \(P\) of this conic will be the point of concurrence of the lines drawn through the midpoints \(A'\), \(B'\), \(C'\) of the sides of the triangle parallel to the lines \(AP'\), \(BP'\), \(CP'\); etc.}

Since the point \(P'\) where the three altitudes of the triangle \(ABC\) meet can lie either inside the triangle or in one of the three regions \(\alpha\), \(\beta\), \(\gamma\), it follows that

III. \Sp{The two similar and similarly situated conics whose centers are \(P\) and \(O\) are 1\(^{\text{o}}\) ellipses if the point \(P'\) lies inside the triangle \(ABC\) or in one of the three regions \(\alpha\), \(\beta\), \(\gamma\); 2\(^{\text{o}}\) hyperbolas if this point \(P'\) lies in one of the three regions \(\alpha'\), \(\beta'\), \(\gamma'\); 3\(^{\text{o}}\) parabolas if this point is infinitely distant from the triangle \(ABC\). Furthermore, the points \(P\) and \(P'\) are homologous points of the two triangles \(ABC\) and \(A'B'C'\).}

In the case of the parabola, where the point \(P'\) is at infinity, the lines \(AA''\), \(BB''\), \(CC''\) are parallel, so it follows that

IV. \Sp{If through the vertices of a given triangle \(ABC\) we draw three parallel lines \(AA''\), \(BB''\), \(CC''\) in an arbitrary direction, meeting the lines containing the opposite sides at \(A''\), \(B''\), \(C''\), these points and the midpoints \(A'\), \(B'\), \(C'\) of those same sides will all lie on one parabola.} And conversely, \Sp{if through the midpoints \(A'\), \(B'\), \(C'\) of the sides of a given triangle \(ABC\) we draw any parabola that meets those same sides again at \(A''\), \(B''\), \(C''\), the lines \(AA''\), \(BB''\), \(CC''\) will necessarily be parallel.}

\Head{\SecKey{I16-s16}16.}
By central projection we can deduce the following theorems from the preceding ones (15):

I. \Sp{Let any conic be circumscribed about a given triangle \(ABC\)} (\Go{en-fig-I16.6}{Fig. 6}), \Sp{and draw through an arbitrary point \(G\) and the vertices of the triangle the lines \(AG\), \(BG\), \(CG\), meeting the lines containing the opposite sides at \(A'\), \(B'\), \(C'\). Draw also the lines \(B'C'\alpha\), \(C'A'\beta\), \(A'B'\gamma\), meeting the lines containing the corresponding sides of the given triangle at \(\alpha\), \(\beta\), \(\gamma\), which lie on} \NFolio{S1}{205}\Sp{one line \(\alpha\beta\gamma\). Finally, let \(P\) be the pole of this line, and draw the lines \(PA'\alpha'\), \(PB'\beta'\), \(PC'\gamma'\), meeting the line \(\alpha\beta\gamma\) at \(\alpha'\), \(\beta'\), \(\gamma'\) respectively. The lines \(AA''\alpha'\), \(BB''\beta'\), \(CC''\gamma'\), meeting the sides of the given triangle at \(A''\), \(B''\), \(C''\), will all three meet at the same point \(P'\); the six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) will lie on a second conic; the line \(\alpha\beta\gamma\) will be a common secant of this second conic and the first; the poles \(P\), \(O\) of this line with respect to the two conics and the two points \(G\) and \(P'\) will lie on one line \(PGOP'\), on which they will be arranged harmonically. Furthermore, if through any point \(D\) on the conic circumscribed about the given triangle and through each of the points \(\alpha'\), \(\beta'\), \(\gamma'\) we draw lines, their intersections with the corresponding sides of the given triangle will all three lie on one line.}

\Figs{\OneFig{I16.6}{6}}
And conversely,

II. \Sp{Through any point \(G\) in the plane of a given triangle \(ABC\) and through each of its vertices draw the lines \(AGA'\), \(BGB'\), \(CGC'\), meeting the lines containing the opposite sides at \(A'\), \(B'\), \(C'\) respectively. Then draw the lines \(B'C'\alpha\), \(C'A'\beta\), \(A'B'\gamma\), meeting the lines containing those same sides at \(\alpha\), \(\beta\), \(\gamma\), three points that will lie on one line \(\alpha\beta\gamma\). If through another arbitrary point \(P\) we draw the lines \(PA'\alpha'\), \(PB'\beta'\), \(PC'\gamma'\), which meet the line \(\alpha\beta\gamma\) at \(\alpha'\), \(\beta'\), \(\gamma'\), the lines \(A\alpha'\), \(B\beta'\), \(C\gamma'\) will meet at the same point \(P'\). Now, if from the points \(\alpha'\), \(\beta'\), \(\gamma'\) we draw oblique lines to the lines containing the opposite sides of the given triangle so that they meet at one point \(D\) and their feet lie on one line, the locus of the point \(D\) will be a certain conic circumscribed about the given triangle; the point \(P\) will be the pole of the line \(\alpha\beta\gamma\) with respect to this conic, etc.}

Or, in other words:

\Sp{If through any point \(P'\) in the plane of a given triangle \(ABC\) and through its vertices we draw the lines \(AP'\), \(BP'\), \(CP'\), and then draw an arbitrary line \(\alpha'\beta'\gamma'\) meeting those lines at \(\alpha'\), \(\beta'\), \(\gamma'\) respectively, there will then be infinitely many points \(D\) such that the lines \(D\alpha'\), \(D\beta'\), \(D\gamma'\) meet the corresponding sides of the given triangle at three points lying on one line, and the locus of these points \(D\) will be a certain conic circumscribed about the given triangle, etc.}

III. \Sp{The two points \(P\), \(P'\)} (1) \Sp{are homologous points with respect to the triangles \(ABC\), \(A'B'C'\); when one of them falls} \NFolio{S1}{206}\Sp{on the line \(\alpha\beta\gamma\), the other coincides with that point, and the conic through the six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) then touches the line \(\alpha\beta\gamma\) at this point \(P\) or \(P'\).}

And conversely,

\Sp{if a conic passes through three given points \(A'\), \(B'\), \(C'\) and touches a given line \(\alpha\beta\gamma\) at a certain point \(Q\), it will meet the lines containing the sides of the triangle \(ABC\), determined by the lines \(A'\alpha\), \(B'\beta\), \(C'\gamma\), at three points \(A''\), \(B''\), \(C''\), which will lie on the lines \(AQ\), \(BQ\), \(CQ\), and} \emph{vice versa}, \Sp{etc.}

This property is common to all conics that pass through the same three given points \(A'\), \(B'\), \(C'\) and touch the same line \(\alpha\beta\gamma\).

\Head{\SecKey{I16-s17}17.}
The preceding theorems have their \Sp{reciprocal polars}; here, for example, is one:

\Sp{Draw any line meeting the sides of a given triangle \(ABC\) at \(\alpha\), \(\beta\), \(\gamma\), and through any point \(D\) in the plane of this triangle draw the lines \(D\alpha\), \(D\beta\), \(D\gamma\). Then from the vertices of the given triangle we can draw oblique lines \(A\alpha'\), \(B\beta'\), \(C\gamma'\) to the respective opposite lines, so that they meet at one point \(E\) and their feet \(\alpha'\), \(\beta'\), \(\gamma'\) lie on one line. This line will envelop a certain conic inscribed in the given triangle; etc.}

\Head{\SecKey{I16-s18}18.}
Circumscribe any conic about a given triangle \(ABC\) (\Go{en-fig-I16.7}{Fig. 7}). Through the vertices of the triangle and any point \(P'\) in its plane draw the lines \(AP'A''\alpha\), \(BP'B''\beta\), \(CP'C''\gamma\), meeting the lines containing the opposite sides of the triangle at \(A''\), \(B''\), \(C''\) and the curve at \(\alpha\), \(\beta\), \(\gamma\), respectively. If through any point \(D\) on this conic we draw the lines \(D\alpha\), \(D\beta\), \(D\gamma\), meeting the opposite sides of the given triangle at \(\alpha'\), \(\beta'\), \(\gamma'\), these three points will always lie on one line \(\alpha'\beta'\gamma'\) passing through the point \(P'\); for, from the inscribed hexagon \(D\beta BCA\alpha D\), for example, the three points \(\alpha'\), \(\beta'\), \(P'\) must lie on one line (\Name{Pascal}).

\Figs{\OneFig{I16.7}{7}}
As the point \(D\) moves along the curve, the line \(\alpha'\beta'\gamma'\) turns about its point \(P'\), and \emph{vice versa}.

\Head{\SecKey{I16-s19}19.}
Suppose the conic is a circle and the lines \(A\alpha\), \(B\beta\), \(C\gamma\) are perpendicular to the respective sides of the given triangle. Then the point \(D\) will be the focus of a parabola inscribed in the triangle, and we have (6)
\[P'A'' = A''\alpha, \quad P'B'' = B''\beta, \quad P'C'' = C''\gamma.\]
\NFolio{S1}{207}Draw the line \(DE\) parallel to \(\gamma P'\); it will be perpendicular to the tangent \(AB\). If it meets \(\alpha'\beta'\gamma'\) at \(E\) and \(AB\) at \(F\), we have
\[DF = FE, \text{ for } \gamma C'' = C''P';\]
it follows that the point \(E\) lies on the directrix of the parabola, and consequently the line \(\alpha'\beta'\gamma'\) is itself this directrix. Thus:

\Sp{The directrices of all parabolas inscribed in the same given triangle \(ABC\) all meet at the same point \(P'\), the intersection of the three altitudes of the triangle; and}

\Sp{The points of intersection of the three altitudes of all triangles circumscribed about the same parabola all lie on the directrix of that parabola}\Fn{This is theorem 5, proposed for proof on p. 134.}.

If we note that four given lines in a plane can all be touched by the same parabola, we have a proof of the following theorem:

\Sp{In the four triangles formed by taking three at a time of four lines drawn in the same plane, the points of concurrence of the three altitudes all four lie on one line}\Fn{This is theorem 8 on p. 128.}.

\Head{\SecKey{I16-s20}20.}
The feet \(F\), \(\ldots\) of the perpendiculars dropped from the focus \(D\) to the lines containing the sides of the triangle \(ABC\) lie on one line, parallel to the directrix \(\alpha'\beta'\gamma'\). This gives a very simple way to solve the following problem by projection:

\Sp{Let any conic be circumscribed about a given triangle \(ABC\). If from any point \(D\) on the curve we draw oblique lines to the sides of the triangle, parallel respectively to the diameters through the midpoints of those sides, their feet \(F\), \(\ldots\) will lie on one line. This being so, where on the curve must the point \(D\) lie for this line to be parallel to a given line?}

Indeed, if we draw the lines \(A\alpha\), \(B\beta\), \(C\gamma\) parallel to the respective diameters in question, and then through their point of concurrence \(P'\) draw the line \(\alpha'\beta'\gamma'\) parallel to the given line, the lines \(\alpha\alpha'\), \(\beta\beta'\), \(\gamma\gamma'\) will meet at the required point \(D\).

\Head{\SecKey{I16-s21}21.}
From what precedes we have the following further special case:

\Sp{The centers of all equilateral triangles circumscribed about the same parabola lie on the directrix of that parabola, and}

\NFolio{S1}{208}\Sp{The directrices of all parabolas inscribed in the same given equilateral triangle all pass through the center of that triangle.}

From this we infer (5 and 11) by parallel projection that

\Sp{Let any triangle \(ABC\) be circumscribed about a given parabola, and let \(Q\) be the point of concurrence of the lines joining its vertices to the points of contact on the respective opposite sides. If we consider all triangles for which this point \(Q\) is the same, the centers of gravity of all these triangles will lie on one line, the polar of the point \(Q\); the smallest ellipses circumscribed about those same triangles will be similar and similarly situated, and they will all meet at that same point \(Q\).}

And conversely,

\Sp{To each parabola inscribed in the same given triangle \(ABC\) there corresponds a point \(Q\) where the lines drawn from the vertices to the points of contact on the opposite sides meet; and the polars of all the points \(Q\) with respect to the corresponding parabolas all meet at the same point \(G\), the center of gravity of the triangle.}

\Head{\SecKey{I16-s22}22.}
If through the points \(A''\), \(B''\), \(C''\), the respective midpoints of the segments \(P'\alpha\), \(P'\beta\), \(P'\gamma\) (\Go{en-fig-I16.7}{Fig. 7}), we draw lines parallel respectively to \(D\alpha\), \(D\beta\), \(D\gamma\), they will pass through the respective midpoints of the segments \(P'\alpha'\), \(P'\beta'\), \(P'\gamma'\) and will meet at one point \(D'\) on the conic that would pass through the six points \(A'\), \(B'\), \(C'\), \(A''\), \(B''\), \(C''\) (6), so that the three points \(D\), \(D'\), \(P'\) will lie on a straight line. From this follows a theorem due to M. \Name{Lamé}:

\Sp{Four points \(A\), \(B\), \(C\), \(P'\) given in one plane determine three pairs of lines, \(AP'\) and \(BC\), \(BP'\) and \(CA\), \(CP'\) and \(AB\), which meet at \(A''\), \(B''\), \(C''\) respectively. If we cut these pairs of lines by any line \(\alpha'\beta'\gamma'P'\) drawn through \(P'\), and if through the points \(A''\), \(B''\), \(C''\) and the midpoints of the segments of this line we draw the lines \(A''D'\), \(B''D'\), \(C''D'\), these lines will meet at one point \(D'\), and the locus of this point will be a conic passing through the points \(A''\), \(B''\), \(C''\) and the midpoints of the segments \(BC\), \(CA\), \(AB\), \(AP'\), \(BP'\), \(CP'\), etc.}

\Head{\SecKey{I16-s23}23.}
Let us return once again to the case where the conic circumscribed about the given triangle \(ABC\) is a circle. In this case the point \(D\) is the focus and the line \(\alpha'\beta'\gamma'P'\) the directrix of a parabola inscribed in the triangle; consequently, the polar of the point \(P'\) with respect to the parabola passes through the \NFolio{S1}{209}point \(D\) and is perpendicular to the line \(P'D\). This polar will therefore envelop a certain conic whose focus is \(P'\) and whose principal axis coincides (5) with the diameter \(PP'\) of the circle circumscribed about the triangle. Thus:

\Sp{The polars of the point \(P'\) where the three altitudes of a given triangle \(ABC\) meet, with respect to all parabolas inscribed in the triangle, envelop a certain conic whose focus is the point \(P'\), whose principal axis passes through the center of the circle circumscribed about the given triangle, and which is inscribed in the triangle formed by drawing parallels to the sides of the given triangle through its vertices.}

Or, more generally, by projection:

\Sp{The polars of any point \(P'\) in the plane of a given triangle \(ABC\), with respect to all parabolas inscribed in that triangle, envelop a conic inscribed in the triangle formed by drawing parallels to the three sides of the given triangle through its vertices.}

\Head{\SecKey{I16-s24}24.}
It follows further from this by central projection (12) that:

\Sp{The polars of any point in the plane of a complete quadrilateral, with respect to all conics inscribed in that quadrilateral, envelop a new conic touching the three diagonals of the same quadrilateral.}

\Head{\SecKey{I16-s25}25.}
When the point \(P'\) goes to infinity, its polars become diameters whose conjugates meet at that point \(P'\) and are therefore parallel. Since the former are tangent to a certain conic (24), they will be parallel in pairs. From this we conclude that

\Sp{Among the conics inscribed in the same given quadrilateral, no three can have pairs of conjugate diameters parallel to each other; but if we draw any pair of conjugate diameters for one of these conics, there will be another inscribed conic with two conjugate diameters parallel to those.} Thus:

\Sp{If we are asked to inscribe in a quadrilateral a conic with two conjugate diameters parallel to two given lines, the problem will have at most two solutions.}

\Head{\SecKey{I16-s26}26.}
We know that the centers of all the conics \(C\), \(C'\), \(C''\), \(\ldots\) inscribed in the same given complete quadrilateral lie on the line \(D\) joining the midpoints of its three diagonals. The conjugates \(\Delta\), \(\Delta'\), \(\Delta''\), \(\ldots\) of this common diameter \(D\) touch a certain conic \(S\) (25), \NFolio{S1}{210}so in general there must be two among the diameters \(\Delta\), \(\Delta'\), \(\Delta''\), \(\ldots\) that are parallel to an arbitrary line \(L\). Conversely, among the conjugates of the diameters parallel to a given line \(L\), there are generally two that coincide with the line \(D\); from this we conclude that this line touches the conic \(S\). Thus:

\Sp{For the conics inscribed in the same given quadrilateral, the conjugates of the diameters parallel to one and the same line envelop one conic, and} \emph{all the enveloped conics that result from varying the direction of this line are inscribed in the complete quadrilateral formed by the locus of the centers of the conics of the first series and by the three diagonals of the given complete quadrilateral.}

\Head{\SecKey{I16-s27}27.}
Parallel diameters meet at one point at infinity, and when their common direction varies, all the points of concurrence lie on one line, also at infinity. The poles of this line with respect to the same conics are their centers, which lie on the line joining the midpoints of the three diagonals of the given complete quadrilateral. From this, by central projection, we deduce the following theorems:

\(1^{0}\). \Sp{The poles of any line, with respect to all conics inscribed in the same given complete quadrilateral, lie on one line;} \(2^{0}\). \Sp{the polars of any point on this line envelop a certain conic, and} \emph{all the enveloped conics that we get by varying the position of this point on the line are inscribed in the quadrilateral whose sides are that same line and the three diagonals of the given complete quadrilateral;} \(3^{0}\). \Sp{if the polar turns about a point on it, the line of poles will envelop a new conic, etc.}

\Head{\SecKey{I16-s28}28.}
These various theorems have their \Sp{reciprocal polars}; here, for example, is one:

\(1^{0}\). \Sp{The polars of any point, with respect to all conics circumscribed about the same given quadrilateral, all meet at one point;} \(2^{0}\). \Sp{the poles of any line passing through this point lie on a certain conic, and} \emph{all the conics of this kind that we get by varying the direction of the line drawn through this point are circumscribed about the quadrilateral whose vertices are that same point and the three points where the pairs of lines joining the four vertices of the given quadrilateral two by two meet;} \(3^{0}\). \Sp{if the pole traces a line, the point of concurrence of the polars will trace a new conic, etc.}

\selectlanguage{english}\frenchspacing
\UnitStart{I17}{No. 17}{17. Radii of Circles and Spheres (1828)}
\Source{\emph{Annales de Math\'ematiques} 19 (1828), pp.~85--96}
\PaperTitle{\NFolio{S1}{213}An Investigation of the Relations between the Radii of Circles Touching Three Given Lines in a Plane and between the Radii of Spheres Touching Four Given Planes in Space.}
I. Let \(a\), \(b\), \(c\) be the three sides of a triangle. Taken as lines extending indefinitely, these sides divide the plane of the triangle into \Sp{seven} regions, only one of which is bounded, namely the triangle itself. Three of the other six are each bounded by one side of the triangle and the extensions of the other two beyond its endpoints. The last three are the angles opposite the respective angles of the triangle.

Since three conditions are needed to determine a circle, it is only in the first four regions that we can look for inscribed circles. One of these circles will lie inside the triangle; it is, strictly speaking, the \Sp{inscribed} circle, and we will denote its radius by \(r\). The other three will be what M. \emph{L'Huilier} called the \Sp{excircles}, and we will denote their radii by \(\alpha\), \(\beta\), \(\gamma\), according to the sides of the triangle on which they rest. It is easy to prove that all four circles are touched by the circle drawn through the midpoints of the sides of the triangle.

Let \(T\) be the area of the triangle. By considering the triangles that have the three sides \(a\), \(b\), \(c\) of the given triangle as their bases and the centers of the four circles as their vertices, we have
\[\left\{\begin{aligned} 2T &= r(a+b+c), \\ 2T &= \alpha(b+c-a), \\ 2T &= \beta(c+a-b), \\ 2T &= \gamma(a+b-c). \end{aligned}\right. \tag{1}\]
If we multiply these equations respectively by \(-\alpha\beta\gamma\), \(+\beta\gamma r\), \(+\gamma\alpha r\), \(+\alpha\beta r\), add the products, and divide by \(2T\), we find
\[\alpha\beta\gamma = r(\beta\gamma+\gamma\alpha+\alpha\beta),\]
\NFolio{S1}{214}or
\[\frac{1}{r} = \frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}; \tag{2}\]
that is, \Sp{the reciprocal of the radius of the circle inscribed in a triangle is equal to the sum of the reciprocals of the radii of the three excircles of the same triangle}\Fn{Several months ago M. \Name{Bobillier} sent us this theorem, along with several others, in a note that lack of space has so far kept us from publishing. \Right{\Name{J. D. Gergonne.}}}.

Or, in other words, \Sp{the rectangular parallelepiped constructed on the radii of the three excircles is equal in volume to the sum of the three rectangular parallelepipeds constructed on those same radii, taken two at a time, and on the radius of the inscribed circle.}

By means of relation (2), the radius of each of the four circles is determined by the radii of the other three.

If the triangle is equilateral, we have
\[\alpha = \beta = \gamma = 3r = h,\]
where \(h\) is the altitude of the triangle.

II. Noting that
\[16T^{2} = (a+b+c)(b+c-a)(c+a-b)(a+b-c),\]
we multiply equations (1) and, on simplifying, find
\[T^{2} = \alpha\beta\gamma r, \tag{3}\]
hence
\[T = \sqrt{\alpha\beta\gamma r};\]
that is, \Sp{the area of a triangle is equal to the square root of the product of the radii of the four circles that touch all three of its sides.} This theorem was first published by \Name{Mahieu} and later by M. \emph{L'Huilier}. (Annales, vol. I, p. 150)\Fn{This theorem is also in M. \Name{Bobillier}'s note. \Right{\Name{J. D. Gergonne.}}}.

For a spherical triangle we would have
\[\sin\frac{1}{2}T = \frac{\sqrt{\operatorname{tang}\alpha\operatorname{tang}\beta\operatorname{tang}\gamma\operatorname{tang}r}}{2\cos\frac{1}{2}a\cos\frac{1}{2}b\cos\frac{1}{2}c}.\]
If from equation (3) we eliminate the four radii in turn by means of relation (2), we find
\[\left\{\begin{aligned} T^{2} &= \frac{\alpha^{2}\beta^{2}\gamma^{2}}{\beta\gamma+\gamma\alpha+\alpha\beta} = r^{2}\frac{\beta^{2}\gamma^{2}}{\beta\gamma-r(\beta+\gamma)} \\ &= r^{2}\frac{\gamma^{2}\alpha^{2}}{\gamma\alpha-r(\gamma+\alpha)} = r^{2}\frac{\alpha^{2}\beta^{2}}{\alpha\beta-r(\alpha+\beta)}. \end{aligned}\right. \tag{4}\]
\NFolio{S1}{215}From equations (1), using (3), we get
\[\left\{\begin{aligned} a &= \frac{\alpha-r}{\alpha r}T = (\alpha-r)\sqrt{\frac{\beta\gamma}{\alpha r}}, \\ b &= \frac{\beta-r}{\beta r}T = (\beta-r)\sqrt{\frac{\gamma\alpha}{\beta r}}, \\ c &= \frac{\gamma-r}{\gamma r}T = (\gamma-r)\sqrt{\frac{\alpha\beta}{\gamma r}}, \end{aligned}\right. \tag{5}\]
hence
\[\frac{a\alpha}{\alpha-r} = \frac{b\beta}{\beta-r} = \frac{c\gamma}{\gamma-r} = \frac{T}{r}, \tag{6}\]
and consequently, by (3),
\[abc = \frac{(\alpha-r)(\beta-r)(\gamma-r)}{r^{2}}T. \tag{7}\]
Let \(R\) be the radius of the circumscribed circle; we know that
\[R = \frac{abc}{4T},\]
so by (7),
\[R = \frac{(\alpha-r)(\beta-r)(\gamma-r)}{4r^{2}}. \tag{8}\]
Eliminating \(r\) from this expression by means of relation (2), we find
\[R = \frac{(\beta+\gamma)(\gamma+\alpha)(\alpha+\beta)}{4(\beta\gamma+\gamma\alpha+\alpha\beta)} \tag{9}\]\Fn{From equations (5) we can write
\[abc = T^{3}\left(\frac{1}{r}-\frac{1}{\alpha}\right)\left(\frac{1}{r}-\frac{1}{\beta}\right)\left(\frac{1}{r}-\frac{1}{\gamma}\right),\]
or, expanding and arranging the terms,
\[abc = T^{3}\left\{\frac{1}{r^{3}}-\left(\frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}\right)\frac{1}{r^{2}}+\left(\frac{1}{\beta\gamma}+\frac{1}{\gamma\alpha}+\frac{1}{\alpha\beta}\right)\frac{1}{r}-\frac{1}{\alpha\beta\gamma}\right\}.\]
By relation (2) the first two terms of this expansion cancel, and we have simply
\[abc = T\left(\frac{T^{2}}{\beta\gamma r}+\frac{T^{2}}{\gamma\alpha r}+\frac{T^{2}}{\alpha\beta r}-\frac{T^{2}}{\alpha\beta\gamma}\right),\]
or, by (3),
\[abc = T(\alpha+\beta+\gamma-r),\]
and finally
\[R = \frac{1}{4}(\alpha+\beta+\gamma-r);\]
that is, \Sp{the radius of the circle circumscribed about a triangle is one quarter of the excess of the sum of the radii of its three excircles over the radius of its inscribed circle.} This elegant theorem is due to M. \Name{Bobillier}. \Right{\Name{J. D. Gergonne.}}}. \NFolio{S1}{216}If from the same expression we eliminate \(\alpha\), \(\beta\), \(\gamma\) in turn by means of the same relation, we find
\[\left\{\begin{aligned} R &= \frac{(\beta-r)(\gamma-r)(\beta+\gamma)}{4(\beta\gamma-\beta r-\gamma r)} \\ &= \frac{(\gamma-r)(\alpha-r)(\gamma+\alpha)}{4(\gamma\alpha-\gamma r-\alpha r)} \\ &= \frac{(\alpha-r)(\beta-r)(\alpha+\beta)}{4(\alpha\beta-\alpha r-\beta r)}. \end{aligned}\right. \tag{10}\]

III. If the triangle is assumed to be right-angled, and we denote the hypotenuse by \(c\), we have
\[2T = ab,\]
so that equations (1) become
\[\left\{\begin{aligned} \alpha &= \frac{ab}{b+c-a}, \\ \beta &= \frac{ab}{c+a-b}, \\ \gamma &= \frac{ab}{a+b-c}, \\ r &= \frac{ab}{a+b+c}. \end{aligned}\right. \tag{11}\]
Dividing each of the first three equations by the last and clearing denominators, we get
\[r(a+b+c) = \alpha(b+c-a) = \beta(c+a-b) = \gamma(a+b-c),\]
from which we readily find
\[\frac{\beta(\alpha-r)}{a} = \frac{\alpha(\beta-r)}{b} = \frac{r(\alpha+\beta)}{c}. \tag{12}\]
Thus (11), if the three sides of the right triangle are commensurable, the radii of the four circles will be commensurable too, and conversely (12).

If, for example, we take the triangle of \Name{Pythagoras}, for which we have
\[a = 3, \quad b = 4, \quad c = 5,\]
we will have
\[\alpha = 2, \quad \beta = 3, \quad \gamma = 6, \quad r = 1.\]
The equation
\[a^{2}+b^{2} = c^{2}\]
gives
\[2ab = (a+b)^{2}-c^{2},\]
or
\[2ab = (a+b+c)(a+b-c);\]
but the last two equations (11) give
\[\gamma r = \frac{a^{2}b^{2}}{(a+b+c)(a+b-c)};\]
\NFolio{S1}{217}hence
\[\gamma r = \frac{ab}{2} = T,\]
which, compared with equation (3), gives
\[\alpha\beta = \gamma r = T; \tag{13}\]
that is, \Sp{in every right triangle the rectangle on the radii of the excircles corresponding to the two sides of the right angle is equal in area to the rectangle on the radii of the inscribed circle and the excircle corresponding to the hypotenuse, and both are equal in area to the triangle.}

IV. Let \(a\), \(b\), \(c\), \(d\) be the four faces of a tetrahedron in order of size, from largest to smallest. Taken as planes extending indefinitely, these faces divide space into \Sp{fifteen} regions, of which only \Sp{one} is bounded, namely the tetrahedron itself. \Sp{Four} of the remaining fourteen are each bounded by one face of the tetrahedron and by the extensions of the planes of the other three beyond that face. There are \Sp{six} each bounded by the extensions of the planes of the four faces beyond a single edge. Finally, the last four are trihedral angles opposite those of the tetrahedron.

Since four conditions are needed to determine a sphere, it is only in the first eleven regions that we can look for inscribed spheres. But it is easy to see that there cannot be spheres at once in all six regions along the edges, which are opposite in pairs, and that if a sphere exists in one of them, none can be inscribed in the opposite region. There can therefore be no more than eight spheres, one inscribed and seven exscribed, touching all four faces of a tetrahedron at once when the faces are taken as planes extending indefinitely. The exscribed spheres fall into two classes: four are exscribed to the faces and the other three to the edges.

Let \(r\) be the radius of the inscribed sphere; let \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) be the radii of the four spheres exscribed to the faces \(a\), \(b\), \(c\), \(d\) respectively; let \(\alpha'\), \(\beta'\), \(\gamma'\) be the radii of the spheres exscribed respectively to the edges \(ad\) or \(bc\), \(bd\) or \(ca\), \(cd\) or \(ab\); and finally let \(T\) be the volume of the tetrahedron.

By considering the tetrahedra that have the faces of the tetrahedron \(T\) as their bases and, in each set, the center of one of these spheres as their common vertex, we readily find
\[3T = r(a+b+c+d), \tag{1}\]
\[3T = \alpha(b+c+d-a), \tag{2}\]
\[3T = \beta(c+d+a-b), \tag{3}\]
\[3T = \gamma(d+a+b-c), \tag{4}\]
\NFolio{S1}{218}\[3T = \delta(a+b+c-d), \tag{5}\]
\[3T = \pm\alpha'(b+c-a-d), \tag{6}\]
\[3T = \pm\beta'(c+a-b-d), \tag{7}\]
\[3T = \pm\gamma'(a+b-c-d); \tag{8}\]
the signs on the right-hand sides of the last three equations are to be chosen so that those sides are positive.

From equations (2), (3), (4), (5) we readily get
\[\left\{\begin{aligned} a &= \frac{3T}{4}\left(\frac{1}{\beta}+\frac{1}{\gamma}+\frac{1}{\delta}-\frac{1}{\alpha}\right), \\ b &= \frac{3T}{4}\left(\frac{1}{\gamma}+\frac{1}{\delta}+\frac{1}{\alpha}-\frac{1}{\beta}\right), \\ c &= \frac{3T}{4}\left(\frac{1}{\delta}+\frac{1}{\alpha}+\frac{1}{\beta}-\frac{1}{\gamma}\right), \\ d &= \frac{3T}{4}\left(\frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}-\frac{1}{\delta}\right). \end{aligned}\right. \tag{9}\]
Substituting these values into equation (1), we find
\[\frac{2}{r} = \frac{1}{\alpha}+\frac{1}{\beta}+\frac{1}{\gamma}+\frac{1}{\delta}; \tag{10}\]
that is, \Sp{the sum of the reciprocals of the radii of the spheres exscribed to the faces of a tetrahedron is twice the reciprocal of the radius of its inscribed sphere.}

Substituting the same values (9) into equations (6), (7), (8) gives
\[\left\{\begin{aligned} \pm\frac{2}{\alpha'} &= \frac{1}{\alpha}+\frac{1}{\delta}-\frac{1}{\beta}-\frac{1}{\gamma}, \\ \pm\frac{2}{\beta'} &= \frac{1}{\beta}+\frac{1}{\delta}-\frac{1}{\gamma}-\frac{1}{\alpha}, \\ \pm\frac{2}{\gamma'} &= \frac{1}{\gamma}+\frac{1}{\delta}-\frac{1}{\alpha}-\frac{1}{\beta}; \end{aligned}\right. \tag{11}\]
that is, \Sp{the sum of the reciprocals of the radii of the spheres exscribed to two faces of a tetrahedron, less the sum of the reciprocals of the radii of the spheres exscribed to the other two faces, is twice the reciprocal of the radius of the sphere exscribed to the edge of the first two faces or to the edge of the last two.}

We see, then, that the radii of our eight spheres are linked by four relations, by means of which four of them are determined by the other four.

\NFolio{S1}{219}By adding each of equations (11) in turn to equation (10), and by subtracting each from it, we get
\[\left\{\begin{aligned} \frac{1}{\alpha}+\frac{1}{\delta} &= \frac{1}{r}\pm\frac{1}{\alpha'}, \\ \frac{1}{\beta}+\frac{1}{\delta} &= \frac{1}{r}\pm\frac{1}{\beta'}, \\ \frac{1}{\gamma}+\frac{1}{\delta} &= \frac{1}{r}\pm\frac{1}{\gamma'}, \end{aligned}\right. \tag{12}\]
\[\left\{\begin{aligned} \frac{1}{\beta}+\frac{1}{\gamma} &= \frac{1}{r}\mp\frac{1}{\alpha'}, \\ \frac{1}{\gamma}+\frac{1}{\alpha} &= \frac{1}{r}\mp\frac{1}{\beta'}, \\ \frac{1}{\alpha}+\frac{1}{\beta} &= \frac{1}{r}\mp\frac{1}{\gamma'}; \end{aligned}\right. \tag{13}\]
that is, \Sp{the sum of the reciprocals of the radii of the spheres exscribed to two faces of a tetrahedron is equal to the sum or difference of the reciprocals of the radii of the inscribed sphere and the sphere exscribed to the edge of those two faces or to its opposite edge.}

If the tetrahedron is regular, we have
\[\begin{gathered} \alpha = \beta = \gamma = \delta = 2r, \\ \alpha' = \beta' = \gamma' = \infty, \end{gathered}\]
which gives the following theorem:

\Sp{If in a regular trihedral angle whose three plane angles are two thirds of a right angle we inscribe a sequence of spheres so that each touches the one immediately preceding it, the radii of these spheres will form a geometric progression with common ratio two.}

\selectlanguage{english}\frenchspacing
\UnitStart{I18}{No. 18}{18. Theorems to Be Proved (1828)}
\Source{\emph{Annales de Math\'ematiques} (Gergonne) 18, pp.~302--304, 339--340, 378--380, and 19, pp.~36, 96, 128 (1828)}
\PaperTitle{\NFolio{S1}{223}Theorems to Prove and Problems to Solve.}
\Head{\HeadMark{I18-h1118}{Theorems on the Complete Quadrilateral}Theorems on the Complete Quadrilateral.}
Let four lines \(A\), \(B\), \(C\), \(D\) meet in pairs at six points and consequently lie in the same plane.

\(1^{0}\). These four lines, taken three at a time, form four triangles whose circumscribed circles all four pass through the same point \(P\).

\(2^{0}\). The centers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of these four circles lie, together with the point \(P\), on the circumference of a fifth circle.

\(3^{0}\). The feet of the perpendiculars dropped from the point \(P\) to the lines \(A\), \(B\), \(C\), \(D\) all four lie on one line \(R\), and this property belongs to the point \(P\) alone.

\(4^{0}\). The points of concurrence of the perpendiculars dropped from the vertices to the lines containing the opposite sides in the four triangles (\(1^{0}\).) lie on one line \(R'\).

\(5^{0}\). The lines \(R\) and \(R'\) are parallel, and the line \(R\) passes through the midpoint of the perpendicular dropped from the point \(P\) to \(R'\).

\(6^{0}\). The midpoints of the diagonals of the complete quadrilateral formed by the four lines \(A\), \(B\), \(C\), \(D\) all three lie on one line \(R''\) (\Name{Newton}).

\(7^{0}\). The line \(R''\) is a common perpendicular to the two lines \(R\), \(R'\).

\(8^{0}\). For each of the four triangles (\(1^{0}\).) there is one inscribed circle and there are three excircles. This makes \Sp{sixteen} circles in all, whose centers lie four at a time on a circumference, giving rise to \Sp{eight} new circles.

\(9^{0}\). These eight new circles fall into two groups such that each of the four circles in one group cuts all the circles in the other group orthogonally. It follows that the centers of the \NFolio{S1}{224}circles in the two groups lie on two lines perpendicular to each other.

\(10^{0}\). Finally, these last two lines meet at the point \(P\) mentioned above.

\ShortRule
\Head{\HeadMark{I18-h1131}{Other Theorems in Geometry}Other Theorems in Geometry.}
\(1^{0}\). If we draw three circles \(A\), \(B\), \(C\) so that each touches one side of a triangle and the extensions of the other two, and then draw three more circles \(A'\), \(B'\), \(C'\) so that each touches two of the first three externally and the third internally, these last three will meet at the same point \(P\), and the lines joining this point \(P\) to the centers of the first three will be perpendicular to the three sides of the triangle respectively.

\(2^{0}\). If we draw four spheres \(A\), \(B\), \(C\), \(D\) so that each touches one face of a tetrahedron and the extensions of the other three, and then draw four more spheres \(A'\), \(B'\), \(C'\), \(D'\) so that each touches three of the first four externally and the fourth internally, these last four will meet at the same point \(P\), and the lines joining this point \(P\) to the centers of the first four will be perpendicular to the four faces of the tetrahedron respectively.

\ShortRule
\Head{\HeadMark{I18-h1135}{Theorems on the Hexagrammum mysticum}Theorems on the Hexagrammum mysticum.}
Six points, taken arbitrarily on any conic, are the vertices of \Sp{sixty} inscribed hexagons and the points of contact of \Sp{sixty} circumscribed hexagons (\Name{Carnot}, Géométrie de position), which have the following properties:

\begin{Facing}
\(1^{0}\). In each inscribed hexagon, the points where the lines containing the opposite sides meet all three lie on one line \(D\) (\Name{Pascal}), so that we get sixty lines \(D\);

\Across
\(1^{0}\). In each circumscribed hexagon, the lines joining the opposite vertices all three meet at one point \(P\) (\Name{Brianchon}), so that we get sixty points \(P\).

\end{Facing}

\begin{Facing}
\(2^{0}\). These sixty lines \(D\) meet, three at a time, at one point \(p\), so that we get twenty points \(p\);

\Across
\(2^{0}\). These sixty points \(P\) lie, three at a time, on one line \(d\), so that we get twenty lines \(d\);

\end{Facing}

\begin{Facing}
\NFolio{S1}{225}\(3^{0}\). These twenty points \(p\) lie, four at a time, on one line \(\delta\), so that we get five lines \(\delta\);

\Across
\NFolioR{S1}{225}\(3^{0}\). These twenty lines \(d\) meet, four at a time, at one point \(\varpi\), so that we get five points \(\varpi\);

\end{Facing}

\begin{Facing}
\(4^{0}\). These five lines \(\delta\) meet at one point \(\varpi'\);

\Across
\(4^{0}\). These five points \(\varpi\) lie on one line \(\delta'\);

\end{Facing}

\(5^{0}\). The sixty points \(P\) are the respective poles of the sixty lines \(D\);

\(6^{0}\). The twenty points \(p\) are the respective poles of the twenty lines \(d\);

\(7^{0}\). The five points \(\varpi\) are the respective poles of the five lines \(\delta\);

\(8^{0}\). Finally, the point \(\varpi'\) is the pole of the line \(\delta'\).

\ShortRule
\Head{\HeadMark{I18-h1150}{Theorems in Geometry}Theorems in Geometry.}
I. Let two nonconcentric circles \(C\), \(c\) be given in the same plane; to fix ideas, let us suppose at first that one lies inside the other.

Draw a sequence of circles \(O_{1}\), \(O_{2}\), \(O_{3}\), \(O_{4}\), \(\ldots\), the first required only to be inscribed in the space between the two circles \(C\), \(c\), and each of the others required not only to be inscribed in this space but also to touch the one immediately preceding it in the sequence.

As we carry on constructing this sequence of circles, either it will continue indefinitely, giving us new circles all different from those already drawn, or else, after going \(n\) times around the space between the two given circles \(C\), \(c\), we will reach a last circle \(O_{m}\) tangent to the first \(O_{1}\), and the sequence will end with this last circle.

The first thing to prove is that this outcome is independent of the position of the first circle \(O_{1}\) in the sequence and depends only on the relative sizes and positions of the two given circles \(C\), \(c\); that is, according to the sizes and positions of these two circles, the sequence will be finite or unlimited, whatever the circle \(O_{1}\) may be.

The further problem is to prove that, when the sequence is finite, if \(R\), \(r\) denote the respective radii of the two circles \(C\), \(c\), and \(d\) the distance between their centers, we must have this remarkable equation:
\[(R-r)^{2}-4rR\operatorname{tang}^{2}\frac{n}{m}\pi = d^{2}.\]
\NFolio{S1}{226}If the two given circles lie outside each other, the equation will be
\[(R+r)^{2}+4rR\operatorname{tang}^{2}\frac{n}{m}\pi = d^{2}\]\Fn{Here is a much simpler theorem that must also be true. Let two nonconcentric circles \(C\), \(c\) be drawn in one plane; to fix ideas, let us suppose that one lies inside the other. \NPar Let \(A_{1}\), \(A_{2}\), \(A_{3}\), \(A_{4}\), \(\ldots\) be a sequence of chords of \(C\) tangent to \(c\), the first arbitrary and each of the following chords required to have an endpoint in common with the one immediately preceding it. \NPar Either the number of these chords will be unlimited, or else, after going \(n\) times around the space between the two circles \(C\), \(c\), we will reach a last chord \(A_{m}\) that ends at the starting point of the first \(A_{1}\), so that the \(m\) chords form a star polygon inscribed in \(C\) and circumscribed about \(c\). \NPar The first thing to prove would be that these alternatives do not depend at all on the position of the first chord \(A_{1}\), but only on the radii \(R\), \(r\) of the two circles and the distance \(d\) between their centers. The next would be to find, in the latter case, the relation that must hold among the quantities \(m\), \(n\), \(R\), \(r\), \(d\). \NPar It has already been established (Annales, vol. I, p. 149, vol. III, p. 346, and vol. XIV, p. 54) that, in the case of \(m = 3\) and \(n = 1\), this relation is
\[R^{2}\mp 2rR = d^{2}.\]
We can also pose the same problem for two circles drawn on the surface of a sphere, and it has been proved (Annales, vol. XIV, p. 59) that, in the case of \(m = 3\) and \(n = 1\), we must have
\[\{\sin(R+r)+\sin(R-r)\}\{3\sin(R\mp r)-\sin(R\pm r)\} = 4\sin^{2}d.\]
\Right{\Name{J. D. Gergonne.}}}.

\noindent The same holds for circles drawn on the surface of a sphere; the equation is then
\[\cos(R\mp r)\pm 2\sin r\sin R\operatorname{tang}^{2}\frac{n}{m}\pi = \cos d.\]

II. Let \(S\), \(s\) be two nonconcentric spheres, which, to fix ideas, we will first suppose to lie one inside the other; and inscribe an arbitrary third sphere \(\Sigma\) in the space between them.

Then draw a sequence of spheres \(O_{1}\), \(O_{2}\), \(O_{3}\), \(O_{4}\), \(\ldots\), the first of which, \(O_{1}\), is required only to touch all three spheres \(S\), \(s\), \(\Sigma\) at once, while each of the others is required not only to touch those same three spheres, but also to touch the one immediately preceding it in the sequence.

Either the sequence of these spheres will continue indefinitely, or else, after \(n\) revolutions around the sphere \(s\), we will reach a last sphere \(O_{m}\) touching the first \(O_{1}\). The first thing to prove would be that these alternatives depend neither on the arbitrary position of the sphere \(\Sigma\) nor on the equally arbitrary position of the first sphere \(O_{1}\) in the sequence, but only on the radii \(R\), \(r\) of the two given spheres \(S\) and \(s\) and the distance \(d\) between their centers.

\NFolio{S1}{227}It would also be necessary to prove that in the latter case we have
\[(R\pm r)^{2}\mp 16rR\sin^{2}\frac{n}{m}\pi = d^{2};\]
the lower signs correspond to the case where the given spheres \(S\), \(s\) lie outside each other.

\ShortRule
\Head{\HeadMark{I18-h1162}{A Problem of Position}A Problem of Position.}
Given the number of faces of a polyhedron, we may ask what kinds of faces it can have. Here are the results for the simplest cases:
\[\text{Solids}\left\{\begin{array}{r|c|c|c|c} & & \multicolumn{3}{c}{\text{Number of Faces.}} \\ & \text{Number of Cases.} & \text{Triang.} & \text{Quadrang.} & \text{Pentag.} \\ \hline \text{Tetrahedron} & 1 & 4 & \text{---} & \text{---} \\ \hline \text{Pentahedra} & 1 & 4 & 1 & \text{---} \\ & 2 & 2 & 3 & \text{---} \\ \hline \text{Hexahedra} & 1 & 6 & \text{---} & \text{---} \\ & 2 & 5 & \text{---} & 1 \\ & 3 & 4 & 2 & \text{---} \\ & 4 & 3 & 2 & 1 \\ & 5 & 2 & 4 & \text{---} \\ & 6 & 2 & 2 & 2 \\ & 7 & \text{---} & 6 & \text{---} \end{array}\right.\]
What is the general law?

\ShortRule
\Head{\HeadMark{I18-h1165}{A Problem in Geometry}A Problem in Geometry.}
If in any given trihedral angle we inscribe a sequence of spheres so that each touches the one immediately preceding it, what law will the radii of the spheres so inscribed follow?

\ShortRule
\NFolio{S1}{228}\Head{\HeadMark{I18-h1168}{Theorems in Geometry}Theorems in Geometry.}
\begin{Facing}
Let there be six points in one plane, three on one line and three on another. The points of one set, joined pair by pair to those of the other, give \Sp{nine} lines; these lines meet in pairs at \Sp{eighteen} new points, lying three at a time on \Sp{six} lines that themselves meet three at a time at \Sp{two} new points.

\Across
Let there be six lines in one plane, three meeting at one point and three at another. The lines of one set, intersected pair by pair with those of the other, give \Sp{nine} points of intersection; these points determine in pairs \Sp{eighteen} new lines, meeting three at a time at \Sp{six} points that themselves lie three at a time on \Sp{two} new lines.

\end{Facing}

\selectlanguage{english}\frenchspacing
\UnitStart{I19}{No. 19}{19. Systematic Development (1832)}
\Source{Book, Berlin: Fincke, 1832}
\PaperTitle{\NFolio{S1}{229}Systematic Development of the Dependence of Geometric Figures on One Another,}
\Center{with Consideration of the Work of Ancient and Modern Geometers on Porisms, Projection Methods, Geometry of Position, Transversals, Duality and Reciprocity, etc.}
\Right{``En observant ce que les résultats particuliers avaient de commun entre eux, on est successivement parvenu à des résultats fort étendus, et les sciences mathématiques sont à la fois devenues plus générales et plus simples.''\Qm{17}\Qt{17}{``By observing what particular results had in common, we have arrived step by step at very far-reaching results, and the mathematical sciences have become both more general and simpler.''}}
\Right{\Name{Laplace}, Leçons à l'Ecole normale\Qm{18}\Qt{18}{``Lectures at the École normale''}.}
\Center{Part One.}
\Center{With Plates XXVI--XXXVII, \Go{en-fig-I19.1}{Fig. 1}--\Go{en-fig-I19.57}{57}.}
\noindent \NFolio{S1}{230}This work (left unfinished) was published in 1832 (in Berlin by Fincke).

\NFolio{S1}{231}\Center{To His Excellency}
\Center{the}
\Center{Privy Minister of State}
\Center{Baron von Humboldt}
\Center{the author dedicates this work}
\Center{as a token}
\Center{of his deepest}
\Center{respect and gratitude}
\NFolio{S1}{233}\Head{\HeadMark{I19-h1185}{Preface}Preface.}
This work contains the final results of several years of research into those fundamental properties of space that hold the seed of all the theorems, porisms, and problems of geometry that ancient and modern times have so freely given us. For this host of properties torn apart from one another, it had to be possible to find a guiding thread and a common root, from which one could gain a comprehensive and clear view of the theorems and see more freely what is peculiar to each and how it stands in relation to the rest. If anyone undertook to prove all the theorems and solve all the problems that have become known up to now by the rules in use so far, it would take much time and effort, and in the end they would have produced only a collection of isolated feats, however ingenious, and no organically connected whole. This work has tried to uncover the organism through which the most diverse phenomena in the world of space are connected. There are a few quite simple fundamental relations that express the pattern by which the remaining mass of theorems develops in due order and without any difficulty. By properly making these few basic relations our own, we master the whole subject; order enters the chaos, and we see how all the parts fit naturally together and fall into ranks in the finest order, and how related parts come together in well-defined groups. In this way we come, as it were, to have at our disposal the elements from which nature starts, so as to endow figures with infinitely many properties with the greatest possible economy and in the simplest way. Here neither the synthetic nor the analytic method is the heart of the matter: it lies in uncovering the dependence of the figures on one another and \NFolio{S1}{234}the way their properties are passed on from simpler figures to more complex ones. This connection and passage are the true source of all the other isolated statements of geometry. Properties of figures (such as the conjugate diameters of conic sections, six points or rays forming an involution, the mystic hexagon and six-side, etc.), whose existence we formerly had to establish by contrived proofs and which, once found, stood there as something marvelous, now appear as necessary consequences of the least conspicuous properties of the fundamental elements we have found; the former are given a priori by the latter.

Now if this work really does reveal, so to speak, the course nature follows, then all the results developed here synthetically can of course be found by analytic means as well, and in my opinion there can be nothing at all \Sp{surprising} about that. The analyst who does this has done no more than their duty if they make use of every advance in science and learn from it so as to improve their method accordingly. It is, moreover, properly their business to generalize those results, and I should think their work would lose none of its value if they refrained from \Sp{putting on airs} with their guide.

The dispute that arose not long ago between the two French mathematicians who have done the most for geometry, over which is to be preferred, the \Sp{principle of duality} or the \emph{Théorie des polaires réciproques}\Qm{19}\Qt{19}{``Theory of reciprocal polars''}\Fn{\emph{Bulletin universel}\Qm{20}, August 1827, p. 109, and \emph{Annales de Mathématiques}\Qm{21}, vol. XVIII, p. 125.}\Qt{20}{``Universal Bulletin''}\Qt{21}{``Annals of Mathematics''}, is, I believe, settled unequivocally by the present development, so I do not think it necessary to go into it further here. Duality emerges with the fundamental forms themselves, while that theory comes to light only later, as a result of particular combinations of the fundamental forms. Yet even if \Name{Gergonne}'s principle proves in this respect to be the more primitive, the one nearer the source, \Name{Poncelet} deserves just as much credit for having done so much to develop and advance synthetic geometry that from now on it must not be treated with the disdain shown to it of late far too often and far too lightly. In addition, the theory in question emerges from the present development in a fuller and more general form than its earlier presentation allowed, though it should not be forgotten that \NFolio{S1}{235}the ingenious \Name{Möbius} was the first to bring to light a freer conception of this theory (Barycentrischer Calcül).

In its outward arrangement the work as a whole will consist of five parts, which are at the same time its five sections. The first will contain ``\Sp{projective lines, plane pencils of rays, and pencils of planes;}'' the second ``\Sp{projective planes and pencils of rays} (in space);'' the third ``\Sp{projective spaces;}'' the fourth ``\Sp{systems and nets of correlations} (including \Sp{systems and nets of involutions});'' and the fifth ``\Sp{a detailed and comprehensive treatment of curves and surfaces of the second degree, by construction and based on projective properties.}'' Two further parts will also be linked to this work. One will deal ``\Sp{with points and axes of mean distance} (including harmonic mean distance), \Sp{with transversals, etc.}'' and projective properties established earlier will be applied to this subject. The other part, by contrast, is devoted to elementary geometry and will contain chiefly ``\Sp{a systematic development of the problems and theorems on the intersection and contact of circles in the plane and on the surface of the sphere, and of spheres.}'' This last part was to have appeared in print earlier and was already worked out in 1826 except for an appendix that was to contain various applications of stereographic projection, as has already been indicated elsewhere (\Sp{Journal f. Mathem.}, vol. I, p. 163)\Fn{P. 21 of this edition.}. But several of the considerations it contains are only special cases of ones that occur in the first five parts, and, in turn, some theorems developed independently for circles and spheres can be transferred directly to particular systems of curves and surfaces of the second degree, as is shown in those five parts. It is therefore better to let it come only after them.

I found the main results developed in this work several years ago (the last of them, in fact, before the middle of 1828), at a time when, as a private tutor, I had more time and leisure at my disposal than I have had since, when burdensome official duties have not infrequently delayed the writing. That some of these results have meanwhile become public (notably, for example, part of the results in \Go{en-I19-s59}{§ 59} of this volume) is easy to explain, since I made no secret of them. This \Sp{interest} showed me that my investigations met with approval; it now gives me hope that the full account of them will not go unnoticed \NFolio{S1}{236}either, for it is not unlikely that by properly combining the results and ideas of one person with the methods of another, more than \Sp{one new discovery} can be made.

Since earlier work of mine, which I published in individual papers in the \Sp{Journal für Mathematik} and in the \emph{Annales de Mathématiques}, has met with the approval of impartial experts\Fn{See \emph{Annales de Mathém.}, vols. XVII (\Go{en-I19-s7}{No. 7}, \Go{en-I19-s10}{10}), XVIII and XIX; \emph{Bulletin des sciences mathématiques}\Qm{22}, vols. VII, VIII, IX, X and XI, 1827--1829; Allgemeine \emph{Literatur-Zeitung}, 1831; --- \Sp{Mathemat. Wörterb.}, parts 5 and 6; etc. Many results from those papers have already been taken up in textbooks and other works, and one paper and several of my individual theorems have been translated into French by \Name{Gergonne}, the editor of the \Sp{Annals} mentioned above.}\Qt{22}{``Bulletin of the Mathematical Sciences''}, I think I may hope with some confidence that the present work, which I have begun by the same method but on a more general and comprehensive plan, will be no less well received. Let me add the wish that the sympathetic reviewer may supply what I have left out: an account of how my work relates to older and more recent work by others on the same subject. I have attributed all the more important theorems already stated by others individually to their originators, as far as my knowledge goes.

Berlin, September 1832.

\Right{Steiner.}
\NFolio{S1}{237}\Head{\HeadMark{I19-h1194}{Introductory Concepts}Introductory Concepts.}
\SecKey{I19-s1}1. The fundamental notions needed in geometry are \Sp{space}, the \Sp{plane}, the \Sp{line} (straight line), and the \Sp{point}. For the considerations to follow in this work, we need to grasp clearly and keep in mind as \Sp{fundamental forms}, on the one hand, these elements in the way they are subordinate to one another, that is, in the way some contain others, and, on the other hand, certain combinations of them, as follows:

I. \Sp{The Line.} On a line we can conceive of infinitely many points following one another without interruption and extending to infinity in two opposite directions from any one of them.

II. \Sp{The Plane Pencil of Rays.} Infinitely many lines can be drawn through any point in a plane. The collection of all such lines is to be called a ``\Sp{plane pencil of rays},'' or a ``\Sp{pencil of rays in the plane}''; the lines, viewed as members of this combination, are to be called ``\Sp{rays},'' and the point at which the rays intersect is to be called the ``\Sp{center}'' of the pencil of rays.

III. \Sp{The Pencil of Planes.} We can conceive of infinitely many planes through any line; all such planes taken together are to be called a ``\Sp{pencil of planes},'' and the line in which the planes meet is to be called the ``\Sp{axis}'' of the pencil of planes.

IV. \Sp{The Plane.} A plane contains infinitely many lines and points, or plane pencils of rays. (Each point in the plane is the center of a pencil of rays lying in it.)

V. \Sp{The Pencil of Rays in Space.} Through any point in space we can conceive of infinitely many lines or rays in all possible directions. All such rays together are to be called a ``\Sp{pencil of rays in space},'' or simply a ``\Sp{pencil of rays},'' and the point at which \NFolio{S1}{238}the rays intersect is to be called the ``\Sp{center}'' of the pencil of rays. Such a pencil of rays contains not only infinitely many rays but also infinitely many plane pencils of rays (II.) and pencils of planes (III.) as subordinate forms or elements; for there are infinitely many planes that pass through its center, and all the rays lying in one such plane form a plane pencil of rays, while all such planes passing through one and the same ray form a pencil of planes. We will say of such plane pencils of rays and pencils of planes that they lie in the pencil of rays in space.

These five forms in space, considered in their relations to one another in various connections and combinations, make up the subject of the first five parts of this work. The result will show \Sp{that these forms are indeed the true foundation of synthetic geometry.}

The fundamental relations on which all the investigations rest are as follows.

The following are related to one another:

a) \Sp{Lines and Plane Pencils of Rays.} First a line and a plane pencil of rays are related to one another so that their elements are paired; that is, to each point of the line there corresponds a definite ray of the pencil of rays. Then lines are related to one another, and plane pencils of rays to one another, in the same way.

b) \Sp{Pencils of Planes with Both Lines and Plane Pencils of Rays.} A pencil of planes and a line or a plane pencil of rays are related so that their elements are paired; that is, each plane of the pencil of planes corresponds to a definite point of the line or a definite ray of the pencil of rays. Pencils of planes are likewise related to one another.

c) \Sp{Planes and Pencils of Rays (in Space).} First a plane and a pencil of rays are related to one another so that their elements correspond as follows:

to each point in the plane \(\ldots\) a ray in the pencil of rays,

to each line in the plane \(\ldots\) a plane in the pencil of rays.

\noindent Then they are also related so that their elements correspond in a different order. Similarly, planes are related to one another, and pencils of rays to one another.

d) \Sp{Spaces with One Another.} First two spaces (that is, space as a whole, or absolute space, thought of twice, so that the two spaces \NFolio{S1}{239}interpenetrate) are related to one another so that each element of one space corresponds to a definite element of the same kind in the other; and then they are related so that elements of different kinds correspond as well.

Just as the fundamental forms are by their nature opposed to one another, namely:

\(\alpha\)) the line \(\ldots\) the plane pencil of rays,

\(\beta\)) the line \(\ldots\) the pencil of planes,

\(\gamma\)) the plane pencil of rays \(\ldots\) the pencil of planes,

\(\delta\)) the plane \(\ldots\) the pencil of rays

\noindent and can thus be related to one another so that their elements correspond in pairs, so too, in general, do their properties, their combinations (into figures), and the theorems that arise from these stand opposed to one another in a definite way. That is, if certain properties or theorems belong to one kind of form, then in each case the opposite kind likewise has definite properties and theorems corresponding to those of the first kind but opposed to them. The nature of this duality of properties and theorems is therefore necessarily determined by the fundamental forms themselves, that is, by the comprehensive conception of the elements of space. So that the grounds for this duality may emerge naturally and clearly and prove sound, we will proceed, as far as possible, by always investigating opposite forms together, developing their corresponding properties and theorems together, and setting them side by side.

The main content, or the essence, of all the results that this work seeks and achieves consists, as one can already gather in outline from the preceding survey, ``\Sp{in investigations into the dependence of shapes (figures) on one another.}''

\NFolio{S1}{240}\Head{\HeadMark{I19-h1218}{First Section. Consideration of Lines, Plane Pencils of Rays, and Pencils of Planes in Their Projective Relations to One Another}First Section.\NL Consideration of Lines, Plane Pencils of Rays, and Pencils of Planes in Their Projective Relations to One Another.}
\ShortRule
\Head{\HeadMark{I19-h1220}{First Chapter. On Projective Lines and Plane Pencils of Rays in the Plane}First Chapter.\NL On Projective Lines and Plane Pencils of Rays in the Plane.}
\ShortRule
\Head{\HeadMark{I19-h1222}{A Line and a Plane Pencil of Rays}A Line and a Plane Pencil of Rays.}
\SecKey{I19-s2}2. If a plane pencil of rays \(\mathfrak{B}\) (\Go{en-fig-I19.1}{Fig. 1}) and any line \(\mathrm{A}\) not passing through its center lie in one plane, they have the following relation to one another:

\Figs{\OneFig{I19.1}{1}}
Through each point \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) of the line there passes a ray \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of the pencil of rays, and conversely each ray of the latter meets the line at a point. To picture the succession of the rays as well as that of the points correctly, imagine a ray moving so that it takes up the position of each of the others in turn. Its corresponding point will then run along the line at the same time, taking the place of each of the other points in turn. For example, let the ray \(\mathrm{p}\), viewed from the center \(\mathfrak{B}\), turn to the right, so that it comes successively into the positions of \(\mathrm{d}\), \(\mathrm{a}\), \(\mathrm{f}\), \(\mathrm{q}\), \(\mathrm{h}\), \(\mathrm{c}\), \(\mathrm{b}\). Then the point \(\mathfrak{p}\) will run along the line so as to arrive in turn at \(\mathfrak{d}\), \(\mathfrak{a}\), \(\mathfrak{f}\), \(\mathfrak{q}\), \(\mathfrak{h}\), \(\mathfrak{c}\), \(\mathfrak{b}\), and will therefore always move in \Sp{one and the same direction}. Only in the one special position of the ray, namely when it is parallel to the line \(\mathrm{A}\), as may be the case with \(\mathrm{q}\), does it not actually intersect the line. But since an actual intersection always occurs both \Sp{before} and \Sp{after} this position, with the immediately preceding intersection as far away as possible on the side beyond \(\mathfrak{h}\), and the immediately following \NFolio{S1}{241}intersection as far away as possible on the other side beyond \(\mathfrak{f}\), we will say from now on, for consistency, that the ray \(\mathrm{q}\) is directed toward the \Sp{infinitely distant point} of the line \(\mathrm{A}\), and shall denote this infinitely distant point by \(\mathfrak{q}\), even though it is not actually to be found in the figure. Thus the line \(\mathrm{A}\) would have only \Sp{one} infinitely distant point \(\mathfrak{q}\), and we may think of it as lying on the one side (beyond \(\mathfrak{h}\)) as well as on the other (beyond \(\mathfrak{f}\))\Fn{That we may think of only \Sp{a single} infinitely distant point on a line will be confirmed later by many indisputable facts. Among these are, for example, the asymptotes of the hyperbola. A line, as we know, can touch the hyperbola at only \Sp{one} point. Now the asymptote is generally regarded as a tangent whose point of contact is infinitely distant. But since two arms of the hyperbola approach the asymptote in the same way as they continue to infinity in opposite directions, their point of contact must be infinitely distant on one side as well as on the other, and consequently the asymptote must be taken to have only a single infinitely distant point.}. It also follows, conversely, that a ray directed toward the infinitely distant point of the line \(\mathrm{A}\) must necessarily be parallel to it.

One of the points on the line \(\mathrm{A}\) thus stands out from all the rest in a distinctive and definite way, namely the infinitely distant point \(\mathfrak{q}\). The special property of this point will often be of great advantage later when we call on it in place of any of the other points. Its corresponding ray \(\mathrm{q}\), which is parallel to the line \(\mathrm{A}\), is henceforth to be called the ``\Sp{parallel ray}.'' This ray offers advantages like those of the point toward which it is directed.

Once we have related a plane pencil of rays \(\mathfrak{B}\) and a line \(\mathrm{A}\) to one another as above, so that their elements belong together in pairs, namely, so that the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) on the line \(\mathrm{A}\) correspond to the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) in the pencil of rays \(\mathfrak{B}\), we can keep this relation fixed while letting the forms (\(\mathrm{A}\), \(\mathfrak{B}\)) themselves change their original position in any way. That is, we can imagine them brought into a position like the one in (\Go{en-fig-I19.2}{Fig. 2}), where the rays of the pencil of rays no longer pass through their corresponding points of the line, but where neither the rays among themselves nor the points among themselves have changed their relative positions. Any such altered position of the forms, in which the rays of the pencil of rays \(\mathfrak{B}\) no longer pass through the points on the line \(\mathrm{A}\) that originally belonged to them, is henceforth to be called an ``\Sp{oblique position},'' whereas the original position is to be called ``\Sp{perspective}.'' Further, \NFolio{S1}{242}when the forms \(\mathrm{A}\), \(\mathfrak{B}\) are related to one another in the manner described, that is, when their elements (points and rays) are determined and kept fixed in the order in which they correspond in pairs, they are to be called ``\Sp{projective}.'' When, in what follows, we say that two forms \(\mathrm{A}\), \(\mathfrak{B}\) are \Sp{in perspective}, this means that they are \Sp{projective} and are in \Sp{perspective} position.

\Figs{\OneFig{I19.2}{2}}
The terms just laid down, which might easily seem ill-chosen, are justified by their agreement with other terms, entirely appropriate ones, that will be laid down below.

\SecKey{I19-s3}3. If a plane pencil of rays \(\mathfrak{B}\) and a line \(\mathrm{A}\) that are projective are in perspective position, then with each ray of the pencil of rays its corresponding point on the line is given directly, and conversely with the latter the former is given. It is otherwise when the forms are in oblique position. In that case, only when several corresponding pairs of elements are given can we use them, by definite laws (relations), to find for any further element of one form the corresponding element of the other, or to bring the forms back into their original perspective position. These are the laws we will look for first.

The points on the line \(\mathrm{A}\) are determined in relation to one another by their distances from one another, and the rays of the pencil of rays \(\mathfrak{B}\) by the angles between them. The laws in question must therefore involve these distances and angles. The simplest way to specify an angle, however, is to take a right-angled triangle between the sides of the angle and record the ratio of two sides of that triangle. This leads, then, to the following considerations:

Let \(\mathrm{p}\) (\Go{en-fig-I19.1}{Fig. 1}) be the ray perpendicular to the line \(\mathrm{A}\). From an arbitrary point \(\alpha\) of the ray \(\mathrm{a}\) and from \(\mathfrak{a}\), let the perpendiculars \(\alpha\delta\), \(\mathfrak{ad}_{1}\) be dropped to the ray \(\mathrm{d}\). Then on the one hand the right-angled triangles \(\mathfrak{Bpd}\) and \(\mathfrak{ad}_{1}\mathfrak{d}\) are similar, and on the other so are the right-angled triangles \(\mathfrak{Bad}_{1}\) and \(\mathfrak{B}\alpha\delta\), so that
\[\frac{\mathfrak{Bp}}{\mathfrak{Bd}} = \frac{\mathfrak{ad}_{1}}{\mathfrak{ad}} \text{ and } \frac{\mathfrak{ad}_{1}}{\mathfrak{Ba}} = \frac{\alpha\delta}{\mathfrak{B}\alpha},\]
from which, by combining the two, we get:
\[\mathfrak{Bp}\cdot \mathfrak{ad} = \mathfrak{Ba}\cdot \mathfrak{Bd}\cdot\frac{\alpha\delta}{\mathfrak{B}\alpha}. \tag{1}\]

The angle between the rays \(\mathrm{a}\), \(\mathrm{d}\) is determined or measured by the ratio \(\alpha\delta:\mathfrak{B}\alpha\), and this ratio is independent of the position of the chosen point \(\alpha\); that is, it stays unchanged wherever we take this point on the ray \(\mathrm{a}\). Such a \NFolio{S1}{243}ratio for measuring an angle is usually called a \Sp{sine}, so that if we denote the angle in question by (\(\mathrm{ad}\)), the ratio in question is represented by \(\sin(\mathrm{ad})\). We can keep this notation here without the reasoning (the method) ceasing to be synthetic, since it only indicates a certain ratio, expressible by two straight lines (\(\alpha\delta\), \(\alpha\mathfrak{B}\)), that determines the angle in question. Equation (1) thus becomes:
\[\mathfrak{Bp}\cdot \mathfrak{ad} = \mathfrak{Ba}\cdot \mathfrak{Bd}\cdot \sin(\mathrm{ad}) \tag{2}\]
or
\[\frac{\mathfrak{ad}}{\sin(\mathrm{ad})} = \frac{\mathfrak{Ba}\cdot \mathfrak{Bd}}{\mathfrak{Bp}}. \tag{3}\]

``\Sp{This expression (3) shows the relation between an angle (\(\mathrm{ad}\)) of the pencil of rays \(\mathfrak{B}\) and its corresponding segment \(\mathfrak{ad}\) of the line \(\mathrm{A}\).}''

On the other side, as the opposition requires, the same relation can be expressed in a corresponding way by
\[\frac{\mathfrak{ad}}{\sin(\mathrm{ad})} = \frac{\mathfrak{Bp}}{\sin(\mathrm{Aa})\cdot \sin(\mathrm{Ad})}, \tag{4}\]
as one can easily verify\Fn{This relation (3, 4) will often prove very fruitful in what follows.}.

\SecKey{I19-s4}4. Since in the same way we can find, for each angle of the pencil of rays \(\mathfrak{B}\) and its corresponding segment of the line \(\mathrm{A}\), an expression like the one just found (\Go{en-I19-s3}{§ 3}, \Go{en-I19-s3}{3}), we have the following six expressions for any four pairs of elements, say for \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\):
\[\begin{array}{llll} \text{(1)} & \frac{\mathfrak{ad}}{\sin(\mathrm{ad})} = \frac{\mathfrak{Ba}\cdot \mathfrak{Bd}}{\mathfrak{Bp}}, & \text{(4)} & \frac{\mathfrak{bc}}{\sin(\mathrm{bc})} = \frac{\mathfrak{Bb}\cdot \mathfrak{Bc}}{\mathfrak{Bp}}, \\ \text{(2)} & \frac{\mathfrak{ac}}{\sin(\mathrm{ac})} = \frac{\mathfrak{Ba}\cdot \mathfrak{Bc}}{\mathfrak{Bp}}, & \text{(5)} & \frac{\mathfrak{bd}}{\sin(\mathrm{bd})} = \frac{\mathfrak{Bb}\cdot \mathfrak{Bd}}{\mathfrak{Bp}}, \\ \text{(3)} & \frac{\mathfrak{ab}}{\sin(\mathrm{ab})} = \frac{\mathfrak{Ba}\cdot \mathfrak{Bb}}{\mathfrak{Bp}}, & \text{(6)} & \frac{\mathfrak{cd}}{\sin(\mathrm{cd})} = \frac{\mathfrak{Bc}\cdot \mathfrak{Bd}}{\mathfrak{Bp}}. \end{array}\]

Four of these expressions, namely (1), (2), (4), (5), can, as is easy to see, be combined to give:
\[\frac{\mathfrak{ad}}{\sin(\mathrm{ad})}:\frac{\mathfrak{bd}}{\sin(\mathrm{bd})} = \frac{\mathfrak{ac}}{\sin(\mathrm{ac})}:\frac{\mathfrak{bc}}{\sin(\mathrm{bc})}, \tag{7}\]
\NFolio{S1}{244}or
\[\frac{\mathfrak{ad}}{\mathfrak{bd}}:\frac{\mathfrak{ac}}{\mathfrak{bc}} = \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}. \tag{I}\]

As one can see, this expression no longer depends on the position of the forms \(\mathfrak{B}\), \(\mathrm{A}\), because the bounded parts \(\mathfrak{Ba}\), \(\mathfrak{Bb}\), \(\ldots\) of the rays no longer occur in it. It thus holds for the \Sp{oblique} as well as the \Sp{perspective} position of the forms, and so it contains the law sought above (\Go{en-I19-s3}{§ 3}). Specifically, it shows:

``\Sp{That for any four corresponding pairs of elements \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), a certain double ratio \(\left[\frac{\mathfrak{ad}}{\mathfrak{bd}}:\frac{\mathfrak{ac}}{\mathfrak{bc}}\right]\), formed from four segments of the line \(\mathrm{A}\), equals the double ratio \(\left[\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}\right]\), formed in the corresponding way from the sines of those angles of the pencil of rays \(\mathfrak{B}\) that correspond to those segments.}''

It is easy to see how the double ratios are put together. The double ratio on the left is formed from the four distances of two points (\(\mathfrak{a}\), \(\mathfrak{b}\)) from the other two (\(\mathfrak{c}\), \(\mathfrak{d}\)), in such a way that the ratio \(\left(\frac{\mathfrak{ad}}{\mathfrak{bd}}\right)\) of the distances of the first two points from one of the other two (\(\mathfrak{d}\)) is measured against the ratio \(\left(\frac{\mathfrak{ac}}{\mathfrak{bc}}\right)\) of their distances from the other (\(\mathfrak{c}\)), taken in the same order. The double ratio on the right is put together in the corresponding way.

It does not matter which of the two pairs of points or pairs of rays we take as the first, for the terms of expression (I) above can be rearranged as follows without disturbing the equality:
\[\frac{\mathfrak{ad}}{\mathfrak{ac}}:\frac{\mathfrak{bd}}{\mathfrak{bc}} = \frac{\sin(\mathrm{ad})}{\sin(\mathrm{ac})}:\frac{\sin(\mathrm{bd})}{\sin(\mathrm{bc})},\]
where, in contrast to before, \(\mathfrak{c}\) and \(\mathfrak{d}\) are now the first pair of points and \(\mathfrak{a}\) and \(\mathfrak{b}\) the second, and something similar holds for the two pairs of rays.

The four points, just like the four rays, can, however, be set against one another in pairs in three essentially different ways, namely:
\[\begin{array}{lccccccl} \alpha) & \text{the} & \text{points} & \mathfrak{a}, \mathfrak{b} & \text{against the} & \text{points} & \mathfrak{c}, \mathfrak{d}; & \alpha) \text{ the rays } \mathrm{a}, \mathrm{b} \text{ against the rays } \mathrm{c}, \mathrm{d}; \\ \beta) & \text{-} & \text{-} & \mathfrak{a}, \mathfrak{c} & \text{-} & \text{-} & \mathfrak{b}, \mathfrak{d}; & \beta) \text{ - - } \mathrm{a}, \mathrm{c} \text{ - - } \mathrm{b}, \mathrm{d}; \\ \gamma) & \text{-} & \text{-} & \mathfrak{a}, \mathfrak{d} & \text{-} & \text{-} & \mathfrak{b}, \mathfrak{c}; & \gamma) \text{ - - } \mathrm{a}, \mathrm{d} \text{ - - } \mathrm{b}, \mathrm{c}. \end{array}\]

Since for each of these three combinations we can find in the same way an expression like (I) above, we have all three of the following expressions in place of \NFolio{S1}{245}that one:
\[\left\{\begin{aligned} \text{(8)}\quad \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} &= \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}, \\ \text{(9)}\quad \frac{\mathfrak{ab}}{\mathfrak{cb}}:\frac{\mathfrak{ad}}{\mathfrak{cd}} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{cd})}, \\ \text{(10)}\quad \frac{\mathfrak{ab}}{\mathfrak{db}}:\frac{\mathfrak{ac}}{\mathfrak{dc}} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{db})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{dc})}. \end{aligned}\right. \tag{II}\]

Any two points or rays taken together as a pair in one of these three combinations are henceforth to be called ``\Sp{associated}'' points or rays.

Two distinctly different cases can be distinguished in the relative positions of the two pairs of associated points or rays, namely:

a) either the points or rays of each pair follow one another immediately, as, for example, in the two pairings (\(\beta\)) and (\(\gamma\)); or

b) the points or rays of the two pairs alternate, as, for example, in the pairing (\(\alpha\)).

These cases are always \Sp{the same} for the four points and for the four rays corresponding to them. That is, if the former are in case (a), then so are the latter, and if the former are in case (b), then so are the latter; and conversely.

\SecKey{I19-s5}5. From the general law (\Go{en-I19-s4}{§ 4}) for any four pairs of elements of the projective forms \(\mathrm{A}\), \(\mathfrak{B}\), we can draw the following consequences at once:

In the perspective position of the forms (\Go{en-fig-I19.1}{Fig. 1}), keep the four points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) fixed on the line \(\mathrm{A}\) while letting the center \(\mathfrak{B}\) of the pencil of rays \(\mathfrak{B}\) move freely about the plane, on either side of the line \(\mathrm{A}\). The angles that the four rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) make with one another change at every instant, but the double ratios formed from the sines of these angles in the expressions above (\Go{en-I19-s4}{§ 4}, II) keep their values unchanged; that is, these values are always equal to those of the corresponding double ratios (on the left), formed from the distances of the four fixed points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) from one another. --- Conversely, if the four rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) of the pencil of rays \(\mathfrak{B}\) are kept fixed in position while the line \(\mathrm{A}\) changes its position in every possible way, then the segments of the line between the four points of intersection \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) in each position change along with the position of the line, but the double ratios formed from these segments (\Go{en-I19-s4}{§ 4}, II) always keep the same values, for \NFolio{S1}{246}they are always equal to the values of the corresponding double ratios on the right. This gives the following pair of theorems:

\begin{Facing}
``\Sp{For all pencils of rays in which four rays pass through the same four fixed points (\(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) on a line \(\mathrm{A}\), the three double ratios that can be formed from the sines of the angles between the four rays in each pencil have the same values;}'' that is, these values are always equal to those of the three double ratios formed from the distances between the four fixed points.

\Across
``\Sp{For all lines that cut the same four fixed rays (\(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\)) of a pencil of rays \(\mathfrak{B}\), the three double ratios that can be formed from the distances between the four points of intersection (\(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) on each line have the same values;}'' that is, these values are always equal to those of the three double ratios formed from the sines of the angles between the four fixed rays.

\end{Facing}

The theorem on the right was first published by a French mathematician, \Name{Brianchon}, in a valuable paper on lines of the second order (\emph{Mémoire sur les lignes du second ordre}\Qm{23}\Qt{23}{``Memoir on Lines of the Second Order''}, p. 7, Paris 1817).

\SecKey{I19-s6}6. From the law above (\Go{en-I19-s4}{§ 4}) it also follows directly:

\(\alpha\)) ``\Sp{That the whole system of corresponding pairs of elements of two projective forms \(\mathrm{A}\), \(\mathfrak{B}\) is determined as soon as any three pairs are given; that is, if any three pairs of elements are given, we can use them to find for any given fourth element of one form the corresponding element of the other, and thus, if the forms are in oblique position, bring them back into their original or perspective position.}''

This assertion may be examined more closely as follows.

I. Suppose, for example, that the three pairs of elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) (\Go{en-fig-I19.2}{Fig. 2}) are given. Then for any given fourth ray \(\mathrm{d}\) of the pencil of rays \(\mathfrak{B}\) we can find the corresponding point \(\mathfrak{d}\) on the line \(\mathrm{A}\), or conversely, if the latter is given, we can find the former. For by any one of the three expressions (\Go{en-I19-s4}{§ 4}, II), for example by the expression
\[\frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})},\]
we know the value of the ratio \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\) in the first case, and in the other \NFolio{S1}{247}case the value of the ratio \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}\), from the other three ratios in each case.

Now if the ratio \(\mathfrak{ad}:\mathfrak{bd}\) is given and the points \(\mathfrak{a}\), \(\mathfrak{b}\) are fixed, the point \(\mathfrak{d}\) sought can evidently satisfy this condition at only two positions. They differ in relation to the two fixed points \(\mathfrak{a}\), \(\mathfrak{b}\) in that the point \(\mathfrak{d}\) lies in one case \Sp{between} them and in the other \Sp{beyond} them. But only one of these two positions can belong to the point \(\mathfrak{d}\) in each case, and the relative positions of the four given rays decide which it is. For according as the associated pairs of rays \(\mathrm{a}\) and \(\mathrm{b}\), \(\mathrm{c}\) and \(\mathrm{d}\) follow one another \Sp{in succession} or \Sp{alternately}, there is also \Sp{succession} or \Sp{alternation} in the pairs of points \(\mathfrak{a}\) and \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{d}\) (\Go{en-I19-s4}{§ 4}), which lets us decide in each case which of the two positions named belongs to the point \(\mathfrak{d}\).

Similarly, if the point \(\mathfrak{d}\) is given and the ray \(\mathrm{d}\) is sought instead, the latter can satisfy the given ratio \(\sin(\mathrm{ad}):\sin(\mathrm{bd})\) in only two different positions, and the relative positions of the four given points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) decide which of the two positions is the only one in which it can correspond to the given point \(\mathfrak{d}\).

Later on (\Go{en-I19-s24}{§ 24}, IV) we will come to some very convenient ways of finding the element sought in each case quickly and surely\Fn{If we were to decide between the two positions of the element sought in each case solely from the given numerical values of the ratios \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\), \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}\), without looking at the figure, then in combining the ratios in the expression above we would have to use the signs \(+\) and \(-\) to indicate how the relative positions of the elements differ. The sign of the ratios \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\), \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}\) would then resolve the uncertainty about the position of the element sought.}.

II. The assertion (\(\alpha\)) above is further proved by the following consideration, which also shows how to bring the forms \(\mathrm{A}\), \(\mathfrak{B}\) back from the \Sp{oblique} position (\Go{en-fig-I19.2}{Fig. 2}) to the \Sp{perspective} position (\Go{en-fig-I19.1}{Fig. 1}).

Let \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) (\Go{en-fig-I19.5}{Fig. 5}) be the three given points on the line \(\mathrm{A}\), and at first consider only two of the three given rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), say \(\mathrm{a}\), \(\mathrm{b}\). If they are to pass through the fixed points \(\mathfrak{a}\), \(\mathfrak{b}\) and enclose a definite angle (\(\mathrm{ab}\)), the locus of the vertex \(\mathfrak{B}\) of this angle is confined to two definite equal circles \(\mathfrak{aBb}\), \(\mathfrak{aB}_{1}\mathfrak{b}\), both passing through the two fixed points \(\mathfrak{a}\), \(\mathfrak{b}\). Likewise, if we consider the two rays \(\mathrm{a}\), \(\mathrm{c}\) only under the condition that they are to pass through the fixed points \(\mathfrak{a}\), \(\mathfrak{c}\) and enclose a given angle (\(\mathrm{ac}\)), the locus of the vertex \(\mathfrak{B}\) of this angle is \NFolio{S1}{248}confined to two definite equal circles \(\mathfrak{aBc}\), \(\mathfrak{aB}_{1}\mathfrak{c}\) that pass through the points \(\mathfrak{a}\), \(\mathfrak{c}\). Hence the vertices of the two given angles (\(\mathrm{ab}\)), (\(\mathrm{ac}\)), if their sides \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) are to pass through the fixed points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), can coincide only at the two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) at which the locus circles lying on one and the same side of the line \(\mathrm{A}\) meet for the second time (apart from \(\mathfrak{a}\)).

\Figs{\OneFig{I19.5}{5}}
This evidently establishes the assertion (\(\alpha\)) above. For if the two forms \(\mathfrak{B}\), \(\mathrm{A}\) were in any oblique position, say as in (\Go{en-fig-I19.2}{Fig. 2}), it follows from this consideration that, once three corresponding pairs of elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) are given, they cannot be brought into perspective position in essentially different ways, that is, into a position in which the three given rays pass through their three corresponding points. For example, if the position of the line \(\mathrm{A}\) is taken as fixed, say as in (\Go{en-fig-I19.5}{Fig. 5}), the pencil of rays can indeed be brought into the position of \(\mathfrak{B}\) or of \(\mathfrak{B}_{1}\) on the two sides of the line, but in both cases any fourth ray \(\mathrm{d}\) of the pencil of rays will evidently meet the very same point \(\mathfrak{d}\) of the line \(\mathrm{A}\). Or if the pencil of rays \(\mathfrak{B}\) is taken as fixed in some position, say as in (\Go{en-fig-I19.6}{Fig. 6}), the line can indeed be brought into the position of either \(\mathrm{A}\) or \(\mathrm{A}_{1}\), with \(\mathrm{A}\) and \(\mathrm{A}_{1}\) parallel and the center \(\mathfrak{B}\) of the pencil of rays midway between them, but in both cases any fourth point \(\mathfrak{d}\) of the line will evidently meet the very same ray \(\mathrm{d}\) of the pencil of rays \(\mathfrak{B}\).

\Figs{\OneFig{I19.6}{6}}
From the preceding consideration, as well as from (I) above, it also follows:

\(\beta\)) ``\Sp{That with two forms \(\mathfrak{B}\), \(\mathrm{A}\) in arbitrary positions we may choose three pairs of elements \(\mathrm{a}\) and \(\mathfrak{a}\), \(\mathrm{b}\) and \(\mathfrak{b}\), \(\mathrm{c}\) and \(\mathfrak{c}\) entirely as we please, and then stipulate that the forms are to be projective and that these pairs of elements are to be corresponding pairs.}''

Finally, by taking the converse we get the following theorem:

\(\gamma\)) ``\Sp{If the elements \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) of two forms \(\mathfrak{B}\) and \(\mathrm{A}\) are paired in order so that any four pairs of elements satisfy the law above} (\Go{en-I19-s4}{§ 4}, II), \Sp{with the four elements of one form necessarily agreeing in their relative positions with those of the other form in each case, then the forms are projective in relation to all those pairs of elements.}''

\SecKey{I19-s7}7. The expressions above (\Go{en-I19-s4}{§ 4}, II) give the law that, for two projective forms \(\mathrm{A}\), \(\mathfrak{B}\), governs, in general, \NFolio{S1}{249}any four corresponding pairs of elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\). Various special cases may arise in these expressions, owing to the particular positions of the four elements in each case, and some of them are interesting enough to examine more closely here.

There may, \Sp{first}, be cases in which the double ratios in those expressions simplify, either because two terms of a double ratio become equal and can be canceled against one another, or because the double ratio (when it concerns the four rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\)) can be reduced by some other means to a simple ratio. Such cases include, for example, the following:

\begin{Facing}
When, among the four points on the line \(\mathrm{A}\), either a) one lies midway between two others, or b) one is the infinitely distant point of the line.

\Across
When, among the four rays of the pencil of rays \(\mathfrak{B}\), either \(\alpha\)) one makes equal angles with two others, or \(\beta\)) two are at right angles to one another.

\end{Facing}

I. For if a) the point \(\mathfrak{d}\) (\Go{en-fig-I19.1}{Fig. 1}), say, lies midway between \(\mathfrak{a}\) and \(\mathfrak{b}\), then for the ratio we have \(\frac{\mathfrak{ad}}{\mathfrak{bd}} = 1\), and so in this case the double ratio on the left in the expression above (\Go{en-I19-s4}{§ 4}, II, 8) simplifies as follows:
\[\mathfrak{ac}:\mathfrak{bc} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})}. \tag{1}\]

If, further, b) one of the four points is the infinitely distant point \(\mathfrak{q}\) (\Go{en-I19-s2}{§ 2}) of the line \(\mathrm{A}\), if for example the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{q}\) are given, then clearly the distances of the last from the other three, namely \(\mathfrak{aq}\), \(\mathfrak{bq}\), \(\mathfrak{cq}\), are to be taken as \Sp{equal} to one another, since they are all infinitely large and differ from one another only by the segments \(\mathfrak{ab}\), \(\mathfrak{ac}\), \(\mathfrak{bc}\). Thus each of the three ratios \(\frac{\mathfrak{aq}}{\mathfrak{bq}}\), \(\frac{\mathfrak{aq}}{\mathfrak{cq}}\), \(\frac{\mathfrak{bq}}{\mathfrak{cq}}\) is simply \(= 1\), and so in this case the double ratios in question (\Go{en-I19-s4}{§ 4}, II), with \(\mathfrak{q}\) put in place of \(\mathfrak{d}\), simplify as follows:
\[\left\{\begin{aligned} \mathfrak{ac}:\mathfrak{bc} &= \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{aq})}{\sin(\mathrm{bq})}, \\ \mathfrak{ab}:\mathfrak{cb} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})}:\frac{\sin(\mathrm{aq})}{\sin(\mathrm{cq})}, \\ \mathfrak{ab}:\mathfrak{ac} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{qb})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{qc})}. \end{aligned}\right. \tag{2}\]

\NFolio{S1}{250}Each of these last three expressions, as one can see, determines the parallel ray \(\mathrm{q}\) as soon as any three corresponding pairs of elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) are given.

If, on the other hand, \(\alpha\)) the ray \(\mathrm{d}\), say, lies midway between \(\mathrm{a}\) and \(\mathrm{b}\), then for the ratio we have \(\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = 1\), and so, when \(\mathrm{c}\) and \(\mathrm{d}\) are associated rays (\Go{en-I19-s4}{§ 4}, \Go{en-I19-s8}{8}), we have
\[\frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \sin(\mathrm{ac}):\sin(\mathrm{bc}). \tag{3}\]

If, further, (\(\beta\)) two rays, say \(\mathrm{a}\) and \(\mathrm{b}\), are perpendicular to each other, then
\[\sin(\mathrm{bc}) = \cos(\mathrm{ac}), \text{ and } \sin(\mathrm{bd}) = \cos(\mathrm{ad}),\]
or
\[\sin(\mathrm{ac}) = \cos(\mathrm{bc}), \text{ and } \sin(\mathrm{ad}) = \cos(\mathrm{bd}),\]
and hence, if \(\mathrm{a}\) and \(\mathrm{b}\) are taken to be associated (\Go{en-I19-s4}{§ 4}, \Go{en-I19-s8}{8}), we have:
\[\left\{\begin{aligned} & \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \operatorname{tg}(\mathrm{ac}):\operatorname{tg}(\mathrm{ad}), \\ & \text{or} \\ & \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \operatorname{tg}(\mathrm{bd}):\operatorname{tg}(\mathrm{bc}). \end{aligned}\right. \tag{4}\]

II. The cases above, as you will notice, give us a convenient way to express the value of a given double ratio by a simple ratio, whether it depends on four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) or on four rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\); or, conversely, to find arbitrary systems of four points or of four rays that have a double ratio whose value is given by a simple ratio.

For if, for example, the value of a double ratio depending on the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) or on the four rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) (\Go{en-fig-I19.3}{Fig. 3}) is to be expressed by a simple ratio, the pair of theorems in \Go{en-I19-s5}{§ 5} lets us do this as follows. On the one hand, the four rays in question cut all lines in the same double ratio, so we need only draw a line \(\mathrm{A}_{1}\) so that it either

\Figs{\OneFig{I19.3}{3}}
a) cuts the four rays so that one of the four points of intersection lies midway between two others (I, a). The line \(\mathrm{A}_{1}\) can obviously satisfy this condition in 12 different directions, since the intersection with each ray can lie midway between any two of the other three intersections; hence there are 12 systems of parallel lines, all of which satisfy that condition; or

b) is parallel to any one of the four rays (I, b). The line \(\mathrm{A}_{1}\) can therefore satisfy this condition in four different directions, \NFolio{S1}{251}or there are four systems of parallel lines, all of which satisfy this condition. Suppose, for example, that the line \(\mathrm{A}_{1}\) is parallel to the ray \(\mathrm{c}\); then the ratios
\[\frac{\mathfrak{b}_{1}\mathfrak{d}_{1}}{\mathfrak{a}_{1}\mathfrak{d}_{1}}, \quad \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{a}_{1}\mathfrak{d}_{1}}, \quad \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{d}_{1}\mathfrak{b}_{1}}\]
will have, in order, the same values as the double ratios in the expressions above (\Go{en-I19-s4}{§ 4}, II).

And since, on the other hand, any four rays of a pencil of rays that pass through the four fixed points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) have double ratios of the same value, to meet the requirement above we need only choose the center of a pencil of rays \(\mathfrak{B}_{1}\) so that either

\(\alpha\)) one of the four rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\) that pass through those fixed points lies midway between two others (I, \(\alpha\)). Under this condition the locus of the center \(\mathfrak{B}_{1}\) is confined to 12 particular circles in all, whose centers all lie on the fixed line \(\mathrm{A}\), as will be proved later (\Go{en-I19-s8}{§ 8}, III); or

\(\beta\)) two of the four rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\) are perpendicular to each other (I, \(\beta\)). This condition obviously confines the locus of the center \(\mathfrak{B}_{1}\) to the 6 circles whose diameters are the distances between the four fixed points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), that is, the segments \(\mathfrak{ab}\), \(\mathfrak{ac}\), \(\mathfrak{ad}\), \(\mathfrak{bc}\), \(\mathfrak{bd}\), and \(\mathfrak{cd}\).

\Head{\HeadMark{I19-h1282}{Harmonic Elements}Harmonic Elements.}
\SecKey{I19-s8}8. A \Sp{second} special case can arise when, in the expressions mentioned before (\Go{en-I19-s7}{§ 7}), the value of a double ratio becomes \(= 1\).

I. Of the three expressions (\Go{en-I19-s4}{§ 4}, II), in each case only one allows for the possibility that the double ratios it contains may become \(= 1\). For example, if they refer to \Go{en-fig-I19.1}{Fig. 1}, only the expression (\Go{en-I19-s4}{§ 4}, \Go{en-I19-s8}{8}) in which the alternate points, and likewise the alternate rays, are associated with one another (\Go{en-I19-s4}{§ 4}, b) allows this; a glance at the figure is enough to see that the other two expressions do not. In fact, if in the first expression one of the two double ratios is taken to be \(= 1\), the other is necessarily \(= 1\) as well, so that we have
\[\frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = 1, \tag{1}\]
and hence at the same time

\begin{Facing}
\noindent \ColDisp{\frac{\mathfrak{ac}}{\mathfrak{bc}} = \frac{\mathfrak{ad}}{\mathfrak{bd}},}{(2)}

\Across
\noindent \ColDisp{\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})} = \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})},}{(2)}

\end{Facing}

\noindent \NFolio{S1}{252}or

\begin{Facing}
\noindent \ColDisp{\frac{\mathfrak{ca}}{\mathfrak{da}} = \frac{\mathfrak{cb}}{\mathfrak{db}},}{(3)}

\Across
\noindent \ColDisp{\frac{\sin(\mathrm{ca})}{\sin(\mathrm{da})} = \frac{\sin(\mathrm{cb})}{\sin(\mathrm{db})},}{(3)}

\end{Facing}

\noindent from which we can see what the relative positions of the four elements in each form are in this case, namely:

\begin{Facing}
``In this case the four points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) lie in such a way that the distances of two associated points (\(\mathfrak{a}\), \(\mathfrak{b}\), or \(\mathfrak{d}\), \(\mathfrak{c}\)) from the other two have the same ratio to one another (are proportional), that is, the ratio of the distances of one point from two associated points is equal to the ratio, taken in the same way, of the distances of its associated (fourth) point from those two points.''

\Across
``In this case the four rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) lie in such a way that the sines of the angles that two associated rays (\(\mathrm{a}\), \(\mathrm{b}\), or \(\mathrm{d}\), \(\mathrm{c}\)) form with the other two have the same ratio to one another, that is, the ratio of the sines of the angles that one ray forms with two associated rays is equal to the ratio, taken in the same way, of the sines of the angles that the fourth ray forms with those two rays.''

\end{Facing}

Under these conditions the four points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are called ``\Sp{four harmonic points},'' and the four rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) ``\Sp{four harmonic rays}.''\Fn{\Name{La Hire} calls four such rays ``\emph{harmonicales}''\Qm{24} in his \emph{Traité des sections coniques}, and \Name{Brianchon} calls them ``\emph{faisceau harmonique}''\Qm{25} in his work mentioned above.}\Qt{24}{``harmonic''}\Qt{25}{``harmonic pencil''} Further, in this case any two associated points (\(\mathfrak{a}\) and \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{d}\)) or rays (\(\mathrm{a}\) and \(\mathrm{b}\), \(\mathrm{c}\) and \(\mathrm{d}\)) are henceforth to be called ``\Sp{associated harmonic points} or \Sp{rays}.''

That the equations (2) written side by side hold at the same time can now be put into words as follows:

\(\alpha\)) ``\Sp{If, for two projective forms \(\mathrm{A}\), \(\mathfrak{B}\), any four elements of one form are harmonic, then the four corresponding elements of the other form are also harmonic.}''

This theorem not only admits a simple converse; in this connection the following also holds:

For the positions of four harmonic elements are such that any three of them, provided it is specified which two are to be associated, obviously determine the fourth unambiguously. For example, if \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) or \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) are given, with \(\mathfrak{a}\) and \(\mathfrak{b}\) or \(\mathrm{a}\) and \(\mathrm{b}\) associated with one another, then \(\mathfrak{d}\) or \(\mathrm{d}\) is determined exactly (\Go{en-I19-s6}{§ 6}, I). And since, further, the projective relation between two forms \(\mathrm{A}\), \(\mathfrak{B}\) is determined by any three corresponding pairs of elements, which may be chosen \NFolio{S1}{253}at will (\Go{en-I19-s6}{§ 6}, \(\beta\)), the forms \(\mathrm{A}\), \(\mathfrak{B}\) can be projective with respect to their harmonic elements \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) not just in one way, say with elements of the same name corresponding, but in every case in which any two associated harmonic elements of one form are taken to correspond to any two associated harmonic elements of the other. This gives 8 cases, since under this condition the four rays can correspond to the four points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) in the following 8 different orders:
\[\begin{array}{llll} \mathrm{adbc} & \mathrm{bdac} & \mathrm{dacb} & \mathrm{cadb} \\ \mathrm{acbd} & \mathrm{bcad} & \mathrm{dbca} & \mathrm{cbda}. \end{array}\]

Accordingly we have the following theorem:

\(\beta\)) ``\Sp{If any four harmonic elements are given in each of two forms \(\mathrm{A}\), \(\mathfrak{B}\), and we make these elements, taken in any order, correspond in pairs, but in such a way that any two associated harmonic elements of one form correspond to two associated harmonic elements of the other, which can be done in eight different ways, then the forms are projective with respect to the four pairs of elements in each case.}''

II. In the present case, where the four elements in each form are harmonic, the following theorems (I, \(\alpha\)) take the place of the general theorems above (\Go{en-I19-s5}{§ 5}):

\begin{Facing}
``\Sp{Any four rays that pass from any center through four fixed harmonic points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are harmonic.}'' Or:

``\Sp{Four harmonic points, together with any other point, determine four harmonic rays}''\FnM{en20}.

\Across
``\Sp{Any four points in which any line is cut by four fixed harmonic rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) are harmonic.}'' Or:

``\Sp{Four harmonic rays cut any line in four harmonic points}''\FnAgain{}.

\end{Facing}\FnT{en20}{\Name{Carnot} first gave the substance of the theorems above in his \emph{Essai sur la théorie des transversales}. The Greeks already knew part of it (\Name{Pappus}, Collect. Mathem. libr. VII. Propos. CXLV).}

III. The following holds for the relative positions that four harmonic elements can have among themselves:

If four harmonic points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\), of which \(\mathfrak{a}\) and \(\mathfrak{b}\), and \(\mathfrak{c}\) and \(\mathfrak{d}\), are associated with one another, follow one another in the order shown in \Go{en-fig-I19.3}{Fig. 3}, then \(\mathfrak{d}\) must lie nearer to \(\mathfrak{b}\) than to \(\mathfrak{a}\) (I, 2), \NFolio{S1}{254}because this is obviously the case for \(\mathfrak{c}\); and conversely, if \(\mathfrak{d}\) is nearer to \(\mathfrak{b}\) than to \(\mathfrak{a}\), then \(\mathfrak{c}\) must always lie beyond \(\mathfrak{b}\); or if \(\mathfrak{d}\) were nearer to \(\mathfrak{a}\) than to \(\mathfrak{b}\), then \(\mathfrak{c}\) would necessarily lie on this side of \(\mathfrak{a}\). Likewise, the present order of the points requires that \(\mathfrak{b}\) lie nearer to \(\mathfrak{d}\) than to \(\mathfrak{c}\). Since the ratio is given by
\[\begin{aligned} \frac{\mathfrak{ac}}{\mathfrak{bc}} &= \frac{\mathfrak{ab}+\mathfrak{bc}}{\mathfrak{bc}} \\ &= 1+\frac{\mathfrak{ab}}{\mathfrak{bc}}, \end{aligned}\]
we see that if we hold the associated harmonic points \(\mathfrak{a}\), \(\mathfrak{b}\) fixed and imagine moving \(\mathfrak{c}\) away from \(\mathfrak{b}\), the farther \(\mathfrak{c}\) moves from \(\mathfrak{b}\), the closer the value of this ratio comes to 1. At the same time, \(\mathfrak{d}\) comes closer and closer to the midpoint \(\mathfrak{m}\) of the fixed segment \(\mathfrak{ab}\), since the ratio \(\frac{\mathfrak{ad}}{\mathfrak{bd}}\) must always equal that ratio. Finally, if we let the infinitely distant point \(\mathfrak{q}\) of the line \(\mathrm{A}\) take the place of \(\mathfrak{c}\), the ratio in question, \(1+\frac{\mathfrak{ab}}{\mathfrak{bq}}\), is simply \(=1\), since \(\mathfrak{bq}\) is infinitely large, and then \(\mathfrak{d}\) must be at that midpoint \(\mathfrak{m}\). If we again hold the points \(\mathfrak{a}\), \(\mathfrak{b}\) fixed and now let \(\mathfrak{c}\) approach the point \(\mathfrak{b}\) more and more closely, then \(\mathfrak{d}\) obviously also approaches the point \(\mathfrak{b}\), and when \(\mathfrak{c}\) finally coincides with \(\mathfrak{b}\), \(\mathfrak{d}\) coincides with them both at the same time. Likewise, \(\mathfrak{c}\) and \(\mathfrak{d}\) can approach the other fixed point \(\mathfrak{a}\) more and more closely until they finally coincide with it at the same time.

On the other hand, it follows that if the ray \(\mathrm{d}\) forms equal angles with the associated harmonic rays \(\mathrm{a}\), \(\mathrm{b}\), so that for the ratio we have
\[\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = 1,\]
then we also have
\[\frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})} = 1\]
(I, 2). Hence \(\mathrm{c}\) must also form equal angles with \(\mathrm{a}\) and \(\mathrm{b}\), and consequently \(\mathrm{d}\) and \(\mathrm{c}\) are in this case perpendicular to each other (because they bisect the angles between \(\mathrm{a}\) and \(\mathrm{b}\)). It follows further, much as it did for the four harmonic points, that if \(\mathrm{a}\) and \(\mathrm{b}\) are fixed while \(\mathrm{c}\) approaches the ray \(\mathrm{b}\) until it finally coincides with it, then \(\mathrm{d}\) also coincides with them both at the same time, and that likewise \(\mathrm{c}\) and \(\mathrm{d}\) can coincide at the same time with the other fixed ray \(\mathrm{a}\).

From this consideration flow the following theorems:

\begin{Facing}
\NFolio{S1}{255}\(\alpha\)) ``\Sp{For any two fixed points \(\mathfrak{a}\), \(\mathfrak{b}\) on a line \(\mathrm{A}\) there are infinitely many pairs of associated harmonic points \(\mathfrak{d}\), \(\mathfrak{c}\). In particular, the point \(\mathfrak{m}\) midway between \(\mathfrak{a}\) and \(\mathfrak{b}\) and the infinitely distant point \(\mathfrak{q}\) of the line \(\mathrm{A}\) form such a pair; and, further, at each of the two points \(\mathfrak{a}\), \(\mathfrak{b}\) itself, the members of such a pair coincide.}''

\Across
\NFolioR{S1}{255}\(\alpha\)) ``\Sp{For any two fixed rays \(\mathrm{a}\), \(\mathrm{b}\) of a pencil of rays \(\mathfrak{B}\) there are infinitely many pairs of associated harmonic rays \(\mathrm{d}\), \(\mathrm{c}\). In particular, the two rays that bisect the angles formed by those rays and are therefore perpendicular to each other form such a pair; and, further, with each of the rays \(\mathrm{a}\), \(\mathrm{b}\), the members of such a pair coincide.}''

\end{Facing}

\begin{Facing}
\(\beta\)) ``\Sp{For any fixed point \(\mathfrak{m}\) on a line \(\mathrm{A}\) and the infinitely distant point \(\mathfrak{q}\) of that line there are infinitely many pairs of associated harmonic points, such as \(\mathfrak{a}\), \(\mathfrak{b}\); any two such points are equally distant from the fixed point \(\mathfrak{m}\), and conversely, any two points that are equally distant from that fixed point form such a pair.}''

\Across
\(\beta\)) ``\Sp{For any two perpendicular fixed rays, say \(\mathrm{c}\), \(\mathrm{d}\), of a plane pencil of rays \(\mathfrak{B}\) there are infinitely many pairs of associated harmonic rays, such as \(\mathrm{a}\), \(\mathrm{b}\); any two such rays are equally distant from each of the two fixed rays, and conversely, any two rays whose angles are bisected by those two fixed rays form such a pair.}''

\end{Facing}

\begin{Facing}
\(\gamma\)) ``\Sp{If one of four harmonic points lies midway between two that are associated with one another, its associated point is infinitely distant, and conversely, if one of the four points is infinitely distant, its associated point lies midway between the other two points.}''

\Across
\(\gamma\)) ``\Sp{If one of four harmonic rays forms equal angles with two that are associated with one another, its associated ray does the same, and conversely, if two associated rays are perpendicular to each other, they bisect the angles formed by the other two rays.}''

\end{Facing}

The last theorems (\(\gamma\)), which are really already included in (\(\alpha\)) and (\(\beta\)), have been stated again more explicitly because they concern the simplest cases of four harmonic elements, cases that occur quite often and that under certain circumstances, as one can readily imagine, offer convenience and advantages. Such simple cases \NFolio{S1}{256}can be exhibited as follows when any four harmonic elements are given, by the theorems above (II) (cf. \Go{en-I19-s7}{§ 7}, II).

If any four fixed harmonic points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are given, and four rays \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) of a pencil of rays \(\mathfrak{B}_{1}\) are to be drawn through them so as to be in the simple case just mentioned, that is, two associated rays are to be perpendicular to each other, or, what amounts to the same thing (\(\gamma\)), one of the rays is to form equal angles with two associated rays, then under these conditions the locus of the center \(\mathfrak{B}_{1}\) of the pencil is obviously confined to two particular circles whose diameters are the distances \(\mathfrak{ab}\), \(\mathfrak{cd}\) between the associated fixed harmonic points. More precisely, the center \(\mathfrak{B}_{1}\) is confined to the first or the second circle according as the rays \(\mathrm{a}_{1}\) and \(\mathrm{b}_{1}\) or \(\mathrm{c}_{1}\) and \(\mathrm{d}_{1}\) are perpendicular to each other or form equal angles with the other rays in each case.~---

If, on the other hand, any four fixed harmonic rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) are given, and we are to cut them by a line \(\mathrm{A}_{1}\) in four points that exhibit the simple case just mentioned, then the line \(\mathrm{A}_{1}\) can obviously satisfy this condition in four different directions. For if it is parallel to one of the four fixed rays, so that one of its intersections is infinitely distant, the associated point lies midway between the other two; and conversely, if an intersection lies midway between two points associated with one another, its associated point is infinitely distant (\(\gamma\)), and hence the line \(\mathrm{A}_{1}\) is parallel to the corresponding ray. From this consideration we draw the following theorems:

\begin{Facing}
\(\delta\)) ``\Sp{If four rays of a pencil of rays \(\mathfrak{B}_{1}\) are to pass through any four fixed harmonic points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\), with one pair of associated rays bisecting the angles formed by the other pair} (\(\gamma\)), \Sp{then the locus of the center \(\mathfrak{B}_{1}\) of the pencil is confined to two particular circles with the distances \(\mathfrak{ab}\), \(\mathfrak{cd}\) between the associated fixed points as their diameters}''\FnM{en21}.

\Across
\(\delta\)) ``\Sp{If a line \(\mathrm{A}_{1}\) is to be cut by any four fixed harmonic rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) in four points such that of two associated points one is infinitely distant and the other lies midway between the other two points, then the line \(\mathrm{A}_{1}\) must be parallel to one of the four fixed rays, and conversely, if it is parallel to one of these rays, those conditions always hold.}''

\end{Facing}\FnT{en21}{Several more theorems can be deduced directly from this one, for example the following: \NPar ``\Sp{If the endpoints \(\mathfrak{a}\), \(\mathfrak{b}\) of the base of a triangle \(\mathfrak{aBb}\)} (\Go{en-fig-I19.4}{Fig. 4}) \Sp{are fixed, and if the line \(\mathrm{d}\) or \(\mathrm{c}\) that bisects the angle at the apex or its adjacent supplementary angle always passes through a third fixed point \(\mathfrak{d}\) or \(\mathfrak{c}\) of the base, then the locus of the apex \(\mathfrak{B}\) of the triangle is a particular circle whose diameter is the distance \(\mathfrak{dc}\) from the third fixed point \(\mathfrak{d}\) or \(\mathfrak{c}\) to the point \(\mathfrak{c}\) or \(\mathfrak{d}\) that is its associated harmonic point with respect to the two endpoints \(\mathfrak{a}\), \(\mathfrak{b}\) just mentioned.}'' \NPar In this case, where the rays \(\mathrm{d}\), \(\mathrm{c}\) bisect the angles formed by the rays \(\mathrm{a}\), \(\mathrm{b}\), we have, as is well known,
\[\frac{\mathfrak{Ba}}{\mathfrak{Bb}} = \frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\mathfrak{ac}}{\mathfrak{bc}};\]
and conversely, if these ratios are equal, that hypothesis holds. Hence we have also the following well-known theorem: \NPar ``\Sp{If the endpoints \(\mathfrak{a}\), \(\mathfrak{b}\) of the base of a triangle \(\mathfrak{aBb}\) are fixed, and if the ratio \(\mathfrak{Ba}:\mathfrak{Bb}\) of the other two sides is given, then the locus of the apex \(\mathfrak{B}\) of the triangle is a circle whose center lies on that base. More precisely, the endpoints of this base are associated harmonic points with respect to the endpoints (\(\mathfrak{d}\), \(\mathfrak{c}\)) of the diameter of the circle that lies on it; and, further, the two lines (\(\mathrm{d}\), \(\mathrm{c}\)) that bisect the angles at the apex of the triangle always pass through two fixed points, namely the endpoints (\(\mathfrak{d}\), \(\mathfrak{c}\)) of that diameter.}'' And conversely: \NPar ``\Sp{If we take on a diameter \(\mathfrak{cd}\) of a circle any two points \(\mathfrak{a}\), \(\mathfrak{b}\) that are associated harmonic points with respect to its endpoints \(\mathfrak{c}\), \(\mathfrak{d}\), then any two lines \(\mathfrak{aB}\), \(\mathfrak{bB}\) that join them to any point \(\mathfrak{B}\) of the circle have the same ratio, and in fact are always in the ratio of the distances of the chosen points from one or the other endpoint of the diameter, that is, as \(\mathfrak{ad}:\mathfrak{bd}\) or as \(\mathfrak{ac}:\mathfrak{bc}\); and, further, the two lines \(\mathfrak{Bd}\), \(\mathfrak{Bc}\) that join the point \(\mathfrak{B}\) on the circle in each case to the endpoints of that diameter bisect the angles formed by the first two lines.}'' \NPar It would be easy to add various other consequences here concerning harmonic points and harmonic lines in relation to the circle, but since the same properties can be proved later for all conic sections at once, it is best to put them off until then.}

\Figs{\OneFig{I19.4}{4}}
\NFolio{S1}{257}The last theorem on the left establishes the assertion made above (\Go{en-I19-s7}{§ 7}, II, \(\alpha\)).

Thus if two rays are drawn through the apex of any triangle, one passing through the midpoint of the base and the other parallel to the base, they are associated harmonic rays with respect to the two (other) sides of the triangle.

IV. The common law governing all pairs of points (\(\mathfrak{d}\), \(\mathfrak{c}\)) or pairs of rays (\(\mathrm{d}\), \(\mathrm{c}\)) that are associated harmonic points or rays with respect to two fixed points \NFolio{S1}{258}\(\mathfrak{a}\), \(\mathfrak{b}\) or rays \(\mathrm{a}\), \(\mathrm{b}\) (\Go{en-fig-I19.1}{Fig. 1}) can be stated more precisely as follows:

From the expressions above (I, 2),
\[\frac{\mathfrak{ad}}{\mathfrak{bd}} = \frac{\mathfrak{ac}}{\mathfrak{bc}}; \quad \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})},\]
which govern the harmonic position of the four elements in each case, we see at once that if the point \(\mathfrak{m}\) lies midway between \(\mathfrak{a}\) and \(\mathfrak{b}\) and the ray \(\mathrm{h}\) lies midway between \(\mathrm{a}\) and \(\mathrm{b}\), then
\[\begin{gathered} \frac{\mathfrak{am}+\mathfrak{md}}{\mathfrak{bm}-\mathfrak{md}} = \frac{\mathfrak{am}+\mathfrak{mc}}{\mathfrak{mc}-\mathfrak{bm}}, \\ \frac{\sin(\mathrm{ah}+\mathrm{hd})}{\sin(\mathrm{bh}-\mathrm{hd})} = \frac{\sin(\mathrm{ah}+\mathrm{hc})}{\sin(\mathrm{ch}-\mathrm{bh})}; \end{gathered}\]
and by familiar transformations we get from this
\[\begin{gathered} \mathfrak{md}\cdot \mathfrak{mc} = \mathfrak{ma}^{2} = \mathfrak{mb}^{2}, \\ \operatorname{tg}(\mathrm{hd})\cdot \operatorname{tg}(\mathrm{hc}) = \operatorname{tg}^{2}(\mathrm{ah}) = \operatorname{tg}^{2}(\mathrm{bh}), \end{gathered}\]
that is:

\begin{Facing}
``\Sp{For any four harmonic points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\), the rectangle (\(\mathfrak{md}\cdot \mathfrak{mc}\)) formed by the distances of two associated points (\(\mathfrak{d}\), \(\mathfrak{c}\)) from the point (\(\mathfrak{m}\)) that lies midway between the other two points (\(\mathfrak{a}\), \(\mathfrak{b}\)) is equal to the square of half the distance (\(\mathfrak{ma}\), \(\mathfrak{mb}\)) between the latter points.}''

\Across
``\Sp{For four harmonic rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\), the product \(\operatorname{tg}(\mathrm{hd})\cdot \operatorname{tg}(\mathrm{hc})\) of the tangents of the angles that two associated rays (\(\mathrm{d}\), \(\mathrm{c}\)) form with the ray (\(\mathrm{h}\)) that lies midway between the other two rays (\(\mathrm{a}\), \(\mathrm{b}\)) is equal to the second power of the tangent of the half-angle ((\(\mathrm{ha}\)), (\(\mathrm{hb}\))) between the latter rays.}''

\end{Facing}

\Center{Or:}
\begin{Facing}
``\Sp{For all pairs of points that are associated harmonic points with respect to two fixed points (\(\mathfrak{a}\), \(\mathfrak{b}\)), 1) the rectangle formed by their distances from the point \(\mathfrak{m}\) that lies midway between the fixed points is constant, namely equal to the square of half the distance} \NFolio{S1}{259}\Sp{between the fixed points; and 2) the two points always lie on the same side of the point \(\mathfrak{m}\) just mentioned; and conversely, any two points that satisfy both these conditions are associated harmonic points with respect to the two fixed points just mentioned.}''

\Across
``\Sp{For all pairs of rays that are associated harmonic rays with respect to two fixed rays (\(\mathrm{a}\), \(\mathrm{b}\)), 1) the product of the tangents of the angles they form with the ray \(\mathrm{h}\) that lies midway between the fixed rays is constant, namely equal to the second} \NFolioR{S1}{259}\Sp{power of the tangent of half the angle formed by the fixed rays; and 2) the two rays always lie on the same side of the ray \(\mathrm{h}\) just mentioned; and conversely, any two rays that satisfy both these conditions are associated harmonic rays with respect to the two fixed rays just mentioned.}''

\end{Facing}

\Head{\HeadMark{I19-h1329}{Two or More Lines and Two or More Plane Pencils of Rays}Two or More Lines and Two or More Plane Pencils of Rays.}
\SecKey{I19-s9}9. Our consideration so far has concerned only the two forms \(\mathfrak{B}\), \(\mathrm{A}\), namely a plane pencil of rays \(\mathfrak{B}\) and a line \(\mathrm{A}\), which were set opposite each other in such a relation that their elements corresponded in a definite way and were thus subject to a definite law, in which case the forms were called \Sp{projective}. We will now go on to investigate the mutual relations that hold, on the one hand, between two lines that are projective with the same pencil of rays, and, on the other hand, between two pencils of rays that are projective with the same line, and that also hold among several forms, lines and pencils of rays, that are projective with one another.

I. If two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-fig-I19.8}{Fig. 8}) are \Sp{projective} with one and the same pencil of rays \(\mathfrak{B}\), so that definite points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) on the line \(\mathrm{A}\) and definite points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), \(\ldots\) on the line \(\mathrm{A}_{1}\) correspond in a definite way (\Go{en-I19-s2}{§ 2}) according to a definite law (\Go{en-I19-s4}{§ 4}) to the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of the pencil \(\mathfrak{B}\), then any two points of the lines, \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), etc., that correspond to the same ray of the pencil are also to be called ``\Sp{corresponding points},'' and the lines are henceforth to be called ``\Sp{projective}'' with respect to the whole system of their corresponding pairs of points. And when the projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in the special position in which both are in perspective with the pencil \(\mathfrak{B}\) at the same time (\Go{en-I19-s2}{§ 2}), so that each ray of the pencil passes through its corresponding points on the two lines (as, for example, in \Go{en-fig-I19.7}{Fig. 7}), then the lines too are to be called ``\Sp{perspective},'' and the point \(\mathfrak{B}\) is then called the ``\Sp{point of projection}.'' Any other position of the lines that is not \Sp{perspective} \NFolio{S1}{260}is to be called an ``\Sp{oblique position}.'' Further, in both the \Sp{oblique} and the \Sp{perspective} position of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\), or the lines \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), \(\ldots\) that pass through corresponding points, are to be called ``\Sp{projecting rays}.'' In the perspective position of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-fig-I19.7}{Fig. 7}), then, all the projecting rays pass through a definite point, the point of projection \(\mathfrak{B}\), and form the pencil \(\mathfrak{B}\) just mentioned; in the oblique position, by contrast (\Go{en-fig-I19.9}{Fig. 9}), they do not meet at one point but are subject to another, very remarkable law, which will be investigated more closely in the third chapter.

\Figs{\OneFig{I19.8}{8}\FigGap \OneFig{I19.7}{7}\FigGap \OneFig{I19.9}{9}}
For two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) we must also mention the peculiar property of the parallel rays. Suppose, for example, that the lines are in perspective with the pencil \(\mathfrak{B}\) and hence with each other (\Go{en-fig-I19.7}{Fig. 7}), and that \(\mathrm{q}\), \(\mathrm{r}\) are the rays parallel to the lines, that is, the \Sp{parallel rays} (\Go{en-I19-s2}{§ 2}). Then the point \(\mathfrak{q}_{1}\) on the line \(\mathrm{A}_{1}\) corresponds to the infinitely distant point \(\mathfrak{q}\) of the line \(\mathrm{A}\), and the point \(\mathfrak{r}\) on the line \(\mathrm{A}\) corresponds to the infinitely distant point \(\mathfrak{r}_{1}\) of the line \(\mathrm{A}_{1}\). The two points \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) are henceforth to be called ``\Sp{the intersections of the parallel rays}.'' It is clear that even if the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are moved into oblique position (\Go{en-fig-I19.9}{Fig. 9}), the projecting rays \(\mathrm{q}\), \(\mathrm{r}\) or \(\mathfrak{q}_{1}\mathfrak{q}\), \(\mathfrak{rr}_{1}\) remain parallel to them (\Go{en-I19-s2}{§ 2}), and so these rays are still to be called \Sp{parallel rays}.

Finally, note that when the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in perspective (\Go{en-fig-I19.7}{Fig. 7}), two corresponding points \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) coincide at their point of intersection (\(\mathfrak{ee}_{1}\)), since the projecting ray \(\mathrm{e}\) obviously cuts both lines at that same point.

II. If two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-fig-I19.11}{Fig. 11}) are \Sp{projective} with one and the same line \(\mathrm{A}\), so that definite rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of the pencil \(\mathfrak{B}\) and definite rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) of the pencil \(\mathfrak{B}_{1}\) correspond in order to definite points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) of the line \(\mathrm{A}\) in the way laid down above (\Go{en-I19-s2}{§ 2}), then the pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), etc., of the pencils that correspond to the same point of the line are also to be called ``\Sp{corresponding rays},'' and the pencils themselves are henceforth to be called ``\Sp{projective}'' with respect to the whole system of their corresponding pairs of rays. And when two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are in the special position in which both are in \Sp{perspective} with the line \(\mathrm{A}\) at the same time, so that the two rays corresponding to each point of the line meet at that point (as, for example, in \Go{en-fig-I19.10}{Fig. 10} or in \Go{en-fig-I19.5}{Fig. 5}), then the pencils too are to be called \NFolio{S1}{261}``\Sp{perspective},'' and the line \(\mathrm{A}\) is then to be called their ``\Sp{perspective intersection}.'' Any other position of the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in which they are not \Sp{perspective} is to be called an ``\Sp{oblique position}.''

\Figs{\OneFig{I19.11}{11}\FigGap \OneFig{I19.10}{10}}
Among the infinitely many corresponding pairs of rays in two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) there are in general two particular pairs that stand out from all the rest in a peculiar way: the two rays in each pencil are \Sp{at right angles} to each other. Suppose, for example, that the pencils are in perspective position (\Go{en-fig-I19.10}{Fig. 10}). Then in general only a single circle can satisfy the conditions that it pass through the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of both pencils and that its center \(\mathfrak{m}\) lie on the perspective intersection \(\mathrm{A}\). If \(\mathfrak{s}\), \(\mathfrak{t}\) are the intersections of this circle \(\mathfrak{m}\) with the line \(\mathrm{A}\), then the two pairs of rays \(\mathrm{s}\) and \(\mathrm{s}_{1}\), \(\mathrm{t}\) and \(\mathrm{t}_{1}\) that correspond to those two points obviously have the property just mentioned, since \(\mathrm{s}\) and \(\mathrm{t}\), as well as \(\mathrm{s}_{1}\) and \(\mathrm{t}_{1}\), form right angles (\(\mathfrak{sBt}\), \(\mathfrak{sB}_{1}\mathfrak{t}\), angles in a semicircle); and it follows further that these two pairs \Sp{alone} have this property. Since the property does not depend on the position of the pencils, the same holds when they are in oblique position (\Go{en-fig-I19.11}{Fig. 11}). The two pairs of rays \(\mathrm{s}\), \(\mathrm{t}\) and \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) are henceforth to be called ``\Sp{the sides of the corresponding right angles}.''

We may also note that when two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are in perspective (\Go{en-fig-I19.10}{Fig. 10}), two corresponding rays \(\mathrm{e}\), \(\mathrm{e}_{1}\) always coincide: this coincident or common ray (\(\mathrm{ee}_{1}\)) is the one that passes through the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of the pencils.

\SecKey{I19-s10}10. For projective lines and projective pencils of rays, the first question we can ask is what laws govern their corresponding pairs of elements.

Since two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), by the definition above (\Go{en-I19-s9}{§ 9}, I), are projective with one and the same pencil of rays \(\mathfrak{B}\), it follows at once (by \Go{en-I19-s4}{§ 4} or \Go{en-I19-s6}{§ 6}) that a definite law must hold between any four corresponding pairs of points of the two lines. For if \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) are any four rays of the pencil \(\mathfrak{B}\), and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\) are their corresponding points on the lines \(\mathrm{A}\) and \(\mathrm{A}_{1}\), then certain double ratios that depend on those rays are equal both to definite double ratios that depend on the first four points and to definite double ratios that depend on the last four points. Consequently, the latter double ratios must also be equal to those that refer to the first four \NFolio{S1}{262}points, and so we have (\Go{en-I19-s4}{§ 4}, II):
\[\left\{\begin{aligned} (1)\quad \frac{\mathfrak{ac}}{\mathfrak{bc}}:\frac{\mathfrak{ad}}{\mathfrak{bd}} &= \frac{\mathfrak{a}_{1}\mathfrak{c}_{1}}{\mathfrak{b}_{1}\mathfrak{c}_{1}}:\frac{\mathfrak{a}_{1}\mathfrak{d}_{1}}{\mathfrak{b}_{1}\mathfrak{d}_{1}}, \\ (2)\quad \frac{\mathfrak{ab}}{\mathfrak{cb}}:\frac{\mathfrak{ad}}{\mathfrak{cd}} &= \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{c}_{1}\mathfrak{b}_{1}}:\frac{\mathfrak{a}_{1}\mathfrak{d}_{1}}{\mathfrak{c}_{1}\mathfrak{d}_{1}}, \\ (3)\quad \frac{\mathfrak{ab}}{\mathfrak{db}}:\frac{\mathfrak{ac}}{\mathfrak{dc}} &= \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{d}_{1}\mathfrak{b}_{1}}:\frac{\mathfrak{a}_{1}\mathfrak{c}_{1}}{\mathfrak{d}_{1}\mathfrak{c}_{1}}. \end{aligned}\right. \tag{I}\]

Since, on the other hand, two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are projective with one and the same line \(\mathrm{A}\), it follows, as before, that a definite law must hold between any four corresponding pairs of rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\) of the two pencils, namely that the following double ratios depending on these rays are equal (\Go{en-I19-s4}{§ 4}, II):
\[\left\{\begin{aligned} (4)\quad \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} &= \frac{\sin(\mathrm{a}_{1}\mathrm{c}_{1})}{\sin(\mathrm{b}_{1}\mathrm{c}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{d}_{1})}{\sin(\mathrm{b}_{1}\mathrm{d}_{1})}, \\ (5)\quad \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})}:\frac{\sin(\mathrm{ad})}{\sin(\mathrm{cd})} &= \frac{\sin(\mathrm{a}_{1}\mathrm{b}_{1})}{\sin(\mathrm{c}_{1}\mathrm{b}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{d}_{1})}{\sin(\mathrm{c}_{1}\mathrm{d}_{1})}, \\ (6)\quad \frac{\sin(\mathrm{ab})}{\sin(\mathrm{db})}:\frac{\sin(\mathrm{ac})}{\sin(\mathrm{dc})} &= \frac{\sin(\mathrm{a}_{1}\mathrm{b}_{1})}{\sin(\mathrm{d}_{1}\mathrm{b}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{c}_{1})}{\sin(\mathrm{d}_{1}\mathrm{c}_{1})}. \end{aligned}\right. \tag{II}\]

These laws (I, II) can be stated in words as follows:

\begin{Facing}
\(\alpha\)) ``\Sp{For two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), any four corresponding pairs of points \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) and \(\mathfrak{d}_{1}\) are so related to one another that the three double ratios formed from the mutual distances of the four points on one line are equal to the three double ratios that can be formed from the mutual distances of the four points on the other line.}''

\Across
\(\alpha\)) ``\Sp{For two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), any four corresponding pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\mathrm{d}\) and \(\mathrm{d}_{1}\) are so related to one another that the three double ratios formed from the sines of the angles between the four rays of one pencil are equal to the three double ratios that can be formed from the sines of the angles between the four rays of the other pencil.}''

\end{Facing}

It is essential to note that in the three expressions (I) the four points on one line are associated with one another (\Go{en-I19-s4}{§ 4}) in the same way as the four points on the other line, and that \NFolio{S1}{263}the relative positions of the associated pairs of points agree on both lines as well. That is, in expression (1) (with reference to \Go{en-fig-I19.7}{Fig. 7} or \Go{en-fig-I19.8}{8}) the associated pairs of points (\(\mathfrak{a}\) and \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{d}\); \(\mathfrak{a}_{1}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) and \(\mathfrak{d}_{1}\)) \Sp{alternate} on both lines (\Go{en-I19-s4}{§ 4}, b), and in expressions (2, 3) the associated pairs of points (\(\mathfrak{a}\) and \(\mathfrak{c}\), \(\mathfrak{b}\) and \(\mathfrak{d}\); \(\mathfrak{a}_{1}\) and \(\mathfrak{c}_{1}\), \(\mathfrak{b}_{1}\) and \(\mathfrak{d}_{1}\); or \(\mathfrak{a}\) and \(\mathfrak{d}\), \(\mathfrak{b}\) and \(\mathfrak{c}\); \(\mathfrak{a}_{1}\) and \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\) and \(\mathfrak{c}_{1}\)) follow one another \Sp{in succession} on both lines (\Go{en-I19-s4}{§ 4}, a). That the relative positions of the associated pairs of points always agree on both lines follows from the similar agreement between each line and the pencil \(\mathfrak{B}\), with which both are projective (end of \Go{en-I19-s4}{§ 4}); that agreement necessarily entails this one.

In just the same way, on the other hand, in expressions (II) we will see the same agreement in the pairing and relative positions of the associated pairs of rays in the two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).

This agreement and expressions (I, II) themselves thus imply that if any 7 of the 8 elements to which one of these expressions refers are given, the eighth element is determined quite unambiguously. For if, for example, the 7 points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\); \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) are given, the value of the ratio \(\mathfrak{a}_{1}\mathfrak{d}_{1}:\mathfrak{b}_{1}\mathfrak{d}_{1}\) is given by the three other ratios in one of the three expressions (I). Now the point \(\mathfrak{d}_{1}\) we are looking for could satisfy this value in two different positions, lying \Sp{between} the fixed points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) in one case and \Sp{beyond} them in the other. But since the relative positions of the four points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\) must agree with those of the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), this decides which of the two positions is the \Sp{only} one that the point \(\mathfrak{d}_{1}\) can occupy. In much the same way it follows, on the other hand, that if any 7 of the 8 rays to which expressions (II) refer are given, the eighth is determined exactly (cf. \Go{en-I19-s6}{§ 6}). Thus we have the following theorems:

\begin{Facing}
\(\beta\)) ``\Sp{The whole system of corresponding pairs of points on two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) is determined if any three pairs are given. That is, as soon as three such pairs are given, say \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), then for any fourth point (\(\mathfrak{d}\)) on one line (\(\mathrm{A}\)), the} \NFolio{S1}{264}\Sp{corresponding point (\(\mathfrak{d}_{1}\)) on the other line is determined exactly by expressions (I).}''

\Across
\(\beta\)) ``\Sp{The whole system of corresponding pairs of rays in two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) is determined if any three pairs are given. That is, as soon as three such pairs are given, say \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), then for any fourth ray (\(\mathrm{d}\)) of one pencil (\(\mathfrak{B}\)),} \NFolioR{S1}{264}\Sp{the corresponding ray (\(\mathrm{d}_{1}\)) of the other pencil is determined exactly by expressions (II).}''

\end{Facing}

\Center{More precisely, it follows (cf. \Go{en-I19-s6}{§ 6}, \(\beta\)):}
\begin{Facing}
\(\gamma\)) ``\Sp{That we may choose three pairs of points entirely at will on two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), say \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), and then stipulate that the lines are to be projective and that these three pairs of points are to be corresponding pairs of points.}''

\Across
\(\gamma\)) ``\Sp{That we may choose three pairs of rays entirely at will in two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), say \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), and then stipulate that the pencils are to be projective and that these three pairs of rays are to be corresponding pairs of rays.}''

\end{Facing}

\Center{And, conversely, it also follows:}
\begin{Facing}
\(\delta\)) ``\Sp{If the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), \(\ldots\) on two lines \(\mathrm{A}\) and \(\mathrm{A}_{1}\) are paired in order in such a way that the conditions above hold for any four pairs of points, namely that they satisfy law (I) and that the relative positions of the four points on one line agree with those of the four points on the other line, then the lines are projective with respect to all those pairs of points.}''

\Across
\(\delta\)) ``\Sp{If the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) of two pencils \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) are paired in order in such a way that the conditions above hold for any four pairs of rays, namely that they satisfy law (II) and that the relative positions of the four rays of one pencil agree with those of the four rays of the other pencil, then the pencils of rays are projective with respect to all those pairs of rays.}''

\end{Facing}

\SecKey{I19-s11}11. Before we investigate the special cases of the theorems just stated (\Go{en-I19-s10}{§ 10}), we will first briefly recall them along with some earlier theorems, and draw a few further consequences that extend them. Together they make up the fundamental theorems on projective lines and plane pencils of rays, and will therefore often be used in later considerations.

I. The theorems (\Go{en-I19-s4}{§ 4} and \Go{en-I19-s6}{§ 6}) and those we just deduced from them (\Go{en-I19-s10}{§ 10}) can be summed up briefly as follows:

\NFolio{S1}{265}\(\alpha\)) ``\Sp{For two projective forms --- whether a line and a plane pencil of rays, two lines, or two plane pencils of rays --- the double ratios determined by any four elements of one form are equal to the double ratios determined by the four corresponding elements of the other form; moreover, the relative positions of the four elements of one form agree with those of the four elements of the other form.}''

\(\beta\)) ``\Sp{Hence the whole system of corresponding pairs of elements of two projective forms is determined if any three such pairs are given.}''

\(\gamma\)) ``\Sp{In fact, three such pairs can be chosen entirely at will.}'' And conversely (\(\alpha\)):

\(\delta\)) ``\Sp{If the elements of two forms are paired so that the double ratios determined by any four elements of one form are equal to the double ratios determined by the four corresponding elements of the other form, with the relative positions of the four elements in the two forms necessarily agreeing in each case, then the forms are projective with respect to all those pairs of elements.}''

II. The preceding theorems immediately imply the following comprehensive theorem:

\(\alpha\)) ``\Sp{If two forms --- lines or plane pencils of rays --- are projective with a third, they are also projective with one another.}''

This theorem covers the following six cases, the first two of which were already given above (\Go{en-I19-s9}{§ 9}) to define projective lines and projective pencils of rays:

\begin{Facing}
\(\beta\)) ``\Sp{If two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are projective with one and the same pencil of rays \(\mathfrak{B}\), they are also projective with one another.}''

\Across
\(\beta\)) ``\Sp{If two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are projective with one and the same line \(\mathrm{A}\), they are also projective with one another.}''

\end{Facing}

\begin{Facing}
\(\gamma\)) ``\Sp{If a line \(\mathrm{A}\) and a pencil of rays \(\mathfrak{B}\) are projective with one and the same line \(\mathrm{A}_{1}\), they are also projective with one another.}''

\Across
\(\gamma\)) ``\Sp{If a pencil of rays \(\mathfrak{B}\) and a line \(\mathrm{A}\) are projective with one and the same pencil of rays \(\mathfrak{B}_{1}\), they are also projective with one another.}''

\end{Facing}

\begin{Facing}
\(\delta\)) ``\Sp{If two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are projective with a third line \(\mathrm{A}_{2}\), they are also projective with one another.}''

\Across
\(\delta\)) ``\Sp{If two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are projective with a third pencil of rays \(\mathfrak{B}_{2}\), they are also projective with one another.}''

\end{Facing}

\NFolio{S1}{266}III. By repeating and combining the preceding theorems (II), we arrive at once at the following more general theorem:

``\Sp{If we take any number \(\mathrm{n}\) of forms --- lines and plane pencils of rays --- in any definite order, and each form in turn is projective with the next, then each is projective with every other, and in particular the first is projective with the last.}''

\SecKey{I19-s12}12. As for the special cases mentioned before (\Go{en-I19-s11}{§ 11}), there are two kinds to distinguish. Either we consider, for arbitrary forms, those \Sp{pairs of elements} for which the expressions (\Go{en-I19-s10}{§ 10}, I, II) simplify substantially, or we consider those \Sp{forms} for which the expressions simplify for any four corresponding pairs of elements.

The special cases of the first kind arise when the particular nature of the pairs of elements makes either individual ratios in the expressions just mentioned equal to 1 or the value of a double ratio equal to 1. The most important cases of this kind are the following:

I. If in two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) we take, instead of the pairs of points \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) and \(\mathfrak{d}_{1}\), the two pairs of points \(\mathfrak{q}\) and \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) and \(\mathfrak{r}_{1}\) belonging to the parallel rays, where \(\mathfrak{q}\), \(\mathfrak{r}_{1}\) are the infinitely distant points of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), and \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) are the so-called \Sp{intersections of the parallel rays} (\Go{en-I19-s9}{§ 9}, I), then the expressions (\Go{en-I19-s10}{§ 10}, I) simplify (by \Go{en-I19-s7}{§ 7}, I) as follows:
\[1:\frac{\mathfrak{ar}}{\mathfrak{br}} = \frac{\mathfrak{a}_{1}\mathfrak{q}_{1}}{\mathfrak{b}_{1}\mathfrak{q}_{1}}:1 \tag{1}\]
\[\mathfrak{ab}:\mathfrak{ar} = \frac{\mathfrak{a}_{1}\mathfrak{b}_{1}}{\mathfrak{q}_{1}\mathfrak{b}_{1}}:1 \tag{2}\]
\[\frac{\mathfrak{ab}}{\mathfrak{rb}}:1 = \mathfrak{a}_{1}\mathfrak{b}_{1}:\mathfrak{a}_{1}\mathfrak{q}_{1}. \tag{3}\]

The first expression (1), which when suitably applied in later considerations leads to remarkable consequences, gives
\[\mathfrak{br}:\mathfrak{ar} = \mathfrak{a}_{1}\mathfrak{q}_{1}:\mathfrak{b}_{1}\mathfrak{q}_{1}, \tag{\(\alpha\)}\]
or
\[\mathfrak{ar}\cdot \mathfrak{a}_{1}\mathfrak{q}_{1} = \mathfrak{br}\cdot \mathfrak{b}_{1}\mathfrak{q}_{1}. \tag{\(\beta\)}\]

If, on the other hand, in two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) we take, instead of the pairs of rays \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\mathrm{d}\) and \(\mathrm{d}_{1}\), the two corresponding pairs of rays forming right angles, \(\mathrm{s}\) and \(\mathrm{s}_{1}\), \(\mathrm{t}\) and \(\mathrm{t}_{1}\), that is, the sides of the corresponding right angles, where \(\mathrm{s}\) and \(\mathrm{t}\) are at right angles to each other and so are \(\mathrm{s}_{1}\) and \(\mathrm{t}_{1}\) (\Go{en-I19-s9}{§ 9}, II), then the expressions (\Go{en-I19-s10}{§ 10}, II) likewise simplify. In particular, from the first of them \NFolio{S1}{267}(which is more important than the other two), on noting that \(\sin(90^{0}\pm\mathrm{x}) = \cos\mathrm{x}\), so that, for example, \(\sin(\mathrm{at}) = \cos(\mathrm{as})\), we have
\[\frac{\sin(\mathrm{as})}{\sin(\mathrm{bs})}:\frac{\cos(\mathrm{as})}{\cos(\mathrm{bs})} = \frac{\cos(\mathrm{a}_{1}\mathrm{t}_{1})}{\cos(\mathrm{b}_{1}\mathrm{t}_{1})}:\frac{\sin(\mathrm{a}_{1}\mathrm{t}_{1})}{\sin(\mathrm{b}_{1}\mathrm{t}_{1})}, \tag{4}\]
or
\[\operatorname{tg}(\mathrm{as}):\operatorname{tg}(\mathrm{bs}) = \operatorname{tg}(\mathrm{b}_{1}\mathrm{t}_{1}):\operatorname{tg}(\mathrm{a}_{1}\mathrm{t}_{1}), \tag{\(\gamma\)}\]
and
\[\operatorname{tg}(\mathrm{as})\cdot \operatorname{tg}(\mathrm{a}_{1}\mathrm{t}_{1}) = \operatorname{tg}(\mathrm{bs})\cdot \operatorname{tg}(\mathrm{b}_{1}\mathrm{t}_{1}). \tag{\(\delta\)}\]
Likewise we have
\[\operatorname{tg}(\mathrm{at}):\operatorname{tg}(\mathrm{bt}) = \operatorname{tg}(\mathrm{b}_{1}\mathrm{s}_{1}):\operatorname{tg}(\mathrm{a}_{1}\mathrm{s}_{1}) \tag{\(\gamma_{1}\)}\]
and
\[\operatorname{tg}(\mathrm{at})\cdot \operatorname{tg}(\mathrm{a}_{1}\mathrm{s}_{1}) = \operatorname{tg}(\mathrm{bt})\cdot \operatorname{tg}(\mathrm{b}_{1}\mathrm{s}_{1}). \tag{\(\delta_{1}\)}\]

Stated in words, the expressions (\(\beta\), \(\delta\), \(\delta_{1}\)) contain the following remarkable theorems:

\begin{Facing}
``\Sp{For two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), the rectangle (\(\mathfrak{ar}\cdot \mathfrak{a}_{1}\mathfrak{q}_{1}\)) formed by the distances of any two corresponding points (\(\mathfrak{a}\), \(\mathfrak{a}_{1}\); or \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\ldots\)) from the intersections (\(\mathfrak{r}\), \(\mathfrak{q}_{1}\)) of the parallel rays is constant, that is, this rectangle has the same area for all pairs of points.}''

\Across
``\Sp{For two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), the product of the tangents of the angles that any two corresponding rays form with the sides with different names (\(\mathrm{s}\), \(\mathrm{t}_{1}\), or \(\mathrm{s}_{1}\), \(\mathrm{t}\)) of the corresponding right angles has a constant value.}''

\end{Facing}

Thus if for two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) the intersections (\(\mathfrak{r}\), \(\mathfrak{q}_{1}\)) of the parallel rays and, besides these, any one pair of corresponding points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) are given, the expressions (\(\alpha\), \(\beta\)) that determine, for any point on one line, say the point \(\mathfrak{b}\) on the line \(\mathrm{A}\), the corresponding point \(\mathfrak{b}_{1}\) on the other line \(\mathrm{A}_{1}\) are very simple and convenient. Not only do those expressions give the magnitude of the distance (\(\mathfrak{b}_{1}\mathfrak{q}_{1}\)) of the point \(\mathfrak{b}_{1}\) from the intersection \(\mathfrak{q}_{1}\) of the parallel ray, but the agreement in the relative positions of the points on the two lines determines the position of the point \(\mathfrak{b}_{1}\) exactly: according as the points \(\mathfrak{a}\), \(\mathfrak{b}\) lie on the \Sp{same} or on \Sp{different} sides of the point \(\mathfrak{r}\), the points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) likewise lie on the \Sp{same} or on \Sp{opposite} sides of the point \(\mathfrak{q}_{1}\) (\Go{en-I19-s10}{§ 10}). As is easy to see, something similar holds, on the other hand, for the two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) with the expressions (\(\gamma\), \(\delta\)).

\NFolio{S1}{268}It is also easy to see that, conversely, if any three corresponding pairs of points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) are given on two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), they determine the intersections \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) of the parallel rays, which can be found by means of the expressions (1, 2, 3) or (\Go{en-I19-s10}{§ 10}, I); and likewise, if any three corresponding pairs of rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) are given in two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), then the sides (\(\mathrm{s}\), \(\mathrm{t}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\)) of the corresponding right angles (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)) are determined and can be found by means of the expressions (\Go{en-I19-s10}{§ 10}, II).

II. Of the expressions (I, II, \Go{en-I19-s10}{§ 10}) (referring to Figs. 7, 8 and 10, 11), the mutual position of the elements allows only two, namely the expressions (1, 4, \Go{en-I19-s10}{§ 10}), to admit the special case in which the double ratios they contain have the value 1. Since in that case the four elements on either side to which each expression refers are harmonic at the same time (\Go{en-I19-s8}{§ 8}, I, \(\alpha\)), it follows (as was already stated in part in \Go{en-I19-s8}{§ 8}, II):

\begin{Facing}
``\Sp{That for two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), any four harmonic points on one line correspond to four harmonic points on the other.}''

\Across
``\Sp{That for two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), any four harmonic rays in one pencil correspond to four harmonic rays in the other.}''

\end{Facing}

\pagebreak
\Center{And conversely (\Go{en-I19-s8}{§ 8}, I, \(\beta\)):}
\begin{Facing}
``\Sp{If on each of two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) any four harmonic points \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) are given, there are eight different ways of stipulating that the lines are to be projective and that those points are to form corresponding pairs of points. All that is required is that in each case any two associated harmonic points on one line also correspond to two associated harmonic points on the other.}''

\Across
``\Sp{If in each of two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) any four harmonic rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) and \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) are given, there are eight different ways of stipulating that the pencils are to be projective and that those rays are to form corresponding pairs of rays. All that is required is that in each case any two associated harmonic rays in one pencil also correspond to two associated harmonic rays in the other.}''

\end{Facing}

\SecKey{I19-s13}\NFolio{S1}{269}13. The special cases of the second kind (\Go{en-I19-s12}{§ 12}) are those in which, for projective \Sp{lines} \(\mathrm{A}\), \(\mathrm{A}_{1}\), any two corresponding segments either stand in the same ratio to each other or are equal to each other, and in which, for projective \Sp{pencils} \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), any two corresponding angles are equal to each other. It is easy to see that these cases are possible if we consider the forms in perspective position, as follows.

I. a) For two perspective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), the following special circumstances may arise: either \(\alpha\)) the point of projection \(\mathfrak{B}\) (\Go{en-I19-s9}{§ 9}) is infinitely distant, so that the projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) are all parallel (as in \Go{en-fig-I19.12}{Fig. 12}, for example); or \(\beta\)) the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) may be parallel, and the point of projection \(\mathfrak{B}\) may lie either 1) between them (as in \Go{en-fig-I19.6}{Fig. 6}) or 2) beyond them (as in \Go{en-fig-I19.13}{Fig. 13}). In each of these cases the following special property plainly holds: ``\Sp{That any two corresponding segments of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) stand in one and the same ratio,}'' so that in this case, for example, in place of the law above (\Go{en-I19-s10}{§ 10}, I), we have:
\[\frac{\mathfrak{ab}}{\mathfrak{a}_{1}\mathfrak{b}_{1}} = \frac{\mathfrak{ac}}{\mathfrak{a}_{1}\mathfrak{c}_{1}} = \frac{\mathfrak{ad}}{\mathfrak{a}_{1}\mathfrak{d}_{1}} = \frac{\mathfrak{bc}}{\mathfrak{b}_{1}\mathfrak{c}_{1}} = \text{ u. s. w.} \tag{1}\]

\Figs{\OneFig{I19.12}{12}\FigGap \OneFig{I19.13}{13}}
Two lines with this special property will henceforth be called projectively ``\Sp{similar}.''

It follows at once from what precedes:

``\Sp{That the whole system of corresponding pairs of points of two projectively similar lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) is determined when any two such pairs are given.}'' And

``\Sp{That we may choose two such pairs at will and then stipulate that the lines are to be projectively similar and that those pairs are to be corresponding pairs of points.}''

It follows further from the law (\Go{en-I19-s10}{§ 10}, I):

``\Sp{That two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are always similar as soon as any three pairs of corresponding segments determined by three pairs of corresponding points, say \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), all stand in the same ratio, that is, if}
\[\mathfrak{ab}:\mathfrak{a}_{1}\mathfrak{b}_{1} = \mathfrak{ac}:\mathfrak{a}_{1}\mathfrak{c}_{1} = \mathfrak{bc}:\mathfrak{b}_{1}\mathfrak{c}_{1}.\]
'' And:

``\Sp{That two projective lines are similar and in perspective as soon as any three projecting rays, say \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), are parallel.}''

One circumstance remains to be noted, which has interesting consequences in later considerations: for \Sp{projectively similar} lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), to every \Sp{finitely} distant point on one line there corresponds a point of the same kind on the other. For in \Go{en-fig-I19.12}{Fig. 12} \NFolio{S1}{270}there is plainly no parallel ray \(\mathrm{q}\) at all (\Go{en-I19-s9}{§ 9}, I), and in Figs. 6 and 13 the two lines have a common parallel ray \(\mathrm{q}\). It necessarily follows, then:

``\Sp{That for two projectively similar lines their two infinitely distant points (\(\mathfrak{q}\), \(\mathfrak{q}_{1}\)) are corresponding points.}'' And conversely:

``\Sp{If the infinitely distant points of two projective lines are corresponding points, the lines are similar.}''

b) Further, if for two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) either \(\alpha\)) the projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) \(\ldots\) are parallel (\Go{en-fig-I19.12}{Fig. 12}) and both lines make \Sp{equal angles} with them (so that \(\mathfrak{daa}_{1} = \mathfrak{d}_{1}\mathfrak{a}_{1}\mathfrak{a}\)), or \(\beta\)) the lines are parallel and the point of projection \(\mathfrak{B}\) lies midway between them (\Go{en-fig-I19.6}{Fig. 6}), or finally \(\gamma\)) the lines are parallel to each other and so are the projecting rays (\Go{en-fig-I19.14}{Fig. 14}), then the following special property plainly holds: ``\Sp{That any two corresponding segments of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are equal to each other,}'' so that in this case, in place of the preceding law (a, 1), we have:
\[\mathfrak{ab} = \mathfrak{a}_{1}\mathfrak{b}_{1}, \quad \mathfrak{ac} = \mathfrak{a}_{1}\mathfrak{c}_{1}, \quad \mathfrak{bc} = \mathfrak{b}_{1}\mathfrak{c}_{1} \quad \text{u. s. w.} \tag{2}\]

\Figs{\OneFig{I19.14}{14}}
In this case, then, the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) will be called projectively ``\Sp{equal}'' (congruent).

Thus, from this consideration, ``\Sp{for two projectively equal lines the whole system of corresponding pairs of points is determined as soon as a single pair is given.}''

It also follows, as is easy to see, ``\Sp{that two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are always equal as soon as any three pairs of corresponding segments on them, determined by three corresponding pairs of points, say \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), are equal to each other, that is, when the equalities}
\[\mathfrak{ab} = \mathfrak{a}_{1}\mathfrak{b}_{1}, \quad \mathfrak{ac} = \mathfrak{a}_{1}\mathfrak{c}_{1}, \text{ and } \mathfrak{bc} = \mathfrak{b}_{1}\mathfrak{c}_{1}\]
\Sp{hold.}''

Finally it follows (a): ``\Sp{That the infinitely distant points of two projectively equal lines are corresponding points.}''

II. Two \Sp{perspective} pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) may in particular be such that either \(\alpha\)) their perspective intersection \(\mathrm{A}\) (\Go{en-I19-s9}{§ 9}, II) is perpendicular to their common ray (\(\mathrm{ee}_{1}\)) and equidistant from the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of the pencils (as in \Go{en-fig-I19.5}{Fig. 5}, say), so that any two corresponding rays cut off equal lengths from each other, namely \(\mathfrak{Ba} = \mathfrak{B}_{1}\mathfrak{a}\), \(\mathfrak{Bb} = \mathfrak{B}_{1}\mathfrak{b}\), etc.; or \(\beta\)) any two corresponding rays are parallel, which is just what would happen if in our minds we altered \Go{en-fig-I19.10}{Fig. 10} so that, while the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of the pencils stayed fixed, their perspective \NFolio{S1}{271}intersection \(\mathrm{A}\) moved off to infinity, giving \Go{en-fig-I19.15}{Fig. 15}. In each of these two cases the following special property plainly holds:

\Figs{\OneFig{I19.15}{15}}
``\Sp{That any two corresponding angles of the two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are equal to each other;}'' so that in place of the law above (\Go{en-I19-s10}{§ 10}, II) we have only the simple relation:
\[(\mathrm{ab}) = (\mathrm{a}_{1}\mathrm{b}_{1}), \quad (\mathrm{ac}) = (\mathrm{a}_{1}\mathrm{c}_{1}), \quad (\mathrm{bc}) = (\mathrm{b}_{1}\mathrm{c}_{1}) \quad \text{u. s. w.} \tag{3}\]

Two pencils with this special property will be called projectively ``\Sp{equal}.''

It follows at once from this property: ``\Sp{That the whole system of corresponding pairs of rays of two projectively equal pencils is determined as soon as a single such pair, say \(\mathrm{a}\), \(\mathrm{a}_{1}\), is given.}'' But here two cases must be distinguished as to the order of the rays, or the position of the pencils. The rays can be taken to follow one another in the two pencils either in the \Sp{same} or in \Sp{reverse} order; that is, we may suppose that the rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) and \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) follow one another, as seen from the centers of the pencils, either 1) \Sp{clockwise} in both pencils or \Sp{counterclockwise} in both (as in \Go{en-fig-I19.15}{Fig. 15}, for example), or 2) \Sp{clockwise} in one pencil and \Sp{counterclockwise} in the other (as in \Go{en-fig-I19.5}{Fig. 5}, for example). This holds whether the pencils are in perspective or oblique position. In case (1) the pencils will be called ``\Sp{in like position}'' and in case (2) ``\Sp{in unlike position}.'' If we turn one pencil over in our minds and put it back in the same plane as the other, the order of its rays is plainly reversed, so that if the pencils were previously \Sp{in like position}, they are now \Sp{in unlike position}, and conversely. This difference in the position of two projectively equal pencils comes out very strikingly further on in the generation of conic sections.

It follows further: ``\Sp{That two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are always equal as soon as any three pairs of corresponding angles of the pencils, determined by three pairs of corresponding rays, are equal.}'' And:

``\Sp{That two projective pencils are therefore equal and in perspective as soon as any three pairs of corresponding rays are parallel.}''

Finally, we may note that for two projectively equal pencils there is not just one pair of corresponding right angles (\Go{en-I19-s9}{§ 9}, II); rather, to every right angle of one pencil there corresponds a right angle of the other.

\NFolio{S1}{272}\Head{\HeadMark{I19-h1411}{On the Mutual Position of the Forms and the Theorems and Problems That Depend on It}On the Mutual Position of the Forms and the Theorems and Problems That Depend on It}
\SecKey{I19-s14}14. Now that we have examined the general and special laws that hold between the corresponding pairs of elements of two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and of two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), we must take a close look at the properties that arise from the mutual position of the forms. We will first look for the criteria by which we can tell whether two such forms are in \Sp{perspective} or \Sp{oblique} position.

Since two corresponding points (\(\mathfrak{e}\), \(\mathfrak{e}_{1}\)) of two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are united at their intersection when the lines are in perspective (\Go{en-I19-s9}{§ 9}, I), and since the whole system of their corresponding pairs of points is determined as soon as any three pairs are given (\Go{en-I19-s10}{§ 10}, \(\beta\)), it necessarily follows that they will always be in perspective position if either any two corresponding points are united at their intersection or any three projecting rays meet at a point.

Suppose, for example, that the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-fig-I19.8}{Fig. 8}) are projective with the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) as corresponding points, and imagine them placed so that any two corresponding points, say \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), coincide (\Go{en-fig-I19.7}{Fig. 7}). Then all the projecting rays \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), \(\ldots\) must pass through one and the same point. For if this were not so, we could take the point \(\mathfrak{B}\) at which any two rays, say \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), meet as the center of a pencil \(\mathfrak{B}\), and this pencil would then cut the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectively (\Go{en-I19-s9}{§ 9}, I), with \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\) as three corresponding pairs of points. But since three pairs of corresponding points determine the whole system of corresponding pairs of points (\Go{en-I19-s10}{§ 10}, \(\beta\)), the new system of corresponding pairs of points must agree completely with the given one. Consequently, every ray \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of the pencil \(\mathfrak{B}\) must pass through two \Sp{given} corresponding points \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) and \(\mathfrak{d}_{1}\), \(\ldots\); or conversely, every ray \(\mathfrak{cc}_{1}\), \(\mathfrak{dd}_{1}\), \(\ldots\) joining a pair of \Sp{given} corresponding points \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), \(\mathfrak{d}\) and \(\mathfrak{d}_{1}\), \(\ldots\) must pass through the point \(\mathfrak{B}\). Next, imagine the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-fig-I19.8}{Fig. 8}) placed so that any three projecting rays, say \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), meet at a point \(\mathfrak{B}\) (\Go{en-fig-I19.7}{Fig. 7}). Then all the remaining projecting rays \(\mathfrak{dd}_{1}\), \(\ldots\) must pass through this same point. For if we do take the point \(\mathfrak{B}\) as the center of a pencil, the pencil cuts the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectively, with \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\) as three corresponding pairs of points. \NFolio{S1}{273}But since these pairs of points also belong to the given system of corresponding pairs of points, the lines are projective for the same pairs of points in both cases. Consequently, every ray \(\mathrm{d}\), \(\ldots\) of the pencil \(\mathfrak{B}\) passes through two \Sp{given} corresponding points \(\mathfrak{d}\) and \(\mathfrak{d}_{1}\), \(\ldots\) of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), or conversely, every projecting ray of the lines passes through that point \(\mathfrak{B}\), and consequently the lines are in perspective.

On the other hand, since two corresponding rays (\(\mathrm{e}\), \(\mathrm{e}_{1}\)) of two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) coincide when the pencils are in perspective (\Go{en-I19-s9}{§ 9}, II), and since the whole system of their corresponding pairs of rays is determined as soon as any three pairs are given (\Go{en-I19-s10}{§ 10}, \(\beta\)), it is clear that they will always be in perspective position if either any two corresponding rays coincide or the intersections of any three pairs of corresponding rays lie on one and the same line. Suppose, for example, that the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-fig-I19.11}{Fig. 11}) are projective with the system of corresponding rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\), and imagine them placed so that any two corresponding rays, say \(\mathrm{e}\) and \(\mathrm{e}_{1}\), coincide (\Go{en-fig-I19.10}{Fig. 10}). Then any two corresponding rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\ldots\) must meet on one and the same line \(\mathrm{A}\). For if we draw a line \(\mathrm{A}\) through two such intersections, say through the intersections \(\mathfrak{a}\), \(\mathfrak{b}\) of the pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), and if for a moment we imagine replacing the given pencils at the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) by others having the line \(\mathrm{A}\) as their perspective intersection (\Go{en-I19-s9}{§ 9}, II), these cannot differ from the given pencils. They would have in common with them the three corresponding pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{e}\) and \(\mathrm{e}_{1}\), which determine the whole system of corresponding pairs of rays. Consequently, any two corresponding pairs of rays \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\mathrm{d}\) and \(\mathrm{d}_{1}\), \(\ldots\) of the given pencils have their intersections on the same line \(\mathrm{A}\), and consequently the pencils are in perspective. Suppose further that the given pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-fig-I19.11}{Fig. 11}) are placed so that any three corresponding pairs of rays, say \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), meet on a line \(\mathrm{A}\) (\Go{en-fig-I19.10}{Fig. 10}). Then, just as before, if we were to imagine at the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) other pencils besides the given ones, with the line \(\mathrm{A}\) as their perspective intersection, they could not differ from the given pencils, since they would have those three corresponding pairs of rays in common. Consequently, the given pencils must be in perspective and have the line \(\mathrm{A}\) as their perspective intersection.

We thus have the following theorems:

\begin{Facing}
\NFolio{S1}{274}``\Sp{Two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are always in perspective position if either \(\alpha\)) any two corresponding points are united at their intersection; or \(\beta\)) any three projecting rays meet at a point.}'' And conversely: ``\Sp{If either of these two circumstances (\(\alpha\) or \(\beta\)) definitely does not hold, the lines are always in oblique position.}''

\Across
\NFolioR{S1}{274}``\Sp{Two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are always in perspective position if either \(\alpha\)) any two corresponding rays coincide; or \(\beta\)) any three corresponding pairs of rays meet on a line.}'' And conversely: ``\Sp{If either of these two circumstances (\(\alpha\) or \(\beta\)) definitely does not hold, the pencils are always in oblique position.}''

\end{Facing}

Thus two projective lines, or two projective pencils, can be brought into perspective position in infinitely many different ways, since we can unite any two corresponding points \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), \(\ldots\) or rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\ldots\).

Here we should note the following in particular.

I. For projectively similar (or equal) lines, the theorem above gives the following special theorems:

``\Sp{Two projectively similar lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are always in perspective if any two corresponding points (\(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), or \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\ldots\), or \(\mathfrak{q}\) and \(\mathfrak{q}_{1}\)) are united at their mutual intersection, as follows: a) if two finitely distant corresponding points are united, such as \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\)} (\Go{en-fig-I19.12}{Fig. 12}), \Sp{then the projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) are all parallel, so that the point of projection \(\mathfrak{B}\) is infinitely distant; and b) if the corresponding infinitely distant} (\Go{en-I19-s13}{§ 13}, I) \Sp{points \(\mathfrak{q}\), \(\mathfrak{q}_{1}\) of the lines are united, that is, if the lines are parallel, then all the projecting rays meet at a finitely distant point \(\mathfrak{B}\), which lies either between} (\Go{en-fig-I19.6}{Fig. 6}) \Sp{or beyond} (\Go{en-fig-I19.13}{Fig. 13}) \Sp{the lines.} (If the lines are \Sp{equal}, the point of projection \(\mathfrak{B}\) lies midway between them in the first case (\Go{en-fig-I19.6}{Fig. 6}), and in the other it is infinitely distant (\Go{en-fig-I19.14}{Fig. 14}).)''

And it follows further:

``\Sp{If any three projecting rays of two projective lines are found to be parallel, we conclude} \NFolio{S1}{275}\Sp{that the lines are similar (or equal) and that they are in perspective} (\Go{en-I19-s13}{§ 13}, I, a).''

II. For pencils it follows in particular:

``\Sp{That two projectively equal pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are always in perspective if any two corresponding rays (\(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\ldots\)) coincide, and that a) if the pencils are in like position} (\Go{en-I19-s13}{§ 13}, II), \Sp{any two corresponding rays are parallel to each other, so that their perspective intersection \(\mathrm{A}\) is infinitely distant; or b) if the pencils are in unlike position, their perspective intersection \(\mathrm{A}\) is perpendicular to their common ray \(\mathfrak{BB}_{1}\) and bisects it} (\Go{en-fig-I19.5}{Fig. 5}).''

And further:

``\Sp{If any three pairs of corresponding rays of two projective pencils are found to be parallel, it follows that the pencils are equal, in like position, and in perspective} (\Go{en-I19-s13}{§ 13}, II).''

\SecKey{I19-s15}15. We should note the following further points about the perspective position of two projective lines or two projective pencils:

Since two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are always in perspective position as soon as any two corresponding points are united at their intersection (\Go{en-I19-s14}{§ 14}), the angle between them has no effect on this property. If we keep one line, say \(\mathrm{A}\) (\Go{en-fig-I19.7}{Fig. 7}), fixed while we move the other \(\mathrm{A}_{1}\) around their common intersection (\(\mathfrak{ee}_{1}\)), but in such a way that the same two corresponding points \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\) always remain united, the lines will not cease to be in perspective for a moment. Their point of projection \(\mathfrak{B}\) will plainly change its position along with \(\mathrm{A}_{1}\), however, and so the question is, \Sp{along what path will it move?}

The parallel rays \(\mathrm{q}\), \(\mathrm{r}\) make this question easy to answer. For since they always remain parallel to the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), and since by hypothesis their intersections \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) do not change their distances from the intersection (\(\mathfrak{ee}_{1}\)) of the lines, so that the segments \(\mathfrak{q}_{1}\mathfrak{e}_{1}\), \(\mathfrak{re}\) do not change in length, the other two sides \(\mathfrak{rB}\), \(\mathfrak{q}_{1}\mathfrak{B}\) of the parallelogram \(\mathfrak{Br}(\mathfrak{ee}_{1})\mathfrak{q}_{1}\) do not change in length either. Finally, since the point \(\mathfrak{r}\) lies on \(\mathrm{A}\) and stays fixed, \Sp{the point of projection \(\mathfrak{B}\) must move along the circle with radius \(\mathfrak{rB}\) and center \(\mathfrak{r}\).}

Since two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in one plane are always in perspective position as soon as any two corresponding rays coincide (\Go{en-I19-s14}{§ 14}), the distance (\(\mathfrak{BB}_{1}\)) between their centers \NFolio{S1}{276}has no effect on this property. If we keep one pencil, say \(\mathfrak{B}\) (\Go{en-fig-I19.10}{Fig. 10}), fixed while we move the other \(\mathfrak{B}_{1}\) nearer to it or farther away, but in such a way that the same two corresponding rays \(\mathrm{e}\) and \(\mathrm{e}_{1}\) always remain united, the pencils will stay in perspective all the while. Their perspective intersection \(\mathrm{A}\) must plainly change its position along with the pencil \(\mathfrak{B}_{1}\), however, and so the question is, \Sp{what is distinctive about its motion?}

This question is easy to answer by means of the parallel rays \(\mathrm{q}\), \(\mathrm{q}_{1}\). For since by hypothesis the pencil \(\mathfrak{B}_{1}\) moves without rotating, each of its rays moves parallel to \Sp{itself}; consequently, the corresponding rays \(\mathrm{q}\), \(\mathrm{q}_{1}\) always remain parallel, so they are always the parallel rays, and consequently \Sp{the perspective intersection \(\mathrm{A}\) must also move parallel to itself}; that is, it must always be parallel to the fixed ray \(\mathrm{q}\).

We thus have the following theorems:

\begin{Facing}
``\Sp{If one of two perspective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) remains fixed while the other rotates about their common intersection without sliding, so that the same two corresponding points always remain united, then the point of projection \(\mathfrak{B}\) moves along a definite circle whose center is one of the two intersections (\(\mathfrak{q}_{1},\mathfrak{r}\)) of the parallel rays, namely the one that lies on the fixed line.}''

\Across
``\Sp{If one of two perspective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) remains fixed while the other moves so that the same two corresponding rays always remain united, and thus without rotating, then the perspective intersection \(\mathrm{A}\) moves parallel to itself, and does so throughout the whole plane; that is, it comes in turn into the position of every line parallel to the initial line \(\mathrm{A}\).}''

\end{Facing}

We should also note the following:

I. If, while the line \(\mathrm{A}\) remains fixed, we place the line \(\mathrm{A}_{1}\) in different positions so that different corresponding points are united in turn at the intersection of the lines, we get different locus circles, but all these locus circles have the point \(\mathfrak{r}\) as their common center.

If the point of projection \(\mathfrak{B}\) is given in any particular position, the line \(\mathrm{A}_{1}\) can have only two different positions (\Go{en-I19-s6}{§ 6}, II), as in \Go{en-fig-I19.16}{Fig. 16}, for example, where \(\mathrm{A}_{1}'\) shows the second position. The corresponding \NFolio{S1}{277}pairs of points \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), \(\mathfrak{f}\) and \(\mathfrak{f}_{1}\), which are united at the intersection of the lines in the two cases, are such that \(\mathfrak{re} = \mathfrak{rf}\) and (on \(\mathrm{A}_{1}\)) \(\mathfrak{q}_{1}\mathfrak{e}_{1} = \mathfrak{q}_{1}\mathfrak{f}_{1}\), because \(\mathfrak{B}\) lies midway between \(\mathrm{A}_{1}\) and \(\mathrm{A}_{1}'\) (\Go{en-I19-s6}{§ 6}, II). Hence it follows further: ``\Sp{That any circle \(\mathfrak{lBk}\) drawn about the center \(\mathfrak{r}\) can be taken as a locus circle, and that for this circle two different corresponding pairs of points (\(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), or \(\mathfrak{f}\) and \(\mathfrak{f}_{1}\)) can be united at the intersection of the lines; and these points are always so placed that the intersections (\(\mathfrak{r}\), \(\mathfrak{q}_{1}\)) of the parallel rays lie midway between them.}''

\Figs{\OneFig{I19.16}{16}}
Two corresponding pairs of points remain to be mentioned that differ from all the others in a particular way. By (\Go{en-I19-s12}{§ 12}, I), the rectangle formed by the distances of any two corresponding points from the intersections of the parallel rays is constant. Now there are two such pairs of points for which this rectangle becomes a square. For imagine a square whose area equals the constant area of all the rectangles, and whose side is represented on the line \(\mathrm{A}\) by each of the two segments \(\mathfrak{rg}\), \(\mathfrak{rh}\). Then \(\mathfrak{q}_{1}\mathfrak{g}_{1}\), \(\mathfrak{q}_{1}\mathfrak{h}_{1}\) must also be sides of the same square, and so we must have
\[\mathfrak{rg} = \mathfrak{q}_{1}\mathfrak{g}_{1} = \mathfrak{rh} = \mathfrak{q}_{1}\mathfrak{h}_{1}.\]
If the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are placed so that one of these pairs of points \(\mathfrak{g}\) and \(\mathfrak{g}_{1}\), \(\mathfrak{h}\) and \(\mathfrak{h}_{1}\) is at their intersection---if, for example, the points \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\) (\Go{en-fig-I19.7}{Fig. 7}) stand for one of these pairs---then the parallelogram \(\mathfrak{Br}(\mathfrak{ee}_{1})\mathfrak{q}_{1}\) is a \Sp{rhombus}, and the ray \(\mathrm{e}\) bisects the angle between the lines. And conversely.

II. If, while the pencil \(\mathfrak{B}\) remains fixed, we place the pencil \(\mathfrak{B}_{1}\) in different positions so that different corresponding rays coincide in turn, the perspective intersection \(\mathrm{A}\) plainly changes direction, and it can take on every possible direction in the plane. For if the perspective intersection \(\mathrm{A}\) is taken in any particular position (as in \Go{en-fig-I19.10}{Fig. 10}, say), then by (\Go{en-I19-s6}{§ 6}, II) the pencil \(\mathfrak{B}_{1}\) can be placed in two different ways so as to be \Sp{in perspective} with that line and with the fixed pencil \(\mathfrak{B}\); in one case two corresponding rays \(\mathrm{e}\), \(\mathrm{e}_{1}\) coincide, as in the figure, and in the other two other corresponding rays, say \(\mathrm{f}\), \(\mathrm{f}_{1}\), coincide. If \(\mathfrak{B}_{1}'\) denotes the second position of the center \(\mathfrak{B}_{1}\), then \(\mathrm{A}\) is perpendicular to the segment \(\mathfrak{B}_{1}\mathfrak{B}_{1}'\) and bisects it (\Go{en-I19-s14}{§ 14}, II); hence \(\mathfrak{B}_{1}'\) also lies on the circle \(\mathfrak{tBB}_{1}\mathfrak{s}\) with center \(\mathfrak{m}\), and hence the angles between the rays \(\mathrm{e}\) and \(\mathrm{f}\) are bisected by the rays \(\mathrm{s}\) and \(\mathrm{t}\). Likewise, in the pencil \(\mathfrak{B}_{1}\) the angles between the rays \(\mathrm{e}_{1}\) and \(\mathrm{f}_{1}\) are bisected by the rays \(\mathrm{s}_{1}\) \NFolio{S1}{278}and \(\mathrm{t}_{1}\). Hence it follows: ``\Sp{That for every given direction of the perspective intersection (\(\mathrm{A}\)) there are two corresponding pairs of rays (\(\mathrm{e}\) and \(\mathrm{e}_{1}\), or \(\mathrm{f}\) and \(\mathrm{f}_{1}\)), either of which can be made to coincide; and these rays lie so that the angles between them are bisected by the sides (\(\mathrm{s}\), \(\mathrm{t}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\)) of the corresponding right angles.}''

As before (I), there are two corresponding pairs of rays to mention here that have a distinctive property. For since the product of the tangents of the angles that any two corresponding rays make with the differently named sides of the corresponding right angles has the same value for all pairs of rays (\Go{en-I19-s12}{§ 12}, I), if one tangent is the square root of this value, the other must equal it, and then the angles themselves will also be equal. Let, for example, (\(\mathrm{gt}\)) (\Go{en-fig-I19.17}{Fig. 17}) be such an angle. It will then equal the angle (\(\mathrm{g}_{1}\mathrm{s}_{1}\)), and if we take it on the other side of \(\mathrm{t}\), that is, if \((\mathrm{ht}) = (\mathrm{gt})\), then \((\mathrm{h}_{1}\mathrm{s}_{1}) = (\mathrm{ht})\) as well, so that
\[(\mathrm{gt}) = (\mathrm{g}_{1}\mathrm{s}_{1}) = (\mathrm{ht}) = (\mathrm{h}_{1}\mathrm{s}_{1}).\]
At the same time we also have
\[(\mathrm{gs}) = (\mathrm{g}_{1}\mathrm{t}_{1}) = (\mathrm{hs}) = (\mathrm{h}_{1}\mathrm{t}_{1}).\]
This property of the corresponding pairs of rays \(\mathrm{g}\) and \(\mathrm{g}_{1}\), \(\mathrm{h}\) and \(\mathrm{h}_{1}\) implies that if the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are placed so that the two rays of one of these two pairs coincide, the perspective intersection \(\mathrm{A}\) becomes parallel to the united rays (and thus to \(\mathfrak{BB}_{1}\)). And conversely.

\Figs{\OneFig{I19.17}{17}}
\SecKey{I19-s16}16. Before we investigate the properties that arise from the oblique position of projective lines and projective pencils, let us first consider special cases in which the mark of neither \Sp{perspective} nor \Sp{oblique} position stands out clearly, namely those in which two projective lines are laid on one another or the centers of two projective pencils are united. These cases are of great importance and in a later installment (the fourth) will serve as the basis for a series of the most interesting results. What precedes (\Go{en-I19-s15}{§ 15}) has shown the whole range of positions for two lines or two pencils in \Sp{perspective} position; only the limiting cases just mentioned were left out.

The first question is:

\begin{Facing}
``\Sp{If two projective \NFolio{S1}{279}lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are laid arbitrarily on one another, do any corresponding points coincide, and how many pairs coincide?}''

\Across
``\Sp{If two projective \NFolioR{S1}{279}pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are laid arbitrarily on one another, do any corresponding rays coincide, and how many pairs coincide?}''

\end{Facing}

We can say in advance that \Sp{three} pairs of corresponding elements cannot coincide either for the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) or for the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), because three such pairs determine all the rest (\Go{en-I19-s11}{§ 11}, \(\beta\)), and consequently the forms would have to be \Sp{equal} (\Go{en-I19-s13}{§ 13}, I, b), so that any two corresponding elements would then coincide. Thus in general no more than \Sp{two} pairs of corresponding elements can coincide. This assertion is confirmed as follows if we start from the perspective position of the forms and let them pass into the limiting cases to be examined here.

I. If the line \(\mathrm{A}_{1}\) (\Go{en-fig-I19.16}{Fig. 16}) is moved under the conditions stated above (\Go{en-I19-s15}{§ 15}) about the intersection (\(\mathfrak{ee}_{1}\)) until it falls on the fixed line \(\mathrm{A}\), which, as we see, can happen in two ways, either with \(\mathfrak{e}_{1}\mathfrak{k}_{1}\) falling on \(\mathfrak{ek}\) or with \(\mathfrak{e}_{1}\mathfrak{l}_{1}\) falling on \(\mathfrak{el}\), then besides the corresponding points \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) already united, in each case only a single pair of corresponding points will coincide. Namely, if \(\mathfrak{k}\) and \(\mathfrak{l}\) are the points where the locus circle of \(\mathfrak{B}\) cuts the line \(\mathrm{A}\), in the first case only the corresponding points \(\mathfrak{k}\), \(\mathfrak{k}_{1}\) will coincide, and in the other case only the corresponding points \(\mathfrak{l}\), \(\mathfrak{l}_{1}\), because plainly only one of the two rays \(\mathrm{k}\), \(\mathrm{l}\) can in each case form with the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) an isosceles triangle whose equal legs lie on those lines. So the point of projection \(\mathfrak{B}\) coincides in one case with \(\mathfrak{k}\) and \(\mathfrak{k}_{1}\), and in the other with \(\mathfrak{l}\) and \(\mathfrak{l}_{1}\). Hence it follows:

``\Sp{If two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lie on one another and two pairs of corresponding points (\(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), with either \(\mathfrak{k}\) and \(\mathfrak{k}_{1}\) or \(\mathfrak{l}\) and \(\mathfrak{l}_{1}\)) are united, then we should treat the lines as perspective and take one pair of points} (whichever we choose) \Sp{as the intersection of the lines and the other as the point of projection (\(\mathfrak{B}\)).}''

If, on the other hand, the pencil \(\mathfrak{B}_{1}\) is moved under the conditions stated above (\Go{en-I19-s15}{§ 15}) until its center is united with the center of the fixed pencil \(\mathfrak{B}\), then, besides the corresponding rays \(\mathrm{e}\), \(\mathrm{e}_{1}\) already united at the outset, only a single pair of corresponding rays will coincide. As is easy to see, it is just the parallel rays \(\mathrm{q}\), \(\mathrm{q}_{1}\), and at the same time the perspective intersection \(\mathrm{A}\) also comes to coincide with this pair of rays. Hence it follows:

\NFolio{S1}{280}``\Sp{If the centers of two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are united and two pairs of corresponding rays (\(\mathrm{e}\) and \(\mathrm{e}_{1}\), \(\mathrm{q}\) and \(\mathrm{q}_{1}\)) coincide, then we should treat the pencils as perspective and take one pair of rays} (it does not matter which) \Sp{as the perspective intersection (\(\mathrm{A}\)).}''

II. The following consideration, which brings all the circumstances clearly into view, may serve to solve the problem before us in its full scope.

For two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), the following relation holds for the order of their corresponding points:

If the lines are in perspective position (as in \Go{en-fig-I19.16}{Fig. 16}, say), and we imagine a projecting ray turning about the point of projection \(\mathfrak{B}\), beginning, for example, in the position of \(\mathrm{h}\) and moving it \Sp{counterclockwise} so that it takes in turn the positions of \(\mathrm{k}\), \(\mathrm{q}\), \(\mathrm{l}\), \(\mathrm{g}\), \(\mathrm{r}\), \(\mathrm{f}\), \(\mathrm{h}\), we see that of the corresponding points \(\mathfrak{h}\), \(\mathfrak{h}_{1}\), one moves on the line \(\mathrm{A}\) from \(\mathfrak{h}\) past \(\mathfrak{k}\) out to the infinitely distant point \(\mathfrak{q}\), then on the opposite side moves past \(\mathfrak{l}\), \(\mathfrak{g}\), \(\mathfrak{e}\) as far as \(\mathfrak{r}\), and from there passes through \(\mathfrak{f}\) to return at last to \(\mathfrak{h}\)---while the other moves on the line \(\mathrm{A}_{1}\) from \(\mathfrak{h}_{1}\) past \(\mathfrak{k}_{1}\) as far as \(\mathfrak{q}_{1}\), from there past \(\mathfrak{l}_{1}\), \(\mathfrak{g}_{1}\), \(\mathfrak{e}_{1}\) out to the infinitely distant point \(\mathfrak{r}_{1}\), and from there on the opposite side past \(\mathfrak{f}_{1}\) to return at last to \(\mathfrak{h}_{1}\). Each of the two points therefore keeps moving in one direction throughout; if the first were to reverse its direction, the other would do the same.

Now if the lines are laid arbitrarily on one another, only the following two essentially different cases can occur: as to the order of the corresponding points, or as to the directions in which, as we have just seen, the points move, the lines are either:

a) \Sp{in like position}, that is, their corresponding points follow one another in the same direction, so that when a point on the line \(\mathrm{A}\) moves from right to left, its corresponding point on the line \(\mathrm{A}_{1}\) also moves from right to left (as in \Go{en-fig-I19.19}{Fig. 19}, for example), or:

\Figs{\OneFig{I19.19}{19}}
b) \Sp{in unlike position}, that is, their corresponding points follow one another in opposite directions, so that when a point on \(\mathrm{A}\) moves from right to left, its corresponding point on \(\mathrm{A}_{1}\) moves from left to right (as in \Go{en-fig-I19.18}{Fig. 18}, for example).

\Figs{\OneFig{I19.18}{18}}
Since the points \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) (the intersections of the parallel rays (\Go{en-I19-s9}{§ 9}, I)), whose corresponding points \(\mathfrak{r}_{1}\), \(\mathfrak{q}\) are infinitely distant, each divide one of the lines into two infinite parts that correspond in pairs \NFolio{S1}{281}(namely, the parts \(\mathfrak{rhk}\ldots\mathfrak{q}\) and \(\mathfrak{q}_{1}\mathfrak{k}_{1}\mathfrak{h}_{1}\ldots\mathfrak{r}_{1}\) correspond to each other, and so do \(\mathfrak{rgl}\ldots\mathfrak{q}\) and \(\mathfrak{q}_{1}\mathfrak{l}_{1}\mathfrak{g}_{1}\ldots\mathfrak{r}_{1}\), and they contain corresponding points, so that to every point in one part there corresponds a point in the other), it is clear that in case (b) no corresponding points can meet along the segment \(\mathfrak{rq}_{1}\). For if we call the points united with \(\mathfrak{r}\), \(\mathfrak{q}_{1}\), say, \(\mathfrak{n}_{1}\), \(\mathfrak{m}\), the points corresponding to the points from \(\mathfrak{r}\) to \(\mathfrak{m}\) plainly lie beyond \(\mathfrak{m}_{1}\), and likewise the points corresponding to the points from \(\mathfrak{q}_{1}\) to \(\mathfrak{n}_{1}\) all lie beyond \(\mathfrak{n}\). Thus corresponding points can coincide only in the segments from \(\mathfrak{r}\) to \(\mathfrak{n}\) and from \(\mathfrak{q}_{1}\) to \(\mathfrak{m}_{1}\). It is easy to see that in each of these segments \Sp{one} and \Sp{only one} pair of corresponding points does in fact always meet. For while, for example, a point on \(\mathrm{A}\) moves from \(\mathfrak{r}\) past \(\mathfrak{h}\), \(\mathfrak{k}\ldots\) out to infinity, its corresponding point on \(\mathrm{A}_{1}\) comes in from there past \(\mathfrak{h}_{1}\), \(\mathfrak{k}_{1}\ldots\) to \(\mathfrak{q}_{1}\), so that the two points must meet somewhere, say at (\(\mathfrak{kk}_{1}\)). Or the same conclusion follows easily from the expression above (\Go{en-I19-s12}{§ 12}, I, \(\beta\)), according to which the rectangle formed by the distances of two corresponding points from the points \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) has a constant area. For if we find two points in the two segments, say \(\mathfrak{e}\), \(\mathfrak{k}\), so that the rectangles \(\mathfrak{re}\cdot \mathfrak{q}_{1}\mathfrak{e}\) and \(\mathfrak{rk}\cdot \mathfrak{q}_{1}\mathfrak{k}\) have that constant area, which is always possible, but in only one way, then \(\mathfrak{e}\) and \(\mathfrak{k}\) must be the only two points that unite with their corresponding points \(\mathfrak{e}_{1}\) and \(\mathfrak{k}_{1}\).

In the other case (a), we see that corresponding points cannot unite either in the part \(\mathfrak{rhk}\ldots\mathfrak{q}\) or in the part \(\mathfrak{q}_{1}\mathfrak{k}_{1}\mathfrak{h}_{1}\ldots\mathfrak{r}_{1}\), precisely because these two parts correspond and contain corresponding points. But \(\mathfrak{rm}\) and \(\mathfrak{q}_{1}\mathfrak{n}_{1}\) are segments of corresponding parts, so corresponding points may meet between \(\mathfrak{r}\) and \(\mathfrak{q}_{1}\). This possibility depends on whether the segment \(\mathfrak{rq}_{1}\) can be divided so that the rectangle formed by the segments has a given area. Namely, if \(\mathfrak{g}\) and \(\mathfrak{g}_{1}\), \(\mathfrak{h}\) and \(\mathfrak{h}_{1}\) have the property ascribed to them above (\Go{en-I19-s15}{§ 15}, I), according to which \(\mathfrak{rg} = \mathfrak{q}_{1}\mathfrak{g}_{1} = \mathfrak{rh} = \mathfrak{q}_{1}\mathfrak{h}_{1}\), then the area in question is \(= \mathfrak{rg}^{2} = \mathfrak{q}_{1}\mathfrak{g}_{1}^{2}\), etc. If, then, the segment \(\mathfrak{rq}_{1}\) is longer than \(\mathfrak{rg}+\mathfrak{q}_{1}\mathfrak{g}_{1}\), or \(\mathfrak{rh}+\mathfrak{q}_{1}\mathfrak{h}_{1}\), there are \Sp{always two} pairs of corresponding points that meet, as before. If the segment \(\mathfrak{rq}_{1}\) is exactly equal to \(\mathfrak{rg}+\mathfrak{q}_{1}\mathfrak{g}_{1}\), or equal to \(\mathfrak{rh}+\mathfrak{q}_{1}\mathfrak{h}_{1}\), \Sp{only one} pair of corresponding points meets, namely either the corresponding points \(\mathfrak{g}\) and \(\mathfrak{g}_{1}\) or \(\mathfrak{h}\) and \(\mathfrak{h}_{1}\); and if, finally, the segment \(\mathfrak{rq}_{1}\) is shorter than \(\mathfrak{rg}+\mathfrak{q}_{1}\mathfrak{g}_{1}\), or \(2\mathfrak{rg}\), as is the case, for example, in \Go{en-fig-I19.19}{Fig. 19}, corresponding points cannot meet at all. Thus if the line \(\mathrm{A}\) remains fixed, the line \(\mathrm{A}_{1}\) can be moved back and forth over a distance \(= 4\mathfrak{rg}\) without corresponding points meeting. The limits of this range of positions allow it to \NFolio{S1}{282}move left until \(\mathfrak{g}\) and \(\mathfrak{g}_{1}\) meet, and right until \(\mathfrak{h}\) and \(\mathfrak{h}_{1}\) meet. At each of these limits a single pair of corresponding points meets, namely the pair just named for that limit; but if we go beyond these limits, two pairs always meet.

On the other hand, a similar consideration for two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) gives exactly corresponding results. If the pencils are placed concentrically, the following two essentially different cases can occur as to the order of the corresponding rays. The pencils are either:

\(\alpha\)) \Sp{in like position}, that is, their corresponding rays follow one another in the \Sp{same order}, so that if we let a ray \(\mathrm{h}\) of the pencil \(\mathfrak{B}\) move \Sp{clockwise} (as seen from the center \(\mathfrak{B}\)), its corresponding ray \(\mathrm{h}_{1}\) in the pencil \(\mathfrak{B}_{1}\) also moves \Sp{clockwise} (\Go{en-I19-s13}{§ 13}, II) (as in \Go{en-fig-I19.20}{Fig. 20}, for example); or:

\Figs{\OneFig{I19.20}{20}}
\(\beta\)) \Sp{in unlike position}, that is, their corresponding rays follow one another in a different or \Sp{reversed order}, so that if rays in one pencil follow one another \Sp{clockwise}, their corresponding rays in the other follow one another \Sp{counterclockwise} (as in \Go{en-fig-I19.21}{Fig. 21}, for example)\Fn{If the pencils are in perspective position, they are \Sp{in like position} or \Sp{in unlike position} depending on whether their centers lie on the \Sp{same} (\Go{en-fig-I19.17}{Fig. 17}) or \Sp{opposite} (\Go{en-fig-I19.5}{Fig. 5}) sides of the perspective intersection \(\mathrm{A}\); and conversely.}.

\Figs{\OneFig{I19.21}{21}}
Using the corresponding right angles (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)) (\Go{en-I19-s9}{§ 9}, II) and the expressions above (\Go{en-I19-s12}{§ 12}, \(\gamma\), \(\delta\)), and taking into account the special property of the rays \(\mathrm{g}\), \(\mathrm{g}_{1}\), \(\mathrm{h}\), \(\mathrm{h}_{1}\) (\Go{en-I19-s15}{§ 15}, II), we can find, much as we did just now for the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), that in the present cases too, in case (\(\alpha\)) either 1) \Sp{two}, or 2) \Sp{one}, or 3) \Sp{none at all} of the corresponding pairs of rays coincide, whereas in case (\(\beta\)) \Sp{two} pairs of corresponding rays always coincide. Or we can derive these results from the earlier ones as follows. If we cut the concentric pencils (\Go{en-fig-I19.20}{Fig. 20} or \Go{en-fig-I19.21}{Fig. 21}) with any line, we can take it as two united lines (\(\mathrm{AA}_{1}\)), each cutting one of the two pencils. By the theorem (\Go{en-I19-s11}{§ 11}, III) these lines are thus projective for the pairs of points at which they are cut by corresponding rays, and the positions of the lines and pencils always \Sp{agree}; that is, the lines (\(\mathrm{AA}_{1}\)) are \Sp{in like position} in \Go{en-fig-I19.20}{Fig. 20} and \Sp{in unlike position} in \Go{en-fig-I19.21}{Fig. 21}. Since whenever corresponding points on the lines meet, the rays to which they belong in the \NFolio{S1}{283}pencils must coincide, and conversely, the stated results follow, as we said.

Taking this consideration as a whole, we have the following theorems:

\begin{Facing}
``\Sp{If two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are laid on one another in any position, in general two pairs of corresponding points are united, as follows: a) If the lines are in like position, there is a definite range of positions within which no corresponding points meet. At each of the two boundaries of this range only one pair (\(\mathfrak{g}\) and \(\mathfrak{g}_{1}\) or \(\mathfrak{h}\) and \(\mathfrak{h}_{1}\)) is united, and beyond these boundaries two pairs of corresponding points are always united; and b) if the lines are in unlike position, two pairs of corresponding points always meet.}''

\Across
``\Sp{If two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are placed concentrically in any position, in general two pairs of corresponding rays coincide, as follows: a) If the pencils are in like position, there is a definite range of positions within which no corresponding rays meet. At each of the two boundaries of this range only one pair (\(\mathrm{g}\) and \(\mathrm{g}_{1}\), or \(\mathrm{h}\) and \(\mathrm{h}_{1}\)) is united, and beyond these boundaries two pairs of corresponding rays are always united; and b) if the pencils are in unlike position, two pairs of corresponding rays always coincide.}''

\end{Facing}

III. For projectively similar or equal lines, and for projectively equal pencils, the preceding theorems (II) are subject to the following particular restrictions:

``\Sp{If two projectively similar lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are laid on one another in any position, in like or unlike position, then two pairs of corresponding points are always united, one pair of course consisting of the infinitely distant points} (\Go{en-I19-s13}{§ 13}, I, a).''

\begin{Facing}
``\Sp{If two projectively equal lines are placed one on the other in like position, then either only one pair of corresponding points coincides, namely the infinitely distant points, or every pair of corresponding points coincides.}''

\Across
``\Sp{If two projectively equal pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are made concentric in like position, then either no corresponding rays coincide or every pair of corresponding rays coincides.}''

\end{Facing}

\begin{Facing}
\NFolio{S1}{284}``\Sp{If two projectively equal lines are placed one on the other in unlike position, then two pairs of corresponding points always coincide, one pair of course being the infinitely distant points} (\Go{en-I19-s13}{§ 13}, I, b).''

\Across
\NFolioR{S1}{284}``\Sp{If two projectively equal pencils of rays are placed one on the other in unlike position, then two pairs of corresponding rays always coincide, namely the sides of two corresponding right angles} (\Go{en-I19-s13}{§ 13}, II).''

\end{Facing}

IV. From the theorems above (II) we can easily deduce the following theorem:

``\Sp{If two projective forms \(\mathrm{A}\), \(\mathfrak{B}\), that is, a line and a plane pencil of rays, are in oblique position} (\Go{en-fig-I19.2}{Fig. 2}), \Sp{then in general two pairs of corresponding elements meet, that is, two rays of the pencil pass through their corresponding points on the line; this always happens if the forms are in unlike position, whereas if they are in like position, the corresponding elements meet in either 1) two pairs, or 2) only one pair, or 3) no pairs at all.}''

\SecKey{I19-s17}17. The following problems arise from the results just found (\Go{en-I19-s16}{§ 16}). A good solution is all the more desirable because several other problems can later be reduced to these.

\begin{Facing}
``\Sp{Given two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) placed one on the other, to find the coincident corresponding points.}''

\Across
``\Sp{Given two concentric projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), to find the coincident corresponding rays.}''

\end{Facing}

\Sp{Solution.} I. The properties developed so far give us the following means of solving the problems:

a) For the projective relation of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) to be determined, at least three pairs of corresponding points must be given (\Go{en-I19-s10}{§ 10}, \(\beta\)). Let, say, \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) (\Go{en-fig-I19.22}{Fig. 22}) be given. First find the intersections \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) of the parallel rays by placing the lines in perspective, that is, by placing them so that they intersect and one of the three pairs of corresponding points, say \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), coincides at their intersection. To do this, draw through \(\mathfrak{c}\) any third line \(\mathrm{A}^{1}\), and on it, besides the point coinciding with \(\mathfrak{c}\), namely \(\mathfrak{c}^{1}\), take points \(\mathfrak{a}^{1}\), \(\mathfrak{b}^{1}\) such that \(\mathfrak{a}^{1}\mathfrak{c}^{1} = \mathfrak{a}_{1}\mathfrak{c}_{1}\), \(\mathfrak{b}^{1}\mathfrak{c}^{1} = \mathfrak{b}_{1}\mathfrak{c}_{1}\), \(\mathfrak{a}^{1}\mathfrak{b}^{1} = \mathfrak{a}_{1}\mathfrak{b}_{1}\); then draw the rays \(\mathfrak{aa}^{1}\), \(\mathfrak{bb}^{1}\), which meet at \(\mathfrak{B}\), and finally draw through this point \(\mathfrak{B}\) the parallel rays \NFolio{S1}{285}\(\mathrm{r}\), \(\mathrm{q}\). Then \(\mathfrak{r}\) is one of the points sought, and if we take \(\mathfrak{q}_{1}\mathfrak{a}_{1} = \mathfrak{q}^{1}\mathfrak{a}^{1}\) with the two segments in like position, then \(\mathfrak{q}_{1}\) is the other. Once the points \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) have been found, all that remains is to find on the coincident lines (\(\mathrm{AA}_{1}\)) two points \(\mathfrak{e}\), \(\mathfrak{k}\) for which the rectangles \(\mathfrak{er}\cdot \mathfrak{eq}_{1}\) and \(\mathfrak{kr}\cdot \mathfrak{kq}_{1}\) have a given area, namely the same area as the given rectangle \(\mathfrak{ar}\cdot \mathfrak{a}_{1}\mathfrak{q}_{1}\). This is a familiar elementary problem, and the points \(\mathfrak{e}\), \(\mathfrak{k}\) found in this way are those that coincide with their corresponding points \(\mathfrak{e}_{1}\), \(\mathfrak{k}_{1}\). In placing the points \(\mathfrak{e}\), \(\mathfrak{k}\), however, we must also take careful account of the circumstances set out above (\Go{en-I19-s16}{§ 16}, II).

\Figs{\OneFig{I19.22}{22}}
b) We can proceed in much the same way with the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\). Specifically, with the help of a pencil \(\mathfrak{B}^{1}\) equal to \(\mathfrak{B}_{1}\) and in perspective with \(\mathfrak{B}\), we first find the corresponding right angles (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)), etc. Or we can reduce this problem to the first (a) by cutting the coincident pencils (\(\mathfrak{BB}_{1}\)) with any line and treating it as two coincident lines (\(\mathrm{AA}_{1}\)), just as was done above (\Go{en-I19-s16}{§ 16}, II).

II. Another, much simpler solution, whose correctness, however, will not be proved until later (\Go{en-I19-s46}{§ 46}, III), is as follows:

a) Draw any circle \(\alpha\varkappa\mathfrak{B}\) (\Go{en-fig-I19.23}{Fig. 23}), and from any point \(\mathfrak{B}\) on it draw through the three pairs of points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) given on the coincident lines (\(\mathrm{AA}_{1}\)) the lines \(\mathfrak{Ba}\), \(\mathfrak{Bb}\), \(\ldots\), which meet the circle a second time at the points \(\alpha\), \(\beta\), \(\gamma\) and \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\). Take one pair of like-named points, say \(\alpha\), \(\alpha_{1}\), and join them crosswise to the other two pairs as follows: draw the lines \(\alpha\beta_{1}\), \(\alpha_{1}\beta\), which meet at \(\beta_{2}\), and the lines \(\alpha\gamma_{1}\), \(\alpha_{1}\gamma\), which meet at \(\gamma_{2}\); then draw the line \(\beta_{2}\gamma_{2}\), which meets the circle at the points \(\varepsilon\), \(\varkappa\). Finally draw from \(\mathfrak{B}\) through these points the lines \(\mathfrak{B}\varepsilon\), \(\mathfrak{B}\varkappa\), and these will meet the line (\(\mathrm{AA}_{1}\)) at the sought pairs of coincident corresponding points \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), \(\mathfrak{k}\) and \(\mathfrak{k}_{1}\). If the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in like position, then the line \(\beta_{2}\gamma_{2}\) will either 1) \Sp{cut} the circle, 2) \Sp{touch} it, or 3) \Sp{miss it altogether}, according as 1) \Sp{two} pairs, 2) \Sp{one} pair, or 3) \Sp{no} pair of corresponding points coincide (\Go{en-I19-s16}{§ 16}).

\Figs{\OneFig{I19.23}{23}}
Thus, as soon as any circle (or, more generally, any conic section) in the same plane as the lines (\(\mathrm{AA}_{1}\)) placed one on the other is given, the problem can be solved with the \Sp{ruler alone}. This solution is given here not only because it is remarkable in itself, but also because it will be used later in many other problems, and in such a way that it leads \NFolio{S1}{286}to solutions that deserve great preference over those known up to now.

b) The other problem can also be solved in just the corresponding way, that is, instead of taking a point \(\mathfrak{B}\) on the circle, we take any tangent to it, etc. The details of this solution are passed over here. It is simpler, in any case, to reduce the problem to the first, just as before (I), and solve it by the procedure given above (a). Or if the auxiliary circle is not given in a fixed position, but we are free to draw it as we please, we can draw it through the common center of the pencils. If, for example, both centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) were united at the point \(\mathfrak{B}\) mentioned above, then, as is easy to see, we could use the corresponding rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) to find the coincident corresponding rays \(\mathrm{e}\) and \(\mathrm{e}_{1}\), \(\mathrm{k}\) and \(\mathrm{k}_{1}\) by the preceding procedure (a).

\SecKey{I19-s18}18. The most important properties of two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and of two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in oblique position, namely the law governing the projecting rays for the lines and the intersections of corresponding rays for the pencils, cannot yet be investigated here in their full scope; they are therefore left in part to the third chapter.

For now we will state only the following theorems and problems, which can easily be reduced to theorems and problems already given:

\begin{Facing}
``\Sp{If two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in oblique position, then through any point \(\mathfrak{B}\) there pass in general two, and at most two, projecting rays; so at most two projecting rays can be parallel to one another.}''

\Across
``\Sp{If two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are in oblique position, then on any line \(\mathrm{A}\) there lie in general two, and at most two, intersections of corresponding rays; so at most two pairs of corresponding rays can be parallel.}''

\end{Facing}

\begin{Facing}
For if we imagine two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) centered at the point \(\mathfrak{B}\) just mentioned and in perspective with the given lines, they must be projective with one another (\Go{en-I19-s11}{§ 11}), and their two pairs of coincident corresponding rays (\Go{en-I19-s16}{§ 16}, II) must obviously be the \NFolio{S1}{287}two projecting rays of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) just mentioned.

\Across
For if we imagine two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) placed one on the other on the line \(\mathrm{A}\) just mentioned and in perspective with the given pencils, they must be projective with one another (\Go{en-I19-s11}{§ 11}), and their two pairs of coincident corresponding points \NFolioR{S1}{287}(\Go{en-I19-s16}{§ 16}, II) must obviously be intersections of corresponding rays of the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).

\end{Facing}

If we now pose the problems:

\begin{Facing}
``\Sp{Given two obliquely placed projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), to find the (two) projecting rays that pass through any given point \(\mathfrak{B}\);}''

\Across
``\Sp{Given two obliquely placed projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), to find the intersections of corresponding rays that lie on a given line \(\mathrm{A}\);}''

\end{Facing}

\noindent then the preceding theorem makes it clear how to solve them easily by the method already given (\Go{en-I19-s17}{§ 17}).

When the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are given, what range of positions is open to the point \(\mathfrak{B}\) if \Sp{two}, \Sp{one}, or \Sp{no} projecting rays are to pass through it? And when the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are given, what range of positions is open to the line \(\mathrm{A}\) if \Sp{two}, \Sp{one}, or \Sp{no} intersections of corresponding rays are to lie on it? As already mentioned, this will emerge clearly from further developments in the third chapter.

A consideration to follow shortly will show how, when the two pairs of forms \(\mathrm{A}\) and \(\mathrm{A}_{1}\), \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) are in oblique position, we can \Sp{project obliquely} by a very simple procedure, namely with the ruler alone; that is, how we can find any corresponding elements.

\Head{\HeadMark{I19-h1497}{Theorems and Porisms Arising from the Combination of Forms}Theorems and Porisms Arising from the Combination of Forms.}
\SecKey{I19-s19}19. Now that the properties and fundamental theorems on projective lines and pencils of rays have been found, many readers might like to see from a few examples how far these theorems reach: how they form the very foundation of many other theorems that follow directly from them, how they make some apparently difficult problems easy to solve, and finally how, in particular, they bring out the true meaning of various porisms.

To make this easier, we will lay down the following definitions:

Ever since \Name{Carnot} first drew attention to the completeness of figures, or to all that they comprise, the expression ``\Sp{complete quadrangle}'' (\emph{quadrilatère complet}\Qm{26}\Qt{26}{``complete quadrilateral''}) has often been used. But in using it no distinction at all has been made between two essentially different figures, a distinction that simply must not and cannot be overlooked on \NFolio{S1}{288}closer and more complete consideration. We must distinguish precisely between a) ``\Sp{complete quadrilateral}'' and b) ``\Sp{complete quadrangle}''; they differ as follows:

\begin{Facing}
Any four lines \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\) (\Go{en-fig-I19.24}{Fig. 24}) taken together are called a ``\Sp{complete quadrilateral}''; the six intersections \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{f}\) of the sides are called its \Sp{vertices}; it thus has three pairs of opposite vertices, namely \(\mathfrak{a}\) and \(\mathfrak{f}\), \(\mathfrak{b}\) and \(\mathfrak{e}\), \(\mathfrak{c}\) and \(\mathfrak{d}\), and so it has three diagonals \(\mathfrak{af}\), \(\mathfrak{be}\), \(\mathfrak{cd}\); and finally it comprises three \Sp{simple four-sides}, namely \(\mathfrak{abfea}\), \(\mathfrak{acfda}\), \(\mathfrak{bcedb}\).

\Across
Any four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) (\Go{en-fig-I19.25}{Fig. 25}) taken together are called a ``\Sp{complete quadrangle}''; the six lines determined by the points are called its sides; it thus has three pairs of opposite sides, namely \(\mathfrak{ab}\) and \(\mathfrak{cd}\), \(\mathfrak{ac}\) and \(\mathfrak{bd}\), \(\mathfrak{ad}\) and \(\mathfrak{bc}\), and so it has three intersections \(\mathfrak{e}\), \(\mathfrak{f}\), \(\mathfrak{g}\) of opposite sides; and finally it comprises three \Sp{simple quadrilaterals}, namely \(\mathfrak{abcda}\), \(\mathfrak{acdba}\), \(\mathfrak{acbda}\).

\end{Facing}

\Figs{\OneFig{I19.24}{24}\FigGap \OneFig{I19.25}{25}}
A \Sp{simple quadrilateral} is at the same time a \Sp{simple four-side}, so either of these two names can be given to the same figure. The same applies to the simple pentagon and five-side, etc. A \Sp{complete pentagon}, however, like a \Sp{complete five-side}, consists of 12 simple \Sp{pentagons} or \Sp{five-sides}; and the complete \Sp{hexagon} and the complete \Sp{six-side} both consist of 60 simple \Sp{hexagons} or \Sp{six-sides}, as I have already pointed out on another occasion (\emph{Annales de mathem.} by Mr. \Name{J. D. Gergonne}, vol. XVIII)\Fn{Page 224 of this edition.}. In fact, if we extend the definitions above, their general form, which \Name{Carnot} has already given in part, is as follows:

\begin{Facing}
``A \Sp{complete \(\mathrm{n}\)-side} is any \(\mathrm{n}\) lines in a plane taken together; the \(\frac{\mathrm{n}(\mathrm{n}-1)}{2}\) intersections of the sides (lines) are called its \Sp{vertices}; it consists of
\ColDisp{\frac{1\cdot 2\cdot 3\cdot 4\ldots(\mathrm{n}-1)}{2}}{}
simple \(\mathrm{n}\)-\Sp{sides} or \(\mathrm{n}\)-\Sp{gons}.''

\Across
``A \Sp{complete \(\mathrm{n}\)-gon} is any \(\mathrm{n}\) points in a plane taken together; the \(\frac{\mathrm{n}(\mathrm{n}-1)}{2}\) lines determined by the vertices (points) are called its \Sp{sides}; it consists of
\ColDisp{\frac{1\cdot 2\cdot 3\cdot 4\ldots(\mathrm{n}-1)}{2}}{}
simple \(\mathrm{n}\)-\Sp{gons} or \(\mathrm{n}\)-\Sp{sides}.''

\end{Facing}

For a simple \(\mathrm{n}\)-gon is formed by joining \(\mathrm{n}\) points taken in any order in a single pass of \(\mathrm{n}\) steps, \NFolio{S1}{289}but so that we stop at each point once and in the end return to the starting point. From this it is easy to see that the numbers given in the preceding definitions are right (see \Go{en-I19-s25}{§ 25}, note).

\SecKey{I19-s20}20. Let \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) (\Go{en-fig-I19.26}{Fig. 26}) be any complete quadrilateral whose three diagonals \(\mathfrak{AB}\), \(\mathfrak{ab}_{1}\), \(\mathfrak{a}_{1}\mathfrak{b}\) (\Go{en-I19-s19}{§ 19}) meet pairwise at \(\mathfrak{C}\), \(\mathfrak{D}\), \(\mathfrak{E}\). For the three rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) take the fourth harmonic ray associated with \(\mathrm{c}\), namely \(\mathrm{d}\), and likewise for the three rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) take the fourth harmonic ray associated with \(\mathrm{c}_{1}\), namely \(\mathrm{d}_{1}\). Then, by earlier theorems, both rays \(\mathrm{d}\) and \(\mathrm{d}_{1}\) must cut the line \(\mathfrak{ab}_{1}\mathfrak{C}\) at the point \(\mathfrak{D}\) that is the fourth harmonic point of the three intersections \(\mathfrak{a}\), \(\mathfrak{b}_{1}\), \(\mathfrak{C}\), and is associated with \(\mathfrak{C}\); and likewise both rays \(\mathrm{d}\), \(\mathrm{d}_{1}\) must pass through the point \(\mathfrak{D}\) on the line \(\mathfrak{a}_{1}\mathfrak{bE}\) that is the fourth harmonic point of the three points \(\mathfrak{a}_{1}\), \(\mathfrak{b}\), \(\mathfrak{E}\), and is associated with \(\mathfrak{E}\). But as the two rays \(\mathrm{d}\), \(\mathrm{d}_{1}\) can have only a single point \(\mathfrak{D}\) in common, it must also be the intersection of the two lines \(\mathfrak{ab}_{1}\mathfrak{C}\), \(\mathfrak{a}_{1}\mathfrak{bE}\); consequently the diagonals cut one another in such a way that the two intersections \(\mathfrak{D}\), \(\mathfrak{C}\) and \(\mathfrak{D}\), \(\mathfrak{E}\) on the diagonals \(\mathfrak{ab}_{1}\) and \(\mathfrak{a}_{1}\mathfrak{b}\) form harmonic pairs associated with the corresponding vertices \(\mathfrak{a}\), \(\mathfrak{b}_{1}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\). In the same way it follows that \(\mathfrak{C}\), \(\mathfrak{E}\) are also harmonic points associated with the vertices \(\mathfrak{A}\), \(\mathfrak{B}\); or we can see this too because the harmonic rays \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) make the points \(\mathfrak{a}_{1}\), \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{B}\) harmonic, these in turn make the rays \(\mathfrak{Da}_{1}\), \(\mathfrak{Dd}_{1}\), \(\mathfrak{Db}_{1}\), \(\mathfrak{DB}\) harmonic, and these finally make the points \(\mathfrak{E}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{A}\) harmonic.

\Figs{\OneFig{I19.26}{26}}
Since the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) form an arbitrary complete quadrangle whose pairs of opposite sides meet at \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{D}\), with these intersections joined by the rays \(\mathrm{c}\) (or \(\mathrm{c}_{1}\)), \(\mathrm{d}\), \(\mathrm{d}_{1}\), the preceding consideration also shows that in such a quadrangle the rays joining the intersections of opposite sides are harmonic rays associated with those sides: namely, the rays \(\mathrm{d}\), \(\mathrm{c}\) are associated with the sides \(\mathrm{a}\), \(\mathrm{b}\) (or \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\)), the rays \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\) with the sides \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), and the rays \(\mathrm{d}\), \(\mathrm{d}_{1}\) with the sides \(\mathfrak{ab}_{1}\), \(\mathfrak{a}_{1}\mathfrak{b}\).

This consideration gives the following series of theorems and problems:

\begin{Facing}
I. ``\Sp{In a complete quadrilateral the points where the three diagonals intersect are harmonic points associated with the corresponding vertices.}''

\Across
I. ``\Sp{In a complete quadrangle the rays joining the intersections of the pairs of opposite sides are harmonic rays associated with those pairs of sides.}''

\end{Facing}

\NFolio{S1}{290}The theorem on the left became more widely known chiefly through \Name{Carnot}, though it is already found in \emph{Pappus Collect. Mathem. lib.} VII.

\begin{Facing}
II. ``\Sp{Given three points, to find the fourth harmonic point, but using the ruler alone.}''

If, say, \(\mathfrak{a}\), \(\mathfrak{b}_{1}\), \(\mathfrak{C}\) are given and we wish to find the fourth harmonic point associated with \(\mathfrak{C}\), namely \(\mathfrak{D}\), draw any line \(\mathfrak{AB}\) through \(\mathfrak{C}\), take two arbitrary points \(\mathfrak{A}\), \(\mathfrak{B}\) on it, and join them to the two remaining given points by the lines \(\mathfrak{Aa}\), \(\mathfrak{Ab}_{1}\), \(\mathfrak{Ba}\), \(\mathfrak{Bb}_{1}\), which meet at \(\mathfrak{a}_{1}\), \(\mathfrak{b}\); then the line \(\mathfrak{a}_{1}\mathfrak{b}\) will pass through the point \(\mathfrak{D}\) sought.

\Across
II. ``\Sp{Given three rays, to find the fourth harmonic ray, but using the ruler alone.}''

If, say, \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) are given and we wish to find the fourth harmonic ray associated with \(\mathrm{c}\), namely \(\mathrm{d}\), take any point \(\mathfrak{B}\) on \(\mathrm{c}\), draw any two lines \(\mathfrak{Ba}\), \(\mathfrak{Ba}_{1}\) through it, meeting the rays \(\mathrm{a}\), \(\mathrm{b}\) at the points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), and join these points by the lines \(\mathfrak{ab}_{1}\), \(\mathfrak{ba}_{1}\), which meet at the point \(\mathfrak{D}\); then the line \(\mathfrak{AD}\) will be the ray required.

\end{Facing}

The problem on the left was first solved in this very way by \emph{de La Hire} (\emph{Sectiones conicae} 1685).

\begin{Facing}
III. ``\Sp{When three lines and a point are given, draw, using the ruler alone, a line through the point so that the point and the three intersections the line makes with the three given lines are four harmonic points.}''

If, say, \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{b}\) and \(\mathfrak{D}\) are given, draw, for example, the line \(\mathfrak{DB}\) or \(\mathrm{d}_{1}\), and for the three rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{d}_{1}\) find the fourth harmonic ray associated with \(\mathrm{d}_{1}\), namely \(\mathrm{c}_{1}\) (II), which meets the third line \(\mathrm{b}\) at \(\mathfrak{A}\); then the line \(\mathfrak{AD}\) will solve the problem, that is, the four points \(\mathfrak{d}\), \(\mathfrak{D}\), \(\mathfrak{d}_{1}\), \(\mathfrak{A}\) are harmonic. Two other lines that also solve the problem can be found in much the same way.

\Across
III. ``\Sp{When three points and a line are given, find, using the ruler alone, a point on the line so that the line and the three lines the point determines with the three given points are four harmonic rays.}''

If, say, \(\mathfrak{a}\), \(\mathfrak{D}\), \(\mathfrak{B}\) and \(\mathrm{b}\) are given, draw, for example, the line \(\mathfrak{aB}\), and for the three points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{B}\) find the fourth harmonic point associated with \(\mathfrak{B}\), namely \(\mathfrak{d}\) (II), and draw the line \(\mathfrak{dD}\); then this line will meet the given line \(\mathrm{b}\) at a point \(\mathfrak{A}\) that solves the problem, so that \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\) are harmonic. Two other points that also solve the problem can be found in much the same way.

\end{Facing}

\NFolio{S1}{291}If \(\mathfrak{A}\) is taken as the point of projection of the lines \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), so that \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) and \(\mathfrak{a}_{1}\), \(\mathfrak{d}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) are corresponding points, and if \(\mathfrak{CD}\) is taken as the perspective intersection of the pencils \(\mathfrak{A}\), \(\mathfrak{B}\), so that \(\mathrm{a}\), \(\mathrm{d}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) and \(\mathrm{a}_{1}\), \(\mathrm{d}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) are corresponding rays, then we have further:

\begin{Facing}
IV. ``\Sp{If, for two lines in perspective \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), we join any two pairs of corresponding points crosswise (\(\mathfrak{a}\), \(\mathfrak{a}_{1}\) with \(\mathfrak{b}\), \(\mathfrak{b}_{1}\) or with \(\mathfrak{d}\), \(\mathfrak{d}_{1}\), etc.) by lines (\(\mathfrak{ab}_{1}\) and \(\mathfrak{ba}_{1}\), \(\mathfrak{ad}_{1}\) and \(\mathfrak{da}_{1}\), \(\ldots\)), then the intersections \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), \(\ldots\) of all these pairs of lines lie on a fixed line \(\mathrm{d}_{1}\), namely the fourth harmonic ray of the lines in perspective \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) and the projecting ray through their intersection \(\mathfrak{B}\), that is, \(\mathrm{c}\) or \(\mathrm{c}_{1}\); it is associated with \(\mathrm{c}_{1}\).}''

\Across
IV. ``\Sp{If, for two pencils in perspective \(\mathfrak{A}\), \(\mathfrak{B}\), we intersect any two pairs of corresponding rays crosswise (\(\mathrm{a}\), \(\mathrm{a}_{1}\) with \(\mathrm{b}\), \(\mathrm{b}_{1}\) or with \(\mathrm{d}\), \(\mathrm{d}_{1}\), etc.) and join the intersections (\(\mathfrak{a}_{1}\) and \(\mathfrak{b}\), \(\mathfrak{e}\) and \(\mathfrak{d}\), \(\ldots\)) by lines (\(\mathfrak{a}_{1}\mathfrak{b}\), \(\mathfrak{ed}\), \(\ldots\)), then all these lines pass through a fixed point \(\mathfrak{E}\), namely the fourth harmonic point of the centers \(\mathfrak{A}\), \(\mathfrak{B}\) of the pencils and the point \(\mathfrak{C}\) where their common ray (\(\mathrm{cc}_{1}\)) is met by the perspective intersection \(\mathfrak{DC}\); it is associated with \(\mathfrak{C}\).}''

\end{Facing}

The theorem on the left is generally known (stated in other words). It is easy to see how, by means of these theorems, the following problems:

\begin{Facing}
V. ``\Sp{Through a given point \(\mathfrak{D}\) to draw a line \(\mathfrak{DD}_{1}\) passing through the intersection \(\mathfrak{B}\) of two given lines \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\), if that intersection is inaccessible.}''

\Across
V. ``\Sp{On a given line \(\mathfrak{DE}\) to find the point \(\mathfrak{E}\) lying on a line with two given points \(\mathfrak{A}\), \(\mathfrak{B}\), if that line cannot be drawn.}''

\end{Facing}

\noindent ---one of which, the one on the left, is also generally known---can be solved using the ruler alone.

Farther on we will see that the theorems (IV) are only special cases of more general theorems, namely those that hold when the projective forms \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) and \(\mathfrak{A}\), \(\mathfrak{B}\) are in oblique position.

\NFolio{S1}{292}Many more consequences might be drawn here, concerning in particular the triangle, the theory of transversals, etc., but I cannot dwell on them.

\SecKey{I19-s21}21. If three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) (\Go{en-fig-I19.27}{Fig. 27}) are projective with one another, namely with respect to the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\); \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\); \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\ldots\), and are so placed that they intersect at a point at which three corresponding points \(\mathfrak{e}\), \(\mathfrak{e}_{1}\), \(\mathfrak{e}_{2}\) coincide, so that any two lines are in perspective, then the three points of projection \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) must necessarily lie on a line. For if \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are the points of projection of the lines \(\mathrm{A}\) and \(\mathrm{A}_{1}\), \(\mathrm{A}\) and \(\mathrm{A}_{2}\), then the line \(\mathfrak{BB}_{1}\) is a projecting ray both for \(\mathrm{A}\) and \(\mathrm{A}_{1}\) and for \(\mathrm{A}\) and \(\mathrm{A}_{2}\), so that the point \(\mathfrak{d}\) where it meets \(\mathrm{A}\) corresponds to the points \(\mathfrak{d}_{1}\), \(\mathfrak{d}_{2}\) where it cuts \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\); consequently it is also a projecting ray for \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\) and passes through their point of projection \(\mathfrak{B}_{2}\).

\Figs{\OneFig{I19.27}{27}}
If, conversely, three pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) are assumed to be projective with one another and so placed that three corresponding rays \(\mathrm{d}\), \(\mathrm{d}_{1}\), \(\mathrm{d}_{2}\) coincide, so that any two pencils are in perspective, then it follows in much the same way as before that the three perspective intersections \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) meet at one point (\(\mathfrak{ee}_{1}\mathfrak{e}_{2}\)). Thus we have the following theorems:

\begin{Facing}
I. ``\Sp{If three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are projective with one another and are so placed that they meet at a point at which three corresponding points coincide, so that any two lines are in perspective, then the three points of projection \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) lie on a line.}''

\Across
I. ``\Sp{If three pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) are projective with one another and are so placed that three corresponding rays coincide, so that their centers lie on a line and any two pencils are in perspective, then the three perspective intersections \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) meet at a point.}''

\end{Facing}

From these theorems the following familiar theorems follow at once:

\begin{Facing}
II. ``\Sp{If the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) joining the vertices of any two triangles \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{bb}_{1}\mathfrak{b}_{2}\) taken in pairs in a definite order meet at a point, then the three points} \NFolio{S1}{293}\Sp{\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) where the opposite sides intersect when taken in pairs in the same order lie on a line.}'' For we can stipulate that the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\) are to be projective with respect to the like-named points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{e}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{e}_{1}\) and \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{e}_{2}\) (\Go{en-I19-s10}{§ 10}, \(\gamma\)).

\Across
II. ``\Sp{If the three points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) where the sides of any two triangles \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{bb}_{1}\mathfrak{b}_{2}\) intersect when taken in pairs in a definite order lie on a line, then the three lines \(\mathrm{A}\),} \NFolioR{S1}{293}\Sp{\(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) joining the opposite vertices taken in pairs in the same order always meet at a point.}'' For we can stipulate that the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) and \(\mathfrak{B}_{2}\) are to be projective with respect to the like-named rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{d}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{d}_{1}\) and \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{d}_{2}\) (\Go{en-I19-s10}{§ 10}, \(\gamma\)).

\end{Facing}

It follows further:

\begin{Facing}
III. ``\Sp{If the vertices of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) move along three fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) that pass through a point \(\mathfrak{e}\), and two of its sides, say \(\mathfrak{aa}_{1}\), \(\mathfrak{aa}_{2}\), turn about fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), then its third side \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) also passes continually through a third fixed point \(\mathfrak{B}_{2}\), which lies on a line with the other two.}''

\Across
III. ``\Sp{If the sides of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) turn about three fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) that lie on a line \(\mathrm{d}\), and two of its vertices, say \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), move along fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), then its third vertex \(\mathfrak{a}_{2}\) also moves along a third fixed line \(\mathrm{A}_{2}\), which meets the other two at a point.}''

\end{Facing}

In the theorems above (I) the special case is possible in which, on the one hand (left), the three points of projection \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) coincide, and on the other the three perspective intersections \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) coincide; this leads to the following problems:

\begin{Facing}
IV. ``\Sp{To bring three given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), projective with one another, into perspective position so that they meet at a point \(\mathfrak{e}\) and have a common point of projection \(\mathfrak{B}\).}''

\Across
IV. ``\Sp{To bring three given pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), projective with one another, into perspective position so that their centers lie on a line and they have a common perspective intersection \(\mathrm{A}\).}''

\end{Facing}

For now the \Sp{solutions} of these problems are left to lovers of the subject as an exercise: they can easily be based on earlier theorems (\Go{en-I19-s15}{§ 15}); they will be given later. I will only say here that the first problem (left) admits in general infinitely many solutions, in which different sets of three corresponding points on the lines can be made to coincide at their common intersection. \NFolio{S1}{294}Are there also corresponding points for which there is no solution when they are made to coincide? And what range of positions do they have? --- What happens in particular when the lines are similar? --- The other problem, by contrast, admits in general essentially only two solutions.

\SecKey{I19-s22}22. By repeating or combining one of the theorems above (\Go{en-I19-s21}{§ 21}) we come straight to a famous porism, which \Name{Pappus} gives in the preface to Book VII of the \emph{Collectiones Mathematicae} and which, because of its appearance of generality, might easily be taken to be harder and more comprehensive than it really is, namely the following porism:

I. ``\Sp{If \(\mathrm{n}\) straight lines drawn arbitrarily in a plane intersect one another in any way, and we hold fixed the \(\mathrm{n}-1\) points of intersection that belong to one of them, no matter which, while moving all the other lines about these points respectively, and while \(\mathrm{n}-2\) of their mutual intersections, no three of which belong to the same three lines, no four to the same four lines, etc., are required to stay on an equal number of given lines taken as guides, then all the remaining intersections of the moving lines, a triangular number of them, will each trace another straight line, and these lines will be given in position along with the guide lines.}''

In more recent times \Name{Robert Simson} was the first to prove this theorem. With the definitions laid down above (\Go{en-I19-s19}{§ 19}), the preceding theorem and the theorem corresponding to it can be stated as follows:

\begin{Facing}
II. ``\Sp{If the vertices of a variable complete \(\mathrm{n}\)-gon move along \(\mathrm{n}\) fixed lines that pass through a point, and \(\mathrm{n}-1\) of its sides, belonging to any one of the simple \(\mathrm{n}\)-gons of which the complete one consists, turn about as many fixed points, then the remaining sides, numbering}
\ColDisp{\frac{(\mathrm{n}-1)(\mathrm{n}-2)}{1\cdot 2},}{}
\Sp{also turn about other fixed points, which are thus given along with the first fixed points.}''

\Across
II. ``\Sp{If the sides of a variable complete \(\mathrm{n}\)-side turn about \(\mathrm{n}\) fixed points that lie on a line, and \(\mathrm{n}-1\) of its vertices, belonging to any one of the simple \(\mathrm{n}\)-sides of which the complete one consists, move along as many fixed lines, then the remaining vertices, numbering}
\ColDisp{\frac{(\mathrm{n}-1)(\mathrm{n}-2)}{1\cdot 2},}{}
\Sp{also move along other fixed lines, which are thus given along with the first fixed lines.}''

\end{Facing}

\NFolio{S1}{295}In fact, as already mentioned, these two theorems are nothing but a connected repetition of the simple theorems above (\Go{en-I19-s21}{§ 21}, I). Or, even more easily, they can be put together from the following theorems, whose truth is self-evident. Namely:

\begin{Facing}
III. ``\Sp{If, of three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) that meet at a point, two are projective with the third and in perspective with it, then they are also projective with one another and in perspective.}''

\Across
III. ``\Sp{If, of three pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) whose centers lie on a line, two are projective with the third and in perspective with it, then they are also projective with one another and in perspective.}''

\end{Facing}

By combining these we see at once:

\begin{Facing}
IV. ``\Sp{If, of \(\mathrm{n}\) lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) that pass through one and the same point, each in turn is projective with the next and in perspective with it, then all are projective with one another and in perspective.}''

\Across
IV. ``\Sp{If, of \(\mathrm{n}\) pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\) whose centers lie on a line, each in turn is projective with the next and in perspective with it, then all are projective with one another and in perspective.}''

\end{Facing}

These theorems contain the ones above (II). For if, for example, in the theorem II on the left, the vertices of a complete quadrangle \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) (\Go{en-fig-I19.28}{Fig. 28}) move along the fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), while, say, the three sides \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\) of the simple quadrilateral \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\mathfrak{a}\) turn about the three fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), then obviously \(\mathrm{A}\) and \(\mathrm{A}_{1}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\), \(\mathrm{A}_{2}\) and \(\mathrm{A}_{3}\), with respect to the points \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{1}\) and \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\) and \(\mathfrak{a}_{3}\), are projective and in perspective, with \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) as their points of projection. Hence by the preceding theorem, \(\mathrm{A}\) and \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{3}\), \(\mathrm{A}\) and \(\mathrm{A}_{3}\), with respect to the points \(\mathfrak{a}\) and \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{1}\) and \(\mathfrak{a}_{3}\), \(\mathfrak{a}\) and \(\mathfrak{a}_{3}\), are also projective and in perspective, so that the three remaining sides \(\mathfrak{aa}_{2}\), \(\mathfrak{a}_{1}\mathfrak{a}_{3}\), \(\mathfrak{aa}_{3}\) of the complete quadrangle also turn about fixed points \(\mathfrak{B}_{4}\), \(\mathfrak{B}_{5}\), \(\mathfrak{B}_{3}\), namely the points of projection of the last-mentioned pairs of lines. Moreover, it also follows (\Go{en-I19-s21}{§ 21}, I) that among the six points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\), \(\mathfrak{B}_{4}\), \(\mathfrak{B}_{5}\) there are four sets of three, each lying on a line, so that these points are the vertices of a complete quadrilateral.

\Figs{\OneFig{I19.28}{28}}
\NFolio{S1}{296}If, on the other hand, for example, the sides of a complete quadrilateral \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\mathrm{a}_{3}\) (\Go{en-fig-I19.29}{Fig. 29}) turn about fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) that lie on a line, while, say, the three vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) of the quadrilateral \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\mathfrak{a}\) move along the three fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), then obviously the pencils \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{1}\) and \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{2}\) and \(\mathfrak{B}_{3}\), with respect to the corresponding rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{a}_{1}\) and \(\mathrm{a}_{2}\), \(\mathrm{a}_{2}\) and \(\mathrm{a}_{3}\), are projective and in perspective, with \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) as their perspective intersections. Hence the pencils \(\mathfrak{B}\) and \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) and \(\mathfrak{B}_{3}\), \(\mathfrak{B}\) and \(\mathfrak{B}_{3}\), with respect to the rays \(\mathrm{a}\) and \(\mathrm{a}_{2}\), \(\mathrm{a}_{1}\) and \(\mathrm{a}_{3}\), \(\mathrm{a}\) and \(\mathrm{a}_{3}\), are also projective and in perspective (IV), so that the three remaining vertices \(\mathfrak{a}_{4}\), \(\mathfrak{a}_{5}\), \(\mathfrak{a}_{3}\) of the complete quadrilateral also move along definite fixed lines \(\mathrm{A}_{4}\), \(\mathrm{A}_{5}\), \(\mathrm{A}_{3}\), namely the perspective intersections of the last-mentioned pairs of pencils. Moreover, it follows (\Go{en-I19-s21}{§ 21}, I) that the 6 lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{5}\) are the 6 sides of a complete quadrangle \(\alpha\), \(\beta\), \(\gamma\), \(\delta\).

\Figs{\OneFig{I19.29}{29}}
The theorems can be verified for any other figure just as in these examples. Various special cases of the theorems above (II or IV)---arising on the one hand (left) when some of the fixed lines coincide, or when the fixed points lie on a line and this line passes through the common intersection of the fixed lines, etc., and on the other hand when some of the fixed points are made to coincide, or when the fixed lines pass through a point and this point lies on a line with the fixed points, etc.---are passed over here. In any case, the theorems above are themselves only special cases of more general and more comprehensive theorems, which will be proved in the next two chapters.

\SecKey{I19-s23}23. If three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) (\Go{en-fig-I19.30}{Fig. 30}), projective with one another, intersect at three points and any two are in perspective, so that two corresponding points coincide at each intersection, namely \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), \(\mathfrak{k}\) and \(\mathfrak{k}_{2}\), \(\mathfrak{l}_{1}\) and \(\mathfrak{l}_{2}\), and if \(\mathfrak{e}_{2}\), \(\mathfrak{k}_{1}\), \(\mathfrak{l}\) are the third points corresponding to the coincident points, then on each of the three rays \(\mathfrak{ee}_{1}\mathfrak{e}_{2}\), \(\mathfrak{kk}_{2}\mathfrak{k}_{1}\), \(\mathfrak{l}_{1}\mathfrak{l}_{2}\mathfrak{l}\) two projecting rays coincide, namely \(\mathfrak{ee}_{2}\) and \(\mathfrak{e}_{1}\mathfrak{e}_{2}\), \(\mathfrak{kk}_{1}\) and \(\mathfrak{k}_{2}\mathfrak{k}_{1}\), \(\mathfrak{l}_{1}\mathfrak{l}\) and \(\mathfrak{l}_{2}\mathfrak{l}\), and hence their mutual intersections \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) must be the points of projection of the pairs of lines \(\mathrm{A}\) and \(\mathrm{A}_{1}\), \(\mathrm{A}\) and \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\). Since the converse can also be shown in much the same way by starting not from the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) but from the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), we have the following theorems.

\Figs{\OneFig{I19.30}{30}}
\begin{Facing}
I. ``\Sp{If the sides \(\mathrm{A}\), \(\mathrm{A}_{1}\) \(\mathrm{A}_{2}\) of a triangle \(\mathfrak{ekl}_{1}\) are projective with one another,} \NFolio{S1}{297}\Sp{and if any two are in perspective, then their points of projection \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) are the vertices of another triangle circumscribed about the first.}''

\Across
I. ``\Sp{If the vertices of a triangle \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) are the centers of projective pencils of rays \NFolioR{S1}{297}of which any two are in perspective, then their perspective intersections \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) form a triangle \(\mathfrak{ekl}_{1}\) inscribed in the first.}''

\end{Facing}

If \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) are any three corresponding points, then the triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) is inscribed in the trilateral \(\mathrm{AA}_{1}\mathrm{A}_{2}\) and at the same time circumscribed about the triangle \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\); and since, to determine the projective relation of the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) or of the three pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), we can choose at will three sets of three corresponding points \(\mathfrak{e}\), \(\mathfrak{e}_{1}\), \(\mathfrak{e}_{2}\); \(\mathfrak{k}\), \(\mathfrak{k}_{1}\), \(\mathfrak{k}_{2}\); \(\mathfrak{l}\), \(\mathfrak{l}_{1}\), \(\mathfrak{l}_{2}\) or rays \(\mathrm{e}\), \(\mathrm{e}_{1}\), \(\mathrm{e}_{2}\); \(\mathrm{k}\), \(\mathrm{k}_{1}\), \(\mathrm{k}_{2}\); \(\mathrm{l}\), \(\mathrm{l}_{1}\), \(\mathrm{l}_{2}\), we have at once the following further theorems:

II. ``\Sp{If an arbitrary triangle \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) has any second triangle \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) circumscribed about it, then there are infinitely many other triangles \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), (\(\mathfrak{bb}_{1}\mathfrak{b}_{2}\), \(\mathfrak{cc}_{1}\mathfrak{c}_{2}\), \(\ldots\)), each inscribed in the first and at the same time circumscribed about the second.}'' Namely:

\begin{Facing}
``\Sp{If we draw any triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) whose vertices, taken in a definite order, lie on the sides of the first triangle, and two of whose sides pass through two vertices of the second, then its third side also always passes through the third vertex of the second.}''

\Across
``\Sp{If we draw any triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) whose sides, taken in a definite order, pass through the vertices of the second triangle, and two of whose vertices lie on two sides of the first, then its third vertex also always lies on the third side of the first.}''

\end{Facing}

Or in other words:

\begin{Facing}
``\Sp{If a triangle \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) has a second triangle \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) circumscribed about it, and the vertices of a third triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) move along the sides of the first while two sides, taken in a definite order, turn about two vertices of the second, then its third side also turns about the third vertex of the second.}''

\Across
``\Sp{If a triangle \(\mathfrak{BB}_{1}\mathfrak{B}_{2}\) has a second triangle \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) inscribed in it, and the sides of a third triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) turn about the vertices of the first while two vertices, taken in a definite order, move along two sides of the second, then its third vertex also moves along the third side of the second.}''

\end{Facing}

\begin{Facing}
III. ``\Sp{If among the vertices of a hexagon \(\mathfrak{B}_{1}\mathfrak{BB}_{2}\mathfrak{a}_{1}\mathfrak{eaB}_{1}\)} \NFolio{S1}{298}\Sp{two sets of three, no two in either set consecutive, each lie on a line, as for example \(\mathfrak{a}\), \(\mathfrak{B}\), \(\mathfrak{a}_{1}\) and \(\mathfrak{B}_{1}\), \(\mathfrak{e}\), \(\mathfrak{B}_{2}\) on \(\mathfrak{aa}_{1}\) and \(\mathfrak{B}_{1}\mathfrak{B}_{2}\), then the three intersections \(\mathfrak{l}_{1}\), \(\mathfrak{k}\), \(\mathfrak{a}_{2}\) of the opposite sides also lie on a line.}''

\Across
III. ``\Sp{If among the sides of a hexagon \(\mathfrak{B}_{1}\mathfrak{Ba}_{1}\mathfrak{eka}_{2}\mathfrak{B}_{1}\)} \NFolioR{S1}{298}\Sp{two sets of three, no two in either set consecutive, each pass through a point, as for example \(\mathfrak{B}_{1}\mathfrak{B}\), \(\mathfrak{a}_{1}\mathfrak{e}\), \(\mathfrak{ka}_{2}\) and \(\mathfrak{Ba}_{1}\), \(\mathfrak{ek}\), \(\mathfrak{a}_{2}\mathfrak{B}_{1}\) through \(\mathfrak{l}_{1}\) and \(\mathfrak{a}\), then the three lines \(\mathfrak{B}_{1}\mathfrak{e}\), \(\mathfrak{Bk}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) through the opposite vertices also meet at a point \(\mathfrak{B}_{2}\).}''

\end{Facing}

Of these two familiar theorems (III), the one on the left is Lemma XIII to the porisms of \Name{Euclid} given by \Name{Pappus} in Book VII. These theorems will be given in a more comprehensive form in the appendix.

The above combinations of three projective lines or pencils of rays, together with others of the same kind, would easily lead to many other theorems if there were room to pursue them here.

\SecKey{I19-s24}24. We will make one more combination here of three projective lines and of three projective pencils of rays, so that in each set of three forms two are in \Sp{oblique} position with respect to each other, but each is \Sp{in perspective} with the third.

If, of any three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) (\Go{en-fig-I19.31}{Fig. 31}) projective with one another, two, say \(\mathrm{A}\), \(\mathrm{A}_{1}\), are in \Sp{oblique} position, but each is in \Sp{perspective} position with the third \(\mathrm{A}_{2}\), so that at the intersection of the first two there coincide two points that do not correspond, say \(\mathfrak{e}\), \(\mathfrak{d}_{1}\), whereas at their intersections with the third line \(\mathrm{A}_{2}\) two pairs of corresponding points coincide, say \(\mathfrak{k}\) and \(\mathfrak{k}_{2}\), \(\mathfrak{l}_{1}\) and \(\mathfrak{l}_{2}\), and if further \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) are the points of projection of \(\mathrm{A}\) and \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\), then obviously on the line \(\mathfrak{B}_{1}\mathfrak{B}_{2}\) three corresponding projecting rays, say \(\mathrm{b}\), \(\mathrm{b}_{1}\), \(\mathrm{b}_{2}\), will coincide, and on each of the two lines \(\mathfrak{B}_{1}\mathfrak{l}_{1}\mathfrak{l}_{2}\), \(\mathfrak{B}_{2}\mathfrak{kk}_{2}\) two corresponding rays will coincide, namely \(\mathfrak{k}_{2}\mathfrak{k}_{1}\) and \(\mathfrak{kk}_{1}\), \(\mathfrak{l}_{2}\mathfrak{l}\) and \(\mathfrak{l}_{1}\mathfrak{l}\).

\Figs{\OneFig{I19.31}{31}}
a) Conversely, if on any projecting ray, say on \(\mathrm{b}\), of two given projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in oblique position we take two arbitrary points \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) as centers of two pencils of rays, relating the first to \(\mathrm{A}\) and the other to \(\mathrm{A}_{1}\), so that the pencils are projective with respect to the rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) and \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{d}_{2}\), \(\ldots\) (\Go{en-I19-s11}{§ 11}, III), then, since on the ray \(\mathrm{b}\) two corresponding rays \(\mathrm{b}_{1}\), \(\mathrm{b}_{2}\) coincide, the pencils will be in perspective (\Go{en-I19-s14}{§ 14}), and their perspective intersection \(\mathrm{A}_{2}\) will obviously be projective and in perspective with each of the two given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\). Specifically, \(\mathrm{A}\) and \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\) will have \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) as their points of projection.

b) If in particular the points \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) are taken at two corresponding points \(\mathfrak{b}_{1}\), \(\mathfrak{b}\) of the given lines \(\mathrm{A}_{1}\), \(\mathrm{A}\), namely \(\mathfrak{B}_{1}\) at \NFolio{S1}{299}\(\mathfrak{b}_{1}\) and \(\mathfrak{B}_{2}\) at \(\mathfrak{b}\), as in \Go{en-fig-I19.33}{Fig. 33}, then the rays \(\mathrm{e}_{1}\), \(\mathrm{d}_{2}\) coincide with the lines \(\mathrm{A}_{1}\), \(\mathrm{A}\), so that the intersections \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{2}\) of the corresponding rays \(\mathrm{e}_{1}\) and \(\mathrm{e}_{2}\), \(\mathrm{d}_{1}\) and \(\mathrm{d}_{2}\) lie at \(\mathfrak{e}_{1}\), \(\mathfrak{d}\), and consequently in this case the perspective intersection \(\mathrm{A}_{2}\) of the pencils cuts the given lines \(\mathrm{A}_{1}\), \(\mathrm{A}\) at the points corresponding to the points \(\mathfrak{e}\), \(\mathfrak{d}_{1}\) that coincide at their intersection. As the line \(\mathrm{A}_{2}\) is determined by the two points \(\mathfrak{e}_{1}\), \(\mathfrak{d}\) or \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{2}\), the perspective intersection (\(\mathrm{A}_{2}\)) thus remains the same wherever we choose to take the centers \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) of the pencils at two corresponding points of the given lines \(\mathrm{A}_{1}\), \(\mathrm{A}\), whether at \(\mathfrak{b}_{1}\) and \(\mathfrak{b}\), or at \(\mathfrak{a}_{1}\) and \(\mathfrak{a}\), or at \(\mathfrak{c}_{1}\) and \(\mathfrak{c}\), etc. Thus the intersections \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{2}\), \(\ldots\) of the pairs of lines \(\mathfrak{ab}_{1}\) and \(\mathfrak{a}_{1}\mathfrak{b}\), \(\mathfrak{bc}_{1}\) and \(\mathfrak{b}_{1}\mathfrak{c}\), \(\mathfrak{ac}_{1}\) and \(\mathfrak{a}_{1}\mathfrak{c}\), \(\ldots\), which for two obliquely placed projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) join any two pairs of corresponding points crosswise, lie on one and the same line \(\mathrm{A}_{2}\).

\Figs{\OneFig{I19.33}{33}}
If, on the other hand, of any three pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) (\Go{en-fig-I19.32}{Fig. 32}) projective with one another, two, say \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), are in \Sp{oblique} position, but each is in perspective position with the third \(\mathfrak{B}_{2}\), so that on the axis \(\mathfrak{BB}_{1}\) of the first two there coincide two rays that do not correspond, say \(\mathrm{e}\), \(\mathrm{d}_{1}\), whereas on each of the two axes \(\mathfrak{BB}_{2}\), \(\mathfrak{B}_{1}\mathfrak{B}_{2}\) two corresponding rays coincide, say \(\mathrm{k}\) and \(\mathrm{k}_{2}\), \(\mathrm{l}_{1}\) and \(\mathrm{l}_{2}\), and if further \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are the perspective intersections of the pencils \(\mathfrak{B}\) and \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) and \(\mathfrak{B}_{2}\), then obviously at the intersection of the lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) the intersections of three corresponding rays, say the intersections \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\) of the rays \(\mathrm{b}\), \(\mathrm{b}_{1}\), \(\mathrm{b}_{2}\), must coincide. Further, at each of the two points where the two pairs of coincident corresponding rays \(\mathrm{kk}_{2}\), \(\mathrm{l}_{1}\mathrm{l}_{2}\) meet their corresponding third ray \(\mathrm{k}_{1}\), \(\mathrm{l}\), two corresponding points \(\mathfrak{k}\) and \(\mathfrak{k}_{2}\), \(\mathfrak{l}\) and \(\mathfrak{l}_{1}\) must coincide. And conversely:

\Figs{\OneFig{I19.32}{32}}
\(\alpha\)) If any two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are given in oblique position, and we draw through the intersection of any two corresponding rays, for example through the intersection \(\mathfrak{b}\) of the rays \(\mathrm{b}\), \(\mathrm{b}_{1}\), two arbitrary lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), these lines will be projective (\Go{en-I19-s11}{§ 11}, III), with the points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), \(\ldots\) and \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{d}_{2}\), \(\ldots\) at which they cut the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) as corresponding points. Since two corresponding points \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\) of the lines coincide at \(\mathfrak{b}\), the lines will lie in perspective (\Go{en-I19-s14}{§ 14}). Moreover, the pencil of rays \(\mathfrak{B}_{2}\) formed by their projecting rays \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{d}_{2}\), \(\ldots\) will obviously be projective and in perspective with each of the two given pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\): the pairs \(\mathfrak{B}\) and \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) and \(\mathfrak{B}_{2}\) will have the lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) as their perspective intersections.

\(\beta\)) If in particular the lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are placed so that they coincide with \NFolio{S1}{300}the rays \(\mathrm{b}_{1}\), \(\mathrm{b}\), as in \Go{en-fig-I19.34}{Fig. 34}, then, as we see, the points \(\mathfrak{e}_{1}\), \(\mathfrak{d}_{2}\) coincide with the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of the given pencils. Thus in this case, instead of the corresponding rays \(\mathrm{k}\) and \(\mathrm{k}_{2}\), \(\mathrm{l}_{1}\) and \(\mathrm{l}_{2}\), it is the corresponding rays \(\mathrm{d}\) and \(\mathrm{d}_{2}\), \(\mathrm{e}_{1}\) and \(\mathrm{e}_{2}\) that coincide. Consequently, in this case the point of projection \(\mathfrak{B}_{2}\) of the lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) is the intersection of the two rays \(\mathrm{d}\), \(\mathrm{e}_{1}\) whose corresponding rays \(\mathrm{d}_{1}\), \(\mathrm{e}\) coincide in the axis \(\mathfrak{BB}_{1}\) of the given pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\). Since the point \(\mathfrak{B}_{2}\) is determined by the rays \(\mathrm{d}\), \(\mathrm{e}_{1}\), the point of projection of the lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) remains the same, whichever two corresponding rays of the given pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) we let the lines coincide with, whether \(\mathrm{b}\) and \(\mathrm{b}_{1}\), or \(\mathrm{a}\) and \(\mathrm{a}_{1}\), or \(\mathrm{c}\) and \(\mathrm{c}_{1}\), etc. Consequently the lines \(\mathrm{a}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{f}_{2}\), \(\ldots\) through the pairs of points \(\mathfrak{a}_{1}\) and \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{1}\) and \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{1}\) and \(\mathfrak{f}_{2}\), \(\ldots\) at which any two pairs of corresponding rays of two projective pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying obliquely intersect crosswise, all meet at one and the same point \(\mathfrak{B}_{2}\).

\Figs{\OneFig{I19.34}{34}}
The preceding considerations contain the proofs and solutions of the following theorems and problems:

\begin{Facing}
I. ``\Sp{In any hexagon \(\mathfrak{B}_{1}\mathfrak{B}_{2}\mathfrak{kaa}_{1}\mathfrak{l}_{1}\mathfrak{B}_{1}\)} (\Go{en-fig-I19.31}{Fig. 31}) \Sp{whose sides are two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying obliquely and any four of their projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{l}\), \(\mathrm{k}\) (a), the three diagonals \(\mathfrak{B}_{1}\mathfrak{a}\), \(\mathfrak{B}_{2}\mathfrak{a}_{1}\), \(\mathfrak{kl}_{1}\) that join opposite vertices meet at a point \(\mathfrak{a}_{2}\).}''

\Across
I. ``\Sp{In any hexagon \(\mathfrak{BaB}_{1}\mathfrak{lbkB}\)} (\Go{en-fig-I19.32}{Fig. 32}) \Sp{whose vertices are the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of two pencils of rays lying obliquely and any four intersections \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{l}\), \(\mathfrak{k}\) of corresponding rays (\(\alpha\)), the three intersections \(\mathfrak{a}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{a}_{2}\) of the three pairs of opposite sides lie on a line \(\mathrm{a}_{2}\).}''

\end{Facing}

\begin{Facing}
II. ``\Sp{For two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying obliquely} (\Go{en-fig-I19.33}{Fig. 33}), \Sp{the intersections \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{2}\), \(\ldots\) of the various pairs of lines} (\(\mathfrak{ab}_{1}\) and \(\mathfrak{ba}_{1}\), \(\mathfrak{bc}_{1}\) and \(\mathfrak{cb}_{1}\), \(\mathfrak{ac}_{1}\) and \(\mathfrak{ca}_{1}\), \(\ldots\)) \Sp{that join any two pairs of corresponding points crosswise lie on a definite line \(\mathrm{A}_{2}\), namely the line that meets the given lines} \NFolio{S1}{301}\Sp{\(\mathrm{A}\), \(\mathrm{A}_{1}\) at the two points \(\mathfrak{d}\), \(\mathfrak{e}_{1}\) whose corresponding points \(\mathfrak{d}_{1}\), \(\mathfrak{e}\) coincide at the intersection of the given lines (b).}''

\Across
II. ``\Sp{For two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying obliquely} (\Go{en-fig-I19.34}{Fig. 34}), \Sp{the lines \(\mathrm{a}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{f}_{2}\), \(\ldots\) through the various pairs of points} (\(\mathfrak{a}_{1}\) and \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{1}\) and \(\mathfrak{c}_{2}\), \(\mathfrak{f}_{1}\) and \(\mathfrak{f}_{2}\), \(\ldots\)) \Sp{at which any two pairs of corresponding rays intersect crosswise meet at a definite point \(\mathfrak{B}_{2}\), namely the point that is joined to the centers \NFolioR{S1}{301}\(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of the pencils by the two rays \(\mathrm{d}\), \(\mathrm{e}_{1}\) whose corresponding rays \(\mathrm{d}_{1}\), \(\mathrm{e}\) coincide in their axis (\(\beta\)).}''

\end{Facing}

The theorems (I) also admit converses. The theorems (II) contain the theorems above (\Go{en-I19-s20}{§ 20}, IV) as special cases and, as is easy to see, \Name{Pappus}'s theorem above and its corresponding theorem (\Go{en-I19-s23}{§ 23}, III) as parts.

\begin{Facing}
III. ``\Sp{Given two lines in position and in their projective relation, to project them obliquely onto one another with the ruler alone;}'' that is: a) ``\Sp{If, for two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) given in oblique position, enough pairs of corresponding points are given to determine their projective relation, that is, three pairs, we are to find further pairs of corresponding points with the ruler alone, or, for any point on one line, we are to find the corresponding point on the other. In particular we are to find b) the two points (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\)) whose corresponding points coincide at the intersection of the lines, c) the intersections of the parallel rays, and finally d) the projecting ray that meets one of the three given projecting rays at any given point.}''

\Across
III. ``\Sp{Given two pencils of rays in position and in their projective relation, to project them obliquely onto one another with the ruler alone;}'' that is: \(\alpha\)) ``\Sp{If, for two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) given in oblique position, enough pairs of corresponding rays are given to determine their projective relation, that is, three pairs, we are to find further pairs of corresponding rays with the ruler alone, or, for any ray of one pencil, we are to find the corresponding ray of the other. In particular we are to find \(\beta\)) the two rays (\(\mathrm{d}\), \(\mathrm{e}_{1}\)) whose corresponding rays coincide in the axis \(\mathfrak{BB}_{1}\) of the pencils, and further \(\gamma\)) the intersection of two corresponding rays that lies on any line through the intersection of one of the three given pairs of corresponding rays.}''

\end{Facing}

\NFolio{S1}{302}\Sp{Solution}. 1) If \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-fig-I19.31}{Fig. 31}) are the given lines, and \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\) are the three given pairs of corresponding points, choose two arbitrary points \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) on one of the three projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), say on \(\mathrm{b}\), and draw from them the pairs of rays \(\mathfrak{B}_{1}\mathfrak{a}\) and \(\mathfrak{B}_{2}\mathfrak{a}_{1}\), \(\mathfrak{B}_{1}\mathfrak{c}\) and \(\mathfrak{B}_{2}\mathfrak{c}_{1}\), which intersect at the points \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\), and draw the line \(\mathrm{A}_{2}\) through these points. If now a) we are to find, for any point \(\mathfrak{x}\) on the line \(\mathrm{A}\), the corresponding point \(\mathfrak{x}_{1}\) on the line \(\mathrm{A}_{1}\), draw the ray \(\mathfrak{B}_{1}\mathfrak{x}\), which will cut the line \(\mathrm{A}_{2}\) at a point \(\mathfrak{x}_{2}\), and then draw from \(\mathfrak{B}_{2}\) through \(\mathfrak{x}_{2}\) a ray \(\mathfrak{B}_{2}\mathfrak{x}_{2}\mathfrak{x}_{1}\). This ray will meet the line \(\mathrm{A}_{1}\) at the required point \(\mathfrak{x}_{1}\). b) Thus if we draw the rays \(\mathfrak{B}_{1}\mathfrak{e}\), \(\mathfrak{B}_{2}\mathfrak{d}_{1}\), then through the points \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{2}\) where they cut the line \(\mathrm{A}_{2}\) draw the rays \(\mathfrak{B}_{2}\mathfrak{e}_{2}\mathfrak{e}_{1}\), \(\mathfrak{B}_{1}\mathfrak{d}_{2}\mathfrak{d}\), these must meet the given lines \(\mathrm{A}_{1}\), \(\mathrm{A}\) at the points \(\mathfrak{e}_{1}\), \(\mathfrak{d}\) that correspond to the points \(\mathfrak{e}\), \(\mathfrak{d}_{1}\) coinciding at the intersection of the given lines. c) And if we further draw through \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) the rays \(\mathrm{q}\), \(\mathrm{r}\) parallel to the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), and then through the points \(\mathfrak{q}_{2}\), \(\mathfrak{r}_{2}\) draw the rays \(\mathfrak{B}_{2}\mathfrak{q}_{2}\mathfrak{q}_{1}\), \(\mathfrak{B}_{1}\mathfrak{r}_{2}\mathfrak{r}\), these will meet the lines \(\mathrm{A}_{1}\), \(\mathrm{A}\) at the intersections \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) of the parallel rays, that is, at the points whose corresponding points \(\mathfrak{q}\), \(\mathfrak{r}_{1}\) are infinitely distant. d) Finally, if through the points \(\mathfrak{k}\), \(\mathfrak{l}_{1}\) where the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are cut by the line \(\mathrm{A}_{2}\) we draw the rays \(\mathfrak{B}_{2}\mathfrak{k}\), \(\mathfrak{B}_{1}\mathfrak{l}_{1}\), these are the projecting rays \(\mathrm{k}\), \(\mathrm{l}\) (of the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\)) that meet the given projecting ray \(\mathrm{b}\) at the arbitrarily chosen points \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\). 2) If we choose the points \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{1}\) at the corresponding points \(\mathfrak{b}\), \(\mathfrak{b}_{1}\) (as in \Go{en-fig-I19.33}{Fig. 33}), the solution to requirement (b) is much simpler, as we see, since the line \(\mathrm{A}_{2}\) then itself passes through the required points \(\mathfrak{e}_{1}\), \(\mathfrak{d}\).

1) If, on the other hand, \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-fig-I19.32}{Fig. 32}) are the given pencils of rays, and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\) are the three given pairs of corresponding rays, draw through the intersection of one of the pairs, say through \(\mathfrak{b}\), two arbitrary lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), which meet the other given rays at the points \(\mathfrak{a}_{1}\), \(\mathfrak{c}_{1}\); \(\mathfrak{a}_{2}\), \(\mathfrak{c}_{2}\), and join these points in pairs by the rays \(\mathrm{a}_{2}\), \(\mathrm{c}_{2}\), which will intersect at a point \(\mathfrak{B}_{2}\). If now \(\alpha\)) we are to find, for any ray \(\mathrm{x}\) of the pencil \(\mathfrak{B}\), the corresponding ray \(\mathrm{x}_{1}\) of the other pencil \(\mathfrak{B}_{1}\), join the point \(\mathfrak{x}_{1}\) where \(\mathrm{x}\) meets the line \(\mathrm{A}_{1}\) to the point \(\mathfrak{B}_{2}\) by a ray \(\mathrm{x}_{2}\), which will cut the line \(\mathrm{A}_{2}\) at a point \(\mathfrak{x}_{2}\). Then \(\mathfrak{B}_{1}\mathfrak{x}_{2}\) will be the required ray \(\mathrm{x}_{1}\). \(\beta\)) Thus if we draw the axis \(\mathfrak{BB}_{1}\), join the intersections \(\mathfrak{e}_{1}\), \(\mathfrak{d}_{2}\) to \(\mathfrak{B}_{2}\) by the rays \(\mathrm{e}_{2}\), \(\mathrm{d}_{2}\), which meet the lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) at \(\mathfrak{e}_{2}\), \(\mathfrak{d}_{1}\), and then draw the rays \(\mathfrak{B}_{1}\mathfrak{e}_{2}\), \(\mathfrak{Bd}_{1}\), or \(\mathrm{e}_{1}\), \(\mathrm{d}\), these are the rays whose corresponding rays \(\mathrm{e}\), \(\mathrm{d}_{1}\) coincide in the axis \(\mathfrak{BB}_{1}\). \NFolio{S1}{303}\(\gamma\)) Finally, if we draw from \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) through \(\mathfrak{B}_{2}\) the rays \(\mathrm{k}\), \(\mathrm{l}_{1}\), which meet the lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) at the points \(\mathfrak{k}\), \(\mathfrak{l}\), these points are the intersections of corresponding rays (\(\mathrm{k}\) and \(\mathrm{k}_{1}\), \(\mathrm{l}\) and \(\mathrm{l}_{1}\) of the given pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)) that lie on the lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) drawn arbitrarily through the intersection \(\mathfrak{b}\) of the given pair of rays \(\mathrm{b}\), \(\mathrm{b}_{1}\). 2) The solution to requirement (\(\beta\)) is simpler if we take the corresponding rays \(\mathrm{b}\), \(\mathrm{b}_{1}\) themselves in place of the lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) (as in \Go{en-fig-I19.34}{Fig. 34}), since the required rays \(\mathrm{d}\), \(\mathrm{e}_{1}\) then pass through the point \(\mathfrak{B}_{2}\).

IV. ``\Sp{If, for two projective forms \(\mathfrak{B}\), \(\mathrm{A}\) lying obliquely} (that is, a pencil of rays \(\mathfrak{B}\) and a line \(\mathrm{A}\), see \Go{en-I19-s6}{§ 6}, I), \Sp{three pairs of corresponding elements are given, we are to use the ruler alone to find, for any element of one form, the corresponding element of the other.}''

This problem is easily reduced to one of the preceding problems (III). For if we cut the pencil of rays \(\mathfrak{B}\) by any line \(\mathrm{A}_{1}\), this line is projective with the given line \(\mathrm{A}\), and the problem is then reduced to the one above (III, left). Or we can relate any pencil of rays \(\mathfrak{B}_{1}\) to the given line \(\mathrm{A}\); it will then be projective with the pencil \(\mathfrak{B}\), and the problem is reduced to the one above (III, right).

\SecKey{I19-s25}25. From the preceding considerations (\Go{en-I19-s24}{§ 24}) only those theorems and problems indispensable for later investigations have been singled out. More theorems and problems could have been added to them. Other combinations of the projective forms considered would also yield many interesting results, if this chapter had not already grown too long.

To close this chapter we will solve just the following familiar problem.

``\Sp{Given any two polygons with the same number of sides in a plane, to construct a third that is circumscribed about one and inscribed in the other.}'' Or: ``\Sp{To construct a polygon whose sides pass in order through given points and whose vertices lie in order on given lines.}''

\Sp{Solution}. This seemingly difficult problem is easily reduced to the one above (\Go{en-I19-s17}{§ 17}), so that as soon as any circle is given in the plane, it can be solved at once with the ruler, as follows:

Suppose, for example, that any four lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{en-fig-I19.35}{Fig. 35}) and any four points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) are given. We are then to construct \NFolio{S1}{304}a quadrilateral whose vertices, taken in a specified order, lie on those lines and whose sides, in a specified order, pass through those points.

\Figs{\OneFig{I19.35}{35}}
If the points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) are taken in order as the points of projection for the pairs of lines \(\mathrm{A}\) and \(\mathrm{A}_{1}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\), \(\mathrm{A}_{2}\) and \(\mathrm{A}_{3}\), \(\mathrm{A}_{3}\) and \(\mathrm{A}_{4}\), where \(\mathrm{A}_{4}\) is a fifth line coinciding with \(\mathrm{A}\), then all the lines are projective with one another, and so in particular are \(\mathrm{A}\) and \(\mathrm{A}_{4}\) (\Go{en-I19-s11}{§ 11}, III). Starting with any point \(\mathfrak{a}\) on the first line \(\mathrm{A}\), we need only draw the rays \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\mathrm{a}_{3}\) to find in order the corresponding points \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\), \(\mathfrak{a}_{4}\) on the other lines. Now the problem obviously asks for nothing more than that we choose the first point \(\mathfrak{a}\) so that the last \(\mathfrak{a}_{4}\) coincides with it. But for two superimposed projective lines \(\mathrm{A}\), \(\mathrm{A}_{4}\), in general at most two pairs of corresponding points coincide (\Go{en-I19-s16}{§ 16}, II); \Sp{consequently in general only two quadrilaterals can satisfy the problem}. The problem is thus reduced to the one above (\Go{en-I19-s17}{§ 17}), since we will have found the quadrilaterals as soon as we know the coincident pairs of corresponding points (\(\mathfrak{e}\) and \(\mathfrak{e}_{4}\), \(\mathfrak{k}\) and \(\mathfrak{k}_{4}\)) of the lines \(\mathrm{A}\), \(\mathrm{A}_{4}\). But to find these pairs of points, we need only take any three points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) on the line \(\mathrm{A}\) and find the corresponding points \(\mathfrak{a}_{4}\), \(\mathfrak{b}_{4}\), \(\mathfrak{c}_{4}\) on the line \(\mathrm{A}_{4}\) as just described.

We could also solve the problem by using, in place of the fifth line \(\mathrm{A}_{4}\), a fifth pencil of rays \(\mathfrak{B}_{4}\), concentric with, say, \(\mathfrak{B}\); but the solution would not be as convenient as the one above.

It is clear that the solution follows just the same pattern, however many sides the polygon to be constructed may have, and that in general the problem admits only two solutions. But if the order of the given points (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\)) and lines (\(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\)) is not fixed, then the number of solutions is much greater and increases with the number of sides of the polygon; for example, in the case we just considered, where the figure to be constructed was only a quadrilateral, there would be 144 solutions\Fn{It was already mentioned above (\Go{en-I19-s19}{§ 19}) that \(\mathrm{n}\) points in a plane determine \(3\cdot 4\cdot 5\ldots(\mathrm{n}-1)\) different simple \(\mathrm{n}\)-gons. We can see this as follows: The points can obviously be joined in as many different orders as \(\mathrm{n}\) elements can be permuted, that is, in \(1\cdot 2\cdot 3\ldots\mathrm{n}\) ways. But any two ways of joining them that are exactly opposite, that is, in which the order of the points is exactly reversed, obviously give not \Sp{two different} but just one and the same \(\mathrm{n}\)-gon (for example, with five points, \(\mathrm{ABCDE}\) and \(\mathrm{EDCBA}\) are one and the same pentagon); the number of different \(\mathrm{n}\)-gons is therefore only half the number of these permutations. In addition, a simple \(\mathrm{n}\)-gon can start at any of its vertices (for example, with five points, \(\mathrm{ABCDE}\) and \(\mathrm{BCDEA}\) and \(\mathrm{CDEAB}\), etc., are always one and the same pentagon), so the number of \(\mathrm{n}\)-gons that really are different from one another is only:
\[\frac{1\cdot 2\cdot 3\ldots\mathrm{n}}{2\cdot \mathrm{n}} = 3\cdot 4\cdot 5\ldots(\mathrm{n}-1).\]
\NPar Now if, in the problem above, the sides of a (simple) \(\mathrm{n}\)-gon are to pass through \(\mathrm{n}\) given points \(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-1}\), there are obviously \(3\cdot 4\cdot 5\ldots(\mathrm{n}-1)\) possible orders here too. For each of these \(3\cdot 4\cdot 5\ldots(\mathrm{n}-1)\) different \(\mathrm{n}\)-gons, we are still free to choose the order in which its vertices lie on the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\). But the number of these orders is obviously equal to the number of permutations of \(\mathrm{n}\) elements (say, \(\mathrm{n}\) people \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) \(\ldots\) in \(\mathrm{n}\) places \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\)), that is, \(= 1\cdot 2\cdot 3\ldots\mathrm{n}\). Finally, since by the solution above there are in general two solutions for a fixed order of the points \(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\) and the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\), it follows that when the order of neither the given points \(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-1}\) nor the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) is fixed, the total number of solutions is in general:
\[3\cdot 4\cdot 5\ldots(\mathrm{n}-1) \times 1\cdot 2\cdot 3\cdot 4\ldots\mathrm{n} \times 2 = 1^{2}\cdot 2^{2}\cdot 3^{2}\cdot 4^{2}\ldots(\mathrm{n}-1)^{2}\cdot \mathrm{n}.\]
}.

\NFolio{S1}{305}The problem includes a great many special cases. What makes them special may be, for example, that some of the given points lie on common lines, or that some of the given lines pass through the same points, or that some of the given points or lines coincide, etc. The solution in all these cases can easily be read off from the solution above.

The problem above was first solved by the mathematicians \Name{Servois}, \Name{Gergonne}, and \emph{L'Huilier} in vol. II of the \emph{Annales de Mathématiques}. The solution above, because ``\Sp{it consists only in drawing straight lines between given pairs of points once any circle is given in the plane,}'' is the simplest and easiest of all the solutions I know.

\ShortRule
\Head{\HeadMark{I19-h1603}{Second Chapter. On Projective Lines, Plane Pencils of Rays, and Pencils of Planes in Space}Second Chapter.\NL On Projective Lines, Plane Pencils of Rays, and Pencils of Planes in Space.}
\ShortRule
\Head{\HeadMark{I19-h1605}{A Pencil of Planes Combined with Lines and Plane Pencils of Rays}A Pencil of Planes Combined with Lines and Plane Pencils of Rays.}
\SecKey{I19-s26}26. In the preceding chapter we expressly confined the forms we considered to a plane. It remains, then, to investigate these forms, namely projective \Sp{lines} and \NFolio{S1}{306}plane \Sp{pencils of rays}, when they no longer lie in one and the same plane. For this purpose it is convenient and, as we will see, in keeping with the nature of the matter to consider the third form, namely the \Sp{pencil of planes} (\Go{en-I19-s1}{§ 1}, III), together with them.

In the considerations that follow, the forms and their various combinations are not easily pictured in drawings (figures), since they no longer lie in a plane. But there is no need for this either, since well-chosen names make it easier to keep track of the combinations of forms under consideration. In general, I think we understand considerations of solid geometry correctly only when we see them in their purity, without any aid to the senses, by the inner power of imagination alone. At least this is necessary for the synthetic approach, and above all for anyone who wants to use it inventively. For only in this way can they let the subject itself take its course, see easily and correctly the full range of the properties of a combination of figures in all its individual cases and out to all its limits, and recognize all these cases together as a whole whose parts flow into one another or that emerges from itself. Even if this free exercise of the imagination takes some effort at first, we will soon gain a certain facility in it and find ourselves amply repaid for the effort it cost us. Anyone who tried to spare themselves this effort by other means would hardly do themselves a favor: instead of making their power of imagination healthy, strong, and active, they would keep it in a state of dim, sluggish understanding.

Since the considerations that follow agree closely with those of the preceding chapter, and indeed for the most part have been prepared by them or rest on them, I will be able to be briefer. I need only carry the development far enough to bring it back to earlier considerations, or far enough that the rest of the investigation can be completed by exactly the same procedure as before.

\SecKey{I19-s27}27. By the definition given above (\Go{en-I19-s1}{§ 1}, III), a \Sp{pencil of planes} consists of the infinitely many planes that pass through one and the same line, called its \Sp{axis}. The axis of any such pencil of planes is to be denoted by \(\mathfrak{A}\), and if individual planes of the pencil need to be named, let them be called \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).

I. If we think of any pencil of planes \(\mathfrak{A}\) and any line \(\mathrm{A}\) in space and relate them to each other, we find:

\NFolio{S1}{307}1) That in general a plane of the pencil of planes \(\mathfrak{A}\) passes through each point of the line \(\mathrm{A}\). Each point and the plane through it are to be called \Sp{corresponding}, and the planes corresponding to the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) are to be denoted in order by \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). Only one plane is parallel to the line \(\mathrm{A}\), or passes through its infinitely distant point; let it be called the \Sp{parallel plane} (\Go{en-I19-s2}{§ 2}).

2) In particular, the line \(\mathrm{A}\) can come into a position in which it intersects the axis \(\mathfrak{A}\) of the pencil of planes. It then lies in one plane of the pencil and cuts all the other planes at one and the same point, namely the intersection of the lines \(\mathrm{A}\) and \(\mathfrak{A}\). This includes the special case where the line \(\mathrm{A}\) is parallel to the axis \(\mathfrak{A}\), that is, directed toward its infinitely distant point.

II. If we think of the pencil of planes \(\mathfrak{A}\) together with any other plane \(\mathrm{B}\), the following relations hold between them:

1) Their mutual intersection is a plane pencil of rays; that is, the lines of intersection in which all the planes of the pencil of planes \(\mathfrak{A}\) cut the particular plane \(\mathrm{B}\) together form a pencil of rays \(\mathfrak{B}\) in that plane, with its center \(\mathfrak{B}\) at the intersection of the plane \(\mathrm{B}\) and the axis \(\mathfrak{A}\). Let the rays, or lines of intersection, through which the individual planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) pass be denoted in order by \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\); each ray and the plane through it are to be called \Sp{corresponding}.

2) In particular, the plane \(\mathrm{B}\) can change its position so that it becomes parallel to the axis \(\mathfrak{A}\); the center of the plane pencil of rays \(\mathfrak{B}\) then recedes to infinity, and all its rays become parallel, namely parallel to the axis \(\mathfrak{A}\). If in this case the plane \(\mathrm{B}\) approaches the axis \(\mathfrak{A}\) to which it is parallel until it finally contains it, it will coincide with one of the planes of the pencil of planes \(\mathfrak{A}\) and have the axis \(\mathfrak{A}\) as its common intersection with all the other planes, so that the pencil of rays \(\mathfrak{B}\) is reduced to this axis.

3) Finally, the plane \(\mathrm{B}\) can also take up the special position in which it is perpendicular to the axis \(\mathfrak{A}\); the angles in the pencil of rays \(\mathfrak{B}\) then represent the dihedral angles in the pencil of planes \(\mathfrak{A}\). That is, the angle between any two rays of the former is equal to the dihedral angle between the corresponding planes, so that, for example, for the angles we have
\[(\mathrm{ab}) = (\alpha\beta), \quad (\mathrm{ac}) = (\alpha\gamma), \quad (\mathrm{bc}) = (\beta\gamma), \quad \ldots,\]
\NFolio{S1}{308}where the angle between two planes, say \(\alpha\), \(\beta\), is denoted by (\(\alpha\beta\)).

III. When, as above, a line \(\mathrm{A}\) (I) or a plane pencil of rays \(\mathfrak{B}\) (II) is related to a pencil of planes \(\mathfrak{A}\), the two forms in each case, \(\mathrm{A}\) and \(\mathfrak{A}\), or \(\mathfrak{B}\) and \(\mathfrak{A}\), are to be called ``\Sp{projective},'' with \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), \(\mathfrak{c}\) and \(\gamma\), \(\ldots\), or \(\mathrm{a}\) and \(\alpha\), \(\mathrm{b}\) and \(\beta\), \(\mathrm{c}\) and \(\gamma\), \(\ldots\) as the corresponding pairs of elements. If the forms are so placed that the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) or the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) lie in their corresponding planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), as in the preceding considerations, we say they are or lie ``\Sp{in perspective}''; if this is not the case, their position is called ``\Sp{oblique}.''

IV. In particular, the pencil of planes \(\mathfrak{A}\) can change so that its axis \(\mathfrak{A}\) recedes to infinity, making all its planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) parallel to one another. Conversely, then, we can think of any system of parallel planes as a pencil of planes with an infinitely distant axis. In such a pencil of planes any cutting plane \(\mathrm{B}\) will produce a plane pencil of rays (II) whose rays are also parallel.

\SecKey{I19-s28}28. The lines and plane pencils of rays that are in perspective with one and the same pencil of planes \(\mathfrak{A}\) (\Go{en-I19-s27}{§ 27}) have the following relations to one another:

Any two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that lie in the same pencil of planes \(\mathfrak{A}\), that is, that arise when the latter is cut by any two planes \(\mathrm{B}\), \(\mathrm{B}_{1}\), are projective, with corresponding pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\ldots\) lying respectively in the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of the pencil of planes \(\mathfrak{A}\); in fact, we may say that they lie in perspective. For if the line of intersection of the two planes \(\mathrm{B}\), \(\mathrm{B}_{1}\) is denoted by \(\mathrm{A}\), then, as we can see directly, all the pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\ldots\) of the pencils \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) will intersect on the line \(\mathrm{A}\). If these points of intersection are named, as they should be, \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), then on the one hand \(\mathfrak{B}\) and \(\mathrm{A}\), with elements \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), are projective, and on the other hand \(\mathfrak{B}_{1}\) and \(\mathrm{A}\), with elements \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), are projective (\Go{en-I19-s2}{§ 2}). Consequently \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) are also projective, with \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) as corresponding elements. Since the intersections of corresponding rays lie on one line, namely on \(\mathrm{A}\), their position, although they do not lie in \Sp{one} plane, is to be called \Sp{perspective}; the line \(\mathrm{A}\) is to be called their \Sp{perspective intersection}, and the axis \(\mathfrak{A}\) of the pencil of planes their \Sp{axis of projection}. So take two projective plane pencils of rays that lie in perspective in one plane (such as \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in \Go{en-fig-I19.10}{Fig. 10}). If \NFolio{S1}{309}one is turned about their perspective intersection \(\mathrm{A}\), the pencils remain in perspective throughout, and as soon as they no longer lie in one plane, they lie in a pencil of planes \(\mathfrak{A}\), which they determine.

If in particular the planes \(\mathrm{B}\), \(\mathrm{B}_{1}\) meet the axis \(\mathfrak{A}\) of the pencil of planes at one and the same point, so that the plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are concentric, then the perspective intersection \(\mathrm{A}\) also passes through their common center, and two corresponding rays coincide in it (in \(\mathrm{A}\)). And so conversely: If two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are placed concentrically in any way, not lying in \Sp{one} plane but so that two corresponding rays coincide, then they are in perspective: they lie in one and the same pencil of planes \(\mathfrak{A}\), which they determine, and the common ray is to be taken as their perspective intersection.

It follows further that any plane pencil of rays \(\mathfrak{B}\) and any line \(\mathrm{A}\) (not lying in the plane \(\mathrm{B}\)) that lie in the same pencil of planes \(\mathfrak{A}\) are projective, with \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) as corresponding elements. For if we think of any plane \(\mathrm{B}_{1}\) through \(\mathrm{A}\), it gives rise (in the pencil of planes \(\mathfrak{A}\)) to a plane pencil of rays \(\mathfrak{B}_{1}\), which, as we can see, is projective with \(\mathrm{A}\), with \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) as corresponding elements. Since, by the preceding consideration, it is also projective with \(\mathfrak{B}\), it follows that \(\mathfrak{B}\) and \(\mathrm{A}\) are also projective (\Go{en-I19-s11}{§ 11}, II), as claimed.

Hence any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) that lie in the same pencil of planes \(\mathfrak{A}\) are also projective, with corresponding points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\). For they are both projective with the plane pencil of rays \(\mathfrak{B}\), and therefore with each other. If the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) intersect, they are in perspective: their point of projection lies on the axis of the pencil of planes \(\mathfrak{A}\), at the intersection of that axis with the plane in which the lines then lie.

The preceding considerations thus give the following properties:

I. ``\Sp{Any two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that lie in one and the same pencil of planes \(\mathfrak{A}\) are in perspective, and the intersection of their planes is their perspective intersection.}'' And conversely: ``\Sp{If two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) have a perspective intersection \(\mathrm{A}\),} that is, \Sp{if they are in perspective, they lie in a pencil of planes \(\mathfrak{A}\) which they determine, or, in a special case, in a plane. Indeed, if one is turned about \(\mathrm{A}\), they always remain in some pencil of planes, and when at last the planes} \NFolio{S1}{310}\Sp{of the two pencils of rays coincide, all the planes of the pencil of planes coincide with them.}'' ``\Sp{If, in particular, the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lie concentrically in the pencil of planes \(\mathfrak{A}\), two corresponding rays coincide in the perspective intersection \(\mathrm{A}\), which then passes through the common center. Conversely, if the centers and two corresponding rays coincide in two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) not lying in the same plane, they lie in a pencil of planes \(\mathfrak{A}\) whose axis \(\mathfrak{A}\) naturally passes through the common center, and the common ray is to be taken as the perspective intersection of the pencils of rays.}''

II. ``\Sp{Any line \(\mathrm{A}\) and any plane pencil of rays \(\mathfrak{B}\) that lie in one and the same pencil of planes \(\mathfrak{A}\) are projective.}''

III. ``\Sp{Any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) that lie in one and the same pencil of planes \(\mathfrak{A}\) are projective, and if they intersect, they are in perspective and their point of projection lies on the axis \(\mathfrak{A}\) of the pencil of planes.}''

The following properties hold in particular for similar lines and for equal plane pencils of rays:

IV. ``\Sp{All lines that lie in the same pencil of planes \(\mathfrak{A}\) and are parallel to one and the same plane of that pencil are projectively similar.}'' And conversely: ``\Sp{All lines that lie in the same pencil of planes and are similar are parallel to one and the same plane of that pencil.}'' For since every plane of the pencil passes through corresponding points of the lines, and since the lines are parallel to the same plane, their infinitely distant points will correspond (\Go{en-I19-s27}{§ 27}, I), and hence the lines are similar (\Go{en-I19-s13}{§ 13}, I, a). If in particular the pencil of planes \(\mathfrak{A}\) consists of parallel planes, that is, if its axis is infinitely distant (\Go{en-I19-s27}{§ 27}, IV), then all lines that lie in such a pencil of planes are \Sp{projectively similar}, and those lines that are inclined to the planes at equal angles are \Sp{projectively equal}.

V. ``\Sp{Plane pencils of rays that lie in the same pencil of planes are projectively equal if either}

1) \Sp{their planes are parallel, or}

2) \Sp{the plane that bisects the dihedral angle formed by the planes of the pencils of rays is perpendicular to the axis \(\mathfrak{A}\) of the pencil of planes;}

\noindent \Sp{and conversely.}'' The truth of this theorem is easy to show: in the first case (1), any two corresponding \NFolio{S1}{311}rays of the pencils are obviously parallel, and consequently any two corresponding angles are equal, etc.

\SecKey{I19-s29}29. Since the dihedral angles of the pencil of planes \(\mathfrak{A}\) are represented by any plane pencil of rays \(\mathfrak{B}_{1}\) whose plane is perpendicular to the axis \(\mathfrak{A}\) of the pencil of planes (\Go{en-I19-s27}{§ 27}, II, 3), and since this pencil of rays \(\mathfrak{B}_{1}\) is projective with any other pencil of rays \(\mathfrak{B}\) or any line \(\mathrm{A}\) that lies in the pencil of planes \(\mathfrak{A}\) (\Go{en-I19-s28}{§ 28}), the following conditions hold for any four triples of corresponding elements of the three projective forms \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathrm{A}\), say for \(\alpha\), \(\beta\), \(\gamma\), \(\delta\); \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\); \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) (\Go{en-I19-s4}{§ 4} and \Go{en-I19-s10}{§ 10}):
\[\left\{\begin{aligned} \frac{\sin(\alpha\gamma)}{\sin(\beta\gamma)} : \frac{\sin(\alpha\delta)}{\sin(\beta\delta)} &= \frac{\sin(\mathrm{ac})}{\sin(\mathrm{bc})} : \frac{\sin(\mathrm{ad})}{\sin(\mathrm{bd})} = \frac{\mathfrak{ac}}{\mathfrak{bc}} : \frac{\mathfrak{ad}}{\mathfrak{bd}}, \\ \frac{\sin(\alpha\beta)}{\sin(\gamma\beta)} : \frac{\sin(\alpha\delta)}{\sin(\gamma\delta)} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{cb})} : \frac{\sin(\mathrm{ad})}{\sin(\mathrm{cd})} = \frac{\mathfrak{ab}}{\mathfrak{cb}} : \frac{\mathfrak{ad}}{\mathfrak{cd}}, \\ \frac{\sin(\alpha\beta)}{\sin(\delta\beta)} : \frac{\sin(\alpha\gamma)}{\sin(\delta\gamma)} &= \frac{\sin(\mathrm{ab})}{\sin(\mathrm{db})} : \frac{\sin(\mathrm{ac})}{\sin(\mathrm{dc})} = \frac{\mathfrak{ab}}{\mathfrak{db}} : \frac{\mathfrak{ac}}{\mathfrak{dc}}. \end{aligned}\right. \tag*{I.}\]
And conversely:

II. ``\Sp{If the elements of two forms \(\mathfrak{A}\) and \(\mathfrak{B}\), or \(\mathfrak{A}\) and \(\mathrm{A}\), are taken to correspond so that every four pairs of elements (with the elements taken in the same order in the two forms in each case; \Go{en-I19-s6}{§ 6}, \(\gamma\) or \Go{en-I19-s10}{§ 10}) give equal double ratios like those above, then the forms are projective.}''

It follows further:

III. ``\Sp{The whole system of pairs of corresponding elements of two projective forms \(\mathfrak{A}\) and \(\mathfrak{B}\), or \(\mathfrak{A}\) and \(\mathrm{A}\), is determined as soon as three pairs are given} (\Go{en-I19-s6}{§ 6}, \(\alpha\)); \Sp{and to determine a projective relation between the forms, three pairs of corresponding elements may be chosen arbitrarily} (\Go{en-I19-s6}{§ 6}, \(\beta\)).''

If three pairs of corresponding elements are given for \(\mathfrak{A}\) and \(\mathfrak{B}\), or for \(\mathfrak{A}\) and \(\mathrm{A}\), and we are to find other corresponding elements, the problem is easily reduced to the one above (\Go{en-I19-s6}{§ 6} or \Go{en-I19-s24}{§ 24}, III). For whatever the relative position of the forms, we need only choose a plane pencil of rays \(\mathfrak{B}_{1}\) or a line \(\mathrm{A}_{1}\) in perspective with the pencil of planes \(\mathfrak{A}\), and we can at once solve the corresponding problem for \(\mathfrak{B}_{1}\) or \(\mathrm{A}_{1}\) together with the given form \(\mathfrak{B}\) or \(\mathrm{A}\).

IV. ``\Sp{If two projective forms \(\mathfrak{A}\) and \(\mathfrak{B}\), or \(\mathfrak{A}\) and \(\mathrm{A}\), are positioned so that any three pairs of corresponding elements meet,} that is, \Sp{so that three rays of \(\mathfrak{B}\), or three points} \NFolio{S1}{312}\Sp{of \(\mathrm{A}\), lie in the three corresponding planes of \(\mathfrak{A}\), then the two forms in each case lie in perspective} (\Go{en-I19-s27}{§ 27}), \Sp{so that every pair of corresponding elements meets.}''

\begin{Facing}
V. ``\Sp{If two projective forms \(\mathfrak{A}\) and \(\mathrm{A}\) lie in any oblique position, then either two, or one, or no pairs of corresponding elements meet, just as for the forms \(\mathfrak{B}\) and \(\mathrm{A}\)} (\Go{en-I19-s16}{§ 16}, IV), \Sp{or as for two superimposed projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\)} (\Go{en-I19-s16}{§ 16}, II).'' For if we think of another line \(\mathrm{A}_{1}\) coinciding with the given line \(\mathrm{A}\) and in perspective with the pencil of planes \(\mathfrak{A}\), then \(\mathrm{A}\) and \(\mathrm{A}_{1}\) are projective, which at once proves the assertion. The coincident pairs of corresponding elements of the forms \(\mathfrak{A}\), \(\mathrm{A}\) are therefore found as in \Go{en-I19-s17}{§ 17}.

\Across
V. ``\Sp{If two projective forms \(\mathfrak{A}\) and \(\mathfrak{B}\) lie in oblique position, with the center \(\mathfrak{B}\) on the axis \(\mathfrak{A}\), then either two, or one, or no pairs of corresponding elements coincide, just as for two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that lie concentrically in one plane} (\Go{en-I19-s16}{§ 16}, II).'' For if we think of another pencil \(\mathfrak{B}_{1}\) in the plane of the given pencil \(\mathfrak{B}\), concentric with it and in perspective with \(\mathfrak{A}\), then \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) are projective, which at once gives the stated properties. The coincident pairs of corresponding elements of the forms \(\mathfrak{A}\), \(\mathfrak{B}\) are therefore found as in \Go{en-I19-s17}{§ 17}.

\end{Facing}

Taking \Go{en-I19-s8}{§ 8} and \Go{en-I19-s12}{§ 12}, II into account, we have the following further result in particular (\Go{en-I19-s28}{§ 28}, I, II, III):

VI. ``\Sp{If any four planes of the pencil of planes \(\mathfrak{A}\), say the planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), cut either any line \(\mathrm{A}\) in four harmonic points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), or any plane \(\mathrm{B}\) in four harmonic rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), then they also cut every other line \(\mathrm{A}_{1}\) in four harmonic points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\), and every other plane \(\mathrm{B}_{1}\) in four harmonic rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\).}''

Under these circumstances the four planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are to be called ``\Sp{harmonic planes}''; just as with harmonic points and harmonic rays (\Go{en-I19-s8}{§ 8}, I), any two nonconsecutive planes are to be called ``\Sp{associated harmonic planes}.'' Then almost all the properties developed there (\Go{en-I19-s8}{§ 8}) for four harmonic rays can be transferred word for word to four harmonic planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\). The last theorems in \Go{en-I19-s12}{§ 12}, II are also to be transferred, as follows:

\NFolio{S1}{313}VII. ``\Sp{If four harmonic planes are given in a pencil of planes \(\mathfrak{A}\), and four harmonic points on a line \(\mathrm{A}\) or four harmonic rays in a plane pencil of rays \(\mathfrak{B}\), then the forms \(\mathfrak{A}\) and \(\mathrm{A}\), or \(\mathfrak{A}\) and \(\mathfrak{B}\), are projective in eight different ways with respect to the given elements: each pair of associated harmonic elements of one form can be taken to correspond to either pair of associated harmonic elements of the other form.}''

It follows further:

\begin{Facing}
VIII. ``\Sp{If three planes (\(\alpha\), \(\beta\), \(\gamma\)) of a pencil of planes \(\mathfrak{A}\) are cut by any line \(\mathrm{A}\) or by any plane \(\mathrm{B}\), then the locus of the point \(\mathfrak{d}\) or ray \(\mathrm{d}\) that is the fourth harmonic point or ray to the three points of intersection (\(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) or rays of intersection (\(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\)) is a definite fourth plane \(\delta\) of the pencil of planes \(\mathfrak{A}\), namely the fourth harmonic plane to the three given planes.}''

\Across
VIII. ``\Sp{If through three given points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) on a line \(\mathrm{A}\) there pass three planes (\(\alpha\), \(\beta\), \(\gamma\)) of a pencil of planes \(\mathfrak{A}\) or three rays (\(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\)) of a plane pencil of rays \(\mathfrak{B}\), then the fourth harmonic plane \(\delta\) to the three planes, or the fourth harmonic ray \(\mathrm{d}\) to the three rays, passes through a definite fourth point \(\mathfrak{d}\) on the line \(\mathrm{A}\), namely the fourth harmonic point to the three given points.}''

\end{Facing}

These last theorems, combined with \Go{en-I19-s20}{§ 20}, IV, give the following further results:

\begin{Facing}
IX. ``\Sp{If \(\alpha\), \(\beta\), \(\gamma\) are any three planes of a pencil of planes \(\mathfrak{A}\), and we take in one of them, say in \(\beta\), any point \(\mathfrak{b}\), draw through it two arbitrary lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), which will meet the two other planes \(\alpha\), \(\gamma\) at the pairs of points \(\mathfrak{a}\) and \(\mathfrak{c}\), \(\mathfrak{a}_{1}\) and \(\mathfrak{c}_{1}\), and join these pairs crosswise by lines (\(\mathfrak{ac}_{1}\), \(\mathfrak{ca}_{1}\)), then the locus of the intersection \(\mathfrak{d}\) of these lines is a definite} \NFolio{S1}{314}\Sp{fourth plane \(\delta\) of the pencil of planes, namely the fourth harmonic plane to those three planes, associated with \(\beta\).}''

\Across
IX. ``\Sp{If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are any three points of a line \(\mathrm{A}\), and we pass through one of them, say through \(\mathfrak{b}\), any plane \(\beta\), take in it two arbitrary lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), which with the two other points \(\mathfrak{a}\), \(\mathfrak{c}\) determine the pairs of planes \(\alpha\) and \(\gamma\), \(\alpha_{1}\) and \(\gamma_{1}\), and pass a plane through the two lines of intersection in which these pairs of planes meet crosswise (\(\alpha\gamma_{1}\), \(\gamma\alpha_{1}\)), then this plane always passes through a} \NFolioR{S1}{314}\Sp{definite fourth point \(\mathfrak{d}\) on the line \(\mathrm{A}\), namely the fourth harmonic point to \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), associated with \(\mathfrak{b}\).}''

\end{Facing}

From these theorems, following \Name{Carnot}, we infer further:

\begin{Facing}
X. ``\Sp{If any two triangular pyramids \(\mathfrak{baa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{bcc}_{1}\mathfrak{c}_{2}\) have a common solid angle \(\mathfrak{b}\), the following holds for their other elements: let the planes in which the bases \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\), \(\mathfrak{cc}_{1}\mathfrak{c}_{2}\) lie be called \(\alpha\), \(\gamma\), the pencil of planes they determine \(\mathfrak{A}\), and the plane of that pencil through the apex \(\mathfrak{b}\) be called \(\beta\). Then the points of intersection of the diagonals of the three quadrilaterals \(\mathfrak{aa}_{1}\mathfrak{cc}_{1}\), \(\mathfrak{aa}_{2}\mathfrak{cc}_{2}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\mathfrak{c}_{1}\mathfrak{c}_{2}\), which lie in the side planes of the solid angle \(\mathfrak{b}\), lie in a fourth plane \(\delta\) of the pencil of planes \(\mathfrak{A}\), and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are four harmonic planes, with \(\alpha\) and \(\gamma\) associated, and \(\beta\) and \(\delta\) associated.}''

\Across
X. ``\Sp{If any two triangular pyramids \(\beta\alpha\alpha_{1}\alpha_{2}\), \(\beta\gamma\gamma_{1}\gamma_{2}\) have a common base \(\beta\), the following holds for their other elements: let the apices of the pyramids be called \(\mathfrak{a}\), \(\mathfrak{c}\), the line through these apices \(\mathrm{A}\), and the point at which it meets the plane of the base \(\beta\) be called \(\mathfrak{b}\). Then the three planes drawn in the three four-faced solid angles \(\alpha\alpha_{1}\gamma\gamma_{1}\), \(\alpha\alpha_{2}\gamma\gamma_{2}\), \(\alpha_{1}\alpha_{2}\gamma_{1}\gamma_{2}\) through the opposite edges in which the planes with unlike names (\(\alpha\), \(\gamma_{1}\), and \(\alpha_{1}\), \(\gamma\); \(\alpha\), \(\gamma_{2}\) and \(\alpha_{2}\), \(\gamma\); \(\alpha_{1}\), \(\gamma_{2}\) and \(\alpha_{2}\), \(\gamma_{1}\)) intersect pass through a fourth point \(\mathfrak{d}\) on the line \(\mathrm{A}\), and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) are four harmonic points.}''

\end{Facing}

Further consequences, of which many more are possible here, are passed over for now; some will be taken up in the second installment, when there is a suitable occasion to apply them.

\Head{\HeadMark{I19-h1656}{Relations between Pencils of Planes}Relations between Pencils of Planes.}
\SecKey{I19-s30}30. So far the forms we have considered have included only a single pencil of planes. Now we are to consider several at once, relating them to one another much as we did the other forms before, and investigating the properties that arise from this relation.

\NFolio{S1}{315}Two pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) that are projective either with one and the same straight line \(\mathrm{A}\) or with one and the same plane pencil of rays \(\mathfrak{B}\) (\Go{en-I19-s27}{§ 27}, III) are also to be called ``\Sp{projective}'' with one another.

By this definition and the theorems above (\Go{en-I19-s29}{§ 29}), the following laws hold for the corresponding elements of projective pencils of planes:

I. Any four pairs of corresponding elements of two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), say the planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) and \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\delta_{1}\), satisfy the following conditions (\Go{en-I19-s29}{§ 29}, I):
\[\begin{aligned} \frac{\sin(\alpha\gamma)}{\sin(\beta\gamma)} : \frac{\sin(\alpha\delta)}{\sin(\beta\delta)} &= \frac{\sin(\alpha_{1}\gamma_{1})}{\sin(\beta_{1}\gamma_{1})} : \frac{\sin(\alpha_{1}\delta_{1})}{\sin(\beta_{1}\delta_{1})}, \\ \frac{\sin(\alpha\beta)}{\sin(\gamma\beta)} : \frac{\sin(\alpha\delta)}{\sin(\gamma\delta)} &= \frac{\sin(\alpha_{1}\beta_{1})}{\sin(\gamma_{1}\beta_{1})} : \frac{\sin(\alpha_{1}\delta_{1})}{\sin(\gamma_{1}\delta_{1})}, \\ \frac{\sin(\alpha\beta)}{\sin(\delta\beta)} : \frac{\sin(\alpha\gamma)}{\sin(\delta\gamma)} &= \frac{\sin(\alpha_{1}\beta_{1})}{\sin(\delta_{1}\beta_{1})} : \frac{\sin(\alpha_{1}\gamma_{1})}{\sin(\delta_{1}\gamma_{1})}. \end{aligned}\]

II. And conversely:

``\Sp{If the planes of two pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are taken to correspond in such a way that any four pairs have equal double ratios like those above, in which case the order of the planes in the two pencils must necessarily agree} (\Go{en-I19-s10}{§ 10}), \Sp{then the pencils of planes are projective.}''

III. It follows further:

``\Sp{The entire system of corresponding pairs of planes of two projective pencils of planes is determined if any three pairs are given} (\Go{en-I19-s29}{§ 29}, III); \Sp{and if we wish to relate two pencils of planes projectively to one another, three pairs of corresponding planes may be chosen arbitrarily.}''

IV. ``\Sp{In two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), four harmonic planes in one correspond to four harmonic planes in the other} (\Go{en-I19-s29}{§ 29}, IV).''

V. It follows further (\Go{en-I19-s11}{§ 11}, II):

``\Sp{If several forms---straight lines, plane pencils of rays, and pencils of planes---are taken in any order, and each in turn is projective with the next, then each is projective with every other.}''

VI. The dihedral angles of two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) can be represented by two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-I19-s27}{§ 27}, II, 3). Since the latter pencils are projective with one another (V), because they are projective with the former and the former are projective with one another, it follows further (\Go{en-I19-s9}{§ 9}, II):

\NFolio{S1}{316}``\Sp{In two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), there are in general only two corresponding right dihedral angles (\(\sigma\tau\)), (\(\sigma_{1}\tau_{1}\)).}''

These pairs of planes, \(\sigma\) and \(\sigma_{1}\), \(\tau\) and \(\tau_{1}\), have the following further property (\Go{en-I19-s12}{§ 12}, I):
\[\operatorname{tg}(\alpha\sigma)\cdot \operatorname{tg}(\alpha_{1}\tau_{1}) = \operatorname{tg}(\beta\sigma)\cdot \operatorname{tg}(\beta_{1}\tau_{1})\]
and
\[\operatorname{tg}(\alpha\tau)\cdot \operatorname{tg}(\alpha_{1}\sigma_{1}) = \operatorname{tg}(\beta\tau)\cdot \operatorname{tg}(\beta_{1}\sigma_{1});\]
that is: ``\Sp{In two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), the product of the tangents of the angles that any two corresponding planes (\(\alpha\) and \(\alpha_{1}\), or \(\beta\) and \(\beta_{1}\)) make with the faces with unlike names (with \(\sigma\) and \(\tau_{1}\), or \(\sigma_{1}\) and \(\tau\)) of the corresponding right dihedral angles is constant.}''

\SecKey{I19-s31}31. When we consider the relative position of two projective pencils of planes, we find cases and circumstances like those of the forms considered earlier, namely:

I. Two projective pencils of planes, or their position, are to be called ``\Sp{perspective}'' if the lines of intersection of the corresponding pairs of planes form a plane pencil of rays. To see that this position is possible, take any plane pencil of rays \(\mathfrak{B}\) and draw through its center \(\mathfrak{B}\) any two straight lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) (not in the plane \(\mathrm{B}\)). Then the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are projective (\Go{en-I19-s30}{§ 30}) when we take as corresponding the planes that pass through the same ray of the pencil of rays \(\mathfrak{B}\), and by the definition they lie \Sp{in perspective}.

The pencil of rays \(\mathfrak{B}\), or its plane \(\mathrm{B}\), is then to be called the ``\Sp{perspective intersection}'' of the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\). In particular, the pencil of rays \(\mathfrak{B}\) may consist of a system of parallel rays; then the axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are parallel to those rays too, and hence to the plane \(\mathrm{B}\).

One further essential feature of the perspective position is that two corresponding planes, say \(\varepsilon\), \(\varepsilon_{1}\), obviously coincide (\Go{en-I19-s9}{§ 9}, II), namely in the plane containing the two axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) of the pencils of planes. Conversely, this feature serves as a test or a condition for the two pencils of planes to lie in perspective. The two main tests are these:

``\Sp{Two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) always lie in perspective if either:}

1) \Sp{some two corresponding planes \(\varepsilon\), \(\varepsilon_{1}\) coincide, or if}

\NFolio{S1}{317}2) \Sp{the three lines of intersection of some three corresponding pairs of planes lie in one and the same plane.}''

These statements are easy to prove with the help of earlier theorems. For in the first case (1), the axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) lie in the plane \(\varepsilon\varepsilon_{1}\) common to the pencils of planes and so must intersect at some point \(\mathfrak{B}\) or, in particular, be parallel. The intersection of any two corresponding planes must then pass through the point \(\mathfrak{B}\), since both planes obviously pass through it. Now draw a plane \(\mathrm{B}\) through two such intersections, say through \(\mathrm{a}\), \(\mathrm{b}\), that is, through the intersections of the corresponding pairs of planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\). This plane will meet the plane \(\varepsilon\varepsilon_{1}\) in a definite ray \(\mathrm{ee}_{1}\) and cut the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in two projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\). Since they have the three rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{ee}_{1}\) in common as rays corresponding to themselves, they are projectively equal and coincide, so that all the other intersections of corresponding pairs of planes lie in the plane \(\mathrm{B}\). If in particular the axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are parallel, the plane \(\mathrm{B}\) is parallel to them too. In the other case (2), the plane containing the three lines of intersection must cut the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that are projectively equal and coincide, since they have those three rays in common and are determined by them. It follows that the line of intersection of any two corresponding planes must lie in that plane \(\mathrm{BB}_{1}\).

If in particular the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are equal, that is, if any two corresponding dihedral angles are equal, then when the forms lie in perspective this property shows itself in one of two ways:

a) the perspective intersection \(\mathrm{B}\) bisects the angle between the axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) and is perpendicular to the plane of that angle, or

b) the perspective intersection \(\mathrm{B}\) is infinitely distant, so that any two corresponding planes of the pencils of planes are parallel,

\noindent and conversely, either of these conditions ensures that the pencils of planes are equal. If in the first case (a) the axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are parallel, then they lie on opposite sides of the perspective intersection \(\mathrm{B}\) and are equally far from it.

II. If the position of the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) is not perspective (I), it is to be called ``\Sp{oblique}.'' Two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are always in an \Sp{oblique} position in any of the following cases (I):

1) their axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) do not lie in one plane, or

2) the three lines of intersection of some three corresponding pairs of planes do not lie in one plane, or

\NFolio{S1}{318}3) their axes lie in a plane, but no two corresponding planes (\(\varepsilon\), \(\varepsilon_{1}\)) coincide in it.

In general, when two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) lie obliquely, two main cases must be distinguished. Their axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) lie either

a) in one plane, or

b) not in one plane.

In case (a), the axes must necessarily intersect at a point, which we may call \(\mathfrak{D}\), and since every plane passes through it, so does the line of intersection of any two corresponding planes. In particular, the axes and those lines of intersection may all be parallel.

In case (b), the lines of intersection of the corresponding pairs of planes no longer pass through one and the same point, but each does cut both axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), and they all obey a common law, which will be investigated more closely in the third chapter.

The problem ``\Sp{Given three pairs of corresponding planes in two projective pencils of planes lying obliquely, find other pairs of corresponding planes, or, in other words, project the pencils of planes obliquely onto one another}'' is easy to solve in both cases (a, b): we bring in straight lines or plane pencils of rays and then proceed much as in \Go{en-I19-s24}{§ 24}, III. In case (b) we need only a single straight line as an auxiliary line, namely one that cuts the three lines of intersection of any three corresponding pairs of planes (\Go{en-I19-s51}{§ 51}).

The further problem ``\Sp{Bring two projective pencils of planes lying obliquely into perspective position}'' is easy to solve in view of the conditions that go with the perspective position (I).

III. Finally, two projective pencils of planes can also lie so that their position can be taken to be both \Sp{perspective} and \Sp{oblique}, namely when their axes coincide (cf. \Go{en-I19-s16}{§ 16}). In this case the circumstances are much the same as for two projective straight lines laid one on the other, or for two concentric projective plane pencils of rays in one plane (\Go{en-I19-s16}{§ 16}, III). For if, for example, we cut the given pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) with any plane, we get two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that satisfy the stated conditions. Hence in general two pairs of corresponding planes in the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) will coincide, etc. And so we can easily find these coincident pairs of corresponding planes by \Go{en-I19-s17}{§ 17}.

\NFolio{S1}{319}\Head{\HeadMark{I19-h1695}{Theorems and Porisms from Combinations of Projective Forms}Theorems and Porisms from Combinations of Projective Forms.}
\SecKey{I19-s32}32. In what we have considered so far, we have developed the fundamental theorems on projective straight lines, plane pencils of rays, and pencils of planes in space. We might now go on to consider various ways of connecting and combining these forms. By repeating and combining the theorems we have found, we would arrive at more complex theorems, much as in the first chapter from \Go{en-I19-s19}{§ 19} to the end. But here I will confine myself to a few combinations, and in two notes at the end I will briefly indicate two lines of inquiry that can easily be carried out.

The following theorems correspond to those set out above in \Go{en-I19-s22}{§ 22}. It is easy to see that they are true from the properties proved earlier.

\begin{Facing}
I. ``\Sp{If, for \(\mathrm{n}\) straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) that pass through the same point (but otherwise lie arbitrarily), each in turn is projective with the next and lies in perspective with it, then any two are projective and lie in perspective.}''

\Across
I. ``\Sp{If, for \(\mathrm{n}\) pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) whose axes lie in the same plane, each in turn is projective with the next and lies in perspective with it, then any two are projective and lie in perspective.}''

\end{Facing}

\begin{Facing}
II. ``\Sp{If three projective straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) pass through the same point, and if three corresponding points (\(\mathfrak{e}\), \(\mathfrak{e}_{1}\), \(\mathfrak{e}_{2}\)) coincide there, so that any two of the lines lie in perspective, then the three points of projection (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\)) belonging to them taken in pairs lie on a straight line \(\mathfrak{A}\), or, in other words, the lines lie in perspective with a particular pencil of planes \(\mathfrak{A}\)} (\Go{en-I19-s27}{§ 27}, III), that is, \Sp{the planes \(\alpha\), \(\beta\), \(\ldots\) that any three corresponding points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\); \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\); \(\ldots\) of the lines} \NFolio{S1}{320}\Sp{determine form a pencil of planes \(\mathfrak{A}\).}''

III. ``\Sp{If four projective straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) meet at one point, and if they all lie in perspective with one another, then the six points of projection belonging to them lie three at a time on a straight line in four ways, and so all six lie in one plane, and so four corresponding points, say \(\mathfrak{b}\), \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\), \(\mathfrak{b}_{3}\), lie in that plane.}''

\Across
II. ``\Sp{If the axes of three projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\) lie in one plane, and if three corresponding planes (\(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\)) coincide there, so that any two of the pencils of planes lie in perspective, then the three perspective intersections (\(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\)) belonging to them meet in a straight line \(\mathrm{A}\), or, in other words, the pencils of planes also lie in perspective with a particular straight line \(\mathrm{A}\)} (\Go{en-I19-s27}{§ 27}, III), that is, \Sp{the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) in which any three corresponding planes \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\); \(\beta\), \(\beta_{1}\), \(\beta_{2}\); \(\ldots\) of the pencils of planes} \NFolioR{S1}{320}\Sp{meet lie on a straight line \(\mathrm{A}\).}''

III. ``\Sp{If four projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\mathfrak{A}_{3}\) whose axes lie in one plane all lie in perspective with one another, then the six perspective intersections belonging to them meet three at a time in a straight line in four ways, and so all six meet at one point, and so four corresponding planes, say \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\beta_{3}\), meet at that point.}''

\end{Facing}

\begin{Facing}
IV. ``\Sp{If \(\mathrm{n}\) points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) move, in order, along \(\mathrm{n}\) arbitrary fixed straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) that pass through the same point, and if the \(\mathrm{n}-1\) straight lines (\(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\)) through the pairs of points \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\) rotate, in order, about \(\mathrm{n}-1\) fixed points (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-2}\)), then the straight line through any two of those points (\(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) \(\ldots\)) rotates about a fixed point.}''

\Across
IV. ``\Sp{If \(\mathrm{n}\) planes \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\) rotate, in order, about \(\mathrm{n}\) arbitrary fixed straight lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) that lie in one plane, and if the \(\mathrm{n}-1\) lines of intersection (\(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\)) of the pairs of planes \(\alpha\) and \(\alpha_{1}\), \(\alpha_{1}\) and \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-2}\) and \(\alpha_{\mathrm{n}-1}\) move, in order, in \(\mathrm{n}-1\) fixed planes (\(\mathrm{B}\), \(\mathrm{B}_{1}\), \(\mathrm{B}_{2}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-2}\)), then the line of intersection of any two of those planes (\(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\)) moves in a fixed plane.}''

\end{Facing}

The porism of \Name{Pappus} mentioned above (\Go{en-I19-s22}{§ 22}) is contained in the preceding theorem (IV, left) as a special case: the porism imposes the restriction that the given straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) lie in one plane.

The following problem, which includes the one above (\Go{en-I19-s25}{§ 25}) as a special case, may serve as a further example:

V. ``\Sp{If any \(\mathrm{n}\) straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) are given in space that form a skew \(\mathrm{n}\)-gon (or \(\mathrm{n}\)-side)} (that is, \Sp{each cuts the next and the last cuts the first), and if a point is given in each plane determined by two successive lines, making \(\mathrm{n}\) points in all (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\)), then another (skew) \(\mathrm{n}\)-gon is to be constructed whose sides pass in order through these} \NFolio{S1}{321}\Sp{points and whose vertices lie in order on those lines.}

The solution of this problem is similar to the one above (\Go{en-I19-s25}{§ 25}), so anyone can carry it out without difficulty. I will only point out that the present problem in general admits two solutions, because the order of the given elements cannot be changed. This restriction on the number of solutions is lifted if the problem is given in the following form:

``\Sp{If \(\mathrm{n}\) arbitrary planes \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) \(\beta_{\mathrm{n}-1}\) are given, and a point in each, hence \(\mathrm{n}\) points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\), then \(\mathrm{n}\) other planes \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\) are to be placed so that they pass in order through the sides of the \(\mathrm{n}\)-gon determined by those points, and so that the \(\mathrm{n}\) lines of intersection of successive planes lie in the given planes.}''

\ShortRule
\Head{\HeadMark{I19-h1712}{First Note. On Projective Forms in a Pencil of Rays in Space}First Note.\NL On Projective Forms in a Pencil of Rays in Space.}
\SecKey{I19-s33}33. To close this chapter, let us look more closely at one particular combination of projective forms, namely of plane pencils of rays and pencils of planes: the combination in which all these forms belong to one pencil of rays in space (\Go{en-I19-s1}{§ 1}, V). That is, in this combination all the plane pencils of rays have one and the same center, and the axes of all the pencils of planes pass through that very point, which is called the center of the pencil of rays in space and is to be denoted by \(\mathfrak{D}\).

Under these circumstances the relations between projective plane pencils of rays and pencils of planes in the same pencil of rays \(\mathfrak{D}\) are obviously analogous throughout to those between projective straight lines and plane pencils of rays in the same plane, which are the subject of the first chapter. For if the pencil of rays \(\mathfrak{D}\) is cut by any plane, which we may call \(\mathrm{E}\), each pencil of planes is cut in a plane pencil of rays, each plane pencil of rays in a straight line, and each ray in a point. All the forms that the section generates in the plane \(\mathrm{E}\) can be taken to lie in perspective with the forms to which they belong in the pencil of rays \(\mathfrak{D}\) (\Go{en-I19-s27}{§ 27}, III). Then, if any two forms in the plane \(\mathrm{E}\) are projective, the corresponding forms in the pencil of rays \(\mathfrak{D}\) will also be projective (\Go{en-I19-s30}{§ 30}, V), and conversely. \NFolio{S1}{322}Hence almost all the laws, properties, theorems, porisms, problems, etc., that hold for projective forms in the plane \(\mathrm{E}\) will also hold in much the same way for the corresponding forms in the pencil of rays \(\mathfrak{D}\), with only a few particular properties and circumstances as exceptions.

Thus all the investigations carried out in the first chapter on forms in the plane \(\mathrm{E}\) could be carried out in a corresponding way for the forms in the pencil of rays \(\mathfrak{D}\). But at bottom this investigation would contain nothing essentially new, since, as we have just seen, it can be derived directly from the investigation in the plane \(\mathrm{E}\) or reduced to it. So I will not dwell on it any longer here: it is not at all difficult to find one's way in any case that comes up by following the indications already given. I will only add that the figures in the plane \(\mathrm{E}\) agree in a certain way with the corresponding figures in the pencil of rays \(\mathfrak{D}\). That is, a polygon in \(\mathrm{E}\) corresponds to a solid angle of the same name in \(\mathfrak{D}\): for example, a triangle corresponds to a solid angle with three edges or three faces, a quadrilateral to a solid angle with four edges, etc., and a circle to a cone (of the second degree).

The following problem may serve as a useful example to illustrate what has been said:

``\Sp{If two projective plane pencils of rays \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) lie in perspective in a pencil of rays \(\mathfrak{D}\), so that two corresponding rays \(\mathrm{e}_{1}\), \(\mathrm{e}_{2}\) coincide} (\Go{en-I19-s28}{§ 28}), \Sp{and if we imagine one pencil of rays fixed while the other moves around the common ray, the question is what surface the axis of projection \(\mathfrak{A}\)} (that is, the axis of the pencil of planes in which both pencils of rays \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) lie (\Go{en-I19-s28}{§ 28})) \Sp{describes.}''

Imagine a plane \(\mathrm{E}\) perpendicular to the common ray \(\mathrm{e}_{1}\mathrm{e}_{2}\). It will cut the plane pencils of rays \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) in two straight lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) that lie in perspective with one another (as in \Go{en-fig-I19.7}{Fig. 7}, say, if we write \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) in place of \(\mathrm{A}\), \(\mathrm{A}_{1}\) in that figure), and the point \(\mathfrak{B}\) where it cuts the axis of projection \(\mathfrak{A}\) is the point of projection of the straight lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\). Now if one of the pencils of rays, say \(\mathfrak{B}_{2}\), is moved as indicated, its straight line \(\mathrm{A}_{2}\) will turn in the plane \(\mathrm{E}\) about the common point of intersection \(\mathfrak{e}_{1}\mathfrak{e}_{2}\) of the lines, and the point of projection \(\mathfrak{B}\) will move along a certain circle whose center is \(\mathfrak{r}\) (\Go{en-I19-s15}{§ 15}). Hence the axis of projection \(\mathfrak{A}\) will describe a conical surface \(\mathfrak{D}\) of the second degree passing through that circle. This cone is oblique, since the \NFolio{S1}{323}perpendicular \(\mathrm{e}_{1}\mathrm{e}_{2}\) dropped from the vertex \(\mathfrak{D}\) to the plane \(\mathrm{E}\) of the circle does not meet the center (\(\mathfrak{r}\)) of the circle. ``\Sp{Thus the axis of projection \(\mathfrak{A}\) describes an oblique conical surface that is cut in a circle by every plane perpendicular to the common ray \(\mathrm{e}_{1}\mathrm{e}_{2}\) of the pencils of rays \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\).}''

\Head{\HeadMark{I19-h1719}{Second Note. On Projective Forms on a Spherical Surface}Second Note.\NL On Projective Forms on a Spherical Surface.}
\SecKey{I19-s34}34. Imagine a spherical surface \(\mathrm{K}\) whose center is the center \(\mathfrak{D}\) of the pencil of rays in space that we took as our starting point above (\Go{en-I19-s33}{§ 33}). The forms in the pencil of rays \(\mathfrak{D}\) cut this surface as follows: each ray (\(\mathrm{a}\), \(\mathrm{b}\), \(\ldots\)) cuts it in a \Sp{point} (\(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\)); each plane pencil of rays \(\mathfrak{B}\) in a \Sp{great circle} (largest circle) \(\mathrm{H}\), whose points correspond to the rays of the pencil and whose segments (arcs) correspond to its angles; and a pencil of planes \(\mathfrak{A}\) in a \Sp{spherical pencil of rays} \(\mathfrak{B}\), that is, in infinitely many great circles. These circles correspond to the planes of the pencil of planes, their angles correspond to the angles between those planes, and they all pass through the same point \(\mathfrak{B}\) (the point of intersection of the axis \(\mathfrak{A}\)), which is to be called the \Sp{center} of the spherical pencil of rays. Now if any two forms (\(\mathrm{H}\) and \(\mathfrak{B}\), or \(\mathrm{H}\) and \(\mathrm{H}_{1}\), or \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\)) on the spherical surface \(\mathrm{K}\) are also called \Sp{projective} when their corresponding forms (\(\mathfrak{B}\) and \(\mathfrak{A}\), or \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\), or \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\)) in the pencil of rays \(\mathfrak{D}\) are projective, it follows at once from this definition that the most essential projective relations that hold between the forms in the pencil of rays \(\mathfrak{D}\) (or between the forms in the plane \(\mathrm{E}\) (\Go{en-I19-s33}{§ 33})) must also hold between the forms on the spherical surface \(\mathrm{K}\).

As we see, then, the considerations on the spherical surface \(\mathrm{K}\) have nothing new of their own; they are only a particular restriction of the considerations in the pencil of rays \(\mathfrak{D}\). In general, investigations on the spherical surface seldom have the importance that a superficial view inclines us to attach to them. For they can often be derived from corresponding investigations in the pencil of rays \(\mathfrak{D}\) or in the plane \(\mathrm{E}\), and many of them could then be transferred in much the same way to other curved surfaces. I will discuss later how, in general, operations (constructions) can be carried out on the spherical surface. We can take the spherical surface alone as the field of operations, or we can carry out the corresponding operations in the pencil of rays \(\mathfrak{D}\) or in any plane \(\mathrm{E}\) and then transfer them to the spherical surface \(\mathrm{K}\). If we were to start the construction \NFolio{S1}{324}on the spherical surface \(\mathrm{K}\), we could conversely transfer the results to the pencil of rays \(\mathfrak{D}\) or to the plane \(\mathrm{E}\), though that may not be the most suitable course.

As for projective forms on the spherical surface, I will only add that few of the properties demonstrated in the first chapter for projective forms in the plane fail to occur in a corresponding way here. Among the exceptions are, for example, the parallelism of straight lines and their infinitely distant points. The properties founded on the projective relation, by contrast, occur in much the same way as in the plane \(\mathrm{E}\) or in the pencil of rays \(\mathfrak{D}\). For the segments (arcs) of a great circle \(\mathrm{H}\) are obviously just the measures of their corresponding (opposite) angles in the associated plane pencil of rays \(\mathfrak{B}\), and the angles that the rays of a spherical pencil of rays \(\mathfrak{B}\) make with one another are obviously the very angles made by the corresponding planes in the associated pencil of planes \(\mathfrak{A}\). Hence equality of ratios must also hold for projective forms on the spherical surface if we use the sines of the arcs for great circles and the sines of the angles between the rays for pencils of rays (\(\mathfrak{B}\)). Hence the following, for example: ``\Sp{1) In two projective great circles \(\mathrm{H}\), \(\mathrm{H}_{1}\) there are two corresponding segments (arcs) that are quadrants; 2) in two projective spherical pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) there are two corresponding right angles; and 3) in a great circle \(\mathrm{H}\) and a pencil of rays \(\mathfrak{B}\) that are projective there are a quadrant and a right angle that correspond; and for these distinctive elements the same law holds as for projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in the plane} (\Go{en-I19-s12}{§ 12}, I, \(\delta\), \(\delta_{1}\)), \Sp{or as for projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\)} (\Go{en-I19-s30}{§ 30}, VI).'' Further, for projective spherical forms we must distinguish \Sp{perspective} and \Sp{oblique} positions. In the former, two great circles have a \Sp{point of projection}, and two pencils of rays have a \Sp{perspective intersection}. The example above (\Go{en-I19-s33}{§ 33}) gives the following theorem: ``\Sp{If two projective great circles \(\mathrm{H}\), \(\mathrm{H}_{1}\) lie in perspective, and if one remains fixed while the other moves around their common point of intersection, the point of projection moves along a spherical conic section} (that is, the intersection of a cone of the second degree whose vertex lies at the center of the sphere with the spherical surface).'' --- If two projective spherical forms of the same kind (\(\mathrm{H}\) and \(\mathrm{H}_{1}\), or \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\)) are laid one on the other, we find \NFolio{S1}{325}circumstances like those in the corresponding investigations in \Go{en-I19-s16}{§ 16} and \Go{en-I19-s31}{§ 31}, III. A corresponding problem can also be posed and solved in much the same simple way (using a circle or any spherical conic section) as in \Go{en-I19-s17}{§ 17}, and it can then be applied just as fruitfully as the problem there is in the investigations that follow it, etc.

\ShortRule
\Head{\HeadMark{I19-h1724}{Chapter Three. Generation by Projective Forms of Lines of the Second Order and of Surfaces of the Second Order Made of Straight Lines}Chapter Three.\NL Generation by Projective Forms of Lines of the Second Order and of Surfaces of the Second Order Made of Straight Lines.}
\SecKey{I19-s35}35. In the preceding investigation of projective forms, I deliberately left aside a closer study of the laws that govern, when the forms lie obliquely, the projecting rays of two straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-I19-s9}{§ 9}, I); the intersections of corresponding pairs of rays of two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), or the planes determined by corresponding pairs of rays (when \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lie in the pencil of rays \(\mathfrak{D}\) (\Go{en-I19-s33}{§ 33})); and the lines of intersection of corresponding pairs of planes of two pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) (\Go{en-I19-s31}{§ 31}). We will take up that investigation now. As we will see, it leads to the most interesting and fruitful properties of lines of the second order, or the so-called conic sections, from which almost all their other properties can be developed as one comprehensive whole, in a way that is surprisingly simple and easy to see. For it shows how conic sections necessarily arise from the fundamental forms of geometry, and in doing so reveals a very remarkable double generation of them by projective forms. In the same way it shows a double generation of surfaces of the second degree made of straight lines, that is, of all those surfaces of the second degree that contain straight lines (that is, cone, cylinder, simple hyperboloid, hyperbolic paraboloid, pair of planes).

When we consider the acumen with which mathematicians in earlier and more recent times have investigated conic sections, and the almost countless properties they have discovered in them, it is indeed striking that the properties just mentioned could remain hidden for so long. For almost all the known properties (together with many new ones), as we will see, come from them as if cast in one piece; indeed, they lay open, as it were, the inner nature of conic sections before our eyes. For although there are known \NFolio{S1}{326}properties close to the ones I have mentioned, to my knowledge the latter are nowhere explicitly stated. In no case was their importance recognized---the importance they take on in the present development, which raises them to fundamental theorems. Besides, it was not even those known properties that led me to these.

Since the aim here is to consider projective forms, conic sections cannot yet be investigated here as fully as they easily could be with the help of the properties just mentioned. Instead I will confine myself to a few developments that either follow necessarily from the course of the investigation of those forms or will be useful in investigating them later. Once the investigation of projective forms is complete, conic sections will be investigated comprehensively on the basis of their generation by projective forms, as described above. The forms will then serve only as subordinate aids, and the investigation is to justify the preceding claims.

\Head{\HeadMark{I19-h1728}{Intersection of a Plane and a Conical Surface}Intersection of a Plane and a Conical Surface.}
\SecKey{I19-s36}36. I will begin by briefly considering conic sections proper, as we see them directly in the cone, and drawing particular attention to a few features that matter a great deal for their synthetic investigation. I must only point out that, strictly speaking, this discussion belongs in the second part (the next installment), where it will be carried out in a broader setting.

Imagine all the rays \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) of a pencil of rays \(\mathfrak{D}\) that pass through any circle \(\mathrm{K}\), as, for example, in \Go{en-fig-I19.36}{Fig. 36}, where the paper is to represent the plane \(\mathrm{E}\) of the circle and the point \(\mathfrak{D}\) is to lie above it (\Go{en-I19-s34}{§ 34}). The surface filled by these rays is called a \Sp{conical surface}; and because, like the circle, it can be cut by any straight line in at most two points, it is accordingly called a \Sp{conical surface of the second degree}. If we imagine the rays (or edges) not bounded by the circle \(\mathrm{K}\) and the point \(\mathfrak{D}\) but extending without limit, we see that the conical surface consists of two equal parts \(\mathrm{M}\), \(\mathrm{M}_{1}\) whose apexes meet at the point \(\mathfrak{D}\), so that this point is called the ``\Sp{center}'' of the cone or conical surface (\Name{Biot}). Further, any plane that passes through the center \(\mathfrak{D}\) and through any tangent \(\mathrm{A}\) to the circle is called a \Sp{tangent plane} \NFolio{S1}{327}(a plane that touches), because only a single ray of the conical surface lies in it, namely the one that passes through the point of contact \(\mathfrak{B}\) of that tangent. Now the figure in which any plane intersects the conical surface, that is, the set of all the points the plane has in common with the surface, is called a \Sp{conic section}. We can readily grasp and survey what all the sections of a cone have in common and what is special or distinctive about them if we first investigate the sections made by planes passing through the center \(\mathfrak{D}\). There are three essentially different ways in which such a plane can meet the cone:

\Figs{\OneFig{I19.36}{36}}
a) \Sp{No} ray of the conical surface lies in the plane; all are cut by it at the point \(\mathfrak{D}\). This case includes, then, every plane that neither cuts nor touches the circle \(\mathrm{K}\). The two parts \(\mathrm{M}\), \(\mathrm{M}_{1}\) of the cone lie on opposite sides of every such plane.

b) \Sp{One} ray of the conical surface lies in the plane, and the plane cuts all the others at the point \(\mathfrak{D}\). This case includes all the so-called tangent planes of the cone, that is, every plane drawn through a tangent to the circle \(\mathrm{K}\). The parts \(\mathrm{M}\), \(\mathrm{M}_{1}\) of the cone lie on alternate sides of every such plane.

c) \Sp{Two} rays of the conical surface lie in the plane, and all the others are cut by it at the point \(\mathfrak{D}\). This case includes every plane that cuts the circle \(\mathrm{K}\). Every such plane splits each part \(\mathrm{M}\), \(\mathrm{M}_{1}\) of the cone into two portions, so that on each side of the plane there are two portions in which, taken together, all the rays that the plane cuts occur.

Now every other plane in space that does not pass through the center \(\mathfrak{D}\) must necessarily be parallel to one of the planes in the three groups above. So, like that plane, it will either cut \Sp{all} the rays of the conical surface, or, for only \Sp{one} or only \Sp{two} of them, it will \Sp{not} actually cut them but will instead be directed toward their infinitely distant points, that is, be parallel to them. These particular rays are the ones that lie in the parallel plane passing through the center \(\mathfrak{D}\). Hence there are three classes of conic sections:

I. Every plane parallel to any plane in group (a) above cuts all the rays of the conical surface at a finite distance, and cuts only one of the two parts \(\mathrm{M}\), \(\mathrm{M}_{1}\) of the conical surface. The intersection, as it appears directly to the eye, is therefore a closed curve (which entirely bounds a part of the plane). Such a section, or such a \NFolio{S1}{328}line, is called an \Sp{ellipse}. The straight lines in which the cutting plane intersects the tangent planes to the cone are all \Sp{tangents} to the ellipse, which is therefore touched at each of its points by a definite straight line. This class of conic sections includes circles in particular, such as the circle \(\mathrm{K}\) from which we began. It also includes, as limiting cases, the sections made by the planes (a), for which the ellipses reduce to the single point \(\mathfrak{D}\).

II. Every plane parallel to any plane in (b) cuts only one of the two parts \(\mathrm{M}\), \(\mathrm{M}_{1}\) of the conical surface. It meets all the rays at a finite distance except the one along which its parallel plane touches the cone and toward whose infinitely distant point it is directed. Thus, as we can picture it, the section is a curve that bends, with both arms extending to infinity on the same side, making for one and the same \Sp{infinitely distant point}, the point toward which that particular ray is directed. Such a section is called a \Sp{parabola}. The lines of intersection of the cutting plane and the tangent planes to the cone are \Sp{tangents} to the parabola, which is therefore touched at each of its points by a definite straight line. But the tangent plane parallel to the cutting plane is directed toward an \Sp{infinitely distant tangent}, the one belonging to the infinitely distant point of the parabola.

The sections made by the planes in (b) belong here as limiting cases: in them the parabolas reduce to the individual rays of the conical surface.

III. Every plane parallel to any plane in group (c) cuts the two portions of the conical surface that lie on the same side of the latter plane as it does. It cuts all the rays of the surface at a finite distance except the two that lie in the parallel plane and toward whose infinitely distant points it is directed. Thus, as we see, the section consists of two curved lines, each with two arms extending to infinity. In each case, the diagonally opposite arms of the two lines tend in opposite directions but toward the same \Sp{infinitely distant point}, the one toward which one of those two particular rays is directed. The two lines are therefore joined through these infinitely distant points, so that they make up only a \NFolio{S1}{329}single line. Such a line is called a \Sp{hyperbola}. Each tangent plane to the cone generates a \Sp{tangent} to the hyperbola, which is therefore touched at each of its points by a definite straight line. The two planes that touch the cone along those two particular rays generate the tangents belonging to the infinitely distant points of the hyperbola. These tangents themselves are at a \Sp{finite} distance, and because of their special property they are called \Sp{asymptotes} of the hyperbola.

The sections made by the planes in (c) belong here as limiting cases: in them the hyperbola reduces to two straight lines, two rays of the conical surface.

These (I, II, III) are the three kinds of conic sections. In considering them synthetically, the facts ``\Sp{that the ellipse has no infinitely distant point, the parabola one, and the hyperbola two, and that only the parabola has an infinitely distant tangent}'' \Sp{should be kept firmly in mind as simple distinguishing features.}

It now follows from the note above (\Go{en-I19-s33}{§ 33}) that if properties of any conic section arise from projective forms, those properties must also hold in a corresponding way for the conical surface and hence for every other conic section. Thus if, for example, one conic section can be generated by projective forms, then the conical surface and every other conic section must also arise from projective forms, and conversely. So in investigating such properties we can often confine ourselves to the circle, the best-known and simplest conic section (apart from the limiting cases mentioned). It is easy to handle, and the investigation that follows will serve as an example.

\Head{\HeadMark{I19-h1742}{Generation of Conic Sections and the Conical Surface by Projective Forms}Generation of Conic Sections and the Conical Surface by Projective Forms.}
\SecKey{I19-s37}37. Properties of the circle known from elementary geometry show almost at once how it is generated by projective forms, as follows:

If from any two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of a circle \(\mathfrak{M}\) (\Go{en-fig-I19.37}{Fig. 37}) we draw to all its other points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\); \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\), these rays form equal angles, each pair of angles standing on the same arc. Specifically, for the angles we have
\[(\mathrm{ab}) = (\mathrm{a}_{1}\mathrm{b}_{1}), \quad (\mathrm{ac}) = (\mathrm{a}_{1}\mathrm{c}_{1}), \quad (\mathrm{bc}) = (\mathrm{b}_{1}\mathrm{c}_{1}), \quad \ldots.\]
Consequently, the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) so formed are, for the correspondence given by \NFolio{S1}{330}the pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\ldots\), \Sp{projectively equal} (\Go{en-I19-s13}{§ 13}, II). Imagine, say, that the point \(\mathfrak{a}\) can move, and let it approach the point \(\mathfrak{B}\) until it finally meets it, as at \(\mathfrak{e}\). Then one of the rays belonging to it, \(\mathrm{e}\), must necessarily touch the circle. Likewise, for the point \(\mathfrak{d}\) that coincides with \(\mathfrak{B}_{1}\), one of the rays belonging to it, \(\mathrm{d}_{1}\), will touch the circle. Thus the rays \(\mathrm{e}\), \(\mathrm{d}_{1}\) corresponding to the coincident rays \(\mathrm{e}_{1}\), \(\mathrm{d}\) touch the circle at \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)\Fn{This also agrees with the fact that the angles the corresponding pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\ldots\) make with one another at the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\ldots\) are all equal, namely equal to the angles the chord \(\mathfrak{ed}\) makes with the tangents at its endpoints.}. The pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are therefore in an \Sp{oblique position} (\Go{en-I19-s14}{§ 14}), and, as we see, they are \Sp{in like position}\Fn{This detail is essential, for if the same pencils of rays are in an oblique position and are \Sp{in unlike position}, then instead of generating the circle as above they generate the equilateral hyperbola, as we will see in due course.} (\Go{en-I19-s13}{§ 13}, II).

\Figs{\OneFig{I19.37}{37}}
If, on the other hand, \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-fig-I19.38}{Fig. 38}) are any two tangents to a circle \(\mathfrak{M}\), and \(\mathrm{q}\), \(\mathrm{r}\) are the parallel tangents to the same circle, which meet the first two crosswise at the points \(\mathfrak{r}\), \(\mathfrak{q}_{1}\), then, as is easy to see, the straight line \(\mathfrak{rq}_{1}\) is bisected by the center \(\mathfrak{M}\) of the circle, so that \(\mathfrak{Mr} = \mathfrak{Mq}_{1}\); the segments satisfy \(\mathfrak{rd} = \mathfrak{dq}_{1}\) and the angles satisfy \(\alpha = \alpha_{1}\). Now let \(\mathrm{a}\) be any other tangent, cutting the first two \(\mathrm{A}\), \(\mathrm{A}_{1}\) at the points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\). If we join these points to the center \(\mathfrak{M}\) of the circle by the straight lines \(\mathfrak{Ma}\), \(\mathfrak{Ma}_{1}\), the angle \(\mathfrak{aMa}_{1}\) remains the same size however the tangent \(\mathrm{a}\) changes its position: the angle (or its supplementary angle for tangents such as \(\mathrm{b}\)) is always \(= \alpha = \alpha_{1}\)\Fn{For in the triangle \(\mathfrak{aMa}_{1}\) we have \(\beta + \gamma + \alpha_{2} = 2\mathrm{R}\), and in the quadrilateral \(\mathfrak{arq}_{1}\mathfrak{a}_{1}\) we have \(2\beta + 2\gamma + \alpha + \alpha_{1} = 4\mathrm{R}\). Hence \(2\alpha_{2} = \alpha + \alpha_{1}\), and since \(\alpha = \alpha_{1}\), we have \(\alpha_{2} = \alpha = \alpha_{1}\).}, and the angles also satisfy \(\beta = \beta\) and \(\gamma = \gamma\). The triangles \(\mathfrak{aMa}_{1}\), \(\mathfrak{arM}\), \(\mathfrak{Mq}_{1}\mathfrak{a}_{1}\) are therefore similar because their angles are equal, so that from the last two we have
\[\mathfrak{ar}:\mathfrak{rM} = \mathfrak{Mq}_{1}:\mathfrak{q}_{1}\mathfrak{a}_{1},\]
or
\[\mathfrak{ar}\cdot \mathfrak{a}_{1}\mathfrak{q}_{1} = \mathfrak{Mr}\cdot \mathfrak{Mq}_{1} = \mathfrak{Mr}^{2} = \mathfrak{Mq}_{1}^{2};\]
that is, the rectangle \(\mathfrak{ar}\cdot \mathfrak{a}_{1}\mathfrak{q}_{1}\) contained by the distances from the points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), where any tangent \(\mathrm{a}\) cuts the two fixed tangents \(\mathrm{A}\), \(\mathrm{A}_{1}\), to the intersections \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) of the parallel tangents \(\mathrm{r}\), \(\mathrm{q}\) has constant area\Fn{\Name{Brianchon} proved this theorem for all conic sections (\emph{Memoire sur les lignes du second ordre}\Qm{27}, XXVIII. p. 27); later (\Go{en-I19-s40}{§ 40}, I) it follows immediately.}\Qt{27}{``Memoir on Lines of the Second Order''}, equal to the square on \(\mathfrak{Mr}\) or \(\mathfrak{Mq}_{1}\). This shows the projective relation between the tangents \NFolio{S1}{331}\(\mathrm{A}\), \(\mathrm{A}_{1}\) for the pairs of points \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\ldots\), where the remaining tangents \(\mathrm{a}\), \(\mathrm{b}\), \(\ldots\) cut them (\Go{en-I19-s12}{§ 12}, I), so that the latter are the projecting rays and, in particular, \(\mathrm{r}\), \(\mathrm{q}\) are the parallel rays, as their notation already suggests (\Go{en-I19-s9}{§ 9}, I). Imagine the tangent \(\mathrm{a}\) moving so that the point \(\mathfrak{a}\) approaches the point of intersection \(\mathfrak{d}\) of the fixed tangents \(\mathrm{A}\), \(\mathrm{A}_{1}\). At the same time its corresponding point \(\mathfrak{a}_{1}\) will approach the point of contact \(\mathfrak{d}_{1}\) of the tangent \(\mathrm{A}_{1}\), in such a way that when \(\mathfrak{a}\) meets \(\mathfrak{d}\), \(\mathfrak{a}_{1}\) also coincides with \(\mathfrak{d}_{1}\). Likewise it follows that the point \(\mathfrak{e}_{1}\) corresponding to the point of contact \(\mathfrak{e}\) of the tangent \(\mathrm{A}\) lies at the intersection of the tangents \(\mathrm{A}\), \(\mathrm{A}_{1}\)\Fn{This can also be proved as follows. Draw the straight line \(\mathfrak{Md}\); then from the similar right-angled triangles \(\mathfrak{rMd}\), \(\mathfrak{reM}\) we have \(\mathfrak{re}\cdot \mathfrak{rd} = \mathfrak{rM}\cdot \mathfrak{rM}\), and since \(\mathfrak{rd} = \mathfrak{q}_{1}\mathfrak{e}_{1}\), we also have \(\mathfrak{re}\cdot \mathfrak{q}_{1}\mathfrak{e}_{1} = \mathfrak{rM}\cdot \mathfrak{rM}\). Thus, as we see, \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) satisfy the condition above for two corresponding points.}.

\Figs{\OneFig{I19.38}{38}}
The two preceding investigations thus give the following theorems:

\begin{Facing}
``\Sp{Any two tangents (\(\mathrm{A}\), \(\mathrm{A}_{1}\)) to a circle are projective for the corresponding pairs of points in which the other tangents cut them. Specifically, the points \(\mathfrak{d}\), \(\mathfrak{e}_{1}\) that coincide at their intersection correspond to the points of contact \(\mathfrak{d}_{1}\), \(\mathfrak{e}\), each on the other tangent.}''

\Across
``\Sp{Any two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of a circle are the centers of two projective pencils of rays whose corresponding rays meet at the other points of the circle. Specifically, the coincident rays \(\mathrm{d}\), \(\mathrm{e}_{1}\) correspond to the tangents \(\mathrm{d}_{1}\), \(\mathrm{e}\), each at the other of those two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).}''

\end{Facing}

\SecKey{I19-s38}38. As already noted above (\Go{en-I19-s36}{§ 36}, end), corresponding theorems for the cone of the second degree and its other sections follow immediately from the theorems just established for the circle (\Go{en-I19-s37}{§ 37}). For if the tangents to the circle \(\mathrm{K}\) (\Go{en-fig-I19.36}{Fig. 36}) are projective, then the plane pencils of rays that belong to them in the pencil of rays \(\mathfrak{D}\), whose planes touch the cone \(\mathfrak{D}\) belonging to the circle, are also projective with one another (\Go{en-I19-s33}{§ 33}). And if the pencils of rays for the circle are projective, then the pencils of planes that belong to them in the cone are also projective with one another. So we have at once the following theorems:

\begin{Facing}
I. ``\Sp{In any two tangent planes to a cone of the second degree there are two} \NFolio{S1}{332}\Sp{projective plane pencils of rays whose pairs of corresponding rays lie in the other tangent planes. In particular, the rays (\(\mathrm{d}\), \(\mathrm{e}_{1}\)) that coincide in the intersection of those planes correspond to the rays (\(\mathrm{d}_{1}\), \(\mathrm{e}\)) along which they touch the cone.}''

\Across
I. ``\Sp{Any two rays of a conical surface of the second degree are the axes of two projective \NFolioR{S1}{332}pencils of planes whose pairs of corresponding planes meet along the other rays. In particular, the planes (\(\delta\), \(\varepsilon_{1}\)) that coincide in the plane of those rays correspond to the planes (\(\delta_{1}\), \(\varepsilon\)) that touch the cone along them.}''

\end{Facing}

\Center{And conversely:}
\begin{Facing}
II. ``\Sp{Any two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying obliquely in the same pencil of rays \(\mathfrak{D}\) generate a cone of the second degree that touches their planes,} that is, \Sp{the planes determined by the pairs of corresponding rays, together with the planes of the pencils of rays, are all the tangent planes of a particular cone of the second degree. Specifically, it touches the planes of the pencils of rays along the rays (\(\mathrm{d}_{1}\), \(\mathrm{e}\)) whose corresponding rays (\(\mathrm{d}\), \(\mathrm{e}_{1}\)) coincide in their intersection.}''

\Across
II. ``\Sp{Any two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) lying obliquely in the same pencil of rays \(\mathfrak{D}\) generate a cone of the second degree that passes through their axes,} that is, \Sp{the lines of intersection of the pairs of corresponding planes, together with the axes of the pencils of planes, are all the rays of a particular cone of the second degree. Specifically, it is touched along those axes (\(\mathfrak{A}\), \(\mathfrak{A}_{1}\)) by the planes (\(\delta_{1}\), \(\varepsilon\)) whose corresponding planes coincide in the plane determined by those axes.}''

\end{Facing}

Now if two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lie in any two tangent planes to the cone, an arbitrary plane \(\mathrm{E}\) cuts them in two projective straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\); and if two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) lie in the cone, that same plane \(\mathrm{E}\) cuts them in two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-I19-s33}{§ 33}). Hence, as noted above, we have the following remarkable theorems for all conic sections:

\begin{Facing}
III. ``\Sp{Any two tangents \(\mathrm{A}\), \(\mathrm{A}_{1}\) to a conic section are projective for the pairs of points in which the other} \NFolio{S1}{333}\Sp{tangents cut them. Specifically, the points (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\)) that coincide at their intersection correspond to the points of contact (\(\mathfrak{d}_{1}\), \(\mathfrak{e}\)), each on the other tangent.}''

\Across
III ``\Sp{Any two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of a conic section are the centers of two projective plane pencils of rays, \NFolioR{S1}{333}whose corresponding rays meet at its other points. Specifically, the coincident rays (\(\mathrm{d}\), \(\mathrm{e}_{1}\)) correspond to the tangents (\(\mathrm{d}_{1}\), \(\mathrm{e}\)), each at the center of the other pencil (\(\mathfrak{B}_{1}\), \(\mathfrak{B}\)).}''

\end{Facing}

\Center{And conversely:}
\begin{Facing}
IV. ``\Sp{Any two projective straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying obliquely in a plane generate a conic section that touches them,} that is, \Sp{they and all their projecting rays make up all the tangents to a particular conic section. Specifically, it touches the lines at the points (\(\mathfrak{e}\), \(\mathfrak{d}_{1}\)) whose corresponding points (\(\mathfrak{e}_{1}\), \(\mathfrak{d}\)) coincide at their intersection.}''

\Across
IV. ``\Sp{Any two projective (plane) pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying obliquely in a plane generate a conic section that passes through their centers,} that is, \Sp{the centers and the intersections of the pairs of corresponding rays make up all the points of a particular conic section. Specifically, it is touched at those centers by the rays (\(\mathrm{e}\), \(\mathrm{d}_{1}\)) whose corresponding rays (\(\mathrm{e}_{1}\), \(\mathrm{d}\)) coincide.}''

\end{Facing}

It hardly needs saying that, by the second note above (\Go{en-I19-s34}{§ 34}), corresponding theorems hold for projective forms on the spherical surface.

\SecKey{I19-s39}39. The new theorems just established for the cone of the second degree and its sections (\Go{en-I19-s38}{§ 38}) are more important to the investigation of these figures than any of the theorems about them known so far. They are the real, true fundamental theorems: they are so comprehensive that almost all the other properties of these figures follow from them in the easiest and clearest way, and the method of deriving those properties from them surpasses every previous way of investigating the figures in simplicity and convenience. Though I am reserving a detailed investigation of these figures for later, I cannot help drawing here a few of the most immediate consequences from that main source. They may serve as a small sample to bear out the claim I have just made.

As for how the present investigation is to proceed, I will first call attention to some special circumstances and limiting cases of the theorems just mentioned. Then \NFolio{S1}{334}I will develop in brief outline some essential properties of conic sections (and of the cone) that will be useful in later investigations of projective forms, as well as some porisms drawn from them. After that we will return to the main subject itself and investigate what is generated by projective forms lying in arbitrary positions in space.

\Head{\HeadMark{I19-h1764}{Special Cases}Special Cases.}
\SecKey{I19-s40}40. In connection with the theorems above (\Go{en-I19-s38}{§ 38}, II and IV), the first questions still to be answered are these: What different shapes can the figures generated take? How can we tell to which class (\Go{en-I19-s36}{§ 36}) the conic section generated by two projective forms belongs, and can the same two forms generate a conic section of a different kind if placed differently? For some cases the answer to these questions follows directly from earlier theorems; for the rest it will follow later. What can be said at once about these questions is the following.

I. Since two projectively similar straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) have an infinitely distant projecting ray, and conversely are similar if their infinitely distant points correspond or if they have an infinitely distant projecting ray (\Go{en-I19-s13}{§ 13}, I), and since of the conic sections only the parabola has an infinitely distant tangent (\Go{en-I19-s36}{§ 36}, II), it follows (\Go{en-I19-s38}{§ 38}, IV):

``\Sp{That two projectively similar straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying obliquely in a plane generate a parabola.}'' And conversely:

``\Sp{That any two tangents to a parabola are cut in a projectively similar way by all its other tangents.}''

The latter theorem, put in other words, is generally known. Since there are no parallel rays for two projectively similar straight lines (\Go{en-I19-s13}{§ 13}, I), it follows further: ``\Sp{That no two tangents to a parabola that are not infinitely distant can be parallel.}'' (The infinitely distant tangent can be considered parallel to every other tangent.)

Thus any two projective straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) that are not similar can \Sp{never} generate a parabola, but the very same two straight lines can generate both ellipses and hyperbolas, depending on which points (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\)) coincide at their intersection; this will be considered later. The angle the straight lines make with each other therefore has no effect on the kind of conic section, but only on its particular shape; for example, there is a system of pairs of points such \NFolio{S1}{335}that, if the points of one of the pairs are brought together at the intersection of the straight lines, the lines then generate a circle at a certain angle. If, in particular, the intersections \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) of the parallel rays, that is, the points whose corresponding points \(\mathfrak{r}_{1}\), \(\mathfrak{q}\) are infinitely distant, are brought together at the intersection of the straight lines, the conic section is evidently a hyperbola and the straight lines are its asymptotes (\Go{en-I19-s36}{§ 36}, III and \Go{en-I19-s38}{§ 38}, IV). Hence the familiar properties of the hyperbola follow at once: ``\Sp{That the rectangle contained by the segments \(\mathfrak{ra}\), \(\mathfrak{q}_{1}\mathfrak{a}_{1}\), or \(\mathfrak{rb}\), \(\mathfrak{q}_{1}\mathfrak{b}_{1}\), \(\ldots\), which any tangent \(\mathrm{a}\), or \(\mathrm{b}\), \(\ldots\), cuts off on the asymptotes (\(\mathrm{A}\), \(\mathrm{A}_{1}\)), has a constant magnitude} (\Go{en-I19-s12}{§ 12});'' ``\Sp{that the area of the triangle \(\mathfrak{raa}_{1}\), which the tangent encloses with the asymptotes, is therefore also constant,}'' and other properties that will be listed in full later.

Since the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in the present case (where they are not similar) have parallel rays \(\mathrm{r}\), \(\mathrm{q}\), it follows:

``\Sp{That for the ellipse as well as for the hyperbola the tangents are parallel in pairs}''\Fn{This property also follows easily from the consideration of the cone above (\Go{en-I19-s36}{§ 36}), as we will see in the second part.}.

Here \Name{Brianchon}'s theorem concerning the intersections \(\mathfrak{r}\), \(\mathfrak{q}_{1}\) of the parallel rays, mentioned in the footnote above (\Go{en-I19-s37}{§ 37}), also follows at once, as is easy to see.

If we watch the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) as they pass gradually from oblique to perspective position, we see that the conic section ultimately passes into the straight line (\(\mathrm{ee}_{1}\)) joining the resulting point of projection \(\mathfrak{B}\) to the intersection (\(\mathfrak{ee}_{1}\)) of the straight lines. The ellipse passes into the portion bounded by the points (\(\mathfrak{ee}_{1}\)), \(\mathfrak{B}\), the hyperbola into the other two (infinite) portions, and the parabola, whose point of projection \(\mathfrak{B}\) goes to infinity (\Go{en-I19-s13}{§ 13}, I), into one half of the straight line (\(\mathrm{ee}_{1}\)) divided by the point (\(\mathfrak{ee}_{1}\)).

II. Just as for two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying concentrically in a plane either \Sp{two}, or \Sp{only one}, or \Sp{no} pairs of corresponding rays coincide (\Go{en-I19-s16}{§ 16}, II), so, when the pencils are placed arbitrarily, either \Sp{two}, or \Sp{only one}, or \Sp{no} pairs of corresponding rays will be parallel. For if, starting from the former position, we move one of the pencils so that each ray moves parallel to itself, we get the latter position, and the pairs of corresponding rays that coincided before will then be parallel. But if two corresponding rays are parallel, that shows that the conic section generated has an infinitely \NFolio{S1}{336}distant point toward which they are directed. Thus in general the same two pencils can generate conic sections of all three kinds, depending on how they are oriented relative to each other (\Go{en-I19-s36}{§ 36} and \Go{en-I19-s16}{§ 16}, II), as follows:

a) ``\Sp{Two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in like position can generate ellipses, parabolas, or hyperbolas, depending on how they are oriented relative to each other: within a certain range of positions they generate only ellipses; at its two limits, that is, in two particular orientations in which one or the other pair of rays \(\mathrm{g}\), \(\mathrm{g}_{1}\) or \(\mathrm{h}\), \(\mathrm{h}_{1}\) are parallel} (\Go{en-I19-s16}{§ 16}, II), \Sp{they generate parabolas; and beyond those limits they generate only hyperbolas.}'' And

b) ``\Sp{If the pencils are in unlike position, they generate only hyperbolas.}''

If the pencils generate a hyperbola, the two pairs of parallel corresponding rays must be parallel to its asymptotes, since they and the asymptotes are directed toward the same infinitely distant points. And since the hyperbola is called \Sp{equilateral} if the asymptotes are at right angles to each other, it follows: ``\Sp{That in both the preceding cases} (a, b) \Sp{the pencils generate an equilateral hyperbola if they are oriented relative to each other so that the sides} (\(\mathrm{s}\) and \(\mathrm{s}_{1}\), \(\mathrm{t}\) and \(\mathrm{t}_{1}\)) \Sp{of the corresponding right angles} (\Go{en-I19-s9}{§ 9}, II) \Sp{are parallel.}''

If in particular the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are \Sp{equal}, they generate a circle in case (a) (\Go{en-I19-s37}{§ 37}) and an equilateral hyperbola in case (b).

If we let the arbitrary pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) pass gradually into perspective position by making two parallel corresponding rays coincide, which can therefore happen only from a hyperbolic or parabolic position, we see that the conic section ultimately passes into two particular straight lines. One is the resulting perspective intersection \(\mathrm{A}\), and the other is the common ray \(\mathfrak{BB}_{1}\) (passing through both centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)). In the parabolic position these two straight lines become parallel.

If we let the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) pass into concentric position, the hyperbola passes into \Sp{two} straight lines and the parabola into \Sp{one straight line}, namely the lines in which corresponding rays coincide. The ellipse, on the other hand, contracts to the common center (\(\mathfrak{BB}_{1}\)) of the pencils.

III. For the cone in general there are no classes as essentially distinct as there are for its sections (\Go{en-I19-s36}{§ 36}), though there are in one special case; the cone can, in fact, pass into limiting cases and take on a special shape, as follows.

\NFolio{S1}{337}The cone generated by two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) or plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-I19-s38}{§ 38}, II) necessarily changes its shape according to how the forms are oriented relative to each other. It can become rounder or flatter, and if in particular the forms come into perspective position, the cone passes into the following limiting cases: for the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), into \Sp{two planes}, one of which is their perspective intersection \(\mathfrak{B}\) (\Go{en-I19-s31}{§ 31}), while the other is the plane (\(\varepsilon\varepsilon_{1}\)) through both axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) (in this latter plane two corresponding elements \(\varepsilon\), \(\varepsilon_{1}\) coincide); and for the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), into the \Sp{plane} passing through their axis of projection \(\mathrm{A}\) and through the line of intersection (\(\mathrm{ee}_{1}\)) of the planes \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).

If we let the same two pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) gradually change their position until their axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are parallel, all the rays of the cone must become parallel to the axes, so that its center \(\mathfrak{D}\) goes to infinity. In this special case the figure generated is no longer called a cone but a ``\Sp{cylinder},'' specifically a \Sp{cylinder of the second degree}. In this special position of the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), just as with two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in a plane (II), either \Sp{two} or \Sp{only one} or \Sp{no} pairs of corresponding planes can be parallel (\Go{en-I19-s31}{§ 31}, III). The cylindrical surface can thus have either \Sp{two} or \Sp{only one} or \Sp{no} infinitely distant rays, which distinguishes three classes of cylinders from one another, called, in order, \Sp{hyperbolic}, \Sp{parabolic}, and \Sp{elliptic} cylinders. The conditions under which the pencils of planes generate one or another of these three cylinders are quite similar to those above under which the plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) generate one or another of the three conic sections (II). This also holds in the special case where the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are \Sp{equal}, in which case they generate either the so-called \Sp{right} cylinder or the \Sp{equilateral} hyperbolic cylinder.

If the cylinder is cut by any plane \(\mathrm{E}\), the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) that generate it are cut in two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), which must be in the same situation as concerns parallel corresponding rays as the pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are as concerns parallel corresponding planes (since parallel planes are cut by any other plane in parallel straight lines). Thus the plane \(\mathrm{E}\) can cut the first cylinder only in a \Sp{hyperbola}, the second only in a \Sp{parabola}, and the third only in an \Sp{ellipse} (II). If the cutting plane \(\mathrm{E}\) becomes parallel to the rays of the cylindrical surface or to the axes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), the section passes into two such rays. \NFolio{S1}{338}Hence it follows: ``\Sp{that two parallel straight lines can be considered a limiting case of the hyperbola, the parabola, and the ellipse alike.}''

On the other hand, the only plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that can generate the cylinder are the special ones consisting of parallel rays. They behave much like the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) above (I).

The cylinder generated by two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) or by two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (whose rays are parallel) passes, when the forms come into perspective position, into \Sp{two} planes in the first case and into \Sp{one} in the other, just as the cone does above.

\Head{\HeadMark{I19-h1788}{Some Properties of Conic Sections}Some Properties of Conic Sections.}
\SecKey{I19-s41}41. As already mentioned above (\Go{en-I19-s39}{§ 39}), we will now derive a few noteworthy theorems on conic sections in very brief compass from the fundamental theorems above (\Go{en-I19-s38}{§ 38}, III, IV).

I. Since the projective relation between two straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) is determined as soon as any three pairs of corresponding points or any three projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) are given, and since likewise the projective relation between two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) is determined by three pairs of corresponding rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), or by their intersections \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) (\Go{en-I19-s10}{§ 10}, \(\beta\)), we have at once the following theorems (\Go{en-I19-s38}{§ 38}, IV):

\begin{Facing}
``\Sp{Any five tangents} (\(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\)) \Sp{determine a conic section; that is, any five straight lines in a plane can always be touched by one, but by only one, conic section.}''

\Across
``\Sp{Any five points} (\(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\)) \Sp{in a plane determine a conic section; that is, any five points in a plane always lie on one, but on only one, conic section.}''

\end{Facing}

These theorems always hold, whatever the relative position of the five given elements, provided that we also allow the limiting cases into which the conic section can pass (\Go{en-I19-s40}{§ 40}, I, II). Only in the single case where four of the five given straight lines meet at a point, or four of the five given points lie on a straight line, is the conic section not completely determined. How to tell easily what shape or kind of conic section we have in any given case will be shown later.

II. From \Go{en-I19-s24}{§ 24}, III we see how, if any five tangents or any five points of a conic section are given, any \NFolio{S1}{339}other tangents or any other points of it can then be found with the ruler alone.

III. From \Go{en-I19-s18}{§ 18} it follows:

\begin{Facing}
1. ``\Sp{that in general two, and at most two, tangents to a conic section pass through any point in its plane. More precisely, two tangents, only one, or none at all pass through that point according as it lies outside, on, or inside the conic section.}''

\Across
1. ``\Sp{that any straight line in the plane of a conic section cuts it in two points in general, and in at most two. More precisely, the straight line in question can cut the conic section in two points, or meet it in only one point, that is, touch it, or not meet it at all.}''

\end{Facing}

This property of conic sections is why they are called ``\Sp{lines of the second class}''\Fn{\Name{Gergonne} calls a curve to which at most \(\mathrm{n}\) tangents can be drawn from any point a curve of the \(\mathrm{n}\)th class.} and ``\Sp{lines of the second order}.'' These same properties can also be derived from the circle by means of the cone (\Go{en-I19-s36}{§ 36}).

It follows further (\Go{en-I19-s18}{§ 18}):

\begin{Facing}
2. ``\Sp{that when five tangents to a conic section are given without the conic section itself being drawn, one can draw its tangents through any point with the ruler alone, and how to do so, provided that any circle (or other conic section) is given in the same plane.}''

\Across
2. \Sp{that when five points of a conic section are given without the conic section itself being drawn, one can find its points on any straight line with the ruler alone, and how to do so, provided that any circle (or other conic section) is given in the same plane.}''

\end{Facing}

\SecKey{I19-s42}42. I. Since five elements determine a conic section (\Go{en-I19-s41}{§ 41}, I), definite relations must hold among six of its elements. Some of these relations are contained in \Go{en-I19-s24}{§ 24}, I and can be carried over here as follows (\Go{en-I19-s38}{§ 38}, IV):

\begin{Facing}
1. ``\Sp{In every six-side circumscribed about a conic section (that is, whose sides are tangents to the conic section), the three principal diagonals, \NFolio{S1}{340}namely those joining opposite vertices, meet at a point.}''

\Across
1. ``\Sp{In every hexagon inscribed in a conic section (that is, whose vertices lie on the conic section), the three points of intersection} \NFolioR{S1}{340}\Sp{of the pairs of opposite sides always lie on a straight line.}''

\end{Facing}

\Center{And conversely:}
\begin{Facing}
2. ``\Sp{If the three principal diagonals of a six-side meet at a point, its sides are touched by a definite conic section.}''

\Across
2. ``\Sp{If the three intersections of the pairs of opposite sides of a hexagon lie on a straight line, its vertices lie on a conic section.}''

\end{Facing}

The theorem on the right (1) was first published by \Name{Pascal}\Fn{In his \emph{Essai sur les Coniques.}} and the one on the left by \Name{Brianchon}\Fn{In issue XIII of the \emph{Journal de l'Ecole Polytechnique.}}. \Name{Pascal} called the hexagon in question ``\emph{Hexagrammum mysticum.}''\Qm{28}\Qt{28}{``Mystic hexagram.''} In a paper that has been lost, he is said to have based a complete treatment of conic sections on his theorem. Later \Name{Pascal}'s theorem was proved chiefly by \Name{Maclaurin}, \Name{Robert Simson}, and \Name{Carnot}; \Name{Schwab} also gives it, in the appendix to \emph{Euclid's Data}, for the circle in particular. Since \Name{Brianchon} discovered his theorem, the importance of the two theorems for the study of conic sections has been especially clear, and in recent times they have been proved so often and in such different ways that few geometrical theorems have received equal attention. Those who have worked on them include in particular the French mathematicians \Name{Gergonne}, \Name{Poncelet}, \Name{Chasles}, \Name{Sturm}, \Name{Bobillier}, and others, the Belgian \Name{Dandelin}, and the Germans \Name{Möbius} and \Name{Plücker}. The present derivation shows the theorems in a new light: it shows that they are not the true foundation for the investigation of conic sections, but that they and many other properties follow very easily and clearly from a more comprehensive source, namely the relation between projective forms. I first published a substantial extension of the two theorems in vol. XVIII of the \emph{Annales de Mathématiques}\Fn{Cf. \Go{en-f-S1-224}{p. 224} of this edition.}; it will be presented for proof again further below (in the appendix).

The earlier theorems (\Go{en-I19-s23}{§ 23}, III) are limiting cases of the ones just stated, as one will readily see (\Go{en-I19-s40}{§ 40}).

The theorems above (1, 2) can also be understood and stated in another way. Instead of the hexagon in each case, we consider two triangles determined by the same \NFolio{S1}{341}six elements: in place of the circumscribed hexagon, the two triangles of which one has the first, third, and fifth vertices of the hexagon for its vertices and the other the second, fourth, and sixth; and in place of the inscribed hexagon, the two triangles of which one has its first, third, and fifth sides for its sides and the other its second, fourth, and sixth. In these terms the theorems read as follows:

\begin{Facing}
3. ``\Sp{If the three straight lines joining the vertices of two triangles in a plane, taken in pairs in any order, meet at a point, then the other six straight lines joining the vertices of one triangle to those of the other are always touched by a conic section.}'' \Sp{And the converse holds as well.}

\Across
3. ``\Sp{If the three points of intersection of the sides of two trilaterals in a plane, taken in pairs in any order, lie on a straight line, then the other six points of intersection of the sides of one trilateral with those of the other always lie on a conic section.}'' \Sp{And the converse holds as well.}

\end{Facing}

II. The closing remarks in the theorems (\Go{en-I19-s38}{§ 38}, IV) show that the same procedure by which, in the problem above (\Go{en-I19-s24}{§ 24}, III, b, \(\beta\)), we found, for two obliquely placed projective forms (\(\mathrm{A}\), \(\mathrm{A}_{1}\) or \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)), the elements (\(\mathfrak{d}_{1}\), \(\mathfrak{e}\) or \(\mathrm{d}_{1}\), \(\mathrm{e}\)) corresponding to the coincident elements (\(\mathfrak{d}\), \(\mathfrak{e}_{1}\) or \(\mathrm{d}\), \(\mathrm{e}_{1}\)), also gives the following:

\begin{Facing}
``\Sp{when any five tangents to a conic section are given, their points of contact can be found with the ruler alone.}''

\Across
``\Sp{when any five points of a conic section are given, the tangents at those points can be found with the ruler alone.}''

\end{Facing}

This also includes the following familiar theorems:

\begin{Facing}
``\Sp{In every pentagon circumscribed about a conic section, the diagonals joining any two pairs of vertices and the straight line joining the fifth vertex in each case to the point of contact of the opposite side} \NFolio{S1}{342}\Sp{meet at a point.}''

\Across
``\Sp{In every pentagon inscribed in a conic section, the points of intersection of any two pairs of sides and the point of intersection of the fifth side in each case with the tangent at the opposite vertex} \NFolioR{S1}{342}\Sp{always lie on a straight line.}''

\end{Facing}

III. The theorems in \Go{en-I19-s24}{§ 24}, II can be stated again here in other words as follows (\Go{en-I19-s38}{§ 38}, IV):

\begin{Facing}
1. ``\Sp{For all four-sides circumscribed about a conic section, with one pair of opposite sides lying in any two fixed tangents to it, the point of intersection of the straight lines through opposite vertices (the diagonals) lies on one and the same particular straight line, namely the one through the points of contact of those two fixed tangents.}''

\Across
1. ``\Sp{For all quadrilaterals inscribed in a conic section, with one pair of opposite vertices lying at any two fixed points on it, the straight line joining the points of intersection of opposite sides passes through one and the same particular point, namely the one that lies on the tangents at those fixed points (their point of intersection).}''

\end{Facing}

These well-known theorems can be stated more briefly as follows:

\begin{Facing}
2. ``\Sp{In every four-side circumscribed about a conic section, the two diagonals and the straight line joining the points of contact of two opposite sides pass through one and the same point.}''

\Across
2. ``\Sp{In every quadrilateral inscribed in a conic section, the points of intersection of opposite sides and the intersection of the tangents at two opposite vertices lie on a straight line.}''

\end{Facing}

Or, for the complete quadrilateral formed by any four tangents to a conic section and for the complete quadrangle determined by any four points on a conic section, since each contains three simple quadrilaterals (or four-sides) (\Go{en-I19-s19}{§ 19}), we get at once the following properties:

3. ``\Sp{If any four tangents to a conic section are taken as a complete quadrilateral and their four points of contact as a complete quadrangle, where, say, \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\)} (\Go{en-fig-I19.39}{Fig. 39}) \Sp{are the four tangents and \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) are the four points of contact, the following relation holds between them:}

\Figs{\OneFig{I19.39}{39}}
\begin{Facing}
\Sp{The three diagonals \(\mathfrak{bg}\), \(\mathfrak{cf}\), \(\mathfrak{de}\) of the complete quadrilateral} \NFolio{S1}{343}\Sp{coincide with the three straight lines \(\mathfrak{xy}\), \(\mathfrak{xz}\), \(\mathfrak{yz}\) joining the intersections \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) of opposite sides of the complete quadrangle.}''

\Across
\Sp{The three intersections \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) of opposite sides \NFolioR{S1}{343}of the complete quadrangle coincide with the three intersections \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) of the diagonals of the complete quadrilateral.}''

\end{Facing}

Thus, as we see, this theorem makes it very easy to do the following with the ruler:

\begin{Facing}
4. ``\Sp{if any four tangents \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) to a conic section and the point of contact of one of them, say \(\mathfrak{a}\), are given, find the points of contact \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) of the other three tangents.}'' For the four tangents give the points \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\); these, together with \(\mathfrak{a}\), determine the rays \(\mathrm{d}\), \(\mathrm{c}\), \(\mathrm{b}\) that pass through the required points \(\mathfrak{a}_{3}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{1}\).

\Across
4. ``\Sp{if any four points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) on a conic section and the tangent at one of them, say \(\mathrm{A}\), are given, find the tangents \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) at the other three points.}'' For the four points determine the straight lines \(\mathfrak{xy}\), \(\mathfrak{xz}\), \(\mathfrak{yz}\); these, together with \(\mathrm{A}\), give the points \(\mathfrak{d}\), \(\mathfrak{c}\), \(\mathfrak{b}\) that lie on the required tangents \(\mathrm{A}_{3}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\).

\end{Facing}

IV. The theorems in II and III, along with many others, can be derived from the theorems in I, as some French mathematicians have done, by letting one or two pairs, and so on, of the six elements of the conic section in each case gradually come together. For example, let the two triangles in I, 3 (on the left as well as on the right) change gradually until the sides of one touch the conic section. The vertices of the other must then come to lie at the points of contact of the sides of the first, and we get at once the following familiar theorems:

\begin{Facing}
1. ``\Sp{In every trilateral circumscribed about a conic section, the three straight lines joining the vertices to the points of contact of the opposite sides meet at a point.}''

\Across
1. ``\Sp{In every triangle inscribed in a conic section, the three points in which the sides are cut by the tangents at the opposite vertices lie on a straight line.}''

\end{Facing}

\Center{And conversely:}
\begin{Facing}
2. ``\Sp{If three straight lines are drawn from the vertices of a triangle through any point, \NFolio{S1}{344}they meet the opposite sides at three points at which those sides are touched by a definite conic section.}''

\Across
2. ``\Sp{If the sides of a triangle are cut by any straight line,} \NFolioR{S1}{344}\Sp{the three straight lines joining the intersections to the opposite vertices are tangents to a definite conic section circumscribed about the triangle.}''

\end{Facing}

We see how these theorems make it very easy to do the following:

\begin{Facing}
3. ``\Sp{if any three tangents to a conic section and the points of contact of two of them are given, find the point of contact of the third.}''

\Across
3. ``\Sp{if any three points of a conic section and the tangents at two of them are given, find the tangent at the third.}''

\end{Facing}

The preceding theorems admit many consequences, but we cannot pursue them now; some of them will be developed later. I published a long series of theorems related to them in the first and second issues of vol. XIX of the \emph{Annales de Mathématiques}\Fn{Cf. pp. 189---210 of this edition.}.

\SecKey{I19-s43}43. I. Other relations among six elements of the same kind in a conic section (\Go{en-I19-s42}{§ 42}, I) are based on the equality of double ratios in projective forms and read as follows (\Go{en-I19-s10}{§ 10}, \(\alpha\) and \Go{en-I19-s38}{§ 38}, III):

\begin{Facing}
1. ``\Sp{Of any six tangents to a conic section, any two are cut by the other four in such a way that the double ratios formed from the segments are equal.}'' Or

``\Sp{Any four fixed tangents to a conic section cut all its other tangents in one and the same double ratio.}''

\Across
1. ``\Sp{Of any six points on a conic section, any two determine, with the other four, rays such that the double ratios of the sines of the angles between them are equal.}'' Or

``\Sp{Any four fixed points on a conic section determine, with any other point on it, four rays that have one and the same double ratio.}''

\end{Facing}

\Center{And conversely:}
\begin{Facing}
2. ``\Sp{Given any four fixed straight lines, all possible straight lines that they cut in one and the same double ratio \NFolio{S1}{345}are, together with the four fixed straight lines, tangents to a definite conic section.}''

\Across
2. ``\Sp{Given any four fixed points, all possible points that determine with them four rays having a given \NFolioR{S1}{345}double ratio lie on a conic section passing through the four fixed points.}''

\end{Facing}

The theorems on the left are known in another form.

The many consequences that can be drawn from the preceding theorems must be passed over here; only the following special case will be considered for now.

II. If in the preceding theorems the double ratios in question have the special value \(=1\), so that the four elements concerned in each case are harmonic (\Go{en-I19-s12}{§ 12}, II), the theorems read in particular as follows:

\begin{Facing}
1. ``\Sp{If four tangents to a conic section cut any fifth tangent harmonically, they cut every other tangent to it in the same way.}''

\Across
1. ``\Sp{If four points on a conic section determine harmonic rays with any fifth point, they do the same with every other point on it.}''

\end{Facing}

\Center{And conversely:}
\begin{Facing}
2. ``\Sp{Given any four fixed straight lines, all straight lines that they cut harmonically touch a definite conic section, which is also touched by those fixed straight lines.}''

\Across
2. ``\Sp{Given any four fixed points, all points that determine four harmonic rays with them lie on a definite conic section, which passes through those fixed points.}''

\end{Facing}

The four fixed tangents are to be called ``\Sp{four harmonic tangents}'' with respect to the conic section in question, and conversely the conic section is to be called ``\Sp{the inscribed harmonic conic section}'' with respect to the four-side formed by those tangents. Likewise, on the other hand, the four fixed points are to be called ``\Sp{four harmonic points}'' with respect to the corresponding conic section, and conversely the conic section is to be called ``\Sp{the circumscribed harmonic conic section}'' with respect to the quadrilateral determined by the points. The following considerations must be added here to make these properties entirely clear.

If \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{en-fig-I19.40}{Fig. 40}) are any four harmonic tangents to a conic section, and \(\mathrm{A}_{4}\) is any fifth tangent to it, then the four points \(\mathfrak{h}\), \(\mathfrak{i}\), \(\mathfrak{k}\), \(\mathfrak{l}\) at which it is cut by the four tangents are harmonic. Now, for example, \(\mathrm{A}\) and \(\mathrm{A}_{4}\) are projective with respect to the points at which the other tangents cut them, \NFolio{S1}{346}and in particular the point \(\mathfrak{h}\) on \(\mathrm{A}_{4}\) corresponds to the point of contact \(\mathfrak{a}\) on \(\mathrm{A}\) (\Go{en-I19-s38}{§ 38}, III), so that the four points \(\mathfrak{h}\), \(\mathfrak{i}\), \(\mathfrak{k}\), \(\mathfrak{l}\) on \(\mathrm{A}_{4}\) correspond to the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) on \(\mathrm{A}\); consequently the latter four points are harmonic as well. The same follows for the other three tangents \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\). But if both \(\mathfrak{c}\), \(\mathfrak{b}\), \(\mathfrak{a}\), \(\mathfrak{d}\) and \(\mathfrak{c}\), \(\mathfrak{e}\), \(\mathfrak{a}_{2}\), \(\mathfrak{g}\) are harmonic, the three straight lines \(\mathfrak{be}\), \(\mathfrak{aa}_{2}\), \(\mathfrak{dg}\) must meet at one and the same point \(\mathfrak{f}\) (\Go{en-I19-s12}{§ 12} and \Go{en-I19-s14}{§ 14}). For the same reasons the points of contact \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{3}\) of the associated harmonic tangents \(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) and the intersection \(\mathfrak{c}\) of the other two \(\mathrm{A}\), \(\mathrm{A}_{2}\) lie on a straight line \(\mathfrak{ca}_{1}\mathfrak{a}_{3}\).

\Figs{\OneFig{I19.40}{40}}
On the other hand, if \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) (\Go{en-fig-I19.41}{Fig. 41}) are any four harmonic points on a conic section, and \(\mathfrak{B}_{4}\) is any fifth point on it, then the four rays \(\mathrm{h}\), \(\mathrm{i}\), \(\mathrm{k}\), \(\mathrm{l}\) are harmonic. Since the pencils of rays \(\mathfrak{B}_{4}\) and \(\mathfrak{B}\) are projective with respect to the rays \(\mathrm{h}\), \(\mathrm{i}\), \(\mathrm{k}\), \(\mathrm{l}\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), where \(\mathrm{a}\) is the tangent at the center \(\mathfrak{B}\) (\Go{en-I19-s38}{§ 38}, III), the four rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\) are consequently harmonic as well. The same holds for the other three points \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\). But if both \(\mathrm{c}\), \(\mathrm{b}\), \(\mathrm{a}\), \(\mathrm{d}\) and \(\mathrm{c}\), \(\mathrm{e}\), \(\mathrm{a}_{2}\), \(\mathrm{g}\) are harmonic, the three points \(\mathfrak{B}_{1}\), \(\mathfrak{c}\), \(\mathfrak{B}_{3}\) must lie on a straight line (\Go{en-I19-s12}{§ 12} and \Go{en-I19-s14}{14}). For similar reasons the tangents \(\mathrm{a}_{1}\), \(\mathrm{a}_{3}\) at the two associated harmonic points \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{3}\) must meet the straight line \(\mathrm{c}\) determined by the other two (associated) points \(\mathfrak{B}\), \(\mathfrak{B}_{2}\) at a point \(\mathfrak{f}\).

\Figs{\OneFig{I19.41}{41}}
From this consideration we get the following:

\begin{Facing}
3. ``\Sp{Any four harmonic tangents to a conic section are so related that \(\alpha\)) the point of contact of each is the fourth harmonic point for the three points at which it is cut by the other three, and is associated with the point at which the tangent in question is cut by its associated tangent; and that \(\beta\)) the points of contact of any two associated tangents and the intersection of the other two tangents lie on a straight line.}'' And conversely: \(\gamma\)) ``\Sp{If four} \NFolio{S1}{347}\Sp{tangents to a conic section satisfy either of the two conditions} (\(\alpha\)), (\(\beta\)), \Sp{they are harmonic.}'' Hence it follows further (\(\gamma\) on the right): \(\delta\)) ``\Sp{that four harmonic tangents to a conic section touch it at four harmonic points.}''

\Across
3. ``\Sp{Any four harmonic points on a conic section are so related that \(\alpha\)) the tangent at each is the fourth harmonic ray for the three rays it determines with the other three, and is associated with the ray that passes through the point associated with the point in question; and that \(\beta\)) the tangents at any two associated points and the straight line joining the other two points pass through a point.}'' And conversely: \(\gamma\)) ``\Sp{If four points on a conic section} \NFolioR{S1}{347}\Sp{satisfy either of the two conditions} (\(\alpha\)), (\(\beta\)), \Sp{they are harmonic.}'' Hence it follows further (\(\gamma\) on the left): \(\delta\)) ``\Sp{that four tangents to a conic section that touch it at four harmonic points are harmonic as well.}''

\end{Facing}

With these properties the following problems can be solved very easily:

\begin{Facing}
4. ``\Sp{To find the three harmonic conic sections inscribed in a given four-side, that is, to give the points at which they touch the given straight lines.}''

\Across
4. ``\Sp{To find the three harmonic conic sections circumscribed about a given quadrilateral, that is, to give the tangents that touch them at the given points.}''

\end{Facing}

Since the sides of the given four-side, say \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{en-fig-I19.42}{Fig. 42}), can be associated in three different ways (\Go{en-I19-s4}{§ 4}), namely either a) \(\mathrm{A}\) and \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) and \(\mathrm{A}_{3}\); or b) \(\mathrm{A}\) and \(\mathrm{A}_{2}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{3}\); or c) \(\mathrm{A}\) and \(\mathrm{A}_{3}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\), there are also three inscribed harmonic conic sections, whose points of contact are found directly as follows. If \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) are the intersections of the three diagonals of the four-side, then in case (a) the points of contact \(\mathfrak{i}\), \(\mathfrak{i}_{1}\) must lie on a straight line with \(\mathfrak{g}\) (3, \(\beta\)) and also with \(\mathfrak{z}\) (\Go{en-I19-s42}{§ 42}, III); hence they must lie on the straight line \(\mathfrak{gz}\). Similarly, the other two points of contact \(\mathfrak{i}_{2}\), \(\mathfrak{i}_{3}\) are given by the straight line \(\mathfrak{bz}\). For the same reasons, in case (b) the two pairs of points of contact \(\mathfrak{a}\) and \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{1}\) and \(\mathfrak{a}_{3}\) are given by the straight lines \(\mathfrak{fy}\), \(\mathfrak{cy}\); and likewise, in case (c) the two required pairs of points of contact \(\mathfrak{h}\) and \(\mathfrak{h}_{3}\), \(\mathfrak{h}_{1}\) and \(\mathfrak{h}_{2}\) are found simply by drawing the straight lines \(\mathfrak{ex}\), \(\mathfrak{dx}\). --- On the other hand, that is, in the problem on the right, the required tangents are found by a corresponding procedure that anyone will be able to carry out easily.

\Figs{\OneFig{I19.42}{42}}
\begin{Facing}
5. ``\Sp{Given any three tangents to a conic section, to find the fourth harmonic tangent.}''

\Across
5. ``\Sp{Given any three points on a conic section, to find the fourth harmonic point.}''

\end{Facing}

It hardly needs saying that the solution of these problems follows at once from (3, \(\beta\)). The different ways of forming the associated pairs give three solutions to each problem.

\NFolio{S1}{348}Just as for two fixed points \(\mathfrak{h}\), \(\mathfrak{k}\) on a straight line \(\mathrm{A}_{4}\) (\Go{en-fig-I19.40}{Fig. 40}) there are infinitely many possible pairs of associated harmonic points \(\mathfrak{i}\), \(\mathfrak{l}\) (\Go{en-I19-s8}{§ 8}, III), so for any two fixed tangents \(\mathrm{A}\), \(\mathrm{A}_{2}\) to a conic section there are infinitely many possible pairs of associated harmonic tangents \(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\). The intersection \(\mathfrak{f}\) of each of these latter pairs must lie (by 3, \(\beta\)) on the straight line \(\mathfrak{aa}_{2}\) through the points of contact of the fixed pair of tangents, and their various pairs of points of contact must lie on straight lines \(\mathfrak{a}_{1}\mathfrak{a}_{3}\), \(\ldots\) all passing through the intersection \(\mathfrak{c}\) of the fixed tangents. The corresponding result follows in the other case. Hence we have these further theorems:

\begin{Facing}
6. ``\Sp{With respect to any two tangents \(\mathrm{A}\), \(\mathrm{A}_{2}\) to a conic section there are infinitely many pairs of associated harmonic tangents: any two tangents} (\(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\)) \Sp{whose intersection} (\(\mathfrak{f}\)) \Sp{lies on the straight line \(\mathfrak{aa}_{2}\) through the points of contact of the two given tangents form such a pair.}''

\Across
6. ``\Sp{With respect to any two points \(\mathfrak{B}\), \(\mathfrak{B}_{2}\) on a conic section there are infinitely many pairs of associated harmonic points: any two points} (\(\mathfrak{B}_{1}\), \(\mathfrak{B}_{3}\)) \Sp{that lie on a straight line} (\(\mathrm{f}\)) \Sp{passing through the intersection of the tangents at the two given points form such a pair.}''

\end{Facing}

These theorems admit several converses, some of which appear in the next section as parts of more general theorems\Fn{They also contain special cases that will come up later when we investigate the conjugate diameters of conic sections. We will find that the vertices of any two conjugate diameters of a conic section are four harmonic points on it, and that the corresponding tangents are four harmonic tangents to it.}.

\Head{\HeadMark{I19-h1875}{Harmonic Poles and Straight Lines with Respect to a Conic Section}Harmonic Poles and Straight Lines with Respect to a Conic Section.}
\SecKey{I19-s44}44. From the preceding theorems a remarkable property of conic sections follows easily. It is very fruitful for investigations of various kinds and in recent times, since \Name{Monge} drew attention to it, has been used with good results. Its essential features will be sketched briefly here.

Let \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) (\Go{en-fig-I19.43}{Fig. 43}) be any four tangents to a conic section and \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) their points of contact. Besides the relations given in \Go{en-I19-s42}{§ 42}, III, 3, the four-side \(\mathrm{AA}_{1}\mathrm{A}_{2}\mathrm{A}_{3}\) and the quadrilateral \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\) also have the properties stated in \Go{en-I19-s20}{§ 20}, I, which give, for example, among other things, that the four rays \(\mathfrak{za}\), \(\mathfrak{zy}\), \(\mathfrak{za}_{3}\), \(\mathfrak{zx}\) are harmonic. These rays will therefore cut any straight line \NFolio{S1}{349}harmonically (\Go{en-I19-s8}{§ 8}, II), so that the four points \(\mathfrak{a}\), \(\mathfrak{r}\), \(\mathfrak{a}_{3}\), \(\mathfrak{x}\) are harmonic, as are \(\mathfrak{a}\), \(\mathfrak{y}\), \(\mathfrak{a}_{2}\), \(\mathfrak{u}\), and \(\mathfrak{a}_{1}\), \(\mathfrak{y}\), \(\mathfrak{a}_{3}\), \(\mathfrak{v}\), and \(\mathfrak{a}_{1}\), \(\mathfrak{s}\), \(\mathfrak{a}_{2}\), \(\mathfrak{x}\). It follows from these points that the four rays \(\mathfrak{fa}_{1}\), \(\mathfrak{fy}\), \(\mathfrak{fa}_{3}\), \(\mathfrak{fv}\) and the four rays \(\mathfrak{ea}_{1}\), \(\mathfrak{es}\), \(\mathfrak{ea}_{2}\), \(\mathfrak{ex}\) are also harmonic. Since for the three points \(\mathfrak{a}\), \(\mathfrak{a}_{2}\), \(\mathfrak{u}\) there is only a single possible fourth harmonic point associated with \(\mathfrak{u}\), namely \(\mathfrak{y}\), it follows that if the conic section, the tangents \(\mathrm{A}\), \(\mathrm{A}_{2}\), and the straight line \(\mathfrak{cu}\) remain fixed, the chord of contact \(\mathfrak{a}_{1}\mathfrak{a}_{3}\) of the tangents \(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) must always pass through the same fixed point \(\mathfrak{y}\), wherever we take the intersection \(\mathfrak{f}\) of the tangents on the fixed straight line \(\mathfrak{cu}\). For similar reasons, if the conic section, the tangents \(\mathrm{A}\), \(\mathrm{A}_{3}\), and the straight line \(\mathfrak{dr}\) remain fixed, the straight line \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) joining the points of contact of the tangents \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) must always pass through the fixed point \(\mathfrak{x}\), no matter where we move the intersection \(\mathfrak{e}\) of these tangents along the fixed straight line \(\mathfrak{dr}\). If we note in addition that (by \Go{en-I19-s43}{§ 43}, II, 3, \(\beta\)) the straight line \(\mathfrak{de}\) passes through the points of contact \(\mathfrak{p}\), \(\mathfrak{q}\) of the tangents \(\mathfrak{xp}\), \(\mathfrak{xq}\) that meet at \(\mathfrak{x}\) (this would also follow if we let the three points \(\mathfrak{e}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) gradually coincide with \(\mathfrak{p}\) or \(\mathfrak{q}\)), then taken together these observations give the following theorems:

\Figs{\OneFig{I19.43}{43}}
\begin{Facing}
I. ``\Sp{If a straight line} (\(\mathfrak{a}_{1}\mathfrak{a}_{3}\) or \(\mathfrak{a}_{1}\mathfrak{a}_{2}\)) \Sp{that cuts a conic section turns about any fixed point (on that straight line)} (\(\mathfrak{y}\) or \(\mathfrak{x}\)), \(\alpha\)) \Sp{then the locus of the point} (\(\mathfrak{v}\) or \(\mathfrak{s}\)) \Sp{that is the fourth harmonic point for the two points of intersection} (\(\mathfrak{a}_{1}\), \(\mathfrak{a}_{3}\) or \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\)) \Sp{and the fixed point, and is associated with the latter, is a definite straight line} (\(\mathrm{y}\) or \(\mathrm{x}\)); \Sp{and} \(\beta\)) \Sp{the intersection} (\(\mathfrak{f}\) or \(\mathfrak{e}\)) \Sp{of the two tangents} (\(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) or \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\))\Sp{, through whose points of contact the moving secant passes, moves along that same straight line.}''

\Across
I. ``\Sp{If a point} (\(\mathfrak{f}\) or \(\mathfrak{e}\)) \Sp{moves along a fixed straight line} (\(\mathrm{y}\) or \(\mathrm{x}\)) \Sp{in the plane of a conic section,} \(\alpha\)) \Sp{then the straight line} (\(\mathrm{v}\) or \(\mathrm{s}\)) \Sp{that is the fourth harmonic straight line} (ray) \Sp{for the two tangents through the point} (\(\mathrm{A}_{1}\), \(\mathrm{A}_{3}\) or \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\)) \Sp{and the fixed straight line, and is associated with the latter, passes through a definite point} (\(\mathfrak{y}\) or \(\mathfrak{x}\)); \Sp{and} \(\beta\)) \Sp{the straight line} (\(\mathfrak{a}_{1}\mathfrak{a}_{3}\) or \(\mathfrak{a}_{1}\mathfrak{a}_{2}\)) \Sp{through the points of contact} (\(\mathfrak{a}_{1}\), \(\mathfrak{a}_{3}\) or \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\)) \Sp{of the two tangents in each position turns about that same point.}''

\end{Facing}

Because of this remarkable mutual relation between the point \(\mathfrak{y}\) or \(\mathfrak{x}\) and the straight line \(\mathrm{y}\) or \(\mathrm{x}\) with respect to the conic section (\(\alpha\)), we will from now on call the straight line ``\Sp{the harmonic of the point}'' and \NFolio{S1}{350}the point ``\Sp{the harmonic pole of the straight line},'' with respect to the conic section\Fn{The French mathematicians usually call them simply \Sp{Polaire} and \Sp{Pôle}.}. We see that, according as the point lies \Sp{inside} the conic section, like \(\mathfrak{y}\), or \Sp{outside} it, like \(\mathfrak{x}\), its harmonic either \Sp{does not meet} the conic section \Sp{at all}, like \(\mathrm{y}\), or \Sp{cuts} it, like \(\mathrm{x}\), and does so at the points of contact \(\mathfrak{p}\), \(\mathfrak{q}\) of the tangents through the point \(\mathfrak{x}\), as already noted above. Thus ``\Sp{the intersection of any two tangents to a conic section is the harmonic pole of the straight line through their points of contact;}'' thus, for example, \(\mathrm{e}\) is the harmonic of the point \(\mathfrak{e}\), \(\mathrm{f}\) the harmonic of the point \(\mathfrak{f}\), \(\mathrm{c}\) the harmonic of the point \(\mathfrak{c}\), and so on. Accordingly the harmonic of every point (\(\mathfrak{f}\), \(\mathfrak{c}\), \(\mathfrak{x}\), \(\ldots\)) on the straight line \(\mathrm{y}\) passes through the harmonic pole of that straight line. The same holds for the straight line \(\mathrm{x}\): not only the harmonics of the points \(\mathfrak{e}\), \(\mathfrak{d}\), \(\ldots\) outside the conic section, but also those of points inside, such as \(\mathfrak{s}\), pass through the pole \(\mathfrak{x}\); for since the four points \(\mathfrak{a}_{1}\), \(\mathfrak{s}\), \(\mathfrak{a}_{2}\), \(\mathfrak{x}\) are harmonic, \(\mathfrak{x}\) lies on the harmonic \(\mathrm{s}\) of the point \(\mathfrak{s}\). Hence it follows (and part of this is stated in other words in the preceding theorem (I, \(\beta\))):

\begin{Facing}
II. ``\Sp{With respect to a conic section, the harmonic poles of all straight lines that pass through any point} (\(\mathfrak{y}\) or \(\mathfrak{x}\)) \Sp{lie on a definite straight line} (\(\mathrm{y}\) or \(\mathrm{x}\)), \Sp{namely the harmonic of that point.}''

\Across
II. ``\Sp{With respect to a conic section, the harmonics of all points that lie on any straight line} (\(\mathrm{y}\) or \(\mathrm{x}\)) \Sp{pass through a definite point} (\(\mathfrak{y}\) or \(\mathfrak{x}\)), \Sp{namely the harmonic pole of that straight line.}''

\end{Facing}

\Center{Or more briefly:}
\begin{Facing}
``\Sp{If a straight line passes through any point, the harmonic of the point passes through the harmonic pole of the straight line.}''

\Across
``\Sp{If a point lies on any straight line, the pole of the straight line lies on the harmonic of the point.}''

\end{Facing}

One will notice that these are really one and the same theorem. From now on, any two such straight lines, each of which passes through the harmonic pole of the other, will be called ``\Sp{two associated harmonic straight lines}'' or simply ``\Sp{two associated harmonics,}'' and similarly their poles will be called ``\Sp{two associated harmonic poles}.'' Thus \(\mathrm{y}\) and \(\mathrm{x}\), \(\mathrm{x}\) and \(\mathrm{z}\), \(\mathrm{z}\) and \(\mathrm{y}\), and so on, are all pairs of associated harmonics, and \(\mathfrak{x}\) and \(\mathfrak{y}\), \NFolio{S1}{351}\(\mathfrak{x}\) and \(\mathfrak{z}\), \(\mathfrak{y}\) and \(\mathfrak{z}\), and so on, are all pairs of associated harmonic poles. Further, any three straight lines each of which passes through the harmonic poles of the other two, such as \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) or \(\mathrm{x}\), \(\mathrm{e}\), \(\mathrm{s}\), will be called ``\Sp{three associated harmonics,}'' and likewise any three points each of which is the intersection of the harmonics of the other two, such as \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) or \(\mathfrak{x}\), \(\mathfrak{e}\), \(\mathfrak{s}\), will be called ``\Sp{three associated harmonic poles}.'' The intersections of three associated harmonics are, as we see, at the same time three associated harmonic poles, and conversely.

Since the three straight lines \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) as well as the three points \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) are determined both by the complete quadrilateral \(\mathrm{AA}_{1}\mathrm{A}_{2}\mathrm{A}_{3}\) and by the complete quadrangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\), we have at once the following theorems:

\begin{Facing}
III. ``\Sp{All conic sections inscribed in a complete quadrilateral \(\mathrm{AA}_{1}\mathrm{A}_{2}\mathrm{A}_{3}\) have in common three associated harmonics and three associated harmonic poles, namely the three diagonals \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) of the quadrilateral and their intersections \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\).}

\Across
III. ``\Sp{All conic sections circumscribed about a (complete) quadrangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\) have in common three associated harmonic poles and three associated harmonics, namely the three intersections of opposite sides and the straight lines determined by them.}''

\end{Facing}

Under the plan laid down, we cannot take this fruitful consideration any further for now; we will make room here only for the following problems, which can be solved very easily with the ruler:

\begin{Facing}
IV. ``\Sp{To find the harmonic of any given point with respect to a given conic section.}''

\Across
IV. ``\Sp{To find the harmonic pole of a given straight line with respect to a given conic section.}''

\end{Facing}

Let \(\mathfrak{x}\) or \(\mathfrak{y}\), say, be the given point (on the left). Draw through it any two straight lines \(\mathrm{d}\), \(\mathrm{e}\) or \(\mathrm{c}\), \(\mathrm{f}\) cutting the conic section, and join the four intersections \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\) in each case in pairs by the two pairs of straight lines \(\mathrm{b}\) and \(\mathrm{g}\), \(\mathrm{c}\) and \(\mathrm{f}\), or \(\mathrm{b}\) and \(\mathrm{g}\), \(\mathrm{d}\) and \(\mathrm{e}\). Then the intersections \(\mathfrak{z}\), \(\mathfrak{y}\) or \(\mathfrak{z}\), \(\mathfrak{x}\) of these pairs of straight lines lie, by the relations given above, on the required harmonic \(\mathrm{x}\) or \(\mathrm{y}\), which is thus found. To solve the problem on the right, use this procedure to find the harmonics of any two points on the given straight line; the intersection of these harmonics is then the required pole (II).

V. ``\Sp{To draw with the ruler tangents to a} (drawn) \Sp{conic section that pass through a given point \(\mathfrak{x}\) outside it.}

\NFolio{S1}{352}As in (IV) on the left, find the harmonic \(\mathrm{x}\) of the given point \(\mathfrak{x}\) and join the points \(\mathfrak{p}\), \(\mathfrak{q}\) at which it meets the conic section to the given point by straight lines. These are the required tangents (by the consideration above).

\SecKey{I19-s45}45. The theorems just developed (\Go{en-I19-s44}{§ 44}) on harmonic straight lines and poles are the fundamental theorems of a very fruitful geometrical investigation that French mathematicians have very recently applied and developed with great success. I must leave it until later (in the fourth part) to return to this subject, when not only will long series of theorems and remarkable properties be developed, but the real nature of the subject will also be revealed more thoroughly and comprehensively. For in fact it will turn out that neither what precedes (which was developed here only in passing) nor the way others have treated the subject up to now gives a proper account of the inner nature and true meaning of these properties. The subject as it has so far been understood and recognized is, rather, only part of a more comprehensive whole, the other part of which is very closely related to the first and has long been generally known in another form; and finally, the common original source of both parts \Sp{springs from a peculiar combination of projective forms}\Fn{This will, among other things, explain in a very simple and satisfactory way the remarkable property of six points on a straight line that \Name{Desargues} called ``\Sp{involution}'' and that various mathematicians have worked on since.}.

To show, by just one example, how fruitfully the properties of harmonic straight lines and poles established above can be applied, we will use them to prove a remarkable theorem on conic sections discovered by \Name{Brianchon}\Fn{\emph{Cahier}\Qm{29} X. \emph{du Journal de l'Ecole Polytechnique.}}\Qt{29}{``Issue X of the Journal de l'Ecole Polytechnique.''}. The following problem leads to the theorem:

\begin{Facing}
``\Sp{If any two conic sections \(\mathrm{K}\), \(\mathrm{K}_{1}\) lie in a plane, what law governs the harmonic poles that correspond to the tangents of the one, \(\mathrm{K}_{1}\), with respect to the other, \(\mathrm{K}\)?}''\FnM{en22}\Qt{30}{``Theory of reciprocal polars.''}

\Across
``\Sp{If any two conic sections \(\mathrm{K}\), \(\mathrm{K}_{1}\) lie in a plane, what law governs the harmonics that correspond to the points of the one, \(\mathrm{K}_{1}\), with respect to the other, \(\mathrm{K}\)?}''\FnAgain{}

\end{Facing}\FnT{en22}{If several straight lines or points are taken in the plane of a conic section and are subject to any definite law governing their relative position, one may ask what law governs the harmonic poles or straight lines that correspond to them with respect to the conic section. A similar question may be asked with respect to a surface of the second degree in space. The French mathematicians have called the investigation that arises from these questions ``\emph{\Sp{Théorie des polaires réciproques}}.''\Qm{30} \Name{Möbius} (Barycentrischer Calcül, § 287) also proved, very skillfully, the general law underlying this investigation.}

\NFolio{S1}{353}Let \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\mathrm{f}\) be any six tangents to the conic section \(\mathrm{K}_{1}\), and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{f}\) the corresponding harmonic poles. The six-side \(\mathrm{abcdef}\) has the property that the three diagonals joining opposite vertices meet at a point (\Go{en-I19-s42}{§ 42}, I, 1). The three intersections of opposite sides of the hexagon \(\mathfrak{abcdef}\) must therefore lie on a straight line, since they are the harmonic poles of those diagonals (\Go{en-I19-s44}{§ 44}, II). Thus the hexagon \(\mathfrak{abcdef}\) must be inscribed in a conic section \(\mathrm{K}_{2}\) (\Go{en-I19-s42}{§ 42}, I, 2). And since this conic section is determined by any five points, say by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\mathfrak{e}\) (\Go{en-I19-s41}{§ 41}, I), it is the locus of the harmonic poles of the tangents to the conic section \(\mathrm{K}_{1}\), because any other tangent may be taken in place of the sixth, \(\mathrm{f}\). If we let the moving tangent \(\mathrm{f}\) gradually coincide with one of the fixed tangents, say with \(\mathrm{a}\), the intersection of the two tangents will come to coincide with the point of contact \(\mathfrak{a}_{1}\) of the fixed tangent \(\mathrm{a}\), and then their poles \(\mathfrak{f}\), \(\mathfrak{a}\) must coincide too, so that the secant \(\mathfrak{af}\) of the conic section \(\mathrm{K}_{2}\) passes into the tangent \(\mathrm{a}_{1}\) at the point \(\mathfrak{a}\); specifically, this tangent \(\mathrm{a}_{1}\) must be the harmonic of that point of contact \(\mathfrak{a}_{1}\). Hence the following theorems:

``\Sp{If any two conic sections \(\mathrm{K}\), \(\mathrm{K}_{1}\) lie in a plane, then the harmonic poles \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) corresponding to the tangents \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) of the second, \(\mathrm{K}_{1}\), with respect to the first, \(\mathrm{K}\), lie on a definite third conic section \(\mathrm{K}_{2}\), and the harmonics \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) corresponding to the points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) of the second, \(\mathrm{K}_{1}\), touch one and the same third conic section \(\mathrm{K}_{2}\). This correspondence is such that to each tangent \(\mathrm{a}\) and its point of contact \(\mathfrak{a}_{1}\) on the second conic section \(\mathrm{K}_{1}\) there correspond a definite point \(\mathfrak{a}\) and its tangent \(\mathrm{a}_{1}\) on the third conic section \(\mathrm{K}_{2}\).}''

Provided that the second conic section \(\mathrm{K}_{1}\) is not (or at least not entirely) enclosed by the first \(\mathrm{K}\), \Name{Brianchon}'s theorem mentioned at the outset follows immediately from this theorem by \Go{en-I19-s44}{§ 44}, namely:

``\Sp{If two variable tangents to a conic section \(\mathrm{K}\) move in such a way:}

\begin{Facing}
\noindent \NFolio{S1}{354}\Sp{that the straight line through their points of contact always touches a second conic section \(\mathrm{K}_{1}\), then their intersection traces out a third conic section \(\mathrm{K}_{2}\)}''\FnM{en23}.

\Across
\noindent \NFolioR{S1}{354}\Sp{that their intersection traces out a second conic section \(\mathrm{K}_{1}\), then the straight line through their points of contact always touches a third conic section \(\mathrm{K}_{2}\)}''\FnAgain{}.

\end{Facing}\FnT{en23}{These theorems allow each of the following two problems: \NoteCols{\NPar ``\Sp{To find the common tangents to two given conic sections}''}{\NPar ``\Sp{To find the common points of two given conic sections}''} to be reduced to the other.}

\Head{\HeadMark{I19-h1906}{More Complex Theorems and Porisms}More Complex Theorems and Porisms}
\SecKey{I19-s46}46. By combining or linking projective forms (lines and plane pencils of rays), and taking into account how they generate conic sections (\Go{en-I19-s38}{§ 38}, III, IV), we arrive at many remarkable theorems and porisms. In keeping with what was laid down above (\Go{en-I19-s39}{§ 39}), a few of them will be developed here as examples.

I. If any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-fig-I19.45}{Fig. 45}) in a plane are in perspective, if \(\mathfrak{B}_{2}\) is their point of projection, and if they are also in perspective with any two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), namely \(\mathrm{A}\) with \(\mathfrak{B}\) and \(\mathrm{A}_{1}\) with \(\mathfrak{B}_{1}\), then these pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are projective to each other (\Go{en-I19-s11}{§ 11}, III) and consequently generate (\Go{en-I19-s38}{§ 38}, IV) a conic section. That is, the intersections \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\ldots\) of their corresponding rays, and thus in particular the intersection \(\mathfrak{ee}_{1}\) of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), since two corresponding rays \(\mathrm{e}\), \(\mathrm{e}_{1}\) meet there, lie on a conic section that we will henceforth denote by \([\mathfrak{BB}_{1}]\). --- If, on the other hand, \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-fig-I19.44}{Fig. 44}) are any two pencils of rays in perspective, if \(\mathrm{A}_{2}\) is their perspective intersection, and if they are also in perspective with any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), then these lines are projective to each other and so generate a conic section \([\mathrm{AA}_{1}]\). This gives the following familiar theorems at once:

\Figs{\OneFig{I19.45}{45}\FigGap \OneFig{I19.44}{44}}
\begin{Facing}
``\Sp{If the vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\) of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\)} (\Go{en-fig-I19.44}{Fig. 44}) \Sp{move along any three fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), and two of its sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) always pass through two fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), then the third side \(\mathrm{a}_{2}\) continually touches a certain \NFolio{S1}{355}conic section \([\mathrm{AA}_{1}]\), which also has as tangents the first two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and the line \(\mathrm{ee}_{1}\) through the fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).}''

\Across
``\Sp{If the sides \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\)} (\Go{en-fig-I19.45}{Fig. 45}) \Sp{turn about any three fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), and two of its vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) move along two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), then the third vertex \(\mathfrak{a}_{2}\) traces a certain conic section \NFolioR{S1}{355}\([\mathfrak{BB}_{1}]\), on which also lie the first two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) and the intersection \(\mathfrak{ee}_{1}\) of the fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\).}''

\end{Facing}

\Center{And conversely:}
\begin{Facing}
``\Sp{If one side \(\mathrm{a}_{2}\) of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) moves as a tangent to a fixed conic section \([\mathrm{AA}_{1}]\), and the other two sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) turn about any two fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) on a tangent to it, and the vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) of the triangle opposite these sides move along any two other fixed tangents \(\mathrm{A}\), \(\mathrm{A}_{1}\) to the conic section, then the third vertex \(\mathfrak{a}_{2}\) traces a certain line \(\mathrm{A}_{2}\).}'' Likewise, either of the two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), or either of the two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), may be taken as a consequence of the other five forms in each case.

\Across
``\Sp{If one vertex \(\mathfrak{a}_{2}\) of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) moves along a fixed conic section \([\mathfrak{BB}_{1}]\) while the other two vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) trace any two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) whose intersection \(\mathfrak{ee}_{1}\) lies on the conic section, and the sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) opposite these vertices turn about any two fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of the conic section, then the third side \(\mathrm{a}_{2}\) always passes through a certain point \(\mathfrak{B}_{2}\).}'' Likewise, either of the two points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), or either of the two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), may be taken as a consequence of the other five forms in each case.

\end{Facing}

II. If any four forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-fig-I19.46}{Fig. 46}) are projective to one another, with \(\mathrm{A}\) and \(\mathfrak{B}\), as well as \(\mathrm{A}_{1}\) and \(\mathfrak{B}_{1}\), in perspective, but with \(\mathrm{A}\) and \(\mathrm{A}_{1}\), as well as \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\), in oblique position, so that the last two pairs generate two conic sections \([\mathrm{AA}_{1}]\), \([\mathfrak{BB}_{1}]\), then the following theorems follow at once by considering corresponding elements such as \(\mathfrak{a}\), \(\mathfrak{a}_{1}\); \(\mathrm{a}\), \(\mathrm{a}_{1}\) and the elements \(\mathrm{a}_{2}\), \(\mathfrak{a}_{2}\) they generate:

\Figs{\OneFig{I19.46}{46}}
\begin{Facing}
1. ``\Sp{If two sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) turn about any two fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of a fixed conic section \([\mathfrak{BB}_{1}]\), while the opposite vertices \(\mathfrak{a}_{1}\), \(\mathfrak{a}\) move along two fixed lines \(\mathrm{A}_{1}\), \(\mathrm{A}\) \NFolio{S1}{356}and the third vertex \(\mathfrak{a}_{2}\) traces the conic section, then the third side \(\mathrm{a}_{2}\) moves as a tangent to a certain conic section \([\mathrm{AA}_{1}]\), which also touches those two fixed lines.}''

\Across
1. ``\Sp{If two vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) move along any two fixed tangents \(\mathrm{A}\), \(\mathrm{A}_{1}\) to a fixed conic section \([\mathrm{AA}_{1}]\), while the opposite sides \(\mathrm{a}_{1}\), \(\mathrm{a}\) turn about two fixed points \(\mathfrak{B}_{1}\), \(\mathfrak{B}\) \NFolioR{S1}{356}and the third side \(\mathrm{a}_{2}\) always touches the conic section, then the third vertex \(\mathfrak{a}_{2}\) traces another definite conic section \([\mathfrak{BB}_{1}]\), which always passes through those two fixed points.}''

\end{Facing}

I leave it to the reader to state the remaining theorems, in which, instead of inferring the conic sections \([\mathfrak{BB}_{1}]\), \([\mathrm{AA}_{1}]\) as we do here, we go the other way and infer one of the forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).

The two conic sections \([\mathrm{AA}_{1}]\), \([\mathfrak{BB}_{1}]\) have a peculiar relation to each other, which shows itself, so long as \([\mathrm{AA}_{1}]\) lies wholly or partly inside \([\mathfrak{BB}_{1}]\), in the following remarkable property. For when the moving point \(\mathfrak{a}_{2}\) reaches the intersections \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\mathfrak{d}_{2}\), \(\mathfrak{e}_{2}\) of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) with the conic section \([\mathfrak{BB}_{1}]\), the rays \(\mathrm{b}_{1}\) and \(\mathrm{b}_{2}\) plainly coincide, as do \(\mathrm{c}_{1}\) and \(\mathrm{c}_{2}\), \(\mathrm{d}\) and \(\mathrm{d}_{2}\), and \(\mathrm{e}\) and \(\mathrm{e}_{2}\), so that each of the two triangles \(\mathfrak{b}_{2}\mathfrak{c}_{2}\mathfrak{B}_{1}\), \(\mathfrak{d}_{2}\mathfrak{e}_{2}\mathfrak{B}\) is inscribed in the conic section \([\mathfrak{BB}_{1}]\) and circumscribed about the conic section \([\mathrm{AA}_{1}]\). Since these two triangles and either of the two conic sections determine the projective relations given above for the forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), as one can easily see, we have the following familiar theorems:

\begin{Facing}
2. ``\Sp{If two triangles \(\mathfrak{b}_{2}\mathfrak{c}_{2}\mathfrak{B}_{1}\), \(\mathfrak{d}_{2}\mathfrak{e}_{2}\mathfrak{B}\) are inscribed in a conic section \([\mathfrak{BB}_{1}]\), then they are also circumscribed about another conic section \([\mathrm{AA}_{1}]\).}''

\Across
2. ``\Sp{If two triangles \(\mathfrak{b}_{2}\mathfrak{c}_{2}\mathfrak{B}_{1}\), \(\mathfrak{d}_{2}\mathfrak{e}_{2}\mathfrak{B}\) are circumscribed about a conic section \([\mathrm{AA}_{1}]\), then they are also inscribed in another conic section \([\mathfrak{BB}_{1}]\).}''

\end{Facing}

And it follows further:

3. ``\Sp{If two conic sections \([\mathrm{AA}_{1}]\), \([\mathfrak{BB}_{1}]\) are so placed that a triangle can be circumscribed about one and at the same time inscribed in the other, then infinitely many other triangles can be drawn subject to the same conditions} (namely, any point of the conic section \([\mathfrak{BB}_{1}]\) that does not lie inside the conic section \([\mathrm{AA}_{1}]\) can be a vertex of such a triangle).''

III. \Sp{Proof of the solution} in \Go{en-I19-s17}{§ 17}, II. The very convenient method used in that solution, which concerns one of the most fruitful problems, rests on the following combination. Suppose that, besides the \NFolio{S1}{357}projective relations given above, the four forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) have the further special position that \(\mathrm{A}\) and \(\mathrm{A}_{1}\) coincide and \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) are concentric, as in \Go{en-fig-I19.23}{Fig. 23}, and that a conic section passes through the common center (\(\mathfrak{BB}_{1}\)) of the pencils of rays and cuts their rays at \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\); \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\). Then if, say, \(\alpha\) and \(\alpha_{1}\) are taken as the centers of two pencils of rays \(\alpha\), \(\alpha_{1}\), the pencils \(\alpha\) and \(\mathfrak{B}_{1}\) will be projective with respect to the rays \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\ldots\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\), and likewise the pencils \(\alpha_{1}\) and \(\mathfrak{B}\) with respect to the rays \(\mathrm{a}_{3}\), \(\mathrm{b}_{3}\), \(\mathrm{c}_{3}\), \(\ldots\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) (\Go{en-I19-s38}{§ 38}, III). Hence the pencils \(\alpha\) and \(\alpha_{1}\) are also projective with respect to the rays \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\ldots\) and \(\mathrm{a}_{3}\), \(\mathrm{b}_{3}\), \(\mathrm{c}_{3}\), \(\ldots\) (\Go{en-I19-s11}{§ 11}, III), and since two corresponding rays \(\mathrm{a}_{2}\), \(\mathrm{a}_{3}\) coincide, they are in perspective, so that the line \(\beta_{2}\gamma_{2}\) or \(\mathrm{A}_{2}\) is their perspective intersection. Each point of the line \(\mathrm{A}_{2}\) therefore determines two corresponding rays of the pencils \(\alpha\), \(\alpha_{1}\), as, for example, \(\beta_{2}\) determines the rays \(\mathrm{b}_{2}\), \(\mathrm{b}_{3}\); and the points \(\beta_{1}\), \(\beta\) at which these rays meet the conic section in turn determine two corresponding rays \(\mathrm{b}_{1}\), \(\mathrm{b}\) of the pencils \(\mathfrak{B}_{1}\), \(\mathfrak{B}\). Hence it is clear that the points \(\varepsilon\), \(\varkappa\) at which the line \(\mathrm{A}_{2}\) is met by the conic section determine in this way corresponding pairs of rays \(\mathrm{e}\) and \(\mathrm{e}_{1}\), \(\mathrm{k}\) and \(\mathrm{k}_{1}\) of the pencils \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) that must coincide, and that at the points where these rays meet the coincident lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), the corresponding pairs of points \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), \(\mathfrak{k}\) and \(\mathfrak{k}_{1}\) of those lines therefore coincide as well, as was assumed in the solution above.

If, instead of the conic section that passes through the common center (\(\mathfrak{BB}_{1}\)) of the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), we were to use another conic section that touches the coincident lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), we would have the proof of the opposite solution, which was mentioned above (\Go{en-I19-s17}{§ 17}, II, b). I leave it to the reader to carry it out.

IV. Besides the relations assumed above (II) for the four forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), namely that they are projective to one another and that \(\mathrm{A}\) and \(\mathfrak{B}\), as well as \(\mathrm{A}_{1}\) and \(\mathfrak{B}_{1}\), are in perspective, let us now also assume either that the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are equal, coincide, and are in like position, as in \Go{en-fig-I19.48}{Fig. 48}, or that the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are equal, concentric, and in like position, as in \Go{en-fig-I19.47}{Fig. 47}. Then the following familiar theorems follow at once:

\Figs{\OneFig{I19.48}{48}\FigGap \OneFig{I19.47}{47}}
\begin{Facing}
``\Sp{If the angle (\(\mathrm{aa}_{1}\)) at the apex of a variable trilateral \(\mathrm{aa}_{1}\mathrm{a}_{2}\)} (\Go{en-fig-I19.47}{Fig. 47}) \NFolio{S1}{358}\Sp{remains constant in magnitude but turns about its fixed vertex (\(\mathfrak{BB}_{1}\)), while the other two vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) of the triangle trace any two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), then the base \(\mathrm{a}_{2}\) moves as a tangent to a certain conic section \([\mathrm{AA}_{1}]\), which also touches the two fixed lines.}'' If both the angle (\(\mathrm{dd}_{1}\)) and the angle (\(\mathrm{ee}_{1}\)) equal the constant angle (\(\mathrm{aa}_{1}\)), then \(\mathfrak{d}\), \(\mathfrak{e}_{1}\) are the points at which the conic section touches the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-I19-s38}{§ 38}, IV). It will be shown later that the point (\(\mathfrak{BB}_{1}\)) is always a focus of the conic section\FnM{en24}.

\Across
``\Sp{If the base \(\mathfrak{aa}_{1}\) of a variable triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\)} (\Go{en-fig-I19.48}{Fig. 48}) \Sp{keeps its length} \NFolioR{S1}{358}\Sp{constant but moves along an arbitrary fixed line (\(\mathrm{AA}_{1}\)), while the other two sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) turn about two fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), then the apex \(\mathfrak{a}_{2}\) of the triangle traces a definite conic section \([\mathfrak{BB}_{1}]\), which in particular passes through the two fixed points.}'' If both \(\mathfrak{dd}_{1}\) and \(\mathfrak{ee}_{1}\) equal the constant base \(\mathfrak{aa}_{1}\), then \(\mathrm{d}\), \(\mathrm{e}_{1}\) are the tangents to the conic section at the points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\Go{en-I19-s38}{§ 38}, IV). Since the infinitely distant points of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) correspond to each other (\Go{en-I19-s16}{§ 16}, III), (\(\mathrm{AA}_{1}\)) must necessarily be an asymptote of the conic section, which must therefore be a hyperbola; etc.

\end{Facing}\FnT{en24}{If we let one of the lines, say \(\mathrm{A}_{1}\), recede until we think of it as infinitely distant, we see that the rays \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) become parallel and hence that the angle (\(\mathrm{aa}_{2}\)) also becomes constant if (\(\mathrm{aa}_{1}\)) is constant. But in this case the conic section \([\mathrm{AA}_{1}]\) must be a parabola because of the infinitely distant tangent \(\mathrm{A}_{1}\) (\Go{en-I19-s36}{§ 36}), so we have the following familiar theorem: ``\Sp{If the vertex \(\mathfrak{a}\) of a constant angle (\(\mathrm{aa}_{2}\)) moves along a fixed line \(\mathrm{A}\), while one of its sides \(\mathrm{a}\) turns about a fixed point (\(\mathfrak{BB}_{1}\)), then the other side \(\mathrm{a}_{2}\) moves as a tangent to a definite parabola, which also touches the fixed line} (and has the fixed point as its focus).'' --- On the other hand (right), a special case of its own also arises if we let one of the points, say \(\mathfrak{B}_{1}\), recede to infinity. Here, too, the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) may be taken to be similar, which changes the above theorem substantially.}

V. If four lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) are projective to one another, if \(\mathrm{A}\) and \(\mathrm{A}_{2}\) are equal, and likewise \(\mathrm{A}_{1}\) and \(\mathrm{A}_{3}\), with the lines of each pair coincident and in like position (as in \Go{en-fig-I19.49}{Fig. 49}), and if \(\mathrm{A}\) and \(\mathrm{A}_{1}\) are in perspective, whereas \(\mathrm{A}\) and \(\mathrm{A}_{3}\), \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\), and \(\mathrm{A}_{2}\) and \(\mathrm{A}_{3}\) are in oblique position, so that the former pair have a point of projection \(\mathfrak{B}\) and the latter pairs generate three conic sections \([\mathrm{AA}_{3}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \([\mathrm{A}_{2}\mathrm{A}_{3}]\); --- and if, on the other hand, among four projective pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\mathfrak{B}_{3}\) (\Go{en-fig-I19.50}{Fig. 50}), \(\mathfrak{B}\) and \(\mathfrak{B}_{2}\), and likewise \(\mathfrak{B}_{1}\) and \(\mathfrak{B}_{3}\), are equal, concentric, and in like position, and \NFolio{S1}{359}\(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) are in perspective, whereas \(\mathfrak{B}\) and \(\mathfrak{B}_{3}\), \(\mathfrak{B}_{1}\) and \(\mathfrak{B}_{2}\), and \(\mathfrak{B}_{2}\) and \(\mathfrak{B}_{3}\) are in oblique position, so that the former pair have a perspective intersection \(\mathrm{A}\) and the latter pairs must generate three conic sections, then this combination gives at once the following theorems, some of which are familiar:

\Figs{\OneFig{I19.49}{49}\FigGap \OneFig{I19.50}{50}}
\begin{Facing}
``\Sp{If two opposite sides \(\mathfrak{aa}_{2}\), \(\mathfrak{a}_{1}\mathfrak{a}_{3}\) of a variable complete quadrangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\mathfrak{a}_{3}\)} (\Go{en-fig-I19.49}{Fig. 49}) \Sp{remain constant in length but move along any two fixed lines (\(\mathrm{AA}_{2}\)), (\(\mathrm{A}_{1}\mathrm{A}_{3}\)), while a third side \(\mathfrak{aa}_{1}\) turns about an arbitrary fixed point \(\mathfrak{B}\), then the other three sides \(\mathfrak{aa}_{3}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\) move as tangents to three conic sections \([\mathrm{AA}_{3}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \([\mathrm{A}_{2}\mathrm{A}_{3}]\), each of which touches those two fixed lines.}''\FnM{en25}\Qt{31}{``Mathematical Principles of Natural Philosophy''}

\Across
``\Sp{If two opposite angles (\(\mathrm{aa}_{2}\)), (\(\mathrm{a}_{1}\mathrm{a}_{3}\)) of a variable complete quadrilateral \(\mathrm{aa}_{1}\mathrm{a}_{2}\mathrm{a}_{3}\)} (\Go{en-fig-I19.50}{Fig. 50}) \Sp{remain constant in magnitude but turn about their fixed vertices (\(\mathfrak{BB}_{2}\)), (\(\mathfrak{B}_{1}\mathfrak{B}_{3}\)), while a third vertex (\(\mathrm{aa}_{1}\)) moves along an arbitrary fixed line \(\mathrm{A}\), then the other three vertices (\(\mathrm{aa}_{3}\)), (\(\mathrm{a}_{1}\mathrm{a}_{2}\)), (\(\mathrm{a}_{2}\mathrm{a}_{3}\)) trace three conic sections \([\mathfrak{BB}_{3}]\), \([\mathfrak{B}_{1}\mathfrak{B}_{2}]\), \([\mathfrak{B}_{2}\mathfrak{B}_{3}]\), each of which passes through those two fixed points.}''\FnAgain{}

\end{Facing}\FnT{en25}{\Name{Newton} used the theorem on the right (when only the conic section \([\mathfrak{B}_{2}\mathfrak{B}_{3}]\) is considered) to generate or trace conic sections (\emph{Princip. phil. nat. math.}\Qm{31}), and \Name{Maclaurin} used it in his organic geometry. \NPar The above theorems, as one can see, are in fact only special cases of the theorems that hold when, on the one hand, \(\mathrm{A}\) and \(\mathrm{A}_{1}\) and, on the other hand, \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) are not in perspective but in oblique position. In that case the side \(\mathfrak{aa}_{1}\) must move as a tangent to a conic section touching the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), and on the other hand the vertex (\(\mathrm{aa}_{1}\)) must trace a conic section passing through the points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\).}

\SecKey{I19-s47}47. Of the many ways to combine projective lines and plane pencils of rays, there is room here for just one more. It leads to complex theorems (or porisms) and problems of a kind that, by the standards usually applied to such theorems and problems under the customary way of presenting them up to now, might easily be thought more important and difficult than they really are in light of the present development.

Suppose that \(\mathrm{n}\) arbitrary projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) are given in a plane, with every two in oblique position (so that every two generate a conic section). Then they generate \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) conic sections in all, and each set of corresponding points, say \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\), determines a complete \(\mathrm{n}\)-gon, each of whose \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) sides (\Go{en-I19-s19}{§ 19}) touches \Sp{one} of those conic sections. \NFolio{S1}{360}Conversely, \(\mathrm{n}-1\) of these conic sections that together depend on all the lines, say the conic sections \([\mathrm{AA}_{1}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \([\mathrm{A}_{2}\mathrm{A}_{3}]\), \(\ldots\) \([\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}]\), that is, the \(\mathrm{n}-1\) conic sections that depend on immediately successive lines once the lines have been put in order, plainly determine the projective relation of the lines, and so determine all the other conic sections as well. --- Since the corresponding facts hold on the other side, we have the following comprehensive theorems:

\begin{Facing}
I. ``\Sp{If there are \(\mathrm{n}\) arbitrary fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) in a plane, each successive pair, taken in order, touched by an arbitrary fixed conic section, so that there are \(\mathrm{n}-1\) conic sections \([\mathrm{AA}_{1}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \(\ldots\) \([\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}]\) in all, and if a variable complete \(\mathrm{n}\)-gon \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\ldots\mathfrak{a}_{\mathrm{n}-1}\) moves so that its vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) trace those fixed lines in order, while its \(\mathrm{n}-1\) sides joining immediately successive vertices, that is, the sides \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\), move as tangents about the respective fixed conic sections, then the remaining \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) sides move as tangents about just as many conic sections, each of which in particular touches the two fixed lines traced by the endpoints of the corresponding side.}''

\Across
I. ``\Sp{If there are \(\mathrm{n}\) arbitrary fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\) in a plane, each successive pair, taken in order, lying on an arbitrary fixed conic section, so that there are \(\mathrm{n}-1\) conic sections \([\mathfrak{BB}_{1}]\), \([\mathfrak{B}_{1}\mathfrak{B}_{2}]\), \(\ldots\) \([\mathfrak{B}_{\mathrm{n}-2}\mathfrak{B}_{\mathrm{n}-1}]\) in all, and if a variable complete \(\mathrm{n}\)-side \(\mathrm{aa}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\) moves so that its sides \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\) turn about those fixed points in order, while its \(\mathrm{n}-1\) vertices at which immediately successive sides meet, that is, the vertices \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\mathrm{a}_{2}\mathrm{a}_{3}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\mathrm{a}_{\mathrm{n}-1}\), trace the respective fixed conic sections in order, then the remaining \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) vertices of the \(\mathrm{n}\)-side trace just as many distinct conic sections, each of which in particular passes through the two fixed points about which the two sides meeting at the corresponding vertex turn.}''

\end{Facing}

\NFolio{S1}{361}The preceding theorems contain a great many special cases, which arise in particular when we give the forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) or \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) some special position, or take them to be equal, or take the former to be similar, etc. Among them, for example, are the following, in which we assume that, of the forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) or \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\), each immediately successive pair, taken in order, is in perspective. In this case the above theorems reduce to the following familiar theorems:

\begin{Facing}
II. ``\Sp{If the vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) of a variable complete \(\mathrm{n}\)-gon trace, in order, \(\mathrm{n}\) arbitrary fixed lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) lying in a plane, while \(\mathrm{n}-1\) of its sides belonging to any one of the simple \(\mathrm{n}\)-gons that make up the complete one, say the sides \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\), turn about just as many arbitrary fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-2}\), then the remaining \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) sides, taken separately, move as tangents about just as many conic sections, each of which touches the two fixed lines traced by the two vertices on the corresponding side.}'' We could further apply the theorem on the right to the \(\mathrm{n}-1\) sides \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\) just mentioned, which would extend the theorem on this side still further.

\Across
II. ``\Sp{If the sides \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\) of a variable complete \(\mathrm{n}\)-side turn, in order, about \(\mathrm{n}\) arbitrary fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\) lying in a plane, while \(\mathrm{n}-1\) of its vertices belonging to any one of the simple \(\mathrm{n}\)-gons that make up the complete one, say the vertices \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\mathrm{a}_{\mathrm{n}-1}\), trace just as many arbitrary fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\), then the remaining \(\frac{1}{2}(\mathrm{n}-1)(\mathrm{n}-2)\) vertices, taken separately, trace an equal number of definite conic sections, each of which passes through the two fixed points about which the two sides meeting at the corresponding vertex turn.}'' We could further apply the theorem on the left to the \(\mathrm{n}-1\) vertices \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-2}\mathrm{a}_{\mathrm{n}-1}\) just mentioned, which would make the theorem on this side still more complete.

\end{Facing}

The theorem on the left was first proved by \Name{Braikenridge}\Fn{Exercitatio geometrica de descriptione linearum curvarum.\Qm{32}}\Qt{32}{``A Geometrical Exercise on the Tracing of Curved Lines.''}; he and \Name{Maclaurin} disputed who had discovered part of this theorem (Phil. Trans.).

\NFolio{S1}{362}It is easy to see that the theorems above (\Go{en-I19-s22}{§ 22}, II) are in turn special cases of the preceding theorems, and in what way.

The following two problems are comprehensive in much the same way as the theorems above (I):

\begin{Facing}
III. ``\Sp{If each immediately successive pair of sides \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) of an arbitrary \(\mathrm{n}\)-gon is touched by a conic section, giving \(\mathrm{n}\) conic sections \([\mathrm{AA}_{1}]\), \([\mathrm{A}_{1}\mathrm{A}_{2}]\), \(\ldots\) \([\mathrm{A}_{\mathrm{n}-1}\mathrm{A}]\) in all, then construct another \(\mathrm{n}\)-gon whose vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) lie, in order, on the sides of the given \(\mathrm{n}\)-gon, and whose sides \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\mathfrak{a}\) touch those conic sections in order.}''

\Across
III. ``\Sp{If each immediately successive pair of vertices \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-1}\) of an arbitrary \(\mathrm{n}\)-gon lies on a conic section, giving \(\mathrm{n}\) conic sections \([\mathfrak{BB}_{1}]\), \([\mathfrak{B}_{1}\mathfrak{B}_{2}]\), \(\ldots\) \([\mathfrak{B}_{\mathrm{n}-1}\mathfrak{B}]\) in all, then construct another \(\mathrm{n}\)-gon whose sides \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\) pass, in order, through the vertices of the given \(\mathrm{n}\)-gon, and whose vertices \(\mathrm{aa}_{1}\), \(\mathrm{a}_{1}\mathrm{a}_{2}\), \(\ldots\) \(\mathrm{a}_{\mathrm{n}-1}\mathrm{a}\) lie on those conic sections in order.}''

\end{Facing}

The means to solve these problems easily are already in what precedes and have been used several times, so I may leave the solution to the reader as an exercise to do on their own. The earlier problem in \Go{en-I19-s25}{§ 25}, by the way, is a special case of each of the two preceding problems.

\Head{\HeadMark{I19-h1944}{Note}Note}
\SecKey{I19-s48}48. It hardly needs saying again that the considerations carried out from \Go{en-I19-s41}{§ 41} up to this point, which were based on projective forms (lines and plane pencils of rays) in the plane, apply in a corresponding way to projective forms (plane pencils of rays and pencils of planes) in a pencil of rays in space. Indeed, the results of those considerations can be transferred at once to the latter forms if, as already indicated above (\Go{en-I19-s33}{§ 33} and the end of \Go{en-I19-s36}{§ 36}), we put \Sp{ray}, plane \Sp{pencil of rays}, \Sp{pencil of planes}, \(\mathrm{n}\)-edged \Sp{solid angle}, \(\mathrm{n}\)-sided \Sp{solid angle}, \Sp{cone} (of the second degree) in place of \Sp{point}, \Sp{line}, plane \Sp{pencil of rays}, \Sp{\(\mathrm{n}\)-gon}, \Sp{\(\mathrm{n}\)-side}, \Sp{conic section}, respectively, throughout. --- The considerations likewise apply in a corresponding way on the surface of a sphere, and the results just mentioned can be transferred to it in much the same way (\Go{en-I19-s34}{§ 34} and \Go{en-I19-s38}{§ 38}).

\NFolio{S1}{363}\Head{\HeadMark{I19-h1946}{What Projective Forms Generate in Space}What Projective Forms Generate in Space}
\SecKey{I19-s49}49. It remains to investigate (\Go{en-I19-s39}{§ 39}) what figures are generated by corresponding pairs of elements of any two projective forms that lie neither in the same plane nor in the same pencil of rays, but in arbitrary positions in space. The three kinds of forms, lines, plane pencils of rays, and pencils of planes, give the following six cases when taken in pairs:

1) a line \(\mathrm{A}\) and a pencil of planes \(\mathfrak{A}\),

2) two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\),

3) a pencil of planes \(\mathfrak{A}\) and a plane pencil of rays \(\mathfrak{B}\),

4) a plane pencil of rays \(\mathfrak{B}\) and a line \(\mathrm{A}\),

5) two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and

6) two pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\).

Of these six cases, the fifth and sixth are far more important and have far more consequences than the other four; let us therefore dispose of the latter first.

I. If two projective forms, a line \(\mathrm{A}\) and a pencil of planes \(\mathfrak{A}\), lie in arbitrary positions in space, that is, if they are in oblique position, nothing is generated directly by their corresponding pairs of elements. What is generated indirectly is given below in the appendix (\Go{en-I19-s60}{§ 60}, \Go{en-I19-s26}{26}).

II. If two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lie in arbitrary positions in space, they too generate nothing directly, but the following does hold:

``\Sp{If from an arbitrarily chosen point \(\mathfrak{D}\) we draw lines that meet the corresponding pairs of rays \(\mathrm{a}\) and \(\mathrm{a}_{1}\), \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\ldots\), of the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), then all these lines lie on a conical surface} \(\mathfrak{D}^{(2)}\) of the second degree.''

This theorem rests on the earlier one (\Go{en-I19-s38}{§ 38}, II, right). For if we imagine two pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) whose axes pass through the point \(\mathfrak{D}\) and which are in perspective with the given plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), they will be projective to each other. Hence the intersections of their corresponding pairs of planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), \(\gamma\) and \(\gamma_{1}\), \(\ldots\), will lie on a conical surface \(\mathfrak{D}^{(2)}\) by the theorem cited. Since these intersections are plainly the lines just drawn through the point \(\mathfrak{D}\), the theorem above follows.

III. If two projective forms \(\mathfrak{A}\), \(\mathfrak{B}\) --- a pencil of planes and a plane pencil of rays --- lie in arbitrary positions in space, ``\Sp{then the points at which their corresponding pairs of elements \(\alpha\) and \(\mathrm{a}\), \(\beta\) and \(\mathrm{b}\), \(\gamma\) and \(\mathrm{c}\), \(\ldots\) meet plainly lie on a} \NFolio{S1}{364}\Sp{conic section.}'' For the plane of the pencil of rays \(\mathfrak{B}\) cuts the pencil of planes \(\mathfrak{A}\) in a plane pencil of rays \(\mathfrak{B}_{1}\), which is projective to the pencil of rays \(\mathfrak{B}\) and together with it generates the conic section just mentioned.

IV. If two projective forms \(\mathrm{A}\), \(\mathfrak{B}\) --- a line and a plane pencil of rays --- lie in arbitrary positions in space, every two corresponding elements determine a plane. That is, through each point \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) of the line \(\mathrm{A}\) and the corresponding ray \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) of the pencil of rays \(\mathfrak{B}\) there passes a definite plane. The question is: what law do all these planes obey? The earlier theorems readily answer this question, for example as follows.

If we imagine a pencil of rays \(\mathfrak{B}_{1}\) concentric with the given pencil \(\mathfrak{B}\) and in perspective with the line \(\mathrm{A}\), then it will be projective to \(\mathfrak{B}\), and the planes through the corresponding pairs of rays of the two pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) will plainly be the planes we have just set out to investigate. Now by \Go{en-I19-s38}{§ 38}, II, a cone of the second degree touches all these planes, and the cone also has the special property of touching the planes of the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) along the two rays whose corresponding rays coincide in the intersection of the planes. Hence the cone also touches the forms \(\mathrm{A}\), \(\mathfrak{B}\) at the elements whose corresponding elements meet at the intersection of the forms. That is, if the line \(\mathrm{A}\) meets the ray \(\mathrm{d}\) of the pencil of rays \(\mathfrak{B}\), and is met by that ray at the point \(\mathfrak{e}\), then the cone touches the line at the point \(\mathfrak{d}\) and the plane of the pencil along the ray \(\mathrm{e}\). This gives the following theorem:

``\Sp{If a line \(\mathrm{A}\) and a plane pencil of rays \(\mathfrak{B}\) are projective and lie in arbitrary positions in space, then the planes determined by their corresponding pairs of elements touch a conical surface of the second degree whose center (vertex) coincides with the center \(\mathfrak{B}\) of the pencil of rays, and which touches the line \(\mathrm{A}\) and the plane of the pencil of rays \(\mathfrak{B}\) at the elements \(\mathfrak{d}\), \(\mathrm{e}\) whose corresponding elements \(\mathrm{d}\), \(\mathfrak{e}\) meet (at the intersection of the forms).}''

Two special cases of this theorem can occur. 1) The line \(\mathrm{A}\) may meet the center of the pencil of rays \(\mathfrak{B}\); then the cone reduces to the line \(\mathrm{A}\), that is, the tangent planes in this case form a pencil of planes whose axis is \(\mathrm{A}\). 2) The pencil of rays \(\mathfrak{B}\) may consist of a system of parallel rays; then a cylinder takes the place of the cone.

\SecKey{I19-s50}\NFolio{S1}{365}50. Of the six cases above, the two most important remain to be investigated (\Go{en-I19-s49}{§ 49}, \Go{en-I19-s5}{5}, \Go{en-I19-s6}{6}). We must still find what laws govern all the projecting rays of two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying in arbitrary positions in space, and the lines of intersection of corresponding pairs of planes of two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) lying in arbitrary positions in space. That is, what figures do they generate, and what noteworthy circumstances occur? By treating these cases in the same way as the other four, we can begin by stating the following properties.

If two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in arbitrary positions in space, any point \(\mathfrak{D}\), together with all their projecting rays, determines a system of planes that are all the tangent planes of a cone \(\mathfrak{D}^{(2)}\) of the second degree. For if we imagine two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) with their centers at \(\mathfrak{D}\) and in perspective with the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), they are projective to each other (\Go{en-I19-s11}{§ 11}, III) and generate (by \Go{en-I19-s38}{§ 38}, II) the cone just mentioned. For the planes through the corresponding pairs of rays of the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are plainly the same as those determined by the point \(\mathfrak{D}\) and the corresponding pairs of points (or the projecting rays) of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\). This shows that the assertion is correct.

If, on the other hand, two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) are in arbitrary oblique positions in space, then any plane \(\mathrm{E}\) cuts all the lines of intersection of their corresponding pairs of planes in a conic section. That is, the points at which the plane meets all those lines of intersection form a conic section. For the plane \(\mathrm{E}\) cuts the given pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) in two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that are projective (because \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\) are), and so (by \Go{en-I19-s38}{§ 38}, IV) generate a conic section that is plainly the one just mentioned.

Thus we have, first of all:

\begin{Facing}
``\Sp{If two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lie in arbitrary positions in space, then the planes that an arbitrarily chosen point \(\mathfrak{D}\) determines with all their projecting rays are all the tangent planes of a cone of the second degree having that point as its center.}''

\Across
``\Sp{If two projective pencils of planes \(\mathfrak{A}\), \(\mathfrak{A}_{1}\) lie in arbitrary positions in space, then the figure (surface) determined by all the lines of intersection of their corresponding pairs of planes is cut in a conic section by any plane \(\mathrm{E}\).}''

\end{Facing}

\SecKey{I19-s51}\NFolio{S1}{366}51. To carry the investigation we have begun (\Go{en-I19-s50}{§ 50}) through to its full extent, consider the following, which sets out the matter completely and clearly.

I. If two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in perspective with one and the same pencil of planes \(\mathrm{A}_{2}\) (which, for convenience in the present discussion, will be denoted by \(\mathrm{A}_{2}\) instead of \(\mathfrak{A}_{2}\) as before) (\Go{en-I19-s28}{§ 28}, III), they are projective to each other, and if they do not intersect, we can regard their position as an arbitrary oblique position in space. Since the corresponding pairs of points \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), etc., of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lie in the planes \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), etc., of the pencil of planes \(\mathrm{A}_{2}\), their projecting rays \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), etc., or \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) must lie in these planes too. Hence all the projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) meet the axis \(\mathrm{A}_{2}\) and so form a system of lines, each of which meets the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\). --- If, on the other hand, two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in perspective with one and the same line \(\mathrm{A}_{2}\), and thus projective to each other, and if their axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) do not lie in one plane, so that their position can be regarded as arbitrarily oblique, then the lines of intersection of every two corresponding planes, that is, the lines of intersection of the pairs of planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), \(\gamma\) and \(\gamma_{1}\), etc., plainly meet each of the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\).

II. If, conversely, we start from the requirement that, given any three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) in space, no two of which lie in one plane, we are to find other lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) meeting all three, then from what we have just seen (I) there are two ways to solve the problem in full:

\emph{a}) Imagine an arbitrary plane \(\alpha_{2}\) through one of the three given lines, say \(\mathrm{A}_{2}\). It cuts the other two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) at two points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), which determine a line \(\mathfrak{aa}_{1}\) or \(\mathrm{a}\) that plainly meets the requirement. Now imagine the plane \(\alpha_{2}\) turning about \(\mathrm{A}_{2}\). We see the line \(\mathrm{a}\) glide along the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), necessarily passing in turn into the position of every other line \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) that satisfies the problem. It follows at once that through each point of each of the two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) there passes \Sp{one}, but \Sp{only one}, line meeting all three. For in its motion the plane \(\alpha_{2}\) describes a pencil of planes \(\mathrm{A}_{2}\), so the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are projective (\Go{en-I19-s28}{§ 28}, III) with respect to the corresponding pairs of points \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), etc., at which they are cut in succession by that moving plane. That is, they are cut projectively by all the lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) that meet the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \NFolio{S1}{367}so that this family of straight lines consists of their projecting rays. The two lines meeting them, or projecting rays \(\mathrm{q}\), \(\mathrm{r}\), that are directed toward the infinitely distant points \(\mathfrak{q}\), \(\mathfrak{r}_{1}\) of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), and thus are the parallel rays (\Go{en-I19-s9}{§ 9}), are found when the moving plane \(\alpha_{2}\) comes into a position parallel to \(\mathrm{A}\) or \(\mathrm{A}_{1}\). For if it is parallel to \(\mathrm{A}\), it cuts the other line \(\mathrm{A}_{1}\) at the point \(\mathfrak{q}_{1}\), and if it is parallel to \(\mathrm{A}_{1}\), it meets \(\mathrm{A}\) at the point \(\mathfrak{r}\). The rays we then draw through these points \(\mathfrak{q}_{1}\), \(\mathfrak{r}\) parallel to the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are the parallel rays \(\mathrm{q}\), \(\mathrm{r}\) just mentioned. This also solves the problem: ``\Sp{To find the line} (\(\mathrm{q}\) or \(\mathrm{r}\)) \Sp{that meets any two lines} (\(\mathrm{A}_{2}\) and \(\mathrm{A}_{1}\), or \(\mathrm{A}_{2}\) and \(\mathrm{A}\)) \Sp{given} (in space) \Sp{and is parallel to a given third line} (\(\mathrm{A}\) or \(\mathrm{A}_{1}\))\Sp{.}''

Just as the two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are cut projectively by the family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\), so too are the two lines \(\mathrm{A}\), \(\mathrm{A}_{2}\), or \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), and thus all three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are cut projectively by this family.

\emph{b}) Take an arbitrary point \(\mathfrak{a}_{2}\) on one of the three given lines, say \(\mathrm{A}_{2}\), and imagine the two planes \(\alpha\), \(\alpha_{1}\) that join it to the other two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\). The line of intersection \(\mathrm{a}\) of these planes plainly meets the requirement above, that is, it meets the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\). Now imagine the point \(\mathfrak{a}_{2}\) moving along the line \(\mathrm{A}_{2}\). The line of intersection \(\mathrm{a}\) glides along the three fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), passing in turn into the position of every other line \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) that satisfies the problem. Through each point of the line \(\mathrm{A}_{2}\) there therefore passes \Sp{one}, and \Sp{only one}, line that meets the three fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\). As the point \(\mathfrak{a}_{2}\) traces the line \(\mathrm{A}_{2}\), the planes \(\alpha\), \(\alpha_{1}\) turn about the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) and so describe two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) that are projective to each other, since both are in perspective with the line \(\mathrm{A}_{2}\), and whose corresponding planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), \(\gamma\) and \(\gamma_{1}\), etc., have the family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) as their lines of intersection. When the infinitely distant point of the line \(\mathrm{A}_{2}\) takes the place of the moving point \(\mathfrak{a}_{2}\), the corresponding planes (\(\alpha\), \(\alpha_{1}\)) plainly become parallel to the line \(\mathrm{A}_{2}\), and consequently their line of intersection also becomes parallel to that line. This gives a second way to solve the special problem stated above (a): ``\Sp{to find a line that meets any two given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and is parallel to a given third line \(\mathrm{A}_{2}\)}''; if we draw through \(\mathrm{A}\), \(\mathrm{A}_{1}\) the two \NFolio{S1}{368}planes parallel to \(\mathrm{A}_{2}\), their line of intersection is the required line.

The family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) that meet the given lines consists of the lines of intersection of the corresponding pairs of planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), etc., of the two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\). In just the same way it consists of the lines of intersection for the two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{2}\) as well as for \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), and hence for three projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\).

III. Any three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) in space, no two of which lie in one plane, can thus (II) be met by an infinite family of other straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\). Moreover, every two of those three lines are cut projectively by this family of straight lines, and on the other hand they are the axes of two projective pencils of planes whose corresponding planes have the family of straight lines as their lines of intersection. Since the position of two such projective lines or pencils of planes, say \(\mathrm{A}\) and \(\mathrm{A}_{1}\), can be regarded as an arbitrary oblique position, we may conjecture, conversely, that the projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of any two obliquely situated projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), or the lines of intersection \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of the corresponding pairs of planes of any two obliquely situated projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), can always be met by many other lines, such as \(\mathrm{A}_{2}\). Here is how we can show that this conjecture is true:

\emph{a}) Suppose that two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in arbitrary oblique positions in space, and that we draw a line \(\mathrm{A}_{2}\) that meets any three of their projecting rays, say \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) (II). If we consider for a moment the family of straight lines that meet the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), the two given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are cut projectively by that family (II). Now the three lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) belong to both systems of projecting rays of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), and three projecting rays determine their projective relation. Consequently the original projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\) of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and the family of straight lines that meet the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are one and the same family of straight lines. Hence any line \(\mathrm{A}_{2}\) that meets any three projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) of the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) also meets all their other projecting rays \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\).

\emph{b}) Suppose that two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in arbitrary oblique positions, and that we draw a line \(\mathrm{A}_{2}\) that meets any three lines of intersection of corresponding pairs of planes, say the lines of intersection \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\) of the pairs of planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), \(\gamma\) and \(\gamma_{1}\). It must then also meet all the other lines of intersection \NFolio{S1}{369}of corresponding planes. For if we were to imagine, about the same axes \(\mathrm{A}\), \(\mathrm{A}_{1}\), two other pencils of planes projective to each other and both at the same time in perspective with the line \(\mathrm{A}_{2}\), so that every two corresponding planes pass through the same point of the line \(\mathrm{A}_{2}\), these could not differ from the given pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), since they would have in common with them the three corresponding pairs of planes just mentioned, and these are precisely what determine the projective relation.

From the two preceding considerations (a, b) we thus have:

\begin{Facing}
1) ``\Sp{The projecting rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in arbitrary oblique positions in space can be met by infinitely many lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\), and each of the latter meets all those projecting rays as soon as it meets any three of them.}''

\Across
1) ``\Sp{The lines of intersection \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of the corresponding planes of two obliquely situated projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) can be met by infinitely many lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\), and each of the latter meets all those lines of intersection as soon as it meets any three of them.}''

\end{Facing}

2) ``\Sp{Thus the projecting rays of two obliquely situated projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in space and the lines of intersection of the corresponding planes of two obliquely situated projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) have the same property: they form a family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\) that is met by another family of infinitely many straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\), with the following further property} (by II):

\begin{Facing}
\noindent \Sp{Any two lines belonging to either family are projective to each other, and in each case their projecting rays are the straight lines of the other family.}''

\Across
\noindent \Sp{Any two lines belonging to either family are the axes of projective pencils of planes, whose corresponding planes have the other family as their lines of intersection.}''

\end{Facing}

\Center{Or (II):}
\begin{Facing}
3) ``\Sp{If any three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are given in space, no two of which lie in one plane, there are infinitely many triples of points on them that lie on a} \NFolio{S1}{370}\Sp{line, so that the three lines can be met by an infinite family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\), and these in turn can be met by another family of straight lines to which the three given lines also belong;} or:

\Across
3) ``\Sp{If any three pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are given in space, no two of whose axes lie in one plane, there are infinitely many triples of planes in them \NFolioR{S1}{370}that intersect in a line meeting the three axes, so that these axes are met by a family of straight lines which are in turn met by another family of straight lines to which the three given axes belong;} or:

\end{Facing}

``\Sp{If any three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) in space meet any three other lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), then all the lines \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\) that meet the first three meet all the lines \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) that meet the last three}\Fn{With the help of the projective relations, this property is indisputably proved much more simply here than, for example, in the proof that \Name{Hachette} gives in the \Sp{Journal für Mathematik}, vol. I, p. 342.}; \Sp{and the two families of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\mathrm{e}\), \(\ldots\) are related to each other in this way:}

\begin{Facing}
\noindent \Sp{Any two lines belonging to the same family are projective to each other, and their projecting rays are the straight lines of the other family.}''

\Across
\noindent \Sp{Any two lines belonging to one family are the axes of projective pencils of planes, whose corresponding planes have the other family as their lines of intersection.}''

\end{Facing}

IV. Two such families of straight lines that meet each other fill a skew, curved surface of the second order, namely the ``\Sp{simple hyperboloid}'' (\emph{hyperboloïde à une nappe}\Qm{33}\Qt{33}{``hyperboloid of one sheet''}). In keeping with the preceding theorems, we may therefore also say:

\begin{Facing}
1) ``\Sp{Any two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying in arbitrary oblique positions in space generate a simple hyperboloid, that is, they and all their projecting rays, together with the family of straight lines that meet those rays, lie on a simple hyperboloid.}''

\Across
1) ``\Sp{Any two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying in arbitrary oblique positions in space generate a simple hyperboloid, that is, the lines of intersection of their corresponding planes, together with the family of straight lines that meet those lines of intersection, lie on a simple hyperboloid.}''

\end{Facing}

When we are to consider the simple hyperboloid in what follows as generated by two projective lines or pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), let it be denoted by \([\mathrm{AA}_{1}]\).

\NFolio{S1}{371}The preceding discussion also gives the following properties of the simple hyperboloid at once:

2) ``\Sp{The simple hyperboloid can be generated in two ways by moving a line \(\mathrm{a}\) or \(\mathrm{A}\) along three fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) or \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\)} (III, 3); \Sp{or it contains two families of straight lines (or two systems of rays) that meet each other and bear to each other the relation stated above} (III, 3), \Sp{namely:}

\begin{Facing}
\Sp{The lines of each family are projective to one another, and their projecting rays are the straight lines of the other family.}''

\Across
\Sp{The lines of each family are axes of projective pencils of planes, whose corresponding planes have the straight lines of the other family as their lines of intersection.}''

\end{Facing}

Since, then, each line of either family is the axis of a pencil of planes whose planes pass through the straight lines of the other family in each case, the following familiar property is immediate:

3) ``\Sp{Every plane that cuts the simple hyperboloid in any straight line always cuts it in another straight line as well, and these two lines do not belong to the same family.}''

Every such plane containing two rays of the hyperboloid is called a ``\Sp{tangent plane}'' to the hyperboloid, and the point at which the two rays in it intersect is called its ``\Sp{point of contact.}'' With this in mind, we can now state the propositions above (\Go{en-I19-s50}{§ 50}) as follows:

\begin{Facing}
4) ``\Sp{All the tangent planes to a hyperboloid that pass through any given point \(\mathfrak{D}\) envelop a cone of the second degree.}''

\Across
4) ``\Sp{The mutual intersection of a simple hyperboloid and any arbitrary plane \(\mathrm{E}\) is a conic section.}''

\end{Facing}

Since any two lines of one family are projective and have the other family as their projecting rays (2), and since in general, that is, when they are not similar, they have parallel rays (\Go{en-I19-s9}{§ 9}, I), there must be two lines of the other family parallel to them, one to each, and so it follows further:

5) ``\Sp{The two families of straight lines of a simple hyperboloid are parallel in pairs, that is, to any line of one family a particular line of the other family is parallel.}''

Later, in the third volume, further development will add the following property to the last proposition:

\NFolio{S1}{372}6) ``\Sp{All planes that can be drawn through the various pairs of parallel lines} (5) \Sp{of a simple hyperboloid meet at one and the same point, namely the center of the hyperboloid, and all touch a particular cone of the second degree, called the asymptotic cone of the hyperboloid.}''

Suppose, for example, that \(\mathrm{a}\) and \(\mathrm{A}\) are two parallel lines. If we consider the pencil of planes \(\mathrm{A}\), all its planes \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) will be parallel to the line \(\mathrm{a}\); and since they pass through the family of straight lines \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\), to which \(\mathrm{a}\) also belongs (3), the following proposition follows by taking the converse:

7) ``\Sp{If through the lines of one family of a simple hyperboloid we draw planes that are all parallel to any one line (\(\mathrm{a}\)) of that family, then all these planes intersect in one and the same line (\(\mathrm{A}\)), which belongs to the other family and is parallel to that particular line (\(\mathrm{a}\)).}''

There is still one remarkable property of the straight lines on a simple hyperboloid to point out, concerning their directions. Consider the hyperboloid as generated by two pencils of planes, say the pencils \(\mathrm{A}\), \(\mathrm{A}_{1}\), and imagine a third pencil of planes \(\mathfrak{A}\) equal to \(\mathrm{A}\) and so placed that the corresponding planes (and hence the axes too) of the pencils \(\mathrm{A}\), \(\mathfrak{A}\) are parallel, and that the axes of the pencils \(\mathfrak{A}\), \(\mathrm{A}_{1}\) intersect. These last two pencils of planes will then also be projective and will generate a cone \([\mathfrak{A}\mathrm{A}_{1}]\) of the second degree (\Go{en-I19-s38}{§ 38}, II). Since the corresponding planes of the pencils \(\mathrm{A}\), \(\mathfrak{A}\) are parallel and are therefore cut by the corresponding planes of the pencil \(\mathrm{A}_{1}\) in parallel lines, the rays of the hyperboloid \([\mathrm{AA}_{1}]\) are parallel to the rays of the cone \([\mathfrak{A}\mathrm{A}_{1}]\). In other words, we have the following interesting proposition:

8) ``\Sp{All the rays (straight lines) of a simple hyperboloid are parallel to the rays of a certain cone of the second degree, so that if through any point we imagine rays parallel to the rays of the hyperboloid, they fill a particular conical surface of the second degree}''\Fn{The rays of the hyperboloid are, in particular, parallel to those of its asymptotic cone (6), and each ray of the latter lies midway between the two rays of the hyperboloid to which it is parallel and with which it lies in a plane. I already communicated this property, together with the properties above (3, 5, 6, 7, 8 and 9, b), on an earlier occasion, in \Sp{Journ. f. Mathem.}, vol. II, p. 268. (Cf. \Go{en-f-S2-145}{p. 145} of this edition.)}.

\NFolio{S1}{373}From the last proposition and the propositions above (2, 4 right) it follows further:

9) ``Besides the cases above (1, 2), the simple hyperboloid is also determined, among other ways, by the following data and generated as indicated in each case, namely:

a) ``when any two straight lines belonging to one family and any plane section (4 right) of the hyperboloid are given, that is, when there are given in space any conic section \(\mathrm{K}\) and any two lines cutting it, say \(\mathrm{A}\), \(\mathrm{A}_{1}\), neither of which lies in its plane and which do not lie in a plane together; for if a third line \(\mathrm{a}\) is then moved so that it always cuts the three given fixed elements \(\mathrm{K}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\), it traces the surface in question; or if through each point of the conic section \(\mathrm{K}\) a line is drawn cutting the two given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (II), all the lines so drawn make up one family, and the two given lines belong to the other family of straight lines on that surface;''

b) ``when we are given any two straight lines belonging to one family and any cone to whose rays both families of straight lines are parallel; that is, when there are given any cone \(\mathrm{K}\) of the second degree and any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) that are parallel to two rays of the cone but do not lie in a plane; for then a third line traces the surface in question if it moves so as always to cut the two given fixed lines and always to run parallel to a ray of the cone; or if for each ray of the cone a line is drawn parallel to it and cutting the two given lines (II), all such lines make up one family, and the two given lines belong to the other family of straight lines on that surface;''

c) ``when any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) belonging to the same family and the directions of any three other lines are given; for since these are the directions of three lines of the one family as well as of the other (5), we can thus find (by II) the three lines that cut the two given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), that is, that do not belong to the same family as these. This brings us to case (2) above; (the present case can also be reduced to the preceding one (b)).''

Finally, as is easy to see, it also follows:

10) ``\Sp{The simple hyperboloid is determined in form or kind as soon as the directions of any five of its rays \NFolio{S1}{374}are given, that is, the directions of all the remaining rays, and hence the asymptotic cone, are then determined exactly.}''

\SecKey{I19-s52}52. In special cases, where the projective forms under consideration are either similar or in a particular position relative to one another, the surface they generate, which above was in general the simple hyperboloid (\Go{en-I19-s51}{§ 51}, IV), takes on a special shape or passes into limiting cases that lead to various interesting propositions, some of them familiar.

I. Suppose that any two lines that do \Sp{not} intersect, in one of the two families of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) and \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) (\Go{en-I19-s51}{§ 51}, IV), say the two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), are \Sp{projectively similar}. Their infinitely distant points must then correspond (\Go{en-I19-s13}{§ 13}, I), so one of their projecting rays, that is, a line of the other family (\(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\)), must be infinitely distant. Thus not only those two lines but any two lines of the first family \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) are \Sp{projectively similar}, since they have the same infinitely distant projecting ray. Consider the pencil of planes that has any line of the first family, say the line \(\mathrm{A}_{2}\), as its axis. Its planes \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) will pass through the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) (\Go{en-I19-s51}{§ 51}, IV), and the plane directed toward the infinitely distant line just mentioned will necessarily be parallel to the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), since it is directed toward their infinitely distant points. This plane therefore brings together the directions of the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\); and since the same holds if, instead of the line \(\mathrm{A}_{2}\), we take any of the remaining lines \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\), and since the directions of the first two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) determine all the directions in a plane, the directions of all the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\mathrm{A}_{4}\), \(\ldots\) must belong to a single plane. That is, the lines of this family must all be parallel to one plane, and through each line we can draw such a plane, to which they are all parallel and which therefore contains all their directions. All such planes are consequently parallel to one another; they form a pencil of planes consisting of a system of parallel planes whose axis is the infinitely distant line of the second family just mentioned. To make this easier to keep in mind, let us denote this infinitely distant line by \(\mathrm{e}\). The parallel planes are then called \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\varepsilon_{3}\), \(\ldots\), in the order in which they pass through the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\). Since these parallel planes pass through the first family of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), they cut the other family along those lines, and they cut it \Sp{projectively similarly}, since parallel planes divide all lines \NFolio{S1}{375}that they meet in the same ratio. Thus the first family likewise cuts the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) \Sp{projectively similarly}, so the latter must have the same properties as the former. One of its projecting rays, that is, a line of the first family, which we may call \(\mathrm{A}_{\mathrm{n}}\), must be infinitely distant; further, its lines must all be parallel to a plane, so that through each of them passes a plane to which they are all parallel, and all these planes, called \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\delta_{\mathrm{n}}\), \(\ldots\) in order, are parallel to one another and form a pencil of planes whose axis is the infinitely distant line \(\mathrm{A}_{\mathrm{n}}\) of the first family just mentioned.

Now consider again the pencil of planes \(\mathrm{A}_{2}\) mentioned earlier, whose planes \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) pass through the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\), and look at the plane pencil of rays in which one of the parallel planes \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\), say the plane \(\alpha_{\mathrm{n}}\), cuts it. Call this pencil of rays \(\alpha_{\mathrm{n}}\) as well. The rays \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) of this pencil will plainly be parallel to the lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) of the second family (since if, for example, a line \(\mathrm{a}\) is parallel to a plane \(\alpha_{\mathrm{n}}\), then every plane \(\alpha_{2}\) through \(\mathrm{a}\) cuts the plane \(\alpha_{\mathrm{n}}\) in a ray \(\mathrm{a}_{\mathrm{n}}\) parallel to \(\mathrm{a}\)). It follows that this family of straight lines contains exactly all the directions of a plane pencil of rays \(\alpha_{\mathrm{n}}\), or exactly all the directions of a plane \(\alpha_{\mathrm{n}}\). For the same reasons, the first family of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) must also include all the directions of a plane pencil of rays, or of a plane, namely the parallel planes \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\) passing through them. Now the pencil of planes \(\mathrm{A}_{2}\) is in perspective, on the one hand, with the plane pencil of rays \(\alpha_{\mathrm{n}}\) with respect to the elements \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) and \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\), and, on the other hand, with the line \(\mathrm{A}\) with respect to the elements \(\alpha_{2}\), \(\beta_{2}\), \(\gamma_{2}\), \(\ldots\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) (where \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) are the points at which the line \(\mathrm{A}\) is also cut by the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\)). Consequently the plane pencil of rays \(\alpha_{\mathrm{n}}\) and the line \(\mathrm{A}\) are projective with respect to the elements \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\). And since the line \(\mathrm{A}\) is also projective with all the other lines of the first family \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), it follows that the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) is parallel to the rays \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) of a plane pencil of rays \(\alpha_{\mathrm{n}}\) that is projective with the lines of the first family \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\). Likewise, the first family of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) is parallel to the rays of a plane pencil that is projective with the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) and that, if drawn, for instance, in the plane \(\varepsilon\), is to be called \(\varepsilon\). As we noted earlier, the two families of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) are parallel to two planes \(\varepsilon\), \(\alpha_{\mathrm{n}}\) (or rather to \NFolio{S1}{376}two systems of parallel planes \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\)), exhausting exactly all their directions, whereas earlier, in the general case, they were parallel to the rays of a cone of the second degree (the asymptotic cone) (\Go{en-I19-s51}{§ 51}, IV, 8). It follows that in the present case this cone has split into those two planes and thus passed into a limiting case. Further, since each of those planes passes through a line at a finite distance and a line at infinity, and since the intersection of two such lines is necessarily infinitely distant, their points of contact (\Go{en-I19-s51}{§ 51}, IV) with the curved surface (which is filled by the two families of straight lines) are infinitely distant. Thus each such plane may be called an ``\Sp{asymptotic plane},'' so that in the present case the surface has two systems of asymptotic planes \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\).

The lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) of one family are projectively similar with respect to the points at which the asymptotic planes \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\) cut them (since those planes pass through the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\)). Thus any two of them inclined at equal angles to those planes will plainly be \Sp{projectively equal}. It is easy to show that they are indeed projectively equal in pairs, and that the same holds for the second family of straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\). Consider two asymptotic planes, say \(\varepsilon\) and \(\alpha_{\mathrm{n}}\), call their line of intersection \(\mathrm{X}\), and imagine in the latter plane \(\alpha_{\mathrm{n}}\) the plane pencil of rays \(\alpha_{\mathrm{n}}\) whose rays \(\mathrm{a}_{\mathrm{n}}\), \(\mathrm{b}_{\mathrm{n}}\), \(\mathrm{c}_{\mathrm{n}}\), \(\ldots\) are parallel to the lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\). One particular ray will be perpendicular to the line of intersection \(\mathrm{X}\), and the remaining rays go in pairs that make equal angles both with that ray and with the line of intersection \(\mathrm{X}\), and so are necessarily inclined at equal angles to the first plane \(\varepsilon\). It follows further that the lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) parallel to them also make equal angles of inclination with the plane \(\varepsilon\) in pairs, and are therefore projectively equal in pairs. But the line parallel to the particular ray perpendicular to the line of intersection \(\mathrm{X}\) cannot be projectively equal to any other line. Suppose this is the line \(\mathrm{a}\), through which the asymptotic plane \(\alpha_{\mathrm{n}}\) passes; then \(\mathrm{a}\) is perpendicular to \(\mathrm{X}\). For the same reasons, among the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\) of the first family there must be a particular one that is projectively equal to no other. Suppose it is the line \(\mathrm{A}\), through which the asymptotic plane \(\varepsilon\) passes; then \(\mathrm{A}\) is also perpendicular to \(\mathrm{X}\). Hence the tangent plane (\(\mathrm{aA}\)) through the two lines \(\mathrm{a}\), \(\mathrm{A}\) must be perpendicular to the line of intersection \(\mathrm{X}\), and therefore to both systems of asymptotic planes \NFolio{S1}{377}\(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\) at once. In these circumstances \(\mathrm{X}\) is called the ``\Sp{axis},'' and the point of intersection of the lines \(\mathrm{a}\), \(\mathrm{A}\), or the point of contact of the plane (\(\mathrm{aA}\)), which we may call \(\mathfrak{A}\), is called the ``\Sp{vertex}'' of the curved surface.

If any arbitrary plane \(\mathrm{E}\) cuts the curved surface, the section must plainly be a hyperbola in general. For since the surface has two infinitely distant lines, the section must have two infinitely distant points, namely those toward which the two lines of intersection of the asymptotic planes \(\varepsilon\), \(\alpha_{\mathrm{n}}\) with the plane \(\mathrm{E}\) are directed. The section must therefore be a hyperbola whose asymptotes are parallel to those lines of intersection. But in the special case in which those lines of intersection are parallel to the axis \(\mathrm{X}\) (that is, where the cutting plane \(\mathrm{E}\) is parallel to the axis \(\mathrm{X}\), or to the line of intersection of any two asymptotic planes), and are thus directed toward a \Sp{single} infinitely distant point, the hyperbola passes into a parabola. Two lines from the two families of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) are also parallel to the asymptotes of that hyperbola, namely, in each case, the two lines parallel to the lines of intersection in which the plane \(\mathrm{E}\) cuts the asymptotic planes \(\varepsilon\), \(\alpha_{\mathrm{n}}\).

Any two lines from one of the two families \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\), for example the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), are axes of two projective pencils of planes whose corresponding planes have the other family in each case as their lines of intersection (\Go{en-I19-s51}{§ 51}, III). But the two corresponding planes that have the infinitely distant line \(\mathrm{e}\) of the other family as their line of intersection, that is, the planes \(\varepsilon\), \(\varepsilon_{1}\), must necessarily be parallel. And since this is the only feature that distinguishes the two pencils of planes in this case, it is clear that, conversely, if any two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) are in such an oblique position that a pair of corresponding planes is parallel, then all the circumstances and properties given above must hold.

In these special circumstances the curved surface is no longer called a simple hyperboloid, but a ``\Sp{hyperbolic paraboloid}.'' From the preceding consideration follow these properties and ways of generating the hyperbolic paraboloid:

1) ``\Sp{The hyperbolic paraboloid has, among others, the following essential properties: a) it contains two families of straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) that cut each other projectively similarly; the lines of each family are also projectively equal in pairs, so that each line is projectively equal to a particular other line; two lines} \NFolio{S1}{378}\Sp{\(\mathrm{A}\), \(\mathrm{a}\), one from each family, are exceptions, that is, they have no equals; b) two other lines \(\mathrm{A}_{\mathrm{n}}\), \(\mathrm{e}\), one from each family, are infinitely distant; c) through each family of straight lines passes a system of parallel planes, which are directed toward the infinitely distant line of the other family and are therefore asymptotic planes, so that the paraboloid has two systems of parallel asymptotic planes \(\varepsilon\), \(\varepsilon_{1}\), \(\varepsilon_{2}\), \(\ldots\), \(\alpha_{\mathrm{n}}\), \(\beta_{\mathrm{n}}\), \(\gamma_{\mathrm{n}}\), \(\ldots\); d) the lines of each family are parallel to the asymptotic planes that pass through the same family, and they include exactly all the directions of those planes, so that the rays of a pencil of rays in one of these planes represent exactly the directions of all those lines, that is, each ray is parallel to a particular line, and conversely; e) every such pencil of rays whose rays are parallel to the lines of one family is projective with the lines of the other family (each point at which one of the latter lines is cut by one of the former corresponding to the ray of the pencil parallel to the line that cuts it); f) any two projectively equal lines (a) of one family are inclined at equal angles to the asymptotic planes that pass through the other family, and conversely; g) the two particular lines \(\mathrm{A}\), \(\mathrm{a}\) that are projectively equal to no other lines are perpendicular in direction to the lines of intersection of the two systems of asymptotic planes, so that their plane (\(\mathrm{aA}\)) is perpendicular to all the asymptotic planes and to their lines of intersection; their point of intersection \(\mathfrak{A}\) is called the vertex, and the line of intersection \(\mathrm{X}\) of the asymptotic planes \(\varepsilon\), \(\alpha_{\mathrm{n}}\) passing through them is called the axis; their plane (\(\mathrm{aA}\)), the tangent plane at the vertex, is the only tangent plane perpendicular to the axis \(\mathrm{X}\); h) finally, an arbitrary plane \(\mathrm{E}\) cuts the paraboloid in general in a hyperbola whose asymptotes are parallel to the lines of intersection in which it cuts the two systems of asymptotic planes, and hence also to two lines that belong to the two families of straight lines (a); and only in the special case in which the cutting plane \(\mathrm{E}\) is parallel to the axis \(\mathrm{X}\) is the paraboloid cut in a parabola}''\Fn{The so-called oblique quadrilateral that \Name{M. Hirsch} considers in his \Sp{Sammlung geometrischer Aufgaben}, vol. II, p. 238, is, as will be seen, a bounded part of a hyperbolic paraboloid, and the properties proved there follow directly from those given above.}.

\NFolio{S1}{379}2) ``\Sp{The hyperbolic paraboloid is determined, among others, in the following cases and is generated in the ways indicated:}

a) \Sp{by any two projectively similar or projectively equal lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying in any oblique position in space; the lines belong to one family, and their projecting rays are all the straight lines of the other family;}

b) \Sp{by any two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying obliquely in space, but so that a pair of corresponding planes is parallel; the axes of the pencils belong to one family, and the lines of intersection of their corresponding planes are the straight lines of the other family;}

c) \Sp{by two projective pencils of planes, one of which consists of a system of parallel planes and so has an infinitely distant axis (\(\mathrm{A}_{\mathrm{n}}\) or \(\mathrm{e}\)), while the axis of the other cuts those planes; their axes belong to one family, the lines of intersection of their corresponding planes are the straight lines of the other family, and the parallel planes are one system of asymptotic planes;}

d) \Sp{by any three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) parallel to a plane \(\varepsilon\), but no two of which lie in a plane; the plane \(\varepsilon\) is an asymptotic plane, the lines belong to one family, and all lines cutting them are the straight lines of the other family; or a line \(\mathrm{a}\) that moves so as always to cut those three traces the other family of straight lines and thus the surface named above;}

e) \Sp{by any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in space and by any plane \(\alpha_{\mathrm{n}}\) cutting them, which is taken as an asymptotic plane; the lines belong to one family, and all lines that cut them and are parallel to the plane \(\alpha_{\mathrm{n}}\) are the straight lines of the other family; or a line \(\mathrm{a}\) that moves so as always to cut those two lines and always to be parallel to the plane traces the surface in question;}

f) \Sp{by any line \(\mathrm{A}\) and any plane pencil of rays \(\alpha_{\mathrm{n}}\) that are projective and so placed that the line is not parallel to the plane of the pencil;} \NFolio{S1}{380}\Sp{the plane of the pencil of rays is an asymptotic plane, and the line belongs to one family; the lines that cut it and are each parallel to the ray of the pencil corresponding to their point of intersection are the straight lines of the other family; or a line \(\mathrm{a}\) that moves so as always to cut the line \(\mathrm{A}\) and at each instant to be parallel to the ray of the pencil corresponding to its point of intersection traces the surface in question}''\Fn{In the limiting case in which the given line \(\mathrm{A}\) becomes parallel to the plane of the pencil of rays \(\alpha_{\mathrm{n}}\) (cuts it at an infinitely distant point), a parabola takes the place of the curved surface in question. That is, the lines determined in the way indicated (the second family of straight lines), together with the given line \(\mathrm{A}\), make up all the tangents to a parabola whose plane is parallel to the plane of the pencil of rays.}.

The number of these cases can easily be increased, for example by taking the hyperbola and parabola (1, h) as determining elements too\Fn{The main synthetic feature distinguishing the present surface from the simple hyperboloid is that it contains two infinitely distant lines. Thus, as soon as we know for any reason that the curved surface generated has one (or two) infinitely distant lines, we can conclude that it is no longer the general simple hyperboloid but the surface named above.}.

II. There is a special case of the hyperbolic paraboloid that stands in much the same relation to the general case as the equilateral hyperbola does to an arbitrary hyperbola, namely the case in which the two systems of asymptotic planes are \Sp{perpendicular} to each other. If \(\mathrm{A}\), \(\mathrm{a}\) have the property assigned to them in the preceding consideration (I), of being perpendicular to the line of intersection \(\mathrm{X}\) of the asymptotic planes \(\varepsilon\), \(\alpha_{\mathrm{n}}\), then in the special case just mentioned \(\mathrm{A}\) will be perpendicular to the plane \(\alpha_{\mathrm{n}}\) and \(\mathrm{a}\) to the plane \(\varepsilon\). Hence \(\mathrm{A}\) will be \Sp{perpendicular} to all the lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\), and \(\mathrm{a}\) to all the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), \(\ldots\), since these families of straight lines are parallel to those planes \(\alpha_{\mathrm{n}}\), \(\varepsilon\). If in these circumstances we call the curved surface an ``\Sp{equilateral hyperbolic paraboloid},'' the following special properties and ways of generating it follow (I, 1):

1) ``\Sp{In the equilateral hyperbolic paraboloid, a) the two systems of asymptotic planes are perpendicular to each other; b) a particular line from each family of straight lines is perpendicular to all the lines of the other family (and to the asymptotic planes that} \NFolio{S1}{381}\Sp{pass through them).}'' And conversely:

2) ``\Sp{If in a hyperbolic paraboloid a line of one family is perpendicular to any two lines of the other family, or to an asymptotic plane, then the paraboloid is equilateral.}''

3) ``\Sp{The equilateral hyperbolic paraboloid is determined and generated:}

a) \Sp{by any two projectively similar lines, as soon as they are placed in such an oblique position in space that both are perpendicular to one and the same projecting ray;}

b) \Sp{by any two projective pencils of planes, as soon as they are placed in such an oblique position that, of the two pairs of corresponding planes that enclose the corresponding right angles} (\Go{en-I19-s30}{§ 30}, VI), \Sp{one or the other pair is parallel; the line of intersection of the other pair is then one of the lines \(\mathrm{A}\), \(\mathrm{a}\) named above;}

c) \Sp{by two projective pencils of planes, one consisting of parallel planes to which the axis of the other is perpendicular; that axis is then one of the lines \(\mathrm{A}\), \(\mathrm{a}\) named above;}

d) 1) \Sp{by any three lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), no two of which lie in a plane, but which cut a fourth line \(\mathrm{a}\) at right angles; or: 2) by any two lines that do not lie in a plane, if they are taken as lines of the same family, one of them as one of the particular lines \(\mathrm{A}\), \(\mathrm{a}\) named above; a third line that moves so as always to cut the two given fixed lines and always to be perpendicular to one of them traces the surface in question;}

e) \Sp{by any two lines that do not lie in a plane, and any plane passing through a third line whose direction is perpendicular to those two lines} (it may cut them as well), \Sp{if those two lines are taken as belonging to one family and the plane as an asymptotic plane; a line that moves so as always to cut the two fixed lines and always to remain parallel to the fixed plane will then trace the surface \NFolio{S1}{382}in question} (the asymptotic plane can also be given under the following conditions: as a plane perpendicular to any other plane parallel to both lines; or as a plane so placed that the planes of the angles of inclination that the two lines make with it are parallel);

f) \Sp{by a line (\(\mathrm{A}\)) and a plane pencil of rays (\(\alpha_{\mathrm{n}}\)) that are projective, the line being perpendicular to the plane of the pencil, if the line is taken as belonging to one family of straight lines and the rays of the pencil as parallel to the other family of straight lines; a line that moves so as always to cut the given fixed line and at each instant to be parallel to the ray of the pencil corresponding to its point of intersection (in the projective relation) will then trace the surface named above.}''

\SecKey{I19-s53}53. The following are other special cases (\Go{en-I19-s52}{§ 52}) in which there is something distinctive about the way projective forms generate curved surfaces, and about the shape and properties of those surfaces:

I. Let us begin with a few properties whose truth follows from the first elements of geometry. If we consider any two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in a plane, we find that for each ray of one pencil there is a particular ray of the other perpendicular to it. Suppose that the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) of the pencil \(\mathfrak{B}\) are perpendicular in order to the rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\) of the pencil \(\mathfrak{B}_{1}\). The points of intersection of these pairs of mutually perpendicular rays lie on a circle that has as its diameter the line \(\mathfrak{BB}_{1}\) joining the centers of the pencils. Hence the pencils are projective with respect to their pairs of mutually perpendicular rays (\Go{en-I19-s38}{§ 38}, III). Thus:

``\Sp{Any two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying in a plane are projective with respect to their mutually perpendicular rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\), \(\ldots\) and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{d}_{1}\), \(\ldots\), and generate a circle in which their centers are the endpoints of a diameter}''\Fn{The familiar converse of this theorem is: \NPar ``\Sp{If a right angle (\(\mathrm{aa}_{1}\)) moves in a plane so that its sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) always pass through any two fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), then} \Sp{its vertex (\(\mathrm{aa}_{1}\)) traces a circle whose diameter is the distance between the fixed points.}'' \NPar This theorem and the one above, incidentally, are only special cases of those we get under the same conditions if we take any other fixed angle instead of a right angle.}.

\NFolio{S1}{383}With this simple theorem it is now easy to show that similar propositions hold for two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying in a pencil of rays \(\mathfrak{D}\), and for two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying arbitrarily in space or in a pencil of rays \(\mathfrak{D}\), and that several remarkable consequences can be drawn from them.

II. Consider two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) whose axes have any position relative to each other (provided their directions are not perpendicular). For each plane of one pencil there will be a particular plane of the other perpendicular to it, so that their planes are mutually perpendicular in pairs. Suppose that the planes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) of the pencil of planes \(\mathrm{A}\) are perpendicular in order to the planes \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\delta_{1}\), \(\ldots\) of the pencil \(\mathrm{A}_{1}\), and call the lines of intersection of the pairs of mutually perpendicular planes \(\mathrm{a}_{2}\), \(\mathrm{b}_{2}\), \(\mathrm{c}_{2}\), \(\mathrm{d}_{2}\), \(\ldots\) in order. Now consider any plane \(\mathrm{E}\) perpendicular to the axis of one pencil of planes, say to \(\mathrm{A}\). It will cut the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) whose centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lie on the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) and whose rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\), \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) lie in the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) (\Go{en-I19-s27}{§ 27}, II); and the plane \(\mathrm{E}\) will be perpendicular to all the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), since it is perpendicular to the axis \(\mathrm{A}\). Now it is clear that, since, for example, the planes \(\mathrm{E}\), \(\alpha_{1}\) are both perpendicular to the plane \(\alpha\), their line of intersection \(\mathrm{a}_{1}\) is also perpendicular to that plane and hence to the line \(\mathrm{a}\), since the latter lies in the plane \(\alpha\). For the same reasons, any two rays with matching names in the pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), hence \(\mathrm{b}\) and \(\mathrm{b}_{1}\), \(\mathrm{c}\) and \(\mathrm{c}_{1}\), \(\mathrm{d}\) and \(\mathrm{d}_{1}\), etc., are perpendicular to each other. It follows: a) that the points of intersection of all these pairs of rays lie on a circle whose diameter is the line \(\mathfrak{BB}_{1}\) joining the centers of the pencils (I); and further: b) that the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are projective with respect to those pairs of rays, and c) that the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) are therefore also projective with respect to their pairs of mutually perpendicular planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), \(\gamma\) and \(\gamma_{1}\), etc. (since they are in perspective with those pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\)), and that they therefore generate d) in general a special simple hyperboloid (\Go{en-I19-s51}{§ 51}, IV, 1), or e) when their axes intersect, a special cone of the second degree (\Go{en-I19-s38}{§ 38}, II). The plane \(\mathrm{E}\) cuts the hyperboloid or cone in the \NFolio{S1}{384}circle just mentioned (a), whose diameter \(\mathfrak{BB}_{1}\) is perpendicular to the axis \(\mathrm{A}\) (since this axis is perpendicular to \(\mathrm{E}\)), so that f) this diameter \(\mathfrak{BB}_{1}\) traces an equilateral hyperbolic paraboloid (\Go{en-I19-s52}{§ 52}, II, 3, d, 2) when the plane \(\mathrm{E}\) moves parallel to itself. Finally, it follows further g) that the pencil of planes \(\mathrm{A}\) and the plane pencil of rays \(\mathfrak{B}_{1}\) are projective with respect to their pairs of mutually perpendicular elements \(\alpha\) and \(\mathrm{a}_{1}\), \(\beta\) and \(\mathrm{b}_{1}\), \(\gamma\) and \(\mathrm{c}_{1}\), etc., since both are projective with the plane pencil of rays \(\mathfrak{B}\). Or, plainly, we can say conversely that if from any point \(\mathfrak{B}_{1}\) we drop perpendiculars \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) to the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of an arbitrary pencil of planes \(\mathrm{A}\), then all the perpendiculars form a plane pencil of rays \(\mathfrak{B}_{1}\) whose plane \(\mathrm{E}\) (or \(\mathfrak{B}_{1}\)) is perpendicular to the axis \(\mathrm{A}\) of the pencil of planes, and which is projective with that pencil of planes with respect to their pairs of mutually perpendicular elements. The relation is such that any two corresponding angles, for instance (\(\mathrm{a}_{1}\mathrm{b}_{1}\)) and (\(\alpha\beta\)), that is, the angle between any two rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) and the angle between their corresponding planes \(\alpha\), \(\beta\), are equal or add up to two right angles.

Note also the following:

h) If from any point \(\mathfrak{D}\) we drop perpendiculars \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\); \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) to the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\); \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) of the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), they form two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) that are projective with the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), respectively (g). They are consequently projective with each other as well, in such a way that any two corresponding rays, for instance \(\mathrm{a}\) and \(\mathrm{a}_{1}\), are perpendicular to each other, since these are perpendiculars to planes \(\alpha\) and \(\alpha_{1}\) that are perpendicular to each other (g); thus the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) will in general generate a cone of the second degree. (We can also see this by supposing, when the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) intersect (e), that the plane \(\mathrm{E}\) named above passes through their point of intersection, which we may call \(\mathfrak{D}\), is perpendicular to the axis \(\mathrm{A}\), and cuts the other pencil of planes \(\mathrm{A}_{1}\) in a pencil of rays \(\mathfrak{B}_{1}\). The rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) of the latter are then still perpendicular to the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of the pencil of planes \(\mathrm{A}\), just as in the preceding consideration. If we now imagine any other plane through the point \(\mathfrak{D}\) cutting the pencil of planes \(\mathrm{A}\) in a plane pencil of rays \(\mathfrak{B}\), then the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) of the latter will be perpendicular to the rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) of the pencil of rays \(\mathfrak{B}_{1}\), and the two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) will be projective with respect to their pairs of mutually perpendicular rays, since they are projective with the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-I19-s30}{§ 30}, V), and will consequently generate a cone of the second degree.) i) If the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (h) are cut by any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), the lines will be projective with respect to the points \(\mathfrak{a}\), \NFolio{S1}{385}\(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\); \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\ldots\) at which the rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\); \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{c}_{1}\), \(\ldots\) of the pencils meet them (since the pencils are projective with each other), so that any two corresponding points, for example \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), are seen from the point \(\mathfrak{D}\) at a right angle (\(\mathrm{aa}_{1}\)), and so that if the lines do not lie in a plane, they generate a simple hyperboloid (\Go{en-I19-s51}{§ 51}, IV, 1), and if they do lie in a plane, they generate a conic section.

This consideration leads to the following series of propositions:

1) ``\Sp{Two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) whose axes do not lie in a plane are projective with respect to their pairs of mutually perpendicular planes \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), \(\gamma\) and \(\gamma_{1}\), etc. (c), and so generate a special simple hyperboloid. Every plane perpendicular to the axis of either pencil of planes cuts it in a circle that has the endpoints of a diameter on those axes, and all such diameters, in either system of circles, lie on an equilateral hyperbolic paraboloid.}'' Or:

2) ``\Sp{If the faces \(\alpha\), \(\alpha_{1}\) of a right dihedral angle (\(\alpha\alpha_{1}\)) turn about any two fixed lines (axes) \(\mathrm{A}\), \(\mathrm{A}_{1}\) that do not lie in a plane, its edge \(\mathrm{a}_{2}\) traces a special simple hyperboloid that passes through the two fixed lines and has the further property that every plane \(\mathrm{E}\) perpendicular to one or the other line cuts it in a circle, that the endpoints of a diameter of this circle lie on those lines, and that all such diameters of either system of circles, taken on its own, lie on an equilateral hyperbolic paraboloid}''\Fn{\Name{Binet} first proved the first part of this theorem, in vol. II, p. 71 of the \emph{Correspondance sur l'Ecole impériale Polytechnique.} When I proposed the theorem for proof in the Journal für Mathematik, vol. II, some properties were left out by an oversight. (Cf. \Go{en-f-S1-162}{p. 162} of this edition.)}.

\begin{Facing}
3) ``\Sp{Two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying in a pencil of rays \(\mathfrak{D}\) (h) are projective with respect to their pairs of mutually perpendicular rays, and so generate a special cone of the second degree whose center \NFolio{S1}{386}is at \(\mathfrak{D}\), and which touches the planes of the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) along the rays perpendicular to their line of intersection, on which the rays corresponding to them must plainly coincide} (\Go{en-I19-s38}{§ 38}, II).''

\Across
3) ``\Sp{Two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying in a pencil of rays \(\mathfrak{D}\) are projective with respect to their pairs of mutually perpendicular planes, and so generate a special cone of the second degree whose center is at \(\mathfrak{D}\),} \NFolioR{S1}{386}\Sp{and which every plane \(\mathrm{E}\) perpendicular to the axis of either pencil of planes cuts in a circle in which the endpoints of a diameter always lie on those two axes.}''

\end{Facing}

\Center{Or:}
\begin{Facing}
4) ``\Sp{If a right angle (\(\mathrm{aa}_{1}\)) turns about its fixed vertex \(\mathfrak{D}\), which lies on the line of intersection of any two fixed planes \(B\), \(B_{1}\), so that its sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) always lie in those planes, then its plane always touches a certain special cone of the second degree, whose center is that fixed vertex \(\mathfrak{D}\), and which touches the two fixed planes along the lines perpendicular to their mutual line of intersection.}''

\Across
4) ``\Sp{If a right dihedral angle (\(\alpha\alpha_{1}\)) moves so that its planes \(\alpha\), \(\alpha_{1}\) always pass through any two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) intersecting at a point \(\mathfrak{D}\), then its edge traces a certain special cone of the second degree, whose center is that point of intersection \(\mathfrak{D}\), and which every plane \(\mathrm{E}\) perpendicular to one or the other of those fixed lines cuts in a circle in which the endpoints of a diameter lie on those lines}''\FnM{en26}.

\end{Facing}\FnT{en26}{\Name{Hachette} seems to have been the first to prove this theorem, \emph{Correspondance sur l'Ecole Polytechnique}, vol. I, p. 179.}

Or, by \Go{en-I19-s34}{§ 34} and \Go{en-I19-s48}{§ 48}, the latter propositions (3) and (4) can be recast as spherical propositions as follows:

\begin{Facing}
5) ``\Sp{Any two great circles \(\mathrm{H}\), \(\mathrm{H}_{1}\) on a sphere are projective with respect to their pairs of points a quadrant apart, and so generate a special spherical conic section that touches those great circles at the points a quadrant away from their} \NFolio{S1}{387}\Sp{mutual points of intersection.}''

\Across
5) ``\Sp{Any two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) on a sphere are projective with respect to their pairs of mutually perpendicular rays, and so generate a special spherical conic section that passes through the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) of the pencils of rays and whose tangents at these points are perpendicular to the} \NFolioR{S1}{387}\Sp{great circle \(\mathfrak{BB}_{1}\) through them.}''

\end{Facing}

\Center{Or:}
\begin{Facing}
6) ``\Sp{If a quadrant \(\mathfrak{aa}_{1}\) moves on a sphere so that its endpoints \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) always lie on any two fixed great circles \(\mathrm{H}\), \(\mathrm{H}_{1}\), then it always touches a certain spherical conic section that also touches the fixed great circles, at the points midway between their mutual points of intersection.}'' Or: ``\Sp{If the angle at the apex of a spherical triangle is given in magnitude and position, and its base is a quadrant, then in all its different positions the base always touches a certain spherical conic section that touches the sides of the fixed angle at the points a quadrant away from its vertex.}''

\Across
6) ``\Sp{If a spherical right angle (\(\mathrm{aa}_{1}\)) moves so that its sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) always pass through any two fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), then its vertex (\(\mathrm{aa}_{1}\)) traces a certain spherical conic section that passes through the fixed points and whose tangents at these points are perpendicular to the great circle through them.}'' Or: ``\Sp{If the base of a spherical triangle is given in length and position, and the angle at its apex is a right angle, then the locus of that apex is a certain spherical conic section that passes through the endpoints of the fixed base and whose tangents at these points are perpendicular to the base.}''

\end{Facing}

It follows further (i):

7) ``\Sp{Any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in space are projective with respect to their pairs of points that are seen at right angles from any point \(\mathfrak{D}\), that is, toward which pairs of mutually perpendicular rays run from that point. Thus the family of straight lines joining those pairs of points lies on a simple hyperboloid, and the planes of all those right angles touch a cone of the second degree whose center is at the point \(\mathfrak{D}\) just named} (\Go{en-I19-s50}{§ 50}).'' Or:

8) ``\Sp{If a right angle (\(\mathrm{aa}_{1}\)) moves about its vertex, which lies at any fixed point \(\mathfrak{D}\), so that its} \NFolio{S1}{388}\Sp{sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) always cut any two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) that do not lie in a plane, then the line through the two points of intersection in each position traces a simple hyperboloid on which the two fixed lines also lie, and the plane of the moving angle always touches a certain cone of the second degree whose center is that fixed point \(\mathfrak{D}\), and which the two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) also touch}''\Fn{\Name{Poncelet} first made this theorem known in a memoir he submitted to the Academy of Sciences in Paris. He deduced it from \Name{Binet}'s theorem above (2). Indeed, the present development too shows that propositions 7) and 8) are counterparts of propositions 1) and 2), and as such they could have been placed alongside them. Thus, for example, propositions 2) and 8) could be stated opposite each other as follows: \NoteCols{\NPar ``\Sp{If a right-angled three-faced solid angle \(\alpha\alpha_{1}E\) moves so that the hypotenuse face \(E\) always remains in a fixed plane \(E\), while the other two faces \(\alpha\), \(\alpha_{1}\) turn about any two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), then the edge \(\mathrm{a}_{2}\) of the right angle (\(\alpha\alpha_{1}\)) traces a simple hyperboloid on which the two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) also lie, and the vertex of the solid angle traces a certain conic section, namely the mutual intersection of the fixed plane \(E\) and the hyperboloid.}''}{\NPar ``\Sp{If a variable right triangle \(\mathfrak{aa}_{1}\mathfrak{D}\) moves so that the vertex \(\mathfrak{D}\) of the right angle always remains at a fixed point \(\mathfrak{D}\), while the other two vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) move along any two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), then the hypotenuse \(\mathfrak{aa}_{1}\) traces a simple hyperboloid on which the two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) also lie, and the plane of the triangle moves as a tangent plane to a certain cone of the second degree, namely the tangent cone from the point \(\mathfrak{D}\) to the hyperboloid.}''}}.

9) ``\Sp{If in the last two propositions} (7 and 8) \Sp{all the conditions remain the same except that the given fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are to lie in a plane \(\mathrm{E}\), then the conclusions also remain the same, except that the simple hyperboloid is replaced by a conic section that is generated by the lines, so lies in their plane, and through which the cone \(\mathfrak{D}\) just mentioned passes.}'' ``\Sp{If, further, the fixed point \(\mathfrak{D}\) is so placed that the ray joining it to the point of intersection of the fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) is perpendicular to both of those lines, then the conic section in question is a hyperbola whose asymptotes are the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\).}'' The truth of this last case follows, as is easy to see, from the fact that the infinitely \NFolio{S1}{389}distant points of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) plainly correspond to the points that coincide at their mutual intersection (\Go{en-I19-s40}{§ 40}, I). This case can also be deduced from the proposition above (4, left) by cutting the planes \(B\), \(B_{1}\) named there with a third plane \(\mathrm{E}\) perpendicular to their line of intersection, and hence parallel to the two rays along which the cone \(\mathfrak{D}\) named there touches those planes (\Go{en-I19-s36}{§ 36}, III).

10) ``\Sp{If the axis of a pencil of planes \(\mathrm{A}\) is perpendicular to the plane of a plane pencil of rays \(\mathfrak{B}_{1}\), the two forms are projective with respect to their pairs of mutually perpendicular elements (g) and generate a circle that lies in the plane of the pencil of rays and has as its diameter the distance from the point \(\mathfrak{B}\) at which that axis \(\mathrm{A}\) meets this plane to the center \(\mathfrak{B}_{1}\) of the pencil of rays.}''

Since three pairs of corresponding elements determine the projective relation between two forms, the following propositions follow by taking the converses of those above (1, 3, 5, 7 and 10):

11) a) ``\Sp{If, in two projective forms---be they 1) two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) whose axes may lie in a plane (3) or not (1); or 2) two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying in a plane \(\mathrm{E}\) (I) or in a pencil of rays \(\mathfrak{D}\) (3); or 3) two spherical great circles \(\mathrm{H}\), \(\mathrm{H}_{1}\) (5); or 4) two spherical pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (5); or finally 5) a pencil of planes \(\mathrm{A}\) and a plane pencil of rays \(\mathfrak{B}_{1}\) (10)---the elements in any three corresponding pairs are perpendicular to each other, then the elements in each of the remaining corresponding pairs are likewise perpendicular to each other;}'' and: b) ``\Sp{If, in two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (7), any three pairs of corresponding points are seen at right angles from some point \(\mathfrak{D}\), the same holds for each of the remaining pairs of corresponding points.}''

And it follows further:

12) a) ``\Sp{For two projective forms in arbitrary positions---of the kinds just named (11, a), except for the fifth case---in general two pairs of corresponding elements, and never more than two, are at right angles to each other: there are either two such pairs, or only one, or none at all, just as pairs of corresponding elements coincide when two projective forms lie in or on one another;}'' and: b) ``\Sp{For two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in arbitrary positions, likewise either \NFolio{S1}{390}two pairs of corresponding points, or only one, or none at all, are seen at right angles from any arbitrary point.}'' The pairs of elements just mentioned are easy to find as follows. If, for example, two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in arbitrary positions are given, imagine a third pencil of planes \(\mathrm{A}_{2}\) that has the same axis as \(\mathrm{A}_{1}\) and is projective with \(\mathrm{A}\) in the correspondence given by their pairs of perpendicular planes (1). Then \(\mathrm{A}_{1}\) and \(\mathrm{A}_{2}\) are also projective, and however many pairs of corresponding elements of these latter pencils coincide, just as many pairs of corresponding elements of \(\mathrm{A}\), \(\mathrm{A}_{1}\) must obviously be at right angles to each other. The coincident pairs of corresponding elements of \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are found as in \Go{en-I19-s31}{§ 31}, III. The solution is similar for the other pairs of forms.

The theorems above (2, 4 and 6) can pass into the following limiting cases, among others:

13) ``\Sp{If, indeed, in (2) and in (4) the given fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are at right angles to each other (in direction in (2)), then two planes obviously take the place of both the simple hyperboloid (2) and the cone (4). Each plane passes through one of the two fixed lines and is perpendicular to the other, so the planes are also perpendicular to each other. That is, if the faces \(\alpha\), \(\alpha_{1}\) of a right dihedral angle (\(\alpha\alpha_{1}\)) are to pass through those two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) at right angles to each other, the locus of its edge \(\mathrm{a}_{2}\) is restricted to the two planes just named. And if (in 4, left) the given fixed planes \(B\), \(B_{1}\) are at right angles to each other, the cone named there reduces to the lines along which it previously touched those planes; or rather, the conical surface becomes the surface of the angle enclosed by these lines. For then each of these two lines is perpendicular to every line in the other plane. Similar conclusions follow for the spherical theorems (6).}''

14) ``\Sp{To place two given projective forms, namely either \(\alpha\)) two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), or \(\beta\)) two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), so that their pairs of corresponding elements are at right angles to each other; and further: \(\gamma\)) if two projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are given in arbitrary oblique positions in space, to find the point \(\mathfrak{D}\) from which their pairs of corresponding points are seen at right angles.}''

\Sp{Solution.} \(\alpha\)) Keep one pencil of planes, say \(\mathrm{A}\), fixed in its given position, and from an arbitrary point \(\mathfrak{B}_{1}\) \NFolio{S1}{391}drop perpendiculars to its planes. These form a plane pencil of rays \(\mathfrak{B}_{1}\), which is projective with the pencil of planes \(\mathrm{A}\) (10) and hence with the pencil of planes \(\mathrm{A}_{1}\) as well. It then remains only to place the pencil of planes \(\mathrm{A}_{1}\) so that it is in perspective with the fixed pencil of rays \(\mathfrak{B}_{1}\). For this purpose, find the sides \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) and the faces \(\sigma_{1}\), \(\tau_{1}\) of the corresponding right angles of the two forms \(\mathfrak{B}_{1}\), \(\mathrm{A}_{1}\) (\Go{en-I19-s30}{§ 30}, VI). Since the rays \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) are fixed by assumption, the locus of the edge \(\mathrm{A}_{1}\) of the right dihedral angle (\(\sigma_{1}\tau_{1}\)), if its faces are to pass through those rays, is restricted to the two planes \(\mathrm{S}\), \(\mathrm{T}\) that pass through \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) and are perpendicular, respectively, to \(\mathrm{t}_{1}\), \(\mathrm{s}_{1}\) (13). If, further, \(\alpha_{1}\), \(\beta_{1}\) are any two other planes of the pencil of planes \(\mathrm{A}_{1}\) at right angles to each other, and \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) are their corresponding rays in the pencil of rays \(\mathfrak{B}_{1}\), the locus of the edge \(\mathrm{A}_{1}\) of the right dihedral angle (\(\alpha_{1}\beta_{1}\)), if its faces are to pass through those rays, is restricted to a special conical surface \(\mathrm{K}\) of the second degree (4). This surface passes through the rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) and is therefore necessarily cut by one or the other of the preceding locus planes \(\mathrm{S}\), \(\mathrm{T}\) in two rays \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\). Only in these rays can the edges of the two dihedral angles (\(\sigma_{1}\tau_{1}\)), (\(\alpha_{1}\beta_{1}\)) coincide, and hence only in these rays can the axis \(\mathrm{A}_{1}\) lie if the problem is to be satisfied, that is, if the pencil of planes \(\mathrm{A}_{1}\) is to be in perspective with the fixed pencil of rays \(\mathfrak{B}_{1}\). To find the rays \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) in practice, we can then proceed, for example, as follows. Let the paper (\Go{en-fig-I19.51}{Fig. 51}) represent the plane of the pencil of rays \(\mathfrak{B}_{1}\); imagine the planes \(\mathrm{S}\), \(\mathrm{T}\) passing through the rays \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) and perpendicular to the plane of the paper. Since the two pairs of perpendicular planes just named, \(\sigma_{1}\) and \(\tau_{1}\), \(\alpha_{1}\) and \(\beta_{1}\), in the pencil of planes \(\mathrm{A}_{1}\) necessarily alternate, say in the order \(\sigma_{1}\), \(\alpha_{1}\), \(\tau_{1}\), \(\beta_{1}\), their corresponding pairs of rays \(\mathrm{s}_{1}\) and \(\mathrm{t}_{1}\), \(\mathrm{a}_{1}\) and \(\mathrm{b}_{1}\) in the pencil of rays \(\mathfrak{B}_{1}\) must also alternate, in the order \(\mathrm{s}_{1}\), \(\mathrm{a}_{1}\), \(\mathrm{t}_{1}\), \(\mathrm{b}_{1}\) (\Go{en-I19-s29}{§ 29}, II). Further, every plane \(\mathrm{E}\) perpendicular to one of the two rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) cuts the cone \(\mathrm{K}\) in a circle, the endpoints of one of whose diameters lie on these rays (4, right). Thus every straight line \(\mathfrak{ab}\) drawn between these rays and perpendicular, for example, to \(\mathrm{a}_{1}\) is such a diameter and must always intersect one of the other two rays \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\), here \(\mathrm{t}_{1}\). Now draw the circle on this diameter in the corresponding plane \(\mathrm{E}\), which cuts the plane \(\mathrm{T}\) in a line \(\mathfrak{a}_{1}'\mathfrak{a}_{1}''\). The circle will meet that line \(\mathfrak{a}_{1}'\mathfrak{a}_{1}''\) in two points \(\mathfrak{a}_{1}'\), \(\mathfrak{a}_{1}''\), through which the required rays \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) pass. (We could also draw a circle on the same diameter in the plane of the figure and \NFolio{S1}{392}find there the lengths of the segments \(\mathfrak{a}_{1}'\mathfrak{t}\), \(\mathfrak{a}_{1}''\mathfrak{t}\), as well as the angles that the rays \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) make with the ray \(\mathrm{t}_{1}\), or in short, the triangles \(\mathfrak{a}_{1}'\mathfrak{tB}_{1}\), \(\mathfrak{a}_{1}''\mathfrak{tB}_{1}\), as is easy to see.) Once we have found in this way two definite positions \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) for the axis \(\mathrm{A}_{1}\), we know at once all its possible positions, since it can move from those to its other admissible positions by moving parallel to itself, and only in that way. Thus if the axis \(\mathrm{A}\) is taken as fixed somewhere, it is not the position, or locus, of the axis \(\mathrm{A}_{1}\) that is restricted, but only its direction, and that is restricted to \Sp{only two} definite directions \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\). The axis \(\mathrm{A}_{1}\) can therefore also be put in a position in which it intersects the other axis, and in which the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) then generate the special cone mentioned several times already. --- If in particular the given pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) are equal, it is easy to see that the two rays \(\mathrm{A}_{1}'\), \(\mathrm{A}_{1}''\) coincide in a single ray perpendicular to the plane of the pencil of rays \(\mathfrak{B}_{1}\). The axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) of the pencils of planes thus become parallel, and the latter then generate what is called a right cylinder.

\Figs{\OneFig{I19.51}{51}}
\(\beta\)) It follows first from the theorems above (3 and 4, left) that, to bring the given pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) into the required position, two sides with unlike names from their corresponding right angles (\(\mathrm{st}\)), (\(\mathrm{s}_{1}\mathrm{t}_{1}\)) (\Go{en-I19-s9}{§ 9}, II) must be brought into coincidence: either \(\mathrm{s}\) and \(\mathrm{t}_{1}\), or \(\mathrm{t}\) and \(\mathrm{s}_{1}\). Once this is done, with the centers of the pencils also made to coincide (at \(\mathfrak{D}\)), it remains only to place the pencils---that is, to incline their planes to each other---so that any other pair of corresponding rays in them, say \(\mathrm{a}\) and \(\mathrm{a}_{1}\), are at right angles to each other. For then three pairs of corresponding rays, \(\mathrm{s}\) and \(\mathrm{s}_{1}\), \(\mathrm{t}\) and \(\mathrm{t}_{1}\), \(\mathrm{a}\) and \(\mathrm{a}_{1}\), are at right angles to each other, and the problem is therefore solved (11). But a closer look at this procedure soon shows that we are not free to bring \Sp{either} of those pairs of rays with unlike names into coincidence: only \Sp{one} of the two may be made to coincide. Here is how the matter stands:

Of the two sums of angles \((\mathrm{as})+(\mathrm{a}_{1}\mathrm{t}_{1})\) and \((\mathrm{at})+(\mathrm{a}_{1}\mathrm{s}_{1})\), one is in general \Sp{greater} and the other \Sp{less} than a right angle, since together the two sums amount to two right angles. The greater sum always contains the two rays that alone may be brought into coincidence. Carrying out the solution makes this clear, as follows. Suppose, for example, that the sum \((\mathrm{at})+(\mathrm{a}_{1}\mathrm{s}_{1})>\mathrm{R}\); then place the pencils of rays so that their centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) coincide, as do the rays \(\mathrm{t}\) and \(\mathrm{s}_{1}\). If the position of one pencil, say that of \(\mathfrak{B}\), is then taken as fixed (\Go{en-fig-I19.52}{Fig. 52}), the other, \(\mathfrak{B}_{1}\), can change its position only by \NFolio{S1}{393}turning about the common fixed ray \(\mathrm{t}(\mathrm{s}_{1})\). As it turns, the ray \(\mathrm{a}_{1}\) obviously describes a (right) cone of the second degree. But we are to find the position of this ray in which it is at right angles to its corresponding ray \(\mathrm{a}\). In this case it must also lie in the plane \(\mathrm{E}\) that is perpendicular at the point \(\mathfrak{B}\) to the ray \(\mathrm{a}\) and thus passes through the ray at right angles to \(\mathrm{a}\), namely \(\mathrm{e}\). Consequently, only the two rays \(\mathrm{a}_{1}'\), \(\mathrm{a}_{1}''\) in which this plane \(\mathrm{E}\) cuts that cone can give the required position of the ray \(\mathrm{a}_{1}\). This at once determines the position of the pencil of rays \(\mathfrak{B}_{1}\) in which alone it satisfies the problem. It is easy to see from these directions how to construct the rays \(\mathrm{a}_{1}'\), \(\mathrm{a}_{1}''\) in practice. We can now also see why the solution becomes impossible when \((\mathrm{at})+(\mathrm{a}_{1}\mathrm{s}_{1})<\mathrm{R}\): for then the angle inequality \((\mathrm{a}_{1}\mathrm{s}_{1})<(\mathrm{et})\) holds, so the plane \(\mathrm{E}\) cannot cut the cone described by \(\mathrm{a}_{1}\) in two rays. --- If in particular the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are equal, the plane \(\mathrm{E}\) touches the cone just named, since the angles then satisfy \((\mathrm{et})=(\mathrm{a}_{1}\mathrm{s}_{1})\). Thus both rays \(\mathrm{a}_{1}'\), \(\mathrm{a}_{1}''\) coincide with \(\mathrm{e}\), and the planes of the pencils also coincide. In this case, however, the pencils can also satisfy the problem in the position in which they were considered at the outset above (I); they then generate a circle. --- If the object were to place the pencils so that their corresponding rays were at right angles to each other only in direction, if, for example, their centers were given in fixed positions, etc., we would need only proceed as before and then move the pencil of rays \(\mathfrak{B}_{1}\) parallel to itself so that it also satisfied the other given conditions.

\Figs{\OneFig{I19.52}{52}}
\(\gamma\)) Draw spheres on any three projecting rays of the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), say on \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), taken as diameters. In general they will intersect in two points \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), each of which obviously satisfies the problem (11, b). If the three spheres neither intersect in two points nor at least touch at one point, the problem cannot be solved for the given position of the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\); but if a change in this position is allowed, it is easy to make a solution possible.

We should also note here that each of the two solutions above (\(\alpha\)), (\(\beta\)) can be reduced to the other (h), and that the corresponding spherical problems can be solved in a similar way as well.

The first solution (\(\alpha\)) also solves, at the same time, the following problem (a supplement to \Go{en-I19-s30}{§ 30}):

\NFolio{S1}{394}15) ``\Sp{To bring two projective forms \(\mathrm{A}_{1}\), \(\mathfrak{B}_{1}\), namely a pencil of planes and a plane pencil of rays given in arbitrary oblique positions, into perspective position.}''

As that solution shows, this problem has in general two solutions; that is, if the position of one form is taken as fixed, the other can satisfy the problem in two different positions.

One final remark about the special figures considered above, generated by projective forms whose corresponding elements are at right angles to each other: in certain investigations (in space and on the sphere) they are of much the same help as the circle, which we are accustomed to using generally by virtue of the property stated (in I). We can already see this, for example, in the preceding solution (\(\beta\)). For the special simple hyperboloid (1, 2) and the special cone of the second degree (3, 4, right), then, let us recall here in particular ``\Sp{that these figures can be distinguished from the others of their kind by the fact that every circular section in them is perpendicular to one of their rays, and that they are therefore determined and generated as follows, among other ways} (\Go{en-I19-s51}{§ 51}, IV, 9):

16) ``\Sp{The special simple hyperboloid just named is determined and generated:}

a) \Sp{if any circle \(\mathrm{K}\) and two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) intersecting it are given, one of them, \(\mathrm{A}\), perpendicular to its plane and the other, \(\mathrm{A}_{1}\), at an arbitrary oblique angle to it, and the lines do not intersect each other; for if a third line \(\mathrm{a}\) then moves so that it always intersects the three given fixed elements \(\mathrm{K}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\), it describes that surface;} or:

b) \Sp{if any two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) that do not lie in one plane are given, and a variable circle \(\mathrm{K}\) moves so that its plane is always perpendicular to one of the lines and the endpoints of one of its diameters always lie on the two fixed lines, the circle describes that surface.}'' And:

17. ``\Sp{If any circle \(\mathrm{K}\) and any line \(\mathrm{A}\) that intersects it and is perpendicular to its plane are given, the special cone just named is generated by every point \(\mathfrak{D}\) on the line together with the circle; that is, the cone that passes through the circle and has that point \(\mathfrak{D}\) as its center is a special cone of that kind.}''

\NFolio{S1}{395}III. Several other theorems could have followed almost directly upon the preceding series, and I will state some of them in the appendix. Here there is room for just one more peculiar case (I), which already came up, with a restriction, in the preceding consideration (II, h).

Indeed, if we drop perpendiculars from an arbitrary point \(\mathfrak{D}\) to the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) of any two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in arbitrary oblique positions, they form two plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\). These are projective with the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), respectively (II, g), and consequently with each other, and thus in general generate a cone of the second degree whose center is \(\mathfrak{D}\). It follows further that the plane of any two corresponding rays (perpendiculars) of the pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), for example the plane (\(\mathrm{aa}_{1}\)) of the rays \(\mathrm{a}\), \(\mathrm{a}_{1}\), is perpendicular to the line of intersection \(\mathrm{a}_{2}\) of the planes \(\alpha\), \(\alpha_{1}\) corresponding to these rays in the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\). If we recall, finally, that the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), since they are in oblique position, in general generate either a simple hyperboloid or a cone of the second degree, we have the following theorems:

1) ``\Sp{All planes (\(\mathrm{aa}_{1}\)) that pass through an arbitrary fixed point \(\mathfrak{D}\) and are each perpendicular to a ray (\(\mathrm{a}_{2}\)) of a simple hyperboloid [\(\mathrm{AA}_{1}\)] envelop a cone \(\mathfrak{D}^{(2)}\) of the second degree.}''

\begin{Facing}
2) ``\Sp{If we drop perpendiculars from any point \(\mathfrak{D}_{1}\) (intersection of the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\)) to the tangent planes of a given cone \(\mathfrak{D}^{(2)}\) of the second degree, they lie on another conical surface [\(\mathrm{AA}_{1}\)] of the same degree}''\FnM{en27}.

\Across
2) ``\Sp{If we draw through any point \(\mathfrak{D}\) planes perpendicular to the rays of a given cone [\(\mathrm{AA}_{1}\)] of the second degree, they envelop and touch another cone \(\mathfrak{D}^{(2)}\) of the same degree}''\FnAgain{}.

\end{Facing}\FnT{en27}{I first stated this theorem, together with some related properties, on one occasion in the \Sp{Journ. f. Mathem.}, vol. II, issue III. (Cf. p. 145 of this edition.)}

\Head{\HeadMark{I19-h2097}{More Complex Theorems and Problems}More Complex Theorems and Problems.}
\SecKey{I19-s54}54. The properties developed in the preceding sections (\Go{en-I19-s50}{§ 50}--\Go{en-I19-s53}{53}) for projective forms in arbitrary oblique positions and for what they generate lead, by repetition and combination, to more complex theorems. They are especially well suited to solving a great many problems easily, proving many theorems simply, bringing out clearly the inner connection of porisms, and finally establishing the \NFolio{S1}{396}dependence of certain systems of unlike figures on one another and showing the laws by which the properties of one system carry over to the other. A few suitable examples will be enough to make all this clear. I must note, however, that we could proceed here much as before (\Go{en-I19-s19}{§ 19}--\Go{en-I19-s25}{25}), (\Go{en-I19-s41}{§ 41}--\Go{en-I19-s43}{43}) and (\Go{en-I19-s46}{§ 46}): by combining the forms step by step and with careful economy, we could develop all the different sequences of theorems and problems. In the appendix I will set out several theorems and problems that belong here for independent practice.

\SecKey{I19-s55}55. For use in some of the following theorems and problems, and to make all later considerations of the same kind easier, we will first lay down a few definitions that supplement or extend those above (\Go{en-I19-s19}{§ 19}), though they could really have been given earlier (\Go{en-I19-s32}{§ 32} or \Go{en-I19-s33}{§ 33}). Just as figures in the plane were defined and considered in their completeness in \Go{en-I19-s19}{§ 19}, so here we will define and consider figures in general, whether they lie in a plane \(\mathrm{E}\), in a pencil of rays \(\mathfrak{D}\), or in space at large, as follows:

\begin{Facing}
Any \(\mathrm{n}\) planes considered as belonging together will henceforth be called a ``\Sp{complete \(\mathrm{n}\)-face}'': the planes will be called its \Sp{faces}, and the lines in which they intersect in pairs its \Sp{edges}. Thus in all it has \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) edges. Further, the \(\mathrm{n}\) planes, when taken in any definite order, with the first taken as following the last (\(\mathrm{n}\)th), will be called a ``\Sp{simple \(\mathrm{n}\)-face},'' and only the lines in which immediately successive planes intersect will be called its \Sp{edges}. The complete \(\mathrm{n}\)-face thus includes \(3\cdot 4\cdot 5\ldots(\mathrm{n}-1)\) simple \(\mathrm{n}\)-faces \NFolio{S1}{397}(\Go{en-I19-s25}{§ 25}, note). Finally, the complete \(\mathrm{n}\)-face, as well as each simple \(\mathrm{n}\)-face, will be said to be ``\Sp{in a pencil of rays}'' or ``\Sp{in space},'' according as its \(\mathrm{n}\) faces all pass through one and the same point \(\mathfrak{D}\) or not. When, in what follows, the shortened names ``\Sp{\(\mathrm{n}\)-face},'' ``\Sp{\(\mathrm{n}\)-face in space}'' are used, they will mean, respectively, ``\Sp{simple \(\mathrm{n}\)-face in a pencil of rays},'' ``\Sp{simple \(\mathrm{n}\)-face in space}.''

\Across
Any \(\mathrm{n}\) points considered as belonging together will henceforth be called a ``\Sp{complete \(\mathrm{n}\)-gon}'': the points will be called its \Sp{vertices}, and the lines on which they lie in pairs its \Sp{sides}. Thus in all it has \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) sides. Further, the \(\mathrm{n}\) points, when taken in any definite order, with the first taken as following the last (\(\mathrm{n}\)th), will be called a ``\Sp{simple \(\mathrm{n}\)-gon},'' and only the lines on which immediately successive points lie in pairs will be called its \Sp{sides}. The complete \(\mathrm{n}\)-gon thus includes \(3\cdot 4\cdot 5\ldots(\mathrm{n}-1)\) simple \(\mathrm{n}\)-gons (\Go{en-I19-s25}{§ 25}, note). Finally, the complete \NFolioR{S1}{397}\(\mathrm{n}\)-gon, as well as each simple \(\mathrm{n}\)-gon, will be said to be ``\Sp{in the plane}'' or ``\Sp{in space},'' according as its \(\mathrm{n}\) vertices all lie in one and the same plane \(\mathrm{E}\) or not. When, in what follows, the shortened names ``\Sp{\(\mathrm{n}\)-gon},'' ``\Sp{\(\mathrm{n}\)-gon in space}'' are used, they will mean, respectively, ``\Sp{simple \(\mathrm{n}\)-gon in the plane},'' ``\Sp{simple \(\mathrm{n}\)-gon in space}.''

\end{Facing}

We should also note that a ``\Sp{simple \(\mathrm{n}\)-face in space}'' can at the same time be taken as a ``\Sp{simple \(\mathrm{n}\)-gon in space}'' or as a ``\Sp{simple \(\mathrm{n}\)-edge or \(\mathrm{n}\)-side in space},'' so that any one of these four names can be given to the same figure, as the circumstances warrant. These names are associated in pairs in such a way that, for example, as above, we say that the simple \(\mathrm{n}\)-face in space has \(\mathrm{n}\) edges and the simple \(\mathrm{n}\)-gon in space has \(\mathrm{n}\) sides, and also conversely; that is, the names \Sp{face} and \Sp{edge}, and \Sp{vertex} and \Sp{side}, are associated with each other in pairs.

There is also the following to note about the \(\mathrm{n}\)-side and the \(\mathrm{n}\)-edge:

\begin{Facing}
\Sp{Any} \(\mathrm{n}\) lines in a plane \(\mathrm{E}\), taken together, are called a ``\Sp{complete \(\mathrm{n}\)-side in the plane}'' (\Go{en-I19-s19}{§ 19}).

\Across
Any \(\mathrm{n}\) rays in a pencil of rays \(\mathfrak{D}\), taken together, will be called a ``\Sp{complete \(\mathrm{n}\)-edge in a pencil of rays}.''

\end{Facing}

The complete \(\mathrm{n}\)-edge thus stands opposite the complete \(\mathrm{n}\)-face in the pencil of rays \(\mathfrak{D}\), just as the complete \(\mathrm{n}\)-gon stands opposite the complete \(\mathrm{n}\)-side in the plane \(\mathrm{E}\) (\Go{en-I19-s19}{§ 19}). For if the pencil of rays \(\mathfrak{D}\) is set opposite the plane \(\mathrm{E}\), the \(\mathrm{n}\)-edge just named corresponds to the \(\mathrm{n}\)-gon and the \(\mathrm{n}\)-face to the \(\mathrm{n}\)-side (\Go{en-I19-s33}{§ 33}).

There are only \Sp{simple} \(\mathrm{n}\)-sides and \(\mathrm{n}\)-edges in space, and no \Sp{complete} ones, unless one were to give that name to any \(\mathrm{n}\) lines in space (no two of them in one plane). But since there is no direct connection between such lines, the name would seem inappropriate.

\SecKey{I19-s56}56. Among the examples mentioned above (\Go{en-I19-s54}{§ 54}) come first the following wide-ranging theorems (porisms) and problems:

\begin{Facing}
\NFolio{S1}{398}1) ``\Sp{Suppose we are given in space \(\mathrm{n}\) arbitrary lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) (where \(\mathrm{n}\) is any integer), and likewise \(\mathrm{n}-1\) other arbitrary lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\), with no two lines in either set lying in one plane. If \(\mathrm{n}\) planes \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\), passing in turn through the first \(\mathrm{n}\) lines, move so that the lines of intersection of immediately successive pairs of planes, that is, the \(\mathrm{n}-1\) lines of intersection \(\alpha\alpha_{1}\), \(\alpha_{1}\alpha_{2}\), \(\alpha_{2}\alpha_{3}\), \(\ldots\) \(\alpha_{\mathrm{n}-2}\alpha_{\mathrm{n}-1}\), intersect those other \(\mathrm{n}-1\) fixed lines in the corresponding order, then not only does each of these lines of intersection describe a simple hyperboloid, but so does each of the \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) lines of intersection in which the \(\mathrm{n}\) planes intersect in pairs. Each hyperboloid also contains the two fixed lines about which the two planes in question turn.}''

\Across
\NFolioR{S1}{398}1) ``\Sp{Suppose we are given in space \(\mathrm{n}\) arbitrary lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) (where \(\mathrm{n}\) is any integer), and likewise \(\mathrm{n}-1\) other arbitrary lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\), with no two lines in either set lying in one plane. If \(\mathrm{n}\) points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\), lying in turn on the first \(\mathrm{n}\) lines, move so that the lines through immediately successive pairs of points, that is, the \(\mathrm{n}-1\) lines \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\mathfrak{a}_{2}\mathfrak{a}_{3}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\), intersect those other \(\mathrm{n}-1\) fixed lines in the corresponding order, then not only does each of these intersecting lines describe a simple hyperboloid, but so does each of the \(\frac{1}{2}\mathrm{n}(\mathrm{n}-1)\) lines on which the \(\mathrm{n}\) points lie in pairs. Each hyperboloid also passes through the two fixed lines on which the two points in question move.}''

\end{Facing}

\pagebreak
The truth of these theorems follows without difficulty from the fundamental theorems above (\Go{en-I19-s51}{§ 51}, IV). It is also easy to see that these theorems in a certain sense include the earlier ones (\Go{en-I19-s47}{§ 47}, I and II) as special cases, to see how they do so, and to see that their proof is similar to that of the earlier theorems. Besides these, they include a great many other special cases, such as the following:

\begin{Facing}
2) ``\Sp{If in space an arbitrary \(\mathrm{n}\)-edge \(\mathfrak{AA}_{1}\mathfrak{A}_{2}\ldots\mathfrak{A}_{\mathrm{n}-1}\) and any \(\mathrm{n}-1\) conical surfaces} \NFolio{S1}{399}\Sp{of degree \(2\) [\(\mathfrak{AA}_{1}\)], [\(\mathfrak{A}_{1}\mathfrak{A}_{2}\)], \(\ldots\) [\(\mathfrak{A}_{\mathrm{n}-2}\mathfrak{A}_{\mathrm{n}-1}\)], circumscribed in order about the first \(\mathrm{n}-1\) edge angles (\(\mathfrak{AA}_{1}\)), (\(\mathfrak{A}_{1}\mathfrak{A}_{2}\)), \(\ldots\) (\(\mathfrak{A}_{\mathrm{n}-2}\mathfrak{A}_{\mathrm{n}-1}\)) of the \(\mathrm{n}\)-edge}\FnM{en28}, \Sp{are given, and if a variable simple \(\mathrm{n}\)-face \(\alpha\alpha_{1}\alpha_{2}\ldots\alpha_{\mathrm{n}-1}\) moves so that its faces \(\alpha\), \(\alpha_{1}\), \(\ldots\) \(\alpha_{\mathrm{n}-1}\) turn in order about the edges \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) of that \(\mathrm{n}\)-edge, while its first \(\mathrm{n}-1\) edges \(\alpha\alpha_{1}\), \(\alpha_{1}\alpha_{2}\), \(\ldots\) \(\alpha_{\mathrm{n}-2}\alpha_{\mathrm{n}-1}\) move in the corresponding order as rays on those conical surfaces, then its \(\mathrm{n}\)th edge \(\alpha_{\mathrm{n}-1}\alpha\) also moves on a definite \(\mathrm{n}\)th conical surface of degree \(2\) [\(\mathfrak{A}_{\mathrm{n}-1}\mathfrak{A}\)], circumscribed about the \(\mathrm{n}\)th edge angle (\(\mathfrak{A}_{\mathrm{n}-1}\mathfrak{A}\)) of the given \(\mathrm{n}\)-edge. And each of the remaining \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) edges of the complete \(\mathrm{n}\)-face determined by the simple \(\mathrm{n}\)-face \(\alpha\alpha_{1}\ldots\alpha_{\mathrm{n}-1}\) just named describes a simple hyperboloid. This hyperboloid passes through the two edges of the given \(\mathrm{n}\)-edge about which the two faces that contain the describing edge in each case turn.}''

\Across
2) ``\Sp{If in space an arbitrary \(\mathrm{n}\)-side \(\mathrm{AA}_{1}\mathrm{A}_{2}\ldots\mathrm{A}_{\mathrm{n}-1}\) and any \(\mathrm{n}-1\) conic sections} \NFolioR{S1}{399}\Sp{[\(\mathrm{AA}_{1}\)], [\(\mathrm{A}_{1}\mathrm{A}_{2}\)], \(\ldots\) [\(\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}\)], inscribed in order in the first \(\mathrm{n}-1\) angles (\(\mathrm{AA}_{1}\)), (\(\mathrm{A}_{1}\mathrm{A}_{2}\)), \(\ldots\) (\(\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}\)) of the \(\mathrm{n}\)-side}\FnM{en29}, \Sp{are given, and if a variable simple \(\mathrm{n}\)-gon \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\ldots\mathfrak{a}_{\mathrm{n}-1}\) moves so that its vertices \(\mathfrak{a}\), \(\mathfrak{a}_{1}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-1}\) run in order along the sides \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\) of that \(\mathrm{n}\)-side, while its first \(\mathrm{n}-1\) sides \(\mathfrak{aa}_{1}\), \(\mathfrak{a}_{1}\mathfrak{a}_{2}\), \(\ldots\) \(\mathfrak{a}_{\mathrm{n}-2}\mathfrak{a}_{\mathrm{n}-1}\) move in the corresponding order as tangents around those conic sections, then its \(\mathrm{n}\)th side \(\mathfrak{a}_{\mathrm{n}-1}\mathfrak{a}\) also moves as a tangent around a definite \(\mathrm{n}\)th conic section [\(\mathrm{A}_{\mathrm{n}-1}\mathrm{A}\)], inscribed in the \(\mathrm{n}\)th angle (\(\mathrm{A}_{\mathrm{n}-1}\mathrm{A}\)) of the given \(\mathrm{n}\)-side. And each of the remaining \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) sides of the complete \(\mathrm{n}\)-gon determined by the simple \(\mathrm{n}\)-gon \(\mathfrak{aa}_{1}\ldots\mathfrak{a}_{\mathrm{n}-1}\) just named describes a simple hyperboloid. This hyperboloid also contains the two sides of the given \(\mathrm{n}\)-side along which the two vertices that determine the describing side in each case move.}''

\end{Facing}\FnT{en28}{That is, the conical surface passes through the two edges in each case, so its center lies at their point of intersection.}\FnT{en29}{That is, the conic section touches the two sides of the angle, so it lies in one and the same plane with them.}

\begin{Facing}
3) ``\Sp{If in space an arbitrary \(\mathrm{n}\)-edge \(\mathfrak{AA}_{1}\ldots\mathfrak{A}_{\mathrm{n}-1}\) and any \(\mathrm{n}-1\) planes \(\mathfrak{B}\),} \NFolio{S1}{400}\Sp{\(\mathfrak{B}_{1}\), \(\ldots\) \(\mathfrak{B}_{\mathrm{n}-2}\) passing through the first \(\mathrm{n}-1\) vertices \(\mathfrak{AA}_{1}\), \(\mathfrak{A}_{1}\mathfrak{A}_{2}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-2}\mathfrak{A}_{\mathrm{n}-1}\) of the \(\mathrm{n}\)-edge are given, and if a variable simple \(\mathrm{n}\)-face \(\alpha\alpha_{1}\ldots\alpha_{\mathrm{n}-1}\) moves so that its faces turn in order about the edges of that \(\mathrm{n}\)-edge, while its first \(\mathrm{n}-1\) edges move in the corresponding order in those fixed planes, then its last edge describes a definite conical surface of the second degree circumscribed about the last angle of the given \(\mathrm{n}\)-edge. And each of the remaining \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) edges of the complete \(\mathrm{n}\)-face \(\alpha\alpha_{1}\ldots\alpha_{\mathrm{n}-1}\) determined by the simple \(\mathrm{n}\)-face just named describes a simple hyperboloid that passes through the two edges of the given \(\mathrm{n}\)-edge along which the describing edge in each case moves.}''

\Across
3) ``\Sp{If in space an arbitrary \(\mathrm{n}\)-side \(\mathrm{AA}_{1}\ldots\mathrm{A}_{\mathrm{n}-1}\) and any \(\mathrm{n}-1\) points \(\mathrm{B}\),} \NFolioR{S1}{400}\Sp{\(\mathrm{B}_{1}\), \(\ldots\) \(\mathrm{B}_{\mathrm{n}-2}\) lying in the first \(\mathrm{n}-1\) faces (angle planes) \(\mathrm{AA}_{1}\), \(\mathrm{A}_{1}\mathrm{A}_{2}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-2}\mathrm{A}_{\mathrm{n}-1}\) of the \(\mathrm{n}\)-side are given, and if a variable simple \(\mathrm{n}\)-gon \(\mathfrak{aa}_{1}\ldots\mathfrak{a}_{\mathrm{n}-1}\) moves so that its vertices run in order along the sides of that \(\mathrm{n}\)-side, while its first \(\mathrm{n}-1\) sides turn in the corresponding order about those fixed points, then its last side moves as a tangent around a definite conic section inscribed in the last angle of the given \(\mathrm{n}\)-side. And each of the remaining \(\frac{1}{2}\mathrm{n}(\mathrm{n}-3)\) sides of the complete \(\mathrm{n}\)-gon \(\mathfrak{aa}_{1}\ldots\mathfrak{a}_{\mathrm{n}-1}\) determined by the simple \(\mathrm{n}\)-gon just named describes a simple hyperboloid that passes through the two sides of the given \(\mathrm{n}\)-side along which the describing side in each case moves.}''

\end{Facing}

\begin{Facing}
4) ``\Sp{Given in space \(\mathrm{n}\) arbitrary lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) and the same number of other arbitrary lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), with no two lines in either set lying in one plane, construct an \(\mathrm{n}\)-face (in space) whose planes pass in turn through the first \(\mathrm{n}\) lines and whose edges intersect the last \(\mathrm{n}\) lines in the corresponding order.}''

\Across
4) ``\Sp{Given in space \(\mathrm{n}\) arbitrary lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\ldots\) \(\mathfrak{A}_{\mathrm{n}-1}\) and the same number of other arbitrary lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) \(\mathrm{A}_{\mathrm{n}-1}\), with no two lines in either set lying in one plane, construct an \(\mathrm{n}\)-gon (in space) whose vertices lie in turn on the first \(\mathrm{n}\) lines and whose sides intersect the other \(\mathrm{n}\) lines in the corresponding order.}''

\end{Facing}

\NFolio{S1}{401}Just as the theorems above (1) include other theorems, the present problems (4) in a certain respect include the earlier problems (\Go{en-I19-s25}{§ 25} and \Go{en-I19-s47}{§ 47}, III) as special cases, and their solution follows from the same projective properties on which the solution of the earlier problems rests. To solve problem 4, right, for example, take any point \(\mathfrak{a}\) on the first line \(\mathfrak{A}\) and draw through it a ray \(\mathrm{a}\) that intersects the two lines \(\mathrm{A}\), \(\mathfrak{A}_{1}\) (\Go{en-I19-s51}{§ 51}, II). This gives a definite point \(\mathfrak{a}_{1}\) (the point of intersection) on the latter line. Next draw through it a ray \(\mathrm{a}_{1}\) that intersects the next two lines \(\mathrm{A}_{1}\), \(\mathfrak{A}_{2}\), giving a point \(\mathfrak{a}_{2}\) on the latter line \(\mathfrak{A}_{2}\). Continue in this way until, through a definite point \(\mathfrak{a}_{\mathrm{n}-1}\) on the line \(\mathfrak{A}_{\mathrm{n}-1}\), we finally draw a ray \(\mathrm{a}_{\mathrm{n}-1}\) that intersects the two lines \(\mathrm{A}_{\mathrm{n}-1}\), \(\mathfrak{A}\). This gives a second point on the latter line \(\mathfrak{A}\), which we may call \(\mathfrak{a}_{\mathrm{n}}\) and take as the skew (or broken) projection of the first point \(\mathfrak{a}\). Likewise, for any two other arbitrary points \(\mathfrak{b}\), \(\mathfrak{c}\) on the line \(\mathfrak{A}\), find two corresponding points \(\mathfrak{b}_{\mathrm{n}}\), \(\mathfrak{c}_{\mathrm{n}}\) on it. Then take the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{\mathrm{n}}\), \(\mathfrak{b}_{\mathrm{n}}\), \(\mathfrak{c}_{\mathrm{n}}\) as corresponding points of two projective lines \(\mathfrak{A}\), \(\mathfrak{A}_{\mathrm{n}}\) lying on one another, and find (\Go{en-I19-s17}{§ 17}) their coincident pairs of corresponding points. This settles the proposed problem at once. The other problem (left) is obviously solved at the same time. If the order of the given lines can be chosen at will within each set, then the number of solutions each of the proposed problems allows in general is obviously the same as for the problem above (\Go{en-I19-s25}{§ 25}, note).

The following problems correspond to the theorems above (2) and (3):

\begin{Facing}
5) ``\Sp{Given in space an arbitrary \(\mathrm{n}\)-edge and any \(\mathrm{n}\) conical surfaces of the second degree circumscribed about its \(\mathrm{n}\) angles, construct an \(\mathrm{n}\)-face whose faces pass in turn through the edges of that \(\mathrm{n}\)-edge and whose edges lie in the corresponding order on those conical surfaces.}''

\Across
5) ``\Sp{Given in space an arbitrary \(\mathrm{n}\)-side and any \(\mathrm{n}\) conic sections inscribed in its angles, construct an \(\mathrm{n}\)-gon whose vertices lie in turn on the sides of that \(\mathrm{n}\)-side and whose sides touch those conic sections in the corresponding order.}''

\end{Facing}

\begin{Facing}
6) ``\Sp{Given in space an arbitrary \(\mathrm{n}\)-edge and any \(\mathrm{n}\) planes that pass in} \NFolio{S1}{402}\Sp{turn through its \(\mathrm{n}\) vertices, construct an \(\mathrm{n}\)-face whose faces pass in turn through the edges of that \(\mathrm{n}\)-edge and whose edges lie in the corresponding order in those planes.}''

\Across
6) ``\Sp{Given in space an arbitrary \(\mathrm{n}\)-side and any \(\mathrm{n}\) points that lie in turn} \NFolioR{S1}{402}\Sp{in its angle planes, construct an \(\mathrm{n}\)-gon whose vertices lie in turn on the sides of that \(\mathrm{n}\)-side and whose sides pass through those points in the corresponding order.}''

\end{Facing}

The solution of these problems (5 and 6) rests on the same properties as that of the problem above (4), of which they are in a certain sense special cases. The last two problems (6) are at bottom one and the same, and one of them was in fact already stated earlier (\Go{en-I19-s32}{§ 32}, end) in other words.

\SecKey{I19-s57}57. A very special case of the preceding main problem (\Go{en-I19-s56}{§ 56}, \Go{en-I19-s4}{4}) has recently been considered and solved from different points of view in several mathematical journals. Projective properties let us solve it here with striking ease and set it out clearly in all its various statements, along with a few consequences. The first statement of this case, if we derive it from the problem above by restricting the number of fixed lines given in each set to \Sp{only two}, reads as follows:

\begin{Facing}
1) ``\Sp{On any four given lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\), no two of which lie in one plane, find four points, one on each, that lie on one line.}''

\Across
1) ``\Sp{Through any four given lines \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), \(\mathrm{A}\), \(\mathrm{A}_{1}\), no two of which lie in one plane, draw four planes, one through each, that intersect in one line.}''

\end{Facing}

Or the two problems can be combined into the following familiar problem:

2) ``\Sp{To find the lines that intersect any four given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), no two of which lie in one plane.}''

\Sp{Solution.} The solution above (\Go{en-I19-s56}{§ 56}, \Go{en-I19-s4}{4}) simplifies in the present case as follows. Through one of the four given lines, say \(\mathrm{A}\), draw any three planes \(\alpha\), \(\beta\), \(\gamma\), which intersect the other three lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) in the points \(\mathfrak{a}_{1}\), \(\mathfrak{a}_{2}\), \(\mathfrak{a}_{3}\); \(\mathfrak{b}_{1}\), \(\mathfrak{b}_{2}\), \(\mathfrak{b}_{3}\); \(\mathfrak{c}_{1}\), \(\mathfrak{c}_{2}\), \(\mathfrak{c}_{3}\), respectively. The drawing (\Go{en-fig-I19.53}{Fig. 53}) may help us picture this. Next draw the pairs of rays \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) and \(\mathfrak{a}_{2}\mathfrak{a}_{3}\), \(\mathfrak{b}_{1}\mathfrak{b}_{2}\) and \(\mathfrak{b}_{2}\mathfrak{b}_{3}\), \(\mathfrak{c}_{1}\mathfrak{c}_{2}\) and \(\mathfrak{c}_{2}\mathfrak{c}_{3}\), which meet the line \(\mathrm{A}\) in the pairs of points \(\mathfrak{a}\) and \(\mathfrak{a}_{4}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{4}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{4}\). Take these as pairs of corresponding points \NFolio{S1}{403}of two projective lines \(\mathrm{A}\) and \(\mathrm{A}_{4}\) lying on one another, and go straight to finding their coincident corresponding points (\Go{en-I19-s17}{§ 17}). Finally, through each of these points (and only through these) we can draw a line that satisfies the problem. For a line drawn through either of these points so as to intersect any two of the three lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) also meets the third in each case, and thus intersects all four given lines. In general, then, there are \Sp{two} lines that satisfy the problem, but there may also be \Sp{only one} or \Sp{none at all} (\Go{en-I19-s16}{§ 16}, II).

\Figs{\OneFig{I19.53}{53}}
The correctness of this solution is plain. Indeed, the rays \(\mathfrak{aa}_{2}\), \(\mathfrak{bb}_{2}\), \(\mathfrak{cc}_{2}\), \(\ldots\), which are determined by the planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of the pencil of planes \(\mathrm{A}\) and intersect the three lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), make the lines \(\mathrm{A}\) and \(\mathrm{A}_{2}\) projective in the correspondence between the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) and \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\ldots\). For the same reasons, the lines \(\mathrm{A}_{2}\) and \(\mathrm{A}_{4}\) are projective in the correspondence between the points \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), \(\ldots\) and \(\mathfrak{a}_{4}\), \(\mathfrak{b}_{4}\), \(\mathfrak{c}_{4}\), \(\ldots\). Consequently, the lines \(\mathrm{A}\) and \(\mathrm{A}_{4}\) are also projective in the correspondence between the points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) and \(\mathfrak{a}_{4}\), \(\mathfrak{b}_{4}\), \(\mathfrak{c}_{4}\), \(\ldots\), and at their coincident corresponding points the rays belonging to them must also coincide. These, then, are the lines that satisfy the problem.

The problem above (2) was proposed for solution by \Name{Gergonne} in vol. XVII, p. 83 of his \emph{Annales de Mathématiques}. He stipulated that the required lines should be constructed with full rigor (construire rigoureusement la droite qui etc.\Qm{34}\Qt{34}{``to construct rigorously the straight line that etc.''}), presumably because he found the constructions in the solutions known at the time, carried out by means of coordinates or by projection (Géométrie descriptive\Qm{35}\Qt{35}{``descriptive geometry''}), unsatisfactory. I then published a solution of this problem in vol. II, p. 268 of the \Sp{Journal für Mathematik}\Fn{Cf. p. 145 of this edition.}, and almost at the same time a solution by \Name{Bobilier} and \emph{Garbiński} appeared in the \emph{Annales} just mentioned, vol. XVIII, p. 182. In some respects, however, these two solutions agree with those that \Name{Petit} and \Name{Brianchon} had already given earlier (in vol. I, p. 434 of the \emph{Corresp. sur l'Ecole Polyt.}), though I did not see theirs until later. A third solution also appeared in vol. V, p. 174 of the journal mentioned above. It seems, however, to have little advantage over the earlier ones, except that it proceeds with the aid of coordinates. The solution given above is unquestionably by far the simplest and most convenient of all those mentioned here and, as such, may well satisfy \Name{Gergonne}'s requirement.

Another statement of the problem above, in which it was solved by \Name{Brianchon} and \Name{Petit} in the place cited, is as follows:

\NFolio{S1}{404}3) ``\Sp{To find the points in which a given simple hyperboloid and a given straight line intersect each other.}''

If any three lines of the hyperboloid belonging to one family are taken as the three lines \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) named above (2), and the given line is taken as the earlier line \(\mathrm{A}\), then the coincident corresponding points of the lines \(\mathrm{A}\), \(\mathrm{A}_{4}\) are the points of intersection to be found here.

The same problem can also be put in the following form:

4) ``\Sp{Given any two simple hyperboloids \(\mathrm{H}\), \(\mathrm{H}_{1}\) and any two lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) that lie in both hyperboloids but not in one plane, find the other lines the hyperboloids have in common.}''

Since the two given lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) do not lie in one plane, they belong to one family of straight lines in each hyperboloid (\Go{en-I19-s51}{§ 51}, IV). If any third line is taken from each of these two families, and the two new lines are taken as the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) above (2), then obviously the lines that intersect the four lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) will satisfy the present problem. Thus, besides the given lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\), the hyperboloids in general have two more lines in common, say \(\mathrm{e}\), \(\mathrm{k}\) (\Go{en-I19-s17}{§ 17}), which intersect the first two and thus do not belong to the same family as those two. It is clear that the hyperboloids \(\mathrm{H}\), \(\mathrm{H}_{1}\) cannot have more than two lines of each family in common, since each is determined by three straight lines belonging to one family (\Go{en-I19-s51}{§ 51}, IV). This also proves the following theorem.

5) ``\Sp{If two simple hyperboloids have any two lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) in common that do not lie in one plane, then in general they also intersect in two other lines \(\mathrm{e}\), \(\mathrm{k}\), which in either hyperboloid do not belong to the same family as the first two. But they may instead either \(\alpha\)) touch in (along) one other line (\(\mathrm{ek}\)) that does not belong to the same family as those two, or \(\beta\)) not meet anywhere else at all (2, Solution).}''

In the last case (\(\beta\)) we can say that the hyperboloids also intersect in two imaginary lines. Taking the converse in the second case (\(\alpha\)) gives the following special theorem.

6) ``\Sp{If two simple hyperboloids touch in a line (\(\mathrm{ek}\)), then in general they also intersect in two lines \(\mathrm{A}_{2}\), \(\mathrm{A}_{3}\) that belong to one family in each hyperboloid; or they may also touch in} \NFolio{S1}{405}\Sp{a second line (\(\mathrm{A}_{2}\mathrm{A}_{3}\)), which in either hyperboloid does not belong to the same family as the first (\(\mathrm{ek}\)), or not meet anywhere else at all.}''

\SecKey{I19-s58}58. The inventive \Name{Möbius} was the first to publish and prove the theorem\Fn{In the \Sp{Journal für Mathematik}, vol. III, p. 273.}:

``\Sp{Namely, that there can be pairs of (irregular) tetrahedra in which each is (circumscribed about or) inscribed in the other; that is, the vertices of each lie in the faces of the other, or in their planes.}''

The preceding investigations not only make it easy to see why this theorem is true; they also show clearly how much room there is for it to hold under certain given conditions. To that end, let us pose the following problem and add a few hints about its solution.

``\Sp{Given an arbitrary tetrahedron \(\mathrm{T}\), construct another, \(\tau\), whose vertices lie in the faces of the first, or in their planes, and whose faces, or their planes, pass through the vertices of the first, when two vertices of the second tetrahedron \(\tau\) are given.}''

First, we can make the following remarks about this problem:

Let \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\) be the vertices of the first tetrahedron \(\mathrm{T}\), and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) those of the second, \(\tau\). Suppose the vertices of the second are to lie in the faces of the first, or in their planes, in the following order:
\[\alpha\mathrm{BCD},\quad \beta\mathrm{ACD},\quad \gamma\mathrm{ABD},\quad \delta\mathrm{ABC},\tag*{I.}\]
where, for example, \(\alpha\mathrm{BCD}\) means that the vertex \(\alpha\) is to lie in the plane of the face \(\mathrm{BCD}\). On this assumption we are still free to choose the order in which the planes of the faces of the second tetrahedron \(\tau\) are to pass through the vertices of the first, \(\mathrm{T}\). Simply by combining the letters we get 24 different cases (\Go{en-I19-s25}{§ 25}, note). These 24 cases differ essentially in the number of solutions they admit and in this respect fall into three classes. The first class, for example, includes the following four cases:
\[\left\{\begin{array}{l} \begin{array}{lllll} 1. & \mathrm{A}\beta\gamma\delta, & \mathrm{B}\alpha\gamma\delta, & \mathrm{C}\alpha\beta\delta, & \mathrm{D}\alpha\beta\gamma \end{array}\quad (\mathrm{a}) \\ \left.\begin{array}{lllll} 2. & \mathrm{A}\alpha\beta\gamma, & \mathrm{B}\alpha\beta\delta, & \mathrm{C}\alpha\gamma\delta, & \mathrm{D}\beta\gamma\delta \\ 3. & \mathrm{A}\alpha\beta\delta, & \mathrm{B}\alpha\beta\gamma, & \mathrm{C}\beta\gamma\delta, & \mathrm{D}\alpha\gamma\delta \\ 4. & \mathrm{A}\alpha\gamma\delta, & \mathrm{B}\beta\gamma\delta, & \mathrm{C}\alpha\beta\gamma, & \mathrm{D}\alpha\beta\delta \end{array}\right\}\quad (\mathrm{b}) \end{array}\right.,\tag*{II.}\]
which, as the subdivisions (a), (b) indicate, are \NFolio{S1}{406}essentially of only two kinds. In each of these four cases the proposed problem has infinitely many solutions (in the remaining cases, by contrast, there \Sp{seems} to be either only one possible solution or none at all, depending on the case).

As an example, we will now take a closer look at case (1) above.

Let \(\mathrm{ABCD}\) (\Go{en-fig-I19.54}{Fig. 54}) be the given tetrahedron \(\mathrm{T}\), and let, say, \(\alpha\), \(\gamma\) be the two given vertices of the second tetrahedron \(\tau\) to be constructed. Since the three given points \(\mathrm{B}\), \(\alpha\), \(\gamma\) determine the plane \(\mathrm{B}\alpha\gamma\delta\) in which the vertex \(\delta\) lies (II, 1), and since this vertex must also lie in the face plane \(\mathrm{ABC}\) (I), its locus is confined to the line of intersection \(\mathrm{B}\mathfrak{b}\) of these two planes. Likewise, the other vertex to be found, \(\beta\), must lie both in the plane \(\mathrm{D}\alpha\gamma\) and in the plane \(\mathrm{ACD}\), so its locus is confined to the line of intersection \(\mathrm{D}\mathfrak{d}\) of these two planes. Now each of the two face planes to be found, \(\mathrm{A}\beta\gamma\delta\), \(\mathrm{C}\alpha\beta\delta\) (II, 1), passes through both vertices \(\beta\), \(\delta\), so that the edge \(\beta\delta\) lies on their line of intersection. Thus all we need to do is pass two planes through the two given lines \(\mathrm{A}\gamma\), \(\mathrm{C}\alpha\) so that their line of intersection meets the two given lines \(\mathrm{B}\mathfrak{b}\), \(\mathrm{D}\mathfrak{d}\), or, what comes to the same thing, find a line that meets the four lines \(\mathrm{A}\gamma\mathfrak{a}\), \(\mathrm{B}\mathfrak{b}\), \(\mathrm{C}\alpha\mathfrak{c}\), \(\mathrm{D}\mathfrak{d}\). But once we notice that these four lines are already met by the three lines \(\mathrm{AC}\), \(\mathrm{BD}\), \(\alpha\gamma\), it follows that infinitely many lines, including these three, can meet them (\Go{en-I19-s51}{§ 51}), and in fact that every line meeting any three of the four always meets the fourth as well. Hence infinitely many tetrahedra \(\tau\) can satisfy the proposed problem, in such a way that, for example, any point on the line \(\mathrm{B}\mathfrak{b}\) can be taken as the vertex \(\delta\) we are looking for. The other vertex \(\beta\) is then determined and is easy to find (by \Go{en-I19-s51}{§ 51}, II) (and in the figure used here it is found ``\Sp{simply by drawing three straight lines between given points}''). Or we can conclude that the edge \(\beta\delta\) of the tetrahedron to be constructed has a range open to it in which, through all the various positions that satisfy the problem, it traces a simple hyperboloid (\Go{en-I19-s51}{§ 51}, IV), and that the two vertices \(\beta\), \(\delta\) then divide their respective locus lines \(\mathrm{D}\mathfrak{d}\), \(\mathrm{B}\mathfrak{b}\) projectively.

\Figs{\OneFig{I19.54}{54}}
This solution thus also yields the following theorem.

``\Sp{If an arbitrary tetrahedron \(\mathrm{T}\) and any two points \(\alpha\), \(\gamma\) lying in two of its face planes are given, there are infinitely many other tetrahedra \(\tau\) that are both circumscribed about it and inscribed in it in the manner described above (II, 1), each having those two points as vertices:} \NFolio{S1}{407}\Sp{the locus of their remaining vertices \(\beta\), \(\delta\) is confined to two fixed lines \(\mathrm{D}\mathfrak{d}\), \(\mathrm{B}\mathfrak{b}\), and these lines are projective with respect to their pairs of corresponding points, so that the locus of the edge \(\beta\delta\) joining these vertices is a simple hyperboloid.}''

Let me add that the other three cases (II, b) admit solutions similar to the one above, and that they lead to the same results\Fn{It would be good if someone took the trouble to examine the problem above in full, that is, to make clear what distinguishes each possible case and to investigate the circumstances that arise. The solution just given shows how to tackle the subject through projective properties. In my cursory investigation I also found, among other things: ``\Sp{That if two tetrahedra \(\mathrm{T}\), \(\tau\) are circumscribed about one another in one of the three ways described above (II, b), they also stand in such a relation to one another that each pair of opposite edges of one tetrahedron lies on a simple hyperboloid with a certain pair of opposite edges of the other},'' etc. The earlier problem (\Go{en-I19-s57}{§ 57}, \Go{en-I19-s2}{2}) might help in solving the other 20 cases of the problem above (which appear to be possible besides the 4 mentioned in (II)). If we count solutions in which the tetrahedron \(\tau\) to be constructed passes into a limiting case, that is, into a straight line, there may well be two solutions in each of the 20 cases; for example, in the case considered above (II, 1), each of the three lines \(\mathrm{AC}\), \(\mathrm{BD}\), \(\alpha\gamma\) represented such a limiting case. \NPar In the problem above, instead of the two vertices \(\alpha\), \(\gamma\), we might also take as given either two face planes or a face plane and a vertex of the tetrahedron to be constructed. All these problems, for that matter, are only the simplest cases of broader problems that can be solved in much the same way by projective properties, like those in \Go{en-I19-s56}{§ 56}.}.

\ShortRule
\Head{\HeadMark{I19-h2154}{General Note. On the Dependence of Certain Systems of Figures of Different Kinds on One Another}General Note.\NL On the Dependence of Certain Systems of Figures of Different Kinds on One Another.}
\SecKey{I19-s59}59. By virtue of its properties, and especially because it can be generated in two ways by projective forms, the simple hyperboloid gives us a way to show clearly how certain systems of figures of different kinds depend on one another, to transfer the properties of each system to all the others with ease, and at the same time to transform each system into any other. This subject properly belongs to the second section (because that section will deal with relating planes and pencils of rays in space to one another), where (as in the fourth and fifth sections) \NFolio{S1}{408}it will be treated in full; but because it is so closely related to what we have just discussed, I thought I ought to touch on it briefly here.

I. In the preceding investigations a line \(\mathrm{A}\) in space was considered in two ways, that is, as two forms: either as a line proper \(\mathrm{A}\) (that is, as containing infinitely many points), or as a pencil of planes \(\mathrm{A}\) (that is, as the axis of the pencil of planes). Seen in these two ways, then, a line \(\mathrm{A}\) stands in the following relation to all the points and all the planes in space:

\begin{Facing}
\Center{As a Pencil of Planes \(\mathrm{A}\)}
``\Sp{Every point lies in one of its planes;}''

\Across
\Center{As a Line \(\mathrm{A}\)}
``\Sp{Every plane passes through one of its points;}''

\end{Facing}

\Center{Or:}
\begin{Facing}
``\Sp{It (the axis \(\mathrm{A}\)) determines a plane with every point (not on it).}''

\Across
``\Sp{It determines a point with every plane (not containing it).}''

\end{Facing}

If we consider two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in space at once in these two ways, and in relation to each other, the following facts are essential:

\begin{Facing}
``\Sp{Each plane of the one pencil of planes cuts the other pencil of planes in a plane pencil of rays; all the rays of all these pencils of rays, or all the rays in which the planes of both pencils of planes intersect in pairs, fill all of space just once, that is, through each point in space (that lies on neither of the two axes) passes one of these rays, but only a single one; so that any plane cuts one plane from each of the two pencils of planes in such a ray.}''

\Across
``\Sp{Each point of the one line determines a plane pencil of rays with the points of the other line; all the rays of all these pencils of rays, or all the rays that the points of both lines, taken in pairs, determine with one another, fill all of space just once, and in fact each plane (that contains neither of the two lines) contains one of these rays, but only a single one; so that any point lies on such a ray with one point from each of the two lines.}''

\end{Facing}

As for these rays, determined in space in the way just described by two pencils of planes or two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \NFolio{S1}{409}we know from earlier investigations (\Go{en-I19-s51}{§ 51}) that the family of those that meet any third line \(\mathrm{A}_{2}\) always belongs to a simple hyperboloid, and that on the one hand the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) are projective with respect to the pairs of planes whose lines of intersection are the rays of this family, while on the other hand the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are projective with respect to the pairs of points at which the rays of this family meet them, etc. With all these facts in mind, we can easily pursue the following interesting considerations.

II. If we bring any two planes \(\varepsilon\), \(\varepsilon_{1}\) together with the two double forms \(\mathrm{A}\), \(\mathrm{A}_{1}\), we can use the rays determined by the latter (I) to relate the planes to each other in a particular way. To help us picture the arrangement, let the paper represent the plane \(\varepsilon\) (say in \Go{en-fig-I19.55}{Fig. 55}), so that all the lines that are \Sp{not dotted} lie in this plane. Let the line \(\mathrm{ee}_{1}\) be the line of intersection of the planes \(\varepsilon\), \(\varepsilon_{1}\), and let \(\mathfrak{r}\) and \(\mathfrak{s}\), \(\mathfrak{z}_{1}\) and \(\mathfrak{y}_{1}\) be the points at which the lines or axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) are met by the planes \(\varepsilon\), \(\varepsilon_{1}\), so that
\[\mathfrak{rs}=\mathrm{x}\text{ and }\mathfrak{z}_{1}\mathfrak{y}_{1}=\mathrm{t}_{1}\]
are the two rays of the system determined by the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) as described above (I) that lie in the planes \(\varepsilon\), \(\varepsilon_{1}\). Further, let \(\mathfrak{t}\), \(\mathfrak{x_{1}}\) be the points where the rays \(\mathrm{t}_{1}\), \(\mathrm{x}\) meet the planes \(\varepsilon\), \(\varepsilon_{1}\); together with the points already named, they determine the lines
\[\begin{array}{ll} \mathfrak{tr}=\mathrm{y}, & \mathfrak{x}_{1}\mathfrak{z}_{1}=\mathrm{s}_{1} \\ \mathfrak{ts}=\mathrm{z}, & \mathfrak{x}_{1}\mathfrak{y}_{1}=\mathrm{r}_{1} \end{array}.\]
Once we have fixed all these elements precisely, we can go on to state the following properties:

\Figs{\OneFig{I19.55}{55}}
1) The two planes \(\varepsilon\), \(\varepsilon_{1}\) are related by this system of rays in such a way that in general each point of one plane has a definite corresponding point in the other. That is, through any point \(\mathfrak{a}\) in \(\varepsilon\) there passes a single definite ray \(\mathrm{a}\), which cuts the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) at \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) and meets \(\varepsilon_{1}\) at a definite point \(\mathfrak{a}_{1}\), which we will call the ``\Sp{corresponding}'' point of the former point, or its ``\Sp{skew projection}.'' Only the following points present an essential exception to this definite relation.

For all the points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{x}\), \(\ldots\) of the plane \(\varepsilon\) that lie on the ray \(\mathrm{x}\) mentioned earlier clearly have that ray in common, so the single point \(\mathfrak{x}_{1}\) at which it meets the plane \(\varepsilon_{1}\) corresponds to all those points at once. Now all the rays that go out from the point \(\mathfrak{y}_{1}\) of the plane \(\varepsilon_{1}\) lie in the plane \NFolio{S1}{410}\(\mathfrak{y}_{1}\mathrm{A}\) and form in it a plane pencil of rays \(\mathfrak{y}_{1}\) (I). They must therefore meet the plane \(\varepsilon\) along the line \(\mathrm{y}\), that is, along the line of intersection of the planes \(\mathfrak{y}_{1}\mathrm{A}\) and \(\varepsilon\), so that to all the points \(\mathfrak{r}\), \(\mathfrak{t}\), \(\mathfrak{y}\), \(\ldots\) of this line \(\mathrm{y}\) in \(\varepsilon\) there corresponds the single point \(\mathfrak{y}_{1}\) in \(\varepsilon_{1}\). Likewise, all the points \(\mathfrak{s}\), \(\mathfrak{t}\), \(\mathfrak{z}\), \(\ldots\) of the line \(\mathrm{z}\) in \(\varepsilon\) have the point \(\mathfrak{z}_{1}\) as their common corresponding point in \(\varepsilon_{1}\). For the same reasons, to all the points of the three lines \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) in the plane \(\varepsilon_{1}\) there similarly correspond the three single points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) in the plane \(\varepsilon\). This special property of the points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) and \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) has a great bearing on the results that follow, most of which refer to them more or less directly. Let us therefore keep the triangles \(\mathfrak{rst}\), \(\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}\) in mind as the ``\Sp{principal triangles}'' of the planes \(\varepsilon\), \(\varepsilon_{1}\). By what we have just seen, the principal triangles are related in such a way that all the points of the sides (\(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) or \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\)) of either correspond to the individual vertices (\(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) or \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\)) of the other.

Finally, let us also note that every point on the line of intersection \(\mathrm{ee}_{1}\) of the planes \(\varepsilon\), \(\varepsilon_{1}\) corresponds to itself, or coincides with its corresponding point, since the projecting ray for such a point clearly meets both planes at that point at once.

It is easy to see how to find the corresponding point in one plane for any given point in the other. If, say, \(\mathfrak{a}\) in \(\varepsilon\) is the given point, we plainly find the projecting ray \(\mathrm{a}\) by constructing the planes \(\mathfrak{a}\mathrm{A}\), \(\mathfrak{a}\mathrm{A}_{1}\), whose line of intersection it must be (I); this ray \(\mathrm{a}\) then meets the plane \(\varepsilon_{1}\) at the required corresponding point \(\mathfrak{a}_{1}\). The point \(\mathfrak{a}_{1}\) can therefore also be found simply by drawing two pairs of lines in the planes \(\varepsilon\), \(\varepsilon_{1}\). For if we draw from the given point \(\mathfrak{a}\) through the point \(\mathfrak{r}\) the line \(\mathfrak{arp}\), which meets the line of intersection \(\mathrm{ee}_{1}\) at the point \(\mathfrak{pp}_{1}\), and then draw the line \(\mathfrak{z}_{1}\mathfrak{p}_{1}\) in \(\varepsilon_{1}\), the required point \(\mathfrak{a}_{1}\) must lie on it. And since the line \(\mathfrak{asq}\) in \(\varepsilon\) similarly determines a line \(\mathfrak{y}_{1}\mathfrak{q}_{1}\) in \(\varepsilon_{1}\) on which the point \(\mathfrak{a}_{1}\) must also lie, that point is the intersection of the two lines \(\mathfrak{z}_{1}\mathfrak{p}_{1}\), \(\mathfrak{y}_{1}\mathfrak{q}_{1}\).

2) We now have to say how any two corresponding figures in the planes \(\varepsilon\), \(\varepsilon_{1}\) are related to each other, and by what laws their properties depend on one another. The first question is what figure corresponds to a straight line, and then what figure corresponds to any given curve. The answers follow almost immediately from what precedes, as follows:

\NFolio{S1}{411}a) To any straight line in either of the two planes \(\varepsilon\), \(\varepsilon_{1}\), for example the line \(\mathrm{l}\) in \(\varepsilon\), there clearly corresponds some conic section [\(\mathrm{l}_{1}\)] in the other plane \(\varepsilon_{1}\); for all the projecting rays that meet this line, or project all its points onto the plane \(\varepsilon_{1}\), lie on a simple hyperboloid (I), which cuts the plane \(\varepsilon_{1}\) in that conic section (\Go{en-I19-s51}{§ 51}, IV, 4). Since the line \(\mathrm{l}\) cuts the sides \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) of the principal triangle at the points \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\), it follows from these points that the conic section [\(\mathrm{l}_{1}\)] passes through the three points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) (1), so that it is circumscribed about the principal triangle \(\mathfrak{x}_{1}\mathfrak{y}_{1}\mathfrak{z}_{1}\). The conic section also passes through the very point \(\mathfrak{ee}_{1}\) at which the line \(\mathrm{l}\) meets the line of intersection \(\mathrm{ee}_{1}\) (1). Naturally, conversely, to any conic section [\(\mathrm{l}_{1}\)] circumscribed about the principal triangle \(\mathfrak{x}_{1}\mathfrak{y}_{1}\mathfrak{z}_{1}\) there must correspond a straight line \(\mathrm{l}\) in \(\varepsilon\). And indeed all the projecting rays of such a conic section (that is, all the rays that pass through its points) likewise lie on a simple hyperboloid (by \Go{en-I19-s51}{§ 51}, IV, 9, a); and since the plane \(\varepsilon\) clearly cuts it in the ray \(\mathrm{x}\) (which belongs to the point \(\mathfrak{x}_{1}\)), it must also cut it in another straight line \(\mathrm{l}\) (\Go{en-I19-s51}{§ 51}, IV, 3), which corresponds to the given conic section [\(\mathrm{l}_{1}\)].

It is clear that everything said here about the plane \(\varepsilon_{1}\) holds conversely, in the corresponding sense, for the plane \(\varepsilon\) as well.

What we have said about the line \(\mathrm{l}\) admits an essential exception or special case only if this line passes through one of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\): it then corresponds to a straight line \(\mathrm{l}_{1}\) in the plane \(\varepsilon_{1}\) as well, passing through one of the three points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\), respectively. For if, for example, the line \(\mathrm{l}\) passes through the point \(\mathfrak{r}\), as does \(\mathfrak{arp}\), then all the projecting rays belonging to it (or to all its points) clearly lie in the plane \(\mathrm{lA}\) or \(\mathfrak{p}\mathrm{A}\). The line \(\mathrm{l}_{1}\) corresponding to it must therefore be the line in which that plane cuts the plane \(\varepsilon_{1}\), and so must pass through the point \(\mathfrak{z}_{1}\) (it is thus the line \(\mathfrak{p}_{1}\mathfrak{a}_{1}\mathfrak{z}_{1}\)). Moreover, the lines \(\mathrm{l}\), \(\mathrm{l}_{1}\) must be in perspective, with the point at which the plane \(\mathrm{lA}\) meets the axis \(\mathrm{A}_{1}\) as their point of projection (I), and must meet on the line of intersection \(\mathrm{ee}_{1}\) (at the point \(\mathfrak{pp}_{1}\)). Much the same holds if the line \(\mathrm{l}\) passes through the point \(\mathfrak{s}\). But if it passes through the point \(\mathfrak{t}\), it no longer lies in the same plane as the line \(\mathrm{l}_{1}\), which then passes through the point \(\mathfrak{x}_{1}\). Instead, in this case the lines lie on a simple hyperboloid that cuts the plane \(\varepsilon\) in the lines \(\mathrm{l}\) and \(\mathrm{x}\) and the plane \(\varepsilon_{1}\) in the lines \(\mathrm{l}_{1}\) and \(\mathrm{t}_{1}\); for since the line \(\mathrm{l}\) passes through the point \(\mathfrak{t}\), \(\mathrm{t}_{1}\) is always one of its projecting rays, and the plane \(\varepsilon_{1}\) must then cut that hyperboloid \NFolio{S1}{412}in another line \(\mathrm{l}_{1}\) as well, which must pass through the point \(\mathfrak{x}_{1}\) because \(\mathrm{x}\) is always a projecting ray of the line \(\mathrm{l}\)\Fn{If the lines \(\mathrm{l}\), \(\mathrm{l}_{1}\) pass through the points \(\mathfrak{r}\) and \(\mathfrak{z}_{1}\), or \(\mathfrak{s}\) and \(\mathfrak{y}_{1}\), they are \Sp{projectively similar} in \Sp{two} definite positions; but if they pass through the points \(\mathfrak{t}\) and \(\mathfrak{x}_{1}\), this happens in only \Sp{one} position.}.

There are thus three pairs of pencils of rays in the two planes \(\varepsilon\), \(\varepsilon_{1}\), namely \(\mathfrak{r}\) and \(\mathfrak{z}_{1}\), \(\mathfrak{s}\) and \(\mathfrak{y}_{1}\), \(\mathfrak{t}\) and \(\mathfrak{x}_{1}\), whose rays, considered as lines \(\mathrm{l}\) and \(\mathrm{l}_{1}\), correspond in pairs, and which, as is easy to see, are projective with respect to these pairs of rays. Moreover, both \(\mathfrak{r}\) and \(\mathfrak{z}_{1}\), and \(\mathfrak{s}\) and \(\mathfrak{y}_{1}\), are in perspective, because they are the intersections of the planes \(\varepsilon\), \(\varepsilon_{1}\) with the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), or because their corresponding rays (such as \(\mathfrak{rp}\), \(\mathfrak{z}_{1}\mathfrak{p}_{1}\)) meet on the line \(\mathrm{ee}_{1}\).

Thus we have, to begin with, the following law:

``\Sp{To all the straight lines in either of the two planes \(\varepsilon\), \(\varepsilon_{1}\), except the rays of the three pencils of rays (\(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\)) or (\(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\)), whose centers are the vertices of the principal triangle, there correspond in the other plane all the conic sections that can be circumscribed about the principal triangle, and conversely.}'' And further: ``\Sp{The lines that are rays of the pencils just named correspond in pairs: the rays of the pencils \(\mathfrak{r}\) and \(\mathfrak{z}_{1}\), \(\mathfrak{s}\) and \(\mathfrak{y}_{1}\), \(\mathfrak{t}\) and \(\mathfrak{x}_{1}\) correspond to one another, and these pencils of rays are projective with respect to their corresponding pairs of rays}, and in fact the first two pairs of pencils are in perspective, so that each pair has the line of intersection \(\mathrm{ee}_{1}\) as its perspective intersection, whereas in the third pair (\(\mathfrak{t}\) and \(\mathfrak{x}_{1}\)) two corresponding rays coincide on that line; moreover, any two corresponding rays of \(\mathfrak{r}\) and \(\mathfrak{z}_{1}\) or \(\mathfrak{s}\) and \(\mathfrak{y}_{1}\) are in perspective, and their point of projection lies on the axis \(\mathrm{A}_{1}\) or \(\mathrm{A}\); by contrast, any two corresponding rays of \(\mathfrak{t}\) and \(\mathfrak{x}_{1}\) generate a simple hyperboloid, and the hyperboloids of this family have the four lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{x}\), \(\mathrm{t}_{1}\) in common.''

b) A particular case, already covered by the preceding law as we will see, deserves a closer look here because of its bearing on later results. We may ask: What is the locus in each of the two planes \(\varepsilon\), \(\varepsilon_{1}\) of the points whose corresponding points in the other plane are infinitely distant? This question is easily answered as follows:

All the projecting rays directed toward the infinitely distant points of either of the two planes, say the plane \(\varepsilon\), are necessarily parallel to it, and consequently lie on a \Sp{hyperbolic} \NFolio{S1}{413}\Sp{paraboloid} (\Go{en-I19-s52}{§ 52}, I, 2, e), which the plane \(\varepsilon_{1}\) cuts in a conic section, in general a hyperbola. This conic section, which we may denote by [\(\mathrm{Q}_{1}\)], clearly passes through the three points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\), because a projecting ray parallel to the plane \(\varepsilon\) passes through each of these points (for the ray \(\mathrm{x}\), which passes through the point \(\mathfrak{x}_{1}\), counts as parallel to this plane too). It also follows that one asymptote of the conic section [\(\mathrm{Q}_{1}\)], or its axis if it is a parabola, is parallel to the line of intersection \(\mathrm{ee}_{1}\), since \(\varepsilon\) is an asymptotic plane of the paraboloid (\Go{en-I19-s52}{§ 52}). (By the same reasoning the other asymptote is parallel to the line in which the plane \(\varepsilon_{1}\) is cut by the plane that passes through \(\mathrm{A}\) or \(\mathrm{A}_{1}\) and is parallel to \(\mathrm{A}_{1}\) or \(\mathrm{A}\).)

Now to any conic section circumscribed about the principal triangle \(\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}\) in \(\varepsilon_{1}\) there corresponds a straight line in \(\varepsilon\) (a). Thus all the infinitely distant points of the plane \(\varepsilon\) are to be taken as lying on a line \(\mathrm{Q}\)\Fn{This is a familiar old theorem in the theory of perspective; it will be presented more simply and clearly in the second section.}, namely the line corresponding to that conic section [\(\mathrm{Q}_{1}\)]. Likewise, to the infinitely distant points of the plane \(\varepsilon_{1}\), or to its infinitely distant line, which we may call \(\mathrm{R}_{1}\), there must correspond a \Sp{definite} conic section [\(\mathrm{R}\)] in \(\varepsilon\), circumscribed about the principal triangle \(\mathfrak{rst}\), etc. If, in particular, either of the two conic sections [\(\mathrm{R}\)], [\(\mathrm{Q}_{1}\)] is a parabola, so is the other, as is easy to show; etc.

It follows that:

``\Sp{To the infinitely distant points of either plane \(\varepsilon\), \(\varepsilon_{1}\) there corresponds a definite conic section [\(\mathrm{Q}_{1}\)] or [\(\mathrm{R}\)] in the other plane, circumscribed about the principal triangle, so that those points must be taken to lie on a line \(\mathrm{Q}\) or \(\mathrm{R}_{1}\); each of the two conic sections, which are in general hyperbolas}\Fn{The infinitely distant points of these hyperbolas correspond to one another.}, \Sp{has an asymptote parallel to the line of intersection \(\mathrm{ee}_{1}\); if one of them is a parabola, so is the other, and then their axes are parallel to the line \(\mathrm{ee}_{1}\).}''

c) The following details about the preceding results (a, b) should be added: If the conic section [\(\mathrm{l}_{1}\)] corresponds to the line \(\mathrm{l}\) as drawn in \Go{en-fig-I19.55}{Fig. 55}, then to any conic section that touches this line and is also circumscribed about the principal triangle \(\mathfrak{rst}\), for example the one that touches it at \(\mathfrak{a}\) and that we may denote by [\(\mathrm{T}\)], there will correspond a straight line \(\mathrm{T}_{1}\) in \(\varepsilon_{1}\) that touches the conic section [\(\mathrm{l}_{1}\)] at the point \(\mathfrak{a}_{1}\) corresponding to the first-mentioned \NFolio{S1}{414}point \(\mathfrak{a}\); for since \(\mathrm{l}\) and \([\mathrm{T}]\) have only the single point \(\mathfrak{a}\) in common, and since in general each point in \(\varepsilon\) has only a single corresponding point in \(\varepsilon_{1}\), it follows that \([\mathrm{l}_{1}]\) and \(\mathrm{T}_{1}\) cannot have more than one point in common.

Moreover, the rays \(\mathfrak{ra}\) and \(\mathfrak{z}_{1}\mathfrak{a}_{1}\) correspond to one another, and the points of the line \(\mathfrak{ts} = \mathrm{z}\) all correspond to one and the same point \(\mathfrak{z}_{1}\). Thus we see that if the ray \(\mathfrak{ra}\) turns about \(\mathfrak{r}\) until \(\mathfrak{a}\) reaches the ray \(\mathfrak{ts}\), the point \(\mathfrak{a}_{1}\) will move toward \(\mathfrak{z}_{1}\) until it finally coincides with it, so that the corresponding ray in the other plane then touches the conic section \([\mathrm{l}_{1}]\) at \(\mathfrak{z}_{1}\). Likewise, the tangent that touches the conic section \([\mathrm{l}_{1}]\) at \(\mathfrak{y}_{1}\) is determined and found from the ray that goes from \(\mathfrak{s}\) to the point of intersection of the lines \(\mathrm{l}\) and \(\mathfrak{rt}\). And likewise the tangent at the point \(\mathfrak{x}_{1}\) is the ray corresponding to the ray \(\mathfrak{tx}\). Thus:

``\Sp{If any straight line and its corresponding conic section are given in the two planes \(\varepsilon\), \(\varepsilon_{1}\), for example the line \(\mathrm{l}\) in \(\varepsilon\) and the conic section \([\mathrm{l}_{1}]\) in \(\varepsilon_{1}\), then to any tangent \(\mathrm{T}_{1}\) of the conic section there corresponds a definite conic section \([\mathrm{T}]\) in the other plane, which touches the line \(\mathrm{l}\) at the point \(\mathfrak{a}\) corresponding to the point of contact \(\mathfrak{a}_{1}\) of that tangent; but to the tangents that touch the given conic section at the principal points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) there correspond the lines through \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) that in the other plane join the vertices of the principal triangle to the points where the opposite sides \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) are cut by the given line \(\mathrm{l}\).}''

Thus, for the conic section \([\mathrm{Q}_{1}]\) mentioned above (b), we find its tangent at the point \(\mathfrak{y}_{1}\) by drawing the ray through \(\mathfrak{s}\) parallel to the side \(\mathrm{y}\), since in this case the corresponding line \(\mathrm{l}\) (or \(\mathrm{Q}\)), and hence the point on \(\mathrm{y}\) as well, is infinitely distant. Its tangent at the point \(\mathfrak{z}_{1}\) is found in the same way, and its tangent at the point \(\mathfrak{x}_{1}\) in a similar way; or the latter can also be found from the first two (\Go{en-I19-s42}{§ 42}, IV, 1). The same holds for the conic section \([\mathrm{R}]\).

From the preceding theorem, and bearing in mind \Go{en-I19-s36}{§ 36}, end, and (b), we can now also see easily what kind of conic section corresponds to any straight line in either of the two planes \(\varepsilon\), \(\varepsilon_{1}\), namely:

``\Sp{The conic section corresponding, for example, to the line \(\mathrm{l}\) is a hyperbola, a parabola, or an ellipse, according as the line \(\mathrm{l}\) cuts the conic section \([\mathrm{R}]\), touches it, or does not meet it at all.}''

\NFolio{S1}{415}d) Using the results so far, we can now easily state the main properties of the figure that corresponds to any given curve. Suppose \(\mathrm{C}\) is an arbitrary curve of degree \(\mathrm{n}\) in the plane \(\varepsilon\), and \(\mathrm{C}_{1}\) is the corresponding curve in the plane \(\varepsilon_{1}\). Since any conic section \([\mathfrak{rst}]\) circumscribed about the principal triangle \(\mathfrak{rst}\) can cut \(\mathrm{C}\) in \(2\mathrm{n}\) points in general, and in \Sp{at most} that many, and since all the straight lines in the plane \(\varepsilon_{1}\) correspond to these conic sections (a), each of these lines likewise cuts the curve \(\mathrm{C}_{1}\) in \(2\mathrm{n}\) points in general, and in \Sp{at most} that many. Thus this curve is in general of degree \(2\mathrm{n}\).

Moreover, since the curve \(\mathrm{C}\) in general cuts each of the three sides \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) of the principal triangle in \(\mathrm{n}\) points, the curve \(\mathrm{C}_{1}\) must have the three principal points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) as what are called \Sp{singular} points: each is an \Sp{\(\mathrm{n}\)-fold} point of the curve (1). The \(\mathrm{n}\) tangents to the curve \(\mathrm{C}_{1}\) at each of the three points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) are very easy to find from the points of intersection of the sides \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) with the curve \(\mathrm{C}\); for if, say, \(\mathfrak{y}\) is such a point of intersection, then the ray corresponding to the ray \(\mathfrak{syb}\), namely \(\mathfrak{y}_{1}\mathfrak{b}_{1}\), is a tangent to the curve \(\mathrm{C}_{1}\) at the point \(\mathfrak{y}_{1}\) (c). If the curve \(\mathrm{C}\) touches one of the three lines \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\), the point of contact corresponds to a \Sp{cusp} on the curve \(\mathrm{C}_{1}\); and as many times as one of those lines is touched by \(\mathrm{C}\), just so many cusps of \(\mathrm{C}_{1}\) come together at whichever of the points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) corresponds to that line. The tangent belonging to a cusp is easy to find, just as before, once the corresponding point of contact is given. (Are \Sp{points of inflection} or \Sp{points of flexure} also included among the cusps just mentioned?)

The degree of the curve \(\mathrm{C}_{1}\) necessarily drops by 1, 2, or 3 units if the corresponding given curve \(\mathrm{C}\) passes through 1 or 2 or all 3 principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) (that is, passes through each only \Sp{once}), since under these circumstances any of those conic sections \([\mathfrak{rst}]\) can cut the curve \(\mathrm{C}\) in only \(2\mathrm{n}-1\), or \(2\mathrm{n}-2\), or \(2\mathrm{n}-3\) points apart from those points.

In particular, if the given curve \(\mathrm{C}\) is only of the second degree, and hence a conic section, then the corresponding curve \(\mathrm{C}_{1}\) is in general of the fourth degree and has the three principal points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) as double points\Fn{If the given conic section \(\mathrm{C}\) touches all three sides \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) of the principal triangle \(\mathfrak{rst}\), then by what precedes \(\mathrm{C}_{1}\) is a curve of the fourth degree with the three principal points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) as cusps; and it follows further (in view of 42, IV, 1, left) \Sp{that the three tangents at the three cusps of the curve \(\mathrm{C}_{1}\) always meet one another at some point.} --- Does this last property hold for every curve of the fourth degree with three cusps? Or: do the conic sections that can be inscribed in the principal trilateral \(\mathrm{xyz}\), taken all together, in fact give as their corresponding curves all the curves of the fourth degree that have the three points \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\) as cusps?}. Or, taking the special cases together, \NFolio{S1}{416}we can say: ``\(\mathrm{C}_{1}\) is of the \Sp{fourth}, \Sp{third}, \Sp{second}, or \Sp{first} degree, according as the given conic section \(\mathrm{C}\) passes through \Sp{none} of the principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), through \Sp{one}, through \Sp{two}, or through all \Sp{three}.'' The third case, in which \(\mathrm{C}_{1}\) is of the second degree and thus is also a conic section, follows as well from \Go{en-I19-s51}{§ 51}, IV, 9. By that result, if, for example, the given conic section \(\mathrm{C}\) passes through the points \(\mathfrak{r}\), \(\mathfrak{s}\), then all its projecting rays lie on a simple hyperboloid that the other plane \(\varepsilon_{1}\) cuts in a conic section \(\mathrm{C}_{1}\), which must pass through the points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\). The same conclusion also follows from the fact that the pencils of rays \(\mathfrak{r}\) and \(\mathfrak{z}_{1}\), \(\mathfrak{s}\) and \(\mathfrak{y}_{1}\), \(\mathfrak{t}\) and \(\mathfrak{x}_{1}\) are projective (a). For if the conic section \(\mathrm{C}\) passes, say, through the points \(\mathfrak{s}\), \(\mathfrak{t}\), it establishes a projective relation between the pencils of rays \(\mathfrak{s}\), \(\mathfrak{t}\) (\Go{en-I19-s38}{§ 38}, III). But since, as we have noted, these are projective with the pencils of rays \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\), respectively, the latter are also projective with each other and generate a conic section \(\mathrm{C}_{1}\), which passes through their centers \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) and clearly corresponds to the conic section \(\mathrm{C}\). Thus:

``\Sp{To every conic section \(\mathrm{C}\) in the plane \(\varepsilon\) that passes through any two of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) (but only through two), there corresponds in the other plane \(\varepsilon_{1}\) a conic section \(\mathrm{C}_{1}\) as well, which in each case passes through the corresponding two of the principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\); and conversely.}''

3) The preceding results (2) are the fundamental theorems on how the figures in the two planes \(\varepsilon\), \(\varepsilon_{1}\) depend on one another. A long series of further consequences can be developed directly from them, leading to some interesting propositions. From the way the figures in the two planes depend on each other, it is clear that certain properties and theorems that belong to figures or forms in one plane, and hence most of the properties, theorems, problems, etc., set out or considered in the first chapter and the present third chapter for projective forms and other figures in the plane, must hold in some analogous way in the other plane as well (even if for figures of quite different kinds). A few examples will suffice to illustrate this.

The figures and forms in the plane \(\varepsilon\), their properties, and the propositions and problems that belong to them correspond, \NFolio{S1}{417}as follows, to the figures and forms in the plane \(\varepsilon_{1}\), their properties, propositions, and problems:

\Center{In the Plane \(\varepsilon\) \(\ldots\) There Correspond \(\ldots\) in the Plane \(\varepsilon_{1}\)}
\Head{A.}
\begin{Facing}
1) \Sp{To a definite point \(\mathfrak{a}\):}

\Across
1) \Sp{A definite point \(\mathfrak{a}_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{To the individual vertices \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) of the principal triangle:}

\Across
2) \Sp{All the points of the sides \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) of the principal triangle.}

\end{Facing}

\begin{Facing}
3) \Sp{To the three pencils of rays \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
3) \Sp{The three pencils of rays \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{To a straight line \(\mathrm{l}\) that passes through none of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
4) \Sp{A conic section \([\mathrm{l}_{1}]\) that passes through the three principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\).}

\end{Facing}

\begin{Facing}
5) \Sp{To four harmonic points of the line \(\mathrm{l}\)} (by 3):

\Across
5) \Sp{Four harmonic points of the conic section \([\mathrm{l}_{1}]\)} (\Go{en-I19-s43}{§ 43}, II).

\end{Facing}

\begin{Facing}
6) \Sp{To any two points \(\mathfrak{a}\), \(\mathfrak{c}\); the line \(\mathrm{l}\) determined by them; and the conic section \([\mathrm{T}]\) determined by them and by the principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
6) \Sp{Two definite points \(\mathfrak{a}_{1}\), \(\mathfrak{c}_{1}\); the conic section \([\mathrm{l}_{1}]\) passing through them and through the principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\); and the line \(\mathrm{T}_{1}\) determined by \(\mathfrak{a}_{1}\mathfrak{c}_{1}\).}

\end{Facing}

\begin{Facing}
7) \Sp{To any pencil of rays \(\mathfrak{B}\), that is, the family of lines passing through any point \(\mathfrak{B}\):}

\Across
7) \Sp{A family of conic sections \([\mathfrak{B}_{1}]\) passing through the principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) and through a definite fourth point \(\mathfrak{B}_{1}\).}

\end{Facing}

\begin{Facing}
8) \Sp{Since among the rays of this pencil \(\mathfrak{B}\) there are in general two, and at most two, that touch the above-mentioned} (2, c) \Sp{conic section \([\mathrm{R}]\):}

\Across
8) \Sp{So among the family of conic sections \([\mathfrak{B}_{1}]\) passing through four given points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\), \(\mathfrak{B}_{1}\) there are in general two parabolas, and at most two.}

\end{Facing}

\begin{Facing}
9) \Sp{To any four harmonic rays of the pencil \(\mathfrak{B}\), that is, four harmonic lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\):}

\Across
9) \Sp{Four harmonic conic sections \([\mathrm{a}_{1}]\), \([\mathrm{b}_{1}]\), \([\mathrm{c}_{1}]\), \([\mathrm{d}_{1}]\) of the family of conic sections \([\mathfrak{B}_{1}]\).}

\end{Facing}

\begin{Facing}
\Sp{These four lines cut every other line \(\mathrm{l}\) in four harmonic points} (\Go{en-I19-s8}{§ 8}, II):

\Across
\Sp{These four conic sections cut every conic section \([\mathrm{l}_{1}]\) in four harmonic points;}

\end{Facing}

\begin{Facing}
\NFolio{S1}{418}\Sp{And every conic section \([\mathrm{T}]\) that passes through their center \(\mathfrak{B}\) likewise in four harmonic points:}

\Across
\NFolioR{S1}{418}\Sp{And every line \(\mathrm{T}_{1}\) that passes through their fourth point of intersection \(\mathfrak{B}_{1}\) likewise in four harmonic points.}

\end{Facing}

\begin{Facing}
10) \Sp{If, in particular, the center \(\mathfrak{B}\) of the pencil of rays lies on one of the three sides \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) of the principal triangle, say at \(\mathfrak{y}\) on the side \(\mathrm{y}\):}

\Across
10) \Sp{Then the fourth point \(\mathfrak{B}_{1}\) coincides with the principal point \(\mathfrak{y}_{1}\), and the family of conic sections \([\mathfrak{B}_{1}]\) has a common tangent \(\mathfrak{y}_{1}\mathfrak{B}_{1}\) at the point \(\mathfrak{y}_{1}\).}

\end{Facing}

\begin{Facing}
11) \Sp{To the projective relations of lines and pencils of rays, the properties of the complete quadrangle and the complete quadrilateral, and generally to most of the propositions, problems, and porisms investigated in the first chapter:}

\Center{U. s. w.}
\Across
11) \Sp{Analogous relations, properties, propositions, problems, and porisms for conic sections \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\), that is, conic sections passing through the three principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\).}

\Center{U. s. w.}
\end{Facing}

\Head{B.}
\begin{Facing}
1) \Sp{To a conic section \([\mathrm{T}]\); the family of lines \(\mathrm{g}\) that touch it, and their points of contact:}

\Across
1) \Sp{A straight line \(\mathrm{T}_{1}\); the family of conic sections \([\mathrm{g}_{1}]\) that touch it, and their points of contact.}

\end{Facing}

\begin{Facing}
2) \Sp{Since among this family of lines \(\mathrm{g}\) there are in general four, and at most four, that touch the conic section \([\mathrm{R}]\), that is, that are common tangents of the conic sections \([\mathrm{T}]\), \([\mathrm{R}]\):}

\Across
2) \Sp{So among the family of conic sections \([\mathrm{g}_{1}]\) that pass through three points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) and touch a straight line \(\mathrm{T}_{1}\) there are in general four parabolas, and at most four.}

\end{Facing}

\begin{Facing}
3) \Sp{To any four of these tangent lines \(\mathrm{g}\) that are harmonic} (\Go{en-I19-s43}{§ 43}, II):

\Across
3) \Sp{Four of these tangent conic sections \([\mathrm{g}_{1}]\) that are harmonic;}

\end{Facing}

\begin{Facing}
\Sp{They cut each of the other lines belonging to the family \(\mathrm{g}\) in four harmonic points:}

\Across
\Sp{They cut each of the other conic sections belonging to the family \([\mathrm{g}_{1}]\) in four harmonic points;}

\end{Facing}

\begin{Facing}
\Sp{And their points of contact are four harmonic points of the conic section \([\mathrm{T}]\):}

\Across
\Sp{And their points of contact are four harmonic points of the line \(\mathrm{T}_{1}\)} (1).

\end{Facing}

\begin{Facing}
\NFolio{S1}{419}4) \Sp{Since any two conic sections \([\mathrm{M}]\), \([\mathrm{N}]\) are touched by four definite lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\):}

\Across
\NFolioR{S1}{419}4) \Sp{So for any two given lines \(\mathrm{M}_{1}\), \(\mathrm{N}_{1}\) there are four conic sections \([\mathrm{a}_{1}]\), \([\mathrm{b}_{1}]\), \([\mathrm{c}_{1}]\), \([\mathrm{d}_{1}]\), each of which touches both lines.}

\end{Facing}

\begin{Facing}
5) \Sp{To the numerous theorems and problems set out above from \Go{en-I19-s42}{§ 42} to \Go{en-I19-s48}{§ 48}, concerning a conic section \([\mathrm{T}]\) and its secants and tangents, as well as any other straight lines, for example the theorems about hexagons, pentagons, quadrilaterals, and triangles circumscribed about or inscribed in the conic section \([\mathrm{T}]\), about harmonic poles and polars, etc.:}

\Across
5) \Sp{Analogous theorems and problems, all concerning the line \(\mathrm{T}_{1}\) and the conic sections \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\) that cut or touch it, as well as other definite conic sections \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\).}

\end{Facing}

\Head{C.}
\begin{Facing}
1) \Sp{To a conic section that passes through any two of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), say a conic section \([\mathfrak{rs}]\) that passes through \(\mathfrak{r}\), \(\mathfrak{s}\); to all the straight lines \(\mathrm{g}\) that touch it, and to their points of contact:}

\Across
1) \Sp{A conic section that passes through the corresponding two principal points, that is, a conic section \([\mathfrak{z}_{1}\mathfrak{y}_{1}]\); all the conic sections \([\mathrm{g}_{1}]\) that touch it, and their points of contact.}

\end{Facing}

\begin{Facing}
\Sp{Since in general, and at most, four of the family of straight lines \(\mathrm{g}\) touch the conic section \([\mathrm{R}]\):}

\Across
\Sp{There are in general, and at most, four parabolas among the family of conic sections \([\mathrm{g}_{1}]\).}

\end{Facing}

\begin{Facing}
2) \Sp{To the propositions and problems mentioned above} (B, 3 and 5).

\Across
2) \Sp{Analogous propositions and problems.}

\end{Facing}

\begin{Facing}
3) \Sp{To the family of conic sections on which the four points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{z}\), \(\mathfrak{y}\)} (\Go{en-fig-I19.55}{Fig. 55}) \Sp{lie:}

\Across
3) \Sp{The family of conic sections that have two common tangents at the points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{To the family of conic sections that pass through two principal points \(\mathfrak{r}\), \(\mathfrak{s}\) and through an arbitrary point \(\mathfrak{p}\) and touch any straight line \(\mathrm{l}\):}

\Across
4) \Sp{The family of conic sections that pass through the three corresponding points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{p}_{1}\) and touch a particular conic section \([\mathrm{l}_{1}]\).}

\end{Facing}

\begin{Facing}
\NFolio{S1}{420}\Sp{Or to the family of conic sections that pass through \(\mathfrak{r}\), \(\mathfrak{s}\) and touch the straight line \(\mathrm{l}\) at a given point \(\mathfrak{a}\):}

\Across
\NFolioR{S1}{420}\Sp{The family of conic sections that pass through \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) and touch a conic section \([\mathrm{l}_{1}]\) at a point \(\mathfrak{a}_{1}\).}

\end{Facing}

\begin{Facing}
\Sp{Or to the family of conic sections that pass through \(\mathfrak{r}\), \(\mathfrak{s}\) and touch any two given straight lines \(\mathrm{M}\), \(\mathrm{N}\):}

\Across
\Sp{The family of conic sections that pass through \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) and touch two particular conic sections \([\mathrm{M}_{1}]\), \([\mathrm{N}_{1}]\).}

\end{Facing}

\begin{Facing}
\Sp{Or to the family of conic sections that pass through \(\mathfrak{r}\), \(\mathfrak{s}\) and touch the conic section \([\mathrm{R}]\) at any point \(\mathfrak{q}\):}

\Across
\Sp{A family of parabolas that pass through \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\) and whose axes are parallel and directed toward an infinitely distant point \(\mathfrak{q}_{1}\).}

\end{Facing}

\Center{U. s. w.}
\begin{Facing}
5) \Sp{Since any two conic sections \([\mathfrak{rs}]\) are in general touched by four particular straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\):}

\Across
5) \Sp{Any two conic sections \([\mathfrak{z}_{1}\mathfrak{y}_{1}]\) are touched by four particular conic sections \([\mathrm{a}_{1}]\), \([\mathrm{b}_{1}]\), \([\mathrm{c}_{1}]\), \([\mathrm{d}_{1}]\).}

\end{Facing}

\Center{U. s. w.}
\Head{D.}
\begin{Facing}
1) \Sp{To an arbitrary conic section \(\mathrm{C}\); to the straight lines \(\mathrm{g}\) that touch it; to their points of contact:}

\Across
1) \Sp{A particular curve of the fourth degree; the conic sections \([\mathrm{g}_{1}]\) that touch it; their points of contact.}

\end{Facing}

\begin{Facing}
2) \Sp{To the propositions and problems from \Go{en-I19-s42}{§ 42} to \Go{en-I19-s48}{§ 48}, especially the porisms in \Go{en-I19-s47}{§ 47}:}

\Across
2) \Sp{Analogous propositions, problems, and porisms.}

\end{Facing}

From this we see, as already mentioned, that most of the results developed in earlier considerations that concern figures in the plane, and in particular their network-like structure, can be travestied in several ways according to the preceding schemes: those propositions, problems, etc., in which only points and straight lines occur (polygons, multilaterals, projective straight lines and plane pencils of rays, etc.), according to (A); if, besides these elements, a single conic section or a certain family of conic sections also occurs, according to (B, C, and D); and if the propositions, etc., involve arbitrary conic sections besides those elements, according to (D). The new results in turn can be transformed in the same way, etc. But if we went on repeating these transformations, they would grow tedious, they would contain nothing essentially new, and so would be less important than the simple elementary propositions from which \NFolio{S1}{421}they were derived and of which, at bottom, they would seem mere caricatures.

The propositions above (on the right), most of which are only sketched, can easily be stated in full\Fn{In the propositions above, for example, the symbol \([\mathfrak{z}_{1}\mathfrak{y}_{1}\mathfrak{x}_{1}]\) means (as can in any case be inferred from the whole context) one or more conic sections that pass through the three principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\); \([\mathfrak{z}_{1}\mathfrak{y}_{1}]\) means one or more conic sections that pass through the two principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\); \([\mathrm{N}_{1}]\) or \([\mathrm{a}_{1}]\) or \([\mathrm{g}_{1}]\) means a conic section that passes through the three principal points \(\mathfrak{z}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{x}_{1}\) and corresponds to a particular straight line \(\mathrm{N}\) or \(\mathrm{a}\) or \(\mathrm{g}\) in \(\varepsilon\); etc. Something similar holds for \(\varepsilon_{1}\).}. Moreover, the course of the consideration of projective planes and pencils of rays leads \Sp{necessarily} back to these propositions from another direction as well, and they will then be presented partly more broadly and partly with more attention to details and special cases.

III. The preceding consideration (II) has its counterpart in the one that follows, as the contrast observed throughout this work requires; but I will sketch only a few of its essential points, and very briefly.

1) If we bring any two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) into connection with the double forms \(\mathrm{A}\), \(\mathrm{A}_{1}\) (I), then by means of the system of rays belonging to the latter we can relate the two pencils to each other in the same way as we just did the planes \(\varepsilon\), \(\varepsilon_{1}\). For in general a plane of each of the two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) passes through every ray of the system of rays \([\mathrm{AA}_{1}]\). For example, a particular plane \(\alpha\) in \(\mathfrak{D}\) and a particular plane \(\alpha_{1}\) in \(\mathfrak{D}_{1}\) will pass through a particular ray \(\mathrm{a}\); any two such planes are to be called ``\Sp{corresponding planes}'' (or each is to be called the ``\Sp{skew projection}'' of the other). Thus to each plane in either of the two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) there corresponds a particular plane in the other pencil of rays, and, as we will see in a moment, there are only a few exceptions to this general law.

First let us fix special notation and names for certain elements. Let \(\rho\), \(\sigma\) denote the two planes in \(\mathfrak{D}\) that pass through the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\), and \(\mathrm{x}\) their line of intersection; on the other hand, let \(\zeta_{1}\), \(\eta_{1}\) denote the two planes in \(\mathfrak{D}_{1}\) that pass through \(\mathrm{A}\), \(\mathrm{A}_{1}\), and \(\mathrm{t}_{1}\) their line of intersection. Thus \(\mathrm{x}\) and \(\mathrm{t}_{1}\) are the rays of the pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) that meet both axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) and so also belong to the system of rays \([\mathrm{AA}_{1}]\). Further, let \(\tau\) denote the plane in \(\mathfrak{D}\) that passes through the ray \(\mathrm{t}_{1}\) in \(\mathfrak{D}_{1}\), and \(\mathrm{y}\), \(\mathrm{z}\) the lines in which it intersects the planes \(\rho\), \(\sigma\); on the other hand, let \(\xi_{1}\) denote the plane in \(\mathfrak{D}_{1}\) that passes through the ray \(\mathrm{x}\) in \(\mathfrak{D}\), and let its lines of intersection \NFolio{S1}{422}with the planes \(\zeta_{1}\), \(\eta_{1}\) be denoted by \(\mathrm{s}_{1}\), \(\mathrm{r}_{1}\). From now on the planes \(\rho\), \(\sigma\), \(\tau\) and \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) are to be called the ``\Sp{principal planes},'' the rays \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) and \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) the ``\Sp{principal rays},'' or the three-faces \(\rho\sigma\tau\) and \(\zeta_{1}\eta_{1}\xi_{1}\) the ``\Sp{principal three-faces}'' of the pencils of rays \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\). We may also call the pairs of planes \(\rho\) and \(\zeta_{1}\), \(\sigma\) and \(\eta_{1}\), \(\tau\) and \(\xi_{1}\) \Sp{corresponding} principal planes, and the pairs of rays \(\mathrm{z}\) and \(\mathrm{r}_{1}\), \(\mathrm{y}\) and \(\mathrm{s}_{1}\), \(\mathrm{x}\) and \(\mathrm{t}_{1}\) \Sp{corresponding} principal rays. Finally, let \(\mathrm{ee}_{1}\) denote the ray that the two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) have in common (the straight line through their centers \(\mathfrak{D}\), \(\mathfrak{D}_{1}\)). The exceptions just mentioned can then be stated as follows (cf. II, 1):

``\Sp{All the planes of the pencils of planes \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) and \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) have as their corresponding planes, respectively, the individual principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) and \(\rho\), \(\sigma\), \(\tau\); and further, each plane of the pencil of planes \(\mathrm{ee}_{1}\) corresponds to itself, or two corresponding planes coincide in it.}''

By means of the principal planes \(\rho\), \(\sigma\), \(\tau\) and \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) we can find the plane corresponding to any given plane of either pencil of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) (much as we found corresponding points above (II, 1)).

2) The next question is this: if any particular system of planes is given in one of the two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), what law then governs the corresponding planes in the other pencil of rays? The answer is very easy to see:

a) First imagine any pencil of planes \(\mathrm{l}\) in the pencil of rays \(\mathfrak{D}\). Its planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) pass through rays \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\ldots\) of the system of rays \([\mathrm{AA}_{1}]\) that lie on a simple hyperboloid ((I) or (\Go{en-I19-s51}{§ 51})), and so their corresponding planes \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) in \(\mathfrak{D}_{1}\) will envelop a particular conical surface of the second degree \([\mathrm{l}_{1}]\) (\Go{en-I19-s51}{§ 51}, IV, 4). This surface is necessarily inscribed in the principal three-face \(\zeta_{1}\eta_{1}\xi_{1}\), because a plane of the pencil of planes \(\mathrm{l}\) passes through each of the three principal rays \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) (in \(\mathfrak{D}\)), and because the planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) correspond to these planes (1); (the conical surface \([\mathrm{l}_{1}]\) also touches the plane \(\mathrm{l}(\mathrm{ee}_{1})\) that passes through the axis \(\mathrm{l}\) and the ray \(\mathrm{ee}_{1}\), because this plane corresponds to itself (1)). Thus:

``\Sp{To all the planes of any pencil of planes in either of the two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), say to the planes of the pencil of planes \(\mathrm{l}\) in \(\mathfrak{D}\), there correspond, in the other pencil of rays \(\mathfrak{D}_{1}\), all the tangent planes of a particular conical surface of the second degree \([\mathrm{l}_{1}]\); and these always include the three principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\).}'' Or: ``\Sp{To each ray in either of the two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), say to} \NFolio{S1}{423}\Sp{the ray \(\mathrm{l}\) in \(\mathfrak{D}\), there corresponds in the other pencil of rays \(\mathfrak{D}_{1}\) a particular conical surface of the second degree \([\mathrm{l}_{1}]\) inscribed in the principal three-face \(\zeta_{1}\eta_{1}\xi_{1}\), and conversely; so that to all the rays of one pencil of rays there correspond all the conical surfaces of the second degree inscribed in the principal three-face in the other pencil of rays.}''

There are the following exceptions to this general law: If the axis of the pencil of planes \(\mathrm{l}\) just mentioned lies in one of the three principal planes \(\rho\), \(\sigma\), \(\tau\), then what corresponds to it in \(\mathfrak{D}_{1}\) is likewise a pencil of planes \(\mathrm{l}_{1}\), whose axis lies in the corresponding one of the three principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\); (the pencils of planes \(\mathrm{l}\), \(\mathrm{l}_{1}\) are projective. If their axes lie in \(\rho\) and \(\zeta_{1}\), or in \(\sigma\) and \(\eta_{1}\), the pencils are in perspective, but if the axes lie in \(\tau\) and \(\xi_{1}\), the pencils generate a simple hyperboloid that always passes through the four straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{x}\), \(\mathrm{t}_{1}\). All possible pairs of corresponding axes \(\mathrm{l}\) and \(\mathrm{l}_{1}\) generate three pairs of projective plane pencils of rays, \(\rho\) and \(\zeta_{1}\), \(\sigma\) and \(\eta_{1}\), \(\tau\) and \(\xi_{1}\) (in \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\)), of which the first two pairs are in perspective: they have \(\mathrm{A}\), \(\mathrm{A}_{1}\) as their respective perspective intersections, and each has the ray \(\mathrm{ee}_{1}\) as its axis of projection, etc.).

b) Now imagine a system of planes in \(\mathfrak{D}\) that envelop any conical surface \(\mathrm{K}\) of degree \(\mathrm{n}\), and ask what sort of conical surface \(\mathrm{K}_{1}\) the corresponding planes in \(\mathfrak{D}_{1}\) touch. The answer is again very easy to see. For any conical surface of the second degree \([\mathrm{T}]\) inscribed in the principal three-face \(\rho\sigma\tau\) has in general, and at most, \(2\mathrm{n}(\mathrm{n}-1)\) tangent planes in common with the given conical surface \(\mathrm{K}\). So a particular ray \(\mathrm{T}_{1}\) (which corresponds to that conical surface \([\mathrm{T}]\) (a)) in \(\mathfrak{D}_{1}\) lies in just as many planes touching the conical surface \(\mathrm{K}_{1}\), and consequently the latter is in general of class \(2\mathrm{n}(\mathrm{n}-1)\) (\Go{en-I19-s41}{§ 41}, III, note). Further, since in general \(\mathrm{n}(\mathrm{n}-1)\) planes that touch the given conical surface \(\mathrm{K}\) pass through each of the three principal rays \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) in \(\mathfrak{D}\), the conical surface \(\mathrm{K}_{1}\) must in general touch each of the three principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) \(\mathrm{n}(\mathrm{n}-1)\) times; etc.\Fn{If, for example, the given conical surface \(\mathrm{K}\) is of the second degree and passes through the three principal rays \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\), the corresponding conical surface \(\mathrm{K}_{1}\) is of the fourth class and has three \Sp{rays of inflection}, along which the three principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) touch it, and which lie in one plane; etc. (cf. II, 2, d, note above).}

If in particular the given conical surface \(\mathrm{K}\) is only of the second degree, the corresponding conical surface \(\mathrm{K}_{1}\) is in general of the fourth class and touches each of the three principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\) doubly; or, in this case, the surface \(\mathrm{K}_{1}\) is of the fourth, third, \NFolio{S1}{424}second, or first class according as the surface \(\mathrm{K}\) touches \Sp{none}, \Sp{one}, \Sp{two}, or all \Sp{three} of the principal planes \(\rho\), \(\sigma\), \(\tau\). Thus:

``\Sp{To every conical surface of the second degree \(\mathrm{K}\) in \(\mathfrak{D}\) that touches any two of the three principal planes \(\rho\), \(\sigma\), \(\tau\), there corresponds in \(\mathfrak{D}_{1}\) a conical surface of the second degree \(\mathrm{K}_{1}\) that touches the corresponding two} (1) \Sp{of the principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\); and conversely.}''

3) By means of the preceding fundamental theorems (1 and 2) on the mutual relation of the two pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), we can now, much as we did above (II, 3) for the planes \(\varepsilon\), \(\varepsilon_{1}\), travesty in a new way the series of properties, propositions, problems, etc., indicated there [once we have first transferred them (by \Go{en-I19-s33}{§ 33} and \Go{en-I19-s48}{§ 48}) to one of the two pencils of rays]. But I am content to have drawn attention to this here; in what follows (IV), a few examples of this kind will be singled out, though in a modified form.

IV. The results developed in the two preceding considerations on the two pairs of forms \(\varepsilon\) and \(\varepsilon_{1}\), \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\) can be transferred directly from either pair to the other (by \Go{en-I19-s33}{§ 33}). That is, the properties found for the planes \(\varepsilon\), \(\varepsilon_{1}\) (II) can be transferred to the pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), and the properties indicated for the latter (III) can be translated directly to the former.

1) For example, if the pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), after being related to each other as above (III) by means of the system of rays \([\mathrm{AA}_{1}]\), are cut by two arbitrary new planes \(\varepsilon\), \(\varepsilon_{1}\), then corresponding principal elements must arise in these planes, like those of the pencils of rays. That is, in the planes \(\varepsilon\) and \(\varepsilon_{1}\) there arise two \Sp{principal trilaterals} \(\mathrm{rst}\) and \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\), whose sides \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) and \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) are \Sp{principal lines}, and whose vertices (in the order in which they lie opposite the sides) \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\) and \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\) are \Sp{principal points}. These principal elements are produced, respectively, by the principal three-faces \(\rho\sigma\tau\) and \(\zeta_{1}\eta_{1}\xi_{1}\), the principal planes \(\rho\), \(\sigma\), \(\tau\) and \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\), and the principal rays \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\) and \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\), \(\mathrm{t}_{1}\) of the pencils of rays \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\) (III, 1). Further, for example, a conical surface of the second degree inscribed in either of the two \Sp{principal three-faces} will generate in the corresponding plane a conic section inscribed in the \Sp{principal trilateral}, etc. Thus the following relation holds between the two cutting planes \(\varepsilon\), \(\varepsilon_{1}\):

\Center{\Sp{To the elements and forms}}
\Center{\Sp{in the plane \(\varepsilon\)} \(\ldots\) correspond \(\ldots\) \Sp{in the plane \(\varepsilon_{1}\):}}
\Head{A.}
\begin{Facing}
1) \Sp{To any ray \(\mathrm{a}\)} (straight line):

\Across
1) \Sp{A particular ray \(\mathrm{a}_{1}\).}

\end{Facing}

\begin{Facing}
\NFolio{S1}{425}2) \Sp{To the infinitely distant ray \(\mathrm{Q}\)} (II, 2, b):

\Across
\NFolioR{S1}{425}2) \Sp{A particular ray \(\mathrm{Q}_{1}\) at a finite distance.}

\end{Facing}

\begin{Facing}
3) \Sp{To a certain special ray \(\mathrm{R}\):}

\Across
3) \Sp{The infinitely distant ray \(\mathrm{R}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{To the individual sides \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\) of the principal trilateral} (viewed as rays):

\Across
4) \Sp{All the rays of the pencils of rays \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\).}

\end{Facing}

\begin{Facing}
5) \Sp{To all the rays of the pencils of rays \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\):}

\Across
5) \Sp{The individual (principal) rays \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\).}

\end{Facing}

\begin{Facing}
6) \Sp{To the three principal lines \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\)} (viewed as forms):

\Across
6) \Sp{The three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\).}

\end{Facing}

\begin{Facing}
7) \Sp{To any pencil of rays \(\mathfrak{B}\), that is, to any point \(\mathfrak{B}\) and all the rays that pass through it:}

\Across
7) \Sp{A particular conic section \([\mathfrak{B}_{1}]\) inscribed in the principal trilateral \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), and all its tangents} (III, 2, a);

\end{Facing}

\pagebreak
\Center{or simply:}
\begin{Facing}
\Sp{To any point \(\mathfrak{B}\) that does not lie on any of the three principal lines \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\):}

\Across
\Sp{A particular conic section \([\mathfrak{B}_{1}]\) inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\);}

\end{Facing}

\Center{and thus:}
\begin{Facing}
\Sp{To all the points that do not lie on any of the three principal lines \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\):}

\Across
\Sp{All the conic sections \([\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}]\) inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{To the points on the three principal lines \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\)}\FnM{en30}:

\Across
\Sp{The points on the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\)}\FnAgain{}.

\end{Facing}\FnT{en30}{In fact, the straight lines \(\mathrm{r}\) and \(\mathrm{z}_{1}\), \(\mathrm{s}\) and \(\mathrm{y}_{1}\), \(\mathrm{t}\) and \(\mathrm{x}_{1}\) are projective with respect to the corresponding pairs of points.}

\begin{Facing}
8) \Sp{To any straight line \(\mathrm{g}\), that is, to the family of points that lie on any straight line \(\mathrm{g}\):}

\Across
8) \Sp{A family of conic sections \([\mathrm{g}_{1}]\), that is, all the conic sections that touch the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) and a particular fourth straight line \(\mathrm{g}_{1}\).}

\end{Facing}

\begin{Facing}
9) \Sp{To that special} (3) \Sp{straight line \(\mathrm{R}\):}

\Across
9) \Sp{The family of parabolas \([\mathrm{R}_{1}]\), that is, all the parabolas that can be inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\).}

\end{Facing}

\begin{Facing}
10) \Sp{Since the straight line \(\mathrm{g}\)} (8) \Sp{meets the special straight line \(\mathrm{R}\) at only} \NFolio{S1}{426}\Sp{a single point:}

\Across
10) \Sp{Among the family of conic sections \([\mathrm{g}_{1}]\)} \NFolioR{S1}{426}\Sp{(which touch the four straight lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), \(\mathrm{g}_{1}\)) there is only a single parabola.}

\end{Facing}

\begin{Facing}
11) \Sp{If the straight line \(\mathrm{g}\) passes through one of the three principal points \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\)} (5):

\Center{U. s. w.}
\Across
11) \Sp{Then the straight line \(\mathrm{g}_{1}\) coincides with one of the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), which the family of conic sections \([\mathrm{g}_{1}]\) then touches at a particular point.} Etc.

\end{Facing}

\Head{B.}
\begin{Facing}
1) \Sp{To any two rays \(\mathrm{a}\), \(\mathrm{b}\);}

\Across
1) \Sp{Two particular rays \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{to the point \(\mathfrak{B}\) they determine, that is, their point of intersection;}

\Across
\Sp{the conic section \([\mathfrak{B}_{1}]\) determined by them and by the principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{and to the conic section \([\mathfrak{T}]\) determined by them and by the principal lines \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\):}

\Across
\Sp{the point they determine, that is, their point of intersection \(\mathfrak{T}_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{To any conic section \([\mathfrak{T}]\) (inscribed in the principal trilateral \(\mathrm{rst}\));}

\Across
2) \Sp{A particular point \(\mathfrak{T}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{to any point \(\mathfrak{P}\) on its perimeter:}

\Across
\Sp{a particular conic section \([\mathfrak{P}_{1}]\) that passes through it (and is inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\));}

\end{Facing}

\begin{Facing}
\Sp{and to the ray \(\mathrm{a}\) that touches the conic section at that point:}

\Across
\Sp{the ray \(\mathrm{a}_{1}\) that this conic section touches at that point.}

\end{Facing}

\begin{Facing}
3) \Sp{To any conic section \([\mathfrak{T}]\);}

\Across
3) \Sp{A particular point \(\mathfrak{T}_{1}\);}

\end{Facing}

\begin{Facing}
\Sp{to the family of points \(\mathfrak{P}\) that lie on its perimeter:}

\Across
\Sp{the family of conic sections \([\mathfrak{P}_{1}]\) that pass through it;}

\end{Facing}

\begin{Facing}
\Sp{and to all the rays that touch it:}

\Across
\Sp{all the rays of the pencil of rays \(\mathfrak{T}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{Since of the family of points \(\mathfrak{P}\) lying on the conic section \([\mathfrak{T}]\)} (3), \Sp{in general, and at most, two lie on the special straight line \(\mathrm{R}\):}

\Across
4) \Sp{There are in general, and at most, two parabolas among the family of conic sections \([\mathfrak{P}_{1}]\) (which touch three straight lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) and pass through a point \(\mathfrak{T}_{1}\)).}

\end{Facing}

\begin{Facing}
\NFolio{S1}{427}5) \Sp{Since any two conic sections \([\mathfrak{M}]\), \([\mathfrak{N}]\) (inscribed in the trilateral \(\mathrm{rst}\)) intersect in general, and at most, in four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\):}

\Center{U. s. w.}
\Across
\NFolioR{S1}{427}5) \Sp{There are in general, and at most, four conic sections \([\mathfrak{a}_{1}]\), \([\mathfrak{b}_{1}]\), \([\mathfrak{c}_{1}]\), \([\mathfrak{d}_{1}]\) that pass through two particular points \(\mathfrak{M}_{1}\), \(\mathfrak{N}_{1}\) (and touch three straight lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\)).}

\Center{U. s. w.}
\end{Facing}

\Head{C.}
\begin{Facing}
1) \Sp{To any conic section that touches any two of the three principal lines \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\), for example, to any conic section \([\mathrm{rs}]\) that touches \(\mathrm{r}\), \(\mathrm{s}\); to the family of points \(\mathfrak{P}\) that lie on its perimeter; (and to the family of rays \(\mathrm{a}\) that touch it):}

\Across
1) \Sp{A particular conic section that touches the corresponding two of the principal lines (\(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\)), thus, for example, a particular conic section \([\mathrm{z}_{1}\mathrm{y}_{1}]\); the family of conic sections \([\mathfrak{P}_{1}]\) that touch it; (and the family of rays \(\mathrm{a}_{1}\) that touch it (and these conic sections)).}

\end{Facing}

\begin{Facing}
2) \Sp{Since of the family of points \(\mathfrak{P}\)} (1) \Sp{of the conic section \([\mathrm{rs}]\), in general, and at most, two lie on the special straight line \(\mathrm{R}\):}

\Across
2) \Sp{There are in general two parabolas among the family of conic sections \([\mathfrak{P}_{1}]\) (which touch a conic section \([\mathrm{z}_{1}\mathrm{y}_{1}]\), two of its tangents \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), and a third straight line \(\mathrm{x}_{1}\)).}

\end{Facing}

\begin{Facing}
3) \Sp{Since any two conic sections \([\mathrm{rs}]\) intersect in general in four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\):}

\Center{U. s. w.}
\Across
3) \Sp{In general any two conic sections \([\mathrm{z}_{1}\mathrm{y}_{1}]\) can be touched by four particular conic sections \([\mathfrak{a}_{1}]\), \([\mathfrak{b}_{1}]\), \([\mathfrak{c}_{1}]\), \([\mathfrak{d}_{1}]\).} Etc.

\end{Facing}

\Head{D.}
\begin{Facing}
1) \Sp{To an arbitrary curve \(\mathrm{C}\) of degree \(\mathrm{n}\):}

\Across
1) \Sp{A particular curve \(\mathrm{C}_{1}\) of class \(2\mathrm{n}(\mathrm{n}-1)\)} (III, 2, b).

\end{Facing}

\begin{Facing}
\Sp{Since in general \(\mathrm{n}(\mathrm{n}-1)\) rays that touch the given curve \(\mathrm{C}\) pass through each of the three principal points \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\):}

\Across
\Sp{Each of the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) must in general be touched \(\mathrm{n}(\mathrm{n}-1)\) times by the curve \(\mathrm{C}_{1}\) just mentioned.}

\end{Facing}

\Center{U. s. w.}
\begin{Facing}
\NFolio{S1}{428}2) \Sp{To an arbitrary conic section \(\mathrm{C}\) that does not touch any of the three principal lines \(\mathrm{r}\), \(\mathrm{s}\), \(\mathrm{t}\),}

\Across
\NFolioR{S1}{428}2) \Sp{A particular curve \(\mathrm{C}_{1}\) of the fourth class that touches each of the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) doubly;}

\end{Facing}

\begin{Facing}
\Sp{to the family of points \(\mathfrak{P}\) that lie on its perimeter, and to the family of rays \(\mathrm{a}\) that touch it at these points:}

\Across
\Sp{the family of conic sections \([\mathfrak{P}_{1}]\) that touch it, and the family of tangents \(\mathrm{a}_{1}\) it has in common with them (at the points of contact).}

\end{Facing}

\begin{Facing}
3) \Sp{To an arbitrary conic section \(\mathrm{C}\) that passes through each of the three principal points \(\mathfrak{z}\), \(\mathfrak{y}\), \(\mathfrak{x}\):}

\Center{U. s. w.}
\Across
3) \Sp{A curve \(\mathrm{C}_{1}\) of the fourth class with three singular points, at which the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) touch it, and which lie on one straight line.}

\Center{U. s. w.}
\end{Facing}

From this we see how the mutual relation of the planes \(\varepsilon\), \(\varepsilon_{1}\) (or of the pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\)) on the one hand \Sp{agrees} with the mutual relation of the planes \(\varepsilon\), \(\varepsilon_{1}\) (II), and on the other \Sp{differs} from it. In scope it agrees with the latter completely, so that all those properties, propositions, problems, etc., mentioned above (II, 3) can be transformed by it in just as many ways, and indeed all the remarks made there apply to it as well. It differs from the other relation, however, in the kind of elements that correspond: if, for example, any proposition about figures in the planes \(\varepsilon\), \(\varepsilon_{1}\) is given, the corresponding proposition in the new planes \(\varepsilon\), \(\varepsilon_{1}\) (or in the pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\)) can be derived directly from it by putting here, wherever they occur, \Sp{straight line}, \Sp{point}, \Sp{principal trilateral}, \Sp{inscribed conic section}, etc. (or, for \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), \Sp{plane}, \Sp{ray}, \Sp{principal three-face}, \Sp{inscribed conical surface}, etc.), where there stand, respectively, \Sp{point}, \Sp{straight line}, \Sp{principal triangle}, \Sp{circumscribed conic section}, etc.; and conversely. That corresponding properties and propositions hold at the same time in the pairs of forms \(\varepsilon\) and \(\varepsilon_{1}\), \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\), which are of different kinds and are related to each other in different ways, follows necessarily and naturally from the fact that both relations were produced by the system of rays \([\mathrm{AA}_{1}]\). For the same reasons there is, moreover, even a dependence between the properties of any two forms of different kinds, as can be shown in the following way.

2) Indeed, by means of the system of rays \([\mathrm{AA}_{1}]\) we can also relate two forms of different kinds, for example the plane \(\varepsilon\) and the pencil of rays \(\mathfrak{D}_{1}\), to \NFolio{S1}{429}each other. To do this, let the points at which the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) meet \(\varepsilon\) be denoted, as above (II), by \(\mathfrak{r}\), \(\mathfrak{s}\), and the ray that passes through them by \(\mathrm{x}\). On the other hand, let the planes in \(\mathfrak{D}_{1}\) that pass through the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) be denoted, as above (III), by \(\zeta_{1}\), \(\eta_{1}\), and their line of intersection by \(\mathrm{t}_{1}\). Further, let the point at which the ray \(\mathrm{t}_{1}\) meets \(\varepsilon\) be denoted by \(\mathfrak{t}\), and the straight lines in which the planes \(\zeta_{1}\), \(\eta_{1}\) cut it by \(\mathrm{z}\), \(\mathrm{y}\). Finally, let the plane in \(\mathfrak{D}_{1}\) that passes through the ray \(\mathrm{x}\) be denoted by \(\xi_{1}\), and the rays in which it cuts the planes \(\zeta_{1}\), \(\eta_{1}\) (or which pass through the points \(\mathfrak{r}\), \(\mathfrak{s}\)) by \(\mathrm{r}_{1}\), \(\mathrm{s}_{1}\). Then, in much the same sense as above (II and III), we can call the triangle \(\mathfrak{rst}\) the \Sp{principal triangle} of the plane \(\varepsilon\), and the three-face \(\zeta_{1}\eta_{1}\xi_{1}\) the \Sp{principal three-face} of the pencil of rays \(\mathfrak{D}_{1}\). Further, for example, we can call the point \(\mathfrak{a}\) in \(\varepsilon\) and the plane \(\alpha_{1}\) in \(\mathfrak{D}_{1}\) that are both determined by any one and the same ray \(\mathrm{a}\) of the system of rays \([\mathrm{AA}_{1}]\) \Sp{corresponding elements} of the forms \(\varepsilon\), \(\mathfrak{D}_{1}\), etc. We can thus draw up a similar table of relations between these two forms to those above for pairs of forms of the same kind. The following examples may illustrate this:

\Center{\(\alpha\)) \Sp{To the elements and forms}}
\Center{\Sp{in the plane \(\varepsilon\) \(\ldots\) correspond \(\ldots\) in the pencil of rays \(\mathfrak{D}_{1}\):}}
\begin{Facing}
1) \Sp{To any point \(\mathfrak{a}\)} (in general):

\Across
1) \Sp{A particular plane \(\alpha_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{To any straight line \(\mathrm{l}\), that is, to all the points that lie on any straight line \(\mathrm{l}\) that passes through none of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
2) \Sp{A particular conical surface \([\mathrm{l}_{1}]\), that is, all the tangent planes of a conical surface of the second degree inscribed in the principal three-face \(\zeta_{1}\eta_{1}\xi_{1}\).}

\end{Facing}

\begin{Facing}
3) \Sp{To any pencil of rays \(\mathfrak{B}\), that is, to all the straight lines that pass through any point \(\mathfrak{B}\) that lies on none of the three principal lines \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\):}

\Across
3) \Sp{A particular family of conical surfaces \([\mathfrak{B}_{1}]\) of the second degree that touch, besides the three principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\), a particular fourth plane \(\mathfrak{B}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{To any conic section \([\mathrm{l}]\) circumscribed about the principal triangle \(\mathfrak{rst}\):}

\Across
4) \Sp{A particular ray \(\mathrm{l}_{1}\)} (or pencil of planes \(\mathrm{l}_{1}\)), \Sp{which lies in none of the 3 principal planes \(\zeta_{1}\), \(\eta_{1}\), \(\xi_{1}\).}

\end{Facing}

\begin{Facing}
5) \Sp{To any conic section that passes through any} \NFolio{S1}{430}\Sp{two principal points, say to a conic section \([\mathfrak{rs}]\):}

\Across
5) \Sp{A conical surface of the second degree that touches the corresponding \NFolioR{S1}{430}two principal planes, that is, a conical surface \([\zeta_{1}\eta_{1}]\).}

\end{Facing}

Or if we now imagine a new plane \(\mathrm{E}_{1}\) cutting the pencil of rays \(\mathfrak{D}_{1}\), and keep the notation and names fixed above (1) for its principal elements, the following mutual relation holds between the planes \(\varepsilon\), \(\mathrm{E}_{1}\):

\Center{\(\beta\)) \Sp{To the elements and forms}}
\Center{\Sp{in the plane \(\varepsilon\) \(\ldots\) correspond \(\ldots\) in the plane \(\mathrm{E}_{1}\):}}
\begin{Facing}
1) \Sp{To any point \(\mathfrak{a}\) in general:}

\Across
1) \Sp{A particular straight line \(\mathrm{a}_{1}\).}

\end{Facing}

\begin{Facing}
2) \Sp{To all the points that lie on one of the three principal lines \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\):}

\Across
2) \Sp{One and the same straight line, namely one of the three principal lines \(\mathrm{x}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{z}_{1}\).}

\end{Facing}

\begin{Facing}
3) \Sp{To the individual principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
3) \Sp{All the rays of the principal pencils of rays \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\).}

\end{Facing}

\begin{Facing}
4) \Sp{To a certain special point \(\mathfrak{R}\):}

\Across
4) \Sp{The infinitely distant straight line \(\mathrm{R}_{1}\).}

\end{Facing}

\begin{Facing}
5) \Sp{To any straight line \(\mathrm{g}\) that passes through none of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\); to the family of points that lie on it:}

\Across
5) \Sp{A particular conic section \([\mathrm{g}_{1}]\) inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\); the family of straight lines that touch it.}

\end{Facing}

\Center{Hence:}
\begin{Facing}
\Sp{To all the straight lines (in the plane):}

\Across
\Sp{All the conic sections \([\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}]\).}

\end{Facing}

\begin{Facing}
6) To the infinitely distant straight line \(\mathrm{Q}\):

\Across
6) A particular special conic section \([\mathrm{Q}_{1}]\).

\end{Facing}

\begin{Facing}
7) \Sp{To any straight line that passes through one of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\); to the family of points that lie on it:}

\Across
7) \Sp{A particular point that lies on one of the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\); the family of straight lines that pass through it.}

\end{Facing}

\Center{Or:}
\begin{Facing}
\Sp{To any straight line that passes through one of the three principal points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
\Sp{A particular pencil of rays whose center lies on one of the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\).}

\end{Facing}

\NFolio{S1}{431}\Center{And thus:}
\begin{Facing}
\Sp{To all the rays of one of the three pencils of rays \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\):}

\Across
\Sp{All the points on the corresponding one of the principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\).}

\end{Facing}

\begin{Facing}
8) \Sp{To any pencil of rays \(\mathfrak{B}\), that is, to all the straight lines that pass through any point \(\mathfrak{B}\) (which lies on none of the three principal lines \(\mathrm{z}\), \(\mathrm{y}\), \(\mathrm{x}\)):}

\Across
8) \Sp{A family of conic sections \([\mathrm{B}_{1}]\), that is, all the conic sections that, besides the three principal lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), also touch a particular fourth straight line \(\mathrm{B}_{1}\).}

\end{Facing}

\begin{Facing}
9) \Sp{To the special pencil of rays \(\mathfrak{R}\)} (4):

\Across
9) \Sp{The family of parabolas \([\mathrm{R}_{1}]\) (which can be inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\)).}

\end{Facing}

\begin{Facing}
10) \Sp{Since only a single ray of the pencil of rays \(\mathfrak{B}\)} (8) \Sp{passes through the special point \(\mathfrak{R}\):}

\Across
10) \Sp{There is only a single parabola among the family of conic sections \([\mathrm{B}_{1}]\) that touch any four straight lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\), \(\mathrm{B}_{1}\)} (9).

\end{Facing}

\begin{Facing}
11) \Sp{To any conic section \([\mathrm{T}]\) circumscribed about the principal triangle \(\mathfrak{rst}\); to the family of points that lie on it; and to the family of straight lines that touch it:}

\Across
11) \Sp{A particular point \(\mathfrak{T}_{1}\); the family of straight lines that pass through it} (that is, the pencil of rays \(\mathfrak{T}_{1}\)); \Sp{and the family of conic sections \([\mathfrak{T}_{1}]\) that pass through it (and are inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\)).}

\end{Facing}

\Center{Hence:}
\begin{Facing}
\Sp{To all the conic sections \([\mathfrak{rst}]\):}

\Across
\Sp{All the points.}

\end{Facing}

\begin{Facing}
12) \Sp{Since the conic section \([\mathrm{T}]\)} (11) \Sp{is touched in general, and at most, by two rays of the pencil of rays \(\mathfrak{R}\)} (9)\Sp{:}

\Across
12) \Sp{Among the family of conic sections \([\mathfrak{T}_{1}]\) that pass through a point \(\mathfrak{T}_{1}\) and touch three straight lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) there are in general two parabolas \([\mathrm{R}_{1}]\).}

\end{Facing}

\begin{Facing}
13) \Sp{To the family of conic sections \([\mathrm{P}]\) that pass through any point \(\mathfrak{P}\) (and are circumscribed about the principal triangle \(\mathfrak{rst}\)):}

\Across
13) \Sp{The family of points \(\mathfrak{P}_{1}\) that lie on a certain straight line \(\mathrm{P}_{1}\) (which passes through none of the three principal points \(\mathfrak{r}_{1}\), \(\mathfrak{s}_{1}\), \(\mathfrak{t}_{1}\)).}

\end{Facing}

\begin{Facing}
\NFolio{S1}{432}14) \Sp{To the family of conic sections \([\mathrm{G}]\) that touch any straight line \(\mathrm{G}\) (and are circumscribed about the principal triangle \(\mathfrak{rst}\)):}

\Across
\NFolioR{S1}{432}14) \Sp{The family of points \(\mathfrak{G}_{1}\) that lie on a particular conic section \([\mathfrak{G}_{1}]\) (which is inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\)).}

\end{Facing}

\begin{Facing}
15) \Sp{To the family of parabolas \([\mathrm{Q}]\) that can be circumscribed about the principal triangle \(\mathfrak{rst}\):}

\Across
15) \Sp{The family of points \(\mathfrak{Q}_{1}\) on the special conic section \([\mathfrak{Q}_{1}]\) (inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\)).}

\end{Facing}

\begin{Facing}
16) \Sp{Among the family of conic sections \([\mathrm{P}]\) that pass through four given points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), \(\mathfrak{P}\)} (13), \Sp{there are in general two parabolas;}

\Across
16) \Sp{Because the straight line \(\mathrm{P}_{1}\) has in general, and at most, two points in common with the conic section \([\mathfrak{Q}_{1}]\).}

\end{Facing}

\begin{Facing}
17) \Sp{Since any two conic sections \([\mathrm{M}]\), \([\mathrm{N}]\) (circumscribed about the principal triangle \(\mathfrak{rst}\)) are touched in general, and at most, by four straight lines \(\mathrm{a}\), \(\mathrm{b}\), \(\mathrm{c}\), \(\mathrm{d}\):}

\Across
17) \Sp{There are in general, and at most, four conic sections \([\mathfrak{a}_{1}]\), \([\mathfrak{b}_{1}]\), \([\mathfrak{c}_{1}]\), \([\mathfrak{d}_{1}]\) that touch three given straight lines \(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\) and pass through two given points \(\mathfrak{M}_{1}\), \(\mathfrak{N}_{1}\).}

\end{Facing}

\begin{Facing}
18) \Sp{Through three given points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) there pass in general, and at most, four conic sections \([\mathrm{a}]\), \([\mathrm{b}]\), \([\mathrm{c}]\), \([\mathrm{d}]\), each of which touches any two given straight lines \(\mathrm{M}\), \(\mathrm{N}\):}

\Center{U. s. w.}
\Across
18) \Sp{Because any two conic sections \([\mathfrak{M}_{1}]\), \([\mathfrak{N}_{1}]\) inscribed in the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) intersect in general, and at most, in four points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), \(\mathfrak{d}_{1}\).} Etc.

\end{Facing}

If in particular the plane \(\mathrm{E}_{1}\) coincides with the plane \(\varepsilon\), the principal trilateral \(\mathrm{z}_{1}\mathrm{y}_{1}\mathrm{x}_{1}\) and the principal triangle \(\mathfrak{rst}\) coincide, and then some remarkable circumstances arise that may be considered later. Likewise there is a special relative position for the plane \(\varepsilon\) and the pencil of rays \(\mathfrak{D}_{1}\) that gives rise to distinctive and interesting circumstances, which are to be developed in detail in their proper place (in the second section).

3) We may recall further that, since everything just noted about the two planes \(\varepsilon\), \(\mathrm{E}_{1}\) holds in like manner for two pencils of rays \(\mathfrak{D}\), \(\mathrm{D}_{1}\), or since, more generally, everything said and indicated in the preceding considerations about the pairs of planes \(\varepsilon\) and \(\varepsilon_{1}\) (II), \(\mathrm{E}\) and \(\mathrm{E}_{1}\) (1), \(\varepsilon\) and \(\mathrm{E}_{1}\) (2) holds in like manner for the pairs of pencils of rays \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\) (III), \(\mathrm{D}\) and \(\mathrm{D}_{1}\), \(\mathfrak{D}\) and \(\mathrm{D}_{1}\), it follows, I say, that \NFolio{S1}{433}\Sp{all the results of the preceding considerations} (from II to this point), \Sp{some developed and others merely indicated, can be transferred to the surface of the sphere by means of the pairs of pencils of rays \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\), \(\mathrm{D}\) and \(\mathrm{D}_{1}\), \(\mathfrak{D}\) and \(\mathrm{D}_{1}\)} (see the note to \Go{en-I19-s34}{§ 34} and see \Go{en-I19-s48}{§ 48}).

V. In the preceding considerations, as in many earlier ones, various special cases are possible. They arise when we give the axes \(\mathrm{A}\), \(\mathrm{A}_{1}\) and the forms \(\varepsilon\) and \(\varepsilon_{1}\), \(\mathfrak{D}\) and \(\mathfrak{D}_{1}\), etc., particular positions, by placing one or the other axis, or one or the other form, at an infinite distance, for example, etc. The results then take on distinctive forms of statement that often make them more interesting than the general results. Later there will be an opportunity to discuss all these cases, by which time the properties of projective planes and pencils of rays will have been developed and the body of results will be somewhat larger and more comprehensive. To close, we may perform the following maneuver with the figures we have considered. This will bring out more clearly and precisely some properties that were passed over in silence before, and, for one thing, give us a freer view of the preceding considerations, of how they fit together, and of the results that have come from them.

The system of rays \([\mathrm{AA}_{1}]\) on which the preceding considerations rest is generated on the one hand by two straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), and on the other by two pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), since each of its rays is determined both by a pair of points, one on each of these straight lines, and by a pair of planes, one from each of these pencils of planes. By changing the position of these forms we can make the system pass into the following special cases. On the one hand, taking the straight lines on their own, we can place them so that they intersect and hence lie in a plane, which we may denote by \(\varepsilon_{2}\). This obviously draws all the rays into that plane, so that they are exactly all the rays (straight lines) of the plane. On the other hand, taking the pencils of planes on their own, we can place them so that their axes intersect and hence the pencils lie in a pencil of rays, which we may denote by \(\mathfrak{D}_{2}\). This obviously crowds all those rays into this pencil of rays, so that they are exactly, or simply, all the rays of that pencil. Now imagine alongside these two special systems of rays \(\varepsilon_{2}\) and \(\mathfrak{D}_{2}\) the original system of rays \([\mathrm{AA}_{1}]\) as well, and denote the latter by \(\mathrm{R}\) to show that its position in space is arbitrary. Then between the three systems of rays \(\mathrm{R}\), \(\varepsilon_{2}\), \(\mathfrak{D}_{2}\), \NFolio{S1}{434}the following relation holds: to any ray in one of them there corresponds a particular ray in each of the other two (systems of rays). For example, to any ray \(\mathrm{a}\) in \(\mathrm{R}\) that meets the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) at the points \(\mathfrak{a}\), \(\mathfrak{a}_{1}\) and is the intersection of the two planes \(\alpha\), \(\alpha_{1}\) of the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), there corresponds a particular ray \(\mathfrak{aa}_{1}\) in \(\varepsilon_{2}\) and a particular ray \(\alpha\alpha_{1}\) in \(\mathfrak{D}_{2}\) (that is, the line of intersection of the planes \(\alpha\), \(\alpha_{1}\)). Thus it is easy to see that certain properties of one of the three systems of rays must carry over in a corresponding form to the other two systems in each case. This dependence rests chiefly on the projective properties of the fundamental forms, that is, on the many projective relations of the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and of the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\). Imagine, for example, any family of rays in the first system of rays \(\mathrm{R}\) that lie on a simple hyperboloid. They relate the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) projectively to each other on the one hand, and the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) on the other. Thus, in general, the rays corresponding to them in \(\varepsilon_{2}\) will envelop a conic section that touches the principal lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-I19-s38}{§ 38}, IV), and the rays corresponding to them in \(\mathfrak{D}_{2}\) will lie on a conical surface of the second degree that passes through the axes (of the principal pencils of planes) \(\mathrm{A}\), \(\mathrm{A}_{1}\) (\Go{en-I19-s38}{§ 38}, II). Denote the two points of the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\varepsilon_{2}\) that coincide at their intersection by \(\mathfrak{e}\), \(\mathfrak{e}_{1}\), and the two planes of the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\) that coincide by \(\eta\), \(\eta_{1}\). Suppose further that \(\mathrm{e}\) is the ray in \(\mathrm{R}\) that both joins the points \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) of the straight lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and is the line of intersection of the planes \(\eta\), \(\eta_{1}\) of the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\). Then, whenever this ray \(\mathrm{e}\) belongs to the family of rays of the hyperboloid just mentioned, the principal lines in \(\varepsilon_{2}\) on the one hand and the principal pencils of planes in \(\mathfrak{D}_{2}\) on the other will always be in perspective, so that in every such case there corresponds to the hyperboloid in \(\mathrm{R}\) a point \(\mathfrak{B}\) (the point of projection of the principal lines \(\mathrm{A}\), \(\mathrm{A}_{1}\)) in \(\varepsilon_{2}\), and a plane \(\beta\) (the perspective intersection of the principal pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\)) in \(\mathfrak{D}_{2}\). But to a hyperboloid that does not pass through the ray \(\mathrm{e}\) there will correspond in \(\varepsilon_{2}\) a conic section inscribed in the angle \(\mathrm{AA}_{1}\), and in \(\mathfrak{D}_{2}\) a conical surface of the second degree circumscribed about the angle \(\mathrm{AA}_{1}\). Conversely, it is clear that if we relate the principal lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\varepsilon_{2}\) to each other, either in perspective from any point \(\mathfrak{B}\) or projectively by means of a conic section \([\mathrm{AA}_{1}]\) that touches them, then to this point or to this conic section there corresponds a simple hyperboloid in \(\mathrm{R}\) that in the first case passes through the ray \(\mathrm{e}\); and a corresponding result holds \NFolio{S1}{435}for the principal pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\). Thus to all the simple hyperboloids in \(\mathrm{R}\) that have the ray \(\mathrm{e}\) in common correspond, on the one hand, all the points of the plane \(\varepsilon_{2}\) and, on the other, all the planes of the pencil of rays \(\mathfrak{D}_{2}\). But to all the hyperboloids in \(\mathrm{R}\) that do not pass through the ray \(\mathrm{e}\) there correspond in \(\varepsilon_{2}\) all the conic sections inscribed in the angle \(\mathrm{AA}_{1}\), and in \(\mathfrak{D}_{2}\) all the conical surfaces of the second degree circumscribed about the angle \(\mathrm{AA}_{1}\). Etc.

This consideration thus lets us draw up tables of relations among the three systems of rays \(\mathrm{R}\), \(\varepsilon_{2}\), \(\mathfrak{D}_{2}\) like those above (II, III, and IV). But the format of these pages does not let us set the corresponding properties of \Sp{all three} systems side by side, as their connection really calls for. They will therefore be set side by side \Sp{only in pairs}, and only for the two pairs \(\mathrm{R}\) and \(\varepsilon_{2}\), \(\varepsilon_{2}\) and \(\mathfrak{D}_{2}\). The fundamental properties on which the relation of these two pairs rests are the following:

\Center{\(\alpha\)) \Sp{To the elements and figures}}
\Center{in \(\varepsilon_{2}\) \(\ldots\) correspond \(\ldots\) in \(\mathrm{R}\):}
\begin{Facing}
1) \Sp{To any ray \(\mathrm{a}\):}

\Sp{(To the infinitely distant ray \(\mathrm{Q}\):)}

\Across
1) \Sp{A ray \(\mathrm{a}\).}

\Sp{(The infinitely distant ray \(\mathrm{Q}\).)}

\end{Facing}

\begin{Facing}
2) \Sp{To any point \(\mathfrak{B}\) viewed as the center of a pencil of rays:}

\Across
2) \Sp{A simple hyperboloid \([\mathfrak{B}]\) that passes through \(\mathrm{A}\), \(\mathrm{A}_{1}\) and the ray \(\mathrm{e}\).}

\end{Facing}

\begin{Facing}
3) \Sp{Thus to all the points:}

\Across
3) \Sp{All the simple hyperboloids that have the three rays \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{e}\) in common.}

\end{Facing}

\begin{Facing}
4) \Sp{To any straight line \(\mathrm{g}\), that is, to the family of points that lie on it:}

\Across
4) \Sp{A family of simple hyperboloids \([\mathrm{G}]\) that have in common, besides \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{e}\), a fourth ray \(\mathrm{g}\).}

\end{Facing}

\begin{Facing}
\Sp{(To the infinitely distant straight line \(\mathrm{Q}\):)}

\Across
\Sp{(All the hyperbolic paraboloids that pass through the three rays \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{e}\).)}

\end{Facing}

\begin{Facing}
5) \Sp{To any conic section \([\mathrm{AA}_{1}]\) that touches the principal lines \(\mathrm{A}\), \(\mathrm{A}_{1}\):}

\Across
5) \Sp{A simple hyperboloid \([\mathrm{AA}_{1}]\).}

\end{Facing}

\begin{Facing}
6) \Sp{To any curve \(\mathrm{C}\); to any point \(\mathrm{P}\) on it; and to the tangent \(\mathrm{T}\) that \NFolio{S1}{436}touches it at that point:}

\Center{U. s. w.}
\Across
6) \Sp{A surface \(\mathrm{C}\) made of straight lines; a simple hyperboloid \NFolioR{S1}{436}\(\mathrm{P}\) that touches it; and the ray along which it touches the surface.}

\Center{U. s. w.}
\end{Facing}

\Center{\(\beta\)) \Sp{To the elements and figures}}
\Center{in \(\varepsilon_{2}\) \(\ldots\) correspond \(\ldots\) in \(\mathfrak{D}_{2}\):}
\begin{Facing}
1) \Sp{To each ray (straight line) \(\mathrm{a}\):}

\Across
1) \Sp{A ray \(\mathrm{a}\).}

\end{Facing}

\begin{Facing}
2) \Sp{To each point or pencil of rays \(\mathfrak{B}\):}

\Across
2) \Sp{A plane or a plane pencil of rays \(\beta\).}

\end{Facing}

\begin{Facing}
3) \Sp{To each straight line \(\mathrm{g}\), viewed as a form containing a family of points:}

\Across
3) \Sp{A pencil of planes \(\gamma\).}

\end{Facing}

\begin{Facing}
\Sp{(To the infinitely distant line \(\mathrm{Q}\):)}

\Across
\Sp{(A particular pencil of planes.)}

\end{Facing}

\begin{Facing}
4) \Sp{To a conic section \([\mathrm{AA}_{1}]\) that touches the principal lines \(\mathrm{A}\), \(\mathrm{A}_{1}\):}

\Across
4) \Sp{A conical surface \([\mathrm{AA}_{1}]\) of the second degree that passes through the principal rays \(\mathrm{A}\), \(\mathrm{A}_{1}\).}

\end{Facing}

\begin{Facing}
5) \Sp{To any conic section \(\mathrm{C}\) whatsoever:}

\Across
5) \Sp{Any conical surface \(\gamma\) of the second degree.}

\end{Facing}

\begin{Facing}
6) \Sp{To any curve \(\mathrm{C}\) whatsoever; to any point \(\mathfrak{B}\) on it; and to the tangent \(\mathrm{T}\) at that point;}

\Center{U. s. w.}
\Across
6) \Sp{Any particular conical surface \(\gamma\); any plane \(\beta\) touching it; and its ray of contact \(\mathrm{t}\).}

\Center{U. s. w.}
\end{Facing}

If the pencil of rays \(\mathfrak{D}_{2}\) is cut by any plane \(\mathrm{E}_{2}\), the relation between the planes \(\varepsilon_{2}\) and \(\mathrm{E}_{2}\) rests on the following fundamental properties:

\Center{\(\gamma\)) \Sp{To the elements and figures}}
\Center{\Sp{in \(\varepsilon_{2}\) \(\ldots\) there correspond \(\ldots\) in \(\mathrm{E}_{2}\):}}
\begin{Facing}
1) \Sp{To each point or pencil of rays \(\mathfrak{B}\):}

\Across
1) \Sp{A ray or a straight line \(\mathrm{b}\).}

\end{Facing}

\begin{Facing}
2) \Sp{To each ray or straight line \(\mathrm{g}\):}

\Across
2) \Sp{A point or a pencil of rays \(\mathfrak{G}\).}

\end{Facing}

\begin{Facing}
\Sp{(To the infinitely distant line \(\mathrm{Q}\):)}

\Across
\Sp{(A particular point \(\mathfrak{Q}\).)}

\end{Facing}

\begin{Facing}
3) \Sp{To each point \(\mathfrak{B}\) and any ray \(\mathrm{a}\) passing through it:}

\Across
3) \Sp{A straight line \(\mathrm{b}\) and any point \(\mathfrak{A}\) lying on it.}

\end{Facing}

\begin{Facing}
4) \Sp{To any curve \(\mathrm{C}\); to any point \(\mathfrak{P}\) on it; and to the tangent \(\mathrm{T}\) at that point:}

\Across
4) \Sp{Any curve \(\mathfrak{C}\); any tangent \(\mathrm{p}\) to it; and its point of contact \(\mathfrak{T}\).}

\end{Facing}

\NFolio{S1}{437}\Center{Hence:}
\begin{Facing}
5) \Sp{To any curve \(\mathrm{C}\) of degree \(\mathrm{n}\):}

\Center{U. s. w.}
\Across
5) \Sp{A curve \(\mathfrak{C}\) of degree \(\mathrm{n}(\mathrm{n}-1)\), or of class \(\mathrm{n}\).}

\Center{U. s. w.}
\end{Facing}

If, as we assumed earlier, the planes \(\eta\), \(\eta_{1}\) of the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\) coincide, while the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\varepsilon_{2}\) are placed so that, instead of the points \(\mathfrak{e}\), \(\mathfrak{e}_{1}\), any two other points, say \(\mathfrak{d}\), \(\mathfrak{d}_{1}\), coincide at their intersection, and if we then consider the relation between the systems of rays \(\mathfrak{D}_{2}\), \(\varepsilon_{2}\) in terms of their corresponding elements, as determined by their original connection in \(\mathrm{R}\), then this relation is the same as the one that held between the forms \(\varepsilon\), \(\mathfrak{D}_{1}\) above (IV, 2, \(\alpha\)). The system of relation just set out (\(\gamma\)) is therefore only a special case of the one above (IV, 2, \(\beta\)). (Likewise, if we cut the system of rays \(\mathrm{R}\) by any plane \(\varepsilon_{1}\), we get a system of relation between the planes \(\varepsilon_{2}\) and \(\varepsilon_{1}\) that is a special case of the one above (IV, 2, \(\beta\)).)

The system of relation just set out (\(\gamma\)) also contains the fundamental theorems on which the so-called ``\emph{Théorie des polaires réciproques}''\Qm{36}\Qt{36}{``Theory of Reciprocal Polars''} rests. This theory is usually presented by means of an auxiliary conic section (\Go{en-I19-s44}{§ 44}), in which case both systems of figures necessarily lie in one and the same plane (that is, the planes \(\varepsilon_{2}\), \(\mathrm{E}_{2}\) coincide). Here these properties appear in a more general way, independently of the conic section, and, as already noted, only as a special case of the system of relation above (IV, 2, \(\beta\)). But the credit for first taking a freer view of this theory, independently of the conic section, belongs to that thorough investigator \Name{Möbius} (\Sp{Barycentr. Calcül}).

The preceding consideration shows that the system of rays \(\mathrm{R}\), which served only as a means in the considerations above (II, III and IV), itself has, in a definite corresponding way, all the properties that were developed and indicated there for other forms. In fact, the figures in the planes \(\varepsilon\), \(\varepsilon_{1}\) above (II) can be viewed as arbitrary intersections (of these planes) with the system of rays \(\mathrm{R}\), so that their properties appear only as consequences of the properties of that system. Likewise, the pencils of rays \(\mathfrak{D}\), \(\mathfrak{D}_{1}\) (III) were related to each other only by means of the properties of the system of rays \(\mathrm{R}\), etc. Since, then, certain weblike properties (almost all the results of the first and third chapters) hold in a definite corresponding way in each of the 9 forms \(\varepsilon\), \(\varepsilon_{1}\), \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), \(\mathrm{E}\), \(\mathrm{E}_{1}\), \(\mathrm{D}\), \(\mathrm{D}_{1}\) and \(\mathrm{R}\), the properties of the system of rays \(\mathrm{R}\) are not properly \NFolio{S1}{438}spatial, although this system fills the whole of space, but are only such as belong by their very nature to the plane (\(\varepsilon\)) or to the pencil of rays (\(\mathfrak{D}\)). (Properties of this kind that are properly spatial will be discussed in the third and fourth parts.) The preceding consideration also shows that the system of rays \(\mathrm{R}\) can in fact be viewed, on the one hand, as a plane \(\varepsilon_{2}\) spread throughout space and, on the other hand, as a pencil of rays \(\mathfrak{D}_{2}\) taken apart and scattered throughout space. In this sense we may also view those earlier forms \(\varepsilon\), \(\varepsilon_{1}\), \(\mathrm{E}\), \(\mathrm{E}_{1}\), \(\mathfrak{D}\), \(\mathfrak{D}_{1}\), \(\mathrm{D}\), \(\mathrm{D}_{1}\) as transformations of the systems of rays \(\varepsilon_{2}\) and \(\mathfrak{D}_{2}\) (or of the system of rays \(\mathrm{R}\)), which reveals a new side of the connection between all these forms, as follows:

Suppose, then, that the two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), which were placed above in a plane \(\varepsilon_{2}\), are placed a second time in the same plane or in any other plane \(\varepsilon_{3}\), but so that it is not the same two points \(\mathfrak{e}\), \(\mathfrak{e}_{1}\) that coincide at their intersection as the first time. Then the relation between the systems of rays \(\varepsilon_{2}\), \(\varepsilon_{3}\) is evidently the same, apart from a few incidental details, as that between the planes \(\varepsilon\), \(\varepsilon_{1}\) above (IV, 1). If we denote by \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) the two plane pencils of rays in which the plane \(\mathrm{E}_{2}\) (\(\gamma\)) mentioned above cuts the principal pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in \(\mathfrak{D}_{2}\), and imagine placing them a second time (in the same plane or) in any other plane \(\mathrm{E}_{3}\) so that it is no longer the same two rays of these pencils that coincide as there in \(\mathrm{E}_{2}\), then the relation between the planes \(\mathrm{E}_{2}\), \(\mathrm{E}_{3}\) in their corresponding elements is like that between the planes \(\varepsilon\), \(\varepsilon_{1}\) above (II). The corresponding result holds if we keep the pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) above fixed in two different positions, in one and the same pencil of rays or in two different pencils of rays \(\mathfrak{D}_{2}\), \(\mathfrak{D}_{3}\), and relate them to each other. In this sense, then, all the preceding systems of relation could have been linked directly to the fundamental theorems above (\Go{en-I19-s38}{§ 38}). In the fifth part this last way of looking at things will be discussed in more detail and applied with success.

In closing I point out once more that all the preceding systems of relation can be generated and considered in various other ways, some simpler and easier to grasp, with projective properties (as above) as their basis in some cases and other specifications in others, as the later developments will show in detail. The systems of relation will then be presented in such generality that they also cover the cases in which some of the principal elements (principal points, principal lines, etc., see II, III and IV above), which were always real in the present consideration, are imaginary. We will \NFolio{S1}{439}then also meet similar systems of relation in space. In certain special cases, in particular, two spaces are so related to each other that to each plane in one space there corresponds a surface of the second degree in the other, so that we can then readily generate all surfaces of the second degree under certain conditions and derive their properties from those of the planes that correspond to them\Fn{In connection with the present consideration, let me mention a few further examples of special systems of relation. Each of the first two propositions (set side by side) in \Go{en-I19-s46}{§ 46}, I gives a system of relation between two planes thought of as coinciding. According to the proposition on the right, for example, the relation is that to any point \(\mathfrak{B}_{2}\) in one plane there corresponds a particular conic section \([\mathfrak{BB}_{1}]\) in the other plane, which passes through three particular fixed points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) (\(\mathrm{AA}_{1}\)); etc. I indicated another way of arriving at such special systems of relation as early as 1828, in several theorems (Journal für Mathematik, vol. III, p. 211, theorems 22--25). (Cf. \Go{en-f-S1-178}{p. 178} of this edition, theorems 12--15.) --- It is easy to see how other, more complex systems of this kind can be set up in this way. Indeed, any porism in which, for example, the dependence of two points on each other is such that, while one moves along any line (or curve), the other traces a particular curve, gives rise to such a system of relation; etc.}.

\ShortRule
\Head{\HeadMark{I19-h2500}{Appendix. Problems and Theorems}Appendix.\NL Problems and Theorems.}
\SecKey{I19-s60}60. The following problems and theorems are placed here to give readers who wish to work on their own with the method set out in this book an opportunity to practice on suitable examples. If there should in fact be any enthusiasts who turn their attention with success to one or another of these propositions, or who find and prove other propositions of this kind themselves, and if they should care to send them to me so that they may become known, I would be glad to take them into account at the next suitable opportunity, or, if they were treated by another method but were of general interest, I would pass them on to Mr. \Name{Crelle} and ask him to include them in his \Sp{Journal für Mathematik}. The submissions would, of course, have to be sent postage paid, and could be addressed, as the sender prefers, to the editor of that journal or to me.

\ShortRule
\NFolio{S1}{440}1) If four harmonic points are given on a line \(\mathrm{A}\) and four harmonic rays in a plane pencil of rays \(\mathfrak{B}\), then the two forms \(\mathrm{A}\), \(\mathfrak{B}\) are projective in 8 different ways for these given elements (\Go{en-I19-s8}{§ 8}, I, \(\beta\)), and for each of these ways they can be brought into perspective position (\Go{en-I19-s6}{§ 6}). Now if, in a plane, the position

\begin{Facing}
\noindent of the line \(\mathrm{A}\) is taken as fixed and the pencil of rays \(\mathfrak{B}\) is placed in perspective with it in all possible ways, how are the 8 (or 16) points on which its center falls related to one another?

\Across
\noindent of the pencil of rays \(\mathfrak{B}\) is taken as fixed and the line \(\mathrm{A}\) is placed in perspective with it in all possible ways, how are the 8 (or 16) lines on which it comes to lie related to one another?

\end{Facing}

2) The problem in the pencil of rays \(\mathfrak{D}\) corresponding to the preceding problem (1), when, namely, four harmonic elements are given in a plane pencil of rays \(\mathfrak{B}\) and in a pencil of planes \(\mathrm{A}\) (\Go{en-I19-s53}{§ 53}, \Go{en-I19-s15}{15}).

\begin{Facing}
3) If two arbitrary lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) are given in a plane, and any four harmonic points on each, then the latter, taken in pairs, determine 16 rays \(\mathrm{s}\), which intersect at 72 points \(\mathfrak{p}\), etc.; what property do the rays \(\mathrm{s}\) have as to their mutual positions, and what property do the points \(\mathfrak{p}\) have? How often do 3 of the latter lie on a line, and how often do 6? etc. (Are there, for example, 8 conic sections each of which touches the given lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and 4 rays \(\mathrm{s}\)? Among the points \(\mathfrak{p}\), are there, for instance, 8 sets of 6 lying on a line, and do these lines meet 4 at a time at a point? etc.)

\Across
3) If two arbitrary pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are given in a plane, and any four harmonic rays in each, then the latter, taken in pairs, intersect at 16 points \(\mathfrak{p}\), which determine 72 rays \(\mathrm{s}\), etc.; what property do the points \(\mathfrak{p}\) have as to their mutual positions, and what property do the rays \(\mathrm{s}\) have? How often do 3 of the latter pass through a point, and how often do 6? etc. (Are there, for example, 8 conic sections each of which passes through the centers \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) and through 4 points \(\mathfrak{p}\)? Among the rays \(\mathrm{s}\), are there, for instance, 8 sets of 6 passing through a point, and do these points lie 4 at a time on a line? etc.)

\end{Facing}

4) Problems in space similar to the preceding ones (3), when four harmonic elements are given in each of two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) or in each of two fixed pencils of planes \(B\), \(B_{1}\).

\NFolio{S1}{441}5) Problems similar to the preceding ones (3), when two sets of four harmonic points, or two sets of four harmonic tangents, are given for a conic section (\Go{en-I19-s43}{§ 43}, II).

6) The problems above (\Go{en-I19-s21}{§ 21}, IV) belong here.

7) The problems in the pencil of rays \(\mathfrak{D}\) corresponding to the preceding ones (6), namely when three projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\) and three projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) are given.

\begin{Facing}
8) If three mutually projective lines \(\mathrm{a}\), \(\mathrm{a}_{1}\), \(\mathrm{a}_{2}\) lie arbitrarily in space, each triple of corresponding points determines a plane; what curved surface do all these planes touch?

\Across
8) If three mutually projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\) lie arbitrarily in space, each triple of corresponding planes intersects at a point; on what curve do all these points lie?

\end{Facing}

\begin{Facing}
9) If four mutually projective lines lie arbitrarily in space, how often do four corresponding points lie in a plane?

\Across
9) If four mutually projective pencils of planes lie arbitrarily in space, how often do four corresponding planes meet at a point?

\end{Facing}

10) To place two arbitrary projective lines \(\mathrm{a}\), \(\mathrm{a}_{1}\) in a plane so that they generate a circle (\Go{en-I19-s40}{§ 40}, I).

11) To place two arbitrary projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), or two arbitrary projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\), in the pencil of rays \(\mathfrak{D}\) so that they generate a right circular cone.

12) To place two arbitrary projective lines \(\mathrm{a}\), \(\mathrm{a}_{1}\) or two arbitrary projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in space so that they generate either a) a simple hyperboloid of revolution (whose rays are parallel to the rays of a right circular cone (\Go{en-I19-s51}{§ 51}, IV)), or b) the particular simple hyperboloid described in (\Go{en-I19-s53}{§ 53}, II, 1).

13) To place two arbitrary projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) in a plane so that they generate either a) the ellipse that comes closest to a circle, or b) the hyperbola that departs most from an equilateral hyperbola (\Go{en-I19-s40}{§ 40}, II).

14) To cut a given cone of the second degree or a given simple hyperboloid (by a plane) in a circle; or: Given two projective pencils of planes \(\mathrm{A}\), \(\mathrm{A}_{1}\) in any fixed position, to cut them by a plane \(\varepsilon\) so that the resulting plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) are equal and in like position, and hence generate a circle (\Go{en-I19-s40}{§ 40}, II); (likewise when any two projective plane pencils of rays \(\beta\), \(\beta_{1}\) are given in a pencil of rays \(\mathfrak{D}\)).

\NFolio{S1}{442}15) If four arbitrary fixed planes are given in space, to what locus do all the lines that they cut in one and the same given double ratio belong?

There is another problem alongside this one; what is it? What happens in particular when the given double ratio is harmonic?

16) If two arbitrary angles (\(\mathrm{ab}\)), (\(\mathrm{a}_{1}\mathrm{b}_{1}\)) (\Go{en-fig-I19.56}{Fig. 56}) of fixed magnitude turn in a plane about their fixed vertices \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), which lie on a given conic section, so that the point of intersection \(\mathfrak{a}\) of two of their sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) runs along this conic section, then each of the three remaining points \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) at which their sides intersect in pairs traces a conic section that passes through the two fixed vertices \(\mathfrak{B}\), \(\mathfrak{B}_{1}\). --- There is a counterpart to this; what is it?

\Figs{\OneFig{I19.56}{56}}
17) If two dihedral angles (\(\alpha\beta\)), (\(\alpha_{1}\beta_{1}\)) of given magnitude turn about their fixed edges \(\mathrm{A}\), \(\mathrm{A}_{1}\) so that the line of intersection (\(\alpha\alpha_{1}\)) of two of their faces \(\alpha\), \(\alpha_{1}\) always meets a given fixed line \(\mathrm{A}_{2}\), then each of the three remaining lines of intersection (\(\beta\beta_{1}\)), (\(\alpha\beta_{1}\)), (\(\beta\alpha_{1}\)) formed by the faces taken in pairs traces a simple hyperboloid that passes through the fixed edges \(\mathrm{A}\), \(\mathrm{A}_{1}\). --- Now for the counterpart; what does it say?

\begin{Facing}
18) If the base of a triangle is given in magnitude and position, and if either a) the sum or b) the difference of the angles at the base is given, then the locus of the apex of the triangle is restricted: a) to two equal circles that have the base as their common chord, or b) to two equal equilateral hyperbolas that likewise have the base as their common chord.

\Across
18) If the angle at the apex of a triangle is given in magnitude and position, and if either a) the sum or b) the difference of the sides enclosing it is given, then the base in all its possible positions always touches one of four parabolas inscribed in the given angle (and its adjacent supplementary and vertical angles), which are equal in pairs (those lying in vertical angles).

\end{Facing}

\begin{Facing}
19) If an edge angle (\(\mathrm{ab}\)) of a three-edged solid angle (\(\mathrm{abc}\)) is given in magnitude and position, and if either a) the sum or b) the difference of the two dihedral angles adjacent to it is given, then \NFolio{S1}{443}the locus of the third edge \(\mathrm{c}\) is restricted to four particular (and special) conical surfaces of the second degree, circumscribed about the given edge angle (\(\mathrm{ab}\)) and equal in pairs.

\Across
19) If a dihedral angle (\(\alpha\beta\)) of a three-faced solid angle (\(\alpha\beta\gamma\)) is given in magnitude and position, and if either a) the sum or b) the difference of the two edge angles adjacent to it is given, then the third \NFolioR{S1}{443}face \(\gamma\), in all its possible positions, always touches one of four particular conical surfaces of the second degree, inscribed in the given dihedral angle and equal in pairs.

\end{Facing}

\Center{Or:}
\begin{Facing}
If the base of a spherical triangle is given in magnitude and position, and if either a) the sum or b) the difference of the two angles at the base is given, then the locus of the apex of the triangle is restricted to four particular spherical conic sections that have that base as their common chord and are equal in pairs.

\Across
If two sides of a spherical triangle are to lie on two given great circles, and if either a) their sum or b) their difference is given, then the third side in all its possible positions always touches one of four particular spherical conic sections that touch those great circles and are equal in pairs.

\end{Facing}

20) If two planes \(\alpha\), \(\alpha_{1}\) turn about two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in such a way that either a) the sum or b) the difference of the angles they make with a fixed third plane \(\varepsilon\), parallel to both those lines, remains constant, then their line of intersection (\(\alpha\alpha_{1}\)) traces a simple hyperboloid that passes through the fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\). --- What is the corresponding proposition?

21) If two planes \(\alpha\), \(\alpha_{1}\) turn about two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) so that they are always parallel to a pair of associated diameters of a given fixed conic section, then their line of intersection (\(\alpha\alpha_{1}\)) traces a simple hyperboloid (cf. \Go{en-I19-s53}{§ 53}, II, 2). If the lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lie in one plane, a conical surface of the second degree takes the place of the hyperboloid.

\begin{Facing}
22) If an edge angle of a three-edged solid angle is given in magnitude and position, and if the opposite dihedral angle is given in magnitude, on what conical surface does the edge of the latter lie in all its various positions?

\Across
22) If a dihedral angle of a three-faced solid angle is given in magnitude and position, and if the opposite edge angle is given in magnitude, what conical surface does the plane of the latter touch in all its various positions?

\end{Facing}

\NFolio{S1}{444}These problems answer a need in solid geometry. Although the conical surfaces in question are of the fourth degree, they may be of so special a kind that they can still be used conveniently in various constructions. What are the spherical problems corresponding to the preceding ones? (\Go{en-I19-s34}{§ 34} and \Go{en-I19-s48}{§ 48})

\begin{Facing}
23) If an angle (\(\mathrm{aa}_{1}\)) of fixed magnitude turns about its fixed vertex so that its sides \(\mathrm{a}\), \(\mathrm{a}_{1}\) always meet two fixed lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) in space, what curved surface does the line through the points of intersection trace?

\Across
23) If a dihedral angle (\(\alpha\alpha_{1}\)) of fixed magnitude moves so that its faces \(\alpha\), \(\alpha_{1}\) always pass through two fixed lines \(\mathrm{a}\), \(\mathrm{a}_{1}\) in space, what curved surface does its edge (\(\alpha\alpha_{1}\)) trace?

\end{Facing}

24) If two projective forms, a line \(\mathrm{A}\) and a plane pencil of rays \(\mathfrak{B}\), lie in any oblique position in a plane, and through each point of the line we draw a ray that is either a) parallel to the ray of the pencil that corresponds (to the point in question), or b) perpendicular to it, then all such rays touch a particular parabola, which is also touched by the given line \(\mathrm{A}\).

25) If the same forms \(\mathrm{A}\), \(\mathfrak{B}\) (24) lie in any oblique position in space, and through the points on \(\mathrm{A}\) we draw rays parallel to the corresponding rays in \(\mathfrak{B}\), then those rays lie on a hyperbolic paraboloid (\Go{en-I19-s52}{§ 52}); and if through the points on \(\mathrm{A}\) we draw planes perpendicular to the corresponding rays in \(\mathfrak{B}\), then all these planes touch a particular parabolic cylinder (\Go{en-I19-s40}{§ 40}, III).

26) If two projective forms, a line \(\mathrm{A}\) and a pencil of planes \(\mathrm{a}\), lie in oblique position, and we drop perpendiculars from the points on \(\mathrm{A}\) to the corresponding planes in \(\mathrm{a}\), then all these perpendiculars lie on a hyperbolic paraboloid. --- What happens if we pass through the points on \(\mathrm{A}\) planes parallel to the corresponding planes in \(\mathrm{a}\)?

27) If two projective plane pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lie arbitrarily in space, and through any given point \(\mathfrak{D}\) we pass planes each parallel to a pair of corresponding rays of the pencils, then these planes envelop a conical surface \(\mathfrak{D}\) of the second degree; or, if we draw through \(\mathfrak{D}\) lines whose directions are perpendicular to those of a pair of corresponding rays of the pencils, then these lines lie on a conical surface of the second degree.

28) If any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and any pencil of planes \(\mathrm{a}\) are given in fixed positions in space, and another line \(\mathrm{g}\) moves \NFolio{S1}{445}along those two lines so that it is always perpendicular to a plane of the pencil, then it traces an equilateral hyperbolic paraboloid (\Go{en-I19-s52}{§ 52}, II).

29) If any cone of the second degree and any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) perpendicular to any two of its tangent planes are given, and a third line \(\mathrm{a}\) moves so that it always meets those two lines and is at all times perpendicular to a tangent plane of the cone, then it traces a simple hyperboloid.

30) All planes that pass through any fixed point \(\mathfrak{D}\) and cut a given simple hyperboloid in equilateral hyperbolas touch a cone \(\mathfrak{D}\) of the second degree\Fn{All planes that pass through any given point \(\mathfrak{D}\) and cut any given surface of the second degree in parabolas envelop a cone of the second degree that is equal and parallel to the asymptotic cone of that surface.}. --- For the hyperbolic paraboloid this proposition can always be realized (\Go{en-I19-s52}{§ 52} and \Go{en-I19-s53}{§ 53}, \Go{en-I19-s4}{4}, left).

31) What kind of conical surface is enveloped by all the planes that pass through any given point and cut any given surface of the second degree in similar curves?

32) ``On a simple hyperboloid, all the normals along any one of its rays lie on an equilateral hyperbolic paraboloid.'' --- This familiar theorem is easily proved by means of projective properties (\Go{en-I19-s52}{§ 52} and \Go{en-I19-s53}{§ 53}).

33) On every surface of the second degree, the normals along any plane section of the surface are always parallel to the rays of a cone of the second degree.

34) In general, how many normals can be drawn from an arbitrary point to any given surface of the second degree, and what relation do they have to one another?

35) In general, for each diameter of a surface of the second degree there is a particular other diameter associated with it and perpendicular to it. All diameters that are associated with and perpendicular to diameters lying in any diametral plane \(\varepsilon\) (that is, a plane through the center of the surface) lie on a conical surface of the second degree that passes through the diameter of the surface associated with that plane \(\varepsilon\) and through the diameter perpendicular to it.

36) All diametral planes of a surface of the second degree associated with diameters lying on any conical surface of the second degree touch another conical surface of the same degree; and the converse also holds.

37) In every diametral plane of a surface of the second degree there are in general two associated diameters perpendicular to each other; \NFolio{S1}{446}what is their locus for a pencil of diametral planes \(\mathrm{A}\) (that is, for a family of planes passing through a diameter \(\mathrm{A}\) of the surface)?

\ShortRule
38) If any two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) and any plane curve \(\mathrm{C}\) of degree \(\mathrm{n}\) are given in space, and a third line \(\mathrm{a}\) moves so that it always meets those three fixed elements \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{C}\), then it traces a surface of degree \(2\mathrm{n}\), which, however, can be cut by infinitely many planes \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) in curves of degree \(\mathrm{n}\), and in fact all such planes form a particular pencil of planes. --- There is another proposition alongside this one; what does it say?

39) If we imagine a family (that is, all possible members) of similar conic sections of any particular kind circumscribed about a given triangle \(\mathfrak{xyz}\), they are always enveloped (touched) by a particular curve \(\mathrm{C}\) of the fourth degree, which has the three vertices \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) of the triangle as singular points. The point at which each conic section is touched by the curve \(\mathrm{C}\) and the point at which it intersects the circle \(\mathrm{K}\) circumscribed about the triangle \(\mathfrak{xyz}\) for the fourth time (besides the points \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\)) are always endpoints of one and the same diameter of the conic section. The circle \(\mathrm{K}\) is intersected at every point by two of these conic sections, and the two points at which these are touched by the curve \(\mathrm{C}\) always lie on an equilateral hyperbola circumscribed about the triangle \(\mathfrak{xyz}\); etc. For the curve \(\mathrm{C}\) there are the following essential limiting cases: a) If the family of conic sections passes into \Sp{circles}, they all merge into a single circle, into which the curve \(\mathrm{C}\) also passes, and which is the \Sp{circumscribed circle \(\mathrm{K}\)} of the triangle; b) if the conic sections become \Sp{parabolas}, the curve \(\mathrm{C}\) passes into an \Sp{infinitely distant line}; and c) if the conic sections are \Sp{equilateral hyperbolas}, the curve \(\mathrm{C}\) reduces to a \Sp{point}, namely the point at which the three altitudes of the triangle meet, that is, ``each of these hyperbolas passes through this point.''

What is the locus of the centers, and what is the locus of the foci, of the family of conic sections just described?

40) If for each pair of the three circles \(\alpha\), \(\beta\), \(\gamma\) (\Go{en-fig-I19.57}{Fig. 57}) inscribed in any trilateral \(\mathrm{xyz}\) we draw a (fourth) common tangent \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), these tangents form a trilateral \(\mathrm{AA}_{1}\mathrm{A}_{2}\) in which infinitely many triangles \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\) can be described so that their sides touch those circles. For if from an arbitrary point \(\mathfrak{a}\) on \(\mathrm{A}\) \NFolio{S1}{447}we draw a tangent \(\mathfrak{aa}_{1}\) to the circle \(\gamma\), and then from the point \(\mathfrak{a}_{1}\) thus determined on \(\mathrm{A}_{1}\) draw a tangent \(\mathfrak{a}_{1}\mathfrak{a}_{2}\) to the circle \(\alpha\), the line \(\mathfrak{aa}_{2}\) always touches the circle \(\beta\). --- We get a similar proposition if we also call on the fourth circle \(\delta\) that can be inscribed in the given trilateral \(\mathrm{xyz}\). Both propositions, however, are only special cases of the following general proposition (on the right).

\Figs{\OneFig{I19.57}{57}}
\begin{Facing}
41) If any \(\mathrm{n}\) conic sections are circumscribed about a given triangle \(\mathfrak{xyz}\), and we consider the \(\mathrm{n}\) points \(\mathfrak{B}\), \(\mathfrak{B}_{1}\), \(\mathfrak{B}_{2}\), \(\ldots\) at which each pair of immediately successive conic sections intersects, then infinitely many \(\mathrm{n}\)-gons can be described so that their sides pass through those points in succession and their vertices lie on those conic sections in order.

\Across
41) If any \(\mathrm{n}\) conic sections are inscribed in a given trilateral \(\mathrm{xyz}\), and we draw a (fourth) common tangent \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\) for each pair of immediately successive conic sections, then infinitely many \(\mathrm{n}\)-gons can be described so that their vertices lie on those tangents in succession and their sides touch those conic sections in order.

\end{Facing}

If \Sp{one} or \Sp{two} lines are taken as a conic section, these propositions also contain, among others, the propositions above (\Go{en-I19-s23}{§ 23}, II and III) and (\Go{en-I19-s42}{§ 42}, I) as special cases. Other noteworthy special cases arise if some of the given elements \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) and \(\mathrm{x}\), \(\mathrm{y}\), \(\mathrm{z}\) are assumed to be \Sp{imaginary} or \Sp{infinitely distant}.

42) If an arbitrary \(\mathrm{n}\)-side and all but two vertices of an \(\mathrm{n}\)-gon are given in a plane, these two are to be found on the condition that infinitely many \(\mathrm{n}\)-gons are then possible that are both inscribed in the \(\mathrm{n}\)-side and circumscribed about the \(\mathrm{n}\)-gon. (The locus of the two required vertices is restricted to two particular lines, which these vertices divide projectively, so that the side joining them, in all its different possible positions, always touches a particular conic section.) --- What is the counterpart to this problem? Both problems also apply when the given \(\mathrm{n}\)-side and \(\mathrm{n}\)-gon lie not in a plane but in space (\Go{en-I19-s55}{§ 55}); the problem mentioned below belongs here in particular.

43) The problem and the proposition in \Go{en-I19-s58}{§ 58}, note, belong here.

44) Given an arbitrary \(\mathrm{n}\)-gon in the plane, to describe another that is both \Sp{circumscribed about} and \Sp{inscribed in} it. --- \Name{Möbius} has shown that this problem is not yet possible for the triangle and the quadrilateral (\Sp{Journ. f. Mathem.}). The solution given in \Go{en-I19-s25}{§ 25} \NFolio{S1}{448}must confirm this if we make the two quadrilaterals equal and let them coincide; we will then find that no corresponding points coincide on the coincident projective lines \(\mathrm{A}\), \(\mathrm{A}_{1}\). We must likewise be able to find out whether the proposed problem is possible for the pentagon, etc.

45) Given any \(\mathrm{n}\)-face (\Go{en-I19-s55}{§ 55}) and any \(\mathrm{n}\)-gon in space:

\begin{Facing}
To describe an \(\mathrm{n}\)-gon (in space) inscribed in the \(\mathrm{n}\)-face and circumscribed about the given \(\mathrm{n}\)-gon.

\Across
To describe an \(\mathrm{n}\)-face (in space) inscribed in the given \(\mathrm{n}\)-face and circumscribed about the \(\mathrm{n}\)-gon.

\end{Facing}

\Center{Or:}
Given \(\mathrm{n}\) arbitrary planes and \(\mathrm{n}\) arbitrary points in space, to describe an \(\mathrm{n}\)-gon in space (\Go{en-I19-s55}{§ 55}) so that its vertices lie in those planes in succession and its sides pass through those points in succession. --- How many solutions does this problem admit in general (cf. \Go{en-I19-s25}{§ 25}, note)? Are there cases in which all these solutions are possible at once, or is it that while some are possible, the others are \Sp{not}? The same question can be asked in \Go{en-I19-s25}{§ 25} and \Go{en-I19-s56}{§ 56}, \Go{en-I19-s4}{4}.

\begin{Facing}
46) Two sets of three associated harmonic poles with respect to a given conic section (\Go{en-I19-s44}{§ 44}) always lie on another conic section.

\Across
46) Two sets of three associated harmonics with respect to a given conic section (\Go{en-I19-s44}{§ 44}) always touch another conic section.

\end{Facing}

\begin{Facing}
47) If any three conic sections \(\mathrm{K}\), \(\mathrm{K}_{1}\), \(\mathrm{K}_{2}\) in a plane have two (real or imaginary) points \(\mathfrak{r}\), \(\mathfrak{s}\) in common, then the locus of the point \(\mathfrak{P}\) whose three harmonics with respect to them (\Go{en-I19-s44}{§ 44}) intersect at a point \(\mathfrak{P}_{1}\), as well as the locus of that latter point, is one and the same particular fourth conic section \(\mathrm{K}_{3}\), which has the same two points in common with the other three; and further: the line \(\mathfrak{PP}_{1}\) always passes through a particular fixed point \(\mathfrak{Q}\), which is the harmonic pole of the line \(\mathfrak{rs}\) with respect to the fourth conic section \NFolio{S1}{449}\(\mathrm{K}_{3}\), and at which the three secants common to the three given conic sections, taken in pairs (apart from the secant \(\mathfrak{rs}\)), intersect; etc.

\Across
47) If any three conic sections \(\mathfrak{K}\), \(\mathfrak{K}_{1}\), \(\mathfrak{K}_{2}\) in a plane have two (real or imaginary) tangents \(\mathrm{r}\), \(\mathrm{s}\) in common, then every line \(\mathrm{g}\) whose three harmonic poles with respect to them (\Go{en-I19-s44}{§ 44}) lie on another line \(\mathrm{g}_{1}\), as well as that latter line, always touches one and the same particular fourth conic section \(\mathfrak{K}_{3}\), which has the same two tangents in common with the other three; and further: the point (\(\mathrm{gg}_{1}\)) always lies on a particular fixed line \(\mathrm{Q}\), which is the harmonic of the point of intersection (\(\mathrm{rs}\)) with respect to the fourth \NFolioR{S1}{449}conic section \(\mathfrak{K}_{3}\), and on which lie the three points of intersection of the three pairs of tangents common to the three given conic sections, taken in pairs; etc.

\end{Facing}

\begin{Facing}
48) If three arbitrary conic sections are given in a plane, what is the locus of the point \(\mathfrak{P}\) whose three harmonics with respect to the conic sections intersect at another point \(\mathfrak{P}_{1}\)? And what curve is touched by the line \(\mathfrak{PP}_{1}\)?

\Across
48) If three arbitrary conic sections are given in a plane, what curve is touched by the line \(\mathrm{g}\) whose three harmonic poles with respect to the conic sections lie on another line \(\mathrm{g}_{1}\)? And what is the locus of the point of intersection (\(\mathrm{gg}_{1}\))?

\end{Facing}

49) What becomes of the preceding propositions (47) and problems (48) in the special cases where two lines (left) or two points (right) are taken in place of each given conic section?

\begin{Facing}
50) If any four given surfaces of the second degree have a (real or imaginary) conic section \(\mathrm{K}\) in common, then the locus of the point \(\mathfrak{P}\) whose four harmonic planes with respect to them intersect at another point \(\mathfrak{P}_{1}\), as well as the locus of that latter point, is one and the same particular fifth surface of the same degree, which has the same conic section \(\mathrm{K}\) in common with the other four; and further: the line \(\mathfrak{PP}_{1}\) always passes through a particular fixed point \(\mathfrak{Q}\), which is the harmonic pole of the plane \(\mathrm{K}\) with respect to the fifth surface, and through which pass the planes of the six conic sections common to the four given surfaces, taken in pairs; etc.

\Across
50) If any four given surfaces of the second degree have a cone of contact \(\mathfrak{K}\) in common, then every plane \(\varepsilon\) whose four harmonic poles with respect to them lie in another plane \(\varepsilon_{1}\), as well as that latter plane, always touches one and the same particular fifth surface of the same degree, which has the same cone of contact \(\mathfrak{K}\) in common with the other four; and further: the line (\(\varepsilon\varepsilon_{1}\)) always lies in a particular fixed plane \(\varkappa\), which is the harmonic plane of the point \(\mathfrak{K}\) with respect to the fifth surface, and in which lie the centers of the six cones of contact common to the four given surfaces, taken in pairs; etc.

\end{Facing}

\begin{Facing}
\NFolio{S1}{450}51) If four arbitrary surfaces of the second degree are given, what is the locus of the point \(\mathfrak{P}\) whose four harmonic planes with respect to them intersect at another point \(\mathfrak{P}_{1}\)? And what is the locus of the line (\(\mathfrak{PP}_{1}\))?\FnM{en31}

\Across
\NFolioR{S1}{450}51) If four arbitrary surfaces of the second degree are given, what curved surface is touched by the plane \(\varepsilon\) whose four harmonic poles with respect to them lie in another plane \(\varepsilon_{1}\)? And what is the locus of the line of intersection (\(\varepsilon\varepsilon_{1}\))?\FnAgain{}

\end{Facing}\FnT{en31}{What special features do these problems and the propositions (50) have when, in particular, a conical surface of the second degree or two planes are taken for each given surface?}

\begin{Facing}
52) If any two conic sections have four points in common, and if three of the eight tangents that touch them at those points pass through a point, then a fourth tangent always passes through the same point, and the four remaining tangents then also pass through one and the same point.

\Across
52) If any two conic sections have four tangents in common, and if three of the eight points at which those tangents touch them lie on a line, then a fourth point always lies on the same line, and the four remaining points then also lie on one and the same line.

\end{Facing}

In the propositions above (47), the fourth conic section has the same relation to each of the three given ones as the two conic sections here have to each other.

\begin{Facing}
53) If any two surfaces of the second degree have two conic sections in common, and if two of the four conical surfaces that touch them along those conic sections have one and the same center, then the two remaining conical surfaces also have a point as their common center.

\Across
53) If any two surfaces of the second degree have two cones of contact in common, and if two of the four conic sections along which those cones touch them lie in one and the same plane, then the two remaining conic sections also lie in one and the same plane.

\end{Facing}

In the propositions above (50), the fifth surface has the same relation to each of the four given ones as the two surfaces of the second degree here have to each other.

\begin{Facing}
54) ``Any 6 points of an arbitrary conic section determine 60 inscribed simple hexagons \NFolio{S1}{451}(\Go{en-I19-s19}{§ 19}); in each of these, the three points at which opposite sides intersect lie on a line \(\mathrm{G}\) (\Go{en-I19-s42}{§ 42}, I), so that there are 60 such lines \(\mathrm{G}\); of these 60 lines, groups of three pass through a point \(\mathrm{P}\), giving 20 such points \(\mathrm{P}\); and of these 20 points, 15 sets of 4 lie on a line \(\mathrm{g}\), so that each point lies on three such lines.'' (What further relation do these 15 lines \(\mathrm{g}\) have to one another?

\Across
54) ``Any 6 tangents of an arbitrary conic section determine 60 circumscribed simple six-sides \NFolioR{S1}{451}(\Go{en-I19-s19}{§ 19}); in each of these, the three diagonals joining opposite vertices pass through a point \(\mathfrak{P}\) (\Go{en-I19-s42}{§ 42}, I), so that there are 60 such points \(\mathfrak{P}\); of these 60 points, groups of three lie on a line \(\mathfrak{G}\), giving 20 such lines \(\mathfrak{G}\); and of these 20 lines, 15 sets of 4 pass through a point \(\mathfrak{p}\), so that each line passes through three such points.'' (What further relation do these 15 points \(\mathfrak{p}\) have to one another?)

\end{Facing}

``If for one and the same conic section the six given points (left) are also the points of contact of the six given tangents (right), then:

the 60 lines \(\mathrm{G}\) are the harmonics of the 60 points \(\mathfrak{P}\) (\Go{en-I19-s44}{§ 44}),

the 20 points \(\mathrm{P}\) are the harmonic poles of the 20 lines \(\mathfrak{G}\),

the 15 lines \(\mathrm{g}\) are the harmonics of the 15 points \(\mathfrak{p}\) with respect to the conic section.''\Fn{When these propositions were first published (\emph{Annales de Mathématiques}, vol. XVIII, cf. \Go{en-f-S1-224}{p. 224} of this edition), an error slipped in concerning the lines \(\mathrm{g}\) and the points \(\mathfrak{p}\). --- The means to prove the propositions are contained in this part (\Go{en-I19-s42}{§ 42} and \Go{en-I19-s46}{§ 46}). --- I first published the propositions (56) in the same place.}

\begin{Facing}
55) If, in the preceding proposition (54), the 6 points are chosen in particular so that, taken in pairs, they lie on three lines passing through one and the same point, what special arrangement do the 60 lines \(\mathrm{G}\), the 20 points \(\mathrm{P}\), and the 15 lines \(\mathrm{g}\) then have?

\Across
55) If, in the preceding proposition (54), the 6 tangents are chosen in particular so that, taken in pairs, they intersect at three points lying on one and the same line, what special arrangement do the 60 points \(\mathfrak{P}\), the 20 lines \(\mathfrak{G}\), and the 15 points \(\mathfrak{p}\) then have?

\end{Facing}

56) If, in the propositions (54), the given conic section consists on the left of two lines and on the right of two points, then we have in particular the following further propositions (\Go{en-I19-s23}{§ 23}, III):

\begin{Facing}
``If three arbitrary points are taken \NFolio{S1}{452}on each of two lines \(\mathrm{A}\), \(\mathrm{A}_{1}\) lying in a plane, joining the points in pairs gives 9 lines \(\mathrm{G}\), which intersect in pairs at 18 points \(\mathrm{P}\), of which 6 sets of 3 lie on a line \(\mathrm{g}\); and of these 6 lines \(\mathrm{g}\), groups of 3 pass through a point.''

\Across
``If three arbitrary rays are taken \NFolioR{S1}{452}in each of two pencils of rays \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lying in a plane, these rays intersect in pairs at 9 points \(\mathfrak{P}\), and joining these points in pairs gives 18 lines \(\mathfrak{G}\), of which 6 sets of 3 pass through a point \(\mathfrak{p}\); and of these 6 points \(\mathfrak{p}\), groups of 3 lie on a line.''

\end{Facing}

57) If, in the propositions above (54):

\begin{Facing}
five of the six chosen points remain fixed while the sixth runs along the conic section, how do the 60 lines \(\mathrm{G}\) then move, how do the 20 points \(\mathrm{P}\) move, and how do the 15 lines \(\mathrm{g}\) move?

\Across
five of the six chosen tangents remain fixed while the sixth moves around the conic section, how do the 60 points \(\mathfrak{P}\) then move, how do the 20 lines \(\mathfrak{G}\) move, and how do the 15 points \(\mathfrak{p}\) move?

\end{Facing}

58) The propositions (54) concern six elements of a conic section, all of the same kind. What distinctive propositions hold for six elements of different kinds, that is, when 5, 4, 3, 2, 1 points and 1, 2, 3, 4, 5 tangents, respectively, of a conic section are given?

59) If we imagine any two right-angled coordinate systems in space about one and the same origin, the following holds:

\begin{Facing}
The 6 coordinate axes always lie on a conical surface of the second degree.

\Across
The 6 coordinate planes always touch a conical surface of the second degree.

\end{Facing}

This proposition is a special case of a more general one. It can also be extended further in a corresponding way, like (54) above (\Go{en-I19-s33}{§ 33} and \Go{en-I19-s48}{§ 48}).

60) Given any 9 points of a surface of the second degree, to find (by construction) any other points on it; or: ``What relation holds among any 10 points of a surface of the second degree?''

The second question has already been set twice as a prize problem by the Brussels Academy, but both times, as far as I know, without success.

61) Given any eight points of the curve of intersection of two surfaces of the second degree, to find (by construction) any other points on it.

62) To draw a conical surface of the second degree through eight arbitrary given points in space. --- In general, the problem admits four solutions.

\NFolio{S1}{453}63) What is the locus of the centers (vertices) of all conical surfaces of the second degree that pass through any 6 or 7 given points in space?

64) Given eight arbitrary lines in space, to find a conical surface of the second degree that touches them.

65) What is the locus of the centers (vertices) of all conical surfaces of the second degree that touch any 6 or 7 given lines in space?

66) What is the locus of all planes that cut any 6 or 7 given lines in space so that the hexagon or heptagon determined by the points of intersection is circumscribed about a conic section?

67) The locus of the centers of all conical surfaces of the second degree inscribed in any given hexagon in space (\Go{en-I19-s55}{§ 55}) (that is, touching its sides) is a simple hyperboloid.

This proposition and the preceding problems (60 to 66) have their counterparts; what are they?

68) What is the locus of the center of the right circular conical surface that a) passes through any 4 or 5 given points in space, or b) touches any 4 or 5 given lines in space?

69) What is the locus of the plane of the circle that a) touches any 4 or 5 given planes, or b) intersects any 4 or 5 given lines in space?

70) What properties does a family of similar spheroids passing through any 4 or 5 given points in space have? For example, what curved surface envelops them (cf. 39), and what is the locus of their centers or of their foci? etc.

71) What is the locus of the centers of all simple hyperboloids that pass through the sides of a given quadrilateral in space (\Go{en-I19-s55}{§ 55})?

72) ``To find a sphere that touches any four given lines in space.''

73) To find a surface of the second degree that touches any 9 given lines in space. (How many solutions are possible?)

74) To find the axes (that is, the three mutually perpendicular conjugate diameters) of a given oblique cone of the second degree.

\ShortRule
75) If any two planes \(\varepsilon\), \(\varepsilon_{1}\) are projected onto each other by means of any pencil of rays \(\mathfrak{D}\), so that each point of one plane corresponds to a particular point in the other, and the planes are then put into any other (oblique) position, the question arises: what law do the projecting rays, that is, the lines joining the corresponding \NFolio{S1}{454}points, then obey, or what curved surface do they touch? --- This problem, together with its counterpart, will be solved by the considerations in the second part.

76) If polyhedra are distinguished only by the kind or type of their bounding faces, that is, according as these are triangles, quadrilaterals, pentagons, etc., it is well known that there are only \Sp{one} four-faced solid, \Sp{two} five-faced solids, and \Sp{seven} six-faced solids\Fn{See \Sp{System der Geometrie} by \Name{Schweins}.}. ``How many different solids with 7, 8, 9, \(\ldots\) \(\mathrm{n}\) faces are possible in this respect?''\Fn{I have already posed this problem elsewhere (\emph{Annales de Mathém.} vol. XIX, p. 36. Cf. \Go{en-f-S1-227}{p. 227} of this edition), but no solution has yet been given.}

77) Given any convex polyhedron, can we always (or only in what cases can we) describe another that agrees with it in the kind and arrangement of its bounding faces (or is of the same type), inscribed in or circumscribed about a sphere, or inscribed in or circumscribed about any other surface of the second degree (that is, with all its vertices on that surface, or all its bounding faces touching it)?

78) ``If perpendiculars are dropped from the vertices of an arbitrary four-vertex solid (triangular pyramid) to the opposite bounding faces, all four perpendiculars lie in general on a hyperboloid, and they belong to one and the same family of its rays, so that there are infinitely many lines, each of which meets all four perpendiculars (\Go{en-I19-s51}{§ 51}). If, in particular, two of the four perpendiculars intersect, the two remaining ones also intersect; and if, in particular, three perpendiculars intersect, then necessarily all four intersect at \Sp{one and the same} point.''

In the special cases the hyperboloid clearly passes into a limiting case (two planes, and a cone). When I first published this theorem (\Sp{Journal f. Mathem.} vol. II, p. 97)\Fn{Cf. \Go{en-f-S1-128}{p. 128} of this edition, theorem 10.}, I stated the special cases incorrectly.

There is a counterpart to the preceding proposition; what is it?

79) ``If any two four-faced solids (triangular pyramids) are so placed that the four perpendiculars dropped from the vertices of one, in a definite order, to the bounding faces of the other meet at a point, then the four perpendiculars dropped in the corresponding order from the vertices of the second to the bounding faces of the first always pass through one and the same point.'' Or:

\NFolio{S1}{455}a) ``If from any point \(\mathrm{E}\) we drop the perpendiculars \(\mathrm{Ed}\), \(\mathrm{Ec}\), \(\mathrm{Eb}\), \(\mathrm{Ea}\) to the faces \(\mathrm{ABC}\), \(\mathrm{ABD}\), \(\mathrm{ACD}\), \(\mathrm{BCD}\) of any given tetrahedron \(\mathrm{ABCD}\), take any four points \(\mathrm{d}\), \(\mathrm{c}\), \(\mathrm{b}\), \(\mathrm{a}\) on these perpendiculars as vertices of a second tetrahedron \(\mathrm{dcba}\), and drop the perpendiculars \(\mathrm{Ae}\), \(\mathrm{Be}\), \(\mathrm{Ce}\), \(\mathrm{De}\) from the vertices \(\mathrm{A}\), \(\mathrm{B}\), \(\mathrm{C}\), \(\mathrm{D}\) of the first tetrahedron to the faces \(\mathrm{dcb}\), \(\mathrm{dca}\), \(\mathrm{dba}\), \(\mathrm{cba}\) of the second, these perpendiculars always meet at a point \(\mathrm{e}\).'' And further:

b) ``If in the same way we take four other points \(\mathrm{d}_{1}\), \(\mathrm{c}_{1}\), \(\mathrm{b}_{1}\), \(\mathrm{a}_{1}\) on the first four perpendiculars as vertices of a third tetrahedron, a point \(\mathrm{e}_{1}\) will correspond to it in the same relation. Then the four lines of intersection \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of the four pairs of corresponding faces of the second and third tetrahedra (that is, the lines of intersection of the pairs of planes \(\mathrm{dcb}\) and \(\mathrm{d}_{1}\mathrm{c}_{1}\mathrm{b}_{1}\), \(\mathrm{dca}\) and \(\mathrm{d}_{1}\mathrm{c}_{1}\mathrm{a}_{1}\), \(\mathrm{dba}\) and \(\mathrm{d}_{1}\mathrm{b}_{1}\mathrm{a}_{1}\), \(\mathrm{cba}\) and \(\mathrm{c}_{1}\mathrm{b}_{1}\mathrm{a}_{1}\)) always lie in a plane (\(\alpha\beta\gamma\delta\)); and

c) this plane (\(\alpha\beta\gamma\delta\)) is always perpendicular to the line \(\mathrm{ee}_{1}\) through the two points just named, \(\mathrm{e}\), \(\mathrm{e}_{1}\).''

I have already proposed this theorem for proof elsewhere, together with the two analogous theorems in the plane and on the sphere, in which triangles take the place of the tetrahedra considered here\Fn{There is also an analogous theorem in a pencil of rays.} (\Sp{Journal f. Mathem.}, vol. II, p. 287)\Fn{Cf. \Go{en-f-S1-157}{p. 157} of this edition, theorems 1--3.}. All three theorems, incidentally, are special cases of somewhat more general theorems, as will be seen in due course. All three also have their associated theorems; what are they?

80) \(\alpha\)) ``Suppose any two circles \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) that do not intersect are given in a plane, and for now imagine one lying inside the other. If we draw a chain of circles \(\mathrm{m}_{1}\), \(\mathrm{m}_{2}\), \(\mathrm{m}_{3}\), \(\mathrm{m}_{4}\) \(\ldots\) in the space between the two circles, so that each touches those two and the one immediately before it, one of two cases occurs: either a) the chain goes on without end and is incommensurable, or b) it returns to itself and is commensurable. That is, after it has made a number \(\mathrm{u}\) of revolutions in that intervening space, we reach an \(\mathrm{n}\)th circle \(\mathrm{m}_{\mathrm{n}}\) that touches the first circle \(\mathrm{m}_{1}\) and thus has it as its successor, so that the chain closes there.''

\(\beta\)) ``Of these two cases, the same one always occurs, and in the same way, wherever we choose the first circle \(\mathrm{m}_{1}\). Which case occurs therefore depends solely on the size and position of the two fixed circles \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\).''

\NFolio{S1}{456}\(\gamma\)) ``If we denote the radii of the circles \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) by \(\mathrm{R}_{1}\), \(\mathrm{R}_{2}\) and the distance between their centers by \(\mathrm{A}\), then for the case in which the chain of circles is commensurable in the way described, we have the following simple equation expressing the condition:
\[(\mathrm{R}_{1}\mp\mathrm{R}_{2})^{2}\mp 4\mathrm{R}_{1}\mathrm{R}_{2}\operatorname{tang}^{2}\frac{\mathrm{u}}{\mathrm{n}}\pi = \mathrm{A}^{2},\]
from which any one of the five quantities \(\mathrm{R}_{1}\), \(\mathrm{R}_{2}\), \(\mathrm{A}\), \(\mathrm{u}\), \(\mathrm{n}\) can be found when the other four are given. When one of the circles \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) lies inside the other, take the upper signs; when they lie outside each other, take the lower signs.''

81) ``For circles on the sphere (and likewise for right cones in a pencil of rays), the circumstances are analogous to those for circles in the plane in the preceding theorem. The equation expressing the condition is:
\[\cos(\mathrm{R}_{1}\mp\mathrm{R}_{2})\pm 2\sin\mathrm{R}_{1}\sin\mathrm{R}_{2}\operatorname{tang}^{2}\frac{\mathrm{u}}{\mathrm{n}}\pi = \cos\mathrm{A}.\text{“}.\]
''

82) ``Let \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) be any two spheres. To make things easier to follow, suppose that one of them, \(\mathrm{M}_{3}\), lies inside the other, and let \(\mathrm{M}_{2}\) be any sphere that lies in the space between those two spherical surfaces and touches them both.''

``If we draw a chain of spheres \(\mathrm{m}_{1}\), \(\mathrm{m}_{2}\), \(\mathrm{m}_{3}\), \(\ldots\) so that each touches all three spheres \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\) and they touch one another in order, it is either commensurable or not. That is, either a) after the chain has made \(\mathrm{u}\) revolutions around the sphere \(\mathrm{M}_{2}\), we reach an \(\mathrm{n}\)th sphere \(\mathrm{m}_{\mathrm{n}}\) that again touches the first sphere \(\mathrm{m}_{1}\), or b) this never happens, even if we continue the chain without end.''

``Neither where we choose the sphere \(\mathrm{M}_{2}\) nor where we place the first sphere \(\mathrm{m}_{1}\) of the chain has any bearing on which of the two cases occurs. That is, the same case always occurs in the same way, wherever we choose the spheres \(\mathrm{M}_{2}\), \(\mathrm{m}_{1}\) under the conditions just stated, so that only the size and position of the two fixed spheres \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) determine which case occurs.''

``If \(\mathrm{R}_{1}\), \(\mathrm{R}_{3}\) are the radii of the spheres \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) and \(\mathrm{A}\) is the distance between their centers, then in the commensurable case (a) we have:
\[(\mathrm{R}_{1}\pm\mathrm{R}_{3})^{2}\mp 16\mathrm{R}_{1}\mathrm{R}_{3}\sin^{2}\frac{\mathrm{u}}{\mathrm{n}}\pi = \mathrm{A}^{2}.\]
The lower signs apply when the fixed spheres \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) lie outside each other.

\NFolio{S1}{457}83) ``As set out in the last theorem (82), the three spheres \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\) touch one another in order, and each of them touches the chain of spheres \(\mathrm{m}_{1}\), \(\mathrm{m}_{2}\), \(\mathrm{m}_{3}\), \(\ldots\). To this we can add the following properties.''

a) ``The three spheres \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\) are members of a second chain of spheres \(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\), \(\mathrm{M}_{3}\), \(\mathrm{M}_{4}\), \(\ldots\), each of which touches every sphere in the first chain as well as the one immediately before it.''

b) ``The centers of each chain of spheres, taken by itself, lie on a conic section. The planes of the two conic sections are perpendicular to each other, and the principal vertices of each are also the foci of the other, so that either \(\alpha\)) both conic sections are (equal) parabolas, or \(\beta\)) one is an ellipse and the other a hyperbola.''

c) ``The two chains of spheres depend on each other in such a way \Sp{that they are commensurable together and incommensurable together};

d) and in the commensurable case the following remarkable law always holds:
\[\frac{\mathrm{u}}{\mathrm{n}}+\frac{\mathrm{U}}{\mathrm{N}} = \frac{1}{2},\]
where \(\mathrm{U}\) denotes the number of revolutions and \(\mathrm{N}\) the number of members of the second chain of spheres (82).''

I have already proposed theorems 80, 81, and 82 for proof in the \emph{Annales de Mathém.}, vol. XVIII\Fn{Cf. \Go{en-f-S1-225}{p. 225} of this edition.}, and theorem 83 in the \Sp{Journal für Mathematik}, vol. II, p. 192\Fn{Cf. \Go{en-f-S1-135}{p. 135} of this edition, theorem 11.}. In the same volume of the \Sp{Journal} I stated some special cases of theorem 82 (p. 290, theorems 59, 60, and 61)\Fn{Cf. \Go{en-f-S1-160}{p. 160} of this edition, theorems 6--8.}, as well as a problem (p. 96)\Fn{Cf. \Go{en-f-S1-127}{p. 127} of this edition, theorem 4.} that had theorem 80 as its aim. As a result of these special cases and this problem, \Name{Clausen} proved theorems 80 and 81 analytically in volumes 6 and 7 of the \Sp{Journal}, without, it seems, knowing of the theorems in the \Sp{Annales}; his expressions also differ in form from mine. Part of theorem 80, namely (\(\beta\)), I have already proved in the first volume (p. 256) of the journal just mentioned\Fn{Cf. \Go{en-f-S1-43}{p. 43} of this edition.}. In later developments there will be an opportunity to prove all four theorems in as elementary a way as possible. --- Several interesting cases arise if we take a plane in place of one of the fixed spheres (in 82 and 83), or a straight line or a great circle in place of one of the fixed circles (in 80 or 81).

\NFolio{S1}{458}84) If the chains of spheres in the last theorem (83) are commensurable, the equation above expressing the condition (82) holds in each chain for any two spheres taken as fixed between which just \Sp{one} other sphere lies in the order of the chain, as for \(\mathrm{M}_{1}\), \(\mathrm{M}_{3}\) in the second chain, for example. We may ask: does an equation of the same kind also hold for spheres that have \Sp{two} spheres, or any number \(\mathrm{x}\) of them, in between? And what is it?

\Head{\HeadMark{I19-h2650}{Note}Note.}
85) Many of the preceding problems and theorems can be transformed in various ways by means of the systems of correlation above (\Go{en-I19-s59}{§ 59}), and also in accordance with the notes (\Go{en-I19-s33}{§ 33}, \Go{en-I19-s34}{§ 34} and \Go{en-I19-s48}{§ 48}). Which ones? And what are the new problems and theorems?

\ShortRule
\Center{\Sp{End of the First Part.}}
\selectlanguage{english}\frenchspacing
\UnitStart{I20}{No. 20}{20. Geometric Constructions (1833)}
\Source{Book, Berlin: Dümmler, 1833}
\PaperTitle{\NFolio{S1}{461}Geometrical Constructions Carried Out by Means of the Straight Line and One Fixed Circle, as a Subject of Instruction in Higher Schools and for Practical Use.}
\Center{With Plates XXXVIII--XLIV, \Go{en-fig-I20.1}{Fig. 1}--\Go{en-fig-I20.25}{25}.}
\NFolio{S1}{462}\Center{This work was published in 1833 (in Berlin by Ferdinand Dümmler).}
\NFolio{S1}{463}\Head{\HeadMark{I20-h2656}{Introductory Survey}Introductory Survey.}
\ShortRule
\Head{\SecKey{I20-s1}§ 1.}
Geometry in the narrower sense needs two instruments for its constructions, the compasses and the ruler. An Italian mathematician, \Name{Mascheroni}, has shown in an ingenious way\Fn{\Name{Mascheroni}'s ``\Sp{Gebrauch des Zirkels}'', translated from Italian into French by \Name{Carette} and into German by \Name{Grüson}, Berlin 1825.} that all geometrical problems can be solved with the compasses alone. On the other hand, quite recently several French mathematicians have drawn attention to numerous problems that require only the ruler to solve, or in other words, only the drawing of straight lines between given points. Indeed, some have already gone so far as to conjecture that all constructions can be carried out with the ruler once any fixed auxiliary circle is given in the plane. The purpose of this little work is to confirm that conjecture. And this turns out to be easier than I at first believed and than the scope of the subject made it seem. For if we look closely at all the constructions that occur in ordinary geometry when the compasses and ruler may be used freely, we see that, apart from the cases in which the ruler alone is enough, they rest at bottom on just the following two main constructions:

a) ``\Sp{finding the intersections of a straight line and a circle}'' and

b) ``\Sp{finding the intersections of two circles}'',

\noindent however complicated they may otherwise be. With the more limited means at hand here, it turned out that of these two problems only the first counts as a main problem, so that the solutions to all the problems rest on the single main problem:

A) ``\Sp{finding the intersections of a straight line and a circle}'',

\noindent for the other problem above (b) can and must be reduced to this one. But the fact that the intersections \NFolio{S1}{464}of a straight line and the given auxiliary circle are given directly means that we can begin with the following auxiliary problems, which come up often and by their nature cover most elementary problems:

c) ``\Sp{drawing parallel lines}'';

d) ``\Sp{multiplying a segment of given length as many times as desired or dividing it into any number of equal parts}'';

e) ``\Sp{drawing lines perpendicular to each other}'';

f) ``\Sp{drawing through a given point a straight line that makes with a given straight line an angle equal to an angle given in magnitude and position}'';

g) ``\Sp{bisecting a given angle}, or multiplying it as many times as desired'';

h) ``\Sp{laying off from a given point in any direction a segment equal to a segment given in length and position}'',

\noindent and solve them easily. The way these problems are solved is naturally quite different from the way usual in geometry. Here some of these problems serve to solve the two main problems above (a), (b), or rather the single main problem (A), in all circumstances, and so to find even the intersections of a straight line and a circle given only in position and size (that is, only the center and radius are given; the circle itself is not drawn), whereas in ordinary geometry it is the main problems that are used to solve the others.

I cannot say whether I have managed to reach the goal I set myself in the simplest way, and I am not even sure that I have used the most convenient constructions at every turn along the path I took. If, however, the subject should stir some interest, then, with geometry being pursued so eagerly in our time, others will soon fill in what is missing, and I may then hope for a little indulgence.

If \Name{Mascheroni}'s constructions are of great advantage to mechanics, especially in making astronomical instruments, as he maintains, then the present ones may be of no less use to engineers and surveyors. On that, however, I will wait to hear the expert judgment of the latter themselves.

\Head{\SecKey{I20-s2}§ 2.}
The theorems and properties of figures on which the solutions to the foregoing problems (\Go{en-I20-s1}{§ 1}) rest can be found, among other places, partly in the \NFolio{S1}{465}first part of the ``\Sp{Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander}''\Fn{Cf. \Go{en-f-S1-229}{p. 229} of this edition.} and partly in the paper ``\Sp{Einige geometrische Betrachtungen}'' (Journal für Mathematik, vol. I, p. 161)\Fn{Cf. p. 17 of this edition.}, so that by referring to those works one could settle the problems at hand in the space of a few pages. But since this little work may well come into the hands of many who do not have those writings, I thought it best to repeat those theorems and properties briefly here, and I have tried to present them in as elementary a way as possible. The present work accordingly consists of three chapters, with the following contents:

\Sp{Chapter One.} Some properties of rectilinear figures involving transversals, harmonic rays and points; constructions with the ruler alone under certain assumptions, that is, when either parallel lines or segments divided in a given ratio are given, other segments given in length and position can be multiplied and divided as desired, and other parallels drawn (and right angles can be bisected and any given angles multiplied).

\Sp{Chapter Two.} On the Circle. I. Harmonic Properties of the Circle. II. On the Centers of Similitude (or Points of Projection) of Two or More Circles. III. On Power for Circles; A. Locus of Equal Powers; B. Common Power in Relation to the Centers of Similitude.

\Sp{Chapter Three.} Solution of all geometrical problems with the ruler when any fixed auxiliary circle is given; including the eight problems above (\Go{en-I20-s1}{§ 1}, a to h). Closing Remark.

An appendix also sets out a few essential problems on conic sections, meant to serve as suitable examples of how to apply the present method.

\ShortRule
\Head{\HeadMark{I20-h2681}{Chapter One. Some Properties of Rectilinear Figures and Constructions with the Ruler Alone Based on Them}Chapter One.\NL Some Properties of Rectilinear Figures and Constructions with the Ruler Alone Based on Them.}
\ShortRule
\Head{\SecKey{I20-s3}\HeadMark{I20-h2683}{I. Harmonic Rays and Points, Transversals. § 3}I. Harmonic Rays and Points, Transversals.\NL § 3.}
I. Let \(ABC\) (\Go{en-fig-I20.1}{Fig. 1}) be any triangle; from the vertex \(B\) let the ray \(b\) pass through the midpoint \(\mathfrak{b}\) and the ray \(d\) run parallel to the base \NFolio{S1}{466}\(AC\). If we draw any straight line, or transversal \(\mathfrak{ad}\), through the midpoint \(\mathfrak{b}\) of the base, the two sides \(a\), \(c\) and the rays \(b\), \(d\) cut it at the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) in such a way that
\[\begin{aligned} A\mathfrak{b}:B\mathfrak{d} &= \mathfrak{ab}:\mathfrak{ad} \quad (\text{because } \triangle \mathfrak{a}A\mathfrak{b} \infty \triangle \mathfrak{a}B\mathfrak{d}),\\ C\mathfrak{b}:B\mathfrak{d} &= \mathfrak{cb}:\mathfrak{cd} \quad (\text{because } \triangle \mathfrak{c}C\mathfrak{b} \infty \triangle \mathfrak{c}B\mathfrak{d}); \end{aligned}\]
hence, since
\[A\mathfrak{b} = C\mathfrak{b},\]
we have
\[\mathfrak{ab}:\mathfrak{ad} = \mathfrak{cb}:\mathfrak{cd},\]
or
\[\mathfrak{ab}:\mathfrak{bc} = \mathfrak{ad}:\mathfrak{cd};\]
that is, the segment \(\mathfrak{ad}\) is divided into three parts in such a way that the first, \(\mathfrak{ab}\), is to the second, \(\mathfrak{bc}\), as the whole, \(\mathfrak{ad}\), is to the third, \(\mathfrak{cd}\).

\Figs{\OneFig{I20.1}{1}}
Because of this property, the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) are called ``\Sp{four harmonic points},'' and \(\mathfrak{a}\) and \(\mathfrak{c}\), as well as \(\mathfrak{b}\) and \(\mathfrak{d}\), are called ``\Sp{associated harmonic points}.'' Likewise, the four rays \(a\), \(b\), \(c\), \(d\) are called ``\Sp{four harmonic rays},'' and \(a\) and \(c\), as well as \(b\) and \(d\), are called ``\Sp{associated harmonic rays}.''

II. If the rays \(a\), \(b\), \(c\), \(d\) are taken as fixed and unlimited, they not only divide harmonically every transversal that passes through the point \(\mathfrak{b}\); they plainly cut any transversal at all at four harmonic points. For wherever such a transversal meets the ray \(b\), we can always imagine a line through that point parallel to \(AC\) and then apply the preceding proof. If in particular the transversal is parallel to one of the four harmonic rays \(a\), \(b\), \(c\), \(d\), as \(AC\) is to \(d\), then the point \(\mathfrak{b}\), at which it cuts the harmonic ray \(b\) associated with the parallel ray \(d\), lies midway between the two points \(\mathfrak{a}\) and \(\mathfrak{c}\), at which the other two rays \(a\) and \(c\) cut it; and conversely, if the latter holds, the transversal is parallel to that ray.

If, on the other hand, the four harmonic points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) are taken as fixed, it follows in much the same way that any four rays \(a\), \(b\), \(c\), \(d\) that pass through them from any point \(B\) are four harmonic rays.

III. It is easy to see that if three rays (passing through one point) are given and two of them are taken as associated, there is just one ray that is harmonic and associated with the third. For if, for example, the three rays \(a\), \(c\), \(d\) are given, and \(a\) and \(c\) are to be associated, imagine any line \(AC\) parallel to the third \NFolio{S1}{467}ray \(d\). The fourth ray \(b\), associated with \(d\), must then pass through the midpoint \(\mathfrak{b}\) of the segment \(AC\), so it is completely determined. Or through any point of the third ray, say through the point \(\mathfrak{b}\) of the ray \(b\) if the three rays \(a\), \(b\), \(c\) are taken as given and \(a\) and \(c\) as associated, imagine drawing a line \(AC\) between \(a\) and \(c\) so that the point \(\mathfrak{b}\) bisects it. Then the ray \(d\) parallel to the line \(AC\) is the only possible fourth harmonic ray associated with \(b\). Something similar holds for four harmonic points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\).

IV. If in particular the triangle \(ABC\) is isosceles, with \(BA = BC\), then the ray \(b\), since it passes through the midpoint \(\mathfrak{b}\) of the base \(AC\), is perpendicular to the base as well as to the ray \(d\) and makes equal angles with the rays \(a\) and \(c\), so that angle \((ab) = (bc)\); hence \(d\) too must make equal angles \((ad) = (dc)\) with \(a\) and \(c\). That is:

``\Sp{If one of four harmonic rays \(a\), \(b\), \(c\), \(d\), say \(b\), makes equal angles with two associated rays \(a\) and \(c\), the same holds for its associated ray \(d\), and the two rays \(b\) and \(d\) are perpendicular to each other; and conversely, if two associated rays \(b\) and \(d\) among four harmonic rays are perpendicular to each other, they bisect the angles formed by the other two rays \(a\), \(c\).}''

\Head{\SecKey{I20-s4}§ 4.}
Any four lines \(a\), \(c\), \(a_{1}\), \(c_{1}\) (\Go{en-fig-I20.2}{Fig. 2}) in a plane that in general intersect in pairs at six points \(A\), \(C\), \(F\), \(G\), \(H\), \(I\) are called a ``\Sp{complete quadrilateral}.'' Such a quadrilateral, as we see, has three diagonals \(AC\), \(GF\), \(HI\), which intersect at the three points \(B\), \(D\), \(E\). It is easy to show that these three diagonals cut one another harmonically, as follows:

\Figs{\OneFig{I20.2}{2}}
If we imagine taking, with the three rays \(a\), \(c\), \(d\), the fourth harmonic ray \(b\) associated with \(d\), and likewise, with the three rays \(a_{1}\), \(c_{1}\), \(d_{1}\), the fourth harmonic ray \(b_{1}\) associated with \(d_{1}\), then each of the two rays \(b\), \(b_{1}\) must cut the diagonal \(ACD\) at the point \(B\) that is the fourth harmonic point with respect to the three given points \(A\), \(C\), \(D\) and is associated with \(D\) (\Go{en-I20-s3}{§ 3}). Likewise both rays \(b\), \(b_{1}\) must cut the diagonal \(HIE\) at the point \(B\) that is the fourth harmonic point with respect to the three points \(H\), \(I\), \(E\) and is associated with \(E\). But since \(b\) and \(b_{1}\) can have only one point \(B\) in common, that point must also be the point of intersection of the diagonals \(AC\), \(HI\), which shows that these diagonals are cut harmonically. It can likewise be shown \NFolio{S1}{468}that the third diagonal \(GF\) is divided harmonically at the points \(D\), \(E\) by the other two. Thus:

``\Sp{In every complete quadrilateral, each of the three diagonals is cut harmonically by the other two; that is, the points at which one of the three diagonals is cut by the other two are associated harmonic points with respect to the vertices it joins. For example, \(A\), \(B\), \(C\), \(D\) are harmonic, and \(B\), \(D\) are associated harmonic points.}''

\Head{\SecKey{I20-s5}§ 5.}
Of the many consequences and applications that can be drawn from the last theorem (\Go{en-I20-s4}{§ 4}), only a few are to be singled out here, starting with the following:

I. ``\Sp{Given any three points on a line, to find a fourth harmonic point with the ruler alone.}''

\(a\)) Suppose the three points \(G\), \(D\), \(F\) (\Go{en-fig-I20.2}{Fig. 2}) are given and we are to find the fourth harmonic point \(E\) associated with \(D\). Draw the lines \(AG\), \(AD\), \(AF\) to any point \(A\), take any point \(C\) on \(AD\), and draw the lines \(GCI\), \(FCH\), which give the two intersections \(I\) and \(H\). Finally draw the line \(HI\); it will give the required point \(E\). Or:

\(b\)) If \(G\), \(F\), \(E\) are given and the fourth harmonic point \(D\) associated with \(E\) is to be found, draw the lines \(FA\), \(GA\) to an arbitrary point \(A\) and cut them at the points \(I\), \(H\) with any line \(EIH\) through \(E\). Then draw the lines \(GI\), \(FH\), which cross at \(C\), and finally draw the line \(AC\); it will pass through the point \(D\) we are looking for.

II. ``\Sp{Given any three rays passing through one point, to find a fourth harmonic ray with the ruler.}''

Suppose the three rays \(a\), \(c\), \(d\) (\Go{en-fig-I20.2}{Fig. 2}) are given and we are to find the fourth harmonic ray \(b\) associated with \(d\). Through any point \(G\) on the ray \(d\) draw any two lines \(GA\), \(GI\), which cut the rays \(a\), \(c\) at \(A\), \(I\), \(C\), \(H\). Then draw the lines \(AC\), \(HI\), which cross at \(B\). The ray \(FB\) is the one we are looking for.

In the same way, if the rays \(a\), \(b\), \(c\) are given, we can find the fourth harmonic ray \(d\) associated with \(b\).

III. ``\Sp{If a right angle and any other angle have the same vertex and a common} \NFolio{S1}{469}\Sp{side, the latter angle is to be doubled with the ruler.}''

Suppose \((bd)\) (\Go{en-fig-I20.1}{Fig. 1}) is the right angle and \((bc)\) the other angle. Find a fourth harmonic ray \(a\) with respect to the three rays \(b\), \(c\), \(d\), associated with \(c\) (II). Then by (\Go{en-I20-s3}{§ 3}, IV), angle \((ab) = (bc)\), so angle \((ac)\) is the required double angle.

IV. ``\Sp{If one of three rays through a point makes equal angles with the other two, find with the ruler a fourth ray that likewise makes equal angles with the latter two and is therefore perpendicular to the first.}''

The solution to this problem, like the preceding one, rests on (II) and (\Go{en-I20-s3}{§ 3}, IV).

V. ``\Sp{If any two lines \(a\), \(c\)} (\Go{en-fig-I20.2}{Fig. 2}) \Sp{are cut by arbitrary lines \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\), passing through any point \(G\), and we take any two of the latter and join their points of intersection with the first two lines crosswise by a pair of lines, say \(AC\) and \(HI\), or \(AL\) and \(HM\), then all the points, such as \(B\), \(K\), at which these pairs of lines cross lie on a fixed line \(b\). This line passes through the point of intersection \(F\) of the two lines \(a\), \(c\) first named, and is the fourth harmonic line with respect to these two and the line \(FG\), or \(d\), with which it is associated.}''

It is easy to see that this theorem follows from (II) or (\Go{en-I20-s4}{§ 4}).

VI. ``\Sp{Through a given point, to draw with the ruler a line directed toward the same point as two given lines, when that point is inaccessible because of obstacles in the way.}''

Let \(B\) (\Go{en-fig-I20.2}{Fig. 2}), say, be the given point and \(AM\), \(HL\) the given lines, which we are to suppose cannot be extended as far as the point \(F\) toward which they are directed. Draw the lines \(AB\), \(HB\), which cut the given lines at \(C\), \(I\), and then draw the lines \(AH\), \(IC\), which cross at \(G\). Through this point \(G\) draw any line \(GM\) (which need not pass through \(B\)), cutting the given lines at \(M\), \(L\), and then draw \(AL\), \(HM\), which cross at \(K\). The line \(KB\) will solve the problem. The procedure is the same whatever position the point \(B\) has in relation to the given lines \(AM\), \(HL\), for example the position of \(G\); likewise the two lines can have any position relative to each other, for example they can be parallel.

\NFolio{S1}{470}As you will notice, it is the preceding theorem (V) that makes this solution work. (Cf. \Sp{Abhäng. geom. Gestalten.} Part I, p. 77.)\Fn{Cf. \Go{en-f-S1-291}{p. 291} of this edition.}

\Head{\SecKey{I20-s6}\HeadMark{I20-h2712}{II. Constructions with the Ruler under Certain Assumptions. A. When Parallel Lines or Segments Divided in a Rational Ratio Are Given. § 6}II. Constructions with the Ruler under Certain Assumptions.\NL A. When Parallel Lines or Segments Divided in a Rational Ratio Are Given.\NL § 6.}
There is an important special case of the problem above (\Go{en-I20-s5}{§ 5}, I) that needs a closer look.

For if, of the three given points \(G\), \(D\), \(F\), the point \(D\) happens to lie exactly midway between \(G\) and \(F\), then the fourth harmonic point \(E\) associated with it goes off to infinity; that is, the line \(HI\) that gives it must be parallel to the given line \(GDF\). Conversely, if we cut two sides \(AG\), \(AF\) of any triangle \(GAF\) with any line \(HI\) (\Go{en-fig-I20.3}{Fig. 3}) parallel to the base \(GF\), join the points of intersection \(H\), \(I\) to the opposite vertices on the base by lines \(FH\), \(GI\), which cross at the point \(C\), and draw the line \(ACD\) through this point and the apex \(A\) of the triangle, the line always passes through the midpoint \(D\) of the base.

\Figs{\OneFig{I20.3}{3}}
The solutions to the following problems rest on this:

I. ``\Sp{If three points \(G\), \(D\), \(F\)} (\Go{en-fig-I20.3}{Fig. 3}) \Sp{are given on a line, with one of them, \(D\), midway between the other two, then (with the ruler alone) draw through any point \(H\) a line parallel to the given line.}''

Draw the lines \(GH\), \(FH\), take any point \(A\) on \(GH\), and draw \(AD\), \(AF\). From \(G\) draw the line \(GCI\) through the intersection \(C\) of the lines \(FH\) and \(AD\); it cuts \(AF\) at \(I\). Then \(HI\) is the required parallel.

II. ``\Sp{If any two parallel lines \(GF\), \(HI\)} (\Go{en-fig-I20.3}{Fig. 3}) \Sp{are given, bisect any given segment on either line, say the segment \(GF\).}''

From any point \(A\) draw lines \(AG\), \(AF\) to the endpoints \(G\), \(F\) of the given segment, cutting the other parallel at \(H\), \(I\) (if the point \(A\) were between the parallels, as \(C\) is, or beyond \(GF\), we would have to extend the lines \(AG\), \(AF\) \NFolio{S1}{471}until they cut \(HI\)). Join these points of intersection to those endpoints by lines \(HF\), \(IG\), which meet at a point \(C\). Finally draw the line \(ACD\) through this point and the chosen point \(A\); it will pass through the midpoint \(D\) of the given segment \(GF\).

III. ``\Sp{If any two parallel lines are given, draw a third parallel through any given point.}''

By (II), bisect any segment on one of the two given lines. The problem is then reduced to (I).

IV. ``\Sp{If two parallel lines are given and on one of them any bounded segment, we are to:}

\(a\)) \Sp{lay off on the same line, starting at any given point, another segment that is any multiple of the former, say \(n\) times as long;} or

\(b\)) \Sp{divide the given segment into any given number of equal parts, or into two parts whose ratio is that of two given numbers;} or, finally,

\(c\)) \Sp{find another segment (on the same line) that stands in a given rational ratio to the given segment.}''

Let \(BF\), \(bf\) (\Go{en-fig-I20.4}{Fig. 4}) be the given parallels and \(BC\), say, the given segment. Through any point \(A\) draw a third parallel \(AG\) (III), and to the endpoints of the segment draw the lines \(AB\), \(AC\), which cut the second parallel at \(b\), \(c\). Next draw the line \(Cb\), which meets the third parallel at \(G\), and draw \(GcD\). Then, as is easy to see, \(DC = BC\), and consequently \(BD\) is twice as long as the given segment \(BC\). If we go on to draw the line \(AD\) and then \(GdE\), next \(AE\) and then \(GeF\), and so on, the segments \(BC\), \(CD\), \(DE\), \(EF\), \(\ldots\) plainly have equal lengths, so that in this way we can get any multiple of the segment \(BC\); for example, \(BF\) is four times as long.

\Figs{\OneFig{I20.4}{4}}
(\(a\)) If a multiple of this kind is to be laid off from any given point \(X\), draw the line \(Xb\) (or \(Xf\)), extend it if necessary until it cuts \(AG\) at \(Y\), and draw \(YfZ\). Then \(XZ\) is the required segment, \(n\) times as long (here four times).

(\(b\)) If the given segment \(BC\) is to be divided into \(n\) equal parts, then, with \(bf\) equal to \(n\) times \(bc\), draw the lines \(Cb\), \(Bf\), which cross at \(I\), and then draw \(cI\gamma\), \(dI\delta\), \(eI\varepsilon\), \(\ldots\). The \NFolio{S1}{472}segments \(C\gamma\), \(\gamma\delta\), \(\delta\varepsilon\), \(\ldots\) will be equal to one another, each an \(n\)th part of the given segment \(BC\).

If the given segment \(BC\) is to be divided into two parts whose ratio is that of two given numbers \(p\), \(q\), then \(bf\) must be \((p+q)\) times as long as \(bc\). Count off \(p\) segments \(bc\), \(cd\), \(\ldots\) starting at \(b\), and from the endpoint of the last, say from \(d\), draw the line \(dI\delta\). The parts \(C\delta\), \(B\delta\) will be in the ratio \(p:q\).

(\(c\)) Finally, if a segment is to be found whose ratio to the given one is \(q:p\), suppose, for example, that \(fd\), \(db\) are also in the ratio \(q:p\). Draw the lines \(Bb\), \(Cd\), and from the point where they cross draw a line through \(f\). This line will meet the line \(BC\) at a point we may call \(W\), and \(CW\) is then the required segment; that is, \(BC:CW = p:q\).

\Sp{Note.} If only a certain unit fraction of the given segment \(BC\) is to be cut off, that is, a piece whose ratio to the whole is \(1:n\), where \(n\) is an integer, we can also proceed as follows:

From any point \(A\) (\Go{en-fig-I20.5}{Fig. 5}) draw the lines \(AB\), \(AC\) to the endpoints of the segment, meeting the other parallel at \(b\), \(c\). Then draw the lines \(Bc\), \(Cb\), which meet at \(d\), and go on to draw \(AdD\). Then \(CD\) is half the given segment \(BC\).

\Figs{\OneFig{I20.5}{5}}
If we now draw the line \(cD\), which meets the line \(Cb\) at \(e\), and then draw \(AeE\), we have \(CE = \frac{1}{3}BC\). For in the complete quadrilateral \(Aced\) (whose three diagonals are \(Ae\), \(cd\), \(CD\)), the four points \(B\), \(D\), \(E\), \(C\) are harmonic (\Go{en-I20-s4}{§ 4}), so we have
\[CE:ED = CB:DB,\]
from which, since
\[DB = CD = \frac{1}{2}CB,\]
it follows that
\[CE = \frac{1}{3}CB.\]

In much the same way it follows that if we go on to draw the line \(cE\), which cuts \(Cb\) at \(f\), and then \(AfF\), we have \(CF = \frac{1}{4}CB\); and that by the same procedure we reach \(CG = \frac{1}{5}CB\), and so on.

This ingenious procedure seems to have been first used by a French artillery captain, \Name{Brianchon} (\emph{Application de la Théorie des Transversales, Paris} 1818, p. 37). He also deals with several of the preceding problems and shows in particular what useful applications can be made of them in the field, in war, and so on. I therefore refer military personnel and surveyors to his work.

\NFolio{S1}{473}\Head{\SecKey{I20-s7}§ 7.}
``\Sp{If two adjacent segments \(BD\), \(DC\)} (\Go{en-fig-I20.6}{Fig. 6}) \Sp{on a line are given and stand in any given rational ratio to each other, then} (with the ruler alone) \Sp{draw a line through any point parallel to the given line.}''

\Figs{\OneFig{I20.6}{6}}
Since this problem is likely to be of more theoretical interest than practical use, I will only sketch why it can be solved and leave it to others to find the easiest and most convenient solution.

The problem can be counted as solved as soon as we have found on the given line any three points one of which is equally distant from the other two (\Go{en-I20-s6}{§ 6}, I).

The given rational ratio of the given segments \(BD\), \(DC\), in whatever form it is given, can always be expressed by two integers \(a\), \(b\) that are relatively prime. Suppose \(a > b\). Construct, for the three given points \(B\), \(D\), \(C\), the fourth harmonic point \(E\) associated with \(D\) (\Go{en-I20-s5}{§ 5}, I). Then we have
\[BD:CD = BE:CE,\]
or, if we replace the segments by the corresponding numbers and express \(CE\) by the number \(x\),
\[a:b = (a+b+x):x,\]
and consequently
\[x = \frac{b(a+b)}{a-b}.\]

If we put \(BC = a+b = y\), we have
\[x:y = \frac{b(a+b)}{a-b}:a+b,\]
or
\[x:y = b:(a-b); \tag{1}\]
that is, ``\Sp{From the given segments \(BD\), \(CD\), whose ratio is that of the numbers \(a\), \(b\), we can find two new segments \(BC\), \(CE\), or \(y\), \(x\), whose ratio is that of the difference \(a-b\) of the given numbers to the smaller number \(b\).}'' By repeating this procedure we will eventually reach two segments that are equal; that is, we will have three points one of which is midway between the other two. That reduces the problem at hand to the one above (\Go{en-I20-s6}{§ 6}, I). For if, for example, the difference \(a-b\) is greater than \(b\), a new construction gives us two segments whose ratio is \NFolio{S1}{474}\(b:(a-2b)\). And so we can go on until we reach two segments whose ratio is \(b:(a-nb)\), where the remainder \(a-nb\) is smaller than \(b\) and is, say, \(= c\). We then find two more segments whose ratio is \(c:b-c\), and so on. Since \(a\), \(b\), \(c\), \(\ldots\) are integers that decrease in succession, this must in the end lead to two segments in the ratio \(1:1\).

If for \(DE\) we put \(b+x = z\), then on substituting the value above for \(x\) we have
\[a:z = a:b+\frac{b(a+b)}{a-b},\]
or
\[a:z = a-b:2b; \tag{2}\]
that is, the same construction gives us two segments \(BD\), \(DE\), whose ratio is that of the difference \(a-b\) of the given numbers to twice the smaller number, \(2b\). In certain cases this brings us a little faster toward the required ratio \(1:1\).

If, for example,
\[a = 2 \text{ and } b = 1, \tag{\(\alpha\)}\]
then \(x = 3\), and so \(C\) is midway between \(B\) and \(E\); and if
\[a = 3 \text{ and } b = 1, \tag{\(\beta\)}\]
then \(x = 2\), and so \(D\) is midway between \(B\) and \(E\). Each of these two cases therefore calls for only a single auxiliary construction.

\Head{\SecKey{I20-s8}\HeadMark{I20-h2744}{B. When Two Pairs of Parallels, or Two Segments Divided in Rational Ratios, or Both Parallels and Segments Divided in Rational Ratios Are Given. § 8}B. When Two Pairs of Parallels, or Two Segments Divided in Rational Ratios, or Both Parallels and Segments Divided in Rational Ratios Are Given.\NL § 8.}
I. ``\Sp{If any two pairs of parallel lines, and thus a parallelogram, are given in a plane, then (with the ruler alone)}

\(a\)) \Sp{draw parallel lines in all directions, that is, through any given point draw a parallel to any given line; and}

\(b\)) \Sp{multiply or divide any given segment in any given ratio.}''

Let \(AB\) and \(DC\), \(AD\) and \(BC\) (\Go{en-fig-I20.7}{Fig. 7}) be the given parallels, and hence \(ABCD\) the given parallelogram, whose diagonals \(AC\), \(BD\) meet at \(E\). Through the point \(E\) draw a third parallel \(EF\) to one of the two pairs of parallels, say \(AD\), \(BC\). It plainly lies midway between the two, that is, it is equally distant from both, so these three parallels cut every \NFolio{S1}{475}other line (not parallel to them) at three points, one of which is midway between the other two.

\Figs{\OneFig{I20.7}{7}}
Now if a line, say \(GK\), is given, the three parallels cut it at the three points \(G\), \(F\), \(H\), one of which, \(F\), lies midway between the other two, \(G\) and \(H\). The requirement (\(a\)), ``to draw through any arbitrary point a line parallel to the line \(GK\),'' can thus be met by \Go{en-I20-s6}{§ 6}, I.

Or, instead of drawing the third parallel \(EF\), we can proceed as follows. Through the points \(I\), \(K\) where the given line \(GK\) cuts the parallels \(AB\), \(DC\), draw the lines \(IE\), \(KE\), which meet those parallels at \(L\), \(M\). The line \(LM\) is plainly parallel to \(IK\), and by \Go{en-I20-s6}{§ 6}, III we can then draw a parallel to \(IK\) through any point.

The second requirement (\(b\)) is met with the help of the first and by following \Go{en-I20-s6}{§ 6}, IV.

II. ``\Sp{If in a plane either:}

\(a\)) \Sp{three parallels that cut any fourth line in a given rational ratio; or}

\(b\)) \Sp{any two segments on two parallels, the segments being in a given rational ratio to each other; or}

\(c\)) \Sp{any two parallels and any segment divided in a given rational ratio; or, finally,}

\(d\)) \Sp{two arbitrary nonparallel segments, each divided in a given rational ratio,}

\noindent \Sp{are given, then we are to:}

\(\alpha\)) \Sp{draw parallels in any direction, and}

\(\beta\)) \Sp{divide or multiply any given segment in any rational ratio.}''

\Sp{Case} \(a\). Suppose, for example, the three parallels \(AB\), \(CD\), \(EF\) (\Go{en-fig-I20.8}{Fig. 8}) cut a fourth line \(AE\) so that its segments \(AC\), \(CE\) are in the ratio \(p:q\), where \(p\), \(q\) are relatively prime. Then multiply an arbitrary segment on one of the parallels, say on \(AB\), and take \(AG\) to be \(p\) times and \(GB\) to be \(q\) times that segment (\Go{en-I20-s6}{§ 6}, IV, \(a\)). Next draw the lines \(GC\), \(BE\). They will be parallel (since \(AC:CE = AG:GB = p:q\)), and the problem at hand is thus reduced to the preceding one (I).

\Figs{\OneFig{I20.8}{8}}
To get another pair of parallels we could also, by \Go{en-I20-s7}{§ 7}, draw any parallel to the line \(AE\), since it is divided in a rational ratio, but that would take longer than the first procedure.

\Sp{Case} \(b\). Let \(AB\), \(CD\) (\Go{en-fig-I20.8}{Fig. 8}) be the given parallels and \(AB\), \(CH\), say, the given segments, whose ratio is that of two \NFolio{S1}{476}given numbers \(p\), \(q\). Draw the lines \(AC\), \(BH\) through the endpoints of the segments; they meet at a point \(E\) (one could equally well draw the lines \(AH\), \(BC\)). Then, from the similar triangles \(AEB\), \(CEH\), we have, for example,
\[AE:CE = AB:CH = p:q;\]
so the ratio of the segments \(AC:CE\) is also given, namely \(= (p-q):q\), and this reduces the present case to the preceding one (\(a\)). (It is \Sp{not} necessary to draw the third parallel \(EF\), as is easy to see.)

\Sp{Case} \(c\). Suppose \(A\), \(B\) (\Go{en-fig-I20.9}{Fig. 9}) are the given parallels and \(CE\) the given segment, divided at \(D\) so that the parts \(CD\), \(DE\) are in the ratio of two given numbers \(p\), \(q\). Draw through the points \(C\), \(D\), \(E\) three lines parallel to the lines \(A\), \(B\) (\Go{en-I20-s6}{§ 6}, III), and we have the first case (\(a\)).

\Figs{\OneFig{I20.9}{9}}
Or draw a parallel to \(CE\) through any point (\Go{en-I20-s7}{§ 7}), and the problem is reduced to (I) above.

\Sp{Case} \(d\). Suppose \(AC\), \(DF\) (\Go{en-fig-I20.10}{Fig. 10}) are the given segments, divided at the points \(B\), \(E\) in given ratios, so that \(AB:BC = p:q\) and \(DE:EF = r:s\), where \(p\), \(q\), \(r\), \(s\) are given numbers. Draw a parallel to \(AC\) through any point and a parallel to \(DF\) through (the same or) any other point (\Go{en-I20-s7}{§ 7}), and we have reduced the problem to (I) above. Or draw parallels to the other line \(AC\) through two points of the one line, say through \(F\), \(E\) (\Go{en-I20-s7}{§ 7}). That reduces the problem to case (\(a\)), and in most cases the construction as a whole will be a little shorter than the preceding one.

\Figs{\OneFig{I20.10}{10}}
\Head{\SecKey{I20-s9}\HeadMark{I20-h2766}{C. When a Square Is Given. § 9}C. When a Square Is Given.\NL § 9.}
Besides the problems that could be solved earlier with the help of an arbitrary parallelogram (\Go{en-I20-s8}{§ 8}, I), the following problems, among others, can also be solved in the special case where the parallelogram is a square.

``\Sp{If any square is given in a plane, one is to:}

\(a\)) \Sp{drop a perpendicular from any given point to any given line;}

\(b\)) \Sp{bisect any given right angle;}

\(c\)) \Sp{multiply any given angle as many times as desired.}''

\NFolio{S1}{477}Let \(ABCD\) (\Go{en-fig-I20.11}{Fig. 11}) be the given square, and let \(E\) be the point of intersection of its diagonals \(AC\), \(BD\), hence its center.

\Figs{\OneFig{I20.11}{11}}
If we draw an arbitrary line \(GF\) through the center, it is easy to find the line \(IK\) perpendicular to it at the center \(E\). To do this, draw from \(F\) the line \(FH\) parallel to the side \(BC\) or \(AD\) (\Go{en-I20-s6}{§ 6}, III), and then from the point \(H\), where it meets the side \(AB\), draw the line \(HI\) parallel to the diagonal \(AEC\) (\Go{en-I20-s6}{§ 6}, I). The line \(IEK\) will then be perpendicular to \(FEG\). For by this construction, as is easy to see, \(FC = HB = BI\); moreover, \(BE = CE\) and angle \(EBI = ECF\), so the triangles \(EBI\) and \(ECF\) are congruent, hence angle \(BEI = CEF\), and consequently angle \(BEC = IEF =\) a right angle.

The congruence of the triangles \(BEI\) and \(CEF\) further shows that \(EI = EF\), so the triangle \(IEF\) is isosceles and the line \(EL\) that bisects its angle at the apex \(E\) is perpendicular to the base \(IF\). This makes the angle easy to bisect. For this purpose draw \(EN\) parallel to \(IF\) and \(GK\), and draw \(MEL\) perpendicular to \(EN\) in the way just shown. Then \(EL\) will bisect the right angle \(IEF\).

If we are now asked to drop a perpendicular to any given line \(gf\) from any given point \(i\) (\(a\)), draw the line \(FG\) through the center \(E\) parallel to \(fg\), erect \(KEI\) perpendicular to \(FEG\), and draw the line \(ie\) through the given point \(i\) parallel to \(IEK\) (\Go{en-I20-s6}{§ 6}, I). This plainly meets the requirement. It is clear that the procedure is the same if a perpendicular to the given line \(fg\) is to be erected at the point \(e\) on that line.

If we are further asked to bisect any given right angle \(fei\) (\(b\)), draw \(EF\) parallel to \(ef\) and \(EI\) parallel to \(ei\), then bisect the angle \(FEI\) at once by means of the line \(EL\), and finally draw the line \(el\) through the point \(e\) parallel to \(EL\). This plainly meets the requirement.

Finally, case (\(c\)) is easily dealt with by means of case (\(a\)) and an earlier problem (\Go{en-I20-s5}{§ 5}, III). For if we call the sides of the given angle \(a\), \(b\) and erect at its vertex a perpendicular to one of them, say to \(b\) (as just shown in (\(a\))), the angle can at once be doubled as directed in \Go{en-I20-s5}{§ 5}, III. That is, we have two angles \((ab)\), \((bc)\) that are equal and have the side \(b\) in common, so that the angle \((ac)\) is twice the given angle \((ab)\). If we now go on to erect a perpendicular to the side \(c\) in the same way and double the two angles \((cb)\), \((ca)\) at that side, we get \NFolio{S1}{478}two new sides \(d\), \(e\), and \((ad)\) is three times and \((ae)\) four times the given angle \((ab)\). In the same way a perpendicular to the last side \(e\) now gives us 5, 6, 7, and 8 times the given angle, and then a new perpendicular gives us 9 to 16 times it, and so on; namely, the \(n^{\text{th}}\) perpendicular gives us \((2^{n}+1)\) to \(2^{n+1}\) times the given angle.

\ShortRule
\Head{\HeadMark{I20-h2779}{Chapter Two. On Some Properties of the Circle}Chapter Two.\NL On Some Properties of the Circle.}
\ShortRule
\Head{\SecKey{I20-s10}\HeadMark{I20-h2781}{I. On Harmonic Properties}I. On Harmonic Properties\Fn{Although these properties do little to serve the main purpose of this work (Chapter Three), they are nevertheless developed briefly here, because they are interesting in themselves, because they are still almost entirely absent from textbooks, and because they can be derived here easily and by elementary means from the preceding considerations.}.\NL § 10.}
I. If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) (\Go{en-fig-I20.12}{Fig. 12}) are any four harmonic points, then any four rays \(a\), \(b\), \(c\), \(d\) drawn from any point \(B\) through them are harmonic as well (\Go{en-I20-s3}{§ 3}). If the four points are taken as fixed, and two associated rays, say \(a\) and \(c\), are to be perpendicular to each other and thus bisect the angles enclosed by the other two, so that angle \((ab) = (ad)\) and \((cb) = (cd)\) (\Go{en-I20-s3}{§ 3}, IV), then the locus of the point \(B\) is plainly a circle \(M\) with the segment \(\mathfrak{ac}\) as diameter.

\Figs{\OneFig{I20.12}{12}}
The rays \(b\), \(d\) meet the circle \(M\) a second time at \(\mathfrak{e}\), \(\mathfrak{f}\). Since angle \((bc) = (dc)\), arc \(\mathfrak{ec} = \mathfrak{fc}\) as well. It follows (if we draw the equal chords \(\mathfrak{ec}\), \(\mathfrak{fc}\)) that angle \(\gamma = \delta\) and angle \(\mathfrak{edc} = \mathfrak{fdc}\). It follows further that the fourth harmonic ray \(\mathfrak{bq}\) for the three rays \(\mathfrak{be}\), \(\mathfrak{bc}\), \(\mathfrak{bf}\), the one associated with \(\mathfrak{bc}\), is perpendicular to \(\mathfrak{bc}\) and makes equal angles with the other two rays \(\mathfrak{be}\) (or \(\mathfrak{b}B\)), \(\mathfrak{bf}\), namely, angle \(\alpha = \beta\); likewise, the fourth harmonic ray \(\mathfrak{dx}\) for the three rays \(\mathfrak{de}\), \(\mathfrak{dc}\), \(\mathfrak{df}\), the one associated with \(\mathfrak{dc}\), is perpendicular to the ray \(\mathfrak{dc}\) and makes equal angles with the other two, \(\mathfrak{de}\), \(\mathfrak{df}\). Finally, it follows further from these harmonic rays that \(\mathfrak{d}\), \(\mathfrak{f}\), \(\mathfrak{y}\), \(B\) are four harmonic points, and likewise \(B\), \(\mathfrak{b}\), \(\mathfrak{e}\), \(\mathfrak{x}\).

\NFolio{S1}{479}Since in this consideration the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) and the circle \(M\) are assumed fixed, so too are the lines \(\mathfrak{bq}\) and \(\mathfrak{dx}\), the first of which cuts the circle at \(\mathfrak{p}\), \(\mathfrak{q}\). The rays \(b\), \(d\), \(\mathfrak{bf}\), \(\mathfrak{de}\), on the other hand, change position along with the point \(B\): they turn about the fixed points \(\mathfrak{b}\), \(\mathfrak{d}\) as \(B\) travels around the circle. Moreover, since the varying angles \(\alpha\) and \(\beta\) are always equal, \(B\) and \(\mathfrak{f}\) must approach the fixed point \(\mathfrak{q}\) at the same time, so that in the end they both coincide with it, and consequently the line \(\mathfrak{dq}\), which the ray \(d\) becomes in this case, is a tangent to the circle. (The latter also follows if we imagine the point \(B\) to have reached the fixed point \(\mathfrak{q}\) and then consider the rays \(\mathfrak{qa}\), \(\mathfrak{qb}\), \(\mathfrak{qc}\), \(\mathfrak{qd}\). These are harmonic, and moreover \(\mathfrak{qa}\) and \(\mathfrak{qc}\) are perpendicular to each other, so angle \(\mathfrak{cqb} = \mathfrak{cqd} = \mathfrak{cpb}\), and consequently \(\mathfrak{dq}\) is a tangent.) Likewise it follows that \(\mathfrak{dp}\) is a tangent to the circle.

These considerations yield, among others, the following theorem:

``\Sp{If arbitrary lines are drawn through any fixed point, \(\mathfrak{b}\) or \(\mathfrak{d}\), such as \(B\mathfrak{bex}\) or \(\mathfrak{dfy}B\), cutting a fixed circle \(M\), then the locus of the point \(\mathfrak{x}\) or \(\mathfrak{y}\) that is the fourth harmonic point for the two points of intersection, \(B\) and \(\mathfrak{e}\) or \(\mathfrak{f}\) and \(B\), and the fixed point \(\mathfrak{b}\) or \(\mathfrak{d}\), and that is associated with this last point, is a certain line, \(\mathfrak{xd}\) or \(\mathfrak{yb}\). It is perpendicular to the circle's diameter \(\mathfrak{abcd}\) through the fixed point, and lies outside the circle (\(\mathfrak{xd}\)) or cuts it (\(\mathfrak{yb}\)), according as the fixed point lies inside (\(\mathfrak{b}\)) or outside (\(\mathfrak{d}\)) the circle.}'' ``\Sp{In the latter case, where the fixed point \(\mathfrak{d}\) lies outside the circle, the corresponding locus line \(\mathfrak{yb}\) cuts the circle at the points \(\mathfrak{p}\), \(\mathfrak{q}\) where it is touched by the tangents \(\mathfrak{dp}\), \(\mathfrak{dq}\) through the fixed point \(\mathfrak{d}\).}''

Because of this reciprocal relation between the fixed point in each case, \(\mathfrak{b}\) or \(\mathfrak{d}\), and the corresponding locus line, \(\mathfrak{xd}\) or \(\mathfrak{yb}\), the former is called the ``\Sp{harmonic pole}'' of the latter, and the latter is called the ``\Sp{harmonic}'' of that point with respect to the fixed circle.

II. If from the fixed point \(\mathfrak{d}\) we draw any two secants through the circle \(M\), say \(\mathfrak{dg}\) and \(\mathfrak{di}\), then the four points of intersection \(\mathfrak{e}\), \(\mathfrak{g}\), \(\mathfrak{h}\), \(\mathfrak{i}\) determine four lines \(\mathfrak{hel}\), \(\mathfrak{igl}\), \(\mathfrak{eki}\), \(\mathfrak{gkh}\), or a complete quadrilateral whose diagonals cut one another harmonically (\Go{en-I20-s4}{§ 4}). Thus the two diagonals \(\mathfrak{eg}\) and \(\mathfrak{hi}\) are cut by the third \(\mathfrak{kl}\) at the points \(\mathfrak{n}\) and \(\mathfrak{m}\), which are the fourth harmonic points associated with \(\mathfrak{d}\) for the triples \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{g}\) and \(\mathfrak{d}\), \(\mathfrak{h}\), \(\mathfrak{i}\); but by the preceding theorem (I) the very same lines \(\mathfrak{deg}\), \(\mathfrak{dhi}\) are cut by \NFolio{S1}{480}the line \(\mathfrak{pbq}\) at the same harmonic points \(\mathfrak{n}\), \(\mathfrak{m}\). So the diagonal \(\mathfrak{kl}\) must coincide with the line \(\mathfrak{pq}\), that is, the points \(\mathfrak{k}\), \(\mathfrak{l}\) must lie on the harmonic \(\mathfrak{pq}\) of the point \(\mathfrak{d}\). It likewise follows that if we draw any two secants \(B\mathfrak{be}\), \(\mathfrak{abc}\) through the point \(\mathfrak{b}\) (the latter need not be a diameter), their four points of intersection \(B\), \(\mathfrak{e}\), \(\mathfrak{a}\), \(\mathfrak{c}\) with the circle determine a complete quadrilateral \(\mathfrak{aes}\), \(B\mathfrak{cs}\), \(\mathfrak{a}B\mathfrak{r}\), \(\mathfrak{ecr}\), whose third diagonal \(\mathfrak{rs}\) must cut the other two \(B\mathfrak{e}\), \(\mathfrak{ac}\) at the points \(\mathfrak{x}\), \(\mathfrak{d}\) that are the fourth harmonic points associated with \(\mathfrak{b}\) for the triples \(B\), \(\mathfrak{b}\), \(\mathfrak{e}\) and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), so that the diagonal \(\mathfrak{rs}\) coincides with the harmonic \(\mathfrak{xd}\) of the point \(\mathfrak{b}\). Thus:

``\Sp{If from any fixed point, \(\mathfrak{d}\) or \(\mathfrak{b}\), we draw two arbitrary secants, \(\mathfrak{dg}\), \(\mathfrak{di}\) or \(B\mathfrak{e}\), \(\mathfrak{ac}\), through a fixed circle \(M\), their four points of intersection, \(\mathfrak{e}\), \(\mathfrak{g}\), \(\mathfrak{h}\), \(\mathfrak{i}\) or \(B\), \(\mathfrak{e}\), \(\mathfrak{a}\), \(\mathfrak{c}\), determine a (simple) quadrilateral (which has those secants as its diagonals, and) whose pairs of opposite sides, \(\mathfrak{he}\) and \(\mathfrak{ig}\), \(\mathfrak{ei}\) and \(\mathfrak{gh}\), or \(B\mathfrak{c}\) and \(\mathfrak{ae}\), \(\mathfrak{a}B\) and \(\mathfrak{ec}\), meet on the harmonic, \(\mathfrak{pq}\) or \(\mathfrak{xd}\), of the fixed point in each case, \(\mathfrak{d}\) or \(\mathfrak{b}\), namely at the points \(\mathfrak{l}\), \(\mathfrak{k}\) or \(\mathfrak{s}\), \(\mathfrak{r}\).}''

III. By this theorem (II), the harmonic of the point \(\mathfrak{l}\) must therefore pass through the points \(\mathfrak{d}\) and \(\mathfrak{k}\), since \(\mathfrak{he}\) and \(\mathfrak{ig}\) are two secants through that point; but by (I) it also passes through the points of contact of the tangents drawn from the point \(\mathfrak{l}\) to the circle. From this we can conclude that the harmonic of any point \(\mathfrak{l}\) lying on the line \(\mathfrak{pq}\) but beyond the circle, and thus on its extension to one side or the other, passes through the harmonic pole \(\mathfrak{d}\) of that line, and that conversely the harmonic pole of every secant through the fixed point \(\mathfrak{d}\) lies on the harmonic \(\mathfrak{pq}\) of that point but beyond the circle. Thus the tangents drawn to the circle at the points of intersection of the secant, say at \(\mathfrak{h}\), \(\mathfrak{i}\) for the secant \(\mathfrak{dhi}\), meet on that harmonic. But the harmonics of all points on the line \(\mathfrak{pq}\) lying inside the circle, and so on the segment \(\mathfrak{pq}\), also pass through the harmonic pole \(\mathfrak{d}\) of that line. For if, for example, we consider the harmonic of the point \(\mathfrak{m}\), it must meet the line \(\mathfrak{imh}\) at the point that is the fourth harmonic point for the three points \(\mathfrak{i}\), \(\mathfrak{m}\), \(\mathfrak{h}\) and is associated with \(\mathfrak{m}\) (I); it must therefore meet it at \(\mathfrak{d}\).

It follows in the same way that the harmonic of any point on the fixed line \(\mathfrak{xd}\) (which does not cut the circle) passes through the harmonic pole \(\mathfrak{b}\) of that line. For if we consider, say, the harmonic of the point \(\mathfrak{x}\), it must meet the line \(\mathfrak{xe}B\) at the point \NFolio{S1}{481}that is the fourth harmonic point for the three points \(\mathfrak{x}\), \(\mathfrak{e}\), \(B\) and is associated with \(\mathfrak{x}\) (I); but since, by the consideration above, the point \(\mathfrak{b}\) has this property, the harmonic must pass through \(\mathfrak{b}\). Since the point \(\mathfrak{x}\) lies outside the circle, tangents can be drawn to it from that point, and its harmonic passes through their points of contact (I).

This consideration yields, among others, the following theorems:

1. ``\Sp{If a point lies on any line} (as, for instance, \(\mathfrak{l}\) or \(\mathfrak{m}\) on \(\mathfrak{pq}\), or \(\mathfrak{x}\) or \(\mathfrak{r}\) on \(\mathfrak{xd}\)), \Sp{then its harmonic passes through the harmonic pole of that line} (\(\mathfrak{d}\) or \(\mathfrak{b}\)).''

Or, in other words, more fully:

2. ``\Sp{The harmonics of all points lying on any line} (\(\mathfrak{pq}\) or \(\mathfrak{xd}\)) \Sp{meet at a certain point} (\(\mathfrak{d}\) or \(\mathfrak{b}\)), \Sp{namely, the harmonic pole of that line;}'' and conversely: ``\Sp{the harmonic poles of all lines passing through any fixed point} (\(\mathfrak{d}\) or \(\mathfrak{b}\)) \Sp{lie on the harmonic} (\(\mathfrak{pq}\) or \(\mathfrak{xr}\)) \Sp{of that point.}''

3. ``\Sp{If we imagine two tangents to a fixed circle \(M\) moving so that their point of intersection} (\(\mathfrak{l}\) or \(\mathfrak{x}\)) \Sp{slides along any fixed line} (\(\mathfrak{pq}\) or \(\mathfrak{xr}\)), \Sp{then the line through their points of contact turns about a certain fixed point} (\(\mathfrak{d}\) or \(\mathfrak{b}\)).'' And conversely: ``\Sp{If a secant to a fixed circle turns about any fixed point} (\(\mathfrak{d}\) or \(\mathfrak{b}\)), \Sp{then the point of intersection of the tangents whose points of contact it passes through moves along a certain line} (\(\mathfrak{pq}\) or \(\mathfrak{xr}\)).''

IV. The preceding considerations give us a convenient way to solve the following problems \Sp{with the ruler alone}:

1. ``\Sp{If any circle \(M\) is given in a plane, find \(\alpha\)) the harmonic of any given point, and \(\beta\)) the harmonic pole of any given line.}''

Let \(\mathfrak{d}\) or \(\mathfrak{b}\) (\Go{en-fig-I20.12}{Fig. 12}), say, be the given point. Draw any two secants through it, say \(\mathfrak{dg}\) and \(\mathfrak{di}\) or \(B\mathfrak{e}\) and \(\mathfrak{ac}\), and join their four points of intersection, \(\mathfrak{e}\), \(\mathfrak{g}\), \(\mathfrak{h}\), \(\mathfrak{i}\) or \(B\), \(\mathfrak{e}\), \(\mathfrak{a}\), \(\mathfrak{c}\), with the circle \(M\) in pairs by two pairs of lines, \(\mathfrak{he}\), \(\mathfrak{ig}\) and \(\mathfrak{hg}\), \(\mathfrak{ie}\), or \(B\mathfrak{c}\), \(\mathfrak{ae}\) and \(\mathfrak{a}B\), \(\mathfrak{ec}\). Their points of intersection, \(\mathfrak{l}\) and \(\mathfrak{k}\) or \(\mathfrak{s}\) and \(\mathfrak{r}\), will lie on the required line (\(\alpha\)), which is thus found at once.

If, further, the line \(\mathfrak{pq}\) or \(\mathfrak{xr}\), say, is given (\(\beta\)), find in the way just shown the harmonics of any two points on it, say \NFolio{S1}{482}\(\mathfrak{l}\) and \(\mathfrak{m}\) or \(\mathfrak{x}\) and \(\mathfrak{s}\). Their point of intersection, \(\mathfrak{d}\) or \(\mathfrak{b}\), will be the required pole (III).

2. ``\Sp{Through any given point \(\mathfrak{d}\)} (lying outside the circle), \Sp{draw tangents to a given circle \(M\).}''

Construct the harmonic \(\mathfrak{pq}\) of the given point \(\mathfrak{d}\) (1, \(\alpha\)) and join the points \(\mathfrak{p}\), \(\mathfrak{q}\) where it cuts the circle to that point by the lines \(\mathfrak{dp}\), \(\mathfrak{dq}\). These are the tangents sought.

\Sp{Note.} Other propositions that follow directly from the consideration above and that concern, in part, triangles, quadrilaterals, etc. inscribed in and circumscribed about the circle are passed over here as too far removed from the purpose at hand. These, together with the preceding theorems and problems, may be found proved for all conic sections at once in the work named above (\Sp{Systematische Entwickelung} etc.), in a comprehensive way that suits the subject. --- The preceding theorems, incidentally, are the basis of what is called the ``\emph{Théorie des polaires réciproques.}''\Qm{37}\Qt{37}{``Theory of reciprocal polars.''}

\Head{\SecKey{I20-s11}\HeadMark{I20-h2804}{II. On the Center of Similitude. § 11}II. On the Center of Similitude.\NL § 11.}
In a plane, draw rays (straight lines) \(A\mathfrak{a}\), \(A\mathfrak{b}\), \(A\mathfrak{c}\), \(\ldots\) in all directions through any point \(A\) (\Go{en-fig-I20.13}{Fig. 13}), and use these rays to relate all the points of the plane to one another, so that to each point \(\mathfrak{a}\) on such a ray \(A\mathfrak{a}\) there corresponds another point \(\mathfrak{a}_{1}\) on the same ray, on the condition that the distances of any two corresponding points from the point \(A\), for example \(A\mathfrak{a}\) and \(A\mathfrak{a}_{1}\), have one and the same given ratio throughout, say \(n:n_{1}\). This gives a system of relation in which the plane is taken twice. We can also picture this as two planes, which we may call \(E\), \(E_{1}\), lying one on the other, since each point can be viewed as belonging to either plane. For example, the point \(\mathfrak{c}(\mathfrak{d}_{1})\) may be viewed as belonging to the plane \(E\), that is, as \(\mathfrak{c}\), in which case the point \(\mathfrak{c}_{1}\) corresponds to it; or it may be viewed as belonging to the plane \(E_{1}\), that is, as \(\mathfrak{d}_{1}\), in which case the point \(\mathfrak{d}\) corresponds to it.

\Figs{\OneFig{I20.13}{13}}
If we imagine the point \(\mathfrak{a}\) moving closer to the point \(A\), the corresponding point \(\mathfrak{a}_{1}\) must also approach the fixed point \(A\) at the same time, until in the end they both coincide with \(A\) at once. Thus we may say that \Sp{two corresponding points coincide at \(A\)}, and it is clear that this property can belong to that point alone \NFolio{S1}{483}(except in the special system of relation where the ratio in question satisfies \(n:n_{1} = 1\), in which case every point coincides with its corresponding point).

From the simple law that determines the corresponding points of the two planes \(E\), \(E_{1}\), the mutual relation between any system of points in one plane and the corresponding system in the other follows immediately as well. That is, if any figure is given in one plane, it is easy to say what kind of figure corresponds to it in the other and how any two such corresponding figures are related to each other. The principal properties, or main theorems, of this relation rest on the following:

To begin with, it is clear that the line \(\mathfrak{ab}\) through any two points \(\mathfrak{a}\), \(\mathfrak{b}\) in the one plane \(E\) is parallel to the line \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) through the two corresponding points \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\) in the other plane \(E_{1}\), and that the segments \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) on these lines, bounded by the points just named, are in the same ratio as the distances of any two corresponding points from the point \(A\); that is,
\[\mathfrak{ab}:\mathfrak{a}_{1}\mathfrak{b}_{1} = n:n_{1}.\]
For by the system of relation the triangles \(\mathfrak{a}A\mathfrak{b}\) and \(\mathfrak{a}_{1}A\mathfrak{b}_{1}\) are plainly similar, and the assertions just made follow directly. It likewise follows that each of the two lines \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) contains all the points corresponding to all the points on the other line. Namely, to any point on one line, say the point \(\mathfrak{e}\) on the line \(\mathfrak{ab}\), there corresponds the point \(\mathfrak{e}_{1}\) on the other line \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) that lies with it on the same ray (through \(A\)), so that to each line in one plane there corresponds a certain line in the other. This yields the following theorems:

I. ``\Sp{To every line in one plane there corresponds a certain line in the other; that is, to all the points on the first line there correspond all the points on the second. Any two such corresponding lines are parallel, and any two corresponding segments (on two such lines) are in the same ratio as the distances of any two corresponding points from the point \(A\), that is, as \(n:n_{1}\).}'' And conversely: ``\Sp{A line through any two points in one plane corresponds to the line determined by the corresponding points in the other plane.}'' An important special case of this is the following theorem:

\NFolio{S1}{484}II. ``\Sp{In every line through \(A\), hence in every ray, two corresponding lines coincide.}''

III. ``\Sp{The point of intersection of any two lines in one plane corresponds to the point of intersection of the corresponding lines in the other plane.}''

IV. ``\Sp{If from any two corresponding points,} say \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \Sp{we draw in any direction two parallel segments,} say \(\mathfrak{ae}\) and \(\mathfrak{a}_{1}\mathfrak{e}_{1}\), \Sp{whose ratio agrees with the system of relation, so that \(\mathfrak{ae}:\mathfrak{a}_{1}\mathfrak{e}_{1} = n:n_{1}\), then their other endpoints,} \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), \Sp{are also corresponding points and as such lie on a ray (through \(A\)).}''

The following propositions now follow from these fundamental theorems:

V. ``\Sp{To any rectilinear figure in one plane there corresponds a similar and similarly situated figure in the other plane: the vertices of the two figures are corresponding points, so that they lie in pairs on rays (through \(A\)), and their sides are corresponding lines (or segments), and thus parallel in pairs.}''

VI. ``\Sp{To any curved line \(C\) in one plane \(E\) there corresponds a similar and similarly situated curve \(C_{1}\) in the other plane \(E_{1}\); the points where the first curve \(C\) is cut by any line \(G\) correspond to the points where the corresponding line \(G_{1}\) cuts the second curve \(C_{1}\), so that \(C\) and \(G\) meet in as many points as \(C_{1}\) and \(G_{1}\). Thus to each tangent to the first curve there will correspond a certain parallel tangent to the second curve, and their points of contact must also be corresponding points. Every ray through \(A\) that touches one curve touches the other curve too, at the corresponding point;}'' etc.

In particular, then, it follows from this that:

VII. ``\Sp{to any circle in one plane there must also correspond a circle in the other plane, and the centers of any two such circles are also corresponding points;}'' etc.

Because of these properties of the system of relation, the point \(A\) is called ``\Sp{the center of similitude},'' or, for the two planes \(E\) and \(E_{1}\) lying one on the other, ``\Sp{the point of projection}.''

In such a system of relation, however, two essentially different cases are to be distinguished. We can take either

\NFolio{S1}{485}\(\alpha\)) any two corresponding points, such as \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), to lie on the same side of the center of similitude \(A\), as in the preceding consideration, or

\(\beta\)) any two corresponding points to lie on opposite sides of the center of similitude, which in that case will from now on be denoted by \(I\).

In what follows these two cases will be distinguished by saying that in the first the system of relation has an ``\Sp{external}'' center of similitude, and in the second it has an ``\Sp{internal}'' one.

Any two similar figures, rectilinear or curvilinear, can be placed so that they have an \Sp{external} center of similitude, or so that they have an \Sp{internal} center of similitude. There is also a certain class of figures that can satisfy both requirements at once; that is, they can be placed so as to have both an external and an internal center of similitude at the same time. If two figures in a plane are said to be similar and similarly situated, they always have a center of similitude (V and VI).

\Head{\SecKey{I20-s12}§ 12.}
I. The preceding general laws about the center of similitude give the following properties for the circle in particular:

``\Sp{If any two circles are given in a plane, whatever their relative position, they always have both an external and an internal center of similitude.}''

Let \(M\), \(M_{1}\) (\Go{en-fig-I20.14}{Fig. 14}) be the centers of the circles, and let, say, \(\mathfrak{ab}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) be any two parallel diameters. If we draw the line \(MM_{1}\) through the centers and call it the ``\Sp{axis}'' from now on, the lines joining endpoints of the diameters on the same side of the axis will pass through the external center of similitude, and those joining endpoints on opposite sides of it will pass through the internal center of similitude. That is, the lines or rays \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\) meet the axis at one and the same fixed point \(A\), and the rays \(\mathfrak{ab}_{1}\), \(\mathfrak{ba}_{1}\) meet it at a fixed point \(I\). For since the diameters are parallel, the triangles \(AM\mathfrak{a}\) and \(AM_{1}\mathfrak{a}_{1}\) are plainly similar, as are the triangles \(IM\mathfrak{a}\) and \(IM_{1}\mathfrak{b}_{1}\), so that
\[AM:AM_{1} = M\mathfrak{a}:M_{1}\mathfrak{a}_{1} \tag{\(a\)}\]
and
\[IM:IM_{1} = M\mathfrak{a}:M_{1}\mathfrak{b}_{1}, \tag{\(b\)}\]
which, as we can see, satisfies the principle of the center of similitude. For the ratios on the right, formed from the radii of the circles, \NFolio{S1}{486}remain constant whatever parallel direction these radii may have, so the ratios on the left, namely \(AM:AM_{1}\) and \(IM:IM_{1}\), must also have that same constant value, say \(n:n_{1}\). Therefore (since the centers \(M\), \(M_{1}\) are fixed): ``\Sp{all lines or rays through endpoints of parallel diameters that lie on the same side of the axis \(MM_{1}\) meet the axis at one and the same fixed point \(A\), and the rays through endpoints lying on opposite sides of the axis meet it at one and the same fixed point \(I\); these two fixed points are the centers of similitude of the given circles}.''

\Figs{\OneFig{I20.14}{14}}
Since \(M_{1}\mathfrak{a}_{1} = M_{1}\mathfrak{b}_{1}\), both being radii of the circle \(M_{1}\), the two ratios on the right (in (\(a\)) and (\(b\))) are equal, so we also have
\[AM:AM_{1} = IM:IM_{1}. \tag{\(c\)}\]
That is: ``\Sp{The two centers \(M\), \(M_{1}\) of the circles and their two centers of similitude \(A\), \(I\) always form four harmonic points, the former two and the latter two each being associated harmonic points}.''

We can also note that the centers of the circles must always lie on the same side of the external center of similitude, whereas the internal center of similitude must always lie between them.

Note also the following about the relative positions of the circles and their centers of similitude:

1) If the circles lie entirely outside one another, their common external tangents meet at the external center of similitude \(A\), and their common internal tangents meet at the internal center of similitude \(I\), so both centers of similitude lie outside both circles.

2) If we imagine the circles moving closer together or, if their centers and centers of similitude are to stay fixed, growing in the same proportion until they touch, that is, touch \Sp{externally}, then their point of contact is also their \Sp{internal} center of similitude.

3) If we move the circles still farther in the same way until they intersect, the internal center of similitude \(I\) lies inside both circles.

4) If the smaller circle moves so far into the larger that it only just touches it, that is, touches it \Sp{internally}, then their point of contact is also their \Sp{external} center of similitude.

5) If the smaller circle moves wholly inside the larger, both centers of similitude lie inside the smaller circle.

\NFolio{S1}{487}6) If, finally, the circles become concentric, both centers of similitude coincide with their common center.

7) If in particular the circles are equal, whether they intersect or lie outside one another, the internal center of similitude \(I\) lies midway between their centers, and the external center of similitude \(A\) is infinitely distant.

The preceding considerations make it very easy to see that these statements are correct.

II. From the preceding consideration, the endpoints of any two parallel radii of the two circles lie on a line with the external or internal center of similitude according as they lie on the same or on different sides of the axis \(MM_{1}\). The converse must therefore hold as well, namely:

``\Sp{If a line is drawn through one of the two centers of similitude \(A\), \(I\) of two given circles \(M\), \(M_{1}\) and cuts one of the circles, it must also cut the other circle, and at corresponding points, so that the radii drawn to those points in the two circles are parallel in pairs. For example, if a line through \(A\) cuts the circles \(M\), \(M_{1}\), say at \(\mathfrak{b}\) and \(\mathfrak{c}\), \(\mathfrak{b}_{1}\) and \(\mathfrak{c}_{1}\), then the radii \(M\mathfrak{b}\) and \(M_{1}\mathfrak{b}_{1}\) must be parallel, and so must \(M\mathfrak{c}\) and \(M_{1}\mathfrak{c}_{1}\)}.''

III. Since in both systems of similitude the ratio \(n:n_{1}\) that determines the corresponding points (\Go{en-I20-s11}{§ 11}) is given by the radii of the circles (I) and thus has the same value for both, and since both \(AM:AM_{1}\) and \(IM:IM_{1}\) are equal to this value (I, \(a\) and \(b\)), \Sp{\(M\) and \(M_{1}\) are consequently corresponding points in both systems at once.}

Take any point \(\mathfrak{q}\) and view it, for both systems of similitude, as belonging to the same plane \(E\) as the circle \(M\) (\Go{en-I20-s11}{§ 11}). In the other plane \(E_{1}\), to which the other circle \(M_{1}\) belongs, two different points will correspond to it: a certain point \(\mathfrak{q}_{1}\) for the center of similitude \(A\), and a certain point \(\mathfrak{p}_{1}\) for the center of similitude \(I\). These two points \(\mathfrak{q}_{1}\), \(\mathfrak{p}_{1}\) must plainly lie on one and the same diameter of the circle \(M_{1}\) at equal distances from its center. That is, \(\mathfrak{q}_{1}M_{1}\mathfrak{p}_{1}\) must be a straight line, and we must have \(\mathfrak{q}_{1}M_{1} = M_{1}\mathfrak{p}_{1}\). For \(M\) and \(M_{1}\) are corresponding points for both centers of similitude, and moreover \(\mathfrak{q}\) and \(\mathfrak{q}_{1}\) are corresponding points for the center of similitude \(A\), while \(\mathfrak{q}\) and \(\mathfrak{p}_{1}\) are corresponding points for the center of similitude \(I\). Thus both \(M_{1}\mathfrak{q}_{1}\) and \(M_{1}\mathfrak{p}_{1}\) are parallel to \(M\mathfrak{q}\) (\Go{en-I20-s11}{§ 11}, I), so \(\mathfrak{q}_{1}M_{1}\mathfrak{p}_{1}\) is a straight line, and \NFolio{S1}{488}we have
\[AM:AM_{1} = M\mathfrak{q}:M_{1}\mathfrak{q}_{1}\]
and
\[IM:IM_{1} = M\mathfrak{q}:M_{1}\mathfrak{p}_{1},\]
hence (I, \(c\))
\[M\mathfrak{q}:M_{1}\mathfrak{q}_{1} = M\mathfrak{q}:M_{1}\mathfrak{p}_{1}\]
and consequently
\[M_{1}\mathfrak{q}_{1} = M_{1}\mathfrak{p}_{1}.\]
Thus: ``\Sp{To any point taken as belonging to one of the circles, say the point \(\mathfrak{q}\) taken as belonging to the circle \(M\), there correspond, by virtue of the two centers of similitude \(A\), \(I\), two points for the other circle \(M_{1}\), namely \(\mathfrak{q}_{1}\), \(\mathfrak{p}_{1}\), which lie on one and the same diameter of that circle and are equally far from its center} (on opposite sides)\Sp{; and only the centers \(M\), \(M_{1}\) of the two circles have the property of being corresponding points for both centers of similitude at once.}''

From this, if, say, the circle \(M_{1}\) is drawn but the other is not, and the centers of similitude \(A\), \(I\) are given, it is easy to find, for any point \(\mathfrak{q}_{1}\) or \(\mathfrak{p}_{1}\) that we take as belonging to the first circle, the corresponding point for the second circle in the external and internal systems of similitude. To do this, draw the line \(\mathfrak{q}_{1}M_{1}\mathfrak{p}_{1}\), take the point \(\mathfrak{p}_{1}\) or \(\mathfrak{q}_{1}\) so that \(\mathfrak{q}_{1}M_{1} = M_{1}\mathfrak{p}_{1}\) (which is easily done on the assumption that the circle \(M_{1}\) is given), and draw the lines \(A\mathfrak{q}_{1}\), \(I\mathfrak{p}_{1}\). They will meet at the required point \(\mathfrak{q}\). If we also draw the lines \(A\mathfrak{p}_{1}\), \(I\mathfrak{q}_{1}\), they meet at a point \(\mathfrak{p}\) that also meets the requirement, and \(\mathfrak{q}M\mathfrak{p}\) is a straight line and \(\mathfrak{q}M = M\mathfrak{p}\). The points lying on the circumference of the circle are easiest to find, for in this case each diameter of the given circle supplies two equal segments at once, as, for example, in the \Sp{diameter \(\mathfrak{a}_{1}\mathfrak{b}_{1}\) the segments \(\mathfrak{a}_{1}M_{1}\) and \(M_{1}\mathfrak{b}_{1}\), from which the endpoints \(\mathfrak{a}\), \(\mathfrak{b}\) of the corresponding diameter in the other circle can immediately be found as just described.} This last construction is often used in the problems below (\Go{en-I20-s18}{§ 18}).

From the preceding theorem it is also easy to infer: ``\Sp{That to each line taken as belonging to one circle, for example any line \(G\) thought of as belonging to the circle \(M\), there correspond, for the two centers of similitude \(A\), \(I\), two distinct lines belonging to the circle \(M_{1}\),} \NFolio{S1}{489}\Sp{\(G_{1}\), \(H_{1}\), which are parallel to one another (since each is parallel to \(G\)) and equally far from the center \(M_{1}\).}'' ``If, in particular, the line \(G\) passes through the center \(M\) of the circle it belongs to, the two lines \(G_{1}\), \(H_{1}\) coincide and likewise pass through the center \(M_{1}\) of their circle;'' ``and if, finally, \(G\) coincides with the axis \(MM_{1}\), \(G_{1}\), \(H_{1}\) coincide with it.''\Fn{Of the great many applications that can be derived from the properties of the center of similitude, and that I will develop at length elsewhere, I want to sketch only one here, which brings out in a distinctive way the connection between certain remarkable points of the rectilinear triangle that are often considered, namely the following example: \NPar I. If in any triangle \(\mathfrak{abc}\) (\Go{en-fig-I20.15}{Fig. 15}) we join the vertices to the midpoints \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) of the opposite sides by straight lines \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\), these, as is well known, meet at one and the same point \(I\) and divide one another so that the segments of each are in the ratio \(2:1\); that is,
\[I\mathfrak{a}:I\mathfrak{a}_{1} = I\mathfrak{b}:I\mathfrak{b}_{1} = I\mathfrak{c}:I\mathfrak{c}_{1} = 2:1. \tag{1}\]
\NPar It follows that we may take the point \(I\) as the center of similitude (or point of projection) of a system of relation in which \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\) are corresponding points, so that \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) belong to one plane \(E\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) to the other plane \(E_{1}\); or, in a word, that the triangles \(\mathfrak{abc}\) and \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) are corresponding triangles, and that any two similarly situated points for these triangles are also similarly situated for the center of similitude \(I\). That is, they lie on a line with it and their distances from it are in the constant ratio \(2:1\) (\Go{en-I20-s11}{§ 11}). \NPar Suppose we now take it as known that the three perpendiculars \(\mathfrak{a}_{1}M\), \(\mathfrak{b}_{1}M\), \(\mathfrak{c}_{1}M\) erected on the sides of the first triangle \(\mathfrak{abc}\) at their midpoints \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) meet at a point \(M\), namely the center of the circle circumscribed about the triangle, and note that they are also perpendicular to the corresponding sides of the second triangle \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) (since each of these sides is parallel to its counterpart in the first triangle). Then if for a moment we take those perpendiculars as belonging to the triangle \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\), it follows at once from the center of similitude \(I\) that the three lines corresponding to them, that is, the lines through the vertices \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) of the first triangle parallel to those perpendiculars and thus perpendicular to the opposite sides of this triangle, \(\mathfrak{a}A\), \(\mathfrak{b}A\), \(\mathfrak{c}A\), also meet at a certain point \(A\). They meet, in fact, at the point corresponding to the point \(M\), so the three points \(M\), \(I\), \(A\) lie on a straight line (projecting ray), and
\[IA:IM = 2:1. \tag{2}\]
\NPar At the same time this consideration gives us, to begin with, the following well-known theorem in two ways: ``\Sp{That in a triangle} (\(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\), or \(\mathfrak{abc}\)) \Sp{the perpendiculars dropped from the vertices to the opposite sides} (\(\mathfrak{a}_{1}M\), \(\mathfrak{b}_{1}M\), \(\mathfrak{c}_{1}M\), or \(\mathfrak{a}A\), \(\mathfrak{b}A\), \(\mathfrak{c}A\)) \Sp{always meet at one and the same point (\(M\) or \(A\)).}'' \NPar It follows further, if we take the point \(M\) as belonging to the first plane \(E\), specifically as the center of the circle circumscribed about the triangle \(\mathfrak{abc}\), that the center \(M_{1}\) of the circle circumscribed about the triangle \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) corresponds to it. Consequently this latter point \(M_{1}\) must also lie on the projecting ray \(MIA\) just mentioned, and its position must be such that
\[IM:IM_{1} = 2:1. \tag{3}\]
\NPar From this ratio and the preceding one (2) it follows, as we see in the figure, that we also have
\[AM:AM_{1} = 2:1, \tag{4}\]
so the point \(A\) is plainly the external center of similitude of the two circles \(M\), \(M_{1}\). \NPar Thus we have the following theorem: \NPar ``\Sp{In any triangle \(\mathfrak{abc}\), the two points \(A\) and \(I\), of which the one, \(A\), is the point of intersection of the three altitudes and the other, \(I\), is the point of intersection of the three lines drawn from the vertices to the midpoints of the opposite sides, always lie on one and the same line with the centers \(M\) and \(M_{1}\) of the two circles, one circumscribed about the triangle and the other passing through the midpoints of its sides. The first two points are the centers of similitude of the two circles, so the four points named lie harmonically} (\Go{en-I20-s12}{§ 12}, I), \Sp{with both the first and the second pair being pairs of associated harmonic points; and further, the distances of the four points from one another are in the following particular ratio:}
\[IM_{1}:IM:AM_{1}:AM = 1:2:3:6.\text{“} \tag{5}\]
\NPar II. The circles \(M\), \(M_{1}\) and their centers of similitude \(A\), \(I\) immediately yield still more properties, for example the following: \NPar 1) The segments \(A\mathfrak{a}\), \(A\mathfrak{b}\), \(A\mathfrak{c}\) in \(E\) correspond, for the internal center of similitude \(I\), to the segments \(M\mathfrak{a}_{1}\), \(M\mathfrak{b}_{1}\), \(M\mathfrak{c}_{1}\) in \(E_{1}\); hence
\[A\mathfrak{a}:M\mathfrak{a}_{1} = A\mathfrak{b}:M\mathfrak{b}_{1} = A\mathfrak{c}:M\mathfrak{c}_{1} = 2:1.\]
\NPar 2) The points \(a_{1}\), \(b_{1}\), \(c_{1}\) at which the circle \(M_{1}\) cuts the rays \(A\mathfrak{a}\), \(A\mathfrak{b}\), \(A\mathfrak{c}\) are, by virtue of the external center of similitude \(A\), the midpoints of these rays, so that
\[A\mathfrak{a}:Aa_{1} = A\mathfrak{b}:Ab_{1} = A\mathfrak{c}:Ac_{1} = 2:1.\]
\NPar 3) If we denote the points where the circles \(M\) and \(M_{1}\) are cut by the three rays \(\mathfrak{aa}_{1}\), \(\mathfrak{bb}_{1}\), \(\mathfrak{cc}_{1}\) through their internal center of similitude \(I\) by \(\mathfrak{d}\) and \(\mathfrak{d}_{1}\), \(\mathfrak{e}\) and \(\mathfrak{e}_{1}\), \(\mathfrak{f}\) and \(\mathfrak{f}_{1}\), respectively, then
\[I\mathfrak{d}:I\mathfrak{d}_{1} = I\mathfrak{e}:I\mathfrak{e}_{1} = I\mathfrak{f}:I\mathfrak{f}_{1} = 2:1.\]
\NPar 4) Since the point \(M_{1}\) lies midway between \(M\) and \(A\) (I, 4), and since \(M\mathfrak{a}_{1}\) and \(A\alpha_{1}\) are perpendicular to \(\mathfrak{a}_{1}\alpha_{1}\), the circle \(M_{1}\) must also pass through \(\alpha_{1}\), since it passes through \(\mathfrak{a}_{1}\); it must likewise pass through \(\beta_{1}\) and \(\gamma_{1}\). Or the same thing follows from the fact that \(M_{1}\mathfrak{a}_{1}\) is parallel to \(M\mathfrak{a}\) by virtue of the center of similitude \(I\), and \(M_{1}a_{1}\) is also parallel to \(M\mathfrak{a}\) by virtue of the center of similitude \(A\), so that \(\mathfrak{a}_{1}M_{1}a_{1}\) is a diameter of the circle \(M_{1}\) and consequently \(\mathfrak{a}_{1}\alpha_{1}a_{1}\) is a right angle in a semicircle, etc. \NPar 5) So if the rays \(A\alpha_{1}\), \(A\beta_{1}\), \(A\gamma_{1}\) are extended until they cut the first circle \(M\) at \(\alpha\), \(\beta\), \(\gamma\), then by virtue of the center of similitude \(A\) we have
\[A\alpha:A\alpha_{1} = A\beta:A\beta_{1} = A\gamma:A\gamma_{1} = 2:1.\]
\NPar 6) From the circle \(M_{1}\) it follows further (4 and \Go{en-I20-s17}{§ 17}) that
\[\begin{aligned} \text{rectangle } \mathfrak{ab}_{1}\cdot \mathfrak{a}\beta_{1} &= \mathfrak{ac}_{1}\cdot \mathfrak{a}\gamma_{1},\\ \text{- } \mathfrak{ba}_{1}\cdot \mathfrak{b}\alpha_{1} &= \mathfrak{bc}_{1}\cdot \mathfrak{b}\gamma_{1}, \end{aligned}\]
and
\[\text{- } \mathfrak{ca}_{1}\cdot \mathfrak{c}\alpha_{1} = \mathfrak{cb}_{1}\cdot \mathfrak{c}\beta_{1}.\]
\NPar 7) From the center of similitude \(A\) it follows (\Go{en-I20-s17}{§ 17}) that
\[\begin{aligned} \text{rectangle } & A\mathfrak{a}\cdot A\alpha_{1} = A\mathfrak{b}\cdot A\beta_{1} = A\mathfrak{c}\cdot A\gamma_{1} =\\ \text{- } & A\alpha\cdot Aa_{1} = A\beta\cdot Ab_{1} = A\gamma\cdot Ac_{1}; \end{aligned}\]
and from the center of similitude \(I\) it follows that
\[\begin{aligned} \text{rectangle } & I\mathfrak{a}\cdot I\mathfrak{d}_{1} = I\mathfrak{b}\cdot I\mathfrak{e}_{1} = I\mathfrak{c}\cdot I\mathfrak{f}_{1} =\\ \text{- } & I\mathfrak{d}\cdot I\mathfrak{a}_{1} = I\mathfrak{e}\cdot I\mathfrak{b}_{1} = I\mathfrak{f}\cdot I\mathfrak{c}_{1}. \end{aligned}\]
\NPar It is easy to put these preceding propositions (1 to 7) into words in the usual way, as, for example, in the following proposition: \NPar ``\Sp{In any triangle \(\mathfrak{abc}\) the 12 points---namely, the three midpoints \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) of the sides, the three feet \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\) of the altitudes, the three midpoints \(a_{1}\), \(b_{1}\), \(c_{1}\) of the segments of the altitudes between their point of intersection \(A\) and the vertices of the triangle, and finally the three points \(\mathfrak{d}_{1}\), \(\mathfrak{e}_{1}\), \(\mathfrak{f}_{1}\) that lie on the lines drawn from the vertices through the midpoints of the opposite sides and are half as far from their common point of intersection \(I\) as the points \(\mathfrak{d}\), \(\mathfrak{e}\), \(\mathfrak{f}\) where those same lines cut the circumscribed circle \(M\), but do not lie on the same side of that point \(I\) as the latter points---always lie together on one and the same circle \(M_{1}\).}'' Etc. \NPar III. In view of the remark above (I) that similarly situated points for the triangles \(\mathfrak{abc}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) are also similarly situated for the center of similitude \(I\), we can add that if we picture the four circles each touching the three sides (or their extensions) of the triangle \(\mathfrak{abc}\), and likewise the four circles inscribed in the second triangle \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\), then the latter four correspond to the former four respectively. That is, in pairs these circles have the point \(I\) as their internal center of similitude, so their centers lie in pairs on rays through that point and their distances from it are in the ratio \(2:1\). Something similar holds for the triangles \(\mathfrak{abc}\) and \(a_{1}b_{1}c_{1}\) with respect to their center of similitude \(A\). --- The triangles \(a_{1}b_{1}c_{1}\) and \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) are equal, and \(M_{1}\) is their (internal) center of similitude, since \(\mathfrak{a}_{1}M_{1}a_{1}\) is a straight line and \(M_{1}\) is midway between \(\mathfrak{a}_{1}\) and \(a_{1}\). --- Etc. \NPar IV. ``\Sp{If we take any four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{g}\) on the circumference of a circle \(M\), they determine, taken three at a time, four triangles that have the point \(M\) in common as the center of their circumscribed circle, but have four different points of each kind, \(I\), \(M_{1}\), and \(A\). The four points of any one kind lie on a circle of their own. The radii of the three new circles are, respectively, \(\frac{1}{3}\), \(\frac{1}{2}\), \(\frac{1}{1}\) of the radius of the given circle \(M\), and their centers lie on a line with the center of the latter, at distances from it that are, in that order, in the ratio \(2:3:6\), so that the point \(M\) is the common center of similitude of the three new circles.}'' And further: ``\Sp{If we join each of the four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{g}\), say \(\mathfrak{g}\), to the point \(A\) that belongs to the other three} (that is, to the point of intersection of the altitudes of the triangle determined by the other three) \Sp{by a straight line, the four lines so drawn meet at one and the same point, and each is bisected by that point.}'' Etc. \NPar V. I have already indicated the most important of the preceding theorems elsewhere, namely in connection with the paper ``\emph{Développement d'une série de théorèmes relatifs aux sections coniques},''\Qm{38} in the \emph{Annales de Mathématiques, rédigé par \Name{Gergonne}, à Montpellier}\Qm{39}, vol. XIX, 1828 (cf. p. 189 of this edition). In the same place I also indicated the theorem ``\Sp{that the circle \(M_{1}\) touches all four circles that can be inscribed in the triangle \(\mathfrak{abc}\),}'' not knowing that it had already been made known by \Name{Feuerbach}. Professor \Name{Dove}, incidentally, has also derived the relation between the four points in I, 5, as well as property II, 4, in a simple way by relating the two triangles \(\mathfrak{abc}\), \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) directly to one another without using the center of similitude.}\Qt{38}{``Development of a Series of Theorems Relating to Conic Sections''}\Qt{39}{``Annals of Mathematics, edited by Gergonne, in Montpellier''}

\Figs{\OneFig{I20.15}{15}}
For what follows, it is convenient to give the elements considered here definite names. Namely, any two corresponding \NFolio{S1}{490}points, say \(\mathfrak{q}\) and \(\mathfrak{q}_{1}\), or \(\mathfrak{q}\) and \(\mathfrak{p}_{1}\), will in what follows be called ``\Sp{similarly situated points}'' for the two circles \(M\), \(M_{1}\) to which they belong. Likewise, two lines that correspond in one of the two systems of similitude will from now on be called ``\Sp{similarly situated lines}'' for the circles. Finally, every ray through one of the two centers of similitude \(A\) or \(I\) will be called a ``\Sp{ray of similitude}'' (or a ``\Sp{projecting ray}'') for the circles.

\NFolio{S1}{491}\Head{\SecKey{I20-s13}§ 13.}
I. Consider any three circles in a plane whose centers \(M_{1}\), \(M_{2}\), \(M_{3}\) (\Go{en-fig-I20.17}{Fig. 17}) do not lie on a line. Then every two of them have two centers of similitude, one external and one internal (\Go{en-I20-s12}{§ 12}). Let \(A_{3}\) and \(I_{3}\), \(A_{2}\) and \(I_{2}\), \(A_{1}\) and \(I_{1}\) be the centers of similitude of the pairs of circles \(M_{1}\) and \(M_{2}\), \(M_{1}\) and \(M_{3}\), \(M_{2}\) and \(M_{3}\), respectively. Of these six centers of similitude there are always four sets of three that lie on a line: the three external ones lie on a line, and each external one lies with the two internal ones not belonging to its pair of circles on a \NFolio{S1}{492}straight line. That is, \(A_{3}A_{2}A_{1}\), \(A_{3}I_{2}I_{1}\), \(A_{2}I_{1}I_{3}\), and \(A_{1}I_{2}I_{3}\) are each straight lines. For if, for example, we draw the line \(A_{3}A_{2}\), it is, by virtue of the points \(A_{3}\), \(A_{2}\), an external line of similitude both for the circles \(M_{1}\) and \(M_{2}\) and for \(M_{1}\) and \(M_{3}\). It must therefore also be an external line of similitude of the circles \(M_{2}\) and \(M_{3}\) and, as such, pass through their external center of similitude \(A_{1}\). Or, to see this more plainly, imagine drawing from the centers \(M_{1}\), \(M_{2}\), \(M_{3}\) of the circles, in any direction as far as the line \(A_{3}A_{2}\), the parallels \(M_{1}N_{1}\), \(M_{2}N_{2}\), \(M_{3}N_{3}\). By virtue \NFolio{S1}{493}of the centers of similitude \(A_{3}\) and \(A_{2}\), these are in the same ratios as the radii of the circles. Thus if these radii are denoted by \(R_{1}\), \(R_{2}\), \(R_{3}\), we have
\[\begin{aligned} M_{1}N_{1}:M_{2}N_{2} &= R_{1}:R_{2} \quad (\text{by virtue of } A_{3})\\ M_{1}N_{1}:M_{3}N_{3} &= R_{1}:R_{3} \quad (\text{by virtue of } A_{2}), \end{aligned}\]
and hence also
\[M_{2}N_{2}:M_{3}N_{3} = R_{2}:R_{3},\]
from which it follows (\Go{en-I20-s11}{§ 11}, IV) that the line \(N_{2}N_{3}\), or \(A_{3}A_{2}\), passes through the center of similitude \(A_{1}\) of the circles \(M_{2}\), \(M_{3}\).

\Figs{\OneFig{I20.17}{17}}
The other three cases follow in the same way. Thus:

1) ``\Sp{Of the six centers of similitude belonging to three arbitrary circles in a plane taken in pairs, four sets of three lie on a line: the three external ones lie on a line, and each external one lies on a line with the two internal ones not belonging to its pair of circles;}'' or, in other words: ``\Sp{the three circles have four common rays of similitude, one external and three internal}.''

2) If in particular the three circles all lie outside one another, their common tangents meet at their six centers of similitude (\Go{en-I20-s12}{§ 12}, I, 1), so the preceding theorem applies also to the points of intersection of the six pairs of tangents that the circles, taken in pairs, have in common.

3) If in particular one of the circles, say \(M_{3}\), touches the other two, the two points of contact are also \(a\)) either (\Go{en-I20-s12}{§ 12}, I, 2 and 4) the centers of similitude \(A_{1}\) and \(A_{2}\) or \(I_{1}\) and \(I_{2}\), or \(b\)) the centers of similitude \(A_{1}\) and \(I_{2}\) or \(A_{2}\) and \(I_{1}\), according as it touches them (\(a\)) in like manner or (\(b\)) in unlike manner (that is, in respect of external or internal contact). Hence we can also say (1): ``\Sp{If any two circles \(M_{1}\), \(M_{2}\) are touched by an arbitrary third circle \(M_{3}\), the two points of contact always lie on a straight line with the external (\(A_{3}\)) or internal (\(I_{3}\)) center of similitude of the two circles, according as the third circle touches these in like manner or in unlike manner.}''

4) If, further, two circles in particular are equal, say \(R_{1} = R_{3}\), their internal center of similitude \(I_{2}\) lies midway between their centers \(M_{1}\), \(M_{3}\), and their external center of similitude \(A_{2}\) is infinitely distant (\Go{en-I20-s12}{§ 12}, I, 7). The rays of similitude \(I_{1}I_{3}[A_{2}]\), \(A_{1}A_{3}[A_{2}]\) must therefore be parallel to the axis \(M_{1}M_{3}\). If all three circles become equal, the ray of similitude \(A_{1}A_{3}A_{2}\) recedes to infinity, and the three internal rays of similitude \(I_{1}I_{2}\), \(I_{2}I_{3}\), \(I_{3}I_{1}\) become parallel to the axes \(M_{1}M_{2}\), \(M_{2}M_{3}\), \(M_{3}M_{1}\).

II. Only one more remark will be added here about the three circles under consideration, concerning similarly situated points. If \NFolio{S1}{494}\(\mathfrak{q}_{1}\) and \(\mathfrak{q}_{2}\) are, say, any two similarly situated points for the circles \(M_{1}\) and \(M_{2}\) with respect to their external center of similitude \(A_{3}\), then the rays \(A_{2}\mathfrak{q}_{1}\) and \(A_{1}\mathfrak{q}_{2}\) will meet at the point \(\mathfrak{q}_{3}\) that corresponds to those two points with respect to the centers of similitude \(A_{2}\), \(A_{1}\). That is, \(\mathfrak{q}_{1}\) and \(\mathfrak{q}_{3}\), \(\mathfrak{q}_{2}\) and \(\mathfrak{q}_{3}\) are similarly situated points for the circles \(M_{1}\) and \(M_{3}\), \(M_{2}\) and \(M_{3}\), respectively. Likewise the rays \(I_{2}\mathfrak{q}_{1}\) and \(I_{1}\mathfrak{q}_{2}\) will meet at the point \(\mathfrak{p}_{3}\) that corresponds to the two points \(\mathfrak{q}_{1}\), \(\mathfrak{q}_{2}\) with respect to the centers of similitude \(I_{2}\), \(I_{1}\). The two points \(\mathfrak{q}_{3}\) and \(\mathfrak{p}_{3}\), however, will always lie on one diameter of the third circle \(M_{3}\) and be equally far from its center. It is easy to see from what precedes that these properties hold.

\Head{\SecKey{I20-s14}\HeadMark{I20-h2854}{III. On Power in Circles. A. On the Locus of Equal Powers. § 14}III. On Power in Circles.\NL A. On the Locus of Equal Powers.\NL § 14.}
If any two fixed points \(M\), \(M_{1}\) (\Go{en-fig-I20.16}{Fig. 16}) are given in a plane and we are to find the locus of the point \(N\) for which the difference of the squares of its distances from the two fixed points is a given quantity, say \(= u^{2}\), so that
\[MN^{2} - M_{1}N^{2} = u^{2},\]
the locus in question is plainly a line \(NQ\) perpendicular to the line \(MM_{1}\) determined by the two fixed points, and dividing it so that the difference of the squares of its segments is also equal to the given quantity. That is, we also have
\[MQ^{2} - M_{1}Q^{2} = u^{2}.\]
For if the point \(N\) satisfies the given condition and we drop the perpendicular \(NQ\) from it to the line \(MM_{1}\), the right-angled triangles \(NQM\) and \(NQM_{1}\) give
\[NM^{2} - QM^{2} = NM_{1}^{2} - QM_{1}^{2} = NQ^{2},\]
and hence
\[NM^{2} - NM_{1}^{2} = QM^{2} - QM_{1}^{2} = u^{2}.\]

\Figs{\OneFig{I20.16}{16}}
But the line \(MM_{1}\) can be divided at only a single point \(Q\) so that the difference of the squares of its segments, that is, \(QM^{2} - QM_{1}^{2}\), has a given value \(u^{2}\). Thus the perpendicular \(NQ\) always meets the line \(MM_{1}\) at the same fixed point \(Q\), and so the locus of \(N\) is a fixed line \(NQ\).

Whether the point \(Q\) lies between the two fixed points \(M\), \(M_{1}\) or beyond them depends on how the quantity \(u\) compares with the segment \(MM_{1}\), namely on whether \(u\) is smaller or larger than \(MM_{1}\).

\NFolio{S1}{495}\Head{\SecKey{I20-s15}§ 15.}
Imagine circles drawn about the points \(M\), \(M_{1}\) with arbitrary radii \(R\), \(R_{1}\), and suppose we want the locus of the point \(N\) in the special case in which the difference of the squares of its distances from those points equals the difference of the squares of the radii, so that
\[MN^{2} - M_{1}N^{2} = R^{2} - R_{1}^{2} = u^{2}.\]
If, in particular, the circles intersect, the sought locus line \(NQ\) must then be their common secant, that is, it will pass through their points of intersection. For if either of these two points is denoted by \(N\), then
\[MN = R \text{ and } M_{1}N = R_{1},\]
which plainly satisfies the condition set for \(N\).

But if the circles do not intersect, the locus line \(NQ\) meets neither of them. Rather, it lies either \Sp{between} or \Sp{beyond} the circles, according as they lie \Sp{outside} one another or \Sp{one inside the other}.

In general, the locus line \(NQ\) also has the following relation to the two circles:

\(a\)) ``\Sp{The tangents drawn from any point on it to the circles are equal;}'' and:

\(b\)) ``\Sp{The shortest chords drawn in the two circles through any point on it that lies inside the circles} (thus in the case where they intersect) \Sp{are equal.}'' And conversely:

\(c\)) ``\Sp{Every point with either of these two properties (\(a\)) or (\(b\)) lies on the locus line \(NQ\).}''

For imagine drawing a tangent to each circle from any point \(N\) of the locus line, denoting the points of contact by \(B\), \(B_{1}\), and then drawing the lines \(MN\), \(M_{1}N\) and the radii \(MB\), \(M_{1}B_{1}\). From the right-angled triangles \(MBN\) and \(M_{1}B_{1}N\) we have
\[NB^{2} = MN^{2} - MB^{2} = MN^{2} - R^{2}\]
and
\[NB_{1}^{2} = M_{1}N^{2} - M_{1}B_{1}^{2} = M_{1}N^{2} - R_{1}^{2}.\]
But by the equation above the differences on the right in these two equations are equal, so we must also have
\[NB^{2} = NB_{1}^{2},\]
or
\[NB = NB_{1},\]
that is, the tangents must be equal (\(a\)). The second case (\(b\)) is proved in the same way.

\NFolio{S1}{496}Because of this property, the locus line \(NQ\) is called ``\Sp{the line of equal powers},'' or, for its points outside the circles, ``\Sp{the line of equal tangents}'' of the two circles. For the underlying reasons for the first name, see the paper mentioned above (\Go{en-I20-s2}{§ 2}) (in \emph{Journ. f. Mathem.})\Fn{Cf. the note on \Go{en-f-S1-22}{p. 22} of this edition.}, where the subject is treated in a little more detail.

If in particular the circles touch, the line of equal powers is also their common tangent at their point of contact.

\Head{\SecKey{I20-s16}§ 16.}
If we take any three circles \(M_{1}\), \(M_{2}\), \(M_{3}\) in a plane whose centers do not lie on one straight line, then any two of them have a line of equal powers; let \(N_{3}Q_{3}\), \(N_{2}Q_{2}\), \(N_{1}Q_{1}\) be the lines of equal powers of the circles \(M_{1}\) and \(M_{2}\), \(M_{1}\) and \(M_{3}\), \(M_{2}\) and \(M_{3}\), respectively.

Consider the point \(\mathfrak{q}\) at which two of the three lines of equal powers, say the lines \(N_{3}Q_{3}\) and \(N_{2}Q_{2}\), intersect. Because it lies on the line \(N_{3}Q_{3}\), this point has equal powers with respect to the circles \(M_{1}\) and \(M_{2}\), and because it lies on the line \(N_{2}Q_{2}\), it has equal powers with respect to the circles \(M_{1}\) and \(M_{3}\). That is, if the point \(\mathfrak{q}\) lies outside the circles, then the tangents through it to the circles \(M_{1}\) and \(M_{2}\), and likewise to the circles \(M_{1}\) and \(M_{3}\), are equal, so that for the tangents we have \(\mathfrak{q}B_{1} = \mathfrak{q}B_{2}\) and \(\mathfrak{q}B_{1} = \mathfrak{q}B_{3}\); and if it lies inside the circles, then the shortest chords through it of the circles \(M_{1}\) and \(M_{2}\), and likewise of the circles \(M_{1}\) and \(M_{3}\), are equal. It therefore has equal powers with respect to the circles \(M_{2}\) and \(M_{3}\) as well (that is, the tangents or shortest chords of these circles through it are equal, namely, for the tangents, \(\mathfrak{q}B_{2} = \mathfrak{q}B_{3}\)), and consequently it lies on the third locus line \(N_{1}Q_{1}\), which belongs to these circles. This property gives the point \(\mathfrak{q}\) its name, ``\Sp{the point of equal powers of the three circles}.''

From this consideration we get the following theorems:

\(a\)) ``\Sp{The three lines of equal powers \(N_{3}Q_{3}\), \(N_{2}Q_{2}\), \(N_{1}Q_{1}\) that belong to any three circles in a plane taken in pairs always meet at a point \(\mathfrak{q}\), namely, the point of equal powers of all three circles.}'' And in particular:

\(b\)) ``\Sp{If three circles in a plane cut one another, the three secants (or chords) that they have in common when taken in pairs always meet at a point \(\mathfrak{q}\)} (\Go{en-I20-s15}{§ 15}).''

\NFolio{S1}{497}\(c\)) ``\Sp{If three circles in a plane touch one another, the tangents drawn to them at their points of contact meet at a point \(\mathfrak{q}\)}.''

If the three circles intersect at one point, that point is obviously also their point of equal powers \(\mathfrak{q}\).

\Head{\SecKey{I20-s17}\HeadMark{I20-h2876}{B. On Common Power. § 17}B. On Common Power.\NL § 17.}
I. From one of the two centers of similitude of two circles \(M\), \(M_{1}\) (\Go{en-fig-I20.18}{Fig. 18}), say from the external center of similitude \(A\), draw any straight line \(A\mathfrak{b}_{1}\) cutting the circles. Of the four points of intersection, two and two are similarly situated, namely, \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\) (\Go{en-I20-s12}{§ 12}, III). But the two points of intersection on one circle can be paired with those on the other in a different order as well, namely, \(\mathfrak{a}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{a}_{1}\); for now, each of these two pairs is to be called a pair of \Sp{dissimilarly situated points}. Now draw any second straight line \(A\mathfrak{d}_{1}\) through the same center of similitude \(A\), cutting the circles. It too contains two pairs of dissimilarly situated points, namely, \(\mathfrak{c}\) and \(\mathfrak{d}_{1}\), \(\mathfrak{d}\) and \(\mathfrak{c}_{1}\), and it is easy to show that each of these pairs of points lies on a circle with each pair of dissimilarly situated points on the first line. Thus each of the following sets of four points lies on a circle: \(\mathfrak{a}\), \(\mathfrak{b}_{1}\) and \(\mathfrak{c}\), \(\mathfrak{d}_{1}\); \(\mathfrak{a}\), \(\mathfrak{b}_{1}\) and \(\mathfrak{d}\), \(\mathfrak{c}_{1}\); \(\mathfrak{b}\), \(\mathfrak{a}_{1}\) and \(\mathfrak{c}\), \(\mathfrak{d}_{1}\); \(\mathfrak{b}\), \(\mathfrak{a}_{1}\) and \(\mathfrak{d}\), \(\mathfrak{c}_{1}\). The proof is as follows:

\Figs{\OneFig{I20.18}{18}}
Draw, for example, the chords \(\mathfrak{ac}\), \(\mathfrak{bd}\), \(\mathfrak{a}_{1}\mathfrak{c}_{1}\). The lines \(\mathfrak{ac}\) and \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), being corresponding or similarly situated lines, are parallel (\Go{en-I20-s11}{§ 11}, I and \Go{en-I20-s12}{§ 12}, III); hence the angles of the two quadrilaterals \(\mathfrak{abdc}\) and \(\mathfrak{a}_{1}\mathfrak{bdc}_{1}\) must be equal in pairs. Since the first quadrilateral is inscribed in a circle \(M\), the other must therefore also be inscribed in a circle; that is, the four points \(\mathfrak{a}_{1}\), \(\mathfrak{b}\), \(\mathfrak{d}\), \(\mathfrak{c}_{1}\) must lie on one and the same circle. Likewise, since the chords \(\mathfrak{bc}\) and \(\mathfrak{b}_{1}\mathfrak{c}_{1}\) are parallel as similarly situated lines, it follows that the quadrilateral \(\mathfrak{adc}_{1}\mathfrak{b}_{1}\) is inscribed in a circle; etc.

Since the four points \(\mathfrak{b}\), \(\mathfrak{d}\), \(\mathfrak{a}_{1}\), \(\mathfrak{c}_{1}\) lie on a circle, we have for the secants \(A\mathfrak{b}\), \(A\mathfrak{c}_{1}\), by a well-known theorem (the power of the point \(A\) with respect to the circle \(\mathfrak{ba}_{1}\mathfrak{dc}_{1}\); see the paper mentioned above (\Go{en-I20-s15}{§ 15}), § I, \Go{en-I20-s2}{No. 2})\Fn{Cf. \Go{en-f-S1-22}{p. 22} of this edition.}:
\[A\mathfrak{b}\cdot A\mathfrak{a}_{1} = A\mathfrak{d}\cdot A\mathfrak{c}_{1};\]
likewise, since \(\mathfrak{a}\), \(\mathfrak{d}\), \(\mathfrak{c}_{1}\), \(\mathfrak{b}_{1}\) lie on a circle, it follows that
\[A\mathfrak{a}\cdot A\mathfrak{b}_{1} = A\mathfrak{d}\cdot A\mathfrak{c}_{1};\]
\NFolio{S1}{498}and for similar reasons it follows that
\[A\mathfrak{a}\cdot A\mathfrak{b}_{1} = A\mathfrak{c}\cdot A\mathfrak{d}_{1}\]
and
\[A\mathfrak{b}\cdot A\mathfrak{a}_{1} = A\mathfrak{c}\cdot A\mathfrak{d}_{1};\]
putting these together, we have
\[A\mathfrak{a}\cdot A\mathfrak{b}_{1} = A\mathfrak{b}\cdot A\mathfrak{a}_{1} = A\mathfrak{c}\cdot A\mathfrak{d}_{1} = A\mathfrak{d}\cdot A\mathfrak{c}_{1}.\]

These equations always hold, whatever directions the lines \(A\mathfrak{b}_{1}\), \(A\mathfrak{d}_{1}\) take in cutting the circles, so that, for example, they hold all the while we turn the ray \(A\mathfrak{b}_{1}\) about the fixed center of similitude \(A\). Since a similar result holds for the internal center of similitude \(I\), we have the following theorem:

``\Sp{If from one of the two centers of similitude of any two circles \(M\), \(M_{1}\) we draw arbitrary rays cutting the circles, then any two pairs of dissimilarly situated points of intersection belonging to two different rays always lie on a circle;}'' and further: ``\Sp{the rectangle whose sides are the distances of any two dissimilarly situated points from the center of similitude in question has a constant area; that is, for all rays or for all pairs of points this rectangle has one and the same definite area.}''

This constant area of all the rectangles is called ``\Sp{the common power}'' of the circles \(M\), \(M_{1}\) with respect to the center of similitude in question, and specifically the ``\Sp{external}'' or ``\Sp{internal}'' common power, according as this center of similitude is the external one \(A\) or the internal one \(I\); and any two dissimilarly situated points that determine a rectangle, such as \(\mathfrak{a}\) and \(\mathfrak{b}_{1}\), are called ``\Sp{power-holding}'' points. (Two power-holding points need not, however, lie on the given circles themselves, but only on one ray, in such a way that the rectangle whose sides are their distances from the center of similitude has the definite constant area, and that they lie on the \Sp{same} side or on \Sp{opposite} sides of the center of similitude, according as it is \(A\) or \(I\).)

II. For the problems to come, it is important to point out the following as well.

Since the four points \(\mathfrak{b}\), \(\mathfrak{a}_{1}\), \(\mathfrak{d}\), \(\mathfrak{c}_{1}\) lie on a circle, the chords \(\mathfrak{bd}\) and \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), as common chords of this circle and the given circles \(M\) and \(M_{1}\), must meet at a point \(\mathfrak{q}\) on the common chord \(\mathfrak{rs}\) of the latter circles (\Go{en-I20-s16}{§ 16}, \(b\)). For similar reasons the chords (or secants) \(\mathfrak{ac}\) and \(\mathfrak{b}_{1}\mathfrak{d}_{1}\), \(\mathfrak{ad}\) and \(\mathfrak{b}_{1}\mathfrak{c}_{1}\), \(\mathfrak{bc}\) and \(\mathfrak{a}_{1}\mathfrak{d}_{1}\) must meet, pair by pair, on the common chord (or secant) \(\mathfrak{rs}\) of the given circles \(M\), \(M_{1}\). The corresponding result holds for the internal center of similitude \(I\). Thus:

\NFolio{S1}{499}``\Sp{Any two pairs of power-holding points that lie on the circles themselves} (but not on one and the same ray) \Sp{always determine two chords (or secants) in these circles that meet at a point on their common secant \(\mathfrak{rs}\).}''

\ShortRule
\Head{\SecKey{I20-s18}\HeadMark{I20-h2887}{Chapter Three. Solution of All Geometrical Problems with the Ruler When a Fixed Circle Is Given. § 18}Chapter Three.\NL Solution of All Geometrical Problems with the Ruler When a Fixed Circle Is Given.\NL § 18.}
I. The considerations in the two preceding chapters on the properties of figures now put us in a position to fulfill the real purpose of this work, namely, to meet the requirement: ``\Sp{to solve all geometrical problems using only the ruler when any fixed circle in the plane is given}.'' As was noted at the outset (\Go{en-I20-s1}{§ 1}), the main thing here is simply to solve the following eight problems. When the reasons why the constructions used to solve these problems are correct are contained in earlier theorems, I will indicate them briefly; when they consist of simple, generally known elementary theorems, I will pass over them in silence.

II. Let us assume, then, that an arbitrary circle already drawn in the plane is given, together with its center, which from now on will be denoted by \(M\), and that the only instrument we are allowed to use is the ruler, to draw straight lines between given points. If, however, we are allowed to take the points of intersection of the auxiliary circle \(M\) with any straight line as immediately given, the problems at hand can be solved as follows.

\Head{\HeadMark{I20-h2890}{First Problem}First Problem.}
``\Sp{Given any straight line, to draw a parallel to it through any point.}''

\(a\)) \Sp{If the given line passes through the center of the auxiliary circle, as does \(aMb\)} (\Go{en-fig-I20.19}{Fig. 19}). --- In this case we have three points on the line at once, namely, the two points \(a\) and \(b\) at which it cuts the circle and the center \(M\) of the circle. One of these points, namely \(M\), lies midway between the two \NFolio{S1}{500}others, so that with their help we can at once draw a parallel to \(ab\) through any point (\Go{en-I20-s6}{§ 6}, I).

\Figs{\OneFig{I20.19}{19}}
\(b\)) \Sp{If the given line cuts the auxiliary circle but does not pass through its center, as is the case with \(cd\).} --- Draw the diameters \(cMc_{1}\), \(dMd_{1}\) from the points of intersection \(c\), \(d\) through the center \(M\) of the circle. Their other endpoints \(c_{1}\), \(d_{1}\) determine a chord \(c_{1}d_{1}\) parallel to the given line \(cd\), and with its help the problem can be solved at once (\Go{en-I20-s6}{§ 6}, III).

\(c\)) \Sp{If the given line is in any position, as for example the line \(ef\).} --- 1. From an arbitrary point of the given line, say \(g\), draw the diameter \(abg\); through any point \(c\) on the circle draw the chord \(cde\) parallel to \(ab\) (\(a\)), then draw the diameters \(cMc_{1}\), \(dMd_{1}\) and through their endpoints \(c_{1}\), \(d_{1}\) the line \(d_{1}c_{1}f\). We then have three points \(e\), \(g\), \(f\) on the given line, one of which, \(g\), is obviously the same distance from the other two, so we can at once draw a parallel to this line through any point (\Go{en-I20-s6}{§ 6}, I). --- Or 2. From any two points \(h\), \(i\) of the given line draw the diameters \(hc_{1}c\), \(idd_{1}\) and through their endpoints the parallel chords \(cde\), \(d_{1}c_{1}f\), which meet the line at \(e\), \(f\). From these points draw the diameters \(eMe_{1}\), \(fMf_{1}\), which cut those chords at \(e_{1}\), \(f_{1}\). The line \(e_{1}f_{1}\) will then be parallel to the given line \(ef\), and we can at once draw a parallel to the latter through any point (\Go{en-I20-s6}{§ 6}, III).

\Sp{Note.} 1) The third case (\(c\)) is general: it includes both the preceding cases as well as the special case in which the given line touches the circle.

2) If parallels to several given lines are to be drawn through given points, the most convenient procedure is to draw any diameter \(ab\) and then two chords \(cd\), \(c_{1}d_{1}\) equidistant from it and parallel to it. For these three parallels then obviously determine on any line (unless it happens to be parallel to them) three points, such as \(e\), \(g\) and \(f\), one of which, \(g\), lies midway between the other two.

\Head{\HeadMark{I20-h2897}{Second Problem}Second Problem.}
``\Sp{If any finite segment on a straight line is given, then a) find another segment that is a given multiple of it; or b) divide the given segment into any given number of equal parts; or finally c) find another segment that has any given rational ratio to the given one.}''

\NFolio{S1}{501}Draw any parallel to the given line (First Problem), and the proposed problem can be solved at once by following \Go{en-I20-s6}{§ 6}, IV.

\Head{\HeadMark{I20-h2900}{Third Problem}Third Problem.}
``\Sp{To draw through any given point a straight line perpendicular to a given straight line.}''

\Head{\HeadMark{I20-h2902}{A. Using Parallels}A. Using Parallels.}
a. \Sp{If the given line is any diameter of the auxiliary circle, say \(ab\)} (\Go{en-fig-I20.19}{Fig. 19}). --- Draw any chord \(cd\) parallel to the given diameter \(ab\) (\Go{en-I20-s6}{§ 6}, I), then draw the diameter \(dMd_{1}\) and next the chord \(cd_{1}\). This chord will be perpendicular to the given diameter \(ab\) and will be bisected by it at the point \(k\); we therefore need only draw a parallel to the chord \(ckd_{1}\) through the given point (\Go{en-I20-s6}{§ 6}, I) to solve the problem at once.

To find in particular the diameter perpendicular to the given diameter \(ab\), imagine the lines \(ac\), \(bd\) drawn (after first drawing \(cd\) parallel to \(ab\)), and draw a straight line through their point of intersection and the center \(M\). This is the required diameter; the lines \(ad_{1}\), \(bc_{1}\) likewise meet on the diameter sought.

b. \Sp{If the given line cuts the auxiliary circle, as does \(cd\).} --- Draw the diameters \(cc_{1}\), \(dd_{1}\) and then the chords \(cd_{1}\), \(dc_{1}\). The latter will be perpendicular to the given line \(cd\) and hence parallel to each other; the problem is therefore solved by drawing a parallel to these chords through the given point in each case (\Go{en-I20-s6}{§ 6}, III).

c. \Sp{If the given line does not cut the auxiliary circle, as is the case with \(ef\).} --- Draw any chord parallel to the given line \(ef\) (Problem 1), say \(dc_{1}\), then draw the diameters \(dd_{1}\), \(c_{1}c\) and next the chords \(cd\), \(d_{1}c_{1}\). These are perpendicular to the chord \(dc_{1}\) and so also to the given line \(ef\), and are therefore parallel to each other. Thus the problem is solved at once by drawing a parallel to the chords \(cd\), \(d_{1}c_{1}\) through the given point (\Go{en-I20-s6}{§ 6}, III).

As is easy to see, in all three cases (a), (b), (c) the given point can lie anywhere, on the given line itself or off it.

\Head{\HeadMark{I20-h2908}{B. Using Harmonic Properties}B. Using Harmonic Properties.}
a. \Sp{If the given line is a diameter of the auxiliary circle, say \(ab\)} (\Go{en-fig-I20.20}{Fig. 20}). --- \(\alpha\). Let the given point lie outside \NFolio{S1}{502}the auxiliary circle, as does \(p\). Through the point \(p\) and the endpoints of the diameter \(ab\), draw the lines \(pa\), \(pb\), which cut the circle a second time at \(c\), \(d\), and draw the lines \(ad\), \(cb\), which intersect at a point \(p_{1}\). The line \(pp_{1}\) will be the one required. For since \(acb\) and \(adb\) are right angles, \(p_{1}c\) and \(pd\) are two perpendiculars drawn from the vertices of the triangle \(pap_{1}\) to the opposite sides, and hence \(ab\) must be the perpendicular drawn from the third vertex to the opposite side, since all three perpendiculars must meet at one and the same point \(b\). The proof also follows from harmonic properties: for this we need only draw the line \(csd\) as well (\Go{en-I20-s10}{§ 10}). If, in particular, the given point lies on the given diameter, as does \(r\), draw through it any line \(ref\) cutting the circle. Then draw the lines \(ae\) and \(bf\), \(af\) and \(be\), which meet at the points \(q\), \(q_{1}\), and through these draw the line \(qq_{1}\), which meets the given diameter \(ab\) at \(s\). Draw any secant \(csd\) through this point \(s\), then draw the lines \(ac\) and \(db\), \(ad\) and \(cb\), which meet at \(p\), \(p_{1}\), and finally draw the line \(pp_{1}\); this line will solve the problem. The correctness of this construction follows from \Go{en-I20-s10}{§ 10}, III and IV: note that \(sqq_{1}\) is the harmonic of the point \(r\) and \(prp_{1}\) the harmonic of the point \(s\), etc. --- \(\beta\). Let the given point lie inside the auxiliary circle, as does \(q\). Draw the lines \(aq\), \(bq\), which cut the circle at \(e\), \(f\), and then the lines \(af\), \(be\), which meet at \(q_{1}\); the line \(qq_{1}\) is the one required. If \(s\) is the given point, draw any chord \(csd\) through it and then the lines \(ac\) and \(db\), \(ad\) and \(cb\), which meet at \(p\), \(p_{1}\). Next draw the line \(pp_{1}\), which meets the diameter \(ab\) at \(r\), draw any secant \(ref\) through this point, and then draw the lines \(ae\) and \(bf\), \(af\) and \(be\), which meet at \(q\), \(q_{1}\). The line \(qq_{1}\) will satisfy the requirement; that is, it will be perpendicular to the given diameter \(ab\) at the given point \(s\). The reasons are much the same as before (\(\alpha\)).

\Figs{\OneFig{I20.20}{20}}
b. \Sp{If the given line is in any position, say \(pp_{1}\) (or \(qq_{1}\)).} --- Find its harmonic pole \(s\) (or \(r\)) with respect to the auxiliary circle (\Go{en-I20-s10}{§ 10}, IV) and draw the diameter \(Ms\) (or \(Mr\)) through it. This diameter is perpendicular to the given line \(pp_{1}\) (or \(qq_{1}\)) at the point \(r\) (or \(s\)). Next find the harmonic \(xy\) of this point \(r\), then draw \(yMz\) and next \(az\), \(bx\), which intersect at \(v\). The diameter \(vM\) will be parallel to the given line \(pp_{1}\) (or \(qq_{1}\)), and to solve the problem we need only drop a perpendicular to it from the given point, as in (a). For the line \(qq_{1}\) the solution is a little simpler, as is easy to see.

\NFolio{S1}{503}\Head{\HeadMark{I20-h2911}{Fourth Problem}Fourth Problem.}
``\Sp{To draw through a given point a straight line that makes with a given straight line an angle equal to a given angle.}''

Let \(AmC\) (\Go{en-fig-I20.21}{Fig. 21}) be the given angle, \(EF\) the given line, and say \(p\) the given point. --- Draw the diameters \(ab\), \(cd\) parallel to the sides of the angle (Problem 1), so that for the angles we have \(aMc = AmC\), and draw the diameter \(ef\) parallel to the given line \(EF\). Then draw the chord \(ce\) and through \(a\) the chord \(ag\) parallel to it, and next the diameter \(gh\). For the arcs we now have \(ac = ge\), and hence for the angles \(gMe = aMc = AmC\). Finally, then, draw through the given point \(p\) a parallel \(pq\) to the diameter \(gMh\) (\Go{en-I20-s6}{§ 6}, I); the angle \(pqE\) (\(= gMe = AmC\)) will be the required angle. If we drew the chord \(ae\) instead of \(ce\), an\(\mathrm{d}\) through \(c\) a chord parallel to it, etc., we would get the other angle, which also solves the problem and would face toward \(F\) instead of toward \(E\).

\Figs{\OneFig{I20.21}{21}}
The problem is solved in the same way if, in particular, the given point lies on the given line \(EF\) itself, as does \(q\); that is, if the usual problem is set: ``On a given straight line \(EF\), at a given point \(q\), to construct an angle equal to an angle \(AmC\) given in magnitude and position.''

\Head{\HeadMark{I20-h2915}{Fifth Problem}Fifth Problem.}
``\Sp{Given an angle, a) to bisect it, or b) to multiply it as many times as desired.}''

\Sp{Case a.} Let \(AmC\) (\Go{en-fig-I20.21}{Fig. 21}) be the given angle. --- Draw the diameters \(ab\), \(cd\) parallel to the sides \(mA\), \(mC\) of the angle, so that for the angles we have \(aMc = AmC\). Then draw the chord \(ad\) (or \(cb\)) and through the vertex of the given angle the line \(mn\) parallel to \(ad\) (or \(cb\)). The line \(mn\) will bisect the angle \(AmC\).

\Sp{Case b.} This case can be dealt with by means of the third problem, following \Go{en-I20-s9}{§ 9}. It could also be done here in another way, but I will leave that aside, since it does not seem particularly important to me.

\Head{\HeadMark{I20-h2919}{Sixth Problem}Sixth Problem.}
``\Sp{To lay off from a given point a straight line equal to a straight line given in length and position.}''

Let \(M_{1}a_{1}\) (\Go{en-fig-I20.22}{Fig. 22}) be the given straight line, and say \(M_{2}\) the given point. If many straight lines equal to the given segment \(M_{1}a_{1}\) are to be laid off from the point \(M_{2}\) at once, the following procedure seems the most suitable. To make it easier to understand, \NFolio{S1}{504}note first that the endpoints of all the straight lines that solve the problem obviously lie on a circle \(M_{2}\) whose radius equals the given segment \(M_{1}a_{1}\). This suggests taking the point \(M_{2}\) and one endpoint of the given line, say \(M_{1}\), as the centers of two equal circles, each with radius equal to the given segment \(M_{1}a_{1}\), and then looking to the relations of the three circles \(M\), \(M_{1}\), \(M_{2}\) to one another, and in particular to their centers of similitude, for the means to solve the proposed problem. To this end, let \(A_{2}\) and \(I_{2}\), \(A_{1}\) and \(I_{1}\), \(A\) and \(I\) stand respectively for the centers of similitude of the pairs of circles \(M\) and \(M_{1}\), \(M\) and \(M_{2}\), \(M_{1}\) and \(M_{2}\). Since the circles \(M_{1}\), \(M_{2}\) are equal, their internal center of similitude \(I\) lies midway between their centers \(M_{1}\), \(M_{2}\), and their external center of similitude \(A\) is infinitely distant (\Go{en-I20-s12}{§ 12}, I, 7); hence the rays of similitude \(A_{1}A_{2}[A]\), \(I_{2}I_{1}[A]\) must be parallel to the axis \(M_{1}M_{2}\) (\Go{en-I20-s13}{§ 13}, I, 4). The proposed problem can accordingly be solved as follows:

\Figs{\OneFig{I20.22}{22}}
Draw the lines \(MM_{1}\), \(MM_{2}\) and \(M_{1}M_{2}\); next draw the diameter \(ab\) parallel to the given line \(M_{1}a_{1}\), and then the lines \(a_{1}a\), \(a_{1}b\), which cut \(M_{1}M\) at \(A_{2}\), \(I_{2}\). Then through the point \(A_{2}\) draw the line \(A_{2}A_{1}\) parallel to \(M_{2}M_{1}\), meeting \(M_{2}M\) at \(A_{1}\). Next draw the line \(A_{1}I_{2}\), which meets \(M_{1}M_{2}\) at \(I\), and finally the line \(IA_{2}\), which cuts \(MM_{2}\) at \(I_{1}\)\Fn{To find the points \(A_{1}\), \(I_{1}\), we can also follow the preliminaries above and, instead of drawing the line \(A_{2}A_{1}\) through \(A_{2}\), draw the line \(I_{2}I_{1}\) through \(I_{2}\) parallel to \(M_{2}M_{1}\). The line \(A_{2}I_{1}\) then gives us the point \(I\) at once, and the line \(II_{2}\) gives us the point \(A_{1}\); or, as a third way, we can first find the midpoint \(I\) of the line \(M_{1}M_{2}\) (Problem 2) and then use the lines \(II_{2}\), \(IA_{2}\) to find the points \(A_{1}\), \(I_{1}\).}. The points \(A_{1}\), \(I_{1}\) are then the centers of similitude of two circles \(M\), \(M_{2}\), of which the latter has the given segment \(M_{1}a_{1}\) for its radius.

With these preliminaries it is now easy to lay off from the point \(M_{2}\) as many straight lines as we like equal to the given segment \(M_{1}a_{1}\). For if we draw any diameter in the auxiliary circle, for example \(ab\) (which need not, however, be parallel to \(M_{1}a_{1}\)), and join its endpoints \(a\), \(b\) to the points \(A_{1}\), \(I_{1}\) by the lines \(A_{1}a\) and \(bI_{1}\), \(A_{1}b\) and \(aI_{1}\), these intersect in two points \(a_{2}\), \(b_{2}\), each at the given distance \(M_{1}a_{1}\) from the given point \(M_{2}\), and the three points \(a_{2}\), \(M_{2}\), \(b_{2}\) lie on one straight line (\Go{en-I20-s12}{§ 12}, III).

If, however, the direction of the straight line to be laid off is given---if, for example, a line through \(M_{2}\) on which it is to lie is given, or \NFolio{S1}{505}if any line to which it is to be parallel is given---we must first draw the diameter of the auxiliary circle \(M\) parallel to this line (Problem 1) and then proceed as before.

\Head{\HeadMark{I20-h2925}{Seventh Problem}Seventh Problem.}
``\Sp{To find the points of intersection of a given straight line and a circle given in size and position (but not already drawn).}''

Let \(G_{1}\) (\Go{en-fig-I20.23}{Fig. 23}) be the given straight line, \(M_{1}\) the center of the given circle, and, say, \(M_{1}a_{1}\) its radius.

\Figs{\OneFig{I20.23}{23}}
The proposed problem can be solved by constructing the centers of similitude \(A\), \(I\) of the two circles \(M\), \(M_{1}\), and then finding the line \(G\) whose position relative to the auxiliary circle \(M\) is similar, with respect to one or the other center of similitude, to that of the given line \(G_{1}\) relative to the circle \(M_{1}\). For then the points of intersection \(g\), \(h\) of the former (\(G\) and \(M\)) must correspond to the points of intersection \(g_{1}\), \(h_{1}\) of the latter (\(G_{1}\) and \(M_{1}\)), or be similarly situated to them, so that these (\(g_{1}\), \(h_{1}\)) can be found at once from those (\(g\), \(h\)). Here is how to do all this:

Draw the diameter \(ab\) parallel to the given radius \(M_{1}a_{1}\), and draw the axis \(MM_{1}\) and the lines \(a_{1}a\), \(a_{1}b\), which cut the axis at the centers of similitude \(A\), \(I\) (\Go{en-I20-s12}{§ 12}, I). Extend the radius \(a_{1}M_{1}\) until it meets the given line \(G_{1}\) at \(c_{1}\), then draw the ray \(Ac_{1}\), which meets the diameter \(ab\) at \(c\). The points \(c\) and \(c_{1}\) are thus similarly situated with respect to the external center of similitude \(A\) (because \(aM\), \(a_{1}M_{1}\) are similarly situated lines (\Go{en-I20-s11}{§ 11})). Next draw any diameter \(de\) in the auxiliary circle, draw the lines \(Ae\), \(dI\), which meet at \(e_{1}\) (or the lines \(Ad\), \(eI\), which meet at \(d_{1}\)), and draw the diameter \(e_{1}M_{1}\) (or \(d_{1}M_{1}\)), which corresponds to the diameter \(de\) and is therefore parallel to it, and which cuts the line \(G_{1}\) at \(f_{1}\). Finally draw the ray \(Af_{1}\), which meets the diameter \(de\) at \(f\). The points \(f\) and \(f_{1}\) are likewise similarly situated with respect to the center of similitude \(A\). Hence the lines \(cf\), \(c_{1}f_{1}\), or \(G\), \(G_{1}\), are similarly situated with respect to the center of similitude \(A\) (\Go{en-I20-s11}{§ 11}, I), as are the points \(g\) and \(g_{1}\), \(h\) and \(h_{1}\) at which they cut their respective circles \(M\), \(M_{1}\). So draw the line \(cf\), which cuts the circle \(M\) at \(g\), \(h\), and then draw the rays \(Ag\), \(Ah\). These meet the given line \(G_{1}\) at the points \(g_{1}\), \(h_{1}\) required by the problem.

\Sp{Note.} 1. There are three possible cases for the relative position of the circle \(M\) and the line \(G\): either 1) they cut each other at two points, or 2) they touch at one point, \NFolio{S1}{506}or 3) they do not meet at all. In each of these three cases, the same obviously holds for the relative position of the given circle \(M_{1}\) and the given line \(G_{1}\).

2. If the radius \(M_{1}a_{1}\) happened to be parallel to the given line \(G_{1}\), the point \(c_{1}\) would be infinitely distant, and it would then be more convenient to use another point in its place in the construction, one found and used in the same way as the point \(f_{1}\). In field applications, for convenience one would use another point even if the point \(c_{1}\) were merely very far away, that is, even if the lines \(a_{1}M_{1}\) and \(G_{1}\) simply formed a very acute angle.

3. Just as we used the external center of similitude \(A\) to construct the line \(G\), or chord \(gh\), needed to solve the problem, so we can use the internal center of similitude \(I\) to draw a line \(H\) that corresponds to the given line \(G_{1}\) with respect to it. Then two rays through \(I\) (and through the points of intersection of the line \(H\) and the auxiliary circle \(M\), which are the other endpoints of the diameters of the circle \(M\) through \(g\), \(h\) (\Go{en-I20-s12}{§ 12}, III)) give the same required points \(g_{1}\), \(h_{1}\) as before. So if obstacles arose in a practical case, in the field, for example---if the given line \(G_{1}\) were not accessible everywhere, say, but were given only by two points, such as \(c_{1}\) and \(f_{1}\), placed so that one could not see from one to the other---we would use both centers of similitude \(A\) and \(I\) at once in the way described, to find each of the two required points \(g_{1}\), \(h_{1}\) as the intersection of two rays, one through \(A\) and the other through \(I\). In this case, however, the procedure would have to be changed a little. We would first draw the diameters \(c_{1}M_{1}\), \(f_{1}M_{1}\) through the given points \(c_{1}\), \(f_{1}\), then draw the diameters \(ab\), \(de\) parallel to them, and from there on everything would be as before.

4. If the given radius \(M_{1}a_{1}\) happened to lie on the axis \(MM_{1}\), if it were \(M_{1}k_{1}\), for example, how would we proceed in solving the problem? A similar special case can arise in the preceding problem, namely, when the segment \(M_{1}a_{1}\) given there lies on the line of a diameter of the auxiliary circle \(M\), and something similar can also happen in the next problem (Problem 8). The solution of these special cases is left as an exercise for those who enjoy such things.

\Head{\HeadMark{I20-h2934}{Eighth Problem}Eighth Problem.}
``\Sp{To find the points of intersection of two given circles.}''

\NFolio{S1}{507}\Sp{First Case.} If one circle is already drawn, namely, if it is the auxiliary circle \(M\) itself, and the other is given only in size and position. Suppose, for example, that \(M_{1}\) (\Go{en-fig-I20.18}{Fig. 18}) is the center and \(M_{1}\mathfrak{b}_{1}\) is the given radius of the second circle.

To solve this case, we obviously need to find the common secant of the two circles, since it then gives the required points \(\mathfrak{r}\), \(\mathfrak{s}\) directly on the auxiliary circle. By \Go{en-I20-s17}{§ 17}, this can be done, among other ways, as follows:

In the auxiliary circle \(M\), draw the diameter \(\mathfrak{bc}\) parallel to the given radius \(M_{1}\mathfrak{b}_{1}\), and draw the axis \(MM_{1}\) and the lines \(\mathfrak{b}_{1}\mathfrak{b}\), \(\mathfrak{b}_{1}\mathfrak{c}\), which meet this axis at the centers of similitude \(A\), \(I\) and cut the circle \(M\) a second time at \(\mathfrak{a}\), \(\mathfrak{e}\). Next draw the ray \(A\mathfrak{c}\), which meets the circle \(M\) a second time at \(\mathfrak{d}\) and the extended radius \(\mathfrak{b}_{1}M_{1}\) at \(\mathfrak{c}_{1}\), the latter point also lying on the circle \(M_{1}\). Then draw the diameter \(\mathfrak{af}\) and next the line \(\mathfrak{f}I\), which meets the ray \(A\mathfrak{b}_{1}\) at the point \(\mathfrak{a}_{1}\), which also lies on the circle \(M_{1}\) (\Go{en-I20-s12}{§ 12}, III). Then the two points \(\mathfrak{a}\) and \(\mathfrak{b}_{1}\), and likewise \(\mathfrak{b}\) and \(\mathfrak{a}_{1}\), and \(\mathfrak{d}\) and \(\mathfrak{c}_{1}\), are power-holding points with respect to the center of similitude \(A\) (\Go{en-I20-s17}{§ 17}, I). So draw the two pairs of chords \(\mathfrak{ad}\) and \(\mathfrak{b}_{1}\mathfrak{c}_{1}\) (the latter extended), \(\mathfrak{bd}\) and \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), which meet at \(\mathfrak{p}\), \(\mathfrak{q}\), and finally draw the line \(\mathfrak{pq}\). This is the common secant of the given circles (\Go{en-I20-s17}{§ 17}, II) and cuts the auxiliary circle \(M\) at the points \(\mathfrak{r}\), \(\mathfrak{s}\) required by the problem.

\Sp{Note.} 1. If, besides the restrictions already placed on the means available, we were required to use no point of the circle \(M_{1}\) other than the point \(\mathfrak{b}_{1}\) (and the center \(M_{1}\)), perhaps because of some obstacle, the problem could also be solved using the other circle \(M\) alone, as follows. After finding the centers of similitude \(A\), \(I\) and the points of intersection \(\mathfrak{a}\), \(\mathfrak{e}\) by means of the lines \(\mathfrak{b}_{1}\mathfrak{b}\), \(\mathfrak{b}_{1}\mathfrak{c}\) in the same way as before, we would use the ray \(A\mathfrak{c}\) to find the point \(\mathfrak{d}\) and the ray \(\mathfrak{b}I\) to find the point \(\mathfrak{g}\); then the chords \(\mathfrak{ad}\) and \(\mathfrak{eg}\) would give the point \(\mathfrak{p}\) and the chords \(\mathfrak{ag}\) and \(\mathfrak{de}\) the point \(\mathfrak{t}\). These points \(\mathfrak{p}\), \(\mathfrak{t}\) would lie on the common secant \(\mathfrak{rs}\) of the two given circles \(M\), \(M_{1}\). It is easy to find the reasons why this procedure is correct (Chapter Two).

2. If the line \(\mathfrak{pq}\) thus found only touches the circle \(M\), or does not meet it at all, this shows that the circle \(M_{1}\) likewise touches it, or does not meet it at all.

\Sp{Second Case.} If the two circles are given only in size and position. Let \(M_{1}\), \(M_{2}\) (\Go{en-fig-I20.24}{Fig. 24}) be the centers and, say, \(M_{1}a_{1}\), \(M_{2}c_{2}\) the radii of the two given circles.

\Figs{\OneFig{I20.24}{24}}
\NFolio{S1}{508}This case can be solved, among other ways, by constructing the common secant of the two given circles and then finding the points of intersection of this secant and one of the two circles. Here is one way to do it:

In the auxiliary circle \(M\), draw the diameters \(ab\), \(cd\) parallel to the given radii \(M_{1}a_{1}\), \(M_{2}c_{2}\) and find at once the centers of similitude \(A_{2}\) and \(I_{2}\), \(A_{1}\) and \(I_{1}\) of the pairs of circles \(M\) and \(M_{1}\), \(M\) and \(M_{2}\). Then use the centers of similitude \(A_{2}\) and \(I_{2}\) to construct the diameter \(c_{1}d_{1}\) of the circle \(M_{1}\) parallel to \(cd\) and hence also to \(c_{2}M_{2}\) (\Go{en-I20-s12}{§ 12}, III), and in the same way find the second endpoint \(d_{2}\) of the diameter \(c_{2}M_{2}\). Then draw the lines \(c_{2}c_{1}\), \(d_{1}d_{2}\), which cut the radius \(a_{1}M_{1}\) at \(e_{1}\), \(f_{1}\), and draw the rays \(A_{2}e_{1}\), \(A_{2}f_{1}\), which meet the diameter \(aMb\) at \(e\), \(f\). Here \(e\) and \(e_{1}\), \(f\) and \(f_{1}\) are similarly situated points for the circles \(M\), \(M_{1}\) with respect to the center of similitude \(A_{2}\). Next draw the lines \(ce\), \(df\), which cut the auxiliary circle \(M\) (a second time) at \(g\), \(h\), and then draw the rays \(A_{2}g\) and \(A_{2}h\), \(A_{1}g\) and \(A_{1}h\). The first ray of each pair meets the line \(c_{2}c_{1}\), at \(g_{1}\) and \(g_{2}\) respectively, and the second meets the line \(d_{1}d_{2}\), at \(h_{1}\) and \(h_{2}\) respectively. These points also lie on the circles \(M_{1}\), \(M_{2}\), and \(c_{1}\) and \(g_{2}\), \(g_{1}\) and \(c_{2}\), \(d_{1}\) and \(h_{2}\), and \(h_{1}\) and \(d_{2}\) are all pairs of power-holding points of these circles with respect to their external center of similitude (\(A\)). Now imagine the chords (\(g_{1}h_{1}\)), (\(g_{2}h_{2}\)) drawn (to avoid crowding the figure, these and several of the following lines have not actually been drawn), denote the points at which they cut the diameters \(c_{2}d_{2}\), \(c_{1}d_{1}\) respectively by \(\mathfrak{p}\), \(\mathfrak{q}\), and finally draw the line (\(\mathfrak{pq}\)). This is the common secant of the circles \(M_{1}\), \(M_{2}\) (\Go{en-I20-s17}{§ 17}, II), and the proposed problem has thus been reduced to the preceding one (Problem 7), since all that now remains is to find the points of intersection of the line (\(\mathfrak{pq}\)) and one of the two circles, say the circle \(M_{1}\). This, however, is very easy to do with the auxiliary lines we already have. Draw the rays (\(A_{2}\mathfrak{p}\)), (\(A_{2}\mathfrak{q}\)), and call the points at which they meet the chord (\(gh\)) and the diameter \(cd\) respectively (\(p\)), (\(q\)). Then draw the line (\(pq\)), call the points at which it cuts the auxiliary circle \(M\) (\(r\)), (\(s\)), and finally draw the rays (\(A_{2}r\)), (\(A_{2}s\)). These meet the line (\(\mathfrak{pq}\)) at the points \(\mathfrak{r}\), \(\mathfrak{s}\) that solve the problem.

I pass over several other ways of solving this problem here, since none is simpler than the one just completed. One, for example, is to find the lines of equal powers (or common secants) of the pairs of circles \(M\) and \(M_{1}\), \(M\) and \(M_{2}\) (First Case) and from their point of intersection (\(\mathfrak{q}\)) drop a \NFolio{S1}{509}perpendicular to the axis \(M_{1}M_{2}\). This perpendicular is then the common secant of the circles \(M_{1}\), \(M_{2}\), etc.

\Head{\SecKey{I20-s19}\HeadMark{I20-h2945}{§ 19. Concluding Remark}§ 19.\NL Concluding Remark.}
It is easy to see that all geometrical problems, taken in the narrower sense, can now indeed be tackled with the help of the preceding eight problems (\Go{en-I20-s18}{§ 18}); that is, however involved they may seem, their solution consists in combining and repeating, to a greater or lesser extent, the constructions given for these eight problems. We can therefore now count the purpose of this work as achieved. That this is possible rests chiefly on the \Sp{seventh} and \Sp{eighth} problems above, for, as was noted at the outset, in ordinary geometry most problems, and the hardest ones, are solved by these two alone. If, however, we really wanted to solve all geometrical problems by the present method, and to do so in the simplest possible way, then naturally, in composite constructions, we should not follow step by step the procedure ordinarily used when both instruments, the compasses and the ruler, may be used freely. Instead, we should aim to make the solutions as simple and convenient as possible for the means allowed here. In this respect the first six problems above are themselves essential examples. All the preceding problems also show that here, as in geometry generally, what matters most is to \Sp{investigate more closely the properties of figures in their dependence on one another.} --- In particular, I will only add here that, for example, in such problems as ``to inscribe a regular polygon in, or circumscribe one about, a circle \(M_{1}\) given only in size and position (or even a circle \(M_{1}\) determined only by any three conditions),'' one can, among other ways, first solve the same problem for the given auxiliary circle \(M\) and then project the polygon thus found onto the circle \(M_{1}\) by means of the centers of similitude \(A\) and \(I\) belonging to the circles, etc. The constructions above give sufficient directions for this.

Let me add the following remark here:

It seems that in general too little care has been devoted to geometrical constructions so far. The customary method handed down to us by the ancients, by which a problem is considered solved as soon as it has been shown by what \NFolio{S1}{510}means it can be reduced to others considered before, gets badly in the way of judging what a complete solution requires. And so it often happens that constructions are put forward in this way that would soon be abandoned if one were obliged to \Sp{actually} and \Sp{accurately} carry out everything they involve. One would surely soon see that it is quite a different matter to carry out constructions in fact, that is, with the instruments in one's hand, than to carry them out, if I may use the expression, with the tongue alone\Fn{I need only recall here, for example, the earlier construction of the circle that is to touch three given circles. And any attentive teacher can easily see for themselves that even in ordinary school teaching similar examples occur in much simpler problems.}. It is easy enough to say: I do this, and then that, and then the other; but the difficulty, and in some cases one can say the impossibility, of actually completing highly involved constructions means that, faced with a problem, one must consider carefully which of the various procedures is simplest when carried out in full, or which is most suitable in particular circumstances, and how much of what the tongue carries out rather glibly can be dispensed with when the object is to save all unnecessary labor, to achieve the greatest accuracy, or to spare the drawing surface (the paper) as much as possible, etc. In a word, then, what is needed is ``\Sp{to investigate how the construction for each geometrical problem can be carried out most simply, most accurately, or most reliably, in theory or in practice, and specifically 1) which procedure is most suitable in general, 2) which when the means are limited, and 3) which when there are obstacles.}'' This investigation would therefore cover both \Name{Mascheroni}'s method of construction and the present one, and a comparison of all the methods with one another would then give a proper understanding of the matter and would certainly not be without interest for the science itself. The fact that the preceding problems may seem rather long should not, then, put anyone off the present method. For if, as I have said, we actually carry out in ordinary geometry too everything required for the construction of a composite problem, we soon see that much is not nearly so simple there either as it seems when the business is settled in words alone. I have also already found that on the present path, even with seemingly difficult problems, we reach solutions so simple \NFolio{S1}{511}that they can be made neither shorter nor more convenient, whatever means we are allowed to use, as the following examples in particular will confirm.

\ShortRule
\Head{\SecKey{I20-s20}\HeadMark{I20-h2950}{Appendix. Miscellaneous Problems, with an Outline of Their Solution Using the Ruler and a Fixed Circle. § 20}Appendix.\NL Miscellaneous Problems, with an Outline of Their Solution Using the Ruler and a Fixed Circle.\NL § 20.}
To show how simply some seemingly difficult problems can be solved with the ruler alone when any fixed circle \(M\) is given in the plane, I add a few suitable examples here. The reasons behind some of the solutions sketched here can be found in the first part of the ``\Sp{Systematische Entwickelung} etc.''\Fn{Cf. \Go{en-f-S1-229}{pp. 229}--460 of this edition.}, and those behind the rest will be developed in the later parts of that work. The same work will also contain many other problems of this kind; indeed, several already occur in the first part, but it seemed unnecessary to repeat them all here.~---

As for the solutions that follow, I must say beforehand that if the reader wants to see the constructions described here actually drawn on paper, they should follow the solution and draw for themselves the pictures (figures) needed in each case.

\Head{\HeadMark{I20-h2953}{Problem 1}Problem 1.}
``\Sp{If two arbitrary triangles are given in a plane, find a third that is at once circumscribed about the first and inscribed in the second.}''

Let \(B\), \(B_{1}\), \(B_{2}\) be the vertices of the first triangle, and \(A\), \(A_{1}\), \(A_{2}\) the sides of the second, more precisely, its sides extended without limit.

Take an arbitrary point \(\mathfrak{a}\) on \(A\) and draw the ray \(\mathfrak{a}B\), which meets the line \(A_{1}\) (both extended far enough) at a point \(\mathfrak{a}_{1}\). Then draw the ray \(\mathfrak{a}_{1}B_{1}\), which cuts \(A_{2}\) at a point \(\mathfrak{a}_{2}\), and finally the ray \(\mathfrak{a}_{2}B_{2}\), which meets \(A\) at a point \(\alpha\). The object of the problem is now plainly nothing other than to choose the first point \(\mathfrak{a}\) so that the point \(\alpha\) found last coincides with it, since in this case the triangle \(\mathfrak{aa}_{1}\mathfrak{a}_{2}\alpha\) solves the problem. But since in general they do not coincide and \(\mathfrak{a}\) and \(\alpha\) will instead be two distinct but interdependent, \NFolio{S1}{512}corresponding points, take two other arbitrary points \(\mathfrak{b}\), \(\mathfrak{c}\) on the line \(A\) and find their corresponding points \(\beta\), \(\gamma\) on the same line in the same way. Then take any point \(P\) on the circumference of the auxiliary circle \(M\) and draw the rays \(P\mathfrak{a}\) and \(P\alpha\), \(P\mathfrak{b}\) and \(P\beta\), \(P\mathfrak{c}\) and \(P\gamma\), which cut the circle (a second time) at the points \(a\) and \(\alpha_{1}\), \(b\) and \(\beta_{1}\), \(c\) and \(\gamma_{1}\), respectively. Join one of these pairs of points, say the first, crosswise to each of the others; that is, draw the lines \(a\beta_{1}\) and \(\alpha_{1}b\), which meet at a point \(\mathfrak{p}\), and the lines \(a\gamma_{1}\) and \(\alpha_{1}c\), which meet at a point \(\mathfrak{q}\). Next draw the line \(\mathfrak{pq}\), which in general cuts the circle \(M\) at two points \(r\), \(s\), and finally draw the rays \(Pr\), \(Ps\). These meet the side (or line) \(A\) at the points \(\mathfrak{r}\), \(\mathfrak{s}\), which alone can, and indeed do, serve as the vertex of the triangle to be drawn, so that the triangle has now been found. There are therefore in general \Sp{two} triangles \(\mathfrak{rr}_{1}\mathfrak{r}_{2}\mathfrak{r}\), \(\mathfrak{ss}_{1}\mathfrak{s}_{2}\mathfrak{s}\), each of which solves the proposed problem. But if, in particular, the line \(\mathfrak{pq}\) only touches the circle, there is only \Sp{one}, and if it does not meet it at all, there is \Sp{no} triangle that satisfies the conditions of the problem.

\Sp{Note.} The problem is solved in exactly the same way if we take arbitrary quadrilaterals or pentagons, etc., instead of triangles.

\Head{\HeadMark{I20-h2958}{Problem 2}Problem 2.}
``\Sp{The points of intersection of a given straight line and a conic section for which only}

a) \Sp{five points,} or

b) \Sp{five tangents}

\noindent \Sp{are given} (and which is therefore not already drawn) \Sp{are to be found.}''

\Sp{Case a.} Let \(A\) be the straight line and \(B\), \(B_{1}\), \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) the five points of the conic section. --- From any two of the five points, say \(B\), \(B_{1}\), draw rays through the other three, namely, the rays \(B\mathfrak{A}\) and \(B_{1}\mathfrak{A}\), \(B\mathfrak{B}\) and \(B_{1}\mathfrak{B}\), \(B\mathfrak{C}\) and \(B_{1}\mathfrak{C}\), and call the points at which they meet the line \(A\) (when extended far enough) \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), \(\mathfrak{c}\) and \(\gamma\), respectively. With these three pairs of points, find at once the two points \(\mathfrak{r}\), \(\mathfrak{s}\) on the line \(A\) in exactly the same way as in the preceding solution (Problem 1), that is, using the auxiliary circle \(M\). These are the required points of intersection. If the line \(\mathfrak{pq}\) found in the rest of the construction does not meet the auxiliary circle \(M\), the given line and the conic section do not cut each other either. If the former touch, so do the latter, and in this case the points \(\mathfrak{r}\) and \(\mathfrak{s}\) coincide.

\NFolio{S1}{513}\Sp{Case b.} This case is easily reduced to the first, since the ruler alone can be used to find the five points at which the given five tangents touch the conic section. (\Sp{Abhängigk. geom. Gestalten}, part I, p. 152.)\Fn{Cf. \Go{en-f-S1-341}{p. 341} of this edition.}

\Head{\HeadMark{I20-h2965}{Problem 3}Problem 3.}
``\Sp{To find the straight lines that pass through a given point and touch a conic section for which only}

a) \Sp{five tangents,} or

b) \Sp{five points}

\noindent \Sp{are given.}''

\Sp{Case a.} Let \(B\) be the given point and \(A\), \(A_{1}\), \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) the five given tangents to the conic section. Denote the points at which \(A\) and \(A_{1}\) are cut by \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) by \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}\) and \(\mathfrak{c}_{1}\), respectively. Draw the rays \(B\mathfrak{a}_{1}\), \(B\mathfrak{b}_{1}\), \(B\mathfrak{c}_{1}\) and call the points at which they meet the line \(A\) respectively \(\alpha\), \(\beta\), \(\gamma\). Then, in the same way as in the two preceding problems, use the three pairs of points \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), \(\mathfrak{c}\) and \(\gamma\) and the auxiliary circle \(M\) to find the two points \(\mathfrak{r}\), \(\mathfrak{s}\) on the line \(A\), and then draw the lines \(B\mathfrak{r}\), \(B\mathfrak{s}\). These, and only these, will satisfy the requirement of the problem. If the line \(\mathfrak{pq}\) found in the rest of the construction (see Problem 1) does not cut the auxiliary circle \(M\), this shows that the given point \(B\) lies inside the conic section, and hence that the problem cannot be solved; and if that line touches the circle, this shows that the point lies on the conic section itself, and hence that only a single line (in which two have come together) can solve the problem.

\Sp{Case b.} This case can be reduced to the first (a) in the corresponding way, just as in the preceding problem (2); further details can likewise be found in the place cited there.

\Head{\HeadMark{I20-h2972}{Problem 4}Problem 4.}
``\Sp{If four points and a tangent of a conic section are given, find the point at which the conic section touches the tangent.}''

I. Let \(A\) be the given straight line and \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\) the four given points. Draw three pairs of lines through these points, namely, \(\mathfrak{AB}\) and \(\mathfrak{CD}\), \(\mathfrak{AC}\) and \(\mathfrak{BD}\), \(\mathfrak{AD}\) and \(\mathfrak{BC}\); call the points at which they meet the line \(A\) respectively \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), \(\mathfrak{c}\) and \(\gamma\), and then, in the same way as in the preceding problems, find on \NFolio{S1}{514}the line \(A\) the points \(\mathfrak{r}\) and \(\mathfrak{s}\). Each of these will solve the proposed problem, so that in general there are \Sp{two} conic sections each of which passes through the four given points and touches the given straight line. The signs by which we can tell whether the problem in fact admits \Sp{two} solutions, or \Sp{only one}, or \Sp{none at all} (that is, whether 2 conic sections are possible, or only 1, or \Sp{none}) are the same as in the preceding problems.

II. To shorten the construction a little, we can also proceed in this problem as follows: Draw only two pairs of lines (I), say \(\mathfrak{AB}\) and \(\mathfrak{CD}\), \(\mathfrak{AC}\) and \(\mathfrak{BD}\), which meet the tangent \(A\) at the points \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\). Then from the point \(P\) chosen arbitrarily on the auxiliary circle \(M\) (cf. Problem 1), draw the rays \(P\mathfrak{a}\) and \(P\alpha\), \(P\mathfrak{b}\) and \(P\beta\), which cut the circle at \(a\) and \(\alpha_{1}\), \(b\) and \(\beta_{1}\). Next draw the lines \(a\beta_{1}\) and \(b\alpha_{1}\), which meet at a point \(\mathfrak{p}\), and the lines \(ab\) and \(\alpha_{1}\beta_{1}\), which meet at a point \(\mathfrak{t}\). Draw the line \(\mathfrak{pt}\), which will in general cut the circle \(M\) at two points \(r\) and \(s\), and finally draw the rays \(Pr\) and \(Ps\). These will meet the line \(A\) at the required points \(\mathfrak{r}\) and \(\mathfrak{s}\).

\Head{\HeadMark{I20-h2976}{Problem 5}Problem 5.}
``\Sp{If four tangents and a point of a conic section are given, find the tangent that touches the conic section at that point.}''

Let \(A\), \(B\), \(C\), \(D\) be the four given tangents and \(\mathfrak{A}\) the given point. Call the points at which \(A\) is cut by \(B\), \(C\), \(D\) respectively \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), and the points at which \(D\) and \(C\), \(D\) and \(B\), \(C\) and \(B\) cut one another respectively \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\). Draw the rays \(\mathfrak{Aa}_{1}\), \(\mathfrak{Ab}_{1}\), \(\mathfrak{Ac}_{1}\), and call the points at which they meet the tangent \(A\) respectively \(\alpha\), \(\beta\), \(\gamma\). Then proceed as before, using the pairs of points \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), \(\mathfrak{c}\) and \(\gamma\) to find on the line \(A\) the points \(\mathfrak{r}\) and \(\mathfrak{s}\), and then draw the rays \(\mathfrak{Ar}\) and \(\mathfrak{As}\), each of which will solve the problem. --- Here too, the two points \(\mathfrak{r}\), \(\mathfrak{s}\) can be found by the same shorter procedure as in the preceding problem (Problem 4, II), for which only two of the three pairs of points, say \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), are needed.

\Head{\HeadMark{I20-h2979}{Problem 6}Problem 6.}
``\Sp{If three points and two tangents of a conic section are given, find the points at which it touches the tangents.}''

Denote the given tangents by \(B\), \(C\) and any two of the three given points by \(\mathfrak{a}\), \(\alpha\). Draw the line \(\mathfrak{a}\alpha\) and \NFolio{S1}{515}call the points at which it cuts \(B\) and \(C\) respectively \(\mathfrak{b}\) and \(\beta\); then find on the line \(\mathfrak{a}\alpha\) (there \(A\)) the two points \(\mathfrak{r}\) and \(\mathfrak{s}\), in the same way as above (Problem 4, II). Now draw a straight line through the third given point and one of the other two, \(\mathfrak{a}\) or \(\alpha\), and find on it in exactly the same way the two points \(\mathfrak{r}_{1}\) and \(\mathfrak{s}_{1}\). Then draw the four lines \(\mathfrak{rr}_{1}\), \(\mathfrak{rs}_{1}\), \(\mathfrak{sr}_{1}\) and \(\mathfrak{ss}_{1}\). Each of these will cut the tangents \(B\), \(C\) at points at which they are touched by one and the same conic section passing through the three given points. The proposed problem therefore admits in general four solutions, or there are in general four conic sections that have the three given points and the two given tangents in common\Fn{Cf. \emph{Mémoire sur les lignes du second ordre}\Qm{40}, par \Name{Brianchon}, Capitaine d'Artillerie, ancien élève de l'École Polytechnique. Paris 1817 p. 47; and \Sp{Abhäng. geom. Gestalten}, p. 285 (cf. \Go{en-f-S1-432}{p. 432} of this edition).}\Qt{40}{``Memoir on Lines of the Second Order, by Brianchon, Captain of Artillery, former student at the École Polytechnique.''}. The problem becomes impossible (or the conic sections become impossible) if one of the pairs of points just named, \(\mathfrak{r}\) and \(\mathfrak{s}\), \(\mathfrak{r}_{1}\) and \(\mathfrak{s}_{1}\), is not real. But this case can be recognized directly from the relative position of the five given elements, without any preliminary construction: it occurs when, among the angles formed by the tangents \(B\), \(C\), the given points lie in \Sp{adjacent angles} (but no two of them lie on one straight line with the intersection of the tangents). Special or limiting cases arise if either the three given points lie on one straight line, or two of them lie on one straight line with the intersection of the tangents \(B\), \(C\); etc.

\Head{\HeadMark{I20-h2982}{Problem 7}Problem 7.}
``\Sp{If three tangents and two points of a conic section are given, find the tangents that touch it at those points.}''

Denote the three given tangents by \(B\), \(C\), \(D\), the two given points by \(\mathfrak{a}\), \(\alpha\), and the intersections of the pairs of tangents \(B\) and \(C\), \(B\) and \(D\), \(C\) and \(D\) by \(\mathfrak{D}\), \(\mathfrak{C}\), \(\mathfrak{B}\), respectively. Draw the line \(\mathfrak{a}\alpha\) and call the points at which it cuts one pair of tangents, say \(B\) and \(C\), \(\mathfrak{b}\) and \(\beta\); then for the two pairs of points \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), find on the line \(\mathfrak{a}\alpha\) the pair of points \(\mathfrak{r}\) and \(\mathfrak{s}\) determined by them (Problem 4, II). Similarly, for the given pair of points \(\mathfrak{a}\) and \(\alpha\) and the pair of points at which the line \(\mathfrak{a}\alpha\) is cut by another pair of tangents, say \(B\) and \(D\), find the pair of points \(\mathfrak{r}_{1}\) and \(\mathfrak{s}_{1}\) determined by them. Then draw the rays \(\mathfrak{Dr}\) \NFolio{S1}{516}and \(\mathfrak{Ds}\), \(\mathfrak{Cr}_{1}\) and \(\mathfrak{Cs}_{1}\), denote the points of intersection of \(\mathfrak{Dr}\) and \(\mathfrak{Cr}_{1}\), \(\mathfrak{Dr}\) and \(\mathfrak{Cs}_{1}\), \(\mathfrak{Ds}\) and \(\mathfrak{Cr}_{1}\), \(\mathfrak{Ds}\) and \(\mathfrak{Cs}_{1}\) by \(u\), \(x\), \(y\), \(z\), respectively, and finally draw the pairs of lines \(u\mathfrak{a}\) and \(u\alpha\), \(x\mathfrak{a}\) and \(x\alpha\), \(y\mathfrak{a}\) and \(y\alpha\), \(z\mathfrak{a}\) and \(z\alpha\). Each of these pairs, taken by itself, will solve the proposed problem; that is, every such pair of lines touches, at the corresponding points \(\mathfrak{a}\) and \(\alpha\), a definite conic section that is also touched by the three given lines \(B\), \(C\), \(D\). Thus the problem in general admits four solutions, or there are four conic sections that have both the three given tangents and the two given points in common, etc.

With the help of the preceding problems (2 to 7) we can now easily solve the following two-part problems as well. As will be seen, they are partly combinations and partly special cases of the earlier problems.

\Head{\HeadMark{I20-h2986}{Problem 8}Problem 8.}
``\Sp{To find the points of intersection of a given straight line and a conic section for which}

a) \Sp{four points and a tangent,} or

b) \Sp{four tangents and a point}

\noindent \Sp{are given.}''

\Head{\HeadMark{I20-h2991}{Problem 9}Problem 9.}
``\Sp{To find the straight lines that pass through a given point and touch a conic section for which}

a) \Sp{four tangents and a point,} or

b) \Sp{four points and a tangent}

\noindent \Sp{are given.}''

\Head{\HeadMark{I20-h2996}{Problem 10}Problem 10.}
``\Sp{To find the points of intersection of a given straight line and a conic section for which}

a) \Sp{three points and two tangents,} or

b) \Sp{three tangents and two points}

\noindent \Sp{are given.}''

\Head{\HeadMark{I20-h3001}{Problem 11}Problem 11.}
``\Sp{To find the straight lines that pass through a given point and touch a conic section for which}

a) \Sp{three tangents and two points,} or

b) \Sp{three points and two tangents}

\noindent \Sp{are given.}''

\NFolio{S1}{517}\Head{\HeadMark{I20-h3006}{Problem 12}Problem 12.}
``\Sp{The points of intersection of a given straight line and a conic section specified by}

a) \Sp{four points and the tangent at one of them,} or

b) \Sp{four tangents and the point of contact of one of them}

\noindent \Sp{are to be found.}''

\Head{\HeadMark{I20-h3011}{Problem 13}Problem 13.}
``\Sp{To find the straight lines that pass through a given point and touch a conic section of which}

a) \Sp{four tangents and the point of contact of one of them,} or

b) \Sp{four points and the tangent at one of them}

\noindent \Sp{are given.}''

\Head{\HeadMark{I20-h3016}{Problem 14}Problem 14.}
``\Sp{To find the points of intersection of a given straight line and a conic section of which}

a) \Sp{three points and the tangents at two of them,} or

b) \Sp{three tangents and the points of contact of two of them}

\noindent \Sp{are given.}''

\Head{\HeadMark{I20-h3021}{Problem 15}Problem 15.}
``\Sp{To find the straight lines that pass through a given point and touch a conic section of which}

a) \Sp{three tangents and the points of contact of two of them,} or

b) \Sp{three points and the tangents at two of them}

\noindent \Sp{are given.}''

As you can see, Problems 8 and 9, for example, can be reduced to Problems 2 and 3 by means of Problems 4 and 5, and Problems 10 and 11 can likewise be reduced to Problems 2 and 3 by means of Problems 6 and 7, etc. From this it is easy to see how many solutions each of the present problems can possibly have.

\Head{\HeadMark{I20-h3027}{Problem 16}Problem 16.}
``\Sp{If two common points (or points of intersection) of two conic sections are given, along with any three points of each separately, find their other two common points and their four common tangents.}''

\NFolio{S1}{518}Let the conic sections be denoted by \(K\) and \(K_{1}\), their two given common points by \(\mathfrak{R}\), \(\mathfrak{S}\), the other three given points of the conic section \(K\) by \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), and those of \(K_{1}\) by \(\mathfrak{A}_{1}\), \(\mathfrak{B}_{1}\), \(\mathfrak{C}_{1}\); and let the two common points sought be called \(\mathfrak{r}\), \(\mathfrak{s}\). The following, for example, is one way to solve the problem:

Draw, for instance, the lines \(\mathfrak{AR}\) and \(\mathfrak{BS}\), \(\mathfrak{CS}\), and find the points \(\mathfrak{a}_{1}\) and \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\) where they meet \(K_{1}\) a second time (besides \(\mathfrak{R}\) and \(\mathfrak{S}\))---as is well known, this can easily be done with the ruler alone, since five points of \(K_{1}\) are given. Then draw the pairs of lines \(\mathfrak{AB}\) and \(\mathfrak{a}_{1}\mathfrak{b}_{1}\), \(\mathfrak{AC}\) and \(\mathfrak{a}_{1}\mathfrak{c}_{1}\), call the points where they cross \(\mathfrak{p}\) and \(\mathfrak{q}\), respectively, and draw the line \(\mathfrak{pq}\). This is a common secant of the two conic sections \(K\), \(K_{1}\) (associated with the given secant \(\mathfrak{RS}\)), so all that remains is to find its intersections with one of the two conic sections (Problem 2, \(a\)) to get the points \(\mathfrak{r}\), \(\mathfrak{s}\) required by the problem.

To find the four common tangents, on the other hand, take any point \(\mathfrak{P}\) on the given secant \(\mathfrak{RS}\) (but one that lies outside the conic sections), draw two tangents from it to each conic section, then use the ruler to find their points of contact \(a\) and \(b\), \(a_{1}\) and \(b_{1}\), and draw the pairs of lines \(aa_{1}\) and \(bb_{1}\), \(ab_{1}\) and \(ba_{1}\). The pairs intersect at \(A\) and \(I\), respectively, which are also the points of intersection of the two pairs of common tangents sought, so that these tangents can be found at once by Problem 3.

I will give and prove a simpler solution to the proposed problem elsewhere.

\Head{\HeadMark{I20-h3033}{Problem 17}Problem 17.}
``\Sp{If for two conic sections \(K\), \(K_{1}\) we are given two common tangents \(A\), \(A_{1}\) and, in addition, any three tangents of each separately, say \(a\), \(b\), \(c\) and \(a_{1}\), \(b_{1}\), \(c_{1}\), find their other two common tangents and their four common points.}''

Let the points where \(A\) and \(A_{1}\) are cut by \(a\), \(b\), \(c\) be called \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and \(\mathfrak{a}_{1}\), \(\mathfrak{b}_{1}\), \(\mathfrak{c}_{1}\), respectively. From each of the last three points draw a second tangent to \(K_{1}\) (that is, the tangent in addition to \(A_{1}\), which is already given), and denote the points where these tangents meet \(A\) by \(\alpha\), \(\beta\), \(\gamma\), respectively. Then use the auxiliary circle to find on the line \(A\) the two points \(\mathfrak{r}\) and \(\mathfrak{s}\) for the three pairs of points \(\mathfrak{a}\) and \(\alpha\), \(\mathfrak{b}\) and \(\beta\), \(\mathfrak{c}\) and \(\gamma\). Finally, draw a (second) tangent from each of these points to \(K\) (or \(K_{1}\)). These will also \NFolio{S1}{519}touch \(K_{1}\) (or \(K\)), and so will be the two common tangents sought. --- The common points of the conic sections can then be found at once in a way that corresponds to the one used for the common tangents in the preceding problem.

We can now go on to pose a host of problems made up of the last two (16 and 17) and the earlier problems, for example the following:

\Head{\HeadMark{I20-h3037}{Problem 18}Problem 18.}
``\Sp{If two common points of two conic sections are given, along with any three tangents of each separately, find their remaining common points and their common tangents.}''

\Head{\HeadMark{I20-h3039}{Problem 19}Problem 19.}
``\Sp{If two common tangents of two conic sections are given, along with any three points of each separately, find their remaining common tangents and their common points.}''

\Center{U. s. w.}
As the examples above show well enough, there is no difficulty at all in solving any of these problems, so I do not think it necessary to go into them any further. For it is easy to see, for example, from the final remark in the solution to 7, that Problem 18 in general covers 16 cases, each of which can be reduced separately to Problem 16. The situation is similar for 19.

Of the problems on conic sections, I will add only the following pair here:

\Head{\HeadMark{I20-h3044}{Problem 20}Problem 20.}
``\Sp{To inscribe an \(n\)-gon in a conic section given by any five points (or by any five conditions), so that it is also circumscribed about any given \(n\)-gon (that is, so that its sides also pass in a specified order through \(n\) arbitrary given points).}''

\Head{\HeadMark{I20-h3046}{Problem 21}Problem 21.}
``\Sp{To circumscribe an \(n\)-gon about a conic section given by any five tangents, so that it is also inscribed in any given \(n\)-side (that is, so that its vertices also lie in order on \(n\) arbitrary straight lines).}''

Of these two problems, the first, or rather just a special case of it, has attained a rare degree of fame, for \NFolio{S1}{520}the most eminent mathematicians have worked on it\Fn{See \Name{Klügel}'s \Sp{Mathematisches Wörterbuch}, part III, article \Sp{Kreis}, § 115, p. 155, and also the later work on the same subject by the mathematicians \Name{Gergonne}, \Name{Encontre}, \Name{Servois}, \Name{Rochat}, \Name{Brianchon}, \Name{Poncelet}, \Name{Lhuilier}, etc., in the \emph{Annales de Mathématiques}, vols. I and VIII, in the \emph{Journal de l'École Polytechnique}, issue X, etc.}. With the aids allowed here, one way to solve it is, in essence, as follows:

Call the conic section \(M_{2}\) and the given \(n\)-gon \(N_{2}\). Any three of the five given points of the conic section, say \(\mathfrak{a}_{2}\), \(\mathfrak{b}_{2}\), \(\mathfrak{c}_{2}\), determine a circle; call it \(M_{1}\). First, with the auxiliary circle \(M\), we can find the centers of similitude \(A\) and \(I\) of the circles \(M\), \(M_{1}\) (for this we need no more than those three points of \(M_{1}\)). Use \(A\) and \(I\) to determine any two new points of the circle \(M_{1}\), say \(\mathfrak{d}_{1}\), \(\mathfrak{e}_{1}\). Then, since five points of each of \(M_{1}\) and \(M_{2}\) are given, we can find a point of projection for the two (in most cases it is the point of intersection of two of their common tangents); call it \(P\). From \(P\) and a common secant of \(M_{1}\) and \(M_{2}\), say the secant \(\mathfrak{a}_{2}\mathfrak{b}_{2}\), we can find at once the \(n\)-gon \(N_{1}\) belonging to \(M_{1}\) that corresponds to the given \(n\)-gon \(N_{2}\) belonging to \(M_{2}\); then with \(A\) and \(I\) we can easily find the \(n\)-gon \(N\) belonging to \(M\) that corresponds to the \(n\)-gon \(N_{1}\) belonging to \(M_{1}\). Now, using only the ruler, inscribe in the circle \(M\), which is already drawn, an \(n\)-gon \(\mathfrak{N}\) that is also circumscribed about the given \(n\)-gon \(N\)\Fn{This can be done, for example, by the method that \Name{Poncelet} first published in the \emph{Annales de Mathématiques}, vol. VIII.}. Then use \(A\) and \(I\) to find the \(n\)-gon \(\mathfrak{N}_{1}\) belonging to the circle \(M_{1}\) that corresponds to it with respect to the center of similitude \(A\) (or \(I\)), and then (using \(P\) and \(\mathfrak{a}_{2}\mathfrak{b}_{2}\)) the corresponding \(n\)-gon \(\mathfrak{N}_{2}\) belonging to the conic section \(M_{2}\). This last polygon will meet the requirement of the problem. The other problem (21) can also be solved in a corresponding way.

\Sp{Note.} The preceding problems, from the second onward, are, as you will notice, associated in pairs under the so-called law of duality: 2 and 3, 4 and 5, \(\ldots\), 20 and 21.

\ShortRule
\Head{\HeadMark{I20-h3052}{Problem 22}Problem 22.}
``\Sp{Given any point \(a_{1}\)} (\Go{en-fig-I20.25}{Fig. 25}) \Sp{of a circle and its center \(M_{1}\), the latter being assumed inaccessible, find as many other \NFolio{S1}{521}points of the circle as desired.}'' If, for example, the point \(M_{1}\) is marked by some tall object, say a tower or a tree, etc., on a small island or in the middle of a city, so that it is not easy to reach it from all sides across the area \(RS\), but it can be seen from the point \(a_{1}\) and from other points \(M\), \(A\), \(a\), \(\ldots\), and if the task is to lay out a circular road, canal, etc., around the water \(RS\) surrounding the island or around the city, so that it passes through the given point \(a_{1}\) and has the object \(M_{1}\) at its center, then \Sp{one man alone}, with little equipment---just stakes and a chain (or cord) of a specified length---can find as many points as desired through which the road, etc., is to pass, as follows:

\Figs{\OneFig{I20.25}{25}}
Set a stake at \(a_{1}\) and, in the direction \(M_{1}a_{1}\) along which \(M_{1}\) is visible, take any two equal segments, say \(a_{1}m = mn\), and set stakes at \(m\), \(n\) as well. On a level piece of ground, stake out a straight line \(ab\) parallel to \(a_{1}mn\) (\Go{en-I20-s6}{§ 6}, I). At the point \(M\), which is taken as the center of the auxiliary circle, set a stake loosely encircled by a ring at one end of the chain, take \(Ma = Mb =\) the length of the chain, and set stakes at \(a\) and \(b\). Now set a stake at \(A\), where the lines \(a_{1}a\) and \(M_{1}M\) cross, and another at \(I\), where the lines \(a_{1}b\) and \(M_{1}M\) intersect. With these preparations it is easy to find as many points of the circle \(M_{1}\) as one likes. For example, stretch the chain in any direction, say toward \(c\), set a stake there, then stretch it in exactly the opposite direction as far as \(d\) and set a stake there too. Then both the intersection of the lines \(Ac\) and \(dI\) and that of the lines \(Ad\) and \(cI\), that is, both \(c_{1}\) and \(d_{1}\), are points of the circle \(M_{1}\).

If there were obstacles that kept one from seeing across the area \(R\), so that one could not see \(c_{1}\) from \(A\) and \(I\), one would first determine only as many points as needed along the visible arc \(a_{1}d_{1}\), then place the auxiliary circle elsewhere to get a new arc or extend the previous one, and continue in this way until the circle \(M_{1}\) was complete.

If, instead of the center \(M_{1}\) of the circle to be constructed and the one point \(a_{1}\) on its circumference, any three points on the circumference were given, say \(a_{1}\), \(d_{1}\), \(e_{1}\), the problem could be solved, for example, as follows:

Stake out any triangle \(ade\) whose sides are respectively parallel to the sides of the given triangle \(a_{1}d_{1}e_{1}\); find the center \(M\) of the circle \(ade\) (that is, the circle circumscribed about the triangle \(ade\)), \NFolio{S1}{522}and the centers of similitude \(A\), \(I\) of the circles \(ade\), \(a_{1}d_{1}e_{1}\), and then proceed as above. To draw the line \(ad\), for example, parallel to the line \(a_{1}d_{1}\) given by the two points \(a_{1}\) and \(d_{1}\), one has to extend the latter beyond one of its endpoints so as to take two equal segments on the extension, like the segments \(a_{1}m = mn\) before. But as is well known, one can extend it even if neither of the two endpoints \(a_{1}\), \(d_{1}\) can be seen from the other and the segment between them (from \(a_{1}\) to \(d_{1}\)) is inaccessible, as long as they can be seen from the side, say from \(B\)\Fn{See ``\Sp{Handbuch des Feldmessens und Nivellirens}'' by \Name{Crelle}, Berlin 1826, § 67, p. 116, where this problem, among others, is treated with care.}. The same applies to the other pairs of sides \(ae\) and \(a_{1}e_{1}\), \(de\) and \(d_{1}e_{1}\). The similar triangles \(a_{1}d_{1}e_{1}\), \(ade\) are then either \Sp{in like position} or \Sp{in unlike position}; in the first case, which is the one shown in the present figure, the lines through corresponding vertices of the triangles, such as \(a_{1}a\) and \(d_{1}d\), intersect at the \Sp{external} center of similitude \(A\), etc.

\selectlanguage{english}\frenchspacing
\UnitStart{I21}{No. 21}{21. Notes to Volume I (1881)}
\Source{Weierstrass and his helpers, 1881}
\PaperTitle{\NFolio{S1}{523}Notes on the Papers in the First Volume\Fn{These notes point out the passages in \Name{Steiner}'s works in the present volume where revision revealed errors that could not be recognized at once as slips of the pen or mistakes in calculation, or that seemed to need explanation. One point, however, should be made. Given the great number of propositions that \Name{Steiner} states without proof, it was impossible to establish the correctness of them all. They have therefore been left throughout as \Name{Steiner} stated them, even when they gave cause for doubt. Grammatical errors and roughnesses of style found in some passages have been removed where this could be done without substantially changing the text. Some departures in the text of the new edition from the original, however, are due to the fact that in \Name{Steiner}'s papers published in \Name{Crelle}'s Journal, the editor, as the surviving manuscripts show, made changes of style in certain passages that in most cases were not improvements, so it seemed appropriate to print such passages in their original wording. \emph{W.}}.}
\Head{\HeadMark{I21-h3058}{Some Geometrical Considerations}Some Geometrical Considerations.}
\textbf{1)} \Go{en-f-S1-51}{p. 51}, theorem (c). If the two circles \(M_{1}\), \(M_{2}\) touch externally, it may also happen that one of the two circles \(m_{1}\), \(m_{2}\), say \(m_{2}\), encloses and touches the other three, in which case we have not
\[2 + \frac{M_{1}P_{1}}{r_{1}} = \frac{M_{2}P_{2}}{r_{2}},\]
but
\[2 - \frac{M_{1}P_{1}}{r_{1}} = \frac{M_{2}P_{2}}{r_{2}}.\]
The equation given by \Name{Steiner} has therefore been made correct here by adding the condition that the circles \(m_{1}\), \(m_{2}\) are to touch externally. The other case was mentioned in a remark added to the proof of theorem (c) on \Go{en-f-S1-50}{p. 50}, line 4, which was necessary because it is precisely this case that comes up later (\Go{en-f-S1-62}{p. 62}).

\NFolio{S1}{524}\textbf{2)} \Go{en-f-S1-62}{p. 62}, line 4. In the original, the following equations stand in place of the three given here:
\[\frac{P_{1}}{R} + 2 = \frac{h_{1}}{R_{1}}, \quad \frac{P_{2}}{R} + 2 = \frac{h_{2}}{R_{2}}, \quad \frac{P_{3}}{R} + 2 = \frac{h_{3}}{R_{3}}.\]
In light of the preceding remark, they are not correct. All the same, the final formula (2) is correct, since an error of sign occurs twice in the calculation.

\textbf{3)} It might seem that \Name{Steiner} did not solve the problem treated in No. 29 completely. For one thing, he considers only the case in which any two of the given circles \(M_{1}\), \(M_{2}\), \(M_{3}\) touch externally; for another, he overlooks that there is not always a circle that encloses and touches all three given circles, but that in this case there are two circles that touch each of the given circles externally. The final equations (8, 9), however, suffice to settle the problem in all cases. If each of four circles whose centers do not lie on a straight line touches the other three, there are only two possibilities: either every pair touches externally, in which case equation (8) holds, or three touch one another externally and the fourth encloses and touches each of them, in which case equation (9) holds if \(Q\) denotes the reciprocal of the radius of the last circle. If we further agree to take the radius of the circle that encloses and touches the others as a negative quantity in the second case, equation (8) holds in full generality. If the circles \(M_{1}\), \(M_{2}\), \(M_{3}\) are taken as given, this equation then yields two values of \(q\), which we may call \(q'\), \(q''\):
\[\begin{aligned} q' &= q_{1} + q_{2} + q_{3} + 2\sqrt{q_{2}q_{3} + q_{3}q_{1} + q_{1}q_{2}} \\ q'' &= q_{1} + q_{2} + q_{3} - 2\sqrt{q_{2}q_{3} + q_{3}q_{1} + q_{1}q_{2}}. \end{aligned}\]
It follows that
\[\begin{aligned} q'q'' &= q_{1}^{2} + q_{2}^{2} + q_{3}^{2} - 2q_{2}q_{3} - 2q_{3}q_{1} - 2q_{1}q_{2} \\ &= -(\sqrt{q_{1}} + \sqrt{q_{2}} + \sqrt{q_{3}})(\sqrt{q_{2}} + \sqrt{q_{3}} - \sqrt{q_{1}})(\sqrt{q_{3}} + \sqrt{q_{1}} - \sqrt{q_{2}})(\sqrt{q_{1}} + \sqrt{q_{2}} - \sqrt{q_{3}}). \end{aligned}\]
Now if each of the given circles touches the other two externally, then \(q_{1}\), \(q_{2}\), \(q_{3}\) are all positive, but one of the three quantities
\[\sqrt{q_{2}} + \sqrt{q_{3}} - \sqrt{q_{1}}, \quad \sqrt{q_{3}} + \sqrt{q_{1}} - \sqrt{q_{2}}, \quad \sqrt{q_{1}} + \sqrt{q_{2}} - \sqrt{q_{3}}\]
may be negative or equal to zero. Thus \(q'\) is always positive, but \(q''\) may take a positive or a negative value, or be equal to zero. The circle corresponding to \(q'\) always touches the given circles externally, whereas the one corresponding to \(q''\) touches them externally or encloses and touches them according as \(q''\) is positive or negative, and becomes a straight line if \(q'' = 0\).

If one of the given circles, say \(M_{1}\), encloses and touches the other two, \(q_{1}\) must be taken as negative in the preceding equations, so that \(q'q''\) turns out to be positive. But since the absolute value of \(q_{1}\) is less than each of the quantities \(q_{2}\), \(q_{3}\), the sum \(q_{1} + q_{2} + q_{3}\) is positive too, and so both \(q'\) and \(q''\) are positive. In this case, then, there are two circles, both of which touch the given circles externally.

\textbf{4)} \Go{en-f-S1-75}{p. 75}, line 27. The equation
\[q = Qx^{2} + 2x\]
\NFolio{S1}{525}was proved in No. 27 only when \(x\) is an integer, whereas here this quantity is to be allowed to take arbitrary values.

\Head{\HeadMark{I21-h3064}{On the Division of Planes and Space}On the Division of Planes and Space.}
\textbf{5)} \Go{en-f-S1-82}{p. 82}, line 17. It is assumed here that there are at least two systems of parallels.

\Head{\HeadMark{I21-h3066}{Transformation and Division of Spherical Figures by Construction}Transformation and Division of Spherical Figures by Construction.}
\textbf{6)} The figures for this paper have been redrawn using stereometric projection, so that all the angles in the drawing are equal to the angles they represent.

\textbf{7)} \Go{en-f-S1-115}{p. 115}, line 12. The last statements are not correct; for if \(HG\) were parallel to \(PC\), we would have
\[\triangle PCH = \triangle PCG\]
or
\[\begin{aligned} PIL + ILCK + CKH &= PIL + PFI + ILCK + FIKG, \\ \triangle CKH &= \triangle PFI + FIKG, \end{aligned}\]
whereas the result should be
\[\triangle CKH =  FIKG.\]

\Head{\HeadMark{I21-h3069}{Problems and Theorems}Problems and Theorems.}
\textbf{8)} \Go{en-f-S1-128}{p. 128}, Theorem 10. As \Name{Steiner} himself remarks elsewhere (\Go{en-f-S1-454}{p. 454}, Theorem 78), the special case is misstated here, for it does not necessarily follow that all four perpendiculars meet at one point if any two of them intersect; all that follows is that the other two perpendiculars also intersect.

\textbf{9)} \Go{en-f-S1-130}{p. 130}, line 5. The original contains an error in the formula for \(\frac{R_{2}}{R_{1}}\).

\Head{\HeadMark{I21-h3072}{Remarks on a Problem in Vol. III of Crelle’s Journal}Remarks on a Problem in Vol. III of \Name{Crelle}'s Journal.}
\textbf{10)} In the original there are errors in equations (7, 8) on \Go{en-f-S1-166}{p. 166} and in equations (III, V) on \Go{en-f-S1-168}{p. 168}.

\Head{\HeadMark{I21-h3074}{Théorèmes relatifs aux sections coniques4141``Theorems Relating to Conic Sections’’}Théorèmes relatifs aux sections coniques\Qm{41}\Qt{41}{``Theorems Relating to Conic Sections''}.}
\textbf{11)} On \Go{en-f-S1-202}{p. 202}, line 11 from the bottom, circonscrites for inscrites\Qm{42}\Qt{42}{``circumscribed for inscribed''},

on \Go{en-f-S1-202}{p. 202}, line 10 from the bottom, sommets for cotés\Qm{43}\Qt{43}{``vertices for sides''},

and on \Go{en-f-S1-203}{p. 203}, line 3 from the bottom, passant par les trois points\Qm{44}\Qt{44}{``passing through the three points \(\alpha\), \(\beta\), \(\gamma\)''} \(\alpha\), \(\beta\), \(\gamma\) for circonscrite au quadrilatère\Qm{45}\Qt{45}{``circumscribed about the quadrilateral''}

\noindent have been substituted.

\Head{\HeadMark{I21-h3079}{Cercles touchant trois droites4646``Circles Touching Three Straight Lines, and Spheres Touching Four Planes’’, et sphères touchant quatre plans}Cercles touchant trois droites\Qm{46}\Qt{46}{``Circles Touching Three Straight Lines, and Spheres Touching Four Planes''}, et sphères touchant quatre plans.}
\textbf{12)} \Go{en-f-S1-214}{p. 214}. The original contains an error in the formula for \(\sin\frac{1}{2}\tau\).

\textbf{13)} \Go{en-f-S1-218}{p. 218}. Only the upper sign can apply in equations (7) and (8), since under the assumptions made, \(a - b\), \(c - d\), \(a - c\), \(b - d\) are all positive.

\NFolio{S1}{526}\Head{\HeadMark{I21-h3082}{Théorèmes sur l’Hexagrammum mysticum4747``Theorems on the Mystic Hexagram’’}Théorèmes sur l'Hexagrammum mysticum\Qm{47}\Qt{47}{``Theorems on the Mystic Hexagram''}.}
\textbf{14)} \Go{en-f-S1-224}{pp. 224} and 225. The propositions stated here need a correction, which \Name{Steiner} himself gave in the ``Systematische Entwickelung'' (\Go{en-f-S1-451}{p. 451} of this edition, Theorem 54), after \Name{Plücker} (\Name{Crelle}'s Journal, vol. V, p. 280) had already substituted the following for propositions \(3^{0}\) through \(8^{0}\):

\begin{Facing}
\(3^{0}\). Ces vingt points appartiennent\Qm{48}\Qt{48}{``\(3^{0}\). These twenty points lie on fifteen straight lines \(\delta\), each of which contains four of them, so that each of the twenty points lies on three of these fifteen lines.''} à quinze droites \(\delta\), dont chacune en contient quatre, de sorte que par chacun des vingt points passent trois de ces quinze droites.

\Across
\(3^{0}\). Ces vingt droites concourent\Qm{49}\Qt{49}{``\(3^{0}\). These twenty straight lines meet at fifteen points \(\varpi\), through each of which four of them pass, so that each of the twenty lines contains three of these fifteen points.''} en quinze points \(\varpi\), par chacun desquels en passent quatre, de sorte que chacune des vingt droites contient trois de ces quinze points.

\end{Facing}

\(4^{0}\). Les soixante points\Qm{50}\Qt{50}{``\(4^{0}\). The sixty points \(P\) are the respective poles of the sixty straight lines \(D\).''} \(P\) sont les pôles respectifs des soixante droites \(D\).

\(5^{0}\). Les vingt points\Qm{51}\Qt{51}{``\(5^{0}\). The twenty points \(p\) are the respective poles of the twenty straight lines \(d\).''} \(p\) sont les pôles respectifs des vingt droites \(d\).

\(6^{0}\). Les quinze points\Qm{52}\Qt{52}{``\(6^{0}\). The fifteen points \(\varpi\) are the respective poles of the fifteen straight lines \(\delta\).''} \(\varpi\) sont les pôles respectifs des quinze droites \(\delta\).

\Head{\HeadMark{I21-h3089}{Théorèmes de géométrie5353``Theorems of Geometry’’}Théorèmes de géométrie\Qm{53}\Qt{53}{``Theorems of Geometry''}.}
\textbf{15)} \Go{en-f-S1-225}{pp. 225}--227. Some of the theorems stated here were already dealt with in earlier papers by \Name{Steiner}. (Cf. pp. 17--76 and \Go{en-f-S1-129}{p. 129}, Theorem 12, of this edition.)

\Head{\HeadMark{I21-h3091}{Systematic Development of the Dependence of Geometrical Figures on One Another}Systematic Development of the Dependence of Geometrical Figures on One Another.}
\textbf{16)} Only the first part of this work, which according to the preface was planned in seven parts, appeared. Some changes in notation have been made in this edition: the principle generally followed by \Name{Steiner}, of denoting points by German letters, straight lines by Latin letters, and planes by Greek letters, has been followed more strictly than in the original. The rule retained is to use lowercase letters when the points, lines, and planes to be denoted occur as elements of a form, but to use capital letters for the center of a pencil of rays and for lines considered as carrying ranges of points. To be consistent, a capital Latin letter should also have been used everywhere to denote the axis of a pencil of planes, but to avoid making too sweeping a change, this rule has been departed from in several places, particularly in the last section of the work and in the ``General Note.''

\textbf{17)} \Go{en-f-S1-251}{p. 251} (8). Although \Name{Steiner} points out in the note on \Go{en-f-S1-247}{p. 247} that, to determine the fourth element of a double ratio unambiguously from its value when three elements are given, one must use the signs \(+\) and \(-\) to distinguish the different positions of the elements relative to one another, he nowhere uses this device. For that reason he gives the value of the double ratio of four harmonic elements simply as 1, rather than as \(-1\), as is now generally done.

\textbf{18)} \Go{en-f-S1-258}{p. 258}, line 3. Fig. 1, referred to here, is not arranged to suit the present purpose, because the points \(\mathfrak{a}\), \(\mathfrak{b}\) are assumed here to be harmonically separated by the points \(\mathfrak{c}\), \(\mathfrak{d}\).

\textbf{19)} \Go{en-f-S1-294}{p. 294}, line 32 on the right. Here \(\mathrm{n}\)-side has been printed instead of \(\mathrm{n}\)-gon.

\NFolio{S1}{527}\textbf{20)} \Go{en-f-S1-304}{p. 304}. In the note, in place of the formula
\[3\cdot 4\cdot 5 \ldots (\mathrm{n} - 1),\]
the original mistakenly gives
\[3\cdot 4\cdot 5 \ldots \mathrm{n}.\]

\textbf{21)} \Go{en-f-S1-352}{p. 352}, line 20. \Name{Steiner} is referring here to the systems of points and of rays (involutions) introduced in his later lectures, which arise from simple forms projectively related to one another when these forms are in involutory position, and to the plane polar system (net of involutions).

\textbf{22)} \Go{en-f-S1-359}{p. 359}, line 9 on the left. Here ``of the quadrilateral'' has been printed instead of ``of the quadrangle.''

\textbf{23)} \Go{en-f-S1-388}{p. 388}, note. The ``right-angled three-faced solid angle'' means here a three-face in which two planes are perpendicular to one another; the third plane is then called the ``hypotenuse face.''

\textbf{24)} \Go{en-f-S1-396}{p. 396}, lines 1 and 2 from the bottom. Cf. the preceding note (20).

\textbf{25)} \Go{en-f-S1-442}{p. 442}. Question (15) must be modified, since the locus sought for the lines in question does not form a surface but is the entire system of secants of a space curve of the third order.

\Head{\HeadMark{I21-h3102}{Geometrical Constructions}Geometrical Constructions.}
\textbf{26)} \Go{en-f-S1-472}{p. 472}, line 15 from the bottom. Here
\[CE:ED = CB:DB\]
has been printed instead of
\[CE:ED = DB:CB.\]

\textbf{27)} \Go{en-f-S1-479}{p. 479}, line 4 from the bottom. Here
\[\mathfrak{hi} \text{ instead of } \mathfrak{fi}\]
has been printed.

\ShortRule
\Head{\HeadMark{I21-h3106}{Correction}Correction.}
On \Go{en-f-S1-359}{p. 359}, line 7 on the right, it should read
\[(\mathrm{aa}_{2}) \text{ instead of } (\mathrm{aa}_{3}).\]

\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{II0}{Volume II, 1834--1868}
\UnitStart{II0}{PREFACE}{Preface}
\Source{Weierstrass, preface to volume II, 1882}
\PaperTitle{\NFolio{S2}{V}Preface.}
In presenting the second (and final) volume of \Name{Steiner}'s works to the mathematical public, I should first point out that the expectation, expressed in several letters to me and, I hear, shared by many, that this volume would bring a number of interesting, as yet unpublished contributions from \Name{Steiner}'s literary estate rests on a mistaken idea of what the estate contains. Its owner, Mr. \Name{Geiser}, a professor in Zurich, was kind enough to tell me that it consists mainly of the preparatory work and the various drafts of a number of papers already published. To put the material it contains to use would require the same thorough reworking as was given to the pieces on which the lectures of \Name{Steiner} published by Messrs. \Name{Schröter} and \Name{Geiser} are based. It was therefore out of the question to use the estate for the new edition of \Name{Steiner}'s works that I was preparing on behalf of the Academy, which was to contain \NFolio{S2}{VI}only the works that he himself had published or had left substantially ready for print. (Cf. the preface to the first volume of \Name{Jacobi}'s collected works.) Only a few additions that \Name{Steiner} had made by hand to several papers after their publication and that Mr. \Name{Geiser} passed on to me could be included in the ``Notes and Additions'' appended to this volume. Besides this, I have taken the liberty of reprinting a note that I published some time ago, following an oral communication from \Name{Steiner}, on the ``\Name{Steiner} surface,'' which has since become so well known, and of taking this opportunity to give a not uninteresting problem that \Name{Steiner} put to me concerning another surface of the fourth degree.

Two of \Name{Steiner}'s most important papers, in which he set down the results of his many years of investigations ``on maximum and minimum for figures in the plane, on the surface of the sphere, and in space in general,'' had until now been known only in French translations. \Name{Steiner} had in fact submitted these papers to the Paris Academy in German, but at the request of \Name{Liouville}, who reported on them, he had the first paper appear in French in the latter's journal, with the result that not only this paper but also the second was later published in the same language in \Name{Crelle}'s Journal. Fortunately, however, \Name{Steiner}'s original manuscript survived, and Mr. \Name{Geiser} most kindly made it available to me. Comparing it with the translations showed at once that it had \NFolio{S2}{VII}considerable advantages over them: in quite a few places they miss the meaning or are not clear and precise enough in their wording, and here and there they contain errors not found in the original. I therefore thought it necessary to restore \Name{Steiner}'s original text in the new edition of these papers, all the more so because the manuscript had been prepared so carefully that it could be printed entirely unchanged apart from very few passages.

All the papers in this volume, like those in the first, were carefully reviewed before printing, some by Professor \Name{Kiepert} (sheets 1--20), the others by Dr. \Name{Schur} (sheets 21--42), and then once more in proof by the former. In expressing my sincerest thanks to both gentlemen for their help, I should add that Mr. \Name{Kiepert}, without whose devoted assistance I could not possibly have finished the task I had taken on in so comparatively short a time, also redrew all the figures for this volume.

\Sp{Berlin}, March 6, 1882.

\Right{\Name{Weierstrass.}}
\selectlanguage{english}\frenchspacing
\UnitStart{II1}{No. 1}{1. Attraction of an Ellipsoidal Shell (1834)}
\Source{\emph{J.~reine angew. Math.} 12 (1834), pp.~141--143}
\PaperTitle{\NFolio{S2}{3}Geometrical Proof of a Theorem on the Attraction Exerted by an Ellipsoidal Shell on an Exterior Point.}
The October 12, 1833, issue of the journal ``\emph{l'Institut}'' contains an extract from a memoir on the attraction of a homogeneous ellipsoid that M. \Name{Poisson} read to the Paris Academy of Sciences. In it we find a theorem remarkable for its simplicity, namely ``\Sp{that an infinitesimally thin shell between two concentric, similar, and similarly situated ellipsoids exerts on an exterior point an attraction directed along the axis of the cone circumscribed about the shell and having the attracted point as its vertex}.'' It is this theorem that we will prove by very simple geometrical considerations.

\ShortRule
\Head{\HeadMark{II1-h3115}{Lemma}Lemma.}
``\Sp{Let the ellipse \(ABCD\)} (Plate I, \Go{en-fig-II1.1}{Fig. 1}) \Sp{be touched by the sides \(PA\), \(PB\) of the angle \(APB\). If we bisect this angle by the line \(PQ\), which meets the chord of contact \(AB\), the polar of the point \(P\), at \(Q\), I say that \(PQ\) will make equal angles with the lines \(PC\), \(PD\) joining the point \(P\) to the two ends of any chord through the point \(Q\).}''

\Figs{\OneFig{II1.1}{1}}
\Sp{Proof.} If we draw \(PR\) perpendicular to \(PQ\), we know that \(PR\), \(PA\), \(PQ\), \(PB\) will be four harmonic lines. Consequently the four points \(R\), \(A\), \(Q\), \(B\), as well as the following four, \(P\), \(G\), \(Q\), \(F\), are harmonic, and \(PR\) is the polar of the point \(Q\). It follows that \(D\), \(Q\), \(C\), \(E\) are four harmonic points and consequently that \(PD\), \(PQ\), \(PC\), \(PE\) are four harmonic lines; and since the conjugate lines \(PE\) and \(PQ\) are perpendicular to each other, we conclude that they must \NFolio{S2}{4}bisect the angle formed by the conjugate lines \(PD\), \(PC\), so that
\[DPQ = CPQ,\]
as was to be proved\Fn{Proofs of the properties we use here can be found in the following works: \emph{La Perspective} by \Name{Lambert}; \emph{les Mémoires} by M. \Name{Brianchon}; \emph{le traité des propriétés projectives} by M. \Name{Poncelet}; or in my two works entitled ``\emph{Systematische Entwickelung der Abhängigkeit geometrischer Gestalten von einander}''\Qm{54} (see vol. I, \Go{en-f-S1-229}{p. 229} of this edition) and ``\emph{Die geometrischen Constructionen, ausgeführt mittelst der geraden Linie und Eines festen Kreises}''\Qm{55} (see vol. I, \Go{en-f-S1-461}{p. 461} of this edition).}\Qt{54}{``Systematic Development of the Dependence of Geometrical Figures on One Another''}\Qt{55}{``Geometrical Constructions Carried Out by Means of the Straight Line and One Fixed Circle''}.

\Head{\HeadMark{II1-h3118}{Theorem}Theorem.}
``\Sp{The attraction exerted on an exterior point \(P\) by a homogeneous infinitesimally thin shell between two concentric, similar, and similarly situated ellipsoids is directed along the axis of the cone that has its center at the attracted point and envelops the attracting shell.}''

\Sp{Proof.} Imagine an infinitesimal element on the outer surface of the shell, and let \(C\) be a point of this element. The plane determined by this point and the axis of the cone circumscribed about the outer surface will cut that surface in an ellipse \(ACBD\), which will be touched by the two generators \(PA\), \(PB\) of the cone lying in this plane. It is also evident that the line \(AB\) is the intersection of this plane with the plane containing the curve of contact of the cone and the outer surface, and that \(Q\) is the point where the latter plane meets the axis of the cone. Since the axis \(PQ\) bisects the angle \(APB\) formed by the two generators lying in the same plane as the axis, the preceding lemma shows that the angles \(CPQ\), \(DPQ\) are equal. Now imagine a line turning about the point \(Q\) and tracing the boundary of the surface element just mentioned. This line will determine in the ellipsoidal shell two volume elements on opposite sides of the point \(Q\), and we will consider their attraction first on the interior point \(Q\) and then on the exterior point \(P\). As for the attractions these elements exert on the point \(Q\), we know that they are equal and opposite. It is on the mutual cancellation of the attractions exerted by two such opposite elements that the equilibrium of any point inside the ellipsoidal shell rests, as \Name{Maclaurin} showed by geometry alone and as \Name{Lagrange} later confirmed by analysis. Assuming this result, we conclude that the two volume elements, which we will denote for the moment by (\(C\)) and (\(D\)), satisfy the proportion
\[(C):(D) = (QC)^{2}:(QD)^{2}.\]

\NFolio{S2}{5}On the other hand, from the equality of the angles \(CPQ\) and \(DPQ\) established above, it follows that
\[QC:QD = PC:PD,\]
and hence, on comparing,
\[(C):(D) = (PC)^{2}:(PD)^{2},\]
a proportion which proves that the two elements attract the point \(P\) equally, and therefore that the resultant of these two actions is directed along the axis \(PQ\). Since this result applies to every pair of corresponding elements of the shell, the stated theorem is rigorously established.

The preceding proof also gives the following corollary:

``\Sp{Any plane passing through the point \(Q\) divides the ellipsoidal shell into two parts that exert equal attractions on the point \(P\).}''

We can also draw several geometrical truths from the preceding considerations, of which I will state just one:

``\Sp{If through the ellipse in which the ellipsoid meets any plane passing through the point \(Q\) we imagine a cone with its vertex at the point \(P\), the axis of that cone will coincide with the line \(PQ\).}''

Berlin, January 1834.

\selectlanguage{english}\frenchspacing
\UnitStart{II2}{No. 2}{2. A Theorem on Prime Numbers (1835)}
\Source{\emph{J.~reine angew. Math.} 13 (1835), pp.~356--360}
\PaperTitle{\NFolio{S2}{9}A New Theorem on Prime Numbers.}
\SecKey{II2-s1}1. The theorem to be proved here is as follows:

``\Sp{Take any prime number \(p\) and any \(p-1\) other numbers not divisible by \(p\) that give, in some order or other, the distinct remainders \(1\), \(2\), \(3\), \(\ldots\) \(p-1\), or, what is basically the same thing, are these remainders themselves taken in any order. Take any number \(n\) of these numbers, form combinations of the \((p-n)^{\text{th}}\) class with repetition but without permutation, and multiply together the numbers in each selection. The sum of all these products is always divisible by \(p\), whatever value of \(n\) you choose from \(2\) to \(p-1\) inclusive.}''

\Sp{Proof.} Multiply each side of the identity
\[x = (x-a_{1})+a_{1}\]
by \(x\): the left side by \(x\), the first term on the right by \((x-a_{2})+a_{2}\), and the second by \((x-a_{1})+a_{1}\). On putting the terms in order we get
\[x^{2} = (x-a_{1})(x-a_{2})+(a_{1}+a_{2})(x-a_{1})+a_{1}^{2}.\]
Multiplying the terms of this last equation in the same way by the respective expressions in
\[x = (x-a_{3})+a_{3} = (x-a_{2})+a_{2} = (x-a_{1})+a_{1}\]
gives
\[\begin{aligned} x^{3} = {}& (x-a_{1})(x-a_{2})(x-a_{3})+(a_{1}+a_{2}+a_{3})(x-a_{1})(x-a_{2}) \\ & +(a_{1}^{2}+a_{1}a_{2}+a_{2}^{2})(x-a_{1})+a_{1}^{3}. \end{aligned}\]

In the same way we arrive at the equation
\[\begin{aligned} x^{4} = {}& (x-a_{1})(x-a_{2})(x-a_{3})(x-a_{4}) \\ & +(a_{1}+a_{2}+a_{3}+a_{4})(x-a_{1})(x-a_{2})(x-a_{3}) \\ & +(a_{1}^{2}+a_{1}a_{2}+a_{1}a_{3}+a_{2}^{2}+a_{2}a_{3}+a_{3}^{2})(x-a_{1})(x-a_{2}) \\ & +(a_{1}^{3}+a_{1}^{2}a_{2}+a_{1}a_{2}^{2}+a_{2}^{3})(x-a_{1})+a_{1}^{4}, \end{aligned}\]
and by repeating the same procedure, at the general equation
\[\begin{aligned} x^{p-1} = {}& (x-a_{1})(x-a_{2})\ldots(x-a_{p-1}) \\ & +(a_{1}+a_{2}+\cdots+a_{p-1})(x-a_{1})(x-a_{2})\ldots(x-a_{p-2}) \\ & +(a_{1}^{2}+a_{1}a_{2}+\cdots+a_{1}a_{p-2}+a_{2}^{2}+a_{2}a_{3}+\cdots \\ & \quad \cdots+a_{p-2}^{2})(x-a_{1})(x-a_{2})\ldots(x-a_{p-3}) \\ & +\cdots \\ & +(a_{1}^{p-2}+a_{1}^{p-3}a_{2}+a_{1}^{p-4}a_{2}^{2}+\cdots+a_{2}^{p-2})(x-a_{1})+a_{1}^{p-1}, \end{aligned}\]
\NFolio{S2}{10}or, in simpler notation,
\[x^{p-1} = X_{p-1}+A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1}+A_{p-1}. \tag{1}\]
The rule for forming the terms of this equation is plain to see. The coefficient \(A_{1}\) of the second term on the right is the sum of the numbers \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\); the coefficient \(A_{2}\) of the third term is the sum of the products formed by taking the \(p-2\) numbers \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-2}\) in pairs, with repetition but without permutation, and multiplying the numbers in each pair; etc.

Now suppose \(p\) is any prime number and the numbers \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\) are not divisible by \(p\) and leave distinct remainders when divided by \(p\), hence the remainders \(1\), \(2\), \(3\), \(\ldots\) \(p-1\) in some order. Suppose further that the arbitrary number \(x\) is not divisible by \(p\). Then, on moving the last term on the right to the left side, the difference
\[x^{p-1}-a_{1}^{p-1}\]
is divisible by \(p\) by \Name{Fermat}'s theorem. Now if we give \(x\) for a moment a value such that \(x-a_{2}\) is divisible by \(p\), all the terms on the right that have \(x-a_{2}\) as a factor are divisible by \(p\), and so what is now the last term,
\[A_{p-2}X_{1} = (a_{1}^{p-2}+a_{1}^{p-3}a_{2}+a_{1}^{p-4}a_{2}^{2}+\cdots+a_{2}^{p-2})(x-a_{1}),\]
must be divisible by \(p\) as well. It must in fact be the first factor of this term that is divisible, since by hypothesis the other, \(x-a_{1}\), cannot be.

If we now also move this last term \(A_{p-2}X_{1}\) to the left side of the equation, that side is divisible by \(p\); and if we then give \(x\) a particular value such that the factor \(x-a_{3}\) is divisible by \(p\), it follows as before that what is now the last term on the right, \(A_{p-3}X_{2}\), must also be divisible by \(p\). More precisely, since neither of the two factors \(x-a_{1}\), \(x-a_{2}\) can now be divisible by \(p\), it is its coefficient, namely
\[A_{p-3} = a_{1}^{p-3}+a_{1}^{p-4}a_{2}+a_{1}^{p-4}a_{3}+a_{1}^{p-5}a_{2}^{2}+\cdots+a_{2}a_{3}^{p-4}+a_{3}^{p-3},\]
that is divisible by \(p\).

In the same way we conclude that each of the remaining coefficients \(A_{p-4}\), \(A_{p-5}\), \(\ldots\) \(A_{2}\), \(A_{1}\) is divisible by \(p\), which proves the theorem stated above.

To illustrate the theorem with an example, let
\[p = 7, \quad n = 3 \text{ and } a_{1} = 5, \quad a_{2} = 4, \quad a_{3} = 3,\]
so that
\[p-n = 7-3 = 4.\]
The numbers \(5\), \(4\), \(3\) are then to be combined in the \(4^{\text{th}}\) class with repetition but without permutation. Multiply the numbers in each combination and add the \NFolio{S2}{11}products. This gives
\[\begin{gathered} 5^{4}+5^{3}\cdot 4+5^{3}\cdot 3+5^{2}\cdot 4^{2}+5^{2}\cdot 4\cdot 3+5^{2}\cdot 3^{2}+5\cdot 4^{3}+5\cdot 4^{2}\cdot 3+5\cdot 4\cdot 3^{2}+5\cdot 3^{3}+4^{4} \\ +4^{3}\cdot 3+4^{2}\cdot 3^{2}+4\cdot 3^{3}+3^{4} \\ = 625+500+375+400+300+225+320+240+180+135+256 \\ +192+144+108+81 = 4081 = 583\cdot 7, \end{gathered}\]
a result that, as you can see, satisfies the theorem above.

\SecKey{II2-s2}2. From the first term on the right of equation (1), namely
\[X_{p-1} = (x-a_{1})(x-a_{2})(x-a_{3})\ldots(x-a_{p-1}),\]
two other familiar theorems follow easily in light of the preceding proof. Expanding this term gives
\[\begin{aligned} X_{p-1} = {}& x^{p-1}-(a_{1}+a_{2}+a_{3}+\cdots+a_{p-1})x^{p-2} \\ & +(a_{1}a_{2}+a_{1}a_{3}+\cdots+a_{p-2}a_{p-1})x^{p-3}-\cdots+a_{1}a_{2}\ldots a_{p-1}, \end{aligned}\]
or
\[X_{p-1} = x^{p-1}-\mathfrak{A}_{1}x^{p-2}+\mathfrak{A}_{2}x^{p-3}-\mathfrak{A}_{3}x^{p-4}+\cdots-\mathfrak{A}_{p-2}x+\mathfrak{A}_{p-1},\]
where, as you can see, the coefficients \(\mathfrak{A}_{1}\), \(\mathfrak{A}_{2}\), \(\mathfrak{A}_{3}\), \(\ldots\) \(\mathfrak{A}_{p-1}\) represent the simple combinations without repetition or permutation of the numbers \(a_{1}\), \(a_{2}\), \(\ldots\) \(a_{p-1}\) in the first, second, third, \(\ldots\) \((p-1)^{\text{th}}\) classes. This allows us to rewrite equation (1) as follows:
\[\left\{\begin{aligned} & (\mathfrak{A}_{1}x^{p-2}-\mathfrak{A}_{2}x^{p-3}+\mathfrak{A}_{3}x^{p-4}-\cdots+\mathfrak{A}_{p-2}x) \\ & -(A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1}) = \mathfrak{A}_{p-1}+A_{p-1}. \end{aligned}\right. \tag{2}\]

Now suppose \(x\) is divisible by \(p\), or, to the same effect, that \(x\) is equal to \(0\). The left side of the present equation is then divisible by \(p\) (because each term in the first set of parentheses contains the factor \(x\), and the coefficients of the terms in the second set are individually divisible by \(p\) by the proof above). Its right side, that is,
\[\mathfrak{A}_{p-1}+A_{p-1}, \text{ or } a_{1}a_{2}a_{3}\ldots a_{p-1}+a_{1}^{p-1},\]
must therefore also be divisible by \(p\). And since, by \Name{Fermat}'s theorem, one term, \(a_{1}^{p-1}\), leaves the remainder \(+1\) when divided by \(p\), the other,
\[a_{1}a_{2}a_{3}\ldots a_{p-1},\]
must leave the remainder \(p-1\) or \(-1\) when divided by \(p\). Or, in the simplest form,
\[1\cdot 2\cdot 3\cdot 4\ldots(p-1)+1\]
must be divisible by \(p\); that is, ``\Sp{if the product of all the numbers \(1\), \(2\), \(3\), \(\ldots\) \((p-1)\) less than a given prime number \(p\) is increased by \(1\), the sum is always divisible by \(p\)}''; this is \Name{Wilson}'s well-known theorem.

Further, if all the terms in the second set of parentheses on the left side of equation (2), namely
\[A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1},\]
are expanded \NFolio{S2}{12}in powers of \(x\), we get a sum of the form
\[\begin{aligned} & A_{1}x^{p-2}+(A_{1}B_{1}+A_{2})x^{p-3}+(A_{1}B_{2}+A_{2}C_{1}+A_{3})x^{p-4} \\ & \quad +(A_{1}B_{3}+A_{2}C_{2}+A_{3}D_{1}+A_{4})x^{p-5}+ \\ & \quad +\cdots \\ & \quad +(A_{1}B_{p-3}+A_{2}C_{p-4}+A_{3}D_{p-5}+\cdots+A_{p-2})x+S, \end{aligned}\]
where the quantities \(B_{1}\), \(B_{2}\), \(\ldots\) \(B_{p-2}\); \(C_{1}\), \(C_{2}\), \(\ldots\); \(D_{1}\), \(D_{2}\), \(\ldots\), etc. do not contain \(x\) but are, apart from their signs, only certain combinations of the numbers \(a_{1}\), \(a_{2}\), \(\ldots\) \(a_{p-2}\); \(a_{1}\), \(a_{2}\), \(\ldots\) \(a_{p-3}\); \(\ldots\).

Substitute these values into equation (2),
\[\left\{\begin{aligned} & (\mathfrak{A}_{1}x^{p-2}-\mathfrak{A}_{2}x^{p-3}+\mathfrak{A}_{3}x^{p-4}-\cdots+\mathfrak{A}_{p-2}x) \\ & -(A_{1}X_{p-2}+A_{2}X_{p-3}+A_{3}X_{p-4}+\cdots+A_{p-2}X_{1}) = \mathfrak{A}_{p-1}+A_{p-1}, \end{aligned}\right.\]
and note that this equation must hold whatever value is assigned to \(x\). It follows that the coefficients of equal powers of \(x\) must be equal, so that we must have, as exact equalities,
\[\mathfrak{A}_{1} = A_{1}; \quad -\mathfrak{A}_{2} = A_{1}B_{1}+A_{2}; \quad \mathfrak{A}_{3} = A_{1}B_{2}+A_{2}C_{1}+A_{3}; \quad \ldots.\]
Now the proof above shows that each of the quantities \(A_{1}\), \(A_{2}\), \(A_{3}\), \(\ldots\) \(A_{p-2}\), taken separately, is divisible by \(p\). It follows from the last equations that each of the quantities
\[\mathfrak{A}_{1}, \quad \mathfrak{A}_{2}, \quad \mathfrak{A}_{3}, \quad \mathfrak{A}_{4}, \quad \ldots \quad \mathfrak{A}_{p-2}\]
must also be divisible by \(p\). That is:

``\Sp{Given a prime number \(p\) and any \(p-1\) other numbers \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\) that are not divisible by \(p\) and do not give equal remainders, or that in the simplest form are the numbers \(1\), \(2\), \(3\), \(4\), \(\ldots\) \(p-1\) themselves, both the sum of these numbers \(\mathfrak{A}_{1}\) and the sums of their products when they are combined \(2\), or \(3\), or \(4\), \(\ldots\) or \(p-2\) at a time without repetition or permutation, that is, \(\mathfrak{A}_{2}\), \(\mathfrak{A}_{3}\), \(\mathfrak{A}_{4}\), \(\ldots\) \(\mathfrak{A}_{p-2}\), are divisible by \(p\).}''

This theorem, as is well known, was first proved by \Name{Lagrange}.

I should add that the quantity \(\mathfrak{A}_{3}\), that is, the sum of the products taken three at a time, is not only divisible by \(p\) but is also always divisible by \(p^{2}\), as is easy to prove. It can also be proved that the sum of the products of the numbers \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) \(a_{p-1}\), combined \(2\), or \(3\), or \(4\), \(\ldots\) at a time with repetition but without permutation, is always divisible by \(p\); and that the same holds when the second, or third, or fourth, \(\ldots\) powers of the same numbers are combined in the same way or in one of the ways indicated above.

Berlin, December 1834.

\selectlanguage{english}\frenchspacing
\UnitStart{II3}{No. 3}{3. Problems and Theorems (1835, a) (1835)}
\Source{\emph{J.~reine angew. Math.} 13 (1835), pp.~361--364}
\PaperTitle{\NFolio{S2}{15}Problems and Theorems.}
\SecKey{II3-s1}1. The sum of all fractions of the form
\[\frac{1}{(2+x)^{2+y}-1},\]
where \(x\) and \(y\) must each run through every positive integer from \(0\) onward, is equal to \(1\), on the condition, however, that every fraction given more than once by this form, such as \(\frac{1}{63}\), which can be written in this form in three ways, namely
\[\frac{1}{2^{6}-1}, \quad \frac{1}{4^{3}-1}, \quad \frac{1}{8^{2}-1},\]
is counted only once. This can also be achieved by requiring that \(2+x\) not be a higher power (that is, a second, third, fourth, etc., power) of any number, from which it follows that \(x\) cannot be \(6\), \(7\), \(14\), \(23\), \(25\), \(30\), \(34\), \(47\), \(62\), \(79\), etc. In symbols, then:
\[\begin{aligned} 1 = \sum\frac{1}{(2+x)^{2+y}-1} = {}& \frac{1}{3}+\frac{1}{7}+\frac{1}{8}+\frac{1}{15}+\frac{1}{24}+\frac{1}{26}+\frac{1}{31}+\frac{1}{35}+\frac{1}{48}+\frac{1}{63} \\ & +\frac{1}{80}+\frac{1}{99}+\frac{1}{120}+\frac{1}{124}+\frac{1}{127}+\cdots \text{ ad infinitum.} \end{aligned}\]

\SecKey{II3-s2}2. The sum of all the negative powers, from the second onward, of all positive integers, from \(2\) onward, is equal to \(1\), or in symbols:
\[1 = \Sigma(2+x)^{-2}+\Sigma(2+x)^{-3}+\Sigma(2+x)^{-4}+\Sigma(2+x)^{-5}+\cdots \text{ ad infinitum},\]
where under each summation sign \(x\) is to take all the positive integer values \(0\), \(1\), \(2\), \(3\), \(4\), \(\ldots\).

In particular, this gives the familiar theorem:

``\Sp{That the negative second powers of all positive integers form a convergent series.}''

\NFolio{S2}{16}It follows further that, since we can, as is well known, give the values of the individual sums
\[\Sigma(2+x)^{-2}, \quad \Sigma(2+x)^{-4}, \quad \Sigma(2+x)^{-6}, \quad \ldots \quad \Sigma(2+x)^{-2n},\]
we can also express, if not the values of the individual sums
\[\Sigma(2+x)^{-3}, \quad \Sigma(2+x)^{-5}, \quad \ldots \quad \Sigma(2+x)^{-2n+1},\]
then at least the value of their sum, for the preceding theorem gives
\[\begin{aligned} & \Sigma(2+x)^{-3}+\Sigma(2+x)^{-5}+\Sigma(2+x)^{-7}+\cdots \\ & \quad = 1-[\Sigma(2+x)^{-2}+\Sigma(2+x)^{-4}+\Sigma(2+x)^{-6}+\cdots]. \end{aligned}\]

\SecKey{II3-s3}3. Combining the two preceding theorems, 1 and 2, gives the following theorem:

``The sum of all fractions of the form
\[\frac{1}{(2+x)^{2+y}[(2+x)^{2+y}-1]}\]
is equal to the sum of all fractions (or negative powers) of the form
\[(2+z)^{-(2+y)},\]
where for \(y\) one must take every positive integer from \(0\) onward, but for \(x\) only those positive integers for which the sum \(2+x\) is not a (higher) power of any number (as above in Theorem 1); for \(z\), on the other hand, one must take all the positive integers excluded for \(x\), so that the sum \(2+z\) must always be some higher power. Under these conditions, then,
\[\sum\frac{(2+x)^{-(2+y)}}{(2+x)^{2+y}-1} = \Sigma(2+z)^{-(2+y)},\]
or
\[\begin{aligned} & \frac{1}{12}+\frac{1}{56}+\frac{1}{72}+\frac{1}{240}+\frac{1}{600}+\frac{1}{702}+\frac{1}{992}+\cdots \text{ ad infinitum} \\ & = \frac{1}{16}+\frac{1}{64}+\frac{1}{64}+\frac{1}{81}+\frac{1}{256}+\frac{1}{256}+\cdots \text{ ad infinitum.''} \end{aligned}\]

The preceding three theorems can be proved by a quite elementary argument.

\SecKey{II3-s4}4. Denote the straight lines joining three fixed points \(A\), \(B\), \(C\) to any fourth point \(P\) in their plane by \(a\), \(b\), \(c\), and the angles they make with one another by (\(ab\)), (\(bc\)), (\(ca\)). If the point \(P\) is to have the property that the sum of the \(x^{\text{th}}\) powers of the lines \(a\), \(b\), \(c\) is a minimum, that is,
\[a^{x}+b^{x}+c^{x} = \text{ min.},\]
\NFolio{S2}{17}then in general the following two conditions must hold:
\[a^{x-1}\sin(ca) = b^{x-1}\sin(bc) \tag{\(\alpha\)}\]
and
\[a^{x-1}\sin(ab) = c^{x-1}\sin(bc). \tag{\(\beta\)}\]
This theorem includes, in particular, two familiar theorems\Fn{On the other hand, it is a special case of a theorem more general in several respects, which I will prove on another occasion.}, which we get if we

1) set \(x\) equal to \(2\), or require the sum of the squares \(a^{2}+b^{2}+c^{2}\) to be a minimum. In this case \(P\) is the center of gravity of the triangle \(ABC\), and the conditions are
\[a\sin(ca) = b\sin(bc)\]
and
\[a\sin(ab) = c\sin(bc);\]

2) set \(x\) equal to \(1\), or require the sum of the three distances \(a+b+c\) to be a minimum, so that \(P\) is to be the point of least distance from the three fixed points \(A\), \(B\), \(C\). In this case the preceding conditions reduce to
\[\sin(ab) = \sin(ca) = \sin(bc),\]
or equivalently
\[(ab) = (ca) = (bc).\]

\SecKey{II3-s5}5. If in the preceding theorem (4) we give the exponent \(x\) all possible values, or let \(x\) vary continuously, what then is the locus of the point \(P\), and what special relation does this locus have to the three fixed points \(A\), \(B\), \(C\)?

\SecKey{II3-s6}6. For any points on a conic section, the radius of curvature can be constructed in the following very simple way.

Suppose, for example, that an ellipse \(ABC\) (Plate I, \Go{en-fig-II3.2}{Fig. 2}) is given and we are to find the radius of curvature at any point \(C\).

\Figs{\OneFig{II3.2}{2}}
Draw an axis \(AB\) of the ellipse (it does not matter which), draw the tangent \(CD\) at the point \(C\) as far as its intersection with the axis at \(D\), and at \(C\) erect the normal \(CM\) to the tangent. With the tangent \(CD\) as radius, draw a circle about \(C\) that meets the axis \(AB\) a second time at \(E\); draw the line \(CE\), which meets the ellipse a second time at \(F\), and erect the perpendicular \(GM\) to the chord \(CF\) at its midpoint \(G\). This meets the normal \(CM\) at the center of curvature \(M\), so that \(MC\) is the required radius of curvature.

\ShortRule
\NFolio{S2}{18}\Sp{Remark} on paper No. 14 in vol. XIII of \Name{Crelle}'s Journal. The result found here, ``that ordered combinations with repetition can be derived from ordered combinations without repetition,'' is also found in the ``\emph{Analysis}'' of \Name{Schweins}, from 1820, and this same distinguished combinatorialist treated the same subject especially clearly and fully in his more recent work ``\emph{Grössenlehre, systematisch bearbeitet},'' Leipzig, Leop. Voss, 1833.

\selectlanguage{english}\frenchspacing
\UnitStart{II4}{No. 4}{4. The Tangent to the Lemniscate (1835)}
\Source{\emph{J.~reine angew. Math.} 14 (1835), pp.~80--82}
\PaperTitle{\NFolio{S2}{21}A Simple Construction of the Tangent to the General Lemniscate.}
\SecKey{II4-s1}1. Since the lemniscate has come up several times of late in certain physical investigations, I do not think it useless to give here the following simple construction of its tangent at any point.

As is well known, the general lemniscate can be characterized as follows:

``\Sp{If the base \(AB\)} (Plate II, \Go{en-fig-II4.1}{Fig. 1}) \Sp{of a triangle is given in length and position, and the rectangle formed by the other two sides \(AC\), \(BC\) is given in area, the locus of the apex \(C\) is a lemniscate.}'' Or conversely:

\Figs{\OneFig{II4.1}{1}}
``\Sp{On the principal axis of a lemniscate there are always two base points \(A\), \(B\) with the property that if rays are drawn from them to any point \(C\) on the perimeter, the rectangle formed by any two such focal radii \(AC\), \(BC\) has constant area.}''

It follows immediately from this characterization that the curve in question has a center halfway between the two base points \(A\), \(B\), and that the curve is confined to a finite region. Suppose \(D\), \(E\) are the endpoints or vertices of the principal axis. Let 1) the principal axis be given by
\[DE = 2d, \text{ so that } d = MD = ME,\]
2) the distance between the base points be given by
\[AB = 2c, \text{ so that } c = MA = MB,\]
and 3) the constant area of the rectangle formed by any two corresponding focal radii \(AC\), \(BC\), or \(a\), \(b\), be equal to \(h^{2}\). Then
\[h^{2} = ab = (d+c)(d-c) = d^{2}-c^{2},\]
\NFolio{S2}{22}and the three different shapes that the curve can have in general can be specified by the following conditions:

\(\alpha\)) if \(h^{2} > c^{2}\), the curve is connected throughout and in general has an indentation at the vertices of its second axis;

\(\beta\)) if \(h^{2} = c^{2}\), the curve crosses itself at its center \(M\), so that this point is a double point of the curve, and in fact is what is called a point of inflection for each branch; the two tangents at this point are perpendicular to one another, and the point divides the curve into two closed, congruent parts lying in vertical angles formed by those tangents;

\(\gamma\)) if \(h^{2} < c^{2}\), the curve consists of two isolated, congruent parts, each of which appears to the eye as a closed curve, with one enclosing the base point \(A\) and the other the base point \(B\).

It is often only in the form (\(\beta\)) that the curve is called a ``\Sp{lemniscate}''\Fn{On this special lemniscate, cf. the first theorem of the next paper (p. 27).}.

\SecKey{II4-s2}2. With the characteristic property of the general lemniscate just mentioned in mind, we arrive by the following argument at a construction of its tangent at any point.

Draw the focal radii \(a\) and \(b\), \(a_{1}\) and \(b_{1}\) to the endpoints \(C\), \(C_{1}\) of any arc of the curve. Then, by (1) above,
\[ab = a_{1}b_{1} = h^{2},\]
and it follows that
\[a:a_{1} = b_{1}:b.\]

Now draw the secant \(CC_{1}\), and in the triangle \(CAC_{1}\) bisect the angle at the vertex \(A\) with the line \(AA_{1}\) and its adjacent supplementary angle with the line \(AA_{2}\). Similarly, in the triangle \(CBC_{1}\) bisect the angle at the vertex \(B\) and its adjacent supplementary angle with the lines \(BB_{1}\), \(BB_{2}\). As is well known, these lines divide the common base \(CC_{1}\) of the two triangles so that the segments are in the same ratio as the other two sides, that is,
\[CA_{1}:C_{1}A_{1} = CA_{2}:C_{1}A_{2} = a:a_{1}\]
and
\[C_{1}B_{1}:CB_{1} = C_{1}B_{2}:CB_{2} = b_{1}:b.\]
From the preceding proportion
\[a:a_{1} = b_{1}:b\]
\NFolio{S2}{23}it follows easily that
\[CA_{1} = C_{1}B_{1}\]
and
\[CA_{2} = C_{1}B_{2}.\]

The lines \(AA_{1}\) and \(AA_{2}\) are at right angles to one another, since they bisect adjacent supplementary angles, and for the same reason the lines \(BB_{1}\) and \(BB_{2}\) are perpendicular to one another. Now move the secant \(CC_{1}\) so that its intersections \(C\), \(C_{1}\) with the curve come closer and closer together, for example by letting it turn about \(C\), until at last \(C_{1}\) coincides with \(C\). The secant then becomes a tangent, and the lines \(AA_{1}\), \(BB_{1}\) come to coincide with the fixed rays \(AC\), \(BC\), respectively. Thus the tangent at any point \(C\) of the curve is found by the following simple procedure.

``\Sp{Draw the two focal radii \(AC\), \(BC\) to the given point \(C\), erect at the base points \(A\), \(B\) the perpendiculars \(AA_{2}\), \(BB_{2}\) to those radii, and draw between these perpendiculars the line \(A_{2}CB_{2}\) that is bisected by the point \(C\), so that}
\[CA_{2} = CB_{2}.\]
\Sp{This line is the required tangent.}''

Berlin, December 1834.

\selectlanguage{english}\frenchspacing
\UnitStart{II5}{No. 5}{5. Problems and Theorems (1835, b) (1835)}
\Source{\emph{J.~reine angew. Math.} 14 (1835), pp.~88--92}
\PaperTitle{\NFolio{S2}{27}Problems and Theorems.}
\SecKey{II5-s1}1. \Sp{Theorem.} On the principal axis \(DE\) (Plate II, \Go{en-fig-II5.2}{Fig. 2}) of an ordinary lemniscate\Fn{Cf. the preceding paper on the general lemniscate (1, \(\beta\)), p. 22.}, find the point \(F\) or \(G\) that is the fourth harmonic point with respect to the vertices \(D\), \(E\) of this axis and one or the other base point \(A\) or \(B\), and is associated with that base point. From this point drop a perpendicular \(FH\) or \(GK\) to any real diameter of the curve, that is, to any straight line \(HK\) that passes through the center \(M\) of the curve and also intersects it in two points \(L\), \(N\). Then the rectangle whose sides are the distances from the foot of this perpendicular to the endpoints of that diameter, that is, the rectangle \(HL\cdot HN\) or \(KN\cdot KL\), has the same area for all diameters. This area is the square of half the principal axis, that is, \(MD^{2}\), and hence equals the area of the curve (if the two regions it encloses are both counted positively).

\Figs{\OneFig{II5.2}{2}}
\SecKey{II5-s2}2. If we drop perpendiculars from an arbitrary point \(p\) in the plane of any given curve \(A\) to the tangents of that curve, their feet lie on another definite curve \(B\), and the question is:

\(a\)) how can we express the area of the curve \(B\), and

\(b\)) how can we express its length, if the curve \(A\) and the position of the point \(p\) are given? And further:

\(c\)) where must the point \(p\) lie relative to the curve \(A\) to make the area, or

\(d\)) to make the length of the curve \(B\) a \Sp{minimum}? And finally:

\(e\)) what is the locus of the point \(p\) if the area or the length of \(B\) is given?

\SecKey{II5-s3}\NFolio{S2}{28}3. Suppose the given curve \(A\) (2) is closed and everywhere convex, and let it roll on a fixed straight line \(G\) until it has made one complete turn. Every point \(p\) thought of as rigidly attached to it (whether on, inside, or outside \(A\)) will trace a curve, which we may denote by \(pp_{1}\) if \(p_{1}\) is the position of the tracing point at the end of its motion. Further, let \(g\) and \(g_{1}\) be the points at which the rolling curve \(A\) touches the fixed straight line \(G\) at the beginning and at the end of the motion, and draw the straight lines \(pg\), \(p_{1}g_{1}\). We get a quadrilateral \(pgg_{1}p_{1}p\) with a partly curved boundary: of its three straight sides, two, namely \(pg\) and \(p_{1}g_{1}\), are equal and parallel, and the third, \(gg_{1}\), is equal to the perimeter of the curve \(A\). (The fourth side is the curve \(pp_{1}\) just mentioned.) We may now ask:

\(a\)) how can we express the area of the quadrilateral \(pgg_{1}p_{1}p\), and

\(b\)) how can we express the length of the curve \(pp_{1}\), if the rolling curve \(A\) and the position of the tracing point \(p\) relative to it are given? And further:

\(c\)) where must the point \(p\) lie (relative to \(A\)) to make the area of the quadrilateral, or

\(d\)) to make the length of the curve \(pp_{1}\) a minimum? And finally:

\(e\)) what is the locus of the point \(p\) if the area of the quadrilateral \(pgg_{1}p_{1}p\), or the length of the curve \(pp_{1}\), is given?

The same questions are to be asked when the curve \(A\) rolls on a given fixed circle or on any other given fixed curve (instead of on the straight line \(G\)).

If we take one and the same curve \(A\) and the same point \(p\) in this problem and in the preceding one (2), what remarkable relation then holds between the areas of the curve \(B\) and the quadrilateral \(pgg_{1}p_{1}p\), and what relation between the lengths of the curves \(B\) and \(pp_{1}\)? It is this relation that makes the two problems depend on each other, so that they really amount to a single problem.

\SecKey{II5-s4}4. If the lengths of the bases of two triangles are given separately, and if the sum of the four remaining sides is given, find those four sides individually so that the sum of the areas of the two triangles is a \Sp{maximum}. Or conversely: If the sum of the areas of two triangles is given and their bases are given separately, find their remaining four sides in the case where their sum is a \Sp{minimum}.

The same questions are to be applied to quadrilaterals, pentagons, etc. They lead in the end to the following questions:

\SecKey{II5-s5}\NFolio{S2}{29}5. If the bases (or chords) of two circular segments (from different circles) are given separately, and if either \(\alpha\)) the sum of their arcs or \(\beta\)) the sum of their areas is given, find the ratio of the radii of the two circles, or the ratio of the arcs, or the ratio of the areas of the segments, that must hold for the sum of the areas of the segments to be a \Sp{maximum} in case (\(\alpha\)), or for the sum of the arcs to be a \Sp{minimum} in case (\(\beta\)).

\SecKey{II5-s6}6. If the bases of two triangular pyramids are given in shape and size, and if in addition either \(\alpha\)) the sum of the areas of their six remaining faces or \(\beta\)) the sum of their volumes is given, the question is: how must their surface areas, or their volumes, be related for the sum of their volumes to be a \Sp{maximum} in the first case (\(\alpha\)), or for the sum of their surface areas (and hence also the combined area of their \(6\) lateral faces) to be a \Sp{minimum} in the other case (\(\beta\))?

The same questions for \(4\)-, \(5\)-, \(6\)-, \(\ldots\) \(n\)-sided pyramids; likewise for cones when, for example, the given bases are circles.

\SecKey{II5-s7}7. If the bases (or base circles) of two spherical segments are given separately, and if either \(\alpha\)) the sum of their surface areas or \(\beta\)) the sum of their volumes is given, the question is: how must the radii of the corresponding spheres, or the surface areas or volumes of the segments, be related for the sum of the volumes to be a \Sp{maximum} in case (\(\alpha\)), or for the sum of the surface areas to be a \Sp{minimum} in case (\(\beta\))?

\SecKey{II5-s8}8. If two opposite edges of a triangular pyramid are given in length and lie on two given fixed straight lines \(A\), \(A_{1}\), then, as is well known, the volume of the pyramid is constant, wherever those edges are placed on the fixed lines. ``The surface area of the pyramid, on the other hand, is a \Sp{minimum} when the edges are placed so that the line joining their midpoints is perpendicular to both.''

\SecKey{II5-s9}9. Given any three infinite fixed straight lines in space, no two of which lie in a plane, find, \Sp{first}, among all triangles whose vertices lie on the three lines, respectively, the one whose \(a\)) perimeter, or \(b\)) area, or \(c\)) circumscribed circle is a \Sp{minimum}\Fn{The triangle sought with the least perimeter necessarily has the property that the lines bisecting its angles are perpendicular to the three given fixed lines, respectively.}; or find, \NFolio{S2}{30}\Sp{second}, among all spheres that touch the three lines, the \Sp{smallest}.

\SecKey{II5-s10}10. If the bases of three triangles in space are given in length and position, and their apices are to meet at a single point, find the position of that point for which the sum of the areas of the three triangles is a \Sp{minimum}. --- If, further, the three bases are given in length and are to lie respectively on any three infinite straight lines given in position in space, find their positions on those lines, as well as the position of their common apex, for which the sum of their areas is a \Sp{minimum}.

\SecKey{II5-s11}11. If any curve \(C\) of double curvature is given, and we draw straight lines from an arbitrary point \(P\) in space to all its points, these lines fill out a curved conical surface \(F\). Find the point \(P\) for which the area of \(F\) is a \Sp{minimum}.

This problem becomes simpler if, instead of the curve \(C\), we are given any straight-sided skew polygon (quadrilateral, pentagon, etc.) in space.

\SecKey{II5-s12}12. If the sides (or their extensions) of any equilateral \(n\)-gon in the plane pass respectively through any \(n\) given points, find the locus of each of its vertices separately\Fn{The length of the sides of the \(n\)-gon in question is of course arbitrary; nor need it be convex, but it is to be taken in the most general sense.}. --- Among the various \(n\)-gons, is there in general one with the property that if we draw perpendiculars to its sides at the given \(n\) points, they all meet at one and the same point?

The same questions arise if the sides of the \(n\)-gon, instead of being equal, are to stand in any given ratio to one another, for example if they are to be proportional to any \(n\) given magnitudes.

\SecKey{II5-s13}13. If the vertices of \(\alpha\)) an equilateral or \(\beta\)) an equiangular plane \(n\)-gon lie in order on any \(n\) fixed infinite straight lines, what curves do its sides, taken separately, envelop in the one case (\(\alpha\)) and in the other (\(\beta\))?

\SecKey{II5-s14}14. If on a given circle \(ADBE\) (Plate II, \Go{en-fig-II5.3}{Fig. 3}) we let an arc \(AB\), one of whose endpoints, \(A\), is fixed, grow continuously from zero, its center of gravity \(C\) traces a curve \(ACM\). What property does this barycentric curve have? --- It is easy to see that it passes through the center \(M\) of the \NFolio{S2}{31}circle as often as the moving endpoint \(B\) of the arc goes around its circumference, or returns to the fixed endpoint \(A\); that it touches the fixed diameter \(AME\) there (at \(M\)) just as often; and that, in addition, on each subsequent revolution of the point \(B\) it traces a loop, with the loops growing smaller and smaller so that each encloses the next. It is also easy to see that every tangent \(BC\) to the barycentric curve passes through the moving endpoint \(B\) of the arc \(AB\) whose center of gravity is the point of contact \(C\) of the tangent.

\Figs{\OneFig{II5.3}{3}}
The same question is to be asked in general when any curve is given instead of the circle.

The question can also be reversed, that is, given a barycentric curve, we can look for the curve to which it belongs. For example, if the barycentric curve is a circle, what is the corresponding curve? Or again, if the tangent \(BC\) is to have a constant ratio to the arc \(AC\), say \(2:3\), what then is the given curve \(ADBE\)?

\SecKey{II5-s15}15. Questions similar to those in the preceding problem (14) arise if we consider the center of gravity of the segment (instead of the arc) \(ADB\), where again the point \(A\) remains fixed and the other point \(B\) moves along the given curve. --- The same questions also arise for the center of gravity of a variable sector \(AMB\), when \(M\) is any fixed pole (not necessarily the center of the given curve, which is arbitrary), and one side \(MA\) of the sector is fixed while the other \(MB\) turns about the pole \(M\)\Fn{It is easy to see that the moving side \(MB\) of the sector (or, in the first case, the chord \(AB\) of the segment) is divided in a constant ratio by the tangent to the barycentric curve at the center of gravity of the sector in question: the part adjoining the fixed point \(M\) (or \(A\)) is to the other as \(2:1\).}. Moreover, the present problem can be reduced to the preceding one (14), or rather it really amounts to the same problem.

It hardly needs saying that similar questions are to be posed for curved surfaces, as well as for curves of double curvature.

\SecKey{II5-s16}16. We learn in elementary geometry under what conditions an \(n\)-gon in the plane is determined: which and how many of its elements, sides and angles, must be given to determine the rest.

We would now have to investigate under what conditions a skew \(n\)-gon in space is determined, that is, which and how many of its \(3n\) elements or parts (namely \(n\) sides, \(n\) angles, and \(n\) dihedral angles) must be given for all the missing ones to be \NFolio{S2}{32}determined from them. --- If, for example, in general only \(6\) parts may be missing, it would follow that a skew \(n\)-gon is determined by \Sp{only two kinds} of elements, for example by sides and angles alone, only up to the hexagon, while from the heptagon on, three kinds of elements are necessary to determine the subsequent skew polygons. One example of a polygon determined by just two kinds of elements, say by sides and angles, is the skew quadrilateral when all four sides and two angles at the ends of one side are given; the skew pentagon is determined when all \(5\) sides and \(4\) angles are given, and the skew hexagon when all the sides and all the angles are given.

The word ``\Sp{determined}'' is to be taken here in the broader sense that there are not infinitely many, but only a definite number of distinct polygons with the given elements. In the cases where more than \Sp{one} polygon is possible, further conditions must be added to the problem before we can conclude that two polygons formed from the same given parts are congruent, just as in certain cases of congruence for plane polygons.

\selectlanguage{english}\frenchspacing
\UnitStart{II6}{No. 6}{6. Problems and Theorems (1836) (1836)}
\Source{\emph{J.~reine angew. Math.} 15 (1836), pp.~373--378}
\PaperTitle{\NFolio{S2}{35}Problems and Theorems.}
\SecKey{II6-s1}1. Let \(n\) arbitrary planes \(A\), \(B\), \(C\), \(D\), \(\ldots\) be given (for example, the planes in which the faces of some polyhedron lie), and pass an arbitrary plane \(P\) through any fixed point \(K\). Call the angles it makes with them \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), respectively, and multiply the cosines of these angles by the corresponding arbitrary given quantities \(a\), \(b\), \(c\), \(d\), \(\ldots\). The sum of these products will then have some definite value \(S\), so that
\[a\cos\alpha+b\cos\beta+c\cos\gamma+d\cos\delta+\cdots = S.\]
If the plane \(P\) is now to move about the fixed point \(K\) so that (even as the angles \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) change) the sum \(S\) remains constant, it always touches a certain right cone \(K\) (of the second degree) whose axis \(Q\) is fixed. That is, the infinitely many cones \(K\) that arise when we take the generating plane in different initial positions, with the value \(S\) changing at the same time, have a common axis \(Q\). The limits of the family of cones are, on the one hand, the axis \(Q\), where the generating angle of the cone is \(0\), and on the other hand the plane \(R\) perpendicular to the axis \(Q\) at the point \(K\), where the generating angle is \(\frac{1}{2}\pi\). At these limits the value \(S\) reaches its minimum and maximum. (The plane \(R\) is therefore the only one of its kind, since a certain value \(S_{1}\) corresponds to it alone; on the other hand, all planes through the axis \(Q\) have in common a particular value \(S_{2}\), and these two values are thus the least and greatest of all, or the limits of \(S\).)

If we take any other fixed point \(K_{1}\) instead of \(K\), then of course the new limits \(Q_{1}\) and \(R_{1}\) are parallel to the former ones, that is,
\[Q_{1} \parallel Q \text{ and } R_{1} \parallel R.\]

\SecKey{II6-s2}2. If any net of straight-sided convex polygons is given in the plane, with a boundary that is itself a convex polygon, \NFolio{S2}{36}show whether it is always possible to make an analogous net that agrees with the given one in the number and kinds of its polygons and in how they are joined, but has the property that a circle can be circumscribed about each polygon separately.

\SecKey{II6-s3}3. Let \(AB\) (Plate III, \Go{en-fig-II6.1}{Fig. 1}) be the major axis, \(C\), \(D\) the foci, and \(M\) the center of an ellipse. If the axis is divided by any point \(X\) between the foci into two segments \(AX\), \(BX\), and circles with these radii are drawn about the foci \(C\), \(D\), respectively, then, as is well known, they intersect in two points \(a\), \(b\) on the ellipse. If conversely circles with radii \(AX\), \(BX\) are drawn about \(D\), \(C\), respectively, they too intersect in two points \(\alpha\), \(\beta\) on the ellipse; and \(a\) and \(\alpha\) are the endpoints of a diameter, as are \(b\) and \(\beta\). The diameters \(a\alpha\), \(b\beta\) are equal to each other and make equal angles with the axis \(AB\). In the same way, to every other point \(Y\) of the axis between \(C\) and \(D\) there correspond four definite points \(a_{1}\), \(b_{1}\), \(\alpha_{1}\), \(\beta_{1}\) on the ellipse, or two diameters \(a_{1}\alpha_{1}\), \(b_{1}\beta_{1}\) equal to each other and equally inclined to the axis \(AB\). If we now ask where two points \(X\), \(Y\) must lie on the axis for their corresponding diameters to be associated with each other, that is, for \(a\alpha\) and \(a_{1}\alpha_{1}\) to be conjugate diameters of the ellipse, and likewise \(b\beta\) and \(b_{1}\beta_{1}\), we will find that the points depend on each other according to a definite law, which the following construction makes clear at a glance. Draw a semicircle \(MED\) on half the distance between the foci, say on \(MD\), take any point \(E\) on it, draw the chords \(ME\), \(DE\), and lay off their lengths from the center \(M\) in opposite directions along the axis, for example,
\[ME = MX \text{ and } DE = MY.\]
The points \(X\), \(Y\) will then always satisfy the required condition. (If the point \(E\) is the midpoint of the semicircle, the two pairs of conjugate diameters coincide, and these are then the \Sp{equal} conjugate diameters. Something similar happens if the point \(E\) is taken at either endpoint \(M\) or \(D\) of the semicircle, in which case the axes of the ellipse correspond to it.)

\Figs{\OneFig{II6.1}{1}}
What is the analogous theorem for the hyperbola?

\SecKey{II6-s4}4. Consider any hyperbola, with foci \(C\) and \(D\) (Plate III, \Go{en-fig-II6.2}{Fig. 2}), a vertex \(A\) of its principal axis, and center \(M\). Take any point \(E\) on the hyperbola, say on the branch that encloses the focus \(C\), draw the focal radii \(CE\), \(DE\), and lay off half the axis \(MA\) from \(E\) on each, but on the extension of the first, \(CE\), beyond \(E\). The endpoints \NFolio{S2}{37}\(F\), \(G\) of the segments so laid off (\(EF = EG = MA\)) always lie on the diameter of the hyperbola associated with the diameter \(ME\). Or: If an isosceles triangle \(FEG\), whose legs \(FE\), \(GE\) have constant length, moves so that its three sides \(FE\), \(FG\), \(GE\), or their extensions, always pass respectively through three fixed points \(C\), \(M\), \(D\) of a straight line, with the point \(M\), about which the base \(FG\) turns, midway between the other two, \(C\), \(D\), then its apex \(E\) traces a hyperbola with \(M\) as center and \(C\), \(D\) as foci. Half its principal axis (\(MA\)) is equal to the constant legs of the triangle, and the ray \(ME\) is always the diameter conjugate to the base \(MGF\).

\Figs{\OneFig{II6.2}{2}}
What is the analogous theorem for the ellipse?

An analogous theorem also holds for spherical conic sections; it differs from the theorems in the plane only in respect of the conjugate diameters (\(ME\), \(MGF\)).

\SecKey{II6-s5}5. Divide two sides \(ac\), \(bc\) of any given triangle \(acb\) at two points \(x\), \(y\), respectively, so that
\[ax:cy = ac:bc\]
(in which case we always also have
\[cx:by = ac:bc,\]
so that the lower segment of one side is to the upper segment of the other as the former side is to the latter), and so that the straight line \(xy\) joining the points of division has minimum length. (This problem is to be solved geometrically.)

\SecKey{II6-s6}6. ``\Sp{If the bases \(a\), \(a_{1}\) of any two straight-sided plane polygons, an \(N\)-gon and an \(N_{1}\)-gon, are given together with the sum of their perimeters \(U+U_{1}\), then the sum of their areas \(F+F_{1}\) is greatest when 1) each polygon is inscribed in a circle; when 2) within each polygon the undetermined sides are all equal, so that a circle can touch these sides in each polygon; and when finally 3) these two partly inscribed circles are equal.}'' And conversely: ``\Sp{If the bases \(a\), \(a_{1}\) and the sum of the areas \(F+F_{1}\) are given, the sum of the perimeters \(U+U_{1}\) is a minimum when the polygons satisfy the same three conditions just stated.}''

This general theorem of course also holds when the two polygons are of the same kind, that is, when the number of sides \(N\) equals \(N_{1}\).

\NFolio{S2}{38}If in particular we take
\[N = N_{1} = 3,\]
the theorem corresponds to the problem (4) that I posed in vol. XIV, p. 89, of \Name{Crelle}'s Journal\Fn{Cf. vol. II, \Go{en-f-S2-28}{p. 28} of this edition.}, for which, it seems, no satisfactory solution has yet come in.

The following two theorems, among others, follow from the preceding one.

\SecKey{II6-s7}7. ``\Sp{If the straight bases \(a\), \(a_{1}\) and the sum of the perimeters \(U+U_{1}\) of any two figures \(A\), \(A_{1}\)} (whose boundaries, apart from those bases, are quite arbitrary and may be made up of straight lines, of curves, or of both) \Sp{are given, then the sum of their areas \(F+F_{1}\) is greatest when both figures are segments of equal circles.}'' And conversely: ``\Sp{If the bases \(a\), \(a_{1}\) and the sum of the areas are given, then under the same condition the sum of the perimeters of the two figures is a minimum.}''

\SecKey{II6-s8}8. I. ``\Sp{If the bases \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) and the sum of the perimeters \(U_{1}+U_{2}+U_{3}+\cdots\) of any number of straight-sided plane polygons \(N_{1}\), \(N_{2}\), \(N_{3}\), \(\ldots\) are given, the sum of their areas \(F_{1}+F_{2}+F_{3}+\cdots\) is a maximum when 1) each polygon is inscribed in a circle; when 2) the undetermined sides of each are equal to one another and can thus} (by 1) \Sp{be touched by a circle; and when 3) all these partly inscribed circles are equal.}'' And conversely: ``\Sp{If the bases of the polygons are given together with the sum of their areas, then under the same three conditions the sum of their perimeters is a minimum.}''

II. ``\Sp{If the straight bases \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) and the sum of the perimeters \(U_{1}+U_{2}+U_{3}+\cdots\) of arbitrary figures \(A_{1}\), \(A_{2}\), \(A_{3}\), \(\ldots\) are given, the sum of their areas is a maximum when they are all segments of equal circles. If the bases and the sum of the areas are given, then under the same condition the sum of the perimeters is a minimum.}''

\Sp{Note.} The difficulties that often arise in theorems on maximum and minimum in geometry, and that not infrequently defy the usual general rules, tempted me to try treating such theorems by geometry alone, so as to find out what really lies behind them. With many theorems my efforts were \NFolio{S2}{39}rewarded with complete success; and although with others they have so far come to nothing, I still believe that in most cases it will be possible to reach a favorable result. At the same time, this will have the advantage of bringing out more clearly the true nature of the theorems, that is, of showing where they come from or what condition is necessary for them to hold. None of this is called for by the other method, nor can it be achieved with the same simplicity by that method. To be sure, the latter method will also give an immediate and easy proof of any theorem once it has been stated, as soon as one sees what really matters, which quantities to take into account, etc. But that is indisputably less important than deriving the theorem from its first principles in the simplest way and so showing its natural connection with other theorems, or how the theorems depend on one another. Besides, many theorems can be proved with due elegance only by geometric considerations and as consequences of a step-by-step development. It turned out, for example, that the preceding theorems (6, 7, and 8) really rest on nothing but the simple elementary theorem: ``\Sp{That of all the chords of a circle the diameter is the longest},'' although at first sight they seem much more difficult and, especially if posed as problems, might all the more readily lead to involved calculations, in which it would be hard to see the simple condition the theorems contain. They may now be easier to prove.

As my investigations of these subjects grew too extensive and in part brought me up against obstacles I have not yet managed to overcome, I decided for the time being to work out just one section, which will deal in particular with ``\Sp{isoperimetry}'' (in the plane, on the surface of the sphere, and in space), and to publish it before long in a short work. The theorems just mentioned are taken from that work, where they are proved in the way indicated. Several other interesting theorems will likewise be proved there by geometric considerations as elementary as they are suited to the nature of the subject. These theorems might not be so readily approached in any other way, at least to judge by what has been done so far. Here I have in mind, besides the theorems above and those corresponding to the problems in vol. XIV of \Name{Crelle}'s Journal (p. 88, prob. 2 \(a\), \(c\), \(e\); 3 \(a\), \(c\), \(e\); 6, 7)\Fn{Cf. vol. II, \Go{en-f-S2-27}{pp. 27}--29 of this edition.}, especially the theorems on regular spherical figures. For so far as I \NFolio{S2}{40}know, the question has not yet been settled in any way whether, among figures of this kind with the same perimeter, the one with more sides also has greater area, as it does among regular figures in the plane; indeed, the question has not even been decided for the spherical triangle and quadrilateral. In that work the question is answered in general and, I think I may say, in the simplest way, as any impartial reader will no doubt grant. The spherical theorems in question, together with the new proofs of the analogous theorems in the plane, were, incidentally, the subject of a lecture delivered on December 7 of last year at the Royal Academy of Sciences in Berlin.

\selectlanguage{english}\frenchspacing
\UnitStart{II7}{No. 7}{7. Problems and Theorems (1837) (1837)}
\Source{\emph{J.~reine angew. Math.} 16 (1837), pp.~86--94}
\PaperTitle{\NFolio{S2}{43}Problems and Theorems.}
Some of the following theorems, as will be seen, bear a particular relation to the last three I gave in the preceding paper. What was said in the note there therefore applies to some of the theorems that follow here as well.

\SecKey{II7-s1}1. If one angle and the perimeter of a plane or spherical \(n\)-gon are given, its area is a maximum when \(\alpha\)) all the other angles are equal and \(\beta\)) it is circumscribed about a circle.

\SecKey{II7-s2}2. If for two arbitrary polygons, an \(n\)-gon and an \(n_{1}\)-gon, one angle \(\alpha\), \(\alpha_{1}\) in each is given, and the sum of their perimeters \(U+U_{1}\) is given, then the sum of their areas \(F+F_{1}\) is a \Sp{minimum maximorum} when each polygon, taken separately, satisfies the conditions (\(\alpha\), \(\beta\)) of the preceding theorem (1), and when their inscribed circles are equal. (That is, if the given sum \(U+U_{1}\) is distributed in all possible ways between the perimeters \(U\), \(U_{1}\), then in each particular case the sum of the areas \(F+F_{1}\) is greatest when each polygon satisfies the conditions of theorem (1). Of all these greatest sums, the least (minimum maximorum) is the one that occurs when the circles inscribed in the polygons are equal.)

This theorem holds equally for three, four, five, \(\ldots\) polygons.

\SecKey{II7-s3}3. If, in a plane or spherical \(n\)-gon, the sum of \(n-1\) sides and the \(n-2\) angles between them (individually) are given, its area is greatest when the other two angles are equal and those \(n-1\) sides are touched by a circle whose center lies on the \(n^{\text{th}}\) side.

\SecKey{II7-s4}4. I. If two angles, one side, and the sum of the other three sides of a plane or spherical quadrilateral are given, four cases must be distinguished: 1) the given angles are at the ends of the given side, or 2) neither is at an end of it, or 3) they are opposite each other, or finally 4) they are both at the ends of a side adjacent to the given one. The question is under what condition \NFolio{S2}{44}the area of the quadrilateral is a maximum or a minimum in each of the four cases, taken separately. In the first case (1), for example, this occurs when the two angles that are not given are equal; and it is a \Sp{maximum} or a \Sp{minimum} according as the sum of the two given angles is \Sp{greater} or \Sp{less} than \(\pi\) (\(2\) right angles). If the sum is exactly equal to \(\pi\), then the problem is indeterminate, that is, all quadrilaterals have the same area.

II. The analogous problem when one angle, two sides, and the sum of the other two sides are given.

\SecKey{II7-s5}5. Let the sides of a plane or spherical triangle be \(a\), \(b\), \(c\), and the opposite angles \(\alpha\), \(\beta\), \(\gamma\), respectively, and denote the area of the triangle by \(\triangle\), its perimeter by \(u\), the sum of the sides \(a\), \(b\) by \(\mathrm{s}\), and the sum of the angles \(\alpha\), \(\beta\) by \(\sigma\). Among others, the following theorems on maximum and minimum hold for these various quantities (though some apply only to the spherical triangle):
\[\begin{array}{|r|c|c|c|c|} \hline & \text{Given.} & \text{Maximum.} & \text{Minimum.} & \text{Condition.} \\ \hline 1. & u, \quad c & \triangle, \quad \gamma & & a = b. \\ \hline 2. & u & \triangle & & a = b = c. \\ \hline 3. & \triangle, \quad \gamma & & u, \quad c & a = b, \text{ or } \alpha = \beta. \\ \hline 4. & \triangle & & u & a = b = c. \\ \hline 5. & a, \quad b & \triangle & & \gamma = \alpha+\beta. \\ \hline 6. & \alpha, \quad \beta & & u & c+\pi = a+b. \\ \hline 7. & \mathrm{s} & \triangle & & a = b \text{ and } \gamma = \alpha+\beta. \\ \hline 8. & \sigma & & u & \alpha = \beta \text{ and } c+\pi = a+b. \\ \hline 9. & \triangle, \quad c & \gamma & \sigma, \quad u, \quad \mathrm{s} & a = b. \\ \hline 10. & u, \quad \gamma & \mathrm{s}, \quad \triangle, \quad \sigma & c & \alpha = \beta. \\ \hline 11. & \triangle, \quad \mathrm{s} & & \gamma, \quad u, \quad c & a = b. \\ \hline 12. & u, \quad \sigma & c, \quad \triangle, \quad \gamma & & \alpha = \beta. \\ \hline 13. & c, \quad \gamma & \triangle, \quad u & & a = b, \text{ or } \alpha = \beta. \\ \hline 14. & \mathrm{s}, \quad \gamma & \triangle & c & a = b. \\ \hline 15. & \sigma, \quad c & \gamma & u & \alpha = \beta. \\ \hline 16. & u, \quad \triangle & c, \quad \gamma & c, \quad \gamma & a = b, \text{ or } \alpha = \beta. \\ \hline 17. & \mathrm{s}, \quad \alpha & \triangle & & \gamma = 2\beta. \\ \hline 18. & \sigma, \quad a & & u & c+\pi = 2b. \\ \hline 19. & \mathrm{s}-c, \quad \gamma & \triangle & u & a = b. \\ \hline 20. & \sigma-\gamma, \quad c & u & \triangle & \alpha = \beta. \\ \hline \end{array}\]

Many of these theorems are well known, particularly for the plane triangle. It is easy to state them in words; for example, theorem \Go{en-II7-s17}{No. 17} reads as follows:

\NFolio{S2}{45}``\Sp{If one angle (\(\alpha\)) of a plane or spherical triangle and the sum \(\mathrm{s}\) of two sides (\(a\), \(b\)), one of which is opposite that angle, are given, then its area (\(\triangle\)) is greatest when the angle (\(\gamma\)) opposite the third side is twice the other angle (\(\beta\)) that is not given.}''

\SecKey{II7-s6}6. I. ``\Sp{Join the unbounded sides of a given angle by an arbitrary curve so that the resulting figure has the greatest area for a given perimeter, or the least perimeter for a given area. What shape must the curve have, and how must it lie with respect to the sides of the angle?}''

II. The analogous spherical problem.

III. The analogous problem in space, when, for example, a right cone is given (instead of the angle), and a piece (adjoining the vertex) is to be cut off from it that has the greatest volume for a given surface area.

\SecKey{II7-s7}7. Of all spherical triangles inscribed in any given spherical triangle, the one with the least perimeter has its vertices at the feet of the (spherical) perpendiculars drawn from the vertices of the given triangle to the opposite sides. (It is well known that the same theorem holds for the plane triangle.)

\SecKey{II7-s8}8. Of all spherical triangles circumscribed about any given spherical triangle, the one with the greatest area has its sides along the quadrants that can be drawn between the sides of the given triangle and the vertices opposite them.

\SecKey{II7-s9}9. Of all spherical quadrilaterals circumscribed about or inscribed in a given spherical quadrilateral, specify the particular property of the one whose area is a maximum, or whose perimeter is a minimum.

\SecKey{II7-s10}10. Of all triangular pyramids inscribed in a given triangular pyramid, find the one whose surface area is a minimum. (Likewise for other polyhedra.)

\SecKey{II7-s11}11. I. Of all circular sectors (of different circles, however) with the same perimeter, find the one such that its inscribed circle (which touches the two radii and the arc) is a \Sp{maximum}, or its circumscribed circle \Sp{is a minimum}.

II. Likewise for the analogous spherical problem.

\SecKey{II7-s12}12. Of all sectors of spheres (that is, a right cone whose base is part of a spherical surface centered at the vertex of the cone) \NFolio{S2}{46}with the same surface area, specify the one in which the \Sp{largest} sphere can be inscribed, or about which the \Sp{smallest} sphere can be circumscribed.

\SecKey{II7-s13}13. I. Of all sectors of spherical circles on one and the same sphere with a given perimeter, the one with the greatest area is the one whose central angle (the angle the two spherical radii make at the pole of the circle) is \(\frac{4}{\pi}\) right angles. This greatest area is equal to the square of the chord corresponding to one of the two spherical radii that form the sector (that is, the straight line joining the endpoints of one of those radii through the interior of the sphere).

II. If the perimeter of the sector is given but the sphere is not, determine the sphere so that the area of the sector is a maximum maximorum.

\SecKey{II7-s14}14. I. Among the various straight lines that divide the area of a given triangle into two equal parts, find the \Sp{shortest} or the \Sp{longest}. Likewise when the parts are in the ratio \(n:m\).

II. Likewise when any polygon or any closed plane curve is given in place of the triangle.

III. Likewise for figures on the surface of the sphere.

\SecKey{II7-s15}15. I. Among all planes that divide the volume of a given triangular pyramid into two equal parts (or in the ratio \(n:m\)), specify the one for which the cross section has the \Sp{least} or \Sp{greatest} area or perimeter.

II. Likewise when, in place of that pyramid, any other solid bounded by plane or curved surfaces is given.

\SecKey{II7-s16}16. I. If an unbounded prismatic (or cylindrical) column is cut by arbitrary planes not parallel to its edges, the centers of gravity of the cross-sectional areas all lie on a certain straight line \(A\) parallel to the edges of the column. This straight line \(A\) is to be called the ``\Sp{barycentric axis}'' of the column.

II. ``\Sp{Take any two points \(b\), \(c\) on the barycentric axis \(A\) of a prismatic column, and pass planes \(B\), \(C\) through them, one through each point, cutting the column and its edges to form a prism (or cylinder) cut off obliquely or by parallel planes. Then this prism always has the same volume, whatever positions are given to the cutting planes or bases \(B\), \(C\), provided they always pass through the fixed points \(b\), \(c\).}''

Or:

III. ``\Sp{The volume of any prism (or cylinder) cut off obliquely or by parallel planes is equal to the} \NFolio{S2}{47}\Sp{product of either base \(B\) or \(C\) and the perpendicular dropped to it from the center of gravity (\(c\) or \(b\)) of the other.}'' (It follows also that the area of either base, or of any plane cross section, is smaller the nearer its angle of inclination to the barycentric axis is to a right angle; the area therefore becomes a minimum when the angle reaches that limit.)

IV. ``\Sp{If, for any prism (or cylinder), one base (\(B\)), the position of the lateral faces or the direction of the longitudinal edges, and the volume are given, the size and position of the other base (\(C\)) are undetermined, but in all its infinitely many different positions it always passes through one and the same definite point (\(c\)), which is also its center of gravity and lies on the barycentric axis of the prism.}''

The better textbooks of solid geometry prove a theorem that is the simplest case of the preceding theorem (III), only they look at it from a different point of view. They show ``\Sp{that the volume of a triangular prism cut off obliquely is equal to the product of one base and one third of the sum of the three perpendiculars dropped onto it from the vertices of the other base.}'' The theorem above makes clear the real reason for this expression. It depends on the particular property of the triangle \Sp{that the center of gravity of its area coincides with the center of gravity of its three vertices}, for this property implies that the sum of the three perpendiculars just mentioned is exactly three times the perpendicular dropped from the center of gravity of the second base to the first.

\SecKey{II7-s17}17. I. If the solid angle at the apex of any pyramid (or cone) is given along with its volume, then its base can vary in size and position in infinitely many ways, but it is subject to the law ``\Sp{that in all its different positions it touches a certain curved surface, and that the point of contact is also its center of gravity.}'' The solid angle (or cone) is an ``\Sp{asymptotic solid angle}'' of the curved surface.

II. Find the equation and the properties of this curved surface\Fn{If in particular the given solid angle has three edges, and its edges are taken as coordinate axes, the equation of the surface in question (as follows easily from I) has the simple form
\[xyz=A,\]
from which we see that the surface contains three systems of conic sections: every plane parallel to one of the three coordinate planes (faces of the solid angle) cuts it in a conic section, namely a hyperbola. \NPar Further, if a cone of the second degree is given instead of the solid angle, the corresponding curved surface is likewise only of the second degree, namely the hyperboloid of two sheets.}.

\NFolio{S2}{48}From the stated property (I) it follows further:

III. ``\Sp{That among all pyramids (or cones) of equal volume and with a common solid angle at the apex, the one with the smallest base is the one for which the perpendicular from the apex to the base meets the center of gravity of the latter.}''

IV. ``\Sp{And that among all pyramids (or cones) with bases of equal area and a common solid angle at the apex, the one with the greatest volume is the one with this same property (III).}''

\SecKey{II7-s18}18. I. If any solid is given in shape and size, what curved surface touches all the planes that cut off segments of equal volume from it? And at what point does that surface touch each plane, considered as the base of the segment? (If, for example, the surface of the given solid is of the second degree, the surface sought is similar to it and concentric with it, and the base of the segment is touched at its center of gravity.)

II. The same questions when the area of the base, rather than the volume of the segment, is to remain constant.

\SecKey{II7-s19}19. There are three polyhedra, each of which has either five faces or five vertices, namely 1) the quadrilateral pyramid (which has five vertices and five faces), 2) the truncated triangular pyramid (or prism), and 3) the six-faced double pyramid (bounded by six triangles and having five vertices). Suppose these three solids have equal surface areas and each is constructed so that its volume is a maximum. Then, if we denote their volumes in order by \(a\), \(b\), \(c\), we have
\[a:b=b:c,\text{ or }b^{2}=ac,\text{ with }c>b>a;\]
and conversely, if the solids have equal volumes and each is shaped so that its surface area is a minimum, then, denoting these surface areas by \(\alpha\), \(\beta\), \(\gamma\), we have
\[\alpha:\beta=\beta:\gamma,\text{ with }\alpha>\beta>\gamma.\]

\SecKey{II7-s20}\NFolio{S2}{49}20. What relations analogous to those in the preceding theorem (19) hold for the various solids with six vertices or six faces? --- Or if the 7 different six-faced solids have equal surface areas, and each is shaped to have the greatest volume, in what order of size do these maxima come? Which, for example, is the smallest? And under these conditions, what ratios do the areas of the individual faces of each solid, taken separately, bear to one another?

\SecKey{II7-s21}21. ``\Sp{If the form of the net of a polyhedron} (that is, the number, kinds, and order of its faces) \Sp{and its surface area} (the sum of the areas of all its faces) \Sp{are given, under what conditions is its volume a maximum?}''

\SecKey{II7-s22}22. ``\Sp{If the base of a quadrilateral pyramid is given in shape and size, and if the sum of the areas of its lateral faces is given, find the condition under which the volume of the pyramid is a maximum.}''

The same problem for pyramids with any number of lateral faces.

As far as I know, this problem has been solved only in the particular case where the base of the pyramid is circumscribed about a circle. In the general case at hand the solution is less easy and less simple.

\SecKey{II7-s23}23. If the base of any pyramid is given in shape and size along with its volume, find the condition under which either 1) the measure of the solid angle at the apex (that is, the sum of its dihedral angles), or 2) the sum of the edge angles at the apex, or 3) the sum of the solid angles at the base is a \Sp{maximum}.

\SecKey{II7-s24}24. If the solid angle at the apex of any pyramid is given (in shape and size) along with its volume, specify the condition under which either 1) the perimeter of the base, or 2) the sum of the areas of the lateral faces, or 3) the whole surface area, or 4) the sum of the edge lengths, etc., is a \Sp{minimum}.

\SecKey{II7-s25}25. If the base of any pyramid (or cone) is given in shape and kind (that is, it is similar to a given figure), and its surface area is given, under what conditions is its volume a maximum?

If in particular the base is a circle or a polygon circumscribed about a circle, it is well known that the volume of the pyramid is a maximum when the sum of the areas of the lateral faces is three times the area of the base.

\SecKey{II7-s26}\NFolio{S2}{50}26. If the base of a pyramid is given in shape and size, and the sum of the lengths of the edges meeting at the apex is given, its volume is a maximum when every straight line drawn through the apex parallel to the base makes with those edges angles \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) for which the equation
\[\cos\alpha+\cos\beta+\cos\gamma+\cdots=0\]
always holds.

\SecKey{II7-s27}27. ``\Sp{If the base of a truncated triangular pyramid is given in shape and size, and if the sum of the areas of the other four faces is given, under what condition is its volume a maximum?}''

The same problem for other pyramids, or for a truncated cone whose given base is a circle.

\SecKey{II7-s28}28. ``\Sp{Suppose the surface of a solid consists of two parts: a plane figure \(A\) given in shape and size (taken as the base), and a surface \(B\) given in area alone. Find the shape of the latter for which the volume of the solid is a maximum.}''

The same problem for any particular case, for example when the given base \(A\) is a triangle, quadrilateral, etc., or a regular polygon, or a circular segment, or an ellipse. (If \(A\) is a circle, \(B\) is a segment of a spherical surface.)

Or the same problem more generally, when \(A\) is any given (nonplane) surface and its boundary, which it shares with \(B\), is any (given) skew polygon or any curve of double curvature.

\SecKey{II7-s29}29. If the base of a triangle and its position relative to a straight line \(A\) in the same plane are given, together with the sum of the legs of the triangle, determine the legs so that when the triangle is revolved about that line \(A\) (as a fixed axis), they together sweep out the \Sp{least} or \Sp{greatest} surface area.

\SecKey{II7-s30}30. If the radius of a sphere and the distance from its center to a fixed axis \(A\) are given, then, when the sphere is revolved about the fixed axis, each of its diameters will sweep out a certain surface. In this motion all the diameters that lie in a plane with the axis will sweep out equal areas, in fact the \Sp{greatest} of all, while the diameter perpendicular to that plane will sweep out the \Sp{least} area of all. The question now is what law governs those of the remaining diameters that sweep out equal areas (that is, what kind of conical surface they lie on).

\selectlanguage{english}\frenchspacing
\UnitStart{II8}{No. 8}{8. Maximum and Minimum of an Arc (1837)}
\Source{\emph{J.~reine angew. Math.} 17 (1837), pp.~83--91}
\PaperTitle{\NFolio{S2}{53}Maximum and Minimum of the Arc of an Arbitrary Curve in Relation to the Corresponding Abscissa or Ordinate.}
\SecKey{II8-s1}1. The results below are based on the following

\Head{\HeadMark{II8-h3289}{Fundamental Theorem}Fundamental Theorem.}
``\Sp{If the ordinate \(y\) at any point \(C\) of an arbitrary algebraic or transcendental curve \(BGCH\)} (Plate III \Go{en-fig-II8.3}{Fig. 3}) \Sp{is not perpendicular to the corresponding tangent \(ECF\), but makes with it, on the concave side of the curve, an obtuse angle (\(yt_{1}\)) equal to \(\alpha\) on one side and an acute angle (\(yt_{2}\)) equal to \(\beta\) on the other, then the neighboring ordinate \(y_{1}\) in the obtuse angle cuts off a smaller element \(CG\), equal to \(b_{1}\), from the curve than the element \(CE\), equal to \(t_{1}\), that it cuts off from the tangent; for the neighboring ordinate \(y_{2}\) in the acute angle, on the other hand, the element \(CH\) of the curve, equal to \(b_{2}\), is greater than the element \(CF\) of the tangent, equal to \(t_{2}\). Thus}
\[b_{1}<t_{1}\text{ and }b_{2}>t_{2}.\]
''\Fn{Compare, among other works, the short work by \Name{Crelle}, ``\emph{Ueber die Anwendung der Rechnung mit veränderlichen Grössen auf Geometrie und Mechanik}, Berlin, published by Maurer, 1816,'' where a theorem very close to the present one is discussed and justified in detail.}

\Figs{\OneFig{II8.3}{3}}
The truth of one part of this theorem, namely that the arc \(CH\) in the acute angle \(\beta\) is longer than the tangent \(CF\), or \(b_{2}>t_{2}\), is plain to see. For if we draw the chord \(CH\), it is the longest side of the triangle \(CHF\), since \(\alpha_{1}\), equal to \(\alpha\), is obtuse. Thus \(CH>CF\), and since clearly
\[\text{arc }b_{2}>\text{ chord }CH,\]
it follows all the more that
\[b_{2}>CF\text{ or }b_{2}>t_{2}.\]

\NFolio{S2}{54}As for the other part of the theorem, first note that if the curve has no singular point near \(C\) in the direction of \(G\), then the tangent changes direction continuously and in the same sense from \(C\) to \(G\), so that the initially obtuse angle \(\alpha\) which the tangent \(CE\) makes with the ordinate \(y\) decreases continuously. But since this decrease is only gradual, there must always be points \(G\) close enough to \(C\) for the corresponding tangent \(GL\) and ordinate \(y_{1}\) to enclose on the same side an angle \(\gamma\) that is smaller than \(\alpha\) and greater than (or not smaller than) \(\beta\). Then in the triangle \(GKE\) the angles satisfy
\[\gamma_{1}>\beta_{1},\]
since \(\gamma_{1}\) equals \(\gamma\) and \(\beta_{1}\) equals \(\beta\). Hence, for the sides,
\[EK>GK,\]
and since by \Name{Archimedes}' principle
\[CK+GK>b_{1},\]
all the more do we have
\[CK+KE>b_{1},\]
that is,
\[t_{1}>b_{1},\]
as the theorem asserts.

\SecKey{II8-s2}2. The preceding theorem ceases to hold, in particular, in the following three cases: 1) if \(y\) is the \Sp{normal} at the point \(C\); 2) if \(C\) is a \Sp{point of inflection} of the curve, or 3) a \Sp{cusp}, or if it is infinitely close to such a point.

\SecKey{II8-s3}3. The theorem above (1) makes the following problem easy to solve:

``\Sp{For an arbitrary curve referred to any (rectilinear) coordinate system, to specify the particular property of the point \(C\) whose abscissa \(x\), in proportion to the corresponding arc \(\mathrm{s}\) taken from any given point \(B\) on the curve to that point \(C\), is a maximum or minimum.}''

Let \(BCC_{1}\) (Plate IV \Go{en-fig-II8.4}{Fig. 4}) be the given curve, and \(B\) the given point on it from which the arc \(\mathrm{s}\) is to begin and extend in the direction \(C\), \(C_{1}\), \(\ldots\); further, let \(X\), \(Y\) be the coordinate axes and \(A\) the origin, and let the abscissa be denoted by \(x\) or \(z\) as the case may be.

\Figs{\OneFig{II8.4}{4}}
Imagine a point \(C\) on the curve such that, if we mark off on the tangent \(CD\) at that point the length of the corresponding arc \(BC\), in the direction of this \NFolio{S2}{55}arc, making, say,
\[CD=BC=\mathrm{s},\]
then the endpoint \(D\) of the tangent falls exactly on the ordinate axis \(Y\). The point \(C\) will then in general solve the problem. For in these circumstances, since the ordinates \(y\), \(y_{1}\), \(y_{2}\) and their axis \(Y\) are parallel, we have
\[x:DC=x_{1}:DE\]
or
\[x:\mathrm{s}=x_{1}:\mathrm{s}-t_{1}.\]
If now, for example, the angle (\(yt_{1}\)), that is, \(yCD\), is acute and \(y_{1}\) is close to \(y\), so that \(t_{1}<b_{1}\) (1), then
\[x:\mathrm{s}<x_{1}:\mathrm{s}-b_{1}\]
or
\[x:\mathrm{s}<x_{1}:\mathrm{s}_{1},\tag{I}\]
if we denote the arc \(BG\), equal to \(\mathrm{s}-b_{1}\), by \(\mathrm{s}_{1}\).

Likewise we have
\[x:DC=x_{2}:DF\]
or
\[x:\mathrm{s}=x_{2}:\mathrm{s}+t_{2},\]
and therefore, since \(t_{2}>b_{2}\) (1),
\[x:\mathrm{s}<x_{2}:\mathrm{s}+b_{2}\]
or
\[x:\mathrm{s}<x_{2}:\mathrm{s}_{2},\tag{II}\]
where \(\mathrm{s}_{2}\) denotes the arc \(BH\).

Thus, under the assumed circumstances, the ratio of the abscissa \(x\) of the point \(C\) to the corresponding arc \(\mathrm{s}\) (equal to \(BC\)) is indeed \Sp{smaller} than just before or just after this point, that is, smaller than \(x_{1}:\mathrm{s}_{1}\) (I) and also smaller than \(x_{2}:\mathrm{s}_{2}\) (II). So \(x:\mathrm{s}\) is a \Sp{minimum} (or \(\mathrm{s}:x\) a \Sp{maximum}). What distinguishes this minimum is that of the two angles (\(yt_{1}\)), (\(yt_{2}\)) that the ordinate makes with the tangent on the concave side of the curve, the one (\(yt_{1}\)) in which the end of the arc \(\mathrm{s}\) lies is \Sp{acute}. If the reverse holds, that is, if the angle in which the end of the arc \(\mathrm{s}\) lies is \Sp{obtuse}, as, say, at the point \(C_{1}\), where again the tangent \(C_{1}D_{1}\) is to equal the arc \(BC_{1}\), which equals \(\mathrm{s}\), and the angle (\(yt_{1}\)) is to be obtuse, then it follows just as before, if we denote the abscissa for the moment by \(z\), that
\[z:\mathrm{s}>z_{1}:\mathrm{s}_{1}\tag{I}\]
and
\[z:\mathrm{s}>z_{2}:\mathrm{s}_{2};\tag{II}\]
\NFolio{S2}{56}so in this case the ratio of the abscissa to the corresponding arc, that is, \(z:s\), is a \Sp{maximum} (or conversely \(s:z\) is a \Sp{minimum}).

It is clear that under quite similar circumstances the ordinate \(y\) in proportion to the corresponding arc \(s\) is a minimum or maximum. Indeed, the preceding proof already shows this if we interchange the names of the coordinate axes \(X\), \(Y\).

\SecKey{II8-s4}4. From the preceding consideration (3) we first infer the following general propositions:

a. ``\Sp{If any curve \(BCC_{1}C_{2}\ldots\) is referred to arbitrary coordinate axes \(X\), \(Y\), and we consider a variable arc \(BC\) of it equal to \(\mathrm{s}\), starting at any fixed point \(B\), then one case in which this arc is in general a maximum or minimum in proportion to the abscissa \(x\) (or ordinate \(y\)) of its moving endpoint \(C\) is when the tangent at that point \(C\), taken on the side of the arc as far as the axis \(Y\) (or \(X\)), is exactly equal to the corresponding arc. It is a maximum or a minimum according as the angle that the ordinate \(y\) (or abscissa \(x\)) at that endpoint makes with the tangent (on the same side) is acute or obtuse.}'' Or, to put it another way and make it easier to picture:

b. ``\Sp{If the given curve is developed starting from the point \(B\) where the arc begins, then to each point \(D\), \(D_{1}\), \(D_{2}\), \(\ldots\) (or \(d\), \(d_{1}\), \(d_{2}\), \(\ldots\)) at which the involute \(BDD_{1}\) crosses the axis \(Y\) (or \(X\)) there corresponds a point \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) (or \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\)) on the given curve whose abscissa (or ordinate) in proportion to the corresponding arc is a maximum or minimum. If in particular the given curve is finite and closed, or returns to itself, so that the arc can be taken longer than its perimeter or than any multiple of it, or if it is spiral in shape, then the involute can cross the axis \(Y\) (or \(X\)) infinitely often, and in that case there are also infinitely many points \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) (or \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\)) on the given curve with the stated property.}'' It follows further:

c. ``\Sp{If the involute touches the axis \(Y\) (or \(X\)) at any point, two successive points of intersection coincide there, say \(D\) with \(D_{1}\), and the corresponding points \(C\), \(C_{1}\) on the given curve then also come together, one corresponding to a minimum and the other to a maximum. These different} \NFolio{S2}{57}\Sp{properties cancel each other, however, so that the combined point (\(CC_{1}\)) can have neither; instead, its corresponding ordinate \(y\) is also the normal. If, on the other hand, the given curve \(BCC_{1}\) touches the axis \(Y\) (or \(X\)), the point of contact is also one of the points just mentioned, \(C\), \(C_{1}\), \(\ldots\) (or \(c\), \(c_{1}\), \(\ldots\)), and indeed one for which \(x:\mathrm{s}\) is a minimum. If the given curve is finite and closed (b), infinitely many such points coincide with that point of contact.}''

If we take the curve \(BDD_{1}\ldots\) as given, the converse yields:

d. ``\Sp{If an arbitrary curve \(BDD_{1}\ldots\) is referred to any coordinate system \(YX\), the points on it (\(D\), \(D_{1}\), \(D_{2}\), \(\ldots\) or \(d\), \(d_{1}\), \(d_{2}\), \(\ldots\)) whose corresponding radius of curvature (\(DC\), \(D_{1}C_{1}\), \(D_{2}C_{2}\), \(\ldots\)) in proportion to the abscissa \(x\) or ordinate \(y\) of the center of curvature (\(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) or \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\)) is a maximum or minimum are given directly: they are the points at which the curve is crossed by the ordinate axis (\(Y\)) or the abscissa axis (\(X\)), respectively.}''

\SecKey{II8-s5}5. From the preceding propositions (4) we can now derive, among others, the following particular propositions:

Suppose the coordinate axes \(Y\), \(X\) are perpendicular to each other, and that an arbitrary finite, closed, everywhere convex curve \(A\mathfrak{C}BCA\) (Plate IV \Go{en-fig-II8.5}{Fig. 5}) is symmetric about the axis \(Y\) and is crossed by it at the points \(A\), \(B\), so that every chord \(C\mathfrak{C}\), \(C_{1}\mathfrak{C}_{1}\), \(\ldots\) parallel to the axis \(X\) is bisected by the axis \(Y\), and the tangents at \(A\), \(B\) are parallel to the axis \(X\). Then, if we start the arc \(\mathrm{s}\) at \(A\), the point \(C\) for which the tangent \(CD\) equals the arc \(A\mathfrak{C}C\) is the first whose abscissa \(CE\), equal to \(x\), is a maximum in proportion to the corresponding arc \(A\mathfrak{C}C\), equal to \(\mathrm{s}_{1}\) (4). But by symmetry the abscissa \(\mathfrak{C}E\) is then also a maximum in proportion to the arc \(AC\mathfrak{C}\). So the chord \(C\mathfrak{C}\) is at once a maximum in proportion to the sum of the two arcs
\[A\mathfrak{C}C+AC\mathfrak{C}=u+CB\mathfrak{C},\]
where \(u\) denotes the perimeter of the curve. It follows in the same way that if, for the chord \(C_{1}\mathfrak{C}_{1}\), the tangents satisfy
\[C_{1}D_{1}+\mathfrak{C}_{1}D_{1}=\text{arc }A\mathfrak{C}CAC_{1}+AC\mathfrak{C}A\mathfrak{C}_{1}=2u+C_{1}A\mathfrak{C}_{1}=\mathrm{s}_{2},\]
then the ratio \(C_{1}\mathfrak{C}_{1}:\mathrm{s}_{2}\) is a maximum. Likewise the ratio \NFolio{S2}{58}\(C\mathfrak{C}:s_{2n-1}\) or \(C_{1}\mathfrak{C}_{1}:s_{2n}\) is a maximum if the chord \(C\mathfrak{C}\) or \(C_{1}\mathfrak{C}_{1}\) is such that
\[CD+\mathfrak{C}D=(2n-1)u+CB\mathfrak{C}=s_{2n-1}\]
or
\[C_{1}D_{1}+\mathfrak{C}_{1}D_{1}=2nu+C_{1}A\mathfrak{C}_{1}=s_{2n},\]
where \(n\) denotes any positive integer (1, 2, 3, \(\ldots\)). Similar results follow if the parts of the arc \(s\) start at \(B\) instead of \(A\). Thus:

\Figs{\OneFig{II8.5}{5}}
a. \Sp{If a closed convex curve \(A\mathfrak{C}BCA\) is orthogonally symmetric about any axis \(Y\), then each chord \(C\mathfrak{C}\), \(C_{1}\mathfrak{C}_{1}\) perpendicular to that axis is a maximum in proportion to the corresponding arc \(s\) if this arc equals the sum of the tangents at its endpoints, taken from there to their intersection \(D\), \(D_{1}\) (\(CD+\mathfrak{C}D\), \(C_{1}D_{1}+\mathfrak{C}_{1}D_{1}\)). In each case the arc is longer than the perimeter \(u\) of the curve: it consists of the single arc (\(CB\mathfrak{C}\), \(C_{1}A\mathfrak{C}_{1}\)) that lies over the chord on the side where the tangents meet, together with \(n\) times the perimeter \(u\), where \(n\) denotes any positive integer (at least 1).}''

If we add to the assumptions above that the axis \(X\) is to touch the curve at \(A\), and take the point \(C\) such that the tangent \(Cd\) equals the arc \(AC\), then the ordinate \(y\), equal to \(AE\), of that point is a maximum in proportion to the arc \(AC\) (4). Since by symmetry
\[A\mathfrak{C}=AC\text{ and }\mathfrak{Cd}=Cd,\]
\(AE:A\mathfrak{C}\) is also a maximum, and hence so is \(AE:AC+A\mathfrak{C}\) or \(AE:CA\mathfrak{C}\), that is, ``the altitude \(AE\), equal to \(y\), of the segment \(CA\mathfrak{C}C\) of the curve is then a maximum in proportion to the arc \(CA\mathfrak{C}\).'' The same clearly holds if the tangent satisfies
\[Cd=\text{ arc }AC\mathfrak{C}AC=u+AC,\]
or in general
\[Cd=nu+AC,\]
in which case we also have
\[\mathfrak{Cd}=nu+A\mathfrak{C},\]
and hence
\[Cd+\mathfrak{Cd}=2nu+CA\mathfrak{C}.\]
If, on the other hand, the parts of the arc start at \(B\), and, for example, the tangent \(Cd\) equals the arc \(B\mathfrak{C}AC\) and the tangent \(\mathfrak{Cd}\) equals the arc \(BCA\mathfrak{C}\), so that the entire arc equals \(u+CA\mathfrak{C}\), then this \NFolio{S2}{59}ratio is likewise a maximum, as it is in general when
\[Cd+\mathfrak{Cd}=(2n-1)u+CA\mathfrak{C}.\]
Thus:

b. ``\Sp{If a closed convex curve \(ACB\mathfrak{C}A\) is symmetric about any axis \(Y\), and a chord \(C\mathfrak{C}\) perpendicular to the axis cuts off a segment, then the altitude \(AE\), equal to \(y\), of that segment is in general a maximum in proportion to the arc \(s\) if the tangent \(X\) at the vertex of the curve (or at the midpoint \(A\) of the arc) cuts off from the tangents \(Cd\), \(\mathfrak{Cd}\) at the endpoints \(C\), \(\mathfrak{C}\) of the arc pieces each equal to half the arc. This can happen infinitely often, but from one occurrence to the next the arc grows and includes the perimeter \(u\) of the curve once more, so that in general it consists of \((n-1)u\) and a piece \(CA\mathfrak{C}\). The successive maxima also get smaller, so that the first, when \(n\) equals 1 and the arc \(s\) consists only of the piece \(CA\mathfrak{C}\), is the greatest.}''

\SecKey{II8-s6}6. If the given curve \(ACB\mathfrak{C}A\) is in particular a circle, then, since all circles are similar, the preceding propositions (5) give the following at once:

a. ``\Sp{Of all circular segments (from different circles, but) with arcs of the same length, the ratio of the chord (\(C\mathfrak{C}\)) to the arc (\(s\)) is a maximum for the one for which the sum of the tangents at the endpoints of the arc, taken from there to their intersection (\(D\) or \(D_{1}\)), equals the arc. This happens for infinitely many circles, but the arc \(s\) is always longer than the circumference \(u\) of the circle: it consists of \(nu\) and the smaller arc (\(CB\mathfrak{C}\) or \(C_{1}A\mathfrak{C}_{1}\)) over the chord (\(C\mathfrak{C}\) or \(C_{1}\mathfrak{C}_{1}\)). Moreover, as \(n\) takes the values 1, 2, 3, 4, \(\ldots\), the successive maxima get smaller and smaller.}''

b. ``\Sp{Of all circular segments with arcs of the same length, the one with the greatest altitude \(AE\), equal to \(y\), is the one for which the tangents (\(Cd\), \(\mathfrak{Cd}\)) at the endpoints of the arc mark off on the tangent at its midpoint \(A\) a piece \(d\mathfrak{d}\) (equal to \(Cd+\mathfrak{Cd}\)) that equals the arc. This can happen for infinitely many circles, but only the first time is the arc \(CA\mathfrak{C}\) shorter than the corresponding circle. In each later case it consists of \(nu\) and the larger arc (\(CA\mathfrak{C}\)) over the chord, where \(n\) takes in succession the values 1, 2, 3, 4, \(\ldots\); the successive maxima get smaller and smaller.}''

\SecKey{II8-s7}\NFolio{S2}{60}7. Consider the family of circles (that is, all possible ones) that touch the axis \(X\) (Plate IV \Go{en-fig-II8.6}{Fig. 6}) at the same fixed point \(A\) and whose centers \(M\), \(m\), \(M_{1}\), \(m_{1}\), \(\ldots\) lie on the axis \(Y\) on the same side of \(X\). On all these circles take arcs \(AD\), \(AC\), \(Ac\), \(\ldots\) of the same given length \(s\), starting at \(A\) in the same direction, so that
\[AD=AC=Ac=\cdots=s.\]
The endpoints \(D\), \(C\), \(c\), \(\ldots\) of the arcs will then lie on a certain curve \(DCcAc_{1}C_{1}\ldots\). For the straight line \(AD\) is to be taken as an arc in the case where the circle becomes infinitely large and coincides with the axis \(X\). The curve thus starts at \(D\). From there, as the generating circle grows smaller but its circumference \(u\) remains greater than \(s\), it passes through \(C\), \(c\) on its way to \(A\), where it touches the axis \(X\) and the circumference \(u\) of the corresponding circle becomes exactly equal to \(s\). From \(A\) the curve turns back and forms the loop \(Ac_{1}C_{1}c_{2}A\), for which \(s\) lies between \(u\) and \(2u\). It then touches the axis \(X\) again at \(A\) when \(s\) equals exactly \(2u\), and so on: the curve has infinitely many loops that draw tighter and tighter, each enclosing the next, and it touches the axis \(X\) just as often at \(A\), where \(s\) is exactly a multiple of \(u\) each time. If we now ask what property distinguishes the points of this curve at which the ordinate \(y\) or the abscissa \(x\) is a \Sp{maximum}, the propositions above (6) give the answer at once:

\Figs{\OneFig{II8.6}{6}}
a. ``\Sp{The abscissa \(x\) is a maximum at all those points \(D\), \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\) where the normal to the corresponding generating circle passes through the fixed point \(D\), or where the tangent (for example, \(cd\)) to the circle (\(m\)), taken as far as the axis \(Y\), equals the constant circular arc \(s\) (or \(AD\)).}''

b. ``\Sp{The ordinate \(y\) is a maximum at all those points \(C\), \(C_{1}\), \(C_{2}\), \(\ldots\) where the tangent (\(CD\), \(C_{1}D_{1}\), \(\ldots\)) to the corresponding generating circle (\(M\), \(M_{1}\), \(\ldots\)) passes through the fixed point \(D\). Hence all the points for which the ordinate is a maximum lie on a circle \(CC_{1}C_{2}\ldots A\) with center \(D\) and radius \(DA\) equal to \(s\).}''

That the normal or radius \(cm\) of the circle passes through \(D\) (a) when the tangent satisfies
\[cd=DA=s,\]
and conversely, follows from the congruence of the triangles \(mcd\) and \(mAD\).

The curve \(DCcAc_{1}\ldots\) in question is, incidentally, the same one that is defined in proposition 14, vol. XIV, p. 91 of \Name{Crelle}'s Journal\Fn{Cf. vol. II, \Go{en-f-S2-30}{p. 30} of this edition.} by an \NFolio{S2}{61}apparently different condition and is called there the ``\Sp{barycentric curve}.'' For if we draw the circle \(DGE\) about \(A\) with radius \(AD\) equal to \(s\), and let an arc in it grow continuously from the fixed point \(D\) toward \(G\), \(E\), the locus of its center of gravity is the curve \(DCcAc_{1}C_{1}\ldots\) just described. Indeed, suppose the chords \(DE\) and \(AC\) of any two arcs \(DGE\) and \(AFC\), the latter equal to \(AD\), which equals \(s\), are perpendicular to each other. Then the center of gravity of the arc \(DGE\) lies on \(AC\), and the circular segments \(DGED\) and \(AFCA\) are similar (because, by the construction above, \(DA\) touches the arc \(AFC\) at \(A\)), so that
\[DGE:DE=AFC:AC\]
or
\[DGE:DE=AD:AC,\]
from which it follows that \(C\) is the center of gravity of the arc \(DGE\).

Now by the proposition cited, the curve \(DCcA\ldots\) has the property that for each point \(C\) on it, \(EC\) is the corresponding tangent. Moreover, \(EC\) equals \(DC\), the angle \(\alpha\) equals \(\alpha_{1}\), and \(\gamma\) equals \(\gamma_{1}\). The preceding propositions follow easily from this. For if the ordinate \(y\) of any point \(C\) is to be a maximum, the tangent \(EC\) must be parallel to the axis \(X\). But then \(\beta\) equals \(\alpha_{1}\), so \(\beta\) also equals \(\alpha\), and hence \(DA\) equals \(DC\) (because \(DE\) is perpendicular to \(AC\)). Thus \(DC\) too is a tangent to the circle \(AFC\), since \(DA\) is one. Likewise, if the abscissa \(x\) of any point \(c\) is to be a maximum, the corresponding tangent \(cx\) must be parallel to the axis \(Y\). Then \(\varepsilon\) equals \(\delta_{1}\), and since \(\delta\) always equals \(\delta_{1}\), \(\varepsilon\) equals \(\delta\). Thus \(mc\) equals \(mA\), so \(m\) is the center of the corresponding generating circle, and by the congruence of the triangles \(mcd\) and \(mAD\), the tangent \(dc\) equals \(DA\). All this agrees with the propositions above.

\selectlanguage{english}\frenchspacing
\UnitStart{II9}{No. 9}{9. Problems and Theorems (1838) (1838)}
\Source{\emph{J.~reine angew. Math.} 18 (1838), pp.~278--280 and 369--375}
\PaperTitle{\NFolio{S2}{65}Problems and Theorems.}
Let \(C\) be any fixed plane curve that is closed and everywhere convex, and let a given circle \(K\) roll on its convex side in the same plane. Each point \(P\) that we take to be rigidly attached to the circle then traces a curve \(V\) which, if \(K\) keeps rolling, goes around \(C\) as often as we please, either returning to itself and closing after one or more revolutions or never returning to itself (or only after infinitely many revolutions), according as the circumference of \(K\) and the perimeter of \(C\) are \Sp{commensurable} or \Sp{incommensurable}. For the first case, the only one we will consider here, let
\[\text{circumference }K:\text{ perimeter }C=k:c,\]
where \(k\) and \(c\) are arbitrary integers, but relatively prime. Then every curve \(V\) will return to itself after \(k\) revolutions. The only exception is the curve \(v\) traced by the center \(p\) of the circle \(K\): it returns to itself after the very first revolution and then traces this closed part of itself \(k\) times before the other curves \(V\) close. The region between such a closed curve \(V\) and the base \(C\) is also to be denoted by \(V\) and called the area of the curve \(V\). If \(k>1\), however, so that there are several (\(k\)) revolutions, certain parts of the plane must be taken more than once and counted toward that area. In particular, the area of the curve \(v\) is \(k\) times the region between its single arc traced on the first revolution and the base \(C\). If we further denote the radius of the circle \(K\) by \(r\) and the distance of the point \(P\) from its center \(p\) by \(a\), then, among others, the following propositions and equations hold:

\SecKey{II9-s1}1. ``\Sp{Of all the curves, the curve \(v\) traced by the center \(p\) of the circle \(K\) has the smallest area, and in fact} \NFolio{S2}{66}\Sp{its area is}
\[v=(2c+k)\pi r^{2},\]
that is, \Sp{\((2c+k)\) times the area of the rolling circle.}''

\SecKey{II9-s2}2. ``\Sp{Points \(P\) at the same distance from the center \(p\) of the circle trace curves \(V\) of equal area, and conversely. In fact,}
\[V=(2c+k)\pi r^{2}+(c+k)\pi a^{2}=v+(c+k)\pi a^{2},\]
that is, \Sp{the area of each such curve exceeds that of the curve \(v\) traced by the center \(p\) by \((c+k)\) times the area of the circle concentric with the rolling circle and passing through the generating point \(P\).} \Sp{If in particular the point \(P\) lies on the circle \(K\), so that \(a\) equals \(r\), then}
\[V=(3c+2k)\pi r^{2}.\]
''

\SecKey{II9-s3}3. ``\Sp{The curve \(v\) traced by the center \(p\) is the shortest of all, and its length is}
\[(v)=(c+k)2\pi r,\]
that is, \Sp{\((c+k)\) times the circumference of the rolling circle.}''\Fn{If we consider just one revolution of the curve \(v\), its single arc, and denote it by \(v_{1}\), then the corresponding area (1) is
\[v_{1}=\left(2\frac{c}{k}+1\right)\pi r^{2},\]
and the perimeter (3) is
\[(v_{1})=\left(\frac{c}{k}+1\right)2\pi r.\]
These two results also follow from the theorems that \Name{Crelle} proved in \Name{Gergonne}'s Annals (vol. 12, p. 1--36), where he first set out the concept of parallel curves and their most essential properties. In this sense the curve \(v_{1}\) is parallel to the base \(C\).}

The preceding three propositions cease to hold only in the very special case in which
\[k=c=1,\]
that is, in which the circle \(K\) and the base \(C\) have equal perimeters. For in this case they are true only under certain conditions, for example, if the curve \(C\) has a center. Other propositions do hold, however, and the following is one of the simplest:

\SecKey{II9-s4}4. ``\Sp{If a circle \(K\) rolls around any closed convex curve \(C\) of equal perimeter until it returns to its initial position, then the sum \(S\) of the areas of the \(n\) curves \(V_{1}\), \(V_{2}\), \(\ldots\) \(V_{n}\) traced by any \(n\) points \(P_{1}\), \(P_{2}\), \(\ldots\) \(P_{n}\) that divide the circle \(K\) into \(n\) equal parts (and hence are the} \NFolio{S2}{67}\Sp{vertices of a regular \(n\)-gon) is constant, whatever the curve \(C\) may be. The sum is always \(5n\) times the area of the circle \(K\),} that is,
\[S=5n\pi r^{2}.\]
''

We may also note that analogous propositions hold in general if the circle \(K\) rolls on the inner, concave side of the base \(C\), and that some of the corresponding equations follow at once if we put \(-k\) instead of \(+k\) in the equations above.

If in particular the base \(C\) is a circle, some of the propositions reduce to known theorems about epicycloids and hypocycloids.

More general propositions hold as well, however, such as the following:

\SecKey{II9-s5}5. ``\Sp{If \(K\) is not a circle but an arbitrary closed convex curve with a center \(p\), and if, under the same remaining assumptions as above, \(k\) is even, then the area and perimeter of the curve \(v\) traced by the center \(p\) are likewise both minima, and for the area of the curve \(V\) traced by any other point \(P\) we have, as above} (2),
\[V=v+(c+k)\pi a^{2};\]
''

\noindent here \(a\), as before, denotes the distance of the point \(P\) from the center \(p\). In this case the curve \(v\) no longer returns to itself before the other curves \(V\) do, but likewise only after \(k\) revolutions.

\SecKey{II9-s6}6. ``\Sp{If the rolling curve \(K\) is as before} (5), \Sp{but the base \(C\) also has a center and the numbers \(k\) and \(c\) are both odd (but still relatively prime), then the curve \(v\) generated by the center \(p\) likewise gives a minimum in both area and perimeter, and the area of the curve \(V\) traced by any other point \(P\) has the same expression as before} (5).'' --- This proposition also holds in the particular case in which
\[k=c=1.\]

\SecKey{II9-s7}7. If the curves \(K\), \(C\) are as in the last proposition (6), the curve \(v\) traced by the center \(p\) of the rolling curve \(K\) will have a greater or smaller area depending on which points are chosen for the initial contact of \(K\) and \(C\). We may therefore ask: ``\Sp{At what points must \(K\) and \(C\) initially touch for the area (or perimeter) of the curve \(v\) (considered on its own) to be a maximum or minimum?}'' The area of the curve \(V\) corresponding to any \NFolio{S2}{68}other specified point \(P\) will then clearly also be a maximum or minimum, respectively.

A simple example of this problem would be to take \(K\) and \(C\) to be ellipses of equal perimeter, or, more narrowly still, congruent ellipses.

We may further ask: If \(K\) and \(C\) have equal perimeters and touch at arbitrary points, and if first \(K\) rolls on \(C\) and then \(C\) rolls on \(K\), how do the curves traced by their centers compare in area or perimeter? And in particular, if the curve traced by one center has a maximum or minimum, does the other have the same property?

\SecKey{II9-s8}8. ``\Sp{If \(K\) and \(C\) are congruent ellipses and always touch at corresponding or homologous points as \(K\) rolls on \(C\), then}
\[v=2\pi(\alpha^{2}+\beta^{2})-\pi\alpha\beta\text{ and }V=2\pi(\alpha^{2}+\beta^{2}+a^{2})-\pi\alpha\beta,\]
\Sp{where \(\alpha\), \(\beta\) are the semi-axes of the ellipse, and \(v\), \(V\) and \(a\) have the meanings assigned to them above. Or if we denote the entire regions enclosed by the curves \(v\), \(V\) alone by \(v_{1}\), \(V_{1}\), then}
\[v_{1}=2\pi(\alpha^{2}+\beta^{2})\text{ and }V_{1}=2\pi(\alpha^{2}+\beta^{2}+a^{2}).\]
''

\SecKey{II9-s9}9. If, of two arbitrary (algebraic or transcendental) curves \(AB\), \(\mathfrak{AB}\) (Plate V \Go{en-fig-II9.1}{Fig. 1}) in the same plane, the first rolls on the second, which we take to be fixed, until, say, the point \(B\) meets \(\mathfrak{B}\), so that the arcs \(AB\) and \(\mathfrak{AB}\) have a certain equal length but neither is to contain a singular point, then each point \(P\) that we take to be rigidly attached to the rolling curve traces a quadrilateral \(\mathfrak{A}PP_{1}\mathfrak{BA}\) with both straight and curved sides. Its boundaries are the two straight lines \(P\mathfrak{A}\), \(P_{1}\mathfrak{B}\), which join the point at the beginning and end of the motion to the respective points of contact \(\mathfrak{A}\), \(\mathfrak{B}\) on the base, and the two arcs \(\mathfrak{AB}\), \(PP_{1}\) (where \(PP_{1}\) is the path of the point \(P\)). Let \(F\) denote the area of this quadrilateral and \(a\), \(\mathfrak{a}\) the angles between the normals at the endpoints of the arcs \(AB\), \(\mathfrak{AB}\), respectively. Then the following law holds:

\Figs{\OneFig{II9.1}{1}}
``\Sp{There is always a particular point \(p\) that traces the smallest quadrilateral \(\mathfrak{A}pp_{1}\mathfrak{BA}\), equal to \(f\), of all. Points \(P\) at the same distance from \(p\) trace quadrilaterals of equal area \(F\), and conversely, so that equal quadrilaterals correspond to all points on any circle drawn about \(p\). And each} \NFolio{S2}{69}\Sp{of them exceeds the smallest quadrilateral by exactly a sector of the corresponding circle whose central angle equals the sum of the two angles \(a\), \(\mathfrak{a}\). Or, if we denote the distance from an arbitrary point \(P\) to the point \(p\) by \(r\), then in general}
\[F=f+\frac{1}{2}r^{2}(a+\mathfrak{a}).\]
''

This theorem admits many consequences. Once the particular point \(p\) is found, we can at once, for example, pick out from all the points on the rolling curve itself those whose corresponding quadrilaterals have a (relative) maximum or minimum: they must clearly lie at the feet of the normals dropped from \(p\) to the curve. The preceding propositions are in part special cases of this theorem, and a very special case of it leads to the quadrature of the various cycloids.

``\Sp{But what is the characteristic property of the remarkable point \(p\) in relation to the given curves \(AB\), \(\mathfrak{AB}\); how do they determine it?}''

\SecKey{II9-s10}10. ``\Sp{If \(AB\)} (Plate V \Go{en-fig-II9.2}{Fig. 2}) \Sp{is an arbitrary arc of any plane curve, though it must contain no singular point, and the varying tangent \(AC\) or \(AD\) moves along it on condition that it always equals the focal radius \(AP\) joining the current point of contact to any fixed pole \(P\) in the plane of the curve, then the tangent traces a quadrilateral with both straight and curved sides, \(ACC_{1}BA\) or \(ADD_{1}BA\), whose area \(F\) is greater or smaller depending on how the pole \(P\) is chosen. In each case, however, the two quadrilaterals \(ACC_{1}B\), \(ADD_{1}B\) have equal areas. There is always a particular pole \(p\) to which the smallest quadrilateral \(Acc_{1}B\), equal to \(f\), corresponds. We also have the equation}
\[F=f+\frac{1}{2}r^{2}a,\]
\Sp{where \(r\) denotes the distance of the pole \(P\) from \(p\), and \(a\) the angle between the normals at the endpoints \(A\), \(B\) of the given arc \(AB\).}''

\Figs{\OneFig{II9.2}{2}}
The proposition holds in just the same way if the tangent (\(AC\)) is to have a given or constant ratio to the corresponding focal radius (\(AP\)), and the particular pole \(p\) remains the same.

The following special cases of the preceding proposition may be mentioned here:

\(\alpha\)) Let the given curve be an ellipse with semi-axes \(\alpha\), \(\beta\), and let the arc \(AB\) be its entire perimeter, so that \(B\) coincides with \(A\), \NFolio{S2}{70}\(a\) becomes \(2\pi\), and the curve \(CC_{1}\) or \(cc_{1}\) traced by the endpoint \(C\) or \(c\) of the tangent closes and returns to itself. Let the whole region enclosed by this curve be called \(F_{1}\) or \(f_{1}\) (it consists of the quadrilateral \(F\) above and the area of the ellipse). Then the particular point \(p\) coincides with the center of the ellipse, and we have
\[\begin{aligned}f_{1}&=(\alpha^{2}+\beta^{2})\pi,\\F_{1}&=f_{1}+r^{2}\pi=(\alpha^{2}+\beta^{2}+r^{2})\pi;\end{aligned}\]
that is, ``\Sp{the area (\(f_{1}\)) of the curve \(cc_{1}\) corresponding to the center \(p\) of the ellipse equals the sum of the areas of the two circles whose diameters are the axes of the ellipse;}'' and ``\Sp{the area \(F_{1}\) of the curve (\(CC_{1}\)) corresponding to an arbitrary point \(P\) equals the sum of the areas of three circles whose radii are, respectively, the semi-axes of the ellipse and the distance from its center to that point.}''

If in particular the pole \(P\) lies on the circle concentric with the ellipse and passing through its foci, then
\[F_{1}=2\alpha^{2}\pi,\]
that is, ``\Sp{the area of the corresponding curve \(CC_{1}\) is exactly twice the area of the circle whose diameter is the major axis of the ellipse.}''

\(\beta\)) If the ellipse becomes a circle, so that \(\beta\) equals \(\alpha\), we have
\[f_{1}=2\alpha^{2}\pi,\text{ and }F_{1}=2\alpha^{2}\pi+r^{2}\pi.\]

If the pole \(P\) lies on the circle itself, then
\[F_{1}=3\alpha^{2}\pi,\]
that is, the area of the corresponding curve is three times the area of the circle.

\SecKey{II9-s11}11. ``\Sp{If \(AB\), \(\mathfrak{AB}\)} (Plate V \Go{en-fig-II9.3}{Fig. 3}) \Sp{are arcs of equal length of any two plane curves, neither of which is to contain a singular point, and a varying tangent \(\mathfrak{QP}\) moves along the arc \(\mathfrak{AB}\) on condition that it always equals the focal radius \(QP\) that joins any fixed pole \(P\) in the plane of the other arc \(AB\) to the point \(Q\) on that arc corresponding to the tangent's point of contact \(\mathfrak{Q}\),} that is, \Sp{on condition that at every instant}
\[\mathfrak{QP}=QP\text{ and }\mathfrak{AQ}=AQ,\]
\Sp{then the tangent traces a particular quadrilateral \(\mathfrak{ACC}_{1}\mathfrak{BA}\) whose area \(F\) is smaller or greater depending on how the pole \(P\) is chosen. In each case, however, the area remains the same if the tangent is taken in the opposite direction,} \NFolio{S2}{71}\Sp{namely \(\mathfrak{AD}\) instead of \(\mathfrak{AC}\). There is always a particular pole \(p\) to which the smallest quadrilateral \(\mathfrak{A}cc_{1}\mathfrak{B}\), equal to \(f\), corresponds. We also have the relation}
\[F=f+\frac{1}{2}r^{2}\mathfrak{a},\]
\Sp{where \(\mathfrak{a}\) is the angle between the normals at the endpoints of the given arc \(\mathfrak{AB}\), and \(r\) equals \(Pp\).}''

\Figs{\OneFig{II9.3}{3}}
\SecKey{II9-s12}12. If we drop perpendiculars from any point \(P\) in the plane of any closed convex curve \(C\) that has no singular point (a so-called oval) to all its tangents, then their feet lie on a new curve that returns to itself. It will always have a definite finite area equal to \(F\), and may be called the ``\Sp{pedal curve}'' of the point \(P\) for the given curve \(C\).

``\Sp{If \(n\) arbitrary curves \(C_{1}\), \(C_{2}\), \(\ldots\) \(C_{n}\) of the kind just mentioned are given in a plane in arbitrary positions, there is always a particular point \(p\) with the property that the sum of the areas of its pedal curves, \(f_{1}+f_{2}+\cdots+f_{n}\) equal to \(s\), is a minimum. For any other point (if the sum of the areas of its pedal curves,} that is, \Sp{\(F_{1}+F_{2}+\cdots+F_{n}\), is denoted by \(S\) and its distance from \(p\) by \(r\)), we have}
\[S=s+\frac{1}{2}nr^{2}\pi.\]
''

\SecKey{II9-s13}13. ``\Sp{Of all pedal curves for a given hyperbola, that of its center \(p\) has the smallest area, equal to \(f\).}'' This pedal curve \(IKLM\) (Plate V \Go{en-fig-II9.4}{Fig. 4}) has much the same shape as the lemniscate, and indeed becomes a lemniscate if the hyperbola is equilateral. The point \(p\) is a point of intersection and at the same time a double point of inflection of the curve. Let \(A\), \(B\) be the foci and \(C\), \(D\) the vertices on the principal axis of the hyperbola. Draw circles with \(Ap\), \(pB\) and \(CD\) as diameters. This gives two curvilinear triangles \(pEF\), \(pGH\), or \(x\), \(x_{1}\), whose sum is exactly equal to the area \(f\) of the curve \(IKLM\), so that
\[x+x_{1}=2x=f,\]
and also, since the two loops of the curve are equal,
\[x=IM=KL=\frac{1}{2}f.\]
Further, each sector of the curve taken from its center \(p\) equals a certain corresponding segment of one of the two triangles \(x\), \(x_{1}\).

\Figs{\OneFig{II9.4}{4}}
The area \(F\) of the pedal curve of an arbitrary point \(P\) (Plate V \Go{en-fig-II9.5}{Fig. 5}) for the hyperbola can (if taken in the proper \NFolio{S2}{72}sense) be represented, among other ways, as follows. Let \(RV\), \(SU\) be the asymptotes of the hyperbola. Draw the circle \(NPO\) on \(Pp\) as diameter, and the circle \(QPT\) about \(p\) with radius \(Pp\); let \(QT\) be the tangent to the first circle at the point \(p\). This gives two pairs of regions, \(y\) and \(z\), \(y_{1}\) and \(z_{1}\), whose boundaries can be seen (they are triangles and quadrilaterals with both straight and curved sides). We then have either
\[F=f+2y+2z=2(x+y+z)\tag{I}\]
or
\[F=2x+2y_{1}+2z_{1},\tag{II}\]
according as \(P\) lies in an outer or an inner (actual) angle between the asymptotes, that is, according as the hyperbola lies in the angles \(RpU\) and \(SpV\), or \(RpS\) and \(UpV\), respectively. In special cases the shapes of the regions \(y\), \(z\), \(y_{1}\), \(z_{1}\) may change a little.

\Figs{\OneFig{II9.5}{5}}
``\Sp{If the area \(F\) of the pedal curve is to be constant, then the locus of the point \(P\) is an ellipse whose axes lie on the axes of the hyperbola, so that the two are concentric. The major axis of the ellipse lies on the second axis of the hyperbola. All the locus ellipses that arise in this way, when the area \(F\) of the pedal curve is taken to be greater or smaller, are similar. Thus the ratio of their semi-axes \(a_{1}\), \(b_{1}\) is constant, and in fact}
\[a_{1}:b_{1}=2\alpha b^{2}+f:2\alpha a^{2}-f=\alpha(a^{2}+b^{2})+ab:\alpha(a^{2}+b^{2})-ab,\]
\Sp{where \(a\), \(b\) are the semi-axes of the hyperbola (both taken to be real) and \(\alpha\) is the angle that the second axis (\(b\)) of the hyperbola makes with an asymptote, or \(\alpha\) equals \(\operatorname{arc}\left(\operatorname{tang}=\frac{a}{b}\right)\).}'' If the hyperbola is equilateral, we have
\[a_{1}:b_{1}=\pi+2:\pi-2.\]

The equation of the ellipse referred to its axes is in general
\[y^{2}(\alpha c^{2}+ab)+x^{2}(\alpha c^{2}-ab)=(F-f)c^{2},\]
where \(c^{2}\) equals \(a^{2}+b^{2}\); and in the particular case where the given hyperbola is equilateral,
\[y^{2}(\pi+2)+x^{2}(\pi-2)=4(F-a^{2}).\]

\SecKey{II9-s14}14. If we drop perpendiculars from any point \(P\) on the axis of a given parabola to all its tangents, we get a pedal curve with an asymptote perpendicular to the axis and with \(P\) as a singular point. The whole area of this pedal curve is infinite. (Any of its sectors taken from the pole \(P\) can be found easily.) The region enclosed by the curve and its asymptote, on the other hand, has a definite finite area. If we denote \NFolio{S2}{73}that area by \(F\), the distance of the focus \(B\) of the parabola from its vertex \(A\) by \(a\), and the distance of the point \(P\) from \(B\) by \(2x\), then
\[F=x(2a\mp x)\pi,\]
where the lower sign (\(+\)) is to be taken if \(P\) lies inside the parabola, beyond \(B\). If \(P\) lies on this side of \(B\), and in particular outside the parabola, the pedal curve crosses itself at \(P\) and forms a loop whose area, equal to \(S\), is included in the region \(F\) but counted negatively. That is, in this case \(F\) is the difference between the region \(T\), enclosed by the asymptote and the two arms of the curve that run from \(P\) in opposite directions alongside it to infinity, and the loop \(S\) just mentioned. Thus
\[F=T-S=x(2a-x)\pi.\]

But the areas \(S\) and \(T\) can also be given separately, namely,
\[\begin{aligned}S&=(x+a)\sqrt{a(2x-a)}-x(2a-x)2\alpha,\\T&=(x+a)\sqrt{a(2x-a)}+x(2a-x)(\pi-2\alpha),\end{aligned}\]
so the whole region \(R\) bounded by the curve and its asymptote, if both parts are taken in absolute value, is
\[R=2(x+a)\sqrt{a(2x-a)}+x(2a-x)(\pi-4\alpha),\]
where \(\alpha\) equals \(\operatorname{arc}\left(\operatorname{tang}=\sqrt{\frac{2x}{a}-1}\right)\).

If in particular \(x\) equals \(a\), so that \(P\) lies on the directrix of the parabola, then \(\alpha\) equals \(\frac{1}{4}\pi\) and the four formulas reduce to the following:
\[\begin{aligned}F&=\pi a^{2};&R&=4a^{2};\\S&=2a^{2}-\frac{1}{2}\pi a^{2};&T&=2a^{2}+\frac{1}{2}\pi a^{2}.\end{aligned}\]

If, further, \(x\) equals \(2a\) (so that \(PB\), or \(2x\), equals the parameter of the parabola), then \(\alpha\) equals \(\frac{1}{3}\pi\) and the formulas are
\[F=0;\quad R=6a^{2}\sqrt{3};\quad S=T=3a^{2}\sqrt{3}.\]

If the point \(P\) is chosen arbitrarily in the plane of the parabola, its pedal curve always has an asymptote perpendicular to the axis of the parabola, at a constant distance from \(P\).

``\Sp{What expressions do we get in this case for the areas \(F\), \(S\), \(T\)? And what is the locus of the point \(P\) if one of these areas is to be constant?}''

\SecKey{II9-s15}15. ``\Sp{If a given ellipse \(E\) rolls on any closed convex curve \(C\) of equal perimeter, which has no} \NFolio{S2}{74}\Sp{singular point but does have a center, until it returns to its original position, then its focus \(B\) traces a curve \([B]\) that returns to itself and whose length is constant.} That is, \Sp{whatever the base \(C\) may be under the stated conditions, and at whatever points the curves \(E\) and \(C\) may initially touch, the curve \([B]\) always has the same definite length. It always equals the circumference of the circle whose radius is the major axis of the ellipse, equal to \(2a\). Thus we always have}
\[[B]=4a\pi.\]
''

\selectlanguage{english}\frenchspacing
\UnitStart{II10}{No. 10}{10. The Main Isoperimetric Theorems (1838)}
\Source{\emph{J.~reine angew. Math.} 18 (1838), pp.~281--296}
\PaperTitle{\NFolio{S2}{77}Simple Proofs of the Main Isoperimetric Theorems.}
The relations between the boundary and the content of figures in the plane, on the sphere, and in space give rise to a host of questions about maxima and minima that can almost all be answered easily and clearly from the properties of the circle, the right cone or cylinder, and the sphere. \emph{L'Huilier} was the first to recognize this law (particularly for figures in the plane and in space), and stated it fairly clearly in his work ``\emph{De relatione mutua capacitatis et terminorum figurarum etc. Varsaviae}, 1782''\Qm{56}\Qt{56}{``On the Mutual Relation Between the Content and the Boundaries of Figures, etc. Warsaw, 1782.''}. He brought together with great care all that had been done before him on this subject by elementary means, and improved and extended it with a keen eye. Unfortunately, his work seems to have been cited more often than the method that governs it has been properly understood or given its due and followed. For all his successors have departed more or less from his simple, natural way of looking at things---quite apart from the fact that they also confined themselves to far fewer problems and theorems---and to just that extent the beautiful simplicity of the proofs and the close connection between the theorems, together with the grounds for that connection, disappeared. A purely geometric approach, however, is far from deserving the disdain it has so often met with on the grounds that it is cumbersome and inadequate. On the contrary, it is precisely this approach that makes it possible to present the properties that chiefly matter here in a remarkably simple and at the same time elegant way. What is more, it shows every other method the way to master the subject without great difficulty.

The essence of the method to be followed here is to look for the primitive causes and circumstances that bring about the maximum or minimum. It turns out that from \NFolio{S2}{78}a few simple fundamental theorems certain main theorems follow easily, and from these all the rest can then be developed step by step as if they were mere additions. In this way a distinctive connection comes to light among all the figures that have the property of a maximum or minimum: it becomes clear that they are only different parts of the figures to which the main theorems apply, and that the same grounds on which the latter rest continue to work in the more involved and apparently more difficult theorems.

In my attempts to treat these subjects by purely synthetic means, I found that the three kinds of figures---plane, spherical, and solid---do not admit one uniform kind of proof. Rather, the spherical figures call for quite a different procedure from the solids, while the plane figures admit both kinds of proof. Here, as a small sample, I give only the one that works in an analogous way for figures in the plane and in space.

\ShortRule
\Head{\HeadMark{II10-h3366}{On Plane Figures}On Plane Figures.}
\SecKey{II10-s1}§ 1. \Sp{Fundamental Theorem.} ``\Sp{Of all triangles on equal bases and of equal altitude (or area), the isosceles triangle has the smallest sum of the legs; and conversely.}'' Or in other words:

``\Sp{Every triangle \(ABC\) whose legs are unequal} (Plate VI \Go{en-fig-II10.1}{Fig. 1}) \Sp{can be transformed into another (isosceles) triangle \(abc\) of the same area and with an equal base (\(AB\) equal to \(ab\)), which has a smaller sum of the legs and is symmetric about a certain axis \(X\) passing through the apex \(c\) and the midpoint \(m\) of the base.}''

\Figs{\OneFig{II10.1}{1}}
This familiar theorem needs no proof here.

\SecKey{II10-s2}§ 2. ``If the parallel sides, or bases, \(AB\), \(DE\) of a trapezoid \(ADEB\) are given, along with its altitude or its area, then the sum of the other two sides \(AD+BE\) is smallest when they are equal, or, what comes to the same thing, when they are inclined at equal angles to each of the parallel sides.'' Or:

``\Sp{Any trapezoid \(ADEB\) whose two angles at one base or the other, \(AB\) or \(DE\), are unequal can be transformed into another, \(adeb\), of the same area and with corresponding bases equal (\(AB\) equal to \(ab\), \(DE\) equal to \(de\)), in which the sum of the other two sides is} \NFolio{S2}{79}\Sp{smaller, and which is symmetric about an axis \(X\) passing through the midpoints (\(m\), \(h\)) of the parallel sides and perpendicular to them.}''

As is easy to see, this theorem follows directly from the preceding one (\Go{en-II10-s1}{§ 1}). For if \(DE<AB\), the trapezoids \(ADEB\), \(adeb\) can always be seen as parts of two triangles \(ACB\), \(acb\), from which the straight line \(De\) cuts them off. And since the three straight lines \(Aa\), \(De\) and \(Cc\) are parallel, the sides of the trapezoids, namely \(AD\) and \(BE\), \(ad\) and \(be\), are proportional parts of the corresponding sides \(AC\) and \(BC\), \(ac\) and \(bc\) of the triangles. So if \(ac+bc<AC+BC\), then \(ad+be<AD+BE\) as well. --- If in particular the given bases are equal, so that \(AB\) equals \(DE\), then \(ADEB\) is a parallelogram, \(adeb\) is a rectangle, and the theorem clearly holds in this case too.

\SecKey{II10-s3}§ 3. With the two preceding theorems we can now transform any convex polygon \(V\) into another polygon \(V_{1}\) of the same area, with smaller perimeter and symmetric about an arbitrary axis \(X\). The following examples may make this clear.

I. Let a triangle \(ABC\) (Plate VI \Go{en-fig-II10.2}{Fig. 2}) be given. From its vertices drop the perpendiculars \(Aa\), \(Be\), \(Cc\) to the arbitrarily chosen axis \(X\), and lay the piece \(BD\) of the perpendicular \(Be\) that lies inside the triangle symmetrically across the axis \(X\), so that
\[eb=ed\text{ and }bd=BD.\]
This gives the symmetric quadrilateral \(abcd\), which has the same area as the given triangle but a smaller perimeter. For by construction and by \Go{en-II10-s1}{§ 1},
\[\triangle BAD=\triangle bad,\]
but in general \(ab+ad<AB+AD\); likewise
\[\triangle BCD=\triangle bcd,\]
and \(cb+cd<CB+CD\). So the area of the triangle \(ABC\) equals the area of \(abcd\), but \(ab+bc+cd+da<AB+BC+CA\).

\Figs{\OneFig{II10.2}{2}}
II. By means of a new axis \(Y\) perpendicular to the previous axis \(X\), the quadrilateral \(abcd\) is transformed in the same way into another quadrilateral \(\alpha\beta\gamma\delta\), which again has the same area but a smaller perimeter than the one before it, and which is symmetric about both axes \(X\), \(Y\), hence is equilateral, or a rhombus, with the intersection of the axes, namely \(\mu\), as its center. Thus, by means of two successive perpendicular axes \(X\), \(Y\), any triangle \(ABC\) can be transformed into a rhombus \(\alpha\beta\gamma\delta\) of the same area but smaller perimeter. But the triangle \(ABC\) can also, by means of the first axis \(X\) alone, \NFolio{S2}{80}be transformed into a rhombus. For if, for example, its area is bisected by the perpendicular \(Be\), so that
\[\triangle BAD=\triangle BCD,\]
then \(abcd\) is a rhombus.

III. Suppose next that the given polygon \(V\) is, say, a hexagon \(ABCDEF\) (Plate VI \Go{en-fig-II10.3}{Fig. 3}). The same procedure with the axis \(X\) transforms it into a symmetric decagon \(abf_{1}ce_{1}dec_{1}fb_{1}\). By the corresponding triangles and trapezoids, in virtue of \Go{en-II10-s1}{§ 1} and \Go{en-II10-s2}{§ 2}, it has the same area as the hexagon but a smaller perimeter. --- Clearly a new axis \(Y\) perpendicular to \(X\) will in general transform the decagon just obtained into a 16-gon, which again has the same area but a smaller perimeter, and which is symmetric about both axes \(X\), \(Y\) and so has their intersection as its center.

\Figs{\OneFig{II10.3}{3}}
IV. In the same way, by means of a first axis \(X_{1}\) any given polygon \(V\) of any number \(n\) of sides is transformed into a symmetric polygon \(V_{1}\) of the same area but smaller perimeter, with, in general and at most, \(2n-2\) sides. Then, by means of a second arbitrary axis \(X_{2}\), it is transformed into a symmetric polygon \(V_{2}\) of at most \(2(2n-2)-2\) sides. If we go on in this way, the \(x\)th arbitrary axis \(X_{x}\) brings us to a symmetric polygon \(V_{x}\) of at most \(2^{x}(n-2)+2\) sides, which at the same area has a smaller perimeter than any of the preceding polygons. --- If in particular the second axis \(X_{2}\) is perpendicular to the first \(X_{1}\), then the polygon \(V_{2}\) has a center \(M\) and two perpendicular axes of symmetry (\(X_{2}\) and \(X_{1}\)), but at most only \(2(2n-4)\) sides. After that, each succeeding polygon \(V_{3}\), \(V_{4}\), \(\ldots\) \(V_{x}\) also has a center \(M\) and two perpendicular axes of symmetry, however we choose the later axes \(X_{3}\), \(X_{4}\), \(\ldots\) \(X_{x}\), as is easy to see.

\SecKey{II10-s4}§ 4. These examples show that by repeating the same procedure we can transform any given convex polygon \(V\) into another polygon \(V_{x}\) of the same area but smaller perimeter, with as many sides as we please. But if the number of sides is taken to be very large, or infinitely large, then, since the perimeter does not grow but shrinks, each individual side must become very small, or infinitely small. Thus the perimeter of the polygon \(V_{x}\) must come very close, or infinitely close, to some curve. Since in the same sense any given curve \(V\) can be seen as a polygon with infinitely many, infinitely small sides, it follows that by the same procedure, using an arbitrary axis \(X_{1}\), we can transform it into another curve \(V_{1}\) of the same area but smaller perimeter, symmetric about the axis \(X_{1}\). Similarly, \NFolio{S2}{81}by means of a second axis \(X_{2}\) perpendicular to \(X_{1}\), we arrive at a curve \(V_{2}\) with a smaller perimeter again but the same area, which has two perpendicular axes of symmetry \(X_{1}\), \(X_{2}\) and thus a center \(M\). Further arbitrary choices of axes \(X_{3}\), \(X_{4}\), \(\ldots\) give new curves \(V_{3}\), \(V_{4}\), \(\ldots\), all with the same area but with successively smaller perimeters, and each with a center and some two perpendicular axes of symmetry. In this way the diameters of the curve also clearly come closer and closer to equality, that is, the difference between the smallest and largest diameters grows smaller and smaller. For however the new axis is chosen (provided it is not parallel to the largest or smallest diameter), the transformation makes the largest diameter smaller and the smallest larger, as is easy to see. By choosing the new axes suitably, however, we can bring the diameters closer to equality more quickly\Fn{For example, a given ellipse \(V\) can in this way be transformed by a single axis \(X\) into a circle \(V_{1}\), whose diameters are all equal and which has infinitely many pairs of perpendicular axes of symmetry. Namely, if \(a\), \(b\) are the semi-axes of the ellipse, construct the straight line \(r\) equal to \(\sqrt{ab}\), mark it off in the ellipse as a radius, and take \(X\) perpendicular to that radius. The new figure \(V_{1}\) will then be a circle. Since \(r\) can be marked off as a radius of the ellipse in two different directions, the axis \(X\) can also meet the requirement in two different directions.}.

Thus any closed convex figure \(V\), whether bounded by straight lines or by curves or by both, can be transformed without changing its area, and its perimeter reduced, as long as there is some direction in which it has no axis of symmetry. But if the figure had an axis of symmetry in every direction, or if this state were reached after a few transformations, then in all further transformations the perimeter as well as the area would remain constant. Or rather, there would be no transformation in the proper sense, since the new figure (\(V_{1}\)) would always be congruent to the old one (\(V\)). A figure with axes of symmetry in all directions must have a center \(M\) at which all the axes intersect; for, as we have seen, any two perpendicular axes already determine a center. Further, all the axes or diameters of the figure must be equal. For if, for example, \(X_{1}\), \(X_{2}\) (Plate VI \Go{en-fig-II10.4}{Fig. 4}) are any two of its axes and \(X\) is the third axis that makes equal angles with them (so that \(\alpha\) equals \(\beta\)), then there must correspond to the endpoint \(A\) of the axis \(X_{1}\), by symmetry about the axis \(X\), a point \(C\) lying both on the boundary of the figure \(V\) and on the axis \(X_{2}\). Hence \(C\) must be the endpoint of the axis \NFolio{S2}{82}\(X_{2}\), so the half-axes \(MA\), \(MC\), and thus also the full axes \(AB\), \(CD\), are equal. Accordingly there is only one such figure with an axis of symmetry in every direction, and it is the circle.

\Figs{\OneFig{II10.4}{4}}
\SecKey{II10-s5}§ 5. From the preceding consideration we infer, among others, the following

\Head{\HeadMark{II10-h3381}{Main Theorem}Main Theorem.}
``\Sp{Of all figures with the same area, the circle has the smallest perimeter;}'' and conversely: ``\Sp{of all figures with the same perimeter, the circle has the greatest area.}''

For suppose that \(V\) is the figure with the least possible perimeter for a specified area. It must then be symmetric in all directions. For if it were not symmetric in some direction, an axis \(X\) drawn in that direction would let us transform it into another figure \(V_{1}\) with the same area but a smaller perimeter. But then a third figure \(V'\), similar to the second, \(V_{1}\), and with the same perimeter as the first, \(V\), would clearly have a larger area than the second, so \(V'>V_{1}\) and hence also \(V'>V\), contrary to the assumption. Thus \(V\) must be symmetric in all directions and consequently must be the circle.

The converse follows indirectly from the first theorem in the usual way.

\SecKey{II10-s6}§ 6. As I mentioned at the outset, a very large number of problems and theorems about maxima and minima that arise for plane figures under a variety of conditions can be answered or derived, for the most part almost at once, from the preceding main theorem as mere additions. I will show this in detail on another occasion. The main theorem also admits, among others, two further simple proofs, one of which, besides being rigorous, has the distinction of applying in an analogous way to spherical figures as well.

\SecKey{II10-s7}§ 7. In connection with the consideration above (\Go{en-II10-s4}{§ 4}), we may also ask here:

``\Sp{What shape can a figure \(V\) have if it has two axes of symmetry \(X\), \(Y\) that intersect at an arbitrary given angle \(\alpha\), each meeting the boundary of the figure at only two points?}''

Looking into this question gives the following result. Besides the two given axes of symmetry \(X\) and \(Y\), the figure in general has further ones, namely \(X_{1}\), \(Y_{1}\), \(X_{2}\), \(Y_{2}\), \(\ldots\), and there are either 1) a definite finite number or 2) infinitely many, according as \(\alpha:\pi\) is \Sp{commensurable} or \Sp{incommensurable}.

\NFolio{S2}{83}I. If \(\alpha:\pi\) is commensurable, say equal to \(1:m\), where \(m\) is any integer (if \(\alpha:\pi\) were equal to \(n:m\), with \(n\) also an integer \(>1\), then in the full set of axes \(X\) and \(Y\) would not immediately follow one another, but there would be \(n-1\) other axes between them), then the figure \(V\) has in all \(m\) axes of symmetry that intersect at the same point \(M\) and whose segments, taken in order around the point \(M\), are alternately equal. The boundary of the figure consists of \(2m\) equal parts, one such part lying between the endpoints on the same side of any two immediately consecutive axes. These parts are left undetermined: one of them can be chosen at will, and can be any line or curve, and it then determines all the others. It remains to distinguish two cases, according as \(m\) is \Sp{even} or \Sp{odd}.

1) If \(m\) is even, then \(M\) is the center of the figure \(V\), and the \(m\) axes are alternately equal.

2) If \(m\) is odd, then all the axes are equal, but the segments into which the common point of intersection \(M\) divides them are alternately equal when taken in order.

II. If \(\alpha:\pi\) is incommensurable, the figure \(V\) has infinitely many axes of symmetry, so there must be one in every direction. We conclude that in this case the figure can only be \Sp{the circle}.

\Head{\HeadMark{II10-h3393}{On Solids}On Solids.}
\SecKey{II10-s8}§ 8. \Sp{Fundamental Theorem. If one edge of a triangular pyramid, the two faces adjacent to it, and their dihedral angle are given in magnitude, then the sum of the areas of the other two faces is a minimum when those faces are inclined at equal angles to each of the first two, taken separately, and hence are equal (congruent).} In other words:

``\Sp{Any triangular pyramid \(ABCD\)} (Plate VI, \Go{en-fig-II10.5}{Fig. 5}) \Sp{can be transformed into another, \(abcd\), with an equal edge (\(ab\) equal to \(AB\)), the same areas for the faces adjacent to that edge, and the same dihedral angle at it, in which the sum of the areas of the other two faces is smaller than in the first, and which has a plane of symmetry, namely the plane that bisects the edge \(ab\) just mentioned, is perpendicular to it, and passes through the two remaining vertices of the pyramid.}''

\Figs{\OneFig{II10.5}{5}}
\NFolio{S2}{84}\Sp{Proof.} Denote by \(P\) the unbounded straight line on which the given edge \(AB\) lies, and imagine the unbounded lines \(Q\), \(R\) through the vertices \(C\), \(D\), parallel to \(P\). The edge \(AB\) and the vertices \(C\), \(D\) can then be placed wherever we please on the lines \(P\), \(Q\), \(R\), respectively; the pyramid will always have all the given elements and will always have the same volume.

On \(P\) let \(ab\) be equal to \(AB\), and let \(m\) be the midpoint of \(ab\), so that \(ma\) equals \(mb\). Let the plane \(X\), perpendicular to \(P\) at \(m\), meet the other two lines \(Q\) and \(R\), to which it is likewise perpendicular, at \(c\) and \(d\). The pyramid \(abcd\) will then have all the given elements and, according to the theorem, will have the property that the sum \(acd+bcd\) of the areas of its two faces is a minimum. It follows from the construction (since the triangles \(acd\), \(bcd\) are equal and their planes make equal angles with the plane \(X\)) that the perpendiculars \(ax\), \(bx\) erected at \(a\), \(b\) to the faces \(acd\), \(bcd\) must meet at a point \(x\) in the plane \(X\), and that
\[ax=bx=r.\]
If we consider the four pyramids with the point \(x\) as their common apex and the four faces of the pyramid \(abcd\) as their respective bases, we see that the latter can be expressed in terms of the former as follows:
\[abcd=xacd+xbcd-xabc-xabd.\]

Keep the edge \(ab\) fixed, but let the vertices \(c\), \(d\) shift at will along their respective fixed lines \(Q\), \(R\), and denote them in their new positions by \(c_{1}\), \(d_{1}\). The new pyramid \(abc_{1}d_{1}\) then has all the given elements, and we must show that the sum of the areas satisfies
\[ac_{1}d_{1}+bc_{1}d_{1}>acd+bcd.\]
Since, just as before,
\[abc_{1}d_{1}=xac_{1}d_{1}+xbc_{1}d_{1}-xabc_{1}-xabd_{1}\]
and since the first, fourth, and fifth of these five pyramids are equal in volume to the corresponding pyramids above, we must also have
\[xac_{1}d_{1}+xbc_{1}d_{1}=xacd+xbcd.\]
These two pairs of pyramids have as their bases the two pairs of faces we are to compare. The pyramids \(xacd\), \(xbcd\) have the same altitude, namely \(xa\) equal to \(xb\) equal to \(r\), and clearly it is greater than the altitude of either of the pyramids \(xac_{1}d_{1}\), \(xbc_{1}d_{1}\), since their bases \(ac_{1}d_{1}\), \(bc_{1}d_{1}\) cannot also be perpendicular to the fixed rays \(xa\), \(xb\). The sum of the areas of the bases must therefore be greater in the latter two pyramids than in the former two. Or, to make this inference easier to \NFolio{S2}{85}see, denote the altitudes of the pyramids \(xac_{1}d_{1}\), \(xbc_{1}d_{1}\), since they are less than \(r\), by \(r-u\), \(r-v\). Then the last equation gives
\[(r-u)ac_{1}d_{1}+(r-v)bc_{1}d_{1}=r\cdot acd+r\cdot bcd\]
from which
\[r(ac_{1}d_{1}+bc_{1}d_{1}-acd-bcd)=u\cdot ac_{1}d_{1}+v\cdot bc_{1}d_{1}\]
and consequently
\[ac_{1}d_{1}+bc_{1}d_{1}>acd+bcd\]
which confirms the theorem above.

\SecKey{II10-s9}§ 9. \Sp{If the base of a quadrilateral pyramid \(DAEFB\)} (Plate VI, \Go{en-fig-II10.5}{Fig. 5}) \Sp{is a trapezoid \(AEFB\) whose parallel sides \(AB\), \(EF\) are given in length, and if these sides and the apex \(D\) of the pyramid are to lie respectively on three fixed parallel lines \(P\), \(S\), and \(R\), then the volume of the pyramid remains constant wherever the elements \(AB\), \(EF\), \(D\) are placed on the fixed lines \(P\), \(S\), \(R\). On the other hand, the sum \(ADE+BDF\) of the areas of the two faces whose bases are the sides (\(AE\), \(BF\)) of the pyramid's base that are not given is a minimum when the pyramid \(daefb\) has a plane of symmetry \(X\),} that is, \Sp{when the plane through the apex \(d\) of the pyramid and the midpoints \(m\), \(m_{1}\) of the given parallel edges \(ab\), \(ef\) is perpendicular to those edges.}

A glance at the figure shows how easily this theorem follows from the preceding one. For the quadrilateral pyramid \(DAEFB\) can in general be regarded as a definite, constant part of the preceding triangular pyramid \(DABC\). The sum \(ADE+BDF\) of the areas of the two faces, whose minimum is to be determined here, likewise stands in a definite, constant ratio to the sum \(ADC+BDC\) of the areas of the faces considered there, so that both sums reach their minimum together and under the very same condition.

\SecKey{II10-s10}§ 10. \Sp{If the parallel edges \(AB\), \(EF\), \(GH\) of an obliquely cut triangular prism \(AEGHFB\)} (Plate VI, \Go{en-fig-II10.5}{Fig. 5}) \Sp{are given in length, and if they are to lie respectively on three fixed lines \(P\), \(S\), \(T\), then the volume of the prism remains constant wherever the edges are placed on the fixed lines. On the other hand, the sum \(AGE+BHF\) of the areas of the two bases is a minimum when the prism has a plane of symmetry \(X\), as \(aeghfb\) does,} that is, \Sp{when the plane through the midpoints \(m\), \(m_{1}\), \(m_{2}\) of the given parallel edges \(ab\), \(ef\), \(gh\) is perpendicular to them.}

\NFolio{S2}{86}This theorem, too, as is easy to see, follows almost immediately from the fundamental theorem above (\Go{en-II10-s8}{§ 8}), much as the preceding one did. --- If in particular any two of the three given edges, or all three, are equal, it follows easily on other grounds that the theorem holds in this case too, under the same conditions. The same applies to the preceding theorem (\Go{en-II10-s9}{§ 9}) when the two given edges are equal.

\Sp{Note.} The theorem also holds in the same way for an obliquely cut \(n\)-sided prism when its parallel edges are given and are to lie on fixed lines: the sum of the areas of the two bases is a minimum when the plane through the midpoints of those edges is perpendicular to them and hence is a plane of symmetry of the prism. For here too the volume of the prism remains constant when the given edges are shifted along the fixed lines; the positions of any three edges, however, determine the positions of all the others. We can further conclude that the theorem holds for an arbitrary cylinder if three edges (\(AB\), \(EF\), \(GH\)) of the cylinder are given on any three lines that lie on the cylindrical surface (say \(P\), \(S\), \(T\)).

\SecKey{II10-s11}§ 11. With the preceding three lemmas (\Go{en-II10-s8}{§ 8}--\Go{en-II10-s10}{10}), any given convex solid \(K\) can be transformed, without changing its volume, into another solid \(K_{1}\) that has a smaller surface area and is symmetric about an arbitrary plane \(X\). The transformation is just like the one above for plane figures (\Go{en-II10-s3}{§ 3}), only it cannot be illustrated as conveniently by a drawing. So I will be content to sketch the procedure in the following description.

Suppose, for example, that an arbitrary convex polyhedron \(K\) is given. Drop perpendiculars from its vertices to an arbitrarily chosen plane \(X\), and pass planes through these perpendiculars, taking them in pairs in a definite order. These planes cut the polyhedron \(K\) into pieces that in general are of only three kinds, namely the kinds of solids treated in the three theorems above. Here the perpendiculars take the place of the fixed lines \(P\), \(Q\), \(R\), \(S\), \(T\), \(\ldots\) of those theorems; the variable faces of the present solids are parts of the surface of the given polyhedron \(K\), so that the sum of all those faces makes up precisely this surface, or is equal to it. Now transform all these pieces---each between its three corresponding perpendiculars, regarded as fixed lines---into pieces that have the chosen fixed plane \(X\) as their plane of symmetry. Together they form a new polyhedron \(K_{1}\), \NFolio{S2}{87}which has the same volume as the given \(K\) but obviously a smaller surface area. For its surface represents the sum of those variable faces precisely in the special case in which, according to the theorems above, the sum of the areas of each corresponding pair of faces reaches its minimum. The new polyhedron \(K_{1}\) therefore has a plane of symmetry \(X\), and in general it must have more vertices and more faces than the given polyhedron \(K\). As we can see, the increase in the number of vertices and faces depends on the perpendiculars that pass through the interior of the polyhedron \(K\) and thus meet a face as well as a vertex. Each such perpendicular increases the number of vertices by one, even when it meets an edge or lies in a face. But if a perpendicular passes through two vertices, or if it does not pass through the interior of the polyhedron \(K\) but meets only one of its vertices, it does not increase the number of vertices. The number of faces increases faster: for each perpendicular that meets a face of the polyhedron \(K\), it can increase by two or more.

In the same way the polyhedron \(K_{1}\) can now be transformed, using a new arbitrary plane \(Y\), into another polyhedron \(K_{2}\), which has the same volume and a still smaller surface area, but more vertices and more faces, and which is symmetric about the plane \(Y\). This new polyhedron \(K_{2}\) can likewise be transformed again: the volume remains constant, the surface area decreases, the number of vertices and faces increases, and the resulting polyhedron \(K_{3}\) likewise has a plane of symmetry; and so on.

If in particular the second auxiliary plane \(Y\) is taken perpendicular to the first \(X\), and the line of intersection of the two planes is denoted by \(z\), then the (third) polyhedron \(K_{2}\) is symmetric about both planes \(X\), \(Y\) at once, so that \(z\) is an axis of symmetry of it. That is, every line \(ab\) perpendicular to \(z\) that meets the surface of the polyhedron at any point \(a\) meets it at another point \(b\), and the segment \(ab\) is bisected by the axis \(z\). With a third plane \(Z\), perpendicular to both of the preceding planes, or to the axis \(z\), we get a new polyhedron \(K_{3}\) symmetric about each of the three planes \(X\), \(Y\), \(Z\), with their lines of intersection \(z\), \(y\), \(x\) as its axes of symmetry and their common point of intersection \(M\) as its center. If the polyhedron \(K_{3}\) is now transformed further using arbitrary planes, it will from then on always have a center \(M\), as well as three mutually perpendicular planes of symmetry \NFolio{S2}{88}meeting at that center and three axes of symmetry that are the lines of intersection of these planes.

Since repeated transformations can give the polyhedron as many faces and vertices as we please, while its surface area keeps diminishing, the individual faces must eventually become very small, so that the surface approaches some curved surface and finally comes very close to it, or, as we say, infinitely close. If in the same sense we regard any convex curved surface as made up of infinitely small plane pieces, the solid it encloses can obviously be transformed in exactly the same way into another, symmetric solid with a smaller surface area.

Thus, whatever the surface of a given convex solid \(K\) may be like, whether it consists of plane faces, of a single curved surface, or of both plane and curved surfaces, the solid can be transformed as above, diminishing its surface area without changing its volume, for as long as it does not have planes of symmetry in every direction. But if after a few transformations the solid reaches the state in which it has a plane of symmetry in any direction whatsoever\Fn{For example, any ellipsoid \(K\) can be brought to the state described by two successive transformations, namely it can be transformed into a sphere \(K_{2}\). Let \(a\), \(b\), \(c\) be the semi-axes of the ellipsoid in order of size, with \(a\) the largest. Imagine or construct the line \(r\) equal to \(\sqrt[3]{abc}\), lay it off in the ellipsoid \(K\) as a radius, which can be done in infinitely many different directions, then take the auxiliary plane \(X\) perpendicular to this radius \(r\) and transform \(K\). The new solid \(K_{1}\) is likewise an ellipsoid, as one can easily see, and clearly one of its axes lies along the radius \(r\) and its half is equal to that radius. If \(a_{1}\), \(b_{1}\), \(c_{1}\) are the semi-axes of the ellipsoid \(K_{1}\), then, since the volume is constant,
\[abc=a_{1}b_{1}c_{1}=r^{3}\]
hence \(r\) can only be equal to the middle semi-axis \(b_{1}\), so
\[r=b_{1}=\sqrt{a_{1}c_{1}}.\]
Now picture the principal section of the ellipsoid \(K_{1}\) through its largest and smallest axes, which is therefore an ellipse with the same semi-axes \(a_{1}\), \(c_{1}\) as \(K_{1}\). Again lay off the line \(r\) as a radius in this ellipse, take the auxiliary plane perpendicular to it, and use it to transform \(K_{1}\). The new solid \(K_{2}\) will then be a sphere satisfying the condition above. --- These statements are easy to verify. \NPar If, then, a given ellipsoid \(K_{1}\) is in particular such that the square on the middle axis equals the rectangle on the other two axes, or \(b_{1}^{2}\) equals \(a_{1}c_{1}\), it can be transformed into a sphere using a single suitably chosen plane \(Y\). \NPar To see the range of different directions in which the line \(r\) can be laid off as a radius in an arbitrary ellipsoid \(K\), imagine the spherical surface concentric with it that has \(r\) as its radius. The two surfaces will intersect in a curve of double curvature, through which a conical surface of the second degree concentric with them also passes---and this, as we see, is the locus of the radius \(r\).}, or if it is already in this state to begin with, the transformation stops: both the surface area and the volume, and hence the solid itself, remain constant. But a solid of this kind, with planes of symmetry (and thus also axes of symmetry) in every direction, must have a center, and all its diameters must be equal. It follows that there can be only one such solid, and that it is the sphere.

\SecKey{II10-s12}\NFolio{S2}{89}§ 12. From the preceding consideration we first deduce the following

\Head{\HeadMark{II10-h3411}{Main Theorem}Main Theorem.}
``\Sp{Of all solids of equal volume, the sphere has the smallest surface area;}'' and conversely: ``\Sp{of all solids of equal surface area, the sphere has the greatest volume.}''

The proof of this theorem is plainly contained in what precedes and so need not be repeated, though it could be repeated in much the same way as for the main theorem above (\Go{en-II10-s5}{§ 5}).

\SecKey{II10-s13}§ 13. Much as we have just drawn conclusions about solids in general (\Go{en-II10-s12}{§ 12}), we can also draw conclusions about particular kinds of solids that lie within given bounds or are subject to other conditions, such as prismatic or pyramidal solids of equal altitude and equal volume or equal sum of the areas of their lateral faces. For these solids, the restriction on the transformation above (\Go{en-II10-s11}{§ 11}) is that the auxiliary planes \(X\), \(Y\), \(\ldots\) must all be perpendicular to the base of the solid; apart from that they can have any direction. For prismatic solids, however, one particular auxiliary plane may be parallel to both bases, namely the one equidistant from them. For the two kinds of solids, the consideration above gives the following two theorems, as will be easy to see:

I. ``\Sp{Of all prismatic solids of equal altitude and equal volume, the right cylinder has the smallest lateral surface area.}'' And conversely: ``\Sp{of all prismatic solids of equal altitude and equal lateral surface area, the right cylinder has the greatest volume.}''

II. ``\Sp{The right cone has the twofold property that, among all pyramidal solids of equal altitude,} \NFolio{S2}{90}\Sp{it has the smallest lateral surface area for equal volume, and the greatest volume for equal lateral surface area.}''

\SecKey{II10-s14}§ 14. In view of the consideration above (\Go{en-II10-s11}{§ 11}), the following question should be asked here, much as in \Go{en-II10-s7}{§ 7}:

``\Sp{What shape can a solid \(K\) have if it has two or three arbitrary given planes of symmetry, and if no straight line meets the line of intersection of any of these planes with the surface of the solid in more than two points?}''

I. If the solid \(K\) has two planes of symmetry \(X\), \(Y\) enclosing a given angle \(\alpha\), and if, \Sp{first}, \(\alpha:\pi\) is \Sp{commensurable}, say equal to \(1:m\), then there are \(m\) planes of symmetry in all, intersecting in one and the same line \(z\). The figures cut out in these \(m\) planes and the parts into which they are divided by the line \(z\) are equal to one another in the same way as the \(m\) axes and their segments in the figure \(V\) above (\Go{en-II10-s7}{§ 7}, I). The surface of the solid consists of \(2m\) parts, each bounded by two immediately successive planes of symmetry. They are equal in alternation, so that they fall into two classes, each comprising \(m\) parts that are equal to one another; in addition, the parts in one class are symmetrically equal to those in the other. Apart from this, the parts remain undetermined: they can be arbitrary surfaces within the stated bounds. If, \Sp{second}, \(\alpha:\pi\) is \Sp{incommensurable}, the solid \(K\) has infinitely many planes of symmetry intersecting in a single line \(z\). All the figures cut out by these planes on the surface of the solid are equal, and each is divided into two equal parts by the line \(z\), so that the surface is clearly generated by the revolution of a curve about the axis \(z\). The curve remains undetermined, however, apart from the assumed property that any straight line can intersect it in only two points.

II. If, further, the solid \(K\) has any three planes of symmetry \(X\), \(Y\), and \(Z\), which intersect in pairs, \(X\) and \(Y\), \(X\) and \(Z\), and \(Y\) and \(Z\), along three lines \(z\), \(y\), \(x\) and at given angles \(\alpha\), \(\beta\), \(\gamma\), and which have only one point \(M\) in common, then as soon as any two of the three angles, say \(\alpha\) and \(\beta\), are incommensurable with \(\pi\), the solid must be generated by revolution about two axes \(z\) and \(y\) (I, 2) and hence must be a sphere. But suppose that only one of the three angles is incommensurable with \(\pi\), or even none at all, so that all three are commensurable with \(\pi\). Consider the three systems of planes of symmetry that pass respectively through the lines \(z\), \(y\), \(x\) and are determined as above (I, 1) by the given planes, which themselves belong to the systems when taken \NFolio{S2}{91}in pairs. Even in the latter case, these systems will in general contain two pairs of planes (the two planes of each pair belonging to different systems) that intersect at angles incommensurable with \(\pi\), so that the solid must again be a sphere. Only a few isolated cases seem to be exceptions, notably the two in which, of the three given angles \(\alpha\), \(\beta\), \(\gamma\), 1) any two are right angles, and 2) each is equal to \(\frac{1}{3}\pi\), or, what on closer inspection comes to the same thing, one is equal to \(\frac{1}{2}\pi\) and each of the other two is equal to \(\frac{1}{3}\pi\). Thus:

\Sp{If the solid \(K\) has three arbitrary planes of symmetry that intersect one another in three lines, then in general it is a sphere.}

\selectlanguage{english}\frenchspacing
\UnitStart{II11}{No. 11}{11. The Point of Least Distance (1837)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1837), p.~144}
\PaperTitle{\NFolio{S2}{95}On the Point of Least Distance.}
\Center{(Report on a lecture delivered at the Academy of Sciences in Berlin on November 13, 1837.)}
Simple geometrical considerations identify and prove the characteristic property of the point for which the sum of its distances from arbitrarily given points is a \Sp{minimum}, that is, is less than the sum of the distances for any other point near it, and which is therefore called the ``point of least distance from those points.'' The argument rests on known theorems of polygonometry and polyhedrometry and covers all cases, wherever the given points may lie, in the same plane or anywhere in space. Likewise, as a special case, among all points that lie on any given line or surface, we determine the one that has the smallest sum of distances from the given points, or is a \Sp{relative point of least distance}. We similarly find the property of the point for which, if its distances from the given points are multiplied by given coefficients, the sum of the products is a minimum. This, incidentally, is the general case, since it includes the preceding one as well. Then, by another elementary procedure, we determine the point for which, if the \(n\)th powers of its distances from the given points are multiplied by given coefficients, the sum of the products is a minimum. This case in turn includes both preceding ones, and the author has already indicated it on another occasion (\Name{Crelle}'s Journal, vol. XIII, p. 362)\Fn{Vol. II, \Go{en-f-S2-16}{p. 16} of this edition.}.

\selectlanguage{english}\frenchspacing
\UnitStart{II12}{No. 12}{12. The Center of Gravity of Curvature (1840)}
\Source{\emph{J.~reine angew. Math.} 21 (1840), pp.~33--63 and 101--133}
\PaperTitle{\NFolio{S2}{99}On the Center of Gravity of Curvature of Plane Curves.}
In investigating maxima and minima for geometrical objects, I was led to the following problems:

\(a\)) ``\Sp{If perpendiculars are dropped from an arbitrary point \(P\) in the plane of a given continuously convex curve \(\mathfrak{V}\) to all its tangents, their feet lie on a curve \(V\). Find the point \(S\) whose pedal curve \(v\) has the smallest area.}''

\(b\)) ``\Sp{If the given curve \(\mathfrak{V}\) rolls in its plane on a fixed straight line \(G\) until it has made a full revolution, each point \(P\) attached to it traces a curve \(W\). Find the point \(S\) that traces the curve \(w\) of least area.}'' And

\(c\)) ``\Sp{The analogous question when the curve \(\mathfrak{V}\) rolls on a fixed curve \(\mathfrak{U}\) until its whole perimeter has touched the latter.}''

It turned out that one and the same definite point \(S\) solves the first two problems, and that this law holds in general: \Sp{for any point \(P\), the curve \(W\) always has exactly twice the area of the curve \(V\).}'' This distinguished point \(S\), however, which generates the curves (\(v\) and \(w\)) of least area, has the remarkable property in relation to the given curve \(\mathfrak{V}\) ``\Sp{that it is its center of gravity when the weights of its individual points (which divide it into equal infinitely small elements) are in the same ratios as their respective curvatures, or as the reciprocals of the corresponding radii of curvature.}'' This is why the point \(S\) has been called the ``\Sp{center of gravity of curvature}'' of the curve \(\mathfrak{V}\). The area of the curve \(V\) or \(W\) corresponding to any other \NFolio{S2}{100}point \(P\) depends on this center of gravity of curvature and on the area of the curve \(v\) or \(w\) corresponding to it, according to the law ``\Sp{that points equally far from \(S\) correspond to curves of equal area, and that the increase in area is proportional to the square of that distance.}''

In the third problem (\(c\)), the point \(\mathfrak{S}\) that traces the curve \(w\) of least area does in general differ from the preceding point (\(S\)); yet it depends essentially on that point, and its property is entirely analogous to that of the latter.

If the given curve \(\mathfrak{V}\) is not closed, or if we consider only an arbitrary arc \(AB\) of it, so that perpendiculars are dropped only to the tangents of this arc, or only this arc rolls on the base, there is still a definite point \(R\) to which the smallest figure \(v\) or \(w\) corresponds. This point depends essentially on the point \(S\) or \(\mathfrak{S}\) corresponding to the arc \(AB\) (and also on the chord \(AB\) and on certain angles). Here too, the area of the figure \(V\) or \(W\) corresponding to any other point \(P\) depends on the distance of the point \(P\) from \(R\): the increase in area \(V-v\) or \(W-w\) is always equal to the square of that distance multiplied by a constant coefficient. This reduces the quadrature of all such curves \(V\) or \(W\) to that of \(v\) or \(w\). Much work has been done on curves of this sort, yet to my knowledge this simple law is stated nowhere. Still, the proof of this law, as of the theorems indicated above, is by no means difficult; what mattered was simply finding the theorems themselves\Fn{I have already proposed the problems above for solution in vol. XIV, p. 88 of \Name{Crelle}'s Journal (cf. vol. II, \Go{en-f-S2-27}{pp. 27} and 28 of this edition), and there also indicated a few of the results just mentioned; the problems seem, however, to have gone unanswered.}. It will now be easy to prove them in several ways. Here I do so geometrically, by purely elementary considerations and without assuming the necessary lemmas known from elsewhere. The main line of the argument is as follows.

First, the chief properties of the point of mean distance, or center of gravity, of a system of given points are developed from a simple fundamental theorem. We then turn to the pedal polygons \(V\) for a given polygon \(\mathfrak{V}\), where the most important results rest on those properties of the center of gravity. These results hold at the same time for the pedal curves \(V\) for a given curve \(\mathfrak{V}\). This follows immediately if we let the polygon \(\mathfrak{V}\) pass into a curve, that is, if we let the number of sides become infinitely large and each side infinitely \NFolio{S2}{101}small. If we next move the polygon \(\mathfrak{V}\) by rolling it along a fixed straight line and consider the figures \(W\) traced by the points attached to it, we see that here too the principal results rest in the same way on the property of the center of gravity, and that they remain valid when the rolling polygon passes into a curve \(\mathfrak{V}\). Finally we let the polygon \(\mathfrak{V}\) roll on a fixed polygon \(\mathfrak{U}\). Again we find analogous results, which continue to hold when the polygons pass into curves \(\mathfrak{V}\) and \(\mathfrak{U}\)\Fn{The first occasion for taking this line of argument was the two special theorems of \Name{Querret}, \Name{Sturm}, and \emph{L'Huilier}, cited in vol. I, p. 51 of \Name{Crelle}'s Journal (cf. vol. I, \Go{en-f-S1-15}{p. 15} of this edition). These first led to the general theorem proved there (as well as in vol. II, p. 265 of the same journal, cf. vol. I, \Go{en-f-S1-141}{p. 141} of this edition), and the present paper can be regarded in part as a further development of that theorem,}. In this last case we reach the most general results (\Go{en-II12-s34}{§ 34}). In a sense they include all the preceding results, and they also allow us to draw numerous other special consequences (\Go{en-II12-s35}{§ 35}). From them also follows directly the quadrature of many curves, such as the various kinds of cycloids, and of the region between parallel curves, and so on.

In passing I should add that alongside the present investigation there is another, concerned with the following problems and with what is directly connected with them:

\(\alpha\)) Which point \(M\) in the plane of a given curve \(\mathfrak{V}\) has the shortest pedal curve \(v\) with respect to that curve?

\(\beta\)) If a given curve \(\mathfrak{V}\) rolls in the plane on a fixed straight line \(G\), which point \(M\) attached to it traces the shortest curve \(w\)? And

\(\gamma\)) The same question when the curve \(\mathfrak{V}\) rolls on a fixed curve \(\mathfrak{U}\)?

Here too we find ``\Sp{that one and the same point \(M\) solves the first two problems at once}''; or, more than that, we find the general law ``\Sp{that the pedal curve \(V\) (\(\alpha\)) corresponding to any point \(P\) is exactly as long as the curve \(W\) that point traces in the rolling motion (\(\beta\)).}'' This leads us to compare the lengths of many apparently very different pairs of curves and so yields some interesting theorems.

For all three problems the characteristic property of the point \(M\) can be given geometrically.

This investigation also leads directly to the rectification of a particular series of curves.

\ShortRule
\NFolio{S2}{102}\Head{\SecKey{II12-s1}\HeadMark{II12-h3440}{On the Point of Mean Distance. § 1}On the Point of Mean Distance.\NL § 1.}
\Sp{Fundamental Theorem.} ``\Sp{If from any three points \(A\), \(M\), \(B\)} (Plate VII, \Go{en-fig-II12.1}{Fig. 1}) \Sp{on a straight line \(AB\) we draw three parallel rays}
\[AC = a,\quad MN = m,\quad BD = b\]
\Sp{in any direction to another line \(X\), then, if we set \(AM\) equal to \(b_{1}\) and \(BM\) equal to \(a_{1}\), we have}
\[aa_{1}+bb_{1} = (a_{1}+b_{1})m.\text{“}\tag{1}\]

\Figs{\OneFig{II12.1}{1}}
For if we draw the line \(BC\), which meets \(MN\) at \(E\), the parallel rays give
\[ME:a = a_{1}:a_{1}+b_{1} \text{ and } NE:b = b_{1}:a_{1}+b_{1}\]
from which, since
\[ME+EN = MN = m,\]
equation (1) follows.

Here we should also note the following:

\(a\)) The theorem holds whether the points \(A\), \(M\), \(B\) lie on the same or on different sides of the line \(X\). In the latter case, though, rays on different sides of \(X\) must be taken as opposite, those on one side as positive and those on the other as negative. We can mark this opposition in equation (1) with the signs \(+\) and \(-\), or take it into account directly in the figure. We will take the latter course from now on, and so even in the case of \Go{en-fig-II12.2}{Fig. 2} on Plate VII, instead of the equation
\[bb_{1}-aa_{1} = (a_{1}+b_{1})m\]
which would correspond to those signs, we will again write equation (1) above.

\Figs{\OneFig{II12.2}{2}}
\(b\)) If in particular the line \(X\) passes through the point \(M\), we have
\[aa_{1}+bb_{1} = 0.\tag{2}\]

\(c\)) The theorem is independent of the angle that the rays \(a\), \(m\), \(b\) make with the line \(X\). For simplicity, this angle will therefore be a right angle from now on. In some later theorems, incidentally, this is the only case allowed; other theorems, on the other hand, would allow an arbitrary angle and so would be a little more general, though that is immaterial.

\Head{\SecKey{II12-s2}§ 2.}
If \(\alpha\) and \(\beta\) are any two quantities of the same kind or numbers, and if
\[\alpha:\beta = a_{1}:b_{1}\tag{3}\]
\NFolio{S2}{103}then from equation (1) we have
\[\alpha a+\beta b = (\alpha+\beta)m.\tag{4}\]

If, then, the points \(A\) and \(B\) are taken as fixed and the quantities \(\alpha\) and \(\beta\) as given positive coefficients associated with them, equation (4) gives the following theorems:

\(a\)) If two fixed points \(A\) and \(B\) in a plane are given with their associated coefficients \(\alpha\) and \(\beta\), and if \(a\) and \(b\) are the distances of the two points from an arbitrary line \(X\), then the sum \(\alpha a+\beta b\) is always equal to the product \((\alpha+\beta)m\) of the sum \(\alpha+\beta\) of the coefficients and the distance \(m\) of a third definite point \(M\) from that line \(X\). This third point \(M\) lies on the line joining \(A\) and \(B\) and divides it into segments in inverse proportion to the coefficients associated with their endpoints (3).

\(b\)) If the sum \(\alpha a+\beta b\) is to equal a constant \(K\), so that
\[\alpha a+\beta b = (\alpha+\beta)m = K\tag{5}\]
then the perpendicular \(m\) is also constant, and so the locus of its foot \(N\) is a circle with \(M\) as its center and the line \(X\) as a tangent in all its positions.

\(c\)) If in particular \(K\) is equal to 0, so that
\[\alpha a+\beta b = 0\tag{6}\]
then, because \(m\) becomes 0, the line \(X\) passes through the point \(M\) in all its positions.

\Head{\SecKey{II12-s3}§ 3.}
``\Sp{If any \(n\) points \(A\), \(B\), \(C\), \(D\), \(\ldots\) in a plane are given with their associated (positive) coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), there is always another definite point \(S\) with the following property: if perpendiculars \(a\), \(b\), \(c\), \(d\), \(\ldots\), \(s\) are dropped both from those points and from it to any line \(X\), then the following equation always holds:}
\[\alpha a+\beta b+\gamma c+\delta d+\cdots = (\alpha+\beta+\gamma+\delta+\cdots)s.\text{“}\tag{7}\]

The theorem is easily proved by applying the theorem above (\Go{en-II12-s2}{§ 2}, \(a\)) repeatedly, as follows:

Suppose first that only three points \(A\), \(B\), \(C\) are given. On the line \(AB\) construct the point \(M\) for which
\[AM:BM = \beta:\alpha,\]
so that for every line \(X\) we can always write
\[\alpha a+\beta b = (\alpha+\beta)m.\]
\NFolio{S2}{104}Now find the point \(N\) on the line \(MC\) for which
\[MN:CN = \gamma:(\alpha+\beta)\]
then for every line \(X\) we have
\[(\alpha+\beta)m+\gamma c = (\alpha+\beta+\gamma)n\]
and hence
\[\alpha a+\beta b+\gamma c = (\alpha+\beta+\gamma)n\]
which agrees with our theorem, since the point \(N\) and the perpendicular \(n\) dropped from it to the line \(X\) take the places of \(S\) and \(s\), respectively.

If a fourth point \(D\) were given as well, we would find on the line \(ND\) the point \(P\) for which
\[NP:DP = \delta:(\alpha+\beta+\gamma).\]
Then for every line \(X\) we have
\[(\alpha+\beta+\gamma)n+\delta d = (\alpha+\beta+\gamma+\delta)p\]
and consequently
\[\alpha a+\beta b+\gamma c+\delta d = (\alpha+\beta+\gamma+\delta)p\]
which again agrees with the theorem, since \(P\) and \(p\) take the places of \(S\) and \(s\).

Clearly we can prove the theorem in the same way when 5, 6, \(\ldots\), \(n\) points are given, and this procedure not only proves that the particular point \(S\) exists but finds it at the same time.

\Head{\SecKey{II12-s4}§ 4.}
By virtue of the property we have just proved, the point \(S\) is called the ``\Sp{point of mean distance}'' for the given points \(A\), \(B\), \(C\), \(\ldots\) and their coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). As we can see, it is the same as the center of parallel forces acting on the given points and proportional to their respective coefficients, or as the center of gravity of the given points if they carry weights proportional to those coefficients. For brevity, then, we may from now on call the point \(S\) the \Sp{center of gravity}, without thinking of its property in statics.

That only a single point \(S\) can meet the conditions of the preceding theorem (\Go{en-II12-s3}{§ 3}) is clear from the proof itself, but it can also be proved indirectly as follows. Suppose there were a second point \(S_{1}\) with the same property. Then for every line \(X\) we would have
\[\alpha a+\beta b+\gamma c+\delta d+\cdots = (\alpha+\beta+\gamma+\delta\ldots)s = (\alpha+\beta+\gamma+\delta+\cdots)s_{1}\]
\NFolio{S2}{105}and hence \(s\) would equal \(s_{1}\). The line \(SS_{1}\) would therefore have to be parallel to every line \(X\) we might choose, which is plainly impossible. Thus: ``\Sp{A given system of points \(A\), \(B\), \(C\), \(\ldots\) and associated coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) has only a single point of mean distance, or only a single center of gravity \(S\).}''

Thus the construction above (\Go{en-II12-s3}{§ 3}) always leads to the same point \(S\), in whatever order we choose to combine the given points. From this follows directly a series of theorems about rectilinear polygons (determined in each case by the given points). These theorems will be developed in detail elsewhere.

\Head{\SecKey{II12-s5}§ 5.}
If the sum of the products of the perpendiculars by their respective coefficients is to have a given or constant value \(K\), so that
\[\alpha a+\beta b+\gamma c+\delta d+\cdots = (\alpha+\beta+\gamma+\delta\ldots)s = K,\tag{8}\]
then the locus of the line \(X\) is a circle with \(S\) as its center. The radius \(s\) of this circle changes with the sum \(K\), decreasing and increasing in direct proportion to it.

If in particular \(K\) is equal to 0, so that
\[\alpha a+\beta b+\gamma c+\cdots = (\alpha+\beta+\gamma\ldots)s = 0\tag{9}\]
then \(s\) is also equal to 0, that is, the line \(X\) always passes through the center of gravity \(S\); and conversely, if the line \(X\) passes through \(S\), the sum \(K\) is always equal to 0.

This special case gives the following further consequences.

\Head{\SecKey{II12-s6}§ 6.}
If we draw rays \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) from the point \(S\) to the points \(A\), \(B\), \(C\), \(\ldots\), and denote by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) the angles, all taken in the same direction, that these rays make with a line \(X\) through \(S\), then we have
\[a = a_{1}\sin\mathfrak{a},\quad b = b_{1}\sin\mathfrak{b},\quad c = c_{1}\sin\mathfrak{c},\quad \ldots\tag{10}\]
and if we substitute these values of the perpendiculars \(a\), \(b\), \(c\), \(\ldots\) into the preceding equation (9), we get the new equation
\[\alpha a_{1}\sin\mathfrak{a}+\beta b_{1}\sin\mathfrak{b}+\gamma c_{1}\sin\mathfrak{c}+\cdots = 0\tag{11}\]
which says in words:

``\Sp{The center of gravity \(S\) of a system of points \(A\), \(B\), \(C\), \(\ldots\) with the associated coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) has the property} \NFolio{S2}{106}\Sp{that if the rays \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) drawn from it to those points are multiplied by the sines of the angles \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) they make with any line \(X\) through \(S\), and by the associated coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), then the sum of all these products is always equal to 0.}''

The theorem also holds if the cosines of the angles \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) are taken instead of the sines, as is clear if we consider two mutually perpendicular lines \(X\). Thus we also have
\[\alpha a_{1}\cos\mathfrak{a}+\beta b_{1}\cos\mathfrak{b}+\gamma c_{1}\cos\mathfrak{c}+\cdots = 0.\tag{12}\]
As is well known, this theorem has a meaning in statics too. If forces proportional to the products \(\alpha a_{1}\), \(\beta b_{1}\), \(\gamma c_{1}\), \(\ldots\) act on the point \(S\) in the directions of \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\), there is equilibrium.

\Head{\SecKey{II12-s7}§ 7.}
If, further, from any point \(P\) on the line \(X\) through \(S\) we draw rays \(a\), \(b\), \(c\), \(\ldots\) to the points \(A\), \(B\), \(C\), \(\ldots\) (the perpendiculars denoted above by \(a\), \(b\), \(c\), \(\ldots\) do not come into play here), and set \(PS\) equal to \(s\), then we have
\[\left\{\begin{aligned} a^{2} &= a_{1}^{2}+s^{2}-2a_{1}s\cos\mathfrak{a},\\ b^{2} &= b_{1}^{2}+s^{2}-2b_{1}s\cos\mathfrak{b},\\ c^{2} &= c_{1}^{2}+s^{2}-2c_{1}s\cos\mathfrak{c},\\ &\ldots \end{aligned}\right.,\tag{13}\]
from which, by multiplying by the respective coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) and then adding, we get
\[\left\{\begin{aligned} \alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = {}&\alpha a_{1}^{2}+\beta b_{1}^{2}+\gamma c_{1}^{2}+\cdots+(\alpha+\beta+\gamma+\cdots)s^{2}\\ &-2s(\alpha a_{1}\cos\mathfrak{a}+\beta b_{1}\cos\mathfrak{b}+\gamma c_{1}\cos\mathfrak{c}+\cdots), \end{aligned}\right.\tag{14}\]
and hence, by equation (12),
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = \alpha a_{1}^{2}+\beta b_{1}^{2}+\gamma c_{1}^{2}+\cdots+(\alpha+\beta+\gamma+\cdots)s^{2}\tag{15}\]
or, in abbreviated notation,
\[\Sigma(\alpha a^{2}) = \Sigma(\alpha a_{1}^{2})+s^{2}\Sigma(\alpha).\tag{16}\]
In other words:

\(a\)) ``\Sp{If any number of points \(A\), \(B\), \(C\), \(\ldots\) are given in a plane with their associated coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), and we draw rays \(a\), \(b\), \(c\), \(\ldots\) (or \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\)) from any other point \(P\) (or \(S\)) to all those points and multiply the squares of these rays by the associated coefficients, then the sum of the products is a minimum when the chosen point is the center of gravity \(S\) of the given points. But if the chosen point is any} \NFolio{S2}{107}\Sp{other point \(P\), the sum \(\Sigma(\alpha a^{2})\) corresponding to it exceeds that minimum \(\Sigma(\alpha a_{1}^{2})\) by \((\alpha+\beta+\gamma\ldots)\) times the square of its distance \(s\) from the center of gravity \(S\).}''

\(b\)) ``\Sp{If the sum of products \(\Sigma(\alpha a^{2})\) just mentioned is to be constant, say equal to \(\Sigma\), so that}
\[\Sigma(\alpha a_{1}^{2})+s^{2}\Sigma(\alpha) = \Sigma\]
\Sp{then the locus of the point \(P\) is a circle always having \(S\) as its center and \(s\) as its radius.}'' And conversely: ``\Sp{Equal sums correspond to points equally far from the center of gravity \(S\).}'' And further: ``\Sp{the sum \(\Sigma\) and the radius \(s\) vary together, increasing or decreasing together.}''

Thus the point \(S\) has a third essential property: it is the \Sp{point of least squares of distances} for the given points and coefficients\Fn{A few other relations follow easily from equation (16) above, which holds in the same way whether the given points \(A\), \(B\), \(C\), \(\ldots\) lie arbitrarily in a plane or in space. For example, consider the following: \NPar If we let the arbitrary point \(P\) coincide with one of the given \(n\) points \(A\), \(B\), \(C\), \(\ldots\), say with \(A\), then
\[a = 0,\quad b = AB,\quad c = AC,\quad d = AD,\quad \ldots,\quad s = a_{1} = AS\]
and in this case equation (16) above becomes
\[\beta(AB)^{2}+\gamma(AC)^{2}+\delta(AD)^{2}+\cdots = \Sigma(\alpha a_{1}^{2})+a_{1}^{2}\Sigma(\alpha).\tag{I}\]
There is an analogous equation for each of the given \(n\) points. If we multiply each of these equations by the coefficient \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) associated with the corresponding point \(A\), \(B\), \(C\), \(\ldots\), and then add all the equations, we get
\[\Sigma[\alpha\beta(AB)^{2}] = \Sigma(\alpha)\Sigma(\alpha a_{1}^{2})\tag{II}\]
that is, ``if the square of each of the \(\frac{1}{2}n(n-1)\) lines joining the given \(n\) points in pairs is multiplied by the coefficients associated with that pair of points, then the sum of all these products \(\Sigma[\alpha\beta(AB)^{2}]\) equals a product whose first factor is the sum of the coefficients \(\Sigma(\alpha)\) and whose other factor is the sum of products \(\Sigma(\alpha a_{1}^{2})\) of the squares of the distances of the given points from their center of gravity \(S\) by their respective coefficients.'' \NPar If we combine equation (II) with equation (16) above and eliminate the quantity \(\Sigma(\alpha a_{1}^{2})\), we get
\[s\Sigma(\alpha) = \sqrt{\Sigma(\alpha)\Sigma(\alpha a^{2})-\Sigma[\alpha\beta(AB)^{2}]}.\tag{III}\]
\NPar Dividing this equation by \(\Sigma(\alpha)\) gives the distance \(s\) of the arbitrary point \(P\) from the center of gravity \(S\), an expression that \Name{Lagrange} first stated and proved in a distinctive (though not simple) way (\emph{Mécanique analytique}\Qm{57}, t. I, première partie, sect. III, no. 20). If we imagine forces \(\alpha a\), \(\beta b\), \(\gamma c\), \(\ldots\) acting in the directions of the rays \(a\), \(b\), \(c\), \(\ldots\), the preceding equation (III), as is easy to see, gives the magnitude of the resultant \(s\Sigma(\alpha)\), and the resultant has the direction of the ray \(s\), so that it always passes through the center of gravity \(S\). Thus both the distance \(s\) and the resultant \(s\Sigma(\alpha)\) are found as soon as the distances of the \(n\) points \(A\), \(B\), \(C\), \(\ldots\) from one another and from the point \(P\) are given, together with the associated coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). \NPar For each of the \(n\) points \(A\), \(B\), \(C\), \(\ldots\) there is an equation of the form (I). If we add these \(n\) equations, we get
\[\Sigma[(\alpha+\beta)(AB)^{2}] = n\Sigma(\alpha a_{1}^{2})+\Sigma(\alpha)\Sigma(a_{1}^{2})\tag{IV}\]
that is, ``if the square of the distance between any two of the given \(n\) points \(A\), \(B\), \(C\), \(\ldots\) is multiplied by the sum of the coefficients associated with the two points, then the sum of the products \(\Sigma[(\alpha+\beta)(AB)^{2}]\) equals \(n\) times the sum of the products of the squares of the distances (\(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\)) of the given points from their center of gravity \(S\) by the associated coefficients, \(n\Sigma(\alpha a_{1}^{2})\), plus the product of the sum of the coefficients by the sum of those squares, \(\Sigma(\alpha)\Sigma(a_{1}^{2})\).'' \NPar Eliminating the quantity \(\Sigma(\alpha a_{1}^{2})\) from (II) and (IV) gives
\[\Sigma(a_{1}^{2})(\Sigma(\alpha))^{2} = \Sigma(\alpha)\Sigma[(\alpha+\beta)(AB)^{2}]-n\Sigma[\alpha\beta(AB)^{2}]\tag{V}\]
from which, for example, we can find the sum of squares \(\Sigma(a_{1}^{2})\) of the distances of the center of gravity \(S\) from the \(n\) points \(A\), \(B\), \(C\), \(\ldots\), if these points are given together with the associated coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). \NPar In the special case in which the coefficients are equal, so that we can set
\[\alpha = \beta = \gamma = \cdots = 1,\]
equations (II), (IV), and (V) reduce to the following:
\[\Sigma(AB)^{2} = n\Sigma(a_{1}^{2})\tag{VI}\]
which shows ``that \(n\) times the sum of the squares of the rays \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) joining the center of gravity \(S\) to the given points \(A\), \(B\), \(C\), \(\ldots\) equals the sum of the squares of the distances of these points from one another.'' --- Applied to regular polygons, this theorem immediately gives some familiar theorems. Analogous theorems about regular polyhedra follow from it. \NPar Under the same restriction, equation (III) reduces to the following:
\[(ns)^{2} = n\Sigma(a^{2})-\Sigma(AB)^{2}.\tag{VII}\]
}\Qt{57}{``Analytical Mechanics, vol. I, first part, sect. III, no. 20''}.

\NFolio{S2}{108}\Head{\SecKey{II12-s8}§ 8.}
We can also reach the preceding series of theorems by a different elementary development, resting on a fundamental theorem just as simple as the preceding one (\Go{en-II12-s1}{§ 1}). The theorems then follow from one another in reverse order, so that we are led first to the results just stated (\Go{en-II12-s7}{§ 7}) and can at once derive from them the theorems that precede them above. For those who enjoy simple geometrical considerations, a brief indication of this other line of development may not be uninteresting; hence what follows:

\Head{\SecKey{II12-s9}§ 9.}
\Sp{Fundamental Theorem.} ``\Sp{If from the apex \(P\) of any triangle \(APB\)} (Plate VII, \Go{en-fig-II12.3}{Fig. 3}) \Sp{we draw to an arbitrary point \(M\) on the base \(AB\) the line \(PM\) equal to \(m\), denote the} \NFolio{S2}{109}\Sp{segments \(AM\) and \(BM\) of the base by \(b_{1}\) and \(a_{1}\) respectively, and the legs \(AP\) and \(BP\) of the triangle by \(a\) and \(b\), then we always have}
\[a_{1}a^{2}+b_{1}b^{2} = (a_{1}+b_{1})m^{2}+(a_{1}+b_{1})a_{1}b_{1}.\tag{17}\]

\Figs{\OneFig{II12.3}{3}}
For by a fundamental equation of trigonometry, if \(\varphi\) denotes the angle \(AMP\), we have
\[\cos\varphi = \frac{m^{2}+b_{1}^{2}-a^{2}}{2mb_{1}} = -\frac{m^{2}+a_{1}^{2}-b^{2}}{2ma_{1}}\tag{18}\]
from which equation (17) follows easily. The proof can, incidentally, be given just as simply by geometry, using the so-called generalized Pythagorean theorem.

\Head{\SecKey{II12-s10}§ 10.}
If we set
\[a_{1}:b_{1} = \alpha:\beta\tag{19}\]
where \(\alpha\) and \(\beta\) are arbitrary quantities of the same kind or numbers, then equation (17) above can be written as follows:
\[\alpha a^{2}+\beta b^{2} = (\alpha+\beta)m^{2}+(\alpha+\beta)a_{1}b_{1}\tag{20}\]
from which, among others, we can deduce the following theorems:

\(a\)) ``\Sp{If two fixed points \(A\) and \(B\) are given in a plane together with their associated coefficients \(\alpha\), \(\beta\), and the squares of their distances \(a\), \(b\) from an arbitrary point \(P\) are multiplied by the respective coefficients, then the sum of the products \(\alpha a^{2}+\beta b^{2}\) is always greater by the constant \((\alpha+\beta)a_{1}b_{1}\) than the product \((\alpha+\beta)m^{2}\), one factor of which is the sum \(\alpha+\beta\) of the coefficients and the other the square of the distance \(m\) from the point \(P\) to a third, fixed point \(M\). This third definite point \(M\) lies on the line joining \(A\) and \(B\) and divides it into segments in inverse proportion to the coefficients associated with their endpoints}'' (19).

\(b\)) \Sp{If the points \(A\) and \(B\) are given together with the coefficients \(\alpha\) and \(\beta\), and if the sum \(\alpha a^{2}+\beta b^{2}\) is to be constant, say equal to \(K\), then \(m\) too is constant, and hence the locus of the point \(P\) is a circle whose center is \(M\). Conversely, equal sums \(\alpha a^{2}+\beta b^{2}\) correspond to points \(P\) equally far from \(M\). This sum and the radius \(m\) of the circle also increase and decrease together, so that}

\(c\)) \Sp{The sum \(\alpha a^{2}+\beta b^{2}\) becomes a minimum, equal to \(\alpha b_{1}^{2}+\beta a_{1}^{2}\), when \(m\) is equal to 0, that is, when the point \(P\) falls on the fixed point \(M\).}

\NFolio{S2}{110}\Head{\SecKey{II12-s11}§ 11.}
\(a\)) ``\Sp{If any number of arbitrary points \(A\), \(B\), \(C\), \(\ldots\) in a plane are given with their associated coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), there is another definite point \(S\) with the following property: if rays \(a\), \(b\), \(c\), \(\ldots\), \(s\) are drawn from any point \(P\) to all the points, then we always have}
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = (\alpha+\beta+\gamma+\cdots)s^{2}+K,\tag{21}\]
\Sp{where \(K\) denotes a constant quantity, though one that depends on the given elements.}''

The proof of this theorem is analogous to that of the corresponding theorem in \Go{en-II12-s3}{§ 3}. It rests simply on repeated application of the preceding theorem (\Go{en-II12-s10}{§ 10}). For if at first only three points \(A\), \(B\), \(C\) are given, then for the points \(A\) and \(B\) we have
\[\alpha a^{2}+\beta b^{2} = (\alpha+\beta)m^{2}+(\alpha+\beta)a_{1}b_{1} = (\alpha+\beta)m^{2}+(\alpha+\beta)AM\cdot BM\]
and further, for the points \(M\) and \(C\), with associated coefficients \(\alpha+\beta\) and \(\gamma\),
\[(\alpha+\beta)m^{2}+\gamma c^{2} = (\alpha+\beta+\gamma)n^{2}+(\alpha+\beta+\gamma)MN\cdot CN\]
from which, by combining the two equations, we get
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2} = (\alpha+\beta+\gamma)n^{2}+(\alpha+\beta+\gamma)MN\cdot CN+(\alpha+\beta)AM\cdot BM\]
in agreement with the theorem, since the last two terms on the right are constant. For the point \(N\) lies on the line \(MC\) and divides it into segments \(MN\) and \(CN\) in the ratio of \(\gamma\) to \(\alpha+\beta\), just as in \Go{en-II12-s3}{§ 3}; \(n\) is the ray that joins \(N\) to the arbitrary point \(P\).

The proof for four, five, \(\ldots\), \(n\) points proceeds in the same way.

The preceding theorem also gives the following theorems:

\(b\)) ``\Sp{If the sum of products \(\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots\) is to be constant, say equal to \(\Sigma\), so that}
\[\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots = \Sigma = (\alpha+\beta+\gamma+\cdots)s^{2}+K\tag{22}\]
\Sp{then the locus of the point \(P\) is a circle that always has the fixed point \(S\) as its center and \(s\) as its radius. The sum \(\Sigma\) and the radius \(s\) of the circle increase or decrease together.}'' It follows further:

\(c\)) ``\Sp{The sum \(\Sigma\) becomes a minimum when \(s\) is equal to 0, that is, when \(P\) falls on the definite point \(S\). So of all points in the plane it is the point \(S\) to which the smallest sum corresponds, and in this case we have}
\[\Sigma = \alpha a_{1}^{2}+\beta b_{1}^{2}+\gamma c_{1}^{2}+\cdots = K\tag{23}\]
\NFolio{S2}{111}\Sp{where \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) are the rays that join \(S\) to the given points \(A\), \(B\), \(C\), \(\ldots\)} (\Go{en-II12-s6}{§ 6}), \Sp{which determines the constant \(K\) in a second way.}''

\Head{\SecKey{II12-s12}§ 12.}
As we see, this second route has brought us to the same theorems as those in \Go{en-II12-s7}{§ 7}. As already mentioned in \Go{en-II12-s8}{§ 8}, we can now go the other way and easily deduce the theorems that precede those from the ones just proved.

Further, a long series of theorems about rectilinear polygons and the circle can be developed directly from the present consideration. They differ from the ones mentioned earlier (\Go{en-II12-s4}{§ 4}), though some of them can be set alongside those earlier ones as corresponding to them in a certain sense. By their simplicity and close connection with one another, these theorems are particularly well suited to arousing students' interest in class and prompting them to work on their own, as past experience has convinced me. I will treat them in a suitable place; here they lie outside our actual purpose. But a large part of the theorems in this paper can also be included in the school curriculum without difficulty, all the more easily if they are presented in connection with the theorems passed over here and with those that must be left out of the considerations to follow, since they lie outside our immediate purpose.

\Head{\SecKey{II12-s13}§ 13.}
The following may also be said about the theorems above (\Go{en-II12-s11}{§ 11} or \Go{en-II12-s7}{7}):

If the sums of the products \(\alpha a^{2}+\beta b^{2}+\gamma c^{2}+\cdots\) are known for two given points \(P\) and \(P_{1}\), say they are \(\Sigma\) and \(\Sigma_{1}\), then by eq. (22) in \Go{en-II12-s11}{§ 11} we have
\[\Sigma-\Sigma_{1} = (\alpha+\beta+\gamma+\cdots)(s^{2}-s_{1}^{2})\]
or
\[s^{2}-s_{1}^{2} = \frac{\Sigma-\Sigma_{1}}{\alpha+\beta+\gamma+\cdots}\tag{24}\]
where \(s\) and \(s_{1}\) are the rays joining the given points \(P\) and \(P_{1}\) to the center of gravity \(S\). Equation (24) does not determine these rays \(s\) and \(s_{1}\). But if we take them as variable, as rays joining the points \(P\) and \(P_{1}\) to an arbitrary point \(S_{1}\), then, since the expression on the right in eq. (24) is constant or given, the locus of the point \(S_{1}\) is a straight line easy to construct, \NFolio{S2}{112}perpendicular to the line \(PP_{1}\) and passing through the center of gravity \(S\). If we also know the corresponding sum \(\Sigma_{2}\) for a third given point \(P_{2}\) (which, however, must not lie on the line \(PP_{1}\)), then the center of gravity \(S\) is determined and easy to find. It must then lie on two more lines, found from the equations
\[s^{2}-s_{2}^{2} = \frac{\Sigma-\Sigma_{2}}{\alpha+\beta+\gamma+\cdots} \text{ and } s_{1}^{2}-s_{2}^{2} = \frac{\Sigma_{1}-\Sigma_{2}}{\alpha+\beta+\gamma+\cdots}.\]
The intersection these two lines share with the first (24) is the required center of gravity \(S\).

We may add that if the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) associated with a given system of points \(A\), \(B\), \(C\), \(\ldots\) are replaced by other coefficients \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) in the same ratios to one another as the original coefficients, the center of gravity \(S\) of the system is the same in both cases. For the new coefficients \(\alpha_{1}\), \(\beta_{1}\), \(\gamma_{1}\), \(\ldots\) can then always be written as \(x\alpha\), \(x\beta\), \(x\gamma\), \(\ldots\), where \(x\) denotes some definite number.

\Head{\SecKey{II12-s14}\HeadMark{II12-h3500}{On Pedal Polygons and Pedal Curves. A. On Pedal Polygons. § 14}On Pedal Polygons and Pedal Curves.\NL A. On Pedal Polygons.\NL § 14.}
\Sp{Definition.} If we drop perpendiculars from a point \(P\) in the plane of a given polygon \(\mathfrak{V}\) to all its sides and join successive feet by straight lines, we get a new polygon \(V\), inscribed in the given polygon and of the same kind as it. We will from now on call this new polygon \(V\) ``\Sp{the pedal polygon of the point \(P\) with respect to the given polygon \(\mathfrak{V}\)}.''

Thus each point \(P\) in the plane of the given polygon \(\mathfrak{V}\) has a definite pedal polygon \(V\) corresponding to it, even when the point \(P\) coincides with a vertex of the given polygon \(\mathfrak{V}\) or falls on one of its sides. Under particular circumstances the pedal polygon can pass into certain limiting cases.

\Head{\SecKey{II12-s15}§ 15.}
``\Sp{In the plane of a given polygon \(\mathfrak{V}\), the locus of all points \(P\) whose pedal polygons \(V\) with respect to \(\mathfrak{V}\) are to have the same given area is a definite circle whose radius} \NFolio{S2}{113}\Sp{varies along with that area, but whose center is always one and the same fixed point \(S\). This point \(S\) is the center of gravity of the vertices of the given polygon \(\mathfrak{V}\) when each vertex is assigned, as its coefficient, the sine of twice the supplement of the angle at that vertex in the given polygon \(\mathfrak{V}\).}''

Let \(ABCD\) (Plate VII, \Go{en-fig-II12.4}{Fig. 4}) be the given polygon \(\mathfrak{V}\), and let the perpendiculars \(PA_{1}\), \(PB_{1}\), \(PC_{1}\), \(PD_{1}\) be dropped from an arbitrary point \(P\) to its sides. Then \(A_{1}B_{1}C_{1}D_{1}\) is the variable pedal polygon \(V\) corresponding to the point \(P\). Let us further denote by \(a\), \(b\), \(c\), \(d\) the variable rays \(PA\), \(PB\), \(PC\), \(PD\) from the point \(P\) to the vertices of the given polygon \(\mathfrak{V}\), and by \(A\), \(B\), \(C\), \(D\) the supplements of the angles \(DAB\), \(ABC\), \(BCD\), \(CDA\) at those vertices. Then because the quadrilaterals \(AD_{1}PA_{1}\), \(BA_{1}PB_{1}\), \(\ldots\) have constant angles (some of them right angles), the areas of these quadrilaterals and those of the corresponding triangles \(D_{1}PA_{1}\), \(A_{1}PB_{1}\), \(\ldots\) satisfy the following equations:
\[\left\{\begin{aligned} 2D_{1}PA_{1}-AD_{1}PA_{1} &= \frac{1}{4}a^{2}\sin 2A,\\ 2A_{1}PB_{1}-BA_{1}PB_{1} &= \frac{1}{4}b^{2}\sin 2B,\\ 2B_{1}PC_{1}-CB_{1}PC_{1} &= \frac{1}{4}c^{2}\sin 2C,\\ 2C_{1}PD_{1}-DC_{1}PD_{1} &= \frac{1}{4}d^{2}\sin 2D. \end{aligned}\right.\tag{25}\]

\Figs{\OneFig{II12.4}{4}}
Now the triangles in these equations together make up the polygon \(A_{1}B_{1}C_{1}D_{1}\), and the quadrilaterals in them together make up the polygon \(ABCD\). Thus adding the equations gives:
\[2A_{1}B_{1}C_{1}D_{1}-ABCD = \frac{1}{4}(a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+d^{2}\sin 2D).\tag{26}\]

Clearly we always get a similar equation, however many sides the given polygon \(\mathfrak{V}\) may have. Thus in general, if \(\mathfrak{V}\) denotes the area of the given polygon and \(V\) the area of the pedal polygon,
\[4(2V-\mathfrak{V}) = a^{2}\sin 2A+b^{2}\sin 2B+c^{2}\sin 2C+\cdots = \Sigma(a^{2}\sin 2A).\tag{27}\]

This equation fully establishes the theorem. For if the point \(P\) is to be chosen so that the area \(V\) of its pedal polygon is a given constant, then the difference \((2V-\mathfrak{V})\) is constant too. Equation (27) then agrees exactly with the earlier equation (eq. (22) in \Go{en-II12-s11}{§ 11}, or eq. (16) in \Go{en-II12-s7}{§ 7}), the known quantities \(\sin 2A\), \(\sin 2B\), \(\ldots\) taking the place of the earlier coefficients \(\alpha\), \(\beta\), \(\ldots\). So in the present case too the locus of the point \(P\) must be a circle whose center is the center of gravity \(S\) described in the theorem.

\NFolio{S2}{114}\Head{\SecKey{II12-s16}§ 16.}
To examine the theorem more fully, rewrite the last equation (27) on the model of equation (16) in \Go{en-II12-s7}{§ 7}. This gives
\[\left\{\begin{aligned} 4(2V-\mathfrak{V}) &= a_{1}^{2}\sin 2A+b_{1}^{2}\sin 2B+c_{1}^{2}\sin 2C+\cdots\\ &+s^{2}(\sin 2A+\sin 2B+\sin 2C+\cdots)\\ &= \Sigma(a_{1}^{2}\sin 2A)+s^{2}\Sigma(\sin 2A), \end{aligned}\right.\tag{28}\]
where \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) and \(s\) are the rays joining the center of gravity \(S\) just described to the vertices \(A\), \(B\), \(C\), \(\ldots\) and to the arbitrary point \(P\).

If, then, \(v\) denotes the area of the pedal polygon corresponding to the center of gravity \(S\) itself, in this case \(s\) is equal to 0, and consequently
\[4(2v-\mathfrak{V}) = \Sigma(a_{1}^{2}\sin 2A).\tag{29}\]
Subtracting this equation from the preceding one (28), we get
\[4(V-v) = \frac{1}{2}s^{2}\Sigma(\sin 2A).\tag{30}\]
From this we see ``\Sp{that the increase in area of the pedal polygon \(V\) grows or shrinks in the same proportion as the square of the distance \(s\) of the corresponding point \(P\) from the center of gravity \(S\).}'' It follows further:

``\Sp{That in general, of all the pedal polygons, the one \(v\) corresponding to the center of gravity \(S\) has either a minimum or a maximum area, according as the constant quantity \(\Sigma(\sin 2A)\) is positive or negative.}''

Whether the quantity \(\Sigma(\sin 2A)\) is positive or negative, however, depends on the following circumstances. 1) If the angles \(A\), \(B\), \(C\), \(\ldots\) are all acute, the quantity is obviously positive, and the pedal polygon of \(S\) then has a minimum area. 2) If, on the other hand, some of the angles \(A\), \(B\), \(C\), \(\ldots\) are obtuse, then \(\Sigma(\sin 2A)\) can be negative, so that the area of the pedal polygon of \(S\) can be a maximum. This case can occur especially when the given polygon \(\mathfrak{V}\) is not convex; but it can also occur for convex polygons, and in particular it always occurs for a triangle (for if the given polygon \(\mathfrak{V}\) is a triangle, at least two of the three angles \(A\), \(B\), \(C\) are obtuse, and it is easy to see that \(\Sigma(\sin 2A)\) is always negative in this case).

If in particular \(\Sigma(\sin 2A)\) is equal to 0, there is neither a minimum nor a maximum. Instead, in this case the area of the pedal polygon \(V\) is constant for all points \(P\).

\NFolio{S2}{115}\Head{\SecKey{II12-s17}§ 17.}
For later investigations it is useful to give a more precise account of the meaning of the expression
\[\frac{1}{2}s^{2}\Sigma(\sin 2A) = \frac{1}{2}s^{2}\sin 2A+\frac{1}{2}s^{2}\sin 2B+\frac{1}{2}s^{2}\sin 2C+\cdots,\tag{31}\]
which represents four times the difference between the areas of the pedal polygons of an arbitrary point \(P\) and of the point \(S\) (30). We confine ourselves here to the particular case in which the given polygon \(\mathfrak{V}\) is convex and, moreover, the exterior angles \(A\), \(B\), \(C\), \(\ldots\) supplementary to all its angles are acute, so that \(\Sigma(\sin 2A)\) is positive. In this case, as is well known, the sum of the exterior angles \(A\), \(B\), \(C\), \(\ldots\) is \(2\pi\), and hence
\[2A+2B+2C+2D+\cdots = 4\pi.\tag{32}\]
Once we note that \(\frac{1}{2}s^{2}\sin 2A\) is the area of an isosceles triangle whose legs are equal to \(s\) and whose angle at the apex is \(2A\), it follows that the quantity \(\frac{1}{2}s^{2}\Sigma(\sin 2A)\) in Eq. (31) can be taken as the sum of the areas of \(n\) isosceles triangles whose legs are all equal to \(s\) and whose angles at the apex are \(2A\), \(2B\), \(2C\), \(\ldots\), respectively. Imagine a polygon \(U\) inscribed in a circle of radius \(s\), making two revolutions in it\Fn{Readers unfamiliar with such polygons can get an idea of them, for example, by drawing the five diagonals of any pentagon inscribed in a circle in a single stroke; these are at once the sides of a pentagon that makes two revolutions.}, and whose sides \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) subtend central angles equal to those angles \(2A\), \(2B\), \(2C\), \(\ldots\), respectively (and together equal to \(4\pi\)). The area of this polygon is plainly the sum of the areas of the triangles just mentioned, for the radii to its vertices do in fact divide it into those triangles. Thus
\[\frac{1}{2}s^{2}\Sigma(\sin 2A) = U,\tag{33}\]
and hence by (30),
\[4(V-v) = U,\]
or
\[V = v+\frac{1}{4}\cdot U.\tag{34}\]
So for the case at hand we have the following theorem:

``\Sp{If, for a given polygon \(\mathfrak{V}\), the area of the pedal polygon \(v\) corresponding to the center of gravity \(S\) is known, then the area of any pedal polygon \(V\) corresponding to an arbitrary point \(P\) at a distance \(s\) from \(S\) can be found by adding to that area \(v\) one fourth of the area of another} \NFolio{S2}{116}\Sp{specified polygon \(U\). This other polygon \(U\) is inscribed in a circle of radius \(s\), makes two revolutions in it, and its sides subtend central angles equal to twice the exterior angles of the given polygon \(\mathfrak{V}\).}''

\Head{\SecKey{II12-s18}§ 18.}
\Sp{Note.} Here too we must pass over numerous special theorems that could be deduced directly from what precedes. Let us give here only the following theorems of \Name{Querret}, \Name{Sturm}, and \Name{Lhuilier}, mentioned at the beginning, on the arbitrary triangle and the regular polygon (\(n\)-gon).

1. For any triangle \(\mathfrak{V}\) (\(ABC\)), it is easy to show directly that the center of the circle circumscribed about it is also the center of gravity \(S\) of its vertices when the sines of twice the exterior angles are assigned to the vertices as coefficients. But this can also be inferred from the theorem above (\Go{en-II12-s17}{§ 17}). For if the point \(P\) coincides with one of the vertices of the triangle, the area of the pedal triangle is always 0; hence the three vertices lie on a locus circle whose center must be the center of gravity \(S\) just mentioned. From this we also infer the familiar theorem: ``that if perpendiculars are dropped from any point on the circle circumscribed about the triangle to its three sides, then the feet of these perpendiculars always lie on a straight line. For the area of the pedal triangle must again be 0.

2. The theorem cited for any regular polygon \(\mathfrak{V}\) follows just as easily. First, all the angles of the polygon, and hence all the coefficients \(\sin 2A\), \(\sin 2B\), \(\sin 2C\), \(\ldots\), are equal to one another, so that the center of the polygon must also be its corresponding center of gravity \(S\). Second, when the point \(P\) is placed in turn at each vertex of the polygon \(\mathfrak{V}\), the corresponding pedal polygons \(V\) are all of equal area and are in fact congruent. Thus the circle through the vertices is a locus circle (for \(P\)) and as such must have the center of gravity \(S\) as its center. Likewise, the midpoints of the sides of the given polygon \(\mathfrak{V}\) would have congruent pedal polygons \(V\), which would warrant similar conclusions.

\Head{\SecKey{II12-s19}§ 19.}
If, for a given polygon \(\mathfrak{V}\), we know the areas of the pedal polygons \(V\), \(V_{1}\), \(V_{2}\) of any three given points \(P\), \(P_{1}\), \(P_{2}\) and denote the distances of these points from the center of gravity \NFolio{S2}{117}\(S\) by \(s\), \(s_{1}\), \(s_{2}\), we have the following equations (\Go{en-II12-s17}{§ 17} and \Go{en-II12-s13}{§ 13}):
\[\left\{\begin{aligned} V-V_{1} &= \frac{1}{8}(s^{2}-s_{1}^{2})\Sigma(\sin 2A),\\ V-V_{2} &= \frac{1}{8}(s^{2}-s_{2}^{2})\Sigma(\sin 2A),\\ V_{1}-V_{2} &= \frac{1}{8}(s_{1}^{2}-s_{2}^{2})\Sigma(\sin 2A). \end{aligned}\right.\tag{35}\]
If we regard \(s\), \(s_{1}\), \(s_{2}\) as variable but \(V\), \(V_{1}\), \(V_{2}\) and \(\Sigma(\sin 2A)\) as constant, or the points \(P\), \(P_{1}\), \(P_{2}\) as fixed, these equations determine three straight lines \(X_{2}\), \(X_{1}\), \(X\) perpendicular to the sides of the triangle \(PP_{1}P_{2}\) and meeting at the center of gravity \(S\) (\Go{en-II12-s13}{§ 13}). Thus in general any two of them suffice to find the center of gravity \(S\).

\Head{\SecKey{II12-s20}\HeadMark{II12-h3524}{B. On Pedal Curves. § 20}B. On Pedal Curves.\NL § 20.}
We can imagine the polygon \(\mathfrak{V}\) on which the preceding consideration rests changing so that it comes closer and closer to a curve and finally passes into it. If we keep increasing the number of sides of the polygon while letting each side shrink away, then once there are very many sides and each is very small, the polygon plainly approaches a curve; and when the number of sides becomes infinitely large and each side infinitely small (as one usually says), the polygon can simply be treated as a curve. Conversely, we can likewise treat any given curve \(\mathfrak{V}\) as a polygon with infinitely many sides, all infinitely small. It is clear that the sides of the polygon, when extended, become the tangents to the curve, and that the exterior angles \(A\), \(B\), \(C\), \(\ldots\) considered above become infinitesimal for the curve, since they are now the exterior angles at which successive tangents to the curve intersect, or, for short, may be taken as the angles that the individual tangents make with the curve itself at their points of contact. It is also clear that as the polygon \(\mathfrak{V}\) passes into a curve, the pedal polygon \(V\) corresponding to any point \(P\) also passes into a curve, which we will accordingly call the ``\Sp{pedal curve of the point \(P\) with respect to the given curve \(\mathfrak{V}\)}.'' It is the locus of the feet of all the perpendiculars dropped from the point \(P\) to the tangents to the curve \(\mathfrak{V}\). We can also see at once that these feet do in fact form a continuous curve. For if a right angle moves so that one side proceeds along the curve \(\mathfrak{V}\) as a tangent while the other always passes through the fixed \NFolio{S2}{118}point \(P\), its vertex describes a curve, namely the pedal curve \(V\) just mentioned.

Since the polygons \(\mathfrak{V}\) and \(V\) pass into the curves \(\mathfrak{V}\) and \(V\) in this way, the theorems stated above for the polygons must necessarily remain valid for the curves as well. For example, we can infer at once: \(a\)) that for every closed convex curve \(\mathfrak{V}\) there must be a point \(S\) whose pedal curve \(v\) with respect to it has the least area of all, and that all points \(P\) at the same distance \(s\) from \(S\) have pedal curves \(V\) of equal area, and conversely; \(b\)) that the equations above (\Go{en-II12-s16}{§ 16} and \Go{en-II12-s17}{§ 17}) also hold among the quantities just mentioned (\(\mathfrak{V}\), \(v\), \(s\), \(V\), etc.); \(c\)) that if the given curve \(\mathfrak{V}\) has a center, it must also be that special point \(S\) (\Go{en-II12-s18}{§ 18}, \Go{en-II12-s2}{2}), etc.

These theorems, sketched here, would give us at once, for example, a series of theorems about the circle and the ellipse. For in the case of the circle we know the pedal curve \(v\) of its center \(S\), and in the case of the ellipse we know the pedal curve \(V\) of its focus \(P\) as well as the distance \(s\) of that focus from the center \(S\); for either curve it is therefore easy to find the area of the pedal curve of any point \(P\). We will come back to these theorems later. First, though, we must state more precisely what characterizes the point \(S\) for curves in general and investigate its relation to the curve itself more closely.

\Head{\SecKey{II12-s21}§ 21.}
Since the point \(S\) for the polygon \(\mathfrak{V}\) is determined by the sines of the doubled exterior angles \(2A\), \(2B\), \(2C\), \(\ldots\), but for the curve \(\mathfrak{V}\) these angles become infinitesimal and their sines therefore become unusable, we must find out what other definite quantities can take the place of these sines.

For this purpose we take the original polygon \(\mathfrak{V}\) to be equilateral, which we may do without sacrificing the generality of the results to be deduced. Let, for example, \(ZABCD\ldots\) (Plate VII, \Go{en-fig-II12.5}{Fig. 5}) be part of an arbitrary equilateral convex polygon \(\mathfrak{V}\). At the midpoints \(A_{1}\), \(B_{1}\), \(C_{1}\), \(D_{1}\), \(\ldots\) of its sides, erect the perpendiculars \(A_{1}R\), \(B_{1}RS\), \(C_{1}ST\), \(\ldots\) to those sides, take each up to the point \(R\), \(S\), \(T\), \(\ldots\) where the next one intersects it, and set the resulting segments equal to
\[A_{1}R = \alpha_{1},\quad B_{1}S = \beta_{1},\quad C_{1}T = \gamma_{1},\quad \ldots;\]
then draw the rays
\[AR = \alpha,\quad BS = \beta,\quad CT = \gamma,\quad \ldots\]
\NFolio{S2}{119}and denote half the side length of the polygon by \(h\), so that
\[h = AA_{1} = AB_{1} = BC_{1} = \cdots.\]
Then, for example, from the quadrilateral \(AA_{1}RB_{1}\), in which \(RA_{1}\) and \(RB_{1}\) are both equal to \(\alpha_{1}\) and the angles at \(A_{1}\) and \(B_{1}\) are right angles, we have the following equation:
\[\sin(2A) = 4\frac{h\alpha_{1}(\alpha_{1}^{2}-h^{2})}{\alpha^{4}} = 4\frac{h}{\alpha}\left(\frac{\alpha_{1}^{3}}{\alpha^{3}}-\frac{h^{2}\alpha_{1}}{\alpha^{3}}\right).\tag{36}\]
Likewise,
\[\begin{aligned} \sin 2B &= 4\frac{h}{\beta}\left(\frac{\beta_{1}^{3}}{\beta^{3}}-\frac{h^{2}\beta_{1}}{\beta^{3}}\right),\\ \sin 2C &= 4\frac{h}{\gamma}\left(\frac{\gamma_{1}^{3}}{\gamma^{3}}-\frac{h^{2}\gamma_{1}}{\gamma^{3}}\right),\\ &\ldots \end{aligned},\]
and hence, for example,
\[\frac{\sin(2A)}{\sin(2C)} = \frac{\gamma}{\alpha}\left(\frac{\alpha_{1}^{3}}{\alpha^{3}}-\frac{h^{2}\alpha_{1}}{\alpha^{3}}\right):\left(\frac{\gamma_{1}^{3}}{\gamma^{3}}-\frac{h^{2}\gamma_{1}}{\gamma^{3}}\right).\tag{37}\]

\Figs{\OneFig{II12.5}{5}}
We now have to find the value of this ratio (37) when the polygon \(\mathfrak{V}\) has passed into a curve. To reach this case, the half side \(h\) must become smaller and smaller and finally infinitesimal, so that \(\alpha_{1}\) and \(\alpha\), and \(\gamma_{1}\) and \(\gamma\), approach equality more and more closely, until in the end we must simply set \(\alpha_{1}\) equal to \(\alpha\) and \(\gamma_{1}\) equal to \(\gamma\). But then at the same time
\[\alpha_{1}^{3}:\alpha^{3} = 1,\quad \gamma_{1}^{3}:\gamma^{3} = 1,\]
and, since \(h\) is infinitesimal compared with \(\alpha\) and \(\gamma\),
\[\frac{h^{2}\alpha_{1}}{\alpha^{3}} = 0 \text{ and } \frac{h^{2}\gamma_{1}}{\gamma^{3}} = 0.\]
Thus the limiting value of the ratio (37), or its value for the curve \(\mathfrak{V}\), is
\[\sin(2A):\sin(2C) = \gamma:\alpha = \frac{1}{\alpha}:\frac{1}{\gamma}.\tag{38}\]

In this case, however, the rays \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) are the radii of curvature of the curve \(\mathfrak{V}\) at the points \(A\), \(B\), \(C\), \(\ldots\), as the construction shows. For example, \(R\) is the center and \(\alpha\) the radius of a circle through three successive vertices \(Z\), \(A\), \(B\) of the polygon \(\mathfrak{V}\), and as the polygon passes into the curve this circle becomes the circle of curvature of the latter at the point \(A\). We have thus arrived at the following result (38):

``\Sp{The sines of the doubled angles \(2A\), \(2B\), \(2C\), \(\ldots\) that the tangents to a curve \(\mathfrak{V}\) make with the curve itself at their points of contact (or at which \NFolio{S2}{120}successive tangents intersect) are inversely proportional to the radii of curvature \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), or directly proportional to the curvatures of the curve at the corresponding points of contact.}''

This result can also be deduced as follows. Since the angle denoted by \(A\) (the exterior angle supplementary to \(ZAB\)) equals the angle \(A_{1}RB_{1}\), and that angle is bisected by the ray \(RA\) equal to \(\alpha\), we have
\[\sin A = 2\sin(\frac{1}{2}A)\cdot \cos(\frac{1}{2}A) = 2\frac{h\alpha_{1}}{\alpha^{2}},\]
and likewise
\[\sin B = 2\frac{h\beta_{1}}{\beta^{2}},\quad \sin C = 2\frac{h\gamma_{1}}{\gamma^{2}},\quad \ldots..\]
Hence, for example,
\[\frac{\sin A}{\sin C} = \frac{\gamma}{\alpha}\cdot\frac{\alpha_{1}\gamma}{\alpha\gamma_{1}},\]
and when the polygon passes into a curve, so that \(\alpha_{1}\) becomes equal to \(\alpha\) and \(\gamma_{1}\) to \(\gamma\), we get
\[\sin A:\sin C = \gamma:\alpha = \frac{1}{\alpha}:\frac{1}{\gamma}.\tag{39}\]
This brings us to a second result: ``\Sp{that the sines of the undoubled angles that the tangents make with the curve \(\mathfrak{V}\) at their points of contact are also proportional to the curvatures of the curve at those points.}''

This result does not contradict the previous one (38); rather, each confirms the other. For since
\[\sin(2A):\sin(2C) = \sin A\cos A:\sin C\cos C,\]
and for very small or infinitesimal angles \(A\) and \(C\) we may simply set
\[\cos A:\cos C = 1,\]
we have (for the curve \(\mathfrak{V}\))
\[\sin(2A):\sin(2C) = \sin A:\sin C,\tag{40}\]
which gives the stated result. Finally, for later considerations we may also note that very small angles (expressed in arcs or as numbers) are proportional to their sines, so that
\[\sin A:\sin C = A:C = \frac{1}{\alpha}:\frac{1}{\gamma}.\tag{41}\]
Thus, thirdly, ``\Sp{the angles that the tangents to the curve \(\mathfrak{V}\) make with it are also proportional to the curvatures of the curve at the points of contact.}''

\NFolio{S2}{121}\Head{\SecKey{II12-s22}§ 22.}
The result above now puts us in a position to determine the point \(S\) for any curve \(\mathfrak{V}\) by means of certain finite quantities that can be visualized. To determine \(S\), we can use, in place of the infinitesimal coefficients \(\sin 2A\), \(\sin 2B\), \(\sin 2C\), \(\ldots\), the quantities proportional to them, namely the reciprocals
\[\frac{1}{\alpha},\quad \frac{1}{\beta},\quad \frac{1}{\gamma},\quad \ldots\]
of the respective radii of curvature \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of the curve \(\mathfrak{V}\). Thus the point \(S\) so determined stands in the following relation to the curve \(\mathfrak{V}\). ``\Sp{It is the curve's center of gravity if we imagine the curve divided into equal infinitesimal elements and loaded at the points of division with weights inversely proportional to the corresponding radii of curvature, or directly proportional to the corresponding curvatures.}'' For this reason we will henceforth call the point \(S\) the ``\Sp{center of gravity of curvature}'' of the curve \(\mathfrak{V}\).

This makes it clear once again (\Go{en-II12-s20}{§ 20}) that if the curve \(\mathfrak{V}\) has a center, its center of gravity of curvature \(S\) must coincide with it.

\Head{\SecKey{II12-s23}§ 23.}
It is plain, and was noted earlier (\Go{en-II12-s20}{§ 20}), that the equations and theorems established for the polygon \(\mathfrak{V}\) must remain valid in the limiting case in which it passes into a curve \(\mathfrak{V}\). Thus for the curve, keeping the same symbols in the same sense, we have at once the following equations corresponding to (27), (28), and (34):
\[4(2V-\mathfrak{V}) = \Sigma(a^{2}\sin 2A),\tag{42}\]
\[4(2V-\mathfrak{V}) = \Sigma(a_{1}^{2}\sin 2A)+s^{2}\Sigma(\sin 2A),\tag{43}\]
\[4(V-v) = \frac{1}{2}s^{2}\Sigma(\sin 2A) = U.\tag{44}\]
Put into words, these equations give us first the following theorems:

\(a\)) ``\Sp{If, for a given closed and everywhere convex curve \(\mathfrak{V}\), the area of the pedal curve \(V\) corresponding to any variable point \(P\) is to remain constant, then the locus of the point \(P\) is a definite circle whose radius \(s\) grows or diminishes with that area \(V\), but whose center is always one and the same fixed point, namely the center of gravity of curvature \(S\) of the given curve \(\mathfrak{V}\).}'' And conversely: ``\Sp{If we draw any circle about} \NFolio{S2}{122}\Sp{the center of gravity of curvature \(S\) of the given curve \(\mathfrak{V}\), then all points \(P\) on that circle have pedal curves \(V\) of equal area.}''

\(b\)) ``\Sp{Of all the pedal curves \(V\) for a given closed and everywhere convex curve \(\mathfrak{V}\), the one corresponding to the center of gravity of curvature \(S\) of the curve \(\mathfrak{V}\) has the least area \(v\).}''

To say more precisely how much the area of the pedal curve \(V\) corresponding to a point \(P\) increases as that point moves away from the center of gravity of curvature \(S\), we must determine the quantity \(\frac{1}{2}s^{2}\Sigma(\sin 2A)\), or the polygon \(U\), more precisely. As we saw earlier (\Go{en-II12-s17}{§ 17}), this polygon \(U\) is inscribed in a circle of radius \(s\) and makes two revolutions in it. Since in the present case (for the curve \(\mathfrak{V}\)) the central angles \(2A\), \(2B\), \(2C\), \(\ldots\) subtended by its sides \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) are all infinitesimal, the sides \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) are all infinitesimal as well. The perimeter of the polygon therefore coincides with the circumference of the circle, but goes around it twice. Thus the area of the polygon \(U\) is also twice the area of the circle, or
\[U = \frac{1}{2}s^{2}\Sigma(\sin 2A) = 2\pi s^{2} \text{ and } \Sigma(\sin 2A) = 4\pi;\tag{45}\]
hence in place of Eqs. (43) and (44) we have the following:
\[4(2V-\mathfrak{V}) = \Sigma(a_{1}^{2}\sin 2A)+4\pi s^{2},\tag{46}\]
\[V = v+\frac{1}{2}\pi s^{2}.\tag{47}\]
From this last equation (47) we infer the following theorems:

\(c\)) ``\Sp{For the given closed convex curve \(\mathfrak{V}\), the area \(V\) of the pedal curve of any point \(P\) is always equal to the area \(v\) of the pedal curve corresponding to the center of gravity of curvature \(S\), plus half the area of the circle whose radius is the distance \(PS\), equal to \(s\), between the two points \(P\) and \(S\).}''

Thus if we know, for the given curve \(\mathfrak{V}\), the area \(v\) of the pedal curve corresponding to the center of gravity of curvature \(S\), we can find at once the area \(V\) of the pedal curve of any other point \(P\), provided only that we know its distance \(s\) from the center of gravity \(S\). Conversely, if for a curve \(\mathfrak{V}\) and any point \(P\) we know the quantities \(V\) and \(s\), this immediately gives us \(v\) as well, and hence the area of the pedal curve of any other point, provided its distance from \(S\) is given.

\(d\)) ``\Sp{If, for a given curve \(\mathfrak{V}\), we know the areas \(V\), \(V_{1}\), \(V_{2}\) of the pedal curves of any three given \NFolio{S2}{123}points \(P\), \(P_{1}\), \(P_{2}\) that do not lie on a straight line, then the center of gravity of curvature \(S\) of the given curve \(\mathfrak{V}\), as well as the area \(v\) of its pedal curve, is determined and easy to find.}''

For this purpose, by \Go{en-II12-s19}{§ 19} and Eq. (47), we have the following three equations:
\[\left\{\begin{aligned} V-V_{1} &= \frac{1}{2}\pi(s^{2}-s_{1}^{2}),\\ V-V_{2} &= \frac{1}{2}\pi(s^{2}-s_{2}^{2}),\\ V_{1}-V_{2} &= \frac{1}{2}\pi(s_{1}^{2}-s_{2}^{2}). \end{aligned}\right.\tag{48}\]
They determine three straight lines \(X_{2}\), \(X_{1}\), \(X\) whose common intersection is the required center of gravity of curvature \(S\).

\Head{\SecKey{II12-s24}\HeadMark{II12-h3548}{§ 24. Special Cases}§ 24.\NL Special Cases.}
If the given curve is a circle or an ellipse in particular, the preceding theorems make it easy to give the area \(V\) of the pedal curve of any point \(P\), as follows:

\Head{\HeadMark{II12-h3550}{A. When the Given Curve V Is a Circle}A. When the Given Curve \(\mathfrak{V}\) Is a Circle.}
It is clear, and was already mentioned above (\Go{en-II12-s22}{§ 22}), that the center of gravity of curvature \(S\) of a circle coincides with its center. Hence the pedal curve of the point \(S\) also coincides with the circle itself, and its area is equal to the area of the circle. So if the radius of the given circle \(\mathfrak{V}\) is denoted by \(r\), we have
\[v = \pi r^{2},\tag{49}\]
and further, by Eq. (47),
\[V = \pi r^{2}+\frac{1}{2}\pi s^{2},\tag{50}\]
that is, ``\Sp{the area of the pedal curve \(V\) of any point \(P\) with respect to the given circle \(\mathfrak{V}\) is equal to the sum of the area of that circle and half the area, \(\frac{1}{2}\pi s^{2}\), of the circle whose radius is the distance \(s\) of the point \(P\) from the center \(S\) of the given circle.}''

As for the shape and other properties of this pedal curve \(V\), the following are easy to see.

The curve \(V\) touches the circle \(\mathfrak{V}\) at the two endpoints of the diameter through \(P\), which is its axis of symmetry; it otherwise lies entirely outside \(\mathfrak{V}\), is confined to a finite region, and closes on itself. It is of the fourth degree, and \(P\) is a singular point of the curve: \(\alpha\)) a real or \(\beta\)) an imaginary double point, according as \(P\) lies outside or inside the circle \(\mathfrak{V}\), respectively, \NFolio{S2}{124}or finally \(\gamma\)) a cusp if \(P\) lies on the circle \(\mathfrak{V}\) itself. In case \(\alpha\)), the curve crosses itself at \(P\), and the two tangents that can be drawn from \(P\) to the circle \(\mathfrak{V}\) are the normals to the curve \(V\) at the point \(P\), so that they determine the angle at which the curve crosses itself at \(P\). If \(s^{2}\) is equal to \(2r^{2}\), this angle is a right angle. The curve also forms two lobes or loops, one of which encloses the other along with the circle \(\mathfrak{V}\). The area of the curve is the sum of the areas of the two loops, so that the region enclosed by the smaller loop is counted twice. If \(s^{2}\) is equal to \(2r^{2}\), the area of the curve is equal to \(2\pi r^{2}\).

In all three cases, as we will see later (\Go{en-II12-s36}{§ 36}), the various curves \(V\) are identical to the various epicycloids generated when a circle of radius \(\frac{1}{2}r\) rolls on an equal circle. Thus in case \(\gamma\)) in particular, where \(P\) lies on the circle, that is, where \(s\) is equal to \(r\), the curve \(V\) is the so-called \Sp{cardioid}, and its area is
\[V = \frac{3}{2}\pi r^{2} = 6\pi(\frac{1}{2}r)^{2},\tag{51}\]
that is, ``\Sp{one and a half times the area of the given circle \(\mathfrak{V}\),}'' or six times the area of the circle whose radius is equal to \(\frac{1}{2}r\), which agrees with the known expression for the cardioid. Each of the two crescent-shaped regions that in this case lie between the perimeters of \(\mathfrak{V}\) and \(V\) is equal to \(\frac{1}{4}\pi r^{2}\), that is, one fourth of the area of the circle \(\mathfrak{V}\). Likewise, in case \(\beta\)) there are two crescent-shaped regions between \(\mathfrak{V}\) and \(V\), each equal to \(\frac{1}{4}\pi s^{2}\).

\Head{\HeadMark{II12-h3555}{B. When the Given Curve V Is an Ellipse}B. When the Given Curve \(\mathfrak{V}\) Is an Ellipse.}
For the ellipse too, the center of gravity of curvature \(S\) plainly coincides with its center. Let \(a\) and \(b\) then be the semi-axes of the ellipse, \(s_{1}\) the distance of its focus \(P_{1}\) from the center \(S\), and \(V_{1}\) the area of the pedal curve of either focus \(P_{1}\). As is well known, this curve is a circle with the major axis, equal to \(2a\), as its diameter. Thus
\[V_{1} = \pi a^{2};\tag{52}\]
from this we infer first (\Go{en-II12-s23}{§ 23}):

``\Sp{If we take any point \(P_{1}\) on the circle concentric with an ellipse \(\mathfrak{V}\) and passing through its foci, then the area of its pedal curve \(V_{1}\) with respect to the ellipse is equal to the area of the circle whose diameter is the major axis \(2a\) of the ellipse.}''

\NFolio{S2}{125}We can now find the area of any other pedal curve for the ellipse as well. For the pedal curve \(v\) of the center \(S\), which is at a distance \(s_{1}\) equal to \(\sqrt{a^{2}-b^{2}}\) from the focus \(P_{1}\), we have by \Go{en-II12-s23}{§ 23}, Eq. (47),
\[v = V_{1}-\frac{1}{2}\pi s_{1}^{2} = \frac{1}{2}\pi(a^{2}+b^{2}) = \pi g^{2},\tag{53}\]
that is:

``\Sp{The area of the pedal curve \(v\) corresponding to the center \(S\) of the ellipse \(\mathfrak{V}\) is half the sum of the areas of the two circles whose diameters are the axes (\(2a\), \(2b\)) of the ellipse; or it equals the area of the circle whose diameter is one of the two equal conjugate diameters (\(2g\)) of the ellipse.}''

The curve \(v\) touches the ellipse \(\mathfrak{V}\) at the four vertices on the axes; it otherwise lies entirely outside it, so that between the two curves there are four crescent-shaped regions that are necessarily equal to one another. Let the area of each be \(m\). Then, since the area of the ellipse is \(\pi ab\), we have
\[4m = \frac{1}{2}\pi(a^{2}+b^{2})-\pi ab = \frac{1}{2}\pi(a-b)^{2},\tag{54}\]
and
\[m = \frac{1}{8}\pi(a-b)^{2},\]
that is, ``\Sp{the sum of the four lunes is equal to half the area of the circle whose diameter is the difference between the two axes of the ellipse, and each of them is equal to one eighth of the area of that circle.}''

For the area \(V\) of the pedal curve of any point \(P\) with respect to the ellipse, Eqs. (47) and (53) now give the following expression:
\[V = \frac{1}{2}\pi(a^{2}+b^{2}+s^{2}),\tag{55}\]
that is, ``\Sp{the area \(V\) of the pedal curve of any point \(P\) with respect to a given ellipse \(\mathfrak{V}\) is equal to half the sum of the areas of three circles whose radii are the semi-axes of the ellipse and the distance \(s\) of the point \(P\) from the center \(S\) of the ellipse.}''

This general pedal curve \(V\) of the ellipse is analogous in shape and properties to the pedal curve of the circle (\(A\)), so far, of course, as the differences between the ellipse and the circle allow. For example, the curve \(V\) is confined to a finite region, closes on itself, and lies outside the ellipse. It touches the ellipse, however, at four points in general, and at no more than four. If the point \(P\) lies outside the ellipse \(\mathfrak{V}\), then it is a real double point or \NFolio{S2}{126}point of intersection of the curve \(V\); the tangents drawn from it to the ellipse \(\mathfrak{V}\) are also the normals to the curve \(V\) there, and hence determine the angle at which it crosses itself. The area of the curve \(V\) in this case is the sum of the regions or lobes enclosed by its two loops. If in particular the curve is to cross itself at a right angle at the point \(P\), the locus of the point \(P\) is the same circle that is the locus of the vertex of a right angle whose sides touch the ellipse; that is, a circle concentric with the ellipse whose radius \(s\) is equal to \(\sqrt{a^{2}+b^{2}}\). Hence the area of the curve \(V\) is constant in this case, namely, by Eq. (55),
\[V = \pi s^{2} = \pi(a^{2}+b^{2}),\tag{56}\]
that is, ``\Sp{it is equal to the sum of the areas of the two circles whose diameters are the axes of the ellipse, or to the area of the corresponding locus circle.}'' If, on the other hand, the point \(P\) lies inside the ellipse \(\mathfrak{V}\), the curve \(V\) has just \Sp{one} loop, enclosing the ellipse \(\mathfrak{V}\), so that between the two curves there are four, three, or two crescent-shaped regions, depending on the number of their points of contact, and their sum \(M\) is determined exactly in each case. Namely,
\[M = \frac{1}{2}\pi(a-b)^{2}+\frac{1}{2}\pi s^{2},\tag{57}\]
which also includes the special example above (54) as the case where \(s\) is equal to 0.

All the curves \(V\) that appear here as pedal curves of the ellipse can also be generated much like the epicycloids, by letting one ellipse roll on another equal to it, as we will see below (\Go{en-II12-s36}{§ 36}).

\Sp{Note.} A further observation may be made in passing. If a given ellipse \(v\) is taken as the pedal curve of its center \(S\) with respect to an unknown curve \(\mathfrak{V}\), we can give at once the area \(V\) of the pedal curve of any point \(P\) with respect to the unknown base \(\mathfrak{V}\). Namely, if \(a\) and \(b\) are the semi-axes of the ellipse and \(s\) is the distance \(PS\), then
\[V = v+\frac{1}{2}\pi s^{2} = \pi ab+\frac{1}{2}\pi s^{2};\tag{58}\]
for under these assumptions \(S\) is plainly also the center of the unknown curve \(\mathfrak{V}\). --- Other theorems can be stated in the same way.

\NFolio{S2}{127}\Head{\SecKey{II12-s25}\HeadMark{II12-h3565}{§ 25. More General Theorems}§ 25.\NL More General Theorems.}
The theorems established for the pedal polygon \(V\) and for the pedal curve \(V\) lead to more composite theorems when applied to several given figures at once.

Suppose, for example, we are given in a plane any number \(n\) of arbitrary curves \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\mathfrak{V}_{3}\), \(\ldots\), \(\mathfrak{V}_{n}\) in arbitrary positions (though all closed and everywhere convex, \Go{en-II12-s23}{§ 23}); let their centers of gravity of curvature be \(S_{1}\), \(S_{2}\), \(S_{3}\), \(\ldots\), \(S_{n}\), and call the point of mean distance of these \(n\) points \(S\). Further, let \(v_{1}\), \(v_{2}\), \(v_{3}\), \(\ldots\), \(v_{n}\) denote the areas of the pedal curves of this point \(S\), and let \(V_{1}\), \(V_{2}\), \(\ldots\), \(V_{n}\) denote the areas of the pedal curves of any point \(P\) at a distance \(s\) from \(S\), with respect to the given curves \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\), \(\mathfrak{V}_{n}\). Then from what precedes (\Go{en-II12-s7}{§ 7} and \Go{en-II12-s23}{§ 23}, Eq. (47)) we have the following equation:
\[V_{1}+V_{2}+V_{3}+\cdots+V_{n} = v_{1}+v_{2}+\cdots+v_{n}+n(\frac{1}{2}\pi s^{2}),\tag{59}\]
or
\[\Sigma(V_{1}) = \Sigma(v_{1})+n\frac{1}{2}\pi s^{2},\tag{60}\]
that is, \(a\)) ``\Sp{If \(n\) arbitrary closed and everywhere convex curves \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\mathfrak{V}_{3}\), \(\ldots\), \(\mathfrak{V}_{n}\) in arbitrary positions are given in a plane, the locus of all points \(P\) for which the sum of the \(n\) pedal curves \(V_{1}\), \(V_{2}\), \(\ldots\), \(V_{n}\) is to be constant is always a circle whose radius \(s\) grows or diminishes with that sum, but whose center is always one and the same fixed point, namely the center of gravity \(S\) of the centers of gravity of curvature \(S_{1}\), \(S_{2}\), \(\ldots\), \(S_{n}\) of the given curves \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\), \(\mathfrak{V}_{n}\) (with equal coefficients).}'' And further:

\(b\)) ``\Sp{The sum \(\Sigma(v_{1})\) of the pedal curves corresponding to this center of gravity \(S\) is the least of all, and the sum \(\Sigma(V_{1})\) belonging to any other point \(P\) exceeds it by \(n\) times half the area of the circle whose radius is the distance \(s\) of the point \(P\) from \(S\).}''

Similarly, if instead of the curves we are given \(n\) arbitrary convex polygons \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\), \(\mathfrak{V}_{n}\), we have
\[V_{1}+V_{2}+\cdots+V_{n} = v_{1}+v_{2}+\cdots+v_{n}+\frac{1}{4}(U_{1}+U_{2}+\cdots+U_{n}),\tag{61}\]
where the polygons \(U_{1}\), \(U_{2}\), \(\ldots\), \(U_{n}\) are all inscribed in the same circle of radius \(s\), just as the polygon \(U\) was above (\Go{en-II12-s17}{§ 17}), so that
\[U_{1}+U_{2}+\cdots+U_{n} = \frac{1}{2}s^{2}[\Sigma(\sin 2A_{1})+\Sigma(\sin 2A_{2})+\cdots+\Sigma(\sin 2A_{n})].\tag{62}\]

Analogous formulas also hold when the given figures \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\), \(\mathfrak{V}_{n}\) are partly polygons and partly curves.

\NFolio{S2}{128}\Head{\SecKey{II12-s26}\HeadMark{II12-h3571}{On Figures Generated by Rolling Motion. A. When a Given Figure V Rolls on a Fixed Straight Line G. § 26}On Figures Generated by Rolling Motion.\NL A. When a Given Figure \(\mathfrak{V}\) Rolls on a Fixed Straight Line \(G\).\NL § 26.}
If any convex polygon \(\mathfrak{V}\), for example the pentagon \(ABCDE\) (Plate VII, \Go{en-fig-II12.6}{Fig. 6}), rolls on a fixed straight line \(G\) until it has made a full turn---all its sides coming to lie on the straight line \(G\) one after another and end to end, with the polygon finally standing on the same side as at first, so that the segment \(AA_{1}\) is equal to its perimeter---then every point \(P\) conceived as rigidly attached to the polygon describes a line \(PP_{1}P_{2}P_{3}P_{4}P_{5}\) made up of as many circular arcs as the polygon has sides. Specifically, these circular arcs \(PP_{1}\), \(P_{1}P_{2}\), \(P_{2}P_{3}\), \(P_{3}P_{4}\), \(P_{4}P_{5}\) have as their centers the points \(A\), \(B_{1}\), \(C_{1}\), \(D_{1}\), \(E_{1}\) at which the vertices \(A\), \(B\), \(C\), \(D\), \(E\) of the polygon \(\mathfrak{V}\) meet the straight line \(G\), as their radii the rays \(a\), \(b\), \(c\), \(d\), \(e\) joining the point \(P\) to the vertices \(A\), \(B\), \(C\), \(D\), \(E\) of the polygon, and as their central angles the exterior angles \(A\), \(B\), \(C\), \(D\), \(E\) supplementary to the angles of the polygon at those vertices. The line \(PP_{1}P_{2}P_{3}P_{4}P_{5}\) and the three straight lines \(AP\), \(AA_{1}\), and \(A_{1}P_{5}\) bound a figure \(APP_{1}P_{2}P_{3}P_{4}P_{5}A_{1}\), which can be taken as made up of the following parts: 1) a series of triangles \(AP_{1}B_{1}\), \(B_{1}P_{2}C_{1}\), \(\ldots\), \(E_{1}P_{5}A_{1}\), equal respectively to the triangles \(APB\), \(BPC\), \(\ldots\), \(EPA\) into which the given polygon \(\mathfrak{V}\) is divided by the rays \(a\), \(b\), \(\ldots\), \(e\), so that the sum of the areas of the former triangles equals the area of this polygon; and 2) an equal number of circular sectors, whose centers, radii, and central angles have already been specified. This figure \(APP_{1}P_{2}\ldots P_{5}A_{1}\) will henceforth be said to be ``\Sp{described by the point \(P\)}.'' If we denote it, or its area, by \(W\), it follows from what has been said that
\[W = \mathfrak{V}+\frac{1}{2}a^{2}A+\frac{1}{2}b^{2}B+\frac{1}{2}c^{2}C+\cdots = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A),\tag{63}\]
where \(A\), \(B\), \(C\), \(\ldots\) are the exterior angles of the polygon \(\mathfrak{V}\) just mentioned, expressed as numbers.

\Figs{\OneFig{II12.6}{6}}
By \Go{en-II12-s7}{§ 7} the preceding equation can be rewritten as
\[\left\{\begin{aligned} W &= \mathfrak{V}+\frac{1}{2}a_{1}^{2}A+\frac{1}{2}b_{1}^{2}B+\frac{1}{2}c_{1}^{2}C+\cdots+\frac{1}{2}s^{2}(A+B+C+\cdots),\\ &= \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A)+\frac{1}{2}s^{2}\Sigma(A), \end{aligned}\right.\tag{64}\]
where \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\), \(s\) are the rays joining a certain special point \(S\), determined by the polygon \(\mathfrak{V}\), to its vertices \(A\), \(B\), \(C\), \(\ldots\) and to the point \(P\).

\NFolio{S2}{129}If we note that by \Go{en-II12-s17}{§ 17}, Eq. (32),
\[\Sigma(A) = A+B+C+\cdots = 2\pi,\tag{65}\]
it follows from Eq. (64) that
\[W = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A)+\pi s^{2}.\tag{66}\]
Thus for the area \(w\) of the figure described by the point \(S\), for which \(s\) is equal to 0, we have
\[w = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A),\tag{67}\]
which in conjunction with (66) finally gives
\[W = w+\pi s^{2}.\tag{68}\]

Taken together, these formulas give the following theorems:

\(a\)) ``\Sp{If any convex polygon \(\mathfrak{V}\) rolls in a plane on a fixed straight line \(G\) until it has made a full turn, there is a special point \(S\) that, among all points \(P\) rigidly attached to the polygon, describes the figure \(w\) of least area. This distinguished point \(S\) is the center of gravity of the vertices of the given polygon \(\mathfrak{V}\) when the respective exterior angles of the polygon are assigned to them as coefficients.}''

\(b\)) ``\Sp{Every other point \(P\) describes a figure whose area \(W\) exceeds the area of that smallest figure \(w\) by exactly the area of the circle whose radius is the distance \(s\) of the point \(P\) from \(S\);}'' so that:

\(c\)) ``\Sp{All points \(P\) on a circle with center \(S\) describe figures \(W\) of equal area}''; and conversely: ``\Sp{All points \(P\) that describe figures \(W\) of equal area lie on a circle whose center is the center of gravity \(S\).}''

It is plain that for a regular polygon \(\mathfrak{V}\) the center of gravity \(S\) in question must coincide with the center of the polygon. In other special cases too this center of gravity \(S\) can easily be specified or constructed geometrically, as, for example, when the exterior angles of the polygon \(\mathfrak{V}\) are commensurable with one another. For triangles, quadrilaterals, etc., some interesting special theorems follow in this connection.

\Head{\SecKey{II12-s27}§ 27.}
The area of the figure \(W\) can also be represented, with the same component parts, in another form or by another figure \(\mathfrak{W}\), without having to let the polygon \(\mathfrak{V}\) \NFolio{S2}{130}roll on the straight line \(G\). Namely, the circular sectors in the figure \(W\) (Plate VII, \Go{en-fig-II12.6}{Fig. 6}) can be attached directly to the polygon \(\mathfrak{V}\) by drawing them in its exterior angles \(A\), \(B\), \(C\), \(\ldots\), as, for example, in \Go{en-fig-II12.7}{Fig. 7} on Plate VII, where the circular arcs \(\mathfrak{AA}_{1}\), \(\mathfrak{BB}_{1}\), \(\mathfrak{CC}_{1}\), \(\ldots\) are drawn from the vertices \(A\), \(B\), \(C\), \(\ldots\) with the radii \(a\), \(b\), \(c\), \(\ldots\). The figure \(\mathfrak{AA}_{1}\mathfrak{BB}_{1}\mathfrak{CC}_{1}\mathfrak{DD}_{1}\mathfrak{EE}_{1}\), or \(\mathfrak{W}\), plainly has the same area as the figure \(W\) that the point \(P\) describes as the polygon \(\mathfrak{V}\) rolls on the straight line \(G\) (Plate VII, \Go{en-fig-II12.6}{Fig. 6}). The circular sectors can be attached to the polygon \(\mathfrak{V}\) in two different ways so that they all lie in the same direction around it (according as we form the exterior angles of the polygon by extending its sides in one direction or the other). This gives two different figures \(\mathfrak{W}\) and \(\mathfrak{W}_{1}\), which must, however, have equal areas.

\Figs{\OneFig{II12.7}{7}}
It is clear, then, that the formulas and theorems developed above (\Go{en-II12-s26}{§ 26}) for the figures \(W\) and \(w\) must apply in just the same way to the figures \(\mathfrak{W}\) and \(\mathfrak{w}\), where \(\mathfrak{w}\) corresponds to the center of gravity \(S\) and has the same area as \(w\). Thus we have
\[\mathfrak{W}-\mathfrak{V} = \mathfrak{W}_{1}-\mathfrak{V} = \frac{1}{2}\Sigma(a_{1}^{2}A)+\pi s^{2},\tag{69}\]
\[\mathfrak{w}-\mathfrak{V} = \mathfrak{w}_{1}-\mathfrak{V} = \frac{1}{2}\Sigma(a_{1}^{2}A),\tag{70}\]
\[\mathfrak{W}-\mathfrak{w} = \mathfrak{W}_{1}-\mathfrak{w}_{1} = \pi s^{2},\tag{71}\]
and from these equations we get the following theorems:

\(a\)) ``\Sp{If we draw rays \(a\), \(b\), \(c\), \(\ldots\) from the vertices \(A\), \(B\), \(C\), \(\ldots\) of any convex polygon \(\mathfrak{V}\) to any point \(P\) in its plane, and with these as radii draw circular sectors in the respective exterior angles \(A\), \(B\), \(C\), \(\ldots\) of the polygon \(\mathfrak{V}\), the sum (\(\mathfrak{W}-\mathfrak{V}\)) of the areas of these circular sectors is a minimum (\(\mathfrak{w}-\mathfrak{V}\)) when the point \(P\) coincides with the point \(S\) that is the center of gravity of the vertices of the polygon \(\mathfrak{V}\) with coefficients proportional to the respective exterior angles.}''

\(b\)) ``\Sp{For any other point \(P\), the sum (\(\mathfrak{W}-\mathfrak{V}\)) of the areas of the circular sectors exceeds the sum (\(\mathfrak{w}-\mathfrak{V}\)) corresponding to the center of gravity \(S\) by the area \(\pi s^{2}\) of the circle whose radius is the distance \(s\) of the point \(P\) from \(S\).}''

\(c\)) ``\Sp{To points \(P\) on a circle whose center is \(S\) there correspond equal sums (\(\mathfrak{W}-\mathfrak{V}\)) of the areas of the circular sectors},'' and conversely: ``\Sp{all points \(P\) for which the sum of the areas of the circular sectors is the same lie on one and the same circle whose center is \(S\).}''

\NFolio{S2}{131}\Head{\SecKey{II12-s28}§ 28.}
If we let the polygon \(\mathfrak{V}\) considered so far pass into a curve \(\mathfrak{V}\), as above in \Go{en-II12-s20}{§ 20}, then the equations and theorems established in \Go{en-II12-s26}{§ 26} and \Go{en-II12-s27}{§ 27} must still hold in this limiting case. But the other figures \(W\) and \(\mathfrak{W}\) considered along with it also take on different shapes, and the center of gravity \(S\) described there takes on a characteristic property. The following changes occur:

1) If the closed convex curve \(\mathfrak{V}\) rolls on the straight line \(G\) (Plate VII, \Go{en-fig-II12.6}{Fig. 6}), then the line \(PP_{1}\ldots P_{n}\) described by each point \(P\) rigidly attached to the curve \(\mathfrak{V}\), which was formerly made up of circular arcs, is now a definite curve \(PP_{n}\) (or consists of infinitely many infinitely small circular arcs). The figure \(W\) described by the point \(P\) is the quadrilateral \(APP_{n}A_{1}\) bounded by the curve \(PP_{n}\) and the three straight lines \(AP\), \(P_{n}A_{1}\), and \(AA_{1}\). As before, the first two straight lines \(AP\) and \(A_{1}P_{n}\) are equal and parallel, and the third, \(AA_{1}\), is equal to the perimeter of the rolling curve \(\mathfrak{V}\).

2) From the construction of the figure \(\mathfrak{W}\) described in \Go{en-II12-s27}{§ 27} and shown in \Go{en-fig-II12.7}{Fig. 7} on Plate VII, it follows readily that in the present case its perimeter passes into a definite curve \(\mathfrak{W}\). For since the exterior angles and the sides of the polygon \(\mathfrak{V}\) all become infinitesimal in this case, and the latter pass into the tangents to the curve \(\mathfrak{V}\), the circular arcs \(\mathfrak{AA}_{1}\), \(\mathfrak{BB}_{1}\), \(\mathfrak{CC}_{1}\), \(\ldots\) and the segments \(\mathfrak{A}_{1}\mathfrak{B}\), \(\mathfrak{B}_{1}\mathfrak{C}\), \(\mathfrak{C}_{1}\mathfrak{D}\), \(\ldots\) all become infinitesimal as well. Hence any three successive points, such as \(\mathfrak{A}\), \(\mathfrak{A}_{1}\), and \(\mathfrak{B}\), must lie infinitesimally close to one another, so that the curve \(\mathfrak{W}\) can simply be taken as the locus of the points \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\). That is, if on each tangent \(A\mathfrak{A}\) to the given curve \(\mathfrak{V}\) we lay off the ray \(AP\) equal to \(a\) corresponding to its point of contact \(A\), so that \(A\mathfrak{A}\) is taken equal to \(a\), then the locus of the endpoint \(\mathfrak{A}\) of the tangent is a definite curve \(\mathfrak{W}\), which represents the figure \(\mathfrak{W}\) considered earlier. But the ray \(a\) can be laid off from the point of contact \(A\) in either of two opposite directions along the tangent \(A\mathfrak{A}\). The procedure described thus gives two figures \(\mathfrak{W}\) and \(\mathfrak{W}_{1}\), which in general differ in shape but always have equal areas, so that we always have
\[\mathfrak{W} = \mathfrak{W}_{1}.\]

3) Since the special point \(S\) for the polygon \(\mathfrak{V}\) is determined by its exterior angles \(A\), \(B\), \(C\), \(\ldots\) (\Go{en-II12-s26}{§ 26}), but for the curve \(\mathfrak{V}\) these angles---now infinitesimal---are proportional to the respective curvatures of the curve, or to the reciprocals of the respective radii of curvature (\Go{en-II12-s21}{§ 21}), it follows ``\Sp{that in} \NFolio{S2}{132}\Sp{the present case the special point \(S\) is the same point that we called above} (\Go{en-II12-s22}{§ 22}) \Sp{the center of gravity of curvature of the curve \(\mathfrak{V}\).}''

Although the angles \(A\), \(B\), \(C\), \(\ldots\) all become infinitesimal individually here, their sum plainly remains the same as before (\Go{en-II12-s26}{§ 26}, Eq. (65)), so that \(\Sigma(A)\) is equal to \(2\pi\); and the expression \(\frac{1}{2}s^{2}\Sigma(A)\) also retains its former value, equal to \(\pi s^{2}\). Thus the very same equations as above (\Go{en-II12-s26}{§ 26} and \Go{en-II12-s27}{§ 27}) hold for the figures \(\mathfrak{V}\), \(\mathfrak{W}\), \(W\) just described, namely
\[W = \mathfrak{W} = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A),\tag{72}\]
\[W = \mathfrak{W} = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A)+\pi s^{2},\tag{73}\]
\[w = \mathfrak{w} = \mathfrak{V}+\frac{1}{2}\Sigma(a_{1}^{2}A),\tag{74}\]
\[W = \mathfrak{W} = w+\pi s^{2} = \mathfrak{w}+\pi s^{2},\tag{75}\]
\[\mathfrak{W} = \mathfrak{W}_{1} \text{ and } \mathfrak{w} = \mathfrak{w}_{1},\tag{76}\]
\[(\mathfrak{W}-\mathfrak{V}) = (\mathfrak{W}_{1}-\mathfrak{V}) = (\mathfrak{w}-\mathfrak{V})+\pi s^{2} = (\mathfrak{w}_{1}-\mathfrak{V})+\pi s^{2}.\tag{77}\]

Comparing these formulas with those in \Go{en-II12-s23}{§ 23}---using the same curve \(\mathfrak{V}\) throughout and noting that for infinitesimal angles
\[\sin 2A = 2\sin A = 2A,\]
and hence
\[\Sigma(a^{2}\sin 2A) = 2\Sigma(a^{2}A)\]
---leads to the following interesting result:
\[W = \mathfrak{W} = 2V \text{ and } \mathfrak{w} = w = 2v.\tag{78}\]

All these formulas give us the following theorems:

\(a\)) ``\Sp{If any closed and everywhere convex curve \(\mathfrak{V}\) rolls in its plane on a fixed straight line \(G\) until it has made a full turn, every point \(P\) conceived as rigidly attached to it describes a figure \(W\) (a quadrilateral with straight and curved sides) whose area depends on the position of the point \(P\). The figure described by the center of gravity of curvature \(S\) of the given curve \(\mathfrak{V}\) has the least area \(w\) of all. For any other point \(P\), the area of the figure \(W\) it describes exceeds this minimum \(w\) by the area \(\pi s^{2}\) of the circle whose radius is the distance \(s\) of the point \(P\) from the center of gravity of curvature \(S\)} (75). \Sp{Thus all points \(P\) on a circle drawn about the center of gravity \(S\) describe figures \(W\) of equal area}''; and conversely.

\(b\)) ``\Sp{If from any point \(P\) in the plane of any closed convex curve \(\mathfrak{V}\) we draw rays \(a\), \(b\), \(c\), \(\ldots\)} \NFolio{S2}{133}\Sp{to all the points \(A\), \(B\), \(C\), \(\ldots\) of the curve, and at each point lay off the corresponding ray along the tangent to the curve (in the same direction throughout), then the endpoints \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) of the tangents form a closed curve \(\mathfrak{W}\). Of all the curves \(\mathfrak{W}\) that can be generated in this way, the one corresponding to the center of gravity of curvature \(S\) of the given curve has the least area \(\mathfrak{w}\). For any other point \(P\), the resulting curve has an area \(\mathfrak{W}\) exceeding that minimum \(\mathfrak{w}\) by the area \(\pi s^{2}\) of the circle whose radius is the distance \(s\) of the point \(P\) from the center of gravity \(S\). Thus to points \(P\) on a circle drawn about \(S\) (as center) there correspond curves \(\mathfrak{W}\) of equal area;}'' and conversely. Further: ``\Sp{According as the rays \(a\), \(b\), \(c\), \(\ldots\) are laid off in one direction or the other along the tangents to the curve \(\mathfrak{V}\), we get, for the same point \(P\) (\(S\)), two different curves \(\mathfrak{W}\) and \(\mathfrak{W}_{1}\) (\(\mathfrak{w}\) and \(\mathfrak{w}_{1}\)), which have equal areas, however} (76).'' And further: ``\Sp{The regions (\(\mathfrak{W}-\mathfrak{V}\)), (\(\mathfrak{W}_{1}-\mathfrak{V}\)) enclosed between the curves \(\mathfrak{V}\) and \(\mathfrak{W}\), and between \(\mathfrak{V}\) and \(\mathfrak{W}_{1}\), are equal to one another for every point \(P\) and remain constant for all points \(P\) at the same distance \(s\) from the center of gravity of curvature \(S\). These regions have their least areas (\(\mathfrak{w}-\mathfrak{V}\), \(\mathfrak{w}_{1}-\mathfrak{V}\)) when they correspond to the point \(S\); for every other point \(P\) they exceed that minimum (\(\mathfrak{w}-\mathfrak{V}\)) by the area \(\pi s^{2}\) of the circle whose radius is the distance \(PS\) equal to \(s\)} (77).''

\(c\)) ``\Sp{If we consider the same curve \(\mathfrak{V}\) and the same point \(P\) in the two preceding theorems \(a\)) and \(b\)), the figure \(W\) described by the point \(P\) according to theorem \(a\)) always has the same area as the figure \(\mathfrak{W}\) or \(\mathfrak{W}_{1}\) corresponding to that point in theorem \(b\)), so that we always have}
\[W = \mathfrak{W} = \mathfrak{W}_{1}.\text{“}.\]
'' And further:

\(d\)) ``\Sp{Either of the two figures, \(W\) or \(\mathfrak{W}\), has exactly twice the area of the pedal curve \(V\) corresponding to the same point \(P\) with respect to the same given curve \(\mathfrak{V}\)} (78).'' Or, in more detail:

\(\alpha\)) ``\Sp{If the given curve \(\mathfrak{V}\) rolls on a fixed straight line \(G\), every point \(P\) conceived as rigidly attached to it describes a figure \(W\) whose area is exactly twice that of the pedal curve \(V\) corresponding to the same point \(P\) with respect to the same given curve \(\mathfrak{V}\)}''; and:

\NFolio{S2}{134}\(\beta\)) ``\Sp{If a variable isosceles triangle \(PA\mathfrak{A}\) moves so that its apex \(A\) goes around the given curve \(\mathfrak{V}\) and one leg \(A\mathfrak{A}\) is always tangent to that curve \(\mathfrak{V}\) at the apex \(A\), while the vertex opposite the leg \(A\mathfrak{A}\) remains fixed at one and the same point \(P\), then the third vertex \(\mathfrak{A}\) of the triangle and the foot \(A_{1}\) of the perpendicular dropped from the fixed vertex \(P\) to the leg \(A\mathfrak{A}\) describe two curves \(\mathfrak{W}\) and \(V\), of which the first, \(\mathfrak{W}\), always has twice the area of the second, \(V\).}''

\Head{\SecKey{II12-s29}\HeadMark{II12-h3600}{§ 29. Special Cases}§ 29.\NL Special Cases.}
The preceding results are general: the given curve \(\mathfrak{V}\) is quite arbitrary apart from the condition that it be closed and everywhere convex, so that its equation, for example, may be algebraic or transcendental. Nor do the equations of the generated curves \(V\), \(W\), \(\mathfrak{W}\), and \(\mathfrak{W}_{1}\) enter, though these, as is easy to see, may differ greatly both from the equation of the given curve \(\mathfrak{V}\) and from one another. Among others, these results include the following very special theorems:

\Head{\HeadMark{II12-h3602}{α. When the Given Curve V Is a Circle}\(\alpha\). When the Given Curve \(\mathfrak{V}\) Is a Circle.}
If the circle \(\mathfrak{V}\), whose radius is equal to \(r\), rolls on the fixed straight line \(G\), every point \(P\) attached to it describes an ordinary cycloid \(W\)---a common, elongated, or shortened cycloid, according as \(P\) lies on, inside, or outside the circle, respectively---and by \Go{en-II12-s28}{§ 28}, Eq. (78), and \Go{en-II12-s24}{§ 24}, Eq. (50),
\[W = 2\pi r^{2}+\pi s^{2},\tag{79}\]
that is, ``\Sp{the area of any ordinary cycloid \(W\) is equal to the sum of twice the area of the generating circle \(\mathfrak{V}\) and the area of the circle concentric with it that passes through the describing point \(P\).}''

If in particular \(s\) is equal to \(r\), or the describing point \(P\) lies on the circle \(\mathfrak{V}\), then, denoting the area in this case by \(W^{1}\), we have
\[W^{1} = 3\pi r^{2},\tag{80}\]
that is, ``\Sp{the area of the common cycloid is three times the area of the generating circle;}'' a theorem that is generally known.

\NFolio{S2}{135}Further, if \(s\) is equal to \(0\), that is, if \(P\) coincides with the center \(S\) of the circle \(\mathfrak{V}\), then
\[w = 2\pi r^{2}. \tag{81}\]
This is also clear from the fact that in this case \(w\) is a rectangle whose sides are equal to the radius \(r\) and the circumference \(2\pi r\), respectively, of the generating circle \(\mathfrak{V}\).

Corresponding to these three cases we have (\Go{en-II12-s28}{§ 28})
\[\mathfrak{W} = 2\pi r^{2}+\pi s^{2}, \tag{82}\]
\[\mathfrak{W}^{1} = 3\pi r^{2}, \tag{83}\]
\[\mathfrak{w} = 2\pi r^{2}, \tag{84}\]
that is, ``\Sp{The same area as the cycloid \(W\) corresponding to the point \(P\) is enclosed by the curve \(\mathfrak{W}\) that is the locus of the endpoint \(\mathfrak{A}\) of all tangents \(A\mathfrak{A}\) to the generating circle \(\mathfrak{V}\) when, on each tangent, the ray \(PA\) equal to \(a\) from its point of contact \(A\) to the fixed pole \(P\) is laid off.}''

The curve \(\mathfrak{w}\) here is a circle concentric with the given circle \(\mathfrak{V}\), and its radius is equal to \(r\sqrt{2}\), as is easy to see.

Here we can also give exactly the areas of the rings between the curve \(\mathfrak{W}\) and the circle \(\mathfrak{V}\), namely
\[\mathfrak{W}-\mathfrak{V} = \pi r^{2}+\pi s^{2}; \quad \mathfrak{W}^{1}-\mathfrak{V} = 2\pi r^{2}; \quad \mathfrak{w}-\mathfrak{V} = \pi r^{2}. \tag{85}\]
In the second case, \(\mathfrak{W}^{1}-\mathfrak{V}\), there is no ring properly speaking, but a crescent-shaped region (a lune) whose tips, however, meet at the point \(P\).

\Sp{Note.} In the shortened cycloid, if, for example, the point \(P\) lies on the diameter of the circle \(\mathfrak{V}\) through the initial point of contact \(A\) and above both the circle and the base \(G\), as in \Go{en-fig-II12.8}{Fig. 8} on Plate VIII, a loop \(QQ_{1}\) forms as the cycloid crosses itself at the point \(Q\). Its area, that is, \(W\), then consists of the two regions
\[APQP_{1}A_{1}A+QRQ_{1}TQ,\]
or of the three pieces
\[APRA+A_{1}TP_{1}A_{1}+RQ_{1}TR.\]

\Figs{\OneFig{II12.8}{8}}
In all analogous cases, whatever the curve \(\mathfrak{V}\) may be, the area of the figure \(W\) is to be found in the same way.

If we draw the straight line \(PP_{1}\), which touches the cycloid at the points \(P\) and \(P_{1}\), we get the arbelos \(PQP_{1}P\), whose area always differs from that of the loop \(QRQ_{1}TQ\) by an amount that is easy to give. Namely, this difference is always equal to the difference between the rectangle \NFolio{S2}{136}\(APP_{1}A_{1}A\) and the figure \(W\). Or, if we set
\[BP = x, \text{ so } s = r+x,\]
then
\[\begin{gathered} \text{arbelos}(PQP_{1}P)-\text{loop}(QRQ_{1}TQ) = APP_{1}A_{1}A-W \\ = \pi(2rs-s^{2}) = \pi(r^{2}-x^{2}), \end{gathered}\]
that is, ``\Sp{the difference between the area of the arbelos \(PQP_{1}\) and that of the loop \(QQ_{1}\) is also equal to the difference between the area of the rolling circle and the area of the circle whose radius \(x\) is equal to \(s-r\).}''

Thus if \(x\) is equal to \(r\), that is, if \(s\) is equal to \(2r\), we also have
\[PQP_{1} = QRQ_{1}TQ,\]
or: the arbelos has exactly the same area as the loop.

\Head{\HeadMark{II12-h3613}{β. When the Given Curve V Is an Ellipse}\(\beta\). When the Given Curve \(\mathfrak{V}\) Is an Ellipse.}
From \Go{en-II12-s28}{§ 28}, Eq. (78), and \Go{en-II12-s24}{§ 24}, Eq. (55), it follows that
\[W = \pi(a^{2}+b^{2}+s^{2}), \tag{86}\]
that is, ``\Sp{if an ellipse \(\mathfrak{V}\) rolls in its plane on the fixed straight line \(G\) until it has made a full turn, every point \(P\) rigidly attached to it describes a figure \(W\) whose area is equal to the sum of the areas of three circles whose radii are, respectively, the semi-axes \(a\) and \(b\) of the ellipse and the distance \(s\) of the point \(P\) from its center \(S\).}''

If in particular the describing point \(P^{1}\) lies on the circle concentric with the ellipse and passing through its foci, so that \(s^{2}\) is equal to \(a^{2}-b^{2}\), then
\[W^{1} = 2\pi a^{2}, \tag{87}\]
that is, ``\Sp{the area of the figure \(W^{1}\) described by the point \(P^{1}\) is exactly twice the area of the circle whose diameter is the major axis \(2a\) of the ellipse \(\mathfrak{V}\).}''

To the center \(S\) of the ellipse there corresponds
\[w = \pi(a^{2}+b^{2}) = 2\pi g^{2}, \tag{88}\]
that is, ``\Sp{the figure described by the center \(S\) of the ellipse has an area \(w\) equal to the sum of the areas of two circles whose diameters are the axes of the ellipse \(\mathfrak{V}\); or twice the area of the circle whose diameter is one of the equal conjugate diameters of the ellipse} (\Go{en-II12-s24}{§ 24}, B).

The preceding three formulas (86), (87), and (88) also give the areas of the corresponding curves \(\mathfrak{W}\), \(\mathfrak{W}^{1}\), \(\mathfrak{w}\), respectively, just as above for the circle (\(\alpha\)). For the regions or rings between these curves and \NFolio{S2}{137}the ellipse \(\mathfrak{V}\), we have
\[\left\{\begin{aligned} \mathfrak{W}-\mathfrak{V} &= \pi(a^{2}+b^{2}-ab+s^{2}), \\ \mathfrak{W}^{1}-\mathfrak{V} &= a\pi(2a-b), \\ \mathfrak{w}-\mathfrak{V} &= \pi(a^{2}+b^{2}-ab). \end{aligned}\right. \tag{89}\]

\Head{\SecKey{II12-s30}\HeadMark{II12-h3618}{B. When a Figure V Rolls on Another Fixed Figure U. § 30}B. When a Figure \(\mathfrak{V}\) Rolls on Another Fixed Figure \(\mathfrak{U}\).\NL § 30.}
Suppose an arbitrary convex polygon \(\mathfrak{V}\) in a plane, for example \(ABCD\) (Plate VIII, \Go{en-fig-II12.9}{Fig. 9}), rolls on the outside of another fixed convex polygon \(\mathfrak{U}\) equal to \(\mathfrak{D}_{1}\mathfrak{ABCDA}_{1}\) (which may be merely a broken line made up of straight segments), with which it has equal sides in sequence, each pair of equal sides coming to lie on one another, until it again rests on the base \(\mathfrak{U}\) on the same side (\(DA\)) as at first, for example until it reaches the position \(A_{1}B_{1}C_{1}D_{1}\) (equal to \(ABCD\)). Then every point \(P\) rigidly attached to the rolling polygon \(\mathfrak{V}\) describes a figure
\[W = PP_{1}P_{2}P_{3}P_{4}\mathfrak{A}_{1}\mathfrak{DCBA}P.\]
This figure (as above in \Go{en-II12-s26}{§ 26}) is made up of as many triangles and as many circular sectors as the rolling polygon \(\mathfrak{V}\) has vertices. The triangles are equal respectively to those into which the polygon \(\mathfrak{V}\) is divided by the rays \(a\), \(b\), \(c\), \(d\) drawn from its vertices \(A\), \(B\), \(C\), \(D\) to the point \(P\); thus the sum of their areas equals the area of this polygon \(\mathfrak{V}\). The circular sectors have as their radii the same rays \(a\), \(b\), \(c\), \(d\), as their centers the vertices \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\) of the polygon \(\mathfrak{U}\), and as their central angles the sums of the corresponding exterior angles of the two polygons \(\mathfrak{V}\) and \(\mathfrak{U}\). So if, as before, the exterior angles of the polygon \(\mathfrak{V}\) are denoted by \(A\), \(B\), \(C\), \(\ldots\), and those of the polygon \(\mathfrak{U}\) by \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\), what we have said gives
\[\left\{\begin{aligned} W &= \mathfrak{V}+\frac{1}{2}a^{2}(A+\mathfrak{A})+\frac{1}{2}b^{2}(B+\mathfrak{B})+\frac{1}{2}c^{2}(C+\mathfrak{C})+\cdots \\ &= \mathfrak{V}+\frac{1}{2}\Sigma[a^{2}(A+\mathfrak{A})]. \end{aligned}\right. \tag{90}\]

\Figs{\OneFig{II12.9}{9}}
The agreement of this equation with Eq. (63) above in \Go{en-II12-s26}{§ 26} shows at once that analogous laws hold in the present case. Namely, let \(\mathfrak{S}\) denote the center of gravity of the vertices \(A\), \(B\), \(C\), \(\ldots\) of the polygon \(\mathfrak{V}\) when they are assigned the coefficients \((A+\mathfrak{A})\), \((B+\mathfrak{B})\), \((C+\mathfrak{C})\), \(\ldots\), and let \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\) and \(\mathfrak{s}\) denote its distances from the vertices \(A\), \(B\), \(C\), \(\ldots\) of the polygon \(\mathfrak{V}\) and from the point \(P\), respectively. Then the preceding equation (90) can be rewritten as follows (\Go{en-II12-s7}{§ 7} and \Go{en-II12-s26}{§ 26}):
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}\Sigma(A+\mathfrak{A}). \tag{91}\]
\NFolio{S2}{138}Or, since by \Go{en-II12-s26}{§ 26}, Eq. (65),
\[\Sigma(A) = 2\pi,\]
we have, if we set
\[\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\cdots = \mathfrak{q},\]
the equation
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}), \tag{92}\]
where in \Go{en-fig-II12.9}{Fig. 9}, \(\mathfrak{q}\) equals the angle \(\mathfrak{MQN}\) at which the perpendiculars \(\mathfrak{MQ}\) and \(\mathfrak{NQ}\) erected on the first and last sides (\(\mathfrak{D}_{1}\mathfrak{A}\) and \(\mathfrak{DA}_{1}\)) of \(\mathfrak{U}\) intersect.

For the figure \(w\) described by the center of gravity \(\mathfrak{S}\), we accordingly have
\[w = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})], \tag{93}\]
and hence also
\[W = w+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}). \tag{94}\]
This equation gives the following theorem:

``\Sp{If in a plane an arbitrary convex polygon \(\mathfrak{V}\) rolls on the outside of an arbitrary fixed convex polygon \(\mathfrak{U}\) with which it has correspondingly equal sides, until it again rests on it on its initial side, then every point \(P\) rigidly attached to it describes a figure \(W\) whose area attains a minimum equal to \(w\) when the describing point \(P\) coincides with the center of gravity \(\mathfrak{S}\) of the vertices of the polygon \(\mathfrak{V}\), with the sums of the corresponding exterior angles of the two polygons \(\mathfrak{V}\) and \(\mathfrak{U}\) assigned to them as coefficients. All points \(P\) equidistant from this center of gravity \(\mathfrak{S}\) describe figures \(W\) of equal area},'' and conversely; ``\Sp{and for every point \(P\) the area \(W\) exceeds that minimum \(w\) by exactly the area of the circular sector whose radius is the distance \(\mathfrak{s}\) between \(P\) and \(\mathfrak{S}\) and whose central angle is the sum \((2\pi+\mathfrak{q})\) of all those exterior angles.}''

\Head{\SecKey{II12-s31}§ 31.}
Chiefly for the sake of later considerations, we may add the following remarks on what precedes:

It is clear that the center of gravity \(\mathfrak{S}\) can be found directly or in the following way. Find two centers of gravity \(S\) and \(S_{1}\) for the vertices \(A\), \(B\), \(C\), \(\ldots\) of the polygon \(\mathfrak{V}\), taking as the corresponding coefficients for the first, \(S\), the exterior angles of the polygon \(\mathfrak{V}\) itself, and for the second, \(S_{1}\), the respective exterior angles \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) of the polygon \(\mathfrak{U}\). \NFolio{S2}{139}If we then take on the straight line \(SS_{1}\) the point \(\mathfrak{S}\) that divides it so that
\[S\mathfrak{S}:S_{1}\mathfrak{S} = \mathfrak{q}:2\pi, \tag{95}\]
this is plainly the required center of gravity \(\mathfrak{S}\). --- If in particular the exterior angles of each polygon are all equal to one another, then the three points \(S\), \(S_{1}\), and \(\mathfrak{S}\) coincide. But the same can happen under other conditions as well.

Further, the area of the figure \(W\) can be represented in another form, namely by two figures \(\mathfrak{W}\) and \(\mathfrak{T}\). For if we split the expression above for \(W\) as follows (90):
\[W = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A)+\frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \mathfrak{W}+\mathfrak{T}, \tag{96}\]
and set separately
\[\mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A) = \mathfrak{W}; \quad \frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \mathfrak{T}, \tag{97}\]
then we can take \(\mathfrak{W}\) to be the same figure that was already constructed above (\Go{en-II12-s27}{§ 27}). But \(\mathfrak{T}\) is to be the figure made up of all the circular sectors drawn in the exterior angles \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) of the polygon \(\mathfrak{U}\) with the rays \(a\), \(b\), \(c\), \(\ldots\) as radii, on the condition that all the sectors lie in the same direction, which, as with \(\mathfrak{W}\), can be done in two different ways.

The principal relations for the area of the figure \(\mathfrak{W}\) were established in the place cited: it attains a minimum equal to \(\mathfrak{w}\) when the figure corresponds to the center of gravity \(S\); for any other point \(P\),
\[\mathfrak{W} = \mathfrak{w}+\pi s^{2}, \tag{98}\]
where \(s\) denotes the distance of the point \(P\) from \(S\).

If we consider the figure \(\mathfrak{T}\) on its own, it follows in the same way that its area attains a minimum equal to \(\mathfrak{t}\) when the figure corresponds to the center of gravity \(S_{1}\) mentioned above, and that for every other point \(P\),
\[\mathfrak{T} = \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{99}\]
where \(s_{1}\) is equal to \(PS_{1}\) and \(\mathfrak{q}\) to \(\mathfrak{A}+\mathfrak{B}+\mathfrak{C}+\cdots\) (\Go{en-II12-s30}{§ 30}).

Thus by Eq. (96) we have
\[W = \mathfrak{W}+\mathfrak{T} = \mathfrak{w}+\pi s^{2}+\mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}. \tag{100}\]
Formula (99) gives the following theorem:

``\Sp{The area of the figure \(\mathfrak{T}\) attains a minimum equal to \(\mathfrak{t}\) when the figure corresponds to the center of gravity \(S_{1}\); to any points \(P\) equidistant from the center of gravity \(S_{1}\) there correspond figures \(\mathfrak{T}\) of equal area},'' and conversely; ``\Sp{and in each case the area exceeds that minimum \(\mathfrak{t}\) by exactly the area of the circular sector whose radius is the distance} \NFolio{S2}{140}\Sp{\(s_{1}\) of the points \(P\) from \(S_{1}\) and whose central angle is the constant angle \(\mathfrak{q}\).}''

\Head{\SecKey{II12-s32}§ 32.}
If all the assumptions about the polygons \(\mathfrak{V}\) and \(\mathfrak{U}\) remain the same as above (\Go{en-II12-s30}{§ 30}), except that \(\mathfrak{V}\) is now to roll on the inner, concave side of \(\mathfrak{U}\) rather than on the outside, then in general there are three cases to distinguish:

\(\alpha\)) The exterior angles \(A\), \(B\), \(C\), \(\ldots\) of the polygon \(\mathfrak{V}\) are all greater than the corresponding exterior angles \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) of \(\mathfrak{U}\); or:

\(\beta\)) the former are all smaller than the latter; or, finally,

\(\gamma\)) some of the exterior angles \(A\), \(B\), \(C\), \(\ldots\) of \(\mathfrak{V}\) are smaller and some greater (or some, if you like, even equal) than the exterior angles \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\) of \(\mathfrak{U}\).

In the first case --- the easiest to present and the one that agrees most closely with the earlier case, so that it alone will be considered here --- each point \(P\) rigidly attached to the polygon \(\mathfrak{V}\) traces a figure \(W\) which, just as above, consists of triangles whose sum equals \(\mathfrak{V}\) and circular sectors whose radii are \(a\), \(b\), \(c\), \(\ldots\) but whose central angles are \(A-\mathfrak{A}\), \(B-\mathfrak{B}\), \(C-\mathfrak{C}\), \(\ldots\); so that here
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a^{2}(A-\mathfrak{A})] = \mathfrak{V}+\frac{1}{2}\Sigma(a^{2}A)-\frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \mathfrak{W}-\mathfrak{T}, \tag{101}\]
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A-\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}(2\pi-\mathfrak{q}), \tag{102}\]
\[w = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A-\mathfrak{A})], \tag{103}\]
\[W = w+\frac{1}{2}\mathfrak{s}^{2}(2\pi-\mathfrak{q}), \tag{104}\]
\[\left\{\begin{aligned} \mathfrak{W} &= \mathfrak{w}+\pi s^{2}, \\ \mathfrak{T} &= \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \end{aligned}\right. \tag{105}\]
\[W = \mathfrak{w}+\pi s^{2}-\mathfrak{t}-\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{106}\]
where \(w\) and the rays \(a_{1}\) (that is, \(a_{1}\), \(b_{1}\), \(c_{1}\), \(\ldots\)) refer to the point \(\mathfrak{S}\), while \(\mathfrak{w}\) and \(s\), \(\mathfrak{t}\) and \(s_{1}\) refer to the points \(S\), \(S_{1}\), and the three points \(S\), \(S_{1}\), and \(\mathfrak{S}\) are the centers of gravity of the vertices \(A\), \(B\), \(C\), \(\ldots\) of the polygon \(\mathfrak{V}\) when these vertices are assigned as coefficients, respectively, the angles 1) \(A\), \(B\), \(C\), \(\ldots\), 2) \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\), and 3) \(A-\mathfrak{A}\), \(B-\mathfrak{B}\), \(C-\mathfrak{C}\), \(\ldots\). --- The present center of gravity \(\mathfrak{S}\) is thus in general essentially different from the one of the same name above (\Go{en-II12-s30}{§ 30}). The preceding equations also yield theorems analogous to those found there.

\Head{\SecKey{II12-s33}§ 33.}
If we let the polygons \(\mathfrak{V}\) and \(\mathfrak{U}\) on which the preceding consideration was based pass into curves \(\mathfrak{V}\) and \(\mathfrak{U}\), stipulating for now that \(\mathfrak{V}\) be closed and continuously convex, while \(\mathfrak{U}\) need be continuously convex only along the arc \(\mathfrak{AA}_{1}\) \NFolio{S2}{141}(Plate VIII, \Go{en-fig-II12.10}{Fig. 10}), as far as the former rolls on it, then the above equations obviously remain valid in the present case as well, so that for these curves too we have at once (\Go{en-II12-s30}{§ 30} and \Go{en-II12-s31}{§ 31})
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a^{2}(A+\mathfrak{A})] = \mathfrak{W}+\mathfrak{T}, \tag{107}\]
\[W = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})]+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}), \tag{108}\]
\[w = \mathfrak{V}+\frac{1}{2}\Sigma[a_{1}^{2}(A+\mathfrak{A})], \tag{109}\]
\[W = w+\frac{1}{2}\mathfrak{s}^{2}(2\pi+\mathfrak{q}), \tag{110}\]
\[\left\{\begin{aligned} \mathfrak{W} &= \mathfrak{w}+\pi s^{2}, \\ \mathfrak{T} &= \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \end{aligned}\right. \tag{111}\]
\[W = \mathfrak{w}+\pi s^{2}+\mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}. \tag{112}\]

\Figs{\OneFig{II12.10}{10}}
The path of each point \(P\) attached to the curve \(\mathfrak{V}\) --- which previously consisted of a succession of circular arcs --- is here a curve \(PP_{1}\), so that the figure \(W\) traced by \(P\) is bounded by two equal straight lines \(P\mathfrak{A}\), \(P_{1}\mathfrak{A}_{1}\) and two curves \(PP_{1}\), \(\mathfrak{AA}_{1}\). The latter is the base common to all the figures \(W\) and is equal in length to the perimeter of the curve \(\mathfrak{V}\).

The special point \(\mathfrak{S}\) to which the figure \(w\) of least area corresponds retains its earlier property: it is the center of gravity of the curve \(\mathfrak{V}\) when its individual points are assigned coefficients proportional to the sums of the infinitesimal angles that the curves \(\mathfrak{V}\) and \(\mathfrak{U}\) make with the tangent at corresponding points, or to the sums of the corresponding curvatures of the two curves (cf. \Go{en-II12-s28}{§ 28} and \Go{en-II12-s30}{§ 30}). Or, following \Go{en-II12-s31}{§ 31}, the point \(\mathfrak{S}\) can be found as follows. Of the two points \(S\) and \(S_{1}\) used there, the first, \(S\), is here the center of gravity of curvature of the curve \(\mathfrak{V}\) (\Go{en-II12-s22}{§ 22}); the other, \(S_{1}\), is the center of gravity of the same curve when its individual points are given coefficients inversely proportional to the radii of curvature of the base \(\mathfrak{U}\) at the corresponding points. The point \(\mathfrak{S}\) is then the center of gravity of the points \(S\) and \(S_{1}\) when they are assigned the coefficients \(2\pi\) and \(\mathfrak{q}\) respectively, so that \(\mathfrak{S}\) is found, as before, from the equation
\[S\mathfrak{S}:S_{1}\mathfrak{S} = \mathfrak{q}:2\pi,\]
where \(\mathfrak{q}\) is now the angle at which the normals \(\mathfrak{AQ}\), \(\mathfrak{A}_{1}\mathfrak{Q}\) to the base \(\mathfrak{U}\) at the endpoints of the arc traversed by \(\mathfrak{V}\) intersect (\Go{en-II12-s30}{§ 30}).

The figure \(\mathfrak{W}\) is the same one already described in more detail in \Go{en-II12-s28}{§ 28}. By \Go{en-II12-s31}{§ 31}, the figure \(\mathfrak{T}\) is formed by laying off the variable ray \(PA\) of length \(a\) (that is, each straight line from the fixed pole \(P\) to any point \(A\) on the curve \(\mathfrak{V}\)) along the tangent \(\mathfrak{AP}\) at the \NFolio{S2}{142}corresponding point \(\mathfrak{A}\) of the base \(\mathfrak{U}\), with a fixed choice of direction, so that \(\mathfrak{AP}\) is taken equal to \(a\). This finite piece of the tangent then sweeps out the area of the figure \(\mathfrak{T}\) equal to \(\mathfrak{PP}_{1}\mathfrak{A}_{1}\mathfrak{AP}\), which is thus bounded by two straight lines \(\mathfrak{AP}\), \(\mathfrak{A}_{1}\mathfrak{P}_{1}\) and two curves \(\mathfrak{AA}_{1}\), \(\mathfrak{PP}_{1}\), the latter being the locus of the endpoint of the tangent. The least areas of the figures \(\mathfrak{W}\) and \(\mathfrak{T}\) are denoted by \(\mathfrak{w}\) and \(\mathfrak{t}\) and occur when the figures correspond to the centers of gravity \(S\) and \(S_{1}\), respectively. Finally, \(s\) and \(s_{1}\) are the distances from the point \(P\) to the centers of gravity \(S\) and \(S_{1}\).

The above equations thus contain, among others, the following theorem:

``\Sp{If a closed, continuously convex curve \(\mathfrak{V}\) rolls in a plane on any fixed, convex curve \(\mathfrak{U}\) until its initial point (\(A\)) is again in contact with that curve, each point \(P\) attached to the rolling curve traces a figure \(W\) whose area attains a minimum equal to \(w\) when the tracing point is the above-mentioned center of gravity \(\mathfrak{S}\) of the curve \(\mathfrak{V}\). Points \(P\) at equal distances from this center of gravity \(\mathfrak{S}\) trace figures \(W\) of equal area},'' and conversely; ``\Sp{and in each case this area exceeds the minimum \(w\) by precisely the area of the circular sector whose radius is the distance \(\mathfrak{s}\) from the point \(P\) to \(\mathfrak{S}\) and whose central angle is the constant angle \(2\pi+\mathfrak{q}\)} (110).''

A general theorem about the figure \(\mathfrak{T}\) will be stated below.

\Sp{Note.} If the curve \(\mathfrak{V}\) rolls on the concave side of the base \(\mathfrak{U}\), and if it so happens that at every pair of corresponding points of the two curves the first, \(\mathfrak{V}\), has greater curvature than the second, \(\mathfrak{U}\), we get equations analogous to those above: to get them, we need only put
\[-\mathfrak{A}, \quad -\mathfrak{q}, \quad -\mathfrak{T}, \quad -\mathfrak{t}\]
in place of
\[+\mathfrak{A}, \quad +\mathfrak{q}, \quad +\mathfrak{T}, \quad +\mathfrak{t},\]
respectively, in those equations (\Go{en-II12-s32}{§ 32}). If, conversely, the curve \(\mathfrak{V}\) has smaller curvature at each point than the base \(\mathfrak{U}\) at the corresponding point, analogous formulas can again be written down.

\Head{\SecKey{II12-s34}§ 34.}
The preceding consideration (\Go{en-II12-s33}{§ 33}) can be generalized by dropping the condition that ``the curve \(\mathfrak{V}\) be closed and roll until its initial point again rests on the \NFolio{S2}{143}base \(\mathfrak{U}\),'' and assuming instead that it rolls through an arbitrary arc, say the arc \(ACB\) equal to \(\mathfrak{ACB}\) (Plate VIII, \Go{en-fig-II12.11}{Fig. 11}), while still retaining the condition ``that neither of the two arcs, the rolling arc \(AB\) and the fixed arc \(\mathfrak{AB}\) over which it rolls, has a singular point.'' Under these circumstances we do indeed reach more general results, and they can be proved by the same simple and visual method as the earlier ones.

\Figs{\OneFig{II12.11}{11}}
For, just as before, it follows in the present case that the figure \(W\) equal to \(PP_{1}\mathfrak{BCA}P\), traced by any point \(P\) attached to the rolling curve \(AB\) (or \(\mathfrak{V}\)), is equal in area to the sum of two other figures, \(\mathfrak{W}\) equal to \(PA\mathfrak{PP}_{2}BP\) and \(\mathfrak{T}\) equal to \(\mathfrak{APP}_{1}\mathfrak{BCA}\), which arise in the way described earlier (\Go{en-II12-s28}{§ 28} and \Go{en-II12-s33}{§ 33}). But the figure \(\mathfrak{W}\) itself consists of two other figures \(F\) and \(T\), the first, \(F\), equal to the sector \(PACBP\), and the other, \(T\), equal to \(A\mathfrak{PP}_{2}BCA\), so that
\[W = F+T+\mathfrak{T}. \tag{113}\]

For the figures \(T\) and \(\mathfrak{T}\), each considered on its own, we have first, as before, the following formulas:
\[T = \frac{1}{2}\Sigma(a^{2}A) = \frac{1}{2}\Sigma(a_{1}^{2}A)+\frac{1}{2}qs^{2}, \tag{114}\]
\[\mathfrak{T} = \frac{1}{2}\Sigma(a^{2}\mathfrak{A}) = \frac{1}{2}\Sigma(a_{1}^{2}\mathfrak{A})+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{115}\]
\[t = \frac{1}{2}\Sigma(a_{1}^{2}A) \text{ and } \mathfrak{t} = \frac{1}{2}\Sigma(a_{1}^{2}\mathfrak{A}), \tag{116}\]
\[T = t+\frac{1}{2}qs^{2} \text{ and } \mathfrak{T} = \mathfrak{t}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{117}\]
where \(t\) and \(\mathfrak{t}\) denote the least values of \(T\) and \(\mathfrak{T}\), attained when the pole \(P\) coincides with the center of gravity \(S\) or \(S_{1}\) respectively, that is, with the center of gravity of curvature \(S\) of the arc \(AB\), or with the center of gravity \(S_{1}\) of the same arc when the weights of its individual points are proportional to the curvatures of the arc \(\mathfrak{AB}\) at the corresponding points. The ray \(a_{1}\) represents the distances of both the point \(S\) and the point \(S_{1}\) from the various points of the arc \(AB\); \(s\) and \(s_{1}\) are the distances from the point \(P\) to \(S\) and \(S_{1}\); and finally \(q\) and \(\mathfrak{q}\) are the angles between the normals \(AQ\) and \(BQ\), \(\mathfrak{AQ}\) and \(\mathfrak{BQ}\) at the endpoints of the arcs \(AB\), \(\mathfrak{AB}\).

On the straight line \(SS_{1}\) equal to \(d\), take the point \(\mathfrak{S}\) so that
\[S\mathfrak{S}:S_{1}\mathfrak{S} = \mathfrak{q}:q,\]
making \(\mathfrak{S}\) the center of gravity of \(S\) and \(S_{1}\) when they are assigned the coefficients \(q\) and \(\mathfrak{q}\) (or the center of gravity of the arc \(AB\) when weighted by the sums of the curvatures of the two arcs \(AB\) and \(\mathfrak{AB}\) at their corresponding points). If we further set \(P\mathfrak{S}\) equal to \(\mathfrak{s}\), we have \NFolio{S2}{144}for the sum of the two figures \(T\) and \(\mathfrak{T}\):
\[T+\mathfrak{T} = t+\mathfrak{t}+\frac{1}{2}qs^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2} = t+\mathfrak{t}+\frac{1}{2}\frac{q\mathfrak{q}}{q+\mathfrak{q}}d^{2}+\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}, \tag{118}\]
\[T_{1}+\mathfrak{T}_{1} = t+\mathfrak{t}+\frac{1}{2}\frac{q\mathfrak{q}}{q+\mathfrak{q}}d^{2}, \tag{119}\]
\[T+\mathfrak{T} = T_{1}+\mathfrak{T}_{1}+\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}, \tag{120}\]
where \(T_{1}\) and \(\mathfrak{T}_{1}\) stand in place of \(T\) and \(\mathfrak{T}\) when \(P\) coincides with the above-mentioned center of gravity \(\mathfrak{S}\), a case in which, as we see, the sum \(T+\mathfrak{T}\) is a minimum (120).

Now the sector \(F\) can always be viewed as the difference (or the sum) of two other figures, namely the segment
\[ACBDA = G\]
and the triangle
\[APB = \frac{1}{2}by,\]
whose given base \(AB\) equals \(b\) and whose variable altitude \(PE\) equals \(y\), so that
\[F = G-\frac{1}{2}by.\]

With this and Eq. (120), formula (113) becomes
\[W = G+T_{1}+\mathfrak{T}_{1}+\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}-\frac{1}{2}by, \tag{121}\]
where all the quantities on the right except \(\mathfrak{s}\) and \(y\) are constant. But these two variables can be replaced by a single one. Drop the perpendicular \(\mathfrak{S}D\) equal to \(p\) from \(\mathfrak{S}\) to the chord \(AB\), and on its extension beyond \(\mathfrak{S}\) take the point \(R\) so that
\[\mathfrak{S}R = \frac{b}{2(q+\mathfrak{q})}. \tag{122}\]
Then, if \(PR\) is set equal to \(r\), we have (using the perpendicular from \(P\) to \(\mathfrak{S}D\))
\[r^{2}-\mathfrak{s}^{2} = (RD-y)^{2}-(\mathfrak{S}D-y)^{2},\]
and it follows that
\[\frac{1}{2}(q+\mathfrak{q})\mathfrak{s}^{2}-\frac{1}{2}by = \frac{1}{2}(q+\mathfrak{q})r^{2}-\frac{1}{4}b\left(2p+\frac{b}{2(q+\mathfrak{q})}\right), \tag{123}\]
so that Eq. (121) becomes
\[W = G+T_{1}+\mathfrak{T}_{1}-\frac{1}{4}b\left(2p+\frac{b}{2(q+\mathfrak{q})}\right)+\frac{1}{2}(q+\mathfrak{q})r^{2}, \tag{124}\]
where \(r\) is now the only variable on the right. The area of the figure \(W\) thus varies with the distance \(r\) of the tracing point \(P\) from the distinguished point \(R\), and its increase or decrease is proportional to the square of this distance, so that \NFolio{S2}{145}\(W\) attains a minimum equal to \(w\) when \(r\) equals \(0\), that is, when \(P\) coincides with \(R\). Thus
\[w = G+T_{1}+\mathfrak{T}_{1}-\frac{1}{4}b\left(2p+\frac{b}{2(q+\mathfrak{q})}\right) \tag{125}\]
and
\[W = w+\frac{1}{2}(q+\mathfrak{q})r^{2}. \tag{126}\]

The most important theorems from this consideration are the following:

\(a\). ``\Sp{If in a plane an arbitrary, continuously convex arc \(AB\) rolls on the convex side of any other continuously convex, fixed arc \(\mathfrak{AB}\), each point \(P\) rigidly attached to the rolling curve traces a figure \(W\) whose area attains a minimum equal to \(w\) when that point is the particular point \(R\) constructed above. Points \(P\) at equal distances from this special point \(R\), and thus lying on a circle drawn about \(R\), generate figures \(W\) of equal area,}'' and conversely; ``\Sp{and their area exceeds the least area \(w\) by precisely the area of the sector of that circle whose central angle is equal to \(q+\mathfrak{q}\) and hence is constant} (126).''

\(b\). 1) ``\Sp{If a variable tangent \(A\mathfrak{P}\) moves along a continuously convex arc \(ACB\) on the condition that at every instant it equals the ray \(PA\) joining its point of contact (\(A\)) to any fixed pole \(P\) in the plane of the curve, it traces a figure \(T\) whose area attains a minimum equal to \(t\) when that pole is the center of gravity of curvature \(S\) of the given arc \(ACB\). To poles \(P\) lying on any circle drawn about \(S\) there correspond figures \(T\) of equal area, which in each case exceeds the least area \(t\) by precisely the area of a sector of that circle with the constant central angle \(q\)} (117).'' And

2) ``\Sp{If, besides the arc \(AB\), another continuously convex arc \(\mathfrak{ACB}\) of the same length is given, and the tangent \(\mathfrak{AP}\) moves along it on the condition that it always equals the ray \(AP\) joining the point on the curve \(AB\) corresponding to its point of contact to the fixed pole \(P\), it traces a figure \(\mathfrak{T}\) whose area attains a minimum equal to \(\mathfrak{t}\) when the pole is the center of gravity \(S_{1}\) of the arc \(AB\) found above; if the pole \(P\) lies on any circle drawn about \(S_{1}\), the area of \(\mathfrak{T}\) increases by precisely the area of a sector of this circle whose central angle equals the constant angle \(\mathfrak{q}\)} (117).''

\NFolio{S2}{146}3) ``\Sp{If the two figures \(T\) and \(\mathfrak{T}\) are considered together for one and the same pole \(P\), their sum \(T+\mathfrak{T}\) attains a minimum equal to \(T_{1}+\mathfrak{T}_{1}\) when the pole is the center of gravity \(\mathfrak{S}\)} (that is, the center of gravity of the arc \(AB\) with the sums of the curvatures of the two arcs \(AB\) and \(\mathfrak{AB}\) at corresponding points as weights, or the center of gravity of the points \(S\) and \(S_{1}\) with the coefficients \(q\) and \(\mathfrak{q}\)). \Sp{But if the pole \(P\) lies on a circle whose center is \(\mathfrak{S}\), then the sum \(T+\mathfrak{T}\) increases by the area of a sector of this circle whose central angle is always equal to \(q+\mathfrak{q}\)} (120).''

\Sp{Note} 1. The tangent \(A\mathfrak{P}\) or \(\mathfrak{AP}\) can be taken in either of two opposite directions from the point of contact, giving two different figures \(T\) and \(T_{1}\), or \(\mathfrak{T}\) and \(\mathfrak{T}_{1}\), but in either case the two have equal areas, so that \(T\) always equals \(T_{1}\), or \(\mathfrak{T}\) equals \(\mathfrak{T}_{1}\) (cf. \Go{en-II12-s28}{§ 28}).

2. The last theorem (\(b\), 3) holds in much the same way if, in addition to the arc \(\mathfrak{ACB}\), several other arcs \(\mathfrak{A}_{1}\mathfrak{B}_{1}\), \(\mathfrak{A}_{2}\mathfrak{B}_{2}\), \(\ldots\) are given under the same conditions; these will then likewise have corresponding centers of gravity \(S_{2}\), \(S_{3}\), \(\ldots\), angles \(\mathfrak{q}_{1}\), \(\mathfrak{q}_{2}\), \(\ldots\), and figures \(\mathfrak{T}_{1}\), \(\mathfrak{T}_{2}\), \(\ldots\). In the same way, then, the sum \(T+\mathfrak{T}+\mathfrak{T}_{1}+\mathfrak{T}_{2}+\cdots\) attains a minimum equal to \(m\) when the pole \(P\) coincides with the center of gravity \(\mathfrak{S}\) of the points \(S\), \(S_{1}\), \(S_{2}\), \(S_{3}\), \(\ldots\), provided they are assigned the coefficients \(q\), \(\mathfrak{q}\), \(\mathfrak{q}_{1}\), \(\mathfrak{q}_{2}\), \(\ldots\); and for any pole \(P\), if we set \(P\mathfrak{S}\) equal to \(r\), we also have the relation
\[T+\mathfrak{T}+\mathfrak{T}_{1}+\mathfrak{T}_{2}+\cdots = m+\frac{1}{2}(q+\mathfrak{q}+\mathfrak{q}_{1}+\mathfrak{q}_{2}+\cdots)r^{2}. \tag{127}\]

It follows easily from \Go{en-II12-s7}{§ 7} that these statements are correct.

3. If, in the above theorem \(a\)), we are to find among all the points \(P\) on the rolling curve \(\mathfrak{V}\) itself (of which \(ACB\) is only a finite piece) the one that traces the smallest or largest figure \(W\), it is clear that it can only be the foot of a normal drawn from the special point \(R\) to the curve \(\mathfrak{V}\). The same holds if the point \(P\) is to lie on any other curve given in the plane of \(\mathfrak{V}\). --- The same can also be said of the theorems \(b\)).

\Head{\SecKey{II12-s35}§ 35.}
The preceding consideration (\Go{en-II12-s34}{§ 34}) has brought us to the most general results. For not only do they include most of the earlier ones as special cases, but many other special theorems follow from them if we impose certain restrictions and make certain modifications \NFolio{S2}{147}to the given elements\Fn{Since the curves generated by rolling (\Sp{Roulettes}) have been studied so often both in earlier times and more recently, it may well seem surprising that the simple and general law above, which governs the quadrature of any system of such curves, could have remained hidden for so long.}. Among these are giving the angles \(q\) and \(\mathfrak{q}\) definite values (as, for example, when \(q\) equals \(2\pi\) and the curve \(\mathfrak{V}\) is closed, so that the chord \(AB\) equals \(0\), bringing us to the results in \Go{en-II12-s33}{§ 33}); letting one or the other of the given curves \(\mathfrak{V}\) or \(\mathfrak{U}\) become a straight line; and letting one or the other, or both at once, become particular simple curves, circles, for example, etc.

The following special theorems may still find a place here:

I. \Sp{When the Base \(\mathfrak{AB}\) Becomes a Straight Line and}

1) \Sp{\(ACB\) Remains an Arbitrary Arc.}

In this case \(\mathfrak{q}\) becomes equal to \(0\), \(\mathfrak{T}\) becomes equal to \(0\), and \(S_{1}\) drops out or does not come into consideration, so that \(\mathfrak{S}\) coincides with \(S\). Thus the distinguished point \(R\) is found by dropping the perpendicular \(SD\) from the center of gravity of curvature \(S\) of the rolling arc \(AB\) to the chord \(AB\) and taking the point \(R\) on its extension beyond \(S\) so that (122)
\[RS = \frac{b}{2q}. \tag{128}\]

The above formula (126) reduces here to the following:
\[W = w+\frac{1}{2}qr^{2}. \tag{129}\]
That is:

``\Sp{If a continuously convex arc \(AB\) rolls on a fixed straight line \(\mathfrak{AB}\), each point \(P\) attached to it traces a figure \(W\), which is smallest, namely equal to \(w\), when that point is the point \(R\) just described. Points \(P\) lying on any circle drawn about \(R\) generate figures \(W\) whose area exceeds the least area \(w\) by precisely the area of a sector of the circle corresponding to the central angle \(q\).}''

\Sp{Note.} Since here too, just as in \Go{en-II12-s21}{§ 21}, the figure \(W\) is always exactly twice as large as the pedal figure \(V\) corresponding to the same point \(P\) for the given arc \(AB\), as can be shown in the same way, the figure \(V\) is governed by the same law as the figure \(W\); that is, ``\Sp{its area attains a minimum, equal to \(v\), when it corresponds to the distinguished point \(R\); for any other point \(P\), if we set \(PR\) equal to \(r\), we have}
\[V = v+\frac{1}{4}qr^{2}; \tag{130}\]
\NFolio{S2}{148}\Sp{the increase in area is thus exactly half the area of the circular sector with radius \(r\) and central angle \(q\).}''

2) \Sp{When, in Particular, \(AB\) Is a Circular Arc.}

Then \(Q\) becomes the center of the circle, so that \(q\) is the central angle subtended by the arc \(AB\), and the center of gravity of curvature \(S\) obviously coincides with the ordinary center of gravity of the arc \(AB\), so that, as is well known, its distance from the center is
\[QS = \frac{b}{q}. \tag{131}\]

This straight line \(QS\) is perpendicular to the chord \(AB\) equal to \(b\); hence the distinguished point \(R\) also lies on it, and its distance from the center \(Q\), by Eqs. (128) and (131), is
\[QR = QS+SR = \frac{3b}{2q}, \tag{132}\]
that is, ``\Sp{equal to three times the chord divided by twice the central angle.}'' We see from this that \(R\) can lie either inside or beyond the circle, according as \(3b < 2qa\) or \(3b > 2qa\), if \(a\) is the radius of the circle. If
\[3b = 2qa = 2ACB,\]
so that the arc is exactly one and a half times as long as the chord, then \(R\) lies on the arc \(AB\) itself, at its midpoint.

Since \(\mathfrak{T}\) equals \(0\) (1), we have by Eq. (113)
\[W = F+T,\]
and if \(P\) lies at the center \(Q\) of the circle, then
\[F = \frac{1}{2}qa^{2},\]
and by Eq. (114)
\[T = \frac{1}{2}qa^{2}.\]
Hence in this special case (as also follows at once, since the figure \(W_{1}\) traced by \(Q\) is a rectangle whose sides are \(a\) and \(qa\) equal to \(ACB\))
\[W_{1} = qa^{2},\]
and so for the smallest figure traced by \(R\) it follows from Eqs. (129) and (132) that
\[w = qa^{2}-\frac{1}{2}q\left(\frac{3b}{2q}\right)^{2} = qa^{2}-\frac{9}{8q}b^{2} = a^{2}\left(q-\frac{9}{2q}\sin^{2}(\frac{1}{2}q)\right). \tag{133}\]

For the figure traced by any point \(P\), it now follows from Eq. (129) that
\[W = qa^{2}-\frac{9}{8q}b^{2}+\frac{1}{2}qr^{2}. \tag{134}\]

\NFolio{S2}{149}The figures \(W\) and \(w\) are here particular pieces of ordinary cycloids (prolate or curtate), namely pieces bounded by an arc \(PP_{1}\) of a cycloid, the two normals \(P\mathfrak{A}\) and \(P_{1}\mathfrak{B}\) at its endpoints, and the (straight) stretch \(\mathfrak{AB}\) of the base between the two normals. Formulas (133) and (134) give the quadrature of these pieces from the given elements.

In the special case mentioned above, where \(3b\) equals \(2qa\) and \(R\) lies at the midpoint of the arc \(AB\), the smallest figure \(w\) consists of two equal sectors of the so-called common cycloid, and then
\[W = \frac{1}{2}q(a^{2}+r^{2}).\]

In particular, \(w\) can also be equal to \(0\), namely in the case where
\[qa:b = 3:\sqrt{8}, \quad \text{Eq. (133)},\]
that is, where the arc \(ACB\) is to the chord \(AB\) as \(3\) is to \(\sqrt{8}\). Then \(W\) equals \(\frac{1}{2}qr^{2}\), and \(R\) lies beyond the circle.

II. \Sp{When \(ACB\) Becomes a Straight Line and}

1) \Sp{the Base \(\mathfrak{AB}\) Remains an Arbitrary Curve.}

In this case we obviously have
\[T = 0, \quad G = 0 \text{ and } q = 0,\]
and so the point \(S\) drops out; hence the point \(\mathfrak{S}\) coincides with \(S_{1}\), which in turn lies on the straight line \(AB\) itself. It is the line's center of gravity when the line is thought of as weighted so that the weights of its individual points are proportional to the curvatures of the base \(\mathfrak{AB}\) at the corresponding points. The distinguished point \(R\) is therefore found by erecting a perpendicular at the point \(S_{1}\) on the straight line \(AB\) equal to \(b\) (toward the base \(\mathfrak{AB}\)) and taking \(R\) on it so that (122)
\[S_{1}R = \frac{b}{2\mathfrak{q}} = \beta. \tag{135}\]

Thus the above formulas (125) and (126) --- since \(p\) also equals \(0\), as \(S_{1}\) lies on \(AB\) --- reduce to the following:
\[w = \mathfrak{t}-\frac{1}{4}b\frac{b}{2\mathfrak{q}} = \mathfrak{t}-\frac{1}{2}\mathfrak{q}\beta^{2}, \tag{136}\]
\[W = w+\frac{1}{2}\mathfrak{q}r^{2} = \mathfrak{t}-\frac{1}{8\mathfrak{q}}b^{2}+\frac{1}{2}\mathfrak{q}r^{2} = \mathfrak{t}+\frac{1}{2}\mathfrak{q}(r^{2}-\beta^{2}). \tag{137}\]
Thus: ``\Sp{If a straight line \(AB\) rolls} (from one endpoint \(A\) to the other \(B\)) \Sp{on any fixed, continuously convex curve \(\mathfrak{AB}\), then of all the points rigidly attached to it} (that is, points that do not change their position relative to the straight line \(AB\) as it moves) \Sp{the specified point \(R\) traces the smallest figure \NFolio{S2}{150}\(w\); the figure \(W\) traced by any other point \(P\) always exceeds this smallest figure by the area of the circular sector whose radius \(r\) equals \(PR\) and whose central angle} (the angle between the normals at the endpoints of the base \(\mathfrak{AB}\)) \Sp{equals \(\mathfrak{q}\).}''

In the special case where \(r\) equals \(\beta\), so that the point \(P\) lies on the circle drawn about the point \(R\) with radius \(\beta\) equal to \(RS_{1}\), we have by Eq. (137)
\[W_{1} = \mathfrak{t}; \tag{138}\]
and indeed the figure traced by the point \(S_{1}\), which lies on this circle, coincides with the figure \(\mathfrak{t}\).

Of all the points on the straight line \(AB\) itself, \(S_{1}\) traces the smallest figure \(\mathfrak{t}\); each, however, traces an involute of the curve \(\mathfrak{AB}\) (or rather two arcs of it; only an endpoint \(A\) or \(B\) traces just one arc), so that in this case the figure \(W\) is a particular piece of the involute (in general, two sectors of it). Moreover, \(W\) coincides with the figure denoted by \(\mathfrak{T}\) (\Go{en-II12-s34}{§ 34}), and indeed formulas (117) and (137) give the same area for both, since \(r\), \(\beta\), and \(s_{1}\) are the sides of a right-angled triangle, so that
\[r^{2}-\beta^{2} = s_{1}^{2}.\]

2) \Sp{If the base \(\mathfrak{AB}\) is, in particular, a circular arc,} then \(S_{1}\) necessarily lies at the midpoint of the straight line \(AB\). Let the radius of the base be equal to \(\alpha\); then the arc rolled over is
\[\mathfrak{AB} = \mathfrak{q}\alpha = b,\]
and therefore by Eq. (135)
\[\beta = \frac{1}{2}\alpha, \tag{139}\]
that is, ``\Sp{the distance \(\beta\) of the distinguished point \(R\) from the straight line \(AB\) is half the radius \(\alpha\) of the base, and thus remains constant when that radius is given, whether the rolling straight line \(AB\) is taken longer or shorter; moreover, \(R\) lies toward the base \(\mathfrak{AB}\), and the perpendicular dropped from it to \(AB\) meets the latter at its midpoint \(S_{1}\).}''

The figure \(\mathfrak{t}\) traced by the point \(S_{1}\) (137) consists here of two equal sectors of the involute of the base circle, when that circle is unwound from the midpoint \(\mathfrak{S}_{1}\) of the given arc \(\mathfrak{AB}\) to its endpoints \(\mathfrak{A}\) and \(\mathfrak{B}\). Hence
\[\mathfrak{t} = \frac{1}{24}\mathfrak{q}b^{2} = \frac{1}{24}\mathfrak{q}(\mathfrak{q}\alpha)^{2} = \frac{1}{6}\mathfrak{q}^{3}\beta^{2}, \tag{140}\]
\NFolio{S2}{151}and by Eqs. (136) and (137)
\[w = \frac{\mathfrak{q}^{2}-3}{24\mathfrak{q}}b^{2} = \frac{\mathfrak{q}^{2}-3}{24}\mathfrak{q}\alpha^{2} = \frac{\mathfrak{q}^{2}-3}{6}\mathfrak{q}\beta^{2}, \tag{141}\]
\[W = \frac{\mathfrak{q}^{2}-3}{24\mathfrak{q}}b^{2}+\frac{1}{2}\mathfrak{q}r^{2} = \frac{\mathfrak{q}^{2}-3}{24}\mathfrak{q}\alpha^{2}+\frac{1}{2}\mathfrak{q}r^{2} = \frac{\mathfrak{q}^{2}-3}{6}\mathfrak{q}\beta^{2}+\frac{1}{2}\mathfrak{q}r^{2}. \tag{142}\]

As we see (141), the smallest figure \(w\) traced by the point \(R\) can be negative or positive; in particular, \(w\) also equals \(0\) when the angle \(\mathfrak{q}\) equals \(\sqrt{3}\), or \(b\) equals \(\alpha\sqrt{3}\); then the figure traced by any point \(P\) is
\[W = \frac{1}{2}r^{2}\sqrt{3}, \tag{143}\]
that is, \Sp{equal to twice the area of the equilateral triangle on the distance from the point \(P\) to \(R\).}''

If the point \(P\) lies on the rolling straight line \(AB\) itself and \(PS_{1}\) is set equal to \(s_{1}\), then
\[r^{2} = \beta^{2}+s_{1}^{2},\]
and hence by Eq. (142) we have
\[W = \frac{1}{24}\mathfrak{q}b^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2} = \frac{1}{24}\mathfrak{q}^{3}\alpha^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2} = \frac{1}{6}\mathfrak{q}^{3}\beta^{2}+\frac{1}{2}\mathfrak{q}s_{1}^{2}, \tag{144}\]
where \(W\) is now a particular piece of an involute of the base circle, bounded by one of its arcs \(PP_{1}\), the normals \(P\mathfrak{A}\) and \(P_{1}\mathfrak{B}\) at its endpoints, and the corresponding arc \(\mathfrak{AB}\) of the base.

It is clear that in other cases too the center of gravity \(S_{1}\) may fall at the midpoint of the straight line \(AB\), as, for example, when the base \(\mathfrak{AB}\) is orthogonally symmetric about an axis, as in an arc of a conic section with the vertex of one of its axes at the midpoint of the arc. Of such examples we may also consider the following, in which

3) \Sp{the Base \(\mathfrak{AB}\) Is a Complete Arc of the Common Cycloid.}

In this case
\[\mathfrak{q} = \pi, \text{ hence } \beta = \frac{b}{2\pi},\]
which completely fixes the position of the point \(R\) (relative to the rolling straight line \(AB\)), since \(S_{1}\) lies at the midpoint of \(AB\). Let \(\alpha\) be the radius of the circle that generates the cycloid \(\mathfrak{AB}\); then, as is well known,
\[8\alpha = \mathfrak{AB} = AB = b = 2\pi\beta.\]
From another well-known property of the cycloid it follows easily that the area of the figure traced by \(S_{1}\) is
\[\mathfrak{t} = 4\pi\alpha^{2} = \frac{1}{16}\pi b^{2} = \frac{1}{4}\pi^{3}\beta^{2}. \tag{145}\]
\NFolio{S2}{152}Hence by Eqs. (136) and (137) we further have
\[w = \frac{\pi^{2}-2}{16\pi}b^{2} = 4\frac{\pi^{2}-2}{\pi}\alpha^{2} = \frac{\pi^{2}-2}{4}\pi\beta^{2}, \tag{146}\]
\[W = \frac{\pi^{2}-2}{16\pi}b^{2}+\frac{1}{2}\pi r^{2} = 4\frac{\pi^{2}-2}{\pi}\alpha^{2}+\frac{1}{2}\pi r^{2} = \frac{1}{4}(\pi^{2}-2)\pi\beta^{2}+\frac{1}{2}\pi r^{2}. \tag{147}\]

For the figure traced by the endpoint \(A\) or \(B\) (the involute of the cycloid \(\mathfrak{AB}\)), for which
\[r^{2} = \beta^{2}+(\frac{1}{2}b)^{2} = \frac{\pi^{2}+1}{4\pi^{2}}b^{2},\]
we have
\[W = \frac{3}{16}\pi b^{2} = 12\pi\alpha^{2} = \frac{3}{4}\pi^{3}\beta^{2}. \tag{148}\]

III. \Sp{When \(ACB\) Is a Circular Arc and}

1) \Sp{the Base \(\mathfrak{AB}\) Is an Arbitrary Curve.}

Here \(S\) coincides with the ordinary center of gravity of the arc \(AB\); the other essential points \(S_{1}\), \(\mathfrak{S}\), and \(R\) are not specified further. But even without knowing them more precisely, we can find the area of the figures \(W\) and \(\mathfrak{T}\) corresponding to the center \(Q\) of the circle \(AB\). For in this case the ray \(a\) in the above formulas (114) and (115) is constant, namely equal to the radius of the circle \(AB\), so that
\[T = \frac{1}{2}\Sigma(a^{2}A) = \frac{1}{2}a^{2}\Sigma(A) = \frac{1}{2}qa^{2},\]
and
\[\mathfrak{T} = \frac{1}{2}\mathfrak{q}a^{2}; \tag{149}\]
moreover, the sector is
\[F = \frac{1}{2}qa^{2},\]
so that (113)
\[W = \frac{1}{2}(2q+\mathfrak{q})a^{2}. \tag{150}\]

Thus we have the following two theorems:

\(\alpha\)) ``\Sp{If a constant tangent \(\mathfrak{AP}\) equal to \(a\) moves along a fixed, continuously convex curve \(\mathfrak{AB}\), it traces a figure \(\mathfrak{T}\) whose area equals that of a circular sector, namely \(\frac{1}{2}\mathfrak{q}a^{2}\)} (149), \Sp{with the tangent as its radius and the angle between the normals at the endpoints of the curve as its central angle.}'' --- This lets us find at once the areas of various so-called ``\Sp{tractrices}'' (tractories).

\(\beta\)) ``\Sp{If a circle rolls on the convex side of a fixed curve \(\mathfrak{AB}\)} (through an arbitrary arc \(AB\) equal to \(\mathfrak{AB}\), which may be shorter or longer than the circumference of the circle), \Sp{its center \(Q\) traces a figure \(W\) that is always equal to the sector of the circle with central angle equal to twice the central angle subtended by the \NFolio{S2}{153}arc \(AB\) rolled through, plus the angle between the normals at the endpoints of the base \(\mathfrak{AB}\)} (150).'' --- The curve \(QQ_{1}\) traced by the center \(Q\) of the circle and the base \(\mathfrak{AB}\) are called ``\Sp{parallel curves}.'' The figure \(W\) is a piece of the ring between them, bounded by their common normals \(Q\mathfrak{A}\) and \(Q_{1}\mathfrak{B}\). The length of the curve \(QQ_{1}\) is equal to \((q+\mathfrak{q})a\), as follows easily from another geometric consideration. (Cf. the paper by \Name{Crelle} in \Name{Gergonne}'s \emph{Annales de Mathématiques}, vol. XII.)

2) \Sp{When the Base \(\mathfrak{AB}\) Is Also a Circular Arc,}

\noindent then \(S_{1}\) too coincides with the ordinary center of gravity of the arc \(AB\), so that all three points \(S\), \(S_{1}\), and \(\mathfrak{S}\) come together there. Now the special point \(R\) lies on the diameter of the circle \(AB\) through \(\mathfrak{S}\), and its distance from the center \(Q\) of that circle is, by Eqs. (131) and (122),
\[\left\{\begin{aligned} QR &= \frac{b}{q}+\frac{b}{2(q+\mathfrak{q})} = \frac{3q+2\mathfrak{q}}{2q+2\mathfrak{q}}\cdot\frac{b}{q} \\ &= \frac{2a+3\mathfrak{a}}{2a+2\mathfrak{a}}\cdot\frac{b}{q} = \frac{3+2n}{2(1+n)}\cdot\frac{b}{q} = r_{1}, \end{aligned}\right. \tag{151}\]
where \(\mathfrak{a}\) is the radius of the base \(\mathfrak{AB}\) and the ratio of the radii \(a:\mathfrak{a}\) is set equal to \(n\) (in which case \(\mathfrak{q}:q\) is also equal to \(n\)).

Since this gives the distance \(r_{1}\) from the center \(Q\) to the point \(R\), and we also know the area of the figure \(W\) traced by the center (150), we can find the area of the smallest figure \(w\) traced by \(R\): by Eqs. (126) and (150),
\[\left\{\begin{aligned} w &= \frac{1}{2}(2q+\mathfrak{q})a^{2}-\frac{1}{2}(q+\mathfrak{q})r_{1}^{2} = \frac{1}{2}(2q+\mathfrak{q})a^{2}-\frac{1}{8}\frac{(3q+2\mathfrak{q})^{2}}{q+\mathfrak{q}}\cdot\left(\frac{b}{q}\right)^{2} \\ &= \frac{1}{2}qa^{2}+\frac{1}{2}(q+\mathfrak{q})(a^{2}-r_{1}^{2}) = \frac{1}{2}\frac{a+2\mathfrak{a}}{\mathfrak{a}}qa^{2}-\frac{1}{8}\frac{(2a+3\mathfrak{a})^{2}}{(a+\mathfrak{a})q\mathfrak{a}}b^{2} \\ &= \frac{1}{2}qa^{2}+\frac{1}{2}(1+n)q(a^{2}-r_{1}^{2}) = \frac{1}{2}(2+n)qa^{2}-\frac{1}{8}\frac{(3+2n)^{2}}{(1+n)q}b^{2}. \end{aligned}\right. \tag{152}\]

Now we can go on to find the area of the figure \(W\) traced by any point \(P\), as soon as we know its distance \(r\) from \(R\): by Eq. (126),
\[\left\{\begin{aligned} W &= \frac{1}{2}(2q+\mathfrak{q})a^{2}-\frac{1}{2}(q+\mathfrak{q})r_{1}^{2}+\frac{1}{2}(q+\mathfrak{q})r^{2} \\ &= \frac{1}{2}qa^{2}+\frac{1}{2}(q+\mathfrak{q})(a^{2}-r_{1}^{2}+r^{2}) \\ &= \frac{1}{2}\frac{a+2\mathfrak{a}}{\mathfrak{a}}qa^{2}-\frac{1}{8}\frac{(2a+3\mathfrak{a})^{2}}{(a+\mathfrak{a})q\mathfrak{a}}b^{2}+\frac{1}{2}\frac{a+\mathfrak{a}}{\mathfrak{a}}qr^{2} \\ &= \frac{1}{2}q[(2+n)a^{2}+(1+n)r^{2}]-\frac{1}{8}\frac{(3+2n)^{2}}{(1+n)q}b^{2} \\ &= \frac{1}{2}q\left[(2+n)a^{2}+(1+n)r^{2}-\frac{1}{4}\frac{(3+2n)^{2}}{1+n}\left(\frac{b}{q}\right)^{2}\right], \text{ etc.} \end{aligned}\right.. \tag{153}\]

\NFolio{S2}{154}The figure \(W\) is here a particular piece of an epicycloid, whose quadrature is given by the preceding general formula. The angle \(q\) (as well as \(\mathfrak{q}\)) can be arbitrarily large, that is, it can contain any multiple of \(2\pi\), in which case the arc \(AB\) takes in the whole circumference just as many times. If \(q\) is exactly a multiple of \(2\pi\), the chord \(b\) always equals \(0\), and hence so does \(QR\) or \(r_{1}\); that is, the distinguished point \(R\) then coincides with the center \(Q\) of the rolling circle, and the terms containing \(b\) (or \(r_{1}\)) disappear from formulas (152) and (153). To show their disappearance in the formulas themselves, we need only substitute \(2a\sin\frac{1}{2}q\) for \(b\). --- Suppose \(q\) equals \(m2\pi\), where \(m\) is an integer; then we have
\[w = m(2+n)\pi a^{2}; \quad W = m(2+n)\pi a^{2}+m(1+n)\pi r^{2},\]
and if at the same time \(\mathfrak{q}\) equals \(\mathfrak{m}2\pi\), where \(\mathfrak{m}\) is also an integer but \(m\) and \(\mathfrak{m}\) are relatively prime, then
\[w = (2m+\mathfrak{m})\pi a^{2} \tag{154}\]
and
\[W = (2m+\mathfrak{m})\pi a^{2}+(m+\mathfrak{m})\pi r^{2}, \tag{155}\]
in which case the curve traced by the point \(P\) (an epicycloid) closes (or returns into itself), and the circle \(\mathfrak{V}\) or \(AB\) rolls exactly \(\mathfrak{m}\) times around the base \(\mathfrak{U}\) or \(\mathfrak{AB}\).

As for the smallest figure \(w\), when the angle \(q\) is arbitrary, as in Eq. (152), we may further note that its area can be positive or negative, and that between these cases \(w\) equals \(0\) when
\[r_{1}^{2} = \frac{n+2}{n+1}a^{2}, \tag{156}\]
or
\[\left(\frac{b}{q}\right)^{2} = 4\frac{(n+1)(n+2)}{(2n+3)^{2}}a^{2}, \tag{156\(^{a}\)}\]
so that the distances \(r_{1}\) and \(\frac{b}{q}\) of the points \(R\) and \(\mathfrak{S}\) from the center \(Q\) of the rolling circle are determined by the radii of the two circles. The values of \(W\) are then
\[W = \frac{1}{2}(q+\mathfrak{q})r^{2} = \frac{1}{2}(1+n)qr^{2}. \tag{157}\]
And if in this case, in particular,
\[a = \mathfrak{a}, \text{ hence } n = 1,\]
we have
\[r_{1}^{2} = \frac{3}{2}a^{2}; \quad \left(\frac{b}{q}\right)^{2} = \frac{24}{25}a^{2}; \quad W = qr^{2}. \tag{158}\]

There are still other cases, for more general curves, in which the special point \(R\) can be given at once, for example the following:

\NFolio{S2}{155}IV. \Sp{If both curves \(\mathfrak{V}\), \(\mathfrak{U}\) are closed and the rolling curve \(\mathfrak{V}\) has a center; if, further, their perimeters are in the ratio of two integers \(v:u\) with no common divisor, but with \(v\) even; and if, finally, \(\mathfrak{V}\) rolls until it returns exactly to its initial position, that is, until the same points \(A\) and \(\mathfrak{A}\) of the two curves meet again, which occurs only after \(v\) revolutions of \(\mathfrak{V}\) around \(\mathfrak{U}\), when each point \(P\) attached to \(\mathfrak{V}\) returns to its initial position and thus the curve \(W\) it traces closes on itself, then the special point \(R\) always coincides with the center of the rolling curve \(\mathfrak{V}\).}

For under these conditions all four points \(S\), \(S_{1}\), \(\mathfrak{S}\), and \(R\) coincide with the center of the curve \(\mathfrak{V}\). That \(S\), to begin with, falls there follows from the fact that the arc \(AB\) in question on \(\mathfrak{V}\) consists of the perimeter of this curve taken exactly \(u\) times. The center of gravity of curvature \(S\) of the whole arc therefore coincides with that for a single circuit of the curve \(\mathfrak{V}\) and is thus its center (\Go{en-II12-s22}{§ 22}). It follows at the same time that the angle is
\[q = u2\pi,\]
and, since the endpoint \(B\) of the arc coincides with its starting point \(A\), that the chord \(b\) equals \(0\). Likewise the angle is
\[\mathfrak{q} = v2\pi,\]
because the arc \(\mathfrak{AB}\) rolled over consists of the perimeter of the base \(\mathfrak{U}\) taken \(v\) times.

To show that the center of gravity \(S_{1}\) of the arc \(AB\), which depends on the curvature of the base \(\mathfrak{AB}\), falls at the same center, imagine the curves \(\mathfrak{V}\) and \(\mathfrak{U}\) divided from the initial points \(A\) and \(\mathfrak{A}\) into \(v\) and \(u\) equal parts, respectively; then all these parts have the same length. Let the parts of \(\mathfrak{V}\), starting from \(A\), be denoted in order by \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\mathfrak{V}_{3}\), \(\ldots\) \(\mathfrak{V}_{v}\). They lie opposite one another in pairs and are congruent --- because \(\mathfrak{V}\) has a center and \(v\) equal to \(2n\) is an even number --- so that
\[\mathfrak{V}_{1} = \mathfrak{V}_{n+1}, \quad \mathfrak{V}_{2} = \mathfrak{V}_{n+2}, \quad \ldots \quad \mathfrak{V}_{n} = \mathfrak{V}_{2n},\]
and so that, moreover, any point \(X_{1}\) in \(\mathfrak{V}_{1}\) and its homologous point \(X_{n+1}\) in \(\mathfrak{V}_{n+1}\) are always the endpoints of a diameter of the curve \(\mathfrak{V}\), whose center therefore lies at the midpoint of the straight line \(X_{1}X_{n+1}\). Let the parts of the base \(\mathfrak{U}\), taken from \(\mathfrak{A}\) in the corresponding direction, be denoted by \NFolio{S2}{156}\(\mathfrak{U}_{1}\), \(\mathfrak{U}_{2}\), \(\mathfrak{U}_{3}\), \(\ldots\) \(\mathfrak{U}_{u}\). Each of these parts is rolled over once by each of the \(v\) parts of the perimeter of \(\mathfrak{V}\) --- while it makes its \(v\) revolutions around \(\mathfrak{U}\) --- as we can easily see just by counting. Now fix any point \(\mathfrak{X}\) in any part of \(\mathfrak{U}\), say in \(\mathfrak{U}_{x}\). It comes into contact with \(v\) points \(X_{1}\), \(X_{2}\), \(X_{3}\), \(\ldots\) \(X_{2n}\) of the rolling curve \(\mathfrak{V}\), distributed across its \(v\) parts \(\mathfrak{V}_{1}\), \(\mathfrak{V}_{2}\), \(\ldots\) \(\mathfrak{V}_{2n}\) so that they are the endpoints of \(n\) diameters of \(\mathfrak{V}\). Thus the weights assigned to each system of \(v\) such points \(X_{1}\), \(X_{2}\), \(\ldots\) \(X_{2n}\) by the curvature of the base \(\mathfrak{U}\) at the point \(\mathfrak{X}\) always have the center of the curve \(\mathfrak{V}\) as their center of gravity; consequently the common center of gravity of all the systems, that is, \(S_{1}\), must also fall at this center.

But when \(S\) and \(S_{1}\) coincide, \(\mathfrak{S}\) coincides with them too; and since the chord \(b\) also equals \(0\), \(R\) lies at the same point as well. Thus all four points \(S\), \(S_{1}\), \(\mathfrak{S}\), and \(R\) coincide with the center of the rolling curve \(\mathfrak{V}\).

Substituting the values given above for the angles \(q\) and \(\mathfrak{q}\) in formula (126), we have in the present case
\[W = w+(v+u)\pi r^{2}, \tag{159}\]
that is:

``\Sp{If any point \(P\) is taken on an arbitrary circle that has the same center \(R\) as the rolling curve \(\mathfrak{V}\), the figure \(W\) it traces always exceeds the figure \(w\) traced by the center \(R\) by exactly \((v+u)\) times the area of the circle.}''

The above conditions (IV) can be modified in various ways, with analogous results, as for example:

1) ``\Sp{If, in particular, \(\mathfrak{V}\) is a circle, while the number \(v\) is arbitrary --- even or odd --- except that it cannot equal \(1\)}\Fn{Through an oversight this condition was not stated quite correctly when the theorem was first communicated (in \Name{Crelle}'s Journal, vol. XVIII, p. 278; cf. vol. II, \Go{en-f-S2-65}{p. 65} of this edition).} \Sp{and if \(v\) and \(u\) are still relatively prime, the theorem holds in the same way.}''

For even if \(v\) is odd, the points \(X_{1}\), \(X_{2}\), \(X_{3}\), \(\ldots\) \(X_{v}\), since they necessarily divide the circumference of the circle \(\mathfrak{V}\) into \(v\) equal parts, still have its center as their center of gravity.

In this case, if the radius of the circle is set equal to \(a\), we have from Eqs. (150) and (159)
\[w = (2v+u)\pi a^{2}, \tag{160}\]
\NFolio{S2}{157}and
\[W = (2v+u)\pi a^{2}+(v+u)\pi r^{2}, \tag{161}\]
and in the special case where \(P\) lies on the circle \(\mathfrak{V}\) itself,
\[W = (3v+2u)\pi a^{2}. \tag{162}\]

For these formulas, as well as for Eq. (159), note ``\Sp{that the particular shape of the base \(\mathfrak{U}\), provided only that its perimeter meets the required conditions, has no effect on the area of the figures \(W\) and \(w\).}'' The same holds for some of the earlier formulas.

2) ``\Sp{If \(\mathfrak{V}\) is as it was at first} (IV), \Sp{but \(\mathfrak{U}\) also has a center, and if the numbers \(v\) and \(u\) are both odd --- though still relatively prime --- then the theorem, together with formula} (159), \Sp{holds in the same way.}''

For if \(\mathfrak{U}\) has a center, it has equal curvature at the endpoints \(\mathfrak{X}\), \(\mathfrak{Y}\) of any diameter; now two such points come into contact with two sets of points on \(\mathfrak{V}\), say \(X_{1}\), \(X_{2}\), \(\ldots\) \(X_{v}\) and \(Y_{1}\), \(Y_{2}\), \(\ldots\) \(Y_{v}\), which are pairwise the endpoints of diameters of \(\mathfrak{V}\), paired so that each point \(X\) belongs with a point \(Y\) (because \(v\) and \(u\) are odd). Hence the center of gravity of these two sets of points, when they have equal weights --- by virtue of the curvatures at \(\mathfrak{X}\) and \(\mathfrak{Y}\) --- must fall at the center of the curve \(\mathfrak{V}\); from this it follows that the center of gravity \(S_{1}\) also falls at that same center.

This theorem also holds when, in particular,
\[v = u = 1.\]

\Head{\SecKey{II12-s36}§ 36.}
To conclude, I add the following remarks:

1) If in particular the two curves \(\mathfrak{V}\) and \(\mathfrak{U}\) are equal (congruent), and if --- while \(\mathfrak{V}\) rolls on \(\mathfrak{U}\) --- they always touch at homologous points, then the curve \(W\) traced by any point \(P\) attached to \(\mathfrak{V}\) is always similar to the pedal curve \(V\) corresponding to the homologous point \(\mathfrak{P}\) for the base \(\mathfrak{U}\). The two curves have the fixed point \(\mathfrak{P}\) as their (external) center of similitude, and their corresponding dimensions are in the ratio \(2:1\). For it is obvious that the common tangent to the curves \(\mathfrak{V}\) and \(\mathfrak{U}\) at their point of contact (\(A\mathfrak{A}\)) passes at every instant through the midpoint of the straight line \(\mathfrak{P}P\) and is perpendicular to it, which proves the assertion.

\NFolio{S2}{158}It follows at the same time that the curve \(W\) can itself be viewed as a pedal curve, namely that of the point \(\mathfrak{P}\) for a curve \(\mathfrak{U}_{1}\) that is similar to the curve \(\mathfrak{U}\), shares with it the center of similitude \(\mathfrak{P}\), and moreover has dimensions twice as large. Thus, for example, all the pedal curves for a given circle are nothing other than the various epicycloids that arise when the rolling circle equals the base and the diameter of the base equals the radius of the given circle. The same consequences follow for the other conic sections, giving various theorems that will not be stated here in detail\Fn{Some of these theorems are in \Name{Klügel}'s \emph{Math. Wörterb.}, art. \Sp{Epicykloide}, but there (vol. II, p. 128), where it says that the ``\Sp{diameter}'' of the circles traced by the foci is equal to the principal axis of the ellipse or hyperbola, it should say ``\Sp{radius},'' etc.}.

In general, then, the figures \(W\) are governed here by the same laws as the pedal figures \(V\) above (note to \Go{en-II12-s35}{§ 35}, I, 1, and \Go{en-II12-s21}{§ 21}); for the point \(S_{1}\) --- and thus \(\mathfrak{S}\) as well --- always coincides with the center of gravity of curvature \(S\), and the same point \(R\) to which the smallest pedal figure \(v\) corresponds also traces the smallest figure \(w\).

2) If \(AB\) is an arc of a circle \(\mathfrak{V}\) whose radius equals \(a\), and \(\mathfrak{AB}\) is any continuously convex curve on whose convex side \(AB\) rolls; if, further, \(P_{1}\), \(P_{2}\), \(P_{3}\), \(\ldots\) \(P_{n}\) are any system of \(n\) points in the plane of the circle, with its center \(Q\) as their center of gravity and at distances \(r_{1}\), \(r_{2}\), \(r_{3}\), \(\ldots\) \(r_{n}\) from it, respectively; if we set
\[r_{1}^{2}+r_{2}^{2}+r_{3}^{2}+\cdots+r_{n}^{2} = s^{2},\]
and likewise denote by \(S\) the sum of the figures \(W_{1}\), \(W_{2}\), \(\ldots\) \(W_{n}\) traced by the \(n\) points, and by \(\mathfrak{S}\) the sum of the \(n\) eccentric circular sectors \(P_{1}AB\), \(P_{2}AB\), \(\ldots\) \(P_{n}AB\), then we have
\[S = \mathfrak{S}+\frac{1}{2}n(q+\mathfrak{q})a^{2}+\frac{1}{2}(q+\mathfrak{q})s^{2}. \tag{163}\]
If the \(n\) points \(P_{1}\), \(P_{2}\), \(\ldots\) lie on a circle concentric with \(\mathfrak{V}\) whose radius equals \(r\), then
\[S = \mathfrak{S}+\frac{1}{2}n(q+\mathfrak{q})(a^{2}+r^{2}). \tag{164}\]

If the curve \(\mathfrak{AB}\) or \(\mathfrak{U}\) is closed, the perimeters of \(\mathfrak{V}\) and \(\mathfrak{U}\) are in the ratio of two relatively prime integers \(v\) and \(u\), and \(\mathfrak{V}\) rolls exactly \(v\) times around \(\mathfrak{U}\), so that the \(n\) points return to their initial positions and we have
\[q = u2\pi, \quad \mathfrak{q} = v2\pi,\]
then each sector equals \(u\pi a^{2}\), and Eqs. (163) and (164) \NFolio{S2}{159}become
\[S = nu\pi a^{2}+n(u+v)\pi a^{2}+(u+v)\pi s^{2} \tag{165}\]
and
\[S = n(2u+v)\pi a^{2}+n(u+v)\pi r^{2}. \tag{166}\]

If \(\mathfrak{V}\) and \(\mathfrak{U}\) have equal perimeters, so that
\[v = u = 1,\]
then, respectively,
\[S = 3n\pi a^{2}+2\pi s^{2} \tag{167}\]
and
\[S = 3n\pi a^{2}+2n\pi r^{2}, \tag{168}\]
and if \(r\) equals \(a\), so that the \(n\) points lie on the circle \(\mathfrak{V}\) itself, then
\[S = 5n\pi a^{2}. \tag{169}\]

If the base \(\mathfrak{U}\) has a center, the figures \(W_{1}\), \(W_{2}\), \(\ldots\) \(W_{n}\) have equal areas in each of the latter two cases (168) and (169), so that for each figure separately we have, respectively,
\[W = 3\pi a^{2}+2\pi r^{2} \tag{170}\]
and
\[W = 5\pi a^{2}. \tag{171}\]

As we see, the preceding formulas too are independent of the particular nature of the base \(\mathfrak{U}\) (its equation, etc.) (see \Go{en-II12-s35}{§ 35}, IV, 1).

I have already put forward several of the theorems presented in this paper for proof in \Name{Crelle}'s Journal, vol. XVIII (cf. vol. II, pp. 63--74 of this edition).

\selectlanguage{english}\frenchspacing
\UnitStart{II13}{No. 13}{13. Curves of Double Curvature (1839)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1839), pp.~76--80}
\PaperTitle{\NFolio{S2}{163}On Some General Properties of Curves of Double Curvature.}
\Center{(Report on a paper read on April 25, 1839, at the Academy of Sciences in Berlin.)}
First, the characteristic property of the shortest line on any curved surface is proved in an elementary way; the consideration then turns to the famous theorem of \Name{Gauss} about the triangle formed on such a surface by three of those lines. \Name{Jacobi} (in \Name{Crelle}'s Journal, vol. XVI) has already simplified the proof of this theorem considerably and reduced it to another theorem that lends itself to geometric consideration. Here the proof is simplified still further, so that its grounds emerge from an almost immediate geometric intuition. The investigation also yields some properties of curves of double curvature. Let \(C\), then, be any such curve. The normal planes along it are known to touch a curved developable surface \(F\), which the author calls the ``evolute surface'' of the curve \(C\); these planes also touch the edge of regression (arête de rebroussement\Qm{58}\Qt{58}{``edge of regression''}) \(K\) of the surface \(F\), and the intersections of consecutive planes are the tangents to the curve \(K\), or the system of straight lines that the surface \(F\) contains. The edge of regression \(K\) is the locus of the centers of all the osculating spheres of the curve \(C\). The latter has infinitely many evolutes, all lying on the surface \(F\) and all shortest lines on it; each is the edge of regression of a developable surface, and any two of these surfaces intersect along the curve \(C\) at a fixed angle that is the same at every point. The centers of curvature of the curve \(C\) lie on a definite curve \(M\) on the surface \(F\); it is a shortest line on that surface. If a plane \(E\) rolls without slipping as a tangent plane \NFolio{S2}{164}on the surface \(F\) (and is thus one of the normal planes just mentioned), the curve \(C\) always intersects it at the same point \(P\), or, put another way, a particular point \(P\) of the plane traces the curve \(C\). In this way each point of the rolling plane \(E\) traces a curve \(C\) of double curvature, and this family of curves has the same evolute surface \(F\) in common; their curves of centers of curvature (\(M\)), on the other hand, are different, as are their evolutes. Conversely, if the plane \(E\) is taken as fixed and the evolute surface \(F\) is allowed to roll on it, so that the surface is developed onto the plane, then once again the curve \(C\) always passes through the same point \(P\) of the plane, so that we can say it reduces to that point. The edge of regression \(K\), on the other hand, is bent into a different curve \(K_{1}\) of the same length, with the same radii of curvature at corresponding points. The various evolutes of the curve \(C\) develop on the fixed plane into straight lines, all passing through the point \(P\). The curve of centers of curvature \(M\) is imprinted on the fixed plane as another definite curve \(M_{1}\) of unchanged length; this curve is precisely the locus of the feet of the perpendiculars dropped from the point \(P\) to the tangents of the curve \(K_{1}\). These perpendiculars themselves equal the corresponding radii of curvature of the curve \(C\), just as the rays that join the point \(P\) to the points of contact of the tangents equal the radii of the corresponding osculating spheres. Further, the area between the curve \(K_{1}\) and the pedal curve \(M_{1}\) equals that of the corresponding part of the evolute surface \(F\) between its edge of regression \(K\) and the curve of centers of curvature \(M\); etc. The relations among the various quantities --- the radius of curvature of the curve \(C\), the radius of the osculating sphere, the angle the two make with each other, and the arc elements of the curves \(C\) and \(K\) --- that \Name{Jacobi} expressed in a particularly symmetric form in vol. XIV of \Name{Crelle}'s Journal can thus also be derived from plane curves: they are properties of the curve \(K_{1}\) and the pedal curve \(M_{1}\). Conversely, the theorems about pedal curves that the author proved in a paper read last year\Fn{Cf. vol. II, pp. 97--157 of this edition.} carry over just as directly to curves of double curvature, in particular the theorem about the pedal curve whose area is a minimum.

The theorems just outlined are also of particular interest in the special case where the evolute surface \(F\) is an arbitrary conical surface and \(C\) is therefore a spherical curve. The curve \(M_{1}\) is then always a circular arc whose radius is exactly half the radius of the sphere \NFolio{S2}{165}on which \(C\) lies. Another special case is when the radius of the osculating sphere of the curve \(C\) is constant throughout. The two curves \(C\) and \(K\) then have a definite reciprocity: each is the locus of the centers of the osculating spheres of the other, and at the same time the locus of its centers of curvature, so that the radius of curvature is constant for both and equals the radius of the osculating sphere. If in this case the evolute surface \(F\) of either curve is developed onto a plane \(E\), then \(K_{1}\) becomes a circle with center \(P\) and radius equal to that constant radius. If, in particular, one curve is a helix, a cylindrical spiral, then the other is of the same kind; the cylinders on which they lie have the same axis; the sum of the angles of inclination of the two spirals is a right angle. Thus if one angle equals \(45^{0}\), the other is equal to it, and the spirals then lie on the same cylinder and are symmetrically equal, that is, one winds to the right and the other to the left around the cylinder. This is the basis of the simple and rigorous solution of a problem that arises in engineering (with the cloth-shearing machine).

The author also notes in passing that, in the course of occasional investigations into the curve of shortest perimeter, he arrived at a new and very general theorem, namely: ``If on any curved surface a polygon bounded by arbitrary arcs is given, and another figure of given perimeter is to be drawn inside it so that its boundary line meets each side of the polygon but extends beyond none of them, although it may share stretches with them, and so that its area is a maximum, then its characteristic property is this: 1) all parts of its perimeter that do not lie on the sides of that polygon are of the same kind as the curve of shortest perimeter, so that if we lay a developable surface tangent to the given surface along such a part and then develop it, that part becomes a circular arc; 2) all these circular arcs have equal radii; and finally 3) each of those sides of the polygon, considered separately, is cut at equal angles by the two parts that meet it, or, in particular, is touched by both.''

\selectlanguage{english}\frenchspacing
\UnitStart{II14}{No. 14}{14. Quadrature of Various Curves (1840)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1840), pp.~46, 47}
\PaperTitle{\NFolio{S2}{169}On a Simple Principle for the Quadrature of Various Curves.}
\Center{(Report on a paper read on February 17, 1840, at the Academy of Sciences in Berlin.)}
An elementary consideration makes it easy to find the quadrature of many curves without knowing their equations, provided only that certain geometric conditions are given that determine or generate the curves. The principle of this quadrature rests on the following theorems:

1) ``If in a plane a variable ray \(a\) moves about its fixed endpoint and a variable tangent \(b\) moves along a fixed, continuously convex curve, both with the same angular velocity and on the condition that at each instant
\[a = b,\]
then the areas swept out by \(a\) and \(b\) are always equal.''

2) ``If three variable rays \(a\), \(b\), \(c\) move in a plane about their fixed endpoints with the same angular velocity and on the condition that at all times
\[c^{2} = a^{2}+b^{2},\]
then the area of the figure (sector) swept out by the ray \(c\) equals the sum of the areas swept out by \(a\) and \(b\).''

From these theorems a more elaborate theorem follows easily, namely: ``If any number of variable rays \(a_{1}\), \(a_{2}\), \(a_{3}\), \(\ldots\) move about their fixed endpoints and any number of variable tangents \(b_{1}\), \(b_{2}\), \(b_{3}\), \(\ldots\) move along fixed, continuously convex curves, all with the same angular velocity, and if at each instant there is a fixed relation between the squares of the rays and tangents, with the proviso that the squares may be \NFolio{S2}{170}combined with one another only by addition and subtraction, then the same relation holds for the areas swept out by the rays and tangents.''

If the individual squares of the rays and tangents are multiplied by given coefficients, we must also multiply the corresponding areas by those coefficients.

It turns out that infinitely many curves can be determined by geometric conditions and their areas found directly by the stated theorems, without first having to find their equations. Among the simplest examples are, in particular, the various pedal curves for the conic sections, which are of the fourth degree for the ellipse and hyperbola, but only of the third degree for the parabola. Then there are the so-called tractories or tractrices; etc. Many theorems in the author's paper\Fn{Ueber den Krümmungs-Schwerpunct ebener Curven. Cf. vol. II, pp. 97--159 of this edition.} of April 5, 1838, can also be derived from the present principle.

\selectlanguage{english}\frenchspacing
\UnitStart{II15}{No. 15}{15. Parallel Surfaces (1840)}
\Source{\emph{Monatsbericht der Akademie der Wissenschaften zu Berlin} (1840), pp.~114--118}
\PaperTitle{\NFolio{S2}{173}On Parallel Surfaces.}
\Center{(Report on a paper read at the Berlin Academy of Sciences on May 14, 1840.)}
As is well known, parallel plane curves are curves that are everywhere the same distance apart, or that have common normals, or that are involutes of one and the same curve. \Name{Leibniz} seems to have been the first to suggest such curves; \Name{Kästner} and \emph{de Prasse} later studied them. More recently, \Name{Crelle} stated and proved two important theorems about them (Annales de Mathém.). These two theorems can also be reached by elementary means. If a circle of constant radius \(h\) rolls on a given curve \(A\), its center traces a curve \(B\) parallel to \(A\). Now if the curve \(A\) is taken to be a polygon to begin with, the two properties just mentioned follow at once. Namely, \(B\) is equal to \(A\pm h\varphi\), where \(\varphi\) is the angle between the common normals at the endpoints of the arcs \(A\), \(B\) (or the total curvature of the arc \(A\)); and the area enclosed by the two arcs and those normals is equal to \(\frac{1}{2}h(A+B)\). The latter theorem was already proved in this way in the paper of April 5, 1838\Fn{Cf. vol. II, p. 97--159 of this edition.}.

For curves of double curvature, parallelism can be defined by \Sp{constant distance} in a narrower or a broader sense: either along \Sp{straight} lines or along specified \Sp{curved} lines. Imagine any curved surface \(F\) through the given curve \(A\) (of double curvature), and on it all the shortest lines perpendicular to \(A\). Cut off from them (on the same side of \(A\)) pieces of equal length \(h\); then their endpoints lie on a curve \(B\), which is perpendicular to those same shortest lines and is called parallel to the curve \(A\) (\emph{Gauss Disqu. gen. cir. supf. curv.\Qm{59}\Qt{59}{``General Investigations of Curved Surfaces.''}}). Now if the surface \(F\) is made of straight lines (that is, generated by the motion of a straight line), and \(A\) is perpendicular to the \NFolio{S2}{174}straight lines, these are the system of shortest lines just mentioned, along which one must lay off the constant length \(h\) to get the curve \(B\) parallel to \(A\). And if, in particular, the surface \(F\) is developable, its edge of regression is a common evolute of the parallel curves \(A\) and \(B\); only in this case do these curves have the property that their tangents at corresponding points are parallel as well. For any parallel curves \(A\) and \(B\) on a developable surface \(F\), the second theorem above holds in an analogous way, as follows at once when the surface is developed onto a plane. --- Parallel spherical curves \(A\), \(B\) have the special property that they also lie on a developable surface \(F\) and are normal to its system of straight lines, so that both their spherical distance \(h\) and their straight-line distance \(g\) are constant: the former (\(h\)) is an arc of a great circle (a shortest line on the sphere), and the latter (\(g\)) is the corresponding chord. The difference between the arcs \(A\) and \(B\) can be given here in two different ways, according to the two surfaces on which they lie. It is even easier to find the areas that the arcs \(A\) and \(B\), together with their end normals, bound on the two surfaces. These areas depend on one another: the spherical area is to the area on the surface \(F\) made of straight lines as \(g\) is to \(\sin h\).

The same notion as for curves can be used to define parallel curved surfaces. Two surfaces \(A\) and \(B\) are to be called parallel if they have common normals, or if they are everywhere the same distance apart, etc. Conversely, it follows that if equal pieces of length \(h\) are cut off along the normals to the surface \(A\), all on the same side of it, their endpoints lie on a surface \(B\) parallel to \(A\); or, if a sphere of constant radius \(h\) rolls on the given surface \(A\), its center \(M\) traces a surface \(B\) parallel to \(A\). From this way of generating parallel surfaces \(A\), \(B\), it is easy to find expressions for their difference and for the volume between them. Imagine for a moment that the given surface \(A\) is polyhedral and let the sphere \(M\) roll on its convex side. We see that the surface \(B\) and the space between the two surfaces consist of the following parts:

\(\alpha\)) While the sphere rolls on the same face \(a\) of \(A\), its center traces a plane polygon \(a_{1}\) in the surface \(B\) equal to \(a\), and the solid region between the parts \(a\) and \(a_{1}\) of the surfaces is a right prism whose volume is equal to \(ha\). The sum of all such polygons \(a_{1}\) is equal to \(A\) and the sum of all the prisms is equal to \(hA\).

\(\beta\)) As long as the sphere touches one and the same edge \(\gamma\) of \(A\), its center \(M\) traces a piece \(\gamma_{1}\) of \(B\) that belongs to a right \NFolio{S2}{175}cylindrical surface with \(\gamma\) as its axis and \(h\) as its radius, and the solid region between \(\gamma\) and \(\gamma_{1}\) is a sector \(c\) of the cylinder. If the exterior dihedral angle at the edge \(\gamma\) is called \(\varphi\), then
\[\gamma_{1} = \gamma h\varphi \text{ and } c = \frac{1}{2}\gamma h^{2}\varphi.\]
If the sum of all such pieces of surface \(\gamma_{1}\) is denoted by \(K\) and the sum of all the cylindrical sectors \(c\) by \(C\), then
\[K = h\Sigma(\gamma\varphi) \text{ and } C = \frac{1}{2}hK = \frac{1}{2}h^{2}\Sigma(\gamma\varphi).\]

\(\gamma\)) As long as the sphere touches the same vertex \(\varepsilon\) of the polyhedral surface \(A\), its center traces a spherical polygon \(\varepsilon_{1}\) in the surface \(B\). It has as many sides as the vertex \(\varepsilon\) has edges, and these sides measure the exterior dihedral angles at those edges. The region between the vertex \(\varepsilon\) and the polygon \(\varepsilon_{1}\) is what is called a spherical pyramid \(p\), whose volume is equal to \(\frac{1}{3}h\varepsilon_{1}\). Let the sum of all the spherical polygons \(\varepsilon_{1}\) be called \(E\) and the sum of the pyramids \(p\) be \(P\); then
\[E = \Sigma\varepsilon_{1} \text{ and } P = \frac{1}{3}h\Sigma\varepsilon_{1} = \frac{1}{3}hE.\]

Thus for the surface \(B\) and for the volume \(I\) between the two surfaces \(A\) and \(B\) we have the following expressions:
\[B = A+h\Sigma(\gamma\varphi)+\Sigma\varepsilon_{1} = A+K+E, \tag{1}\]
\[I = hA+\frac{1}{2}h^{2}\Sigma(\gamma\varphi)+\frac{1}{3}h\Sigma\varepsilon_{1} = hA+\frac{1}{2}hK+\frac{1}{3}hE; \tag{2}\]
or, if any particular length of the arbitrary distance \(h\) is taken as the unit and set equal to \(1\), and if in this case the quantities \(K\) and \(E\) are denoted by \(k\) and \(e\), so that in every other case \(K\) equals \(hk\) and \(E\) equals \(h^{2}e\), then we have:
\[B = A+hk+h^{2}e, \tag{3}\]
\[I = hA+\frac{1}{2}h^{2}k+\frac{1}{3}h^{3}e = \frac{1}{2}h(A+B-\frac{1}{3}h^{2}e). \tag{4}\]

The constant \(k\) is a quantity with the dimensions of length, namely
\[k = \Sigma(\gamma\varphi),\]
that is, the sum of the products of the edges of the polyhedron \(A\) and the adjacent exterior dihedral angles, the latter expressed as numbers; whereas \(e\), equal to \(\Sigma\varepsilon_{1}\), is a number, namely the sum of the numerical values of the polar solid angles corresponding to the vertices \(\varepsilon\) of the polyhedron \(A\). Since the quantities \(k\) and \(e\) depend only on the curvatures of the surface \(A\), let them be called its \Sp{sums of curvature}, namely ``\Sp{\(k\) the sum of the curvature of the edges}'' and ``\Sp{\(e\) the sum of the curvature of the vertices}.''

The formulas above plainly remain valid when the polyhedral surface \(A\) becomes a curved surface. In this case, however, we arrive at new expressions for the quantities \(B\) and \(I\), as well as for \(k\) and \(e\).

At any point of the given surface \(A\), let the principal radii of curvature be \(r\) and \(r_{1}\), and the element of area be \(a\). At the corresponding \NFolio{S2}{176}point of the surface \(B\) parallel to \(A\), let the element of area be called \(b\); then
\[b = a\left(1+\frac{h}{r}\right)\left(1+\frac{h}{r_{1}}\right) = a+h\left(\frac{a}{r}+\frac{a}{r_{1}}\right)+h^{2}\frac{a}{rr_{1}}. \tag{5}\]

Thus for the sum of all the elements \(b\), or for the area \(B\), we have
\[B = A+h\Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right)+h^{2}\Sigma\frac{a}{rr_{1}}, \tag{6}\]
and for the volume \(I\) we have:
\[I = hA+\frac{1}{2}h^{2}\Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right)+\frac{1}{3}h^{3}\Sigma\frac{a}{rr_{1}}. \tag{7}\]
From formulas (3) and (6) it follows that
\[k = \Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right) \tag{8}\]
and
\[e = \Sigma\frac{a}{rr_{1}}. \tag{9}\]
This shows what the quantities \(\Sigma\left(\frac{a}{r}+\frac{a}{r_{1}}\right)\) and \(\Sigma\frac{a}{rr_{1}}\) mean for the curved surface \(A\). Together they are the ``\Sp{total curvature}'' of the surface \(A\). \Name{Gauss} gives this name to the expression \(\Sigma\frac{a}{rr_{1}}\) alone, which, however, represents only the sum of the curvature of the vertices \(e\).

The quantity \(e\) can be determined in general; the quantity \(k\) cannot. In some special cases, however, \(k\) can be reduced to \(e\), for example when the sum of the radii of curvature \(r+r_{1}\) is a constant \(s\) at every point of the surface \(A\), for then
\[k:e = s:1.\]

If in particular \(A\) is a \Sp{minimal} surface, then, as is well known, its radii of curvature at each point are equal and opposite, so that
\[r = -r_{1} \text{ and } \frac{a}{r}+\frac{a}{r_{1}} = 0 \quad \text{(also } k = 0),\]
and hence
\[B = A-h^{2}\Sigma\frac{a}{r^{2}}, \tag{10}\]
that is, ``every minimal surface \(A\) has the following property: 1) at every point of it the curvature of the edges \(\frac{a}{r}+\frac{a}{r_{1}}\) is zero; 2) among all surfaces \(B\) parallel to it, it is a \Sp{maximum}, and of these surfaces (\(B\)) any two that are equally far from it (on opposite sides) are equal in area.''

\selectlanguage{english}\frenchspacing
\UnitStart{II16}{No. 16}{16. Maximum and Minimum, I (1841)}
\Source{Laid before the Paris Academy in 1841. German text first in these \emph{Works}, 1882; in French in \emph{J.~reine angew. Math.} 24 (1842), pp.~93--162, and in \emph{J.~Math. Pures Appl.} 6 (1841), pp.~105--170}
\PaperTitle{\NFolio{S2}{179}On Maximum and Minimum of Figures in the Plane, on the Sphere, and in Space in General.}
\Center{First Paper.}
\Center{With Plates IX--XI, \Go{en-fig-II16.1}{Fig. 1}--\Go{en-fig-II16.19}{19}.}
\NFolio{S2}{178}This and the following paper, which \Name{Steiner} had submitted to the Paris Academy (\emph{Compt. rend.} XII. 1841, p. 479), appear here in print for the first time from the original German manuscript. In French translation the first was published in \Name{Liouville}'s Journal (vol. VI, p. 105--170) and in \Name{Crelle}'s Journal (vol. XXIV, p. 93--162), the second only in the latter (vol. XXIV, p. 189--250).

\Center{First Paper.}
Investigating the properties that give rise to a \Sp{maximum} or a \Sp{minimum} in geometrical figures presents unusual difficulties, and it seems that not enough has been done so far to overcome them, or at least not with enough success. Of the two methods usually distinguished in treating the subject, one, the \Sp{synthetic}, has been badly neglected and was generally thought so inadequate that it had to be set aside, while the other, the \Sp{analytic}, was fondly imagined to possess every advantage. But the general rules that analysis gives for this purpose are in many cases no easy road to the goal; indeed, they often seem quite unsuited to showing the real nature or the true cause of the maximum and minimum, while in other cases they point only to some property more or less remote from the original cause, though dependent on it, and not to the cause itself. It therefore seemed advisable to take a different line of inquiry, or rather to return to the abandoned method, and above all to look for the underlying causes that give rise to maxima and minima in this field. Now even if no single common fundamental principle can be laid down for everything we are to consider, there are nevertheless several fundamental properties, each of which gives rise to a system of closely connected theorems. Along the way one comes upon many theorems whose proof outside this setting might often present great difficulties, for example theorems 62 and 65 in the following paper. \NFolio{S2}{180}The fundamental properties are, as it were, the seed from which the theorems, together with their connections, grow as necessary consequences; but this dependence might well be considered more important, or hold greater interest, than the individual theorems themselves.

We owe the most comprehensive work on the elementary treatment of maxima and minima in geometry to \Name{Lhuilier}\Fn{\emph{De relatione mutua capacitatis et terminorum figurarum}\Qm{60} etc. Varsaviae 1782 and \emph{Abrégé d'isopérimétrie élémentaire}\Qm{61} etc. Genêve.}\Qt{60}{``On the Mutual Relation of the Content and the Boundaries of Figures.''}\Qt{61}{``Compendium of Elementary Isoperimetry.''}. He used the synthetic method in his investigations and maintained that it was the most suitable for the purpose. With good judgment he brought together everything his predecessors had done along these lines, from the first attempts of the Greeks to the work carried on by \Name{R. Simson} and others; he improved it with discernment and extended it considerably. Unfortunately his successors abandoned this natural course; they did often cite his work and borrow individual examples from it --- but they did not follow the method that runs through it. Rather than improving on that natural way of looking at things, they preferred to resort to artificial means, to calculation; indeed, even where they proceeded geometrically, they disdained to take over the simple proofs he had given along with the theorems (as, for example, \Name{Legendre}, \Name{M. Hirsch}, and others). So the beautiful simplicity and elegance of the proofs, and the organic connection of the theorems, faded more and more, and the further development one could have wished for the whole doctrine came imperceptibly to a standstill. Misled by the almost effortless mechanism by which calculation solves a certain class of problems, some wanted to leave everything to this convenient aid, to the point of thinking they ought even to advise against the synthetic method. But in this they were surely just as mistaken as \Name{Lhuilier} was in claiming that many theorems could not be proved at all by differential calculus. In these investigations, to be sure, the difficulties are very great and varied, and the open questions numerous; but that is just why the two methods do not yet seem to me entitled to exclude each other or set themselves above each other. Rather, both, separately and together, may well have their hands full for a long time yet before they gain even some command of the subject; only then should their relative merits be judged.

For in fact no part of geometry seems to present as many difficulties as this one. Wherever one tries to proceed comprehensively, alongside the easiest problems one at once finds others quite unexpectedly hard to deal with. There is the further peculiarity that in many cases a great deal depends on \NFolio{S2}{181}how one approaches the theorem or problem; for one often meets with insurmountable obstacles from one direction, while from another one reaches the goal by the most trivial means (as, for example, in theorem 26 on spherical polygons in the following paper). What is true in this respect of individual theorems is also true of whole systems of theorems. In several lines of inquiry I believe I have more or less found the most favorable approach, in that I found fundamental theorems from which a long series of theorems can be developed with ease and elegance. But again, in the middle of such a series, questions arise whose answers call for new means of a quite different sort. The difficulties are especially great, however, in investigations in space (in solid geometry); here, when it comes to which has the advantage, the two methods do not have much to reproach each other with, for so far both have accomplished so little that there is hardly so much as a real beginning to be glad of.

Now even if, in my view, the synthetic method is best suited to investigating and establishing those fundamental theorems, as well as to their immediate development, the help of analysis would be by no means out of place with the questions that arise later, so that in suitable cases the subject may be pursued further. The investigations of the former must first lay the right foundation for the latter, so that it can then bring its strength to bear and build on it successfully; that is how things have generally gone in geometry, without people always admitting it.

I have already published several samples of what I have attempted on this subject\Fn{In \Name{Crelle}'s \emph{Journal für Mathem.} and in the \emph{Schriften der Königl. Akademie der Wissenschaften zu Berlin.} The reports of the same Academy also give the contents of a few papers not yet in print. (Cf. vol. II, p. 28, p. 75, and \Go{en-f-S2-165}{p. 165} of this edition.)}. The present paper deals in particular with the relations between the perimeter and the area of figures in the plane and on the sphere; it gives only the first of the five ways in which I have developed this part of the subject. All five methods of proof apply to plane figures; they differ only in the line of thought that leads to the main theorem, but along each of these routes many theorems present themselves of their own accord that might be proved only with difficulty on the others. Besides the method of proof in the present paper, the second likewise applies to spherical figures, whereas figures in space can be treated in anything like the same way only by the three remaining methods.

\NFolio{S2}{182}The first method of proof, the only one used in this paper, is to infer a certain main theorem from two simple fundamental theorems, and then to develop the other theorems from it. For in doing so we see that there is a peculiar connection among the very figures to which a maximum or a minimum belongs: they are in a sense only parts of the figure to which the main theorem refers, and the grounds on which it rests also account for all those more involved, seemingly more difficult theorems.

\ShortRule
\Head{\HeadMark{II16-h3767}{First Section. On Plane and Spherical Figures. First Method of Proof. § 1. Fundamental Theorems for Plane Figures}First Section.\NL On Plane and Spherical Figures.\NL First Method of Proof.\NL § 1. Fundamental Theorems for Plane Figures.}
\SecKey{II16-s1}1. \Sp{Lemma.} The apices of all isosceles triangles on the same base lie on the straight line that cuts the base at right angles at its midpoint. Of any two such triangles, the greater in area is the one with the greater perimeter, and conversely.

\SecKey{II16-s2}2. \Sp{Lemma.} The areas of arbitrary triangles on the same base are in the ratio of their altitudes. If the triangles have equal areas and lie on the same side, their apices lie on a straight line parallel to the base.

\Head{\HeadMark{II16-h3770}{First Fundamental Theorem}First Fundamental Theorem.}
\SecKey{II16-s3}3. I. ``\Sp{Of all possible triangles on the same base and with the same perimeter, the isosceles triangle has the greatest area.}''

II. ``\Sp{Of any two of these triangles, the one with the smallest or largest angle at the base, or with the shortest or longest leg, has the smaller area; and conversely.}''

\Sp{Proof.} I. Of the two triangles \(ACB\), \(ADB\) (Plate IX, \Go{en-fig-II16.1}{Fig. 1}) on the base \(AB\), let the first be isosceles, so that
\[AC = BC,\]
\NFolio{S2}{183}and, as the theorem requires, let
\[AC+BC = AD+BD.\]
Since the areas of the triangles always have a piece \(AEB\) in common\Fn{For the apex of either triangle can never lie inside the other (\Name{Euclid}, Book I, Proposition 21).}, the theorem is proved if we show that triangle
\[AEC > BED.\]

\Figs{\OneFig{II16.1}{1}}
Since angle
\[\alpha = \beta,\]
we have \(\beta > \gamma\), and hence \(AE > BE\). Take
\[EF = EB.\]
If \(ED\) is laid off from \(E\) along \(EC\), say
\[EG = ED,\]
then the endpoint \(G\) must fall between \(E\) and \(C\). For if it fell at \(C\), we would have
\[ED = EC,\]
and so triangles \(BED\) and \(FEC\) would be congruent; hence
\[FC = BD.\]
Further, we would have
\[BC = FD,\]
and consequently, since by hypothesis
\[AC+BC = AD+BD,\]
\(BD+AF\) or \(FC+AF\) would have to be equal to \(AC\), that is, the sum of two sides of triangle \(AFC\) would be equal to the third, which is impossible. Still less can the point \(G\) fall beyond \(C\), say at \(H\), for then by the same reasoning we would have
\[AF+FH+HC = AC,\]
that is, the broken line \(AFHC\) would be equal to the straight line \(AC\). Thus the endpoint \(G\) can only fall between \(E\) and \(C\). But then triangle
\[FEG = BED,\]
so triangle \(AEC > BED\), and consequently the isosceles triangle \(ACB\) is also greater than the triangle \(ADB\) with unequal legs.

II. If \(ACB\) and \(ADB\) (Plate IX, \Go{en-fig-II16.2}{Fig. 2}) are any two triangles of equal perimeter (so the first need not be isosceles, as it was before), and we assume that of their four angles at the base \(\gamma\) is the smallest, so that \(\gamma < \beta\), it can be shown just as before (I) that triangle \(ADB < ACB\), that is, that the triangle with the smallest angle at the base has a smaller area than the other. \NFolio{S2}{184}To see that triangle \(ADB < ACB\) also follows on assuming either that \(\delta\) is the largest angle, or that \(BD\) is the shortest leg or \(AD\) the longest, we can reason as follows. First, these three conditions hold together with the preceding assumption, \(\gamma < \beta\). For to show that \(\delta\) is the largest angle, that is, that \(\delta > \alpha\) if \(\gamma < \beta\), we need only turn triangle \(ADB\) over into the position \(AD_{1}B\), so that the angles \(\gamma\), \(\delta\) take the positions \(\gamma_{1}\), \(\delta_{1}\), and thus
\[\gamma_{1} = \gamma \text{ and } \delta_{1} = \delta;\]
for the apex \(D_{1}\) must then lie beyond the side \(AC\), because \(\beta > \gamma\) and \(\gamma\) equals \(\gamma_{1}\), in which case evidently \(\delta_{1} > \alpha\) or \(\delta > \alpha\). To show further that \(BD\) is the \Sp{shortest} and \(AD\) the \Sp{longest} leg, I claim that \(AD\) can be neither \Sp{equal to} nor \Sp{shorter than} \(AC\), so that only \(AD > AC\) and hence \(BC > BD\) is possible. For if
\[AD = AC,\]
then we would also have
\[BC = BD,\]
and triangle \(ACB\) would consequently be congruent to \(ADB\). But if \(AD < AC\), then \(BD > BC\), and in triangles \(ACD\) and \(BCD\) we would have angle \(ACD < ADC\), and at the same time angle \(BCD > BDC\), which is impossible. Consequently
\[AD > AC \text{ and } BD < BC.\]
It now follows in the same way for triangles \(ACB\) and \(AD_{1}B\) that \(BD_{1} > BC\) and \(AD_{1} < AC\), or that
\[AD > BC \text{ and } BD < AC.\]
Thus \(BD\) is in fact the shortest and \(AD\) the longest of all four legs. It is now easy to reason indirectly that, conversely, each of the three conditions just mentioned implies the first, \(\gamma < \beta\), and so always implies the assertion of the theorem, ``triangle \(ADB < ACB\)''; and that, likewise, under the assumption ``triangle \(ADB < ACB\)'' all four relations hold at once.

\Figs{\OneFig{II16.2}{2}}
The second part (II) of the theorem, as we see, includes the first (I), which states the maximum, as a special case. Each part has its own use in what follows.

\SecKey{II16-s4}4. \Sp{Of all triangles on the same base and with the same area, the isosceles triangle has the smallest perimeter.}

\Sp{Proof.} Let \(G\) be the isosceles triangle and \(U\) any triangle with unequal legs on the same base and with the same area. On the same base, imagine a second isosceles \NFolio{S2}{185}triangle \(G_{1}\) with the same perimeter as \(U\). Then \(G_{1} > U\) (3), and hence, since \(U\) equals \(G\), we also have \(G_{1} > G\); therefore, further,
\[\text{perimeter } G_{1} > \text{ perimeter } G \quad (1),\]
and consequently also
\[\text{perimeter } U > \text{ perimeter } G.\]

\SecKey{II16-s5}5. \Sp{Of all triangles with the same perimeter, the equilateral triangle has the greatest area.} And conversely: \Sp{Of all triangles with the same area, the equilateral triangle has the smallest perimeter.}

\Sp{Proof} I. The triangle that is to have the greatest possible area for a given perimeter must be isosceles on each side taken as its base (3); so any two sides, and consequently all three sides, must be equal to one another.

Even though there is nothing to object to in the correctness and rigor of this proof, it is somewhat unsatisfying in one respect: if an equilateral triangle and any non-equilateral triangle of the same perimeter are given, the proof does not let us show directly that the former really has a greater area than the latter. To remedy this defect, \Name{Lhuilier} gave a different proof, based on repeatedly transforming the given non-equilateral triangle into isosceles triangles of the same perimeter, and so coming closer and closer to the equilateral triangle by an infinite process\Fn{For example, let any non-equilateral triangle \(U\) be given. Imagine an isosceles triangle \(G\) of the same perimeter on its base; then \(G > U\). Let the difference between the base and a leg of triangle \(G\) be equal to \(u\). On one of these legs, taken as the base, imagine a new isosceles triangle \(G_{1}\) of the same perimeter; then \(G_{1} > G\), and the difference between the base and a leg of triangle \(G_{1}\) will be equal to \(\frac{1}{2}u\). If we continue in this way, we get a series of isosceles triangles \(G\), \(G_{1}\), \(G_{2}\), \(G_{3}\), \(\ldots\) of equal perimeter, each greater than the preceding one, while the difference between the base and a leg grows smaller and smaller; in fact, these differences form the decreasing geometric progression
\[u, \quad \frac{1}{2}u, \quad \frac{1}{4}u, \quad \frac{1}{8}u, \quad \ldots \quad \frac{1}{2^{\infty}}u.\]
Thus the triangles \(G\), \(G_{1}\), \(G_{2}\), \(\ldots\) come closer and closer to the equilateral triangle, which is to be taken as the limit or last member of their series, and whose area is therefore a maximum.}. But even this proof does not give the satisfaction we were looking for. With the following proof I sought to meet the requirement.

\Sp{Proof} II. Let any non-equilateral triangle \(U\) be given. On its longest side, taken as the base, construct an isosceles triangle \(G\) of the same perimeter; then \(G > U\) (3). Let triangle \(G\) be \NFolio{S2}{186}\(ACB\) (Plate IX, \Go{en-fig-II16.3}{Fig. 3}). The base \(AB\) is therefore greater, and each of the two legs \(AC\), \(BC\) is less, than a third of the perimeter. Let the piece \(BD\) of the base be a third of the perimeter. On the extension of the adjacent leg \(BC\), take the point \(E\) so that triangle \(DEB\) has the same perimeter as \(ACB\), that is, so that
\[DE+EC = DA+AC\]
(because \(BC\) and \(BD\) are parts of both perimeters)\Fn{The point \(E\) can also easily be constructed by solving the familiar problem: ``To construct a triangle from one side \(BD\), an angle \(B\) at that side, and the sum of the two remaining sides \(BE+DE\).''}. Since \(BC\) is less than a third of the perimeter, we have \(BD > BC\), hence angle \(x > y\), and therefore angle \(ADC > ECD\), so that triangle \(ECD > ADC\) (3, II), and so finally triangle
\[DEB > ACB \text{ or } DEB > G.\]
Let triangle \(DFB\) be equilateral, and thus have the same perimeter as \(DEB\) (as well as \(G\) and \(U\)), since \(DB\) is a third of that perimeter. Then triangle \(DFB > DEB\) (3), so \(DFB > G\) as well, and hence all the more
\[DFB > U.\]
This proof of the theorem is as plain to the eye as it is rigorous.

\Figs{\OneFig{II16.3}{3}}
The converse theorem is easily proved indirectly, as the preceding one (4) was, or it can also be deduced from that theorem.

\Head{\HeadMark{II16-h3784}{Second Fundamental Theorem}Second Fundamental Theorem.}
\SecKey{II16-s6}6. ``\Sp{If two sides of a triangle are given, it has the greatest area when they include a right angle.}''

\Sp{Proof.} If we take one of the given sides as the base, the greater the altitude, the greater the area of the triangle; but the altitude is obviously greatest when it equals the other given side, that is, when the latter is perpendicular to the base.

To make the proof easier to see and bring it more closely into line with the proof of the analogous spherical theorem (14) below, we can proceed as follows:

Let \(AB\) (Plate IX, \Go{en-fig-II16.4}{Fig. 4}), one of the given sides, be taken as the fixed base. Then the locus of the apices of all the triangles possible with the given sides is a circle \(FCG\) with \(A\) as its center and the other given side \(AC\) as its radius. If we draw straight lines \(FG\), \(DE\), \(\ldots\) parallel to the base \(AB\) and cutting the circle, the two points of intersection of each are the apices of two triangles with the given sides, for example triangles \(ADB\) and \NFolio{S2}{187}\(AEB\), which have equal areas. This area grows greater the farther that straight line is from the base. But it is obviously farthest away when it touches the circle at \(C\), where, then, it corresponds to just one triangle \(ACB\). Consequently this triangle has the greatest area of them all, and also has the property that the given sides \(AB\), \(AC\) include a right angle.

\Figs{\OneFig{II16.4}{4}}
\SecKey{II16-s7}7. \Sp{If the sum of two sides of a triangle is given, it has the greatest area when they are equal and perpendicular to one another.}

\Sp{Proof.} However the given sum is divided between the two sides, each time the triangle has the greatest area when it is right-angled between them (6). So all we still have to show is that of all these right-angled triangles the isosceles one is the largest. On the hypotenuse of one of the triangles with unequal legs, imagine an isosceles triangle with the same sum of its legs; this triangle is larger than the first, but smaller than the right-angled isosceles triangle mentioned, whose legs are equal to its own.

These additions follow as well: ``That the product of the two segments of a given straight line is greatest when the segments are equal,'' or: ``That of all parallelograms with the same sides the rectangle is the largest, and that of all rectangles with the same perimeter the square is the largest.''

\Head{\HeadMark{II16-h3792}{§ 2. Fundamental Theorems for Spherical Figures}§ 2. Fundamental Theorems for Spherical Figures.}
\SecKey{II16-s8}8. \Sp{Lemma.} For all isosceles spherical triangles on the same base, the vertex opposite the base lies on the great circle (largest circle) that cuts the base at right angles at its midpoint. Of any two of these triangles, the greater in area is the one with the greater perimeter, and conversely.

\SecKey{II16-s9}9. \Sp{Lemma.} For arbitrary spherical triangles on the same base, the area is \Sp{smaller} or \Sp{greater} according as the circle through the apex of the triangle (in each case) and the opposite points\Fn{Of the endpoints of a diameter of the sphere, each is called the ``\Sp{opposite point}'' of the other.} of the endpoints of its base inclines \Sp{less} or \Sp{more} away from the base (that is, according as the angle between the circle and the base is \Sp{smaller} or \Sp{greater}), so that the apices of all triangles that have the same area lie on the same circle, and conversely\Fn{I first published this theorem in a paper entitled ``\Sp{Verwandlung und Theilung sphärischer Figuren durch Construction}'' in \Name{Crelle}'s \emph{Journ. für Mathem.}, vol. II, p. 45, March 1827 (cf. vol. I, p. 101 of this edition). It served as the foundation of that paper and was meant to bring spherical and plane geometry into closer agreement in the operations named. Although part of the theorem had first been proved by \Name{Lexell} and later by \Name{Legendre}, it was only with the essential addition, ``\Sp{That the circle containing the apices of all triangles of equal area passes through the opposite points of the endpoints of the base},'' that it became really convenient to use. For readers who do not have access to the cited paper, I will briefly outline the proof of the above theorem here. The necessary figures can easily be drawn from the description.\NPar 1. In an isosceles spherical triangle the angles at the base are equal.\NPar 2. In every spherical quadrilateral \(ABCD\) inscribed in a circle, the sums of the opposite angles are equal, so that
\[A+C = B+D.\]
For if we draw the spherical radii \(PA\), \(PB\), \(PC\), \(PD\) from the pole \(P\) of the circle to the vertices of the quadrilateral, four isosceles spherical triangles \(APB\), \(BPC\), \(\ldots\) are formed, each with equal angles at the base, from which the equation
\[A+C = B+D\]
follows at once.\NPar 3. In the same inscribed quadrilateral \(ABCD\), draw the spherical diagonal \(AC\), and call the parts into which it divides the angles \(A\), \(C\), respectively, \(\alpha\) and \(\alpha_{1}\), \(\gamma\) and \(\gamma_{1}\), with \(\alpha\), \(\gamma\) lying in triangle \(ABC\) and \(\alpha_{1}\), \(\gamma_{1}\) in triangle \(ADC\). Then, since \(\alpha+\alpha_{1}+\gamma+\gamma_{1}\) equals \(B+D\) (2), we have
\[(\alpha+\gamma)-B = D-(\alpha_{1}+\gamma_{1}).\]
\NPar If the three vertices \(A\), \(D\), \(C\) stay fixed while \(B\) moves along the arc \(ABC\) of the circle \(P\), the angles \(B\), \(\alpha\), \(\gamma\) do change in size, but the difference \((\alpha+\gamma)-B\) stays constant, for it is always equal to the unchanging difference \(D-(\alpha_{1}+\gamma_{1})\). Thus: \Sp{If the base \(AC\) of a spherical triangle \(ABC\) is given in length and position, and if the difference between the sum of the angles at the base (\(\alpha+\gamma\)) and the angle at the apex (\(B\)) is given, then the locus of the apex \(B\) is a definite circle \(P\), which always passes through the endpoints \(A\), \(C\) of the base.}\NPar 4. Let \(A_{1}\), \(C_{1}\) also be the opposite points of the fixed points \(A\), \(C\); they lie on the legs \(AB\), \(CB\) extended beyond \(B\), so that we have two vertically opposite triangles \(ABC\) and \(A_{1}BC_{1}\) that change at the same time. Their angles at the common apex \(B\) are equal as vertical angles, and of the angles \(\alpha\) and \(\gamma\), \(A_{1}\) and \(C_{1}\) at the fixed bases \(AC\), \(A_{1}C_{1}\), those in one triangle are respectively equal to the supplementary angles of those in the other, so that
\[\alpha+A_{1} = \pi \text{ and } \gamma+C_{1} = \pi.\]
Since by (3) \(\alpha+\gamma-B\) is constant, namely equal to \(D-\alpha_{1}-\gamma_{1}\) and thus to \(K\), it follows that
\[A_{1}+B+C_{1} = 2\pi-K,\]
that is, if in the first triangle \(ABC\) the difference \(\alpha+\gamma-B\) is constant, then in the other, \(A_{1}BC_{1}\), the sum of the three angles, and so its area as well, is constant, and conversely. Now under this condition the locus of the apex \(B\) is a circle \(P\) that always passes through the fixed points \(A\), \(C\), which proves the theorem above.\NPar If in particular the fixed base \(AC\) becomes a diameter of the circle \(P\), then \(K\) is equal to 0 (so \(D\) is equal to \(\alpha_{1}+\gamma_{1}\) and \(B\) to \(\alpha+\gamma\)), and conversely. In this case we then have
\[A_{1}+B+C_{1} = 2\pi,\]
and consequently the area of triangle \(A_{1}BC_{1}\) is equal to a quarter of the surface of the sphere.\NPar Another, still simpler, proof of the theorem above follows from considerations in solid geometry.}; and that every \NFolio{S2}{188}other triangle then has a smaller or greater area than those triangles, according as its apex lies between the circle and the base or beyond the circle.

\SecKey{II16-s10}10. \Sp{Lemma.} When two circles on the surface of a sphere touch each other, the point of contact and their poles lie on a great circle, so that the great circle determined by any two of those three points always passes through the third as well.

\Head{\HeadMark{II16-h3796}{First Fundamental Theorem}First Fundamental Theorem.}
\SecKey{II16-s11}11. I. ``\Sp{Of all spherical triangles on the same base and with the same perimeter, the isosceles triangle has the greatest area.}''

II. ``\Sp{Of any two of these triangles, the one with the smallest or largest angle at the base, or with the shortest or longest leg, has the smaller area; and conversely.}''

\NFolio{S2}{189}The proof of this theorem is quite like the proof of the analogous theorem above (3). We need only note that here the spherical triangles corresponding to triangles \(BED\) and \(FEG\) (Plate IX, \Go{en-fig-II16.1}{Fig. 1}) are not congruent, but are equal by reflection, which does not affect the reasoning (besides, as is well known, any two such triangles can always be cut into congruent pieces). This remark applies also to all the following cases where a similar difference occurs.

\SecKey{II16-s12}12. \Sp{Of all spherical triangles on the same base and with the same area, the isosceles triangle has the smallest perimeter.}

The proof of this theorem is like that of the corresponding theorem above (4).

\SecKey{II16-s13}13. \Sp{Of all spherical triangles with the same perimeter, the equilateral triangle has the greatest area; and of all spherical triangles with the same area, the equilateral triangle has the smallest perimeter.}

The proofs of theorem (5) above apply in a similar way to the present theorem.

\NFolio{S2}{190}\Head{\HeadMark{II16-h3804}{Second Fundamental Theorem}Second Fundamental Theorem.}
\SecKey{II16-s14}14. ``\Sp{If two sides of a spherical triangle are given, it has the greatest area when the angle they include is as great as the sum of the other two angles, or when the circumscribed circle has the third side as its diameter.}''

\Sp{Proof.} Let \(AC\) (Plate IX, \Go{en-fig-II16.5}{Fig. 5}), one of the given sides, be the fixed base. The locus of the apex of the triangle is then a circle \(DBE\) with \(A\) as its pole and the other given side \(AB\) as its (spherical) radius. Let \(A_{1}\), \(C_{1}\) be the opposite points of the fixed points \(A\), \(C\). Every circle through \(A_{1}\) and \(C_{1}\), for example the circle \(A_{1}DEC_{1}\), is the locus of the apices of a system of triangles with equal area on the base \(AC\) (9). If it cuts the fixed circle \(A\) at two points \(D\) and \(E\), these are the apices of two triangles \(ADC\) and \(AEC\) with the given sides and with equal areas, from which it follows in passing ``\Sp{That all the triangles possible with the two given sides always fall into pairs of equal area.}'' The farther the locus circle \(A_{1}DEC_{1}\) inclines away from the base \(AC\), the greater the area (9); but if this circle is to meet the fixed circle \(A\), it gets farthest from the base when it only touches that circle at one point \(B\). Thus triangle \(ABC\) has the greatest area of all those possible with the given two sides. The pole \(F\) of the touching circle \(A_{1}BC_{1}\) lies on the extension of the leg \(AB\) (10). Since
\[FA_{1} = FB = FC_{1},\]
in triangle \(A_{1}BC_{1}\) we have angle
\[\gamma_{1} = \alpha_{1}+\beta_{1};\]
and since, further,
\[\alpha+\alpha_{1} = \gamma+\gamma_{1} = \pi\]
(because \(\alpha_{1}\), \(\gamma_{1}\) are equal to the supplementary angles of \(\alpha\), \(\gamma\)) and
\[\beta_{1} = \beta,\]
it follows that
\[\alpha = \beta+\gamma,\]
that is, in this largest triangle \(ABC\) the angle \(\alpha\) included by the given sides \(AB\), \(AC\) is as great as the sum of the other two \(\beta+\gamma\), as asserted in the theorem. Divide the angle \(\alpha\) by the great circle \(AG\) so that angle \(BAG\) equals \(\beta\) and angle \(CAG\) equals \(\gamma\); then
\[AG = BG = CG,\]
\NFolio{S2}{191}and consequently \(G\) is the pole and \(BC\) the diameter of the circle circumscribed about triangle \(ABC\), which confirms the further assertion of the theorem.

\Figs{\OneFig{II16.5}{5}}
\SecKey{II16-s15}15. \Sp{If the sum of two sides of a spherical triangle is given, it has the greatest area when the sides are equal and include an angle as great as the sum of the other two.}

The proof of this theorem is quite analogous to that of the corresponding plane theorem (7). There are analogous additions about spherical quadrilaterals here as well.

\Head{\HeadMark{II16-h3809}{§ 3. More General Theorems on Plane and Spherical Figures. General Preliminary Remark}§ 3. More General Theorems on Plane and Spherical Figures.\NL General Preliminary Remark.}
\SecKey{II16-s16}16. Just as the preceding theorems on the plane and spherical triangle could be stated in much the same words and proved along the same lines, so the same can be done for the theorems and proofs about other figures. For brevity, however, in what follows the theorems for both kinds of figures, plane and spherical, will always be stated together, or at least, even if only the terms appropriate to plane figures are used, they are to be understood as stated together. I have tried to give the proofs so that for spherical figures they can generally be framed in the same way and in as nearly the same words as possible. In those proofs where an essential difference occurs, I point it out, and sometimes discuss it more closely. To show in general the reason (origin) of these differences, let me draw attention here to a few special properties of spherical figures and to a peculiar relation among them.

I. The perimeter of a convex spherical polygon is in general shorter than a great circle, which is its limit. Likewise the area (or the sum of the angles) cannot take just any value (if the sphere is given); the area has half the surface of the sphere as its limit. Or, if we chose to take either of the two parts into which the boundary line of the polygon divides the surface of the sphere as its area, then the area would have the \Sp{whole} surface of the sphere as its limit. In the case where the greater part was taken as its area, however, the polygon would have to be called not \Sp{convex} but \Sp{concave}. Ordinarily the smaller part is taken as its area. The two parts, however, depend on one another in such a way that when one is given, so is the other, and if, for example, one becomes a maximum under some given conditions, the other must at the same time become a minimum, \NFolio{S2}{192}and conversely. --- What has been said here of polygons applies also to convex closed curves.

II. The property of polar figures on the sphere gives rise to a definite duality and reciprocity of spherical theorems. For every theorem about an \(n\)-gon that holds under certain assumptions about sides and angles, perimeter and area, etc., there is always a definite counterpart, also about the \(n\)-gon. It is determined by the first and is derived from it by interchanging everywhere side with angle, perimeter with area, and likewise, for example, maximum with minimum, etc., both in the given assumptions and in the properties inferred from them\Fn{For example, from theorem (11) above one can immediately derive the following:\NPar I. ``\Sp{Of all spherical triangles with the same angle at the apex and the same area, the one with equal angles at the base has the smallest perimeter.}''\NPar II. ``\Sp{Of any two of these triangles, the one with the longest or shortest leg, or with the largest or smallest angle at the base, has the greater perimeter; and conversely.}''}. We will not, however, make use of this rule for deriving theorems from one another in what follows, since it does not hold in the same way for figures in the plane. Let me only point out here the following property that arises from it.

For any two reciprocal polar figures on the sphere, there is a definite constant relation between the perimeter of each and the area of the other, so that either of the two quantities can be found at once if the other is known. If a quarter of a great circle (a quadrant) and an eighth of the surface of the sphere (an octant) are taken as units, and the perimeter of one figure and the area of the other are expressed in the respective units and denoted by (the numbers) \(u\) and \(f\), then we always have
\[u+f = 4,\]
that is, ``\Sp{any two spherical figures that are mutual polars have the property that the perimeter (\(u\)) of either, together with the area (\(f\)) of the other, amounts to exactly four.}''

This law gives, for example, the following consequences:

``\Sp{When one of the two quantities \(u\) and \(f\), that is, the perimeter of one figure and the area of the other, becomes a maximum or a minimum, the other at the same time becomes a minimum or a maximum.}''

\NFolio{S2}{193}``\Sp{If a spherical curve is either rectifiable or quadrable, then its polar curve must be quadrable or rectifiable, respectively; and if the former is not possible, neither is the latter.}''

And further:

``\Sp{Once one curve has been rectified or squared, we know at the same time the area or the perimeter of the other, respectively.}'' Etc.

\Head{\HeadMark{II16-h3819}{Main Theorem}Main Theorem.}
\SecKey{II16-s17}17. ``\Sp{Of all plane (or spherical) figures with the same perimeter, the circle has the greatest area.}'' And conversely: ``\Sp{Of all figures with the same area, the circle has the smallest perimeter.}''

\Sp{Proof.} It is clear of itself that for a given perimeter infinitely many figures of different shapes are possible, and their areas too may differ. It is equally clear that the area (though it can be arbitrarily small) cannot be arbitrarily large, since for any given perimeter it is always easy to specify a region greater in area. One such region, for example, is the circle whose center lies on the boundary and whose radius is equal to half the given perimeter. But if figures with the same given perimeter can have unequal areas, yet their area cannot be arbitrarily large, then there must necessarily be either \Sp{one} figure that has the greatest area of them all, or \Sp{several} differently shaped figures that have this property in common, that is, that have equal areas among themselves but greater than that of any of the rest. Now it is clear: ``\Sp{No figure whose area can be increased while keeping its perimeter belongs to those largest figures.}'' The first thing that follows is that any figure that is to have the greatest possible area must necessarily be convex, and that it cannot be rectilinear, or at least cannot have two successive straight sides; for in either case it could be enlarged, as is easy to see.

Let \(EFGH\) (Plate IX, \Go{en-fig-II16.6}{Fig. 6}) be one of the figures just mentioned with the greatest area. For any point \(A\) on the boundary line there is a definite corresponding point \(B\) that, together with it, bisects the perimeter, so that in length the lines satisfy
\[AEFB = AHGB.\]
If \(A\) and \(B\) are assumed to have this property, the straight line \(AB\) must also divide the area of the figure into two equal \NFolio{S2}{194}pieces; for if one of them, say \(AHGBA\), were greater than the other \(AEFBA\), the latter could be made equal to the former, since they have the base \(AB\) in common and thus have equal perimeters. But that would increase the area of the whole figure at the same perimeter, contrary to the assumption; consequently the two pieces must be equal in area. If, further, they differed in shape, we could still imagine changing one, say \(AEFBA\), so that it became equal by reflection to the other \(AHGBA\), with their common base \(AB\) as the axis of symmetry; for then the new figure, made up of both pieces, would be equal in perimeter and area to the previous one, and so would rank among the largest figures. Let us assume for a moment, then, that \(AEFBA\) is the transformed piece itself, symmetric to \(AHGBA\). It follows that the perpendicular \(DJ\) dropped from any point \(D\) on one half of the perimeter \(AHGB\) to the axis \(AB\), when extended, meets the other half \(AEFB\) at a point \(C\) just as far from the axis, so that we always have
\[DJ = JC;\]
it follows further that triangles \(ADB\) and \(ACB\) are equal by reflection, or congruent. If the corresponding angles at \(D\) and \(C\) in these triangles were \Sp{not right angles}, their areas could be increased at the same time (6) while keeping the legs \(DA\) and \(DB\), \(CA\) and \(CB\). The segments of the figure on these legs, namely \(AHD\), \(DGB\), \(BFC\), \(CEA\), would stay the same, and only the common base \(AB\) would change; but as a result the area of the whole figure would increase as well (namely, one part of it, the quadrilateral \(ADBC\)), without any change in the size of its perimeter, contrary to the assumption. The angles mentioned at \(D\) and \(C\) must therefore be \Sp{right angles}. And so it follows further --- since the points \(A\) and \(B\) are fixed, but the point \(D\) can be any point on the half of the perimeter \(AHGB\) --- that the figure under consideration must be a circle. Now of course only one half of this circle, namely \(AHGBA\), belongs to the original figure, for we had to allow above that the other half, \(AEFBA\), could have a different shape. But the result just stated says that the unchanged half of the original figure must always be a semicircle (\(AHGBA\)); and since, on the one hand, the choice of dividing points \(A\) and \(B\), or, on the other hand, the choice of the half that is to be left unchanged, is arbitrary, we conclude from either that the whole figure must be a circle. Thus there are \Sp{not several} possible figures of different shapes that have the property of ``having the greatest area for a given perimeter,'' but only \Sp{one}, and that is the circle.

\Figs{\OneFig{II16.6}{6}}
\NFolio{S2}{195}\Sp{Note.} I. As for the converse theorem above, its proof follows indirectly from the first theorem. --- Much the same holds for most of the converse theorems that follow, so from now on their proofs will be passed over in silence.

II. As for spherical figures, let me recall once more (16) that when a proof refers to a fundamental theorem about the plane triangle or to other theorems, for spherical figures the corresponding theorem about the spherical triangle, etc., is generally the one to use. Thus, for example, where we concluded in the preceding proof ``that in triangles \(ADB\) and \(ACB\) the angles \(D\) and \(C\) must be right angles,'' we conclude in the case of spherical figures (14) ``that each of these angles must equal the sum of the two angles at the base.''

\SecKey{II16-s18}18. The preceding theorem (17) does indeed prove itself to be the ``\Sp{main theorem}'': it gathers into a single whole, as it were, the most essential reasons that decide most questions of maxima and minima concerning area, perimeter, etc., in plane and spherical figures. And the questions are answered as simply and directly as possible: the theorems that decide them are derived step by step from that main theorem. They thus appear only as parts of it, or rather only as theorems about particular parts of the figure that is the subject of the main theorem. For just as the whole circle has the double property ``that of all figures of equal perimeter or equal area it has, respectively, the greatest area or the smallest perimeter,'' so do its individual parts or pieces, which is where those theorems come from. In this way these theorems are connected with the main theorem so that they follow as additions to it, or at least their proofs can be given very simply and mostly by indirect reasoning. Even so, many of them may be less easy and simple to deal with if one tries to prove them individually and in another way, outside this natural connection; perhaps this too is why, to my knowledge, they have not been stated and proved before.

To state the theorems to be derived more easily and handle them with more assurance, however, it would be useful to settle on names for the various parts or pieces into which chords, secants, and tangents cut the circular area and the rest of the plane surrounding it, and to put a few relevant lemmas first. But since a full discussion of these matters would take up too much room here, only a few things will be sketched briefly.

\NFolio{S2}{196}Just as certain pieces of the circular area have been given the names ``\Sp{segment}'' and ``\Sp{sector},'' so every other piece of area that has, for example,

\(a\)) several chords and the arcs between them; or

\(b\)) several circumscribed angles and the arcs between them; or

\(c\)) chords and circumscribed angles together with the arcs between them, etc.

\noindent as its boundary would have to be given a name of its own. I chose the following, respectively:

\(a\)) ``\Sp{piece of a circle between \(n\) chords}'';

\(b\)) ``\Sp{piece of a circle between \(m\) circumscribed angles}'';

\(c\)) ``\Sp{piece of a circle between \(n\) chords and \(m\) circumscribed angles}''; etc.

\noindent We would then have to investigate further under what conditions each of these pieces of a circle is determined; if certain elements of it are given, what range and what limits the remaining elements have; and so on. This investigation can be carried out geometrically by letting the circle (or other elements) vary continuously. One can then see directly that certain configurations and properties are possible, as set out in the lemmas mentioned above. In what follows, then, we will simply assume these lemmas, just as some of them are already customarily assumed, for example ``that when the sides of a polygon are given, there is a circle in which it can be inscribed.''

To illustrate what has been said, let us consider the simplest piece of a circle, the segment, in the way just indicated.

1) A chord \(a\) (Plate IX, \Go{en-fig-II16.7}{Fig. 7}) divides the circular area into two segments \(a\alpha\), \(a\beta\), which can be distinguished precisely from one another as the ``\Sp{acute-angled}'' and the ``\Sp{obtuse-angled}'' segment, the qualifier coming from the angle the chord makes with the arc. Accordingly, a \Sp{right-angled} segment is the same as a \Sp{semicircle}.

\Figs{\OneFig{II16.7}{7}}
2) If the chord \(a\) and the circle \(K\) are given, the areas and the arcs (\(\alpha\), \(\beta\)) of the segments remain constant, however the chord may change its position.

3) If only the chord \(a\) is given and we let the circle \Sp{grow} or \Sp{shrink}, the greater arc \(\beta\) changes in the same way, whereas the smaller \(\alpha\) does the reverse and \Sp{shrinks} or \Sp{grows}; the areas of the segments \(a\beta\), \(a\alpha\) also change in the same way as their corresponding \NFolio{S2}{197}arcs. The increase or decrease of the greater arc \(\beta\) is greater than the decrease or increase of the smaller \(\alpha\), and the same holds for the corresponding segments. --- When the circle reaches its minimum and \(a\) becomes its diameter, then
\[\alpha = \beta\]
and
\[a\alpha = a\beta;\]
if, on the other hand, the circle grows infinitely large, the arc \(\alpha\) passes into its limit, the chord \(a\), and the segment \(a\alpha\) reaches its limiting value 0, whereas \(\beta\) and \(a\beta\) become infinitely large. Thus, as the circle varies as much as possible, the arcs \(\alpha\) and \(\beta\) together run through all possible lengths from \(a\) to \(\infty\), and the areas of the segments \(a\alpha\) and \(a\beta\) run through all values from 0 to \(\infty\). We infer further:

4) If any two of the four quantities --- 1. the circle \(K\), 2. the chord \(a\), 3. the arc \(\alpha\) or \(\beta\), 4. the area of the segment \(a\alpha\) or \(a\beta\) --- are given, the other two in each case are \Sp{uniquely} (or absolutely) determined; the exception is when the arc and the area are given, in which case \Sp{two} different segments are possible in general, one acute-angled and the other obtuse-angled, as will be shown later (33). The given quantities must not, however, be incompatible with one another in view of the limits indicated in (3).

\Head{\HeadMark{II16-h3841}{Consequences of the Main Theorem}Consequences of the Main Theorem.}
\SecKey{II16-s19}19. \Sp{If the boundary of a figure consists of a straight line \(G\) of arbitrary length and a line \(L\) of arbitrary shape, and either the length of the line \(L\) or the area is given, then the area is greatest or the line \(L\) shortest, respectively, when the figure is a semicircle.}

\Sp{Proof.} Every figure covered by the theorem can be seen as one half of a symmetric figure whose axis of symmetry is the straight line \(G\) and whose perimeter, consisting of \(2L\), is given. Since the area of the half must reach a maximum at the same time as that of the whole figure, the theorem follows from \Go{en-II16-s17}{No. 17}\Fn{The present theorem can also be proved on its own, and the main theorem (17) then deduced from it instead. The proof can in fact be made very short if one is willing to proceed less rigorously and less generally than in that theorem, by assuming, that is, that there must be a greatest figure. For then it follows easily that this can only be the semicircle, since any other figure can be enlarged, as can \(AEFBA\) (Plate IX, \Go{en-fig-II16.6}{Fig. 6}) (where \(AB\) represents the arbitrary straight line \(G\) and \(AEFB\) the given line \(L\)), unless the angle \(ACB\) is a right angle for every point \(C\) on the line \(AEFB\).}.

\NFolio{S2}{198}In particular, it follows from the preceding theorem: ``\Sp{That among all segments of a circle with arcs of the same length or with the same area, the semicircle has the greatest area or the shortest arc, respectively.}''

\SecKey{II16-s20}20. \Sp{Of all figures bounded by a given straight line \(a\) and a line \(L\) of arbitrary shape, the segment of a circle has the greatest area for the same length of the line \(L\), and the shortest line \(L\) for the same area.}

\Sp{Proof.} Let the line \(L\) have any shape and bound a figure \(aL\) together with the straight line \(a\). A segment of a circle \(a\alpha\) can always be drawn on \(a\) with its arc \(\alpha\) equal to \(L\) (18); let \(\alpha\) and \(L\) lie on the same side of \(a\). Imagine the whole circle and call the other arc \(\beta\). Then the circle bounded by \(\alpha+\beta\) is larger than the figure bounded by \(L+\beta\) (17), so
\[a\alpha+a\beta > aL+a\beta,\]
and hence
\[a\alpha > aL.\]

\Sp{Note.} The preceding theorem gives us a general rule to bear in mind for the theorems that follow, namely:

\Sp{That in any figure whose area is to be a maximum under any conditions whatever, every part of the perimeter that can take an arbitrary shape between any two fixed points must always be an arc of a circle.}

\SecKey{II16-s21}21. \Sp{Of all figures whose boundary line is to consist of two given straight lines \(a\), \(b\) and one or two arbitrary lines \(l\), \(l_{1}\), the piece of a circle between the straight lines taken as chords} (18) \Sp{has the greatest area for the same sum \(l+l_{1}\), equal to \(L\), and the least sum \(L\) of the lines \(l\), \(l_{1}\) for the same area.}

\Sp{Proof.} Let \(K\) be the piece of a circle and \(F\) any other figure covered by the theorem. Complete \(K\) to a circle \(K_{1}\) by adding the two segments \(a\alpha\), \(b\beta\) on the chords \(a\), \(b\), and add the very same segments on the sides \(a\), \(b\) to \(F\) to make a figure \(F_{1}\). Then \(K_{1}\) and \(F_{1}\) have the same perimeter \(L+\alpha+\beta\); so in area \(K_{1} > F_{1}\), and consequently
\[K > F.\]

\Sp{Note.} As we see, it makes no difference whether the straight lines \(a\), \(b\) follow each other immediately on the perimeter and have an endpoint in common or not, and hence whether there is just one line \(L\) or two, \(l\), \(l_{1}\), whose sum equals \(L\).

\SecKey{II16-s22}\NFolio{S2}{199}22. \Sp{If, instead of the individual straight lines \(a\), \(b\) as in the preceding theorem} (21), \Sp{their sum \(s\), equal to \(a+b\), is given, then under the same remaining conditions the area of the piece of a circle is a maximum maximorum, or the sum \(L\) of the lines \(l\), \(l_{1}\) a minimum minimorum, when the straight lines are equal, that is, when}
\[a = b = \frac{1}{2}s.\]

\Sp{Proof.} Let \(a\) and \(b\) be unequal in any way whatever, and imagine the piece of a circle between them, but with a common endpoint \(C\) (so that, say, \(l_{1}\) is equal to 0 and \(l\) to \(L\)). Join their other endpoints \(A\), \(B\) by the chord \(AB\), dividing the figure into a segment \(AlB\) and a triangle \(ACB\). This triangle on its base \(AB\) grows larger if we make the legs \(a\), \(b\) equal. But this also makes the whole figure larger, and it grows larger still when it becomes a piece of a circle between the equal legs taken as chords, which confirms the theorem.

\SecKey{II16-s23}23. \Sp{Of all figures whose boundary line consists of \(n\) given straight lines \(a\), \(b\), \(c\), \(\ldots\) and of 1, or 2, or 3, \(\ldots\) or \(n\) arbitrary lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) \(l_{n-1}\), the piece of a circle between those straight lines taken as chords} (18) \Sp{has the greatest area for the same sum \(L\) of the lines \(l\), \(l_{1}\), \(\ldots\), and the least sum \(L\) of those lines for the same area.}

The proof is similar to that of theorem (21).

\SecKey{II16-s24}24. \Sp{If, in the preceding theorem} (23), \Sp{instead of the \(n\) individual straight lines \(a\), \(b\), \(c\), \(\ldots\), their sum, equal to \(s\), is given, then for the same perimeter the area of the piece of a circle is a maximum maximorum, or for the same area the sum \(L\) of the lines \(l\), \(l_{1}\), \(\ldots\) is a minimum minimorum, when the straight lines are equal to one another.} --- The situation is similar if only the sum of some of the straight lines is given, or if sums of individual straight lines are given in separate groups; the straight lines in each group must then be equal to one another.

The proof is similar to that of theorem (22) above.

\SecKey{II16-s25}25. If, in particular, in theorems 23 and 24 the arcs \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) are all zero, we have the following familiar theorems:

I. \Sp{If the sides \(a\), \(b\), \(c\), \(\ldots\) of a polygon are given, it has the greatest area when it is a piece of a circle between the chords \(a\), \(b\), \(c\), \(\ldots\), that is, when it is inscribed in a circle.}

II. \Sp{If the perimeter of an \(n\)-gon is given, its area is greatest when it is equilateral and inscribed in a circle, \NFolio{S2}{200}that is, when it is regular.} And conversely: \Sp{Of all \(n\)-gons with the same area, the regular one has the least perimeter.}

\SecKey{II16-s26}26. If we consider polygons with different numbers of sides but with the same perimeter or the same area and ask which has the greatest area or the least perimeter, respectively, we need deal only with the regular ones (25); for these the following law holds:

\Sp{For regular polygons with the same perimeter, the areas form an increasing sequence that begins with the triangle and ends with the circle; and for the same area, the perimeters form a decreasing sequence from the triangle to the circle.}

\Sp{Proof.} If two regular polygons with the same perimeter have different numbers of sides, for example a pentagon \(ABCDE\) and a quadrilateral \(abcd\), we can always view the latter as a pentagon with one side zero; or---if a point \(e\) is taken on the side \(ad\)---as a pentagon \(abcde\) whose angle at \(e\) equals \(\pi\). Thus the regular quadrilateral \(abcd\) is a pentagon with unequal sides and consequently has a smaller area than the regular pentagon \(ABCDE\).

\Sp{Remark.} I. Similar progressions or laws occur in theorem (24) above, as well as in many of the theorems that follow, if we take the sum of all the straight sides \(a\), \(b\), \(c\), \(\ldots\) as given and let their number vary. It is enough just to draw attention to this.

II. However striking the preceding proof may be, it is just as striking that it was not found earlier. The proofs of the theorem for plane figures that I know are more or less cumbersome and long-winded; \Name{Lhuilier} gave the most elegant one. For spherical figures, however, there seems to be no proof at all. But I must admit that only after I had worked out several other proofs for plane figures and gone to no little trouble trying to transfer them in an analogous way to spherical figures---only then was I led to the proof above, which now applies equally to both kinds of figures.

\SecKey{II16-s27}27. I. \Sp{Of all figures whose boundary line consists of \(n\) given straight lines \(a\), \(b\), \(c\), \(\ldots\), a straight line \(G\) of arbitrary length, and lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) of arbitrary shape (the number of these lines can vary from 1 to \(n\)), the piece of a circle between the chords \(a\), \(b\), \(c\), \(\ldots\) and the straight line \(G\) as diameter has, for the same sum \(L\) of the lines} \NFolio{S2}{201}\Sp{\(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), the greatest area, and for the same area, the least sum \(L\) of those lines.}

II. \Sp{If the sum of the \(n\) straight lines \(a\), \(b\), \(c\), \(\ldots\) is given, the theorem holds in a similar way when they are equal to one another.}

III. \Sp{If in both cases I and II the lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) are all equal to zero, the figure becomes an (\(n+1\))-gon inscribed in a circle whose diameter is the arbitrary side \(G\).}

The proof rests on preceding theorems and is similar to that of theorem (19).

\SecKey{II16-s28}28. Of all figures whose boundary line consists of the sides \(AB\), \(AC\) of arbitrary length of a right angle \(A\) and of an arbitrary line \(L\), the quadrant of a circle has the greatest area for the same length of the line \(L\), and the shortest line \(L\) for the same area. --- If the line \(L\) is made up of given straight lines \(a\), \(b\), \(c\), \(\ldots\) and arbitrary lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), the theorem holds in a similar way when the figure is a piece of a circle between the chords \(a\), \(b\), \(\ldots\) and the radii \(AB\), \(AC\). The same holds if the sum and the number of the straight lines \(a\), \(b\), \(c\), \(\ldots\) are given.

In all these cases the figure can be seen as one half of another figure whose axis of symmetry is \(AB\) or \(AC\), and the theorems then follow immediately from the earlier ones (19 and 27).

\SecKey{II16-s29}29. I. If, further, the line \(L\) is to start at a given point \(B\) on one side \(AB\), the stated maximum or minimum occurs (28) when the figure is one half of a piece of a circle whose axis of symmetry is the other side \(AC\), so that the center of the circle lies on that side and \(L\) is perpendicular to it.

II. If instead of a right angle we have an acute angle \(BDC\) and the point \(B\) is given on the side \(DB\), the same theorems hold, except that the figure is enlarged by a constant triangle \(BAD\), cut off from the angle by the perpendicular \(BA\) from \(B\) to the side \(DC\). Here too the center of the circle lies on the side \(DC\).

\SecKey{II16-s30}30. \Sp{Of all figures bounded by the sides \(AB\), \(AC\) of arbitrary length of a given angle \(BAC\) and by a line \(L\) of arbitrary shape but of given length, the sector of a circle has the greatest area.}

\Sp{Proof.} Imagine the figure doubled symmetrically across one side \(AC\), with \(ABLC\) on one side and \(AB_{1}L_{1}C\) on the other. Then, if the area is to be a maximum, the line \(BLCL_{1}B_{1}\), and thus its half \(L\), must be an arc of a circle whose center lies \NFolio{S2}{202}on the side \(AC\); but for the same reasons this center (of \(L\)) must also lie on the side \(AB\). It therefore lies at their intersection, at \(A\).

Another proof follows from (29, I).

\SecKey{II16-s31}31. I. \Sp{If the line \(L\)} (30) \Sp{is to consist of given straight lines \(a\), \(b\), \(c\), \(\ldots\) and arbitrary lines \(l\), \(l_{1}\), \(\ldots\), the theorem holds in an analogous way: the greatest figure is a piece of a circular sector between the chords \(a\), \(b\), \(c\), \(\ldots\) and the radii \(AB\), \(AC\).} And:

II. \Sp{If we let the arcs \(l\), \(l_{1}\), \(\ldots\) dwindle until each is equal to zero, we have a theorem about a polygon when one of its angles \(BAC\) and all the sides \(a\), \(b\), \(\ldots\) not adjacent to it are given}\Fn{In particular, it follows that \Sp{of all triangles with the same angle \(A\) at the apex, the isosceles triangle has the greatest area for the same base \(a\), and the least base for the same area.}}.

These theorems, together with the preceding one (30), become various earlier theorems if we give the angle \(A\) the values \(\frac{1}{2}\pi\), \(\pi\), \(2\pi\).

\SecKey{II16-s32}32. \Sp{Of all sectors of a circle with the same perimeter, the one whose arc equals the diameter has the greatest area.}

\Sp{Proof.} Every sector is equal in area to half a right triangle whose legs equal the arc and the diameter, respectively; but this triangle is a maximum when it is isosceles (7).

\Sp{Remark.} For the spherical sector of a circle, the theorem does not hold in quite the same way: the arc equals not the spherical diameter but the actual straight-line diameter of the circle. Nor does the proof seem to admit an analogous geometric treatment; by calculation, on the other hand, it follows easily.

In other respects the two theorems agree as follows:

I. The central angle of the greatest sector remains constant, whether the perimeter is taken smaller or larger, and is the same on the sphere and in the plane, namely \(\frac{4}{\pi}90^{0}\).

II. The area of the plane sector equals the square of the radius; the area of the spherical sector equals the square of the straight chord corresponding to the spherical radius (the chord, that is, that joins its endpoints).

If, in particular, the perimeter of the spherical sector equals the whole perimeter of half a great circle, that is, \(r\pi+2r\), then \NFolio{S2}{203}the sector belongs to a great circle, and its area equals \(2r^{2}\), or \(\frac{O}{2\pi}\), where \(O\) is the surface of the whole sphere of radius \(r\).

\SecKey{II16-s33}33. \Sp{Of any two acute-angled} (18) \Sp{segments of a circle with arcs of the same length, the one with the greater angle or the smaller chord has the greater area; and of any two obtuse-angled segments with arcs of the same length, the one with the smaller angle or the greater chord has the greater area.}

\Sp{Proof.} Let \(ALB\) and \(A_{1}L_{1}B_{1}\) be two acute-angled segments (Plate X, \Go{en-fig-II16.8}{Fig. 8}), with arc \(L\) equal to \(L_{1}\) and chord \(AB < A_{1}B_{1}\). Let \(C\) be the center of \(L\). Extend the radii \(CA\), \(CB\) and draw the chord \(A_{1}B_{1}\) between them, parallel to \(AB\) (hence beyond it), with the segment \(A_{1}L_{1}B_{1}\) on it, facing outward. Then sector \(CALBC > CA_{1}L_{1}B_{1}C\) (30); so, after taking away the triangle \(ACB\) from both, segment \(ALB > AA_{1}L_{1}B_{1}BA\), and hence all the more
\[\text{Segment } ALB > \text{ segment } A_{1}L_{1}B_{1}.\]
The other part of the theorem is proved similarly.

\Figs{\OneFig{II16.8}{8}}
\Sp{Remark.} I. Between the acute-angled and obtuse-angled segments with arcs of the same length stands the right-angled segment, or semicircle, with the greatest area (19). The others grow smaller the more they depart from it, and since their size decreases continuously, there must always be pairs with the same area, one acute-angled and one obtuse-angled. Thus when the area and the arc are given, two different segments are always possible, but only two; the area need only be smaller than that of the semicircle with the given arc. This confirms the assertion above (18, 4).

II. Analogous theorems hold for other figures (pieces of a circle) on two unequal bases (chords) \(AB\) and \(A_{1}B_{1}\) whose remaining parts of the perimeter, \(L\) and \(L_{1}\), consist of the same given straight lines \(a\), \(b\), \(c\), \(\ldots\) and of other arbitrary pieces \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) with the same sum, so that \(L\) equals \(L_{1}\); their proof follows from (31).

\SecKey{II16-s34}34. \Sp{Of all figures whose boundary line consists of the sides of a given angle \(A\), one side \(AB\) ending at \(B\) and being given, while the other side \(AC\) is arbitrary, and of an arbitrary line \(L\) drawn from \(B\) to the side \(AC\) but not going beyond it, the convex piece of a circle between the secant \(AB\) and the tangent \(AC\) has the greatest area for the same perimeter (or for the same sum \(L+AC\))}; and conversely as well.

\NFolio{S2}{204}\Sp{Proof.} Let \(BLC\) (Plate X, \Go{en-fig-II16.9}{Fig. 9}) be an arc of a circle that touches the side \(AC\) at \(C\), with \(L+AC\) of the given length, so that \(ABLCA\) is the stated piece of a circle. We must show that no other line \(L_{1}\) from \(B\) to any point \(E\) or \(F\) on the side \(AC\) can give, without going beyond that side, a figure with the same perimeter and an equal or greater area.

\Figs{\OneFig{II16.9}{9}}
Imagine the line \(L_{1}\) drawn to \(E\) (Plate X, \Go{en-fig-II16.9}{Fig. 9}). The segment \(BLC\) and the figure \(BL_{1}EC\) then have the same base \(BC\) and the same perimeter, so (20) \(BLC > BL_{1}EC\), and consequently
\[ABLCA > ABL_{1}EA.\]

Now imagine the line \(L_{1}\) drawn to \(F\). To enclose as large a space as possible it must in any case be an arc of a circle (20, Note), and it must also rise in part above the arc \(L\), so that it crosses it again somewhere besides \(B\). But it must obviously also cross the extension of \(L\), the arc \(CD\), so that two circles would have to have three points in common, which is impossible. --- If this line of reasoning does not seem quite satisfactory, we can proceed in a way that is easier to picture, as follows.

Whatever shape the line \(L_{1}\) from \(B\) to \(F\) may have, it must always cross the arc \(CD\) (the extension of \(L\)) at some point \(G\) (since it can neither pass between the circle and the side \(AC\) nor go beyond that side). This gives a mixed-line triangle \(FGC\) in which
\[FG+CG > CF,\]
or
\[CF-CG < FG. \tag{\(\alpha\)}\]
Since the figures \(ABLCA\) and \(ABL_{1}FA\) are to have the same perimeter, we have
\[BLC+CF = BL_{1}G+GF, \tag{\(\beta\)}\]
and so, subtracting (\(\alpha\)) from (\(\beta\)),
\[BLC+CG > BL_{1}G, \tag{\(\gamma\)}\]
from which we conclude that the segment of a circle \(BLCG\) is greater than the figure \(BL_{1}G\) on the same base \(BG\). Consequently we also have
\[ABLCA > ABL_{1}FA,\]
all the more so since the former has the additional triangle \(FGC\).

On the range and limits of the theorem, note that even if the perimeter of the figure is taken very large in comparison with the given side \(AB\), the theorem still always applies, unless we impose the condition that ``\Sp{the line \(L\)} \NFolio{S2}{205}\Sp{must not go beyond the extension of the side \(AB\) either}.'' For then the theorem would apply only until the point \(D\) fell at \(B\) and the circle \(L\) touched the side \(AB\) at \(B\). Beyond that limit the theorem would have to change, becoming one that follows later (37). If, on the other hand, the perimeter becomes smaller or the angle \(A\) becomes larger, the point of contact \(C\) moves closer to the vertex \(A\) until it finally reaches it. The figure then becomes a segment of a circle on the chord \(AB\), which can in a sense be taken as a limit of the theorem, since the side \(AC\) becomes equal to 0. For if the perimeter then becomes still smaller or the angle \(A\) still larger, the figure remains a segment of a circle on the chord \(AB\), but the arc \(L\) no longer touches the side \(AC\) and instead crosses it at \(A\).

\SecKey{II16-s35}35. \Sp{If, in the preceding theorem} (34), \Sp{instead of the sum \(L+AC\) the difference \(L-AC\) or \(AC-L\) is given, then the area of the figure is a minimum (instead of a maximum) when it is a concave piece of a circle} (Plate X, \Go{en-fig-II16.10}{Fig. 10}) \Sp{between the secant \(AB\) and the tangent \(AC\).}

\Figs{\OneFig{II16.10}{10}}
For if we draw the straight line \(BA_{1}\) from \(B\) to a sufficiently distant point \(A_{1}\) on the side \(AC\), then when \(L-AC\) or \(AC-L\) is given, \(L+A_{1}C\) is also given, since we know \(AA_{1}\). Now the region \(ABLC\) is obviously a minimum when \(A_{1}BLC\) is a maximum, and this occurs when the condition stated in the theorem is met (34).

\SecKey{II16-s36}36. \Sp{If, in the last two theorems} (34 and 35), \Sp{the line \(L\) is to consist of given straight lines \(a\), \(b\), \(c\), \(\ldots\) and arbitrary pieces \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), then in the same way the figure is a maximum or a minimum, respectively, when it is a convex or concave piece of a circle between the secant \(AB\), the tangent \(AC\), and the chords \(a\), \(b\), \(c\), \(\ldots\).}

The range and limits of these two theorems belong to the investigations indicated in (18). Here we need only note that if the angle \(A\), the side \(AB\), and the straight lines \(a\), \(b\), \(c\), \(\ldots\) are given, then in general there are two particular values of the perimeter for which the stated piece of a circle becomes a polygon (so that all the arcs \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) become zero), and that in the interval between the two polygons the theorem cannot apply.

\SecKey{II16-s37}37. \Sp{If the boundary of a figure is to consist of the sides \(AB\), \(AC\) of arbitrary length of a given angle \(A\) and of an arbitrary line \(L\) joining them but not going beyond them, and if the perimeter of the figure is given, then the figure is a maximum when it is a convex piece of a circle \NFolio{S2}{206}\(ABLCA\)} (Plate X, \Go{en-fig-II16.11}{Fig. 11}) \Sp{in the circumscribed angle \(A\) (that is, when \(L\) is an arc of a circle that touches the sides).}

\Figs{\OneFig{II16.11}{11}}
\Sp{And if instead of the perimeter the difference between the line \(L_{1}\) (in place of \(L\)) and the sum of the sides \(AB+AC\) is given, the figure is a minimum when it is a concave piece of a circle (\(ABL_{1}CA\)) in the circumscribed angle.}

\Sp{Proof.} Take any point \(D\) on the line \(L\) and draw the straight line \(AD\). If the figure is to be a maximum, the parts \(DB\) and \(DC\) must be arcs of circles that touch the sides \(AB\) and \(AC\) (34). But since the point \(D\) is arbitrary, the whole line \(L\) must be an arc of a circle that touches both sides.

\Sp{Remark.} I. If the angle satisfies
\[A = \pi \text{ or } A > \pi,\]
the convex piece of a circle becomes the whole circle and the theorem loses its proper meaning. The concave piece of a circle vanishes.

II. If the sides of the angle \(A\) are cut off by a straight line \(EF\) or \(GH\), and that line is taken as given together with the adjacent angles \(E\), \(F\) or \(G\), \(H\), the theorems apply in the same way to the figures \(EBLCF\) and \(EBL_{1}CF\), or \(GBL_{1}CH\) and \(GBLCH\). The first is a maximum for a given perimeter, and the other is a minimum for a given difference \((EB+FC)-L_{1}\) or \((GB+HC)-L\). These theorems still hold when, in particular (\(A\) being equal to 0), the sides \(EG\) and \(FH\) become parallel.

\SecKey{II16-s38}38. \Sp{If the line \(L\) or \(L_{1}\)} (37) \Sp{is to consist of given straight lines \(a\), \(b\), \(c\), \(\ldots\) and arbitrary arcs \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), then in the same way the figure is a maximum or a minimum when it is a convex or concave piece of a circle between the chords \(a\), \(b\), \(c\), \(\ldots\) and the circumscribed angle \(A\).}

In the limiting cases of this theorem the arcs \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) become zero, and the figure becomes a polygon in which the sides \(AB\) and \(AC\) are equal.

\SecKey{II16-s39}39. I. \Sp{If the boundary of a figure consists of the sides \(AB\), \(AC\) of unspecified length of a given angle \(A\) and of a line \(L\) joining them but not going beyond them, and if the sum of the line \(L\) and one side \(AC\) is given, the figure is a maximum when it is a convex piece of a circle between the tangent \(AC\) and the normal secant \(AB\) (which passes through the center).}

II. \Sp{And if the difference between \(L\) and \(AC\) is given, the figure is a minimum when it is a concave piece of a circle between the tangent \(AC\) and the normal secant \(AB\).}

\NFolio{S2}{207}III. \Sp{If the line \(L\) is made up of given straight lines \(a\), \(b\), \(c\), \(\ldots\) and arbitrary arcs \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), both theorems hold in a similar way.}

\Sp{Proof.} If in each case we double the figure symmetrically across the side \(AB\), the theorems follow from the preceding ones (37 and 38).

\SecKey{II16-s40}40. I. \Sp{If a figure is to be bounded by the sides \(AC\) and \(AF\), \(BD\) and \(BE\), of arbitrary length, of two given angles \(A\), \(B\) (whose positions are unspecified), and by one or two arbitrary lines \(l\), \(l_{1}\) joining the sides of one angle to those of the other, and if it is to lie within both angular regions while its perimeter is given, then the figure is a maximum when it is a convex piece of a circle \(AClDBEl_{1}FA\)} (Plate X, \Go{en-fig-II16.12a}{Fig. 12}\(a\)) \Sp{between the circumscribed angles \(A\), \(B\).}

\Figs{\OneFig{II16.12a}{12, a}\FigGap \OneFig{II16.12b}{12, b}\FigGap \OneFig{II16.12c}{12, c}}
\Sp{Or if the difference between the sum of the sides of the smaller angle \(A\) and the sum of all the remaining parts of the perimeter, that is,}
\[(AC+AF)-(BD+BE+l+l_{1})\]
\Sp{is given, the figure is a minimum when it is a concave piece of a circle \(AClDBEl_{1}FA\)} (Plate X, \Go{en-fig-II16.12a}{Fig. 12}\(b\)) \Sp{between the circumscribed angles \(A\), \(B\).}

\Sp{Proof.} The convex piece of a circle
\[AClDBEl_{1}F = K\]
(Plate X, \Go{en-fig-II16.12a}{Fig. 12}\(a\)) consists (when the circle is completed by the arcs \(\alpha\), \(\beta\)) of the whole circle \(\alpha l\beta l_{1}\), equal to \(K_{1}\), and the two pieces \(A\alpha\), \(B\beta\) (concave pieces of a circle in the circumscribed angles \(A\), \(B\)). Now imagine any figure \(F\) covered by the theorem and cut off from it (in the angles \(A\), \(B\)) the very same two pieces \(A\alpha\), \(B\beta\). The remaining figure \(F_{1}\), as is easy to see, has a perimeter either \Sp{equal to} or \Sp{less than} that of the circle \(K_{1}\), so that in all cases \(K_{1} > F_{1}\), and consequently \(K > F\).

Another proof follows from this line of reasoning. First, we can show that the greatest figure cannot be bounded by the sides of the angles \(A\), \(B\) alone (so it cannot be a quadrilateral), but that there must be lines \(l\), \(l_{1}\). It then follows that these lines must be arcs of circles (20) that touch the sides (34 or 37), and that they belong to one and the same circle (38). For if we take two arbitrary points \(x\), \(x_{1}\) on \(l\), \(l_{1}\) and draw the straight line \(xx_{1}\) equal to \(a\), it divides the figure into two parts, each of which is a maximum when it is a piece of a circle between the angle \(A\) or \(B\) and the chord \(a\) (38).

II. The shape of the greatest figure is not absolutely determined. Rather, the arcs \(l\), \(l_{1}\) can change in size at will, as long as their \NFolio{S2}{208}sum remains constant and the circle stays the same. For instance, while the angle \(A\) stays fixed, the other angle \(B\) can move around the circle from the position in which its side \(BE\) lies on a straight line with \(AF\) to the position in which its other side \(BD\) falls on \(AC\) (or its extension). On the way it reaches the position in which the straight line \(AB\) through the vertices of the angles bisects them and the whole figure and passes through the center of the circle.

In the limiting position where the sides \(BE\) and \(AF\) lie on one straight line (Plate X, \Go{en-fig-II16.12a}{Fig. 12}\(c\)), the theorem can also be stated as follows:

\Sp{If the boundary of a figure is to consist of three consecutive straight lines \(CA\), \(AB\), \(BD\) of unspecified length and of an arbitrary line \(L\) joining the first and third (straight lines) but not going beyond them, and if the two angles \(A\), \(B\) between the straight lines and the perimeter of the figure are given, the figure is a maximum when the line \(L\) is an arc of the circle that touches the three straight lines.}

There is an analogous position for the concave piece of a circle (I).

III. In the special case just described (II), where the diagonal \(AB\) passes through the center of the circle and divides the figure into two symmetric halves, we have the following addition:

\Sp{If the boundary of a figure consists of three consecutive straight lines \(CA\), \(AB\), \(BD\) and of a line \(l\) joining the first and third straight lines but not going beyond them, and if the two angles \(\frac{1}{2}A\), \(\frac{1}{2}B\) between the sides and the sum of the line \(l\) and the two outer sides \(CA\), \(BD\) are given, the figure is a maximum when \(l\) is an arc of a circle that touches the outer sides and whose center lies on the middle side \(AB\).}

\SecKey{II16-s41}41. \Sp{If, in the preceding theorem} (40), \Sp{instead of the individual angles \(A\), \(B\) their sum \(S\), equal to \(A+B\), is given, then under the same remaining conditions the figure is a maximum maximorum when the angles are equal.}

\Sp{Proof.} Take the angles to be unequal, with \(A > B\), and let the piece of a circle have the shape it had just before (40, II, Plate X, \Go{en-fig-II16.12a}{Fig. 12}\(c\)). Draw the straight line \(A_{1}B_{1}\) so that the angles satisfy
\[CA_{1}B_{1} = DB_{1}A_{1}\]
and the triangles \(AA_{1}B_{1}\), \(ABB_{1}\) are equal in area. Then the figure \(A_{1}CLDB_{1}\) also has the same area as \(ACLDB\). If the triangles had the same perimeter, so that
\[AA_{1}+A_{1}B_{1} = AB+BB_{1},\]
\NFolio{S2}{209}we would have triangle \(AA_{1}B_{1} > ABB_{1}\), since \(x > y\) (3, II). But the triangles are equal in area, so we must have
\[AA_{1}+A_{1}B_{1} < AB+BB_{1},\]
and hence also
\[\text{Perimeter } A_{1}CLDB_{1} < \text{ perimeter } ACLDB.\]
But if the former figure has a smaller perimeter than the other for the same area, it can obviously have a greater area than the other for the same perimeter, and will be greater still when, like the other, it is a piece of a circle.

This proof was devised chiefly with spherical figures in mind. For plane figures alone one could proceed more simply, or argue more directly, for example as follows:

Let the straight line \(A_{1}B_{1}\) be drawn so that the angles satisfy
\[A_{1} = B_{1}\]
and
\[AA_{1}+A_{1}B_{1} = AB+BB_{1}.\]
Then, since \(x > y\), we have triangle
\[AA_{1}B_{1} > ABB_{1} \quad (3, \text{ II}),\]
and consequently for the same perimeter the figure
\[A_{1}CLDB_{1} > ACLDB, \quad \text{u. s. w.}\]

The figure dealt with in the preceding addition (40, III) can also be used for another proof.

\SecKey{II16-s42}42. I. \Sp{Suppose the boundary of a figure is to consist of:}

1) \Sp{the sides, of unspecified length, of \(m\) given angles \(A\), \(B\), \(C\), \(\ldots\) whose sum is greater than \((m-2)\pi\),}

2) \Sp{arbitrary lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) joining the sides of different angles, their number being arbitrary from 1 to \(m\);}

\Sp{and suppose further that the figure is to extend beyond none of the \(m\) angular regions and that its whole perimeter is given. Then its area is a maximum when it is a convex piece of a circle between the circumscribed angles \(A\), \(B\), \(C\), \(\ldots\).}

\Sp{If \(A\) is the smallest of the given angles, with its supplementary angle greater than the sum of the supplementary angles of all the others, and if the difference between the sum of the sides of the angle \(A\) and the sum of all the remaining parts of the perimeter is given, the figure is a minimum when it is a concave piece of a circle between the circumscribed angles \(A\), \(B\), \(C\), \(\ldots\).}

\NFolio{S2}{210}This concave piece of a circle has the same shape as the one considered in (40). We will pass over it in the theorems that follow.

II. \Sp{If, instead of the individual angles \(A\), \(B\), \(C\), \(\ldots\), their sum \(S\) is given, the figure is a maximum maximorum when the angles are equal and the figure is in the same way a piece of a circle between them.}

The proof of these theorems is similar to that of theorem (40) above.

\SecKey{II16-s43}43. I. \Sp{If the angles and the perimeter of an \(m\)-gon are given}\Fn{In a plane \(m\)-gon only \(m-1\) angles may be given, since they determine the last. In a spherical \(m\)-gon, on the other hand, the \(m\) given angles already determine the area, so the theorem must be stated differently for it, namely: \Sp{If the angles of a spherical \(m\)-gon are given, its perimeter is a minimum when it is circumscribed about a circle.} The theorem for the plane \(m\)-gon agrees more closely with this one if we take the angles and the area as given.}, \Sp{its area is a maximum when it is circumscribed about a circle}\Fn{\Name{Lhuilier} seems to have been the first to state this theorem (for plane figures), in his work mentioned at the outset. He proves it by calculation, not very simply, but ingeniously. I have not found the theorem in later writers; they probably shied away from the proof.}.

II. \Sp{If only the perimeter is given, the \(m\)-gon is a maximum when it is equiangular and circumscribed about a circle, that is, when it is regular} (cf. 25, II).

These theorems follow as limiting cases of the preceding ones (42) if we let the sum of the given angles decrease until it finally equals \((m-2)\pi\). The piece of a circle then becomes an \(m\)-gon, since the arcs \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\) (whose sum equals \(A+B+C+\cdots-(m-2)\pi\)) all become zero. --- The present theorems can also be proved directly, in the same way as theorem (40).

\SecKey{II16-s44}44. I. \Sp{Suppose a figure is to be bounded:}

1) \Sp{by the sides, of unspecified length, of \(m\) given angles \(A\), \(B\), \(C\), \(\ldots\) whose sum is greater than \((m-1)\pi\),}

2) \Sp{by a straight line \(g\) of arbitrary length, and}

3) \Sp{by arbitrary lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\);}

\Sp{and suppose further that the figure is to lie within each angular region and that the rest of the perimeter apart from the base \(g\) is given. Then its area is a maximum when it is a piece of a circle between the circumscribed angles \(A\), \(B\), \(C\), \(\ldots\) and the diameter \(g\).}

Thus if the base \(g\) ends at a side of one of the given angles, it is perpendicular to that side.

\NFolio{S2}{211}If we let the sum of the angles decrease until it equals \((m-1)\pi\), we have the following addition:

II. \Sp{If the sum of the two angles at the base \(g\) of a polygon equals \(\pi\), all the other angles are given individually, and the sum of all the sides except the base is given, the polygon is a maximum when those sides all touch the circle whose diameter is the arbitrary base \(g\); the angles at the base must therefore be right angles.}

If, instead of the individual angles \(A\), \(B\), \(C\), \(\ldots\), the sum of two, three, \(\ldots\) is given, whether or not they follow one another on the perimeter, the area is greatest when they are equal to one another.

These theorems follow from the preceding ones (42) if the figure is doubled symmetrically across the base \(g\).

\SecKey{II16-s45}45. I. \Sp{If in} \Go{en-II16-s44}{No. 44} \Sp{the straight line \(g\) is omitted and we assume instead that the sum of the \(m\) angles is greater than \((m-\frac{3}{2})\pi\), that the angle satisfies \(A < \frac{1}{2}\pi\), and that of its sides \(AA_{1}\), \(AA_{2}\) the first, \(AA_{1}\), is arbitrary and thus only the remainder of the perimeter is given, then the figure is a maximum when it is a piece of a circle between the circumscribed angles \(B\), \(C\), \(\ldots\), the tangent \(AA_{2}\), and the normal secant \(AA_{1}\).}

If the sum of the angles becomes equal to \((m-\frac{3}{2})\pi\), the theorem reads:

II. \Sp{If the angles of a polygon are given, with the two angles at the base \(AA_{1}\) such that one satisfies \(A < \frac{1}{2}\pi\) and the other, \(A_{1}\), equals \(\frac{1}{2}\pi\), and if the sum of all the sides apart from the base is given, the polygon is a maximum when the sides touch a circle whose center lies on the base \(AA_{1}\).}

III. \Sp{If, instead of the individual angles \(A\), \(B\), \(C\), \(D\), \(\ldots\), their sum is given, then in both cases} (I and II) \Sp{the figure is a maximum maximorum when the angles satisfy}
\[B = C = D = \cdots = 2A\]
\Sp{and the figure meets the other conditions stated. The sides between the angles \(B\), \(C\), \(D\), \(\ldots\) are also equal, each being twice as long as the side perpendicular to the base at \(A_{1}\).}

These theorems follow from \Go{en-II16-s42}{No. 42} in the same way as the preceding ones in \Go{en-II16-s44}{No. 44}.

\SecKey{II16-s46}46. I. \Sp{Suppose the boundary of a figure consists:}

1) \Sp{of the sides of \(m\) given angles \(A\), \(B\), \(C\), \(D\), \(\ldots\) whose sum is greater than \((m-2)\pi\),}

\NFolio{S2}{212}2) \Sp{of arbitrary lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\);}

\Sp{suppose the angles \(A\), \(B\) are both acute, and two of their sides \(AA_{1}\), \(AA_{2}\) and \(BB_{1}\), \(BB_{2}\), say \(AA_{1}\) and \(BB_{1}\), lie on one straight line \(AB\); and suppose the perimeter, apart from the base \(AB\), is given. Then the area of the figure is a maximum when it is a piece of a circle between the circumscribed angles \(C\), \(D\), \(\ldots\), the tangents \(AA_{2}\), \(BB_{2}\), and the normal secant \(AB\).}

II. \Sp{If the angles of a polygon are given, with the two angles \(A\), \(B\) at the base \(AB\) acute or at most right angles, and if the sum of all the sides except the base is given, the polygon is a maximum when all these sides touch a circle whose center lies on the base \(AB\).} And further:

III. \Sp{If the angles are arbitrary, the polygon is a maximum when the angles satisfy}
\[C = D = \cdots = 2A = 2B;\]
\Sp{all the sides except the base are also equal to one another}; or:

IV. \Sp{If only the angle \(A\) is given, and it is no greater than \(\frac{1}{2}\pi\), the polygon is greatest when}
\[C = D = \cdots = 2B;\]
\Sp{at the same time, all the sides not adjacent to the angle \(A\) are equal to one another.} For the quadrilateral and the triangle, this theorem (IV) may be repeated separately:

1) If, in a quadrilateral \(ABCD\), the angle \(A\), which is \(< \frac{1}{2}\pi\), and the sum of the three sides \(BC\), \(CD\), \(DA\) are given, its area is greatest when the angles satisfy
\[C = D = 2B\]
and
\[BC = CD;\]
--- and if \(A\) equals \(\frac{1}{2}\pi\), we also have
\[2DA = BC = CD.\]

2) If, in a triangle \(ABC\), the angle \(A\) at the base \(AB\), which is \(< \frac{1}{2}\pi\), and the sum of the legs \(AC+BC\) are given, the area is greatest when the angle \(C\) at the apex is twice the other angle \(B\) at the base\Fn{Even in this simplest case, the greatest figure (the triangle) cannot be constructed geometrically, because, as we see, this requires trisecting an angle, namely the supplementary angle of \(A\), which equals \(3B\).}; --- \NFolio{S2}{213}or if \(A\) equals \(\frac{1}{2}\pi\), then
\[C = 2B = \frac{1}{3}\pi\]
and, in addition,
\[BC = 2CA,\]
which is a familiar property.

\SecKey{II16-s47}47. I. \Sp{Suppose a figure is bounded:}

1) \Sp{by the sides of \(m\) given angles \(A\), \(B\), \(C\), \(\ldots\) whose sum is \(> (m-1)\pi\),}

2) \Sp{by arbitrary lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\);}

\Sp{if the sides \(AA_{1}\), \(AA_{2}\) of the angle \(A\) are of arbitrary length, while the rest of the perimeter is given, the figure is a maximum when it is a piece of a circle between the circumscribed angles \(B\), \(C\), \(\ldots\) and the central angle \(A\).}

The sides \(AA_{1}\), \(AA_{2}\) are thus radii of the circle; if one of them ends not at an arc (\(l\)) but at the side of an angle, it is perpendicular to that side.

II. \Sp{If the sum of two angles \(A_{1}\), \(A_{2}\) of a polygon, with just one other angle \(A\) between them, equals \(\pi\), and if the remaining angles \(A\), \(B\), \(C\), \(\ldots\) are given individually and the sum of all the sides not adjacent to the angle \(A\) is given, the polygon is a maximum when the arbitrary sides \(AA_{1}\) and \(AA_{2}\) are radii of a circle that touches all the other sides, so that the angles \(A_{1}\), \(A_{2}\) are equal and are right angles.} Or:

III. \Sp{If of the remaining angles only the angle \(A\) is given individually, under the same conditions the polygon is a maximum when the angles \(B\), \(C\), \(\ldots\) \(X\) are equal to one another. Then the sides between these angles are also equal to one another, while the two sides \(BA_{1}\) and \(XA_{2}\) at the first and last angles are equal to each other and half as long as those sides.}

In this case, in fact, the polygon has the shape of a sector of a regular polygon, and it actually is such a sector if the angle \(A\) is commensurable with \(\pi\).

In these theorems the angle \(A\) can have any magnitude whatever. If, in particular, \(A\) equals \(\pi\) or \(A\) equals \(2\pi\), the theorems become those in (44) or in (42).

\SecKey{II16-s48}48. I. \Sp{If everything remains as before} (47), \Sp{except that one side \(AA_{2}\) of the angle \(A\) is given and thus only the other side \(AA_{1}\) is arbitrary, the figure is a maximum when} \NFolio{S2}{214}\Sp{it is a convex piece of a circle between the circumscribed angles \(B\), \(C\), \(\ldots\), the secant \(AA_{2}\), and the normal secant \(AA_{1}\).}

For a particular length of the given part of the perimeter, the figure becomes a polygon, which is a limiting case of the theorem.

II. \Sp{If the angle satisfies \(A < \frac{1}{2}\pi\), and if \(AA_{2}\) is given individually (as before) as well as the sum of all the other parts of the perimeter (thus including \(AA_{1}\)), the figure is a maximum when it is a convex piece of a circle between the circumscribed angles \(B\), \(C\), \(\ldots\), the tangent \(AA_{1}\), and the secant \(AA_{2}\).}

Here too the limiting case of the theorem is a polygon.

\SecKey{II16-s49}49. I. \Sp{Suppose the boundary line of a figure is to consist of:}

1) \Sp{\(n\) given straight lines \(a\), \(b\), \(c\), \(\ldots\),}

2) \Sp{the sides, of unspecified length, of \(m\) given angles \(A\), \(B\), \(C\), \(\ldots\) whose sum is greater than \((m-2)\pi\),}

3) \Sp{arbitrary lines \(l\), \(l_{1}\), \(l_{2}\), \(\ldots\), their number being arbitrary from 1 to \(n+m\);}

\noindent \Sp{and suppose further that the figure is to extend beyond none of the \(m\) angular regions and that its whole perimeter is given. Then its area is a maximum when it is a convex piece of a circle between the \(n\) chords \(a\), \(b\), \(c\), \(\ldots\) and the \(m\) circumscribed angles \(A\), \(B\), \(C\), \(\ldots\).}

II. \Sp{If the sum of certain sides or angles is given instead of the individual sides or angles, the area of the figure is increased if the elements in each group whose sum is given are equal to one another and the figure meets the same conditions just stated. Thus, for the same sum of the \(n\) straight lines, the same sum of the \(m\) angles, and the same perimeter, the figure is a maximum maximorum when the straight lines (chords) are all equal and the angles are all equal.}

At the limit of these two theorems (I and II), for a particular perimeter, the piece of a circle becomes a polygon that is partly inscribed in the circle and partly circumscribed about it. It can have any number of sides at will from at least \(n+m+1\) to at most \(2n+m\) or \(n+2m\) (according as \(m > n\) or \(n > m\)), depending on the order in which we place the elements \(a\), \(b\), \(c\), \(\ldots\) and \(A\), \(B\), \(C\), \(\ldots\) on its perimeter. These theorems also encompass many of the preceding ones.

\SecKey{II16-s50}50. I. \Sp{If, besides the preceding parts} (49, I), \Sp{the boundary line of the figure may contain a straight line \(g\) of arbitrary length, and if the sum of the given \(m\) angles is greater than \((m-1)\pi\), the figure is a maximum when it is a convex \NFolio{S2}{215}piece of a circle between the chords \(a\), \(b\), \(c\), \(\ldots\), the circumscribed angles \(A\), \(B\), \(C\), \(\ldots\), and the diameter \(g\).}

In the limiting case of this theorem the piece of a circle becomes a polygon. This case occurs when we let the perimeter decrease to a particular length.

II. \Sp{If the boundary line remains as in} (49, I), \Sp{but the angle is to satisfy \(A < \frac{1}{2}\pi\), one of its sides \(AA_{1}\), \(AA_{2}\), namely \(AA_{1}\), is to be excluded from the given perimeter, and the sum of all the angles is to be greater than \((m-\frac{3}{2})\pi\), then for the maximum the figure is a piece of a circle between the chords \(a\), \(b\), \(c\), \(\ldots\), the circumscribed angles \(B\), \(C\), \(\ldots\), the tangent \(AA_{2}\), and the normal secant \(AA_{1}\).}

If the side \(AA_{2}\) were given individually, it would have to be a secant of the piece of a circle. --- Or:

III. \Sp{If the angle \(A\) has any given magnitude, both its sides are excluded from the given part of the perimeter and so are of arbitrary length, and the sum of all the \(m\) angles is greater than \((m-1)\pi\), then for the maximum \(A\) must be a central angle and its sides \(AA_{1}\), \(AA_{2}\) must be radii of the piece of a circle.}

The last theorem (III) encompasses many earlier theorems, which follow from it when the angle \(A\) becomes equal to \(\pi\) or to \(2\pi\), or when we omit the \(n\) chords \(a\), \(b\), \(c\), \(\ldots\) or the \(m\) angles \(A\), \(B\), \(C\), \(\ldots\). In its limiting case, which occurs when the given part of the perimeter dwindles to a particular length, the piece of a circle becomes a polygon.

\Head{\HeadMark{II16-h3988}{Note}Note.}
\SecKey{II16-s51}51. In most of the preceding theorems, where a piece of a circle becomes a polygon in its limiting case, the theorem in question is still valid for that polygon, but it covers only one particular case of the polygon itself if we consider it on its own and give the elements that could vary before (in the piece of a circle) values other than those they have at the limit. For if we go beyond these values while the figure is to remain a polygon with the same number of sides (and so may not acquire arcs \(l\), \(l_{1}\), \(\ldots\) or become a piece of a circle), then quite different conditions govern the maximum, and these conditions themselves differ according as the given value is \Sp{greater} or \Sp{less} than the limiting value.

We are led to these properties of the polygon if we investigate its maxima and minima rather more generally \NFolio{S2}{216}and thoroughly than has been done so far, that is, if in every case where fewer elements of the polygon are given than are needed to determine it, we ask for the maximum or minimum of the remaining elements. The number of these cases, as is easy to see, is considerable, even if we restrict the elements to sides, angles, sums of several sides or angles, and area. The whole investigation, however, seems to rest on the quadrilateral alone (just like the theory of congruence of polygons), so to begin with we would only have to settle all the cases for the quadrilateral. These cases number perhaps 25 to 30, of which it seems barely half can be settled directly with the means now at hand. The others, though, are probably so dependent on one another that only a few need proofs of their own for all the others to follow from them.

\Head{\HeadMark{II16-h3991}{Theorems That Apply to Several Figures at Once, and to Figures Confined by Fixed Boundaries or Subject to Fixed Elements}Theorems That Apply to Several Figures at Once, and to Figures Confined by Fixed Boundaries or Subject to Fixed Elements.}
\SecKey{II16-s52}52. I. \Sp{If each of two figures \(a\alpha\), \(b\beta\) is bounded by a straight base \(a\), \(b\) and an arbitrary line \(\alpha\), \(\beta\); if the bases \(a\), \(b\) are given individually and the sum of the lines \(\alpha\), \(\beta\), say \(\alpha+\beta\) equal to \(\sigma\), is given, then the sum of the areas \(a\alpha+b\beta\), equal to \(S\), is a maximum when the figures are segments of equal circles, with the specific requirement that the segment on the smaller base \(b\) be acute-angled.}

\Sp{Proof.} Suppose a circle \(ABC\) (Plate XI, \Go{en-fig-II16.13}{Fig. 13}) is possible in which the bases \(a\) and \(b\), drawn as chords \(AC\) and \(BC\), have arcs \(\alpha\) and \(\beta\) on them whose sum equals \(\sigma\) but is less than the whole circumference. Then the sum of the two segments \(a\alpha+b\beta\) is obviously a maximum under the given conditions. For if we keep the piece of a circle \(ab\gamma\) fixed and let the arcs \(\alpha\) and \(\beta\) vary at will, subject to the condition that \(\alpha+\beta\) stays equal to \(\sigma\), they will always bound with the fixed arc \(\gamma\) a figure that (for the same perimeter) is smaller than the circle \(ABC\). Consequently the sum of the two figures that they bound with the bases \(a\) and \(b\) must also be smaller than the sum of those segments of a circle \(a\alpha+b\beta\). The segment \(b\beta\) on the smaller chord is necessarily acute-angled, whereas the segment \(a\alpha\) on the larger chord can be acute- or obtuse-angled.

\Figs{\OneFig{II16.13}{13}}
It remains to show that the circle we assumed is in fact possible in every case.

\NFolio{S2}{217}The smallest circle \(M\) in which the given bases \(a\), \(b\) can be drawn as chords has the larger chord \(a\) as diameter. Suppose for a moment that \(ABC\) is this circle \(M\). Then three cases are possible, namely either
\[\alpha+\beta = \sigma, \tag{1}\]
or
\[\alpha+\beta > \sigma, \tag{2}\]
or
\[\alpha+\beta < \sigma. \tag{3}\]

In the first case (1) the circle \(M\) meets the requirement above.

In the second case (2), let the circle \(M\) grow and at the same time let the chords \(a\), \(b\) move apart, so that the center of the circle comes to lie between them, in the region \(ab\gamma\), and both segments \(a\alpha\), \(b\beta\) are acute-angled. Then both arcs \(\alpha\), \(\beta\), and hence their sum \(\alpha+\beta\), must decrease continuously. This sum will therefore approach the given quantity \(\sigma\) until, for a particular circle \(M_{1}\), it finally equals it, and the requirement is met again.

In the third case (3), again let the circle \(M\) grow, but let the chord \(a\) move closer to the chord \(b\), so that the center of the circle comes to lie in the segment \(a\alpha\) (which thus becomes obtuse-angled while \(b\beta\) always remains acute-angled). Then only the arc \(\alpha\) will grow, while \(\beta\) will dwindle. But since \(\alpha\) obviously increases more than \(\beta\) decreases, the sum \(\alpha+\beta\) must grow. And since \(\alpha\) can grow arbitrarily large while \(\beta\) can dwindle only as far as the limit \(b\), the sum \(\alpha+\beta\) must be able to reach any magnitude and so must at some point, for a particular circle \(M_{1}\), become equal to the given quantity \(\sigma\), however large that quantity may be. The requirement is then met again.

Thus in all circumstances the requirement above can be met (provided only that \(\sigma > a+b\)), but in each case in just one way. In all cases the segment \(b\beta\) on the smaller chord is acute-angled, whereas the other segment \(a\alpha\) can be acute-, right-, or obtuse-angled.

II. The preceding theorem (I) gives only the absolute or principal maximum of the sum of the two figures when they vary as much as possible, that is, as much as the given elements allow. To treat the subject more fully, we can proceed as follows:

However the given sum \(\sigma\) is divided between the parts \(\alpha\), \(\beta\) of the perimeters of the two figures \(a\alpha\), \(b\beta\), each of these figures, and \NFolio{S2}{218}thus their sum \(S\), is always a maximum when they are segments of circles. So let us stipulate that the figures \(a\alpha\), \(b\beta\) are indeed to be segments of circles only. If we now let their arcs \(\alpha\), \(\beta\) vary continuously, but under the condition that we always have
\[\alpha+\beta = \sigma,\]
then the sum of their areas
\[a\alpha+b\beta = S\]
will also vary continuously, and we can ask: \Sp{under what conditions and how often does this latter sum become a maximum or a minimum?}

A closer look at this question gives the following result:

\Sp{If the chords \(a\), \(b\) of two segments of circles \(a\alpha\), \(b\beta\) and the sum of their arcs \(\alpha+\beta\) equal to \(\sigma\) are given, then the sum of their areas \(a\alpha+b\beta\) equal to \(S\) is in general a maximum or a minimum when the segments have equal radii;} and further: \Sp{if neither segment is to be larger than the whole circle, then equal radii are in general possible only three times at most. If, on the other hand, the segments may also be larger than the circle without restriction, the stated condition can occur more often, and the greater the sum \(\sigma\) of the arcs in relation to the chords \(a\), \(b\), the more often it can occur.}

In the more restricted case where neither of the arcs \(\alpha\), \(\beta\) is to be longer than the whole circumference, we can show as follows that the circles at which there is a maximum or a minimum exist.

If we draw the given straight lines \(a\), \(b\) as chords in any circle and denote the smaller arcs on them by \(\alpha\), \(\beta\) and the larger ones by \(\alpha_{1}\), \(\beta_{1}\), we can form four different sums from these four arcs, namely
\[\alpha+\beta, \quad \alpha_{1}+\beta, \quad \alpha+\beta_{1}, \quad \alpha_{1}+\beta_{1},\]
and the question is for how many circles one of these sums can equal the given quantity \(\sigma\).

As for the first two sums \(\alpha+\beta\) and \(\alpha_{1}+\beta\), which contain the smaller arc \(\beta\) on the smaller chord \(b\), it was already shown above (I) that there is always one circle \(M_{1}\), but only one, that satisfies one of them. It remains to find how many circles can satisfy one of the two sums \(\alpha+\beta_{1}\) and \(\alpha_{1}+\beta_{1}\), for which the segment on the smaller chord \(b\) is obtuse-angled.

\NFolio{S2}{219}Consider the circle \(N\) for which the sum of the smaller arc \(\alpha\) on the larger chord \(a\) and the larger arc \(\beta_{1}\) on the smaller chord \(b\), that is, the sum \(\alpha+\beta_{1}\), is a minimum equal to \(\sigma_{1}\). Then three cases are possible, namely either
\[\sigma_{1} > \sigma, \tag{1}\]
or
\[\sigma_{1} = \sigma, \tag{2}\]
or
\[\sigma_{1} < \sigma. \tag{3}\]

In case (1) there is obviously no possible circle that meets the requirement above.

In case (2) the circle \(N\) itself meets the requirement, but no other does.

In case (3) two different circles in general meet the requirement, as we can see by looking more closely at the following circumstances:

It is easy to see that the sum of the two larger arcs \(\alpha_{1}+\beta_{1}\) is smallest for the circle \(M\) that has the larger chord \(a\) as diameter. In this case \(\alpha_{1}\) is no longer properly the larger arc; rather, we have
\[\alpha_{1} = \alpha.\]
Let this least sum be equal to \(\sigma_{2}\). Then, in conjunction with (3), the following three cases are possible, namely either
\[\sigma_{1} < \sigma \text{ and at the same time } \sigma_{2} < \sigma, \tag{\(a\)}\]
or
\[\sigma_{1} < \sigma \text{ and at the same time } \sigma_{2} = \sigma, \tag{\(b\)}\]
or
\[\sigma_{1} < \sigma \text{ and at the same time } \sigma_{2} > \sigma. \tag{\(c\)}\]

In each of these three cases, starting from the two underlying circles \(N\) and \(M\), we can now reach two circles that meet the requirement above, as follows:

\(A\). In (\(a\)), \Sp{first} let the circle \(N\) grow. Then the sum of the arcs \(\alpha+\beta_{1}\) must also increase (since it starts at a minimum equal to \(\sigma_{1}\) and \(\beta_{1}\) grows faster than \(\alpha\) dwindles), and since \(\beta_{1}\) can grow arbitrarily large while \(\alpha\) can dwindle only to \(a\), we must reach a circle \(N_{1}\) that meets the requirement, that is, for which we get
\[\alpha+\beta_{1} = \sigma.\]
--- \Sp{Second}, let the circle \(M\) grow. Then the \NFolio{S2}{220}sum \(\alpha_1+\beta_1\) also grows, and we must reach a circle \(M_2\) for which we get
\[\alpha_1+\beta_1 = \sigma\]
and which thus also meets the requirement.

\(B\). In (\(b\)), \Sp{first}, the circle \(M\) itself suffices. --- \Sp{Second}, let the circle \(N\) grow. Then \(\alpha+\beta_1\) also grows and, as before, we reach a circle \(N_1\) for which
\[\alpha+\beta_1 = \sigma.\]

\(C\). In (\(c\)), \Sp{first} let the circle \(N\) grow. Then, as before, we reach a circle \(N_1\) that meets the requirement, that is, for which we get
\[\alpha+\beta_1 = \sigma.\]
--- \Sp{Second}, let the circle \(N\) shrink. Then \(\alpha+\beta_1\) must grow, and before the circle becomes the smallest circle \(M\) we must reach a circle \(N_2\) for which we get
\[\alpha+\beta_1 = \sigma.\]

We can further use theorem (I) to prove geometrically that the various circles that meet the requirement above have the following property:

\(\alpha\)) In all the circles denoted by \(N_1\), the sum of the segments \(a\alpha+b\beta_1\) is a relative maximum.

\(\beta\)) In the circle \(M_2\), as in the circle \(M\) (in case \(B\)), the sum of the segments \(a\alpha_1+b\beta_1\) is a minimum, and in the circle \(N_2\) the sum of the segments \(a\alpha+b\beta_1\) is a minimum.

\(\gamma\)) In the circle \(N\), however, in the special case (2) above, the sum of the segments \(a\alpha+b\beta_1\) is neither a maximum nor a minimum. For this case is only the limit of case (\(C\)): here the two circles \(N_1\) and \(N_2\) merge with \(N\), and their opposite properties must then cancel each other out.

Besides the cases listed so far, there are also two definite limiting minima for the sum of the two segments of circles. These occur when the arcs \(\alpha\), \(\beta\) (here \(\alpha\), \(\beta\) are no longer specifically to mean the smaller arcs) vary continuously until they reach their limits: on the one hand when the arc \(\beta\) dwindles until it coincides with its chord \(b\), or on the other when the arc \(\alpha\) diminishes continuously until it coincides with its chord \(a\). In both cases the sum of the segments \(a\alpha+b\beta\) also decreases continuously, so that it is least at the limit itself. Each of these limiting minima therefore consists of just one segment, \(a\alpha'\) or \(b\beta'\), since the other becomes equal to \(0\), and the arcs of these segments are, respectively,
\[\alpha' = \sigma-b \text{ and } \beta' = \sigma-a;\]
\NFolio{S2}{221}moreover, of these segments the one with the smaller chord is the smaller, so
\[a\alpha' > b\beta'.\]

III. The results established for the two segments of circles \(a\alpha\), \(b\beta\) are modified in various ways when the given chords \(a\), \(b\) have particular relative lengths, as, for example, in the following two cases:

1) If
\[a = b,\]
the circle \(N\) coincides with \(M\) and the circle \(N_1\) with \(M_1\), the circle \(N_2\) is no longer possible, and for the remaining circles the following more precise statements hold:

\(\alpha\)) If
\[\sigma > \pi a \text{ or } \sigma = \pi a,\]
that is, if the given sum \(\sigma\) of the arcs is not less than the circumference \(M\) that has \(a\) as diameter, then at the principal maximum (I) the arcs \(\alpha_1\) and \(\beta\) (equal to \(\alpha\)) together make up the whole circumference \(M_1\), or the segments \(a\alpha_1\) and \(b\beta\) complete each other to give the whole area of the circle \(M_1\). In the circle \(M_2\) (II, \(\beta\)), where the sum \(a\alpha_1+b\beta_1\) is a minimum, the segments, on the other hand, are equal to each other,
\[a\alpha_1 = b\beta_1 \text{ and } \alpha_1 = \beta_1,\]
both obtuse-angled and thus together greater than the circle \(M_2\).

\(\beta\)) If
\[\sigma < \pi a,\]
there is only the principal maximum in the circle \(M_1\) for the sum of the segments \(a\alpha+b\beta\), which are equal to each other and acute-angled, so that
\[a\alpha = b\beta.\]
In both cases, of course, the limiting minima (II) still hold.

2) If we have
\[b = 0,\]
then we also have
\[\beta = 0 \text{ and } b\beta = 0;\]
on the other hand \(\beta_1\) is the whole circumference, and \(b\beta_1\) the whole area of the circle. In this case, therefore, the principal maximum (in the circle \(M_1\)) consists of just one segment \(a\alpha\) or \(a\alpha_1\). Here the circle \(N\), for which the sum
\[\alpha+\beta_1 = 2\alpha+\alpha_1\]
is a minimum equal to \(\sigma_1\) (II), has this special property: \Sp{That the sum of the tangents \(AD+BD\) at the endpoints of the chord \(a\), equal to \(AB\), taken as far as their intersection \(D\), is exactly equal to \(\alpha+\beta_1\), that is, exactly} \NFolio{S2}{222}\Sp{equal to the sum of the smaller arc \(\alpha\) on the chord and the whole circumference \(\beta_1\).}

The minimum \(\sigma_2\) of the sum \(\alpha_1+\beta_1\), attained for the circle \(M\) with diameter \(a\), is given here by
\[\sigma_2 = \frac{3}{2}\pi a.\]

\(\alpha\)) If
\[\sigma_1 < \sigma \text{ and at the same time } \sigma_2 > \sigma \quad (\text{II}, c),\]
there are two circles \(N_1\) and \(N_2\). For the first, the sum \(a\alpha+b\beta_1\) (that is, the sum of the segment \(a\alpha\) and the whole circle \(N_1\)) is a relative maximum, and for the other the sum \(a\alpha+b\beta_1\) is a minimum. More precisely,
\[N_1 > N \text{ and } N_2 < N \quad (\text{II}, C).\]

\(\beta\)) If \(\sigma_2 < \sigma\), the circle \(M_2\) takes the place of the circle \(N_2\), and for this circle the sum \(a\alpha_1+b\beta_1\) is a minimum.

In light of the property of the circle \(N\) stated above, the two propositions (\(\alpha\)) and (\(\beta\)) can be stated conversely as follows: \Sp{If in any circle \(\beta_1\) we draw a chord \(AB\) equal to \(a\) and the tangents \(AD\), \(BD\) at its endpoints, then the sum of the circle and the smaller (acute-angled) segment, that is, the sum \(b\beta_1+a\alpha\), is a maximum or a minimum according as the sum of the tangents is less or greater than the sum of the whole circumference and the smaller arc, that is, according as}
\[AD+BD \lessgtr \beta_1+\alpha\]
\Sp{holds. Here the arc \(\alpha\) and the circle \(\beta_1\) are allowed to vary relative to one another (to take on unequal radii), but on condition that the sum \(\beta_1+\alpha\) remain equal to \(\sigma\) and that the chord \(a\) also remain constant.}

In the same sense the sum \(b\beta_1+a\alpha_1\) is a minimum in every case.

IV. Among the further additions that follow from the propositions above are these:

1) An acute-angled circular segment \(b\beta\) is greater than a sector \(C\gamma\) of the same circle \(C\) if the arc \(\gamma\) of the sector is twice the difference between the arc \(\beta\) and the chord \(b\) of the segment, that is, if
\[\gamma = 2(\beta-b).\]

This proposition also holds for segments greater than a semicircle, up to a certain obtuse-angled segment that is exactly equal to the sector in question. Beyond that segment the sector is greater than the segment.

\NFolio{S2}{223}Likewise, the difference between the areas of a circle and an inscribed convex polygon is greater than a sector whose arc is twice the difference between their perimeters, provided the center \(C\) of the circle does not lie outside the polygon. Similarly, for two acute-angled segments on the same chord \(b\), the difference \(b\alpha-b\beta\) is greater than a sector \(C\gamma\) of the smaller circle (of which \(\alpha\) is an arc) if
\[\gamma = 2(\alpha-\beta).\]

2) If we have three circular segments \(a\alpha\), \(a\beta\), \(a\gamma\) on the same chord \(a\) and on the same side of it, and their arcs satisfy the equation
\[2\beta = \alpha+\gamma,\]
then the lunules \(\alpha\beta\), \(\beta\gamma\) lying between these arcs compare in area as follows:
\[\text{If } \beta < \pi, \text{ then } \alpha\beta > \beta\gamma \tag*{1.}\]
and
\[\text{if } \beta > \pi, \text{ then } \alpha\beta < \beta\gamma. \tag*{2.}\]

\SecKey{II16-s53}53. \Sp{If, in the proposition above} (52, I), \Sp{the sum \(a+b\) equal to \(s\) is given instead of the individual bases \(a\) and \(b\), then, under the same stated conditions, the smaller the difference between \(a\) and \(b\), the smaller the sum \(a\alpha+b\beta\), equal to \(S\), of the two circular segments. Thus the sum \(S\) is a minimum maximorum when}
\[a = b = \frac{1}{2}s;\]
\Sp{and on the other hand \(S\) is greatest of all, or a limiting maximum, when,} for example,
\[a = s \text{ and } b = 0,\]
\Sp{in which case \(b\beta\) is equal to \(0\), so that \(a\alpha\) alone represents this greatest value.}

\Sp{Proof.} Take \(a\) and \(b\) to be arbitrary and unequal, say \(a > b\). Let the circular segments whose sum \(a\alpha+b\beta\) gives the principal maximum in this case be placed so that they belong to one and the same circle \(\alpha\beta\gamma\) (Plate XI \Go{en-fig-II16.14}{Fig. 14}), and their chords \(AC\) and \(BC\) (that is, \(a\) and \(b\)) have an endpoint \(C\) in common. Now let
\[a_1+b_1 = a+b = s,\]
but
\[a_1-b_1 < a-b.\]
Then, first of all, for the triangles we have \(AC_1B > ACB\) (3). On \(a_1\), \(b_1\), imagine the circular segments \(a_1\alpha_1\), \(b_1\beta_1\) whose sum gives the maximum in this case, so that for the arcs we also have
\[\alpha_1+\beta_1 = \alpha+\beta = \sigma \quad (52).\]
\NFolio{S2}{224}The three arcs \(\alpha_1\), \(\beta_1\), \(\gamma\) then enclose a figure which, with the same perimeter, is smaller than the circle \(\alpha\beta\gamma\). From this we conclude that the sum of the segments satisfies
\[a_1\alpha_1+b_1\beta_1 < a\alpha+b\beta,\]
since that figure consists of the segments \(a_1\alpha_1\), \(b_1\beta_1\), \(c\gamma\) and the triangle \(AC_1B\).

\Figs{\OneFig{II16.14}{14}}
\SecKey{II16-s54}54. \Sp{If the straight bases \(a\), \(b\), \(c\), \(d\), \(\ldots\) of any number of figures \(a\alpha\), \(b\beta\), \(c\gamma\), \(d\delta\), \(\ldots\) are given individually, and if the sum of the remaining parts of their perimeters \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) is given, that is, if we are given
\[\alpha+\beta+\gamma+\delta+\cdots = \sigma,\]
then the sum of their areas can be a maximum only if these figures are all segments of equal circles; and for the principal maximum it is further required that only the segment on the longest base may be obtuse-angled.}

This proposition follows from (52, I) above.

One may ask whether there might not be several cases in which the figures satisfy the requirements of the proposition, namely that they are segments of equal circles and that either none of them, or only the one on the longest chord, is obtuse-angled. And is the sum of their areas then a maximum in every such case?

In the circle \(M\) that has the longest base, which we may take to be \(a\), as its diameter (and which is in fact the smallest circle that can come into consideration), inscribe all the other bases \(b\), \(c\), \(d\), \(\ldots\) as chords. Denote the smaller arcs on them by \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), and the arcs on \(a\) by \(\alpha\) and \(\alpha_1\), with \(\alpha_1\) to be the larger arc later, when the circle grows. Three different cases are possible, namely, either
\[\alpha+\beta+\gamma+\delta+\cdots < \sigma, \tag{1}\]
or
\[\alpha+\beta+\gamma+\delta+\cdots = \sigma, \tag{2}\]
or
\[\alpha+\beta+\gamma+\delta+\cdots > \sigma. \tag{3}\]

I. In the first case let the circle \(M\) grow and take \(\alpha_1\) instead of \(\alpha\). We will always reach a circle \(M_1\) for which the sum satisfies
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma.\]
For even if at first the arcs \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) together decrease more than \(\alpha_1\) increases, the reverse must hold later, since \(\alpha_1\) can grow without bound, whereas \NFolio{S2}{225}\(\beta+\gamma+\delta+\cdots\) can decrease only to the limit \(b+c+d+\cdots\). Hence that sum can reach any given value \(\sigma\). But it is also clear that in this case the requirement can be met only once.

II. In the second case the circle \(M\) itself meets the requirement to begin with. Furthermore, if \(\alpha_1\) at first increases less rapidly than the sum \(\beta+\gamma+\delta+\cdots\) decreases, we reach, just as before (I), a circle \(M_1\) for which
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma.\]

III. In the third case, as the circle \(M\) grows, we first reach a circle \(M_3\) for which
\[\alpha+\beta+\gamma+\delta+\cdots = \sigma,\]
since the arcs \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) are all decreasing. Now if \(\alpha_1\) at first increases less than \(\beta+\gamma+\delta+\cdots\) decrease together, so that the sum \(\alpha_1+\beta+\gamma+\delta+\cdots\) decreases, there must be a certain circle \(M_m\) for which this sum reaches a minimum equal to \(\sigma_1\). Beyond that circle the sum begins to grow and can then grow to any value, since \(\alpha_1\) has no upper limit. Now if \(\sigma_1 < \sigma\), there must be a circle \(M_2\) between \(M\) and \(M_m\) for which
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma;\]
and beyond \(M_m\), as the circle continues to grow, we must reach a circle \(M_1\) for which again
\[\alpha_1+\beta+\gamma+\delta+\cdots = \sigma.\]

These different circles that meet the requirement above have the following further properties:

\(a\)) For all the circles denoted by \(M_1\), the sum of the segments \(a\alpha_1+b\beta+c\gamma+d\delta+\cdots\) is a maximum, as is the sum of the segments \(a\alpha+b\beta+c\gamma+\cdots\) for the circle \(M_3\).

\(b\)) For the circle \(M_2\) (III), on the other hand, the sum of the segments \(a\alpha_1+b\beta+c\gamma+\cdots\) is a minimum.

If in (III) in particular
\[\sigma_1 = \sigma,\]
then the circles \(M_2\) and \(M_1\) both coincide with \(M_m\), and neither a maximum nor a minimum can then correspond to this circle.

It remains to determine which of the two maxima that occur together in (III) for the circles \(M_3\) and \(M_1\) is the greater, and hence the principal maximum.

\Sp{Remark.} The proposition above answers, among others, the following problem:

\NFolio{S2}{226}``\Sp{Stretch a flexible thread of given length \(\sigma\) around a given convex polygon so that it passes through all its vertices and encloses as much space as possible}.'' Or on the sphere the problem can be put this way: ``\Sp{Given several fixed points on the boundary of a country (state), and given its entire perimeter, draw the boundary line so that the area is a maximum}.''

\SecKey{II16-s55}55. \Sp{If in the preceding proposition} (54) \Sp{the figures are assumed to be circular segments, without restriction, so that each segment may be smaller or greater than the whole circle as desired, then under the other given conditions their sum is in general always a maximum or a minimum when they have equal radii.}

It is easy to see that under these assumptions the number of cases in which the proposition is satisfied can be very large. Indeed, even if the segments greater than the circle are ruled out, there are still many possible cases, provided that one may take either the smaller or the larger segment on each chord. To decide whether certain cases are possible or not, one can use auxiliary circles like the circle \(M_m\) above (54, III), that is, circles for which, when the given chords \(a\), \(b\), \(c\), \(d\), \(\ldots\) are inscribed in them, the sum of the arcs on those chords is a minimum, provided it is specified for each chord whether the smaller or the larger arc is to be taken. These circles would thus be the subject of a preliminary problem. One may ask what their characteristic property is. In a very special case this property can be stated as follows:

``\Sp{If the given chords are equal to one another, that is,
\[a = b = c = \cdots,\]
and their number is odd, say equal to \(2n+1\), and if, when they are inscribed in a variable circle \(M_m\), the larger arc \(\alpha_1\) is to be taken on \(n\) chords and the smaller arc \(\alpha\) on the remaining \(n+1\), then this sum of arcs \(n\alpha_1+(n+1)\alpha\) is a minimum when it is exactly equal to the sum of the tangents \(AD+BD\) at the endpoints of one of the chords \(a\)}'' (52, III).

In connection with this property a proposition analogous to the one in (52, III, 2) would follow here.

\SecKey{II16-s56}56. The propositions (52) and (54) admit many applications, some of which will be touched on only briefly here, while others will be discussed in a little more detail.

\NFolio{S2}{227}First, we may note that just as proposition (52) concerns two pieces of circles of the simplest kind, a proposition can be stated about any two more complicated pieces of circles. Without going into these many propositions one by one, we can sum them up as follows:

I. \Sp{If for each of the two figures \(F\) and \(F_1\) we are told what elements make up its boundary line and which of these elements are given, just as in the earlier propositions from \Go{en-II16-s21}{No. 21} to \Go{en-II16-s50}{No. 50}, and if the sum of their perimeters is also given, then the sum of their areas can be a maximum only if the figures are pieces of equal circles; or if the figures are required to be pieces of circles, then in general the sum of their areas is always a maximum or a minimum when they have equal radii.}

This assertion is easily confirmed with the help of (52, I). For if the sum of the figures \(F+F_1\) is to be a maximum, they must first of all be pieces of circles, and so contain circular arcs \(L\), \(L_1\). Then, if along these arcs we cut off arbitrary acute-angled segments \(a\alpha\), \(b\beta\) from the figures and for a moment take the chords \(a\), \(b\), and the sum
\[\alpha+\beta = \sigma\]
as given, the sum of the segments \(a\alpha+b\beta\) must be a maximum. Hence the arcs \(\alpha\), \(\beta\), and consequently \(L\), \(L_1\) as well, must have equal radii.

II. \Sp{If in particular the figures \(F\) and \(F_1\) are to be pieces of circles between circumscribed (given) angles alone (so that their boundary lines contain no given chords), and if the sum of their perimeters is given, then the sum of their areas is a minimum when they have equal radii.}

Here too there are two limiting maxima, namely when one figure or the other becomes equal to \(0\). One may ask which of the two is the greater. If \(F\) and \(F_1\) are pieces of circles in just one circumscribed angle each, say \(F\) in \(A\) and \(F_1\) in \(B\), they have equal perimeters in those limiting cases, and then \(F > F_1\) when \(A > B\) for the angles.

For plane figures, proposition II is in yet another respect only a special case, namely of the following proposition:

III. \Sp{If two arbitrary plane figures \(F\), \(F_1\) are given in shape} (that is, \Sp{they are to be similar to two given figures \(f\), \(f_1\)), and if the sum of their perimeters \(U+U_1\) is given, then the sum of their areas is a minimum when the areas are in the same ratio as the perimeters, that is, when}
\[F:F_1 = U:U_1.\]

\NFolio{S2}{228}By (54), propositions I and II above can be extended in the same way to any number of arbitrary pieces of circles.

The two propositions (52) and (54) also lead directly to the following new series of propositions about figures subject in part to fixed elements and confined in part by fixed boundaries.

\SecKey{II16-s57}57. I. \Sp{If the boundary line of a figure is to pass through the endpoints of a given straight line \(AB\) equal to \(a\)} (Plate XI \Go{en-fig-II16.15}{Fig. 15}), \Sp{and if its perimeter is given as \(U\) but is less than the circumference of the circle with diameter \(a\), that is, if}
\[U < \pi a,\]
\Sp{then the area of the figure is a maximum when it consists of two equal circular segments \(a\alpha\), \(a\beta\) on the chord \(AB\)} (52, I).

\Figs{\OneFig{II16.15}{15}}
If
\[U > \pi a \text{ or } U = \pi a,\]
the condition that the boundary line pass through \(A\) and \(B\) no longer has any effect; the figure is then always a circle.

II. \Sp{If the perimeter \(U\) remains constant in length while the straight line \(a\) changes, growing or shrinking, then the area must shrink or grow, respectively} (33).

Once \(a\) has decreased to the point where \(U\) equals \(\pi a\), the area remains constant from then on, for the figure is then always a circle.

\SecKey{II16-s58}58. I. If the boundary line of a figure consists of a straight line \(G\) of arbitrary length and an arbitrary line \(L\) of given length, if the line \(L\) is to pass through a point \(A\) whose distance from the straight line \(G\) is given as \(p\), and if
\[L < \pi p,\]
then the area of the figure is a maximum when the line \(L\) consists of two equal circular arcs \(\alpha\), \(\beta\) that are normal to \(G\), so that their centers lie on \(G\) (57, I). If
\[L > \pi p \text{ or } L = \pi p,\]
the figure is always a semicircle, with \(L\) as the arc and \(G\) as the diameter.

II. If the boundary line of a figure consists of two fixed straight lines \(AB\) and \(G\), the first of which is bounded and given while the second may be of arbitrary length, and further of two arbitrary lines \(\alpha\) and \(\beta\) whose sum
\[\alpha+\beta = \sigma\]
is given and which join the endpoints of \(AB\) to any points on \(G\), then the area of the figure can be a maximum only if \(\alpha\) and \(\beta\) are arcs of equal circles and are normal to \(G\).

\NFolio{S2}{229}If a fixed angle \(GH\) were given instead of the straight line \(G\), and the fixed straight line \(AB\) lay within it, then \(\alpha\) and \(\beta\) would have to be normal to its sides \(G\) and \(H\), respectively, and have equal radii.

III. If the boundary line of a figure is to consist of a fixed straight line \(G\) of arbitrary length and a line \(L\) of given length, and if the line \(L\) is to pass through a series of given points \(A\), \(B\), \(C\), \(\ldots\) all on the same side of \(G\), then the area of the figure can be a maximum only if all the parts of the line \(L\) between successive fixed points, as well as the two outermost parts that join the first and last points to the straight line \(G\), are arcs of equal circles (54), and if the latter two are normal to the straight line \(G\) (I).

The proposition is analogous if a fixed angle \(GH\) is given instead of the straight line \(G\). Etc.

\SecKey{II16-s59}59. \Sp{If a straight line \(G\) and a point \(A\) are given in fixed positions} (Plate XI \Go{en-fig-II16.16}{Fig. 16}), \Sp{if \(AB\) equal to \(a\) is the perpendicular from \(A\) to \(G\), and if the length of the boundary line \(L\) of a figure is given, the line is to pass through \(A\) and reach as far as \(G\), and}
\[L < \pi a,\]
\Sp{then the area of the figure is a maximum when \(L\) consists of two equal circular arcs \(\alpha\) and \(\beta\) that have \(AB\) as their common chord and thus cut the straight line \(G\) at equal angles. But if}
\[L > \pi a \text{ or } L = \pi a,\]
\Sp{then the figure is always a circle \(ACD\) that touches the straight line \(G\).}

\Figs{\OneFig{II16.16}{16}}
\SecKey{II16-s60}60. \Sp{If two fixed parallel straight lines \(G\), \(H\)} (Plate XI \Go{en-fig-II16.17}{Fig. 17}) \Sp{are given at a distance equal to \(a\) from one another, and if the length of the boundary line \(L\) of a figure is given, with the figure required to meet both straight lines without extending beyond either, but free to have either just a point or a segment in common with each, then the area of the figure is a maximum when the boundary line takes the following different forms according to its length, namely when it}

\Figs{\OneFig{II16.17}{17}}
1) \Sp{if \(L\) equals \(\pi a\), is a circle \(\gamma\gamma\) that touches \(G\) and \(H\) and so has \(a\) as its diameter;}

2) \Sp{if \(L < \pi a\), consists of two equal circular arcs \(\alpha\) and \(\beta\) that have the perpendicular \(AB\) equal to \(a\) as their common chord and cut both \(G\) and \(H\) at equal angles; and}

\NFolio{S2}{230}3) \Sp{if \(L > \pi a\), consists of two semicircles \(\alpha_1\) and \(\beta_1\), each of which touches \(G\) and \(H\) and so has \(a\) as its diameter, and of two equal segments \(CD\) and \(EF\).}

\SecKey{II16-s61}61. I. \Sp{If the boundary line of a figure consists of a given fixed straight line \(AB\) equal to \(2b\)} (Plate XI \Go{en-fig-II16.18}{Fig. 18}) \Sp{and an arbitrary line \(L\) of given length that is to meet but not extend beyond a straight line \(G\) parallel to \(AB\) at a distance equal to \(a\), and that may have just a point or a segment in common with it, as desired, then if the area of the figure is to be a maximum, the line \(L\) must take the following different shapes according to its length:}

\Figs{\OneFig{II16.18}{18}}
1) \Sp{at its least value, equal to \(2c\), which is a limiting value, \(L\) consists of two equal straight lines \(AC\) and \(BC\), and the figure is an isosceles triangle \(ACB\);}

2) \Sp{at a certain length equal to \(\gamma\), \(L\) becomes a circular arc \(ACB\) that touches the straight line \(G\) at \(C\), and the figure is a circular segment \(A\gamma C\gamma B\);}

3) \Sp{at another certain length equal to \(2b+\pi a\), \(L\) consists of two equal semicircles \(\delta\), \(\varepsilon\) that touch the straight line \(G\) at \(D\) and \(E\), and whose diameters \(AD\), \(BE\) are perpendicular to it and equal to \(a\), and of the segment \(DE\) equal to \(2b\); the figure consists of the rectangle \(ADEB\) and the semicircles \(A\delta D\) and \(B\varepsilon E\).}

\Sp{Now between these special cases, and beyond the last of them, the line \(L\) takes the following forms:}

4) \Sp{If}
\[2c < L < \gamma,\]
\Sp{then \(L\) consists of two equal circular arcs \(\alpha\) and \(\beta\) that cut the straight line \(G\) at the particular point \(C\) and at equal angles;}

5) \Sp{if}
\[\gamma < L < 2b+\pi a,\]
\Sp{then \(L\) consists of two equal circular arcs \(\alpha_1\) and \(\beta_1\) that touch the straight line \(G\) at \(A_1\) and \(B_1\), and of the segment \(A_1B_1\) whose midpoint is the fixed point \(C\); and}

6) \Sp{if}
\[2b+\pi a < L,\]
\Sp{then \(L\) consists of two circular arcs \(\alpha_2\) and \(\beta_2\) of the same radius that touch the straight line \(G\) at \(A_2\) and \(B_2\) and complete each other to form a circle} (59), \Sp{their chords \(AA_2\) and \(BB_2\) \NFolio{S2}{231}being parallel, and of the segment \(A_2B_2\), whose length is constant and equal to \(2b\), but whose position can vary.}

It is clear that in the last case (6) the larger arc can lie at either point \(A\) or point \(B\).

In all cases it is easy to express the area of the figure in terms of the given quantities \(a\), \(b\), and \(L\). For example, in case (6) it is equal to
\[2ab+\frac{(L-2b)^{2}}{4\pi}.\]

II. \Sp{If the straight line \(G\) has any fixed position (except that it must not pass between the endpoints of the straight line \(AB\)), if, for example, it is farther from \(B\) than from \(A\), as in \Go{en-fig-II16.19}{Fig. 19} on Plate XI, then the line \(L\), if the area of the figure is to be a maximum, takes the following different forms in succession: In the limiting case, when it is shortest, it consists of two straight lines \(AC\) and \(BC\) that cut the straight line \(G\) at equal angles and whose sum is a minimum among all sums of distances from any point on \(G\) to the points \(A\) and \(B\). If now}
\[L > AC+BC,\]
\Sp{it first consists of two circular arcs \(\alpha\) and \(\beta\) of the same radius \(r\) that cut the straight line \(G\) at the same point \(D\) (between \(C\) and \(E\)) and at the same angle \(\varphi\); the point \(D\) moves from \(C\) to \(E\), and the radius \(r\) and the angle \(\varphi\) decrease. When \(L\) reaches a certain length equal to \(\varepsilon\), it consists of a single circular arc \(A\varepsilon E\varepsilon B\) that touches \(G\) at \(E\); the angle \(\varphi\) then becomes equal to \(0\) and stays so from then on. From that point, as the line \(L\) continues to grow, it consists of two circular arcs \(\alpha_1\) and \(\beta_1\) of the same radius \(r\) that touch the straight line \(G\) at \(A_1\) and \(B_1\), and of the segment \(A_1B_1\). The points \(A_1\) and \(B_1\) move away from \(E\) toward \(C\) and \(F\), respectively, the radius \(r\) is still decreasing, and each of the arcs \(\alpha_1\) and \(\beta_1\) is smaller than a semicircle. Finally there comes a stage when the arc \(\beta_1\) becomes a semicircle with the perpendicular \(BF\) from \(B\) to \(G\) as its diameter; at this stage the radius \(r\) is a minimum, \(B_1\) falls at \(F\), and \(A_1\) reaches its greatest distance from \(E\), in the direction of \(C\) or beyond it. From then on, as \(L\) grows further, \(\beta_1\) becomes larger and larger and \(\alpha_1\) smaller and smaller than a semicircle, the point \(A_1\) moves back toward \(E\), \(F\), \(\ldots\), following the point \(B_1\), and the radius \(r\) and the segment \(A_1B_1\) go on growing.}

\Figs{\OneFig{II16.19}{19}}
\SecKey{II16-s62}\NFolio{S2}{232}62. \Sp{If the boundary line of a figure \(F\) is to meet every side of a given polygon \(P\), but may have in common with each side either just one point or a segment of arbitrary length, as desired, and if the entire perimeter of the figure \(F\) is given, then its area can be a maximum only if all the parts of its perimeter that join successive sides of the polygon \(P\) are arcs of equal circles, and if each side is cut at the same angle by the two arcs adjoining it. This angle is equal to \(0\) if the side has a segment in common with the boundary line of \(F\), or if, in particular, the two arcs have the same center} (61, II).

Considering the limits of the figure \(F\) leads to some interesting results, some of which will be discussed more closely below.

\SecKey{II16-s63}63. I. If we let the perimeter of the inscribed figure \(F\) vary, becoming smaller or larger, while the polygon \(P\) stays unchanged, it is in general not easy to say what limits that perimeter has or what shape the figure \(F\) takes at them, especially if the given polygon \(P\) is understood in the broader sense. Indeed, even if \(P\) is a convex polygon and the figure \(F\) is expressly to be confined to its interior, it is not always easy to recognize these limiting cases, since in some cases this condition goes against the nature of the problem. One can say, to be sure, that under this assumption the perimeter of \(F\) has a definite upper limit, namely the perimeter of the polygon \(P\) itself. At the lower limit, on the other hand, where the perimeter of \(F\) is least, the shape of \(F\) can turn out quite differently depending on the nature of the polygon \(P\). Yet there are various definite cases in which the figure \(F\) at this limit becomes a (rectilinear) polygon \(F_1\) inscribed in the polygon \(P\) and of the same kind (with the same number of sides). The sides of the polygon \(F_1\) are then to be taken as circular arcs of one and the same radius, which has become infinitely large; and, as before with the actual circular arcs of \(F\), each side of the polygon \(P\) must form equal angles with the two adjoining sides of the polygon \(F_1\). From this property of the polygon \(F_1\) it also follows \Sp{that among all polygons inscribed in the given polygon \(P\), its perimeter is a minimum} (or at least that it is one of the polygons whose perimeter is a minimum, as will be seen below). But whether, conversely, a polygon \(F_1\) with the stated property (that each side of \(P\) forms equal angles with the two adjoining \NFolio{S2}{233}sides of \(F_1\)) must always be taken as a limit of the figure \(F\) still needs closer investigation. The general question here is whether it is always possible to inscribe in a given polygon \(P\) a polygon \(F_1\) with the stated property, or what special property \(P\) must have for this to be possible; and if it is possible, whether \(F_1\) is in fact to be taken as a limit of the figure \(F\).

It is easy to see that in certain cases the polygon \(F_1\) with the required property is possible. For if we turn the question around and take it as given for a moment, the corresponding polygon \(P\) is determined and easy to construct: the straight lines that bisect the exterior angles of the polygon \(F_1\) are the sides of the polygon \(P\).

What follows gives an outline of the answers to these questions:

II. Assume that the polygon \(F_1\) is inscribed in the polygon \(P\) in the way just discussed. Let the angles of \(P\) in order be \(A_1\), \(A_2\), \(A_3\), \(\ldots\) \(A_m\), and likewise let the angles of \(F_1\) be \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_m\), with the vertex \(a_1\) to lie on the side \(A_1A_2\), \(a_2\) on \(A_2A_3\), etc. We then have
\[\left\{\begin{aligned} 2A_1 &= a_m+a_1, \\ 2A_2 &= a_1+a_2, \\ 2A_3 &= a_2+a_3, \\ &\ldots \\ 2A_m &= a_{m-1}+a_m. \end{aligned}\right. \tag{\(A\)}\]

From these equations we conclude the following:

1) \Sp{If the number of sides of the polygons is odd, that is, if}
\[m = 2n+1,\]
\Sp{then the angles of the polygon \(F_1\) to be inscribed are determined by the angles of the given polygon \(P\) and can be expressed directly in terms of them: each angle of \(F_1\) is equal to the difference between the sum of the angles of \(P\) with odd indices and the sum of the angles of \(P\) with even indices, provided the numbering is chosen so that of the two angles nearest the angle in question, one is first and the other last. Thus,} for example,
\[a_m = (A_1+A_3+\cdots+A_{2n+1})-(A_2+A_4+\cdots+A_{2n}). \tag{\(B\)}\]

2) \Sp{If, on the other hand, the number of sides is even, that is, if}
\[m = 2n,\]
\NFolio{S2}{234}\Sp{then the angles of the polygon \(F_1\) are not determined in the same way. Instead, the angles of the polygon \(P\) are subject to a definite condition, so that it cannot be an arbitrary polygon: the sum of its even-numbered angles is equal to the sum of its odd-numbered angles, that is,}
\[A_1+A_3+\cdots+A_{2n-1} = A_2+A_4+\cdots+A_{2n}. \tag{\(C\)}\]

In case (1) the polygon \(F_1\) is in general always possible without the polygon \(P\) having to meet any special conditions, and it is absolutely (or uniquely) determined. In general, however, it is unsuitable as a representative and limiting case of the figure \(F\) (under the more restrictive requirement in I above) as soon as some of its angles become negative, which can easily happen, as we can see from expression (\(B\)) above.

But in case (2), if the angles of \(P\) satisfy the stated condition (\(C\)), \(F_1\) is not absolutely determined in the same way. Rather, infinitely many polygons \(f_1\) are possible at once, all inscribed in the polygon \(P\) under the conditions above, and their perimeter is therefore a minimum, that is, they all have the same perimeter, smaller than that of any other polygon inscribed in \(P\). Among these polygons \(f_1\) is the polygon \(F_1\) that is the limit of the figure \(F\), and it can obviously only be the one whose area is a maximum among them all.

The following consideration shows most clearly how to find the polygon \(F_1\) in either case or, in the latter case, how to find any of the polygons \(f_1\); it casts a new light on the property of these polygons.

III. \(A\). Let an arbitrary polygon \(P\) with an odd number of sides equal to \(2n+1\) be given. From any point \(a\) on the first side \(A_1A_2\) let a ray of light set out at an arbitrary angle \(\alpha\) to that side and fall on the second side. Let it be reflected from that side, or refracted so that the refracted ray has exactly the opposite direction to the reflected ray, and be sent to the third side, and from there in the same way to the fourth, etc. When it finally falls on the first side from the last and strikes it at a point \(b\) and at an angle \(\beta\), let it be sent from there once more to the second side, from there to the third, etc., until it falls on the first side for the second time, striking it at a point \(c\) and at an angle \(\gamma\). Then the following laws hold, as one can easily see:

1) \Sp{The angles always satisfy}
\[\gamma = \alpha.\]

\NFolio{S2}{235}2) \Sp{If the angle \(\alpha\) stays constant while the starting point \(a\) varies arbitrarily in position (on the side \(A_1A_2\)), then the segment \(ac\) also stays constant, and so, in a certain sense, does the length of the ray's path. The sense is this: if the ray of light is merely reflected everywhere, all parts of the path are taken as positive, but if it is refracted at certain points, the parts of the path before and after each refraction are taken with opposite signs (\(+\) and \(-\))---in a word, if the path changes sign after each refraction.}

3) \Sp{For any given angle \(\alpha\) there is in general a particular position of the starting point \(a\) at which the point \(b\) coincides with it; and for every position of the point \(a\) there is a particular angle of departure \(\alpha\) for which \(b\) likewise falls on \(a\).}

4) \Sp{There is always one particular angle \(\alpha\), and only one, for which, first, the equation for the segment}
\[ac = 0\]
\Sp{always holds,} that is, \Sp{for which the endpoint \(c\) always falls on the starting point \(a\), wherever along the side \(A_1A_2\) the latter is taken. Thus the path of the ray of light is always a polygon \(f_2\) with}
\[2m = 4n+2\]
\Sp{sides, inscribed in the polygon \(P\) so that it makes two revolutions in it and therefore has two vertices on each of its sides, as,} for example, \Sp{the vertices \(a\) and \(b\) on the first side \(A_1A_2\). In this case, second, the angles satisfy}
\[\beta = \alpha,\]
that is, \Sp{the ray of light returns to the first side after just one revolution at the same angle at which it left it, so the sides of each polygon \(f_2\) are parallel in pairs. Third, the perimeter of the polygon \(f_2\) is constant, provided it is taken as the length of the ray's path in the same sense as in the second case. Fourth, the vertices \(a\) and \(b\) are always equally distant from a fixed point \(m\) on the side \(A_1A_2\), so that we always have}
\[am = mb,\]
\Sp{and the same holds for every other side. If \(a\) is taken at \(m\), then \(b\) falls there too,} that is, \Sp{the ray of light is back on its course after just one revolution;} \NFolio{S2}{236}\Sp{it traces a polygon \(F_1\) of \(2n+1\) sides, which it merely repeats on the second revolution, so it must be taken twice to count as a polygon \(f_2\). Finally, fifth, this particular polygon is precisely the one discussed above} (II)\Sp{, the polygon \(F_1\); of all the polygons \(f_2\) it is also the one whose area is a maximum (provided, as just noted, that it is taken twice).}

\(B\). Let the given polygon \(P\) have an even number of sides equal to \(2n\). Let a ray of light move within it in the same way as before, setting out from any point \(a\) on the first side \(A_1A_2\), forming an arbitrary angle \(\alpha\) with it, striking it after the first revolution at a point \(b\) and at an angle \(\beta\), etc. Here the following laws hold:

1) \Sp{We always have}
\[\alpha-\beta = (A_1+A_3+\cdots+A_{2n-1})-(A_2+A_4+\cdots+A_{2n}) = u.\]

2) \Sp{If this difference \(u\) is commensurable with \(\pi\), the ray of light will strike the first side after a definite number of revolutions at the same angle at which it initially set out from it. Let it strike that side at the point \(t\) and at the angle \(\tau\); we then have}
\[\tau = \alpha.\]
\Sp{If \(\alpha\) stays constant while \(a\) changes its position, both the segment \(at\) and the length of the ray's path remain constant;} etc.

3) \Sp{Let}
\[u = 0,\]
that is, \Sp{let the sum of the even-numbered angles of the given polygon \(P\) equal the sum of the odd-numbered angles. Then, first,}
\[\beta = \alpha,\]
that is, \Sp{the ray of light returns to the first side after just one revolution at the same angle at which it left it. Second, if the angle \(\alpha\) stays the same but the starting point \(a\) changes position, both the length of the ray's path and the distance \(ab\) between its endpoints \(a\) and \(b\) remain constant. Third, there is always a particular starting angle \(\alpha\) for which the point \(b\) always falls on \(a\), wherever the latter is taken. Thus the path of the ray of light is always a polygon \(f_1\) inscribed in the given polygon \(P\), of the same kind and of constant \NFolio{S2}{237}perimeter. Fourth, among these polygons \(f_1\) we find the one mentioned above} (II)\Sp{, the polygon \(F_1\), which represents the limit of the figure \(F\) and is the one whose area is a maximum. On the other hand, it has this characteristic property:} ``\emph{that the sum of its even-numbered sides is equal to the sum of its odd-numbered sides},'' \Sp{which completely determines it.}

\(C\). Note that the first proposition (\(A\)), in which the given polygon \(P\) has an odd number of sides, can be taken as a special case of the second (\(B\), 3), in which the number of sides is even. For since there are two revolutions in (\(A\)), it is just as if the polygon \(P\) had twice as many sides, that is, \(2m\) or \(4n+2\) sides, and there were just one revolution; and indeed the condition in (\(B\), 3), that \(u\) be equal to \(0\), is then met. Accordingly, the following construction applies both to the polygons \(f_1\) and to the polygons \(f_2\).

For this construction, let us first note:

1) that the corresponding sides of the various polygons \(f_1\) are parallel to one another (by virtue of the constant angle \(\alpha\));

2) that, moreover, as soon as the direction of any one particular side has been found, the directions of all the other sides, and thus all the polygons \(f_1\) as well, are to be taken as given or as found;

3) and finally that, for example, the first side \(a_1a_2\) of any one of the polygons \(f_1\), whose endpoints \(a_1\) and \(a_2\) lie on the first two sides \(A_1A_2\) and \(A_2A_3\) of the polygon \(P\), can pass through any given point \(p_1\). In fact, here is how to find this side:

``From the given point \(p_1\) drop the perpendicular \(p_1q_1\) to the second side \(A_2A_3\) of \(P\), and take the point \(p_2\) on its extension so that
\[p_2q_1 = p_1q_1;\]
from \(p_2\) drop the perpendicular \(p_2q_2\) to the third side \(A_3A_4\) and take the point \(p_3\) on its extension so that
\[p_3q_2 = p_2q_2;\]
in the same way construct the point \(p_4\) from the perpendicular from \(p_3\) to the side \(A_4A_5\), etc., until at last the perpendicular from the point \(p_m\) to the first side \(A_1A_2\) leads to a point \(p_{m+1}\) that lies on the required side \(a_1a_2\) (or on its extension), so that this side must lie on the straight line determined by the two points \(p_1\) and \(p_{m+1}\).''

From what was pointed out earlier, it is now also easy, in both cases, to find the particular polygon \(F_1\) once we have constructed any polygon \(f_1\) or \(f_2\) by the procedure \NFolio{S2}{238}just described.

If \(P\) has an odd number of sides, another construction for the polygons \(f_2\) follows from the property above (II, 1), which gives the angle \(\alpha\), or the direction of the side \(a_1a_2\), directly from the angles of the given polygon \(P\).

\SecKey{II16-s64}64. The following simple examples of the figures and propositions we have been considering (62 and 63) deserve particular mention:

I. If the given polygon \(P\) in (63, III, \(B\), 3) is in particular a quadrilateral \(ABCD\), it must be inscribed in a circle, since for its angles
\[A+C = B+D.\]
The quadrilaterals \(f_1\) inscribed in it with the least perimeter can be found by a new procedure somewhat simpler than the preceding one. First, the particular quadrilateral \(F_1\) whose area is a maximum and which represents the limit of the figure \(F\) is found by the following construction:

``In the quadrilateral \(ABCD\) draw the diagonals \(AC\) and \(BD\). From their intersection \(E\) drop the perpendiculars \(Ea\), \(Eb\), \(Ec\), and \(Ed\) to the sides of the quadrilateral. Their feet \(a\), \(b\), \(c\), and \(d\) are then the vertices of the quadrilateral \(F_1\) just mentioned.''

This quadrilateral \(F_1\) or \(abcd\) also has the property \Sp{that it is circumscribed about a circle whose center is \(E\).}

The remaining quadrilaterals \(f_1\) or \(a_1b_1c_1d_1\) can now be found by choosing one vertex \(a_1\) arbitrarily and then drawing the sides \(a_1b_1\), \(b_1c_1\), \(\ldots\) parallel to the corresponding sides \(ab\), \(bc\), \(\ldots\) of the quadrilateral \(abcd\).

II. If in proposition (62) above the given polygon \(P\) is in particular a triangle \(ABC\), and if the figure \(F\) to be inscribed is expressly to be confined to its interior, the boundary line \(L\) of \(F\) has the following different forms and limits:

1) \Sp{At a certain length of \(L\), say when \(L\) is equal to \(a\), \(F\) becomes the circle inscribed in the triangle.}

2) \Sp{If \(L > a\), then \(L\) consists of three circular arcs of one and the same radius touching the sides of the triangle in pairs, and of three segments of those sides.}

3) \Sp{If \(L < a\), then \(L\) consists of three arcs of equal circles that form a curvilinear triangle \(\alpha\beta\gamma\) inscribed in the triangle \(ABC\), each side of the given triangle being cut at equal angles by the two adjoining sides of the curvilinear one. The three straight lines that bisect the angles of the curvilinear triangle \(\alpha\beta\gamma\) meet at a point \(D\). If the given triangle \(ABC\) is acute-angled, \NFolio{S2}{239}then the lower limit of \(F\) (or of the triangle \(\alpha\beta\gamma\)), namely \(F_1\)} (63), \Sp{is the rectilinear triangle \(abc\) whose vertices are at the feet \(a\), \(b\), \(c\) of the perpendiculars dropped from the vertices of the triangle \(ABC\) to the opposite sides. The triangle \(abc\) therefore has the least perimeter of all triangles inscribed in the given triangle \(ABC\); the straight lines that bisect its angles are just those perpendiculars, which meet at a point \(D\); its exterior angles, on the other hand, are bisected by the sides of the triangle \(ABC\).}

\Sp{Remark.} The properties and propositions stated here for the plane triangle \(ABC\) hold in a wholly analogous way for the spherical triangle. How far the preceding proposition (I) about the quadrilateral \(ABCD\), or in general the propositions above (63) about the polygons \(P\), \(f_1\), and \(f_2\), hold analogously on the surface of the sphere, or what takes their place, remains to be investigated. It is clear that the polygon \(F_1\), as a limit of the figure \(F\), exists in the same way, and likewise that its perimeter is a minimum. And if we take the polygon \(F_1\) as given, then the polygon \(P\) is found by the same construction as above (63, I).

\SecKey{II16-s65}65. Just as in the proposition above (62) the figure \(F\) to be drawn was constrained by fixed straight lines, the sides of a rectilinear polygon \(P\), so for the same purpose one can use arbitrary fixed curves or a curvilinear polygon \(P_1\). The proposition then seems more general---but at bottom it still rests only on the preceding proposition, and so the main properties of the figure \(F\) remain the same as there, namely: \Sp{The area of the figure \(F\) can be a maximum only if 1) all the parts of its perimeter that join successive fixed curves or sides of \(P_1\) are arcs of equal circles, and 2) any two of these circular arcs adjoining the same curve (or side of \(P_1\)) either meet it at the same point and at equal angles or touch it at different points.} This proposition, moreover, holds not only in the plane and on the surface of the sphere, but in an analogous way on any curved surface, as I have already said on another occasion\Fn{See ``Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Akademie der Wissenschaften zu Berlin,'' April 1839. Cf. vol. II, \Go{en-f-S2-165}{p. 165} of this edition.}. We have the following general proposition:

\NFolio{S2}{240}``\Sp{If on any curved surface \(S\) we are given any number of arbitrary curves, or a curvilinear polygon \(P_1\), and if a figure \(F\) of given perimeter is to be inscribed in it so that its boundary line meets every side of the polygon \(P_1\), then its area can be a maximum only if it has the characteristic property}

1) \Sp{that the parts of its boundary line that join successive curves or sides of \(P_1\) are such that if a developable surface is placed tangent to the surface \(S\) along such a part and is then developed, that part becomes a circular arc;}

2) \Sp{that all these circular arcs have equal radii;}

3) \Sp{and finally that each curve or each side of \(P_1\) is either met at the same point and cut at equal angles by both of the parts adjoining it, or touched by them at different points.}''

\SecKey{II16-s66}66. In this general proposition (65) too, the figure \(F\) can become in its limiting case a polygon \(F_1\) (63), whose sides are then \Sp{shortest lines} on the given surface \(S\), which become \Sp{straight lines} under the development just described. This polygon \(F_1\) also has the property that its perimeter is in general a minimum or a maximum among all polygons inscribed in the polygon \(P_1\) in the same way with shortest lines. It seems that the converse can also be asserted in general, namely that if a polygon \(F_1\) with shortest lines is inscribed in the polygon \(P_1\) and its perimeter is a minimum or a maximum, then it is also a limiting case of the figure \(F\). The following special case, however, is in part an exception to this.

In the plane in particular, where \(P_1\) is any system of \(m\) fixed curves or a curvilinear polygon, \(F_1\) becomes a rectilinear polygon, and the tangents drawn at its vertices to the respective curves form a polygon \(P\), to which \(F_1\) has the same relation as above (63). That is, the polygon \(F_1\) must obviously also be a limiting case, for the polygon \(P\), of the figure \(F\) inscribed in the latter. The perimeter of \(F_1\) must be a minimum among all polygons inscribed in the polygon \(P\); the exterior angles of \(F_1\) must be bisected by the sides of \(P\); and finally, if \(m\) is even, and hence
\[m = 2n,\]
the sum of the angles of \(P\) with even indices must equal the sum of the \NFolio{S2}{241}angles with odd indices. In this case, where
\[m = 2n,\]
the polygon \(F_1\) must further have the property that the sum of its sides with even indices equals the sum of its sides with odd indices (63, III, \(B\), 3). Thus if a polygon \(f_1\) is inscribed in a curvilinear polygon \(P_1\) of \(2n\) sides in such a way that its perimeter is a minimum or a maximum, it does not yet follow that it is also a limiting case of the figure \(F\). Rather, this is possible only if the sum of its sides with even indices is also equal to the sum of its sides with odd indices. This is the exception mentioned above; it does not occur if \(m\) is odd, and hence
\[m = 2n+1.\]
In this case we have, among others, the following special proposition:

\Sp{If the vertices of a triangle \(abc\) (or \(F_1\)) are to lie respectively on three fixed curves \(A\), \(B\), \(C\) (or \(P_1\)), its perimeter is a minimum or a maximum only if the normals to the curves at the vertices of the triangle bisect its angles and thus all three meet at a point, or if the normal at each vertex meets the tangents at the other two vertices at one and the same point} (64, II).

This proposition holds in an analogous way on the surface of the sphere.

\SecKey{II16-s67}67. In this last consideration we can pass to special cases in the plane in yet another respect, for example when instead of the \(m\) fixed curves \(P_1\) we are given a single curve \(P_1\) in which a figure \(F\) or a rectilinear polygon \(f_1\) is to be inscribed under similar conditions. The property of the polygon \(f_1\) remains the same as before, namely:

\Sp{Among all rectilinear polygons with \(m\) sides inscribed in a given curve \(P_1\), the perimeter can be a minimum or a maximum only for a polygon \(f_1\) with the property that its angles are bisected by the normals to the curve.}

We can pose the following problem here: \Sp{In the special case where the given curve \(P_1\) is an ellipse, determine more precisely, or find, the polygon \(f_1\) of greatest perimeter just described.}

\SecKey{II16-s68}68. The polygon \(f_1\) of least (or greatest) perimeter that we have just considered leads me, finally, to speak also of the rectilinear polygon \(p\) inscribed in a similar way in a curvilinear polygon or a curve \(P_1\), and whose area is to be a maximum or a minimum. We have the following proposition:

\NFolio{S2}{242}\Sp{If an \(m\)-sided rectilinear polygon \(p\) is inscribed in a given \(m\)-sided curvilinear polygon (or in a single curve) \(P_1\), its area can be a maximum or a minimum only if the tangent at each vertex (of the polygon \(p\), to the respective curve) is parallel to the diagonal joining the next vertices on either side.}

On the surface of the sphere there is a somewhat analogous proposition.

If \(P_1\) is an ellipse in particular, then, as is well known, infinitely many polygons \(p\) are possible at once that satisfy the stated condition; they all have the same area, which is a maximum.

\Sp{Remark.} Just as the polygons \(f_1\) and \(p\) are inscribed in the curvilinear polygon \(P_1\) above, so they can also be circumscribed about it, and one can ask in the same way what characteristic property they must have if either their perimeter or their area is to be a maximum or a minimum.

\selectlanguage{english}\frenchspacing
\UnitStart{II17}{No. 17}{17. Maximum and Minimum, II (1841)}
\Source{Laid before the Paris Academy in 1841. German text first in these \emph{Works}, 1882; in French in \emph{J.~reine angew. Math.} 24 (1842), pp.~189--250}
\PaperTitle{\NFolio{S2}{245}On Maximum and Minimum of Figures in the Plane, on the Surface of the Sphere, and in Space in General.}
\Center{Second Treatise.}
\Center{With Plates XII--XIV, \Go{en-fig-II17.1}{Fig. 1}--\Go{en-fig-II17.17}{17}.}
\Center{Second Treatise.}
\Head{\HeadMark{II17-h4150}{On Plane and Spherical Figures (Continued)}On Plane and Spherical Figures (Continued).}
Although the method of proof followed in the first treatise for plane and spherical figures leaves nothing to be desired in elegance and generality, and although in this respect it may far surpass all the methods of proof that follow, I still think it useful to outline the latter briefly here. For in a subject like this one, which still needs so much development, it is always desirable to know different ways in which one or another proposition can be presented particularly easily or clearly, so that we can use an analogous procedure in other cases where we can do so to advantage. The many methods of proof grew out of the various attempts I made at the beginning of my investigations to treat the subject as effectively and as fully as possible.

As was already noted at the beginning of the first treatise, only one of the four methods of proof that follow is valid for spherical figures.

\ShortRule
\NFolio{S2}{246}\Head{\HeadMark{II17-h4154}{Second Method of Proof. For Plane and Spherical Figures. First Fundamental Theorem}Second Method of Proof.\NL For Plane and Spherical Figures.\NL First Fundamental Theorem.}
\SecKey{II17-s1}1. ``\Sp{Of all triangles on the same base and with the same sum of leg lengths, the isosceles triangle has the greatest area.}''

I will simply refer to the proof of this theorem in the first treatise (3).

\Head{\HeadMark{II17-h4157}{Second Fundamental Theorem}Second Fundamental Theorem.}
\SecKey{II17-s2}2. ``\Sp{Of all triangles with the same angle at the apex and the same sum of the legs, the isosceles triangle has the greatest area and at the same time the smallest base.}''

\Sp{Proof.} Of the two triangles \(ACB\) and \(DCE\) (Plate XII, \Go{en-fig-II17.1}{Fig. 1}), which share the angle \(C\) at the apex, let the first be isosceles, so that
\[CA = CB,\]
and let
\[AC+BC = DC+EC,\]
as the theorem requires. To begin with, we then have
\[AD = BE,\]
and the angles satisfy
\[\alpha = \beta.\]
Draw the line \(DF\) so that it is equal to \(DA\). Then we also have
\[DF = BE,\]
and for the angles
\[\gamma = \alpha = \beta.\]
It follows that the triangles \(DFH\) and \(EBH\) are congruent, so that we have, for the triangles, \(DAH > EBH\) and consequently
\[ACB > DCE,\]
which is the first assertion of the theorem.

\Figs{\OneFig{II17.1}{1}}
The other assertion follows from the fact that
\[DH = HE = \frac{1}{2}DE \text{ and } FH = HB,\]
and further that if \(DG\) is perpendicular to \(AF\), then
\[AG = GF,\]
and hence
\[GH = \frac{1}{2}AB;\]
\NFolio{S2}{247}but in the right-angled triangle \(DGH\) we have \(DH > GH\), so \(\frac{1}{2}DE > \frac{1}{2}AB\), and consequently
\[DE > AB.\]

\Sp{Remark.} As we see, this proof applies in the same way to spherical triangles in general (see Paper I, 16), except that the theorem needs to be stated more precisely. What matters is whether the given sum of the legs is 1) \Sp{less} than, 2) \Sp{equal} to, or 3) \Sp{greater} than half a great circle; for in the first case the isosceles triangle is a \Sp{maximum}, whereas in the third it is a \Sp{minimum}, and in the second it is neither, since here all the triangles covered by the theorem have the same area. In all these cases, however, the isosceles triangle always has the smallest base.

\SecKey{II17-s3}3. \Sp{Additions.} I. \Sp{Of any two triangles covered by the preceding theorem, the one whose legs differ by more has the smaller area and at the same time the larger base; and the converse also holds.}

For by the preceding proof (2), the difference between the isosceles triangle \(ACB\) (Plate XII, \Go{en-fig-II17.1}{Fig. 1}) and any triangle \(DCE\) with unequal legs consists of an isosceles triangle \(ADF\) whose legs satisfy
\[AD = FD = BE = \frac{1}{2}(CE-CD),\]
that is, they equal half the difference between the legs of the triangle \(DCE\). So it is clear that this triangle \(DCE\) gets smaller as the difference between its legs increases. --- That the base \(DE\) grows at the same time can be seen from the right-angled triangle \(DGH\): one of its legs, \(GH\), stays constant, while the other, \(GD\), increases along with \(AD\), so that the hypotenuse \(DH\) and hence the base \(DE\) must also grow.

II. \Sp{The locus of the midpoints (\(H\)) of the bases (\(DE\)) of all the triangles (\(DCE\)) covered by theorem} (2) \Sp{is a fixed line, namely the base \(AB\) of the isosceles triangle \(ACB\) itself}\Fn{Consider a second triangle \(D_1CE_1\) with unequal legs. Then
\[DD_1 = EE_1,\]
and the theorem can be stated as follows: \NPar \Sp{If two arbitrary points \(D\) and \(E\) are given on two fixed lines \(CA\) and \(CB\), and we take other pairs of points \(D_1\) and \(E_1\) on the same lines at equal distances from the original points, so that}
\[DD_1 = EE_1,\]
\Sp{then the locus of the midpoint \(H_1\) of the line \(D_1E_1\) is a fixed line \(AB\) that cuts the given fixed lines at equal angles.} \Sp{Or if we take at the same time two points \(E_1\) and \(E'\) on opposite sides of \(E\) and at equal distances from it, the midpoints \(H_1\) and \(H'\) of the lines \(D_1E_1\) and \(D_1E'\) have as their respective loci two fixed lines \(AB\) and \(A_1B_1\), which intersect at right angles and each of which cuts the two fixed lines at equal angles.} \NPar We can also note \Sp{that all the perpendiculars erected on the lines \(D_1E_1\) at their midpoints \(H_1\) meet at a fixed point \(p\), and likewise the perpendiculars erected on the lines \(D_1E'\) at their midpoints \(H'\) meet at a fixed point \(p_1\). In fact, in all their positions the lines \(D_1E_1\) and \(D_1E'\) touch two fixed parabolas \(P\) and \(P_1\), respectively. These have the fixed lines \(CA\), \(CB\) as common tangents, the points \(p\) and \(p_1\) as foci, and the lines \(AB\) and \(A_1B_1\) as tangents at their vertices. Their axes bisect the angles formed by the fixed lines, and so intersect at right angles at the point \(C\).}}.

\NFolio{S2}{248}III. \Sp{Of all triangles with the same angle \(C\) at the apex and the same area, the isosceles triangle has the smallest base and the smallest sum of the legs, and thus the smallest perimeter}\Fn{It is easy to show that the bases of any two triangles covered by this theorem cut each other in the same ratio, which can come as close as we like to the ratio \(1:1\) but never reaches it. Thus no base can be cut at its midpoint by another, whereas at every other point it is always cut by one, but only one, other base. As is well known, all these bases are touched at their midpoints by a hyperbola that has the fixed sides \(CA\), \(CB\) as its asymptotes. On the sphere this curve that touches them is what is called a spherical conic section. \NPar It also follows easily \Sp{that of all triangles with the same angle at the apex whose bases pass through the same given point \(H\), the one whose base is bisected by \(H\) has the smallest area.} For if (Plate XII, \Go{en-fig-II17.1}{Fig. 1}) \(H\) is the midpoint of the base \(DE\) and \(AB\) is any other base, then if we draw \(DF\) so that angle \(FDH\) equals angle \(BEH\), we always have, for the triangles,
\[FDH = BEH,\]
so that \(ADH > BEH\), and consequently also
\[ACB > DCE.\]
}.

For let the triangle \(ACB\) (Plate XII, \Go{en-fig-II17.2}{Fig. 2}) be isosceles, and consider any triangle \(D_1CE_1\) with unequal legs and the same area. There is always a triangle \(DCE\) similar to it with the same sum of the legs as \(ACB\); but then we have, for the triangles, \(DCE < ACB\) (2), and so also
\[DCE < D_1CE_1,\]
and since \(DE > AB\) and
\[CD+CE = CA+CB,\]
\NFolio{S2}{249}it follows that for the base we have
\[D_1E_1 > AB,\]
and for the sum of the legs
\[CD_1+CE_1 > CA+CB.\]

\Figs{\OneFig{II17.2}{2}}
IV. 1) \Sp{Of all triangles with the same angle \(C\) at the apex and the same perimeter, the isosceles triangle has the greatest area, the greatest sum of the legs, and thus the smallest base.}

For suppose the isosceles triangle \(ACB\) (Plate XII, \Go{en-fig-II17.1}{Fig. 1}) has the given perimeter and any triangle \(DCE\) has the same sum of the legs. The latter has a larger base and thus a larger perimeter, but nevertheless a smaller area (2); it must therefore become smaller still if we move its base \(DE\) parallel to itself until it has the same perimeter as \(ACB\). At the same time the sum of its legs also decreases.

2) \Sp{Of all triangles with the same angle \(C\) at the apex and the same given difference between the sum of the legs and the base, the isosceles triangle has both the smallest area and the smallest base.}

This theorem follows most easily from theorem \Go{en-II17-s3}{No. 3}, II in the first paper\Fn{Cf. vol. II, \Go{en-f-S2-182}{p. 182} of this edition.}. I have included it here because it is connected in a distinctive way with the first (1), as is clear from the later theorem (VIII) and from the following statement:

\Sp{In each of the two preceding theorems, the bases of all the triangles covered touch a fixed circular arc, which is also touched at its endpoints by the sides of the given angle \(C\).}

\Sp{If the given angle is one and the same for both theorems, and if the perimeter given in the first theorem} (1) \Sp{is equal to the difference given in the second} (2), \Sp{then the two circular arcs belong to one and the same circle;} etc.

V. \Sp{Of all triangles with the same angle \(C\) at the apex and equal bases, the isosceles triangle has both the greatest area and the greatest sum of the legs.}

For suppose again that the triangles \(ACB\) and \(DCE\) (Plate XII, \Go{en-fig-II17.1}{Fig. 1}) have the same sum of the legs. If we move the base \(DE\) parallel to itself toward \(C\) until it is equal to \(AB\), both the area and the sum of the legs of the triangle \(DCE\) decrease, and so must be smaller than the area and the sum of the legs, respectively, of the isosceles triangle \(ACB\).

\NFolio{S2}{250}If---in connection with the preceding theorems---we cut off the sides of the given angle \(C\) by an arbitrary line \(JK\) or \(LM\), as, for example, in \Go{en-fig-II17.3}{Fig. 3} on Plate XII, and take this line and the adjacent angles \(J\) and \(K\) or \(L\) and \(M\) as given, we get the following further additions, among others:

\Figs{\OneFig{II17.3}{3}}
VI. \Sp{If in a quadrilateral \(JKBA\) or \(LMBA\)} (Plate XII, \Go{en-fig-II17.3}{Fig. 3}) \Sp{the base \(JK\) or \(LM\), the two adjacent angles \(J\) and \(K\) or \(L\) and \(M\), and the sum of the adjacent sides \(JA+KB\) or \(LA+MB\) are given, the fourth side \(AB\) is a minimum and the area is in general a maximum or a minimum when the two angles \(A\) and \(B\) that are not given are equal. More precisely, the area is a maximum or a minimum according as the sum of the given angles is greater or less than \(\pi\); but if that sum is exactly \(\pi\), neither is the case: the area is then constant.} This follows from \Go{en-II17-s2}{No. 2}.

VII. \Sp{If in a quadrilateral \(JKBA\) or \(LMBA\) the base \(JK\) or \(LM\), the adjacent angles, and the area are given, the side \(AB\) opposite the base is a minimum and the sum of the two remaining sides is a minimum or a maximum when the two angles that are not given are equal. More precisely, the sum of the two sides is a minimum or a maximum according as the sum of the two given angles is greater or less than \(\pi\); if it is equal to \(\pi\), that sum is constant.} This follows from theorem III.

VIII. 1) \Sp{If in a quadrilateral \(JKBA\) the base \(JK\) and the adjacent angles are given, as well as the sum of the three remaining sides, then both the area and the sum of the two sides adjoining the base are a maximum, while the fourth side is a minimum, when the two angles that are not given are equal} (IV, 1).

2) \Sp{If in a quadrilateral \(LMBA\) the base \(LM\), the angles adjacent to it, and the difference between the sum of the sides adjoining the base and the fourth side (\(LA+MB-AB\)) are given, then the area, that sum of the two sides, and the fourth side are all a minimum when the angles \(A\) and \(B\) that are not given are equal.}

If the sum of the given angles is greater than \(\pi\), so that
\[L+M > \pi,\]
\NFolio{S2}{251}then the sides \(AL\) and \(BM\), when extended, meet beyond \(L\) and \(M\) at a point \(C_1\), and we can then pass from this theorem to the one above (IV, 2).

IX. \Sp{If in a quadrilateral \(JKBA\) or \(LMBA\) the base \(JK\) or \(LM\), the two angles adjacent to it, and its opposite side \(AB\) are given, then the sum of the two remaining sides and the area are a maximum or a minimum (according as the sum of the two given angles is greater or less than \(\pi\)) when the two remaining angles are equal} (V). If in particular the sum of the given angles is equal to \(\pi\), the theorem does not apply.

\Sp{Remark.} These various additions can also be extended easily to arbitrary polygons and to curves. This leads to theorems that, taken on their own, seem much harder than those above, from which we can deduce them. This is not the place to go into it further.

\SecKey{II17-s4}4. I. \Sp{If an angle and the two sides \(a\) and \(b\) opposite it are given in a quadrilateral, its area is a maximum when the vertex of the given angle is equidistant from the other three vertices.}

\Sp{Proof.} On the assumption that there is a quadrilateral with the greatest area, the theorem can be proved as follows:

Suppose the quadrilateral \(CABD\) (Plate XII, \Go{en-fig-II17.4}{Fig. 4}) has the greatest area, let \(AB\) and \(BD\) be the given sides \(a\) and \(b\), and let \(C\) be the given angle. It follows first that the two sides \(CA\) and \(CD\) that are not given must be equal. For if we draw the diagonal \(AD\) and take it for a moment as given, it must bound the greatest triangle \(ACD\) in the given fixed angle \(C\). Otherwise, if that triangle could be enlarged, the quadrilateral \(CABD\) would also become larger (since the triangle \(ABD\) stays constant), contrary to our assumption. Hence we must have
\[CA = CD\]
(2).

\Figs{\OneFig{II17.4}{4}}
Now if the diagonal \(CB\) were not equal to the sides \(CA\) and \(CD\), it would have to be greater or smaller: we would have, say,
\[CA = CE < CB \text{ or } CA = CF > CB.\]
But if
\[CA = CE = CD,\]
and we drew from the midpoint \(B_1\) of \(BE\) the lines \(B_1HJ\) and \(B_1GK\) through the midpoints \(H\) and \(G\) of the sides \(AB\) and \(BD\), we would have, for the triangles,
\[JCB_1 > ACB,\]
\NFolio{S2}{252}and
\[KCB_1 > DCB,\]
and hence for the quadrilaterals \(CJB_1K > CABD\). And if we then (since by \Go{en-II17-s2}{No. 2} \(JB_1 < AB\) and \(KB_1 < DB\)) drew from \(B_1\) the lines
\[B_1A_1 = BA = a\]
and
\[B_1D_1 = BD = b,\]
the new quadrilateral would be larger still, so that
\[CA_1B_1D_1 > CABD,\]
contrary to the assumption. Thus we cannot have
\[CA = CE < CB.\]
In the same way we can show that we cannot have
\[CA = CF > CB\]
either. Hence we must have
\[CA = CB = CD.\]

II. If in particular the given angle \(C\) is equal to \(\pi\), so that \(ACD\) is a straight line, the quadrilateral becomes a triangle \(ABD\), and we have the following theorem:

\Sp{Of all triangles with the same two given sides \(a\) equal to \(AB\) and \(b\) equal to \(BD\), the one with the greatest area is the one whose three vertices are equidistant from the midpoint \(C\) of the third side \(AD\), or in which the angle \(B\) between the given sides is as large as the sum of the other two angles \(A\) and \(D\).}

This theorem contains the fundamental theorems 6 and 14 of the first paper.

\SecKey{II17-s5}5. \Sp{If, in the preceding theorem} (4), \Sp{instead of the individual sides \(a\) and \(b\) it is their sum}
\[s = a+b\]
\Sp{that is given, then under the same condition the area is a maximum when these sides are also equal, that is, when the equality}
\[a = b = \frac{1}{2}s\]
\Sp{holds.}

For if we draw the diagonal \(AD\), we can enlarge the triangle \(ABD\) unless \(AB\) is equal to \(BD\) (1), and doing so enlarges the quadrilateral \(CABD\) at the same time.

\SecKey{II17-s6}6. I. \Sp{If in a polygon \(CABD\ldots T\) an angle \(C\) and all the sides \(a\), \(b\), \(c\), \(\ldots\) not adjacent to it are given, its area is a maximum when the vertex of the given} \NFolio{S2}{253}\Sp{angle is equidistant from all the other vertices. This greatest area stays the same no matter in what order the given sides follow one another.}

\Sp{Proof.} First, just as with the quadrilateral above (4), it follows that the sides \(CA\) and \(CT\) enclosing the given angle \(C\) must be equal. Now draw the diagonals \(AP\) and \(TP\) to any vertex \(P\) of the polygon, take them for a moment as given, and keep the segments of the polygon built on them fixed. Then the quadrilateral \(CAPT\), whose angle \(C\) and sides \(AP\) and \(TP\) are given, must have maximum area, and hence
\[CA = CP = CT\]
(4). Since \(P\) is an arbitrary vertex, we conclude that the vertex \(C\) is equidistant from all the other vertices.

II. If in particular the given angle \(C\) is equal to \(\pi\), so that \(ACT\) is a straight line, the theorem reads:

\Sp{If the sides \(a\), \(b\), \(c\), \(\ldots\) of a polygon, except for the base \(AT\), are given, its area is a maximum when all the vertices are equidistant from the midpoint \(C\) of the base, or when the polygon is inscribed in a circle that has the base as a diameter.}

\SecKey{II17-s7}7. If, in the preceding theorems (6), what is given instead of the individual sides \(a\), \(b\), \(c\), \(\ldots\) is their sum
\[s = a+b+c+\cdots,\]
then the area of the polygon is a maximum maximorum when, besides the conditions already stated, the further condition \Sp{that all these sides be equal} is met (5).

We therefore have the following corresponding theorems:

I. \Sp{If in a polygon an angle \(C\) is given together with the sum \(s\) and the number \(m\) of all the sides \(a\), \(b\), \(c\), \(\ldots\) not adjacent to it, its area is a maximum when all these sides are equal and the vertex of the given angle is equidistant from all the other vertices.}

II. \Sp{If the sum \(s\) and the number \(m\) of all the sides of a polygon except the base \(AT\), which is arbitrary, are given, its area is a maximum when those sides are all equal and all the vertices are equidistant from the midpoint \(C\) of the base.}

\SecKey{II17-s8}8. If, further, only the sum \(s\) of the sides is given and the number \(m\) is arbitrary, it follows just as in theorem \Go{en-II17-s26}{No. 26} of the first paper that the greatest area of the polygon always increases as we increase the number of sides \(m\), so that it becomes a maximum maximorum when we imagine the number of sides \(m\) to be infinitely large, \NFolio{S2}{254}that is, when the sum \(s\) becomes a circular arc. Thus we have the following theorems:

I. \Sp{If in a polygon an angle \(C\) is given together with the sum \(s\) of all the sides not adjacent to it, its greatest area keeps increasing the more sides it has, so that it becomes a maximum maximorum when we imagine the number of sides \(m\) to be infinitely large, or when the polygon becomes a circular sector} (7, I).

II. \Sp{If the sum of all the sides of a polygon except the base is given, its greatest area} (7, II) \Sp{keeps increasing the more sides it has, so that it becomes a maximum maximorum when we take the number of sides to be infinitely large,} that is, \Sp{when the polygon becomes a semicircle with the arbitrary base as its diameter.}

III. \Sp{If the perimeter \(s\) of a polygon is given, its greatest area keeps increasing as the number of sides \(m\) increases, so that it becomes a maximum maximorum when we take the number of sides to be infinitely large,} that is, \Sp{when the polygon becomes a circle.}

\Head{\HeadMark{II17-h4204}{General Note}General Note.}
\SecKey{II17-s9}9. What we have done so far is enough to show how the subject can be treated by the present method of proof. From here on we can return to the course of the first method of proof by first showing that the last theorem (8, III) holds in general and then making it, as we did there, the main theorem. With the preceding theorems it is easy to show ``\Sp{that of all possible figures with the same perimeter the circle has the greatest area}.'' For consider any curvilinear figure whose area is to be a maximum for a given perimeter. If we inscribe in it any quadrilateral \(ABCD\) and take its sides and the segments of the figure built on them as fixed, the area of this quadrilateral must also be a maximum. For if it could be increased, the area of the whole figure would increase without changing its perimeter (since the four segments stay fixed), contrary to the assumption. But the area of the quadrilateral is a maximum only if it is inscribed in a circle; hence any four points \(A\), \(B\), \(C\), \(D\) on the perimeter of the supposed largest figure must lie on a circle, and hence the figure itself must be a circle.

\ShortRule
\NFolio{S2}{255}\Head{\HeadMark{II17-h4207}{Third Method of Proof. For Plane Figures}Third Method of Proof.\NL For Plane Figures.}
What distinguishes this method of proof is that everything is derived from a single simple lemma. I confine myself, however, to a few theorems: to deriving the two fundamental theorems in the first paper (\Go{en-II17-s3}{No. 3} and \Go{en-II17-s6}{No. 6}), and to presenting a few theorems that, as we will see further on, hold in an analogous way for solid figures.

\Head{\HeadMark{II17-h4209}{Fundamental Theorem}Fundamental Theorem.}
\SecKey{II17-s10}10. \Sp{Of all the perpendiculars dropped from a given point \(A\) to all the lines passing through another given point \(B\), the one that lies along the line \(AB\) itself is a maximum.} Or:

\Sp{Of all the chords of a circle that start from the same point \(A\), the diameter \(AB\) is a maximum.}

For in a right-angled triangle the hypotenuse is greater than either leg---and the theorem follows from that.

\Sp{Remark.} The first thing that follows from this theorem is the second fundamental theorem in the first paper (6). For if \(AB\) is one of the given sides of the triangle and \(BC\) is the other, whose position is arbitrary, the area and the perpendicular from \(A\) to \(BC\) reach their maxima together.

\SecKey{II17-s11}11. \Sp{Of all triangles on the same base and with the same area, the isosceles triangle has the smallest sum of the legs, or the smallest perimeter.}

\Sp{Proof.} Let \(ACB\) and \(ADB\) (Plate XII, \Go{en-fig-II17.5}{Fig. 5}) be two triangles on the same base \(AB\) and with the same area. Let the first be isosceles, so that
\[AC = BC \text{ or } a = b.\]
At the endpoints \(A\) and \(B\) of these equal legs erect the perpendiculars \(AM\) and \(BM\). This gives a second isosceles triangle \(AMB\), since
\[AM = BM = r.\]
For the sum of the areas of the two isosceles triangles, or the area of the quadrilateral \(MACB\), we have
\[MACB = \frac{1}{2}r(a+b).\]
If we drop perpendiculars from \(M\) to the legs
\[AD = a_1 \text{ and } BD = b_1\]
\NFolio{S2}{256}of the triangle \(ADB\) with unequal legs, each is shorter than \(r\) (10). Denote them by \(r-x\) and \(r-y\), respectively. Then for the sum of the areas of the triangles \(AMB\) and \(ADB\), or the area of the quadrilateral \(MADB\), we have
\[MADB = \frac{1}{2}(r-x)a_1+\frac{1}{2}(r-y)b_1 = \frac{1}{2}r(a_1+b_1)-\frac{1}{2}xa_1-\frac{1}{2}yb_1.\]
But the quadrilaterals \(MACB\) and \(MADB\) have the same area, so
\[r(a+b) = r(a_1+b_1)-xa_1-yb_1,\]
and consequently
\[a+b < a_1+b_1,\]
that is, the sum of the legs of the isosceles triangle is smaller than that of any other triangle. --- (As is well known, there is a much simpler proof.)

\Figs{\OneFig{II17.5}{5}}
\SecKey{II17-s12}12. \Sp{Of all triangles on the same base and with the same sum of the legs, the isosceles triangle has the greatest area.}

\Sp{Proof.} For if the triangles \(ACB\) and \(ADB\) (Plate XII, \Go{en-fig-II17.6}{Fig. 6}), the first being taken as isosceles, have the same sum of the legs, so that
\[a+b = a_1+b_1,\]
it follows from the preceding proof that
\[r(a+b) > r(a_1+b_1)-xa_1-yb_1,\]
or, for the quadrilaterals, \(MACB > MADB\), and hence also, for the triangles,
\[ACB > ADB.\]

\Figs{\OneFig{II17.6}{6}}
This theorem could also be derived indirectly from the preceding one.

As we see, it is the first fundamental theorem in the first paper (3).

\SecKey{II17-s13}13. I pass over the further development here and add only a few theorems that the present method of proof makes especially simple to treat. First comes a problem handed down to us from the ancients by \Name{Pappus}. Various later geometers worked on it, and finally \emph{L'Huilier} answered it correctly and at the same time shed light on it from a historical and critical standpoint. The problem is this:

``\Sp{If the base of each of two triangles is given, together with the sum of their four legs, find the condition under which the sum of their areas is a maximum.}''

\Sp{Solution.} First, it is clear that each of the two triangles must be isosceles (12).

Let \(AB\) and \(DE\) (Plate XIII, \Go{en-fig-II17.7}{Fig. 7}) be the given bases, and let the isosceles triangles on them be \(ACB\) and \(DFE\), whose four \NFolio{S2}{257}legs together equal the given sum \(2s\), so that
\[2a+2b = 2s \text{ or } a+b = s;\]
suppose further that the triangles are such that the perpendiculars \(AM\), \(BM\) and \(DN\), \(EN\) erected on the legs at the endpoints of the bases, each pair taken up to its intersection \(M\) or \(N\), are as long in one triangle as in the other, so that
\[AM = BM = DN = EN = r.\]
Then for the sum of the areas of the two quadrilaterals \(MACB\) and \(NDFE\) we have (11)
\[MACB+NDFE = r(a+b) = rs.\]
Now consider any two other isosceles triangles \(AC_1B\) and \(DF_1E\) on the given bases, whose legs are respectively equal to \(a_1\) and \(b_1\) and satisfy the condition of the problem, so that
\[a_1+b_1 = a+b = s,\]
with either
\[a_1 > a \text{ and } b_1 < b,\]
or
\[a_1 < a \text{ and } b_1 > b.\]
Then the perpendiculars from \(M\) and \(N\) to the legs of the new triangles are shorter than \(r\). Let them be \(r-x\) and \(r-y\), respectively; then for the sum of the areas of the quadrilaterals \(MAC_1B\) and \(NDF_1E\) we have
\[MAC_1B+NDF_1E = (r-x)a_1+(r-y)b_1 = rs-xa_1-yb_1.\]
As we see, this sum is smaller than the preceding one. If we take the two triangles \(AMB\) and \(DNE\) away from each pair of quadrilaterals, it follows that the sums of the remaining triangles satisfy
\[ACB+DFE > AC_1B+DF_1E,\]
that is, the sum of the areas of the triangles \(ACB\) and \(DFE\) is greater than that of any other pair of triangles satisfying the same given conditions of the problem.

\Figs{\OneFig{II17.7}{7}}
\SecKey{II17-s14}14. The solution of the preceding problem (13) gives us a theorem that can be stated in the following three ways:

I. \Sp{If the bases of two triangles and the sum of their four legs are given, the sum of their areas is a maximum when both triangles are isosceles and the perpendiculars erected on the legs at the endpoints of the bases, taken up to their intersection, are as long in one triangle as in the other.}

\NFolio{S2}{258}If, in the two triangles \(ACB\) and \(DFE\) that satisfy the theorem, we erect perpendiculars to the legs at their midpoints, then, taken up to their intersection, they are as long in one triangle as in the other. In fact, they are exactly half as long as the perpendiculars denoted above by \(r\) (13). So the theorem can also be stated as follows:

II. \Sp{The sum of the areas of the triangles in question is a maximum when the perpendiculars dropped to the legs from the centers of the circles circumscribed about the triangles are equal in both triangles, or when the circles that touch the pairs of legs at their midpoints are equal.}

Draw the lines \(MC\) and \(NF\) (Plate XIII, \Go{en-fig-II17.7}{Fig. 7}). Then the angles satisfy
\[\alpha_1 = \alpha, \quad \beta_1 = \beta,\]
and since
\[\sin\alpha_1 = \frac{AB}{2r} \text{ and } \sin\beta_1 = \frac{DE}{2r},\]
we have
\[AB:DE = \sin\alpha_1:\sin\beta_1 = \sin\alpha:\sin\beta,\]
that is:

III. \Sp{The two triangles for which the sum of the areas is a maximum have the property that their bases are in the same ratio as the sines of the angles \(\alpha\) and \(\beta\) at those bases.}

\emph{L'Huilier} gives this property (III) in his work (\emph{De relatione mutua capacitatis et terminorum figurarum}\Qm{62}\Qt{62}{``On the Mutual Relation of the Capacity and Boundaries of Figures''} etc.), noting that he found it by differential calculus; he seemed to doubt that an elementary geometric proof was possible. His solution refuted the wrong answers his predecessors had given to the problem above (13).

\SecKey{II17-s15}15. I. \Sp{If the bases of any two polygons---an \(m\)-gon and an \(n\)-gon---and the sum of all their remaining sides taken together are given, the sum of their areas can be a maximum only if 1) in each polygon all the sides except the base are equal, and each polygon is also inscribed in a circle, and if 2) the perpendiculars dropped from the centers of these circles to the equal sides are as long in one polygon as in the other. Thus in each polygon all the equal sides are touched at their midpoints by a circle concentric with the circumscribed circle, and the two circles that touch the sides are equal.}

\NFolio{S2}{259}\Sp{Proof.} That in each of the two polygons all the sides not given must be equal follows from \Go{en-II17-s12}{No. 12}; that each polygon must be inscribed in a circle may be taken as known here from the two preceding methods of proof (since we broke off the development of the present one above (13)).

If we cut off a triangle from each of the two polygons by drawing diagonals that join the endpoints of any two consecutive sides not given, and take these diagonals, as the bases of the triangles, and the sum of the four legs as given, then the sum of the areas of the triangles must be a maximum. Consequently the perpendiculars erected on the legs at their midpoints, taken up to their intersection, must be equal. But these intersections are obviously the centers of the circles circumscribed about the polygons, and thus two fixed points---from which the theorem follows.

The theorem can also be stated as follows, in analogy with theorem \Go{en-II17-s14}{No. 14}, III above:

II. \Sp{The sum of the areas of the two polygons can be a maximum only if each is inscribed in a circle and in each all the sides not given are equal, and if, further, the given bases \(AB\), \(DE\) and the angles \(\alpha\), \(\beta\) at those bases satisfy the following proportion (equation)}
\[AB:DE = \frac{\sin\frac{m-1}{m-2}\alpha}{\cos\frac{1}{m-2}\alpha}:\frac{\sin\frac{n-1}{n-2}\beta}{\cos\frac{1}{n-2}\beta},\]
\Sp{where \(m\) and \(n\) denote the numbers of sides of the polygons.}

\SecKey{II17-s16}16. \Sp{Remark.} It is clear that the preceding theorem (15) holds in a similar way for any number of polygons if their respective numbers of sides, their bases, and the sum of all their remaining sides taken together are given. For the sum of their areas can be a maximum only if the perpendiculars that can be dropped from the centers of the circles circumscribed about the polygons to the sides not given are equal in all of them. If the number of sides of one of the polygons is taken to be infinitely large, it becomes a circular segment, whose radius must then equal the perpendiculars in the other polygons. This also leads to the theorems on circular segments proved in the first paper (\Go{en-II17-s52}{No. 52} and \Go{en-II17-s54}{No. 54}), though here they appear only as special cases. On the other hand, it does not seem easy to prove \NFolio{S2}{260}the present, more general theorems by any of the other methods of proof.

\ShortRule
\Head{\HeadMark{II17-h4238}{Fourth Method of Proof. For Plane Figures}Fourth Method of Proof.\NL For Plane Figures.}
\SecKey{II17-s17}17. \Sp{Lemmas.} I. \Sp{Of all lines between two given points, the straight line is a minimum (the shortest).}

II. \Sp{The sum of any two sides of a triangle is greater than the third side.}

\Head{\HeadMark{II17-h4241}{Fundamental Theorem}Fundamental Theorem.}
\SecKey{II17-s18}18. I. \Sp{The line \(CD\) from the apex \(C\) of a triangle \(ACB\) to the midpoint \(D\) of the base \(AB\) bisects the area of the triangle and is shorter than half the sum of the legs, so that}
\[2CD < AC+BC.\]

The latter part of this theorem follows from \Go{en-II17-s17}{No. 17}, II. For extend \(CD\) beyond \(D\), take a point \(C_1\) on the extension so that
\[DC_1 = CD,\]
and draw the line \(AC_1\). Then
\[AC_1 = BC,\]
and in the triangle \(CAC_1\) we have
\[CA+AC_1 > CC_1,\]
so we also have
\[CA+CB > 2CD.\]

II. \Sp{The line \(dD\) joining the midpoints \(d\) and \(D\) of the parallel sides \(ab\) and \(AB\) of a trapezoid \(AabB\) bisects its area and is shorter than half the sum of the other two sides \(Aa\) and \(Bb\). In the particular case of a parallelogram, the line \(dD\) is equal to half the sum of the latter sides, and we have}
\[Dd = Aa = Bb.\]

This case follows as an addition to the first (I) if we draw a line \(ab\) between the legs of the given triangle \(ACB\), parallel to the base \(AB\).

\SecKey{II17-s19}19. \Sp{If a figure is bounded by two parallel lines \(AB\) and \(CD\)} (Plate XIII, \Go{en-fig-II17.8a}{Fig. 8}\(a\)) \Sp{and by two lines \(AC\) and \(BD\), or \(a\) and \(b\), of arbitrary shape, and we draw between} \NFolio{S2}{261}\Sp{these lines straight lines \(xy\) parallel to the bases, then the locus of their midpoints \(z\) is a certain line \(c\) that bisects the area of the figure and is in general shorter than half the sum of the lines \(a\) and \(b\). Only in the particular case in which the transversal \(xy\) has constant length does \(c\) equal half the sum of \(a\) and \(b\), and in that case}
\[c = a = b.\]

\Figs{\OneFig{II17.8a}{8, a}\FigGap \OneFig{II17.8b}{8, b}\FigGap \OneFig{II17.8c}{8, c}}
For suppose the transversals \(xy\) follow one another at very small intervals. The parts of the lines \(a\) and \(b\) between them can then be taken as straight, and the element of area between any two successive transversals as a trapezoid. But the theorem (18, II) holds for each of these trapezoids, and hence for their sum, that is, for the whole figure.

\Sp{Remark.} The preceding theorem still holds when, in particular, one of the bases, \(CD\), becomes \(0\), as in \Go{en-fig-II17.8a}{Fig. 8}\(b\) on Plate XIII; it holds likewise when both bases \(AB\) and \(CD\) become zero, as in \Go{en-fig-II17.8a}{Fig. 8}\(c\) on Plate XIII.

\SecKey{II17-s20}20. \Sp{If a line of given length equal to \(L\), but of arbitrary shape, is to be drawn between the unbounded sides of a given angle so that the region it bounds has maximum area, it can only be a circular arc whose center lies at the vertex of the angle.}

\Sp{Proof.} Let \(ACB\) (Plate XIII, \Go{en-fig-II17.9}{Fig. 9}) be the given angle. Suppose the line \(ADB\) has the given length \(L\) and bounds the largest possible region. It follows first that the line, as well as the whole figure \(CADBC\), is divided into two congruent halves by the line \(CD\) bisecting the angle \(C\), so that \(AD\) and \(BD\), or \(a\) and \(b\), are congruent and in particular
\[CA = CB.\]
For if this were not the case, there would always be a second figure \(CA_1DB_1C\) exactly equal to \(CADBC\), namely the one that would coincide with it if we turned it over about the line \(CD\). Thus for the whole line we would have
\[A_1DB_1 = ADB,\]
and for the parts separately
\[a_1 = a, \quad b_1 = b,\]
and the regions \(ADB_1\) and \(A_1DB\) would also be congruent. There would then be a line \(DE\), or \(c\), which, as the locus of the midpoints of all the lines drawn between the lines \(a\) and \(b_1\) parallel to the base \(AB_1\), would bisect the region \(ADB_1\), so that
\[2c < a+b_1 \text{ or } 2c < a+b\]
\NFolio{S2}{262}would hold (19); and likewise the region \(A_1DB\) would be bisected by an equal line \(DF\) of length \(c\). Thus the figure \(CEDFC\) would have the same area as \(CADBC\), even though the line \(EDF\) would be shorter than \(ADB\), since \(2c < a+b\). But this contradicts our assumption above that the line \(ADB\) bounds the largest possible region (since a line longer than \(EDF\) can obviously bound a larger region than it does). Hence the parts \(a\) and \(b\) of the line \(ADB\) must be congruent and
\[CA = CB\]
must hold; in other words, the whole figure \(CADBC\) must be divided by the line \(CD\) into two congruent halves \(CADC\) and \(CBDC\).

\Figs{\OneFig{II17.9}{9}}
Now the same reasoning applied to the halves \(CADC\) and \(CBDC\) shows that the lines \(CG\) and \(CH\), which bisect their angles \(ACD\) and \(BCD\) and meet the lines \(a\) and \(b\) at the points \(G\) and \(H\) (these points and those lines are not drawn in the figure), divide them into congruent parts that are all equal and thus quarters of the whole figure, so that
\[CA = CD = CB\]
must hold. The same reasoning can then be applied to these four quarters, which gives
\[CA = CG = CD = CH = CB;\]
etc. This justifies the conclusion that all the points of the line \(ADB\) must be equally far from the vertex \(C\), which is what the theorem asserts.

\SecKey{II17-s21}21. With the last theorem (20) we can bring the present method of proof to a close. It is broad enough that everything else follows from it. First of all, the theorems on the semicircle and the whole circle follow if the given angle \(C\) is taken to be \(\pi\) and \(2\pi\), respectively. Then the theorems on the circular segment, pieces of a circle, polygons, etc., follow just as in the first paper\Fn{The lemma indispensable to some of these theorems, stated above under \Go{en-II17-s1}{No. 1} and \Go{en-II17-s12}{No. 12} (and in the first paper under \Go{en-II17-s3}{No. 3}), can also be deduced easily from the fundamental theorem (18, I) by the present method of proof. Consider two triangles \(ACB\) and \(ADB\) on the same base \(AB\) and on the same side of it, with the same sum of the legs, the first being isosceles, so that
\[AC+BC = 2AC = AD+BD.\]
On the same side of the base there is always a third triangle \(BD_1A\) congruent to the triangle \(ADB\), with sides satisfying
\[BD_1 = AD \text{ and } AD_1 = BD.\]
The line \(DD_1\) is then parallel to \(AB\), and if \(F\) is its midpoint, the line \(CF\) is perpendicular to \(AB\). Now for the triangle \(DAD_1\) we have
\[2AF < AD+AD_1 \quad (18, \text{I});\]
and since
\[2AC = AD+BD = AD+AD_1,\]
it follows that
\[AC > AF.\]
Hence \(C\) must lie above \(F\), and consequently the triangle \(ACB\) must have a greater altitude and thus a greater area than the triangle \(ADB\) or \(AD_1B\).}.

\NFolio{S2}{263}Or we can state the theorem on the circle instead of theorem (20), or before it, and prove it, for example, as follows.

\Sp{Of all plane figures, the circle has the greatest area for a given perimeter and the smallest perimeter for a given area.}

1. \Sp{Proof.} Imagine a figure that is to have the greatest possible area for a given perimeter. Every line \(AB\), or \(a\), that divides its perimeter into two parts \(\alpha\) and \(\beta\) of equal length must also bisect its area, so that \(a\alpha\) and \(a\beta\) have the same area. For if, say,
\[a\beta < a\alpha,\]
we could take over the fixed chord \(a\), in place of the line \(\beta\), a line \(\alpha_1\) that is the mirror image of \(\alpha\), and then the figure \(\alpha\alpha_1\) would be larger than \(\alpha\beta\) for the same perimeter, contrary to the assumption; hence
\[a\beta = a\alpha\]
must hold. Now if \(\beta\) were different from \(\alpha_1\), there would be a third line \(\gamma\) between \(\beta\) and \(\alpha_1\) that would be shorter than \(\frac{1}{2}(\beta+\alpha_1)\), and thus shorter than \(\beta\), but for which we would still have
\[a\gamma = a\beta = a\alpha_1\]
(19), which would obviously contradict the assumption again. Hence \(\beta\) and \(\alpha_1\) cannot be different. That is, \(\beta\) must be the mirror image of \(\alpha\), and \(a\) must therefore be an axis of the figure. Since the direction of this axis is arbitrary, it follows easily that the figure must be a circle.

2. \Sp{Proof.} From the figure again assumed to have the greatest possible area for a given perimeter, cut off a segment \(a\alpha\) with an arbitrary chord \(a\), and imagine the segment also in the second position it reaches when it is turned over about the line perpendicular to the chord at its midpoint. In this second position of the segment, call its arc \(\alpha_1\). If \(\alpha_1\) did not coincide with \(\alpha\), there could be a third line \(\beta\) between them such that, although
\[2\beta < \alpha+\alpha_1 \text{ or } \beta < \alpha,\]
\NFolio{S2}{264}we would still have for the segment
\[a\beta = a\alpha \quad (19),\]
which would obviously contradict the assumption. Hence \(\alpha_1\) must coincide exactly with \(\alpha\), and \(\alpha\) must be a line symmetric about the perpendicular just mentioned. From this it follows further that the figure must be a circle. --- Or if two segments \(a\alpha\) and \(b\beta\) are cut off at arbitrary places by two equal chords \(a\) and \(b\), it follows for the same reasons (if we lay the segments on top of each other) that the arcs \(\alpha\) and \(\beta\) must be equal, which again points to the nature of the circle.

\ShortRule
\Head{\HeadMark{II17-h4258}{Fifth Method of Proof. For Plane Figures}Fifth Method of Proof.\NL For Plane Figures.}
This method of proof rests on the principle of symmetry. It sheds a new and interesting light on the maximum and the minimum, on the distinctive way they appear in the outward shape of the figure.

\Head{\HeadMark{II17-h4260}{Fundamental Theorem}Fundamental Theorem.}
\SecKey{II17-s22}22. I. \Sp{Any triangle \(ACB\) with unequal legs} (Plate XIII, \Go{en-fig-II17.10}{Fig. 10}) \Sp{can be transformed into another (isosceles) triangle \(acb\) with the same area and a base of the same length}
\[ab = AB,\]
\Sp{but with a smaller sum of the legs, and symmetric about a certain axis \(X\) that passes through the apex \(c\) and the midpoint \(m\) of the base and is perpendicular to the base.}

\Figs{\OneFig{II17.10}{10}}
II. \Sp{Every trapezoid \(ADEB\) can be transformed into another \(adeb\) with the same area and parallel sides of the same lengths}
\[ab = AB \text{ and } de = DE,\]
\Sp{in which the sum of the other two sides is smaller, so that}
\[ad+be < AD+BE,\]
\Sp{and which is symmetric about an axis \(X\) that passes through the midpoints \(m\) and \(n\) of the parallel sides and is perpendicular to them.}

The proof of the first part (I) is simple and well known; the second follows from it as an addition.

\NFolio{S2}{265}If in particular the given sides in the second part (II) are equal to each other,
\[AB = DE,\]
then \(ADEB\) is a parallelogram and \(adeb\) a rectangle; the theorem obviously still holds in this case too.

\SecKey{II17-s23}23. It now follows from the preceding theorem that any given convex polygon \(P\) can be transformed into another polygon \(P_1\) of the same area that has a smaller perimeter and is symmetric about an arbitrary axis \(X\). The following examples may illustrate this.

1) To begin with, let the given polygon be a triangle \(ABC\) (Plate XIII, \Go{en-fig-II17.11}{Fig. 11}). From its vertices drop perpendiculars \(Aa\), \(Be\), \(Cc\) to an arbitrary axis \(X\), and lay off the portion \(BD\) of one of them that lies inside the triangle symmetrically about the axis \(X\), that is, so that
\[bd = BD \text{ and } be = ed.\]
Then the symmetric quadrilateral \(abcd\) has the same area as the triangle \(ABC\) but a smaller perimeter. For by construction the triangles \(BAD\) and \(bad\) have the same area, as do \(BCD\) and \(bcd\), but we have
\[ab+ad < AB+AD\]
and
\[cb+cd < CB+CD \quad (22, \text{I}),\]
from which the assertion follows.

\Figs{\OneFig{II17.11}{11}}
With a new axis \(Y\) perpendicular to the previous axis \(X\), the quadrilateral \(abcd\) can in turn be transformed in the same way into another quadrilateral \(\alpha\beta\gamma\delta\) with the same area but a still smaller perimeter. It is symmetric about both axes, hence equilateral (and thus a rhombus), and has the intersection \(\mu\) of the axes as its center.

Thus any given triangle \(ABC\) can be transformed by means of two axes \(X\) and \(Y\) at right angles to one another into a rhombus \(\alpha\beta\gamma\delta\) with the same area but a smaller perimeter. But a single axis \(X\) can do the same: if the area of the triangle \(ABC\) is bisected by the perpendicular \(BDe\) (if \(D\) is the midpoint of the side \(AC\)), then \(abcd\) is a rhombus.

2) Now suppose the given polygon \(P\) is, say, a pentagon \(ABCDE\) (Plate XIV, \Go{en-fig-II17.12}{Fig. 12}). The same procedure, using an axis \(X\), transforms it into an octagon \(abe_1cdc_1eb_1\), which has the same area but a smaller perimeter, as follows from \Go{en-II17-s22}{No. 22} for the corresponding triangles and trapezoids. --- A new axis \(Y\) perpendicular to \(X\) transforms this octagon into a dodecagon with the same area but once again a smaller perimeter, and with the intersection of the two axes as its center in addition.

\Figs{\OneFig{II17.12}{12}}
\NFolio{S2}{266}3) In the same way any given convex polygon \(P\) with \(m\) sides is transformed by a first axis \(X_1\) into a symmetric polygon \(P_1\) of the same area but with a smaller perimeter. In general it has \(2m-2\) sides, and it never has more. With a second arbitrary axis \(X_2\) it is then transformed into a symmetric polygon \(P_2\) with at most \(2(2m-2)-2\) sides. Continuing in this way, with the \(n\)th axis \(X_n\) we reach a symmetric polygon \(P_n\) with at most \(2^{n}(m-2)+2\) sides, which has the same area but a smaller perimeter than any preceding one.

If an axis is chosen perpendicular to the one before it, for example if \(X_2\) and \(X_1\) are perpendicular, the polygon \(P_2\) has a center \(C\) (the intersection of the two axes) but at most \(2(2m-4)\) sides. Then every subsequent polygon \(P_3\), \(P_4\), \(\ldots\) \(P_n\) likewise has a center \(C\) and two mutually perpendicular axes of symmetry, however we choose the later axes \(X_3\), \(X_4\), \(\ldots\) \(X_n\).

\SecKey{II17-s24}24. These examples show how any given convex polygon \(P\) can be transformed into another polygon \(P_n\) with the same area but a smaller perimeter and more sides. If the transformation is repeated often, the number of sides can become very large and each side very small, so that finally, if we imagine the transformations continuing to infinity, the number of sides becomes infinitely large and each side infinitely small. The polygon \(P_n\) thus approaches some curve, or rather, simply becomes one.

Conversely, in the same sense any given closed convex curve \(P\) can be taken as a polygon with infinitely many infinitely small sides, so the same procedure, using an arbitrary axis \(X_1\), can transform it into another curve \(P_1\) with the same area but a smaller perimeter, symmetric about the axis \(X_1\). Similarly, with a second axis \(X_2\) perpendicular to \(X_1\) we reach a curve with a still smaller perimeter but the same area, which has two mutually perpendicular axes of symmetry and thus has their intersection \(C\) as its center. Further, arbitrarily chosen axes \(X_3\), \(X_4\), \(\ldots\) give new curves \(P_3\), \(P_4\), \(\ldots\) of the same area, with successively smaller perimeters, each of which has a center and at least two axes of symmetry at right angles to one another. By choosing the new axes suitably, we can bring the diameters of the curve ever closer to equality, that is, we can make the difference between the greatest and smallest diameters ever smaller\Fn{For example, in this way a given ellipse \(P\) can be transformed by a single suitably chosen axis \(X\) into a circle \(P_1\), whose diameters are all equal to one another. If \(a\), \(b\) are the semi-axes of the ellipse, construct the line
\[r = \sqrt{ab},\]
lay it off in the ellipse as a radius, and take \(X\) perpendicular to it. Then the new figure \(P_1\) will be a circle. Since \(r\) can be laid off in the ellipse as a radius in two different directions, the axis \(X\) can also meet the requirement in two different directions.}.

\NFolio{S2}{267}Thus any closed convex figure \(P\), whether bounded by straight or curved lines (or by both at once), can be transformed while keeping its area and so have its perimeter reduced, as long as it lacks an axis of symmetry in some direction. But if the figure had an axis of symmetry in every direction, or if it were brought to this state after a few transformations, both its perimeter and its area would stay constant under all further transformations. Or rather, there would then be no further transformation: the new figure would always be equal to the old one.

But a figure like this, with axes of symmetry in all directions, must have a center \(C\) at which all the axes intersect (for as we saw above, any two perpendicular axes already determine it). Moreover, all the axes must be equal. For let \(X\), \(Y\) (Plate XIV, \Go{en-fig-II17.13}{Fig. 13}) be any two axes of the figure, and let \(Z\) be the axis that makes equal angles with them, so that
\[\alpha = \beta.\]
Then the point corresponding to the endpoint \(A\) of the axis \(X\) under symmetry about \(Z\) must be a point \(D\) lying both on the perimeter of the figure \(P\) and on the axis \(Y\). Hence \(D\) must be an endpoint of the axis \(Y\), and hence the semi-axes \(CA\) and \(CD\) (and likewise the full axes \(AB\) and \(DE\)) must be equal. Thus there can be only one such figure with an axis of symmetry in every direction, and that figure is the \Sp{circle}.

\Figs{\OneFig{II17.13}{13}}
\SecKey{II17-s25}25. From the preceding consideration we first infer the following

\Head{\HeadMark{II17-h4277}{Main Theorem}Main Theorem.}
\Sp{Among all figures of equal area, the circle has the least perimeter}; and conversely: \Sp{among all figures of equal perimeter, the circle has the greatest area.}

For imagine a figure \(P\) that has the least possible perimeter for a given area. It must be symmetric in every direction and hence a circle. For if it were not symmetric in some direction, then by means of an \NFolio{S2}{268}axis \(X\) corresponding to that direction it could be transformed into another figure \(P_1\) of equal area but smaller perimeter, contrary to the assumption.

\SecKey{II17-s26}26. In light of the consideration above (24), we may also raise the following question in passing:

\Sp{What shape can a figure have if it has two axes of symmetry \(X\) and \(Y\) that intersect at an arbitrary given angle \(\alpha\), and each of which meets the boundary of the figure in only two points?}

Examining this question gives the following result: besides the two given axes, the figure has, in general, further axes, either a definite finite number or infinitely many, according as \(\alpha:\pi\) is \Sp{commensurable} or \Sp{incommensurable}.

I. If \(\alpha:\pi\) is commensurable, for instance equal to \(1:m\), where \(m\) is an integer, the figure has altogether \(m\) axes of symmetry that meet at the same point \(C\) and whose segments, taken in order around the point \(C\), are alternately equal\Fn{If instead
\[\alpha:\pi = n:m,\]
with \(n\) also an integer, the figure would likewise have \(m\) axes, whose segments would have the same relation, but the given axes \(X\) and \(Y\) would then not follow one another immediately; rather, \(n-1\) other axes would lie between them.}. The boundary of the figure consists of \(2m\) equal parts: one such part lies between the endpoints on the same side of each pair of consecutive axes. These parts remain undetermined; that is, one of them may be chosen arbitrarily, may be any straight line or curve, and then all the others are determined by it and are equal to it.

There are still two cases to distinguish here, according as the number \(m\) is \Sp{even} or \Sp{odd}.

1) If \(m\) is even, then \(C\) is the center of the figure and the \(m\) axes are alternately equal.

2) If \(m\) is odd, all the axes are equal, but the segments into which they are divided by the point \(C\) are alternately equal as they follow one another (and so the two segments of each axis are unequal).

II. If \(\alpha:\pi\) is incommensurable, the figure has infinitely many axes of symmetry, so that there is one in every direction. From this we conclude that the figure in this case must be a \Sp{circle}.

If we take any point \(P\) on the boundary of the figure, then, for example, with respect to the axis \(X\), another point \(P_1\) on the \NFolio{S2}{269}boundary corresponds to it, and
\[CP = CP_1;\]
to the point \(P_1\) there corresponds in turn, with respect to the axis \(Y\), a point \(P_2\), and
\[CP_1 = CP_2;\]
likewise, by virtue of the axis \(X\), a point \(P_3\) corresponds in turn to \(P_2\), and by virtue of the axis \(Y\) a point \(P_4\) corresponds to that point, etc., without end. This sequence of points exhausts the boundary of the figure, and all its points are equally far from the intersection \(C\) of the axes, which proves that the figure is a circle and \(C\) its center.

\ShortRule
\Head{\HeadMark{II17-h4290}{On Figures in Space. On Prismatic Solids}On Figures in Space.\NL On Prismatic Solids.}
\SecKey{II17-s27}27. \Sp{The volume of any prism is equal to the product of its base area and its altitude.}

\Sp{The lateral surface of a right prism is equal in area to a rectangle whose altitude and base are equal, respectively, to the altitude of the prism and the perimeter of its base.}

\SecKey{II17-s28}28. \Sp{Among all prisms on the same base and of equal altitude, the right prism has the least lateral area or the least surface area}; and conversely: \Sp{among all prisms on the same base and of equal lateral area, the right prism has the greatest altitude or the greatest volume.}

If the base is a polygon, the proof of this theorem is clear; if it is a curve, so that the solid is a cylinder, the proof follows by taking the base as the limit of inscribed or circumscribed polygons.

\SecKey{II17-s29}29. I. \Sp{Among all \(n\)-sided prisms, the regular right prism has the property that it has}

1) \Sp{for equal base area and equal altitude, the least lateral area;}

2) \Sp{for equal lateral area and equal altitude, the greatest base area and the greatest volume;}

3) \Sp{for equal base area and equal lateral area, the greatest altitude or the greatest volume}; and finally

4) \Sp{for equal lateral area and equal volume, the least base area and the greatest altitude.}

\NFolio{S2}{270}II. \Sp{Of two regular right prisms, the one with more sides has}

1) \Sp{for equal base area and equal altitude, a smaller lateral area;}

2) \Sp{for equal lateral area and equal altitude, a greater base area and a greater volume;}

3) \Sp{for equal base area and equal lateral area, a greater altitude or a greater volume}; and finally

4) \Sp{for equal lateral area and equal volume, a smaller base area but a greater altitude.}

III. \Sp{Among all prismatic solids, the right circular cylinder has the property that it has}

1) \Sp{for equal base area and equal altitude, the least lateral area;}

2) \Sp{for equal lateral area and equal altitude, the greatest base area and the greatest volume;}

3) \Sp{for equal base area and equal lateral area, the greatest altitude or the greatest volume}; and finally

4) \Sp{for equal lateral area and equal volume, the least base area and the greatest altitude.}

\Sp{Proof.} By theorem \Go{en-II17-s28}{No. 28}, we need consider only right prisms in every case. On this assumption, the individual cases can be proved as follows:

I. 1) Since the lateral surface is equal in area to a rectangle whose altitude and base are equal, respectively, to the altitude of the prism and the perimeter of its base (27), and since this altitude is given, the lateral area and the perimeter of the base are a minimum at the same time. This happens, however, when the base is regular.

2) Since the altitude and the lateral area are given, the perimeter of the base is known as well, so the base has the greatest area when it is regular.

3) Since the lateral area is given, the altitude is greatest when the perimeter of the base is a minimum, that is, when the base is regular.

4) First note here \Sp{that in every right prism the volume divided by the lateral area equals the area of the base divided by its perimeter}; now, since the first two quantities are given, their quotient \(q\) is constant, so the base area and its perimeter (since they have the same quotient) must decrease or increase together. If for \NFolio{S2}{271}a moment we take the area of the base to be given, its perimeter is least, and hence the quotient greatest, when the base is regular. But for every regular polygon this quotient is equal to half the radius of the inscribed circle, and so decreases or increases with the area of the polygon. Consequently, for only one particular regular base \(B\) can the quotient be equal to the given quotient \(q\). Now every other base smaller than \(B\), whether regular or not, also has a smaller quotient and is therefore inadmissible (since the quotient must equal \(q\)). Thus \(B\) is the smallest of all possible bases.

We can also reason as follows: first note \Sp{that the volume of a regular right prism is equal to half the product of its lateral area and the radius of the circle inscribed in its base.} Now let \(P\) be any prism with the given volume and the given lateral area, and let \(P_1\) be a regular right prism with the same lateral area and the same base area. Then by case 3),
\[P_1 > P.\]
If \(P_1\) is now to become smaller at the same lateral area until
\[P_1 = P,\]
the radius of its base, and thus the base itself, must decrease. This again proves the theorem.

II. Here the proof of all four cases follows from the preceding ones (I), provided we take into account theorem \Go{en-II17-s26}{No. 26} in the first paper.

III. These cases follow directly from the preceding ones (II).

\Sp{Remark.} Just as the foregoing theorems are based, in a way, on the properties of plane figures considered earlier, so many other theorems about prisms can be derived from corresponding theorems about plane figures. For example, almost the whole series of theorems on plane figures in the first paper can be transferred directly to right prisms of given altitude that have those figures as bases; etc. But these theorems are not peculiar to solid geometry, so I will content myself with merely pointing them out.

\SecKey{II17-s30}30. \Sp{Among all four-sided prisms, the cube has the property that it has the greatest volume for equal surface area, and the least surface area for equal volume.}

For imagine a four-sided prism that is to have the greatest possible volume for a given surface area. If for a moment we take its lateral area and the area of one base \NFolio{S2}{272}to be given separately, it must be right and regular, and therefore a parallelepiped with a square base. Now since the other two pairs of parallel faces can also be taken as bases, they too must be squares, and hence the solid must be a cube.

\Sp{Remark.} For later considerations, the following characteristic properties should be singled out here:

I. \Sp{In the greatest four-sided prism with a given surface area, the lateral area is twice the sum of the areas of the two bases, or the lateral area is two-thirds of the surface area and each base is one-sixth.}

II. \Sp{This prism is circumscribed about a sphere that touches each of its six bounding faces at its center of gravity.}

\SecKey{II17-s31}31. When it is said in what follows:

1) \Sp{A polygon or a polyhedron is given in kind}, this is to mean that in the former only the number of sides is given, or in the latter the number of faces together with their kinds and the order in which they follow one another (and hence also the number of vertices together with their kinds, etc.).

2) \Sp{A polygon or a polyhedron is given in shape}, this is to mean that it is similar to a given polygon or polyhedron.

\SecKey{II17-s32}32. I. \Sp{Among all \(n\)-sided prisms, the regular right prism whose base is one-sixth of its surface area has the greatest volume for equal surface area, and the least surface area for equal volume. This particular prism is also circumscribed about a sphere that touches every one of its faces at its center of gravity.}

II. \Sp{If we give the number of sides \(n\) all the values in succession: \(3\), \(4\), \(5\), \(6\), \(\ldots\), then the corresponding prisms have successively greater volumes for equal surface area, and successively smaller surface areas for equal volume}; thus it follows:

III. \Sp{Among all prismatic solids, the right cylinder whose lateral area is four times its base area, or whose altitude equals the diameter of its base, has the property that for equal surface area its volume is a maximum maximorum, and for equal volume its surface area is a minimum minimorum.}

\Sp{Proof.} It is clear from what came before that we need consider only regular right prisms (29).

\NFolio{S2}{273}For the first case (I), imagine two regular right prisms, an \(n\)-sided one \(P_n\) and a four-sided one \(P_4\), related to each other so that they have the same altitude and their bases are circumscribed about equal circles (or about one and the same circle). Then the volumes of the prisms, as well as their surface areas and base areas, are in the same ratio as the perimeters of their bases. Thus the surface area of \(P_n\) fixes that of \(P_4\) as well, and then, as the two prisms vary together, when the volume of \(P_4\) becomes a maximum, the volume of \(P_n\) must also become a maximum, and \(P_n\) must then have the property stated in the theorem, because \(P_4\) has the analogous property (30).

The proof for the remaining cases (II and III) now follows easily.

\SecKey{II17-s33}33. \Sp{If the base of a triangular prism is given in shape} (31), \Sp{and if the sum of the areas of the two bases and one of the three faces is given, the volume is a maximum when the prism is right (or when the bases are perpendicular only to the} \emph{one} \Sp{face in question), and when each base is one-sixth of the given sum.}

\Sp{Proof.} Assuming that the prisms \(P_3\) are right, let \(ACB\) (Plate XIV, \Go{en-fig-II17.14}{Fig. 14}) be the base, given in shape but variable in size; let the face that together with the two bases makes up the given sum \(S\) stand on the base \(AB\); and finally let the vertex \(C\) of the triangle also be the center of a square \(DEFG\) with one side \(DG\) on the same straight line as the base \(AB\). This square is to be the base of a right prism \(P_4\) with the same altitude as \(P_3\), varying together with it. Then the volumes of the prisms \(P_3\) and \(P_4\), as well as their base areas, are in the ratio of the base \(AB\) to the perimeter of the square \(DEFG\); and the given part \(S\) of the surface area of \(P_3\) is in the same ratio to the whole surface area of \(P_4\). Thus the surface area of \(P_4\) is given along with \(S\), and when \(P_4\) is a maximum, \(P_3\) is a maximum at the same time, from which the property stated in the theorem follows at once.

\Figs{\OneFig{II17.14}{14}}
The theorem above can also be reversed: namely, if the volume of the prism is given instead of the sum \(S\), then under the same conditions the sum \(S\) is a minimum. --- Most of the following theorems can be reversed in the same way.

\SecKey{II17-s34}34. \Sp{If the base of an \(n\)-sided prism is given in shape and its total surface area is given, then its volume is a maximum when the prism is right and its base is one-sixth of its surface area.}

\NFolio{S2}{274}The proof of this theorem follows from the preceding one (33). Namely, besides a right prism \(P_n\) whose base \(B_n\) has the given shape, imagine a right triangular prism \(P_3\) of equal altitude and equal base area. Let the base \(ACB\) of \(P_3\), moreover, be such that its base line \(AB\) is equal to the perimeter of the base \(B_n\), and stipulate also that it is not to change its shape either. Then the prisms have equal volumes, and the sum \(S\) of the areas of the two bases and the face standing on \(AB\) of the prism \(P_3\) equals the given surface area of \(P_n\), so the theorem follows from \Go{en-II17-s33}{No. 33}.

\SecKey{II17-s35}35. I. \Sp{If the surface area of an \(n\)-sided prism is given except for one base, its volume is a maximum when it is right and regular, and when the base area is half the lateral area.}

\Sp{If we set successively}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{the greatest prisms have successively greater volumes, so that the right cylinder represents the maximum maximorum.}

II. \Sp{If the same part of the surface area is given, and the base is also given in shape, the volume of the prism is a maximum when it is right and the base area is half the lateral area.}

Both cases follow directly from earlier theorems if we view the prism as one half of another prism bisected by the plane of the excluded (not given) base, so that the other half lies below this base.

\SecKey{II17-s36}36. I. \Sp{If the surface area of an \(n\)-sided prism is given except for a single face, its volume is a maximum when it is one half of a regular right prism bisected by that excluded face, and when the base is one-sixth of the given part of the surface area.}

II. \Sp{If the base is given in shape and the other conditions remain the same, the prism is a maximum when it is right and its base is likewise one-sixth of the given part of the surface area.}

\SecKey{II17-s37}37. I. \Sp{If the surface area of an \(n\)-sided prism is given except for one base and one face, the prism is a maximum when it is one half of a regular right prism bisected by} \NFolio{S2}{275}\Sp{the excluded face, and when the base is one-third of the given part of the surface area.}

II. \Sp{And if the base is also given in shape, the prism is a maximum when it is right and the base is likewise one-third of the given part of the surface area.}

More theorems can be stated in much the same way, for example the following:

III. \Sp{If the base of a prism is given in shape and the sum of its area and that of a single face is given, the prism is a maximum when the face in question is perpendicular to the base and twice as large as it.}

In this case the other faces need not be perpendicular to the base, or in other words the prism need not be right.

\SecKey{II17-s38}38. Imagine any unbounded triangular prismatic column.

1) If it is cut by arbitrary planes not parallel to its edges, the sections are triangles \(A\), \(B\), \(C\), \(\ldots\), whose centers of gravity \(a\), \(b\), \(c\), \(\ldots\) all lie on a definite straight line \(Q\) parallel to the edges of the column.

2) If we fix any two planes that cut a prismatic solid off the column and form its bases \(A\) and \(B\), then, as is well known, the volume of this solid is equal to the product of either base area (\(A\) or \(B\)) and the perpendicular dropped to that base from the center of gravity (\(b\) or \(a\)) of the other\Fn{The usual statement, in fact, is that the volume is equal to the product of the area of one base and one-third of the sum of the perpendiculars dropped to it from the vertices of the other base; but the sum of these perpendiculars is exactly three times the perpendicular from the center of gravity in question.}. It follows further:

3) If we keep one base, say \(A\), fixed in position and let the other, \(B\), move freely about the fixed point \(b\), which always remains the center of gravity of the varying triangle \(B\), then the volume of the solid stays constant (because the base \(A\) and the perpendicular dropped to it from \(b\) do not change); and conversely, if the volume of the solid is given, then in all its possible positions the base \(B\) must always pass through the same fixed point \(b\), which is always its center of gravity. The area of the base \(B\) and the perpendicular dropped to it from \(a\) must change together, but in opposite senses. Now the perpendicular is a maximum when it lies on the fixed straight line \(ab\); hence the area of the base \NFolio{S2}{276}\(B\) must be a minimum in this case (namely, when it is perpendicular to the line \(Q\) and thus also to the edges of the column).

\SecKey{II17-s39}39. From the properties stated for the triangular column (38), we easily proceed step by step to analogous properties for columns of \(4\), \(5\), \(6\), \(\ldots\) \(n\) sides, including the cylinder. Namely, we arrive at the following theorems:

1) \Sp{If any unbounded prismatic column (including a cylinder) is cut by arbitrary planes, provided they are not parallel to its edges, then the locus of the centers of gravity \(a\), \(b\), \(c\), \(\ldots\) of all the sections \(A\), \(B\), \(C\), \(\ldots\) is a definite straight line \(Q\) parallel to the edges of the column.}

2) \Sp{Any two of the planes in question cut off a prismatic solid from the column and form its bases, say \(A\) and \(B\). The volume of this solid is always equal to the product of either base area (\(A\) or \(B\)) and the perpendicular dropped to that base from the center of gravity (\(b\) or \(a\)) of the other.}

\Sp{If the bases \(A\) and \(B\) meet within the column, the solid consists of two parts, one of which is to be taken as negative; and if the centers of gravity \(a\) and \(b\) of the bases then coincide, these parts are equal in size and so the volume of the solid is equal to \(0\), since the perpendiculars in question become zero.}

3) \Sp{If we keep one base \(A\) fixed while the other, \(B\), moves freely about its center of gravity \(b\) (which always remains its center of gravity} (1)\Sp{), the volume of the solid stays constant}; and conversely: \Sp{if the fixed base \(A\) (or just its center of gravity \(a\)) and the volume of the solid are given, then the position and size of the other base \(B\) are undetermined, but in all its different positions it always passes through a definite point \(b\), which is invariably its center of gravity.}

\Sp{The area of the base \(B\) is then a minimum when it is perpendicular to the edges of the column}; that is, \Sp{among all planes cutting the given column, the area of the section is a minimum for the plane perpendicular to the edges; and the farther the plane departs from this position, the larger its section.}

If the column and the volume of the solid cut off from it are given, we might ask under what condition the surface area or the lateral area of this prismatic solid is then a \NFolio{S2}{277}minimum. The answer follows easily from the following consideration:

The centers of gravity of the perimeters of all perpendicular sections lie on a straight line \(q\) parallel to the edges (and to the line \(Q\))\Fn{For each system of parallel sections, in fact, the centers of gravity of the perimeters lie on a straight line parallel to the edges of the column; but this line changes with the direction of the section, so that the same cannot hold for arbitrary, nonparallel sections. Thus the proposition put forward by \Name{M. Hirsch} in his work ``\emph{Sammlung geom. Aufgaben},'' part II, p. 216, § 163 \Go{en-II17-s4}{No. 4}, is false in general, and so too are several propositions about the surface area of solids based on it in the same work, such as the propositions in § 163 \Go{en-II17-s5}{No. 5}, \Go{en-II17-s6}{6}; § 164; § 191 and § 192. The proposition in § 175 happens to be right, although it is deduced from the same false principle. The propositions in § 176 and § 177 are worded unintelligibly, so it remains undecided whether they are false or right.}. If \(\alpha\) and \(\beta\) are the points where the arbitrary bases \(A\) and \(B\) cut this line, and \(P\) denotes the perimeter of the perpendicular section, then the lateral area is equal to \(\alpha\beta\cdot P\). If the bases \(A\) and \(B\) rotate freely about the fixed points \(\alpha\) and \(\beta\), the lateral area stays constant. It consists of two parts, one of which is to be taken as negative, if \(A\) and \(B\) cross within the column; and it becomes equal to \(0\) if \(\alpha\) and \(\beta\) coincide. In all these cases the volume of the solid can be as large or as small as we like, since the distance between the points \(a\) and \(b\) where \(A\) and \(B\) cut the line \(Q\) can have any value.

Conversely, if the points \(a\) and \(b\) are fixed and thus the volume is constant, it is clear that the lateral area can then \Sp{have any value whatever}, depending on the length of \(\alpha\beta\).

If in particular the lines \(Q\) and \(q\) coincide, and the bases \(A\) and \(B\) pass through two fixed points \(a\) and \(b\) (or \(\alpha\) and \(\beta\)) on that line, then both the volume and the lateral area stay constant, however the bases may change position. This coincidence of \(Q\) and \(q\) occurs, among others, in the following two cases:

1. if the column is regular, that is, if the section perpendicular to its edges (or to \(Q\)) is a regular polygon;

2. if \(Q\) is a central axis of the column, that is, if every section is a polygon that has a center (and thus an even number of sides). The elliptic cylinder is an example of this second case.

If in particular the cutting planes or bases \(A\) and \(B\) are taken to be parallel, the following theorems follow easily:

4) \Sp{If the prismatic column is given along with the distance of the parallel cutting planes (or bases) \(A\) and \(B\)} \NFolio{S2}{278}\Sp{from each other, the volume of the solid cut off is a minimum when the planes are perpendicular to the edges of the column.}

5) \Sp{If the column is circumscribed about a sphere, and the parallel bases \(A\) and \(B\) are also to touch the sphere, the solid is a minimum under the same condition.}

6) \Sp{Among all \(n\)-sided prisms circumscribed about a sphere, the regular right prism has the least volume, as well as the least surface area, least lateral area, and least base area.} And further:

7) \Sp{If we set}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{the corresponding prisms have successively smaller volumes, as well as smaller surface areas, lateral areas, and base areas; so that among all prisms circumscribed about the given sphere, the right circular cylinder has a minimum minimorum in volume as well as in surface area, lateral area, and base area.}

\Head{\HeadMark{II17-h4370}{On Pyramidal Solids}On Pyramidal Solids.}
\SecKey{II17-s40}40. I. \Sp{If the base of a pyramid is circumscribed about a circle and is given, and if the altitude (or the volume) of the pyramid is further given, then the sum of the areas of its faces is a minimum when the pyramid is circumscribed about a right cone.}

Conversely, if instead of the altitude (or the volume) the sum of the areas of the faces is given, then under the same condition the altitude (or the volume) is a maximum. We will mostly pass over such converses in silence in what follows.

\Sp{Proof.} Let \(B\) be the given base and \(C\) its inscribed circle. On \(C\) imagine the right cone \(K\) with the given altitude, and on \(B\) the pyramid \(P\) circumscribed about it, whose faces we will call \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\). Further imagine a second cone \(\mathfrak{k}\) that intersects the first orthogonally along the circle \(C\) and thus stands on the other side of the base. Let each be called the \Sp{polar cone} of the other, and let the edges of the cone \(\mathfrak{k}\) have length \(r\). Finally, imagine also the pyramid \(p\) on the base \(B\) circumscribed about the cone \(\mathfrak{k}\); its faces touch the cone \(\mathfrak{k}\) along edges that are respectively perpendicular to the faces \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of \(P\). The \NFolio{S2}{279}solid made up of the two pyramids \(P\) and \(p\) can also be viewed as a series of triangular pyramids whose bases are the faces \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of \(P\), whose apices all lie at the vertex of \(p\) (or \(\mathfrak{k}\)), and whose altitudes are all equal to \(r\) (namely, the perpendicular edges just mentioned). Thus we have
\[P+p = \frac{1}{3}r(\alpha+\beta+\gamma+\cdots).\]

Now let \(P_1\) be any third pyramid on the base \(B\), on the same side as \(P\) and of equal altitude, and thus of equal volume. Then \(P_1\) and \(p\) together form a solid likewise made up of triangular pyramids, whose bases are the faces \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\ldots\) of \(P_1\) and whose apices meet at the vertex of \(p\). But their altitudes are in general all less than \(r\); only in special cases can one of them, or at most two, be equal to \(r\). If we denote them by \(r-z\), \(r-y\), \(r-x\), \(\ldots\), we have
\[\begin{aligned} P_1+p &= \frac{1}{3}(r-z)\alpha_1+\frac{1}{3}(r-y)\beta_1+\frac{1}{3}(r-x)\gamma_1+\cdots \\ &= \frac{1}{3}r(\alpha_1+\beta_1+\gamma_1+\cdots)-\frac{1}{3}(z\alpha_1+y\beta_1+x\gamma_1+\cdots), \end{aligned}\]
and hence, since \(P_1\) equals \(P\),
\[r(\alpha+\beta+\gamma+\cdots) = r(\alpha_1+\beta_1+\gamma_1+\cdots)-(z\alpha_1+y\beta_1+x\gamma_1+\cdots),\]
from which it follows that
\[\alpha+\beta+\gamma+\cdots < \alpha_1+\beta_1+\gamma_1+\cdots,\]
that is, that \(P\) has the least sum of face areas.

II. Since the cone \(K\) can always be taken as the limit of the pyramid \(P\), provided we let the number of its faces become infinitely large and their bases (that is, the sides of \(B\)) infinitely small, the foregoing theorem also holds for the cone in the same way, namely:

\Sp{Among all cones on the same circle \(C\) as base and of equal altitude (or volume), the right cone has the least lateral area.}

\SecKey{II17-s41}41. I. \Sp{If the bases \(B\) and \(B_1\) of two pyramids are given and each is circumscribed about a circle, and if the sum of their volumes is further given, then the sum of their lateral areas, taken together, is a minimum only if}

1) \Sp{the pyramids are circumscribed about right cones \(K\) and \(K_1\), and if}

2) \Sp{the polar cones \(\mathfrak{k}\) and \(\mathfrak{k}_{1}\) corresponding to these cones} (40) \Sp{have equal edges (\(r\) equal to \(r_1\)).}

The proof of this theorem follows easily if we take the preceding theorem (40) into account; it is analogous to the proof for the corresponding case of plane figures (13).

\NFolio{S2}{280}The theorem also holds for cones, namely when the given bases are circles. It can also be extended directly to any number of pyramidal solids, so we have the following theorem:

II. \Sp{If the bases of any number of pyramids are given, each of them being either circumscribed about a circle or itself a circle, and if the sum of the lateral areas of all the pyramids is further given, then the sum of their volumes can be a maximum only if}

1) \Sp{all the pyramids are circumscribed about right cones, except for any that are themselves right cones, and if}

2) \Sp{the polar cones corresponding to these cones all have equal edges.}

One special case of the first theorem (I) still deserves mention, namely when the two pyramids stand on the same base but on opposite sides of it, so that together they form what is called a double pyramid. In this case the theorem reads:

III. \Sp{If the base of a double pyramid is given and circumscribed about a circle, and if its surface area is further given, then its volume is a maximum when it is circumscribed about a right, symmetric double cone and is therefore itself symmetric, so that the two single pyramids of which it consists are mirror images of one another.}

\SecKey{II17-s42}42. I. \Sp{If one leg of each of two right triangles and the sum of the two remaining legs are given, then the sum of the hypotenuses is a minimum when the triangles are similar.}

For if \(AB\) and \(DE\), or \(a\) and \(c\) (Plate XIV, \Go{en-fig-II17.15}{Fig. 15}), are the legs given individually, and \(BE\) is the given sum of the other two legs \(b\) and \(d\), then, since the points \(A\) and \(D\) and the line \(BE\) are fixed, the sum of the hypotenuses \(z+y\) is a minimum when the angles satisfy
\[\alpha = \gamma,\]
that is, when the triangles \(ABC\) and \(DEC\) are similar.

\Figs{\OneFig{II17.15}{15}}
II. From the similarity of the triangles it follows that
\[a:b:z = c:d:y. \tag{\(\alpha\)}\]
Set
\[\left\{\begin{aligned} ma &= m_1a_1, & mc &= n_1c_1, \\ mb &= m_1b_1, & md &= n_1d_1, \\ mz &= m_1z_1, & my &= n_1y_1, \end{aligned}\right. \tag{\(\beta\)}\]
where \(m\), \(m_1\), and \(n_1\) are arbitrary given straight lines. Then \(a_1\) and \(c_1\) are also known straight lines, whereas \(b_1\) and \(d_1\) are not determined individually; \NFolio{S2}{281}only the sum \(m_1b_1+n_1d_1\) is constant, namely equal to \(m(b+d)\), where \(m\) and \(b+d\) are given straight lines. Finally, it follows for \(z_1\) and \(y_1\) that \(m_1z_1+n_1y_1\) is a minimum at the same time as the sum \(z+y\), since
\[m_1z_1+n_1y_1 = m(z+y).\]

Since by equations (\(\alpha\)) and (\(\beta\)) we have
\[a_1:b_1:z_1 = c_1:d_1:y_1 = a:b:z = c:d:y, \tag{\(\gamma\)}\]
\(a_1\), \(b_1\), \(z_1\) and \(c_1\), \(d_1\), \(y_1\) can be taken as the sides of two similar right triangles that are also similar to the preceding triangles, whose sides are \(a\), \(b\), \(z\) and \(c\), \(d\), \(y\). Thus we have the following more general theorem:

\Sp{If one leg of each of two right triangles, \(a_1\) and \(c_1\), is given, and so is the sum of the rectangles formed by the other two legs \(b_1\) and \(d_1\) with given straight lines \(m_1\) and \(n_1\) (that is, \(m_1b_1+n_1d_1\)), then the sum of the rectangles formed by the hypotenuses \(z_1\) and \(y_1\) with the same straight lines \(m_1\) and \(n_1\) is a minimum when the triangles are similar.}

It is easy to see that the theorem holds a little more generally, namely when the triangles have arbitrary given angles in place of the right angles \(B_1\) and \(E_1\). The only condition then is that the angles \(\alpha_1\) and \(\gamma_1\) opposite the given sides \(a_1\) and \(c_1\) must be equal.

III. The theorem can also be extended directly to more triangles, namely:

\Sp{If one leg of each of any number of right triangles, \(a\), \(c\), \(e\), \(\ldots\), is given, and if the sum of the rectangles formed by the remaining legs \(b\), \(d\), \(f\), \(\ldots\) with given straight lines \(m\), \(n\), \(o\), \(\ldots\), that is, the sum}
\[\beta = mb+nd+of+\cdots,\]
\Sp{is given, then the sum of the rectangles formed by the hypotenuses \(z\), \(y\), \(x\), \(\ldots\) with the same straight lines, that is, the sum}
\[\mu = mz+ny+ox+\cdots,\]
\Sp{is a minimum when the triangles are similar.}

\Sp{If in particular the given legs are equal, if}
\[a = c = e = \cdots,\]
\Sp{then the triangles are equal as well, so that}
\[b = d = f = \cdots\]
\Sp{and}
\[z = y = x = \cdots,\]
\Sp{and then the minimum \(\mu\) always has the same constant} \NFolio{S2}{282}\Sp{value, whether the number of triangles is taken smaller or larger, provided only that \(a\), as well as \(\beta\) and}
\[\sigma = m+n+o+\cdots,\]
\Sp{remain unchanged.}

For
\[\beta = b\sigma\]
then determines \(b\), and \(a\) and \(b\) in turn determine \(z\), so that the value given by
\[\mu = z\sigma\]
must be constant.

\SecKey{II17-s43}43. \Sp{If two pyramids of equal altitude have bases of equal area and equal perimeter, and only one is circumscribed about a right cone, it has a smaller lateral area than the other; or if both pyramids are circumscribed about right cones, they have equal lateral areas and the cones are equal.}

And further:

\Sp{Pyramids circumscribed about the same right cone and whose bases have either equal area or equal perimeter have equal lateral areas.}

If we denote the altitude of one of the pyramids in question by \(a\), its base area by \(\beta\), the sides of the base by \(m\), \(n\), \(o\), \(\ldots\), the perpendiculars dropped to these sides from the foot of the altitude \(a\) by \(b\), \(d\), \(f\), \(\ldots\), the perimeter of the base, namely \(m+n+o+\cdots\), by \(\sigma\), the altitudes of the individual faces by \(z\), \(y\), \(x\), \(\ldots\), and finally the entire lateral area by \(\mu\), then, as is easy to see, this theorem follows directly from the special case of the preceding theorem (42, III).

We owe this theorem, together with the preceding lemma, to \emph{L'Huilier}. They are only presented a little differently here.

\SecKey{II17-s44}44. \Sp{Among all \(n\)-sided pyramids of equal altitude, the regular one has the least lateral area for equal base area, and the greatest base area and greatest volume for equal lateral area.} And: \Sp{Among all \(n\)-sided pyramids of equal base area and equal lateral area, the regular one has the greatest altitude or the greatest volume.} Etc.

The proof of this theorem follows easily.

\SecKey{II17-s45}45. \Sp{Of two pyramids circumscribed about right cones and having equal altitudes and equal base areas, the one whose base is circumscribed about the larger circle has the smaller lateral area.}

Let the pyramids be called \(P\) and \(P_1\), their lateral areas \(\mu\) and \(\mu_1\), and let the base of \(P\) be circumscribed about the larger circle. From the \NFolio{S2}{283}centers of the circles inscribed in the bases, drop perpendiculars \(p\) and \(p_1\) to the faces. Then obviously
\[p > p_1;\]
and now, since
\[P = \frac{1}{3}p\mu, \quad P_1 = \frac{1}{3}p_1\mu_1\]
and by hypothesis \(P\) equals \(P_1\), we must have
\[\mu < \mu_1.\]

\SecKey{II17-s46}46. \Sp{Among regular pyramids of equal altitude and equal base area, the one whose base has more sides always has the smaller lateral area, so that the right cone has the least lateral area of all} (45). Or: \Sp{Among all pyramidal solids of equal altitude, the right cone has the property that for equal volume its lateral area is a minimum minimorum, and for equal lateral area its volume (or its base area) is a maximum maximorum.} Etc.

\SecKey{II17-s47}47. I. \Sp{Among all tetrahedra, the regular tetrahedron has the property that it has the greatest volume for equal surface area and the least surface area for equal volume.}

For with each of the four faces taken as the base, the solid must be a regular pyramid (44); hence all four faces must be regular, and so the solid must be regular too.

Or the proof follows already from the first theorem on pyramids above (40). For if any one of the four faces is taken as the base, then the solid (as a pyramid) must be circumscribed about a right cone, and the three other faces must make equal angles with the base. It follows that all six dihedral angles of the solid are equal, and hence that the four solid angles are regular and equal, and so that the four faces too must be regular and equal.

II. For use in later theorems, the following properties of the regular tetrahedron should also be noted:

If one of the four faces is taken as the base, we can say:

1) The base area is one-quarter of the surface area, or one-third of the lateral area.

2) The altitude \(l\) of a face, or the edge of the right cone inscribed in the pyramid, is three times the radius \(r\) of the circle inscribed in the base; thus
\[l = 3r.\]

\NFolio{S2}{284}3) The diameter \(d\) of that circle is to the altitude \(h\) of the pyramid as \(1\) is to \(\sqrt{2}\), that is, as the side of a square is to its diagonal. For we have
\[h^{2} = l^{2}-r^{2} = 8r^{2} = 2d^{2},\]
and thus
\[d:h = 1:\sqrt{2}.\]

4) The inscribed sphere touches each face at its center of gravity, and its center coincides with the center of gravity of the pyramid. The altitude of the pyramid is therefore twice the diameter \(\delta\), or four times the radius \(\varrho\), of the sphere; thus
\[h = 2\delta = 4\varrho,\]
and further
\[\delta:d = 1:\sqrt{2};\]
consequently
\[h:d = d:\delta,\]
or
\[d^{2} = h\delta;\]
etc.

\SecKey{II17-s48}48. Since for arbitrary pyramids circumscribed about the same right cone the volumes, as well as the surface areas, lateral areas, and base areas, are in the same ratio as the perimeters of the bases, the following theorems follow easily from the stated properties of the tetrahedron (47):

I. \Sp{If the surface of an \(n\)-sided pyramid is given in area and its base in shape, and the latter can be circumscribed about a circle, then the volume of the pyramid is a maximum when it is circumscribed about a right cone, and when its base is one-quarter of its surface area}; etc.

II. \Sp{Among all \(n\)-sided pyramids of equal surface area, the greatest is the regular one whose base area is one-third of its lateral area, or whose inscribed sphere touches every face at its center of gravity (and has the center of gravity of the pyramid as its center, so that the diameter of the sphere is half the altitude of the pyramid}; etc.).

III. \Sp{If for the same given surface area we set}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{then the corresponding greatest pyramids have successively greater volumes; thus it follows:}

\Sp{Among all pyramids and cones, the right cone whose base is one-quarter of the total surface area \NFolio{S2}{285}has the twofold property that for a given surface area its volume is a maximum maximorum, and for a given volume its surface area is a minimum minimorum.}

In this particular cone, all the relations stated above (47, II) between the quantities \(l\), \(r\), \(d\), \(h\), \(\varrho\), and \(\delta\) also hold, as does the property that its center of gravity coincides with the center of its inscribed sphere, and that this sphere touches each of its edges at a point whose distance from the vertex is two-thirds of the whole edge; that is, it touches the elements of the lateral surface at their centers of gravity.

IV. \Sp{Among all \(n\)-sided pyramids of equal surface area (or of equal volume) that are circumscribed about spheres, the one circumscribed about the largest sphere is the one whose volume is a maximum (or whose surface area is a minimum); that is, the one that is regular and whose base is one-quarter of the total surface area. If we set}
\[n = 3, 4, 5, 6, \ldots,\]
\Sp{while the given surface area (or given volume) stays constant, the corresponding largest spheres become successively larger, so that the sphere corresponding to the cone is a maximum maximorum.}

Let \(P\) be the volume of a pyramid, \(S\) its surface area, and \(\varrho\) the radius of its inscribed sphere. Then we have
\[P = \frac{1}{3}\varrho S,\]
and from this we see that if \(S\) is given, \(\varrho\) is a maximum at the same time as \(P\), and if \(P\) is given, the minimum of \(S\) coincides with the maximum of \(\varrho\).

V. \Sp{Among all \(n\)-sided pyramids circumscribed about the same given sphere, the regular pyramid whose base is one-quarter of its surface area has both the least volume and the least surface area} (IV).

\Sp{If we set}
\[n = 3, 4, 5, \ldots,\]
\Sp{then for the same given sphere the corresponding smallest pyramids have successively smaller volumes and successively smaller surface areas, so that among all pyramids and cones circumscribed about a given sphere, the right cone whose altitude is twice the diameter of the sphere represents a minimum minimorum in both volume and surface area.}

\NFolio{S2}{286}For all these smallest pyramids (and the cone) have the same altitude,
\[h = 2\delta,\]
and their bases are circumscribed about equal circles,
\[d = \delta\sqrt{2},\]
etc.

\SecKey{II17-s49}49. \Sp{If the base of a triangular pyramid is given in shape, and the sum of its area and that of one face is given, and if further the two other faces are perpendicular to the base, the pyramid is a maximum when the base is one-quarter of the given sum.}

This theorem follows from \Go{en-II17-s47}{No. 47} in much the same way as theorem \Go{en-II17-s33}{No. 33} follows from \Go{en-II17-s30}{No. 30}.

\SecKey{II17-s50}50. \Sp{If the base \(\beta\) of an (\(n\)-sided) pyramid is given in shape and the sum of its area and that of one face \(\alpha\) is given, then the pyramid is a maximum when the base is one-third of the given sum, so that}
\[\alpha = 2\beta,\]
\Sp{and when that face is perpendicular to the base.}

This theorem follows from \Go{en-II17-s37}{No. 37}, III.

\SecKey{II17-s51}51. To find the property of the \(n\)-sided pyramid that has the greatest volume for a given lateral area, or the least lateral area for a given volume, we can, as above in \Go{en-II17-s47}{No. 47}, start with the triangular pyramid and then transfer the property we find to all the other pyramids.

First we note that by \Go{en-II17-s44}{No. 44} an \(n\)-sided pyramid can have the greatest volume for a given lateral area only if it is regular. We can therefore restrict ourselves to regular pyramids from the outset in this investigation.

For the triangular pyramid, apart from the remark just made, the solution of our problem follows directly from an earlier theorem about the four-sided prism, as follows:

\SecKey{II17-s52}52. I. \Sp{If the sum of the areas of the three faces of a triangular pyramid is given, its volume is a maximum when it is regular and the solid angle at the apex is right}, that is, \Sp{when the faces are equal isosceles right triangles and hence are perpendicular to one another.}

For if we complete the pyramid to a parallelepiped, that is, if we imagine the parallelepiped that shares with the pyramid the solid angle at the apex and its three edges, then the sum of the areas of the three faces of the pyramid is one-quarter of the \NFolio{S2}{287}surface area of the parallelepiped, and the volume of the former is one-sixth of the volume of the latter. Now the parallelepiped is a maximum for a given surface area when it is a cube (30), which proves the foregoing theorem.

II. For use in later theorems, there are still the following properties to note about the pyramid in question, whose base is an equilateral triangle and whose faces are equal isosceles right triangles:

1) The altitude \(l\) of each face, or the edge of the right cone inscribed in the pyramid, stands to the radius \(r\) of the circle inscribed in the base in the ratio \(\sqrt{3}:1\), that is, as the altitude of an equilateral triangle to half its side. The sum of the areas of the three faces therefore stands in the same ratio to the area of the base.

2) The altitude \(h\) of the pyramid is in the ratio \(\sqrt{2}:1\) to the radius \(r\) just mentioned, and in the ratio \(\sqrt{2}:\sqrt{3}\) to the altitude \(l\) of the faces.

3) The perpendiculars dropped from the center of the circle just mentioned to the faces are equal; let their length be \(\varrho\). Their feet are the centers of gravity of these faces, or, in other words, the three faces are touched at their centers of gravity by a sphere whose center is the center of gravity of the base. The following relations hold between the radius \(\varrho\) of the sphere and the quantities \(l\), \(r\), \(h\):
\[\begin{aligned} \varrho:l &= \sqrt{2}:3; \\ \varrho:r &= \sqrt{2}:\sqrt{3}; \\ \varrho:h &= 1:\sqrt{3}, \end{aligned}\]
or
\[\delta:h = 2:\sqrt{3};\]
that is, the diameter \(\delta\) of the sphere is to the altitude \(h\) of the pyramid as the side of an equilateral triangle is to its altitude.

\SecKey{II17-s53}53. For other pyramids the following theorems now follow easily:

I. \Sp{If the base of a pyramid is given in shape, but is such that it can be circumscribed about a circle, and if the lateral area is further given, the pyramid is a maximum when it is circumscribed about a right cone and when the base area is to the lateral area as \(1:\sqrt{3}\), or the radius \(r\) of the circle inscribed in the base is to the altitude \(h\) of the pyramid as \(1:\sqrt{2}\)}; etc.

II. \Sp{If the base of a triangular pyramid is given in shape and one of its three faces is given in size, and if the other two faces are to be perpendicular to the base, the pyramid is a} \NFolio{S2}{288}\Sp{maximum when the base area is to the area of the given face as \(1:\sqrt{3}\).}

III. \Sp{If the lateral area of an \(n\)-sided pyramid is given, its volume is a maximum when it is regular and when the base area is to the lateral area as \(1:\sqrt{3}\), or}
\[r:h = 1:\sqrt{2};\]
\Sp{or when all its faces are touched at their centers of gravity by a sphere whose center lies in the base (and is its center of gravity).}

IV. \Sp{If we set}
\[n = 3, 4, 5, \ldots,\]
\Sp{the corresponding greatest pyramids have successively greater volumes, so that among all pyramids (and cones) of equal lateral area, the right cone that is a maximum maximorum is the one whose altitude \(h\) is to the radius \(r\) of its base as \(\sqrt{2}:1\), or whose base area is to its lateral area as \(1:\sqrt{3}\). This cone also has the property that the elements of its lateral surface are touched at their centers of gravity (or the edges at points whose distance from the vertex is two-thirds of the whole edge) by a sphere concentric with the base}; etc.

\SecKey{II17-s54}54. From these theorems (53), combined with theorem \Go{en-II17-s41}{No. 41}, III, the following theorems follow:

I. \Sp{If the surface area of an \(n\)-sided double pyramid is given and the base lying inside it is further given in shape, and if the latter can be circumscribed about a circle, then the pyramid is a maximum when the two single pyramids of which it consists are mirror images of one another and each has the form required by the preceding theorem} (53, I)\Sp{.} This double pyramid is accordingly circumscribed about a right symmetric double cone and at the same time about a sphere.

II. \Sp{If in a triangular pyramid a dihedral angle, the ratio of the adjacent faces \(\alpha\) and \(\beta\), and the sum of the two other faces \(\gamma\) and \(\delta\) are given, then its volume is a maximum when the faces \(\alpha\) and \(\beta\) are isosceles on their common base \(h\), the faces \(\gamma\) and \(\delta\) are equal (congruent), and the straight line \(r\) perpendicular to the edge \(h\) and to the edge opposite it is to the edge \(h\) as \(1:\sqrt{8}\).}

\NFolio{S2}{289}III. \Sp{If the surface area of an \(n\)-sided double pyramid is given, its volume is a maximum when it is circumscribed about a sphere that touches every face at its center of gravity; or when it is regular and symmetric and its axis \(h\) is to the diameter \(\delta\) of its inscribed sphere as \(\sqrt{3}:1\)}; etc.

IV. \Sp{If for equal surface area we set}
\[n = 3, 4, 5, \ldots,\]
\Sp{the corresponding greatest double pyramids have successively greater volumes, so that the double cone represents the maximum maximorum.}

\Sp{Remark.} Double pyramids are a special case of the class of solids bounded by an even number \(2n\) of triangles, with two opposite vertices at which \(n\) edges meet and, between them, \(n\) vertices at which four edges meet. The edges joining these middle vertices form a \Sp{skew} \(n\)-gon in the more general case, but a \Sp{plane} \(n\)-gon in a double pyramid. The foregoing theorems III and IV also hold for this more general solid: namely, if its surface area is given, its volume is a maximum when it takes the form of the double pyramid described. That it must take this form follows easily from a later consideration based on the principle of symmetry (cf. \Go{en-II17-s66}{No. 66} and those following).

In particular, it follows:

\Sp{That the regular octahedron has, among all solids of its kind, the greatest volume for equal surface area and the least surface area for equal volume.}

\SecKey{II17-s55}55. Imagine any convex (\(n\)-edged) solid angle (an unbounded pyramidal column); call its vertex \(S\). Every plane that meets all its edges cuts off a pyramid from it and forms its base \(\beta\). If the plane is moved parallel to itself, both the base area and the volume of the pyramid grow or shrink according as the plane moves farther from or nearer to the vertex \(S\); both quantities vary continuously in the process, each from \(0\) to \(\infty\). The whole range of directions available to the base \(\beta\) can be seen clearly by considering another plane \(\alpha\) that passes through the vertex \(S\) but not through the interior of the solid angle. For all the positions that \(\alpha\) can take under this condition determine all the possible directions of \(\beta\), since \(\beta\) can always be taken parallel to \(\alpha\). In each of these different directions, as \NFolio{S2}{290}already noted, both the base area \(\beta\) and the volume of the pyramid cut off can have any given size.

What has been said here of an arbitrary solid angle holds in the same way when it becomes a cone. The same is true of the following theorems.

\SecKey{II17-s56}56. \Sp{Among all pyramids cut off from the same solid angle \(S\) whose bases \(\beta\) pass through a given point \(P\) lying inside it, the one whose base has the point \(P\) as its center of gravity is a minimum.}

\Sp{Proof.} To help us picture it, let \(RST\) (Plate XIV, \Go{en-fig-II17.16}{Fig. 16}) represent the given solid angle \(S\); let \(AB\) represent the base \(\beta\) that has the given point \(P\) as its center of gravity; and let \(AA_1BB_1\) represent a prismatic column on the base \(AB\) (or \(\beta\)), whose edges are parallel to the straight line \(SP\), or at least are so placed that \(S\) lies inside the column. Let \(CD\) be any other base whose plane cuts the prismatic column in the section \(EF\). Then the wedge-shaped portions \(APE\) and \(BPF\) of the prismatic column between the two sections \(AB\) and \(EF\) are equal in volume (39, 2); hence the portions \(APC\) and \(BPD\) of the solid angle \(S\) between the bases \(AB\) and \(CD\) must be unequal. And since obviously
\[APC > APE,\]
whereas
\[BPD < BPF,\]
we have
\[APC > BPD,\]
and consequently for the pyramids too
\[CSD > ASB,\]
which proves the theorem.

\Figs{\OneFig{II17.16}{16}}
\SecKey{II17-s57}57. \Sp{Among all pyramids of equal volume cut off from the same solid angle, the one with the least base area is the one for which the perpendicular \(SP\) dropped from the apex \(S\) to the base \(\beta\) meets it at its center of gravity \(P\).}

For every plane \(\beta_1\) through the center of gravity \(P\) of \(\beta\) cuts off a pyramid \(S\beta_1\) that is larger than \(S\beta\) (56), but whose altitude is smaller than \(SP\), that is, smaller than the altitude of the pyramid \(S\beta\). Now if \(S\alpha\) is any pyramid covered by the theorem, so that
\[S\alpha = S\beta,\]
and \(\beta_1\) is taken parallel to its base \(\alpha\), then, since \NFolio{S2}{291}\(S\beta_1 > S\beta\), we also have
\[S\beta_1 > S\alpha.\]
Hence \(\beta_1\) is farther from \(S\) than \(\alpha\) is (55), and hence all the more does the pyramid \(S\beta\) have a greater altitude than the pyramid \(S\alpha\), so that we must have
\[\beta < \alpha.\]

\SecKey{II17-s58}58. \Sp{Among all pyramids of equal base area cut off from the same solid angle, the one with the same property as before is a maximum} (57).

\SecKey{II17-s59}59. \Sp{Among all pyramids of equal altitude cut off from the same solid angle, the one with the same property is a minimum.}

\SecKey{II17-s60}60. \Sp{If the solid angle at the apex of an \(n\)-sided pyramid is given and circumscribed about a right cone, and if either:}

1) \Sp{the volume of the pyramid or its lateral area is given, then respectively the lateral area is a minimum or the volume a maximum when the axis of the cone in question meets the base at its center of gravity}; or if

2) \Sp{the volume or the total surface area of the pyramid is given, then respectively the surface area is a minimum or the volume a maximum when the inscribed sphere touches the base at its center of gravity.}

Both theorems always apply to the triangular pyramid, since the solid angle at its apex is always circumscribed about a right cone.

\SecKey{II17-s61}61. \Sp{If a continuously convex curved surface \(F\) is given within the given solid angle \(S\), with its concave side turned toward the vertex \(S\), and if the base \(\beta\) of the pyramid to be cut off is to touch the surface \(F\), the pyramid is a minimum when the point of contact is also the center of gravity of the base.}

If in particular \(F\) is a piece of a sphere whose center is at the vertex \(S\), the theorem coincides with that in \Go{en-II17-s59}{No. 59}.

The proofs of these theorems (58, 59, 60, and 61) follow easily from the preceding proofs.

\SecKey{II17-s62}62. \Sp{The bases of all pyramids of equal volume cut off from the same solid angle \(S\) touch a definite curved surface \(F\), and each base is touched at its center of gravity. The solid angle is asymptotic to the surface.} --- In particular, we may note:

\NFolio{S2}{292}1) \Sp{If the solid angle \(S\) has only three edges, and its edges are taken as coordinate axes, then the equation of the surface \(F\) is}
\[xyz = A,\]
\Sp{from which we see that the surface contains three systems of conic sections}; etc.

2) \Sp{If \(S\) is a cone of the second degree, the surface \(F\) is a hyperboloid of two sheets} (\emph{hyperboloïde à deux nappes}\Qm{63}\Qt{63}{``hyperboloid of two sheets''}).

3) \Sp{If segments of constant volume are cut off from a surface of the second degree (by means of planes), the bases \(\beta\) of the segments are touched at their centers of gravity by another surface of the second degree, which is similar to the first, similarly situated, and concentric with it}\Fn{One might investigate what analogous theorem holds for an arbitrary curved surface: namely, if we cut off segments of constant volume from it by means of planes, to investigate what other surface then touches the bases of the segments, and at what point it touches each, or what other property holds in that case.}.

\SecKey{II17-s63}63. If we imagine the three kinds of solids---prisms, pyramids, and double pyramids---constructed so as to have the property of a maximum and a minimum, we can make, among others, the following not uninteresting comparisons between them.

First we note:

If we denote the area of a regular polygon by \(b\), the number of sides by \(n\), and the radius of the inscribed circle by \(r\), then
\[b = r^{2}n\operatorname{tang}\frac{\pi}{n} = r^{2}m.\]
For \(n\) equal to \(\infty\), or for the circle, we have
\[m = n\operatorname{tang}\frac{\pi}{n} = \pi\]
and
\[b = r^{2}\pi.\]

I. Let a prism be constructed so that its volume is a maximum for a given surface area, and its surface area a minimum for a given volume (32, I). Let \(v\) be the volume, \(s\) the total surface area, \(b\) the base area, \(n\) the number of sides of the base, and \(r\) the radius of the circle inscribed in it; further, let \(h\) be the altitude of the prism and \(\varrho\) the radius of the inscribed sphere. Then we have
\[r = \varrho = \frac{1}{2}h; \quad s = 6b = 6r^{2}m = 6\varrho^{2}m, \tag{1}\]
\NFolio{S2}{293}and hence, since \(v\) is equal to \(\frac{1}{3}\varrho s\), also
\[v = 2\varrho^{3}m = \frac{\sqrt{s^{3}}}{3\sqrt{6m}}; \quad \frac{(\sqrt{s})^{3}}{v} = 3\sqrt{6m}. \tag{2}\]

II. Let a pyramid be such that for a given surface area its volume is a maximum, and for a given volume its surface area a minimum (48, II). Let \(v_1\) be the volume, \(s_1\) the total surface area, \(b_1\) the base area, \(n\) the number of sides of the base, and \(r_1\) the radius of the inscribed circle; further, let \(h_1\) be the altitude of the pyramid and \(\varrho_1\) the radius of the inscribed sphere. Then we have (47, II and 48, II)
\[\varrho_1 = \frac{1}{4}h_1; \quad h_1^{2} = 8r_1^{2}; \quad s_1 = 4b_1 = 4r_1^{2}m = 8\varrho_1^{2}m; \tag{1}\]
and since \(v_1\) is equal to \(\frac{1}{3}\varrho_1s_1\), we further have
\[v_1 = \frac{8}{3}\varrho_1^{3}m = \frac{\sqrt{s_1^{3}}}{6\sqrt{2m}}; \quad \frac{(\sqrt{s_1})^{3}}{v_1} = 6\sqrt{2m}. \tag{2}\]

III. Let a double pyramid be as theorem \Go{en-II17-s54}{No. 54}, III requires. Let \(v_2\), \(s_2\), \(b_2\), \(n\), \(r_2\), \(h_2\), and \(\varrho_2\) be, respectively, the analogous quantities to those above (II). Then we have (52 and 54)
\[2r_2^{2} = 3\varrho_2^{2}; \quad s_2 = 2b_2\sqrt{3} = 2\sqrt{3}r_2^{2}m = \varrho_2^{2}3m\sqrt{3}; \tag{1}\]
and since \(v_2\) is equal to \(\frac{1}{3}\varrho_2s_2\), we further have
\[v_2 = \varrho_2^{3}m\sqrt{3} = \frac{\sqrt{s_2^{3}}}{3\sqrt{3m\sqrt{3}}}; \quad \frac{(\sqrt{s_2})^{3}}{v_2} = 3\sqrt{3m\sqrt{3}}. \tag{2}\]

IV. In all three cases (I, II, III), formula (2) shows how, for the respective solids, the surface area, the volume, and the radius of the inscribed sphere determine one another, and how the other two quantities can be calculated from any one of them. The expressions \((\sqrt{s})^{3}\), \((\sqrt{s_1})^{3}\), \((\sqrt{s_2})^{3}\) denote cubes whose bases are equal to the surface areas \(s\), \(s_1\), \(s_2\) of the solids; the numbers \(3\sqrt{6m}\), \(6\sqrt{2m}\), \(3\sqrt{3m\sqrt{3}}\) express the ratios of these cubes to the respective solids.

If the numbers \(n\) and \(m\) \(\left(\text{equal to } n\operatorname{tang}\frac{\pi}{n}\right)\) are taken to be the same in all three cases, these formulas give the following relations:
\[\frac{(\sqrt{s_1})^{3}}{v_1}:\frac{(\sqrt{s})^{3}}{v} = \left(\frac{(\sqrt{s})^{3}}{v}\right)^{2}:\left(\frac{(\sqrt{s_2})^{3}}{v_2}\right)^{2},\]
or
\[\left(\frac{(\sqrt{s})^{3}}{v}\right)^{3} = \frac{(\sqrt{s_1})^{3}}{v_1}\left(\frac{(\sqrt{s_2})^{3}}{v_2}\right)^{2}.\]

\NFolio{S2}{294}If the solids are to have equal volume, so that we set
\[v = v_1 = v_2,\]
it follows that
\[\begin{gathered} s_1:s = s^{2}:s_2^{2}, \text{ or } s^{3} = s_1s_2^{2}; \\ s_1:s = \sqrt[3]{4}:\sqrt[3]{3} \text{ and } s:s_2 = \sqrt[6]{4}:\sqrt[6]{3}, \end{gathered}\]
or
\[s_1^{6}:s^{6}:s_2^{6} = 64:36:27;\]
and likewise
\[\begin{gathered} \varrho_1:\varrho = \varrho^{2}:\varrho_2^{2}, \text{ or } \varrho^{3} = \varrho_1\varrho_2^{2}; \\ \varrho_1:\varrho = \sqrt[3]{3}:\sqrt[3]{4} \text{ and } \varrho:\varrho_2 = \sqrt[6]{3}:\sqrt[6]{4}, \end{gathered}\]
or
\[\varrho_1^{6}:\varrho^{6}:\varrho_2^{6} = 27:48:64.\]

If
\[s = s_1 = s_2,\]
then we have
\[\begin{gathered} v_1:v = v^{2}:v_2^{2} \text{ and } \varrho_1:\varrho = \varrho^{2}:\varrho_2^{2}; \\ v_1^{4}:v^{4}:v_2^{4} = \varrho_1^{4}:\varrho^{4}:\varrho_2^{4} = 27:48:64. \end{gathered}\]

And if finally we assume
\[\varrho = \varrho_1 = \varrho_2,\]
then we have
\[\begin{gathered} v_1:v = v^{2}:v_2^{2} \text{ and } s_1:s = s^{2}:s_2^{2}; \\ v_1^{2}:v^{2}:v_2^{2} = s_1^{2}:s^{2}:s_2^{2} = 64:36:27. \end{gathered}\]

Solids that come up fairly often and for which these relations hold are, for example:

1) the hexahedron, the four-sided pyramid, and the octahedron;

2) the cylinder, the cone, and the double cone.

\Head{\HeadMark{II17-h4486}{General Remark}General Remark.}
\SecKey{II17-s64}64. The theorems presented here on prismatic and pyramidal solids should be seen as a beginning to the investigation of polyhedra in general. Indeed, even for the two more restricted types of solids just mentioned, many questions remain to be settled. I take the liberty of posing a few of them below and, at the same time, indicating what I conjecture the answers to some of them to be.

I. How can we show that the \(n\)-sided prism described in \Go{en-II17-s32}{No. 32}, I is greater, for the same surface area, than any other polyhedron of the same type (that is, than any polyhedron bounded by two opposite \(n\)-gons and \(n\) quadrilaterals)? For example, we are to show:

\NFolio{S2}{295}1) that the triangular prism, if it meets condition (32, I), is greater than any obliquely truncated triangular pyramid of the same surface area;

2) that the cube, for the same surface area, is greater than any other solid bounded by six quadrilaterals.

II. \Sp{If a convex polyhedron is specified as to type and its surface area is given, under what condition is its volume a maximum?}

In the examples above concerning the prism, the pyramid, and the double pyramid (32; 48, II; 54, III), which are covered by this problem, I deliberately singled out the property:

``\Sp{that in each case the greatest polyhedron is circumscribed about a sphere that touches each of its faces at its center of gravity}.''

It remains to investigate \Sp{whether this property holds in general for every convex polyhedron, or to which class of polyhedra alone it belongs.}

There can be no doubt that the regular dodecahedron and the regular icosahedron each give the maximum volume among all solids of the same type and surface area; and indeed they too have the property just mentioned.

Further, the theorems \Go{en-II17-s57}{No. 57}, \Go{en-II17-s58}{58}, \Go{en-II17-s59}{59}, and \Go{en-II17-s60}{60} also point, in a way, to the same property, provided we think of the polyhedron as divided into pyramids whose apices meet at the center of the sphere and whose bases are the individual faces of the polyhedron.

III. Here are some simple cases of the preceding problem (II) that one can begin with:

1) When the solid is of the same type as a prism pointed at both ends; that is, when it has two opposite vertices with \(n\) edges, each enclosed by \(n\) triangles, and there are \(n\) quadrilaterals between these triangles. Or, more generally, when there are two or more layers (zones) between the triangles just mentioned, each of \(n\) quadrilaterals.

2) When the solid has two opposite \(n\)-sided bases, with two (or more) layers of \(n\) quadrilaterals between them.

3) When the solid is of the same type as a truncated \(n\)-sided pyramid (31), and its surface area, apart from one of the bases, is given. --- When, in particular, the base is to be a square or a circle. --- Or: when the solid comes to a pyramidal point instead of having an upper base, so that the given part of the surface consists of \(n\) triangles (at the apex) and \(n\) quadrilaterals. Etc.

\NFolio{S2}{296}4) When the solid is an \(n\)-sided pyramid and its surface area, apart from one lateral face, is given. --- It is easy to show that the lateral faces, apart from the one excluded, must have equal angles at the apex. --- Consider first the four-sided pyramid. (If the above property (II) holds in general, it must be one half of a six-sided pyramid that has this property.)

IV. 1) If the base of a pyramid is given in shape and size (but without the condition that it be circumscribed about a circle), and if the total surface area is given, under what condition is the volume a maximum?

2) The same question when the base is given only in shape (31) and the surface area is also given.

3) Likewise when the base is given in shape and the lateral surface area is given.

The requirement in the first case (1) is met if the pyramid is such that every line \(D\) drawn through the apex parallel to the base makes, by its direction, angles \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) with the sides \(a\), \(b\), \(c\), \(\ldots\) of the base for which the equation
\[a\sin\alpha\cos\alpha_1+b\sin\beta\cos\beta_1+c\sin\gamma\cos\gamma_1+\cdots = 0\]
always holds, where \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\ldots\) are the angles that the respective lateral faces make with the base.

V. 1) If a straight-sided, skew polygon \(P\) is given in space and is taken as the boundary of the lateral surface of a solid angle, find the position of the vertex \(S\) of this solid angle for which the lateral surface area is a minimum.

2) The same requirement when an arbitrary curve of double curvature is given instead of the polygon \(P\).

In the first case (1), the requirement is met if the following condition holds:

Let \(a\), \(b\), \(c\), \(\ldots\) be the sides of the polygon \(P\); \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) the angles that they make (in direction) with any line \(D\) drawn through the vertex \(S\); and \(\alpha_1\), \(\beta_1\), \(\gamma_1\), \(\ldots\) the angles that the planes drawn through the line \(D\) parallel to the sides \(a\), \(b\), \(c\), \(\ldots\) make with the respective faces of the solid angle. Then the requirement is met if the equation
\[a\sin\alpha\cos\alpha_1+b\sin\beta\cos\beta_1+c\sin\gamma\cos\gamma_1+\cdots = 0\]
always holds for every direction of the line \(D\).

The question is whether this equation holds in general as a condition, that is, whether the lateral surface area can be a minimum only under this condition.

\NFolio{S2}{297}As is well known, finding the surface of least area between given boundaries presents such difficulties that all efforts so far have still not reached the desired goal. This led me to consider the preceding problem, in the hope of arriving in this way at new elements for that surface: if, for example, we take four points close to one another on the surface and treat them as the vertices of a skew quadrilateral, we are then to take the point \(S\) called for in (1) as a fifth point on the surface. But the formula above seems too complicated to serve the purpose readily.

VI. If the base of a pyramid is given in shape and size, and its altitude is given, under what condition is the solid angle at the apex a maximum? --- (Might the condition be the same as in \Go{en-II17-s57}{No. 57}, \Go{en-II17-s58}{58}, and \Go{en-II17-s59}{59}?)

\Head{\HeadMark{II17-h4513}{On Solids in General and on the Sphere in Particular}On Solids in General and on the Sphere in Particular.}
The main problem to be considered here:

``\Sp{Which of all solids of the same surface area has the greatest volume, or which has the least surface area for the same volume?}''

\noindent can be solved geometrically in the following two ways, among others.

\Head{\HeadMark{II17-h4517}{First Method. Fundamental Theorem}First Method.\NL Fundamental Theorem.}
\SecKey{II17-s65}65. I. \Sp{Every triangular pyramid \(abcd\)} (Plate XIV, \Go{en-fig-II17.17}{Fig. 17}) \Sp{is cut into two equal parts by the plane through any edge \(cd\) and the midpoint \(m\) of its opposite edge \(ab\), and the section \(cdm\) is always smaller than half the sum of the two faces \(acd\) and \(bcd\) that are not cut.}

\Figs{\OneFig{II17.17}{17}}
II. \Sp{A four-sided pyramid \(abfed\)} (Plate XIV, \Go{en-fig-II17.17}{Fig. 17}) \Sp{whose base is a trapezoid \(abfe\) is bisected by the plane through the apex \(d\) and the midpoints \(m\) and \(n\) of the parallel sides \(ab\) and \(ef\) of the base, and the section \(dmn\) is always smaller than half the sum of the two faces \(aed\) and \(bfd\) that are not cut.}

III. \Sp{Every obliquely cut triangular prism \(aegbfh\)} (Plate XIV, \Go{en-fig-II17.17}{Fig. 17}) \Sp{is bisected by the plane through the midpoints \(m\), \(n\), and \(o\) of the} \NFolio{S2}{298}\Sp{longitudinal edges \(ab\), \(ef\), and \(gh\), and in general the section \(mno\) is smaller than half the sum of the bases \(aeg\) and \(bfh\).}

If, in particular, the bases are parallel, then \(mno\) is exactly half their sum.

\Sp{Proof.} Case I. Project the triangles \(acd\) and \(bcd\) onto the plane of triangle \(mcd\). Let \(a_1\) and \(b_1\) be the projections of their vertices \(a\) and \(b\). Then \(a_1\), \(m\), and \(b_1\) lie on a straight line, and
\[ma_1 = mb_1,\]
from which it follows that triangle
\[mcd = \frac{1}{2}(a_1cd+b_1cd).\]
Now since \(acd > a_1cd\) and \(bcd > b_1cd\), it follows that triangle
\[mcd < \frac{1}{2}(acd+bcd),\]
as the theorem states.

Case II. Since \(ef\) is parallel to \(ab\), the triangles \(aed\), \(mnd\), and \(bfd\) are aliquot parts of the triangles \(acd\), \(mcd\), and \(bcd\), respectively, so this case follows from the preceding one.

Case III. Since \(gh\) is parallel to \(ef\) and \(ab\), this case follows in the same way from the preceding one.

(N. B. The theorem can also be extended, fourthly, to the \(n\)-sided prism, as below in \Go{en-II17-s68}{No. 68}, IV.)

\SecKey{II17-s66}66. \Sp{If a solid is bounded by an arbitrary curved surface, and there is some direction in which every line meets the surface in at most two points, then the midpoints of all the lines drawn in this direction lie on a curved surface \(\gamma\) that bisects the solid and is smaller than half its surface}\Fn{In passing, we can draw a consequence from this theorem concerning the surface of least area between given boundaries, namely: \NPar \Sp{That in general there can be only one surface between given boundaries whose area is a minimum.} \NPar For suppose, for example, there were two, \(\alpha\) and \(\beta\), and say
\[\alpha > \beta.\]
Then between them, by the construction indicated in the theorem, provided the direction of the lines is suitably chosen, there can be a third surface \(\gamma\) such that \(2\gamma < \alpha+\beta\), and consequently \(\gamma < \alpha\). And now, in the same way, there is a surface \(\delta\) between \(\alpha\) and \(\gamma\) such that \(2\delta < \alpha+\gamma\) and thus \(\delta < \alpha\). Similarly, between \(\alpha\) and \(\delta\) there is a surface \(\varepsilon\) smaller than \(\alpha\); etc. These surfaces \(\gamma\), \(\delta\), \(\varepsilon\), \(\ldots\) approach the surface \(\alpha\) more and more and at last come infinitely close to it, but they always remain smaller than it, from which it follows that \(\alpha\) cannot be a minimum. --- If
\[\alpha = \beta,\]
the same reasoning would show that neither could be a minimum.}.

\NFolio{S2}{299}For if we imagine the lines lying close together, the elements of the solid between each three neighboring lines can be treated as triangular prisms to which the preceding theorem (65, III) applies; the present theorem follows at once.

\SecKey{II17-s67}67. \Sp{Of all solids of the same surface area, the sphere has the greatest volume; and of all solids of the same volume, it has the least surface area.}

\Sp{Proof.} Consider a solid that is to have the greatest possible volume for a given surface area. Then in any direction whatever there is undoubtedly a plane that bisects its surface.

Let \(A\) be such a plane, and let \(\alpha\) and \(\beta\) be the two halves of the surface. If the solid were not also bisected by the plane \(A\), if, say,
\[\alpha A > \beta A,\]
it could not have the greatest volume. For one could always take \(\beta\) to be the mirror image of \(\alpha\); then
\[\beta A = \alpha A,\]
and the solid would therefore be greater. Thus we must have
\[\alpha A = \beta A.\]
Now if \(\beta\) were not the mirror image of \(\alpha\), imagine on the same side as \(\beta\) the surface \(\alpha_1\) that is the mirror image of \(\alpha\). Then
\[\alpha_1A = \alpha A = \beta A,\]
and the solid
\[\alpha\alpha_1 = \alpha\beta.\]
Draw parallel lines in the spaces between \(\beta\) and \(\alpha_1\), bounded by these surfaces. Their midpoints lie on a third surface \(\gamma\), which stands on the same base as \(\beta\) and \(\alpha_1\), and we have
\[\gamma A = \beta A = \alpha_1A \text{ or } \gamma\alpha = \beta\alpha,\]
whereas
\[2\gamma < \beta+\alpha_1 \text{ or } \gamma < \beta,\]
since \(\beta\) equals \(\alpha_1\) (66). Thus a smaller surface \(\gamma\) would enclose with \(\alpha\) the same space as \(\beta\) does, contrary to the assumption. Consequently \(\beta\) must be the mirror image of \(\alpha\), and so the assumed greatest solid is such that every plane \(A\) that bisects its surface divides it (and the solid as well) into two halves that are mirror images of one another.

Now let \(A\) and \(B\) be any two planes that bisect the surface of the solid and make with one another an arbitrary angle \(\varphi\) incommensurable with \(\pi\). It follows easily that infinitely many other planes \(C\), \(D\), \(\ldots\) with the same property pass through their line of intersection \NFolio{S2}{300}\(a\), so that every plane \(A_1\) perpendicular to \(a\), if it meets the solid, cuts it in a circle (26). Since the line \(a\) can have any direction whatever, every plane cuts the solid in a circle, and it follows that the solid must be a sphere.

\Sp{Remark.} The preceding theorem can also be reached by a different route. We can begin by considering the solid that is to be bounded by two plane surfaces \(A\) and \(B\) of unspecified area, intersecting at any given angle \(\varphi\), and by a surface \(\alpha\) arbitrary in shape but given in area. By a procedure somewhat analogous to that in the fourth proof for plane figures (20), we find that the solid is a maximum when it is a wedge-shaped spherical sector, that is, when \(A\) and \(B\) are two great semicircles of a sphere and \(\alpha\) is the spherical lune between them. If we then set the angle \(\varphi\) equal to \(\pi\), we arrive at the hemisphere; etc.

\Head{\HeadMark{II17-h4533}{Second Method. Fundamental Theorem}Second Method.\NL Fundamental Theorem.}
\SecKey{II17-s68}68. I. \Sp{If an edge \(ab\) of a triangular pyramid \(abcd\)} (Plate XIV, \Go{en-fig-II17.17}{Fig. 17}) \Sp{is given, and if it and the two vertices \(c\) and \(d\) not on it are to lie on three fixed parallel lines \(P\), \(Q\), and \(R\), respectively, then the faces \(abd\), \(abc\) adjacent to the edge remain constant in area and the pyramid in volume, wherever those elements (\(d\), \(c\), and \(ab\)) are taken on the fixed lines. On the other hand, the sum of the other two faces \(acd\) and \(bcd\) is a minimum when the plane \(dcm\), or \(X\), through the two vertices and the midpoint \(m\) of the edge is perpendicular to the fixed lines, or when the pyramid is symmetric about this plane \(X\).}

II. \Sp{If two sides \(ab\) and \(ef\) of the base of a four-sided pyramid \(abfed\)} (Plate XIV, \Go{en-fig-II17.17}{Fig. 17}) \Sp{are parallel and given, and if they and the apex \(d\) of the pyramid are to lie on three fixed parallel lines \(P\), \(S\), and \(R\), then the volume of the pyramid (and the areas of the three faces \(adb\), \(abfe\), and \(edf\) adjacent to the given sides) remains constant, wherever those elements are taken on the fixed lines. On the other hand, the sum of the two lateral faces \(aed\) and \(bfd\) that stand on the sides (\(ae\) and \(bf\)) of the base that are not given is a minimum when the plane \(dmn\), that is, \(X\), through the apex and} \NFolio{S2}{301}\Sp{the midpoints \(m\) and \(n\) of the given sides is perpendicular to the fixed lines, hence when the pyramid is symmetric about this plane \(X\).}

III. \Sp{If the longitudinal edges \(ab\), \(ef\), \(gh\) of a triangular prism \(aegbfh\) cut obliquely or with parallel bases} (Plate XIV, \Go{en-fig-II17.17}{Fig. 17}) \Sp{are given and are to lie on three fixed parallel lines \(P\), \(S\), and \(T\), then the prism remains constant in volume (and its three lateral faces in area), wherever those edges are taken on the fixed lines. On the other hand, the sum of the two bases \(aeg\) and \(bfh\) is a minimum when the plane \(mno\), that is, \(X\), through the midpoints \(m\), \(n\), \(o\) of the three edges is perpendicular to these edges, hence when the prism is symmetric about this plane \(X\).}

IV. \Sp{The same holds for every many-sided prism, including the cylinder. Namely, if the edges \(P\), \(S\), \(T\), \(U\), \(\ldots\) of an arbitrary prismatic column are fixed, and any three longitudinal edges of a prismatic solid to be cut from it are given, say the longitudinal edges \(ab\), \(ef\), and \(gh\) lying on \(P\), \(S\), and \(T\), then the volume of the solid, as well as all its other longitudinal edges, remains constant, wherever the three edges are taken on the fixed lines \(P\), \(S\), and \(T\). On the other hand, the sum of the two bases \(aeg\ldots\) and \(bfh\ldots\) is a minimum when the plane \(X\) through the midpoints \(m\), \(n\), \(o\), \(\ldots\) of the longitudinal edges is perpendicular to these edges, and thus the solid is symmetric about these planes.}

\Sp{Proof.} Case I. Let the pyramid be constructed as the theorem requires, so that the plane \(dcm\), or \(X\), is perpendicular to the fixed lines \(P\), \(Q\), \(R\). Then the perpendiculars \(ax\) and \(bx\) erected from the vertices \(a\) and \(b\) on the faces \(acd\) and \(bcd\) must meet at some point \(x\) in the plane \(X\), and we must have
\[ax = bx = r.\]
We can express the pyramid \(abcd\) in terms of the four pyramids with apices at the point \(x\) and with the faces of \(abcd\) as their bases, as follows:
\[abcd = xacd+xbcd-xabc-xabd.\]\Fn{If, for example, the equal angles \(acd\) and \(bcd\) were obtuse, one would have to put \(+xabc\) instead of \(-xabc\), etc.}

Now hold the edge \(ab\) fixed and let the vertices \(c\) and \(d\) move arbitrarily along the fixed lines \(Q\) and \(R\). Denote them in any \NFolio{S2}{302}new position by \(c_1\) and \(d_1\). Then we have the analogous expression for the pyramid \(abc_1d_1\):
\[abc_1d_1 = xac_1d_1+xbc_1d_1-xabc_1-xabd_1.\]
Since of these five pyramids the first, fourth, and fifth are equal in volume to the corresponding ones above, we must have
\[xacd+xbcd = xac_1d_1+xbc_1d_1.\]
These two pairs of pyramids have as their bases precisely the faces (\(acd\) and \(bcd\), \(ac_1d_1\) and \(bc_1d_1\)) whose sums are to be compared. The first two pyramids have equal altitudes, namely
\[ax = bx = r.\]
Each of the other two plainly has a smaller altitude (since their bases \(ac_1d_1\) and \(bc_1d_1\) cannot also be perpendicular to the fixed lines \(xa\) and \(xb\)). Denote these altitudes by \(r-\alpha\) and \(r-\beta\). Then by the last equation
\[r\cdot acd+r\cdot bcd = (r-\alpha)\cdot ac_1d_1+(r-\beta)\cdot bc_1d_1,\]
and from this
\[r(ac_1d_1+bc_1d_1-acd-bcd) = \alpha\cdot ac_1d_1+\beta\cdot bc_1d_1,\]
and consequently
\[ac_1d_1+bc_1d_1 > acd+bcd,\]
as the theorem asserts.

Cases II, III, and IV follow easily from the first, as a glance at the figure shows, just as above in \Go{en-II17-s65}{No. 65}.

\SecKey{II17-s69}69. By means of the preceding fundamental theorem, any given convex solid can be transformed, without changing its volume, into another of smaller surface area that is symmetric about any plane \(X\). The transformation proceeds as in the fifth proof for plane figures above (23), which may be consulted to make this easier to follow.

Let any convex polyhedron \(K\), for example, be given. Imagine straight lines \(P\), \(Q\), \(R\), \(S\), \(\ldots\) extending without bound through the vertices, perpendicular to an arbitrary plane \(X\). Slide the part of each line that lies inside the solid (along the line) until it is symmetric about the plane \(X\), that is, until its midpoint lies in \(X\). Then pass planes on both sides of \(X\) through the endpoints of these symmetric lines, forming a plane triangle through the endpoints of each three nearest lines. This gives a new polyhedron \(K_1\), which, as is easy to see from the preceding theorem (68), has the same volume as the given polyhedron \(K\) but a smaller surface area. Clearly \(K_1\) has, in general, more vertices and more faces than \(K\): every line that passes through the interior of \(K\), \NFolio{S2}{303}unless it happens to pass through two vertices, adds \Sp{one} to the number of vertices and at least \Sp{two} to the number of faces. (The faces of \(K_1\), by the way, are not all triangles, as the construction might suggest: two or more adjacent triangles may lie in the same plane and unite to form a polygon of four or more sides.)

In the same way the polyhedron \(K_1\) can now be transformed by means of a new arbitrary plane \(Y\) into another polyhedron \(K_2\), which again has a smaller surface area and more vertices and faces, and is symmetric about the plane \(Y\). Likewise, the polyhedron \(K_2\) can in turn be transformed into a new polyhedron \(K_3\) of the same volume, which once again has a smaller surface area but more vertices and faces, and is likewise symmetric about some plane \(Z\); etc.

If, in particular, the second plane \(Y\) is taken perpendicular to the first plane \(X\), then the third polyhedron \(K_2\) is symmetric about both planes at once and thus has their intersection \(z\) as an axis of symmetry. That is, every line \(ab\) perpendicular to \(z\) that meets the surface of \(K_2\) at some point \(a\) meets it at a second point \(b\) equally far from \(z\), so that \(ab\) is bisected by the axis \(z\). If, further, the third plane \(Z\) is perpendicular to both the preceding planes \(X\) and \(Y\), or to the axis \(z\), then the fourth polyhedron \(K_3\) is symmetric about all three planes at once and has their three intersections \(z\), \(y\), \(x\) as axes of symmetry and their common point of intersection \(C\) as its center. If the polyhedron \(K_3\) is then transformed further by means of arbitrary planes, every subsequent polyhedron \(K_4\), \(K_5\), \(\ldots\) also has a center.

Since repeated transformations can give the polyhedron as many faces and vertices as one likes, while the surface area keeps shrinking, the individual faces can in the end all become very small, so that the surface approaches some curved surface and at last comes infinitely close to it. Conversely, if in the same sense we regard an arbitrary convex curved surface as made up of infinitely small plane pieces, then plainly the solid \(K\) enclosed by it can be transformed in the same way into another symmetric solid \(K_1\) of the same volume but smaller surface area; etc.

Whatever, then, the surface of a given convex solid \(K\) may be like, whether it consists of plane faces, of a single curved surface, or of plane and curved surfaces, one can continue to transform it and so reduce its surface area while keeping its volume the same, as long as it does not have a plane of symmetry in every direction. But when the solid reaches the state in which it has in every direction \NFolio{S2}{304}a plane of symmetry\Fn{For example, any ellipsoid \(K\) can be brought to the state just described by two successive transformations, that is, it can become a sphere. Let \(a\), \(b\), \(c\) be its semi-axes. Consider the sphere \(S\) concentric with \(K\), whose radius is
\[r = \sqrt[3]{abc}.\]
The surfaces of the two solids \(K\) and \(S\) then intersect in a curve \(L\), and every line \(CP\) drawn from the center \(C\) to any point \(P\) on \(L\) will be equal to \(r\). Take the auxiliary plane \(X\) perpendicular to one of these lines \(PC\) at its endpoint \(C\), and transform \(K\). The new solid \(K_1\) is again an ellipsoid, and the line \(PC\) equal to \(r\) is one of its semi-axes. The plane \(X\) and the surfaces \(S\) and \(K_1\) have four points \(Q\) in common. Take the auxiliary plane \(Y\) perpendicular to one of the four lines \(CQ\) (equal to \(r\)), and transform \(K_1\). The new solid \(K_2\) is a sphere, which has the property stated above. --- These statements are easy to verify.}, the transformation comes to an end, or the solid remains constant in shape and size. But such a solid, with planes of symmetry in all directions, also has an axis of symmetry in every direction, as well as a center \(C\) at which all the axes and those planes meet. It follows further that all its diameters must be equal, or that every plane it meets cuts it in a circle. Thus there can be only one such solid, namely the \Sp{sphere} alone.

\SecKey{II17-s70}70. From the preceding argument (69) we first infer the following main theorem:

\Sp{Of all solids of the same volume, the sphere has the least surface area; and of all solids of the same surface area, it has the greatest volume.}

The proof of this theorem is plainly contained in what precedes and need not be repeated.

\SecKey{II17-s71}71. Further, conclusions can also be drawn in particular for solids subject to restrictions, solids that are to lie between given boundaries, for instance, and so on, such as prismatic or pyramidal solids of given altitude and given volume or lateral surface area. In these examples the transformation above (69) is subject to the restriction that the auxiliary planes \(X\), \(Y\), \(Z\), \(\ldots\) must be perpendicular to the base of the solid. This brings us back to the theorems already stated in \Go{en-II17-s29}{No. 29}, III and \Go{en-II17-s44}{No. 44}.

Finally, the same argument also readily confirms what was said above (54, Remark) about solids of the type to which the double pyramid belongs. For if in such a solid \(K\) we draw the principal diagonal, that is, the line joining the two vertices with \(n\) edges, \NFolio{S2}{305}and take the auxiliary plane \(X\) perpendicular to it, then the new solid \(K_1\) is a symmetric double pyramid of the same type.

\SecKey{II17-s72}72. As in \Go{en-II17-s26}{No. 26}, we can raise the following question:

\Sp{What shape can a solid have if it has} 1) \Sp{two or} 2) \Sp{three given planes of symmetry?}

I. If the solid has two planes of symmetry \(X\) and \(Y\) intersecting at a given angle \(\alpha\), and if, \Sp{first}, \(\alpha:\pi\) is commensurable, say equal to \(1:m\), then it has \(m\) planes of symmetry in all, which meet in one and the same line \(z\). The sections of the solid's surface by these \(m\) planes, and the parts into which they are divided by the line \(z\), are equal in corresponding fashion, just like the \(m\) axes and their segments in the plane figure above (26). The surface consists of \(2m\) parts that are equal or mirror images of one another; in other respects these parts remain undetermined. --- If, \Sp{second}, \(\alpha:\pi\) is incommensurable, there are infinitely many planes of symmetry that meet in a line \(z\). Their sections with the surface are equal, and each is divided by the line \(z\) into two symmetric halves, so the surface is plainly generated by the revolution of some curve about the axis \(z\).

II. If the solid has three planes of symmetry \(X\), \(Y\), \(Z\) intersecting in three lines \(z\), \(y\), \(x\) and at the angles \(\alpha\), \(\beta\), \(\gamma\), then as soon as two of these angles, say \(\alpha\) and \(\beta\), are incommensurable with \(\pi\), the solid must be generated by revolution about two axes \(z\) and \(y\) and must therefore be a sphere---or a system of concentric spheres. If only one of the three angles is incommensurable with \(\pi\), or none at all, then even in the latter case the three systems of planes of symmetry (\(z\)), (\(y\)), and (\(x\)) that pass through the lines \(z\), \(y\), and \(x\) by the preceding case (I) will in general include two pairs (with the two planes in each pair belonging to different systems) that meet at angles incommensurable with \(\pi\), so that the solid must again be a sphere. Only a few particular cases can be exceptions\Fn{Namely, essentially only the following four: \NPar 1) When \(\alpha = \beta = \frac{1}{2}\pi\) and \(\gamma\) is arbitrary; \NPar 2) When \(\alpha = \frac{1}{2}\pi\) and \(\beta = \gamma = \frac{1}{3}\pi\); \NPar 3) When \(\alpha = \frac{1}{2}\pi\), \(\beta = \frac{1}{3}\pi\), and \(\gamma = \frac{1}{4}\pi\); \NPar 4) When \(\alpha = \frac{1}{2}\pi\), \(\beta = \frac{1}{3}\pi\), and \(\gamma = \frac{1}{5}\pi\). \NPar I reserve a further discussion of these cases, which leads to some interesting properties, for another place.}. Thus we can assert:

\NFolio{S2}{306}\Sp{If a solid has three planes of symmetry that intersect one another in three lines, then in general it is a sphere, or a system of concentric spheres.}

\Head{\HeadMark{II17-h4557}{Consequences of the Main Theorem No. 70}Consequences of the Main Theorem No. 70.}
\SecKey{II17-s73}73. We can draw a series of consequences from this theorem, in part in the same way as from the main theorem \Go{en-II17-s17}{No. 17} in the first paper. But for solids they are not, in general, as extensive and significant in proportion as they were there for plane and spherical figures. It may therefore suffice to indicate only a few of these consequences briefly here.

I. \Sp{Of all solids \(a\alpha\) bounded by a plane base \(a\) of arbitrary area and a surface \(\alpha\) arbitrary in shape but given in area, the hemisphere is a maximum.}

Thus, in particular, of all spherical segments with the same curved surface area \(\alpha\), the hemisphere has the greatest volume.

II. \Sp{Of all solids whose surface consists of a given circle \(a\) and an arbitrary surface \(\alpha\) of given area, the spherical segment is a maximum.}

III. \Sp{Of all solids bounded by two given circular disks \(a\), \(b\) and a surface \(\alpha\) of given area, the piece of a sphere between the two disks is a maximum}\Fn{The names for pieces of a sphere used in these theorems are analogous to those established for pieces of a circle in the first paper (\Go{en-II17-s18}{No. 18}).}.

Likewise when any number of circular disks \(a\), \(b\), \(c\), \(\ldots\) are given; etc.

IV. \Sp{Of all solids cut from a given solid angle \(S\) by a surface \(\alpha\) of given area, the one that is a maximum is the one for which \(\alpha\) is a piece of a spherical surface whose center lies at the vertex \(S\) of the solid angle.}

Likewise when an arbitrary cone \(S\) is given.

V. \Sp{Of two acute-angled spherical segments (\(a\alpha\), \(b\beta\)) with the same curved surface area (\(\alpha\) equal to \(\beta\)), the greater is the one that has the smaller base or belongs to the smaller sphere; and of obtuse-angled segments, the greater is the one that has the larger base or belongs to the larger sphere.}

VI. \Sp{Of all conical solids \(S\alpha\) of the same surface area cut from a given right cone \(S\) by} \NFolio{S2}{307}\Sp{an arbitrary base \(\alpha\) lying wholly inside the cone, the one that is a maximum is the convex piece of a sphere in the circumscribed cone \(S\)} (that is, \Sp{the one for which \(\alpha\) is a segment of a spherical surface inscribed in the cone \(S\)). --- In the same way, the concave piece of a sphere in the circumscribed cone gives the minimum when, instead of the surface area, the difference \(S-\alpha\) between the lateral surface \(S\) of the cone and the surface \(\alpha\) is given.}

\Sp{If a solid is to be bounded by the lateral surfaces of two given right cones \(S\), \(S_1\) and by an arbitrary surface \(\alpha\), if it is to lie inside both cones, and if its surface area is given, then it is a maximum when it is a convex piece of a sphere between the circumscribed cones \(S\), \(S_1\).} Etc.

VII. \Sp{If the bases \(a\), \(b\) of two solids are given circles, and the sum of the remaining parts \(\alpha\), \(\beta\) of their surfaces is given, then the sum of their volumes is a maximum when they are segments of equal spheres and when, specifically, the segment on the smaller base is acute-angled.}

\Sp{If the bases \(a\), \(b\), \(c\), \(\ldots\) of any number of solids \(a\alpha\), \(b\beta\), \(c\gamma\), \(\ldots\) are given circles, and the sum of the remaining parts \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of their surfaces is given, then the sum of their volumes can be a maximum only if the solids are segments of equal spheres. For the principal maximum it is also necessary that no segment other than the one on the largest base be obtuse-angled.}

Or: \Sp{If the bases \(a\), \(b\), \(c\), \(\ldots\) of any number of spherical segments are given, together with the sum of their curved surface areas \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), then in general the sum of their volumes is a maximum or a minimum as often as the segments belong to equal spheres.} Etc.

\Head{\HeadMark{II17-h4572}{General Remark}General Remark.}
\SecKey{II17-s74}74. There are still many questions about solids in general to be settled, which seem to present more or less difficulty. Only the following examples will be mentioned here:

I. \Sp{If, in the preceding theorem} 73, VI, \Sp{instead of the right cone \(S\), an arbitrary cone (or even just a cone of the second degree) or an arbitrary solid angle is given,} \NFolio{S2}{308}\Sp{what property must the surface \(\alpha\) have (in the case of the maximum)?}

II. \Sp{If a solid is to lie between two parallel planes, and its surface area and the distance of the planes from one another are given, the question is under what conditions its volume is a maximum.}

By the theorems in \Go{en-II17-s69}{No. 69} and \Go{en-II17-s71}{No. 71}, the solid must be generated by revolution about an axis \(z\) perpendicular to the given planes, so that its surface in general includes two circles lying in these planes. Further, the solid must be symmetric about the plane \(Z\) parallel to and equidistant from the given planes, so those circles must be equal. Finally, the given planes touch the rest of the surface along these circles.

If the given surface has less area than the surface of the sphere that touches the given planes, but is still required to meet both planes (to have some piece or merely a point in common with each), then the solid is always a sphere connected to one or two infinitely thin cylinders lying between the sphere and one of the planes.

III. \Sp{If the surface of a solid consists of two parts \(\alpha\) and \(\beta\) that meet along a fixed, straight-sided, skew polygon \(P\), if \(\beta\) is a fixed polyhedral surface (or any curved surface), and if \(\alpha\) is the lateral surface of a solid angle \(S\), given in area, then the question is under what condition the solid is a maximum.}

\Sp{Or, if the volume of the solid is given instead of the lateral surface \(\alpha\), find the position of the vertex \(S\) for which \(\alpha\) is a minimum.} (Is it under the condition expressed by the equation above, \Go{en-II17-s64}{No. 64}, V, 1?)

And further: \Sp{If the polygon \(P\) becomes a curve of double curvature, so that \(S\) becomes a cone, what condition then holds?}

IV. \Sp{If the surface of a solid consists of two parts \(\alpha\) and \(\beta\), of which one, \(\beta\), is fixed and the other, \(\alpha\), is given only in area, then the question is what property \(\alpha\) must have for the solid to be a maximum.}

The same question when, in particular, \(\beta\) is a plane figure, namely 1) a given ellipse or 2) a given square; etc.

I have already published several of the theorems and problems contained in this paper in \Name{Crelle}'s \emph{Journal für Mathematik}. (Cf. vol. II, pp. 75--91 of this edition.)

\selectlanguage{english}\frenchspacing
\UnitStart{II18}{No. 18}{18. Some Theorems on Solids (1842)}
\Source{\emph{J.~reine angew. Math.} 23 (1842), pp.~275--284}
\PaperTitle{\NFolio{S2}{311}On Some Theorems in Solid Geometry.}
The following theorems concern the calculation of volumes of solids bounded by two parallel bases and by faces that are triangles, trapezoids, skew surfaces, or, more generally, curved surfaces made of straight lines. My chief aim here was to find formulas as convenient as possible for the calculation and to prove them simply and by elementary means.

\Head{\SecKey{II18-s1}\HeadMark{II18-h4585}{§ 1. Fundamental Theorem}§ 1.\NL Fundamental Theorem.}
``\Sp{If the base of a four-sided pyramid \(ABCDE\) is a trapezoid \(ABCD\), that is, if \(AD\) is parallel to \(BC\), and if the pyramid is cut by a plane \(EFG\) through its apex \(E\) and the midpoints \(F\), \(G\) of the nonparallel sides \(AB\), \(CD\) of the bases, then the perpendiculars dropped from the vertices \(A\), \(B\), \(C\), \(D\) to this plane are equal, and the volume of the pyramid is equal to four thirds of the product of the triangular section \(EFG\) and one of the perpendiculars.}'' And

``\Sp{If one of the two parallel sides of the base vanishes,} for example, \Sp{if \(BC\) becomes equal to \(0\) and the pyramid thus becomes triangular, the theorem still holds for it as well.}''

This theorem is elementary and very easy to prove.

\Head{\SecKey{II18-s2}§ 2.}
Now consider a polyhedron \(K\) of this kind, bounded by two parallel polygons \(A\), \(B\) as bases, and by faces \(s\), \(s_{1}\), \NFolio{S2}{312}\(s_{2}\), \(\ldots\) that are trapezoids, or some of which may also be triangles. Let the altitude of the solid, \(H\), be equal to \(2h\). Call the section made in the solid by the plane parallel to the bases and midway between them \(C\). In this plane, for example inside the polygon \(C\), take an arbitrary point \(P\) as the common apex of pyramids whose bases are the various faces of the solid \(K\) and which therefore make up the solid. The pyramids on the faces \(s\), \(s_{1}\), \(s_{2}\), \(\ldots\) are all of the kind in the fundamental theorem above. The plane just mentioned cuts each of them in a triangle corresponding to the triangle \(EFG\) above, and all these triangles together form the polygon \(C\), so by the fundamental theorem the sum of the pyramids is equal to \(\frac{4}{3}hC\). The volumes of the pyramids on the bases \(A\) and \(B\) are \(\frac{1}{3}hA\), \(\frac{1}{3}hB\). Thus we have the following expression for the volume of the solid \(K\):
\[K = \frac{1}{3}h(A+B+4C) = \frac{1}{6}H(A+B+4C). \tag{1}\]
That is:

``\Sp{The volume of the solid \(K\) is one sixth that of a prism of the same altitude \(H\) on a base whose area is equal to the areas of the two bases \(A\), \(B\) and four times the middle section \(C\) taken together.}''

\Head{\SecKey{II18-s3}§ 3.}
Each face \(s\) contains three corresponding parallel sides \(a\), \(b\), \(c\) of the three polygons \(A\), \(B\), \(C\), and we always have
\[2c = a+b.\]
This equation holds also when the face is a triangle and hence either
\[a = 0 \text{ or } b = 0.\]
Therefore, if we denote the perimeters of the polygons \(A\), \(B\), \(C\) by (\(A\)), (\(B\)), (\(C\)), we also have
\[2(C) = (A)+(B), \tag{2}\]
that is:

``\Sp{Twice the perimeter of the middle section equals the sum of the perimeters of the two bases.}''

\Head{\SecKey{II18-s4}§ 4.}
If the base \(B\) is rotated in its plane through \(180^{0}\) about any fixed point, each of its sides \(b\) again becomes parallel to the \NFolio{S2}{313}same side \(a\) of the fixed base \(A\) to which it was parallel before. And if the same vertices of \(A\) and \(B\) as before are then joined by straight lines (or edges), a solid \(K_1\) is formed whose faces \(\sigma\), \(\sigma_1\), \(\sigma_2\), \(\ldots\) cross one another, so that the former trapezoids are now replaced by so-called \Sp{crossed} trapezoids and the solid consists of different parts, some to be taken as positive and some as negative\Fn{If, for example, the two bases \(A\), \(B\) are quadrilaterals, then in general the solid consists of three parts: two obliquely truncated triangular pyramids lying on the bases \(A\), \(B\) and having them as faces, and a triangular pyramid between them formed by the four faces \(\sigma\), \(\sigma_1\), \(\sigma_2\), \(\sigma_3\). The first two are then to be taken as positive and the last as negative.}. If in this case the middle section is called \(C_1\) and its side corresponding to \(a\) and \(b\) is called \(c_1\), we now have
\[2c_1 = a-b,\]
so that \(c_1\) can be negative as well as positive, and so can the area of the figure \(C_1\). In addition, just as above, we have
\[K_1 = \frac{1}{6}H(A+B+4C_1), \tag{3}\]
\[2(C_1) = (A)-(B), \tag{4}\]
that is, ``\Sp{This solid \(K_1\) too is one sixth of a prism of the same altitude on a base as large as its two bases and four times the middle section taken together; and the perimeter of this section equals half the difference between the perimeters of the two bases.}''

\Head{\SecKey{II18-s5}§ 5.}
Since the sides (such as \(a\), \(b\), \(c\), \(c_1\)) of the polygons \(A\), \(B\), \(C\), \(C_1\) are respectively parallel, these polygons have correspondingly equal angles (some sides of the bases \(A\), \(B\) are zero if there are triangles among the faces of the solids \(K\), \(K_1\)). And since the corresponding sides also satisfy the equations
\[2c = a+b \text{ and } 2c_1 = a-b,\]
it follows from a known formula---which expresses the area of an \(n\)-gon in terms of \(n-1\) sides and the angles they form---that the areas of the four polygons satisfy the following equation:
\[A+B = 2C+2C_1, \tag{5}\]
that is, ``\Sp{the sum of the bases is twice the sum of the middle sections of the two solids}.''

\NFolio{S2}{314}This changes the expressions (1) and (3) above for the volumes of the two solids \(K\), \(K_1\) into the following:
\[K = H(C+\frac{1}{3}C_1); \tag{6}\]
\[K_1 = H(\frac{1}{3}C+C_1). \tag{7}\]
That is:

``\Sp{Each of the two solids is equal to a prism of the same altitude on a base as large as its own middle section and one third of the middle section of the other solid taken together.}''

Formula (6) agrees with the one Mr. \Name{Koppe} stated and proved by means of the integral calculus in vol. XVIII, p. 275 of \Name{Crelle}'s Journal\Fn{Mr. \Name{Schweins}, the court councilor, had already communicated a special case of this formula to me in 1835, namely the case in which the solid \(K\) is a truncated cone. He had worked it out for convenience in practical calculations. In this case we have
\[K = H\left[\left(\frac{r+r_1}{2}\right)^{2}+\frac{1}{3}\left(\frac{r-r_1}{2}\right)^{2}\right]\pi = H[(r+r_1)^{2}+\frac{1}{3}(r-r_1)^{2}]\frac{\pi}{4},\]
where \(r\) and \(r_1\) are the radii of the bases \(A\) and \(B\).}.

\Head{\SecKey{II18-s6}§ 6.}
If we let the bases \(A\) and \(B\) become curves by increasing the number of their sides, the middle sections \(C\), \(C_1\) also become curves, and the faces of the solids become certain curved developable surfaces \(S\), \(S_1\). Namely, each of these surfaces is the envelope of a plane that rolls on both curves \(A\), \(B\) at once. Since the formulas (1) to (7) established so far are plainly just as valid in this limiting case, we have the following theorems:

1) ``\Sp{If a solid \(K\) or \(K_1\) is bounded by parallel bases \(A\) and \(B\) that are arbitrary curves and by a curved developable lateral surface \(S\) or \(S_1\), then the perimeter of its middle section \(C\) or \(C_1\) is exactly half the sum or the difference of the perimeters of the two bases} (Eq. (2) or (4)).''

2) ``\Sp{The sum of the areas of the two bases is twice the sum of the areas of the middle sections of the two solids} (5).''

3) ``\Sp{The volume of each of the two solids under consideration, \(K\), \(K_1\), is one sixth of the product of its altitude and the sum of the two bases and four times the middle section} (Eq. (1) or (3)); \Sp{or equal to the} \NFolio{S2}{315}\Sp{product of its altitude and the sum of its own middle section and one third of the middle section of the other solid} (Eq. (6) or (7)).''

\Head{\SecKey{II18-s7}§ 7.}
If, in particular, the solids \(K\) and \(K_1\) become truncated pyramids or truncated cones, then the four figures \(A\), \(B\), \(C\), \(C_1\) become similar to one another, so that
\[\sqrt{A}:\sqrt{B}:\sqrt{C}:\sqrt{C_1} = a:b:c:c_1 = a:b:\frac{a+b}{2}:\frac{a-b}{2}, \tag{8}\]
where \(a\), \(b\), \(c\), \(c_1\) are corresponding sides or any homologous dimensions of the polygons or curves \(A\), \(B\), \(C\), \(C_1\). The expressions (1) and (3), or (6) and (7), for the volumes of the solids then take the following forms:
\[K = \frac{1}{3}HA\left(1+\frac{b}{a}+\left(\frac{b}{a}\right)^{2}\right) = \frac{1}{3}HA(1+n+n^{2}) = \frac{1}{3}HA\frac{n^{3}-1}{n-1}; \tag{9}\]
\[K_1 = \frac{1}{3}HA\left(1-\frac{b}{a}+\left(\frac{b}{a}\right)^{2}\right) = \frac{1}{3}HA(1-n+n^{2}) = \frac{1}{3}HA\frac{1+n^{3}}{1+n}, \tag{10}\]
where \(b:a\) is set equal to \(n\). Or, since by Eqs. (2) and (4)
\[2\sqrt{C} = \sqrt{A}+\sqrt{B} \text{ and } 2\sqrt{C_1} = \sqrt{A}-\sqrt{B},\]
and hence
\[4C = A+B+2\sqrt{AB} \text{ and } 4C_1 = A+B-2\sqrt{AB}, \tag{11}\]
they also take the following familiar forms:
\[K = \frac{1}{3}H(A+B+\sqrt{AB}); \quad K_1 = \frac{1}{3}H(A+B-\sqrt{AB}). \tag{12}\]

\Head{\SecKey{II18-s8}§ 8.}
If the bases reduce to two nonparallel straight line segments \(A\) and \(B\), so that their areas are equal to \(0\), then the solid \(K\) (or \(K_1\)) becomes a triangular pyramid. The segments \(A\) and \(B\) are opposite edges and \(H\) is the perpendicular distance between them. The middle section \(C\) becomes a parallelogram whose sides are parallel to the edges \(A\), \(B\) and respectively half as long, so that
\[C = \frac{1}{2}A\cdot \frac{1}{2}B\sin\varphi,\]
where \(\varphi\) is the angle that \(A\) and \(B\) make in direction. Thus in this case we have, by Eq. (1), for the volume of the solid
\[K = \frac{1}{6}H\cdot 4C = \frac{2}{3}HC = \frac{1}{6}HAB\sin\varphi, \tag{13}\]
that is, ``\Sp{the volume of every triangular pyramid is two thirds of the product of the distance \(H\) between two opposite edges \(A\), \(B\) and the middle \NFolio{S2}{316}section \(C\) parallel to those edges; or equal to one sixth of the product of the two edges just named, their distance apart, and the sine of the angle between them.}''

\Head{\SecKey{II18-s9}§ 9.}
If \(A\) and \(B\), \(D\) and \(E\), \(F\) and \(G\) are pairs of opposite edges of a triangular pyramid, then any plane parallel to the edges \(A\) and \(B\) cuts it in a parallelogram \(defg\), whose sides are parallel respectively to \(A\), \(B\), and whose vertices \(d\), \(e\), \(f\), \(g\) lie on the edges \(D\), \(E\), \(F\), \(G\). As the cutting plane moves from \(A\) to \(B\), each of the two diagonals \(de\), \(fg\) of the parallelogram, say \(de\), traces a so-called \Sp{skew} quadrilateral \(ADBE\), that is, a piece of a hyperbolic paraboloid. And since the diagonal always bisects the parallelogram, the skew quadrilateral divides the pyramid into two equal parts, \(k\) equal to \(k_1\). Such a part is bounded by three surfaces: the skew quadrilateral \(ADBE\) and two (plane) triangles that are two faces of the pyramid. Its middle section is a triangle \(\gamma\), namely one half of the parallelogram \(C\) that is the middle section of the pyramid. Thus by Eq. (13) its volume is
\[k = \frac{1}{2}\cdot \frac{2}{3}HC = \frac{2}{3}H\gamma, \tag{14}\]
that is, ``\Sp{the volume of each of these parts is two thirds of the product of the altitude \(H\) and the middle section \(\gamma\)}.''

The following theorems follow in the same way:

If a triangular prism is cut by a plane parallel to one of its faces, the section is a parallelogram. As the plane moves from the face to the opposite edge, the diagonal of the parallelogram traces a skew quadrilateral that divides the prism into two equal parts \(k\), \(k_1\). The volume of each part is equal to \(H\gamma\), that is, equal to the product of the middle section \(\gamma\) and the altitude \(H\) (the distance from the face to the opposite edge). --- Here \(k\), \(k_1\) are solids each bounded by a skew quadrilateral, a parallelogram, and two triangles.

Let the bases \(A\), \(B\) of a four-sided, prism-shaped solid be parallelograms, and let its lateral edges, when extended, neither meet at a point nor be parallel. Then every section parallel to the bases is likewise a parallelogram. As the cutting plane moves from \(A\) to \(B\), its diagonal traces a skew \NFolio{S2}{317}quadrilateral by which the prism is bisected, and for each half we again have
\[k = k_1 = \frac{1}{12}H(A+B+4C).\]
--- Etc.

\Head{\SecKey{II18-s10}§ 10.}
Consider a solid \(\mathfrak{K}\) whose bases are two arbitrary parallel polygons \(A\), \(B\) and whose faces \(s\), \(s_{1}\), \(s_{2}\), \(\ldots\) are skew quadrilaterals, or partly such quadrilaterals and partly trapezoids and triangles. The middle section, as before (\Go{en-II18-s2}{§ 2}), is a straight-sided polygon \(\mathfrak{C}\). On each face \(s\) that is a skew quadrilateral, place a solid \(k\) that is one half of a triangular pyramid, namely the pyramid whose opposite edges are the sides \(a\), \(b\) of the skew quadrilateral \(s\) lying in the bases \(A\), \(B\). This is a solid \(k\) of the kind described at the beginning of the preceding section. Let all these solids \(k\) be placed on the outside. This gives a solid \(K\) whose faces are all plane, namely triangles and trapezoids, and which has the bases \(A\), \(B\) in common with the former solid \(\mathfrak{K}\). Its middle section \(C\) consists of the middle section \(\mathfrak{C}\) of the solid \(\mathfrak{K}\) and a sum of triangles \(\gamma\), each of which is the middle section of one of the added solids \(k\) (\Go{en-II18-s9}{§ 9}), so that
\[C = \mathfrak{C}+\Sigma(\gamma), \text{ or } \Sigma(\gamma) = C-\mathfrak{C}.\]
Similarly, the solid \(K\) consists of the solid \(\mathfrak{K}\) and the sum of the solids \(k\). Thus by Eqs. (1) and (14) we have
\[\left\{\begin{aligned} \mathfrak{K} &= K-\Sigma(k) = \frac{1}{6}H(A+B+4C)-\frac{2}{3}H\Sigma(\gamma) \\ &= \frac{1}{6}H(A+B+4C)-\frac{4}{6}H(C-\mathfrak{C}) \\ &= \frac{1}{6}H(A+B+4\mathfrak{C}), \end{aligned}\right. \tag{15}\]
that is, ``\Sp{the volume of the solid \(\mathfrak{K}\), some or all of whose faces are skew quadrilaterals, is found in the same way: it is one sixth of the product of the altitude and the sum of the bases and four times the middle section.}''

This theorem holds in the same way for the solid \(\mathfrak{K}_{1}\) formed when the base \(B\) is rotated in its plane through \(180^{0}\), so that the faces cross one another, as above in \Go{en-II18-s4}{§ 4} for the polyhedron \(K_1\). Here too, just as above (Eqs. (5), (6), and (7)), the following equations hold:
\[A+B = 2\mathfrak{C}+2\mathfrak{C}_{1}; \tag{16}\]
\[\mathfrak{K} = H(\mathfrak{C}+\frac{1}{3}\mathfrak{C}_{1}) \text{ and } \mathfrak{K}_{1} = H(\frac{1}{3}\mathfrak{C}+\mathfrak{C}_{1}). \tag{17}\]

\NFolio{S2}{318}\Head{\SecKey{II18-s11}§ 11.}
If we let the bases \(A\) and \(B\), which were assumed to be polygons, become curves, the lateral surface of the solid \(\mathfrak{K}\) becomes an arbitrary curved surface \(\mathfrak{S}\) made of straight lines, that is, a surface generated by the motion of a straight line (\emph{surface réglée}\Qm{64}\Qt{64}{``ruled surface''}); the middle section \(\mathfrak{C}\) then also becomes a curve. But plainly formula (15) above still holds in this case. Thus we have the theorem:

``\Sp{If the bases \(A\), \(B\) of a cylinder-shaped solid \(\mathfrak{K}\) are parallel and bounded by arbitrary curves, and its lateral surface \(\mathfrak{S}\) is any curved surface made of straight lines, then its volume is one sixth of the product of the altitude and the sum of the two bases and four times the middle section.}''

The theorem still holds if only parts of the perimeters of the bases become curves and the rest remain straight lines. The lateral surface \(\mathfrak{S}\) can then consist, correspondingly, of different kinds of parts: general curved surfaces made of straight lines and plane surfaces. Thus the theorem applies to arbitrary curved surfaces made of straight lines, that is, it can be used for their cubature.

The simple hyperboloid (\emph{hyperboloïde à une nappe}\Qm{65}\Qt{65}{``hyperboloid of one sheet''}) gives a simple special case of the preceding theorem. If, for example, two parallel planes cut it in ellipses \(A\), \(B\), then the volume of the solid \(\mathfrak{K}\) bounded by the bases \(A\), \(B\) and the part \(\mathfrak{S}\) of the hyperboloid lying between them is found in the way just described. The middle section \(\mathfrak{C}\) is then also an ellipse, and if we denote the semi-axes of the ellipses \(A\), \(B\), \(\mathfrak{C}\) by \(a\) and \(\alpha\), \(b\) and \(\beta\), \(c\) and \(\gamma\), we have
\[\mathfrak{K} = \frac{\pi}{6}H(a\alpha+b\beta+4c\gamma). \tag{18}\]

Another interesting special case is the following:

If two fixed straight lines \(A\), \(B\) extending without bound are given in space, their perpendicular distance apart \(H\) is equal to \(2h\), and a given line segment equal to \(2a\) is made to move with its endpoints sliding along the fixed lines \(A\), \(B\), then it traces a curved surface made of straight lines, bounding a solid whose volume is
\[\mathfrak{K} = \frac{4}{3}h(a^{2}-h^{2})\pi. \tag{19}\]
This result is remarkable because it is independent of the angle \(\varphi\) that the fixed lines \(A\), \(B\) make with one another in direction; that is, the volume of the solid remains constant, whatever the size of this angle, as long as \(h\) and \(a\) do not change. \NFolio{S2}{319}For the middle section \(\mathfrak{C}\) is here an ellipse whose semi-axes \(\alpha\) and \(\beta\)---if \(a^{2}-h^{2}\) is set equal to \(b^{2}\)---are respectively \(b\cot\frac{1}{2}\varphi\) and \(b\operatorname{tang}\frac{1}{2}\varphi\), so its area, equal to
\[\alpha\beta\pi = b^{2}\pi = (a^{2}-h^{2})\pi,\]
is constant. If, in particular, \(\varphi\) becomes equal to \(90^{0}\), the middle section is a circle.

\Head{\SecKey{II18-s12}§ 12.}
\Name{M. Hirsch}, among others, also treats many of the solids considered above in his ``\emph{Sammlung geometrischer Aufgaben}'' (pt. II, § 101--106; § 155--157; § 180--190). He finds the formulas for the volume by means of trigonometry and projection. The present treatment is unquestionably simpler, more coherent, and more comprehensive; some of the formulas are also more convenient. If we compare his formulas with those given here, we find, for example, the following relations.

For the solid \(K\) considered in \Go{en-II18-s2}{§ 2}, \Name{Hirsch} (p. 204, § 156) finds, if the sides of the bases \(A\) and \(B\) are denoted by \(a\), \(a_1\), \(a_2\), \(\ldots\) and \(b\), \(b_1\), \(b_2\), \(\ldots\), the formula
\[K = \frac{1}{3}H(A+B)+\frac{1}{6}H\Sigma[ab_1\sin(aa_1)], \tag{20}\]
where
\[\begin{aligned} \Sigma[ab_1\sin(aa_1)] = ab_1\sin(aa_1)+ab_2\sin(aa_2)+\cdots+ab_{n-2}\sin(aa_{n-2}) & \\ +a_1b_2\sin(a_1a_2)+\cdots+a_1b_{n-2}\sin(a_1a_{n-2}) & \\ +\ldots & \\ +a_{n-3}b_{n-2}\sin(a_{n-3}a_{n-2}). & \end{aligned}.\]
Comparing this formula with (1) above gives
\[\Sigma[ab_1\sin(aa_1)] = 4C-A-B; \tag{21}\]
or, since by Eq. (5)
\[A+B = 2C+2C_1,\]
it follows that
\[\Sigma[ab_1\sin(aa_1)] = 2C-2C_1; \tag{22}\]
and indeed the expressions on the two sides of this equation are identical when we take into account what was said above (\Go{en-II18-s5}{§ 5}) about the polygons \(C\) and \(C_1\).

For the solid \(\mathfrak{K}\) described in \Go{en-II18-s10}{§ 10}, \Name{Hirsch} (p. 252, § 189) gives the formula
\[\left\{\begin{aligned} \mathfrak{K} &= \frac{1}{2}H(A+B)-\frac{1}{12}H[ab\sin(ab)+bc\sin(bc)+cd\sin(cd)+\cdots+ta\sin(ta)] \\ &= \frac{1}{2}H(A+B)-\frac{1}{12}H\Sigma[ab\sin(ab)], \end{aligned}\right. \tag{23}\]
where \(a\), \(b\), \(c\), \(\ldots\) \(t\) are the projections of the lateral edges of the solid onto the \NFolio{S2}{320}base \(A\). Comparing this formula with Eq. (15) gives
\[\Sigma[ab\sin(ab)] = 4(A+B-2\mathfrak{C}), \tag{24}\]
and by Eq. (16)
\[\Sigma[ab\sin(ab)] = 8\mathfrak{C}_{1}. \tag{25}\]

Or, since both formulas still hold when the skew faces become trapezoids and the solid \(\mathfrak{K}\) thus becomes the polyhedron \(K\), we also have in this case
\[\Sigma[ab\sin(ab)] = 8C_1. \tag{26}\]

\selectlanguage{english}\frenchspacing
\UnitStart{II19}{No. 19}{19. A Problem on the Triangle (1844)}
\Source{\emph{J.~reine angew. Math.} 28 (1844), pp.~375--379}
\PaperTitle{\NFolio{S2}{323}An Elementary Solution of a Problem on the Plane and the Spherical Triangle.}
An elementary problem about the rectilinear triangle, which Professor \Name{Lehmus} sent me in 1840 with the request ``\Sp{to find a purely geometrical solution to it}'' and which I later passed on from time to time to others as an exercise, has lately been discussed publicly and solved in various publications. By mistake, however, the problem was sometimes ascribed to me, and some of the solutions were not as elementary as its author and I had asked for; moreover, the subject was accompanied by remarks that went far beyond the simple intention with which I had mentioned the problem in conversation. This prompts me---to prevent misunderstandings---to publish my own solution now, which I found at the time and sent at once to Mr. \Name{Lehmus}, especially since Mr. \Name{Sturm}, a great authority on geometry who had several solutions from his students and others, thought mine the most elementary. I will also take this occasion to point out why the problem is more cumbersome to solve by calculation than one might expect at first sight; besides, I will state it a little more generally and finally treat the analogous spherical problem.

\ShortRule
\Head{\HeadMark{II19-h4633}{Problem I}Problem I.}
``\Sp{If in a rectilinear triangle the segments of the two straight lines that bisect its angles at the base, taken between the vertices of the triangle and the opposite sides, are equal in length, the question is whether the triangle is then isosceles.}''

Thus if, for example, in the triangle \(ACB\) (Plate XV, \Go{en-fig-II19.1}{Fig. 1}) we have \(\alpha = \alpha_1\) and \(\beta = \beta_1\) for the angles and \(AD = BE\), or \(a = b\), for the straight lines, the question is whether \(AC = BC\), or, what comes to the same thing, whether \(\alpha = \beta\).

\Figs{\OneFig{II19.1}{1}}
Suppose the angles \(\alpha\) and \(\beta\) could be unequal, say \(\alpha > \beta\) (and hence also \(\alpha_1 > \beta_1\)); the impossibility is easily seen as follows.

By hypothesis, the triangles \(ADB\) and \(BEA\) have two pairs of equal sides with the unequal angles \(\alpha\) and \(\beta\) \NFolio{S2}{324}between them. It follows that \(BD > AE\), or \(d > e\), and that angle \(ADB > BEA\) (since \(\alpha_1+\alpha+\beta > \beta_1+\beta+\alpha\)). For a moment let us imagine these triangles placed (to make things easier to see) as in Plate XV, \Go{en-fig-II19.2}{Fig. 2}, on opposite sides of the same base \(c = AB\), with sides equal to those marked by the same letters in \Go{en-fig-II19.1}{Fig. 1} on Plate XV. Since by assumption \(a = b\) (that is, \(AD = BE\), Plate XV, \Go{en-fig-II19.1}{Fig. 1}), if we draw the straight line \(DE\), we have angle \(n = m\), and therefore, since angle \(D > E\) (that is, angle \(ADB > BEA\), Plate XV, \Go{en-fig-II19.1}{Fig. 1}), also angle \(x > y\). It follows that \(e > d\), which contradicts the earlier inequality \(d > e\). Thus \(\alpha\) and \(\beta\) cannot be unequal, and consequently the given triangle \(ACB\) must be isosceles.

\Figs{\OneFig{II19.2}{2}}
This is my first solution to the problem, the one I mentioned above. The difficulty the problem presents when treated another way may come from the fact that one of the assumptions is not as definite as one might readily think at first sight. For when we say ``\Sp{the angles at the base are bisected,}'' this can apply to the \Sp{interior} as well as to the \Sp{exterior} angles at the base. This gives essentially three different cases: if we denote the rays that bisect the interior angles, extended to the opposite sides, by \(a\) and \(b\), and those that bisect the exterior angles by \(a_1\) and \(b_1\), then we may assume either
\[a = b, \tag{1}\]
or
\[a_1 = b_1, \tag{2}\]
or
\[\left\{\begin{aligned} & a = b_1, \\ \text{or } & \\ & a_1 = b \end{aligned}\right.. \tag{3}\]
In the first case (1), by the proof above, the triangle is always isosceles. In the second case (2) we must distinguish further whether \(\alpha\)) both rays \(a_1\), \(b_1\) meet the extended opposite sides beyond the apex \(C\), or both meet them below the base \(AB\), or whether \(\beta\)) one meets the opposite side beyond the apex and the other meets it below the base. Under condition (\(\alpha\)) the triangle is isosceles, but not under (\(\beta\)). Finally, in the third case (3) the triangle is not in general isosceles (though it does seem possible that it may be isosceles in a very special case, in which it is then a triangle of quite definite shape, that is, with definite angles).

Since the problem, when approached by calculation, tacitly includes all these cases \NFolio{S2}{325}at once, one can see why the calculation, unless handled skillfully, must lead to equations of higher degree.

For the case (\(\alpha\)) just mentioned, on the condition that both rays \(a_1\), \(b_1\) meet the opposite sides beyond the apex \(C\), the proof is almost the same as the one above.

For suppose \(\alpha_1 > \beta_1\) (Plate XV, \Go{en-fig-II19.3}{Fig. 3}). Then \(p+\beta > q+\alpha\), and hence \(AE > BD\) (as sides of the triangles \(AEB\) and \(BDA\)) and \(y > x\) (as angles of the triangles \(BCE\) and \(ACD\), which have equal angles at \(C\) and in which \(\alpha > \beta\)). If we move the triangle \(AEB\) into the position \(BE_1A\), so that \(BE_1 = AE\), \(q_1 = q\), \(y_1 = y\), \(b_0 = b_1 = a_1\), etc., and draw the line \(DE_1\), then \(n = m\) and \(y_1 > x\), so \(m+y_1 > n+x\), and consequently \(BD > BE_1\), or \(BD > AE\). This contradicts the earlier inequality \(AE > BD\); we conclude that \(\alpha_1 = \beta_1\) and thus that the triangle \(ACB\) must be isosceles\Fn{One could also reason as follows. If \(\alpha_1 > \beta_1\), we would also have, as above, \(y > x\) and \(p > q\), and therefore \(AC > BC\). On the other hand, since the triangles \(ACD\) and \(BCE\), by virtue of their equal angles at \(C\) and their equal sides \(AD = BE\), are inscribed in equal circles, and since \(y > x\), we would also have to have \(BC > AC\), a contradiction. Hence \(\alpha_1 = \beta_1\) and consequently \(AC = BC\). --- Since this proof relies on the circle, it is not as elementary as the one above.}.

\Figs{\OneFig{II19.3}{3}}
If, on the other hand, both rays \(a_1\), \(b_1\) meet the opposite sides below the base, as in \Go{en-fig-II19.4}{Fig. 4} on Plate XV, the proof does not seem to go through in the same way. I have devised the following, less simple proof for this case.

\Figs{\OneFig{II19.4}{4}}
If \(\alpha\) and \(\beta\) could be unequal, say \(\alpha > \beta\), then \(BF > AF\) and hence \(FD > FE\). Take \(FG = FA\) and \(FH = FE\); then \(GB = HD\) (since by hypothesis \(AD = BE\), or \(a_1 = b_1\)). Further, the triangles \(HFG\) and \(EFA\) are congruent, so \(\alpha_2 = \alpha_1 = \alpha\), and thus \(\alpha_2 > \beta_1\). Consequently the straight line \(GH\) must meet the side \(CB\) beyond \(D\), say at \(K\), and at an angle \(\gamma\) which, as is easy to see, equals \(2\varepsilon\). Now from the triangle \(DAC\) we have angle \(\alpha_1 = C+D\), so \(\alpha > D\) (since \(\alpha = \alpha_1\)), and hence \(BD > BA\). If we take \(BL = BA\), the triangles \(BAG\) and \(BLG\) are congruent, so \(\varepsilon_1 = \varepsilon\). But as an exterior angle of the triangle \(GLK\), \(\varepsilon_1 > \gamma\), so also \(\varepsilon > \gamma\), contrary to what we had before, \(\gamma = 2\varepsilon\). Consequently \(\alpha\) and \(\beta\) cannot be unequal; that is, the triangle \(ACB\) must be isosceles\Fn{The earlier case (1) can be proved in much the same way.}.

The problem above (I) can also be stated a little more generally and still be solved just as easily, as follows.

\Head{\HeadMark{II19-h4645}{Problem II}Problem II.}
``\Sp{If the angles at the base of a triangle are divided in the same ratio, so that \(\alpha:\alpha_1 = \beta:\beta_1\), and} \NFolio{S2}{326}\Sp{if the dividing lines \(AD\) and \(BE\), extended to the opposite sides, are equal in length, the question is whether the triangle is then isosceles.}''

In the cases shown in Figs. 1 and 3 on Plate XV, one can show much as before that the triangle must be isosceles under the present conditions as well.

For the spherical triangle, the two corresponding problems can be treated in part in almost the same elementary way.

\Head{\HeadMark{II19-h4649}{Problem III}Problem III.}
``\Sp{If the two great-circle arcs that bisect the angles at the base of a spherical triangle are equal in length when measured from the vertices to the opposite sides, the question is whether the triangle is then isosceles.}''

Let the triangle \(ACB\) (Plate XV, \Go{en-fig-II19.5}{Fig. 5}) have angles \(\alpha = \alpha_1\), \(\beta = \beta_1\), and great-circle arcs \(AD = BE\). If \(\alpha\) and \(\beta\) could be unequal, say \(\alpha > \beta\), then \(BF > AF\), and hence \(FD > FE\). Take \(FH = FA\) and \(FG = FE\); then the triangles \(AFE\) and \(HFG\) are symmetrically congruent, so angle \(x_1 = x\) and \(\alpha_2 = \alpha_1\). Since the triangle \(BFD\) obviously has greater area than the triangle \(HFG\), its angle sum must also be greater. They have the angle at \(F\) in common, and of the remaining angles, \(\alpha_2 > \beta_1\) (since \(\alpha_2 = \alpha_1 > \beta_1\)), so angle \(y > x_1\), and therefore also \(y > x\). Further, since the triangles \(BAD\) and \(ABE\) have two pairs of equal sides with the unequal angles \(\alpha > \beta\) between them, we have \(d > e\) for the sides (that is, \(BD > AE\)). Now imagine the triangle \(ABE\) in the position \(BAE_1\), where angle \(x_2 = x\), \(\gamma = \alpha+\alpha_1\), side \(e_1 = e\) (\(BE_1 = AE\)), etc. Then---provided the angle \(DBE_1 = \gamma+\beta+\beta_1 < \pi\), that is, provided the sum of the angles at the base \(AB\) in the given triangle \(ACB\) is less than two right angles---the great-circle arc \(DE_1\) will lead, in exactly the same way as above in \Go{en-fig-II19.2}{Fig. 2} on Plate XV, to the contradiction that \(e_1 > d\), and hence \(e > d\). We then conclude that \(\alpha\) and \(\beta\) are equal, and from this that \(AC\) and \(BC\) are equal.

\Figs{\OneFig{II19.5}{5}}
For the other, more general problem, in which the angles at the base are divided in the same arbitrary ratio instead of being bisected, it follows in the same way that the triangle must be isosceles if the sum of the two angles at the base is less than two right angles.

If, on the other hand, the sum of the angles at the base is greater than two right angles, the proof no longer works for either problem. --- I will content myself with pointing this out and leave it to those who enjoy such problems to find the complete solution, as elementary as possible.

\selectlanguage{english}\frenchspacing
\UnitStart{II20}{No. 20}{20. Inscribed and Circumscribed Conics (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~97--106; \emph{Giornale arcadico di Roma} 99, pp.~147--161}
\PaperTitle{\NFolio{S2}{329}Theorems on Inscribed and Circumscribed Conics}
\Head{I.}
An arbitrary point \(P\) (Plate XVI, \Go{en-fig-II20.1}{Fig. 1}), taken in the plane of a given triangle \(ABC\), can always be taken as the center of a conic section that touches the sides of the triangle. The following criterion shows what kind of conic section it is. Imagine a second triangle \(A'B'C'\) whose vertices are the midpoints of the sides of the first triangle \(ABC\). The sides of the new triangle \(A'B'C'\), extended to infinity, divide the whole plane into seven parts: that is, the finite region of the triangle \(A'B'C'\) itself, the three regions in the angles vertically opposite its interior angles, and finally the three outer regions adjoining its sides. The conic section will be an ellipse if its center \(P\) lies in one of the first four regions, and a hyperbola if \(P\) lies in one of the three remaining regions. When the point \(P\) is on one of the three sides of the triangle \(A'B'C'\) itself, or on its extension, the conic section reaches the limit at which it shrinks to a straight line, and it can be counted as an ellipse or a hyperbola, whichever one pleases. As the point \(P\) recedes to infinity, the conic section becomes a parabola.

\Figs{\OneFig{II20.1}{1}}
When the conic section is an ellipse, its area \(E\) can always be found easily from the given position of its center \(P\). Indeed, if \(\alpha'\), \(\beta'\), \(\gamma'\) denote the perpendiculars dropped from \(P\) to the sides of the second triangle \(A'B'C'\), and \(r\) is the radius of the circle circumscribed about the first triangle \(ABC\), we always have
\[E^{2} = 4\pi^{2}r\alpha'\beta'\gamma'.\]
For the hyperbola, the same equation holds provided the quantity \(E\) means the area of the ellipse with the same principal axes as the hyperbola.

\Head{II.}
The point \(P\) is always also the center of another conic section circumscribed about the same given triangle \(ABC\), and here we have the \NFolio{S2}{330}remarkable correspondence that this conic is of the same kind as the inscribed one; and when, in the limiting cases, the inscribed one reduces to a straight line, the circumscribed one resolves into a pair of parallel lines.

There is also an interesting formula for the area of the circumscribed ellipse. Indeed, if \(\alpha\), \(\beta\), \(\gamma\) denote the three perpendiculars dropped from \(P\) to the sides of the triangle \(ABC\), and \(F\) is the area of the ellipse, we always have
\[F^{2} = \pi^{2}r\frac{\alpha^{2}\beta^{2}\gamma^{2}}{\alpha'\beta'\gamma'}.\]
For the hyperbola, the preceding remark applies.

Propositions (I) and (II) give the following corollary. If \(E'\), \(F'\) denote the areas of two new ellipses with the same center \(P\), one inscribed in the second triangle \(A'B'C'\) and the other circumscribed about it, we always have
\[E^{2} = 4E'F'.\]
From the preceding theorems we can also deduce the following.

\Head{III.}
Let us consider the conic inscribed in the triangle \(ABC\) and the one circumscribed about it, with their common center at the arbitrary point \(P\). By Mr. \Name{Poncelet}'s beautiful theorem, there are innumerable other triangles, each with one of these same conics inscribed in it and the other circumscribed about it. Through the vertices of the triangle \(ABC\) draw three lines parallel to the opposite sides: this gives a new triangle similar to the triangle \(ABC\), with its sides bisected by the vertices of the triangle \(ABC\). By repeating the same construction on every triangle in which one of the two conics is inscribed and about which the other is circumscribed, we get a series of new triangles with this remarkable property: the conics inscribed in them with the same center \(P\) will all have the same area.

\Head{IV.}
The auxiliary triangle \(A'B'C'\) makes it easy to determine the points of contact of the three sides of the triangle \(ABC\) with the conic section centered at \(P\). Indeed, suppose the vertices \(A'\), \(B'\), \(C'\) are the midpoints of the sides \(BC\), \(CA\), \(AB\) in that order, and let \(\alpha\) be the intersection of the two lines \(PA'\) and \(B'C'\). Draw the line \(A\alpha\); it will cut the side \(BC\) at the point where that side touches the conic section. By reversing this construction, we find the center of the conic section when two of the three points of contact are given; this always tells us the position of the third, since the three lines drawn to the points of contact from the opposite vertices \(A\), \(B\), \(C\) all meet at one point.

For the conic section circumscribed about the given triangle \(ABC\), the analogous problem would be to determine its tangents at the vertices \(A\), \(B\), \(C\), given \NFolio{S2}{331}its center \(P\). This problem too can be solved using the auxiliary triangle \(A'B'C'\), but in a slightly more complicated way.

\Head{V.}
The locus of the centers of all conics of equal area inscribed in the same given triangle \(ABC\) is a curve of the third degree whose asymptotes are the sides of the second triangle \(A'B'C'\) defined above, and whose points of contact with them at infinity are at the same time points of inflection\Fn{If a curve has an asymptote such that the point of contact at infinity is also a point of inflection, then the two branches of the curve that the asymptote approaches in its opposite directions lie on the same side of the asymptote. When the contact at infinity is ordinary contact, the two branches lie on opposite sides of the asymptote. These two branches can always be taken to form a continuous whole by passing through infinity, as one sees in \Sp{polar} projection when the pole, or \Sp{point of view}, is changed so that the projection of the contact falls at an infinite distance.}. For the ellipse, this curve can take different forms. That is, besides the three infinite branches in the outer regions (which form a continuous stretch by passing through infinity), the curve contains in the inner region an isolated oval, an isolated point (the common center of gravity of the two triangles \(ABC\), \(A'B'C'\)), or nothing else real, according as the given area of the ellipse is less than, equal to, or greater than the area of the triangle \(ABC\) multiplied by \(\frac{1}{3\sqrt{3}}\pi\).

\Head{VI.}
The locus of the centers of all conic sections of given area circumscribed about the same given triangle \(ABC\) is a curve of the sixth degree. It has double points at the midpoints \(A'\), \(B'\), \(C'\) of the sides of the triangle, and has double contact with the sides themselves at their points at infinity\Fn{A curve is said to have \Sp{double contact} with a straight line at the points \Sp{at infinity} when that line is at once an asymptote of four branches of the curve, in opposite directions and on both sides of the line. In polar projection these four branches become two branches that touch each other, and the asymptote becomes their common tangent.}. For the ellipse, this contact turns out to be imaginary; and if the area stays below a certain amount, the double points are all isolated points and the curve lies entirely within the triangle \(A'B'C'\). If the area of the ellipse is exactly equal to this amount (which is the area of the triangle \(ABC\) multiplied by \(\pi\)), the three points \(A'\), \(B'\), \(C'\) become cusps. If the given area is greater than that amount, the curve of centers does not stay inside the triangle \(A'B'C'\) alone, but leaves it at the points \(A'\), \(B'\), \(C'\) and passes \NFolio{S2}{332}into the outer regions, where it forms three loops. \Go{en-fig-II20.1}{Figures 1}, \Go{en-fig-II20.2}{2}, and \Go{en-fig-II20.3}{3} of the accompanying Plate XVI show the shape of the curve: the first in the case of the hyperbola, the second and third in the cases of the ellipse when the curve stays entirely within the triangle \(A'B'C'\) and when it extends into the outer regions. We see that in the case of the ellipse the curve always forms a single stretch, and that even in the case of the hyperbola the six infinite branches of the curve must be taken to form a continuous stretch by passing through infinity. Indeed, in the figure shown, let \(abcdef\) and \(a'b'c'd'e'f'\) be points of the curve at infinity: the points \(a\) and \(a'\), \(b\) and \(b'\), etc., must be taken to coincide. Then you can walk along one branch of the curve from the point \(a\) to the point \(b'\), which coincides with \(b\); from the point \(b\), along another branch, to the point \(c'\), which coincides with \(c\); and so on. Finally you will return from the point \(f\) to the point \(a'\), which coincides with the starting point \(a\).

\Figs{\OneFig{II20.2}{2}\FigGap \OneFig{II20.3}{3}}
\Head{VII.}
Given a complete quadrilateral\Fn{Given four lines \(R\), \(R_1\), \(R_2\), \(R_3\), let \(A\) and \(A_1\) be the points of intersection of the pairs \(RR_1\) and \(R_2R_3\); \(B\) and \(B_1\), those of the pairs \(RR_2\) and \(R_3R_1\); \(C\) and \(C_1\), those of the pairs \(RR_3\) and \(R_1R_2\). The lines \(AA_1\), \(BB_1\), \(CC_1\) are called the three diagonals of the quadrilateral formed by the four lines \(R\), \(R_1\), \(R_2\), \(R_3\), which \Name{Carnot} calls a \Sp{complete quadrilateral}.} formed by the three sides of the triangle \(ABC\) and a fourth line \(Q\), we know that the midpoints \(a\), \(b\), \(c\) of its three diagonals lie on one and the same line \(R\); and that a conic cannot touch the four sides of the quadrilateral without having its center on this line \(R\), nor can it have its center on this line \(R\) and touch three of the four sides without touching the fourth as well. Moreover, we can see by looking at the figure that the sides \(B'C'\), \(C'A'\), \(A'B'\) of the auxiliary triangle \(A'B'C'\), whose vertices are the midpoints of the sides of the triangle \(ABC\), pass through the points \(a\), \(b\), \(c\) of the line \(R\); and that, by the principle of symmetry, all the sides of the auxiliary triangles similarly inscribed in the three other triangles formed by taking any three of the four sides of the quadrilateral also meet the line \(R\) at the same points \(a\), \(b\), \(c\).

With this in mind, let \(L\), \(M\), \(N\) denote the angles that \(R\) makes with the three sides \(B'C'\), \(C'A'\), \(A'B'\), or with their parallels \(BC\), \(CA\), \(AB\). The three perpendiculars dropped from \(P\) to \(B'C'\), \(C'A'\), \(A'B'\) will then be
\[\alpha' = Pa\cdot \operatorname{sen}L, \quad \beta' = Pb\cdot \operatorname{sen}M, \quad \gamma' = Pc\cdot \operatorname{sen}N.\]
Thus, if \(E\) is, as before, the area of the conic section, by N\(^{\text{o}}\) I we have
\[\frac{E^{2}}{4\pi^{2}\cdot Pa\cdot Pb\cdot Pc} = r\operatorname{sen}L\operatorname{sen}M\operatorname{sen}N,\]
where \(r\) is the radius of the circle circumscribed about the triangle \(ABC\). But the quantity on the left of this equation remains the same for \NFolio{S2}{333}each of the four triangles formed by the sides of the quadrilateral; so the value of the quantity
\[r\operatorname{sen}L\operatorname{sen}M\operatorname{sen}N\]
will not change if, instead of the triangle \(ABC\), we take one of the three remaining triangles. Hence the following proposition:

``In a given complete quadrilateral, let the line \(R\) through the midpoints of the three diagonals make angles \(a\), \(a_1\), \(a_2\), \(a_3\) with the sides \(A\), \(A_1\), \(A_2\), \(A_3\) of the quadrilateral, and let \(r\), \(r_1\), \(r_2\), \(r_3\) be the radii of the circles circumscribed about the four triangles (\(A_1A_2A_3\)), (\(A_2A_3A\)), (\(A_3AA_1\)), (\(AA_1A_2\)) formed by the sides of the quadrilateral. Then we have
\[\frac{r}{\operatorname{sen}a} = \frac{r_1}{\operatorname{sen}a_1} = \frac{r_2}{\operatorname{sen}a_2} = \frac{r_3}{\operatorname{sen}a_3}.\text{“}.\]
''

\Head{\HeadMark{II20-h4674}{VIII}VIII.}
Now suppose that an arbitrary line \(R\) crosses the sides \(B'C'\), \(C'A'\), \(A'B'\) of the auxiliary triangle \(A'B'C'\) at the points \(a\), \(b\), \(c\), and let us call the regions of the plane \Sp{elliptic} or \Sp{hyperbolic} according as, by N\(^{\text{o}}\) I, they contain the centers of ellipses or hyperbolas inscribed in the given triangle \(ABC\). Since the line \(R\) is not parallel to any side of the triangle \(A'B'C'\), its two ends, extended to infinity, will always lie one in a hyperbolic region and the other in an elliptic region. Let the center \(P\) move along the line \(R\), always in the same direction, starting from the far end at infinity in the hyperbolic region, where it corresponds to an infinite hyperbola, that is, a parabola. The area of the hyperbola, in the sense explained above (N\(^{\text{o}}\) I), decreases steadily until the center \(P\) first meets a side of the triangle \(A'B'C'\). This will happen at one of the three points \(a\), \(b\), \(c\): let it be at the point \(a\). From there the center \(P\) enters an elliptic region and travels through it until it meets a second side: let this happen at the point \(b\). Then the center \(P\) reenters a hyperbolic region and moves on until it meets the third side at the point \(c\). Finally the center \(P\) comes out into an elliptic region, and the area of the ellipse grows steadily from zero to infinity, where the ellipse changes back into the same parabola as at the start. While the center \(P\) travels from \(a\) to \(b\), the conic section is an ellipse whose area vanishes at those two points: the area must therefore have a maximum when its center \(P\) is at a point \(e\) between \(a\) and \(b\). While the center \(P\) moves from \(b\) to \(c\), the conic section is a hyperbola whose area vanishes at those two points: there must therefore be a position of the center \(P\) at a point \(h\) between \(b\) and \(c\) where the hyperbolic area is a maximum. These two maxima will be the only ones, and the positions of the points \(e\), \(h\) can be found as follows. Their midpoint \(m\) is the center of gravity \NFolio{S2}{334}of the three points \(a\), \(b\), \(c\), and their distance from it is
\[em = mh = \sqrt{\frac{ma^{2}+mb^{2}+mc^{2}}{6}}.\]
The preceding theorem gives the solution to the famous problem of finding the conic section inscribed in a given quadrilateral that has a maximum area, a problem that has occupied the most illustrious mathematicians, an \Name{Euler}, a \Name{Gauss}, and others. We need only take the line \(R\) to be the one in N\(^{\text{o}}\) VII above, that is, the line through the midpoints \(a\), \(b\), \(c\) of the three diagonals of the given quadrilateral. We find in this way that among the conic sections inscribed in the given quadrilateral there are two with a maximum area, one an ellipse and the other a hyperbola; that the midpoint \(m\) of their centers is the center of gravity of the midpoints of the three diagonals of the given quadrilateral, or of the six points at which the sides of the quadrilateral meet; and finally that the distance from each of the two centers to the point \(m\) equals the quantity
\[\sqrt{\frac{ma^{2}+mb^{2}+mc^{2}}{6}}.\]

\Head{IX.}
The centers of all conic sections circumscribed about the quadrangle\Fn{In a \Sp{complete quadrangle} \(ABCD\) we consider the six lines
\[AD, \quad BD, \quad CD, \quad BC, \quad CA, \quad AB\]
that join the four vertices \(A\), \(B\), \(C\), \(D\) in pairs, and also the intersections \(A_1\), \(B_1\), \(C_1\) of the three pairs of opposite sides
\[AD \text{ e } BC, \quad BD \text{ e } CA, \quad CD \text{ e } AB,\]
just as in the \Sp{complete quadrilateral} we consider the six intersections of the four sides and the three diagonals.} \(ABCD\) lie on another conic section \(S\) which passes through the midpoints of all six sides and also through the intersections \(A_1\), \(B_1\), \(C_1\) of the three pairs of opposite sides; nor can a conic have its center on \(S\) and pass through three of the four vertices \(A\), \(B\), \(C\), \(D\) without also passing through the fourth. With this theorem, the other famous problem, to find the conic of least area among all the conics circumscribed about a given quadrangle \(ABCD\), reduces to the following: find the conic of least area among all the conics circumscribed about the triangle \(ABC\) whose centers lie on the conic \(S\) just defined, which passes through the midpoints of the sides of the triangle \(ABC\), or in other words through the vertices of the auxiliary triangle \(A'B'C'\). To the problem in this form we can apply the expression given in N\(^{\text{o}}\) II for the area of the conic section circumscribed about the triangle \(ABC\).

\Head{X.}
The conic \(S\) has many remarkable properties. The asymptotes of each hyperbola circumscribed about the quadrangle are parallel to a pair of \NFolio{S2}{335}conjugate diameters of the conic \(S\). The center of \(S\) is the center of gravity of the vertices of the quadrangle \(ABCD\). In each of the four triangles determined by taking the vertices of the quadrangle three at a time, four conics can be inscribed that are similar to \(S\) and similarly situated with it; and all sixteen of these conics touch the same \(S\). Form the product of the areas of the four conics inscribed in each of these four triangles. Of the four products, either one will equal the sum of the other three, or the sum of two will equal the sum of the other two. If the conic \(S\) is an ellipse and we turn it into a circle by parallel projection, the quadrangle in the projection is such that each of its four vertices is the point where the \Sp{altitudes} of the triangle determined by the other three vertices meet\Fn{The vertices of the triangle and the intersection of its three \Sp{altitudes} (that is, the three perpendiculars dropped from the vertices to the opposite sides) always form a system of four points, each of which is the intersection of the three altitudes of the triangle determined by the other three. A familiar property of these triangles is that the four circles circumscribed about them are equal in size.}. By this observation, the various properties of the conic \(S\) set out above become other properties of great importance for the geometry of the rectilinear triangle, which I have dealt with in the book ``\emph{Die geometrischen Constructionen, ausgeführt mittelst der geraden Linie und Eines festen Kreises}, Berlin 1833 bei Dümmler.''\Qm{66}\Qt{66}{``Geometric Constructions Carried Out by Means of the Straight Line and One Fixed Circle, Berlin 1833, published by Dümmler.''}\Fn{Cf. Volume I, \Go{en-f-S2-461}{p. 461} of this edition.} (\emph{Geometric Constructions Carried Out by Means of the Straight Line and a Single Fixed Circle}, Berlin 1833, published by Dümmler.) For elementary geometric constructions, this book is the supplement to \Name{Mascheroni}'s ingenious geometry of the compass.

\Head{XI.}
By polar projection and the principle of reciprocal polars, we can deduce from the preceding propositions others concerning conics inscribed in a quadrilateral or circumscribed about a quadrangle. I will mention the following.

\(a\)) From the six vertices of a quadrilateral draw as many lines parallel to a given direction: three lines will thus pass through each vertex of the quadrilateral, two sides of the quadrilateral and the line parallel to the given direction. Let us draw the \Sp{fourth harmonic}, conjugate to this last line. This gives us six new lines that touch one and the same conic \(C\), and this conic is also touched by the three diagonals of the quadrilateral. Let \(t\) and \(t_1\) be two tangents to the conic \(C\) parallel to the given direction. Four conics touching the lines \(t\) and \(t_1\) can be circumscribed about each of the four triangles formed by the sides of the quadrilateral, and all sixteen of these conics will touch the same conic \(C\)\Fn{One can always draw four conics that pass through three given points and touch two given lines.}. I also observe \NFolio{S2}{336}that when we change the given direction, all the conics \(C\) corresponding to the different directions touch one and the same line.

\(b\)) Once a conic is inscribed in the three diagonals of a complete quadrilateral, we have three tangents to the conic that pass through the six intersections of the sides of the quadrilateral. From each of these six points draw the other tangent to the same conic, and then another line which, as the conjugate of this tangent, forms a \Sp{harmonic pencil} with the two sides through the same point. All six fourth harmonics drawn in this way meet at one and the same point.

\(c\)) Given a quadrangle \(ABCD\), let \(A_1\), \(B_1\), \(C_1\) be the intersections of \(AD\) and \(BC\), of \(BD\) and \(CA\), and of \(CD\) and \(AB\). Any conic \(S\) circumscribed about the triangle \(A_1B_1C_1\) will, at the points \(A_1\), \(B_1\), \(C_1\), have an intersection with each of the six sides \(AD\), \(BD\), \(CD\), \(BC\), \(CA\), \(AB\): the same conic will therefore also have another intersection with each of these six sides. On each side let us find a point that is the \Sp{fourth harmonic} to this intersection with respect to the endpoints of the side: these six fourth harmonics will lie on one and the same line \(L\). The poles of \(L\) with respect to all conics circumscribed about the quadrangle \(ABCD\) lie on the conic \(S\).

In each of the four triangles \(ABC\), \(ABD\), \(BCD\), \(CAD\), four conics can be inscribed that have the line \(L\) as a common secant with \(S\) (\Sp{real} or, in \Name{Poncelet}'s terminology, \Sp{ideal}), and all sixteen of these conics are touched by the same conic \(S\). Since innumerable conics \(S\) can be circumscribed about the triangle \(A_1B_1C_1\), a definite position of the line \(L\) will correspond to each. When the conics \(S\) are required to pass through a fourth specified point \(Q\), the line \(L\) will turn about another fixed point \(Q'\).

\Head{XII.}
Given a complete quadrilateral circumscribed about a circle, form the triangle from its three diagonals: the common point of intersection of the three altitudes of the triangle coincides with the center of the circle.

\Head{\HeadMark{II20-h4688}{XIII}XIII.}
With the focus \(E\) of a conic as center, draw a circle with radius equal to the principal axis of the conic: innumerable triangles \(ABC\) can be inscribed in this circle so that they are at the same time circumscribed about the conic. The altitudes of each of these triangles meet at the other focus \(D\). Consider one of them, \(ABC\). Let us inscribe four circles in each of the four triangles \(ABC\), \(ABD\), \(BCD\), \(CAD\): these sixteen circles will always touch another circle whose diameter is the major axis of the conic.

\NFolio{S2}{337}\Head{XIV.}
Under the same assumptions as in the preceding N\(^{\text{o}}\), let \(a\), \(b\), \(c\) be the feet of the altitudes of the triangle \(ABC\), and imagine the four circles inscribed in the triangle \(abc\): their centers will be the points \(A\), \(B\), \(C\), \(D\), and the circle with center \(D\) will be constant in size and will therefore touch the sides of the whole family of triangles \(abc\). The preceding four circles are touched by another circle that passes through the midpoints of the sides and the feet of the altitudes of the triangle \(abc\); this circle too will be constant in size, and so the locus of its center will also be a circle with center \(D\).

\Head{XV.}
I will take this occasion to give another theorem as well.

Let the vertex \(A\) of a cone \(K\) of the second degree lie on a surface \(S\) of the same degree: the two surfaces will have a curve \(L\) as their common intersection. Take any point \(P\) on the surface \(S\). It has a corresponding polar plane with respect to the cone \(K\); this plane generally cuts the surface \(S\) in a conic \(L'\), which in general will have two intersections \(B\) and \(C\) with the curve \(L\). At these points \(B\) and \(C\) draw the tangents to the conic \(L'\), which meet at a point \(P'\). Then, however the point \(P\) moves on the surface \(S\), the line \(PP'\) will always pass through one and the same fixed point \(A'\).

\selectlanguage{english}\frenchspacing
\UnitStart{II21}{No. 21}{21. Radii of Curvature of Conic Sections (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~271--272}
\PaperTitle{\NFolio{S2}{341}On a Property of the Radii of Curvature of Conic Sections.}
\SecKey{II21-s1}1. For the property I am about to present, it is useful to state the following familiar proposition in a little more detail:

``The locus of the vertices of all right angles circumscribed about a given conic section is a circle \(K\) concentric with it; the square of its radius \(r\) equals the sum of the squares of the semi-axes \(a\) and \(b\) of the conic section, so \(r^{2} = a^{2}\pm b^{2}\).''

For the different conic sections, the following points about this locus circle \(K\) should be noted:

\(a\). For the ellipse its radius \(r\) equals the chord joining the vertices of the axes, so \(r^{2} = a^{2}+b^{2}\). If the ellipse becomes a circle, so that \(a = b\), then \(r^{2} = 2a^{2}\).

\(b\). Of two conjugate hyperbolas \(H_1\) and \(H_2\), right angles can be circumscribed only about the one, \(H_1\), that has the larger real axis \(2a\), or that lies in the acute angle between the asymptotes, and not about the other, \(H_2\). So only the former has a \Sp{real} locus circle \(K\), for which \(r^{2} = a^{2}-b^{2}\). If in particular the hyperbolas are \Sp{equilateral}, then \(r = 0\), that is, the locus circle \(K\) reduces to its center; the asymptotes are then the only pair of mutually perpendicular (real) tangents, and this pair belongs to both hyperbolas at once.

\(c\). For the parabola, the locus circle \(K\) becomes a straight line, namely the directrix.

\SecKey{II21-s2}2. The radii of curvature of conic sections are related to this locus circle as follows:

``\Sp{If each radius of curvature of a given conic section is extended in the opposite direction by its own length, and circles \(K_1\) are drawn with these extensions as diameters, then all these circles intersect that locus circle \(K\) at right angles.}'' And conversely:

\NFolio{S2}{342}``\Sp{If we draw a circle \(K_1\) that touches the given conic section at any point \(A\) and also intersects its locus circle \(K\) at right angles, its diameter always equals the radius of curvature of the conic section at the point \(A\) in question. If the diameter of the circle \(K_1\) that passes through \(A\) is extended beyond \(A\) by its own length, we have the radius of curvature in magnitude and position.}''

These propositions also hold for the second hyperbola \(H_2\) mentioned above (the one that lies in the obtuse angle between the asymptotes (1, b)), if we use for it the locus circle \(K\) of the first hyperbola \(H_1\), conjugate to it, but with the changed condition that each circle \(K_1\) cuts this circle \(K\) along a \Sp{diameter} (instead of at right angles).

For the equilateral hyperbola, all the circles \(K_1\) pass through its center, and for the parabola the centers of all the circles \(K_1\) lie on its directrix.

So if we want to find the radius of curvature at a given point \(A\) of a conic section, we need only construct the diameter through \(A\) of the corresponding circle \(K_1\); this is very simple to do, as follows:

``\Sp{At \(A\) draw the normal \(AB\) to the conic section and construct the harmonic (polar) \(\alpha\) of the point \(A\) with respect to the locus circle \(K\)}\Fn{Draw any two chords \(CD\) and \(C_1D_1\) in the circle \(K\) through the point \(A\). Then draw the chords \(CC_1\) and \(DD_1\), which intersect at \(P\), and the chords \(CD_1\) and \(DC_1\), which intersect at \(Q\). As is well known, the straight line \(PQ\) is the harmonic \(\alpha\) of the point \(A\) with respect to the circle \(K\).}; \Sp{let it meet the normal at \(B\). Then \(AB\) is a diameter of the corresponding circle \(K_1\) and hence equals the required radius of curvature.}''

For the hyperbola \(H_2\) we must again use the locus circle of \(H_1\), but in place of \(\alpha\) we must take another straight line \(\beta\), parallel to \(\alpha\) and so placed that the center of \(K\), or of \(H_2\), is equally distant from \(\alpha\) and \(\beta\). This line then gives the point \(B\) on the normal. For the equilateral hyperbola in particular we must draw, from its center \(M\), the perpendicular to the radius vector \(MA\); this is the harmonic \(\alpha\) in this case, and it meets the normal at \(B\). For the parabola the center of the circle \(K_1\) lies on the directrix, which determines the diameter \(AB\) at once. This gives the familiar proposition that the radius of curvature is twice the length of the segment of the normal up to the directrix.

Berlin, March 1845.

\selectlanguage{english}\frenchspacing
\UnitStart{II22}{No. 22}{22. Theorems and Problems (1846, a) (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~273--276}
\PaperTitle{\NFolio{S2}{345}Theorems and Problems.}
\SecKey{II22-s1}1. Let \(ABC\) be an arbitrary triangle, let \(H\) be the intersection of its three altitudes, and let \(a\), \(b\), \(c\) be the midpoints of the sides opposite the vertices \(A\), \(B\), \(C\). If we draw any circle about \(H\) that intersects the sides \(ab\), \(ac\), \(bc\) of the triangle \(abc\) at the points \(C_1\), \(B_1\), \(A_1\), respectively, then we always have
\[AA_1 = BB_1 = CC_1.\]

\SecKey{II22-s2}2. ``\Sp{Let a triangle and a conic section be given in a plane. If the triangle remains fixed, the conic section can in general be inscribed in it in 6 different ways; the 6 positions of its center lie on a circle whose center is a certain distinguished point of the triangle, which therefore always remains the same even if the conic section changes in shape and size.}'' And conversely: ``\Sp{If the conic section remains fixed, the triangle can be circumscribed about it in 6 different positions, and then that same distinguished point of the triangle is equally distant from the center of the conic section in all 6 positions.}'' Or:

``\Sp{Among the infinite number of conic sections that can be inscribed in a given triangle, the equal (congruent) ones always come in groups of just 6; the centers of each group of 6 equal conic sections lie on a circle, and all these circles have a distinguished point of the triangle as their common center.}'' --- ``\Sp{Likewise, among the infinite family of triangles that can be circumscribed about a given conic section, the congruent ones always come in groups of just 6, and the aforementioned distinguished points of each group of 6 equal triangles always lie on a circle concentric with the conic section.}''

\NFolio{S2}{346}``\Sp{The centers of all similar conic sections inscribed in a given triangle lie on a curve of the fourth order; among such conic sections the equal ones always come in groups of just 6,}'' etc.

\SecKey{II22-s3}3. ``Let any conic section be inscribed in an arbitrary quadrilateral. From each vertex draw two rays to the points of contact on the two opposite sides; the 8 rays thus drawn are always touched by another conic section.'' Or more fully:

``Given four arbitrary tangents to a conic section, if from the point of intersection of any two we draw rays to the points of contact of the other two, giving 12 rays in all, then among these 12 rays there are always three sets of 8, each touched by a conic section.''

``Let any conic section be circumscribed about an arbitrary quadrilateral, and let tangents to it be drawn at the vertices. Each side of the quadrilateral is then intersected at 2 points by the tangents at its opposite vertices, and the 8 points that arise in this way always lie on another conic section.'' Or more fully:

``If an arbitrary conic section is circumscribed about a complete quadrangle and tangents to it are drawn at the vertices of the quadrangle, each of the 6 sides of the quadrangle is intersected at two points by the tangents at the vertices not on that side, giving 12 points in all. There are always three sets of 8 of these 12 points, each lying on a conic section.'' --- And further: ``Each set of 8 points also has the property that its points can be paired in three ways on four straight lines, with the four lines in each case meeting at one point \(a\), \(b\), \(c\); in fact these three points of intersection \(a\), \(b\), \(c\) are the same for each of the three systems of 8 points;'' etc.

\SecKey{II22-s4}4. ``Five arbitrary points \(a\), \(b\), \(c\), \(d\), \(e\) in a plane, joined two at a time, determine 10 straight lines \(G\) that intersect one another (apart from the 5 given points) at 15 points \(r\). To begin with, among these 15 points \(r\) there are 10 sets of 6, each lying on a conic section \(K\). The 15 points \(r\), taken two at a time, determine 75 new straight lines of two kinds: 60 lines \(H\), each passing through two points \(r\) that together depend on all five fundamental points \(a\), \(b\), \(c\), \(d\), \(e\), and 15 lines \(L\), each determined by two points \(r\) that depend on only four of the five given points; through each point \(r\) pass 8 lines \(H\) and 2 lines \(L\). The 15 lines \(L\) are touched in sets of 6 by 10 conic sections \(K_1\) that in a certain sense correspond respectively to the previous 10 conic sections \(K\). The 60 lines \(H\), paired in a definite order, intersect at 30 points \(s\) that lie in sets of 6 on 5 straight lines \(A\), \(B\), \(C\), \NFolio{S2}{347}\(D\), \(E\); these lines pass through the 5 fundamental points \(a\), \(b\), \(c\), \(d\), \(e\), respectively. The 6 points \(s\) on each of these five lines form an involution, etc.; the 30 points \(s\) also lie on the first 10 straight lines \(G\), with 3 points \(s\) on each \(G\). The 5 lines \(A\), \(B\), \(C\), \(D\), \(E\) intersect one another at 10 new points \(t\). Among the 55 points thus determined, namely the \(15r+30s+10t\), there are, among others, 120 sets of 8, each lying on a conic section \(K\), with the 8 points in each case depending jointly on all five fundamental points; and among the same points there are a further 15 sets of 8, each lying on a conic section \(K_1\), but with the 8 points in each case depending on only four fundamental points.''

We arrive at parallel properties if we start with 5 given straight lines.

\SecKey{II22-s5}5. If we draw the 15 chords \(S\) joining 6 arbitrary points of a conic section and the 6 tangents \(T\) at those same points, then the \(15S\) intersect one another in pairs, apart from the given points, at 45 points \(s\), the \(6T\) intersect one another at 15 points \(t\), and finally the \(15S\) and the \(6T\) intersect one another, apart from the given points, at 60 points \(r\). Among these 120 points, \(45s+15t+60r\), there are, among others, 900 sets of 8, each lying on a conic section \(K\), with the 8 points in each case depending jointly on all 6 given points. Among those points there are also 720 sets of 8, each lying on a conic section \(K_1\), but each set of 8 points depends on just 5 of the 6 given points. Finally, there are a further 45 sets of 8, each lying on a conic section \(K_2\), where the 8 points in each case are only \(s\) and \(r\) and depend on just four given points. Thus among the 120 points there are in all 1665 sets of 8, each lying on a conic section.''

\SecKey{II22-s6}6. In a given ellipse \(E\) one can inscribe a family of triangles \(ABC\) of greatest area: every point of the ellipse is a vertex of such a triangle. These triangles have equal area, and their centers of gravity lie at the center \(M\) of the ellipse \(E\).

If \(a\), \(b\) are the semi-axes and \(c\) is the eccentricity of the ellipse \(E\), if \(H\) is the intersection of the three altitudes of the triangle \(ABC\), and if \(N\) is the center of the circle circumscribed about it, then the following properties hold, among others:

1) The locus of the center \(N\) is another ellipse \(E_1\), similar to the given ellipse \(E\); the axes of the two coincide in reverse order, that is, the major axis \(2a_1\) and the minor axis \(2b_1\) of \(E_1\) lie along the minor axis \(2b\) and the major axis \(2a\) of \(E\), respectively, and we have
\[a_1 = \frac{c^2}{4b}; \quad b_1 = \frac{c^2}{4a}; \quad c_1 = \frac{c^3}{4ab}.\]

2) \NFolio{S2}{348}Likewise, the locus of the intersection \(H\) of the altitudes is a third ellipse \(E_2\), similar to the first two and concentric with them. Its axes \(2a_2\), \(2b_2\) coincide with the corresponding axes of the second ellipse \(E_1\), and as for their lengths, \(a_2 = 2a_1\), \(b_2 = 2b_1\), or
\[a_2 = \frac{c^2}{2b}; \quad b_2 = \frac{c^2}{2a}; \quad c_2 = \frac{c^3}{2ab}.\]

3) Draw in the circle \(N\) (the one circumscribed about the triangle \(ABC\)) the diameter \(PQ\) that passes through the center \(M\) of the ellipse \(E\). This point \(M\) divides it into two segments \(MP\), \(MQ\) whose rectangle is constant; we always have
\[PM\cdot MQ = \frac{1}{2}(a^2+b^2).\]

4) The radius \(r\) of the circle \(N\) attains a \Sp{maximum} or a \Sp{minimum} when a vertex of the triangle \(ABC\) lies at a vertex of the \Sp{minor} or \Sp{major} axis of the ellipse \(E\), respectively. Under the same condition, the product of the three sides \(\alpha\), \(\beta\), \(\gamma\) of the triangle \(ABC\) also attains a \Sp{maximum} or a \Sp{minimum}, respectively. These maxima and minima have the following values:
\[\begin{aligned} &\text{Maximum } r = \frac{a^2+3b^2}{4b}; & &\text{Minimum } r = \frac{3a^2+b^2}{4a}; \\ &\text{Maximum } \alpha\beta\gamma = \frac{3\sqrt{3}}{4}a(a^2+3b^2); & &\text{Minimum } \alpha\beta\gamma = \frac{3\sqrt{3}}{4}b(3a^2+b^2). \end{aligned}\]

Berlin, June 1845.

\selectlanguage{english}\frenchspacing
\UnitStart{II23}{No. 23}{23. Focal Radii of Conic Sections (1846)}
\Source{\emph{J.~reine angew. Math.} 30 (1846), pp.~337--340}
\PaperTitle{\NFolio{S2}{351}On a Property of the Focal Radii of Conic Sections.}
Let \(S\), \(S_1\) be the vertices of the principal axis of a conic section, and \(F\), \(F_1\) its foci. Let \(P\), \(P_1\) be two points on the axis, harmonic with respect to the vertices \(S\), \(S_1\), with \(S\) between \(P\) and \(P_1\); let \(P\) also lie outside the conic section, so that from it two tangents \(PT\), \(PT_1\) can be drawn to the conic section, with their chord of contact \(TT_1\) meeting the axis at \(P_1\). From either of the points \(P\) or \(P_1\) draw an arbitrary secant \(PAB\) (or \(P_1AB\)) through the conic section, and from the focus \(F\) nearest the vertex \(S\) draw the focal radii \(FA = \alpha\), \(FB = \beta\) to the points of intersection \(A\), \(B\), and finally the focal radius \(FT = \tau\) to the point of contact \(T\). There are then always two definite constants \(r\) and \(k\) such that we always have
\[(\alpha-r)(\beta-r) = (\tau-r)^2 = k^2, \tag{1}\]
however the secant \(AB\) may change its direction and thus change the lengths of the rays \(\alpha\) and \(\beta\), and whether it passes through \(P\) or through \(P_1\). But if the positions of the fixed poles \(P\) and \(P_1\) change, the constants \(r\) and \(k\) change as well.

The other focus \(F_1\) has at the same time the same constant \(k\), but a different constant \(r_1\). If we draw the focal radii \(F_1A = \alpha_1\), \(F_1B = \beta_1\), \(F_1T = \tau_1\), we have, as for \(F\),
\[(\alpha_1-r_1)(\beta_1-r_1) = (\tau_1-r_1)^2 = k^2.\]

If the conjugate poles \(P\) and \(P_1\) change position, either the sum or the difference of the corresponding values of \(r\) and \(r_1\) remains constant: this sum or difference always equals the principal axis \(2a\) of the conic section, so
\[r_1 \pm r = 2a. \tag{2}\]

Denote the eccentricity of the conic section by \(c\), set \(PT = t\) for the tangent, and for the angle it makes with the focal radius \NFolio{S2}{352}\(FT = \tau\) put \(PTF = \varphi\). Then we have
\[k^2 = (a-r)^2-c^2 \tag{3}\]
and
\[k = \tau-r = \frac{1}{2}t\cos\varphi. \tag{4}\]

In some circumstances, one or another of the quantities \(r\), \(r_1\), \(\alpha\), \(\beta\), \(\ldots\) may change sign. I will go into this in a little more detail, along with a few other particulars of the different conic sections.

I. For the ellipse, the quantity \(r\) may be \Sp{positive}, \Sp{negative}, or \Sp{zero}, depending on where the poles \(P\) and \(P_1\) lie. In the last case, where \(r = 0\), the quantity \(k\) equals the minor semi-axis \(b\) of the ellipse, so in this case (1) becomes
\[\alpha\beta = \tau^2 = b^2. \tag{5}\]

This gives the following special proposition:

``\Sp{If we draw a circle about the focus \(F\) of the ellipse with the minor semi-axis \(b\) as radius, it always intersects the ellipse at two real points \(T\) and \(T_1\). Draw the chord \(TT_1\), which meets the principal axis at \(P_1\), and draw the tangent \(TP\) to the ellipse at \(T\) (or \(T_1\)), which meets the principal axis at \(P\). Then draw from one of the points \(P\) and \(P_1\), no matter which, an arbitrary secant \(AB\) through the ellipse, and from the focus \(F\) the rays \(\alpha\) and \(\beta\) to its points of intersection \(A\) and \(B\). The rectangle under these rays is constant and equals the square on the minor semi-axis.}''

Now if, starting from this configuration, the poles \(P\) and \(P_1\) move nearer to the vertex \(S\), then \(r\) is positive; if instead they move farther from it, \(r\) is negative, and the expressions above become the following:
\[(\alpha+r)(\beta+r) = (\tau+r)^2 = k^2, \tag{1}\]
\[r_1-r = 2a, \tag{2}\]
\[k^2 = (a+r)^2-c^2, \tag{3}\]
and
\[k = \tau+r = \frac{1}{2}t\cos\varphi. \tag{4}\]

Let \(M\) be the center of the ellipse and let \(MP = p\) and \(MP_1 = p_1\). The following relations also hold:
\[k = \frac{c}{2a}\cdot\frac{p^2-a^2}{p} = \frac{c}{2a}\cdot\frac{a^2-p_1^2}{p_1} = \frac{c}{2a}(p-p_1), \tag{6}\]
\[r = a\mp\frac{c}{2a}\cdot\frac{p^2+a^2}{p} = a\mp\frac{c}{2a}\cdot\frac{p_1^2+a^2}{p_1} = a\mp\frac{c}{2a}(p+p_1), \tag{7}\]
\[p = \frac{a}{c}(k\pm\sqrt{k^2+c^2}) = \frac{a}{c}[a-r\pm\sqrt{(a-r)^2-c^2}], \tag{8}\]
\NFolio{S2}{353}where the lower signs in (7) and (8) correspond to the values of \(r_1\) and \(p_1\).

II. For the hyperbola, the quantities \(r\) and \(r_1\) are always positive, and for every position of the poles \(P\) and \(P_1\) we have
\[r_1-r = 2a. \tag{2}\]

As for the rays \(\alpha\), \(\beta\), however, it matters whether the points of intersection \(A\) and \(B\) of the secant \(AB\) lie on the same branch of the hyperbola or not. If they lie on the same branch (which thus has \(S\) as its vertex and encloses the focus \(F\)), we have, as above,
\[(\alpha-r)(\beta-r) = (\tau-r)^2 = k^2\]
and
\[(\alpha_1-r_1)(\beta_1-r_1) = (\tau_1-r_1)^2 = k^2.\]
But if the secant \(AB\) now turns about the fixed pole \(P\) or \(P_1\) until \(B\) recedes to infinity and from there passes over to the other branch, the ray \(\beta\) changes its sign. At the same time we now have \(r > \alpha\), whereas before we had \(\alpha > r\), so the formula then takes the following form:
\[(r-\alpha)(r+\beta) = (\tau-r)^2 = k^2\]
and
\[(r_1-\alpha_1)(r_1+\beta_1) = (\tau_1-r_1)^2 = k^2.\]
The quantities \(r\) and \(r_1\) can be constructed here in a distinctive way. From one of the poles \(P\) or \(P_1\), say \(P\), draw the straight line \(PR\) parallel to an asymptote, meeting the hyperbola at \(R\), and then draw the focal radii \(FR\), \(F_1R\); these are the required quantities \(r\) and \(r_1\).

III. For the parabola, the poles \(P\) and \(P_1\) are always equally distant from the vertex \(S\). For every position of these poles the quantity \(r\) remains constant: it always equals the distance from the focus to the vertex, so \(r = FS = e\). The quantity \(k\) always equals the distance from the pole \(P\) or \(P_1\) to the vertex \(S\), so \(k = SP = SP_1 = d\). Thus we have
\[(\alpha-e)(\beta-e) = d^2,\]
that is: ``\Sp{Draw a circle about the focus \(F\) of the parabola, with the distance \(e\) from the focus to the vertex as radius. Then draw the focal radii \(FA\) and \(FB\) from the focus to any two points \(A\) and \(B\) on the parabola; the circle intersects them at \(A_1\) and \(B_1\). Finally draw the chord \(AB\), which meets the axis of the parabola at a point \(Q\) (that is, \(P\) or \(P_1\)). The rectangle under the segments of the rays between the circle and the parabola always equals the square on the segment \NFolio{S2}{354}of the axis between its vertex and the point \(Q\), so \(AA_1\cdot BB_1 = SQ^2\).}''

From this we deduce the following proposition:

``\Sp{If an arbitrary chord \(AB\) and the tangents at its endpoints \(A\) and \(B\) meet the axis of the parabola at \(Q\), \(A_0\), \(B_0\), respectively, and the perpendicular dropped to the axis from the intersection of the tangents meets it at \(R\), we always have}
\[SA_0\cdot SB_0 = SQ^2 = SR^2.\]
''

Berlin, April 1845.

\selectlanguage{english}\frenchspacing
\UnitStart{II24}{No. 24}{24. Theorems and Problems (1846, b) (1846)}
\Source{\emph{J.~reine angew. Math.} 31 (1846), pp.~90--92}
\PaperTitle{\NFolio{S2}{357}Geometrical Theorems and Problems.}
\Head{\SecKey{II24-s1}\HeadMark{II24-h4744}{Theorem 1}Theorem 1.}
``\Sp{If a given surface \(F\) of the second order is referred to a rectangular coordinate system \(XYZ\) with its origin \(A\) arbitrarily placed, there are two segments on each axis \(X\), \(Y\), \(Z\), measured from \(A\) to the points of intersection with \(F\), which we will denote by \(x\) and \(x_1\), \(y\) and \(y_1\), \(z\) and \(z_1\), respectively, and there are also three segments or chords between the points of intersection, which we may call \(\alpha\), \(\beta\), \(\gamma\). If the rectangular coordinate system is turned in any way about the same fixed origin \(A\), the expression}
\[\frac{\alpha^2}{x^2x_1^2}+\frac{\beta^2}{y^2y_1^2}+\frac{\gamma^2}{z^2z_1^2}\]
\Sp{remains constant.}''

An analogous proposition holds for curves of the second order.

\Head{\SecKey{II24-s2}\HeadMark{II24-h4747}{Theorem 2}Theorem 2.}
``\Sp{If the three diagonals of a polyhedron of octahedral form intersect at a point \(D\) and at right angles, all eight feet of the perpendiculars dropped from that point \(D\) to the faces always lie on a sphere.}'' Or:

``\Sp{If on each of three straight lines \(A\), \(B\), \(C\) intersecting at right angles at the same point \(D\) we take any two points \(a\) and \(\alpha\), \(b\) and \(\beta\), \(c\) and \(\gamma\), no matter whether the points in each pair lie on the same or on opposite \NFolio{S2}{358}sides of \(D\), then these points, taken three at a time, determine eight planes}
\[ab\gamma, \quad ac\beta, \quad bc\alpha, \quad a\beta\gamma, \quad b\alpha\gamma, \quad c\alpha\beta, \quad abc, \quad \alpha\beta\gamma,\]
\Sp{and the feet of the perpendiculars dropped from the point \(D\) to these eight planes lie on a sphere, while twelve sets of four of them lie in a plane and hence on a circle.}''

In the plane we have the simpler proposition:

``\Sp{If the diagonals of a quadrilateral intersect at right angles, the feet of the perpendiculars dropped from their point of intersection \(D\) to the four sides lie on a circle.}'' (The quadrilateral may be convex, concave, or crossed.)

\Head{\SecKey{II24-s3}\HeadMark{II24-h4752}{Theorem 3}Theorem 3.}
Four arbitrary points \(A\), \(B\), \(C\), \(D\) in a plane, taken three at a time, determine four triangles. Draw a circle \(m\) through the midpoints of the sides of each triangle; the four circles \(m\) then all meet at one and the same point \(P\). Further, the three pairs of straight lines \(AB\) and \(CD\), \(AC\) and \(BD\), \(AD\) and \(BC\) intersect at three points \(b\), \(c\), \(d\), respectively, and the circle \(\mu\) drawn through these points also passes through the point \(P\).

And further: if \(D_1\), \(C_1\), \(B_1\), \(A_1\) are the points at which the perpendiculars from the vertices to the opposite sides intersect in the triangles \(ABC\), \(ABD\), \(ACD\), \(BCD\), respectively, then the very same point \(P\) has the same property with respect to these four new points. That is, the four circles \(m_1\) determined in the same way, together with the circle \(\mu_1\) (which passes through the analogous points \(b_1\), \(c_1\), \(d_1\)), all meet at the same point \(P\) as before. Likewise, this very same point \(P\) has the same property for the four new points \(A_2\), \(B_2\), \(C_2\), \(D_2\) at which the altitudes of the four triangles \(D_1C_1B_1\), \(D_1C_1A_1\), \(D_1B_1A_1\), \(C_1B_1A_1\) intersect; and so on without end.

If in particular the four original points \(A\), \(B\), \(C\), \(D\) lie on a circle \(M\), the four points \(A_1\), \(B_1\), \(C_1\), \(D_1\) lie on an equal circle \(M_1\). More than that, the two quadrilaterals \(ABCD\) and \(A_1B_1C_1D_1\) are symmetrically congruent and have the point \(P\) already mentioned as their center of symmetry (internal center of similitude), so the four lines \(AA_1\), \(BB_1\), \(CC_1\), \(DD_1\) all pass through this point \(P\) and are bisected by it; likewise the lines \(bb_1\), \(cc_1\), \(dd_1\), \(MM_1\), \(\mu\mu_1\), together with the four lines \(mm_1\). The eight circles, the four \(m\) and the four \(m_1\), are all equal; their eight centers lie on a \NFolio{S2}{359}circle of the same size about the point \(P\); and this circle \(P\) has, with the circle \(M\), the point \(M_1\) as its external center of similitude, and with the circle \(M_1\), the point \(M\). The four centers \(m\) (as well as the four \(m_1\)) are the vertices of a quadrilateral similar to the quadrilateral \(ABCD\) (or \(A_1B_1C_1D_1\)); the corresponding dimensions are in the ratio \(1:2\). The circles \(\mu\) and \(\mu_1\) touch each other at \(P\), etc. --- The points \(A_2\), \(B_2\), \(C_2\), \(D_2\) coincide respectively with the points \(A\), \(B\), \(C\), \(D\); that is, the latter are themselves the intersections of the altitudes of the four triangles \(D_1C_1B_1\), \(D_1C_1A_1\), \(D_1B_1A_1\), \(C_1B_1A_1\). So in this special case the process does not go on indefinitely as above. Instead, the two sets of four points \(A\), \(B\), \(C\), \(D\) and \(D_1\), \(C_1\), \(B_1\), \(A_1\) have this reciprocity: the four points of each set are the intersections of the altitudes of the four triangles determined by the other set.

If the four points \(A\), \(B\), \(C\), \(D\) have arbitrary positions, the following further property holds. Draw rays from each point to the other three and draw a circle \(n\) through the midpoints of these rays; the four circles \(n\) thus drawn also meet at one and the same point \(Q\). Etc.

This extends an earlier proposition in \Name{Crelle}'s Journal (vol. II, p. 97, proposition 9)\Fn{Cf. vol. I, \Go{en-f-S1-128}{p. 128} of this edition.}.

Berlin, March 1845.

\Head{\SecKey{II24-s4}\HeadMark{II24-h4759}{Problem 4}Problem 4.}
The following two propositions are generally accepted as true:

I. ``\Sp{That nine arbitrary planes are always touched by at least one surface of the second order.}''

II. ``\Sp{That the locus of the vertices of all right-angled trihedral solid angles circumscribed about a surface of the second order is a sphere concentric with that surface, which in the case of paraboloids becomes a plane.}''

Now imagine a rectangular parallelepiped (or even just a cube) \(P\) and, in addition, three mutually perpendicular planes through an arbitrary point \(D\). The six faces of \(P\) together with the three planes through \(D\) must then be touched by some surface \(F\) of the second order (I); and consequently the eight vertices \(E\) of \(P\) together with the point \(D\)---as vertices of right-angled trihedral solid angles circumscribed about the surface \(F\)---would then have to lie, all nine of them, on a sphere (II). The eight vertices \(E\) do \NFolio{S2}{360}in fact always lie on a sphere and determine it; but since the point \(D\) is arbitrary, it does not in general lie on that sphere. Thus the nine vertices, \(8E\) and \(D\), lie neither on a sphere nor in a plane, in clear contradiction to proposition (II). How is this paradox to be explained?

It is to be shown that this contradiction is only apparent and does not take away the general validity of the two propositions above.

Berlin, April 1845.

\selectlanguage{english}\frenchspacing
\UnitStart{II25}{No. 25}{25. Theorems on Parallel Curves (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~75--79}
\PaperTitle{\NFolio{S2}{363}On Theorems of Which the Familiar Theorems on Parallel Curves Are Special Cases.}
Let two arbitrary curves \(A\), \(B\) be given in a plane; let \(\mathfrak{A}\), \(\mathfrak{B}\) be two parallel tangents to them and \(a\), \(b\) their points of contact. Let the tangents roll along the curves at the same time so that they are parallel at every instant; in any final position denote them by \(\mathfrak{A}_1\), \(\mathfrak{B}_1\), and their points of contact by \(a_1\), \(b_1\). Call the arcs \(aa_1\), \(bb_1\) traced by the points of contact \(a\), \(b\) (or rolled over by the tangents) \Sp{corresponding arcs}, and each pair of simultaneous points of contact \(a\), \(b\) \Sp{corresponding points} of these arcs.

From a pole \(P\) chosen arbitrarily in the plane, draw the ray \(Pb\) to each point \(b\) of the arc \(bb_1\). From the point \(a\) of the other arc \(aa_1\) corresponding to \(b\), draw the ray \(ac\) on the concave side of that arc, parallel to \(Pb\), and take \(ac = Pb\). The locus of the endpoint \(c\) of this last ray is a certain third arc \(cc_1\), whose points \(c\) stand in a definite correspondence with the points \(a\), \(b\) of the arcs \(aa_1\), \(bb_1\). \Sp{This arc \(cc_1\) always remains congruent to itself and in like position, wherever the pole \(P\) is chosen in the plane}; so it can pass from any other position, corresponding to a pole \(\mathfrak{P}\), to its former position by a mere straight-line motion without rotation, with every point on it tracing a straight line parallel and equal to \(\mathfrak{P}P\).

Conversely, if from an arbitrary pole \(P\) we draw a ray \(Pa\) to each point \(a\) of the arc \(aa_1\), and from the corresponding point \(b\) of \(bb_1\) draw a ray \(b\gamma\) parallel and equal to \(Pa\), then the locus of the endpoint \(\gamma\) is again an arc \(\gamma\gamma_1\) congruent to the earlier arc \(cc_1\) but symmetrically placed with respect to it, so that it comes into \Sp{like position} with it only when we give it a rotation \Sp{in its own plane} of \(180^{0}\).

\NFolio{S2}{364}The arc \(cc_1\) can also be generated in a third way. Join each pair of corresponding points \(a\), \(b\) of the arcs \(aa_1\), \(bb_1\) by a straight line \(ab\), and draw from any pole \(P\) the ray \(PC\) parallel and equal to \(ab\). The locus of its endpoint is once again an arc \(CC_1\) congruent to the arc \(cc_1\) and in \Sp{like} or \Sp{symmetric} position with respect to it, according as the ray \(PC\) is drawn from \(P\) in one direction or the opposite direction. The arc \(CC_1\) remains equal to itself and in like position as the arcs \(aa_1\) and \(bb_1\) change their relative positions arbitrarily by displacement alone, without rotation.

The arc \(cc_1\), generated in these three different ways, has two properties in relation to the arcs \(aa_1\) and \(bb_1\): 1) ``\Sp{its tangent \(\mathfrak{C}\) at each point \(c\) is parallel to the tangents \(\mathfrak{A}\), \(\mathfrak{B}\) of the arcs \(aa_1\), \(bb_1\) at the corresponding points \(a\), \(b\);}'' and 2) ``\Sp{its length equals the difference of the arcs \(aa_1\) and \(bb_1\).}''

If, in the first construction above, we draw from the point \(a\), instead of the ray \(ac\), a ray \(ad\) in the opposite direction on the \Sp{convex} side of the arc \(aa_1\), parallel to the ray \(Pb\), and take \(ad\) equal to \(Pb\), then the endpoint \(d\) also traces an arc \(dd_1\). Its tangent \(\mathfrak{D}\) at each point \(d\) is always parallel to the tangents \(\mathfrak{A}\), \(\mathfrak{B}\) of the arcs \(aa_1\), \(bb_1\) at the corresponding points \(a\), \(b\), and the arc remains congruent to itself wherever the pole \(P\) for the curve \(bb_1\) is placed; but its length equals the \Sp{sum} of the arcs \(aa_1\) and \(bb_1\). Thus we have
\[cc_1 = aa_1-bb_1 \quad (\text{or } cc_1 = bb_1-aa_1), \tag{I}\]
and
\[dd_1 = aa_1+bb_1; \tag{II}\]
and from these, in turn:
\[2aa_1 = dd_1+cc_1 \tag{III}\]
and
\[2bb_1 = dd_1-cc_1. \tag{IV}\]

The areas of the sector \(Pbb_1\) and the two mixtilinear quadrilaterals \(aa_1c_1c\), \(aa_1d_1d\) (the first of which has as its sides the bounding rays \(ac\), \(a_1c_1\) and the arcs \(aa_1\), \(cc_1\), and the second the bounding rays \(ad\), \(a_1d_1\) and the arcs \(aa_1\), \(dd_1\)) are related as follows: the difference of the quadrilaterals equals twice the sector, so
\[aa_1d_1d-aa_1c_1c = 2Pbb_1. \tag{V}\]

There is this reciprocity between the curves \(bb_1\) and \(cc_1\): if for a moment we take \(cc_1\) instead of \(bb_1\) as given and proceed according to the first construction above, the result is a curve equal to \(bb_1\) and in like position. That is, if from an arbitrary \NFolio{S2}{365}pole \(P\) we draw the ray \(Pc\) to each point \(c\) in \(cc_1\), and from the corresponding point \(a\) in \(aa_1\) draw the parallel ray \(a\beta\) and take \(a\beta = Pc\), then the locus of the endpoint \(\beta\) is an arc \(\beta\beta_1\) equal to the arc \(bb_1\) and in like position with it.

If we draw the straight line \(ab\) joining each pair of corresponding points \(a\), \(b\) on the given curves \(aa_1\), \(bb_1\), the locus of its midpoint \(\delta\) is an arc \(\delta\delta_1\) similar to the arc \(dd_1\) described above and similarly situated, with its dimensions in the ratio \(1:2\) to those of \(dd_1\). The arc \(\delta\delta_1\) remains congruent to itself as \(aa_1\) and \(bb_1\) change their relative positions arbitrarily by mere parallel displacement without rotation. But if the arc \(bb_1\) is turned in the plane through \(180^{0}\) and the very same corresponding points \(a\) and \(b\) are then again joined by the straight line \(ab\), the locus of its midpoint \(\gamma\) is now an arc \(\gamma\gamma_1\) similar to the arc \(cc_1\), likewise in the ratio \(1:2\) to it. If we further draw the straight line \(bc\) between corresponding points \(b\), \(c\) of the arcs \(bb_1\), \(cc_1\), the locus of its midpoint \(\alpha\) is an arc \(\alpha\alpha_1\) similar to \(aa_1\) and similarly situated, likewise in the ratio \(1:2\) to it.

About the four curves \(aa_1\), \(bb_1\), \(cc_1\), \(dd_1\) we may also note what is easy to see: \Sp{their evolutes and their involutes alike have the same relation to one another as the curves themselves.}

\Sp{Special Case.} If in particular the one given curve \(bb_1\) is a circular arc and the pole \(P\) is taken at its center, then the two curves \(cc_1\) and \(dd_1\) are parallel to the other given curve \(aa_1\), and formulas (I) and (II) above then contain one of the two familiar theorems on parallel curves. The other theorem concerns the area of the quadrilaterals \(aa_1c_1c\) and \(aa_1d_1d\) mentioned above. It follows from the first and from the fact that here the rays \(Pb = ac = ad\) have a constant length, namely that they equal the radius \(r\) of the circle; for this makes the sector \(Pbb_1 = \frac{1}{2}r\cdot bb_1\), and for the quadrilaterals we have
\[\left\{\begin{aligned} aa_1c_1c &= r\cdot aa_1-\frac{1}{2}r\cdot bb_1 = r\cdot cc_1+\frac{1}{2}r\cdot bb_1, \\ aa_1d_1d &= r\cdot aa_1+\frac{1}{2}r\cdot bb_1 = r\cdot dd_1-\frac{1}{2}r\cdot bb_1, \end{aligned}\right. \tag{VI}\]
which expresses the second theorem.

If, on the other hand, the pole \(P\) is chosen arbitrarily in the plane of the circle \(bb_1\), the curves \(cc_1\) and \(dd_1\) do indeed remain congruent to themselves, as above, but are no longer parallel to the curve \(aa_1\); \Sp{they can, however, always be brought into a position parallel to it by displacement.}

\NFolio{S2}{366}\Head{\HeadMark{II25-h4778}{Remark}Remark.}
For curved surfaces there are analogous constructions and, in part, analogous propositions as well. A brief indication of them may suffice here.

Imagine two arbitrary curved surfaces \(A\) and \(B\) in fixed positions and any two parallel tangent planes \(\mathfrak{A}\) and \(\mathfrak{B}\) to them. Call these \Sp{corresponding tangent planes}, and call their points of contact \(a\) and \(b\) \Sp{corresponding points} of the surfaces. Further, imagine on these surfaces \(A\) and \(B\) two bounded portions \(A_1\) and \(B_1\) that contain corresponding points throughout, right up to their boundary lines. If we now draw the ray \(Pb\) from a pole \(P\) chosen arbitrarily in space to each point \(b\) of the portion \(B_1\), and from the corresponding point \(a\) of the other portion \(A_1\) draw the ray \(ac\) parallel to it, taking \(ac = Pb\), the locus of the endpoint \(c\) is a certain third surface \(C_1\). Its tangent plane \(\mathfrak{C}\) at the point \(c\) is parallel to the tangent planes \(\mathfrak{A}\) and \(\mathfrak{B}\) of the surfaces \(A_1\) and \(B_1\) at the corresponding points \(a\) and \(b\). The surface \(C_1\) remains congruent to itself and in like position wherever the pole \(P\) for the surface \(B_1\) may be chosen. --- If from the point \(a\) of the surface \(A_1\) we draw, instead of the ray \(ac\), a ray \(ad\) in exactly the opposite direction, hence again parallel to \(Pb\), and likewise take \(ad = Pb\), the locus of the endpoint \(d\) is in the same way a certain fourth surface \(D_1\). Its tangent planes are parallel to those of \(A_1\) and \(B_1\) at corresponding points, and the surface remains congruent to itself and in like position while the pole \(P\) changes its position arbitrarily. Among the relations between the four surfaces is the following:
\[C_1+D_1 = 2A_1+2B_1. \tag{VII}\]

If the surface \(B\) is in particular a sphere and its center is taken as the pole \(P\), the surfaces \(C_1\) and \(D_1\) are parallel to the other given surface \(A_1\) (and to each other). For the rays \(ac\) and \(ad\) are then normal to the surface \(A_1\) and have constant lengths, since they all equal the radius \(Pb = r\) of the sphere \(B\). The rays \(ac\) and \(ad\), or \(cad\), that pass through the boundary line of the portion \(A_1\) (that is, the normals to the surface \(A_1\) along its boundary line) lie on a curved surface \(M\) which, together with the surfaces \(C_1\) and \(D_1\), bounds a certain solid \(K\). For the volume of this solid we have the following expression:
\[K = \frac{1}{3}r(C_1+D_1+4A_1) = \frac{2}{3}r(3A_1+B_1). \tag{VIII}\]

\ShortRule
\NFolio{S2}{367}The following problems were also treated in the same lecture:

``\Sp{Given two arbitrary conic sections \(A\) and \(B\) in the same plane, find the third conic section \(C\) with respect to which they correspond as polars, that is, each is the polar figure of the other.}''

It was shown that in general there are four such conic sections \(C\), each satisfying the requirement of the problem, and that they also have a remarkable relation to one another, in which each depends on every other in a distinctive way and is thus determined by it. --- For spherical conic sections everything holds in the same way. --- The analogous problem for surfaces of the second order also admits a similar treatment; in general it admits 8 solutions, and the 8 surfaces that satisfy the problem have a similar relation to one another, so that each is determined by every other in a distinctive way.

Berlin, March 1846.

\selectlanguage{english}\frenchspacing
\UnitStart{II26}{No. 26}{26. Geometric Theorems (1846) (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~182--184}
\PaperTitle{\NFolio{S2}{371}Geometrical Theorems.}
\SecKey{II26-s1}1. ``\Sp{A curve of the third order contains in general 27 points \(P\) at each of which it can be touched in six points by a conic section. Of these 27 points, 9 are real and 18 imaginary. The equation of degree \(27\) that determines the 27 points \(P\) can always be solved algebraically, which is of interest to algebra itself.}''

Among the 27 points \(P\) there are 108 sets of three on a straight line, and these 108 lines in turn have distinctive relations, both among themselves and to other distinguished lines and points that depend on the curve. For example, among the 9 real points \(P\) there are nine sets of three on a straight line, and of these 9 lines, 3 particular ones, which differ essentially from the other 6, intersect at the same point \(Q\). There are 12 such points \(Q\) in all, if we take all 27 points \(P\) into account, and these 12 points \(Q\) have still other remarkable relations to the curve; etc., etc.

\SecKey{II26-s2}2. If two arbitrary points \(P\) and \(Q\) on a curve of the third order are taken as fixed, and we choose an arbitrary point \(A\) on the curve and draw the straight line \(PA\), which meets the curve a third time at a point \(B\), then draw the straight line \(QB\), which intersects the curve a third time at a point \(C\), then the straight line \(PC\), which meets the curve at a new point \(D\), and continue drawing the straight lines \(QDE\), \(PEF\), \(QFG\), \(\ldots\), which determine in order the new points \(E\), \(F\), \(G\), \(\ldots\) on the curve, we get a polygon \(ABCDEFG\ldots\) inscribed in the curve. Its sides pass in turn alternately through the fixed fundamental points \(P\) and \(Q\), and it either 1) \Sp{does not close}, no matter how long the construction goes on, or 2) \Sp{closes}, and then has an even number \(2n\) of sides. In the latter case the following proposition holds:

\NFolio{S2}{372}``\Sp{If the polygon closes, it always closes and always has the same number \(2n\) of sides, wherever the first vertex \(A\) is taken on the curve.}''

Draw the straight line \(PQ\), which intersects the curve at a third point \(R\); draw a tangent to the curve from \(R\) and call the point of contact \(S\). Then we have the following proposition:

``\Sp{If a closed polygon of \(2n\) sides corresponds to the fundamental points \(P\) and \(Q\), then a polygon of \(4n\) sides corresponds both to the points \(P\) and \(S\) and to the points \(Q\) and \(S\) taken as fundamental points.}''

Thus if we know two fundamental points \(P\) and \(Q\) to which a closed polygon of \(2n\) sides corresponds, it is easy from this to find two fundamental points (\(P\) and \(S\) or \(Q\) and \(S\)) to which a polygon with twice as many sides, \(4n\), corresponds; and conversely.

On a given curve of the third order there are always infinitely many pairs of fundamental points \(P\) and \(Q\) to which a closed polygon with a prescribed even number of sides corresponds. One point can even be chosen arbitrarily, and the other can still satisfy the requirement in several positions.

The proposition itself specifies more precisely the pairs of points to which closed polygons correspond. For the simpler polygons they can be recognized by the following tests.

\(a\)) If the polygon is to be a \Sp{quadrilateral}, the tangents at \(P\) and \(Q\) must meet at a point \(T\) on the curve. In this special case, then, it is easy to find suitable fundamental points \(P\) and \(Q\). It follows, too, that if \(P\) is chosen arbitrarily on the curve, then \(Q\) can satisfy the requirement in three different positions. Further, it follows how to find fundamental points \(P\) and \(S\) to which a closed octagon corresponds, and that, if \(P\) is given, then \(S\) can in general satisfy the requirement in 12 different positions; etc.

\(b\)) If the polygon is to be a \Sp{hexagon}, then, if the tangents at \(P\) and \(Q\) intersect the curve at \(P_1\) and \(Q_1\), respectively, the straight lines \(PQ_1\) and \(QP_1\) must meet at a point \(T\) on the curve. --- Here we have the special circumstance that both the pair \(P\) and \(T\) and the pair \(Q\) and \(T\) also serve as fundamental points for the hexagon. And if the tangent at \(T\) intersects the curve at the point \(T_1\), any two of the three points \(P_1\), \(Q_1\), \(T_1\) serve the same purpose as well; etc. --- In this case, in particular, any two points of inflection of the curve also serve as fundamental points. Moreover, with the help of the points of inflection, all pairs of fundamental points for the hexagon are easy to determine. \NFolio{S2}{373}Let \(U\) and \(V\) be two points of inflection and \(X\) any other point of the curve. If we draw the straight lines \(XU\) and \(XV\), their third points of intersection with the curve are always a pair of fundamental points \(P\) and \(Q\) to which a hexagon corresponds. From this we conclude that if one fundamental point \(P\) is taken arbitrarily, then the other, \(Q\), can satisfy the requirement in 8 different positions. If \(P\) is real, of the 8 points \(Q\) only 2 are real and 6 imaginary; etc.

\(c\)) If the polygon is to be a \Sp{decagon}, \(P\) and \(Q\) must be so placed that, when the tangents at these points intersect the curve at \(P_1\) and \(Q_1\), and the straight lines \(PQ_1\) and \(QP_1\) then meet the curve at \(P_2\) and \(Q_2\), and the straight lines \(PQ_2\) and \(QP_2\) in turn meet it at \(P_3\) and \(Q_3\), the straight lines \(PQ_3\) and \(QP_3\) finally intersect the curve at the same point \(T\).

\SecKey{II26-s3}3. If a curve of the fourth order has two double points \(P\) and \(Q\), polygons \(ABCDEF\ldots\) can be inscribed in it in the same way, with sides passing alternately through those fixed points \(P\) and \(Q\), and the same law holds:

``\Sp{If the polygon closes, then it always closes and always has the same even number \(2n\) of sides, wherever the first vertex \(A\) is taken on the curve.}'' Etc.

\Sp{Remark.} The preceding propositions (2 and 3) hold in an analogous way if the sides of the polygon are conic sections (instead of straight lines): on the given curve we take three arbitrary fixed points \(X\), \(Y\), \(Z\), draw conic sections through these and alternately through \(P\) and \(Q\), and use such conic sections to construct the polygon inscribed in the curve. Etc.

\selectlanguage{english}\frenchspacing
\UnitStart{II27}{No. 27}{27. Curves of the Second and Third Order (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~300--304}
\PaperTitle{\NFolio{S2}{377}Propositions on Curves of the Second and Third Orders.}
\SecKey{II27-s1}1. ``Through every point \(D\) of an ellipse pass three circles of curvature of the ellipse, which osculate it at three other points \(A\), \(B\), \(C\); and the four points \(A\), \(B\), \(C\), \(D\) always lie on a circle.'' This proposition is in a way a special case of the following one.

\SecKey{II27-s2}2. I. If three arbitrary points \(A\), \(B\), \(C\) are chosen on a curve of the third order, then in general 9 conic sections \(K\) pass through them, each osculating the curve at another point. Of these 9 points of osculation, in general three are real and six imaginary, so let us denote them by \(3R\) and \(6I\); correspondingly, of the 9 conic sections \(K\), three are real and six imaginary.

Of the 9 points of osculation, \(3R+6I\), twelve triples lie with the three points \(A\), \(B\), \(C\) on a conic section \(K_1\). Of these 12 conic sections \(K_1\), 4 are real and 8 imaginary. According to a certain relation they fall, three at a time, into four systems, each containing one real and two imaginary \(K_1\). The \(3K_1\) of each system together pass through all 9 points \(R\) and \(I\), so that none of these points lies on two of them. In one system the real \(K_1\) passes through the \(3R\), and the \(6I\) lie three apiece on the two imaginary \(K_1\); in the other three systems the real \(K_1\) pass through the points \(3R\) one apiece and through the points \(6I\) two apiece. Through each of the 9 points \(R\), \(I\) pass four conic sections \(K_1\)\Fn{Further properties hold; for example: The 9 conic sections \(K\) fall into 12 systems of three, according to how their points of osculation \(R\), \(I\) lie in threes on the 12 conic sections \(K_1\). The \(3K\) of each system intersect pairwise (apart from \(A\), \(B\), \(C\)) at 3 points \(X\), giving 12 sets of \(3X\), or \(36X\) in all. The \(12K_1\) were arranged above in four systems of three; the \(3K_1\) of each system likewise intersect pairwise at 3 points \(Y\), giving 12 points \(Y\) in all. Now through each of the 9 points \(R\), \(I\) and through the 3 points \(A\), \(B\), \(C\) we can draw three new conic sections \(L\), each of which touches the curve \(C_3\) at another point \(Z\) (giving 27 conic sections \(L\) and 27 points \(Z\) in all). In each case the 3 points \(Z\) again lie with \(A\), \(B\), \(C\) on a conic section \(L_1\), so that one such conic section \(L_1\) corresponds to each of the 9 points \(R\), \(I\). These \(9L_1\) fall into 12 systems of 3, according to how the 9 points \(R\), \(I\) lie in threes on the \(12K_1\). The \(3L_1\) of each system intersect at one and the same point, and these are the very points \(Y\) mentioned above. Moreover, the \(3L_1\) pass respectively through the points of intersection \(3X\) of the corresponding system of \(3K\). Finally, the 27 points \(Z\) have the further property that at each of them the given curve can be touched in six points by a curve of the fourth order that has \(A\), \(B\), \(C\) as double points; etc.}.

\NFolio{S2}{378}II. The 9 points \(R\), \(I\) are determined by the 3 arbitrarily chosen points \(A\), \(B\), \(C\); and any one of the former determines the other 8, but not those three. For of the three points \(A\), \(B\), \(C\), two or all three can change position at the same time while the 9 points \(R\), \(I\) stay fixed; but if only one of the former changes position, all the latter change too. What follows will make this clearer and easier to see as a whole. For simplicity, let us first confine ourselves to the real points \(3R\) and for this purpose denote them by \(R\), \(S\), \(T\).

Draw the straight line \(BC\), which meets the curve at a third point \(D\), and let it turn about this fixed point \(D\). The two other intersections \(B\), \(C\) change at every moment into new intersections \(B_0\), \(C_1\). Then the same points \(R\), \(S\), \(T\) always correspond to the three points \(A\), \(B_0\), \(C_1\); that is, through \(A\), \(B_0\), \(C_1\) there again pass three conic sections \(K\) that osculate the curve at \(R\), \(S\), \(T\), respectively, and the 6 points \(A\), \(B_0\), \(C_1\), \(R\), \(S\), \(T\) always lie on a conic section \(K_1\). In the same way we can now draw the straight line \(AB_0\) and turn it about its third point of intersection \(E\) with the curve, thus getting new intersections \(A_1\), \(B_1\) in place of \(A\), \(B_0\). The same points \(R\), \(S\), \(T\) then correspond to the system of three points \(A_1\), \(B_1\), \(C_1\) in the same sense as to the original system \(A\), \(B\), \(C\).

We see from this that to get a new system of three points \(A_1\), \(B_1\), \(C_1\), to which the points \(R\), \(S\), \(T\) correspond in the same sense as to the given points \(A\), \(B\), \(C\), we can choose two of them, say \(A_1\) and \(B_1\), arbitrarily on the curve and easily determine the third, \(C_1\), from them.

All these systems \(A\), \(B\), \(C\); \(A_1\), \(B_1\), \(C_1\); etc., to which the same points \(R\), \(S\), \(T\) correspond, can also be determined and seen as a whole in the following way.

1) If from \(A\), \(B\), \(C\) we draw lines through one of the points \(R\), \(S\), \(T\), say through \(R\), then the points \(\alpha\), \(\beta\), \(\gamma\) at which these lines \(AR\), \(BR\), \(CR\) meet the curve for the third time \NFolio{S2}{379}lie on a straight line \(G\)\Fn{The problem ``Given three arbitrary points \(A\), \(B\), \(C\) on a curve of the third order, find the point \(X\) on it for which the lines \(AX\), \(BX\), \(CX\) meet the curve for the third time at points \(\alpha\), \(\beta\), \(\gamma\) that lie on a straight line'' has in general nine solutions; it gives for \(X\) the same nine points \(3R\) and \(6I\) considered above (I).}. And conversely: If we draw any straight line \(G\) and then, from the points \(\alpha\), \(\beta\), \(\gamma\) where it intersects the curve, draw the lines \(\alpha R\), \(\beta R\), \(\gamma R\) through one of the points \(R\), \(S\), \(T\), say through \(R\), these lines always meet the curve in one of the systems mentioned, \(A\), \(B\), \(C\); etc. Thus there are as many systems \(A\), \(B\), \(C\) as there are straight lines \(G\) that can be drawn in the plane. To each straight line \(G\) correspond three systems (with respect to \(R\), \(S\), \(T\)); and conversely, to each system \(A\), \(B\), \(C\) correspond three straight lines \(G\).

2) If we draw any conic section \(K_1\) through the three points \(R\), \(S\), \(T\), it intersects the curve at three further points, which always make up one of the systems \(A\), \(B\), \(C\); \(A_1\), \(B_1\), \(C_1\); etc., mentioned above. (Likewise, any conic section \(K\) that osculates the curve at one of the three points \(R\), \(S\), \(T\) also intersects it in one such system.) This gives the following details.

In particular, the conic section \(K_1\) drawn through \(R\), \(S\), \(T\) may osculate the curve at another point, at which the three points \(A_1\), \(B_1\), \(C_1\) (or \(A\), \(B\), \(C\)) then coincide. According to (I), this can occur at three real points \(R_1\), \(S_1\), \(T_1\) (and at 6 imaginary points \(I_1\)), and these three points must lie with \(R\), \(S\), \(T\) on a conic section \(K_0\). The reciprocal relation also holds: through the points \(R_1\), \(S_1\), \(T_1\) pass three conic sections \(K_0'\) that osculate the curve at \(R\), \(S\), \(T\), respectively. Further, there are 9 conic sections \(K_2\), each of which osculates the curve at one of the points \(R\), \(S\), \(T\) and at one of the points \(R_1\), \(S_1\), \(T_1\) at the same time. Finally, the two associated systems of three points \(R\), \(S\), \(T\) and \(R_1\), \(S_1\), \(T_1\) always lie so that if we draw lines from one point of either system through the points of the other, these three lines always meet the curve at the same three fixed points \(U\), \(V\), \(W\). The nine lines joining the points of the two systems thus meet, three at a time, at the fixed points \(U\), \(V\), \(W\); these points lie on a straight line. They are the real points of inflection of the curve.

The points \(R\), \(S\), \(T\) have the further property that the tangent at each of them and the straight line through the other two meet the curve at the same point, so that the lines \(TS\), \(TR\), \(SR\) and the tangents at \(R\), \(S\), \(T\) \NFolio{S2}{380}intersect the curve at the same three points \(r\), \(s\), \(t\). Likewise, \(R_1\), \(S_1\), \(T_1\) determine three new points \(r_1\), \(s_1\), \(t_1\). These new systems \(r\), \(s\), \(t\) and \(r_1\), \(s_1\), \(t_1\) have all the same properties as the former ones; they are associated with each other, and the 9 lines joining them likewise pass, three at a time, through the points of inflection \(U\), \(V\), \(W\); etc.

III. If only one of the points \(A\), \(B\), \(C\) changes position, all 9 points \(R\), \(I\) change. In particular, if the former come to lie on a straight line \(ABC\), the conic sections \(K\) and \(K_1\) considered above (I) break up into systems of two straight lines. One line of each system is common to all of them: it is the line \(ABC\) just mentioned. The other is \Sp{real} or \Sp{imaginary} according as the conic section in question was real or imaginary before. If we denote these other lines, as we did the conic sections, by \(K\) and \(K_1\), we get the following directly from (I) above:

``A curve of the third order has in general 9 points of inflection, three real \(3R\) and six imaginary \(6I\) (and likewise 9 inflectional tangents \(K\), three real and six imaginary). Twelve triples of the 9 points of inflection lie on straight lines \(K_1\); of these 12 lines \(K_1\), 4 are real and 8 imaginary. They fall into four systems of three, each containing one real and two imaginary lines \(K_1\), which together pass through all 9 points \(R\) and \(I\). In one system the real line passes through the \(3R\), and the two imaginary lines contain the \(6I\) three apiece. In the other three systems the real lines pass through the 3 points \(R\) one apiece and through the 6 points \(I\) two apiece. Through each of the 9 points \(R\), \(I\) pass four lines \(K_1\).''

\SecKey{II27-s3}3. In general, a curve of the third order can be touched in five points at any one of its points \(P\) by a conic section. The two curves then have a sixth point \(A\) in common besides, which is determined as follows. Let the tangent at \(P\) to the curve of the third order intersect it at \(P_1\); let the tangent at \(P_1\) meet it at \(P_2\); then the straight line \(PP_2\) meets it at the required point \(A\).

If we picture the conic sections that touch the curve in five points at any two other points \(Q\) and \(R\), and the respective sixth points \(B\) and \(C\) that it has in common with them, then the following relations, among others, hold:

1) If \(P\), \(Q\), \(R\) lie on a straight line, then \(A\), \(B\), \(C\) lie on a straight line too.

2) If the curve of the third order is touched at \(P\), \(Q\), \(R\) by one and the same conic section, then all 6 points \(P\), \(Q\), \(R\), \(A\), \(B\), \(C\) lie on another conic section; and conversely.

Berlin, June 1845.

\selectlanguage{english}\frenchspacing
\UnitStart{II28}{No. 28}{28. The Circumscribed Quadrilateral (1846)}
\Source{\emph{J.~reine angew. Math.} 32 (1846), pp.~305--310}
\PaperTitle{\NFolio{S2}{383}On the Quadrilateral Circumscribed about a Circle.}
Geometry textbooks contain the theorem:

``\Sp{A circle can be inscribed in a quadrilateral only if the sums of the opposite sides are equal.}''

This theorem is deficient and incomplete; in two respects it is only a fragment. All that was considered was the convex quadrilateral, and even for that only the case in which the circle touches no side on its extension. But since this restriction has already been lifted for the triangle, and instead of \Sp{one} inscribed circle \Sp{four} inscribed circles have been considered, we must take a freer view of the quadrilateral too. The fuller and more comprehensive theorem for the quadrilateral is as follows:

``\Sp{Every quadrilateral in which either the sum of some pair of sides equals the sum of the other two or the difference of some pair of sides equals the difference of the other two is always circumscribed about a circle.}'' And conversely: ``\Sp{In every quadrilateral circumscribed about a circle, for any two sides either their sum or their difference equals the sum or the difference, respectively, of the other two sides.}''

This theorem applies equally to all three kinds of simple quadrilaterals: \Sp{convex}, \Sp{concave} (with a reentrant angle), and \Sp{crossed}.

The two kinds of condition on the \Sp{sum} or \Sp{difference} of the sides of the quadrilateral always hold \Sp{at the same time}; but the condition on the sum holds in only \Sp{one} way, and that on the difference in \Sp{two} different ways. If \(a\), \(b\), \(c\), \(d\) are the sides, apart from their order around the quadrilateral, and if in order of magnitude
\[a > b > c > d, \tag{1}\]
\NFolio{S2}{384}then we have \Sp{at the same time} the three equations
\[\left\{\begin{aligned} a+d &= b+c, \\ a-c &= b-d, \\ a-b &= c-d, \end{aligned}\right. \tag{2}\]
each of which implies the other two. Conversely, if four straight segments \(a\), \(b\), \(c\), \(d\) are given subject to one of these conditions and we join them in any order to form a quadrilateral, then by the theorem it is always circumscribed about a circle. But the four sides can follow one another in only three essentially different orders, so in this respect there are only three different quadrilaterals \(V_1\), \(V_2\), and \(V_3\), which are most easily distinguished by their opposite sides, namely:
\[\begin{aligned} V_1 &= abdc \text{ with opposite sides } a \text{ and } d, b \text{ and } c; \\ V_2 &= abcd \text{ with opposite sides } a \text{ and } c, b \text{ and } d; \\ V_3 &= acbd \text{ with opposite sides } a \text{ and } b, c \text{ and } d. \end{aligned}\]

The quadrilateral is not determined by its four sides; on the contrary, its shape can change in infinitely many ways. It can even pass from one of the three main kinds (convex, concave, and crossed) into the others. Of the infinitely many shapes that each of the three quadrilaterals in question \(V_1\), \(V_2\), \(V_3\) can take by continuous variation, let us single out six. They are shown under I, II, III, IV, V, and VI in the groups of \Go{en-fig-II28.1}{figures 1}, \Go{en-fig-II28.2}{2}, \Go{en-fig-II28.3.I}{3}, Plates XVII--XIX. In all three cases Fig. I is a convex quadrilateral, and the other five come from it simply by flexing it. Let us look at them one by one.

\Sp{Fig.} 1. Here we can pass from I to either triangle II or triangle III; in the former case the diagonal \(AC\) reaches a maximum, in the latter the diagonal \(DB\). II and III then pass into the concave quadrilaterals IV and V, and each of these can finally be reduced to the limiting case, the straight line VI, where both diagonals \(AC\) and \(DB\) reach their minima at the same time.

\Figs{\OneFig{II28.1}{1}}
\Sp{Fig.} 2. Here we can pass from I to triangle II, at which point the diagonal \(AC\) reaches a maximum. II then passes into the concave quadrilateral III, and this in turn into IV, where the side \(d\) lies along \(a\) and the diagonal \(DB\) reaches a minimum. IV then passes into the crossed quadrilateral V, and this at last into the straight line VI, where \(DB\) reaches its maximum and \(AC\) its minimum at the same time. But we can also pass directly from the convex quadrilateral I to the straight line VI by lengthening the diagonal \(DB\) to its maximum.

\Figs{\OneFig{II28.2}{2}}
\Sp{Fig.} 3. Here triangle II comes from I, with \(AC\) at its maximum; then from II comes the concave quadrilateral III; from this comes the transitional case IV, where \(d\) lies along \(a\) and \(DB\) reaches a minimum; and from this \NFolio{S2}{385}in turn comes the crossed quadrilateral V, which finally passes into the straight line VI, at which point \(DB\) reaches a maximum and \(AC\) a minimum at the same time. Here too we can pass directly from I to the straight line VI.

\Figs{\OneFig{II28.3.I}{3, I}\FigGap \OneFig{II28.3.II}{3, II}\FigGap \OneFig{II28.3.III}{3, III}\FigGap \OneFig{II28.3.IV}{3, IV}\FigGap \OneFig{II28.3.V}{3, V}\FigGap \OneFig{II28.3.VI}{3, VI}}
Each of the two quadrilaterals \(V_2\) and \(V_3\) can thus be of any of the three kinds, convex, concave, or crossed, whereas the quadrilateral \(V_1\) can be convex or concave but not crossed, because in a crossed quadrilateral the sums of the opposite sides can never be equal.

As for the position of the inscribed circle relative to the quadrilateral, it lies inside all quadrilaterals \(V_1\), but outside all quadrilaterals \(V_2\) and \(V_3\). For the six shapes above, the details are as follows.

\Sp{Fig.} 1. In I the circle touches each side between its endpoints; in II it touches the sides \(b\) and \(d\) at their common endpoint \(B\); in IV it touches the extensions of the sides \(b\) and \(d\) beyond \(B\); and in VI it reduces to its center, which lies between \(B\) and \(D\). The cases III and V are analogous to II and IV.

\Sp{Fig.} 2 and \Go{en-fig-II28.3.I}{3}. In I the circle touches all the sides on their extensions; in II it touches two sides at the point \(B\) and the other two on their extensions beyond \(A\) and \(C\), so that it lies outside the triangle \(ADC\); in III it touches the sides meeting at \(B\) between their endpoints, and the other two on their extensions beyond \(A\) and \(C\); in IV it touches the two sides \(a\) and \(d\) at their common endpoint \(A\), and of the other two it touches one between its endpoints and the other on its extension; in V it touches the crossing sides between their endpoints and the other two on their extensions beyond \(A\) and \(C\), so that it lies between these vertices \(A\) and \(C\); finally, in VI the circle reduces to its center.

To distinguish the circles inscribed in the quadrilaterals \(V_1\), \(V_2\), \(V_3\), let us denote them by \(K_1\), \(K_2\), \(K_3\) and their radii by \(r_1\), \(r_2\), \(r_3\), respectively. Each of these circles can in general vary in size within a limited range. Its radius can decrease continuously until it becomes zero, but it cannot increase without bound, only up to a definite maximum, which we must specify more precisely.

Set
\[\left\{\begin{aligned} a+d &= b+c = s, \\ a-c &= b-d = t, \\ a-b &= c-d = u. \end{aligned}\right. \tag{3}\]

\NFolio{S2}{386}These equations express, respectively, the relations between opposite sides in the three quadrilaterals \(V_1\), \(V_2\), \(V_3\). If the maxima of the radii \(r_1\), \(r_2\), \(r_3\) are denoted by \(R_1\), \(R_2\), \(R_3\), then we have
\[R_1 = \frac{\sqrt{abcd}}{s}; \quad R_2 = \frac{\sqrt{abcd}}{t}; \quad R_3 = \frac{\sqrt{abcd}}{u}, \tag{4}\]
and hence
\[R_1:R_2:R_3 = \frac{1}{s}:\frac{1}{t}:\frac{1}{u}; \tag{5}\]
and since \(s > t > u\), we also have
\[R_3 > R_2 > R_1. \tag{6}\]

From this it is easy to tell when the following problem is possible and when it is not.

``\Sp{A quadrilateral whose sides are given and also satisfy the conditions} (2) \Sp{above is to be circumscribed about a given circle \(K\).}''

If \(R\) is the radius of the given circle, and if \(R > R_3\), the problem is impossible. If, on the other hand, \(R < R_1\), 6 real solutions are possible: two different quadrilaterals of each of the three types \(V_1\), \(V_2\), \(V_3\) are possible. If further \(R > R_1\) but \(R < R_2\), 4 real solutions are possible: two for each of the quadrilaterals \(V_2\) and \(V_3\). And finally, if \(R > R_2\) and \(R < R_3\), only two different quadrilaterals \(V_3\) are possible. The quadrilaterals thus found to be possible are to be constructed.

There may also be special cases for the three quadrilaterals \(V_1\), \(V_2\), \(V_3\). Some or even all of the sides may be equal to one another without disturbing the condition (2) above. Namely, we may have
\[b = c, \tag*{\(\alpha\))}\]
or
\[a = b, \text{ and } c = d, \tag*{\(\beta\))}\]
or
\[a = b = c = d. \tag*{\(\gamma\))}\]

In case (\(\alpha\)) every distinction between the quadrilaterals \(V_2\) and \(V_3\) disappears, and the maxima (4) above reduce to
\[R_1 = \frac{1}{2}\sqrt{ad}; \quad R_2 = R_3 = \frac{b\sqrt{ad}}{a-b}. \tag{7}\]

In case (\(\beta\)) the quadrilaterals \(V_1\) and \(V_2\) become identical, but the circles \(K_1\) and \(K_2\) remain distinct, so that two distinct circles are inscribed in the same quadrilateral \(V_1\) at once. The quadrilateral \(V_3\) becomes a parallelogram, the circle \(K_3\) inscribed in it becomes infinitely large, and its center is infinitely distant. The \NFolio{S2}{387}maxima here are
\[R_1 = \frac{ac}{a+c}; \quad R_2 = \frac{ac}{a-c}; \quad R_3 = \frac{ac}{0} = \infty. \tag{8}\]

In case (\(\gamma\)) all three quadrilaterals are equal; they are rhombi, and for the maxima we have
\[R_1 = \frac{1}{2}a; \quad R_2 = R_3 = \frac{a}{0} = \infty. \tag{9}\]

Extend the sides of a simple quadrilateral, and we get the complete quadrilateral, which then consists of three simple quadrilaterals, one convex, one concave, and the third crossed. If one of these simple quadrilaterals is circumscribed about a circle, the other two and the complete quadrilateral are circumscribed about the same circle as well. And conversely: any four tangents to a circle form a circumscribed complete quadrilateral consisting of three simple quadrilaterals, all circumscribed about the same circle, so that the sides of each satisfy the condition (2) above.

Let \Go{en-fig-II28.4}{Fig. 4} be a complete quadrilateral. The three simple quadrilaterals it contains are
\[\begin{aligned} \text{the convex } ABCDA &= \mathfrak{A}, \\ \text{the concave } EDFBE &= \mathfrak{B}, \\ \text{the crossed } AECFA &= \mathfrak{C}. \end{aligned}\]

\Figs{\OneFig{II28.4}{4}}
To judge just by looking at the figure, the inscribed circle can have only two positions relative to the complete quadrilateral: it lies either
\[\text{in the region } X \tag*{\(\alpha\))}\]
or
\[\text{in the region } Y. \tag*{\(\beta\))}\]

In case (\(\alpha\)) the sums of opposite sides are equal in the quadrilaterals \(\mathfrak{A}\) and \(\mathfrak{B}\), and the differences of opposite sides are equal in \(\mathfrak{C}\); or, in \(\mathfrak{C}\) the sums of the sides at the vertices \(A\) and \(C\) are equal. Thus we have
\[\left\{\begin{aligned} AB+CD &= AD+CB, \\ BE+DF &= BF+DE, \\ AE+AF &= CE+CF. \end{aligned}\right. \tag{10}\]

In case (\(\beta\)) the differences of opposite sides are equal in each of the three simple quadrilaterals; or, the sides at the vertices have equal sums: in \(\mathfrak{A}\) at \(A\) and \(C\), in \(\mathfrak{B}\) at \(E\) and \(F\), and in \(\mathfrak{C}\) at \(E\) and \(F\). In symbols, then,
\[\left\{\begin{aligned} AB+AD &= CB+CD, \\ EB+ED &= FB+FD, \\ EA+EC &= FA+FC. \end{aligned}\right. \tag{11}\]

\NFolio{S2}{388}This shows how, given one of the three simple quadrilaterals \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) subject to condition (2), we can tell what holds for the other two and where the circle lies. For example, in the crossed quadrilateral \(\mathfrak{C}\) the circle always lies between the opposite vertices (\(A\) and \(C\), or \(E\) and \(F\)) at which the sides meeting there have equal sums; etc.

\Sp{Remark.} The theorem above on the plane quadrilateral circumscribed about a circle, as well as the other considerations about it, apply in the same way to the spherical quadrilateral.

\selectlanguage{english}\frenchspacing
\UnitStart{II29}{No. 29}{29. Solution of a Geometric Problem (1848)}
\Source{\emph{J.~reine angew. Math.} 37 (1848), pp.~161--192}
\PaperTitle{\NFolio{S2}{391}An Elementary Solution of a Geometrical Problem, and on Some Related Properties of Conic Sections.}
\Head{\SecKey{II29-s1}§ 1.}
\Sp{Problem} I. ``\Sp{From the apex \(C\) of a triangle \(ABC\), draw to a point \(D\) on the base \(AB\) a straight line \(CD\) whose square bears to the rectangle under the segments of the base, \(AD\) and \(BD\), a given ratio, say \(m:n\).}'' And

II. ``\Sp{If the base \(AB\) is given in length and position, find the limiting position of the apex \(C\) beyond which the requirement} (I) \Sp{becomes impossible.}''

\Head{\HeadMark{II29-h4854}{First Solution}First Solution.}
Set \(m:n = q\); then we must have
\[CD^2 = q\cdot AD\cdot BD.\]

I. First, the construction of the required line \(CD\), and the question of when it is possible or impossible, are easily settled as follows.

Draw the circle circumscribed about the triangle \(ABC\) (Plate XX, \Go{en-fig-II29.1}{Fig. 1}), and draw parallel to its base two lines \(U\) and \(V\) whose common distance \(p\) from the base is to the altitude \(h\) of the triangle as \(n:m\), so that
\[h:p = m:n = q.\]

\Figs{\OneFig{II29.1}{1}}
Now draw from the apex \(C\), through the intersections \(E\) and \(E_1\), \(F\) and \(F_1\) of the parallels \(U\), \(V\) with the circle, the lines \(CE\), \(CE_1\), \(CF\), \(CF_1\), which meet the base at \(D\) and \(D_1\), \(\mathfrak{D}\) and \(\mathfrak{D}_1\). Then \NFolio{S2}{392}\(CD\), \(CD_1\), \(C\mathfrak{D}\), \(C\mathfrak{D}_1\) are the four distinct lines that satisfy requirement (I). For the circle gives, for example,
\[CD\cdot DE = AD\cdot DB,\]
and the construction gives
\[CD:DE = h:p = q,\]
so
\[CD^2 = q\cdot AD\cdot DB.\]

Of the four points on the base to which the required lines are drawn, two, \(D\) and \(D_1\), always lie between the endpoints of the base \(AB\), whereas the other two, \(\mathfrak{D}\) and \(\mathfrak{D}_1\), lie on its extension: either one on each side, as in \Go{en-fig-II29.1}{Fig. 1} on Plate XX, or both on the same side, as in \Go{en-fig-II29.2}{Fig. 2} on Plate XX, according as \(m > n\) or \(m < n\), respectively. If in particular \(m = n\) and \(h = p\), then \(V\) passes through the apex \(C\), \(F\) coincides with \(C\), and \(C\mathfrak{D}_1\) falls on \(V\), so that the point \(\mathfrak{D}_1\) recedes to infinity, and the line \(C\mathfrak{D}\) becomes the tangent to the circle at the point \(C\).

\Figs{\OneFig{II29.2}{2}}
It is now also clear how the four lines we have constructed can become impossible or imaginary in pairs. For depending on the given quantities \(m\), \(n\), \(h\), one or the other of the parallels \(U\) or \(V\), or both at once, can lie beyond the circle, in which case one or both pairs of lines become impossible. In the transitional case where one of the parallels \(U\) or \(V\) touches the circle, the two lines of the corresponding pair coincide.

\Sp{Remark.} The four lines \(CD\), \(CD_1\), \(C\mathfrak{D}\), \(C\mathfrak{D}_1\), or, more simply, \(d\), \(d_1\), \(\delta\), \(\delta_1\), make equal angles, in pairs, with the legs of the triangle, \(CA\) and \(CB\), or \(a\) and \(b\). Namely,
\[\begin{aligned} \text{angle } (ad) &= (bd_1), & \text{ and } \text{angle } (a\delta) &= (b\delta_1), \\ \text{since arc } AE &= BE_1, & \text{ and } \text{arc } AF &= BF_1. \end{aligned}\]

It follows conversely \Sp{that if we draw two lines from the apex of a triangle to its base that make equal angles with the legs and lie either both inside or both outside the triangle, the squares of these lines always bear the same ratio to the rectangles under the respective segments of the base,} that is,
\[d^2:AD\cdot DB = d_1^2:AD_1\cdot D_1B, \text{ or } \delta^2:A\mathfrak{D}\cdot \mathfrak{D}B = \delta_1^2:A\mathfrak{D}_1\cdot \mathfrak{D}_1B.\]

If in particular the line \(CE_1\) is a diameter of the circle (Plate XX, \Go{en-fig-II29.1}{Fig. 1}), then the angle \(CEE_1\) is a right angle, and consequently \(CD\), or \(d\), is the perpendicular from the apex \(C\) to the base \(AB\). Thus we have the familiar theorem: ``\Sp{If we draw from a vertex of a triangle} \NFolio{S2}{393}\Sp{the diameter of the circumscribed circle and the perpendicular to the opposite side, they make equal angles with the adjacent sides.}''

Suppose for a moment that the triangle \(ABC\) is given but \(p\), or \(q = h:p\), is undetermined. Then it is clear that \(q\) reaches a \Sp{minimum} when the parallel \(U\) or \(V\) touches the circle at \(E_0\) or \(F_0\) (Plate XX, \Go{en-fig-II29.2}{Fig. 2}). At that point \(d\) and \(d_1\) coincide in one line \(d_0\), or \(\delta\) and \(\delta_1\) in one line \(\delta_0\), so these lines \(d_0\) and \(\delta_0\) bisect the (interior and exterior) angles at the apex \(C\). Let \(D_0\) and \(\mathfrak{D}_0\) be the points at which these lines meet the base. Then \(d_0^2:AD_0\cdot BD_0\) on the one hand and \(\delta_0^2:A\mathfrak{D}_0\cdot B\mathfrak{D}_0\) on the other are minima. --- If in particular the triangle is right-angled at the apex \(C\), then
\[d_0^2:AD_0\cdot BD_0 = \delta_0^2:A\mathfrak{D}_0\cdot B\mathfrak{D}_0.\]

II. Now for the second question, about the limiting position of the apex \(C\) when the base \(AB\) is taken as fixed and \(q\) as given. This is easily answered as follows, separately for the interior lines \(d\), \(d_1\) and for the exterior lines \(\delta\), \(\delta_1\).

A. We have already seen that \(d\) and \(d_1\) are possible only as long as the parallel \(U\) intersects the circle, so the case when \(U\) just touches the circle is the limit. Then the point \(E_1\) coincides with \(E\), \(D_1\) with \(D\), and the line \(d_1\) with \(d\). The point \(E\) (Plate XX, \Go{en-fig-II29.3}{Fig. 3}) is the midpoint of the arc \(AEB\), and its locus---as the triangle and its circumscribed circle vary---is the straight line \(Y\) perpendicular to the base \(AB\) at its midpoint \(M\). The line \(d\) bisects the angle \((ab)\) at the apex \(C\). If under these conditions we set \(AD = a_1\), \(BD = b_1\), and \(a_1+b_1 = 2\gamma\), or \(MA = MB = \gamma\), we first have
\[d^2 = qa_1b_1 \tag{1}\]
and
\[\frac{a}{a_1} = \frac{b}{b_1}. \tag{2}\]
Since by a familiar theorem about the triangle
\[ab = d^2+a_1b_1,\]
it follows further from (1) that
\[ab = (1+q)a_1b_1 = \frac{1+q}{q}d^2. \tag{3}\]
From (2) and (3) it follows that
\[\sqrt{1+q} = \frac{a}{a_1} = \frac{b}{b_1}, \tag{4}\]
and from this in turn that
\[a+b = (a_1+b_1)\sqrt{1+q} = 2\gamma\sqrt{1+q}, \tag{5}\]
\NFolio{S2}{394}that is, the sum of the legs \(a+b\) is constant. For this constant, set
\[2\gamma\sqrt{1+q} = 2\alpha, \text{ and } \alpha^2-\gamma^2 = \beta^2;\]
then
\[\frac{\alpha}{\gamma} = \sqrt{1+q} = \frac{a}{a_1} = \frac{b}{b_1}, \tag{6}\]
or
\[\frac{\alpha^2}{\gamma^2} = 1+q = \frac{ab}{a_1b_1}; \quad \frac{\beta^2}{\alpha^2} = \frac{q}{1+q} = \frac{d^2}{ab}; \quad \frac{\beta^2}{\gamma^2} = q = \frac{d^2}{a_1b_1} \tag{7}\]
and
\[d = \frac{\beta}{\alpha}\sqrt{ab} = \frac{\beta}{\gamma}\sqrt{a_1b_1}. \tag{8}\]
Set also \(CE = e\), \(DE = f\), and \(AE = BE = g\); then
\[d:f = h:p = q, \text{ and } e = d+f,\]
or
\[d = qf, \text{ and } e = (1+q)f = \frac{1+q}{q}d, \tag{9}\]
and further
\[e:d:f = \alpha^2:\beta^2:\gamma^2 \tag{10}\]
and
\[de = ab; \quad df = a_1b_1; \quad ef = \frac{1}{q}ab = \frac{\gamma^2}{\beta^2}ab. \tag{11}\]

\Figs{\OneFig{II29.3}{3}}
Since the triangles \(DEB\) and \(DAC\) are similar, we have
\[\frac{g}{f} = \frac{a}{a_1} = \frac{\alpha}{\gamma} = \text{ etc. (6)}, \tag{12}\]
and further
\[g = \frac{\alpha}{\gamma}f = \frac{\gamma}{\alpha}e = \frac{\alpha\gamma}{\beta^2}d = \frac{\gamma}{\beta}\sqrt{ab}. \tag{13}\]
If we denote the angle \((ab)\) or \(ACB\) by \(\varphi\) and note that angle \(BAE = \frac{1}{2}\varphi\), then
\[\cos\frac{1}{2}\varphi = \frac{\gamma}{g} = \frac{\beta}{\sqrt{ab}},\]
or
\[\sqrt{ab}\cos\frac{1}{2}\varphi = \beta. \tag{14}\]

Besides solving the problem above, these equations give many propositions about the ellipse, some of them familiar. In words, they say the following:

``\Sp{All triangles \(ABC\) whose apices \(C\) lie on the required boundary have this in common: the line \(d\) bisects the angle \((ab)\) at the apex; the legs \(a\) and \(b\) bear a constant ratio to the segments \(a_1\) and \(b_1\) of the base adjoining them, namely as} \NFolio{S2}{395}\Sp{\(\sqrt{1+q}:1\); hence the sum \(2\alpha\) of the legs is also constant and is to the base \(2\gamma\) likewise as \(\sqrt{1+q}:1\)} (6); etc.'' Or:

``\Sp{The boundary sought is an ellipse whose foci are the endpoints \(A\), \(B\) of the fixed base, and whose major axis \(2\alpha\) is to the base, or twice the eccentricity, \(2\gamma\), as \(\sqrt{1+q}:1\); or its semimajor axis \(\alpha\), semiminor axis \(\beta\), and eccentricity \(\gamma\) are in the ratio \(\sqrt{1+q}:\sqrt{q}:1\).}''

``\Sp{Every ellipse has the following properties: If from any point \(C\) on it we draw the two focal radii \(a\), \(b\) and construct the normal \(CE\), the normal always divides the part \(AB\) of the principal axis \(X\) between the foci into segments \(a_1\) and \(b_1\) that bear a constant ratio to the focal radii adjoining them, namely \(\gamma:\alpha\),} that is, \Sp{the ratio of the eccentricity to the semimajor axis.}'' ``\Sp{Likewise, the rectangle under these segments, \(a_1b_1\), bears a constant ratio to the square \(d^2\) of the normal---taking the normal as far as the principal axis \(X\)---namely \(\gamma^2:\beta^2\),} that is, \Sp{the ratio of the square of the eccentricity to the square of the semiminor axis.}'' ``\Sp{Similarly, the square of the normal, \(d^2\), bears a constant ratio to the rectangle under the focal radii, \(ab\), namely \(\beta^2:\alpha^2\),} that is, \Sp{the ratio of the squares of the semi-axes;} etc. (7).'' ``\Sp{The three segments of the normal between its foot \(C\) and its points of intersection \(D\), \(E\) with the axes \(X\), \(Y\) are in a constant ratio, namely as the squares of the semi-axes and of the eccentricity: \(e:d:f = \alpha^2:\beta^2:\gamma^2\)} (10); \Sp{so the parts \(d\) and \(e\) of the normal up to the axes \(X\), \(Y\) are inversely proportional to the squares of the respective semi-axes;} etc.'' ``\Sp{The rectangle \(de\) under the parts \(d\), \(e\) of the normal up to the axes equals the rectangle \(ab\) under the focal radii;} etc. (11).'' --- ``\Sp{The line \(g\) joining one of the foci to the point of intersection \(E\) of the normal and the second axis \(Y\) is to the part of the normal up to that axis, \(e\), as the eccentricity is to the semimajor axis} (13), \Sp{and to the part of the normal between the axes, \(f\), as the semimajor axis is to the eccentricity} (13); \Sp{so that \(g\) is the mean proportional between \(e\) and \(f\), or \(g^2 = ef\),} etc.'' --- ``\Sp{The mean proportional \(\sqrt{ab}\) between the focal radii \(a\) and \(b\), multiplied by the cosine of half the angle between them, \(\frac{1}{2}\varphi\), is constant, namely equal to the semiminor axis \(\beta\)} (14).''

\NFolio{S2}{396}Write the radius as \(CM = \beta_{1}\), and imagine the conjugate radius \(MH = \alpha_{1}\) drawn. The latter, as we know, equals the mean proportional between the focal radii \(a\) and \(b\) from \(C\), so \(\alpha_{1} = \sqrt{ab}\), and thus by (14)
\[\alpha_{1}\cos\frac{1}{2}\varphi = \beta.\]

If the angle enclosed by the focal radii from the vertex \(H\) is denoted by \(\psi\), we likewise have
\[\beta_{1}\cos\frac{1}{2}\psi = \beta.\]

Now, as we know, \(\alpha_{1}^{2}+\beta_{1}^{2} = \alpha^{2}+\beta^{2}\); so for the angles \(\varphi\) and \(\psi\) we readily get the interesting relation:
\[\operatorname{tang}\frac{1}{2}\varphi^{2}+\operatorname{tang}\frac{1}{2}\psi^{2} = \frac{\gamma^{2}}{\beta^{2}} = \frac{1}{q}, \tag{15}\]
that is, ``\Sp{The angles formed by the two pairs of focal radii drawn from the vertices \(C\), \(H\) of any two conjugate radii of the ellipse have this property: the sum of the squares of the tangents of the half angles is constant, namely equal to the square of the eccentricity divided by the square of the semiminor axis.}''

At the vertices of the axes, \(\operatorname{tang}\frac{1}{2}\varphi^{2} = \frac{\gamma^{2}}{\beta^{2}}\) and \(\operatorname{tang}\frac{1}{2}\psi^{2} = 0\), as they should be.

For the special ellipse whose axes are in the same ratio as the diagonal of a square to its side, or for which \(\alpha^{2} = 2\beta^{2} = 2\gamma^{2}\), we have
\[\operatorname{tang}\frac{1}{2}\varphi^{2}+\operatorname{tang}\frac{1}{2}\psi^{2} = 1. \tag{16}\]

For this special ellipse, similar interesting modifications occur throughout the equations and propositions above. It corresponds to the problem posed in the particular case where the square of the line \(CD\), or \(d\), to be drawn from the apex \(C\) of the triangle is to equal the rectangle under the segments \(AD\) and \(BD\) of the base, or \(q = 1\).

B. Much the same holds for the exterior lines \(\delta\) and \(\delta_{1}\). They are possible only as long as the parallel \(V\) intersects the circle. If it touches the circle, \(C\) is on the boundary sought, and then the point \(F_{1}\) coincides with \(F\), \(\mathfrak{D}_{1}\) with \(\mathfrak{D}\), and the line \(\delta_{1}\) with \(\delta\). The point \(F\) is then the midpoint of the arc \(AFB\), so that its locus is the same axis \(Y\) perpendicular to the base \(AB\) at its midpoint \(M\), and \(\delta\) bisects the exterior angle at the apex \(C\) of the triangle. For this case set
\[A\mathfrak{D} = a_{2}; \quad B\mathfrak{D} = b_{2}; \text{ and } AB = 2\gamma = b_{2}-a_{2};\]
then, just as above (A), we have \NFolio{S2}{397}\[\delta^{2} = qa_{2}b_{2}, \tag{1}\]
\[\frac{a}{a_{2}} = \frac{b}{b_{2}}, \tag{2}\]
\[ab = a_{2}b_{2}-\delta^{2} = (1-q)a_{2}b_{2} = \frac{1-q}{q}\delta^{2}, \tag{3}\]
\[\sqrt{1-q} = \frac{a}{a_{2}} = \frac{b}{b_{2}}, \tag{4}\]
and
\[b-a = (b_{2}-a_{2})\sqrt{1-q} = 2\gamma\sqrt{1-q}; \tag{5}\]
that is, the difference of the legs \(a\), \(b\) of the triangle is constant. Set
\[2\gamma\sqrt{1-q} = 2\alpha, \text{ and } \gamma^{2}-\alpha^{2} = \beta^{2};\]
then
\[\frac{\alpha}{\gamma} = \sqrt{1-q} = \frac{a}{a_{2}} = \frac{b}{b_{2}}, \tag{6}\]
\[\frac{\alpha^{2}}{\gamma^{2}} = 1-q = \frac{ab}{a_{2}b_{2}}; \quad \frac{\beta^{2}}{\alpha^{2}} = \frac{q}{1-q} = \frac{\delta^{2}}{ab}; \quad \frac{\beta^{2}}{\gamma^{2}} = q = \frac{\delta^{2}}{a_{2}b_{2}}, \tag{7}\]
and
\[\delta = \frac{\beta}{\alpha}\sqrt{ab} = \frac{\beta}{\gamma}\sqrt{a_{2}b_{2}}. \tag{8}\]
If we set \(CF = e\), \(\mathfrak{D}F = f\), and \(AF = BF = g\), then further
\[\delta:f = h:p = q, \text{ and } e = f-\delta,\]
or
\[\delta = qf, \text{ and } e = (1-q)f = \frac{1-q}{q}\delta, \tag{9}\]
\[e:\delta:f = \alpha^{2}:\beta^{2}:\gamma^{2}, \tag{10}\]
and
\[\delta e = ab; \quad \delta f = a_{2}b_{2}; \quad ef = \frac{1}{q}ab = \frac{\gamma^{2}}{\beta^{2}}ab. \tag{11}\]
Since the triangles \(\mathfrak{D}BF\) and \(\mathfrak{D}CA\) are similar, we have further
\[\frac{g}{f} = \frac{a}{a_{2}} = \frac{\alpha}{\gamma} = \text{ etc. (6)}, \tag{12}\]
or
\[g = \frac{\alpha}{\gamma}f = \frac{\gamma}{\alpha}e = \frac{\alpha\gamma}{\beta^{2}}\delta = \frac{\gamma}{\beta}\sqrt{ab}. \tag{13}\]
If the exterior angle at the apex \(C\) is denoted by \(\varphi_{1}\), we have
\[\cos\frac{1}{2}\varphi_{1} = \frac{\gamma}{g} = \frac{\beta}{\sqrt{ab}},\]
or
\[\sqrt{ab}\cos\frac{1}{2}\varphi_{1} = \beta. \tag{14}\]
In words, these various equations say much the same as those in (A) above, for example:

\NFolio{S2}{398}``\Sp{All triangles whose apices \(C\) lie on the boundary sought have the property that the line \(\delta\) bisects the exterior angle at the apex; that the legs \(a\), \(b\) bear a constant ratio to the segments \(a_{2}\), \(b_{2}\) of the base adjoining them, namely \(\sqrt{1-q}:1\)} (4), \Sp{and that therefore the difference \(2\alpha\) of the legs (\(b-a\), or \(a-b\)) is constant} (5) \Sp{and is likewise to the base \(2\gamma\) as \(\sqrt{1-q}:1\)} (6), etc.'' Or:

``\Sp{In the present case the boundary sought is a hyperbola whose foci are the endpoints \(A\), \(B\) of the fixed base, and whose principal axis \(2\alpha\) is to the base, or twice the eccentricity, \(2\gamma\), as \(\sqrt{1-q}:1\); or whose semi-axes \(\alpha\), \(\beta\) and eccentricity \(\gamma\) are in the ratio \(\sqrt{1-q}:\sqrt{q}:1\) (if we take \(\beta\) to be real).}''

For the hyperbola the equations give properties analogous to those above for the ellipse; I need only mention the analogy.

As we see, here we must have \(q < 1\), and hence \(\delta^{2} < a_{2}b_{2}\), for the hyperbola to be \Sp{real}.

If in particular \(q = \frac{1}{2}\), then the hyperbola becomes \Sp{equilateral}, namely \(\alpha = \beta = \frac{1}{2}\gamma\sqrt{2}\), and the formulas and propositions undergo modifications like those above for the special ellipse for which \(q = 1\).

\Sp{Remark.} Thus, in general, the boundary required in problem (II) consists of two conic sections, an ellipse and a hyperbola, which are confocal and also have their second axis \(2\beta\) in common (apart from the fact that it is imaginary for the hyperbola); their principal axes are in the ratio \(\sqrt{1+q}:\sqrt{1-q}\). The conic sections intersect at four points \(C_{0}\), and at right angles. So there are four such special (congruent) triangles \(ABC_{0}\) whose apices \(C_{0}\) lie on both conic sections at once. For each of these triangles, then,
\[d^{2}:a_{1}b_{1} = \delta^{2}:a_{2}b_{2} = q,\]
from which we conclude that they are right-angled at the apex \(C_{0}\) (see above, p. 392, Remark on Problem I). It follows:

``\Sp{If the base \(AB\) remains fixed in length and position while the ratio \(q\) varies, the two conic sections vary too, but the locus of their four points of intersection \(C_{0}\) is a circle with the fixed base as its diameter.}'' Or

``\Sp{If a triangle \(ABC_{0}\) whose base \(AB\) is given in a fixed position is to have the property that the squares of the two lines \(d\) and \(\delta\) bisecting the angles \(\varphi\) and \(\varphi_{1}\) at the apex \(C_{0}\) bear the same ratio to the rectangles under the respective} \NFolio{S2}{399}\Sp{segments of the base, then it must be right-angled at the apex, or the locus of its apex \(C_{0}\) is a circle with the base as its diameter.}''

Suppose the two conic sections, the ellipse and the hyperbola, or more briefly \(E\) and \(H\), are drawn. Together they divide the plane into 7 parts or regions \(R\). Of these regions, 1) two congruent regions \(R_{1}\) lie inside both \(E\) and \(H\); 2) one \(R_{e}\) lies inside \(E\) alone; 3) two congruent regions \(R_{h}\) lie inside \(H\) alone; and finally 4) two congruent regions \(R_{0}\) lie outside both \(E\) and \(H\). Now for the apex \(C\) of the triangle \(ABC\): 1) if it lies in one of the two regions \(R_{1}\), two lines \(d\) (that is, \(d\) and \(d_{1}\)) as well as two lines \(\delta\) are possible; 2) if it lies in the region \(R_{e}\), only two lines \(d\) are possible; 3) if it lies in one of the two regions \(R_{h}\), there are only two lines \(\delta\); and finally 4) if it lies in one of the two regions \(R_{0}\), there is neither \(d\) nor \(\delta\), that is, problem (I) is impossible.

\Head{\HeadMark{II29-h4888}{Second Solution}Second Solution.}
The following consideration gives a clear picture of the boundary required in problem (II).

If the point of division \(D\) is chosen anywhere on the given base \(AB\), then, if \(q\) is given as well, the length of the line \(CD\), or \(d\), is determined, since we must have \(d^{2} = q\cdot AD\cdot BD\). Thus for each point of division \(D\) the locus of the apex \(C\) of the triangle is a circle with center \(D\) and radius \(d\). And so it is clear that the common envelope \(E\) of all these circles \(D\) is the boundary sought. Each circle is touched by the envelope \(E\) at the two points \(C\) where it is intersected by the circle next to it, or, if we may put it that way, where it is intersected by the one that coincides with it (or by itself). At any other point \(C_{1}\) one of the remaining circles intersects it, but only one. Those two points of contact \(C\) can easily be found geometrically, for example by using the property of the centers of similitude of two circles.

Let \(D\) and \(D_{1}\) be two of the circles just described, and let \(F\) and \(F_{1}\) be their centers of similitude. Then the latter are harmonic (not only with respect to the centers \(D\) and \(D_{1}\), but also) with respect to the given points \(A\) and \(B\), as is easy to show. Let an external common tangent \(t\), which therefore passes through the external center of similitude \(F\), touch the circles at \(\mathfrak{C}\) and \(\mathfrak{C}_{1}\), respectively, and let \(C_{1}\) be the point of intersection of the circles nearest these points. If \(D\) stays fixed while \(D_{1}\) moves closer to it until it finally coincides with it, the points \(\mathfrak{C}\) and \(C_{1}\) on the fixed circle \(D\) also move closer together, until at last they come together at a point \(C\), which \NFolio{S2}{400}is the required point of contact. At the same time \(\mathfrak{C}_{1}\) comes to coincide with \(C\), and the internal center of similitude \(F_{1}\), which always lies between \(D\) and \(D_{1}\), comes to coincide with \(D\). Thus the two points \(C\) at which an arbitrary circle \(D\) is touched by the envelope \(E\) are found as follows:

``\Sp{For the three points \(A\), \(D\), \(B\), find the fourth harmonic point \(F\) associated with \(D\) and draw tangents from it to the circle \(D\); their points of contact are the two points \(C\) sought.}''

If from one of the points \(C\) just constructed we draw rays \(a\), \(d\), \(b\), \(f\) to the points \(A\), \(D\), \(B\), \(F\), then these rays too are harmonic. And since \(d\) and \(f\) are perpendicular to each other (as a radius and a tangent of the circle \(D\)), they bisect the angles formed by \(a\) and \(b\). This brings us to the same three fundamental equations for the locus of \(C\) as in the first solution (II, A, 1, 2, 3), from which it follows, as it did there, that the envelope \(E\) is an ellipse.

The circle \(D\) can have \Sp{real} or \Sp{imaginary} contact with the envelope \(E\). Which of the two occurs depends on---or, in the construction above, can be seen from---whether tangents from \(F\) to the circle \(D\) are \Sp{possible} or \Sp{not}, that is, whether \(F\) lies \Sp{outside} or \Sp{inside} the circle, or whether \(d\) is \Sp{less} or \Sp{greater} than \(DF\). There are always circles of both kinds, and the special case where exactly \(d = DF\), or, to distinguish it, \(d_{0} = D_{0}F_{0}\), marks the transition from one kind to the other. In this transitional case the two points of contact \(C_{0}\) coincide with \(F_{0}\), and the circle \(D_{0}\) becomes the circle of curvature of the ellipse \(E\) at the vertex \(F_{0}\) of its principal axis \(2\alpha\). The position of the center \(D_{0}\) is determined by the two equations
\[d_{0}^{2} = q\cdot AD_{0}\cdot BD_{0}, \text{ and } MA^{2} = MD_{0}\cdot MF_{0},\]
or, if we set \(MD_{0} = x\) and \(MA = MB = \gamma\), by
\[d_{0}^{2} = q(\gamma^{2}-x^{2}), \text{ and } \gamma^{2} = x(x+d_{0}).\]
From these we get
\[x = \frac{\gamma}{\sqrt{1+q}} = \frac{\gamma^{2}}{\alpha}; \text{ and } d_{0} = \alpha-x = \frac{\beta^{2}}{\alpha}.\]
Of the two points \(D_{0}\) and \(D_{0}'\) thus determined, let the first lie toward \(A\) and the other toward \(B\). The centers of the two kinds of circle \(D\) are now distributed as follows: ``The segment \(D_{0}D_{0}'\) contains the centers of all circles \(D\) with \Sp{real} contact, whereas the centers of the circles \(D\) with \Sp{imaginary} contact lie on the two segments \(AD_{0}\) and \(BD_{0}'\).'' Here
\[D_{0}D_{0}' = \frac{2\gamma^{2}}{\alpha}, \text{ and } AD_{0} = BD_{0}' = \frac{\gamma}{\alpha}(\alpha-\gamma).\]

\NFolio{S2}{401}The points of contact \(C\) of the circles \(D\) with the envelope \(E\) can also be found in the following more roundabout way, which we will consider here for the sake of a proposition to come.

If we draw parallel diameters \(GG_{1} = 2d\) in all the circles \(D\) in any direction \(R\), their endpoints \(G\) and \(G_{1}\) always lie on a conic section \(K\) [for since \(d^{2} = q\cdot AD\cdot BD\), we have \(y^{2} = q(\gamma-x)(\gamma+x)\) if we set \(d = y\), \(MD = x\), and \(MA = \gamma\)]. If we now draw the tangent \(GF\) to this conic section \(K\) at the point \(G\), it meets the axis \(X\) at the very point \(F\) from which tangents drawn to the circle \(D\) give the required points of contact \(C\) (as in the construction above). --- The transitional case mentioned above, that is, the particular circle \(D_{0}\), can be recognized by the fact that the tangent \(GF\) makes equal angles with the direction \(R\) and the axis \(X\), or that \(D_{0}F = D_{0}G\); and according as the tangent makes a \Sp{larger} or a \Sp{smaller} angle with \(R\) than with \(X\), the corresponding circle \(D\) touches the envelope \(E\) in \Sp{real} or \Sp{imaginary} points. Thus for the special conic section \(K_{0}\) that arises when \(R\) is perpendicular to \(X\), the tangent \(GF\) in that case makes an angle of \(45^{0}\) with the axis \(X\); and according as it makes a \Sp{smaller} or \Sp{larger} angle with that axis, \(D\) and \(E\) touch in \Sp{real} or \Sp{imaginary} points. --- Since \(D_{0}F = D_{0}G = D_{0}G_{1}\) in the transitional case, it follows that the tangents \(GF\) and \(G_{1}F\) then form a right angle. We may also remark in passing that the way the conic sections \(K\) are defined shows at once that they have the base \(AB\) as a common diameter (and thus are concentric with one another and with \(E\)), and that the diameter conjugate to it is, for each \(K\), parallel to the corresponding direction \(R\) and, for all \(K\), of constant length. It is also a diameter \(2d\) of the circle \(D\), or \(D_{m}\), whose center falls at \(M\), so that \(2d_{m} = 2\beta = 2\gamma\sqrt{q}\). It follows further that each conic section \(K\) touches the envelope \(E\) at two points \(H\) and \(H_{1}\), namely at the endpoints of a common diameter. This diameter is determined by the fact that the normals (to \(E\)) at its endpoints are parallel to the direction \(R\) in each case. Thus \(E\) is also the envelope of the family of conic sections \(K\), which are all ellipses and lie within the ellipse \(E\). The particular \(K_{0}\) mentioned above shares the axis \(2\beta\) with \(E\) and touches it at the vertices of that axis. --- For the special ellipse above, which occurs when \(q = 1\) and for which \(\alpha = \beta\sqrt{2} = \gamma\sqrt{2}\), \(AB\) is one of the equal conjugate diameters of each conic section \(K\), since \(2d_{m} = 2\beta = 2\gamma\); and so in this case \(K_{0}\) becomes a circle on the diameter \(AB\).

If instead of the point of division \(D\) between \(A\) and \(B\) we take a point of division \(\mathfrak{D}\) on the extension of the base \(AB\), and hence beyond \NFolio{S2}{402}\(A\) or \(B\), and then draw a circle \(\mathfrak{D}\) about it with the line \(\delta\) thus determined as radius, we reach analogous results. Namely, the envelope \(E\) of all the circles \(\mathfrak{D}\) is a hyperbola. The circles fall into two classes, one with \Sp{real}, the other with \Sp{imaginary} contact with \(E\), and the transition from one class to the other is through the circles of curvature \(\mathfrak{D}_{0}\) at the vertices of the principal axis of the hyperbola \(E\), etc. Further: If we draw a system of parallel diameters \(GG_{1}\) in the circles, their endpoints lie on a hyperbola \(K\), which touches the hyperbola \(E\) at two points \(H\) and \(H_{1}\), namely at the endpoints of a common diameter (a \Sp{real} or an \Sp{imaginary} one); etc.

\Sp{Remark.} By considering the geometry in space and using projection, we can get a clear, immediate picture of how the circles \(D\) above have an ellipse \(E\) as their envelope, how the endpoints \(G\) and \(G_{1}\) of any one system of parallel diameters of those circles lie on another ellipse \(K\), etc. Here is how.

Imagine a fixed plane \(p\) through the center \(M\) of a sphere, intersecting it in a great circle \(P\); and further, a (right) cylinder \(T\) circumscribed about the sphere, whose axis \(t\) always passes through \(M\) and is inclined to the plane \(p\) at an arbitrary angle \(\lambda\). The cylinder touches the sphere along a great circle \(\mathfrak{E}\) that shares a diameter \(QR\), or \(Y\), with the circle \(P\). The cylinder \(T\) intersects the plane \(p\) in an ellipse \(E\) with center \(M\) and minor axis \(QR\) (\(2\beta\)). Let \(Z\) be the diameter of the sphere perpendicular to the plane \(p\), and let \(\mathfrak{A}\) and \(\mathfrak{B}\) be its endpoints. Each plane through \(Z\) intersects the sphere in a great circle \(\mathfrak{K}\); if the plane passes in particular through \(Z\) and \(Y\), let the circle be called \(\mathfrak{K}_{0}\). Each circle \(\mathfrak{K}\) has a diameter \(\mathfrak{HH}_{1}\) in common with the fixed circle \(\mathfrak{E}\). The circles \(\mathfrak{K}\) all have the diameter \(\mathfrak{AB}\) (or \(Z\)) in common, and each shares the diameter conjugate to it with the circle \(P\). A movable plane \(p_{1}\) parallel to the plane \(p\) intersects the sphere in a small circle \(\mathfrak{D}\) whose center \(\mathfrak{D}\) has the diameter \(\mathfrak{AB}\) as its locus. The circle \(\mathfrak{D}\) intersects the fixed circle \(\mathfrak{E}\) at two points \(\mathfrak{C}\) that may be real or imaginary. There are, namely, two special circles \(\mathfrak{D}_{0}\) and \(\mathfrak{D}_{0}'\) that only touch the circle \(\mathfrak{E}\), and beyond these \(\mathfrak{D}\) and \(\mathfrak{E}\) no longer intersect in real points, but the line of intersection \(\mathfrak{CC}\) of their extended planes still remains their \Sp{ideal} common chord. The plane of each circle \(\mathfrak{K}\) cuts all the circles \(\mathfrak{D}\) in a system of parallel diameters \(\mathfrak{GG}_{1}\) whose endpoints \(\mathfrak{G}\) and \(\mathfrak{G}_{1}\) lie on \(\mathfrak{K}\); etc.

If we now project these elements described on the sphere in the direction of the cylinder axis \(t\) onto the fixed plane \(p\), we get the following:

\NFolio{S2}{403}The circle \(P\) corresponds to itself. The circle \(\mathfrak{E}\) corresponds to the ellipse \(E\); the perpendicular diameter \(Z\) corresponds to the major axis \(X\) of \(E\); the endpoints \(\mathfrak{A}\) and \(\mathfrak{B}\) correspond to the foci \(A\) and \(B\) of \(E\). Each circle \(\mathfrak{D}\) corresponds to a congruent circle \(D\), whose center \(D\) has as its locus the segment \(AB\) of the axis \(X\); the two points of intersection \(\mathfrak{C}\) of \(\mathfrak{D}\) and \(\mathfrak{E}\) correspond to the two points of contact \(C\) of \(D\) and \(E\); the two special circles \(\mathfrak{D}_{0}\) and \(\mathfrak{D}_{0}'\) correspond to the circles of curvature \(D_{0}\) and \(D_{0}'\) at the vertices of the major axis \(X\). And in general, according as the circle \(\mathfrak{D}\) intersects the circle \(\mathfrak{E}\) or not, \(D\) has real or imaginary contact with \(E\), and the line of intersection \(\mathfrak{CC}\) of the planes of \(\mathfrak{D}\) and \(\mathfrak{E}\) always corresponds to the \Sp{real} or \Sp{ideal} chord of contact \(CC\) of \(D\) and \(E\). The circles \(\mathfrak{K}\) become a family of ellipses \(K\); each system of parallel diameters \(\mathfrak{GG}_{1}\) of the circles \(\mathfrak{D}\) corresponds to parallel diameters \(GG_{1}\) of the circles \(D\), whose endpoints \(G\) and \(G_{1}\) lie, for each system, on an ellipse \(K\). The points of intersection \(\mathfrak{H}\) and \(\mathfrak{H}_{1}\) of \(\mathfrak{K}\) and \(\mathfrak{E}\) correspond to the points of contact \(H\) and \(H_{1}\) of \(K\) and \(E\), and \(HH_{1}\) is always a common diameter of the latter. The common diameter \(\mathfrak{AB}\) of all the circles \(\mathfrak{K}\) corresponds to the common diameter \(AB\) of all the ellipses \(K\), and the diameters conjugate to these two, in their respective figures, coincide and are also the diameters of the circle \(P\). The special circle \(\mathfrak{K}_{0}\) corresponds to the special ellipse \(K_{0}\), etc.

The ratio or coefficient \(q\) is determined here by
\[q = \operatorname{tang}\lambda^{2}.\]

If in particular the angle is such that \(\lambda = 45^{0}\), then \(q = 1\), and \(E\) becomes the special ellipse already mentioned several times, for which \(\alpha = \beta\sqrt{2}\).

Instead of the sphere we can also use other surfaces of revolution of the second order, namely spheroids and the two-sheeted hyperboloid of revolution. Here, in the same way, the fixed plane \(p\) is to be taken through the center \(M\) of the surface and perpendicular to its axis of rotation \(Z\). For the hyperboloid the circumscribed cylinder \(T\) is then \Sp{hyperbolic}, and its section \(E\) by the plane \(p\) is a hyperbola; likewise all the conic sections \(K\) become hyperbolas, etc.

In these cases the quantity \(q\) is determined by the angle \(\lambda\) and by the two different axes \(2\alpha\), \(2\beta\) of the surface in question. Namely,
\[q = \frac{\beta^{2}}{\alpha^{2}}\operatorname{tang}\lambda^{2},\]
where \(2\alpha\) is the axis of different length, which lies along the axis of rotation \(Z\).

\ShortRule
\NFolio{S2}{404}\Head{\SecKey{II29-s2}§ 2.}
The preceding investigation led to a system of circles that touch a conic section doubly. But on the one hand not all the circles that touch the conic section doubly came into consideration, and on the other not all kinds of conic section occurred. This gives us reason to discuss the subject on its own in a little more detail. A few more properties and propositions, not altogether uninteresting, present themselves.

1. A given conic section \(K\) can be touched doubly by two systems or families of circles \(P\) and \(Q\) whose centers lie on the two axes \(X\) and \(Y\) of the conic section; every point on either axis can be taken as the center of such a circle, real or imaginary. The circles \(P\), whose centers lie on the principal axis \(X\), touch the conic section \(K\) from inside and lie entirely within it, whereas the circles \(Q\), whose centers lie on the second axis \(Y\), either touch it from outside or enclose it and are touched by it from inside. The first family of circles \(P\) consists of real and imaginary circles, whereas the circles \(Q\) of the other family are all real. The real circles \(P\) of the first family fall into two classes, one having \Sp{real} and the other \Sp{imaginary} contact with \(K\) (as we have already seen above). For the circles \(Q\), it depends on the kind of conic section \(K\) whether they all have real contact with it or whether, like the others, they fall into two classes, one having real and the other imaginary contact with it.

Let \(AA_{1} = 2\alpha\) be the principal axis, on \(X\), and \(BB_{1} = 2\beta\) the second axis, on \(Y\); let \(F\) and \(F_{1}\) be the foci (on \(X\)), and let \(FF_{1} = 2\gamma\); let \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\), \(\mathfrak{B}\) and \(\mathfrak{B}_{1}\) be the centers of curvature at the vertices \(A\) and \(A_{1}\), \(B\) and \(B_{1}\) on the axes, respectively; and finally let \(M\) be the center of the conic section \(K\). We can then give the following more detailed account for the different kinds of conic sections.

a. \Sp{For the ellipse.} 1) The circles \(P\) are enclosed by the ellipse. The centers of the \Sp{real} circles \(P\) are confined to the segment \(FF_{1}\), and each of these circles has real or imaginary contact with the ellipse according as its center lies in the segment \(\mathfrak{AA}_{1}\) or in one of the two segments \(\mathfrak{A}F\) and \(\mathfrak{A}_{1}F_{1}\). The circle \(P\) is greatest, a \Sp{maximum}, when it has \(M\) as its center and \(BB_{1} = 2\beta\) as its diameter. It grows smaller the farther its center is from \(M\), until at the limits \(F\) and \(F_{1}\) it reduces to its center. 2) The circles \(Q\) enclose the ellipse and have real or imaginary contact with it according as the center lies in the segment \(\mathfrak{BB}_{1}\) or beyond it on either side. The circle \(Q\) is a \Sp{minimum} \NFolio{S2}{405}when it has \(M\) as its center and \(AA_{1} = 2\alpha\) as its diameter; it grows larger the farther its center is from \(M\). --- In both cases the transition from circles having real contact to those having imaginary contact occurs at the circles of curvature at the vertices of the respective axes \(AA_{1}\) and \(BB_{1}\).

b. \Sp{For the hyperbola.} 1) The circles \(P\) are enclosed by the hyperbola. The centers of the real circles \(P\) lie on either side beyond the segment \(FF_{1}\), from its endpoints out to infinity, and each circle \(P\) has real or imaginary contact with the hyperbola according as its center lies beyond the segment \(\mathfrak{AA}_{1}\) or in one of the two segments \(\mathfrak{A}F\) and \(\mathfrak{A}_{1}F_{1}\); at the limiting points \(F\) and \(F_{1}\) the radius of the circle becomes \(0\), etc. 2) The circles \(Q\) touch the hyperbola from outside, each touches both its branches, and all have \Sp{real} contact, so that every point on the unbounded axis \(Y\) is the center of a circle \(Q\) that touches the hyperbola doubly in real points. The circle \(Q\) is a minimum when it has \(M\) as its center and \(AA_{1} = 2\alpha\) as its diameter; it grows larger the farther its center is from \(M\).

c. \Sp{For the parabola.} 1) The circles \(P\) are enclosed by the parabola. The centers of the real circles \(P\) lie from \(F\) onward toward the interior of the parabola, out to infinity, and each circle \(P\) has real or imaginary contact with the parabola according as its center lies beyond \(\mathfrak{A}\) or in the segment \(F\mathfrak{A}\); at \(F\) the radius of the circle becomes \(0\), etc. 2) Here the second axis \(Y\) is infinitely distant; we can take all the tangents of the parabola as the corresponding circles \(Q\).

\Sp{Remark} I. The radii of the circles \(P\) and \(Q\) drawn to their points of contact with the conic section \(K\) are also normals to that conic section. Conversely, then, the two families of circles are determined by the normals to the conic section \(K\): taken as far as the axes \(X\) and \(Y\), these are the radii of the respective circles. But, as is clear from the above, this gives us not the whole family of circles \(P\), but only the class that has \Sp{real} contact with \(K\). The same holds for the second family of circles \(Q\) when \(K\) is an ellipse.~---

II. Concerning the two families of circles \(P\) and \(Q\) that touch a conic section \(K\) doubly, I will state the following proposition in passing:

``\Sp{The common secant \(SS\) of any two circles of the same family and their chords of contact \(CC\) and \(C_{1}C_{1}\) with the conic section \(K\) are parallel, and the former always lies midway between the latter two.}'' (The three straight lines in question can be real or ideal.) Or:

\NFolio{S2}{406}``\Sp{If two given circles \(N\) and \(N_{1}\) are touched doubly by a conic section \(K\), both in like manner, then the two chords of contact \(CC\) and \(C_{1}C_{1}\) are always parallel to the common secant \(SS\) of the circles and are equally distant from it.}'' --- The two common external tangents, as well as the two common internal tangents, of the circles \(N\) and \(N_{1}\) can be taken as such a conic section \(K\); and for this particular case the proposition is known. --- The proposition in fact holds a little more generally, but I reserve the proof for another occasion.

III. The circles \(Q\) of the second family have, among others, the following special property:

``\Sp{If rays are drawn from the foci \(F\) and \(F_{1}\) to all the tangents of the conic section \(K\) at the same arbitrary angle \(\varphi\), their feet always lie on such a circle \(Q\), so that by varying the angle \(\varphi\) we get the whole family of circles \(Q\).}'' Or conversely: ``\Sp{If an arbitrary given angle \(\varphi\) moves so that one side always touches a fixed conic section \(K\), while the other always passes through one of its two foci \(F\) or \(F_{1}\), then its vertex describes such a circle \(Q\), which touches the conic section doubly (in real or imaginary points) and has its center on the second axis \(Y\) of the conic section.} --- In the particular case where \(\varphi = 90^{0}\) the proposition is generally known, as it is also in the case where \(K\) is a parabola but \(\varphi\) is arbitrary, and the circle \(Q\) becomes infinitely large, that is, becomes a straight line, a tangent to the parabola. --- This is not the place to develop the proposition further or to discuss its connection with other properties.

2. For brevity, let us drop for a moment the assumption above (1) ``that \(X\) is the first or principal axis of the given conic section \(K\),'' and leave it open whether \(X\) is the first or second axis and whether its family of circles \(P\) is the first or second. We then leave it equally open whether the axis \(AA_{1} = 2\alpha\) lying on \(X\), and likewise the foci \(F\) and \(F_{1}\) and their distance \(FF_{1} = 2\gamma\), etc., are real or imaginary. We need then speak of only one family of circles \(P\) and can still describe the properties common to both families at once.

Some propositions already indicated earlier (\Go{en-II29-s1}{§ 1}, Solution 2) can now be stated more fully as follows:

``\Sp{If parallel diameters \(GG_{1}\) are drawn in an arbitrary direction \(R\) in a family of circles \(P\) that touch a given conic section \(K\) doubly, then their endpoints} \NFolio{S2}{407}\Sp{\(G\) and \(G_{1}\) lie on another conic section \(K_{1}\) that has \(FF_{1}\) as a diameter, real or imaginary along with the foci \(F\) and \(F_{1}\). The diameter \(G^{0}G_{1}^{0}\) of \(K_{1}\) conjugate to this diameter \(FF_{1}\) is parallel to the direction \(R\): it is also the diameter \(GG_{1}\) of the circle \(P\) whose center is at \(M\), and is therefore also equal to the other axis \(BB_{1} = 2\beta\) of the given conic section \(K\)} (1) \Sp{and real or imaginary along with it. Hence the sum of the squares of these conjugate diameters \(FF_{1}\) and \(G^{0}G_{1}^{0}\) of \(K_{1}\) is equal to the square of the axis \(AA_{1} = 2\alpha\) of \(K\).}'' If we denote these conjugate diameters of \(K_{1}\), as such, by \(2f\) and \(2g\), then \(f = \gamma\) and \(g = \beta\), and since in \(K\) we have
\[\beta^{2}+\gamma^{2} = \alpha^{2},\]
it follows, as claimed, that
\[g^{2}+f^{2} = \alpha^{2}.\]
Further: \Sp{The conic section \(K_{1}\) touches the given \(K\) at the two points \(H\) and \(H_{1}\) where the normals to \(K\) are parallel to the direction \(R\), and thus at the endpoints of a common diameter \(HH_{1} = 2h\). The diameters \(LL = 2l\) and \(L_{1}L_{1} = 2l_{1}\) conjugate to this diameter in the two conic sections \(K\) and \(K_{1}\) therefore lie on the same line, and the difference of their squares is equal to the square of the other axis \(BB_{1}\) of the given conic section \(K\).} For in \(K_{1}\) we have \(h^{2}+l_{1}^{2} = g^{2}+f^{2} = \alpha^{2}\), and in \(K\) we have \(h^{2}+l^{2} = \alpha^{2}+\beta^{2}\); consequently
\[l^{2}-l_{1}^{2} = \beta^{2}.\]

If the direction \(R\) is varied as far as possible, we get a family of conic sections \(K_{1}\), or \(S\cdot K_{1}\) for short, which all have the following properties:

``\Sp{The \(S\cdot K_{1}\) have \(FF_{1}\) as a common diameter and are therefore concentric with one another and with \(K\). The diameters \(G^{0}G_{1}^{0}\) in the \(S\cdot K_{1}\) conjugate to this diameter are also all the diameters of the circle \(P\) that has \(M\) as its center, hence all equal to one another and also to the other axis \(BB_{1}\) of \(K\). Hence for all \(K_{1}\) the sum of the squares of conjugate diameters is constant, and is equal to the square of the fixed axis \(AA_{1}\) of \(K\) (for \(g^{2}+f^{2} = \alpha^{2}\)). The circle \(M\) described on the axis \(AA_{1} = 2\alpha\) as diameter therefore has the property that the tangents drawn from any point \(m\) of its circumference to any one \(K_{1}\) always form a right angle. The \(S\cdot K_{1}\) have the given conic section \(K\) as their common envelope: \NFolio{S2}{408}each of them touches it at the endpoints of a diameter \(HH_{1}\) common to both, at precisely those points where the normals are parallel to the corresponding direction \(R\). The diameters \(L_{1}L_{1} = 2l_{1}\) and \(LL = 2l\) conjugate to this diameter \(HH_{1}\) in each \(K_{1}\) and in \(K\) lie on the same line, and the difference of their squares is constant, namely equal to the square of the other axis \(BB_{1} = 2\beta\) of \(K\) (or \(l^{2}-l_{1}^{2} = \beta^{2}\), as above).}'' --- ``\Sp{If from any point \(p\) on the common diameter \(FF_{1}\) or its extension two tangents \(pg\) and \(pg_{1}\) are drawn to each \(K_{1}\), then the points of contact \(g\) and \(g_{1}\) all lie on one of the circles \(P\), and the chords of contact \(gg_{1}\) are diameters of that circle and thus meet at a point.}'' --- ``\Sp{The \(S\cdot K_{1}\) are of the same kind as one another and in general also as \(K\); only when \(K\) is an ellipse and \(X\) is specifically its second or minor axis are the \(S\cdot K_{1}\) of a different kind, namely hyperbolas.}''

Following an earlier remark (1, I), we can also state the first proposition this way:

``\Sp{If the normals to a conic section \(K\) are drawn as far as one of its axes \(X\) and are swung about the points where they meet it until they are parallel to an arbitrary given direction \(R\), then their endpoints always lie on another conic section \(K_{1}\), which touches the first at the endpoints of a diameter \(HH_{1}\) common to both and always has as a diameter the distance \(FF_{1}\) between the foci of \(K\) lying on the axis \(X\).}'' Etc.

\SecKey{II29-s3}3. The preceding gives the following converse propositions:

``\Sp{If in a given conic section \(K_{1}\) we draw a system of parallel chords \(GG_{1}\) in an arbitrary direction \(R\), their midpoints \(P\) lie on a diameter \(FF_{1} = 2f\) of that conic section. If we describe circles \(P\) on the chords as diameters, these circles have a certain other conic section \(K\) as their envelope, and they touch it doubly, each at two points \(C\). An axis \(AA_{1} = 2\alpha\) of \(K\) lies along the diameter \(FF_{1}\), and its foci lie at the endpoints \(F\) and \(F_{1}\) of that diameter, so that \(FF_{1} = 2\gamma\) is twice the eccentricity of \(K\), and \(K\) is concentric with \(K_{1}\). The other axis \(BB_{1} = 2\beta\) of \(K\) is equal to the diameter \(G^{0}G_{1}^{0} = 2g\) of} \NFolio{S2}{409}\Sp{\(K_{1}\) that belongs to the system of chords \(GG_{1}\) and is conjugate to \(FF_{1}\). Hence the square of the axis \(AA_{1}\) of \(K\) is equal to the sum of the squares of the conjugate diameters \(FF_{1}\) and \(G^{0}G_{1}^{0}\) of \(K_{1}\). The tangents \(A\mathfrak{G}\) and \(A\mathfrak{G}_{1}\) drawn from a vertex \(A\) of the axis \(AA_{1}\) to \(K_{1}\) form a right angle, and the chord of contact \(\mathfrak{GG}_{1}\) is one of the system of chords \(GG_{1}\); it is the diameter of the circle of curvature, or its midpoint is the center of curvature \(\mathfrak{A}\) of the conic section \(K\) at that vertex \(A\)} (\Go{en-II29-s1}{§ 1}, Solution 2). --- \Sp{The conic section \(K\) touches the given \(K_{1}\) at the endpoints of a diameter \(HH_{1}\) common to both, namely at the points \(H\) and \(H_{1}\) where the normals to \(K_{1}\) are parallel to the direction \(R\) and hence also to the tangents to \(K_{1}\) at \(F\) and \(F_{1}\). Thus the foci \(F\) and \(F_{1}\) and the points of contact \(H\) and \(H_{1}\) of \(K\) are also the points of contact of the sides of a rectangle circumscribed about \(K_{1}\). The diameters \(2l\) and \(2l_{1}\) conjugate in the two conic sections to the diameter \(HH_{1} = 2h\) lie on the same line, and we have}
\[l^{2}-l_{1}^{2} = \beta^{2} = g^{2}.\text{“}.\]
''

If we vary the direction \(R\) as far as possible, we get in this way, for the same given conic section \(K_{1}\), a family of conic sections \(K\), or \(S\cdot K\), which have the following common property:

``\Sp{The \(S\cdot K\) have the same center \(M\) as \(K_{1}\). All the \(K\) have an axis \(AA_{1}\) of the same length, whose square equals the sum of the squares of any two conjugate diameters of \(K_{1}\); hence all the axes \(AA_{1}\) are diameters of a circle \(M\), which is the locus of the vertices of right angles circumscribed about \(K_{1}\). The foci \(F\) and \(F_{1}\) lying on the axes \(AA_{1}\) of the \(S\cdot K\) are also the endpoints of a diameter \(FF_{1}\) of \(K_{1}\) in each case, and thus \(K_{1}\) is their locus. The circle \(M\) just mentioned is further, for each conic section \(K\), the locus of the feet of the perpendiculars dropped from its foci \(F\) and \(F_{1}\) to its tangents.}'' --- ``\Sp{The other axes \(BB_{1}\) of the \(S\cdot K\) are equal to the individual diameters of \(K_{1}\), each to the one conjugate to the diameter \(FF_{1}\). The locus of the endpoints of these axes \(BB_{1}\) is a curve of the fourth degree}\Fn{The equation of this curve is
\[(x^{2}+y^{2})(a^{2}x^{2}+b^{2}y^{2}+a^{2}b^{2}) = (a^{2}+b^{2})(a^{2}x^{2}+b^{2}y^{2}),\]
where \(a\), \(b\) are the semi-axes of the given conic section \(K_{1}\).}.'' --- ``\Sp{Each conic section \(K\) touches the given \(K_{1}\) at the endpoints of a diameter \(HH_{1}\) common to both, namely those endpoints} \NFolio{S2}{410}\Sp{at which the normals are parallel to the direction \(R\) in question. The two foci \(F\) and \(F_{1}\) and the two points of contact \(H\) and \(H_{1}\) of each \(K\) are always also the points of contact of the two pairs of opposite sides of a rectangle circumscribed about \(K_{1}\), and there is always a second \(K\) that, with the roles reversed, has \(H\) and \(H_{1}\) as its foci and \(F\) and \(F_{1}\) as its points of contact.}'' And conversely: ``\Sp{The two pairs of points of contact of the opposite sides of any rectangle circumscribed about \(K_{1}\) correspond in this sense to two conic sections \(K\).}'' --- ``\Sp{The common envelope of all the \(K\) consists of two parts, the given conic section \(K_{1}\) and the circle \(M\) just mentioned; the latter touches each \(K\) at the endpoints \(A\) and \(A_{1}\) of its axis \(AA_{1}\).}'' --- ``\Sp{The quadrilateral inscribed in \(K_{1}\) whose vertices lie at the points of contact of a circumscribed rectangle, such as \(FHF_{1}H_{1}\), is a parallelogram. Its sides are parallel to the diagonals of the rectangle, and the sum or difference of its adjacent sides is constant and is equal to the diagonal of the rectangle, so that \(FH+F_{1}H = AA_{1} = 2\alpha\). The particular chord \(\mathfrak{GG}_{1}\) mentioned in the preceding proposition, the diameter of the circle of curvature \(P_{0}\) at the vertex \(A\) of each \(K\), touches, or has as its envelope, a certain conic section \(M_{1}\), namely the polar figure of the circle \(M\) with respect to the given conic section \(K_{1}\); this conic section \(M_{1}\) also has \(M\) as its center. The locus of the midpoints of the chords \(\mathfrak{GG}_{1}\), or of the centers of curvature \(\mathfrak{A}\) of all the \(K\) at their vertices \(A\) (and \(A_{1}\)) on the axes, is a curve of the fourth degree}\Fn{The equation of this curve is
\[(a^{2}+b^{2})(a^{2}y^{2}+b^{2}x^{2})^{2} = a^{4}b^{4}(y^{2}+x^{2}),\]
where \(a\) and \(b\) are the semi-axes of \(K_{1}\).}\Sp{, which has \(M\) as its center and has the further property that any two of its diameters \(\mathfrak{AA}_{1}\) and \(\mathfrak{A}^{0}\mathfrak{A}_{1}^{0}\) lying along any two conjugate diameters \(FF_{1}\) and \(G^{0}G_{1}^{0}\) of \(K_{1}\) have a constant sum or difference, so that \(\mathfrak{AA}_{1} \pm \mathfrak{A}^{0}\mathfrak{A}_{1}^{0} = AA_{1} = 2\alpha\), and that, further, the diameters \(\mathfrak{A}^{0}\mathfrak{A}_{1}^{0}\) of the curve are individually equal to the diameters \(\mathfrak{GG}_{1}\) of the circles of curvature \(P_{0}\) just mentioned.}'' For the diagonals \(AA_{1}\) and \(A^{0}A_{1}^{0}\) of a circumscribed rectangle \(AA^{0}A_{1}A_{1}^{0}\) always lie along a pair of conjugate diameters \(FF_{1}\) and \(G^{0}G_{1}^{0}\) of \(K_{1}\) (Plate XX, \Go{en-fig-II29.4}{Fig. 4}), and conversely; and the sides of the corresponding inscribed parallelogram \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\) (the same as \(FHF_{1}H_{1}\) above) are parallel to the diagonals of the rectangle, so that \NFolio{S2}{411}\(\mathfrak{AA}_{1} = \mathfrak{GG}_{3}\) and \(\mathfrak{A}^{0}\mathfrak{A}_{1}^{0} = \mathfrak{GG}_{1}\), and thus \(\mathfrak{AA}_{1}+\mathfrak{A}^{0}\mathfrak{A}_{1}^{0} = \mathfrak{GG}_{3}+\mathfrak{GG}_{1} = AA_{1} = 2\alpha\). We also have from earlier (\Go{en-II29-s1}{§ 1}, Solution 2) \(M\mathfrak{A} = \frac{f^{2}}{\alpha}\) and \(M\mathfrak{A}^{0} = \frac{g^{2}}{\alpha}\), and hence \(M\mathfrak{A}+M\mathfrak{A}^{0} = \frac{f^{2}+g^{2}}{\alpha} = \alpha\).

\Figs{\OneFig{II29.4}{4}}
It follows further:

``\Sp{The tangents to each conic section \(K\) all intersect the circle \(M\); and conversely, every chord \(mn\) of the circle \(M\) that does not intersect the given conic section \(K_{1}\) touches two particular conic sections \(K\). They are determined as follows: the perpendiculars \(mm_{1}\) and \(nn_{1}\) erected on the chord at its endpoints \(m\) and \(n\) intersect \(K_{1}\) in the two pairs of foci \(F\) and \(F_{1}\) of these conic sections. If in particular the chord \(mn\) touches the given conic section \(K_{1}\) at a point \(H\), the perpendiculars \(mm_{1}\) and \(nn_{1}\) also touch it, at a pair of points \(F\) and \(F_{1}\); the two \(K\) then coincide in one that touches both the chord \(mn\) and \(K_{1}\) at that point \(H\); etc.}''

``\Sp{The \(S\cdot K\) are in general of the same kind as \(K_{1}\); but when \(K_{1}\) is a hyperbola, the \(S\cdot K\) can be ellipses as well as hyperbolas, and can also become imaginary.}'' --- More generally, the properties just stated undergo various modifications if the given conic section \(K_{1}\) is a parabola or a special hyperbola (equilateral, or with an obtuse angle between its asymptotes).

From the way the parallelogram \(FHF_{1}H_{1}\) (or \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\), Plate XX, \Go{en-fig-II29.4}{Fig. 4}) inscribed in \(K_{1}\) is determined, and from the properties just stated, it follows that its angles are bisected by the respective normals (and tangents) of \(K_{1}\), so that if \(K_{1}\) is an ellipse its perimeter must be a maximum\Fn{See my paper in Mr. \Name{Liouville}'s \emph{Journal de Mathém.}, vol. VI, or in \Name{Crelle}'s \emph{Journal f. Mathem}, vol. 24, p. 151. Cf. vol. II, \Go{en-f-S2-241}{p. 241} of this edition.}, which gives the interesting proposition:

``\Sp{Of all the quadrilaterals inscribed in a given ellipse \(K_{1}\), the one of greatest perimeter is the one whose vertices lie at the points of contact of the sides of a rectangle circumscribed about the ellipse. There are infinitely many such quadrilaterals: every point of the ellipse is a vertex of such a quadrilateral whose perimeter is a maximum. But all these greatest perimeters are equal to one another, and are equal to twice the diagonal of the rectangle just mentioned, or four times the chord joining two vertices on the axes of the ellipse,} \NFolio{S2}{412}\Sp{that is, to \(4\sqrt{(a^{2}+b^{2})} = 4\alpha\). All these quadrilaterals of greatest perimeter, which are all parallelograms, are also circumscribed about a certain other ellipse \(M_{1}\), whose axes \(2a_{1}\), \(2b_{1}\) lie along the corresponding axes \(2a\), \(2b\) of the given ellipse \(K_{1}\) and which is confocal with it. Namely, the lengths of the axes of the two ellipses satisfy the following relations:}
\[\frac{a_{1}}{b_{1}} = \frac{a^{2}}{b^{2}} \tag{1}\]
\[a_{1}^{2}-b_{1}^{2} = a^{2}-b^{2} \tag{2}\]
\Sp{and from these}
\[a_{1} = \frac{a^{2}}{\sqrt{a^{2}+b^{2}}} \text{ and } b_{1} = \frac{b^{2}}{\sqrt{a^{2}+b^{2}}} \tag{3}\]
\[a^{2} = a_{1}(a_{1}+b_{1}) \text{ and } b^{2} = b_{1}(a_{1}+b_{1}) \tag{4}\]
\[(a_{1}+b_{1})^{2} = a^{2}+b^{2} = \alpha^{2} \tag{5}\]
\[a_{1}b_{1} = \frac{a^{2}b^{2}}{a^{2}+b^{2}} \tag{6}\]
\[ab = (a_{1}+b_{1})\sqrt{(a_{1}b_{1})}; \text{ etc.''} \tag{7}\]

Here I would like to mention one more interesting circumstance. A proposition from my investigations into maximum and minimum makes it easy to show that these same quadrilaterals (\(FHF_{1}H_{1}\) or \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\)) have in relation to the second ellipse \(M_{1}\) the further property that they have the least perimeter among all quadrilaterals circumscribed about it. Thus, along with the preceding proposition, we have the following one:

``\Sp{Of all the quadrilaterals circumscribed about a given ellipse \(M_{1}\), the one of least perimeter is the one for which the normals at the points of contact of its sides form a rhombus (an equilateral quadrilateral). There are infinitely many such quadrilaterals whose perimeter is a minimum; every tangent to the ellipse is a side of one of them. But their perimeters are all equal, and equal to twice the sum of the axes of the ellipse, hence \(= 4a_{1}+4b_{1}\). All these quadrilaterals, which are parallelograms, are also inscribed in a certain other ellipse \(K_{1}\) and have the greatest perimeter among all quadrilaterals inscribed in it; etc.}''

The properties just stated therefore hold for any two ellipses whose corresponding axes lie on the same lines and whose lengths satisfy equations (1) and (2) above. Namely, infinitely many parallelograms can be inscribed in one ellipse and at the same time circumscribed about the other, their perimeter is constant, and this \NFolio{S2}{413}perimeter is a maximum for the first ellipse but a minimum for the other, among all other quadrilaterals inscribed in the former or circumscribed about the latter. Along any two conjugate diameters of the inner ellipse \(M_{1}\) lie the diagonals \(FF_{1}\) and \(HH_{1}\) of one of these parallelograms; the outer ellipse \(K_{1}\) bounds the diagonals.

The area of the different parallelograms (\(FHF_{1}H_{1}\)) is no more constant than the area of the corresponding rectangles (circumscribed about the ellipse \(K_{1}\)), ``\Sp{but rather the former is a maximum or a minimum, and the latter at the same time, conversely, a minimum or a maximum, when the sides of the parallelogram are parallel to the equal conjugate diameters or to the axes of the ellipse \(K_{1}\), respectively, or when the diagonals of the rectangle lie along those diameters or along those axes.}'' If \(R\) denotes the area of the rectangle and \(P\) that of the corresponding parallelogram, then we always have
\[R\cdot P = 8a^{2}b^{2} = 8a_{1}b_{1}(a_{1}+b_{1})^{2},\]
so the product of the areas is constant. If we further denote the maxima of the areas \(R\) and \(P\) by \(R_{m}\) and \(P_{m}\) and the minima by \(R_{n}\) and \(P_{n}\), then we have
\[\begin{gathered} \begin{aligned} R_{m} &= 2(a^{2}+b^{2}) = 2(a_{1}+b_{1})^{2}, & \text{ and } R_{n} &= 4ab = 4(a_{1}+b_{1})\sqrt{a_{1}b_{1}}; \\ P_{n} &= \frac{4a^{2}b^{2}}{a^{2}+b^{2}} = 4a_{1}b_{1}, & \text{ and } P_{m} &= 2ab = 2(a_{1}+b_{1})\sqrt{a_{1}b_{1}}; \end{aligned} \\ R_{m} \pm R_{n} = 2(a \pm b)^{2}; \\ P_{m} \pm P_{n} = 2(\sqrt{a_{1}} \pm \sqrt{b_{1}})^{2}\sqrt{a_{1}b_{1}}; \text{ etc.} \end{gathered}.\]

I will add here the following properties of the rectangles \(AA^{0}A_{1}A_{1}^{0}\) circumscribed about the ellipse \(K_{1}\) and the corresponding inscribed parallelograms \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\) (or \(FHF_{1}H_{1}\)). Denote the foci of the ellipse \(K_{1}\) by \(B\) and \(B_{1}\) and set \(BB_{1} = 2b\).

``\Sp{The four vertices of each of these rectangles lie, together with the two foci \(B\) and \(B_{1}\), on an equilateral hyperbola \(\mathfrak{H}\) concentric with the ellipse \(K_{1}\), having \(AA_{1}\), \(A^{0}A_{1}^{0}\), \(BB_{1}\) as diameters and \(M\) as its center. Likewise the vertices of the parallelogram \(\mathfrak{GG}_{1}\mathfrak{G}_{2}\mathfrak{G}_{3}\) lie, together with the foci \(B\) and \(B_{1}\), on another equilateral hyperbola \(\mathfrak{H}_{1}\), which has the diameter \(BB_{1}\) in common with \(\mathfrak{H}\) and is thus concentric with it and with \(K_{1}\). The principal axes \(2a\) and \(2a_{1}\) of these two corresponding equilateral hyperbolas \(\mathfrak{H}\) and \(\mathfrak{H}_{1}\) form a constant angle of 45 degrees, and moreover the sum of the} \NFolio{S2}{414}\Sp{fourth powers of these axes is constant and equal to the fourth power of that diameter \(BB_{1}\), or \(2b\); that is,}
\[a^{4}+a_{1}^{4} = b^{4}.\]
\Sp{The two families of equilateral hyperbolas determined in this way, \(S(\mathfrak{H})\) and \(S(\mathfrak{H}_{1})\), are in all just one and the same family, \(S(\mathfrak{H},\mathfrak{H}_{1})\), determined simply by their having the real diameter \(BB_{1}\) in common. Their tangents at the vertices of their principal axes all touch the one among them, \(\mathfrak{H}_{0}\), which has the greatest axis, namely the diameter \(BB_{1}\) as its principal axis. Hence the principal vertices of the \(S(\mathfrak{H},\mathfrak{H}_{1})\) lie on a \emph{lemniscate} with \(BB_{1}\) as its axis and \(M\) as its center.}'' What has been said therefore also contains the proposition: ``\Sp{The lemniscate has the property that the sum of the fourth powers of any two of its diameters that form an angle of 45 degrees is constant and equal to the fourth power of its axis.}''

The converse follows:

``\Sp{Every equilateral hyperbola \(\mathfrak{H}\) (or \(\mathfrak{H}_{1}\)) concentric with a given ellipse \(K_{1}\) and passing through its foci \(B\), \(B_{1}\) intersects it at the vertices (\(\mathfrak{G}\), \(\mathfrak{G}_{1}\), \(\mathfrak{G}_{2}\), \(\mathfrak{G}_{3}\)) of a parallelogram inscribed in the ellipse, or at the points of contact of the sides of a rectangle circumscribed about it.}'' Or:

``\Sp{The family of equilateral hyperbolas \(\mathfrak{H}\) with a common diameter \(BB_{1}\) given in length and position has the property that the tangents at their principal vertices all touch one and the same member, namely the one \(\mathfrak{H}_{0}\) that has that diameter as its principal axis; that their principal vertices lie on a lemniscate which has the same diameter \(BB_{1}\) as its axis; and that their foci also lie on a lemniscate, etc.}'' And further: ``\Sp{Every circle \(M\) concentric with the hyperbolas and of diameter greater than \(BB_{1}\) intersects each of them at the vertices of a rectangle \(AA^{0}A_{1}A_{1}^{0}\), and all these rectangles are circumscribed about one and the same ellipse \(K_{1}\), which has the endpoints \(B\) and \(B_{1}\) of that diameter as its foci, and touch it at four such points, etc.}'' Or: ``\Sp{Every ellipse \(K_{1}\) that has the endpoints of the diameter \(BB_{1}\) as its foci intersects each hyperbola \(\mathfrak{H}\) at the vertices of a parallelogram. All these parallelograms have the same perimeter and are also circumscribed about another} \NFolio{S2}{415}\Sp{ellipse \(M_{1}\) concentric with the first}; etc.~---

\SecKey{II29-s4}4. The preceding consideration of the two families of circles \(P\) and \(Q\) (1 and following), which touch a given conic section \(K\) doubly, is after all only a special case of the general consideration in which the given conic section \(K\) is to be touched by arbitrary other conic sections \(P\) and \(Q\) passing through two given points \(a\) and \(b\). For, as is known, under this condition there are likewise two families of conic sections \(P\) and \(Q\) with the property that their chords of contact \(\mathfrak{PP}_{1}\) and \(\mathfrak{QQ}_{1}\) with \(K\) pass respectively through two fixed points \(p\) and \(q\) on the straight line \(ab\). The points \(p\) and \(q\) are also determined by being associated harmonic points both for the given points \(a\) and \(b\) and for the intersections \(s\) and \(t\) of the straight line \(ab\) with the conic section \(K\). Now in that special case where the conic sections \(P\) and \(Q\) are merely required to be circles, this condition tacitly fixes the points \(a\) and \(b\), but they are imaginary and lie on the infinitely distant line \(ab\) of the plane. The fixed points \(p\) and \(q\), on the other hand, remain real and lie on the infinitely distant line \(ab\) in the directions of the axes \(X\) and \(Y\) of the conic section \(K\), so that the chords of contact \(\mathfrak{PP}_{1}\) and \(\mathfrak{QQ}_{1}\) are parallel to these axes, respectively.

\SecKey{II29-s5}5. If we were to reverse the preceding consideration by taking two arbitrary circles \(M\) and \(N\) as given and then considering all the conic sections \(K\) that touch them doubly, we would arrive at new results whose development would take us too far here. But this consideration, too, would be only a special case of the one in which, instead of the given circles, we take two arbitrary conic sections \(M\) and \(N\); I reserve a fuller account of that for another occasion. Here I will confine myself to the following statements on the subject.

The problem:

``\Sp{To find a conic section \(K\) that touches each of three given conic sections \(M\), \(N\), \(O\) doubly,}''

\noindent is in general overdetermined and is possible only under certain restrictions. These conditions can be stated more precisely as follows.

A conic section has infinitely many triples of associated harmonic poles \(x\), \(y\), \(z\) and associated harmonic lines \(X\), \(Y\), \(Z\). Any two conic sections (in the same plane) have in common such a triple of associated harmonic poles \(x\), \(y\), \(z\) and lines \(X\), \(Y\), \(Z\), the former being the vertices and the latter the sides of one and the same triangle; that is, the two conic sections have three pairs of corresponding poles and polars \(x\) and \(X\), \(y\) \NFolio{S2}{416}and \(Y\), \(z\) and \(Z\) in common (Abhäng. geom. Gestalten § 44, pp. 165 and 166)\Fn{Cf. vol. I, \Go{en-f-S1-351}{p. 351} of this edition.}. Further, the two conic sections have three pairs of common secants \(\mathfrak{x}\) and \(\mathfrak{x}_{1}\), \(\mathfrak{y}\) and \(\mathfrak{y}_{1}\), \(\mathfrak{z}\) and \(\mathfrak{z}_{1}\) (real or imaginary), which intersect respectively at those poles \(x\), \(y\), \(z\).

Now let \(a\) and \(A\) be any one of the three pairs of corresponding common poles and polars of the given conic sections \(M\) and \(N\); let \(b\) and \(B\) be such a pair for the conic sections \(M\) and \(O\), and let \(c\) and \(C\) be such a pair for the conic sections \(N\) and \(O\). Further, let \(\alpha\) and \(\alpha_{1}\), \(\beta\) and \(\beta_{1}\), \(\gamma\) and \(\gamma_{1}\) be the common secants of the respective conic sections \(M\) and \(N\), \(M\) and \(O\), \(N\) and \(O\), intersecting at the poles \(a\), \(b\), \(c\). Finally, let \(A_{1}\), \(B_{1}\), \(C_{1}\) be the sides \(bc\), \(ac\), \(ab\) of the triangle \(abc\), and \(a_{1}\), \(b_{1}\), \(c_{1}\) the vertices of the trilateral \(ABC\). The conditions in question are then these:

``\Sp{The triangles \(abc\) and \(ABC\) (or \(a_{1}b_{1}c_{1}\)) must be in perspective,} that is, \Sp{the three straight lines \(aa_{1}\), \(bb_{1}\), \(cc_{1}\) through their corresponding vertices must meet at one point, or, what amounts to the same thing, the three points of intersection of their corresponding sides (\(A\) and \(A_{1}\), \(B\) and \(B_{1}\), \(C\) and \(C_{1}\)) must lie on a straight line. Further, the sides \(B_{1}\) and \(C_{1}\) must be harmonic with the secants \(\alpha\) and \(\alpha_{1}\), the sides \(A_{1}\) and \(C_{1}\) with the secants \(\beta\) and \(\beta_{1}\), and likewise the sides \(A_{1}\) and \(B_{1}\) with the secants \(\gamma\) and \(\gamma_{1}\).}''

If these conditions are met, there is a conic section \(K\) that touches the three given conic sections \(M\), \(N\), and \(O\) doubly, and the sides \(A_{1}\), \(B_{1}\), \(C_{1}\) of the triangle \(abc\) are then also its chords of contact with the respective conic sections \(M\), \(N\), \(O\). Moreover, \(a\) and \(A\), \(b\) and \(B\), \(c\) and \(C\) are three pairs of corresponding poles and polars with respect to the conic section \(K\), and they determine it. Conversely, if a conic section \(K\) touches any three other conic sections \(M\), \(N\), \(O\) doubly, the stated properties hold. --- If we let each of the three conic sections \(M\), \(N\), \(O\) degenerate 1) into two points or 2) into two straight lines, the stated conditions give the familiar theorems of \Name{Pascal} and \Name{Brianchon} on the hexagon inscribed in or circumscribed about a conic section \(K\). Further special propositions follow if, of the three conic sections \(M\), \(N\), \(O\), either 3) two degenerate into two pairs of points and the third into a pair of straight lines, or 4) one degenerates into two points and each of the other two into two straight lines.

\SecKey{II29-s6}6. As far as mere simple contact between conic sections is concerned, little has been done so far, to my knowledge. In earlier times \NFolio{S2}{417}and even up to the present, attention has been given almost exclusively to the very restricted case, the problem of contact for circles, and not to the corresponding problems for general conic sections. These are indeed incomparably harder. To show this, it will be enough to single out here only the following main problem:

``\Sp{To find a conic section \(K\) that touches any five given conic sections.}''

If we confine ourselves to finding only the number of the conic sections \(K\) in question, not the conic sections themselves, certain special cases already let us judge that this number must be considerably greater than in the problem for circles, where, as is known, three given circles can be touched by 8 distinct other circles. For example, even when each of the five given conic sections consists of two straight lines, there are 32 conic sections \(K\) that satisfy the problem; and there are just as many when each of the given conic sections consists of two points. Further, if three of the five given conic sections consist of three pairs of straight lines and two of two pairs of points, there are already 128 solutions; and there are just as many if two of the given conic sections consist of two pairs of straight lines and the other three of three pairs of points. The respective 32 and 128 conic sections \(K\) are themselves also easy to find, by elementary means, as can be seen from my little book\Fn{Die geom. Constructionen ausgeführt mittelst der geraden Linie und eines festen Kreises. § 20, pp. 97 and 99. Berlin 1833, published by F. Dümmler. Cf. vol. I, \Go{en-f-S1-514}{pp. 514} and 515 of this edition.}. We have all the more reason, then, to expect a large number of solutions when the five given conic sections are arbitrary\Fn{Even in the special cases mentioned, a much greater number of solutions than the one stated can be shown to exist, once we notice that a conic section \(K\) touches another that consists 1) of two straight lines or 2) of two points if it merely 1) passes through the point of intersection of the straight lines or 2) touches the straight line drawn through the points.}.

By a certain geometrical consideration I now believe I have found:

``\Sp{That five arbitrary given conic sections are touched in general (and at most) by 7776 other conic sections \(K\).}''

My procedure works up to the proposed problem by stages. The first question I ask is this:

``\Sp{How many conic sections \(K\) are there that pass through four given points and touch a given conic section?}''

\NFolio{S2}{418}Here it is easy to prove that in general there are 6 such conic sections \(K\). Then the second question is:

``\Sp{How many conic sections \(K\) can pass through three given points and touch two given conic sections?}''

It turns out that there are \(6\cdot 6 = 36\) such conic sections. And if we continue in this way, we finally arrive at \(6^{5} = 7776\) conic sections \(K\) that satisfy the problem above.

\Head{\HeadMark{II29-h4964}{Remark}Remark.}
\SecKey{II29-s7}7. We should note that the proposition above about quadrilaterals inscribed in or circumscribed about an ellipse with, respectively, the \Sp{greatest} or \Sp{least} perimeter is only one case of a more comprehensive proposition. I will give it here together with a few others, all taken from my other investigations into maximum and minimum.

``\Sp{Infinitely many convex \(n\)-gons whose perimeter is a maximum can be inscribed in a given ellipse: every point of the ellipse is a vertex of such an \(n\)-gon. All these \(n\)-gons are also circumscribed about a certain other ellipse, and among all other convex \(n\)-gons circumscribed about that ellipse their perimeter is a minimum.}'' Or conversely:

``\Sp{Infinitely many convex \(n\)-gons whose perimeter is a minimum can be circumscribed about a given ellipse: every tangent to the ellipse is a side of such an \(n\)-gon. And all these \(n\)-gons are also inscribed in a certain other ellipse and have the greatest perimeter among all convex \(n\)-gons inscribed in it; they all have the same perimeter.}''

This proposition holds not only for ordinary \(n\)-gons of just one revolution, but also for those of \(2,\penalty300  3,\penalty300  4,\penalty300  \ldots u\) revolutions, which can still be convex even though their sides cross one another (for example, the 5 diagonals of a regular pentagon form a convex pentagon of two revolutions). Stated a little more generally, the proposition above becomes the following:

``\Sp{Let a ray of light leave any point \(A\) of a given conic section \(K\) at an arbitrary angle \(\alpha\) and strike the conic section at a second point \(B\). Let it be reflected there by the conic section, or (if the reflected ray does not meet the conic section) refracted so that the refracted ray has exactly the opposite direction to the reflected ray, and let the same happen at all the subsequent points \(C\), \(D\), \(E\), \(\ldots\),} \NFolio{S2}{419}\Sp{where the ray of light strikes the conic section. Then the ray of light continually touches a certain other conic section \(K_{1}\). If we then let a new ray of light \(A_{1}B_{1}\) leave any other point \(A_{1}\) of the first conic section \(K\) so as to touch the second conic section \(K_{1}\), and then be repeatedly reflected or refracted by the first conic section just as the first ray was, it too continually touches the same second conic section \(K_{1}\).}''

In this proposition one of two different cases occurs: the ray of light either

\(a\)) returns to the starting point \(A\) after a certain number, \(u\), of revolutions, or

\(b\)) never returns there (or returns only after infinitely many revolutions).

In the first case (\(a\)) the ray of light runs along the sides of a closed polygon \(N\), say of \(n\) sides and \(u\) revolutions, which is inscribed in the conic section \(K\) and at the same time circumscribed about the conic section \(K_{1}\). The ray returns to the starting point \(A\) at the same angle \(\alpha\) at which it left it, so that if it continues in motion it describes the same \(n\)-gon \(N\) over and over. In this case the second ray of light \(A_{1}B_{1}\) mentioned above, leaving any other starting point \(A_{1}\), likewise always describes a closed polygon \(N_{1}\) of the same kind as the first, that is, with the same number of sides \(n\) and the same number of revolutions \(u\).

Now if the first conic section \(K\) is an \Sp{ellipse}, and the polygon \(N\) is to be \Sp{convex}, then the second conic section \(K_{1}\) is also an ellipse. The various \(n\)-gons \(N\), \(N_{1}\), \(\ldots\) then have the property stated above: \Sp{among all \(n\)-gons of the same kind inscribed in the ellipse \(K\) or circumscribed about the ellipse \(K_{1}\), they have respectively the greatest or the least perimeter, and they have equal perimeters.}

The focal radius from one focus of the ellipse \(K\) to each vertex of the \(n\)-gon \(N\) (or \(N_{1}\), \(\ldots\)) divides the corresponding angle of the polygon into two parts \(x\) and \(y\). Multiply the sum of the cosines of all these parts \(x\), \(y\) by half the major axis of the ellipse \(K\), and we get the perimeter \(U\) of the \(n\)-gon; or in symbols,
\[U = a\Sigma(\cos x+\cos y) = 2a\Sigma[\cos\frac{1}{2}(x+y)\cos\frac{1}{2}(x-y)].\]

The paper on maximum and minimum cited above (note 3) gives the conditions under which the perimeter of a rectilinear polygon \(N\) \Sp{inscribed} in an arbitrary curvilinear polygon \NFolio{S2}{420}\(P\), or in a single curve \(P\), or in another rectilinear polygon \(P\) of the same kind, becomes a minimum or a maximum. The following propositions go alongside those given there.

\(\alpha\). ``\Sp{Among all \(n\)-gons \emph{circumscribed} about a given (rectilinear) \(n\)-gon \(N\), the perimeter can be a minimum only for the one, \(N_{1}\), that has the following property: for each of its sides, the perpendicular erected on it from the vertex of \(N\) lying on it meets at one point the two rays that bisect the exterior angles of \(N_{1}\) at the ends of that side.}

The construction of the \(n\)-gon \(N_{1}\) may be difficult. But if, conversely, we take it as given, then the \(n\)-gon \(N\) about which it is circumscribed with least perimeter is very easy to construct, as is clear from the proposition itself.

\(\beta\). ``\Sp{Among all rectilinear polygons \(P_{1}\) with the same number of sides circumscribed about a given curvilinear polygon \(P\) or a single given curve \(P\), the perimeter can be a minimum only for the one that has the following property: for each of its sides, the normal at the point of contact meets at one point the two straight lines that bisect the exterior angles of the polygon \(P_{1}\) at the ends of that side.}''

These two propositions (\(\alpha\). and \(\beta\).) also hold in an analogous way for spherical figures.

In the particular case where the polygon \(P_{1}\) to be circumscribed is only a triangle, the stated condition (\(\beta\).) implies ``\Sp{that the three normals at the points of contact of the sides of the triangle meet at one and the same point.}'' And from the first proposition (\(\alpha\).) it likewise follows ``\Sp{that the three normals erected at the vertices of the triangle \(N\) on the sides of the triangle \(N_{1}\) meet at a point.}''

\selectlanguage{english}\frenchspacing
\UnitStart{II30}{No. 30}{30. The Greatest Product of the Parts (1850)}
\Source{\emph{J.~reine angew. Math.} 40 (1850), p.~208}
\PaperTitle{\NFolio{S2}{423}On the Greatest Product of the Parts or Summands of Any Number.}
If a given number \(a\) is divided into two arbitrary parts, the product of the parts is, as is known, greatest when the parts are equal. The same holds if the number \(a\) is divided into \(3,\penalty300  4,\penalty300  5,\penalty300  \ldots n\) parts. But as the greatest products that arise in this way differ from one another, the question arises: ``\Sp{Into how many equal parts, or into what kind of parts, must the number \(a\) be divided for their product to be the greatest of all, a maximum maximorum?}''

It is easy to find that each part must equal \(e\), that is, the base of the natural logarithms, and that the number of parts must therefore equal \(\frac{a}{e}\), so that the greatest product sought is
\[= e^{\frac{a}{e}}.\]
Or, since \(\sqrt[e]{e} = 1,4446\ldots\), the greatest product of the summands of any number \(a\) is
\[= (1,4446\ldots)^{a}.\]

Thus if \(xe = yz = a\), then always
\[e^{x} > z^{y}.\]

For \(a = 1\) we get \(x = \frac{1}{e}\), and since we can then also take \(y = \frac{1}{z}\), we have
\[\sqrt[e]{e} > \sqrt[z]{z}, \text{ or } e^{z} > z^{e},\]
that is, ``\Sp{If we take of each number the root whose index is that number itself, the number \(e\) gives the greatest root of all;}'' or: ``\Sp{The number \(e\) has the property \NFolio{S2}{424}that when it and any other number \(z\) are each raised to the power of the other, it always gives the greater power.}''

If two numbers \(b\) and \(c\) are required to satisfy
\[\sqrt[b]{b} = \sqrt[c]{c}, \text{ or } b^{c} = c^{b},\]
then one, say \(b\), is less, and the other, \(c\), is greater than \(e\): \(b\) ranges from \(e\) down to \(1\) as \(c\) grows from \(e\) to \(\infty\). There is only one case in which \(b\) and \(c\) are integers, namely 2 and 4. If \(d > c > e\), then always
\[\sqrt[c]{c} > \sqrt[d]{d}, \text{ or } c^{d} > d^{c}.\]

Berlin, March 1850.

\selectlanguage{english}\frenchspacing
\UnitStart{II31a}{No. 31a}{31a. Theorems (1852) (1852)}
\Source{\emph{J.~reine angew. Math.} 44 (1852), pp.~275--276}
\PaperTitle{\NFolio{S2}{427}Theorems.}
\SecKey{II31a-s1}1. \(a\)) ``\Sp{If any two conic sections are inscribed in a complete quadrilateral, the eight points at which they touch its sides always lie on a third conic section.}''

And conversely:

\(b\)) ``\Sp{If an arbitrary other conic section is drawn through the four points of contact of a conic section inscribed in the quadrilateral, it intersects the sides in four new points at which the sides can always be touched by a third conic section.}''

Further:

\(c\)) ``\Sp{The four mutual intersections of any two conic sections inscribed in the same quadrilateral lie, together with each of the three pairs of opposite vertices of the quadrilateral, on a conic section.}''

And further:

\(d\)) ``\Sp{Of the eight points of contact of any two conic sections inscribed in the same quadrilateral, there are twelve sets of four that lie, together with two of the four mutual intersections of the two conic sections, on a new conic section. The twelve new conic sections thus determined fall into six pairs of conic sections that touch each other doubly: through each pair of the four intersections mentioned pass two new conic sections that touch each other at those points.}''

Analogous properties hold for the complete quadrangle.

\SecKey{II31a-s2}2. ``\Sp{For a complete quadrangle in a circle, the rectangles on the three pairs of perpendiculars dropped from any point of the circle to the three pairs of opposite sides of the quadrangle always have equal areas.}''

\SecKey{II31a-s3}3. \(a\)) ``\Sp{If any four conic sections are inscribed in a trilateral \(ABC\), any two of them have (besides} \NFolio{S2}{428}\Sp{the three sides of the trilateral) a fourth common tangent \(T\), giving six \(T\) in all. These six \(T\) intersect each of the three sides \(A\), \(B\), and \(C\) in six points that form an involution.}'' (Namely, the tangent common to any two conic sections and the tangent common to the other two in each case give a pair of conjugate points.)

\(b\)) ``\Sp{If any four conic sections have a focus and a tangent \(A\) in common, they have; taken two at a time, six further common tangents \(T\), which intersect that tangent \(A\) in six points in involution.}''

\(c\)) ``\Sp{If four parabolas have a common focus, any two of them have only one common tangent \(T\) (besides the infinitely distant one), giving six \(T\) in all. The perpendiculars dropped from any point \(p\) to these six \(T\) (as well as the straight lines drawn through \(p\) parallel to the six \(T\)) always form an involution.}''

\SecKey{II31a-s4}4. \(a\)) ``\Sp{If a parabola \(P^{2}\) and a system of confocal conic sections \(C^{2}\) are given in fixed position in a plane, then \(P^{2}\) has four tangents in common with each \(C^{2}\), which touch \(P^{2}\) at four points \(a\), \(b\), \(c\), and \(d\) in each case. The product of the focal radii drawn from the focus of the parabola to each set of four points of contact is constant, so}
\[fa\cdot fb\cdot fc\cdot fd = \text{ constant.''}\]

If the two pairs of tangents drawn to the parabola from the common foci of the conic sections \(C^{2}\) touch it at the points \(a_{1}\), \(b_{1}\), \(c_{1}\), and \(d_{1}\), then in particular the product
\[fa_{1}\cdot fb_{1}\cdot fc_{1}\cdot fd_{1}\]
also has the same constant value.

\(b\)) ``\Sp{If the parabola is moved arbitrarily in the same plane about its fixed focus \(f\), so that the four points of contact \(a\), \(b\), \(c\), \(d\) determined by each conic section \(C^{2}\) change, then the product}
\[fa\cdot fb\cdot fc\cdot fd\]
\Sp{retains the same constant value for all the conic sections \(C^{2}\).}''

And further:

\(c\)) ``\Sp{For any other parabola, provided only that it has the same focus \(f\), the product in question retains the same constant value.}''

\(d\)) ``\Sp{The stated properties (\(a\), \(b\), \(c\)) continue to hold in an analogous way if a system of concentric circles takes the place of the confocal conic sections \(C^{2}\).}''

Berlin, May 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II31b}{No. 31b}{31b. Theorems (1853) (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~177--180}
\PaperTitle{\NFolio{S2}{431}Theorems.}
\SecKey{II31b-s1}1. ``\Sp{If rays are drawn from the vertices \(a\), \(b\), \(c\) of a given triangle through an undetermined point \(p\) in its plane, meeting the opposite sides at the points \(a_{1}\), \(b_{1}\), \(c_{1}\), respectively, and we require that the product satisfy}
\[ap\cdot bp\cdot cp = pa_{1}\cdot pb_{1}\cdot pc_{1},\]
\Sp{then the locus of the point \(p\) is the ellipse circumscribed about the triangle \(abc\) that has its center of gravity as its center.}''

Thus if in particular the triangle is equilateral, the locus of \(p\) is the circumscribed circle.

\SecKey{II31b-s2}2. ``\Sp{Through any point \(p\) in the plane of a given trilateral \(ABC\), draw the three straight lines \(rr_{1}\), \(ss_{1}\), \(tt_{1}\) which are bounded, respectively, by the sides \(A\) and \(B\), \(B\) and \(C\), \(C\) and \(A\), and are bisected by the point \(p\). Then their three pairs of endpoints \(r\), \(r_{1}\); \(s\), \(s_{1}\); \(t\), \(t_{1}\) always lie on a conic section \(C^{2}\) that necessarily has the point \(p\) as its center. If further we draw rays \(\alpha\), \(\beta\), \(\gamma\) from the same point \(p\) to the vertices \(a\), \(b\) \(c\) of the trilateral and construct at each vertex the fourth harmonic ray for the two adjacent sides and the ray in question, associated with that ray, namely \(\alpha_{1}\), \(\beta_{1}\), and \(\gamma_{1}\), respectively, then these three new rays are always touched at the respective vertices of the triangle by a conic section \(C_{1}^{2}\) that is similar to and similarly situated with respect to the conic section \(C^{2}\), so that the corresponding axes of the two conic sections are parallel, as are their asymptotes if they are hyperbolas.}'' --- ``\Sp{Conversely, any conic section \(C_{1}^{2}\) circumscribed about the triangle \(abc\) determines the point \(p\)} \NFolio{S2}{432}\Sp{as well as the corresponding conic section \(C^{2}\). Thus there is only one pole \(p\) for which the corresponding conic section \(C^{2}\) becomes a circle, or for which the three straight lines \(rr_{1}\), \(ss_{1}\), \(tt_{1}\) become equal; this pole is determined by the circle circumscribed about the triangle \(abc\).}'' Further:

``\Sp{If the conic sections \(C^{2}\) and \(C_{1}^{2}\) are in particular to be equilateral hyperbolas, the locus of the pole \(p\) is a certain straight line \(H\). Namely, if \(a_{1}\), \(b_{1}\), \(c_{1}\) are the feet of the perpendiculars dropped from the vertices \(a\), \(b\), \(c\) to the opposite sides \(A\), \(B\), \(C\), then the three intersections of the straight lines \(a_{1}b_{1}\) and \(C\), \(a_{1}c_{1}\) and \(B\), \(b_{1}c_{1}\) and \(A\) lie on a straight line --- and this is the line \(H\) in question.}'' And

``\Sp{If in particular \(C_{1}^{2}\) is to be a parabola, then \(C^{2}\) breaks up into two straight lines, say \(rst\) and \(r_{1}s_{1}t_{1}\), which are always parallel to the axis of the parabola and equally distant from the pole \(p\). In this case the locus of the pole \(p\) is the ellipse that touches the sides of the given triangle at their midpoints and thus has its center of gravity as its center.}'' Etc.

\SecKey{II31b-s3}3. For all right-angled triangles \(bac\) inscribed in a conic section \(C^{2}\) and having the vertex \(a\) of their right angle in common, the hypotenuses \(bc\) are known all to pass through a certain point \(p\). Thus in this way a definite point \(p\) corresponds to each point \(a\) on \(C^{2}\). Among the further things to be said about the point \(p\) and its relation to the point \(a\) are the following:

``\Sp{The locus of the point \(p\) is a conic section \(C_{1}^{2}\) that is similar to, similarly situated with, and concentric with the given \(C^{2}\). And \(a\) and \(p\) are always symmetric, homologous points of the two conic sections with respect to their common principal axis \(X\);} that is, \Sp{the angle between the radii drawn to \(a\) and \(p\) is always bisected by the axis \(X\).}'' --- Further: ``\Sp{If \(\alpha\), \(\beta\) are the semi-axes of \(C^{2}\) and \(\alpha_{1}\), \(\beta_{1}\) the semi-axes of \(C_{1}^{2}\), then}
\[\alpha_{1} = \alpha\frac{\alpha^{2}-\beta^{2}}{\alpha^{2}+\beta^{2}} \text{ and } \beta_{1} = \beta\frac{\alpha^{2}-\beta^{2}}{\alpha^{2}+\beta^{2}},\]
or
\[\alpha = \alpha_{1}\frac{\alpha_{1}^{2}+\beta_{1}^{2}}{\alpha_{1}^{2}-\beta_{1}^{2}} \text{ and } \beta = \beta_{1}\frac{\alpha_{1}^{2}+\beta_{1}^{2}}{\alpha_{1}^{2}-\beta_{1}^{2}}.\text{“}.\]
'' ``\Sp{The tangent drawn to \(C_{1}^{2}\) at any point \(p\) cuts off in \(C^{2}\) a chord \(b_{1}c_{1}\) that is bisected by \(p\) and is exactly twice as long as the segment \(ap\), so that the circle described on \(b_{1}c_{1}\) touches the conic section \(C^{2}\) at the corresponding} \NFolio{S2}{433}\Sp{point \(a\);} that is, \Sp{the tangents of \(C_{1}^{2}\) give all the chords \(b_{1}c_{1}\) in \(C^{2}\) that are diameters of circles touching \(C^{2}\), and in each case the tangent and the circle touch the two conic sections \(C_{1}^{2}\) and \(C^{2}\) at a pair of corresponding points \(p\) and \(a\).}'' --- If we draw an arbitrary chord \(bc\) in \(C^{2}\) that intersects \(C_{1}^{2}\) at two points \(p\), the circle described on that chord intersects \(C^{2}\) at the two corresponding points \(a\).

\SecKey{II31b-s4}4. The centers of all circles that pass through two fixed points \(a\) and \(a_{1}\) in a plane, or have the chord \(aa_{1}\) in common, lie on a straight line \(AA_{1}\) that intersects the chord at right angles at its midpoint, say \(a_{0}\). Denote the parts of this line on opposite sides of the chord by \(A\) and \(A_{1}\), and accordingly denote each circle by \(A^{2}\) or \(A_{1}^{2}\) according as its center lies in \(A\) or \(A_{1}\). But let the particular circle whose center lies at \(a_{0}\), or which has the chord \(aa_{1}\) as diameter, be called \(A_{0}^{2}\). Similarly, for any two other fixed points \(b\) and \(b_{1}\), distinguish the circles through them by \(B^{2}\) and \(B_{1}^{2}\) and denote the particular circle with \(bb_{1}\) as diameter by \(B_{0}^{2}\). We can then state a proposition as follows:

``\Sp{If any two chords \(aa_{1}\) and \(bb_{1}\) are given in an arbitrary fixed position in a plane, and on them we describe a pair of circles \(A^{2}\) and \(B^{2}\), or \(A_{1}^{2}\) and \(B_{1}^{2}\), whose central angles over the respective chords are equal, the common secant (the line of equal powers) of each such pair of circles always passes through one and the same fixed point \(p\). If, interchanging the choices, we describe a pair of circles \(A^{2}\) and \(B_{1}^{2}\), or \(A_{1}^{2}\) and \(B^{2}\), whose central angles over the chords are likewise equal, the common secant of each such pair passes through another fixed point \(q\). These two points \(p\) and \(q\) lie on the common secant of the particular circles \(A_{0}^{2}\) and \(B_{0}^{2}\).}''

\SecKey{II31b-s5}5. Among all the conic sections inscribed in a complete quadrilateral there is only one parabola \(P^{2}\). Let \(c\) be its focus and \(p\), \(q\), \(r\), \(s\) its points of contact with the sides of the quadrilateral. Further, let \(a\) and \(\alpha\) be the foci of any other conic section \(A^{2}\) inscribed in the quadrilateral, and \(p_{1}\), \(q_{1}\), \(r_{1}\), \(s_{1}\) the points of contact of the two pairs of tangents drawn from those foci to the parabola. We then have the following proposition:

``\Sp{The rectangle on the distances of the two foci \(a\), \(\alpha\) of each conic section} \NFolio{S2}{434}\Sp{\(A^{2}\) inscribed in the quadrilateral from the focus \(c\) of the parabola \(P^{2}\) is constant (in area), and is equal to the square root of the product of the four focal radii drawn from the focus of the parabola to its points of contact with the sides of the quadrilateral.}'' And further: ``\Sp{If the two pairs of tangents to the parabola \(P^{2}\) are drawn from the two foci \(a\), \(\alpha\) of each inscribed conic section \(A^{2}\), then the product of the four focal radii drawn from the focus \(c\) of the parabola to the points of contact (\(p_{1}\), \(q_{1}\), \(r_{1}\), \(s_{1}\)) of these tangents is also constant and is equal to the product just mentioned. Thus}
\[\begin{aligned} ca\cdot c\alpha &= \text{ const. } = \sqrt{cp\cdot cq\cdot cr\cdot cs}, \\ cp_{1}\cdot cq_{1}\cdot cr_{1}\cdot cs_{1} &= \text{ const. } = cp\cdot cq\cdot cr\cdot cs.\text{“} \end{aligned}.\]
'' In particular, then, the rectangles on the three pairs of rays drawn from the focus of the parabola to the opposite vertices of the quadrilateral also have equal areas, equal in turn to the square root just mentioned.

\SecKey{II31b-s6}6. The preceding proposition is, after all, only a special consequence of the following one:

``\Sp{If \(a\) and \(\alpha\), \(b\) and \(\beta\), \(c\) and \(\gamma\) are the foci of any three conic sections inscribed in the same quadrilateral, then their mutual distances always satisfy relations such as}
\[\frac{ac\cdot \alpha c}{bc\cdot \beta c} = \frac{a\gamma\cdot \alpha\gamma}{b\gamma\cdot \beta\gamma}.\]
'' Now if \(c\) and \(\gamma\) are in particular the foci of the parabola \(P^{2}\), and if \(\gamma\) is the infinitely distant one, the fraction on the right becomes \(1\), and hence
\[ac\cdot \alpha c = bc\cdot \beta c = \text{ const.},\]
in agreement with the preceding proposition (5).

Berlin, May 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II32}{No. 32}{32. A Combinatorial Problem (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~181--182}
\PaperTitle{\NFolio{S2}{437}A Combinatorial Problem.}
\(a\)) What number, \(N\), of elements has the property that the elements can be arranged in triples so that any two occur in \Sp{one}, but \Sp{only one}, combination? How many essentially different arrangements, that is, arrangements that cannot be obtained from one another by merely permuting the elements, are there for each number?

\(b\)) If the elements are further to be grouped in quadruples so that any three free elements, that is, elements that do not already form one of the preceding triples (\(a\)), always occur in \Sp{one}, but \Sp{only one}, quadruple, and so that no 3 elements of any such quadruple belong to one of the preceding triples, does this not impose a new condition on the number \(N\)?

\(c\)) If the elements are then to be combined in quintuples so that any four elements still free of one another, that is, which neither make up one of the quadruples previously formed (\(b\)) nor contain one of the earlier triples (\(a\)), always occur in one and only one quintuple, and so that no such quintuple contains one of the triples or quadruples already formed, what further restriction does this place on the number \(N\)?

\(d\)) And if the elements are similarly to be grouped in sextuples so that to any five elements still free of one another there corresponds a definite sixth, but none of the sextuples thus formed contains one of the earlier triples, quadruples, or quintuples, what restriction does this place on the number \(N\)?

\(e\)) In the same way, septuples are to be formed so that to any six elements free of one another there corresponds a definite seventh, but no such septuple contains one of the preceding triples, quadruples, quintuples, or sextuples. And so the process is to continue until, for the number \(N\), no higher combinations of this kind are possible. At each stage we are also to give the general form of the number \(N\) for which the required combinations are possible and, conversely, to show \NFolio{S2}{438}whether the required groupings are in fact possible for every number of the form found. --- If, for example, the first condition (\(a\)) alone requires the number \(N\) to be of the form \(6n+1\) or \(6n+3\), then it must be proved that for every number of either form the \(N\) elements can in fact be grouped in the required way into \(\frac{1}{6}N(N-1)\) triples. For it follows easily from the stated conditions that
\[\begin{array}{ccclcl} \text{the} & \text{number} & \text{of} & \text{triples} & = & \frac{N(N-1)}{2\cdot 3}, \\ \text{-} & \text{-} & \text{-} & \text{quadruples} & = & \frac{N(N-1)(N-3)}{2\cdot 3\cdot 4}, \\ \text{-} & \text{-} & \text{-} & \text{quintuples} & = & \frac{N(N-1)(N-3)(N-7)}{2\cdot 3\cdot 4\cdot 5}, \\ \text{-} & \text{-} & \text{-} & \text{sextuples} & = & \frac{N(N-1)(N-3)(N-7)(N-15)}{2\cdot 3\cdot 4\cdot 5\cdot 6}, \\ \text{-} & \text{-} & \text{-} & \text{septuples} & = & \frac{N(N-1)(N-3)(N-7)(N-15)(N-31)}{2\cdot 3\cdot 4\cdot 5\cdot 6\cdot 7} \end{array}\]
and so on.

I was led to this problem about six years ago in the course of a geometrical consideration (while investigating the bitangents of curves of the fourth degree). This consideration did shed some light on the nature of the required combinations, but it was not enough to clear the matter up completely. Dr. \Name{Eisenstein}, who to the great loss of mathematics died too soon, and to whom I had communicated the problem some time before, later told me that he could make some applications to examples in the theory of probability from case (\(a\)), the only one he considered at first. --- The problem can also be put in geometrical form: think of the \(N\) elements as just as many points placed arbitrarily in a plane, to be joined under analogous conditions into triangles (\(a\)), quadrilaterals (\(b\)), pentagons (\(c\)), etc.

Berlin, November 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II33}{No. 33}{33. Problems and Theorems (1853, a) (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~183--185}
\PaperTitle{\NFolio{S2}{441}Problems and Theorems.}
\SecKey{II33-s1}1. \(a\)) ``\Sp{If a conic section is to be drawn that touches a given curve of the fourth degree at four unspecified points and also touches a straight line given in the same plane, the number of solutions is 252.}'' Or more generally:

\(b\)) ``\Sp{If a conic section is to touch a given curve of the fourth degree at four unspecified points and also a given curve of degree \(n\) (in the same plane) at one unspecified point, then in general the number of solutions is}
\[= 126n(n+1).\text{“}.\]
''

\SecKey{II33-s2}2. ``\Sp{In general there are 126 conic sections that touch a given curve of the fourth degree at four unspecified points and also pass through any given point.}''

\SecKey{II33-s3}3. ``\Sp{In general there are 63 conic sections that touch an arbitrary curve of the fourth degree at any given point on it and also at three other points.}''

\SecKey{II33-s4}4. ``\Sp{In general there are 756 conic sections that touch an arbitrary curve of the fourth degree in four points at a point \(a\), and also touch it simply (that is, in two points) at two other points, \(b\) and \(c\).}'' ``\Sp{The 756 points of contact \(a\) fall into 63 definite groups of 12, and through the 12 points of each group there passes a curve of the third degree.}'' --- ``\Sp{How are these 63 curves of the third degree related to one another?}''

\SecKey{II33-s5}5. ``\Sp{How many points, \(a\), are there on a general curve of the fourth degree at which a conic section touches it in six points?}''

[According to one consideration, the number of points sought should be 324; but a certain fixed number of them fall at each point of inflection \NFolio{S2}{442}of the given curve, and no actual conic sections correspond to these points: the inflectional tangent taken twice stands in their place. If, say, 8 or 9 of the points in question fell at each point of inflection, there would still be 132 or 108 actual solutions left; how many fall at each? By the same procedure I previously found the 27 points, \(a\), at which a curve of the third degree is touched in six points by a conic section (\Name{Crelle}'s Journal, vol. 32, p. 182)\Fn{Cf. vol. II, \Go{en-f-S2-371}{p. 371} of this edition.}. There, of the 54 points indicated by the general consideration, three fell at each point of inflection, so that only 27 remained.]

\SecKey{II33-s6}6. \(a\)) How many such points, \(a\), are there on a curve of degree \(5\), \(6\), \(7\), \(\ldots\) at which a conic section touches it in six points?

\(b\)) How many such points are there on a curve of the fourth degree at which a curve of the third degree touches it in 10 points? And in general, if \(m > n\):

\(c\)) How many such points are there on a curve of degree \(m\) at which a curve of degree \(n\) touches it in \(\frac{1}{2}(n+1)(n+2)\) points?

\SecKey{II33-s7}7. \(a\)) To find a conic section that touches a given curve of the fifth degree at five points. How many solutions are there? --- That the number of solutions must be quite large is clear from the proposition above (1, \(a\)), which can be regarded as a special case and in which the number of solutions is already 252, though it will still be considerably smaller than in the general case.

\(b\)) How many conic sections touch a given curve of degree \(6\), \(7\), \(\ldots\) \(m\) at five points?

\SecKey{II33-s8}8. ``\Sp{Through any point \(p\) in the plane of a curve of degree \(n\) there pass in general \(3n(n-1)\) circles of curvature of that curve.}'' \Sp{If in particular the point \(p\) lies on the curve itself, the circle of curvature at that point must be counted three times, or the number of circles of curvature passing through it is smaller by 2.} --- Thus, for example, in general 6 circles of curvature pass through any point in the plane of a conic section, and only 4 if the point lies on the conic section itself.

\SecKey{II33-s9}9. ``\Sp{If a circle is to touch a given curve at two unspecified points and also pass through a point \(p\) given in its plane, then in general there are}
\[\frac{1}{2}n(n-1)[(n+1)(n+2)-8]\]
\Sp{solutions.}'' --- Thus, if the given curve is of degree \(2\), \(3\), \(4\), \(5\), \(\ldots\), \NFolio{S2}{443}the numbers of solutions are 4, 36, 132, 340, \(\ldots\), respectively. --- ``\Sp{If in particular the point \(p\) lies on the given curve itself, then the curve is touched at \(p\) itself by}
\[n(n+1)-4\]
\Sp{of the circles that solve the problem, and each of these circles must then be counted twice, or the number of solutions is reduced by just that many.}''

\SecKey{II33-s10}10. ``\Sp{If a circle is to pass through two given points and also touch a given curve of degree \(n\), then in general there are}
\[n(n+1)\]
\Sp{solutions.}''

Berlin, November 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II34}{No. 34}{34. New Ways to Determine Conics (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~189--211}
\PaperTitle{\NFolio{S2}{447}On Some New Ways of Defining Curves of the Second Order, Together with New Properties of These Curves That Follow from Them.}
\Head{\SecKey{II34-s1}§ 1.}
The two ways of defining conic sections that come first here are in a sense analogous to the two familiar ways of generating them, namely by the foci or by one focus and its corresponding directrix, and include them as special cases. In the first, instead of taking as given the sum or difference of the focal radii drawn to the foci, we take as given the sum or difference of two tangents drawn from the tracing point to two fixed circles. In the second, the directrix is replaced by any number of arbitrary given straight lines. Perpendiculars are dropped to them from the tracing point and put in a definite relation to the focal radius drawn to one focus and to the perpendiculars dropped from that focus to the same lines. The two propositions that follow are these:

I. ``\Sp{If any two circles \(A^{2}\), \(B^{2}\) are given in a plane, and from an arbitrary point \(X_0\) we draw a tangent \(\alpha\), \(\beta\) to each circle and require either the sum, (\(\alpha+\beta\)), or the difference, (\(\alpha-\beta\)) or (\(\beta-\alpha\)), of these tangents to equal a given length \(l\), then the locus of the point \(X_0\) is always a conic section \(C^{2}\) that touches each circle doubly (in real or imaginary points) and has one or the other of its axes on the line of centers \(AB\) of the circles.}'' And conversely: ``\Sp{If in a given conic section \(C^{2}\) we inscribe any two circles \(A^{2}\) and \(B^{2}\) that touch it doubly,} \NFolio{S2}{448}\Sp{but whose centers \(A\) and \(B\) lie on one and the same axis of the conic section, then the tangents \(\alpha\), \(\beta\) drawn to the circles from any point \(X_0\) of the conic section always have a definite length \(l\) either as their sum or as their difference. In general both occur: the points of contact with the circles divide the conic section into four arcs, and for two of these arcs it is the sum (\(\alpha+\beta = l\)), whereas for the other two it is the difference (\(\alpha-\beta = l\) or \(\beta-\alpha = l\)).}''

II. ``\Sp{If \(n\) arbitrary straight lines \(G_1\), \(G_2\), \(G_3\), \(\ldots\) \(G_n\) and any point \(A\) are given in a plane, and the perpendiculars \(x_1\), \(x_2\), \(x_3\), \(\ldots\) \(x_n\) dropped from an arbitrary point \(X\) to those lines are divided respectively by the perpendiculars \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_n\) dropped from the fixed point \(A\) to the same lines, the resulting quotients are multiplied respectively by given coefficients \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\ldots\) \(\alpha_n\), and the sum of these products is required to equal the focal radius \(AX = x\) drawn from \(A\) to \(X\) divided by a given length \(a\), so that}
\[\alpha_1\frac{x_1}{a_1}+\alpha_2\frac{x_2}{a_2}+\alpha_3\frac{x_3}{a_3}+\cdots+\alpha_n\frac{x_n}{a_n} = \frac{x}{a},\]
\Sp{then the locus of the point \(X\) is always a conic section \(C^{2}\) that has the point \(A\) as a focus and whose radius of curvature \(r\) at the vertex of the principal axis is determined directly by the \(n\) coefficients and the length \(a\). Namely,}
\[r = (\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n)a;\]
\Sp{likewise, the directrix \(G\) corresponding to the focus \(A\) of the conic section \(C^{2}\) depends only on the \(n\) coefficients (and the fixed elements), so that if we let the length \(a\) take in turn every value from 0 to \(\infty\), we get a family of conic sections \(C^{2}\) that have the focus \(A\) and the corresponding directrix \(G\) in common, and for which the radius of curvature \(r\) just mentioned stands in a constant ratio to the corresponding length \(a\),}
\[\frac{r}{a} = \alpha_1+\alpha_2+\cdots+\alpha_n.\text{“}.\]
''

If in the first proposition (I.) the given circles \(A^{2}\), \(B^{2}\) reduce to their centers \(A\), \(B\), and in the second proposition (II.) we leave out all but one of the given straight lines, we get the two familiar propositions mentioned at the start.

\NFolio{S2}{449}\Head{\SecKey{II34-s2}§ 2.}
For now I want only to point out briefly one feature of the second proposition, and then to discuss the first at greater length.

The directrix \(G\) just mentioned is determined by being, in a certain sense, an axis of \Sp{mean} distance for the given \(n\) straight lines, their corresponding coefficients, and the point \(A\). The sense is this: if \(a_0\) and \(x_0\) are the perpendiculars dropped from the points \(A\) and \(X\) to the line \(G\), then for every point \(X\) in the plane we always have
\[\alpha_1\frac{x_1}{a_1}+\alpha_2\frac{x_2}{a_2}+\alpha_3\frac{x_3}{a_3}+\cdots+\alpha_n\frac{x_n}{a_n} = (\alpha_1+\alpha_2+\alpha_3+\cdots+\alpha_n)\frac{x_0}{a_0}.\]
But this does not determine the directrix \(G\) uniquely; it admits several choices. For we must distinguish the two opposite sides of each of the given \(n\) straight lines by the signs \(+\) and \(-\), and we can interchange these signs at will. Interchanging them thus gives, with the same given elements (that is, the same \(n\) lines \(G_1\), \(G_2\), \(\ldots\) \(G_n\), the same \(n\) coefficients \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), the same point \(A\), and the same length \(a\)), many different directrices \(G\) and corresponding conic sections \(C^{2}\), and in general their number is \(2^{n-1}\).

Thus, for example, with only two given lines \(G_1\) and \(G_2\), two different directrices, say \(G\) and \(H\), are possible; both pass through the intersection of those lines and are associated harmonically with them, etc. I will pass over the further development of this subject here.

\Head{\SecKey{II34-s3}§ 3.}
I. To discuss the first proposition (\Go{en-II34-s1}{§ 1}, I.) in detail, let us begin with the particular case in which the given circles \(A^{2}\) and \(B^{2}\) lie outside each other, like the circles \(UaU_1a_1\) and \(VbV_1b_1\) in \Go{en-fig-II34.1}{Fig. 1} on Plate XXI, with diameters \(UU_1\) and \(VV_1\) and centers \(A\) and \(B\).

\Figs{\OneFig{II34.1}{1}}
We must specify the following elements more precisely and draw attention to a few incidental facts.

Denote the radii of the circles \(A^{2}\), \(B^{2}\) by \(a^{1}\), \(b^{1}\), and the distance between their centers, the segment \(AB\), by \(2c\). Let \(M\) be the midpoint of the segment \(AB\), so that \(MA = MB = c\). Call the unbounded line \(UABN\) the \Sp{axis} and denote it by \(X\); let \(U\) and \(U_1\), \(V\) and \(V_1\) be the endpoints of the diameters of the circles that lie on the axis. Further, denote the lengths of the tangents drawn from the points \(V\) and \(V_1\) \NFolio{S2}{450}to the circle \(A^{2}\) by \(v\) and \(v_1\), respectively, and likewise those of the tangents from the points \(U\) and \(U_1\) to the circle \(B^{2}\) by \(u\) and \(u_1\). If the radius \(a^{1} > b^{1}\), then of the 4 tangents \(u\) is the longest and \(u_1\) the shortest; their order is \(u > v_1 > v > u_1\). Let the straight line \(L\) be the so-called line of equal powers of the given circles, that is, the locus of all points from which the tangents \(\alpha\), \(\beta\) to the two circles are equal, \(\alpha = \beta\) or \(\alpha-\beta = 0\). Further, let \(R\), \(R_1\) be the common external tangents of the circles, and \(a\) and \(b\), \(a_1\) and \(b_1\) their points of contact; their mutual intersection \(\mathfrak{x}\) is the external center of similitude of the circles. Likewise let \(S\), \(S_1\) be the common internal tangents, and \(\alpha\) and \(\beta\), \(\alpha_1\) and \(\beta_1\) their points of contact; their intersection \(\mathfrak{x}_1\) is the internal center of similitude of the circles. These two pairs of common tangents are divided by the 8 points of contact, by their 4 mutual intersections \(\mathfrak{y}\), \(\mathfrak{z}\), \(\mathfrak{y}_1\), \(\mathfrak{z}_1\), and by the 4 intersections \(m\), \(\mu\), \(\mu_1\), \(m_1\) with the line \(L\), so that the segments are equal as follows:
\[ab = a_1b_1 = \mathfrak{yz}_1 = \mathfrak{zy}_1, \text{ and } \alpha\beta = \alpha_1\beta_1 = \mathfrak{yz} = \mathfrak{y}_1\mathfrak{z}_1 \tag*{1)}\]
\[a\mathfrak{z} = b\mathfrak{y} = b_1\mathfrak{y}_1 = a_1\mathfrak{z}_1 = \alpha\mathfrak{z} = \beta_1\mathfrak{y} = \beta\mathfrak{y}_1 = \alpha_1\mathfrak{z}_1, \tag*{2)}\]
\[ma = mb = \mu\mathfrak{z} = \mu\mathfrak{y}_1 = \text{etc.}, \text{ and } m\mathfrak{z} = m\mathfrak{y} = \mu\alpha = \mu\beta = \text{etc.} \tag*{3)}\]
Hence the diagonals \(\mathfrak{yy}_1\) and \(\mathfrak{zz}_1\), or \(Y\) and \(Z\), of the complete quadrilateral \(RR_1SS_1\) formed by the four common tangents are equally far from the line \(L\) and, like that line, are perpendicular to the (third diagonal \(\mathfrak{xx}_1\) or) axis \(X\); and for the points \(y\), \(z\), and \(m_0\) where they meet the latter, we have \(m_0y = m_0z\). The four points of contact \(a\), \(b\), \(a_1\), \(b_1\) of the external tangents \(R\), \(R_1\) lie on a circle \(M^{2}\) whose center is the point \(M\) just named. Likewise, the four points of contact \(\alpha\), \(\beta\), \(\alpha_1\), \(\beta_1\) of the two internal tangents \(S\), \(S_1\) lie on another circle \(M^{2}\); and in the same way the four alternate intersections \(\mathfrak{y}\), \(\mathfrak{y}_1\), \(\mathfrak{z}\), \(\mathfrak{z}_1\) of the external with the internal tangents, together with the centers \(A\), \(B\) of the given circles, lie on a third circle \(M_0^{2}\) about the same center \(M\), which thus has radius \(c = MA\). The perpendiculars dropped from the point \(M\) to the tangents \(R\), \(R_1\), \(S\), \(S_1\) have feet \(m\), \(m_1\), \(\mu\), \(\mu_1\), respectively, so their feet lie on the line \(L\).

Finally, let \(N\) be the midpoint of the segment \(\mathfrak{xx}_1\) between the centers of similitude \(\mathfrak{x}\) and \(\mathfrak{x}_1\). The circle \(N^{2}\) drawn about the point \(N\) with radius \(N\mathfrak{x} = N\mathfrak{x}_1 = n\) is called the circle of similitude of the given circles \(A^{2}\) and \(B^{2}\).

II. If we let the defining length \(l\) run through all values in turn, from 0 to \(\infty\), we get the whole family of locus curves \(C^{2}\), or \(S(C^{2})\), embraced by the proposition above (\Go{en-II34-s1}{§ 1}, I.). However these curves may cover the plane, it is clear that only two of them pass through \NFolio{S2}{451}any point \(X_0\) of the plane: for if \(\alpha\), \(\beta\) are the tangents from \(X_0\) to \(A^{2}\), \(B^{2}\), then for one curve \(l = \alpha+\beta\) and for the other \(l = \alpha-\beta\) or \(= \beta-\alpha\). As we are about to see, for any given length \(l\) it is easy to decide whether the corresponding locus curve \(C^{2}\) is an ellipse \(E^{2}\), a hyperbola \(H^{2}\), or a parabola \(P^{2}\), and just how it is situated relative to the circles \(A^{2}\), \(B^{2}\). In fact the curve \(C^{2}\) is an \(H^{2}\) or an \(E^{2}\) according as the length \(l < AB\) or \(l > AB\), and if \(l = AB = 2c\) exactly, we have the one parabola \(P^{2}\). By the way they are situated relative to the given circles, all the hyperbolas fall into three groups, to be denoted by \(Gr(H_1^{2})\), \(Gr(H_2^{2})\), and \(Gr(H_3^{2})\); the following details are to be given about these groups and about the group of ellipses, \(Gr(E^{2})\).

1) For values from \(l = 0\) to \(l = \alpha\beta\) (I.), we get the first group of hyperbolas, \(Gr(H_1^{2})\). It begins (for \(l = 0\)) with the line \(L\) (which is to be taken twice, as a hyperbola whose two branches have come together on the secondary axis) and ends with the pair of internal tangents (\(SS_1\)) for \(l = \alpha\beta = \alpha_1\beta_1\). The principal axis of each \(H_1^{2}\) lies on the axis \(X\), and one branch encloses the circle \(A^{2}\), the other the circle \(B^{2}\); but at first it touches both circles in imaginary points, until \(l = u_1\) (I.), when it touches the larger circle \(A^{2}\) at \(U_1\), and does so in four points, so that the circle is its circle of curvature at the vertex \(U_1\). After that the \(H_1^{2}\) touches the circle \(A^{2}\) at two real points, but the circle \(B^{2}\) still at imaginary points, until \(l = v\) and \(B^{2}\) becomes its circle of curvature at the vertex \(V\). From then on \(H_1^{2}\) touches both circles at real points up to its limit (\(SS_1\)). The real points of contact of all the \(H_1^{2}\) thus lie along the circular arcs \(\alpha U_1\alpha_1\) and \(\beta V\beta_1\).

2) To the values from \(l = \alpha\beta\) to \(l = ab\) corresponds the second group of hyperbolas, \(Gr(H_2^{2})\). It begins with the pair of internal tangents (\(SS_1\)) and ends with the pair of external tangents (\(RR_1\)). The secondary axis of each \(H_2^{2}\) lies on the axis \(X\), and each of its two branches touches both circles from outside. All four points of contact are always real and lie on the two pairs of circular arcs \(a\alpha\) and \(a_1\alpha_1\), \(b\beta_1\) and \(b_1\beta\).

3) If \(l\) takes the values from \(l = ab\) to \(l = AB\), we get the third group of hyperbolas, \(Gr(H_3^{2})\), beginning with the external tangents (\(RR_1\)) and ending with the parabola \(P^{2}\), which, as already noted, corresponds to the value \(l = AB\) and touches the circles at, say, the points \(\mathfrak{a}\) and \(\mathfrak{a}_1\), \(\mathfrak{b}\) and \(\mathfrak{b}_1\). In each \(H_3^{2}\) one branch encloses both circles and touches them at real points; its principal axis lies on \(X\), and the points of contact lie on the arcs \(a\mathfrak{a}\) and \(a_1\mathfrak{a}_1\), \(b\mathfrak{b}\) and \(b_1\mathfrak{b}_1\).

4) Finally, if \(l\) takes the values from \(l = AB\) to \(l = \infty\), we get the group of ellipses, \(Gr(E^{2})\), which begins with the parabola \(P^{2}\) and ends with an ellipse lying entirely at infinity, \(= E_{\infty}^{2}\). Every \(E^{2}\) encloses \NFolio{S2}{452}both circles, and its principal axis lies on \(X\); at first it touches each circle at two real points, until \(l = v_1\), when it touches the circle \(B^{2}\) in four points at \(V_1\) and has it as its circle of curvature. From then on all contacts are imaginary. The real points of contact of all the \(E^{2}\) lie on the arcs \(\mathfrak{a}U\mathfrak{a}_1\) and \(\mathfrak{b}V_1\mathfrak{b}_1\).

As we pass through the whole family of locus curves by increasing the length \(l\) continuously, the center of the curve \(C^{2}\), which we may call \(C\), moves along the axis \(X\) without changing direction. The centers of the various groups run through the following definite segments of the axis \(X\). For the \(Gr(H_1^{2})\), the center \(C\) moves from \(m_0\) to \(\mathfrak{x}_1\); for the \(Gr(H_2^{2})\), from \(\mathfrak{x}_1\) to \(\mathfrak{x}\); for the \(Gr(H_3^{2})\), \(C\) moves in the same direction from \(\mathfrak{x}\) to infinity, to the center \(C_{\infty}\) of the parabola \(P^{2}\); and finally for the \(Gr(E^{2})\), \(C\) comes back from infinity, from \(C_{\infty}\), to \(U\), \(A\), \(\ldots\) and at last to \(M\), so that this last point \(M\) is precisely the center of the last ellipse \(E_{\infty}^{2}\), which corresponds to the value \(l = \infty\) and lies entirely at infinity. --- The center \(C\) thus traverses the whole axis \(X\) except for the segment \(Mm_0\); on this segment lie the centers of imaginary locus curves.

For any given length \(l\), the points of contact of the corresponding curve \(C^{2}\) with the given circles \(A^{2}\) and \(B^{2}\) are easy to construct, for example as follows. To find the points of contact with the circle \(A^{2}\), lay off the given length \(l\) on any tangent to the circle \(B^{2}\), say on the tangent \(R\), starting at its point of contact \(b\), and take \(bb_0 = l\). Then the auxiliary circle \(B_0^{2}\) drawn about the point \(B\) with radius \(Bb_0\) intersects the circle \(A^{2}\) at the required points of contact. If it does not actually intersect it, then the contact is imaginary too, but the line of equal powers of the circles \(B_0^{2}\) and \(A^{2}\) (that is, their ideal common secant) is also the ideal chord of contact of \(C^{2}\) and \(A^{2}\). The points of contact of \(B^{2}\) and \(C^{2}\) are found in the same way. Thus, for example, the points of contact \(\mathfrak{a}\), \(\mathfrak{a}_1\), \(\mathfrak{b}\), \(\mathfrak{b}_1\) of the parabola \(P^{2}\) mentioned earlier are easy to find: for these one takes \(bb_0 = AB\). It is just as easy to find the points of contact of each of the two curves \(C^{2}\) that pass through any given point \(X_0\); etc.

III. The foci of the \(S(C^{2})\) are remarkably placed and are all subject to an interesting law.

``\Sp{The second group of hyperbolas, the \(Gr(H_2^{2})\), has the circle of similitude \(N^{2}\) as the locus of its foci, so that the endpoints of any chord of this circle perpendicular to the diameter \(\mathfrak{xx}_1\) are at the same time the foci of an \(H_2^{2}\).}''

``\Sp{For all the other locus curves, by contrast, the foci lie on the axis \(X\), but each pair of corresponding foci \NFolio{S2}{453}is associated harmonically with the centers of similitude \(\mathfrak{x}\) and \(\mathfrak{x}_1\).}'' The parabola \(P^{2}\) must therefore have the center \(N\) of the circle of similitude as its focus, because the point associated harmonically with it relative to \(\mathfrak{x}\) and \(\mathfrak{x}_1\) lies at infinity. The particular ellipse \(E_{\infty}^{2}\) already mentioned several times has the centers \(A\), \(B\) of the given circles as its foci, for they are harmonic with \(\mathfrak{x}\) and \(\mathfrak{x}_1\) and are equally far from the center \(M\) of \(E_{\infty}^{2}\)\Fn{For every ordinary ellipse, when the center of a circle touching it doubly lies at a focus, the circle reduces to its center, that is, its radius becomes 0 (see \Name{Crelle}'s Journal, vol. 37, p. 175, cf. vol. II, \Go{en-f-S2-404}{p. 404} of this edition); the particular ellipse \(E_{\infty}^{2}\) above, whose perimeter lies at infinity, is thus an exception in this respect.}. This also determines the foci of the particular first hyperbola \(H_1^{2}\) that consists of the line \(L\) taken twice (II. 1), for since it obviously has \(m_0\) as its center, \(y\) and \(z\) are to be taken as its foci, as they are harmonic with \(\mathfrak{x}\) and \(\mathfrak{x}_1\) and are equally far from \(m_0\), with \(ym_0 = zm_0\) (I.).

The foci of all the locus curves are thus subject to the following common law:

``\Sp{The rectangle contained by the distances of the two foci, say \(f\) and \(f_1\), of each locus curve \(C^{2}\) from the point \(N\) (the focus of the parabola \(P^{2}\) or the center of the circle of similitude \(N^{2}\)) is constant, and is equal to \(n^{2}\), that is, to the square of the radius of the circle of similitude, so that we always have \(fN\cdot f_1N = n^{2}\).}''

If the center \(C\) of a locus curve \(C^{2}\) is given, its foci \(f\) and \(f_1\) are therefore determined and easy to find. If \(C\) lies on the diameter \(\mathfrak{xx}_1\), the endpoints of the chord of the circle \(N^{2}\) perpendicular to \(\mathfrak{xx}_1\) at \(C\) are (as already stated) the required foci. If, on the other hand, \(C\) lies on the extension of the diameter to one side or the other, the tangent drawn from \(C\) to the circle \(N^{2}\) is equal to the eccentricity of the corresponding curve \(C^{2}\), so that the circle drawn about \(C\) with the tangent as its radius meets the axis \(X\) at the required foci \(f\) and \(f_1\). --- With this in hand, we can now also find the axes of the curve \(C^{2}\) and its corresponding length \(l\). Write the eccentricity just found as \(Cf = Cf_1 = \gamma\), and denote the semi-axes of the curve by \(\alpha\) and \(\beta\), and the radii of the circles \(A^{2}\) and \(B^{2}\) by \(a\) and \(b\) instead of by \(a^{1}\) and \(b^{1}\) as above (I.). Then in the first case
\[\alpha:\gamma = a:Af = b:Bf,\]
and in the other case
\[\beta^{2}:\gamma^{2} = a^{2}:Af\cdot Af_1 = b^{2}:Bf\cdot Bf_1.\]
In the former case we find \(\alpha\); in the latter we first find \(\beta^{2}\). In either case we find \NFolio{S2}{454}the other axis from the familiar relation between \(\alpha\), \(\beta\), and \(\gamma\). The length \(l\) is determined by
\[l:AB = \alpha:\gamma.\]

IV. Let the points at which a locus curve \(C^{2}\) touches the circles \(A^{2}\), \(B^{2}\) be called \(p\) and \(p_1\), \(q\) and \(q_1\), respectively. ``\Sp{The chords of contact \(pp_1\) and \(qq_1\) are parallel to the line \(L\), are always equally far from it, and, like it, are perpendicular to the axis \(X\); (this holds even when the contact is imaginary and the chords are ideal).}''\Fn{This proposition already appears in an earlier paper of mine, referred to above (vol. 37, p. 176 of \Name{Crelle}'s Journal). Cf. vol. II, \Go{en-f-S2-405}{p. 405} of this edition.} And conversely: ``\Sp{Any two lines parallel to the line \(L\) and equally far from it are the chords of contact of a locus curve \(C^{2}\) with the given circles \(A^{2}\) and \(B^{2}\).}'' --- Further: ``\Sp{The tangents \(\beta\) drawn from the points \(p\) and \(p_1\) to the circle \(B^{2}\) are equal to the tangents \(\alpha\) drawn from the points \(q\) and \(q_1\) to the circle \(A^{2}\), and both are exactly equal to the length \(l\) corresponding to the curve \(C^{2}\).}''

``\Sp{The four points of contact \(p\), \(p_1\), \(q\), \(q_1\) always lie on a circle \(M^{2}\) whose center is the point \(M\) mentioned so often.}'' And conversely: ``\Sp{Every circle \(M^{2}\) drawn about \(M\) intersects the given circles \(A^{2}\), \(B^{2}\) at two pairs of points at which a locus curve \(C^{2}\) touches them.}''

``\Sp{The eight points at which the given circles are touched by any two locus curves always lie on a third conic section, say \(D^{2}\).}'' Thus, for example, the eight points of contact \(a\), \(a_1\), \(b\), \(b_1\) and \(\alpha\), \(\alpha_1\), \(\beta\), \(\beta_1\) of the two pairs of common tangents \(R\), \(R_1\) and \(S\), \(S_1\) also lie on a conic section \(D^{2}\).'' And conversely: ``\Sp{If we draw an arbitrary conic section \(D^{2}\) through the four points of contact \(p\), \(p_1\), \(q\), \(q_1\) of a curve \(C^{2}\), it intersects the circles \(A^{2}\), \(B^{2}\) at four new points \(p^{0}\) and \(p_1^{0}\), \(q^{0}\) and \(q_1^{0}\) at which another locus curve, say \(C_1^{2}\), touches them.}''

``\Sp{The four mutual intersections of any two locus curves \(C^{2}\) and \(C_1^{2}\) always lie on a circle \(M^{2}\) about \(M\);}'' and conversely: ``\Sp{any circle \(M^{2}\) drawn about \(M\) intersects each locus curve \(C^{2}\) at four points through which another locus curve \(C_1^{2}\) always passes.}'' Thus, in particular, every curve \(C^{2}\) also intersects the tangents \(R\) and \(R_1\) at 4 points that lie on a circle \(M^{2}\), and these tangents \NFolio{S2}{455}make equal chords in the curve. The same holds for the internal tangents \(S\) and \(S_1\); and more than that:

``\Sp{The four tangents \(R\), \(R_1\), \(S\), \(S_1\) make four equal chords in every locus curve \(C^{2}\). These chords are equal precisely to the corresponding length \(l\), and their midpoints all lie on the line \(L\) and are the points \(m\), \(m_1\), \(\mu\), \(\mu_1\).}'' Thus for any given length \(l\) we can at once specify the eight points where the corresponding locus curve \(C^{2}\) intersects the four tangents \(R\), \(R_1\), \(S\), \(S_1\).

If the two pairs of points of contact \(p\) and \(p_1\), \(q\) and \(q_1\) of each locus curve \(C^{2}\) are joined crosswise by straight lines, so that we draw the four lines \(pq\), \(pq_1\), \(p_1q\), \(p_1q_1\) for each curve, to be called ``\Sp{alternate chords},'' then all alternate chords have the following property in common:

``\Sp{Every alternate chord makes equal chords in the given circles; that is, if, for example, the straight line \(pq\) meets the circles \(A^{2}\) and \(B^{2}\) a second time, say at the points \(p^{0}\) and \(q^{0}\), then for the chords we always have \(pp^{0} = qq^{0}\).}'' Further:

``\Sp{The midpoint of every alternate chord, say \(\mathfrak{m}\), lies on the line \(L\), and the perpendicular dropped from the point \(M\) to the chord meets it at its midpoint \(\mathfrak{m}\). Hence all the alternate chords touch a parabola, say \(\mathfrak{P}^{2}\), which has \(M\) as its focus and the line \(L\) as its tangent at the vertex \(m_0\) of its axis, and which in particular shares the 4 tangents \(R\), \(R_1\), \(S\), \(S_1\) with the circles \(A^{2}\) and \(B^{2}\)} (these tangents are themselves special alternate chords).''

The tangents of contact of the curve \(C^{2}\) and the circles \(A^{2}\) and \(B^{2}\), that is, the tangents that at the points \(p\) and \(p_1\), \(q\) and \(q_1\) touch both the curve and the respective circles, are to be called \(P\) and \(P_1\), \(Q\) and \(Q_1\). These 4 tangents have properties analogous to those of the 4 points; but I will give only a few of them here, leaving the rest for the later consideration in which arbitrary conic sections are given in place of the circles \(A^{2}\) and \(B^{2}\).

Let \(\mathfrak{p}\) be the intersection \(PP_1\), that is, of \(P\) with \(P_1\), and \(\mathfrak{p}_1\) the intersection \(QQ_1\). Further, let the alternate intersections \(PQ\) and \(P_1Q_1\), \(PQ_1\) and \(P_1Q\) be denoted respectively by \(\mathfrak{q}\) and \(\mathfrak{q}_1\), \(\mathfrak{r}\) and \(\mathfrak{r}_1\), so that \(\mathfrak{p}\) and \(\mathfrak{p}_1\), \(\mathfrak{q}\) and \(\mathfrak{q}_1\), \(\mathfrak{r}\) and \(\mathfrak{r}_1\) are the opposite vertices of the complete quadrilateral \(PP_1QQ_1\).

``\Sp{The points \(\mathfrak{p}\) and \(\mathfrak{p}_1\) lie on the axis \(X\) and are always associated harmonically with the centers of similitude \(\mathfrak{x}\) and \(\mathfrak{x}_1\).}''

``\Sp{The locus of all the alternate intersections \(\mathfrak{q}\), \(\mathfrak{q}_1\), \(\mathfrak{r}\), \(\mathfrak{r}_1\) is the circle of similitude \(N^{2}\).}'' One incidental fact needs to be mentioned here. At one stage the tangents \(P\) and \(P_1\) become the common external \NFolio{S2}{456}tangents of the circles \(A^{2}\) and \(N^{2}\), touching \(N^{2}\) at the points \(\mathfrak{r}^{0}\) and \(\mathfrak{r}_1^{0}\), and at another stage they become their common internal tangents, touching \(N^{2}\) at the points \(\mathfrak{q}^{0}\) and \(\mathfrak{q}_1^{0}\); \Sp{the chords of contact \(\mathfrak{r}^{0}\mathfrak{r}_1^{0}\) and \(\mathfrak{q}^{0}\mathfrak{q}_1^{0}\) then have the property that they touch the circle \(B^{2}\) at the points \(V_1\) and \(V\),} for at the same time the two tangents \(Q\) and \(Q_1\) coincide with the corresponding chord, and the curve \(C^{2}\) touches the circle \(B^{2}\) in four points at the corresponding point \(V_1\) or \(V\) (II.). Conversely: ``\Sp{Draw the two pairs of common tangents to any two circles \(A^{2}\) and \(N^{2}\) lying outside each other, and in one circle or the other, say in \(N^{2}\), draw the two chords of contact \(\mathfrak{r}^{0}\mathfrak{r}_1^{0}\) and \(\mathfrak{q}^{0}\mathfrak{q}_1^{0}\) of the pairs of tangents. If we draw a third circle \(B^{2}\) with the segment \(V_1V\) that these chords mark off on the axis \(X\) as its diameter, then the circles \(B^{2}\) and \(A^{2}\) have the circle \(N^{2}\) as their circle of similitude.}''

\Head{\SecKey{II34-s4}§ 4.}
If the given circles \(A^{2}\) and \(B^{2}\) intersect, or if one lies entirely inside the other, then some of the properties stated above (\Go{en-II34-s3}{§ 3}) change or new circumstances arise. To understand them we have to give the conditions for the tracing point \(X_0\) (\Go{en-II34-s1}{§ 1}, I.) a somewhat broader form. The more general idea is to look at the powers of the point \(X_0\) with respect to the circles (see vol. 1, p. 163 of \Name{Crelle}'s Journal)\Fn{Cf. vol. I, \Go{en-f-S1-22}{p. 22} of this edition.}. Now the power of a point \(X_0\) with respect to a circle \(A^{2}\) can be either \Sp{external} or \Sp{internal}, and is represented as such either by the square of the tangent \(\alpha\) drawn from the point to the circle or by the square of the half-length, say \(\alpha_1\), of the shortest chord through the point, according as the point lies \Sp{outside} or \Sp{inside} the circle. Thus, for two given circles \(A^{2}\) and \(B^{2}\) we can just as well ask for the locus of the point for which the sum, \(\alpha_1+\beta_1\), or the difference, \(\alpha_1-\beta_1\) or \(\beta_1-\alpha_1\), of the halves of the shortest chords of the circles through it is equal to a given length \(l\). We can then combine this condition with the one above about the tangents \(\alpha\) and \(\beta\) in the more general requirement: ``\Sp{To find the locus of the point \(X_0\) for which the (square) roots of the powers of the same kind with respect to the given circles \(A^{2}\) and \(B^{2}\) have a given length \(l\) either as their sum or as their difference.}'' Now although the loci for internal and external power remain separate, and for the same \(l\) there is a separate \NFolio{S2}{457}conic section for each kind of power, the two kinds still have a certain connection and complement each other naturally. --- Further, we can likewise ask for the locus of the point \(Y_0\) for which the sum or difference of the roots of the powers of \Sp{unlike} kinds (that is, of the tangent to one circle and half the shortest chord in the other circle) is equal to the given length \(l\). In this case, however, the required locus is in general a curve of the fourth degree.

With this in mind, the properties above undergo the following changes when the given circles change their relative position as indicated.

\Head{\SecKey{II34-s5}§ 5.}
I. Let the two circles \(A^{2}\) and \(B^{2}\) (Plate XXI, \Go{en-fig-II34.1}{Fig. 1}) move closer together until they come up against each other at the points \(U_1\) and \(V\) and touch at a single point (\(U_1V\)). Both internal tangents \(S\) and \(S_1\) then coincide with the line \(L\), which becomes the tangent of contact of the circles at the point (\(U_1V\)); the internal center of similitude \(\mathfrak{x}_1\), as well as many other points, also moves to this point. The first group of hyperbolas, the \(Gr(H_1^{2})\) (\Go{en-II34-s3}{§ 3}, II.), thus disappears as its last member (\(SS_1\)) comes together with its first member \(L\); or it reduces to this single member \(L\), which is now also the first member of the second group, \(Gr(H_2^{2})\). This group ends, as before, with the pair of external tangents (\(RR_1\)); likewise everything stays as it was in the other groups.

II. If the circles \(A^{2}\) and \(B^{2}\) intersect, as in \Go{en-fig-II34.2}{Fig. 2} on Plate XXII, then the line \(L\) passes through their intersections \(r\) and \(s\), and the circle of similitude \(N^{2} = \mathfrak{x}r\mathfrak{x}_1s\) passes through them too. The \(Gr(H_2^{2})\) again begins here with the line \(L\) and ends with (\(RR_1\)); but its foci no longer fill the whole circle of similitude \(N^{2}\), only its arc \(r\mathfrak{x}s\). The \(Gr(H_3^{2})\) and the \(Gr(E^{2})\) retain their earlier properties (\Go{en-II34-s3}{§ 3}, II.). But there is now a new group of ellipses, say \(Gr(E_1^{2})\), which are determined by internal power (by the half-chords \(\alpha_1\), \(\beta_1\)) and lie inside both circles, in the curvilinear lune \(rVsU_1r\), so that each circle encloses them and touches them doubly, and the secondary or minor axis of every \(E_1^{2}\) lies on the axis \(X\). This \(Gr(E_1^{2})\) can in a sense be seen as a continuation of the \(Gr(H_2^{2})\): the transition takes place through the line \(L\), which belongs to both groups, since the segment \(rs\) is to be taken as an \(E_1^{2}\) and the two infinite portions beyond \(r\) and \(s\) as an \(H_2^{2}\). Both correspond to the same value of \(l\), namely \(l = 0\), or to \(\alpha_1 = \beta_1\) and \(\alpha = \beta\), respectively; moreover, for both, the points \(r\) and \(s\) are to be taken as principal vertices and at the same time as foci. Thus the loci of the foci \NFolio{S2}{458}of the two groups are closely connected: just as the foci of the \(Gr(H_2^{2})\) lie on the arc \(r\mathfrak{x}s\), the foci of the \(Gr(E_1^{2})\) lie on the other arc \(r\mathfrak{x}_1s\) of the circle of similitude \(N^{2}\), so that the endpoints of any chord of the arc \(r\mathfrak{x}_1s\) perpendicular to the segment \(m_0\mathfrak{x}_1\) are at the same time the foci of an \(E_1^{2}\). The centers of the \(Gr(E_1^{2})\) thus lie on the segment \(m_0\mathfrak{x}_1\). If we let the length \(l\) increase from \(l = 0\), then the center \(E_1\) of the locus curve \(E_1^{2}\) moves from \(m_0\) to \(\mathfrak{x}_1\); there \(l(= \alpha_1+\beta_1)\) reaches a definite limiting maximum, and the curve reduces to its center \(\mathfrak{x}_1\). In this case, then, where the locus of the point \(X_0\) is confined to the single position \(\mathfrak{x}_1\), the maximum in question occurs only for the halves of the shortest chords that pass through \(\mathfrak{x}_1\), both of which lie on the straight line \(\mathfrak{ax}_1\mathfrak{b}\) perpendicular to the axis \(X\), so that \(\mathfrak{x}_1\mathfrak{a}+\mathfrak{x}_1\mathfrak{b} = \mathfrak{ab}\) is the limiting maximum of \(l\). Thus: ``\Sp{Of all the points lying inside both circles \(A^{2}\) and \(B^{2}\), the internal center of similitude \(\mathfrak{x}_1\) has the property that the sum of the shortest chords through it is a maximum.}''

\Figs{\OneFig{II34.2}{2}}
The points \(p\) and \(p_1\), \(q\) and \(q_1\) at which each inner locus curve \(E_1^{2}\) touches the circles \(A^{2}\), \(B^{2}\) can be constructed with auxiliary circles in the same way as above (\Go{en-II34-s3}{§ 3}, II.), once the length \(l\) is given. For if, for example, a chord of length \(2l\) is drawn in the circle \(B^{2}\) and its midpoint is called \(b_0\), the circle \(B_0^{2}\) drawn about \(B\) with radius \(Bb_0\) intersects the circle \(A^{2}\) at the required points of contact \(p\) and \(p_1\). Likewise we can specify the limits where real contact ceases, just as above. Denote the half-length of the shortest chord in the circle \(A^{2}\) through the point \(V\) by \(v\), and that of the shortest chord in the circle \(B^{2}\) through the point \(U_1\) by \(u_1\). Then the curve \(E_1^{2}\) touches the circle \(A^{2}\) or \(B^{2}\) at real points only as long as the length \(l\) is less than \(u_1\) or \(v\), respectively; and if \(l = u_1\) or \(l = v\) exactly, the circles are touched in four points at \(U_1\) or \(V\) and are circles of curvature of the curve. If the radius \(a > b\), then \(v > u_1\), and imaginary contact begins earlier with \(A^{2}\) than with \(B^{2}\). --- Imagine a curve \(E_1^{2}\) that touches the circles \(A^{2}\), \(B^{2}\) at real points \(p\) and \(p_1\), \(q\) and \(q_1\). For all points \(X_0\) on the two arcs of \(E_1^{2}\) between the points of contact of different circles, that is, on the arcs \(pq\) and \(p_1q_1\), we always have the sum, \(\alpha_1+\beta_1 = l\), whereas on the arcs \(pp_1\) and \(qq_1\), which are bounded by the points of contact of the same circle, we always have the difference, \(\beta_1-\alpha_1 = l\) and \(\alpha_1-\beta_1 = l\), respectively. If the points \(p\) and \(p_1\) become imaginary, so that \(l > u_1\) and \(l < v\), then \(E_1^{2}\) is divided by the points \(q\) and \(q_1\) into two arcs: the one nearer the point \(U_1\) corresponds to the sum, \(\alpha_1+\beta_1\), and the other, nearer \(V\), to the difference, \(\alpha_1-\beta_1\). If all four contacts are imaginary, then \NFolio{S2}{459}for all points \(X_0\) on \(E_1^{2}\) only the sum, \(\alpha_1+\beta_1 = l\), occurs. The same could also have been said above (\Go{en-II34-s3}{§ 3}, II.) about the \(Gr(E^{2})\), and for the various groups of hyperbolas it is likewise easy to specify more precisely how their arcs differ in this respect.

III. If the circle \(B^{2}\) moves farther into the circle \(A^{2}\) until the point \(V_1\) comes to lie at \(U_1\) and the circles touch each other at just one point (\(U_1V_1\)), then the common external tangents \(R\) and \(R_1\) coincide with the line \(L\). It becomes the tangent of contact of the circles at the point (\(U_1V_1\)), and is also to be taken as the last remnant of the second group of hyperbolas, \(Gr(H_2^{2})\), which has now vanished as well, and at the same time as the first member of the third group, \(Gr(H_3^{2})\). Along with the intersections \(r\) and \(s\), the external center of similitude \(\mathfrak{x}\) moves to the point (\(U_1V_1\)), so that the circle of similitude \(N^{2}\) touches the given circles at that point. The inner group of ellipses, \(Gr(E_1^{2})\), is more complete here: its foci fill the whole circle of similitude and its centers fill its diameter \(\mathfrak{xx}_1\). The first member of the \(Gr(E_1^{2})\), corresponding to the value \(l = 0\), consists of the point (\(U_1V_1\)); apart from it no other \(E_1^{2}\) can touch the circle \(A^{2}\) at a real point, just as no outer locus curve touches the circle \(B^{2}\) at a real point except the line \(L\). Likewise the last member of the \(Gr(E_1^{2})\) reduces to the point \(\mathfrak{x}_1\) when \(l\) reaches its limiting maximum, as before (II.).

IV. Finally, if the circle \(B^{2}\) lies entirely inside the circle \(A^{2}\), as in \Go{en-fig-II34.3}{Fig. 3} on Plate XXII, then the line \(L\) lies at a definite distance beyond both circles, whereas the centers of similitude \(\mathfrak{x}\) and \(\mathfrak{x}_1\), as well as the circle of similitude \(N^{2}\), lie inside the circle \(B^{2}\). Here the still surviving \(Gr(H_3^{2})\) begins with the line \(L\) at the value \(l = 0\), and ends, at \(l = AB\), with the parabola \(P^{2}\), which is also the beginning of the \(Gr(E^{2})\) that ends with \(E_{\infty}^{2}\), as above (\Go{en-II34-s3}{§ 3}, II.). As for the inner locus curves, the \(Gr(E_1^{2})\) begins with the external center of similitude \(\mathfrak{x}\), at the value of \(l\) that is the minimum of the difference \(\alpha_1-\beta_1\). This rests on the following proposition: ``\Sp{Among all points \(X_0\) lying inside the circle \(B^{2}\), the external center of similitude \(\mathfrak{x}\) has the property that the difference of the shortest chords \(2\alpha_1\) and \(2\beta_1\) through it is a minimum.} The straight line \(\mathfrak{abx}\) perpendicular to the axis \(X\) at \(\mathfrak{x}\) contains these two particular chords, so that \(\mathfrak{xa}-\mathfrak{xb} = \mathfrak{ab}\) is precisely the value of \(l\) for which the first \(E_1^{2}\) reduces to the point \(\mathfrak{x}\). In the same way the last member of the \(Gr(E_1^{2})\) reduces to the internal center of similitude \(\mathfrak{x}_1\) and corresponds to the value of \(l\) that is the maximum of the sum \(\alpha_1+\beta_1\). On the straight line \(\mathfrak{a}_1\mathfrak{x}_1\mathfrak{b}_1\) perpendicular to \(X\) at \(\mathfrak{x}_1\), this value is given by \(\mathfrak{x}_1\mathfrak{a}_1+\mathfrak{x}_1\mathfrak{b}_1 = \mathfrak{a}_1\mathfrak{b}_1\), \NFolio{S2}{460}as above (II.). For the \(Gr(E_1^{2})\), then, the length \(l\) ranges from \(l = \mathfrak{ab}\) to \(l = \mathfrak{a}_1\mathfrak{b}_1\).

\Figs{\OneFig{II34.3}{3}}
In the present position, the circle \(A^{2}\) can be touched at real points only by the outer locus curves \(Gr(H_3^{2})\) and \(Gr(E^{2})\), while the circle \(B^{2}\) can be touched at real points only by the inner ones, \(Gr(E_1^{2})\). The limits where real contact begins and ends in either case are determined as above, and likewise, for a given length \(l\), the points of contact are easy to construct by the procedure already described. One incidental fact about the outer locus curves still needs to be singled out here.

Whether any of the \(Gr(H_3^{2})\) come into real contact with the circle \(A^{2}\) depends on whether \(u_1 < AB\) or \(u_1 > AB\), that is, whether the tangent \(u_1\) (\Go{en-II34-s3}{§ 3}, I.) drawn to the circle \(B^{2}\) from the point \(U_1\) (the point on \(A^{2}\) nearest the circle \(B^{2}\)) is shorter or longer than \(AB\). If \(u_1 = AB\) exactly, then only the last member of the \(Gr(H_3^{2})\), the parabola \(P^{2}\), still touches the circle \(A^{2}\) at real points, and does so in four points at \(U_1\). If, on the other hand, \(u_1 > AB\), then after the \(P^{2}\) there follows a further subdivision of ellipses of the \(Gr(E^{2})\) that do not touch at real points, to be distinguished by the notation \(Gr(E_{-}^{2})\). For all points \(X_0\) on such an ellipse \(E_{-}^{2}\), only the difference \(\beta-\alpha = l\) occurs (the same also holds in this case for every \(H_3^{2}\)). The \(Gr(E_{-}^{2})\) corresponds to the values from \(l = AB\) to \(l = u_1\). In the latter case, when \(l = u_1\), we get the ellipse that touches the circle \(A^{2}\) in four points at \(U_1\). The difference \(\beta-\alpha = l\) still holds, to be sure, over its entire perimeter, but all the same it is also the first of the ellipses \(E^{2}\) that touch at real points. From that point on, as \(l\) increases, \(E^{2}\) touches the circle \(A^{2}\) at two real points \(p\) and \(p_1\), which divide the ellipse into two arcs, the one passing around the point \(U_1\) corresponding to the sum \(\alpha+\beta\), and the other, over \(U\), to the difference \(\beta-\alpha\). When \(l = u\) (the tangent from \(U\) to \(B^{2}\)), we reach the last \(E^{2}\) that touches at real points, which touches the circle \(A^{2}\) in four points at \(U\), and for whose entire perimeter only the sum \(\alpha+\beta\) occurs. From that point on, as \(l\) goes on increasing to \(l = \infty\), we get a new subdivision of ellipses in \(Gr(E^{2})\), say \(Gr(E_{+}^{2})\), which do not touch the circle \(A^{2}\) at real points either, but for whose entire perimeter only the sum \(\alpha+\beta\) occurs. Thus, on the assumption that \(u_1 > AB\), the \(Gr(E^{2})\) has two separate subdivisions, \(Gr(E_{-}^{2})\) and \(Gr(E_{+}^{2})\), both of which enclose the circle \(A^{2}\) and touch it at imaginary points. Yet they differ essentially in that for the former only the difference \(\beta-\alpha\) occurs, whereas for the latter only the sum \(\alpha+\beta\) occurs. This difference in their behavior is explained by the following more precise relation between the two circles and the respective curves. In general, denote the foci of an ellipse by \(f\) and \(f_1\), and the centers of curvature at the vertices of its principal axis \NFolio{S2}{461}by \(k\) and \(k_1\). Then the latter points lie between the former; let \(k\) lie nearer \(f\) and \(k_1\) nearer \(f_1\). The centers of all circles that touch the ellipse doubly at imaginary points lie on the segments \(fk\) and \(f_1k_1\) (see \Name{Crelle}'s Journal, vol. 37, p. 175)\Fn{Cf. vol. II, \Go{en-f-S2-404}{p. 404} of this edition.}. With this, we can give the following more precise account of the behavior of the \(Gr(E_{-}^{2})\) and the \(Gr(E_{+}^{2})\) toward the given circles \(A^{2}\) and \(B^{2}\):

``\Sp{For every ellipse \(E_{-}^{2}\), the centers \(A\) and \(B\) of the circles both lie in the same segment \(fk\) or \(f_1k_1\), whereas for every ellipse \(E_{+}^{2}\) they lie in different segments, one in \(fk\) and the other in \(f_1k_1\).}''

We also get the following proposition from all this:

``\Sp{For two given circles \(A^{2}\) and \(B^{2}\) lying one inside the other, locus curves \(E_{-}^{2}\) on whose entire perimeter the difference \(\beta-\alpha = l\) alone holds are possible only if \(u_1 > AB\); the length \(l\) then ranges from \(l = AB\) to \(l = u_1\).}'' And conversely: ``\Sp{If we inscribe in a given ellipse two circles that touch it doubly at imaginary points and whose centers both lie in the same segment \(fk\) or \(f_1k_1\), then for all points \(X_0\) on the ellipse the same constant difference \(\beta-\alpha = l\) holds, and we always have \(u_1 > AB\), while the constant \(l\) is greater than \(AB\) and less than \(u_1\).}''

\Head{\SecKey{II34-s6}§ 6.}
From the preceding consideration it is easy to see that if three arbitrary circles \(A^{2}\), \(B^{2}\), and \(D^{2}\) are given in a plane, with their centers \(A\), \(B\), and \(D\) on the same straight line \(X\), then in general there is always a conic section \(C^{2}\) that is a corresponding locus curve for each pair of circles and so touches each circle doubly. The length \(l\) corresponding to each pair of circles can be found, for example, as follows.

Let \(a\), \(b\), and \(d\) be the radii of the circles, write the distances between their centers as \(AB = 2\mathfrak{d}\), \(AD = 2\mathfrak{b}\), and \(BD = 2\mathfrak{a}\), and denote the length \(l\) for the pairs of circles \(A^{2}\) and \(B^{2}\), \(A^{2}\) and \(D^{2}\), \(B^{2}\) and \(D^{2}\) by \(2\lambda\), \(2\lambda_1\), \(2\lambda_2\), respectively. Then, if \(B\) lies between \(A\) and \(D\), we have the relation
\[\begin{aligned} \lambda &= \frac{\mathfrak{d}}{\mathfrak{ab}}(\mathfrak{a}a^{2}-\mathfrak{b}b^{2}+\mathfrak{d}d^{2}+\mathfrak{abd}), \\ \lambda_1 &= \frac{\mathfrak{b}}{\mathfrak{ad}}(\mathfrak{a}a^{2}-\mathfrak{b}b^{2}+\mathfrak{d}d^{2}+\mathfrak{abd}), \\ \lambda_2 &= \frac{\mathfrak{a}}{\mathfrak{bd}}(\mathfrak{a}a^{2}-\mathfrak{b}b^{2}+\mathfrak{d}d^{2}+\mathfrak{abd}). \end{aligned}\]

\NFolio{S2}{462}\Head{\SecKey{II34-s7}§ 7.}
If, for two given circles \(A^{2}\) and \(B^{2}\), we now ask for the locus of the point \(Y_0\) for which the roots of the powers of opposite signs have a given length \(l\) either as their sum (\(\alpha+\beta_1\) or \(\beta+\alpha_1\)) or as their difference (\(\alpha-\beta_1\), \(\beta_1-\alpha\) or \(\beta-\alpha_1\), \(\alpha_1-\beta\)) (\Go{en-II34-s4}{§ 4}), so that the point \(Y_0\) must in each case lie inside one circle and outside the other, we find that this locus is in general a curve of the fourth degree, \(C^{4}\), which touches each of the two circles at four points (real or imaginary). These points are again easy to construct by means of concentric auxiliary circles (\(B_0^{2}\) and \(A_0^{2}\)), just as in the considerations above (\Go{en-II34-s3}{§ 3}, II. and \Go{en-II34-s5}{§ 5}, II.).

If, however, we require in particular that \(l = 0\), that is, if we ask only for the locus of the point \(Y_0\) whose powers with respect to the two circles are equal in magnitude but opposite in sign, \(\alpha = \beta_1\) or \(\beta = \alpha_1\), then the curve \(C^{4}\) reduces to a double circle, since in this case the two parts of which it otherwise consists coincide and make a single circle, say \(C_0^{2}\). This circle \(C_0^{2}\) is also determined by having the often-mentioned point \(M\), the midpoint of \(AB\), as its center, and by having the line \(L\) in common with the given circles as the locus of equal powers. Thus if the given circles \(A^{2}\) and \(B^{2}\) intersect, as in \Go{en-fig-II34.2}{Fig. 2} on Plate XXII, then \(C_0^{2}\) also passes through their intersections \(r\) and \(s\). If \(B^{2}\) lies entirely inside \(A^{2}\), as in \Go{en-fig-II34.3}{Fig. 3} on Plate XXII, then \(C_0^{2}\) lies in the space between \(B^{2}\) and \(A^{2}\). Finally, if \(A^{2}\) and \(B^{2}\) lie outside each other, as in \Go{en-fig-II34.1}{Fig. 1} on Plate XXI, but so that \(M\) falls inside \(A^{2}\), then the circle \(C_0^{2}\) can still be real, and in that case lies entirely inside \(A^{2}\). From these facts we get the following proposition:

``\Sp{The locus of the equal powers of opposite signs of two given circles \(A^{2}\) and \(B^{2}\) is a definite third circle \(C_0^{2}\), whose center \(M\) is the midpoint of the straight line \(AB\) joining the centers of the given circles and which shares with these circles the locus of equal powers (of the same sign), the line \(L\).}'' Or, from another point of view: ``\Sp{The locus of the center \(Y_0\) of a circle \(Y_0^{2}\) that is intersected at right angles by one of the given circles, \(A^{2}\) or \(B^{2}\), no matter which, and cut in a diameter by the other, is a definite circle \(C_0^{2}\), whose center \(M\) is the midpoint of \(AB\) and which has a common (real or ideal) secant \(L\) with the given circles.}''

\NFolio{S2}{463}If, further, the given circles \(A^{2}\) and \(B^{2}\) are in particular concentric, then for each given length \(l\) the curve \(C^{4}\) splits into two circles \(C^{2}\) and \(C_1^{2}\) concentric with them. Their radii \(c\) and \(c_1\) obey the law that we always have
\[c^{2}+c_1^{2} = a^{2}+b^{2},\]
that is, \Sp{that the sum of the squares of these radii is constant and is equal to the sum of the squares of the radii of the given circles \(A^{2}\) and \(B^{2}\),} into which the circles \(C^{2}\) and \(C_1^{2}\) in fact turn when \(l = u = u_1\) (\Go{en-II34-s3}{§ 3}, I.). --- For \(l = 0\) the circles \(C^{2}\) and \(C_1^{2}\) coincide and form the circle \(C_0^{2}\) mentioned above, for whose radius \(c_0\) we have
\[2c_0^{2} = a^{2}+b^{2}.\]

\Head{\SecKey{II34-s8}§ 8.}
The preceding consideration led to an infinite family of curves of the second degree, \(S(C^{2})\), that touch the two given circles \(A^{2}\) and \(B^{2}\) doubly. But this family does not include all the conic sections that touch the circles doubly; in general there are two other families with the same property. Here we will point out a few noteworthy facts about these last two families of conic sections.

The given circles have (as do any two conic sections lying in the same plane) a common triple of associated poles \(x\), \(y\) and \(z\), and a common triple of conjugate polars \(X\), \(Y\) and \(Z\); the former are the vertices and the latter the respective opposite sides of one and the same triangle. One of the three poles, say \(x\), lies at infinity in the direction of the line \(L\) and is to be taken as its infinitely distant point. This pole is always real, whereas the other two, \(y\) and \(z\), are both \Sp{imaginary} or both \Sp{real}, according as the circles \Sp{intersect} or \Sp{do not}. In fact, they are also the intersections of the axis (or polar) \(X\) with any circle that cuts both given circles \(A^{2}\) and \(B^{2}\) at right angles. Or, if the latter circles lie outside one another, as in \Go{en-fig-II34.1}{Fig. 1} on Plate XXI, the poles \(y\) and \(z\) are also the intersections of the diagonal \(\mathfrak{xx}_1 = X\) with the two other diagonals \(\mathfrak{zz}_1 = Z\) and \(\mathfrak{yy}_1 = Y\) of the quadrilateral \(RR_1SS_1\) formed by the four common tangents. The three families of conic sections just mentioned have the following essential relation to these three poles.

The locus curves above, \(S(C^{2})\), are related to the pole \(x\) and will therefore be denoted by \(S(C_x^{2})\): the chords of contact \(pp_1\) and \(qq_1\) of every curve \(C_x^{2}\) are parallel to the line \(L\) and therefore meet \NFolio{S2}{464}it at the pole \(x\) (\Go{en-II34-s3}{§ 3}, IV.). --- Now there is a second family of conic sections, \(S(C_y^{2})\), which touch the given circles doubly and are related in the same way to the pole \(y\): the chords of contact \(pp_1\) and \(qq_1\) of every curve \(C_y^{2}\) pass through this pole. And likewise there is a third family of conic sections, \(S(C_z^{2})\), which touch the given circles doubly and whose chords of contact \(pp_1\) and \(qq_1\) always pass through the pole \(z\). Among the interesting properties of these last two families of conic sections are the following:

1) ``\Sp{The chords of contact \(pp_1\) and \(qq_1\) of every curve \(C_y^{2}\) and every curve \(C_z^{2}\) are always perpendicular to each other. Conversely, if through the pole \(y\) or \(z\) we draw any two mutually perpendicular secants \(pp_1\) and \(qq_1\) of the two circles \(A^{2}\) and \(B^{2}\), then the circles are always touched at the two pairs of intersections \(p\) and \(p_1\), \(q\) and \(q_1\) by a curve \(C_y^{2}\) or \(C_z^{2}\).}''

2) ``\Sp{Of the two axes of every curve \(C_y^{2}\) or \(C_z^{2}\), one passes through the center \(A\) and the other through the center \(B\). Consequently the locus of the centers of both families, \(S(C_y^{2})\) and \(S(C_z^{2})\), is one and the same circle \(M_0^{2}\), which has the segment \(AB\) as diameter (\Go{en-II34-s3}{§ 3}, I.). Thus each point of this circle is at once the center of a curve \(C_y^{2}\) and of a curve \(C_z^{2}\), and the axes of the two curves coincide.}''

3) ``\Sp{The curves of \(S(C_y^{2})\) are similar to one another, and so are those of \(S(C_z^{2})\). More precisely, the squares of the axes of every \(C_y^{2}\) are in the ratio of the distances of the pole \(y\) from the centers \(A\) and \(B\); likewise the squares of the axes of every \(C_z^{2}\) are in the ratio of the segments \(zA\) and \(zB\). That is, if \(\alpha\), \(\beta\) are the semi-axes of a \(C_y^{2}\), and \(\alpha\) passes through \(A\) and \(\beta\) through \(B\), then}
\[\alpha^{2}:\beta^{2} = yA:yB;\]
\Sp{and likewise if \(\alpha_1\), \(\beta_1\) are the semi-axes of a \(C_z^{2}\) and pass through \(A\), \(B\) respectively, then}
\[\alpha_1^{2}:\beta_1^{2} = zA:zB.\]
\Sp{Now since \(y\) and \(z\) are conjugate poles with respect to both circles \(A^{2}\) and \(B^{2}\), so that}
\[Ay\cdot Az = a^{2}, \text{ and } Bz\cdot By = b^{2},\]
\Sp{the two proportions above give the following:}
\[\alpha\alpha_1:\beta\beta_1 = a:b,\]
\Sp{that is, for any two curves \(C_y^{2}\) and \(C_z^{2}\), one from each family, the rectangle formed by the axes through \(A\) is to the rectangle formed by the axes through \(B\) as the radius \(a\) of the circle \(A^{2}\) is to the radius \(b\) of the circle \(B^{2}\).}''

\NFolio{S2}{465}4) ``\Sp{The locus of the foci of either family, say \(S(C_y^{2})\), consists in general of two circles \(A_y^{2}\) and \(B_y^{2}\), which have the same centers \(A\) and \(B\) as the given circles and which either cut each other at right angles or one of which cuts the other along a diameter. If the principal axis of a curve \(C_y^{2}\) passes through \(A\) or \(B\), its foci \(f\) and \(f_1\) lie on the circle \(B_y^{2}\) or \(A_y^{2}\) respectively. The rectangle formed by the distances of each pair of foci \(f\) and \(f_1\) from the point \(A\), and likewise from the point \(B\), is constant, and in fact equals the square of the radius \(a_y\) or \(b_y\) of the corresponding circle \(A_y^{2}\) or \(B_y^{2}\), so that}
\[Af\cdot Af_1 = a_y^{2}, \text{ and } Bf\cdot Bf_1 = b_y^{2}.\]
\Sp{Likewise the foci of \(S(C_z^{2})\) lie on two circles \(A_z^{2}\) and \(B_z^{2}\), for which the same holds.}''

5) ``\Sp{If between the two pairs of points \(p\) and \(p_1\), \(q\) and \(q_1\) at which each curve \(C_y^{2}\) touches the given circles \(A^{2}\), \(B^{2}\) we draw the four alternate chords \(pq\), \(pq_1\), \(p_1q\) and \(p_1q_1\), then all these chords touch one and the same fixed conic section, say \(Y^{2}\). It has the pole \(y\) as a focus and shares with the circles the four (real or imaginary) tangents \(R\), \(R_1\), \(S\) and \(S_1\), and its foci \(y\) and (the still unknown) \(y_1\) are harmonically associated with the points \(A\) and \(B\). Each alternate chord cuts out two chords in the circles \(A^{2}\) and \(B^{2}\), say \(s\) and \(s_1\); the ratio of these chords is the same for all alternate chords, with \(s:s_1 = k\) constant. --- Likewise the alternate chords of \(S(C_z^{2})\) touch a fixed conic section \(Z^{2}\), which has \(z\) as a focus and shares the same four tangents with the circles \(A^{2}\), \(B^{2}\), and whose foci \(z\) and \(z_1\) are harmonically associated with the points \(A\) and \(B\). The alternate chords likewise cut out chords \(s\) and \(s_1\) in the circles whose ratio is constant but differs from the preceding one, with \(s:s_1 = k_1\) constant.}''

6) ``\Sp{If \(P\) and \(P_1\), \(Q\) and \(Q_1\) are the tangents of contact of the circles \(A^{2}\), \(B^{2}\) with a curve \(C_y^{2}\) (\Go{en-II34-s3}{§ 3}, IV.), the intersections \(PP_1 = \mathfrak{p}\) and \(QQ_1 = \mathfrak{p}_1\) always lie on the polar \(Y\), and all the pairs \(\mathfrak{p}\) and \(\mathfrak{p}_1\) form a system of points (involution). By contrast, the locus of the four alternate intersections \(PQ\) and \(P_1Q_1\), \(PQ_1\) and \(P_1Q\), or \(\mathfrak{q}\) and \(\mathfrak{q}_1\), \(\mathfrak{r}\) and \(\mathfrak{r}_1\) (\Go{en-II34-s3}{§ 3}, IV.), is a fixed circle \(N_y^{2}\). It passes through the same pair of opposite vertices \(\mathfrak{y}\) and \(\mathfrak{y}_1\) as \(Y\), and it has the line \(L\) as a common secant with the circles \(A^{2}\) and \(B^{2}\), so that its center \NFolio{S2}{466}\(N_y\) also lies on the axis \(X\). --- In this respect the same holds, quite analogously, for \(S(C_z^{2})\).}''

To show how the relative position of the given circles affects these properties, let us look a little more closely at the principal cases, namely when the circles lie outside one another and when \(B^{2}\) lies wholly inside \(A^{2}\). In the intermediate case, when the circles intersect, \(S(C_y^{2})\) and \(S(C_z^{2})\) are imaginary.

I. ``\Sp{If the circles lie outside one another, as in \Go{en-fig-II34.1}{Fig. 1} on Plate XXI, the two families \(S(C_y^{2})\) and \(S(C_z^{2})\) consist of hyperbolas \(S(H_y^{2})\) and \(S(H_z^{2})\), with the hyperbolas in each family similar to one another. The circles \(A_y^{2}\) and \(B_y^{2}\) described about the points \(A\) and \(B\), which contain the foci of \(S(H_y^{2})\), cut each other at right angles at the opposite vertices \(\mathfrak{y}\) and \(\mathfrak{y}_1\) of the quadrilateral \(RR_1SS_1\); likewise the circles \(A_z^{2}\) and \(B_z^{2}\) cut each other at right angles at the vertices \(\mathfrak{z}\) and \(\mathfrak{z}_1\). --- If the center of an \(H_y^{2}\) lies on the arc \(\mathfrak{yz}A\mathfrak{z}_1\mathfrak{y}_1\) of the circle \(M_0^{2}\), the hyperbola encloses the circle \(B^{2}\), so its principal axis passes through the point \(B\) and cuts the circle \(A_y^{2}\) at the foci \(f\) and \(f_1\). If, on the other hand, the center of an \(H_y^{2}\) lies on the other arc \(\mathfrak{y}B\mathfrak{y}_1\), it encloses the circle \(A^{2}\); its principal axis passes through \(A\), and its foci lie on the circle \(B_y^{2}\). The passage from one group to the other takes place through the pairs of tangents (\(RS_1\)) and (\(R_1S\)), which are special \(H_y^{2}\) and have \(\mathfrak{y}\) and \(\mathfrak{y}_1\) as their respective centers. The hyperbolas \(H_z^{2}\) behave in much the same way. --- The asymptotes of every \(H_y^{2}\) pass through the fixed vertices \(\mathfrak{z}\) and \(\mathfrak{z}_1\); likewise the asymptotes of every \(H_z^{2}\) pass through the vertices \(\mathfrak{y}\) and \(\mathfrak{y}_1\).}''

II. ``\Sp{If the circle \(B^{2}\) lies wholly inside \(A^{2}\), as in \Go{en-fig-II34.3}{Fig. 3} on Plate XXII, then both families \(S(C_y^{2})\) and \(S(C_z^{2})\) consist of ellipses and are thus \(S(E_y^{2})\) and \(S(E_z^{2})\). Every \(E_y^{2}\) encloses the circle \(B^{2}\) and is enclosed by the circle \(A^{2}\), so that its principal axis always passes through the point \(B\), and its foci \(f\) and \(f_1\) always lie on the same fixed circle \(A_y^{2}\) about \(A\) (here the circle \(A_y^{2}\) cuts the circle \(B_y^{2}\) about \(B\) along a diameter, but apart from these intersections the latter contains no real foci). Likewise every \(E_z^{2}\) encloses the circle \(B^{2}\) and is enclosed by \(A^{2}\), so that its principal axis passes through \(B\) alone and its foci lie on a fixed circle \(A_z^{2}\) about \(A\).}''

\NFolio{S2}{467}\Head{\SecKey{II34-s9}§ 9.}
\Sp{Remark.} In the foregoing we have come across three examples in passing in which a straight line (called an alternate chord there, \Go{en-II34-s3}{§ 3}, IV. and \Go{en-II34-s8}{§ 8}, \Go{en-II34-s5}{5}) that cuts out chords \(s\) and \(s_1\) in a constant ratio in the given circles \(A^{2}\) and \(B^{2}\) has a conic section as its locus. This property is general and gives the following proposition:

``\Sp{The locus of a straight line \(G\) that cuts out chords \(s\) and \(s_1\) in two given fixed circles \(A^{2}\) and \(B^{2}\) with any given ratio \(k\), so that \(s:s_1 = k\), is always a certain conic section \(G^{2}\);}\Fn{As early as 1827 I sent this proposition, along with a series of other propositions, to the editor of the \emph{Annales de Mathématiques} in Montpellier, who later --- perhaps by an oversight --- had it printed under someone else's name.} \Sp{and if the value \(k\) runs through all magnitudes in turn, all the conic sections determined in this way form a pencil of curves, \(B(G^{2})\), with four (real or imaginary) common tangents (\(R\), \(R_1\), \(S\), \(S_1\)). The given circles \(A^{2}\) and \(B^{2}\) themselves belong to this pencil: they correspond respectively to the values \(k = 0\) and \(k = \infty\). The value \(k = 1\) or \(s = s_1\) gives, as above (\Go{en-II34-s3}{§ 3}, IV.), the parabola \(\mathfrak{P}^{2}(= G^{2})\), which has the point \(M\) as its focus and the line \(L\) as its tangent at the vertex. To the value \(k = a:b\) correspond both centers of similitude \(\mathfrak{x}\) and \(\mathfrak{x}_1\), which together form a special \(G^{2}\); etc.}'' --- And conversely: ``\Sp{The tangents of every conic section \(G^{2}\) that shares four real or imaginary tangents with two circles \(A^{2}\) and \(B^{2}\) cut out chords \(s\) and \(s_1\) in those circles whose ratio is constant, that is, has the same fixed value \(k\) for all the tangents; etc.}''

Rather than discuss this subject at length, I will confine myself here to the following statements.

The centers of the locus curves, \(B(G^{2})\), all lie on the axis \(X\), and one axis of each curve lies there too. Whether the first or the second axis of the curve lies on \(X\) depends on whether its center lies beyond the segment \(AB\) or on that segment. This divides the curves into two groups, say \(Gr(G_1^{2})\) and \(Gr(G_2^{2})\). The foci of these two groups have the following properties:

``\Sp{The foci of \(Gr(G_1^{2})\) lie on the axis \(X\), and each pair of foci \(f\) and \(f_1\) is} \NFolio{S2}{468}\Sp{harmonically associated with the points \(A\) and \(B\). By contrast, the foci of \(Gr(G_2^{2})\) lie on the circle \(M_0^{2}\), which has the segment \(AB = 2c\) as diameter (\Go{en-II34-s3}{§ 3}, I.), so that each pair of foci are also the endpoints of a chord of the circle perpendicular to this diameter.}''

It follows that here, just as above (\Go{en-II34-s3}{§ 3}, III. and \Go{en-II34-s8}{§ 8}, \Go{en-II34-s4}{4}), both groups obey the same law:

``\Sp{That the rectangle formed by the distances of the foci \(f\) and \(f_1\) of every curve \(G^{2}\) from the point \(M\), the focus of the parabola \(\mathfrak{P}^{2}\), is constant and indeed equal to \(c^{2}\).}''

Berlin, October 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II35}{No. 35}{35. Conic Sections in Double Contact (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~212--224}
\PaperTitle{\NFolio{S2}{471}A General Consideration of Conic Sections That Touch Each Other Doubly.}
\Head{\SecKey{II35-s10}§ 10.}
I should like to add to the preceding paper, and in particular to the consideration in which I described how all the conic sections that touch two fixed circles doubly behave, a somewhat more general consideration. In place of the circles, any two conic sections are now given in fixed position, which we may again denote by \(A^{2}\) and \(B^{2}\); here too we will consider the properties of all the conic sections that touch them doubly.

I. To have a definite case (figure) before us, imagine or draw two ellipses \(A^{2}\) and \(B^{2}\) that intersect at four points \(r\), \(s\), \(t\), \(u\) and therefore also have four real common tangents \(R\), \(S\), \(T\), \(U\). Call the tangent from whose points of contact two arcs of the two ellipses lead directly to the intersection \(r\) the tangent \(R\), and name the others in the same way. The four intersections form a complete quadrangle \(rstu\) and the four tangents a complete quadrilateral \(RSTU\). For the three pairs of opposite sides of the former and their intersections, and for the three pairs of opposite vertices of the latter and its three diagonals, put:
\[\begin{array}{crcrcr} \text{Side} & rs = \mathfrak{X} & \text{and} & tu = \mathfrak{X}_1; & \text{Intersection} & \mathfrak{XX}_1 = x. \\ \text{-} & rt = \mathfrak{Y} & \text{and} & su = \mathfrak{Y}_1; & \text{-} & \mathfrak{YY}_1 = y. \\ \text{-} & ru = \mathfrak{Z} & \text{and} & st = \mathfrak{Z}_1; & \text{-} & \mathfrak{ZZ}_1 = z. \\ \text{Vertex} & RS = \mathfrak{x} & \text{and} & TU = \mathfrak{x}_1; & \text{Diagonal} & \mathfrak{xx}_1 = X. \\ \text{-} & RT = \mathfrak{y} & \text{and} & SU = \mathfrak{y}_1; & \text{-} & \mathfrak{yy}_1 = Y. \\ \text{-} & RU = \mathfrak{z} & \text{and} & ST = \mathfrak{z}_1; & \text{-} & \mathfrak{zz}_1 = Z. \end{array}\]

The intersections \(x\), \(y\), \(z\) of the three pairs of opposite sides of the quadrangle are the common triple of conjugate poles, and the three diagonals \(X\), \(Y\), \(Z\) \NFolio{S2}{472}of the quadrilateral are the common triple of conjugate polars of the two ellipses, so that we also have
\[\text{Intersection } XY = z, \quad XZ = y, \quad YZ = x\]
and
\[\text{Line } xy = Z, \quad xz = Y, \quad yz = X.\]
Moreover, \(x\), \(\mathfrak{z}\), \(y\) and \(\mathfrak{z}_1\); \(x\), \(\mathfrak{y}\), \(z\) and \(\mathfrak{y}_1\); \(y\), \(\mathfrak{x}\), \(z\) and \(\mathfrak{x}_1\) are in each case four harmonic points, just as \(X\), \(\mathfrak{Z}\), \(Y\) and \(\mathfrak{Z}_1\); \(X\), \(\mathfrak{Y}\), \(Z\) and \(\mathfrak{Y}_1\); \(Y\), \(\mathfrak{X}\), \(Z\) and \(\mathfrak{X}_1\) are in each case four harmonic lines.

With this in mind, and drawing on other notation and terms already used in the preceding paper, we can state these properties as follows.

II. All the conic sections \(C^{2}\) that touch both given ellipses \(A^{2}\) and \(B^{2}\) doubly fall, by their relation to the three poles \(x\), \(y\) and \(z\), into three distinct families \(S(C_x^{2})\), \(S(C_y^{2})\) and \(S(C_z^{2})\) (\Go{en-II34-s8}{§ 8}). In general, however, these families behave alike and have the same properties, so for brevity we need speak of only one of them, say \(S(C_x^{2})\).

1) ``\Sp{If a curve \(C_x^{2}\) touches the ellipse \(A^{2}\) at the points \(p\) and \(p_1\) and the ellipse \(B^{2}\) at the points \(q\) and \(q_1\), the chords of contact \(pp_1\) and \(qq_1\) pass through the pole \(x\) and are always harmonically associated with the opposite sides \(\mathfrak{X}\) and \(\mathfrak{X}_1\).}'' And conversely: ``\Sp{If we draw through the pole \(x\) any two lines harmonically associated with the sides \(\mathfrak{X}\) and \(\mathfrak{X}_1\), say \(G\) and \(H\), they cut the ellipses \(A^{2}\) and \(B^{2}\) respectively at points \(p\), \(p_1\) and \(q\), \(q_1\) at which the ellipses are touched by a curve \(C_x^{2}\). Further, if we interchange the lines, so that \(H\) cuts \(A^{2}\) and \(G\) cuts \(B^{2}\), they cut them at points \(p^{0}\), \(p_1^{0}\) and \(q^{0}\), \(q_1^{0}\) at which \(A^{2}\) and \(B^{2}\) are touched by another curve \(C_x^{2}\).}''

2) ``\Sp{If between any two corresponding pairs of points of contact \(p\) and \(p_1\), \(q\) and \(q_1\) we draw the four alternate chords \(pq\), \(pq_1\), \(p_1q\) and \(p_1q_1\) (\Go{en-II34-s8}{§ 8}, \Go{en-II34-s5}{5}), they all touch a fixed conic section, say \(X^{2}\), which is inscribed in the quadrilateral \(RSTU\) and also touches the two opposite sides \(\mathfrak{X}\) and \(\mathfrak{X}_1\) (since the latter, like the tangents \(R\), \(S\), \(T\), \(U\), are special alternate chords).}'' And further: ``\Sp{The two pairs of tangents drawn to the conic section \(X^{2}\) from the two intersections of the polar \(X\) with the ellipse \(B^{2}\) (or \(A^{2}\)) touch it at the very points where the other ellipse \(A^{2}\) (or \(B^{2}\)) cuts it.}''

3) ``\Sp{If we draw any arbitrary conic section \(D^{2}\) through the four points of contact \(p\) and \(p_1\),} \NFolio{S2}{473}\Sp{\(q\) and \(q_1\), it cuts the given curves \(A^{2}\) and \(B^{2}\) at four new points \(p^{0}\) and \(p_1^{0}\), \(q^{0}\) and \(q_1^{0}\) at which they are touched by another curve \(C_x^{2}\).}'' And conversely: ``\Sp{The eight points of contact of any two curves \(C_x^{2}\) with the ellipses \(A^{2}\) and \(B^{2}\) always lie on some conic section \(D^{2}\).}'' --- ``\Sp{All curves \(C_x^{2}\) have \(x\) and \(X\) as their common pole and polar. Of the common secants of any two curves \(C_x^{2}\), one pair, say \(G\) and \(H\), always passes through the pole \(x\), and its lines are always harmonically associated with \(\mathfrak{X}\) and \(\mathfrak{X}_1\).}''

4) \Sp{Any four points of contact \(p\), \(p_1\), \(q\), \(q_1\) lie on a conic section, say \(M^{2}\), together with the vertices \(r\) and \(s\), and on a conic section \(M_1^{2}\) together with the vertices \(t\) and \(u\). All the conic sections \(M^{2}\) determined in this way touch one another at the points \(r\) and \(s\), so that they have common tangents of contact there, say \(\mathfrak{R}\) and \(\mathfrak{S}\), with the common chord of contact \(rs = \mathfrak{X}\), and thus form a special pencil of curves, \(B(M^{2})\). Let \(m\) be the intersection of the tangents \(\mathfrak{R}\) and \(\mathfrak{S}\); it lies on the polar \(X\), and \(m\) and \(\mathfrak{X}\) are pole and polar for all the \(M^{2}\), that is, for \(B(M^{2})\). Let \(a\) and \(b\) be the poles of the side \(\mathfrak{X}\) with respect to \(A^{2}\) and \(B^{2}\); they too lie on \(X\). If \(c\) is the intersection of \(X\) with \(\mathfrak{X}\), then the four points \(a\), \(m\), \(b\), \(c\) are harmonic. Thus the pole \(m\) is determined by the three points \(a\), \(b\), \(c\), which can be taken as given; it in turn determines the tangents \(\mathfrak{R}\) and \(\mathfrak{S}\) (\(= mr\) and \(ms\)). In just the same way, all the conic sections \(M_1^{2}\) touch one another at the points \(t\) and \(u\), have common tangents of contact \(\mathfrak{T}\) and \(\mathfrak{U}\) there with the chord of contact \(tu = \mathfrak{X}_1\), and form a special pencil of curves \(B(M_1^{2})\). Further, the intersection \(m_1\) of \(\mathfrak{T}\) with \(\mathfrak{U}\) and the poles \(a_1\) and \(b_1\) of the side \(\mathfrak{X}_1\) with respect to \(A^{2}\) and \(B^{2}\) lie on the same polar \(X\). If, moreover, \(c_1\) is the intersection of \(X\) with \(\mathfrak{X}_1\), then the four points \(a_1\), \(m_1\), \(b_1\), \(c_1\) are harmonic, so that \(a_1\), \(b_1\) and \(c_1\) determine the pole \(m_1\), and it in turn determines the tangents \(\mathfrak{T}\) and \(\mathfrak{U}\).}'' --- ``\Sp{The two pairs of tangents \(\mathfrak{R}\) and \(\mathfrak{S}\), \(\mathfrak{T}\) and \(\mathfrak{U}\) determined in this way also touch the conic section \(X^{2}\) above, the locus of all alternate chords (2.). In fact, \(\mathfrak{R}\) and \(\mathfrak{S}\) touch it at their intersections with the side \(\mathfrak{X}_1\), and likewise \(\mathfrak{T}\) and \(\mathfrak{U}\) touch it at their intersections with the side \(\mathfrak{X}\), so that with respect to \(X^{2}\) the roles are reversed: \(m\) is the pole of \(\mathfrak{X}_1\), and \(m_1\) the pole of \(\mathfrak{X}\).}'' If these two pairs of tangents \NFolio{S2}{474}are taken as given, we can also assert the converse: ``\Sp{Every conic section \(M^{2}\) that touches the lines \(\mathfrak{R}\) and \(\mathfrak{S}\) at the points \(r\) and \(s\) cuts the given curves \(A^{2}\) and \(B^{2}\) at four points \(p\) and \(p_1\), \(q\) and \(q_1\) (apart from \(r\) and \(s\)) at which the curves are touched by a curve \(C_x^{2}\).}'' ``\Sp{The four intersections of any two curves \(C_x^{2}\) always lie on a conic section \(M^{2}\) (which touches \(\mathfrak{R}\) and \(\mathfrak{S}\) at \(r\) and \(s\)). Conversely, every conic section \(M^{2}\) cuts every curve \(C_x^{2}\) at four points through which some other curve \(C_x^{2}\) always passes as well.}'' \Sp{The same holds for the conic sections \(M_1^{2}\).}

III. 1) ``\Sp{If \(P\) and \(P_1\), \(Q\) and \(Q_1\) are the tangents of contact of a \(C_x^{2}\) with the given curves \(A^{2}\) and \(B^{2}\), the intersections \(PP_1 = \mathfrak{p}\) and \(QQ_1 = \mathfrak{p}_1\) always lie on the polar \(X\) and are always harmonically associated with the vertices \(\mathfrak{x}\) and \(\mathfrak{x}_1\).}'' And conversely: ``\Sp{If we take any two points on the polar \(X\) harmonically associated with the opposite vertices \(\mathfrak{x}\) and \(\mathfrak{x}_1\), say \(g\) and \(h\), the tangents \(P\) and \(P_1\), \(Q\) and \(Q_1\) drawn from them to the curves \(A^{2}\) and \(B^{2}\) are also the tangents of contact of these curves with some curve \(C_x^{2}\). Likewise, if we interchange the points, the tangents \(P^{0}\) and \(P_1^{0}\), \(Q^{0}\) and \(Q_1^{0}\) drawn from \(h\) and \(g\) to \(A^{2}\) and \(B^{2}\) respectively are also the tangents of contact of a \(C_x^{2}\) with \(A^{2}\) and \(B^{2}\).}''

2) ``\Sp{Any two corresponding pairs of tangents of contact \(P\) and \(P_1\), \(Q\) and \(Q_1\) have four alternate intersections \(PQ\) and \(PQ_1\), \(P_1Q\) and \(P_1Q_1\); the locus of all these alternate intersections is a fixed conic section, say \(\mathfrak{X}^{2}\), which is circumscribed about the quadrilateral \(rstu\) and also passes through the opposite vertices \(\mathfrak{x}\) and \(\mathfrak{x}_1\).}'' And further: ``\Sp{The tangents drawn from the pole \(x\) to the ellipse \(B^{2}\) (or \(A^{2}\)) cut the conic section \(\mathfrak{X}^{2}\) at the very points where the four tangents it shares with the other ellipse \(A^{2}\) (or \(B^{2}\)) touch it.}''

3) ``\Sp{If the four tangents of contact \(P\) and \(P_1\), \(Q\) and \(Q_1\) are touched by any arbitrary other conic section \(D^{2}\), the latter shares with the given curves \(A^{2}\) and \(B^{2}\) two new pairs of tangents \(P^{0}\) and \(P_1^{0}\), \(Q^{0}\) and \(Q_1^{0}\), which are always the tangents of contact of another curve \(C_x^{2}\) with \(A^{2}\) and \(B^{2}\).}'' And conversely: ``\Sp{The eight tangents of contact of any two curves \(C_x^{2}\) with the curves \(A^{2}\) and \(B^{2}\) are always touched by some conic section \(D^{2}\).}'' --- ``\Sp{Of the intersections of the common tangents of any two curves \(C_x^{2}\), one pair, say} \NFolio{S2}{475}\Sp{\(g\) and \(h\), always lies on the polar \(X\), and these points are always harmonically associated with the vertices \(\mathfrak{x}\) and \(\mathfrak{x}_1\).}''

4) ``\Sp{Any four tangents of contact \(P\), \(P_1\), \(Q\), \(Q_1\) are touched by a conic section \(\mathfrak{M}^{2}\) together with the tangents \(R\) and \(S\), and by a conic section \(\mathfrak{M}_1^{2}\) together with the tangents \(T\) and \(U\). All the conic sections \(\mathfrak{M}^{2}\) determined in this way touch the tangents \(R\) and \(S\) at the same points, say \(\mathfrak{r}\) and \(\mathfrak{s}\), and consequently touch one another as well. Thus they have \(\mathfrak{rs} = \mathfrak{M}\) as their common chord of contact, and \(\mathfrak{x}\) and \(\mathfrak{M}\) as their common pole and polar, and they form a special pencil of curves, \(B(\mathfrak{M}^{2})\). The chord of contact \(\mathfrak{M}\) passes through the pole \(x\), as do the polars of \(\mathfrak{x}\) with respect to \(A^{2}\) and \(B^{2}\), which we may call \(\mathfrak{A}\) and \(\mathfrak{B}\). If we also write \(x\mathfrak{x} = \mathfrak{C}\) for the line, then the four lines \(\mathfrak{A}\), \(\mathfrak{M}\), \(\mathfrak{B}\), \(\mathfrak{C}\) are harmonic. Thus \(\mathfrak{M}\) is determined by the three other lines, which can be taken as given, and \(\mathfrak{M}\) in turn determines the points \(\mathfrak{r}\) and \(\mathfrak{s}\) as its intersections with \(R\) and \(S\). The same holds for the conic sections \(\mathfrak{M}_1^{2}\), for \(B(\mathfrak{M}_1^{2})\), which likewise touch the tangents \(T\) and \(U\) at two fixed points \(\mathfrak{t}\) and \(\mathfrak{u}\), etc.}'' --- ``\Sp{The two pairs of points of contact \(\mathfrak{r}\) and \(\mathfrak{s}\), \(\mathfrak{t}\) and \(\mathfrak{u}\) determined in this way lie on the conic section \(\mathfrak{X}^{2}\) above, the locus of the alternate intersections (2.). In fact, the tangents drawn to \(\mathfrak{X}^{2}\) at \(\mathfrak{r}\), \(\mathfrak{s}\) both pass through the vertex \(\mathfrak{x}\), and the tangents drawn to it at \(\mathfrak{t}\), \(\mathfrak{u}\) both pass through the vertex \(\mathfrak{x}_1\), so that with respect to \(\mathfrak{X}^{2}\) the roles are reversed: \(\mathfrak{M}\) is the polar of \(\mathfrak{x}_1\), and \(\mathfrak{M}_1\) the polar of \(\mathfrak{x}\).}'' If the four points \(\mathfrak{r}\) and \(\mathfrak{s}\), \(\mathfrak{t}\) and \(\mathfrak{u}\) are taken as given, we can state the converse: ``\Sp{Every conic section \(\mathfrak{M}^{2}\) (or \(\mathfrak{M}_1^{2}\)) that touches the tangents \(R\) and \(S\) (or \(T\) and \(U\)) at the points \(\mathfrak{r}\) and \(\mathfrak{s}\) (or \(\mathfrak{t}\) and \(\mathfrak{u}\)) shares with the given curves \(A^{2}\) and \(B^{2}\), besides those tangents, two further pairs of tangents, \(P\) and \(P_1\), \(Q\) and \(Q_1\), which are also the tangents of contact of these curves with a curve \(C_x^{2}\).}'' And further: ``\Sp{The common tangents of any two curves \(C_x^{2}\) always touch one of the conic sections \(\mathfrak{M}^{2}\) as well as one of the conic sections \(\mathfrak{M}_1^{2}\). Conversely, every conic section \(\mathfrak{M}^{2}\) or \(\mathfrak{M}_1^{2}\) shares with every curve \(C_x^{2}\) four tangents that are always touched by another curve \(C_x^{2}\) as well.}''

IV. ``\Sp{If we draw tangents to any curve \(C_x^{2}\) at its two intersections with the side \(\mathfrak{Y}\) (I.), one of these two} \NFolio{S2}{476}\Sp{tangents always passes through the vertex \(\mathfrak{z}\) and the other through the vertex \(\mathfrak{z}_1\). Likewise, of the two tangents to the same curve \(C_x^{2}\) at its intersections with the side \(\mathfrak{Y}_1\), one always passes through \(\mathfrak{z}\) and the other through \(\mathfrak{z}_1\).}'' Or conversely: ``\Sp{If we draw both tangents to a curve \(C_x^{2}\) from the vertex \(\mathfrak{z}\) or \(\mathfrak{z}_1\), the point of contact of one tangent always lies on the side \(\mathfrak{Y}\) and the point of contact of the other on the side \(\mathfrak{Y}_1\).}'' --- ``\Sp{In the same way, of the two tangents to every curve \(C_x^{2}\) at its intersections with the side \(\mathfrak{Z}\) or \(\mathfrak{Z}_1\), one always passes through the vertex \(\mathfrak{y}\) and the other through the vertex \(\mathfrak{y}_1\). Or conversely: of the points of contact of the two tangents drawn from the vertices \(\mathfrak{y}\) and \(\mathfrak{y}_1\) to every curve \(C_x^{2}\), one lies on the side \(\mathfrak{Z}\) and the other on the side \(\mathfrak{Z}_1\).}''

As already noted, all the preceding propositions, which refer to \(S(C_x^{2})\) alone, hold analogously for the other two families, \(S(C_y^{2})\) and \(S(C_z^{2})\), so that each proposition occurs three times. It is easy to see which elements go together in each case. For example, in proposition (IV.), where elements with different letters go together, the grouping is as follows:
\[S(C_x^{2}) \text{ with } \left\{\begin{aligned} &\mathfrak{Y}, \mathfrak{Y}_1 \text{ and } \mathfrak{z}, \mathfrak{z}_1; \\ &\mathfrak{Z}, \mathfrak{Z}_1 \text{ and } \mathfrak{y}, \mathfrak{y}_1; \end{aligned}\right\}\]
and accordingly the grouping for the other two cases is as follows:
\[S(C_y^{2}) \text{ with } \left\{\begin{aligned} &\mathfrak{X}, \mathfrak{X}_1 \text{ and } \mathfrak{z}, \mathfrak{z}_1; \\ &\mathfrak{Z}, \mathfrak{Z}_1 \text{ and } \mathfrak{x}, \mathfrak{x}_1; \end{aligned}\right\}; \text{ and } S(C_z^{2}) \text{ with } \left\{\begin{aligned} &\mathfrak{X}, \mathfrak{X}_1 \text{ and } \mathfrak{y}, \mathfrak{y}_1; \\ &\mathfrak{Y}, \mathfrak{Y}_1 \text{ and } \mathfrak{x}, \mathfrak{x}_1. \end{aligned}\right\}\]
But there are also propositions that apply to two families at once, such as the following:

V. 1) ``\Sp{All the poles of the side \(\mathfrak{X}\) with respect to both \(S(C_y^{2})\) and \(S(C_z^{2})\), along with its two poles \(a\) and \(b\) with respect to \(A^{2}\) and \(B^{2}\), lie on one and the same conic section \(M_x^{2}\). It belongs to the pencil \(B(M^{2})\) above (II, 4), so it passes through the vertices \(r\) and \(s\) and touches the lines \(\mathfrak{R}\) and \(\mathfrak{S}\) there. It also passes through the two pairs of opposite vertices \(\mathfrak{y}\) and \(\mathfrak{y}_1\), \(\mathfrak{z}\) and \(\mathfrak{z}_1\) of the quadrilateral \(RSTU\).}'' ``\Sp{Likewise, all the poles of the side \(\mathfrak{X}_1\) with respect to \(S(C_y^{2})\) and \(S(C_z^{2})\), along with its poles \(a_1\) and \(b_1\) with respect to \(A^{2}\) and \(B^{2}\), lie on a conic section \(M_{1x}^{2}\). It belongs to \(B(M_1^{2})\) above (II, 4.), so it passes through the vertices \(t\) and \(u\) and touches \(\mathfrak{T}\) and \(\mathfrak{U}\) there. It also passes through the same opposite vertices \(\mathfrak{y}\) and \(\mathfrak{y}_1\), \(\mathfrak{z}\) and \(\mathfrak{z}_1\).}'' --- This proposition too occurs three times, namely \NFolio{S2}{477}for each of the three pairs of opposite sides of the quadrilateral \(rstu\) together with the two families whose letters differ from those of the pair in question.

2) ``\Sp{All the polars of the vertex \(\mathfrak{x}\) with respect to \(S(C_y^{2})\) and \(S(C_z^{2})\), along with its polars \(\mathfrak{A}\) and \(\mathfrak{B}\) with respect to \(A^{2}\) and \(B^{2}\), touch a fixed conic section \(\mathfrak{M}_x^{2}\). It belongs to \(B(\mathfrak{M}^{2})\) above (III, 4) and therefore touches the tangents \(R\) and \(S\) at the points \(\mathfrak{r}\) and \(\mathfrak{s}\), and it also has as tangents the two pairs of opposite sides \(\mathfrak{Y}\) and \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\) of the quadrilateral \(rstu\).}'' ``\Sp{And likewise all the polars of the vertex \(\mathfrak{x}_1\) with respect to \(S(C_y^{2})\) and \(S(C_z^{2})\), along with its polars \(\mathfrak{A}_1\) and \(\mathfrak{B}_1\) with respect to \(A^{2}\) and \(B^{2}\), touch a conic section \(\mathfrak{M}_{1x}^{2}\). It belongs to \(B(\mathfrak{M}_1^{2})\) above and therefore touches the tangents \(T\) and \(U\) at the fixed points \(\mathfrak{t}\) and \(\mathfrak{u}\), and it also touches the sides \(\mathfrak{Y}\) and \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\).}''

VI. \Sp{Remark.} The stated properties hold in the case we have assumed, in which both the four intersections and the four common tangents of the given conic sections \(A^{2}\) and \(B^{2}\) are real. The conic sections need not be ellipses, however, but may be of any kind. From this case we can pass to the other cases, in each of which some of these elements become imaginary. The principal cases of this kind are the following three. The given, arbitrary conic sections \(A^{2}\) and \(B^{2}\) may be so situated relative to one another that either 1) only the four intersections \(r\), \(s\), \(t\) and \(u\) are real, while the four common tangents are imaginary; or 2) only the four common tangents are real, while the four intersections are imaginary; or finally 3) only two intersections and only two common tangents are real. In each of these three cases some of the other elements described above (I.) also become imaginary, and the stated properties and propositions change accordingly, to a greater or lesser extent, much as above in \Go{en-II34-s8}{§ 8}. For example, if the opposite sides \(\mathfrak{X}\) and \(\mathfrak{X}_1\) become imaginary but their intersection, the pole \(x\), remains real, then proposition (II, 1) changes in that all the pairs of chords of contact \(pp_1\) and \(qq_1\) form an \Sp{elliptic} system of rays, whereas in the original case they form a \Sp{hyperbolic} one. Etc.

\Head{\SecKey{II35-s11}§ 11.}
I. From among the preceding general propositions (\Go{en-II35-s10}{§ 10}), I will now single out the following special propositions that they include.

1) ``\Sp{If any two conic sections \(A^{2}\) and \(B^{2}\) are inscribed in a complete quadrilateral \(RSTU\), the} \NFolio{S2}{478}\Sp{8 points where they touch the sides always lie on some third conic section \(D^{2}\).}'' And: ``\Sp{If we draw an arbitrary conic section \(D^{2}\) through the four points \(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\) and \(\mathfrak{u}\) at which an arbitrary conic section \(A^{2}\) touches the sides \(R\), \(S\), \(T\) and \(U\) of the quadrilateral, it cuts the sides at four new points \(\mathfrak{r}_1\), \(\mathfrak{s}_1\), \(\mathfrak{t}_1\) and \(\mathfrak{u}_1\) at which the sides are always touched by some conic section \(B^{2}\).}''\Fn{I proved the theorems for the trilateral analogous to these two propositions earlier, in 1828, in \Name{Gergonne}'s \emph{Annales de Mathématiques}, vol. XIX. Cf. vol. I, \Go{en-f-S1-184}{p. 184} of this edition.} --- Further: ``\Sp{The four intersections \(r\), \(s\), \(t\), \(u\) of any two conic sections \(A^{2}\) and \(B^{2}\) inscribed in the same quadrilateral \(RSTU\) lie on a conic section together with each pair of opposite vertices of the quadrilateral: with \(\mathfrak{x}\) and \(\mathfrak{x}_1\), with \(\mathfrak{y}\) and \(\mathfrak{y}_1\), and with \(\mathfrak{z}\) and \(\mathfrak{z}_1\), the conic sections being \(\mathfrak{X}^{2}\), \(\mathfrak{Y}^{2}\) and \(\mathfrak{Z}^{2}\) respectively.}'' And further: ``\Sp{Among the 8 points of contact (\(\mathfrak{r}\), \(\mathfrak{s}\), \(\mathfrak{t}\), \(\mathfrak{u}\); \(\mathfrak{r}_1\), \(\mathfrak{s}_1\), \(\mathfrak{t}_1\), \(\mathfrak{u}_1\)) of any two conic sections \(A^{2}\) and \(B^{2}\) inscribed in the quadrilateral, there are 12 instances of four points lying on a conic section \(M^{2}\) (or \(M_1^{2}\)) together with two of the four intersections \(r\), \(s\), \(t\), \(u\) of those conic sections. These 12 conic sections fall into 6 pairs that touch each other doubly: through any two of the four intersections \(r\), \(s\), \(t\), \(u\) pass two conic sections \(M^{2}\), which touch each other at those points. The groups of 6 points that lie together on a conic section \(M^{2}\) are as follows:}
\[\left|\begin{array}{l} \mathfrak{r}, \mathfrak{s}, \mathfrak{r}_1, \mathfrak{s}_1 \\ \mathfrak{t}, \mathfrak{u}, \mathfrak{t}_1, \mathfrak{u}_1 \end{array}\right| \text{ with } \left|\begin{array}{l} r, s \\ t, u \end{array}\right|; \left|\begin{array}{l} \mathfrak{r}, \mathfrak{t}, \mathfrak{r}_1, \mathfrak{t}_1 \\ \mathfrak{s}, \mathfrak{u}, \mathfrak{s}_1, \mathfrak{u}_1 \end{array}\right| \text{ with } \left|\begin{array}{l} r, t \\ s, u \end{array}\right|; \left|\begin{array}{l} \mathfrak{r}, \mathfrak{u}, \mathfrak{r}_1, \mathfrak{u}_1 \\ \mathfrak{s}, \mathfrak{t}, \mathfrak{s}_1, \mathfrak{t}_1 \end{array}\right| \text{ with } \left|\begin{array}{l} r, u \\ s, t \end{array}\right|,\]
\Sp{that is, each of the two groups of four points in the first bracket lies on an \(M^{2}\) with each pair in the second bracket.}''

2) ``\Sp{If two arbitrary conic sections \(A^{2}\) and \(B^{2}\) are circumscribed about a quadrilateral \(rstu\) and tangents are drawn to them at the four vertices, the 8 tangents always touch some third conic section \(D^{2}\).}'' And: ``\Sp{If an arbitrary conic section \(A^{2}\) is circumscribed about the quadrilateral and its tangents \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) and \(\mathfrak{U}\) at the vertices \(r\), \(s\), \(t\) and \(u\) of the quadrilateral are touched by an arbitrary conic section \(D^{2}\), then there are four new tangents \(\mathfrak{R}_1\), \(\mathfrak{S}_1\), \(\mathfrak{T}_1\) and \(\mathfrak{U}_1\) to the latter from the vertices, which are always touched at the vertices by some conic section \(B^{2}\).}'' Further: ``\Sp{The four common tangents \(R\), \(S\), \(T\), \(U\) of any two} \NFolio{S2}{479}\Sp{conic sections \(A^{2}\) and \(B^{2}\) circumscribed about the same quadrilateral \(rstu\) are touched, together with each of the three pairs of opposite sides of the quadrilateral (with \(\mathfrak{X}\) and \(\mathfrak{X}_1\), \(\mathfrak{Y}\) and \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\)), by a conic section (\(X^{2}\), \(Y^{2}\), \(Z^{2}\)).}'' And further: ``\Sp{For any two conic sections \(A^{2}\) and \(B^{2}\) circumscribed about the quadrilateral \(rstu\), there are 12 instances in which four of their 8 tangents (\(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\), \(\mathfrak{U}\); \(\mathfrak{R}_1\), \(\mathfrak{S}_1\), \(\mathfrak{T}_1\), \(\mathfrak{U}_1\)) at the vertices are touched by some conic section \(\mathfrak{M}^{2}\) together with two of their 4 common tangents (\(R\), \(S\), \(T\), \(U\)). These 12 conic sections \(\mathfrak{M}^{2}\) fall into 6 pairs that touch each other doubly and have the four common tangents \(R\), \(S\), \(T\) and \(U\), taken two at a time, as their tangents of contact.}''

II. From the preceding consideration (\Go{en-II35-s10}{§ 10}) we can also pass to those special cases in which the given conic sections \(A^{2}\) and \(B^{2}\), taken individually, consist of a pair of points or of lines. Here we must consider the following five cases:

1) If, say, \(B^{2}\) consists of two lines \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\), then these are a pair of opposite sides of the quadrilateral \(rstu\), and their intersection is the pole \(z\). The four common tangents \(R\), \(S\), \(T\) and \(U\) coincide in pairs, (\(RU\)) and (\(ST\)), and are the two tangents from the pole \(z\) to the curve \(A^{2}\). As a result, two pairs of the six vertices of the former quadrilateral \(RSTU\), namely \(\mathfrak{x}\) and \(\mathfrak{x}_1\), \(\mathfrak{y}\) and \(\mathfrak{y}_1\), merge at the point \(z\), and the remaining two, \(\mathfrak{z}\) and \(\mathfrak{z}_1\), are the points of contact of those tangents (\(RU\)) and (\(ST\)); they lie on the polar \(Z\) and are harmonically associated with the poles \(x\) and \(y\). Here \(S(C_z^{2})\) degenerates into a pencil of rays with center \(z\), that is, each ray (straight line) through \(z\), taken twice, counts as a \(C_z^{2}\). Its intersections with \(A^{2}\) are also its points of contact with \(A^{2}\), whereas its points of contact with \(B^{2} = (\mathfrak{ZZ}_1)\) coincide at \(z\). The families \(S(C_x^{2})\) and \(S(C_y^{2})\) still consist of proper curves and retain their properties stated above, though with suitable modifications to some of them.

2) If \(B^{2}\) consists of two points \(\mathfrak{z}\) and \(\mathfrak{z}_1\), these are a pair of opposite vertices of the quadrilateral \(RSTU\) and lie on the polar \(Z\). The four intersections \(r\), \(s\), \(t\) and \(u\) come together in pairs, (\(ru\)) and (\(st\)), at the intersections of \(\mathfrak{zz}_1 = Z\) with the curve \(A^{2}\). Thus two pairs of opposite sides of the quadrilateral \(rstu\), namely \(\mathfrak{X}\) and \(\mathfrak{X}_1\), \(\mathfrak{Y}\) and \(\mathfrak{Y}_1\), coincide with \(Z\), and the third pair, \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\), become the tangents to \(A^{2}\) at the points (\(ru\)) and (\(st\)), meet at \(z\), and are harmonically associated with the polars \(X\) and \(Y\). Here \(S(C_z^{2})\) consists of all pairs of tangents to the curve \(A^{2}\) that meet on the line \(Z\). By contrast, \(S(C_x^{2})\) and \(S(C_y^{2})\) contain all the proper conic sections \(C^{2}\) that \NFolio{S2}{480}pass through the given points \(\mathfrak{z}\), \(\mathfrak{z}_1\) and touch the given curve \(A^{2}\) doubly.

3) If \(A^{2}\) and \(B^{2}\) consist of two pairs of lines \(\mathfrak{Y}\) and \(\mathfrak{Y}_1\), \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\), we take them as two pairs of opposite sides of the quadrilateral \(rstu\), the intersections within the pairs as the poles \(y\) and \(z\), and their alternate intersections as the intersections \(r\), \(s\), \(t\) and \(u\). The four common tangents \(R\), \(S\), \(T\) and \(U\) all coincide with the line \(yz = X\). The families \(S(C_y^{2})\) and \(S(C_z^{2})\) degenerate into pencils of rays about the poles \(y\) and \(z\) in the same sense as above (1.), leaving only \(S(C_x^{2})\) as proper curves. Their chords of contact pass through the pole \(x\), whereas their alternate chords pass in pairs through the poles \(y\) and \(z\) (\Go{en-II35-s10}{§ 10}, II.).

4) If \(A^{2}\) and \(B^{2}\) consist of two pairs of points \(\mathfrak{y}\) and \(\mathfrak{y}_1\), \(\mathfrak{z}\) and \(\mathfrak{z}_1\), we take them as opposite vertices of the quadrilateral \(RSTU\), their joining lines \(\mathfrak{yy}_1\) and \(\mathfrak{zz}_1\) as the polars \(Y\) and \(Z\), and the lines joining the points of one pair to those of the other as the common tangents \(R\), \(S\), \(T\) and \(U\). The four intersections \(r\), \(s\), \(t\) and \(u\) all coincide at the pole \(x = YZ\). The family \(S(C_y^{2})\) degenerates into all pairs of lines that pass through the points \(\mathfrak{z}\) and \(\mathfrak{z}_1\) and meet on \(Y\); likewise \(S(C_z^{2})\) consists of all pairs of lines that pass through \(\mathfrak{y}\) and \(\mathfrak{y}_1\) and meet on \(Z\). The curves of \(S(C_x^{2})\) remain proper curves, circumscribed about the quadrilateral \(\mathfrak{yy}_1\mathfrak{zz}_1\).

5) If, finally, \(A^{2}\) consists of two points \(\mathfrak{z}\) and \(\mathfrak{z}_1\) and \(B^{2}\) of two lines \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\), we take them to be the elements indicated by this notation, so that we also have the line \(\mathfrak{zz}_1 = Z\) and the intersection \(\mathfrak{ZZ}_1 = z\). The four common tangents coincide in pairs with the lines \(z\mathfrak{z}\) and \(z\mathfrak{z}_1\), namely \((RU) = z\mathfrak{z}\) and \((ST) = z\mathfrak{z}_1\), and hence the two pairs of opposite vertices \(\mathfrak{x}\) and \(\mathfrak{x}_1\), \(\mathfrak{y}\) and \(\mathfrak{y}_1\) coincide at \(z\). Likewise the four intersections \(r\), \(s\), \(t\), \(u\) coincide in pairs (\(r\) and \(u\), \(s\) and \(t\)) at the intersections of \(Z\) with \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\), so that \((ru) = Z\mathfrak{Z}\) and \((st) = Z\mathfrak{Z}_1\). Hence the two pairs of opposite sides \(\mathfrak{X}\) and \(\mathfrak{X}_1\), \(\mathfrak{Y}\) and \(\mathfrak{Y}_1\) coincide with \(Z\), but their intersections, the poles \(x\) and \(y\), are still determined by the fact that they are harmonically associated both with \(\mathfrak{z}\) and \(\mathfrak{z}_1\) and with the intersections \(Z\mathfrak{Z}\) and \(Z\mathfrak{Z}_1\). The family \(S(C_z^{2})\) degenerates into the pencil of rays about \(z\). By contrast, \(S(C_x^{2})\) and \(S(C_y^{2})\) contain proper curves that pass through the points \(\mathfrak{z}\) and \(\mathfrak{z}_1\) and touch the lines \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\).

III. On the strength of these special cases (II.) and the general case above (\Go{en-II35-s10}{§ 10}), we can readily deal with the following problems and determine in advance how many solutions they have:

1) ``\Sp{To find a curve \(C^{2}\) that touches two given conic sections \(A^{2}\) and \(B^{2}\) doubly and in addition either}

\NFolio{S2}{481}\(\alpha\). \Sp{touches a given line \(G\); or}

\(\beta\). \Sp{passes through a given point \(p\).}''

\noindent Each of these two problems admits six solutions: the curves that solve it are two \(C_x^{2}\), two \(C_y^{2}\) and two \(C_z^{2}\). The four intersections of the pair of curves \(C_x^{2}\), say \(p\), \(p_1\), \(p_2\) and \(p_3\), lie on one of the conic sections \(M^{2}\) (\Go{en-II35-s10}{§ 10}, II, 4), which is determined by the given point \(p\). The other three intersections \(p_1\), \(p_2\), \(p_3\) are determined by the fact that one of them, say \(p_2\), lies on the line \(xp\), that the line \(p_1p_3\) then also passes through \(x\), and that the two lines \(pp_2\) and \(p_1p_3\) are moreover harmonically associated with the sides \(\mathfrak{X}\) and \(\mathfrak{X}_1\).

2) ``\Sp{To find a curve \(C^{2}\) that touches a given curve \(A^{2}\) doubly and in addition either}

\(\alpha\). \Sp{touches three given lines \(\mathfrak{Z}\), \(\mathfrak{Z}_1\) and \(G\); or}

\(\beta\). \Sp{touches two given lines \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\) and passes through a given point \(p\); or}

\(\gamma\). \Sp{touches a given line \(G\) and passes through two given points \(\mathfrak{z}\) and \(\mathfrak{z}_1\); or finally}

\(\delta\). \Sp{passes through three given points \(\mathfrak{z}\), \(\mathfrak{z}_1\) and \(p\).}''

\noindent In general, each of these four problems has six solutions, as before (1.).

3) ``\Sp{To find a curve \(C^{2}\) that either}

\(\alpha\). \Sp{touches three given lines \(\mathfrak{Z}\), \(\mathfrak{Z}_1\) and \(G\) and passes through two given points \(\mathfrak{z}\) and \(\mathfrak{z}_1\); or}

\(\beta\). \Sp{touches two given lines \(\mathfrak{Z}\) and \(\mathfrak{Z}_1\) and passes through three given points \(\mathfrak{z}\), \(\mathfrak{z}_1\) and \(p\).}''

\noindent Four solutions in either case.

4) ``\Sp{To find a curve \(C^{2}\) that either}

\(\alpha\). \Sp{touches four given lines (II, 3) and passes through a given point \(p\); or}

\(\beta\). \Sp{passes through four given points (II, 4) and touches a given line \(G\).}''

\noindent Two solutions in either case. And finally:

5) ``\Sp{To find a curve \(C^{2}\) that either}

\(\alpha\). \Sp{touches five given lines; or}

\(\beta\). \Sp{passes through five given points.}''

\noindent Only one solution in either case; that is, \(C^{2}\) is completely determined.

\Head{\SecKey{II35-s12}§ 12.}
\Sp{Remark.} The problem:

``\Sp{To find a curve \(C^{2}\) that touches three given curves \(A^{2}\), \(B^{2}\) and \(D^{2}\) doubly,}'' \NFolio{S2}{482}is in general impossible, as we can readily see from the preceding (\Go{en-II35-s10}{§ 10}). It becomes possible only when the given curves stand in a certain closer relation to one another. This was already pointed out in the paper mentioned several times before (vol. 37, p. 187 of \Name{Crelle}'s Journal)\Fn{Cf. vol. II, \Go{en-f-S2-415}{p. 415} of this edition.} and we can readily verify it as follows.

For suppose the curve \(C^{2}\) touches each of the three given curves \(A^{2}\), \(B^{2}\) and \(D^{2}\) doubly. Let \(A\), \(B\) and \(D\) be their respective chords of contact; further, let \(x\), \(y\), \(z\); \(x'\), \(y'\), \(z'\); \(x''\), \(y''\), \(z''\) be the common triples of conjugate poles, and \(X\), \(Y\), \(Z\); \(X'\), \(Y'\), \(Z'\); \(X''\), \(Y''\), \(Z''\) the common triples of conjugate polars, for the pairs of curves \(A^{2}\) and \(B^{2}\), \(A^{2}\) and \(D^{2}\), \(B^{2}\) and \(D^{2}\). Then the chord of contact \(A\) must pass both through a pole of the first triple, say \(x\), and through a pole of the second triple, say \(x'\) (since \(A^{2}\) belongs to the first and the second pairs of curves) (\Go{en-II35-s10}{§ 10}, II, 1). The chords of contact \(B\) and \(D\) must then also pass respectively through the same poles \(x\) and \(x'\), and both must pass through one and the same pole of the third triple, say \(x''\). Thus the three chords of contact \(A\), \(B\) and \(D\) must always be the sides of a triangle whose vertices are three poles, one from each triple, like the triangle \(xx'x''\); the poles can be combined into 27 such triangles. Now since \(x\) and \(X\), \(x'\) and \(X'\), and \(x''\) and \(X''\) are each pole and polar with respect to the curve \(C^{2}\) (\Go{en-II35-s10}{§ 10}, II, 3), the triangle \(xx'x''\) must be in perspective with the trilateral \(XX'X''\). That is, the three lines joining their vertices in pairs in a definite order meet at some point \(p\), and the three intersections of the corresponding pairs of sides lie on some line \(P\). More precisely, if we call the vertices of the trilateral opposite the sides \(X\), \(X'\), \(X''\) respectively \(a\), \(b\), \(d\) (they are also the poles of the sides \(A\), \(B\), \(D\) of the triangle \(xx'x''\) with respect to the curve \(C^{2}\) and likewise with respect to \(A^{2}\), \(B^{2}\), \(D^{2}\) respectively), the three lines \(ax\), \(bx'\), \(dx''\) meet at a point \(p\), and the three intersections \(AX\), \(BX'\), \(DX''\) lie on a line \(P\) (and \(p\) and \(P\) are also pole and polar with respect to \(C^{2}\)). --- The following properties go along with these. If we denote the four intersections of the three pairs of curves by \(r\), \(s\), \(t\), \(u\); \(r'\), \(s'\), \(t'\), \(u'\); \(r''\), \(s''\), \(t''\), \(u''\) and their four common tangents by \(R\), \(S\), \(T\), \(U\); \(R'\), \(S'\), \(T'\), \(U'\); \(R''\), \(S''\), \(T''\), \(U''\), and name the other elements in the same way, then the pairs of sides \(\mathfrak{X}\) and \(\mathfrak{X}_1\), \(\mathfrak{X}'\) and \(\mathfrak{X}_1'\), \(\mathfrak{X}''\) and \(\mathfrak{X}_1''\) pass respectively through the poles \(x\), \(x'\), \(x''\), and the pairs of vertices \(\mathfrak{x}\) and \(\mathfrak{x}_1\), \(\mathfrak{x}'\) and \(\mathfrak{x}_1'\), \(\mathfrak{x}''\) and \(\mathfrak{x}_1''\) lie respectively on the polars \(X\), \(X'\), \(X''\). Of the former elements, there are then four sets of three that meet at a point, say \(\mathfrak{XX}'\mathfrak{X}''\), \(\mathfrak{XX}_1'\mathfrak{X}_1''\), \NFolio{S2}{483}\(\mathfrak{X}'\mathfrak{X}_1\mathfrak{X}_1''\) and \(\mathfrak{X}''\mathfrak{X}_1\mathfrak{X}_1'\), and of the latter there are four sets of three that lie on a line, \(\mathfrak{xx}'\mathfrak{x}''\), \(\mathfrak{xx}_1'\mathfrak{x}_1''\), \(\mathfrak{x}'\mathfrak{x}_1\mathfrak{x}_1''\) and \(\mathfrak{x}''\mathfrak{x}_1\mathfrak{x}_1'\).

Thus if a curve \(C^{2}\) touches the three given curves \(A^{2}\), \(B^{2}\), \(D^{2}\) doubly, the elements belonging to the latter must have, among others, the properties just stated. But since these properties imply one another and are themselves interdependent, the condition for the curve \(C^{2}\) to be possible comes down to only one part of them at a time, namely:

\Sp{The curve \(C^{2}\) that is to touch the three given curves \(A^{2}\), \(B^{2}\) and \(D^{2}\) doubly is possible as soon as either}

1) \Sp{any one (such as \(xx'x''\)) of the 27 triangles whose vertices are three poles, one from each triple, is in perspective with its corresponding trilateral (\(XX'X''\)); or}

2) \Sp{some three sides of the three quadrilaterals \(rstu\), \(r's't'u'\), \(r''s''t''u''\), one from each quadrilateral (say \(\mathfrak{X}\), \(\mathfrak{X}'\), \(\mathfrak{X}''\)), meet at a point \(p\); or finally}

3) \Sp{some three vertices of the three quadrilaterals \(RSTU\), \(R'S'T'U'\), \(R''S''T''U''\), one from each quadrilateral (say \(\mathfrak{x}\), \(\mathfrak{x}'\), \(\mathfrak{x}''\)), lie on a line \(P\).}''

Berlin, March 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II36}{No. 36}{36. Problems and Theorems (1853, b) (1853)}
\Source{\emph{J.~reine angew. Math.} 45 (1853), pp.~375--380}
\PaperTitle{\NFolio{S2}{487}Problems and Theorems}
\SecKey{II36-s1}1. \Sp{If two line segments \(AB\) and \(CD\) are given in a plane in arbitrary fixed positions, the locus of the point from which they are seen under equal angles (or under angles that add up to two right angles) consists of two curves of the third degree.}'' Both curves pass through the four endpoints of the given segments as well as through the intersection of their lines. The curves also have in common the two points from which both segments subtend right angles. The other two points the curves have in common are imaginary and lie on the infinitely distant line. The theorem embraces many special cases, some of them interesting, that arise under particular assumptions about the relative position and lengths of the two segments.

\SecKey{II36-s2}2. ``\Sp{If we have two similar curves of the third degree, \(C^{3}\) and \(C_{1}^{3}\), in a plane, with homologous dimensions in the ratio \(2:1\), and keep one of them, say \(C^{3}\), fixed, the other can be placed in 24 different ways so that the two curves are similarly situated, directly (not symmetrically), and touch each other at a pair of homologous points \(m\) and \(m_{1}\) and also at a pair of nonhomologous points \(n\) and \(q_{1}\).}'' ``\Sp{Curves of the eighth degree can pass through the 24 points \(m\) on the curve \(C^{3}\); and likewise through the 24 \(m_{1}\) on \(C_{1}^{3}\).}''

\SecKey{II36-s3}3. ``\Sp{An arbitrary curve of the third degree has in general 36 pairs of parallel, equal radii of curvature in like position.}'' --- ``\Sp{How many pairs of parallel, equal radii of curvature in unlike position does the same curve have?}''

If a curve of the third degree, \(C^{3}\), touches a line \(AB\) at \(A\) and cuts it at \(B\), the segment \(AB\) is to be called simply \Sp{the tangent} of the curve, and the direction from \(A\) to \(B\) its \NFolio{S2}{488}\Sp{direction}. Let \(M\) be the midpoint of the tangent. Two parallel tangents \(AB\) and \(A_{1}B_{1}\) are said to be \Sp{in like position} or \Sp{in unlike position} according as their directions are \Sp{the same} or \Sp{opposite}; the line joining their points of contact, or chord of contact, \(AA_{1}\), is to be denoted by \(\mathfrak{S}\) and its midpoint by \(N\). Any line cut by the curve \(C^{3}\) at three points \(A\), \(B\), \(C\) such that the middle point \(B\) is exactly midway between the outer points \(A\) and \(C\) is here to be called a \Sp{chord}, or \(S\). Equal chords, \(S=S_{1}\), are those in which the three points of intersection have the same spacing, so that \(AB=BC=A_{1}B_{1}=B_{1}C_{1}\). With these definitions the following eight theorems and problems (4 to 11) can be stated more simply:

\SecKey{II36-s4}4. ``\Sp{An arbitrary curve of the third degree, \(C^{3}\), has in general 18 pairs of parallel, equal tangents in unlike position, and the midpoints \(N\) of their 18 chords of contact \(\mathfrak{S}\) lie on a fixed conic section \(E^{2}\).}''

\SecKey{II36-s5}5. ``\Sp{How many pairs of parallel, equal tangents in like position does the same \(C^{3}\) have?}''

\SecKey{II36-s6}6. ``\Sp{How many pairs of tangents that bisect each other does the same curve \(C^{3}\) have?}''

\SecKey{II36-s7}7. ``\Sp{In the same given curve \(C^{3}\) there are in general 9 pairs of parallel, equal chords, \(S=S_{1}\) or \(ABC=A_{1}B_{1}C_{1}\); and the midpoints, say \(N_{1}\), of the 9 segments \(BB_{1}\) joining the middle points of the pairs of chords lie on the very same conic section \(E^{2}\) mentioned above (4).}''

\SecKey{II36-s8}8. ``\Sp{In the same curve \(C^{3}\) there are also 9 special chords \(ABC=S\) for which the three tangents \(A_{0}\), \(B_{0}\), \(C_{0}\) at the points of intersection \(A\), \(B\), \(C\) meet at a point; in each case the tangent \(B_{0}\) at the middle point \(B\) is also a diameter of the curve \(C^{3}\), and all 9 tangents \(B_{0}\), moreover, touch the same conic section \(E^{2}\) just mentioned.}''

\SecKey{II36-s9}9. ``\Sp{The locus of the midpoints \(M\) of all tangents \(AB\) of an arbitrary curve \(C^{3}\) of the third degree is a curve of the fifteenth degree, \(M^{15}\), which touches the base \(C^{3}\) at its 9 points of inflection as well as at its three points at infinity, or rather, which has in common with \(C^{3}\) the 9 points of inflection together with their inflectional tangents, as well as the three asymptotes, but also has the three points at infinity of the latter curve as fivefold points.}'' --- On the extensions of the tangent \(AB\), take on one side the point \(M_{1}\) so that \(AB=BM_{1}\), and on the other side the point \(M_{2}\) so that \(BA=AM_{2}\); \Sp{then the loci of the two points \(M_{1}\) and \(M_{2}\) are likewise curves of the fifteenth degree, \(M_{1}^{15}\) \NFolio{S2}{489}and \(M_{2}^{15}\), which stand in much the same relation to the base \(C^{3}\) as the curve \(M^{15}\).}

\SecKey{II36-s10}10. ``\Sp{The locus of the chord of contact \(\mathfrak{S}\) for all pairs of parallel tangents to an arbitrary curve \(C^{3}\) of the third degree is a curve of the ninth class, \(\mathfrak{S}^{9}\), and of the thirty-sixth degree; and the locus of the midpoint \(N\) of the chord of contact \(\mathfrak{S}\) is a curve of the twelfth degree, \(N^{12}\).}'' These two locus curves, like the preceding ones, have a distinctive relation to the base \(C^{3}\). ``\Sp{No two chords of contact \(\mathfrak{S}\) can bisect each other.}''

\SecKey{II36-s11}11. ``\Sp{The locus of all chords \(S\) in an arbitrary curve \(C^{3}\) of the third degree is a curve of the sixth class and the eighteenth degree.}''

For curves of the third degree there are the following two theorems (12 and 13), in a way analogous to familiar theorems on conic sections:

\SecKey{II36-s12}12. I. ``\Sp{From any fixed pole \(P\) in the plane of a given curve of the third degree, \(C^{3}\), draw arbitrary transversals through the curve, and at the three points of intersection in each case draw the tangents to \(C^{3}\), which meet in pairs at three points \(Q\). The locus of these points \(Q\) is a curve of the ninth degree, \(Q^{9}\), which has, among others, the following interesting properties. 1) It has three triple points, \(Q_{3}\), which lie on a line \(A_{0}\); its 27 points in common with the base \(C^{3}\) consist of 2) 6 intersections \(A\) that lie on a conic section \(A^{2}\); 3) 6 points of contact \(B\) (which count for 12 common points) through which a conic section \(B^{2}\) passes; 4) 9 intersections \(3D\), \(3E\), and \(3F\), lying three at a time on three lines \(D_{0}\), \(E_{0}\), and \(F_{0}\). 5) The conic sections \(A^{2}\) and \(B^{2}\) just named touch each other doubly, and the line \(A_{0}\) (1) is also their chord of contact; and finally 6) the four lines \(A_{0}\), \(D_{0}\), \(E_{0}\), and \(F_{0}\) meet at one and the same point.}'' \Sp{Further}: ``\Sp{If the pole \(P\) moves along an arbitrary line \(G\), the four lines \(A_{0}\), \(D_{0}\), \(E_{0}\), and \(F_{0}\) describe four conic sections \(A_{0}^{2}\), \(D_{0}^{2}\), \(E_{0}^{2}\), and \(F_{0}^{2}\), respectively, each of the last three touching the base \(C^{3}\) at three points, etc.}''

II. ``\Sp{If, in particular, the pole \(P\) lies on the base \(C^{3}\) itself, so that the transversal cuts it at only two variable points and thus only the intersection \(Q\) of the two corresponding tangents comes into consideration, the locus of this intersection \(Q\) is now only a curve of the fourth degree, \(Q^{4}\), which has three double points lying on the base \(C^{3}\).}'' --- ``\Sp{As the point \(P\) moves along the whole base \(C^{3}\), the \NFolio{S2}{490}resulting family of curves \(Q^{4}\) is such that any line in the plane is touched by 30 of its members.}''

\SecKey{II36-s13}13. ``\Sp{From every point \(P\) in the plane of a curve \(C^{3}\) of the third degree, 6 tangents go to the curve; joining their points of contact in pairs gives 15 chords of contact \(\mathfrak{S}\). If the pole \(P\) moves along any line \(G\), the 15 \(\mathfrak{S}\) always touch one and the same curve of the ninth class, \(\mathfrak{S}^{9}\), which in every case has the 9 points of inflection and their inflectional tangents in common with the base \(C^{3}\), etc.}'' As one can see, this theorem is essentially identical with the one above (10), since projection takes one into the other.

\SecKey{II36-s14}14. \Sp{Find the theorems for the curve of the fourth degree analogous to the two preceding theorems, 12 and 13.}

\SecKey{II36-s15}15. ``\Sp{Imagine 6 arbitrary points \(p\) in a plane, or a complete hexagon. Denote the midpoint of each of the 15 sides by \(a\), and the center of each conic section determined by 5 of the 6 points \(p\) by \(b\). Through any 4 of the 6 points \(p\) pass two conic sections whose centers lie on the side determined by the other two points \(p\); call each of these centers \(c\). The points thus determined, together with the 6 points \(p\), making \(6p+15a+6b+30c=57\) points in all, always lie on a curve of the fifth degree.}'' ``\Sp{Set up the equation of this curve.}'' --- If, in particular, the 6 given points \(p\) lie on a conic section \(C^{2}\), the 6 centers \(b\) coincide in a single point, which is then a double point of the curve \(C^{5}\). What relation do the two tangents at this double point have to that conic section \(C^{2}\)?

\SecKey{II36-s16}16. ``\Sp{Suppose 6 arbitrary points \(p\) are given in a plane. Draw the two tangents to the conic section through any 5 of them from the sixth point in each case, and denote each of their points of contact by \(a\); further, imagine drawing through any 4 of the 6 points \(p\) the two conic sections that touch the line through the other two points \(p\), and denote each of these points of contact by \(b\). The 42 points thus determined, namely \(12a\) and \(30b\), always lie on a curve of the sixth degree that has the 6 given points \(p\) as double points.}'' ``\Sp{Find the equation of this curve.}''

\SecKey{II36-s17}17. ``\Sp{If 7 arbitrary points \(p\) are given in a plane, and through any 5 of them we draw the \NFolio{S2}{491}conic section they determine and denote its intersections with the line through the other two points \(p\) in each case by \(a\), the 42 points \(a\) thus determined always lie on a curve of the sixth degree that has the 7 given points \(p\) as double points.}'' ``\Sp{Set up the equation of this curve.}''

\SecKey{II36-s18}18. ``\Sp{If a curve of the third degree is to pass through 6 given points \(a\) and have a double point \(d\) whose tangents pass respectively through two other given points \(b\) and \(c\), in general there are 25 solutions.}''

\SecKey{II36-s19}19. ``\Sp{If a curve of the third degree is to pass through 7 given points \(a\) and have a double point \(d\), one of whose tangents passes through a given eighth point \(b\), in general there are 18 solutions.}''

\SecKey{II36-s20}20. ``\Sp{If a curve of the third degree is to pass through 6 given points \(a\) and have a cusp \(r\) whose tangent passes through a given seventh point \(b\), in general there are 18 solutions.}''

\SecKey{II36-s21}21. ``\Sp{On a given base \(ab\) whose endpoints lie on a given curve of the third degree, five parallelograms can be inscribed in the curve. The five points where the diagonals of the individual parallelograms cross always lie on a conic section along with the midpoint of the base \(ab\).}'' Or:

``\Sp{For any chord \(ab\) chosen in a given curve of the third degree, there are in general five other chords equal and parallel to it, and the midpoints of these six chords always lie on a conic section.}'' Each of the 6 chords cuts the given curve also at a third point, and these 6 points likewise lie on a conic section that bears a distinctive relation to the one just named. If we let the chords become infinitely small, that is, pass into tangents, the foregoing theorem turns into a familiar one.

\SecKey{II36-s22}22. Draw a variable transversal through a fixed point \(p\) on a given curve of the third degree \(C^{3}\), cutting the curve (besides at \(p\)) at two points \(a\) and \(b\), and denote the midpoint of the segment \(ab\) by \(P\). The locus of \(P\) is then a curve of the third degree, \(P^{3}\), that has \(p\) as a double point and passes through the three points \(a_{\infty}\) at infinity of the given curve \(C^{3}\). If \(p\), \(p_{1}\), and \(p_{2}\) are three points of the curve \(C^{3}\) that lie on a line \(G\), \Sp{then the three corresponding curves \(P^{3}\), \(P_{1}^{3}\), and \(P_{2}^{3}\) meet one another \NFolio{S2}{492}all together (apart from those 3 points \(a_{\infty}\)) at 6 points \(Q\) that lie on a conic section \(Q^{2}\). If the line \(G\) moves parallel to itself, the 6 points \(Q\) do change along with the points \(p\), \(p_{1}\), \(p_{2}\) and the curves \(P^{3}\), \(P_{1}^{3}\), \(P_{2}^{3}\), but the conic section \(Q^{2}\) on which they always lie remains fixed.}

\SecKey{II36-s23}23. In general the curve of the third degree, \(G^{3}\), is uniquely determined by 9 given points \(p\); and likewise the curve of the third class, \(K^{3}\), by 9 given tangents \(g\).

If instead a curve \(G^{3}\) is to pass through 8 given points \(p\) and touch a given line \(g\), it is determined in four ways, that is, there are 4 solutions; and likewise the curve \(K^{3}\), if it is to touch 8 given lines \(g\) and pass through a given point \(p\), is determined in four ways.

What happens in this respect if the curve \(G^{3}\) is to pass through 7, 6, 5, 4, 3, 2, 1, 0 given points \(p\) and touch 2, 3, 4, 5, 6, 7, 8, 9 given lines \(g\), respectively? How does the number of solutions rise? For the curve \(K^{3}\) everything is analogous.

Berlin, November 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II37}{No. 37}{37. Algebraic Curves (1854)}
\Source{\emph{J.~reine angew. Math.} 47 (1854), pp.~1--6}
\PaperTitle{\NFolio{S2}{495}General Properties of Algebraic Curves}
At the plenary meeting of the Academy on August 10, 1848, Mr. \Name{Steiner} presented a paper on ``General Properties of Algebraic Curves.''

The paper considers these curves in terms of degree and class; it explains the nature of double points and cusps, of bitangents and inflectional tangents, and shows how these elements and the degree and class depend on one another. If \(g\) and \(k\) denote the degree and class, respectively, of a curve, \(K^{g}=\mathfrak{K}^{k}\), and \(d\) and \(r\) the numbers of its double points and cusps, and \(t\) and \(w\) the numbers of its bitangents and inflectional tangents, then we have three equations
\[g(g-1)=k+2d+3r\tag{1}\]
\[k(k-1)=g+2t+3w\tag{2}\]
\[3g(g-2)=6d+8r+w,\tag{3}\]
from which, if any three of the 6 quantities in them are given, the other three can be found; this gives 60 formulas.

In determining curves from given points, we are led to the following familiar theorem as the

\Head{\HeadMark{II37-h5222}{First Fundamental Theorem:}First Fundamental Theorem:}
``\Sp{Through any given \(\frac{1}{2}n(n+3)-1\) points \(a_{1}\) passes a family of infinitely many curves of degree \(n\), \(A^{n}\), and all these curves must in addition pass through another \(\frac{1}{2}(n-1)(n-2)\) fixed points \(a_{0}\), so that they form a pencil of curves \(B(A^{n})\) with \(n^{2}\) common points of intersection \(a\).}'' The points \(a_{1}\) are called the \Sp{determining points}, the points \(a_{0}\) the \Sp{necessary points}, and the two sets together, the \(n^{2}\) points \(a\), the \Sp{base points} of the pencil \(B(A^{n})\).

\NFolio{S2}{496}This is one of the most essential and fruitful theorems for the study of curves, for it yields numerous consequences. Among them is the generation of curves by pencils of curves of lower degree, just as conic sections are generated by projective pencils of rays. There is also a long series of theorems on how curves touch one another, which bring out in particular various remarkable properties of the 28 bitangents of curves of the fourth degree.

Some new, more far-reaching ways of looking at polars are set out, leading to a host of new results.

If tangents are drawn from an arbitrary point \(P\) to a given curve \(A^{n}\) (the base), their \(n(n-1)\) points of contact lie on a curve \(A^{n-1}\); and if tangents are drawn from the same point \(P\) to this new curve, their \((n-1)(n-2)\) points of contact likewise lie on a curve \(A^{n-2}\). Continuing in this way gives the successive curves \(A^{n-1}\), \(A^{n-2}\), \(A^{n-3}\), \(\ldots\) \(A^{2}\), \(A^{1}\), which are called \Sp{the successive polars} of the point \(P\) with respect to the base \(A^{n}\), in order the \(1\)st, \(2\)nd, \(3\)rd, \(\ldots\), \((n-2)\)th, \((n-1)\)th polars, and are written in symbols as follows:
\[\begin{gathered}(P)_{1}:A^{n}=A^{n-1};\quad (P)_{2}:A^{n}=A^{n-2};\quad (P)_{x}:A^{n}=A^{n-x};\quad (P)_{n-2}:A^{n}=A^{2}\\ (P)_{n-1}:A^{n}=A^{1},\end{gathered}\]
where, for example, \((P)_{x}:A^{n}=A^{n-x}\) means that the \(x\)th polar of the point \(P\) with respect to the base \(A^{n}\) is a curve of degree \((n-x)\), equal to \(A^{n-x}\). The \((n-2)\)th polar \(A^{2}\) is a conic section and the \((n-1)\)th polar \(A^{1}\) is a line.

If the pole \(P\) moves along any curve \(L\) (directrix), each of its polars, say the \(x\)th, runs through a continuous family of curves \(A^{n-x}\), or \(S(A^{n-x})\), which envelop a curve called the \Sp{\(x\)th polar envelope \(E_{x}\) of the moving pole \(P\), or simply the \(x\)th polar of the directrix \(L\) with respect to the base \(A^{n}\)}. In symbols this is written as follows:
\[(L)_{x}:A^{n}=S(A^{n-x})=E_{x}.\tag{4}\]

If the directrix \(L\) is a given curve, say of degree \(r\), namely \(D^{r}\), then the degree of each of its polars \(E_{1}\), \(E_{2}\), \(\ldots\) \(E_{n-1}\) is also determined: in general,
\[(D^{r})_{x}:A^{n}=E_{x}^{r(r+2x-3)(n-x)}.\tag{5}\]
That is: ``\Sp{The \(x\)th polar of the curve \(D^{r}\) with respect to the base \(A^{n}\) is a curve \(E_{x}\) of degree \(r(r+2x-3)(n-x)\);}'' or: ``\Sp{If the pole \(P\) moves along the curve \(D^{r}\), its \(x\)th polar envelope \(E_{x}\) is a curve of the stated degree.}''

\NFolio{S2}{497}For the first and last polars, that is, for \(x=1\) and \(x=n-1\), we have in particular
\[(D^{r})_{1}:A^{n}=E_{1}^{r(r-1)(n-1)}\tag{6}\]
and
\[(D^{r})_{n-1}:A^{n}=E_{n-1}^{r(r+2n-5)};\tag{7}\]
but if \(r=1\), so that the directrix is a straight line \(D^{1}\), (5) gives
\[(D^{1})_{x}:A^{n}=E_{x}^{2(x-1)(n-x)},\tag{8}\]
and for \(x=1\) and \(x=n-1\) we get
\[(D^{1})_{1}:A^{n}=E_{1}^{0}\tag{9}\]
and
\[(D^{1})_{n-1}:A^{n}=E_{n-1}^{2(n-2)}=\mathfrak{E}^{n-1}.\tag{10}\]
That is: ``\Sp{If the pole \(P\) moves on a line \(D^{1}\) (9), its first polar envelope is of degree zero, \(E_{1}^{0}\), which indicates that the members of \(S(A^{n-1})\) meet at \((n-1)^{2}\) points \(a\) to which the envelope reduces, or that the family of polars \(A^{n-1}\) becomes a pencil \(B(A^{n-1})\);}'' and (10) ``\Sp{the \((n-1)\)th polar of a line \(D^{1}\) with respect to the base \(A^{n}\) is a curve of degree \(2(n-2)\) and of class \((n-1)\).}''

The following well-known theorem serves in the study of polars as the

\Head{\HeadMark{II37-h5231}{Second Fundamental Theorem:}Second Fundamental Theorem:}
``\Sp{If, with respect to the same base \(A^{n}\), we take the first polars of any two points \(P\) and \(Q\), say \(P^{n-1}\) and \(Q^{n-1}\), and then switch their roles, taking the first polar of \(P\) with respect to the curve \(Q^{n-1}\) and the first polar of \(Q\) with respect to \(P^{n-1}\), these two polars are one and the same curve \(R^{n-2}\); or in symbols:}
\[(Q)_{1}:[(P)_{1}:A^{n}]=(P)_{1}:[(Q)_{1}:A^{n}]=R^{n-2}.\text{“}.\tag{11}\]
''

This theorem is as rich in consequences as the one above. Applying it repeatedly shows first that
\[(Q)_{y}:[(P)_{x}:A^{n}]=(P)_{x}:[(Q)_{y}:A^{n}]=R^{n-x-y}.\tag{12}\]
Another consequence is:

``\Sp{If the point \(Q\) lies on the \(x\)th polar of \(P\), that is, on \(P^{n-x}\), then the \((n-x)\)th polar of \(Q\), that is, \(Q^{x}\), passes through the point \(P\).}'' This also yields the beautiful reciprocity theorem:

``\Sp{If the \(x\)th polar of a point \(P\), that is, \(P^{n-x}\), has a double point \(Q\), then conversely the \((n-x-1)\)th polar of the latter, that is, \(Q^{x+1}\), also has the point \(P\) as a double point.}''

The double points of polars play an essential role, as the following example shows.

\NFolio{S2}{498}``\Sp{The locus of the point \(P\) whose first polar, \(P^{n-1}\), has a double point \(Q\) is a curve of degree \(3(n-2)(n-2)\)}
\[=P_{0}^{3(n-2)^{2}},\]
\Sp{and the locus of the double point \(Q\) is a curve of degree \(3(n-2)\)}
\[=Q_{0}^{3(n-2)};\text{“}\]
''; the latter curve \(Q_{0}\) is thus also the locus of the point \(Q\) whose \((n-2)\)th polar, \(Q^{2}\), has a double point \(P\), and the first curve \(P_{0}\) is the locus of that double point. The polar \(Q^{2}\) is therefore a conic section consisting of two lines that meet at \(P\). The curves \(P_{0}\) and \(Q_{0}\), along with others, are called \Sp{conjugate kernel curves} of the base \(A^{n}\). Among their properties are the following:

``\Sp{The curve \(Q_{0}\) passes through the \(3n(n-2)\) points of inflection of the base \(A^{n}\), whereas the curve \(P_{0}\) touches all its inflectional tangents.}'' --- ``\Sp{The curve \(P_{0}\) is of class \(3(n-1)(n-2)\); in general the curve \(R_{0}\) enveloped by the line \(PQ\) is of the same class; this curve \(R_{0}\) also touches the inflectional tangents of the base \(A^{n}\);}'' etc. --- ``\Sp{The \((n-1)\)th polar of any arbitrary curve \(D^{r}\), that is, \(D^{r(r+2n-5)}\) (7), touches the kernel curve \(P_{0}\) at \(3r(n-2)\) points;}'' etc. --- ``\Sp{The kernel curve \(P_{0}\) has}

\(3(n-2)(4n-9)\) \Sp{inflectional tangents},

\(\frac{3}{2}(n-2)[(3n^{2}+1)(n-4)+28]\) \Sp{bitangents},

\(12(n-2)(n-3)\) \Sp{cusps and}

\(\frac{3}{2}(n-2)[3(n-2)^{3}-14(n-2)+11]\) \Sp{double points.}''

``\Sp{If \(P_{1}\) and \(P_{2}\) are any two points whose first polars \(P_{1}^{n-1}\) and \(P_{2}^{n-1}\) are to touch each other at a point \(X\), the line \(P_{1}P_{2}\) must always touch the curve \(P_{0}\) at a point \(P\); then the point \(X\) is the reciprocal pole \(Q\) of \(P\), and the line \(PQ\) is the common tangent of those polars at the point \(X=Q\). Thus the first polars \(P_{1}^{n-1}\), \(P_{2}^{n-1}\), \(\ldots\) can touch each other only at points \(Q\) that lie on the kernel curve \(Q_{0}\) and hence are also double points of individual polars. To each tangent \(PP_{1}\) of the curve \(P_{0}\) there corresponds a pencil of first polars (9), \(B(P_{1}^{n-1})\), which touch one another at one and the same point \(Q\), the reciprocal pole of the point of contact \(P\) of the tangent. If \(PP_{1}\) is in particular an inflectional tangent of the kernel curve \(P_{0}\), its polars \(B(P_{1}^{n-1})\) osculate at \(Q\); and if \(PP_{1}\) is a bitangent of \(P_{0}\), the \NFolio{S2}{499}polars \(B(P_{1}^{n-1})\) touch one another at two distinct points \(Q\). If, further, \(P\) is in particular a double point of the curve \(P_{0}\), its first polar \(P^{n-1}\) has two double points \(Q\), so that there are as many first polars with two double points as the kernel curve \(P_{0}\) has double points;}'' etc.

All the first polars \(P^{n-1}\), \(P_{1}^{n-1}\), \(P_{2}^{n-1}\), \(\ldots\) form what is called a net, which is determined by any three of them (not belonging to a pencil) and in turn determines the base \(A^{n}\). If the three given curves have common points [1, 2, 3, \(\ldots\) up to at most \(\frac{1}{2}(n-1)(n+2)-2\)], these are double points of the kernel curve \(Q_{0}\). \Sp{Hence}, for example, \Sp{the locus of the double points (or points of contact) of all curves \(P^{x}\) that pass through the same given \(\frac{1}{2}x(x+3)-2\) points \(d\) is a curve \(Q^{3(x-1)}\) that has the points \(d\) as double points. If the curves \(P^{x}\) are to pass through \(\frac{1}{2}x(x+3)-1\) points \(d\), they form a pencil \(B(P^{x})\) and then have \(3(x-1)^{2}\) double points in all.}

As for the polars above (polar envelopes), note that if one of them is taken as the directrix, a series of polar curves in turn corresponds to it, one of which is singled out as its \Sp{reciprocal polar}. Namely, if we take the \((n-x)\)th polar, that is, the reciprocal polar, of the \(x\)th polar of a curve \(D^{r}\), hence of (5)
\[E_{x}^{r(r+2x-3)(n-x)},\]
it ought to be the given curve \(D^{r}\); yet by the general formula (5) it is, if we set \(r(r+2x-3)(n-x)=s\), a curve of degree \(s[s+2(n-x)-3]x\). So the apparent contradiction is even more striking here than in ordinary polarity, where the base is only a conic section, a case that \Name{Poncelet} cleared up. Here the paradox is explained as follows.

The first polar of \(D^{r}\) with respect to the base \(A^{n}\) is \(E_{1}^{r(r-1)(n-1)}\), and for its \((n-1)\)th polar formula (7) gives
\[E_{n-1}^{r(r-1)(n-1)[r(r-1)(n-1)+2n-5]},\]
though by reciprocity it ought to give only the original curve \(D^{r}\). This marvel is now explained by the composition of the curve \(E_{n-1}\):

1) \((n-1)^{2}\) copies of the curve \(D^{r}\) together with its \(3r(r-2)\) inflectional tangents and \(\frac{1}{2}r(r-2)(r^{2}-9)\) bitangents, with each inflectional tangent counted as a threefold line and each bitangent as a twofold line, thus \((n-1)^{2}\times(D^{r}+2d+3w)\), and

2) \NFolio{S2}{500}the \(3r(r-1)(n-1)(n-2)\) common tangents of the curve \(D^{r}\) and the kernel curve \(P_{0}\)

\noindent make up the curve.

A given curve \(Q^{q}\) can be touched by the curves of a given pencil \(B(P^{p})\) in the same plane at \(q(q+2p-3)\) points \(R\), which always lie on a curve \(R^{q+2p-3}\) together with the \(3(p-1)^{2}\) double points of the pencil \(B(P^{p})\). --- If any two pencils of curves \(B(P^{p})\) and \(B(Q^{q})\) are given in the same plane, the locus of the point \(R\) at which two curves, one from each pencil, touch each other is a curve of degree \((2p+2q-3)\); and the number of points \(R_{1}\) at which two curves \(P^{p}\) and \(Q^{q}\) from the two pencils osculate is
\[=3[(p+q)(p+q-6)+2pq+5].\]
If three arbitrary pencils of curves \(B(P^{p})\), \(B(Q^{q})\), and \(B(R^{r})\) are given in a plane, the number of points at which three of these curves, one from each pencil, touch one another is in general
\[=4(pq+pr+qr)-6(p+q+r-1).\]

For curves of the third and fourth degrees in particular, the general consideration above yields many interesting properties, some entirely new, as is easy to see. In particular, distinctive relations again appear among the 28 bitangents of the curve of the fourth degree, a subject on which earlier efforts have so far established little. The curve of the third degree offers still more special cases; in treating them it is shown that the real nature of many of its properties rests chiefly on what is called \Sp{involution}.

Different systems of correlation yield some results analogous to those from polarity and some new theorems about curves.

\selectlanguage{english}\frenchspacing
\UnitStart{II38}{No. 38}{38. Curves with a Center (1854)}
\Source{\emph{J.~reine angew. Math.} 47 (1854), pp.~7--105}
\PaperTitle{\NFolio{S2}{503}On Algebraic Curves That Have a Center, on Related Properties of Curves in General, and on Straight-Line Transversals of the Latter}
\Head{\SecKey{II38-s1}§ 1.}
Curves of the second degree have centers by their very nature; it is an inherent property. Things are different for curves of higher order. Curves of the third degree do still have the property that projection can turn them into curves with centers, whereas all higher curves must be subject to certain restrictions if they are to have a center.

By a ``\Sp{center}'' of a curve of degree \(m\), \(C^{m}\), we mean a point \(\mathfrak{M}\) in its plane with the following property: every unbounded straight line \(S\) drawn through it cuts the curve at \(m\) points arranged in pairs at equal distances from it, so that the points of intersection are equally distributed on the two sides of \(\mathfrak{M}\), and to every point \(p\) on one side there must correspond another point \(p_{1}\) on the opposite side at the same distance from \(\mathfrak{M}\), called its ``\Sp{opposite point}.'' It might therefore seem that a curve \(C^{m}\) can have a center \(\mathfrak{M}\) only if its degree exponent \(m\) is an even number, say \(m=2\mu\), since only then can each transversal \(S\) have the same number of intersections on either side of \(\mathfrak{M}\), which is impossible if \(m\) is odd, \(m=2\nu-1\). But this apparent objection is removed by the fact that in the latter case a single point of intersection lies at the center \(\mathfrak{M}\) itself, so that one branch of the curve \(C^{2\nu-1}\) passes through its own center, leaving \(\nu-1\) intersections on each side of it that \NFolio{S2}{504}correspond in pairs as opposite points; that particular point, however, must be a point of inflection of the curve \(C^{2\nu-1}\).

In special cases the curve \(C^{m}\) can also pass through its own center \(\mathfrak{M}\) more than once, as follows. If \(m=2\mu\), then in particular 2 or 4 or 6 etc. branches of the curve \(C^{2\mu}\) can pass through \(\mathfrak{M}\) at once, that is, it can have its center \(\mathfrak{M}\) as a multiple point as well, but only as a 2-, 4-, 6-, \(\ldots\), \(2(\mu-1)\)-fold point. And if \(m=2\nu-1\), one branch of the curve \(C^{2\nu-1}\) must pass through its center \(\mathfrak{M}\), but in particular 3, 5, 7, \(\ldots\) branches can also pass through it, in which case it is a point of that same multiplicity on the curve. In both cases the tangents at the center \(\mathfrak{M}\) are of a higher kind: they are also inflectional tangents of the respective branches and hence, if \(x\) branches pass through \(\mathfrak{M}\), have \(x+2\) points in common there with the curve, which is to be counted as contact in \((x+2)\) points.

\Head{\SecKey{II38-s2}§ 2.}
To determine curves \(C^{m}\) with centers from given points, one can either 1) give the center \(\mathfrak{M}\) itself and besides a sufficient number of other points \(p\) through which the curve is to pass; or 2) give only arbitrary points \(p\) through which it is to pass and require in addition that it have a center \(\mathfrak{M}\), whose position is then determined by those points. In determining the curve, as before (\Go{en-II38-s1}{§ 1}) and as will be the case below, it matters whether the degree exponent \(m\) is an \Sp{even} or an \Sp{odd} number, that is, whether \(\alpha\)) \(m=2\mu\), or \(\beta\)) \(m=2\nu-1\); for the theorems accordingly divide as follows:

``\Sp{If the center \(\mathfrak{M}\) is given, then}

\(\alpha\)) \Sp{the curve \(C^{2\mu}\) is determined by \((\mu+1)^{2}-1=\frac{1}{4}m(m+4)\),}

\(\beta\)) \Sp{the curve \(C^{2\nu-1}\) is determined by \(\nu(\nu+1)-1=\frac{1}{4}[m(m+4)-1]\)}

\noindent \Sp{other arbitrary given points \(p\) through which it is to pass.}''\Fn{The equations of curves with centers provide a clear and convenient way to determine them. Indeed, if the equation of a curve \(C^{m}\) in arbitrary oblique coordinates, arranged in descending degree in the variables (\(x\) and \(y\)), contains only every other degree, all the rest being zero, so that the equation has the form
\[D^{m}+D^{m-2}+D^{m-4}+\cdots+D^{m-2\alpha+2}+\cdots=0,\]
then the curve always has the origin as its center \(\mathfrak{M}\). Distinguishing between the two forms of the number \(m\), we have the following two equations:
\[\begin{aligned}&\text{I.}&D^{2\mu}+D^{2\mu-2}+D^{2\mu-4}+\cdots+D^{2}+D^{0}&=0;\text{ for } C^{2\mu},\\&\text{II.}&D^{2\nu-1}+D^{2\nu-3}+D^{2\nu-5}+\cdots+D^{3}+D^{1}&=0;\text{ for } C^{2\nu-1}.\end{aligned}\]
\NPar Thus, according as the degree exponent is \Sp{even} or \Sp{odd}, the equation of the curve \(C^{m}\) with its center as origin contains only terms of \Sp{even} or \Sp{odd} degree, all the others having to be equal to 0. In (I.), \(D^{0}\) denotes the constant term. It is clear from (II.) that the curve \(C^{2\nu-1}\) necessarily passes through its own center. \NPar Since each degree comprises one more term than its exponent indicates, for example since \(D^{\alpha}\) comprises the \(\alpha+1\) terms
\[y^{\alpha},\quad y^{\alpha-1}x,\quad y^{\alpha-2}x^{2},\quad \ldots\quad yx^{\alpha-1},\quad x^{\alpha},\]
apart from the coefficients, the total number of terms in the two equations is
\[\begin{aligned}\text{in (I.): }&=(\mu+1)^{2}=\frac{1}{4}(m+2)^{2},\\\text{in (II.): }&=\nu(\nu+1)=\frac{1}{4}(m+1)(m+3).\end{aligned}\]
This tells us how many given points \(p\) determine a curve \(C^{m}\) if it is to pass through them and have another given point \(\mathfrak{M}\) as its center.}

\NFolio{S2}{505}Since in general a curve of degree \(m\) is determined by
\[\gamma)\quad \frac{1}{2}m(m+3)\]
points \(p\), we can see how many determining points \(p\) the given center stands for, namely:

``\Sp{The center \(\mathfrak{M}\) stands for}
\[\begin{aligned}&\alpha^{0})\text{ for } C^{2\mu}:&\mu(\mu+1)&=\frac{1}{4}m(m+2),\\&\beta^{0})\text{ for } C^{2\nu-1}:&\nu^{2}&=\frac{1}{4}[m(m+2)+1]\end{aligned}\]
\Sp{determining points \(p\).}''

But the given center does more: as soon as it is given, all the opposite points \(p_{1}\) of the given points \(p\) are also determined, or can be taken as given; the curve necessarily passes through them too. Thus in all, respectively (\(\alpha\) and \(\beta\)),
\[\frac{1}{2}m(m+4)\text{ and }\frac{1}{2}[m(m+4)-1]\]
points \(p\) and \(p_{1}\) are given, more than are generally required or allowed to determine the curve (\(\gamma\)); to be precise,
\[\begin{aligned}&\text{for } C^{2\mu}:&\mu&=\frac{1}{2}m,\\&\text{for } C^{2\nu-1}:&\nu-1&=\frac{1}{2}(m-1)\end{aligned}\]
more points are given without overdetermining the curve. The theorem above can therefore also be put this way:

``\Sp{If \(\mu(\mu+2)(=\frac{1}{4}m(m+4))\) or \(\nu(\nu+1)-1(=\frac{1}{4}[m(m+4)-1])\) arbitrary line segments or chords \(pp_{1}\) are given, all bisected by the same point \(\mathfrak{M}\), then their \NFolio{S2}{506}\(2\mu(\mu+2)\) or \(2\nu(\nu+1)-2\) endpoints \(p\) and \(p_{1}\) always lie on a curve \(C^{2\mu}\) or \(C^{2\nu-1}\) which they determine and which has the point \(\mathfrak{M}\) as its center.}''

\Head{\SecKey{II38-s3}§ 3.}
If one of the chords \(pp_{1}\) just named is left out, the curve is no longer determined by the endpoints of the others, but it is determined by any point \(p^{0}\) that we freely choose for it to pass through (since we then have \(\mathfrak{M}\) and as many \(p\) as before). Thus infinitely many curves \(C^{m}\) through the remaining endpoints can have \(\mathfrak{M}\) as their center. But these curves all meet, besides at the endpoints of the chords, at other fixed points \(q\) and \(q_{1}\), numbering \(2(\mu-1)^{2}\) and \(2(\nu-1)(\nu-2)+1\), respectively, so that they form a pencil of curves \(B(C^{m})\) with \(m^{2}\) base points (cf. the preceding paper). The new points are likewise the endpoints, in pairs, of chords \(qq_{1}\) whose midpoints are at \(\mathfrak{M}\); and in the second case, where \(m=2\nu-1\), the odd or single point, say \(q_{0}\), lies at \(\mathfrak{M}\) itself. Thus:

``\Sp{If \(\mu(\mu+2)-1\) or \(\nu(\nu+1)-2\) arbitrary chords \(pp_{1}\) are given, all bisected by the same point \(\mathfrak{M}\), the curves of a pencil \(B(C^{2\mu})\) or \(B(C^{2\nu-1})\) pass through their endpoints. They all have the point \(\mathfrak{M}\) as their center, and their remaining \(2(\mu-1)^{2}\) or \(2(\nu-1)(\nu-2)+1\) common points of intersection (\(q\) and \(q_{1}\)) are likewise, in pairs, endpoints of chords \(qq_{1}\) whose midpoints are at \(\mathfrak{M}\). In the second case the single point \(q_{0}\) lies at the center \(\mathfrak{M}\) itself, so that all the curves of the pencil \(B(C^{2\nu-1})\) pass through their common center, which is also a point of inflection of each.}''

Thus, for example, through the four endpoints of two chords \(pp_{1}\) passes a pencil of conic sections \(B(C^{2})\) that all have \(\mathfrak{M}\) as their center and the two chords as diameters, but have no further point in common, since \(2(\mu-1)^{2}=0\) when \(\mu=1\). Through the 8 endpoints of 4 chords \(pp_{1}\) pass the curves of a pencil \(B(C^{3})\), which must have a ninth point \(q_{0}\) in common, namely the center \(\mathfrak{M}\) itself, which is also a point of inflection of each. Through the 14 endpoints of 7 chords \(pp_{1}\) pass the curves of a pencil \(B(C^{4})\), which have \(\mathfrak{M}\) as their center and also meet at the endpoints of a new chord \(qq_{1}\), which likewise has its midpoint at \(\mathfrak{M}\); etc.

Some other properties of these pencils of curves will come up later as the occasion arises.

\NFolio{S2}{507}\Head{\SecKey{II38-s4}§ 4.}
For use later, note here that a curve \(C^{m}\) with a center can also take a special form in which it consists of several parts. Thus the conic section \(C^{2}\), for example, may

1) \Sp{be represented by two intersecting lines \(A\) and \(B\), with their point of intersection taken as the center \(\mathfrak{M}\)}; or

2) \Sp{by two parallel lines, \(A\#B\), in which case the center remains undetermined: it can be any point equidistant from \(A\) and \(B\), so its locus is a third line \(C\) parallel to \(A\) and \(B\) and midway between them.}

Similarly, a curve \(C^{3}\) that is to have a center can in particular be represented by the following elements.

1) \Sp{By a conic section \(C^{2}\) and any line \(C^{1}\) through its center, the center \(\mathfrak{M}\) of \(C^{2}\) being taken as the center of \(C^{3}(=C^{2}+C^{1})\) as well.} (This also holds if \(C^{2}\) is a parabola and \(C^{1}\) is any diameter of it.)

2) \Sp{By three lines, as follows:} a) \Sp{by three lines meeting at a point, in which case that point itself is the center} (this includes the two special cases where all three lines are parallel, or two are parallel and the third is at infinity); or b) \Sp{by two parallel lines and a line crossing them, in which case the center is the midpoint of the segment cut off on the latter by the other two}; or finally c) \Sp{by three parallel lines, if one is equidistant from the other two, in which case every point on the middle line is to be taken as a center.}

The curve \(C^{4}\) can break up into parts in a similar way; etc.

\Head{\SecKey{II38-s5}§ 5.}
The second question above (\Go{en-II38-s2}{§ 2}) asks: ``\Sp{At most how many arbitrary points \(p\) may be given if a curve \(C^{m}\) is to pass through them and have a center that is not itself given?}''

It is easy to see that under this condition only two more points \(p\) may be given than in the case above (\Go{en-II38-s2}{§ 2}), where the center \(\mathfrak{M}\) itself was also given. For as soon as even \Sp{one} \NFolio{S2}{508}more point, say \(q\), is given, \(\mathfrak{M}\) can no longer be placed arbitrarily but is confined to a locus, which will be a curve \(\mathfrak{M}^{x}\); and if instead of \(q\) we take another arbitrary point \(r\) as given, the center \(\mathfrak{M}\) of the curve \(C^{m}\) will have a different locus, say \(\mathfrak{M}_{1}^{x}\). If now a curve \(C^{m}\) is to pass through both points \(q\) and \(r\), its center \(\mathfrak{M}\) can lie only at a point common to the locus curves \(\mathfrak{M}^{x}\) and \(\mathfrak{M}_{1}^{x}\). But since these locus curves intersect in several points, the curve \(C^{m}\) will not be uniquely determined; the stated conditions will allow several solutions. Thus:

``\Sp{If a curve \(C^{m}\) is to have a center, it is determined}

\(\alpha\)) as \(C^{2\mu}\), by \(\mu(\mu+2)+2=\frac{1}{4}[m(m+4)+8]\),

\(\beta\)) as \(C^{2\nu-1}\), by \(\nu(\nu+1)+1=\frac{1}{4}[m(m+4)+7]\)

\noindent \Sp{arbitrarily given points \(p\), but it is not uniquely determined; rather, in general there are several solutions.}''

The two simplest examples that follow show more precisely what happens.

\Head{\SecKey{II38-s6}§ 6.}
\Sp{First Example.} If a conic section \(C^{2}\) is to pass through 4 given points \(3p\) and \(q\), the locus of its center \(\mathfrak{M}\) is a certain other conic section \(\mathfrak{M}^{2}\); and if \(C^{2}\) is to pass through the \(3p\) and another given point \(r\), the locus of its center is a new conic section \(\mathfrak{M}_{1}^{2}\). Now the two loci \(\mathfrak{M}^{2}\) and \(\mathfrak{M}_{1}^{2}\) do intersect in 4 points, but only one of these 4 points has the property of being the center \(\mathfrak{M}\) of a conic section \(C^{2}\) that passes through the 5 points \(3p\), \(q\), and \(r\). The other three do not, for they are the midpoints of the sides of the triangle whose vertices are the \(3p\), and so depend on these \(3p\) alone. For if the \(3p\) are denoted by \(a\), \(b\), \(c\), the conic section \(\mathfrak{M}^{2}\) just named is known to pass through the midpoints of the 6 sides of the complete quadrangle \(abcq\); and likewise \(\mathfrak{M}_{1}^{2}\) passes through the midpoints of the 6 sides of the complete quadrangle \(abcr\). Thus both pass through the midpoints of the 3 sides of the triangle \(abc\), but each of these 3 midpoints is the center of two different conic sections \(C^{2}\), one circumscribed about the quadrilateral \(abcq\) and the other about the quadrilateral \(abcr\).

\Head{\SecKey{II38-s7}§ 7.}
\Sp{Second Example.} I. The curve \(C^{3}\) is determined by the given center \(\mathfrak{M}\) and by 5 points \(p\) through which it is to pass; \NFolio{S2}{509}if the position of \(\mathfrak{M}\) is not given, but a sixth point \(q\) is given through which \(C^{3}\) is to pass, the following theorem holds:

``\Sp{If a curve of the third degree, \(C^{3}\), is to pass through 6 given points \(5p\) and \(q\) and have a center \(\mathfrak{M}\), the locus of the latter is a curve of the fifth degree, \(\mathfrak{M}^{5}\).}''

Of this locus curve \(\mathfrak{M}^{5}\), the following 57 points are either given outright or easy to construct, since they are the centers of special curves \(C^{3}\). Namely, the curve \(\mathfrak{M}^{5}\) passes

1) \Sp{through the 6 given points themselves}; for any one of them can be taken as \(\mathfrak{M}\) and the curve \(C^{3}\) required to pass through the other 5 (\Go{en-II38-s2}{§ 2}).

2) \Sp{Through the midpoints \(\mu\) of the 15 lines \(G\) joining the 6 given points in pairs}; for we can take the midpoint \(\mu\) of such a line \(G\) as \(\mathfrak{M}\) and require \(C^{3}\) to pass through one endpoint of \(G\) and the other 4 given points; it then also passes through the other endpoint of \(G\).

3) \Sp{Through the centers \(m\) of the 6 conic sections \(C^{2}\), one through each set of 5 of the 6 given points.} For such a \(C^{2}\) and its diameter through the sixth point together form a special \(C^{3}\) that has its center in common with \(C^{2}\) (\Go{en-II38-s4}{§ 4}).

4) \Sp{Through the centers \(m_{1}\) of the 30 conic sections \(C_{1}^{2}\), each of which passes through 4 of the 6 given points and has its center on the line \(G\) joining the other 2.} For such a \(C_{1}^{2}\) and the corresponding \(G\) together make up a \(C^{3}\) that passes through all 6 points and has the same center as \(C_{1}^{2}\). On each line \(G\) there are 2 centers \(m_{1}\).

These are 57 points altogether: 1) \(5p+q\); 2) \(15\mu\); 3) \(6m\); and 4) \(30m_{1}\).

For each of the 15 lines \(G\), then, we know all 5 of its intersections with the curve \(\mathfrak{M}^{5}\): its two endpoints (\(2p\), or \(p\) and \(q\)), its midpoint \(\mu\), and the \(2m_{1}\) lying on it.

To make it clearer how the 30 centers \(m_{1}\) are determined, denote the \(5p\) by \(a\), \(b\), \(c\), \(d\), \(e\). Any 4 of the 6 given points, say \(a\), \(b\), \(c\), and \(d\), determine \(6G\) whose midpoints, \(6\mu\), lie on a conic section \(\mathfrak{M}^{2}\), the locus of the centers of all the conic sections (\(C_{1}^{2}\)) through \(a\), \(b\), \(c\), and \(d\) (\Go{en-II38-s6}{§ 6}). It therefore cuts the \(G\) through \(e\) and \(q\) at the \(2m_{1}\) just named. Further, \(\mathfrak{M}^{2}\) also passes through the centers, \(2m\), of the two conic sections \(C^{2}\) determined respectively by the 5 points \(abcde\) and \(abcdq\) (3). Hence we also know all the intersections of the conic section \(\mathfrak{M}^{2}\) with the curve \(\mathfrak{M}^{5}\), namely the \(6\mu\), \(2m_{1}\), and \(2m\) just named, in all \(=10\) intersections. There are 15 such conic sections \(\mathfrak{M}^{2}\) in all.

\NFolio{S2}{510}II. From the foregoing (I.) it is now also easy to decide how many curves \(C^{3}\) with centers pass through 7 given points \(5p\), \(q\), and \(r\). For if \(C^{3}\) is to pass only through the 6 points \(5p\) and \(r\), then, just as above (I.), the locus of its center \(\mathfrak{M}\) is a new curve \(\mathfrak{M}_{1}^{5}\); and if \(C^{3}\) is to pass through all 7 points at once, its center \(\mathfrak{M}\) must lie on both locus curves \(\mathfrak{M}^{5}\) and \(\mathfrak{M}_{1}^{5}\), that is, it must be one of their intersections. Now there are 25 of these intersections; but by the account above, among them there are 16 that cannot satisfy the requirement because they depend on the \(5p\) alone. They are 1) the \(5p\) themselves, 2) \(10\mu\), that is, the midpoints of the 10 lines \(G\) determined by the \(5p\), and 3) one \(m\), the center of the conic section \(C^{2}\) through the \(5p\); for both locus curves pass through these 16 points. That leaves only 9 points of intersection for the position of the center \(\mathfrak{M}\) of the curve \(C^{3}\). This establishes the following theorem:

``\Sp{In general only 9 curves of the third degree with centers pass through 7 given points in a plane.}''

From this we conclude: \(a\)) \Sp{That among the infinitely many curves of the third degree \(A^{3}\) that pass through 8 arbitrarily given points and thus form a pencil of curves \(B(A^{3})\) with 9 common points, there is in general none with a center.} \(b\)) \Sp{But if, in particular, one of the curves does have a center, none of the rest need have one on that account.} \(c\)) \Sp{If, in particular, two among them have centers but are not concentric, none of the rest can have a center, that is,} ``\Sp{through the points of intersection of two curves \(A^{3}\) that have centers but are not concentric, no third curve can pass that also has a center.}'' \(d\)) \Sp{If three curves \(A^{3}\) are known to have 8 points in common and each to have a center, it follows that they must be concentric, that all the curves belonging to their pencil likewise have centers and are concentric with them, and that the 8 (or 9) points must have the special position described above (\Go{en-II38-s3}{§ 3}).} --- Something analogous holds for higher curves.

\Head{\SecKey{II38-s8}§ 8.}
As for the locus curve \(\mathfrak{M}^{5}\) (\Go{en-II38-s7}{§ 7}, I.), a special choice of the 6 given points, \(5p\) and \(q\), or \(a\), \(b\), \(c\), \(d\), \(e\), and \(q\), gives rise to numerous \NFolio{S2}{511}special cases, a few of which will be briefly indicated here.

I. \Sp{If the 6 given points lie on a conic section \(C_{0}^{2}\), whose center we may call \(\mathfrak{M}_{0}\)}, then the 6 conic sections \(C^{2}\) named there (\Go{en-II38-s7}{§ 7}, I, 3) all coincide in \(C_{0}^{2}\) and their six centers \(m\) in \(\mathfrak{M}_{0}\). Since \(C_{0}^{2}\) together with any one of its diameters \(C_{0}^{1}\) represents a \(C^{3}\) that passes through the 6 points and has \(\mathfrak{M}_{0}\) as its center, it follows \Sp{that \(\mathfrak{M}_{0}\) must be a multiple point of the curve \(\mathfrak{M}^{5}\).} --- Or, if the conic section \(C^{2}\) through the 5 points \(a\), \(b\), \(c\), \(d\), \(e\) has the sixth point \(q\) as its center, it follows likewise \Sp{that the curve \(\mathfrak{M}^{5}\) must then have \(q\) as a double point.}

II. \Sp{If three of the 6 points, say \(d\), \(e\), and \(q\), lie on a line \(B\), then \(\mathfrak{M}^{5}\) must break up into this line and a curve \(\mathfrak{M}^{4}\), so that \(\mathfrak{M}^{5}=B+\mathfrak{M}^{4}\).} For any point \(\mathfrak{N}\) on the line \(B\) is the center of a conic section \(\mathfrak{N}^{2}\) that passes through the 3 points \(a\), \(b\), \(c\) and that, with \(B\), therefore represents a curve \(C^{3}\) through the 6 points with its center \(\mathfrak{M}\) at \(\mathfrak{N}\); hence \(B\) belongs to the locus of the centers \(\mathfrak{M}\). --- The curve \(\mathfrak{M}^{4}\) passes through the following 39 points, which are easy to specify. 1) Through \(a\), \(b\), and \(c\); 2) through the midpoints \(\mu\) both of the \(3G\) that join the points \(a\), \(b\), \(c\) to one another and of the \(9G\) that join \(a\), \(b\), \(c\) to \(d\), \(e\), \(q\), making \(12\mu\); 3) through the centers \(m\) of the \(3C^{2}\) that pass respectively through the three sets of 5 points \(abcde\), \(abcdq\), \(abceq\); 4) through 18 points \(m_{1}\) where the \(9G\) just named are cut by their corresponding conic sections \(\mathfrak{M}^{2}\) (as above, \Go{en-II38-s7}{§ 7}, I.); and further through 3 points \(m_{1}\) where the \(3G\) just named, that is, \(ab\), \(ac\), and \(bc\), are cut respectively by 3 lines \(C_{1}\), \(B_{1}\), \(A_{1}\). These are determined so that, for example, \(C_{1}\) passes through the midpoints \(\mu\) of the 3 lines \(cd\), \(ce\), and \(cq\) and meets \(ab\) at \(m_{1}\). Thus we know the 4 intersections of each of the 15 lines \(3G\), \(9G\), \(A_{1}\), \(B_{1}\), and \(C_{1}\) with the curve \(\mathfrak{M}^{4}\); likewise the 8 intersections of each of the 9 conic sections \(\mathfrak{M}^{2}\) with \(\mathfrak{M}^{4}\).

III. \Sp{If the 6 points lie three and three on two lines, say \(a\), \(b\), \(c\) on \(A\), and \(d\), \(e\), \(q\) on \(B\), the locus curve \(\mathfrak{M}^{5}\) must consist of these lines and a curve \(\mathfrak{M}^{3}\), so that \(\mathfrak{M}^{5}=A+B+\mathfrak{M}^{3}\).} The curve \(\mathfrak{M}^{3}\) passes through the following 27 points, which are easy to construct. 1) Through \(9\mu\), the midpoints of the \(9G\) joining the points on \(A\) to those on \(B\); 2) through the \(18m_{1}\) where the \(9G\) are cut by the corresponding \(9\mathfrak{M}^{2}\). Thus we know the 3 intersections of each of the \(9G\) with \(\mathfrak{M}^{3}\). The \(9\mu\) also lie three at a time on 6 lines, \(3A_{1}\) and \(3B_{1}\), of which the \(3A_{1}\) are parallel to \(A\) and the \(3B_{1}\) to \(B\).

\NFolio{S2}{512}IV. If, of the \(15G\) joining the 6 points in pairs, any \(3G\) that together contain all 6 points, say the 3 lines \(ab\), \(cd\), and \(eq\), pass through a point \(N\), they represent a \(C^{3}\) whose center \(\mathfrak{M}\) lies at \(N\) (\Go{en-II38-s4}{§ 4}). If, in particular, the 3 lines \(ab\), \(cd\), \(eq\) are parallel and \(cd\) lies midway between the other two, then \(\mathfrak{M}^{5}\) breaks up into the line \(cd\) and a curve \(\mathfrak{M}^{4}\), on which 46 points are easy to specify, namely, besides \(a\), \(b\), \(e\), \(q\), another \(10\mu\), \(6m\), and \(26m_{1}\). If for a second time three lines are parallel and the middle one is equidistant from the outer two---which can only be (if for the first set \(ab\), \(cd\), \(eq\) we picture the endpoints \(a\), \(c\), \(e\) on the left and \(b\), \(d\), \(q\) on the right) either \(\alpha\)) the lines \(ac\), \(be\), \(dq\), or \(\beta\)) \(ae\), \(cq\), \(bd\)---then a third set of 3 lines must necessarily have the same property, namely (\(\alpha\)) \(bd\), \(aq\), \(ce\) or (\(\beta\)) \(bc\), \(be\), \(ce\), respectively. In both cases the 3 middle lines \(cd\), \(be\), \(aq\) or \(cd\), \(cq\), \(be\) meet at one and the same point \(N_{0}\); but in case (\(\alpha\)) they are the principal diagonals of a hexagon \(abdqeca\), which has the 3 pairs of outer lines as opposite sides, whereas in case (\(\beta\)) the 3 lines of the third system, \(bc\), \(be\), \(ce\), coincide in one and the same line, \(bce\), and \(N_{0}\) lies at \(c\). For both figures \(\mathfrak{M}^{5}\) consists of the three middle lines \(cd\), \(be\), \(aq\) or \(cd\), \(cq\), \(be\) and a conic section \(\mathfrak{M}^{2}\), which in the first figure touches the sides of the hexagon just named at their midpoints and has \(N_{0}\) as its center; etc. --- Finally, the 6 points can also have such a special position that among the \(15G\) there are 10 sets of \(3G\), each set containing all 6 points and meeting at a point \(N\), in which case \(\mathfrak{M}^{5}\) breaks up into 5 lines \(\mathfrak{M}^{1}\). The simplest figure that exhibits this case is the one in which, say, \(a\), \(b\), \(c\), \(d\), \(e\) are the vertices of a regular pentagon and \(q\) is the center of the circle circumscribed about it. The 5 lines \(\mathfrak{M}^{1}\) are then \(qa\), \(qb\), \(qc\), \(qd\), and \(qe\); the 10 points \(N\) lie in pairs on them and, five and five, are the vertices of two new regular pentagons with \(q\) as their center as well. In this case, however, no genuine curve \(C^{3}\) is possible any longer: each consists of \(C^{2}+C^{1}\), and \(C^{1}\) is always the one of the 5 lines \(\mathfrak{M}^{1}\) on which the center \(\mathfrak{M}\) of \(C^{2}\) lies. If \(\mathfrak{M}\) lies in particular at one of the \(10N\), then \(C^{3}\) consists of 3 lines, \(3C^{1}\).

\Head{\SecKey{II38-s9}§ 9.}
Curves with centers have various essential properties relating to their centers, some of which will be set out here in more detail.

For brevity, here as in what follows, the notation

\NFolio{S2}{513}\(dp\) or \(\mathfrak{p}_{2}\) for a double point,

\(dt\) or \(\mathfrak{T}_{2}\) for a bitangent,

\(wp\) or \(\mathfrak{w}\) for a point of inflection,

\(wt\) or \(\mathfrak{W}\) for an inflectional tangent,

\(rp\) or \(\mathfrak{r}\) for a cusp,

\(rt\) or \(\mathfrak{R}\) for a cuspidal tangent,

\(A_{s}\) for an asymptote, and

\(G_{\infty}\) for the infinitely distant line of the plane

\noindent will be used.

I. ``\Sp{If a curve \(C^{m}\) has a center \(\mathfrak{M}\), then in general all its \(m\) asymptotes \(A_{s}\) pass through it. Every other tangent to the curve through the center is necessarily a bitangent \(\mathfrak{T}_{2}\), and its two points of contact, say \(b\) and \(b_{1}\), are opposite points. The number of \(\mathfrak{T}_{2}\) through \(\mathfrak{M}\) is \(\frac{1}{2}m(m-2)\), and their \(m(m-2)\) points of contact, \(b\) and \(b_{1}\), lie on a new curve \(C^{m-2}\) that also has a center, and has as its center the very same point \(\mathfrak{M}\) as the given curve. Thus all the \(A_{s}\) of this new curve, together with a number of \(\mathfrak{T}_{2}\) appropriate to its degree, likewise pass through the center \(\mathfrak{M}\), and the points of contact of the \(\mathfrak{T}_{2}\) lie on a new curve \(C^{m-4}\), which in turn has the same point \(\mathfrak{M}\) as its center}; etc. If we distinguish the two forms of \(m\), we get two sequences of curves in this way:
\[\begin{aligned}&\alpha)\ C^{2\mu},&&C^{2\mu-2},&&C^{2\mu-4},&&\ldots,&&C^{4},&&C^{2};\\&\beta)\ C^{2\nu-1},&&C^{2\nu-3},&&C^{2\nu-5},&&\ldots,&&C^{3},&&C^{1}.\end{aligned}\]
In (\(\alpha\)) the next-to-last curve, \(C^{4}\), still has \(4\mathfrak{T}_{2}\) with 8 points of contact, through which the last curve, \(C^{2}\), passes; and this \(C^{2}\) has only \(2A_{s}\) and no more \(\mathfrak{T}_{2}\). Since the number of \(\mathfrak{T}_{2}\) passing through the center of \(C^{2\nu-1}\) is \(2\nu(\nu-2)+\frac{3}{2}\), the next-to-last term in (\(\beta\)), \(C^{3}\), has only \(\frac{3}{2}\mathfrak{T}_{2}\), which obviously means its inflectional tangent at the center \(\mathfrak{M}\), and the last term \(C^{1}\) is this very \(wt\). Moreover, all the curves of the sequence (\(\beta\)) have this same \(C^{1}\) as their common \(wt\), so that they all touch one another in three points at their common center and point of inflection \(\mathfrak{M}\). For the curve \(C^{2\nu-1}\) too, the fraction \(\frac{3}{2}\) means the inflectional tangent at the point \(\mathfrak{M}\) itself, and the number of proper bitangents is \(2\nu(\nu-2)\).

II. \Sp{The tangents at any two opposite points \(p\) and \(p_{1}\) of the curve \(C^{m}\) are parallel. All the distinguished elements of the curve, namely \(dp\), \(wp\), \(rp\), \(dt\), \(wt\), and \(rt\), unless they lie at the center \(\mathfrak{M}\) or at infinity, on \(G_{\infty}\), must} \NFolio{S2}{514}\Sp{occur in pairs, and the members of each pair must be opposite elements. That is, the \(3m(m-2)\mathfrak{w}\) of the curve must be opposite points in pairs, and the \(\mathfrak{W}\) corresponding to each pair must be parallel; the \(\frac{1}{2}m(m-2)(m^{2}-10)\mathfrak{T}_{2}\) that do not pass through the center \(\mathfrak{M}\) must be parallel in pairs and equally far from \(\mathfrak{M}\), and the points of contact of each pair are respectively opposite points. If the curve has double points, \(\mathfrak{p}_{2}\), that lie neither at \(\mathfrak{M}\) nor on \(G_{\infty}\), they too must occur in pairs and be opposite points, and the two tangents at one \(\mathfrak{p}_{2}\) must be respectively parallel to those at its opposite point. Likewise, the cusps \(\mathfrak{r}\) can occur only in pairs of opposite points, and the corresponding cuspidal tangents must be parallel. If, on the other hand, the curve has a double point lying in particular at infinity, on \(G_{\infty}\) (or at \(\mathfrak{M}\)), it does not likewise require a second; on the contrary, it even gives rise to an apparent exception to proposition (I.) above. For if a double point lies on \(G_{\infty}\), the two tangents at it appear as two parallel asymptotes, which, contrary to that proposition, do not pass through the center \(\mathfrak{M}\), though they are equally far from \(\mathfrak{M}\). Hence \(G_{\infty}\) itself can never be tangent to the curve at a double point. And if, further, a cusp lies on \(G_{\infty}\), its cuspidal tangent must either coincide with \(G_{\infty}\) or pass through \(\mathfrak{M}\), in which latter case it is to be counted as a twofold (or, in a broader sense, a fivefold) asymptote.}

III. Draw any straight line extending indefinitely through the center \(\mathfrak{M}\) of the curve \(C^{m}\), a diameter \(S\). On it lie \(\frac{1}{2}m\) pairs of opposite points \(q\) and \(q_{1}\), or \(\frac{1}{2}m\) chords \(qq_{1}\), and the tangents at the two points of each pair are parallel. In general, each pair of tangents has a direction of its own, so that if, as for a conic section, we were to call these directions of the tangents ``\Sp{conjugate}'' to the diameter \(S\) (or to the respective chords \(qq_{1}\)), there would be \(\frac{1}{2}m\) different conjugate directions for the same diameter. Conversely, there would likewise be several conjugate diameters for each specified direction of the tangents. For in any given direction \(R\), that is, parallel to any given straight line \(R\), there are in general \(m(m-1)\) possible tangents, whose points of contact must be opposite points in pairs, or endpoints of chords \(qq_{1}\). Thus in this respect \(\frac{1}{2}m(m-1)\) different diameters \(S\) (or chords \(qq_{1}\)) are conjugate to one and the same direction \(R\). In this sense we can therefore say: ``\Sp{To each diameter \(S\) there correspond \(\frac{1}{2}m\)} \NFolio{S2}{515}\Sp{conjugate directions \(R\), and to each direction \(R\) there correspond \(\frac{1}{2}m(m-1)\) conjugate diameters \(S\) or chords \(qq_{1}\).}''\Fn{This raises a twofold question: \NPar ``\Sp{What relation holds, on the one hand, among the \(\frac{1}{2}m\) directions \(R\) conjugate to each diameter \(S\), and on the other, among the \(\frac{1}{2}m(m-1)\) diameters \(S\) conjugate to each direction \(R\)?}''}

Now the \(m(m-1)\) points of contact of each system of parallel tangents are known to lie on a new curve \(C^{m-1}\), called the first polar of the pole \(P_{\infty}\) taken at infinity, on \(G_{\infty}\), in the direction of the tangents. And since the points of contact are opposite points in pairs, or the endpoints of \(\frac{1}{2}m(m-1)\) chords \(qq_{1}\), this curve must also have the point \(\mathfrak{M}\) as its center. Likewise, the second, third, \(\ldots\) \((m-1)\)th polars of the same pole \(P_{\infty}\) with respect to the given curve \(C^{m}\), which are in order \(C^{m-2}\), \(C^{m-3}\), \(\ldots\) \(C^{2}\), \(C^{1}\), must have the same point \(\mathfrak{M}\) as their center. The last, \(C^{1}\), is a straight line through \(\mathfrak{M}\), a diameter of each of the other polars as well as of \(C^{m}\). Thus:

``\Sp{If a curve \(C^{m}\) has a center \(\mathfrak{M}\), then all the successive polars \(C^{m-1}\), \(C^{m-2}\), \(C^{m-3}\), \(\ldots\) \(C^{2}\), \(C^{1}\) of every infinitely distant pole \(P_{\infty}\) also have centers, and they are all concentric with the base \(C^{m}\).}''

``\Sp{If the direction \(R\) of the tangents is varied in every possible way, or the pole \(P_{\infty}\) is made to run along the line \(G_{\infty}\), the corresponding first polars have the center \(\mathfrak{M}\) in common and also form a pencil of curves \(B(C^{m-1})\) with \((m-1)^{2}\) base points \(p\) and \(p_{1}\),}\Fn{These \((m-1)^{2}\) points may be taken as the first polar envelope of the line \(G_{\infty}\) with respect to the given curve \(C^{m}\) (cf. the preceding paper). The other polar envelopes, the second, third, \(\ldots\) \((m-1)\)th, all have the point \(\mathfrak{M}\) as their center and take special forms. For example, the last or \((m-1)\)th polar envelope, which in the general case is a curve of class \((m-1)\) and degree \(2(m-2)\), reduces here to the center \(\mathfrak{M}\) alone, since, as stated above, the last polar, \(C^{1}\), always passes through \(\mathfrak{M}\).} \Sp{which are opposite points in pairs, or endpoints of \(\frac{1}{2}(m-1)^{2}\) chords \(pp_{1}\) (cf. \Go{en-II38-s3}{§ 3}). The curves of this pencil have \(3(m-2)^{2}\) double points \(\mathfrak{p}_{2}\) in all. These belong in pairs to individual curves \(C^{m-1}\) and are opposite points; only when a \(\mathfrak{p}_{2}\) lies at \(\mathfrak{M}\) or on \(G_{\infty}\) can it stand alone. There are \(2(m-2)\) double points \(\mathfrak{p}_{2}\) on \(G_{\infty}\), so the number of those pairs (or the number of curves \(C^{m-1}\) that have \(2\mathfrak{p}_{2}\)) is \(\frac{1}{2}(m-2)(3m-8)\).}'' If we take into account the two forms of \(m\), \(m=2\mu\) and \(m=2\nu-1\), then in place of \(B(C^{m-1})\) we have \NFolio{S2}{516}the following two:
\[\alpha)\quad B(C^{2\mu-1})\text{ and }\beta)\quad B(C^{2\nu-2}).\]
\Sp{In (\(\alpha\)) the center \(\mathfrak{M}\) is among the \((m-1)^{2}\) base points} (because each \(C^{2\mu-1}\) passes through its own center); \Sp{in (\(\beta\)), by contrast, \(\mathfrak{M}\) is among the \(3(m-2)^{2}=3(2\nu-3)^{2}\) double points \(\mathfrak{p}_{2}\), because one of the curves, say \(C_{0}^{2\nu-2}\), must pass through \(\mathfrak{M}\) and must therefore have it as a \(\mathfrak{p}_{2}\) (\Go{en-II38-s1}{§ 1}). This particular curve \(C_{0}^{2\nu-2}\) corresponds to the direction \(R\) given by the inflectional tangent of the base \(C^{m}=C^{2\nu-1}\) at the point \(\mathfrak{M}\). In this case the number of pairs of double points is \(2(\nu-2)(3\nu-4)+\frac{1}{2}\), where the fraction \(\frac{1}{2}\) indicates the \(\mathfrak{p}_{2}\) lying at \(\mathfrak{M}\).}

In special cases the properties just given are accompanied by other circumstances, as the following simplest examples show.

1. If the given curve \(C^{m}\) is only a \(C^{3}\), there are 6 tangents in each direction \(R\). Their 6 points of contact lie on a conic section \(C^{2}\) concentric with \(C^{3}\) and are at the same time the endpoints of three diameters of that conic section. Taking all directions \(R\) gives a \(B(C^{2})\) whose curves are all concentric with \(C^{3}\) and whose 4 base points consist of two pairs of opposite points, say \(p\) and \(p_{1}\), \(r\) and \(r_{1}\), and so are the vertices of a parallelogram. The curves of \(B(C^{2})\) have only 3 double points \(\mathfrak{p}_{2}\) in all, but none of them can have \(2\mathfrak{p}_{2}\) here. Instead the \(3\mathfrak{p}_{2}\) belong to three different special \(C^{2}\). One of these, \(C_{0}^{2}\), consists of the diagonals, \(pp_{1}\) and \(rr_{1}\), and each of the other two, \(C_{a}^{2}\) and \(C_{b}^{2}\), consists of a pair of opposite sides of the parallelogram, so that the former has its \(\mathfrak{p}_{2}\) at \(\mathfrak{M}\) and each of the latter has its \(\mathfrak{p}_{2}\) on \(G_{\infty}\). The \(C_{0}^{2}\) corresponds to the direction of the inflectional tangent of the curve \(C^{3}\) at the point \(\mathfrak{M}\); and of \(C_{a}^{2}\) and \(C_{b}^{2}\), each corresponds to the direction of the two opposite sides of which the other consists, so that there is reciprocity between them.

2. If the given curve is a \(C^{4}\), there are 12 tangents in each direction \(R\), whose 12 points of contact lie on a curve \(C^{3}\) concentric with \(C^{4}\). The \(C^{3}\) corresponding to all directions \(R\) form a \(B(C^{3})\) with 9 base points. One is \(\mathfrak{M}\) itself, while the other 8 are 4 pairs of opposite points \(p\) and \(p_{1}\), or the endpoints of 4 chords \(pp_{1}\). The curves of \(B(C^{3})\) have 12 double points \(\mathfrak{p}_{2}\) in all: among them there are 4 curves \(C_{2}^{3}\), each with two \(\mathfrak{p}_{2}\), and 4 curves \(C_{1}^{3}\), each with only one \(\mathfrak{p}_{2}\). Each of the \(4C_{2}^{3}\) splits into \(C^{2}+C^{1}\): \(C^{1}\) is one of the 4 chords \(pp_{1}\) in each case, and \(C^{2}\) passes through the endpoints of the other 3 chords. The single double points of the \(4C_{1}^{3}\) lie at infinity, on \(G_{\infty}\).

\NFolio{S2}{517}\Head{\SecKey{II38-s10}§ 10.}
It is clear from what precedes that a higher-degree curve \(C^{m}\) with a center \(\mathfrak{M}\) is restricted in its entire nature in such a way that no projective transformation could have produced it from a general curve of the same degree, say \(C_{1}^{m}\), or turn it into one. For if \(C^{m}\) is projected from any point \(P\) in space onto an arbitrary plane, the new curve \(C_{1}^{m}\) still retains the following special property that modifies its character, namely (\Go{en-II38-s9}{§ 9}):

``\Sp{That there is a point \(\mathfrak{M}_{1}\) in its plane through which \(\frac{1}{2}m(m-2)\) of its bitangents \(\mathfrak{T}_{2}\) pass, whose \(m(m-2)\) points of contact, \(b\) and \(b_{1}\) for each \(\mathfrak{T}_{2}\), lie on a new curve \(C_{1}^{m-2}\); and that the points of contact of the remaining \(m\) simple tangents from \(\mathfrak{M}_{1}\) to \(C_{1}^{m}\) lie on a straight line \(G\) which meets each \(\mathfrak{T}_{2}\) at the point \(g\) that is harmonic with \(\mathfrak{M}_{1}\) with respect to its two points of contact \(b\) and \(b_{1}\), so that \(g\), \(b\), \(\mathfrak{M}_{1}\), \(b_{1}\) are four harmonic points; that, further, every transversal \(S_{1}\) drawn through \(\mathfrak{M}_{1}\) meets the curve \(C_{1}^{m}\) in \(\frac{1}{2}m\) pairs of points \(q\) and \(q_{1}\), each pair being harmonic with respect to \(\mathfrak{M}_{1}\) and the point \(g_{1}\) at which \(S_{1}\) meets that line \(G\), so that each set of 4 points \(q\), \(\mathfrak{M}_{1}\), \(q_{1}\), \(g_{1}\) is harmonic, and that the two tangents at each pair of points \(q\) and \(q_{1}\) meet on \(G\); and that further, if conversely the \(m(m-1)\) tangents to the curve \(C_{1}^{m}\) are drawn from any point \(P\) on the line \(G\), their points of contact lie in pairs, \(q\) and \(q_{1}\), on straight lines \(S_{1}\) through \(\mathfrak{M}_{1}\), each of which \(G\) meets at the fourth harmonic point \(g_{1}\), so that \(q\), \(\mathfrak{M}_{1}\), \(q_{1}\) and \(g_{1}\) are harmonic; and that, finally, the curve \(C_{1}^{m-1}\) through all \(m(m-1)\) points of contact, that is, the first polar of the pole \(P\) with respect to the base \(C_{1}^{m}\), has the point \(\mathfrak{M}_{1}\) and the line \(G\) as its harmonic pole and harmonic line, just as the base itself does, and that the same holds for the second, third, \(\ldots\) polars.}''

In the other propositions above, too, what is essential in the properties of the center is not lost under the same perspective transformation, but merely takes what seems to be a more general form in the new figure. Thus, for example, the proposition in \Go{en-II38-s3}{§ 3}, combined with \Go{en-II38-s9}{§ 9}, becomes the following under such a transformation:

\NFolio{S2}{518}``\Sp{Draw through a point \(\mathfrak{M}_{1}\)}
\[\alpha)\quad \mu(\mu+2)-1,\text{ or }\beta)\quad \nu(\nu+1)-2\]
\Sp{straight lines \(S_{1}\) extending indefinitely in arbitrary directions; cut them with another arbitrary straight line \(G\) at points \(g\), and then choose on each straight line \(S_{1}\) any pair of points \(p\) and \(p_{1}\) that are associated harmonic points with respect to \(g\) and \(\mathfrak{M}_{1}\). Then through all the points \(p\) and \(p_{1}\) pass the curves of a pencil \(B(C^{2\mu})\) or \(B(C^{2\nu-1})\), which in addition have}
\[\alpha)\ 2(\mu-1)^{2},\text{ or }\beta)\ 2(\nu-1)(\nu-2)+1\]
\Sp{other points \(q\) and \(q_{1}\) in common, likewise lying in pairs on new straight lines \(S_{1}\) through \(\mathfrak{M}_{1}\), which the same straight line \(G\) meets at the fourth harmonic point \(g_{1}\), so that \(q\), \(\mathfrak{M}_{1}\), \(q_{1}\), \(g_{1}\) are harmonic. Each curve of the pencil has the point \(\mathfrak{M}_{1}\) and the line \(G\) as its harmonic pole and harmonic line in the same sense as before. In case (\(\beta\)) all the curves \(C^{2\nu-1}\) pass through the point \(\mathfrak{M}_{1}\), and each has a point of inflection there. In both cases the curves (taken as a \(B(C^{m})\)) have \(3(m-1)^{2}\) double points \(\mathfrak{p}_{2}\) in all, of which \(2(m-1)\) fall on the line \(G\) and in general belong singly to as many curves, whereas the others form \(\frac{1}{2}(m-1)(3m-5)\) pairs, with the members of each pair belonging to the same curve, and each pair lies on a new straight line \(S_{1}\) through \(\mathfrak{M}_{1}\) which the line \(G\) likewise meets at the fourth harmonic point. In case (\(\alpha\)) one of the curves \(C^{2\mu}\) has the point \(\mathfrak{M}_{1}\) as a double point \(\mathfrak{p}_{2}\).}''

The far-reaching effect of the center in the first proposition above shows that, apart from the curve of the second degree \(C^{2}\), only the curve of the third degree \(C^{3}\) undergoes no modification through it that restricts its freedom, since it has no proper bitangents. And indeed any given curve \(C_{1}^{3}\) can also be transformed by projection into another curve \(C^{3}\) with a center \(\mathfrak{M}\), in general in more than one way, as will be clear from what follows.

\Head{\SecKey{II38-s11}§ 11.}
If \(\mathfrak{M}_{1}\) is a point of inflection, equal to \(\mathfrak{w}\), of an arbitrary curve \(C_{1}^{3}\), its first polar, as we know, splits into the corresponding inflectional tangent \(\mathfrak{W}\) and a certain other straight line \(H\). For of the 6 tangents that pass from an arbitrary point to the curve, 3 here coincide with \(\mathfrak{W}\), so their 3 points of contact also lie on \(\mathfrak{W}\). The points of contact of the 3 remaining tangents must therefore \NFolio{S2}{519}likewise lie on a straight line \(H\), which together with \(\mathfrak{W}\) represents the first polar of the point \(\mathfrak{w}\) with respect to \(C_{1}^{3}\). This line \(H\) has the further property: ``\Sp{that it meets every transversal \(S\) drawn through \(\mathfrak{w}\) at the point \(h\) which is the fourth harmonic point (always associated with \(\mathfrak{w}\)) to the 3 points \(p\), \(\mathfrak{w}\), \(p_{1}\) at which \(S\) is met by the curve \(C_{1}^{3}\).}'' Accordingly the straight line \(H\) will be called the ``\Sp{harmonic}'' of the point of inflection \(\mathfrak{w}\) (of which it is the half polar).

This property captures the very essence of the center. For if the curve \(C_{1}^{3}\) is projected onto another plane so that the harmonic \(H\) goes to infinity, that is, so that the infinitely distant line \(G_{\infty}\) in the new plane corresponds to it, then the projection of the point \(\mathfrak{w}\) (\(\mathfrak{M}_{1}\)) is the center \(\mathfrak{M}\) of the new curve \(C^{3}\).

Thus the curve \(C_{1}^{3}\) can be projected in more than one way so that the new curve \(C^{3}\) has a center \(\mathfrak{M}\): each \(\mathfrak{w}\) of the former can become the \(\mathfrak{M}\) of the latter. \Sp{And so a curve \(C^{3}\) with a center \(\mathfrak{M}\) is simply one for which the harmonic \(H\) of one of its points of inflection lies at infinity, and is equal to \(G_{\infty}\).}

It follows that for an arbitrary curve \(C_{1}^{3}\), propositions analogous to those above (\Go{en-II38-s9}{§ 9}, III, 1) and (\Go{en-II38-s10}{§ 10}) hold for each point of inflection \(\mathfrak{w}\) and its corresponding harmonic \(H\), for example:

``\Sp{If any transversal \(S\) is drawn through a point of inflection \(\mathfrak{w}\) of the arbitrary curve \(C_{1}^{3}\), it meets the curve in two points \(q\) and \(q_{1}\) whose tangents meet at a point \(P\) on the harmonic \(H\) of \(\mathfrak{w}\); the two tangents also meet the curve in two new points \(r\) and \(r_{1}\) that lie with \(\mathfrak{w}\) on a new straight line \(S_{1}\).}'' And conversely: ``\Sp{If the 6 tangents to an arbitrary curve \(C_{1}^{3}\) are drawn from any point \(P\) on the harmonic \(H\) of one of its points of inflection \(\mathfrak{w}\), then their 6 points of contact lie in pairs, \(q\) and \(q_{1}\), on three straight lines \(qq_{1}\) through \(\mathfrak{w}\), and the polar \(C^{2}\) through all 6 points of contact has the point \(\mathfrak{w}\) and the straight line \(H\) as pole and polar. Further, the 6 tangents meet the curve in 6 new points, which likewise lie in pairs (\(r\) and \(r_{1}\)) on three straight lines \(rr_{1}\) through \(\mathfrak{w}\), and moreover all 6 lie on a curve \(C_{1}^{2}\) which likewise has \(\mathfrak{w}\) and \(H\) as pole and polar, and which touches that polar \(C^{2}\) at two points. If \(P\) is in particular the common point of intersection of 3 such harmonics \NFolio{S2}{520}\(H\) whose corresponding \(3\mathfrak{w}\) lie on a straight line, then the points of contact of the 6 tangents drawn from \(P\) to the curve must also lie in pairs, in three different ways, on three straight lines \(qq_{1}\), which each time pass through one of the \(3\mathfrak{w}\); and the same holds for the 6 points \(r\) and \(r_{1}\) in which the 6 tangents meet the curve.}'' Etc.

Of the 9 points of inflection \(\mathfrak{w}\) of an arbitrary curve \(C_{1}^{3}\), in general 3 are real and 6 imaginary; the same holds for the corresponding 9 harmonics \(H\) and for the 9 inflectional tangents \(\mathfrak{W}\). It is of interest to look more closely at how these elements behave in relation to one another in the following special cases.

If the curve \(C_{1}^{3}\) has a double point \(\mathfrak{p}_{2}\), it can appear in three different forms: \Sp{first}, as the intersection of two real branches, so that it has two real tangents, say \(\mathfrak{Q}\) and \(\mathfrak{S}\); \Sp{second}, as a cusp \(\mathfrak{r}\), which arises from the preceding case when the loop of the curve contracts to the point \(\mathfrak{p}_{2}\), and the tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\) then coalesce into the cuspidal tangent \(\mathfrak{R}\); \Sp{third}, as a so-called isolated or conjugate point \(\pi_{2}\), through which no real branch passes any longer and which therefore has no real, proper tangents. Accordingly, the elements named earlier also behave differently in the three cases.

I. If the curve \(C_{1}^{3}\) has a \(\mathfrak{p}_{2}\) with two corresponding real tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\), then 6 of the 9 points of inflection fall at \(\mathfrak{p}_{2}\), of which 4 are imaginary and 2, which we may call \(\mathfrak{q}\) and \(\mathfrak{s}\), are real. The tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\) are to be taken as the inflectional tangents corresponding to these two real points of inflection \(\mathfrak{q}\) and \(\mathfrak{s}\) at \(\mathfrak{p}_{2}\), and, with the assignments reversed, also as the corresponding harmonics (\(H\)), so that the inflectional tangents and harmonics of these two points coincide in reverse order. Of the 3 remaining points of inflection that do not lie at \(\mathfrak{p}_{2}\), two are imaginary, \(i\mathfrak{w}\), and one is real, \(\mathfrak{w}\). Let \(W\) be the straight line drawn from \(\mathfrak{p}_{2}\) through this real \(\mathfrak{w}\). Of the three tangents from \(\mathfrak{w}\) to the curve whose points of contact determine the harmonic \(H\), two here coincide with the straight line \(W\), and their two points of contact must be thought of as lying at \(\mathfrak{p}_{2}\). Let the third, proper tangent be \(\mathfrak{H}\) and its point of contact \(b\). Then the straight line \(\mathfrak{p}_{2}b\) is the harmonic \(H\) of \(\mathfrak{w}\), and consequently all three real harmonics, \(\mathfrak{Q}\), \(\mathfrak{S}\) and \(H\), pass through \(\mathfrak{p}_{2}\) (as do the imaginary ones).

It is easy to see how this modifies the preceding propositions. One new circumstance is this: ``\Sp{That the straight lines \(W\) and \(H\) are harmonic with respect to the tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\), that is, that \(\mathfrak{Q}\), \(W\), \(\mathfrak{S}\), \(H\) are four harmonic rays.}'' There is also \NFolio{S2}{521}a more general proposition that holds here and follows from other considerations, namely:

``\Sp{If we draw from the double point \(\mathfrak{p}_{2}\) any two associated harmonic rays \(W_{1}\) and \(H_{1}\) with respect to \(\mathfrak{Q}\) and \(\mathfrak{S}\), they will meet the curve \(C_{1}^{3}\) in two new points, say \(\mathfrak{w}_{1}\) and \(b_{1}\). The locus of the straight lines \(\mathfrak{w}_{1}b_{1}\) joining these points is a curve \(C^{2}\) which in particular touches both the tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\) and the tangent \(\mathfrak{H}\) (or \(\mathfrak{w}b\)) mentioned above.}''

II. If the curve \(C_{1}^{3}\) has a cusp \(\mathfrak{r}\), 8 points of inflection are to be thought of as lying in it (the two \(i\mathfrak{w}\) just mentioned join the previous 6). Of these, 6 are imaginary and 2 real. The latter, since they come from the earlier points \(\mathfrak{q}\) and \(\mathfrak{s}\), have the cuspidal tangent \(\mathfrak{R}\) both as their common harmonic and as their common inflectional tangent (because \(\mathfrak{Q}\) and \(\mathfrak{S}\) have come together in \(\mathfrak{R}\)), so that we can no longer distinguish them by these elements that belong to them, but only perhaps by taking them as belonging to the different branches of the curve. In many respects, then, they are to be counted as only one point. The ninth and proper point of inflection is the previous real one, \(\mathfrak{w}\), but the tangent \(\mathfrak{H}\) (\(=\mathfrak{w}b\)) previously drawn from it to the curve now also coincides with the straight line \(W(=\mathfrak{rw})\), so that all 3 tangents whose points of contact the harmonic \(H\) of \(\mathfrak{w}\) passes through are now united in \(W\), and their three points of contact in \(\mathfrak{r}\). Yet although this no longer determines \(H\), its harmonic position still shows that it must go over, together with \(\mathfrak{Q}\) and \(\mathfrak{S}\), into the cuspidal tangent \(\mathfrak{R}\). Thus in this case the three real harmonics not only all pass through the cusp \(\mathfrak{r}\), but all three coincide with the cuspidal tangent \(\mathfrak{R}\).

Here the following special propositions follow from those above:

``\Sp{Every straight line \(S\) drawn through the point of inflection \(\mathfrak{w}\) is met by the curve \(C_{1}^{3}\) and its cuspidal tangent \(\mathfrak{R}\) in 4 harmonic points; that is, if \(S\) is met by \(C_{1}^{3}\) at the points \(q\), \(\mathfrak{w}\), \(q_{1}\) and by \(\mathfrak{R}\) at the point \(r\), then \(q\), \(\mathfrak{w}\), \(q_{1}\), \(r\) are always four harmonic points.}'' ``\Sp{The tangents to the curve at the two points \(q\) and \(q_{1}\) always meet at a point \(P\) on the cuspidal tangent \(\mathfrak{R}\); and conversely, if from any point \(P\) on the cuspidal tangent \(\mathfrak{R}\) we draw the two tangents to the curve that do not coincide with \(\mathfrak{R}\), their points of contact \(q\) and \(q_{1}\) always lie on a straight line \(S\) through the point of inflection \(\mathfrak{w}\).}'' And further: ``\Sp{If through the} \NFolio{S2}{522}\Sp{cusp \(\mathfrak{r}\) we draw any two associated harmonic rays \(Q\) and \(Q_{1}\) with respect to \(\mathfrak{R}\) and \(W\), they meet the curve in two new points \(q\) and \(q_{1}\) which always lie on a straight line \(S\) with the point of inflection \(\mathfrak{w}\).}'' --- ``\Sp{If, further, the transversal \(S\) drawn through \(\mathfrak{w}\) is in particular parallel to the cuspidal tangent \(\mathfrak{R}\), the intersections \(q\) and \(q_{1}\) are equally far from \(\mathfrak{w}\); and if \(S\) is parallel to one of the three asymptotes of the curve, then one of the two points \(q\) and \(q_{1}\), call it \(q_{0}\) for a moment, lies halfway between \(\mathfrak{w}\) and \(r\). Hence conversely, if we draw a straight line \(Q_{0}\) through the midpoint of the straight line \(W\) (\(=\mathfrak{rw}\)) parallel to \(\mathfrak{R}\), it meets the curve in 3 points \(q_{0}\), and the 3 straight lines \(\mathfrak{w}q_{0}\) drawn from \(\mathfrak{w}\) through them are parallel to the three asymptotes, and the tangents to the curve at the points \(q_{0}\) meet the respective asymptotes on the cuspidal tangent \(\mathfrak{R}\).}''

III. If the curve \(C_{1}^{3}\) has an isolated point \(\pi_{2}\), 6 imaginary points of inflection are to be thought of as lying in it; the other three points of inflection \(\mathfrak{w}\) are real and lie on a straight line. Of the 3 tangents to the curve from each of these three real \(\mathfrak{w}\), two, as above (I.), coincide with the straight line \(\mathfrak{w}\pi_{2}=W\), so that both their points of contact lie at \(\pi_{2}\). Let the third tangent be \(\mathfrak{H}\), as before, and its point of contact \(b\). Then the straight line \(\pi_{2}b\) is the harmonic \(H\) of \(\mathfrak{w}\), and consequently here too the harmonics \(H\) of the 3 real points of inflection \(\mathfrak{w}\) all pass through the double point \(\pi_{2}\). Here too a circumstance analogous to that in (I.) occurs, namely:

``\Sp{The three pairs of straight lines \(W\) and \(H\) (drawn from the double point \(\pi_{2}\) through the points of inflection \(\mathfrak{w}\) and through the points of contact \(b\) of the tangents \(\mathfrak{H}\) drawn from \(\mathfrak{w}\)) are 3 pairs of conjugate rays of an elliptic system of rays, or form an elliptic involution. If we construct any other pair of conjugate rays of the same system, say \(W_{1}\) and \(H_{1}\), they meet the curve in two new points \(\mathfrak{w}_{1}\) and \(b_{1}\), and the locus of the straight lines \(\mathfrak{w}_{1}b_{1}\) joining them is a curve \(C^{2}\) which must also touch those three tangents \(\mathfrak{H}\).}'' ``\Sp{Here \(\pi_{2}\) lies inside the curve \(C^{2}\); in (I.) \(\mathfrak{p}_{2}\) lies outside it, and in (II.) it reduces to the cusp \(\mathfrak{r}\).}''

The 3 pairs of straight lines \(W\) and \(H\), moreover, have a still closer relation to one another: each straight line \(H\) is a fourth harmonic to the 3 straight lines \(W\), and conversely each straight line \(W\) is a fourth harmonic to the \(3H\). This can be seen as follows. \NFolio{S2}{523}If a fourth harmonic line is to be found for three given straight lines \(a\), \(b\), \(c\) passing through a point, there are 3 possible solutions, since any of \(ab\alpha c\), \(abc\beta\), and \(a\gamma bc\) can be harmonic. And if we then take the three new straight lines \(\alpha\), \(\beta\), \(\gamma\) as given, the original straight lines \(a\), \(b\), \(c\) in turn are the corresponding fourth harmonics, so that \(\alpha\beta a\gamma\), \(\alpha\beta\gamma b\), \(\alpha c\beta\gamma\) are all harmonic as well. As we see, each pair of conjugate straight lines, such as \(a\) and \(\alpha\), is harmonic with respect both to \(b\) and \(c\) and to \(\beta\) and \(\gamma\). The 3 pairs of straight lines \(W\) and \(H\) have this very same relation if we take the \(3W\) as \(a\), \(b\), \(c\) and the \(3H\) as \(\alpha\), \(\beta\), \(\gamma\). If in particular the straight lines in two conjugate pairs are at right angles to each other, if, say, (\(a\alpha\)) and (\(b\beta\)) are right angles, then (\(c\gamma\)) is also a right angle, and every two consecutive straight lines in the order \(a\gamma b\alpha c\beta a\) form an angle of \(30^{0}\). The system of rays in question is then a \Sp{right-angled} one, so that every angle (\(W_{1}H_{1}\)) is a right angle. --- Part of the proposition above was already proved by \Name{Möbius} in his paper ``über Linien \Sp{dritter Ordnung}''; that, however, is not how I first arrived at the proposition.

If, in the three special cases I., II., and III. just considered, the given curve \(C_{1}^{3}\) is in each case to be transformed by projection into another curve \(C_{0}^{3}\) that has a (real) center \(\mathfrak{M}\), then \(C_{1}^{3}\) can be projected as follows.

\(A\). In case I., in two essentially different ways, namely either

\(\alpha\)) so that the harmonic \(H\) of the real point of inflection \(\mathfrak{w}\) goes over into the straight line \(G_{\infty}\) and thus \(\mathfrak{w}\) into \(\mathfrak{M}\). The double point \(\mathfrak{p}_{2}^{0}\) of the new curve then also comes to lie on \(G_{\infty}\), so that the tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\) become two parallel asymptotes \(\mathfrak{Q}_{0}\) and \(\mathfrak{S}_{0}\), equally far from \(\mathfrak{M}\), and \(\mathfrak{H}\) becomes the third asymptote \(\mathfrak{H}_{0}\), which passes through \(\mathfrak{M}\) itself; or

\(\beta\)) so that the tangent \(\mathfrak{Q}\) (or \(\mathfrak{S}\)) goes over into \(G_{\infty}\) and with it its point of contact \(\mathfrak{q}\) goes over into \(\mathfrak{M}\), so that \(\mathfrak{M}\) too lies on \(G_{\infty}\) and may be called \(\mathfrak{M}_{\infty}\). Here \(\mathfrak{S}\) becomes the only visible asymptote \(\mathfrak{S}_{0}\) of the new curve, since the other two coincide with \(G_{\infty}\); the 3 straight lines \(\mathfrak{S}_{0}\), \(W_{0}\), \(H_{0}\) become parallel, with \(\mathfrak{S}_{0}\) halfway between the other two and hence passing through the midpoint of the tangent \(\mathfrak{H}_{0}=\mathfrak{w}_{0}b_{0}\).

\(B\). In case II., the curve can be projected only so that the cuspidal tangent \(\mathfrak{R}\) goes over into \(G_{\infty}\). But then the point of inflection \(\mathfrak{w}\) and the cusp \(\mathfrak{r}\), provided we count the two real points of inflection \(\mathfrak{q}\) and \(\mathfrak{s}\) united in the latter as only one, both become centers of the new curve \(C_{0}^{3}\). Thus it has two centers, one of which, \(\mathfrak{M}\), is its proper point of inflection \(\mathfrak{w}_{0}\), and the other, \(\mathfrak{M}_{\infty}\), its infinitely distant \NFolio{S2}{524}cusp \(\mathfrak{r}_{0}\). Here the curve \(C_{0}^{3}\) has no proper asymptote; all three asymptotes coincide with \(G_{\infty}\).

\(C\). In case III., the curve can be projected in three ways, but all equivalent, by taking one of the three harmonics \(H\) into \(G_{\infty}\) in each case and the corresponding point of inflection \(\mathfrak{w}\) into \(\mathfrak{M}\). Thus the double point \(\pi_{2}^{0}\) of the new curve \(C_{0}^{3}\) comes to lie on \(G_{\infty}\) each time, and the tangent \(\mathfrak{H}\) corresponding to the \(\mathfrak{w}\) in question becomes the only real and proper asymptote \(\mathfrak{H}_{0}\) of the curve \(C_{0}^{3}\).

From this behavior of the special elements, the following two propositions should be singled out for later use:

\(1^{0}\). ``\Sp{If a curve \(C^{3}\) is to have a center and also a double point (but only \emph{one}), the latter must necessarily lie at infinity, on \(G_{\infty}\); it may, however, be \(\mathfrak{p}_{2}\), \(\mathfrak{r}\), or \(\pi_{2}\), as the case may be.}''

\(2^{0}\). ``\Sp{If a curve \(C^{3}\) has a center lying at infinity, \(\mathfrak{M}_{\infty}\), then this center is necessarily also a double point, specifically a double point of the first kind, \(\mathfrak{p}_{2}\) (I.), or in particular a cusp, \(\mathfrak{r}\) (II.); and so the straight line \(G_{\infty}\) is necessarily tangent at that point (that is, \(\mathfrak{Q}\) or \(\mathfrak{S}\), or in particular \(\mathfrak{R}\)).}''

\Head{\SecKey{II38-s12}§ 12.}
The properties of special curves of the third degree just considered supplement the propositions in \Go{en-II38-s7}{§ 7} and allow us to draw further consequences from them.

For the family of curves of the third degree, \(S(C^{3})\), that pass through 6 given points \(p\) and have centers \(\mathfrak{M}\), the locus of these centers is a curve of the fifth degree \(\mathfrak{M}^{5}\) (\Go{en-II38-s7}{§ 7}, I.), which in general has five points at infinity, on \(G_{\infty}\). It follows that among the \(S(C^{3})\) there are five curves \(C_{0}^{3}\) which have those infinitely distant points respectively as centers (\(\mathfrak{M}_{\infty}\)) and hence also as double points \(\mathfrak{p}_{2}\) (or in particular \(\mathfrak{r}\)), and are touched at those points by the straight line \(G_{\infty}\) (\Go{en-II38-s11}{§ 11}, \(2^{0}\).). Apart from these \(5C_{0}^{3}\) there is none among the \(S(C^{3})\) that has only \Sp{one} double point, but there are 36 with two double points each, since each consists of \(C^{2}+C^{1}\), as was already shown above (\Go{en-II38-s7}{§ 7}, I.). Thus:

``\Sp{Among the family of curves \(C^{3}\) that pass through 6 given points \(p\) and have centers \(\mathfrak{M}\), there are in general five curves, \(C_{0}^{3}\), whose centers (\(\mathfrak{M}_{\infty}\)) lie at infinity and therefore are also double points \(\mathfrak{p}_{2}\) (or \(\mathfrak{r}\)), with the straight line \(G_{\infty}\) as their corresponding tangent.} \NFolio{S2}{525}\Sp{The \(S(C^{3})\) have 77 double points in all; but only the \(5C_{0}^{3}\) just mentioned have one double point each, whereas there are 36 that each split into \(C^{2}+C^{1}\) and therefore have two double points.}''

Projection gives the following:

``\Sp{If an arbitrary curve \(C^{3}\) is to pass through 6 given points \(p\) and have a given straight line \(H\) as the harmonic of one of its points of inflection \(\mathfrak{w}\), then the locus of this \(\mathfrak{w}\) is a curve of the fifth degree, \(\mathfrak{M}^{5}\), which passes through the \(6p\) as well as through 51 other points that are easy to construct (\Go{en-II38-s7}{§ 7}, I.). In this family of curves \(C^{3}\) there are 36 each of which consists of \(C^{2}+C^{1}\) and thus has two double points. By contrast, there are only 5 curves \(C_{0}^{3}\) each with just one double point \(\mathfrak{p}_{2}\) (or \(\mathfrak{r}\)). These 5 double points lie on the straight line \(H\), are its intersections with the locus curve \(\mathfrak{M}^{5}\), and at each one \(H\) is tangent to the corresponding curve \(C_{0}^{3}\).}'' Or one can also say: ``\Sp{If 6 points \(p\) and a straight line \(H\) are given, there are five curves \(C_{0}^{3}\) that pass through the \(6p\) and have \(H\) as a tangent at a double point \(\mathfrak{p}_{2}\).}'' From this and from the fact ``\Sp{that the curve \(C_{0}^{3}\) is determined if it is to pass through 6 given points \(p\) and have a given seventh point \(q\) as a double point, or if it is to pass through 5 given points \(p\), have a given sixth point \(q\) as a double point, and have a given straight line \(\mathfrak{Q}\) as a tangent at that point,}'' the following further propositions can be deduced:

I. ``\Sp{If a curve \(C_{0}^{3}\) is to pass through 6 given points \(p\) and have a double point \(\mathfrak{p}_{2}\) one of whose tangents \(\mathfrak{Q}\) passes through a given seventh point \(q\), then the locus of the double point \(\mathfrak{p}_{2}\) is a curve of the seventh degree, \(G^{7}\), which has both the point \(q\) and the 6 points \(p\) as double points, with one tangent at each double point \(p\) coinciding with the straight line \(pq\); and further, the locus of the other tangent \(\mathfrak{S}\) at the double point \(\mathfrak{p}_{2}\) of the curve \(C_{0}^{3}\) is a curve of the twenty-fifth class, \(K^{25}\).}'' Many other special points of the curve \(G^{7}\) are easy to construct. Further: ``\Sp{In general the family of curves \(C_{0}^{3}\) contains 18 curves that have a cusp \(\mathfrak{r}\) instead of the double point \(\mathfrak{p}_{2}\). Its (cuspidal) tangent \(\mathfrak{R}\) thus also passes through the given point \(q\) and touches the curve \(K^{25}\) (since \(\mathfrak{Q}\) and \(\mathfrak{S}\) are united in \(\mathfrak{R}\), \Go{en-II38-s11}{§ 11}), and furthermore touches the curve \(G^{7}\) at the point \(\mathfrak{r}\).}'' And further:

\NFolio{S2}{526}``\Sp{If a curve \(C_{0}^{3}\) is to pass through 6 given points \(p\) and have a double point \(\mathfrak{p}_{2}\) whose tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\) pass respectively through two other given points \(q\) and \(s\), then in general there are 25 solutions.}''

II. ``\Sp{If a curve \(C_{0}^{3}\) is to pass through 7 given points \(p\) and have a double point \(\mathfrak{p}_{2}\), then the locus of this double point is a curve of the sixth degree, \(G^{6}\), which has the 7 points \(p\) as double points, and the common locus of its two tangents \(\mathfrak{Q}\) and \(\mathfrak{S}\) is a curve of the eighteenth class, \(K^{18}\).}'' Thus:

``\Sp{If a curve \(C_{0}^{3}\) is to pass through 7 given points \(p\) and have a double point \(\mathfrak{p}_{2}\) one of whose tangents \(\mathfrak{Q}\) passes through an eighth given point \(q\), then in general there are 18 solutions.}''

III. ``\Sp{If a curve \(C_{0}^{3}\) is to pass through 6 given points \(p\) and have a cusp \(\mathfrak{r}\), then the locus of the cusp is a curve of the sixth degree, which has those 6 points \(p\) as double points; and the locus of the cuspidal tangent \(\mathfrak{R}\) is a curve of the eighteenth class.}'' Hence:

``\Sp{If a curve \(C_{0}^{3}\) is to pass through 6 given points \(p\) and have a cusp \(\mathfrak{r}\) whose tangent \(\mathfrak{R}\) passes through a given seventh point \(r\), then in general there are 18 solutions.}''

To this I add one more problem.

IV. If 6 arbitrary points \(p\) are given, every other point \(q\) of the plane is a double point of a determinate curve \(C_{0}^{3}\) passing through those 6 points. If we now distinguish the two kinds of double point by \(\mathfrak{p}_{2}\) and \(\pi_{2}\) (\Go{en-II38-s11}{§ 11}), we can ask: ``\Sp{in which parts or regions of the plane must the point \(q\) lie for it to be a \(\mathfrak{p}_{2}\) or a \(\pi_{2}\)?}'' Do the boundaries of these regions consist solely of the curve of the sixth degree mentioned above (III.)?

\Head{\SecKey{II38-s13}\HeadMark{II38-h5377}{Occurrence of Curves with Centers in the Study of General Curves. Inner Polars. § 13}Occurrence of Curves with Centers in the Study of General Curves.\NL Inner Polars.\NL § 13.}
Through every point \(P\) in the plane of a conic section \(C^{2}\) we can always draw a chord \(aa_{1}\) (real or imaginary) that is bisected by the point \(P\), but in general only one. As soon as two \NFolio{S2}{527}such chords are possible through the same point \(P\), there are infinitely many, and then \(P\) is the center of \(C^{2}\).

This consideration can also be extended to curves of higher degree. Draw any straight line \(S\) through an arbitrary point \(P\) in the plane of a given curve \(C^{m}\), and it meets the curve in \(m\) points. We may now require that the line be drawn so that two of the \(m\) points of intersection, say \(a\) and \(a_{1}\), are equally far from \(P\) and lie on opposite sides of \(P\) (rather than being united in one point of contact). For brevity, every straight line \(S\) containing such a pair of points of intersection will be called simply a ``\Sp{chord},'' and the points \(a\) and \(a_{1}\) the \Sp{endpoints} of the chord. And if a line contains two such pairs of points of intersection at once, say \(a\) and \(a_{1}\), \(b\) and \(b_{1}\), it will be called a ``\Sp{double chord}'' and denoted by \(S_{2}\); such an \(S_{2}\) thus has two pairs of endpoints. In the same way, triple, quadruple, etc., chords can also occur in particular cases.

The following theorem gives the number of all chords \(S\) passing through the same pole \(P\) and the position of their endpoints \(a\) and \(a_{1}\):

I. ``\Sp{Through every point \(P\) in the plane of a given curve \(C^{m}\) there pass in general \(\frac{1}{2}m(m-1)\) chords \(S\), and their \(m(m-1)\) endpoints (\(a\) and \(a_{1}\)) always lie on a curve \(J^{m-1}\) one degree lower, which necessarily has the pole \(P\) as its center.}''\Fn{One way to prove this theorem is by the following geometric picture. Imagine the curve \(C^{m}\) turned in its plane about the fixed pole \(P\) through \(180^{0}\), and denote it in its new position by \(C_{1}^{m}\) --- or, what comes to the same thing, imagine for \(C^{m}\) its symmetric counterpart with respect to the point \(P\), \(C_{1}^{m}\), so that \(C^{m}+C_{1}^{m}\) can be taken as a curve \(C^{2m}\) with \(P\) as its center, and each point \(p\) on \(C^{m}\) has its opposite point \(p_{1}\) on \(C_{1}^{m}\), and conversely. Then the curves \(C^{m}\) and \(C_{1}^{m}\) have parallel asymptotes. Of their \(m^{2}\) mutual intersections, \(m\) thus lie on the line \(G_{\infty}\), so the remaining \(m(m-1)\) intersections must lie on a curve of degree \((m-1)\), \(J^{m-1}\), and they must be opposite points in pairs with respect to \(P\) (for if \(a\) is an intersection of \(C^{m}\) and \(C_{1}^{m}\), its opposite point \(a_{1}\) must also lie on both curves at once). Thus these intersections must be the endpoints of \(\frac{1}{2}m(m-1)\) chords \(aa_{1}\) of the curve \(C^{m}\) (and of \(C_{1}^{m}\)), and consequently the curve \(J^{m-1}\) must have the pole \(P\) as its center.}

The endpoints just mentioned make up exactly the full number of intersections of the two curves. If in particular more than \(\frac{1}{2}m(m-1)\) chords \(S\) are found to pass through a pole \(P\), indeed as soon as even one more passes through it, infinitely many pass through it, so that the given curve \(C^{m}\) itself has the point \(P\) as its center.

If, among all the straight lines through the point \(P\), we consider only \NFolio{S2}{528}those, \(T\), for which two of the \(m\) intersections with the curve \(C^{m}\) are likewise to be equally far from \(P\) but are to lie on the same side of \(P\), and thus are united in one point of contact of the straight line \(T\), then, as is well known, there are \(m(m-1)\) such tangents \(T\). Their \(m(m-1)\) points of contact lie on a curve \(A^{m-1}\) called the \Sp{first polar} of the pole \(P\) with respect to the given curve \(C^{m}\) (cf. the preceding paper).

Because this last condition agrees with the preceding one, the curve \(J^{m-1}\) above will from now on be called (though in another respect the name is not quite fitting) the ``\Sp{inner polar},'' while the curve \(A^{m-1}\) will be called the ``\Sp{outer}'' or simply the \Sp{first polar} of the pole \(P\) with respect to the base \(C^{m}\). Thus the two polars are always of the same degree. Among other things, they also have the following essential relation to one another.

II. ``\Sp{The two polars \(A^{m-1}\) and \(J^{m-1}\) of each point \(P\) with respect to the same given curve \(C^{m}\) have \(m-1\) mutual intersections at infinity, on the straight line \(G_{\infty}\), so their asymptotes must be parallel in pairs, with the two in each pair either both real or both imaginary; and it further follows that the remaining \((m-1)(m-2)\) intersections of the two polars must lie on a curve of degree \((m-2)\), \(C^{m-2}\).}''

\Head{\SecKey{II38-s14}§ 14.}
For the inner polar there are first several special circumstances to consider, some of which lead to interesting results. Specifically, we can ask what effect it has on the polar \(J^{m-1}\), or how this polar behaves in relation to the base \(C^{m}\), if the pole \(P\) lies on the base itself or is in particular a singular point of it; or what happens to the polar \(J^{m-1}\) if the base has a special form, if, for example, it splits into parts; or again, whether there are particular poles in the plane of the base for which the inner polar takes on a form of its own and splits into parts; etc. The most important of these cases will be briefly indicated below.

\Head{\HeadMark{II38-h5388}{I. Behavior of the Inner Polar When the Pole P Lies on the Base Cm Itself}I. Behavior of the Inner Polar When the Pole \(P\) Lies on the Base \(C^{m}\) Itself.}
Here again we must distinguish the two forms \(m = 2\mu\) and \(m = 2\nu-1\), so that we are dealing with the two inner polars
\[J^{2\mu-1} \text{ and } J^{2\nu-2},\]
of which the former always passes through its own center or pole \(P\) and differs from the latter in its behavior in other respects as well.

\NFolio{S2}{529}1. \Sp{If the pole \(P\) is an arbitrary point of the base \(C^{m}\):}

\begin{Facing}
\(\alpha\)) then \(J^{2\mu-1}\) has the tangent to \(C^{m}\) at the point \(P\) as its inflectional tangent, \(wt\) (\Go{en-II38-s9}{§ 9}).

\Across
\(\beta\)) then \(J^{2\nu-2}\) has at the point \(P\) a double point, \(dp\).

\end{Facing}

2. \Sp{If \(P\) is in particular a point of inflection of the base \(C^{m}\):}

\begin{Facing}
\(\alpha\)) then \(J^{2\mu-1}\) has the corresponding inflectional tangent in common with the base.

\Across
\(\beta\)) then \(J^{2\nu-2}\) has \(P\) as a \(dp\) with two \(wt\), one of which coincides with the \(wt\) of the base.

\end{Facing}

3. \Sp{If \(P\) is in particular a double point of the base:}

\begin{Facing}
\(\alpha\)) then \(J^{2\mu-1}\) has at \(P\) a triple \(wp\) with three \(wt\), each of which touches it in five points (\Go{en-II38-s1}{§ 1}).

\Across
\(\beta\)) then \(J^{2\nu-2}\) again has \(P\) as a \(dp\) with two \(wt\), which coincide with the two tangents to the base.

\end{Facing}

4. \Sp{If \(P\) is in particular a cusp of the base:}

\begin{Facing}
\(\alpha\)) then \(J^{2\mu-1}\) has at \(P\) a triple point of inflection with three inflectional tangents, each of which touches it there in five points, as before (3).

\Across
\(\beta\)) then \(J^{2\nu-2}\) has at \(P\) the \(rt\) of the base as a double \(rt\) and a double \(wt\): it touches the \(rt\) of the base doubly there, with two branches, and thus touches itself as well.

\end{Facing}

If, for example, the given base is only of the fourth degree, \(C^{4}\), then in both cases (3. \(\alpha\)) and (4. \(\alpha\)) the inner polar \(J^{3}\) consists of three straight lines, \(3J^{1}\), through \(P\), namely three double chords \(aa_{1}\) or \(S_{2}\), in which one pair of endpoints consists of the points \(b\) and \(b_{1}\) united at \(P\). The outer polar \(A^{3}\) then has in common with the base the double point or the cusp, respectively, together with the corresponding tangents (\(\mathfrak{Q}\) and \(\mathfrak{S}\) in 3., or \(\mathfrak{R}\) in 4.). It follows from the theorem above (\Go{en-II38-s13}{§ 13}, II.): ``\Sp{That the three straight lines, \(3J^{1}\), of which the inner polar consists, or the three double chords \(S_{2} = aa_{1}\) through \(P\), must be parallel, respectively, to the three asymptotes, \(3A_{s}\), of the outer polar \(A^{3}\); and that conversely, if we draw a straight line \(S\) through \(P\) parallel to an asymptote of \(A^{3}\), it is met by the base \(C^{4}\) in two points \(a\) and \(a_{1}\) equally far from \(P\).}''

5. \Sp{Finally, if \(P\) is in particular an \((m-1)\)-fold point of the base \(C^{m}\):}

``\Sp{then both the inner and the outer polar, \(J^{m-1}\) and \(A^{m-1}\) alike, consist of the \(m-1\) tangents to the base at the point \(P\).}''

\NFolio{S2}{530}\Head{\HeadMark{II38-h5405}{II. Behavior of the Inner Polars When the Base Consists of Parts}II. Behavior of the Inner Polars When the Base Consists of Parts.}
The base \(C^{m}\) can split into parts in a variety of ways, that is, it can consist of two or more curves of lower degree, or even of straight lines alone, and the theorem above (\Go{en-II38-s13}{§ 13}) still holds. This leads, among other things, to the following special propositions.

1. \Sp{If the base \(C^{m}\) consists of \(m\) straight lines \(G\):}

``\Sp{If \(m\) arbitrary straight lines \(G\) are given in a plane, and through any pole \(P\) we draw, between each pair of straight lines, the chord \(S\) or \(aa_{1}\) that is bisected by \(P\), giving \(\frac{1}{2}m(m-1)\) chords \(aa_{1}\) in all, then their \(m(m-1)\) endpoints, \(a\) and \(a_{1}\), always lie on a curve of degree \((m-1)\), \(J^{m-1}\), which has \(P\) as its center.}''

2. \Sp{If the base \(C^{m}\) consists of two curves \(C^{\alpha}\) and \(C^{\beta}\), where \(\alpha+\beta = m\):}

``\Sp{If any two curves \(C^{\alpha}\) and \(C^{\beta}\) are given in a plane, and through an arbitrary pole \(P\) we draw the \(\frac{1}{2}\alpha(\alpha-1)\) chords \(aa_{1}\) in the curve \(C^{\alpha}\), the \(\frac{1}{2}\beta(\beta-1)\) chords \(bb_{1}\) in the curve \(C^{\beta}\), and further the \(\alpha\cdot \beta\) chords \(ab\) between the two curves (that is, straight lines \(ab\) with one endpoint \(a\) on \(C^{\alpha}\), the other \(b\) on \(C^{\beta}\), and their midpoint at \(P\)), then the endpoints of all these chords, which come to}
\[\alpha(\alpha-1)+\beta(\beta-1)+2\alpha\beta = m(m-1)\]
\Sp{endpoints in all, always lie on a curve of degree \((\alpha+\beta-1)\) or \((m-1)\), \(J^{m-1}\), which has the pole \(P\) as its center.}''

This includes the special proposition: ``\Sp{That through every point \(P\) in the plane of two arbitrary curves \(C^{\alpha}\) and \(C^{\beta}\), in general \(\alpha\cdot \beta\) chords \(ab\) can be drawn that have one endpoint on one curve, the other on the other curve, and their midpoint at that point \(P\).}''

From this it is also easy to deduce the following proposition:

``\Sp{If any two curves \(C^{\alpha}\) and \(C^{\beta}\) are given in a plane and meet in \(\alpha\cdot \beta\) points \(c\), and through an arbitrary pole \(P\) we draw the \(\frac{1}{2}\alpha(\alpha-1)\) chords \(aa_{1}\) in the curve \(C^{\alpha}\) and the \(\frac{1}{2}\beta(\beta-1)\) chords \(bb_{1}\) in the curve \(C^{\beta}\), then the endpoints of both systems of chords, together with those points of intersection \(c\), making}
\[\alpha(\alpha-1)+\beta(\beta-1)+\alpha\beta = m(m-1)-\alpha\beta\]
\Sp{points in all, always lie on a curve of degree \((\alpha+\beta-1)\), \(J^{m-1}\), which has the pole \(P\) as its center.}''

\NFolio{S2}{531}\Head{\HeadMark{II38-h5414}{III. Position or Locus of the Pole P When the Inner Polar Is to Split into Parts}III. Position or Locus of the Pole \(P\) When the Inner Polar Is to Split into Parts.}
This case leads to complicated investigations even when the given base is only of low degree, only of the third or fourth degree, as the following considerations will show.

\Head{\SecKey{II38-s15}§ 15.}
I. If the given base is only of the third degree, \(C^{3}\), so that the inner polar of every pole \(P\) is a conic section \(J^{2}\), then the only way this conic section can break up is into two straight lines. The question is whether it can actually break up, and where the pole \(P\) must then lie, or what its locus is. It turns out that it can indeed break up in two different ways, and that there are accordingly two different loci, as follows:

``\Sp{The locus of the pole whose inner polar \(J^{2}\) breaks up into two straight lines consists of two separate curves, namely:}

\(A\). \Sp{the given base \(C^{3}\) itself, and}

\(B\). \Sp{a certain curve of the second degree, \(E^{2}\), which is the second polar of the line \(G_{\infty}\) with respect to the base \(C^{3}\) (cf. the preceding paper), or which is the envelope of all the diameters of \(C^{3}\).}'' --- To see this, cut the curve \(C^{3}\) by an arbitrary transversal \(\mathfrak{D}\) and find the center of gravity \(d\) of the three intersections. All the centers of gravity \(d\) for any one system of parallel transversals \(\mathfrak{D}\) lie on a straight line \(D\), which is called a \Sp{diameter} of the curve \(C^{3}\); the direction of the transversals is to be called the ``\Sp{conjugate direction}'' of the diameter. Now all the diameters \(D\) of the curve \(C^{3}\), including in particular its asymptotes \(A_{s}\), touch the conic section \(E^{2}\) just mentioned. If the \(3A_{s}\) are all real, then \(E^{2}\) is the ellipse inscribed in the triangle of asymptotes that touches its sides at their midpoints; and if, in particular, the \(3A_{s}\) meet at one point, \(E^{2}\) reduces to that point, so that all the diameters pass through it. If, on the other hand, only one \(A_{s}\) is real, then \(E^{2}\) is in general a hyperbola that touches this \(A_{s}\) at a point that is easy to construct.

Here are the details about the two loci (\(A\).) and (\(B\).).

II. 1. If the pole \(P\) lies on the base \(C^{3}\) itself (\(A\).), then one of the three chords \(S\) corresponding to it, or \(aa_{1}\), \(bb_{1}\), \(cc_{1}\), say \(cc_{1}\), falls on the tangent at the pole. Its endpoints \(c\) and \(c_{1}\) then coincide with \(P\) and must therefore be taken \NFolio{S2}{532}as lying on the other two chords, say \(c\) on \(aa_{1}\) and \(c_{1}\) on \(bb_{1}\), so that the conic section \(J^{2}\) becomes the two chords \(aca_{1}\) and \(bc_{1}b_{1}\), which for distinction we will denote by \(S_{1}\), or, as the case may be, by \(S\) and \(S_{1}\). \Sp{Thus to every pole \(P\) lying on the base there correspond only two proper chords \(S_{1}\); the third falls on the tangent, becomes infinitely small, and reduces to its point of contact \(P\).} If we now consider the outer polar \(A^{2}\) of the same pole as well, it follows (\Go{en-II38-s13}{§ 13}, II.):

``\Sp{For every pole on the base \(C^{3}\), the two corresponding chords \(S\) and \(S_{1}\) are parallel to the asymptotes of its outer polar \(A^{2}\).}'' ``\Sp{Hence the two chords are real or imaginary according as the polar \(A^{2}\) is a hyperbola or an ellipse, and conversely; and if in particular \(A^{2}\) is a parabola, the chords \(S\) and \(S_{1}\) coincide, and conversely.}'' \Sp{There are only 6 such special poles \(P\) in all, which are to be called \(P_{0}\), for which the chords \(S\) and \(S_{1}\) coalesce into a single chord, \(ab\) or \(S_{0}\), and at the same time the polar \(A^{2}\) becomes a parabola. The 6 poles \(P_{0}\) are precisely the intersections of the curves \(C^{3}\) and \(E^{2}\).}\Fn{It is shown in the preceding paper ``\Sp{that the curve \(E^{2}\) is the locus of all the poles \(P\) for which the outer polar \(A^{2}\) becomes a parabola; and that in general the polar \(A^{2}\) is a hyperbola, an ellipse, or a parabola according as the pole \(P\) lies outside, inside, or on the curve \(E^{2}\).}'' The same therefore holds for the inner polar \(J^{2}\) as well, since it is always similar to \(A^{2}\) and similarly situated. ``\Sp{In general there is only one particular pole \(P\) whose polars \(A^{2}\) and \(J^{2}\) are circles.}'' ``\Sp{If the pole \(P\) lies in particular at the center of the curve \(E^{2}\), its polars \(A^{2}\) and \(J^{2}\) are similar to \(E^{2}\), similarly situated, and concentric with it.}'' For more on this, see below, Problems and Propositions Relating to the Present Paper.} \Sp{Each of the 6 chords \(S_{0}\) has the property that the tangents \(A\), \(B\) to the base \(C^{3}\) at its endpoints \(a\), \(b\) are parallel. If the pole \(P\) lies in particular at a point of inflection \(\mathfrak{w}\) of the base, then one of the two chords \(S\) and \(S_{1}\), say \(S\), falls on the inflectional tangent \(\mathfrak{W}\). In that case \(A^{2}\) also consists of two straight lines, namely \(\mathfrak{W}\) and the harmonic \(H\) of \(\mathfrak{w}\) (\Go{en-II38-s11}{§ 11}), and \(S_{1} \# H\), that is, each of the two polars \(J^{2}\) and \(A^{2}\) then consists of two straight lines, two of which fall on \(\mathfrak{W}\), while the other two, \(S_{1}\) and \(H\), are parallel.}

All the pairs of chords \(S\) and \(S_{1}\) obey the following law:

``\Sp{All the chords \(S_{1}\) into which the inner polar \(J^{2}\) breaks up} \NFolio{S2}{533}\Sp{when the pole \(P\) lies on the base \(C^{3}\) itself, or, what comes to the same thing, all chords \(aca_{1}\) whose midpoints, \(c\), lie on the base itself, touch a certain curve of the sixth class, \(S_{1}^{6}\), and of the eighteenth degree, \(G^{18}\).}''

Here is a little more about how this curve behaves in relation to the base, and about its other properties:

2. ``\Sp{The curve \(S_{1}^{6}\) touches the base \(C^{3}\) at its 9 points of inflection \(\mathfrak{w}\) and at its 3 infinitely distant points \(a_{\infty}\), so that it has the 3 asymptotes \(A_{s}\) in common with it. But \(S_{1}^{6}\) also touches each of these \(3A_{s}\) at another particular point, so that they are bitangents to it. Since the base is also of the sixth class, \(C^{3} = K^{6}\), the 36 common tangents of the two curves consist solely of the 9 inflectional tangents \(\mathfrak{W}\) and the 3 asymptotes of \(C^{3}\), each of these 12 lines counting as 3 common tangents.}''

3. ``\Sp{The curve \(S_{1}^{6}\) touches the 6 special chords \(S_{0}\) mentioned above at their midpoints \(P_{0}\) and thus cuts the base \(C^{3}\) there. So we already know 30 of the \(3\cdot 18 = 54\) common points of the two curves, namely the \(9\mathfrak{w}\) and \(3a_{\infty}\), each counted twice, and the \(6P_{0}\). The other 24 have the property that they are the endpoints \(a_{1}\) at one end of certain special chords \(aca_{1}\), which may be called \(\mathfrak{S}_{0}\). For these chords the tangents \(A\) and \(C\) drawn to the base at the other endpoint \(a\) and at the midpoint \(c\) are parallel, and the chords touch the curve \(S_{1}^{6}\) at the points \(a_{1}\) themselves. Curves of the eighth degree can pass through the 24 points \(a_{1}\).}''

4. ``\Sp{The 12 common tangents of the curves \(S_{1}^{6}\) and \(E^{2}\) consist of: 1) the \(3A_{s}\) of the base, each counted twice, and 2) 6 chords \(S_{1}\) that are also diameters of the base; the 6 midpoints \(c\) of these 6 chords lie on a conic section \(C^{2}\).}''

5. ``\Sp{The curve \(S_{1}^{6}\) also has the line \(G_{\infty}\) as a triple tangent, touching it at 3 points \(g_{\infty}\). These 3 points are determined by being the fourth harmonic points to the three points \(a_{\infty}\) (2.). That is, draw through any point three straight lines \(A\), \(B\), \(C\) parallel to the \(3A_{s}\) of \(C^{3}\) and find the 3 fourth harmonic rays \(A_{1}\), \(B_{1}\), \(C_{1}\) so that \(ABA_{1}C\), \(ABCB_{1}\), \(AC_{1}BC\) are harmonic. Or, equivalently, draw in the triangle of asymptotes \(3A_{s}\) the 3 rays \(A_{1}\), \(B_{1}\), \(C_{1}\) from the vertices through the midpoints of the opposite sides. These rays are directed toward those infinitely distant \NFolio{S2}{534}points of contact \(g_{\infty}\).}'' (The 3 rays constructed in this way are then also parallel, respectively, to the axes of the 3 asymptotic parabolas that touch the curve \(S_{1}^{6}\) in five points at the 3 points \(g_{\infty}\).) Since the curve \(S_{1}^{6}\) is of the eighteenth degree, besides the 9 points already given (the \(3g_{\infty}\), counted twice, and the \(3a_{\infty}\)), it must have 9 other points, \(d_{\infty}\), in common with the line \(G_{\infty}\). \Sp{These points \(d_{\infty}\) are determined by the fact that the corresponding tangents or asymptotes, \(\mathfrak{D}_{0}\), of the curve pass through those points, \(d_{0}\), of the base \(C^{3}\) at which it is touched by certain of its diameters, \(D_{0}\), and have the directions conjugate to these diameters (I.).} We can see that there are 9 such diameters \(D_{0}\) from the fact that they are common tangents of the curves \(C^{3}\) and \(E^{2}\), which have 12 common tangents, three of which, however, are the asymptotes \(A_{s}\) of \(C^{3}\). The 9 asymptotes \(\mathfrak{D}_{0}\) are also special chords \(ad_{0}a_{1}\) (\(= S_{1}\)) for which the three tangents \(A\), \(A_{1}\), and \(D_{0}\) drawn to the base \(C^{3}\) at the endpoints \(a\), \(a_{1}\) and at the midpoint \(d_{0}\) meet at a point \(Q\). Thus: ``\Sp{In a curve of the third degree \(C^{3}\) there are in general 9 transversals \(\mathfrak{D}_{0}\) such that one of the three intersections, \(d_{0}\), lies midway between the other two, \(a\) and \(a_{1}\), the corresponding three tangents meet at a point \(Q\), and the tangent \(D_{0}\) at the middle intersection \(d_{0}\) is also a diameter of the curve.}'' --- The relations of the curve \(S_{1}^{6}\), as regards the 9 lines \(\mathfrak{D}_{0}\) and the 9 points \(Q\), to other curves closely connected with the base \(C^{3}\) are passed over here and will be considered more closely on another occasion.

6. ``\Sp{Through any arbitrary point \(Q\) there pass in general 6 chords \(S_{1}\) or \(aca_{1}\), and their 6 midpoints \(c\) always lie on a conic section. If \(Q\) lies on the base \(C^{3}\) itself, the conic section touches the base at that point.}'' If \(Q\) is moved to infinity, three of the 6 chords \(S_{1}\) fall on \(G_{\infty}\) and the other three are parallel, \Sp{and their midpoints \(c\) lie on the diameter \(D\) conjugate to their direction, and are its intersections with the base \(C^{3}\). Thus the tangents of the curve \(S_{1}^{6}\), or the chords \(S_{1}\), are parallel only in threes, and their midpoints are always the 3 endpoints of the diameter \(D\) of the base \(C^{3}\) conjugate to their direction, and conversely.}''

7. The point of contact \(s\) of each chord \(aca_{1} = S_{1}\) with its locus curve \(S_{1}^{6}\) is found by the following simple construction. At its endpoints \(a\), \(a_{1}\) and at its midpoint \(c\), draw to the base \(C^{3}\) the tangents \NFolio{S2}{535}\(A\), \(A_{1}\), and \(C\); let their intersections \(AA_{1}\), \(AC\), \(CA_{1}\) be called \(p\), \(q\), \(q_{1}\), respectively. On \(A\) and \(A_{1}\) take the points \(\mathfrak{p}\) and \(\mathfrak{p}_{1}\) so that \(q\) and \(q_{1}\) are the midpoints of the segments \(p\mathfrak{p}\) and \(p\mathfrak{p}_{1}\); then draw the lines \(a\mathfrak{p}_{1}\) and \(a_{1}\mathfrak{p}\) and call their intersection \(r\). The line \(pr\) then passes through the desired point of contact \(s\) of the chord \(aa_{1}\). --- One further remark. The line \(C_{1}\) through the points \(\mathfrak{p}\) and \(\mathfrak{p}_{1}\) --- which is parallel to \(C\) and on the same side of \(p\) as \(C\), but twice as far from \(p\) --- cuts the chord \(aa_{1}\) at the point \(s_{1}\) that is harmonic with \(s\) with respect to \(a\) and \(a_{1}\), that is, \(asa_{1}s_{1}\) are harmonic. If in particular \(C\) passes through \(p\), then \(C_{1}\) falls on \(C\), \(s_{1}\) falls at \(c\), and \(s\) goes to infinity.

8. Among other things, (3.) gives the following proposition:

``\Sp{Imagine two similar curves of the third degree, \(C^{3}\) and \(C_{1}^{3}\), in the same plane, with their homologous dimensions in the ratio \(2:1\), and keep one of them, say \(C^{3}\), fixed. The other can then be placed in 24 different ways so that the two curves are similarly situated directly (not symmetrically), and touch each other at a pair of homologous points \(m\) and \(m_{1}\) and also at a pair of nonhomologous points \(n\) and \(q_{1}\).}'' ``\Sp{Curves of the eighth degree can pass through the 24 points \(m\) on the curve \(C^{3}\), and likewise through the \(24m_{1}\) on \(C_{1}^{3}\).}''

III. If the pole \(P\) lies on the curve \(E^{2}\) (I, \(B\).), then its three chords \(S\), or \(aa_{1}\), \(bb_{1}\), \(cc_{1}\), are such that three endpoints, say \(a\), \(b\), \(c\), lie on a straight line \(J\), and hence the other three, \(a_{1}\), \(b_{1}\), \(c_{1}\), also lie on a straight line \(J_{1}\). Thus in these circumstances the inner polar \(J^{2}\) breaks up into the two straight lines \(J\) and \(J_{1}\), which are parallel and equally distant from the pole \(P\) and are also projectively equal, since \(ab = a_{1}b_{1}\), \(ac = a_{1}c_{1}\), \(bc = b_{1}c_{1}\). In this case the outer polar is always a parabola whose axis is parallel to the lines \(J\) and \(J_{1}\) (II, 1.). Among the poles lying on \(E^{2}\), the following stand out at once for their special properties. 1) The 6 intersections \(P_{0}\) of the curves \(C^{3}\) and \(E^{2}\) already mentioned above. At each of them the chord \(cc_{1}\) becomes infinitely small, so that the lines \(J\) and \(J_{1}\), together with the chords \(aa_{1}\) and \(bb_{1}\) (or \(S\) and \(S_{1}\) above), all fall on the same chord \(S_{0}\) found there. 2) There are also three special poles, which may be called \(X\), \(Y\), \(Z\), for which (not only the inner polar but) the outer polar \(A^{2}\) (the parabola) also breaks up into a pair of parallel straight lines \(A\) and \(A_{1}\), which are moreover parallel to the corresponding lines \(J\) and \(J_{1}\). Apart from these three points \(X\), \(Y\), \(Z\), there is no other pole in the whole plane whose outer polar \(A^{2}\) breaks up into two \Sp{parallel} straight lines.

\NFolio{S2}{536}For the lines \(J\), \(J_{1}\) taken together we have the following proposition:

``\Sp{All pairs of lines \(J\) and \(J_{1}\) into which the inner polar \(J^{2}\) breaks up when the pole \(P\) lies on the curve \(E^{2}\) touch a curve of the sixth class, \(J^{6}\), and of the fourteenth degree, which has the 6 chords \(S_{0}\) as asymptotes and the line \(G_{\infty}\) as a fourfold tangent.}'' \Sp{The curve \(J^{6}\), however, touches the line \(G_{\infty}\) not \emph{at four} but \emph{at only two} distinct points, though \emph{doubly} at each, so that it \emph{touches itself} at each of them. These two points are also the common points of the curve \(E^{2}\) and the line \(G_{\infty}\), or the infinitely distant points of the asymptotes of \(E^{2}\).} ``\Sp{If a third line, \(J_{0}\), is drawn through the pole \(P\) parallel to the corresponding lines \(J\) and \(J_{1}\), its locus is a curve of the third class, \(J_{0}^{3}\), and of the fourth degree, which has the line \(G_{\infty}\) as a bitangent and touches it at the two points just mentioned.}'' ``\Sp{Thus the whole system of different pairs of \emph{lines} \(J\) and \(J_{1}\) is also such that every point \(\mathfrak{P}\) in the plane is in general the center of a conic section that touches three of the pairs mentioned, namely the three pairs corresponding to the three lines \(J_{0}\) through the point \(\mathfrak{P}\).}''

``\Sp{The 36 common tangents of the curve \(J^{6}\) and the base \(C^{3}\) consist of 18 pairs of corresponding lines \(J\) and \(J_{1}\).}''

When the lines \(J\) and \(J_{1}\) become tangents to the base \(C^{3}\), two of the three points \(a\), \(b\), \(c\) on \(J\) mentioned above, say \(b\) and \(c\), come together in a point of contact (\(bc\)) or \(\alpha\); likewise the points \(b_{1}\) and \(c_{1}\) on \(J_{1}\) come together in a point of contact (\(b_{1}c_{1}\)) or \(\alpha_{1}\). With that, the chords \(bb_{1}\) and \(cc_{1}\) coalesce into the chord of contact \(\alpha\alpha_{1}\), which we will denote by \(\mathfrak{S}_{1}\); its midpoint, or the corresponding pole \(P\), we will denote by \(P_{1}\). The equal segments \(a\alpha = a_{1}\alpha_{1}\) cut off on \(J\) and \(J_{1}\) are to be called simply \Sp{equal parallel tangents}; but since their directions, from \(\alpha\) to \(a\) and from \(\alpha_{1}\) to \(a_{1}\), are exactly opposite, they are to be called \Sp{in unlike position}. With this in mind, the last proposition yields the following one:

``\Sp{An arbitrary curve of the third degree, \(C^{3}\), has in general 18 pairs of equal parallel tangents, \(\alpha a\) and \(\alpha_{1}a_{1}\), but in unlike position, and the midpoints, \(P_{1}\), of the 18 chords of contact \(\mathfrak{S}_{1}\) (\(= \alpha\alpha_{1}\)) lie on that conic section \(E^{2}\) (described more precisely above).}''

``\Sp{Of the 36 common tangents of the curve \(J^{6}\)} \NFolio{S2}{537}\Sp{and the curve \(S_{1}^{6}\) above (II.), 12 fall on the line \(G_{\infty}\), 6 others are those 6 special chords \(S_{0}\) (II, 1.), and the remaining 18 consist of 9 pairs of corresponding lines \(J\) and \(J_{1}\).}'' Since the latter (as tangents to \(S_{1}^{6}\)) are also 9 pairs of parallel and projectively equal chords \(S_{1}\), or, to distinguish them, \(S_{1}\) and \(S_{1}^{1}\), we have \(J = S_{1} = abc\), \(J_{1} = S_{1}^{1} = a_{1}b_{1}c_{1}\) and \(ab = bc = a_{1}b_{1} = b_{1}c_{1}\), provided \(b\) and \(b_{1}\) are the middle points and hence the midpoints of the chords \(S_{1}\) and \(S_{1}^{1}\). If the corresponding pole \(P\), or the midpoint of the line \(bb_{1}\), is denoted by \(P^{1}\), we have the following further proposition:

``\Sp{In the arbitrary curve \(C^{3}\) there are altogether 9 pairs of equal parallel chords \(S_{1}\) and \(S_{1}^{1}\), and the 9 midpoints \(P^{1}\) of the lines \(bb_{1}\) joining their midpoints \(b\) and \(b_{1}\) lie on the conic section \(E^{2}\) so often mentioned.}''

As for the 42 common points of the curves \(J^{6}\) and \(C^{3}\), we may note that if \(a\) is such a point and \(J\) the corresponding tangent to \(J^{6}\), and we consider the corresponding pair of lines \(J\) and \(J_{1}\) together with its pole \(P\) (which lies on \(E^{2}\)), \Sp{then the tangents at the points \(P\) and \(a_{1}\) to the respective curves \(E^{2}\) and \(C^{3}\) are always parallel.} This gives the following proposition:

``\Sp{Suppose we turn the given curve \(C^{3}\) in its plane about the center, \(E\), of the conic section \(E^{2}\) through \(180^{0}\) and denote it in its new position by \(C_{1}^{3}\). Suppose further that we take a conic section \(E_{1}^{2}\) similar to \(E^{2}\) and similarly situated, with twice its dimensions and with its center \(E_{1}\) on the curve \(C_{1}^{3}\), and move this conic section \(E_{1}^{2}\) so that, as its center \(E_{1}\) traces the whole curve \(C_{1}^{3}\), it stays similarly situated to \(E^{2}\), or, in other words, its axes always remain parallel to themselves. Then the given curve \(C^{3}\) is in general touched 42 times by the conic section \(E_{1}^{2}\) as it moves in this way.}''

IV. In what precedes we came across, in passing, certain individual chords \(S_{0}\), \(\mathfrak{S}_{0}\), and \(\mathfrak{S}_{1}\) for which the tangents to the base \(C^{3}\) at their endpoints were parallel, namely \(6S_{0}\) (II, 1.), \(24\mathfrak{S}_{0}\) (II, 3.), and \(18\mathfrak{S}_{1}\) (III.). If we take this property by itself and denote by \(\mathfrak{S}\) every chord that joins the points of contact, \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), of any two parallel tangents, \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\), of the base \(C^{3}\), we find the following results:

``\Sp{All the chords \(\mathfrak{S}\) that join the points of contact of any two parallel tangents of the given base \(C^{3}\) touch a curve of the ninth class, \(\mathfrak{S}^{9}\), and of (at most) the thirty-sixth \NFolio{S2}{538}degree.}'' Further: ``\Sp{The curve \(\mathfrak{S}^{9}\) has 6 triple tangents, \(\mathfrak{S}_{3}\), which meet in pairs at the three points \(X\), \(Y\), \(Z\) mentioned above, lying on the curve \(E^{2}\) (III.). They also pass three at a time through 4 points \(q\), \(r\), \(s\), and \(t\), so that they are the 6 sides of a complete quadrangle \(rqst\). The same curve also touches the \(3A_{s}\) of \(C^{3}\), each at the center of the hyperbola that touches \(C^{3}\) in five points at its point of contact \(a_{\infty}\) (II, 2.) with that \(A_{s}\).}'' If each tangent of \(C^{3}\) parallel to one of its \(3A_{s}\) is denoted by \(\mathfrak{A}_{0}\) and its point of contact by \(\mathfrak{a}_{0}\), there are altogether \(12\mathfrak{A}_{0}\) and \(12\mathfrak{a}_{0}\). \Sp{These 12 tangents \(\mathfrak{A}_{0}\) are also special chords \(\mathfrak{S}\) and touch the curve \(\mathfrak{S}^{9}\) at the very same points \(\mathfrak{a}_{0}\).} If, further, each tangent of \(C^{3}\) parallel to one of its \(9\mathfrak{W}\) is denoted by \(\mathfrak{V}\) and its point of contact by \(\mathfrak{v}\), there are 36 points \(\mathfrak{v}\) in all, and hence also 36 chords \(\mathfrak{wv} = \mathfrak{S}\), \Sp{which have the special property of touching the curve \(\mathfrak{S}^{9}\) at the points \(\mathfrak{v}\) themselves}; moreover, the \(9\mathfrak{W}\) themselves, as special chords \(\mathfrak{S}\), also touch the curve \(\mathfrak{S}^{9}\) at the corresponding points \(\mathfrak{w}\). From this and what went before, we find the following relations of the curve \(\mathfrak{S}^{9}\) to the curves \(C^{3}\) and \(S_{1}^{6}\):

``\Sp{The curve \(\mathfrak{S}^{9}\) touches the base \(C^{3}\) at its 9 points of inflection \(\mathfrak{w}\) and at the 12 points \(\mathfrak{a}_{0}\). The 54 common tangents of the two curves consist of: 1) the 9 inflectional tangents \(\mathfrak{W}\) of \(C^{3}\), each counted three times, 2) the 12 tangents \(\mathfrak{A}_{0}\), each counted twice, and 3) the 3 asymptotes \(A_{s}\) of \(C^{3}\); which comes to 54 in all.}''

``\Sp{The 54 common tangents of the curves \(\mathfrak{S}^{9}\) and \(S_{1}^{6}\) consist of: 1) the \(9\mathfrak{W}\) and \(3A_{s}\) of the base \(C^{3}\), each counted twice, 2) the \(24\mathfrak{S}_{0}\) above (II, 3.), and 3) the \(6S_{0}\) (II, 1.); which comes to 54 in all.}''

We already know 78 of the common points of the curves \(\mathfrak{S}^{9}\) and \(C^{3}\), namely the \(9\mathfrak{w}\) and \(12\mathfrak{a}_{0}\), counted twice, and the \(36\mathfrak{v}\). Now provided the degree of the curve \(\mathfrak{S}^{9}\) is not less than 36 (which, however, I have not yet proved satisfactorily), there are 30 points still missing. Each is the third intersection of a chord \(\mathfrak{aa}_{1}\) (\(= \mathfrak{S}\)) with the base \(C^{3}\) and at the same time the point of contact of this chord with the curve \(\mathfrak{S}^{9}\). From the position of those 78 points we conclude \Sp{that curves of the tenth degree can pass through these 30 points.}

``\Sp{The point of contact, say \(\mathfrak{s}\), of any chord \(\mathfrak{aa}_{1} = \mathfrak{S}\) with its locus curve \(\mathfrak{S}^{9}\) is found simply from the fact that it lies on a straight line with the two centers of curvature, say \(m\) and \(m_{1}\), of the base \(C^{3}\) at the endpoints \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\) of the chord,} \NFolio{S2}{539}\Sp{so that the line \(mm_{1}\) always cuts the chord \(\mathfrak{aa}_{1}\) at the required point of contact \(\mathfrak{s}\).}'' From this we conclude, among other things:

``\Sp{That in an arbitrary curve of the third degree \(C^{3}\) there are in general 36 pairs of equal parallel radii of curvature in like position.}''

If we denote the midpoint of each chord \(\mathfrak{aa}_{1} = \mathfrak{S}\) by \(\mathfrak{M}\), it follows further:

``\Sp{The locus of the midpoints \(\mathfrak{M}\) of all the chords \(\mathfrak{S}\) joining the points of contact of parallel tangents of the given base \(C^{3}\) is a curve of the twelfth degree, \(\mathfrak{M}^{12}\), and of the ninety-sixth class. It touches the base \(C^{3}\) at its 9 points of inflection \(\mathfrak{w}\), cuts it at the 6 points \(P_{0}\), and has the base's three infinitely distant points \(a_{\infty}\) as quadruple points; this gives the full number of common points of the two curves, namely 36.}'' The 3 times 4 asymptotes of the curve \(\mathfrak{M}^{12}\), which are parallel respectively to the \(3A_{s}\) of \(C^{3}\), lie halfway between each \(A_{s}\) and each of the 4 tangents \(\mathfrak{A}_{0}\) parallel to it.

``\Sp{The curve \(\mathfrak{M}^{12}\) cuts the curve \(E^{2}\) at the same 6 points \(P_{0}\) and also at the 18 points \(P_{1}\) (III.).}''

If the midpoint \(\mathfrak{M}\) of any chord \(\mathfrak{aa}_{1} = \mathfrak{S}\) is taken as the pole \(P\), its inner polar \(J^{2}\) touches the base \(C^{3}\) at the endpoints \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\) of the chord. For no other pole can \(J^{2}\) and \(C^{3}\) touch. That is, they cannot touch at just one point or only once: as soon as they have simple contact at any point \(\mathfrak{a}\), they must also touch at another point \(\mathfrak{a}_{1}\), and then the corresponding tangents at the points of contact, \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\), are parallel, and the chord of contact \(\mathfrak{aa}_{1}\) passes through the pole \(P\) in each case and is bisected by it. Thus:

``\Sp{The locus of the pole whose inner polar \(J^{2}\) is to touch the base \(C^{3}\) is the very same curve of the twelfth degree \(\mathfrak{M}^{12}\) mentioned above; the curves \(J^{2}\) and \(C^{3}\) then touch at two points at once, and the two corresponding tangents at the points of contact are always parallel.}'' It follows further:

``\Sp{That in the given base \(C^{3}\) there cannot be two chords \(\mathfrak{S}\) that bisect each other; and hence the curve \(\mathfrak{M}^{12}\) cannot have any other multiple point apart from those three quadruple points \(a_{\infty}\).}''

\Head{\SecKey{II38-s16}§ 16.}
The propositions and properties set out above (\Go{en-II38-s15}{§ 15}) for the general curve of the third degree undergo more or less considerable \NFolio{S2}{540}changes if the curve is of a special kind. The most important special cases are, broadly, the following:

I. When the curve \(C^{3}\) has a double point; here we must also take into account the three kinds of double point (\Go{en-II38-s11}{§ 11}).

II. When the curve has two double points or breaks up into a conic section and a straight line.

III. When the curve has three double points or breaks up into three straight lines.

Although these cases lead to several special propositions that are not without interest, I must nevertheless leave a closer discussion of them aside here.

\Head{\SecKey{II38-s17}§ 17.}
Now if the given base is a general curve of the fourth degree, \(C^{4}\), and hence the inner polar of every pole is a curve of the third degree, \(J^{3}\), the only ways the latter can break up are into a curve of the second degree and a straight line, or into three straight lines. And this can happen only if, of the 6 chords \(S\), or \(aa_{1}\), \(bb_{1}\), \(cc_{1}\), \(dd_{1}\), \(ee_{1}\), and \(ff_{1}\), passing through the pole \(P\) in each case, two coincide and form a double chord \(S_{2}\). For then no \Sp{proper} curve \(J^{3}\) can pass through the two pairs of endpoints on \(S_{2}\), say \(a\) and \(a_{1}\), \(b\) and \(b_{1}\), so it must break up, and \(S_{2}\) itself must be one of its components. The other component then passes through the 8 endpoints of the 4 remaining chords \(S\) and is in general a conic section \(J^{2}\) with the pole \(P\) as its center. In special cases, however, this conic section can itself break up into two straight lines, and it can do so in two ways. Namely, 1) as soon as a pair among the remaining 4 chords also coincide, the third pair necessarily coincides as well, so that \(J^{3}\) then consists of three double chords \(S_{2}\); or 2) it may happen that four endpoints of the other 4 chords \(cc_{1}\), \(dd_{1}\), \(ee_{1}\), and \(ff_{1}\), one from each chord, say \(c\), \(d\), \(e\), and \(f\), lie on a straight line \(J\). Then the other four, \(c_{1}\), \(d_{1}\), \(e_{1}\), and \(f_{1}\), necessarily lie on another straight line \(J_{1}\), so that \(J^{3}\) then consists of three straight lines \(S_{2}\), \(J\), and \(J_{1}\), the last two of which are parallel and equally distant from the pole \(P\). Thus the inner polar \(J^{3}\) can be made up:

\(A\). Of \(J^{2}+S_{2}\), that is, of a conic section \(J^{2}\) and a straight line or double chord \(S_{2}\) through its center \(P\).

\(B\). \(a\)) Of \(3S_{2}\), that is, of three double chords \(S_{2}\) through the pole \(P\); or

\(b\)) Of \(S_{2}+J+J_{1}\), that is, of a double chord \(S_{2}\) through the pole \(P\) and two parallel straight lines \(J\) and \(J_{1}\) equally distant from it.

\NFolio{S2}{541}Case (\(A\).) occurs most often, whereas the cases under (\(B\).) occur only for certain individual poles. Namely, in case (\(B\), \(a\)): ``\Sp{There are only 9 such poles in all, which are to be called \(P_{3}\), for which the inner polar \(J^{3}\) breaks up into three double chords \(S_{2}\),}'' \Sp{and they are also the 9 poles corresponding to the line \(G_{\infty}\) with respect to the base, that is, the common intersections of all first outer polars \(A^{3}\) with respect to \(C^{4}\) whose poles lie on the line \(G_{\infty}\).} The particular poles for which case (\(B\), \(b\)) occurs are harder to specify, as we will see further below.

The following are some of the propositions and properties concerning the locus of the pole whose inner polar breaks up into parts in the way described, the locus of all the double chords that occur, and other circumstances connected with these:

``\Sp{The locus of the pole \(P\) whose inner polar breaks up in the way described is a curve of the tenth degree, \(P^{10}\), and of the thirty-sixth class, which has as triple points the 9 special poles \(P_{3}\) mentioned above, touches the base \(C^{4}\) at its 4 infinitely distant points \(a_{\infty}\), and thus itself has the base's \(4A_{s}\) as asymptotes.}'' The other 32 common points of the two curves \(P^{10}\) and \(C^{4}\) are special poles, say \(P^{0}\), for which the corresponding double chord \(S_{2}\) becomes a tangent to the base \(C^{4}\), say \(S_{2}^{0}\), one pair of endpoints, \(b\) and \(b_{1}\), having come together at the point of contact \(P^{0}\). Thus:

``\Sp{An arbitrary curve of the fourth degree \(C^{4}\) has altogether 32 tangents \(S_{2}^{0}\) that it cuts at two points \(a\) and \(a_{1}\) equally distant from the point of contact \(P^{0}\).}''\Fn{This proposition agrees with the one Mr. Professor \Name{Hesse} first stated in vol. 36, p. 161 of \Name{Crelle}'s Journal, for the two propositions are transformed into each other by projection; or, to put it another way, both are contained in the following proposition: \NPar ``\Sp{If on each tangent to a given curve of the fourth degree \(C^{4}\) we find the fourth harmonic point \(Q\) associated with its point of contact with respect to its two intersections with the curve, its locus is a curve of the thirty-second degree, \(Q^{32}\), which touches the given curve in three points at each of its 24 points of inflection (has the inflectional tangents in common with it) and cuts it at the 56 points of contact of its 28 bitangents. This gives the full number of common points of the two curves, \(24\cdot 3+56 = 128\).}'' ``\Sp{The 32 special tangents \(S_{2}^{0}\) above are parallel to the 32 asymptotes of the} \Sp{curve \(Q^{32}\).}'' Let me take this opportunity to add the following remark. \NPar The kernel curve denoted by \(Q_{0}^{3(n-2)}\) in the preceding paper is, for the base \(C^{4}\), a certain curve of the sixth degree, \(Q_{0}^{6}\), which passes through the 24 points of inflection of the base \(C^{4}\). Now infinitely many other curves of the thirty-second degree pass through the same 128 points that the curve \(Q^{32}\) has in common with \(C^{4}\); and if a curve of lower degree \(Q^{x}\), \(x < 32\), passes through \(4x\) of those 128 points, then in the same way infinitely many curves of degree \((32-x)\), \(Q^{32-x}\), can pass through the remaining \(128-4x = 4(32-x)\) points. Thus it follows: ``\Sp{That infinitely many curves of the fourteenth degree, \(Q^{14}\), can pass through the 56 points of contact of the 28 bitangents of the base \(C^{4}\).}'' For if we take the kernel curve \(Q_{0}^{6}\) three times (or, in algebraic terms: with its equation cubed), we can count it as a curve of the eighteenth degree, \(Q_{0}^{18}\). As such it passes through the \(24\cdot 3\) or \(4\cdot 18\) points that \(Q^{32}\) and \(C^{4}\) have in common at the 24 points of inflection, and consequently infinitely many curves \(Q^{14}\) can pass through the 56 points of contact of the 28 bitangents. --- I will show in a more suitable place how many different ways such a curve \(Q^{14}\) can itself break up in turn.} ``\Sp{Curves of the eighth degree can pass through the 32 points of contact \(P^{0}\).}''

\NFolio{S2}{542}Of the 10 common points of the curve \(P^{10}\) and the line \(G_{\infty}\), we know only four so far, the \(4a_{\infty}\). Yet these points, along with their corresponding asymptotes, \(4A_{s}\), determine the remaining 6 points and the directions of their corresponding asymptotes. If for a moment we denote the 4 points \(a_{\infty}\) by \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\), and the 6 unknown points by \(x\) and \(x_{1}\), \(y\) and \(y_{1}\), \(z\) and \(z_{1}\), then each pair of the latter is always harmonic with both pairs into which the former are divided, so that, for example,
\[x\alpha x_{1}\beta \text{ and } x\gamma x_{1}\delta; \quad y\alpha y_{1}\gamma \text{ and } y\beta y_{1}\delta; \quad z\alpha z_{1}\delta \text{ and } z\beta z_{1}\gamma\]
are harmonic. Or draw through an arbitrary point the 4 lines \(A\), \(B\), \(C\), and \(D\) parallel to the 4 asymptotes \(A_{s}\), arrange them in two pairs in the three possible ways, namely \(AB\) and \(CD\), \(AC\) and \(BD\), \(AD\) and \(BC\), and construct for them three other pairs of rays \(X\) and \(X_{1}\), \(Y\) and \(Y_{1}\), \(Z\) and \(Z_{1}\) so that at the same time
\[XAX_{1}B \text{ and } XCX_{1}D; \quad YAY_{1}C \text{ and } YBY_{1}D; \quad ZAZ_{1}D \text{ and } ZBZ_{1}C\]
are harmonic. These rays \(X\), \(X_{1}\); \(Y\), \(Y_{1}\); \(Z\), \(Z_{1}\) are then parallel to the 6 unknown asymptotes of the curve \(P^{10}\) and are thus directed toward the 6 points \(x\), \(x_{1}\); \(y\), \(y_{1}\); \(z\), \(z_{1}\) that the curve has in common with \(G_{\infty}\). \Sp{Of these three pairs of points, two pairs are always real and the third imaginary, and accordingly 4 of the 6 asymptotes are real and 2 imaginary}, provided, that is, that the first 4 asymptotes \(A_{s}\) are real.

\Sp{The curve \(P^{10}\) also passes, in particular, through the midpoints of the 28 bitangents of the base \(C^{4}\).}

As for the double chords, \(S_{2}\), the curve \(P^{10}\) is indeed the locus of their midpoints, \(P\), but the chords themselves envelop a different curve, namely:

\NFolio{S2}{543}``\Sp{The locus of all the double chords \(S_{2}\) that are components of the inner polars \(J^{3}\) that break up, or that are possible at all in the given base, is a curve of the ninth class, \(S_{2}^{9}\), and of the thirty-fourth degree. It touches the base in four points at each of its 4 points \(a_{\infty}\) at infinity, and so also has the base's \(4A_{s}\) as asymptotes. But it touches each of them at another particular point as well, so that they are bitangents to it. The curve also touches the 28 bitangents of the base and has the line \(G_{\infty}\) as a sixfold tangent, touching it at the same 6 points \(x\) and \(x_{1}\), \(y\) and \(y_{1}\), \(z\) and \(z_{1}\) specified above.}'' To see this, place the pole \(P\) at one of these 6 points, say at \(x\); the corresponding double chord \(S_{2}\) then falls on the line \(G_{\infty}\) and touches the curve at the conjugate point \(x_{1}\), and conversely. The same holds for the other two pairs of points. These contacts are real or imaginary along with their respective points.

Since the base \(C^{4}\) is in general of the twelfth class, it has altogether \(12\cdot 9 = 108\) tangents in common with the curve \(S_{2}^{9}\), made up of: 1) the 32 tangents \(S_{2}^{0}\) above; 2) the 28 bitangents of the base, each counted twice; and 3) the \(4A_{s}\), each counted five times; which gives exactly \(32+28\cdot 2+4\cdot 5 = 108\) in all, as it should.

We already know 16 of the common points of the curve \(S_{2}^{9}\) and the line \(G_{\infty}\), namely the 6 points of contact \(x\), \(x_{1}\), \(y\), \(y_{1}\), \(z\), and \(z_{1}\), each counted twice, and the 4 points \(a_{\infty}\). Since the curve is of the thirty-fourth degree, there are still 18 points missing. The following consideration identifies them more precisely and brings out some other properties as well.

In general 9 double chords \(S_{2}\) pass through every given point. If the point lies on the base \(C^{4}\) itself, call it \(a\); it is then an endpoint of each of the \(9S_{2}\), \Sp{and the 9 other endpoints \(a_{1}\) corresponding to it lie on a curve of the third degree, \(a_{1}^{3}\), which touches the base in three points at the point \(a\); likewise the midpoints \(P\) of the \(9S_{2}\) lie on another curve of the third degree, \(P^{3}\), which touches the base in two points at the point \(a\).} If in particular the point \(a\) is a point of inflection of the base, \Sp{it is also a point of inflection of each of the two curves \(a_{1}^{3}\) and \(P^{3}\).} And if \(a\) is one of the 32 intersections \(P^{0}\) of the curves \(P^{10}\) and \(C^{4}\) mentioned above, \Sp{then the curve \(a_{1}^{3}\) touches the base in four points there, and the curve \(P^{3}\) in three, so that these two curves also touch each other in three points there.}

Although 9 double chords pass through every point, they are \NFolio{S2}{544}parallel only in threes, so that there are just \(3S_{2}\) in each given direction. In other words: through each point \(Q\) on the line \(G_{\infty}\) there pass only 3 double chords \(S_{2}\) (not themselves at infinity), since the other 6 fall on the line \(G_{\infty}\) itself. The midpoints, \(P\), of each set of three parallel double chords necessarily lie on a diameter, \(D\), of the base \(C^{4}\) (\Go{en-II38-s15}{§ 15}, I.) or, what is the same thing, on the third outer polar, \(D\), of the point \(Q\) with respect to the base, and the three chords \(S_{2}\) have the \Sp{conjugate direction} of the diameter \(D\). Now consider the first outer polar \(A^{3}\) of the same point \(Q\) with respect to the base. As already noted, it passes through those 9 poles \(P_{3}\) that are triple points of the curve \(P^{10}\), and so it can cut that curve at only three further points \(P\), which (by virtue of the position of the \(9P_{3}\)) must all lie on a straight line. But this line is precisely the diameter \(D\) just mentioned, and the three intersections \(P\) are precisely the midpoints of those \(3S_{2}\) directed toward \(Q\). Thus:

``\Sp{If we take the first and third outer polars of any point \(Q\) on the line \(G_{\infty}\) with respect to the base \(C^{4}\), \(A^{3}\) and \(D\), they intersect at the 3 poles \(P\) whose 3 corresponding double chords \(S_{2}\) are directed toward that same point \(Q\), or have the direction conjugate to the diameter \(D\).}'' And: ``\Sp{As the point \(Q\) moves along the line \(G_{\infty}\), the locus of the 3 intersections \(P\) of its first and third outer polars is the same curve of the tenth degree \(P^{10}\) that contains all poles whose inner polars \(J^{3}\) break up.}'' All the polars \(A^{3}\) that occur in this motion form a pencil of curves, \(B(A^{3})\), with the 9 base points \(P_{3}\).

Now one of the polars \(A^{3}\) just mentioned may happen to touch the curve \(P^{10}\). In that case two of the 3 intersections \(P\) come together in a point of contact, say \(\mathfrak{P}_{0}\), of \(P^{10}\), \(A^{3}\), and \(D\), and so the two corresponding double chords \(S_{2}\) also come together in one, say \(\mathfrak{S}_{2}^{0}\). This chord \(\mathfrak{S}_{2}^{0}\) then touches the curve \(S_{2}^{9}\) at the corresponding point \(Q\), or \(Q_{0}\) in this case, and is thus an asymptote of the curve, while \(Q_{0}\) is one of its common points with the line \(G_{\infty}\) sought above. Now since a curve \(P^{p}\) can be touched by the curves of a pencil \(B(Q^{q})\) at \(p(p+2q-3)\) points (cf. the preceding paper), the curve \(P^{10}\) would accordingly have to be touched by the pencil of polars \(B(A^{3})\) at \(10(10+2\cdot 3-3) = 130\) points \(\mathfrak{P}_{0}\). But of these 130 points, 108 are absorbed by those 9 common points \(P_{3}\), so only 22 remain free, and these still include the 4 known points \NFolio{S2}{545}\(a_{\infty}\). Thus there are only 18 admissible points of contact \(\mathfrak{P}_{0}\), and so to these 18 points \(\mathfrak{P}_{0}\) correspond the required 18 points \(Q_{0}\) on the line \(G_{\infty}\), as well as the corresponding 18 asymptotes \(\mathfrak{S}_{2}^{0}\) of the curve \(S_{2}^{9}\). That is: \Sp{The 18 common points \(Q_{0}\) of the curve \(S_{2}^{9}\) and the line \(G_{\infty}\) still missing above have the property, or are determined by the fact, that the first and third polars of each with respect to the base touch each other at a point \(\mathfrak{P}_{0}\), and that the asymptote \(\mathfrak{S}_{2}^{0}\) corresponding to the former point also passes through the latter.} The 4 points \(a_{\infty}\), incidentally, have this same property, but with the difference that each is both \(Q_{0}\) and \(\mathfrak{P}_{0}\), that is, the first and third polars of each touch the curve \(P^{10}\) at the point itself. Its third polar is just the corresponding asymptote \(A_{s}\) of the base, so that the 4 asymptotes of the base are also special diameters of it. As double chords the 18 asymptotes \(\mathfrak{S}_{2}^{0}\) have the special property \Sp{that the pairs of tangents \(A\) and \(A_{1}\), \(B\) and \(B_{1}\) drawn to the base \(C^{4}\) at their endpoints \(a\) and \(a_{1}\), \(b\) and \(b_{1}\) meet on the corresponding diameter \(D\), so that this diameter is a diagonal of the complete quadrilateral \(AA_{1}BB_{1}\), whose two other diagonals are parallel to \(\mathfrak{S}_{2}^{0}\).}

Each diameter \(D\) cuts the curve \(P^{10}\) not only at those 3 points \(P\) that also lie on the corresponding polar \(A^{3}\) but at 7 other points \(P\). The former differ essentially from the latter in that their corresponding double chords \(S_{2}\) have the direction conjugate to the diameter, whereas the double chords corresponding to the other 7 are each conjugate to a different diameter. Thus: ``\Sp{Of the 10 poles \(P\) lying on any given diameter \(D\), 3 belong specifically to it in that their corresponding double chords have the direction conjugate to the diameter, or are directed toward its pole \(Q\) on \(G_{\infty}\).}''

For the diameters as a whole we have the following proposition:

``\Sp{All the diameters, \(D\), of the given base \(C^{4}\) envelop a certain curve of the third class, \(D^{3}\), and of the fourth degree, which has three cusps, \(\mathfrak{r}\), and a bitangent, \(D_{2}\). In particular, this curve touches each of the 4 asymptotes \(A_{s}\) of the base (as special diameters) at the point that is the center of gravity of its 3 intersections with the 3 other asymptotes.}'' \Sp{The curve \(D^{3}\) is also called the third polar of the line \(G_{\infty}\) with respect to the base \(C^{4}\) (cf. the preceding paper).}

\NFolio{S2}{546}Thus in general three diameters of \(C^{4}\) pass through any arbitrary point \(R\) in the plane, and hence three parallel diameters, say \(D_{q}\), pass through every point \(Q\) on \(G_{\infty}\). They have the conjugate direction of the diameter \(D\) corresponding to the point \(Q\) (its third polar); but the directions conjugate to the three diameters \(D_{q}\) differ from one another and, in general, from the direction of the diameter \(D\) as well. Namely:

``\Sp{The base \(C^{4}\) has only three pairs of conjugate diameters in all, that is, diameters such that each has the conjugate direction of the other. They are directed respectively toward the above pairs of points \(x\) and \(x_{1}\), \(y\) and \(y_{1}\), \(z\) and \(z_{1}\) on the line \(G_{\infty}\) and are thus parallel to the pairs of rays \(X\) and \(X_{1}\), \(Y\) and \(Y_{1}\), \(Z\) and \(Z_{1}\) constructed there.}'' If the point \(Q\) is placed at one of the 6 points, say at \(x\), the corresponding diameter \(D\) passes through the conjugate point \(x_{1}\), and conversely. Moreover, \(x_{1}\) is itself one of the three points \(P\) that belong specifically to the diameter \(D\), or at which it is cut by the corresponding polar \(A^{3}\).

\Sp{The 4 asymptotes \(A_{s}\) are those special diameters to which their own direction is conjugate.}

\Sp{The bitangent \(D_{2}\) of the curve \(D^{3}\) is in a sense a double diameter, that is, one to which two different directions are conjugate, so that it also has two different corresponding poles on the line \(G_{\infty}\), say \(Q_{2}\) and \(Q_{2}^{1}\), lying in those two directions. Two sets of 3 poles \(P\) must likewise belong specifically to it, and the corresponding double chords \(S_{2}\) must have the conjugate directions in threes and so be parallel in each group, or directed toward the points \(Q_{2}\) and \(Q_{2}^{1}\).}

\Sp{The conjugate directions of the three diameters passing through any given point \(R\) are always determined by the asymptotes of the two first polars \(A^{3}\) and \(J^{3}\) of that same point, and conversely.}

Each pole \(P\) (lying on \(P^{10}\)) in general belongs specifically to \Sp{only one} of the three diameters passing through it, namely the one to which the corresponding double chord \(S_{2}\) is conjugate. Only the 9 special poles \(P_{3}\) each belong to all three diameters at once, since each also has three corresponding double chords, conjugate respectively to the diameters.

``\Sp{At each of the 9 poles \(P_{3}\), the three diameters through that pole touch the three branches of the curve \(P^{10}\) passing through it.}''

\NFolio{S2}{547}If the pole \(P_{x}(= P)\) is in particular one of the 40 common points of the curves \(P^{10}\) and \(D^{3}\), then two of the three diameters through it coincide, namely with the tangent to the curve \(D^{3}\) at the pole \(P_{x}\), which is to be called \(D_{t}\). The other diameter touches \(D^{3}\) at another point, say \(R_{0}\), and is to be called \(D_{r}\). There are now two possible cases: either the pole \(P_{x}\)

1) belongs specifically to the diameter \(D_{t}\), or

2) to the diameter \(D_{r}\);

\noindent and the following interesting circumstances depend on which is the case:

I. ``\Sp{If the pole \(P_{x}\) belongs to the diameter \(D_{t}\), its inner polar \(J^{3}\) consists of \(J^{2}+S_{2}\), and the double chord \(S_{2}\) is also an asymptote of the conic section \(J^{2}\);}'' and

II. ``\Sp{If the pole \(P_{x}\) belongs to the diameter \(D_{r}\), its inner polar consists of \(S_{2}+J+J_{1}\), where the lines \(J\) and \(J_{1}\) are parallel and equally distant from the pole.}''

This raises the question:

``\Sp{How many of the 40 poles \(P_{x}\) belong to diameters \(D_{t}\), and how many belong to diameters \(D_{r}\)? Or how many inner polars that break up into \(J^{2}+S_{2}\) have \(S_{2}\) as an asymptote of \(J^{2}\), and how many break up into three straight lines \(S_{2}+J+J_{1}\)?}''

For the time being, I do not yet know how to answer this question with certainty, and so I leave it to the kind reader.

I will add the following about the curve \(D^{3}\):

``\Sp{The curve \(D^{3}\) is the locus of the pole \(R_{0}\) whose outer polar \(A^{3}\) touches the line \(G_{\infty}\); and the third polar of the point of contact, \(Q\), is precisely the diameter \(D\) that touches the curve \(D^{3}\) at that pole \(R_{0}\).}'' Now since the inner polar \(J^{3}\) of the same pole \(R_{0}\) always has the same three points in common with the line \(G_{\infty}\) as the outer polar \(A^{3}\) (\Go{en-II38-s13}{§ 13}, II.), it too must touch the line \(G_{\infty}\) at \(Q\). But by what we saw earlier (\Go{en-II38-s11}{§ 11}), this contact is possible only if \(Q\) is a double point of the curve \(J^{3}\). So we can also say:

``\Sp{The locus of the pole \(R_{0}\) whose inner polar \(J^{3}\) has just one double point \(Q\) (or, in particular, three double points)}\Fn{If the polar \(J^{3}\) is to have two double points (or three as well), then it must consist of \(J^{2}+S_{2}\), so the locus of its pole must be the curve \(P^{10}\). The double points are then the intersections of \(J^{2}\) and \(S_{2}\), say \(\mathfrak{Q}\) and \(\mathfrak{Q}_{1}\). Here we may ask: ``\Sp{On what curve, \(\mathfrak{Q}^{n}\), do all these double points lie? Is the degree exponent, \(n\), perhaps equal to the number of poles \(P_{x}\) that belong to diameters \(D_{t}\)? And for these poles are the corresponding} \Sp{double chords \(S_{2}\) also asymptotes of the curve \(\mathfrak{Q}^{n}\)?}'' This unknown curve \(\mathfrak{Q}^{n}\), incidentally, also has the 9 poles \(P_{3}\) as triple points, like the curve \(P^{10}\). The locus of the double points of all the inner polars \(J^{3}\) taken together therefore consists of \(\mathfrak{Q}^{n}+G_{\infty}\).} \Sp{is the curve \(D^{3}\), and the locus of the double point \NFolio{S2}{548}is the line \(G_{\infty}\).}'' For the poles \(P_{x}(= R_{0})\) whose inner polars consist of \(S_{2}+J+J_{1}\) and so have three double points, only one of these (the intersection of \(J\) and \(J_{1}\)) lies on the line \(G_{\infty}\); for the poles \(P_{x}\) whose inner polars consist of \(J^{2}+S_{2}\), the two double points come together in one, which is to be regarded as a cusp and lies on \(G_{\infty}\).

``\Sp{If in particular the pole \(R_{0}\) lies at one of the three cusps \(\mathfrak{r}\) of the curve \(D^{3}\), then the corresponding point \(Q\) is both a point of inflection of its polar \(A^{3}\) and a cusp of its polar \(J^{3}\), and the line \(G_{\infty}\) is, respectively, the corresponding inflectional tangent and cuspidal tangent.}''

If a pole \(R\) lies on the double diameter (bitangent of \(D^{3}\)) \(D_{2}\), then both its polars \(A^{3}\) and \(J^{3}\) pass through the two points \(Q_{2}\) and \(Q_{2}^{1}\) on \(G_{\infty}\) corresponding to \(D_{2}\). Thus as \(R\) moves along \(D_{2}\), two pairs of asymptotes of the polars \(A^{3}\) and \(J^{3}\) remain parallel to themselves, that is, they are always directed toward those points \(Q_{2}\) and \(Q_{2}^{1}\).

\Head{\SecKey{II38-s18}§ 18.}
If the base \(C^{4}\) has a special form---if, for example, it has double points or cusps, or if it consists of parts, namely
\[\text{1) } C^{3}+C^{1}; \quad \text{2) } C^{2}+C_{1}^{2}; \quad \text{3) } C^{2}+2C^{1}; \quad \text{4) } 4C^{1},\]
then the preceding propositions and properties (\Go{en-II38-s17}{§ 17}) change accordingly, and new propositions arise as well. A detailed discussion of all these cases would take us too far here, so I will be content to indicate just a few things briefly.

I. If the base consists of \(C^{2}+C_{1}^{2}\), that is, of any two given curves of the second degree, it has 4 double points, namely the points of intersection \(q\), \(r\), \(s\), \(t\) of \(C^{2}+C_{1}^{2}\). The first and principal change is:

``\Sp{In this case the curve \(P^{10}\) breaks up into two parts \(P^{8}+P^{2}\), and likewise the curve \(S_{2}^{9}\) breaks up into two parts \(S_{2}^{6}+S_{2}^{3}\).}''

For the double chord \(S_{2}\) can now be of two kinds. If \(a\), \(b\) are its points of intersection with \(C^{2}\) and \(a_{1}\), \(b_{1}\) its intersections with \(C_{1}^{2}\), then either

\(A\). The chords \(ab\) and \(a_{1}b_{1}\) have the same midpoint \(P\), in which case the alternate chords are equal in pairs, \(aa_{1} = bb_{1}\), \(ab_{1} = ba_{1}\); or

\NFolio{S2}{549}\(B\). The chords \(ab\) and \(a_{1}b_{1}\) are equal, and one pair of alternate chords, \(aa_{1}\) and \(bb_{1}\) or \(ab_{1}\) and \(ba_{1}\), has the same midpoint \(P\), while the other pair is equal.

The two locus curves break up according to these two kinds of double chord into the parts just named, which, as we will see, stand to some extent on their own.

1. ``\Sp{In case (\(A\).) the locus of the pole \(P\) is a definite conic section \(P^{2}\), and the locus of the double chord \(S_{2}\) is a definite curve of the third class \(S_{2}^{3}\) and of the fourth degree, which has the line \(G_{\infty}\) as a bitangent (and has three cusps \(\mathfrak{r}\)).}'' Put another way: ``\Sp{The locus of the transversal \(S_{2}\) that cuts chords \(ab\), \(a_{1}b_{1}\) with the same midpoint \(P\) in the two given conic sections \(C^{2}\), \(C_{1}^{2}\) is a curve of the third class \(S_{2}^{3}\) and of the fourth degree, and the locus of the midpoint \(P\) is a curve of the second degree \(P^{2}\).}'' Draw any two parallel diameters, say \(\alpha\) and \(\alpha_{1}\), in the given conic sections \(C^{2}\) and \(C_{1}^{2}\), and then draw their conjugate diameters \(\beta\) and \(\beta_{1}\): \Sp{the latter always meet at one of the poles \(P\), and the straight line drawn through this pole parallel to the diameters \(\alpha\) and \(\alpha_{1}\) is its corresponding double chord \(S_{2}\).} In the special case where the diameters \(\beta\) and \(\beta_{1}\) also become parallel, \Sp{\(\alpha\), \(\alpha_{1}\) are then parallel to one asymptote of the curve \(P^{2}\) and \(\beta\), \(\beta_{1}\) to the other.} If through an arbitrary point we draw three pairs of straight lines \(A\) and \(B\), \(A_{1}\) and \(B_{1}\), \(X\) and \(X_{1}\) parallel respectively to the asymptotes of the three conic sections \(C^{2}\), \(C_{1}^{2}\), \(P^{2}\), then
\[AXBX_{1} \text{ and } A_{1}XB_{1}X_{1}\]
are both harmonic; and if \(\alpha\) and \(\beta\), \(\alpha_{1}\) and \(\beta_{1}\), \(x\) and \(x_{1}\) are the points at infinity of the same conic sections, then \(\alpha x\beta x_{1}\) and \(\alpha_{1}x\beta_{1}x_{1}\) are both harmonic. --- \Sp{The curve \(P^{2}\) intersects each of the two given curves, say \(C^{2}\), at the 4 points \(P^{0}\) at which the corresponding tangent \(S_{2}^{0}\) (to \(C^{2}\)) is cut by the other given curve \(C_{1}^{2}\) at equal distances from the point \(P^{0}\), so that \(a_{1}P^{0} = b_{1}P^{0}\). The curve \(P^{2}\) also passes through the centers of the given curves \(C^{2}\) and \(C_{1}^{2}\), through the midpoints of the 6 sides of the complete quadrangle \(qrst\), and through the three points of intersection, say \(\mathfrak{a}\), \(\mathfrak{b}\) and \(\mathfrak{c}\), of its three pairs of opposite sides. Thus the curve \(P^{2}\) has the three straight lines joining the midpoints of opposite sides as diameters and their common intersection as its center, so that its center lies at the center of gravity of the 4 points \(q\), \(r\), \(s\), \(t\).} --- The curve \(S_{2}^{3}\) touches the line \(G_{\infty}\) at the same two points \(x\) and \(x_{1}\) at which that line is intersected by the \NFolio{S2}{550}curve \(P^{2}\). In particular it also touches the two pairs of asymptotes of the given curves \(C^{2}\) and \(C_{1}^{2}\) and those two sets of 4 tangents \(S_{2}^{0}\) to them, as well as the 6 sides of the complete quadrangle \(qrst\) and the three straight lines drawn through the vertices of the triangle \(\mathfrak{abc}\) parallel to its opposite sides.

These properties extend still further. Consider the pencil of conic sections \(B(C^{2})\) determined by \(C^{2}\) and \(C_{1}^{2}\), with the 4 base points \(q\), \(r\), \(s\) and \(t\), that is, all the conic sections that have the same four (real or imaginary) points \(q\), \(r\), \(s\), \(t\) in common with the two given ones. We can then say: ``\Sp{The curve \(P^{2}\) is also the locus of the centers of all these conic sections \(B(C^{2})\), so that every pole \(P\) is always the center of one of them, and conversely.}'' And: ``\Sp{The curve \(S_{2}^{3}\) is also the locus of the asymptotes of all these conic sections \(B(C^{2})\), so that every double chord \(S_{2}\) is also an asymptote of one of them, and conversely.}'' In each case the pole \(P\) is not only the midpoint of the chords \(ab\), \(a_{1}b_{1}\) of the two given conic sections \(C^{2}\) and \(C_{1}^{2}\), \Sp{but also the common midpoint of all the chords that the corresponding \(S_{2}\) cuts in all the conic sections \(B(C^{2})\), and whose lengths run continuously through all values from 0 to \(\infty\).} For there is always one conic section, say \(C_{2}^{2}\), that touches \(S_{2}\) at \(P\), so that its chord \(a_{2}b_{2}\) is equal to 0, and another, say \(C_{n}^{2}\), that has \(S_{2}\) as an asymptote, so that its chord becomes equal to \(\infty\); all the other (real) chords lie in between. The center of the latter conic section \(C_{n}^{2}\) is the pole \(P_{n}(= P)\) at which \(S_{2}\) intersects the curve \(P^{2}\) for the second time. If parallel diameters \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) are drawn in any direction in all the conic sections \(B(C^{2})\), their conjugate diameters \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) all meet at one of the poles \(P\), and conversely. For the conic section, say \(C_{m}^{2}\), that has the pole \(P\) in question as its center, the diameter \(\alpha_{m}\) lies on \(S_{2}\) and its conjugate \(\beta_{m}\) lies on the tangent to the curve \(P^{2}\) at the pole \(P\). Thus: ``\Sp{The diameters \(\alpha_{m}\) in all the conic sections \(B(C^{2})\) whose conjugates \(\beta_{m}\) touch the curve \(P^{2}\) are also all the asymptotes of those same conic sections, and they envelop the curve \(S_{2}^{3}\);}'' and likewise: ``\Sp{The tangents (\(S_{2}^{0}\)) to all the conic sections \(B(C^{2})\) at the points where their curve of centers \(P^{2}\) intersects them are the same asymptotes and envelop the same curve.}'' --- \Sp{In general there are two parabolas among \(B(C^{2})\). They touch the curve \(S_{2}^{3}\) at the points \(x\) and \(x_{1}\) named above, and their axes are parallel to the} \NFolio{S2}{551}\Sp{asymptotes of the curve \(P^{2}\). --- The asymptotes of each conic section of the pencil \(B(C^{2})\) are parallel to a pair of conjugate diameters of the curve \(P^{2}\), and conversely.} Etc.

Since the three pairs of opposite sides of the quadrangle \(qrst\) belong to \(B(C^{2})\) as special conic sections, the properties just given also apply, with some modification, to those pairs alone. This gives several propositions about the complete quadrangle, some of them already known.

2. ``\Sp{In case (\(B\).) the locus of the pole \(P\) is a curve of the eighth degree, \(P^{8}\), and of the twenty-second class, and the locus of the double chord \(S_{2}\) is a curve of the sixth class, \(S_{2}^{6}\), and of the eighteenth degree.}'' Or, more precisely: ``\Sp{The locus of the transversal \(S_{2}\) that cuts equal chords, \(ab = a_{1}b_{1}\), in two given conic sections \(C^{2}\) and \(C_{1}^{2}\) is a curve of the sixth class and of the eighteenth degree, and the locus of the common center of gravity \(P\) of the two chords is a curve of the eighth degree and of the twenty-second class.}'' Among the further properties of the two curves are the following.

The curve \(P^{8}\) has the 4 intersections \(q\), \(r\), \(s\), \(t\) of \(C^{2}\) and \(C_{1}^{2}\) as triple points. It also has 5 definite double points \(p\), which lie on the preceding curve \(P^{2}\) (1.) as well, so that these 5 points and the 4 intersections together take the place of the 9 poles \(P_{3}\) above (\Go{en-II38-s17}{§ 17}). The curve \(P^{8}\) also passes through the midpoints of the 6 sides of the complete quadrangle \(qrst\), and so intersects the curve \(P^{2}\) there. Together with the \(5p\) already named, these make up the full number of points the two curves have in common. The curve \(P^{8}\) also passes through the midpoints of the 4 common tangents to the given curves \(C^{2}\) and \(C_{1}^{2}\) and touches these curves at their points at infinity \(\alpha\) and \(\beta\), \(\alpha_{1}\) and \(\beta_{1}\), so that it has the two pairs of asymptotes in common with them. Its remaining 4 points in common with the line \(G_{\infty}\) consist of two pairs, \(y\) and \(y_{1}\), \(z\) and \(z_{1}\). The two pairs \(\alpha\) and \(\beta\), \(\alpha_{1}\) and \(\beta_{1}\) determine them just as above, namely by the condition that
\[\alpha y\alpha_{1}y_{1} \text{ and } \beta y\beta_{1}y_{1}; \quad \alpha z\beta_{1}z_{1} \text{ and } \alpha_{1}z\beta z_{1}\]
be harmonic. The directions of the corresponding asymptotes are likewise found by the construction above (\Go{en-II38-s17}{§ 17}).

The curve \(S_{2}^{6}\) has the line \(G_{\infty}\) as a quadruple tangent and touches it at the very 4 points \(y\), \(y_{1}\), \(z\) and \(z_{1}\) at which the curve \(P^{8}\) intersects it. In particular the curve \(S_{2}^{6}\) also touches the 6 sides of the complete quadrangle \(qrst\) and the four common tangents to the given curves \(C^{2}\) and \(C_{1}^{2}\). It touches these curves themselves in four points at each of their infinitely distant points \(\alpha\) and \(\beta\), \(\alpha_{1}\) and \NFolio{S2}{552}\(\beta_{1}\), and so has their asymptotes in common with them. Each of these asymptotes is to be counted as 4 common tangents to the curves in question, so that all 12 tangents that \(S_{2}^{6}\) has in common with \(C^{2}\) or \(C_{1}^{2}\) have now been given. Of the 18 points that the curve \(S_{2}^{6}\) has in common with the line \(G_{\infty}\), 12 have already been given, namely the 4 points of contact \(y\), \(y_{1}\), \(z\) and \(z_{1}\), counted twice, and the 4 points \(\alpha\), \(\beta\), \(\alpha_{1}\) and \(\beta_{1}\). The 6 points still missing are determined much as the 18 points \(Q_{0}\) were above (\Go{en-II38-s17}{§ 17}).

II. If the base consists of \(4C^{1}\), that is, of four arbitrary straight lines, say \(A\), \(B\), \(C\) and \(D\), they form a complete quadrilateral \(ABCD\), whose 6 vertices count as double points of the base. The changes here are greater still than before, as follows:

``\Sp{In this case the curve \(P^{10}\) consists of three conic sections \(P^{2}\) and the 4 given straight lines themselves, and the curve \(S_{2}^{9}\) consists of three distinct curves \(S_{2}^{3}\).}''

For here we must distinguish three kinds of double chord. If the points of intersection of the transversal \(S_{2}\) with the lines \(A\), \(B\), \(C\), \(D\) are denoted respectively by \(a\), \(b\), \(c\), \(d\), the following three cases are possible: either

\(\alpha\)) the chords \(ab\) and \(cd\), or

\(\beta\)) the chords \(ac\) and \(bd\), or

\(\gamma\)) the chords \(ad\) and \(bc\)

\noindent have the same midpoint \(P\). Now denote the three pairs of opposite vertices of the quadrilateral \(ABCD\), namely \(AB\) and \(CD\), \(AC\) and \(BD\), \(AD\) and \(BC\), respectively by \(e\) and \(e_{1}\), \(f\) and \(f_{1}\), \(g\) and \(g_{1}\); denote its diagonals \(ee_{1}\), \(ff_{1}\), \(gg_{1}\) by \(E\), \(F\), \(G\), their midpoints by \(e_{0}\), \(f_{0}\), \(g_{0}\), and their mutual intersections \(EF\), \(EG\), \(FG\) by \(\mathfrak{g}\), \(\mathfrak{f}\), \(\mathfrak{e}\). We can then relate the three cases to the three simple quadrilaterals contained in the complete quadrilateral \(ABCD\), and so distinguish them more precisely as follows.

\(a\). Case (\(\alpha\).) corresponds to the quadrilateral \(fgf_{1}g_{1}\), which has \(A\) and \(B\), \(C\) and \(D\) as its pairs of opposite sides and \(F\), \(G\) as its diagonals.

\(b\). Case (\(\beta\).) corresponds to the quadrilateral \(ege_{1}g_{1}\), which has \(A\) and \(C\), \(B\) and \(D\) as its pairs of opposite sides and \(E\), \(G\) as its diagonals.

\(c\). Case (\(\gamma\).) corresponds to the quadrilateral \(efe_{1}f_{1}\), which has \(A\) and \(D\), \(B\) and \(C\) as its pairs of opposite sides and \(E\), \(F\) as its diagonals.

\noindent As we can see from this correspondence, the double chord \(S_{2}\) is determined by the two simple chords between the two pairs of opposite sides of the quadrilateral in question. Accordingly the two locus curves break up into the parts named above, as follows:

``\Sp{For each of the three simple quadrilaterals \(fgf_{1}g_{1}\), \(ege_{1}g_{1}\) and \(efe_{1}f_{1}\), taken separately, the locus of the pole \(P\)} \NFolio{S2}{553}\Sp{is the very curve \(P^{2}\) on which lie the centers of the pencil of conic sections \(B(C^{2})\) circumscribed about the quadrilateral, and the locus of the corresponding double chord \(S_{2}\) is the very curve \(S_{2}^{3}\) enveloped by all the asymptotes of those conic sections. Each of the three curves \(S_{2}^{3}\) has the line \(G_{\infty}\) as a bitangent and touches it at the same points at which the corresponding curve \(P^{2}\) intersects it.}'' In general, the two curves \(P^{2}\) and \(S_{2}^{3}\) stand in just the same relation to their quadrilateral as the curves of the same names did to the quadrangle \(qrst\) above (I, 1.). There is just one point to single out here about how the three curves \(P^{2}\) are related to one another. For this purpose distinguish the \(3P^{2}\) by the intersections of the diagonals of their respective quadrilaterals, denoting them by \(P_{\mathfrak{e}}^{2}\), \(P_{\mathfrak{f}}^{2}\) and \(P_{\mathfrak{g}}^{2}\). Then (besides the fact that each of these curves passes through the midpoints of the 4 sides and through the intersection of the diagonals of its quadrilateral) the following holds:

\(a^{0}\). The curve \(P_{\mathfrak{e}}^{2}\) passes through the midpoints \(f_{0}\), \(g_{0}\) of the diagonals of the quadrilateral \(fgf_{1}g_{1}\), as well as through the intersections \(e\), \(e_{1}\) of its two pairs of opposite sides, which are also a pair of opposite vertices of the complete quadrilateral \(ABCD\). Its center lies at the midpoint of the segment \(f_{0}g_{0}\) and is the center of gravity of the four vertices \(f\), \(g\), \(f_{1}\), \(g_{1}\).

\(b^{0}\). The curve \(P_{\mathfrak{f}}^{2}\) passes through the midpoints \(e_{0}\), \(g_{0}\) of the diagonals of the quadrilateral \(ege_{1}g_{1}\) and through the intersections \(f\), \(f_{1}\) of its opposite sides. Its center lies at the midpoint of the segment \(e_{0}g_{0}\), etc.

\(c^{0}\). The curve \(P_{\mathfrak{g}}^{2}\) passes through the midpoints \(e_{0}\), \(f_{0}\) of the diagonals and through the intersections \(g\), \(g_{1}\) of the opposite sides of the quadrilateral \(efe_{1}f_{1}\). Its center lies at the midpoint of the segment \(e_{0}f_{0}\).

Thus the three curves \(P_{\mathfrak{e}}^{2}\), \(P_{\mathfrak{f}}^{2}\), \(P_{\mathfrak{g}}^{2}\) together pass through all 6 vertices of the given complete quadrilateral \(ABCD\), each through one pair of opposite vertices, \(e\) and \(e_{1}\), \(f\) and \(f_{1}\), \(g\) and \(g_{1}\). They also intersect one another in pairs at the midpoints \(g_{0}\), \(f_{0}\), \(e_{0}\) of its three diagonals and have as diameters the segments joining these three midpoints (\(g_{0}f_{0}\), \(g_{0}e_{0}\), \(f_{0}e_{0}\)). Since, as is well known, these three midpoints lie on a straight line, \Sp{the centers of the three curves also lie on that same line.} --- The three points, say \(3p\), at which any two of the three curves also intersect \Sp{must necessarily lie on the third curve as well, and they have the special property that three double chords \(S_{2}\) correspond to each of them. These 3 points \(p\) and the 6 vertices \(efge_{1}f_{1}g_{1}\) of the given quadrilateral \(ABCD\) together take the place of the 9 poles \(P_{3}\) above} (\Go{en-II38-s17}{§ 17}). Of the 11 regions into which the four lines \(A\), \(B\), \(C\), \(D\) divide the plane, \NFolio{S2}{554}in general three are completely bounded, namely two triangles and a quadrilateral. \Sp{In each of these three regions lies one of the three poles \(p\).} The same four lines, taken three at a time, form four triangles. \Sp{The vertices and the center of gravity of each of these triangles lie on a conic section together with the three poles \(p\).} Each of these four conic sections is further determined by the fact \Sp{that its tangents at the vertices of the triangle pass through the midpoints of the segments cut off on the fourth line in each case by the lines (sides) that form those vertices}. For example, for the triangle \(e_{1}f_{1}g_{1}\) formed by \(B\), \(C\), \(D\), the tangents to the corresponding conic section at the vertices \(e_{1}\), \(f_{1}\), \(g_{1}\) pass respectively through the midpoints of the segments \(fg\), \(eg\), \(ef\) on the line \(A\).

Since for each of the poles \(P\) considered above the inner polar \(J^{3}\) with respect to the simple quadrilateral in question consists of \(J^{2}+S_{2}\), we can say: ``\Sp{If a point in the plane of a given simple quadrilateral is to have the property that the 8 endpoints of the four chords \(S\) drawn through it between successive sides of the quadrilateral lie on a conic section \(J^{2}\), it must be a pole \(P\), or, in other words, its locus is the same curve \(P^{2}\) as above. And if we also draw through the same point, between each side and each of the two diagonals, the chords \(S\) that it likewise bisects, giving 8 new chords, then the 24 endpoints of all 12 simple chords \(S\) lie on a curve of the fourth degree \(J^{4}\) that has \(P\) as its center.}''

\Head{\SecKey{II38-s19}§ 19.}
I have not investigated how far the inner polars also break up for bases of higher degree, what circumstances attend this, or what properties and propositions follow. I have only made a cursory attempt with the base of the fifth degree and have also determined the locus of the double chords for every base, with the following among the results.

If the base is a general curve of the fifth degree, \(C^{5}\), the inner polar \(J^{4}\) of any pole \(P\) may possibly consist either

1) of \(J^{3}+S_{2}\),

2) of \(J^{2}+2S_{2}\),

3) of \(4S_{2}\);

\noindent or

4) of \(J^{2}+J_{1}^{2}\).

\noindent Now the first thing we find is that here the locus of the pole \(P\) cannot \NFolio{S2}{555}be a curve as in the preceding examples. Instead, only a definite number of poles correspond to the first three cases, and case (3.) in particular occurs only under special circumstances.

For example, if case (1.) is to occur, the pole \(P\) must necessarily lie on the base \(C^{5}\) itself. On the one hand, it must be not only the midpoint of the double chord \(S_{2}\) but also its fifth intersection with the base; on the other, it must be the center of the curve \(J^{3}\) that passes through it. Of the 10 corresponding chords \(S\), one lies on the tangent to the base and has both its endpoints at the point of contact, at \(P\). One of these endpoints then counts as lying on \(S_{2}\) and the other as lying on \(J^{3}\), so that the curve \(J^{3}\) also passes through the 14 endpoints of 7 other chords \(S\), and the remaining two chords lie on \(S_{2}\). Since obviously not every point on the base can have this property, it is clear that this case occurs only for certain individual poles. The number of these poles is governed by the following proposition:

``\Sp{The locus of all double chords \(S_{2}\) possible in the given base \(C^{5}\) is a curve of the forty-fifth class, \(S_{2}^{45}\), and the locus of their midpoints, \(P\), is at most a curve of the forty-fifth degree, \(P^{45}\).}''

Thus the only poles that can satisfy case (1.) are points common to the two curves \(C^{5}\) and \(P^{45}\), and so there can be at most \(5\cdot 45 = 225\) such poles. The two cases (2.) and (3.) are also included in this count, as is easy to see, and it remains to decide how far they are possible. For case (2.) requires that the pole \(P\) also be a double point of the curve \(P^{45}\), whereas case (3.) requires that the pole be a point of the base \(C^{5}\) at which the corresponding tangent touches it in four points, or else that it be a double point of the base. Thus this case does not occur at all in general.

By taking the converse and projecting, we get the following proposition:

``\Sp{If through a point of inflection \(\mathfrak{P}\) of any given curve of the third degree \(\mathfrak{J}^{3}\) we draw any 7 secants \(\mathfrak{S}\), which meet it at 14 new points, then every curve of the fifth degree \(\mathfrak{C}^{5}\) drawn through these 14 points necessarily passes through that point of inflection as well; or every \(\mathfrak{C}^{5}\) that passes through any 14 of the 15 points named always passes through the fifteenth.}'' \Sp{In each curve \(\mathfrak{C}^{5}\) there is also a secant \(\mathfrak{S}_{2}\) through \(\mathfrak{P}\) that meets the curve in two pairs of points, \(a\) and \(a_{1}\), \(b\) and \(b_{1}\),} \NFolio{S2}{556}\Sp{both of which are harmonically associated with \(\mathfrak{P}\) and the intersection, say \(\mathfrak{Q}\), of \(\mathfrak{S}_{2}\) with the harmonic \(H\)} (\Go{en-II38-s11}{§ 11}) \Sp{of \(\mathfrak{P}\) with respect to the curve \(\mathfrak{J}^{3}\); that is, both \(a\mathfrak{P}a_{1}\mathfrak{Q}\) and \(b\mathfrak{P}b_{1}\mathfrak{Q}\) are harmonic.}

Conversely, we can see that case (4.) can also occur for a general base \(C^{5}\), since we can indeed draw such a curve through the 10 endpoints of 5 arbitrary diameters of a given conic section \(J^{2}\) without its losing any of its generality. But then its inner polar corresponding to the center \(P\) of \(J^{2}\) must necessarily consist of this conic section and another conic section \(J_{1}^{2}\) concentric with it. The question to investigate, then, would be: ``\Sp{Does case (4.) also occur only for certain individual poles, or is the locus of the pole \(P\) in this case a curve, and if so, which one?}'' --- In this case it may also happen that for some pole there are five double chords \(S_{2}\) whose endpoints nevertheless lie on \(J^{2}+J_{1}^{2}\); such a pole would then be a quintuple point of the curve \(P^{45}\).

The locus of the double chords can, moreover, be given in general for any base:

``\Sp{The locus of all double chords \(S_{2}\) possible in a given general curve of degree \(m\) is a curve of class \(\frac{3}{8}m(m-1)(m-2)(m-3)\).}''

\Head{\SecKey{II38-s20}§ 20.}
Besides the property stated at the very beginning for the two polars \(A^{m-1}\) and \(J^{m-1}\) of every pole \(P\) with respect to a given base \(C^{m}\) (\Go{en-II38-s13}{§ 13}, II.), there are still other relations between the two polars to investigate, as well as the relation of the inner polar \(J^{m-1}\) to other curves connected with it. I have made only a modest attempt at this too, but it has already yielded some not altogether uninteresting results, as will be seen from what follows. I leave a fuller treatment of the subject to others.

I. If the given base is a curve of the third degree, \(C^{3}\), then three chords \(S\), or \(aa_{1}\), \(bb_{1}\) and \(cc_{1}\), pass through any pole \(P\). We will henceforth denote all 6 of their endpoints by \(a\); these 6 endpoints \(a\) lie on the polar \(J^{2}\). Each of the three chords also meets the base at a third point, respectively \(\alpha\), \(\beta\) and \(\gamma\); or, if each of these intersections is denoted by \(\alpha\), the \(3S\) meet the base at 3 further points \(\alpha\).

``\Sp{The 3 points \(\alpha\) always lie on a straight line,} \NFolio{S2}{557}\Sp{say \(R\).}'' And: ``\Sp{This line \(R\) is always a (real or ideal) common secant of the two polars \(A^{2}\) and \(J^{2}\) of the corresponding pole \(P\) with respect to the base \(C^{3}\), so that the lines \(G_{\infty}\) and \(R\) always form a pair of opposite common secants of the two polars.}'' Further: ``\Sp{The line \(R\) is always parallel to the second outer polar \(A^{1}\) of the same pole with respect to the base.}'' If the pole \(P\) lies on the base itself, in particular, \(R\) and \(A^{1}\) both coincide with the corresponding tangent.

\Sp{If the line \(R\) is to pass through any given point \(\alpha\) on the base \(C^{3}\), then the locus of its corresponding pole \(P\) is a curve of the third degree, say \(P_{\alpha}^{3}\), which has a double point at \(\alpha\) and shares with the base its three points at infinity \(a_{\infty}\), and consequently has asymptotes parallel to those of the base. And if the line \(R\) is to pass through two given points \(\alpha\) and \(\beta\) on the base, which determines both the line and its third intersection \(\gamma\) with the base, there are still 6 distinct poles \(P\) corresponding to it. They are the points at which the locus curves \(P_{\alpha}^{3}\), \(P_{\beta}^{3}\) and \(P_{\gamma}^{3}\) corresponding to the points \(\alpha\), \(\beta\) and \(\gamma\) intersect one another apart from those three points \(a_{\infty}\). They thus lie on a conic section (since the \(3a_{\infty}\) lie on \(G_{\infty}\)), and this conic section is also the first outer polar, say \(A_{r}^{2}\), of the point \(r_{\infty}\) at infinity in the direction of the line \(R\), with respect to the base.} The second polars, \(A^{1}\), of the 6 poles \(P\) are all parallel to the line \(R\). \Sp{If the line \(R\) is moved parallel to itself, the three locus curves \(P_{\alpha}^{3}\), \(P_{\beta}^{3}\) and \(P_{\gamma}^{3}\) change, and so do their 6 intersections or poles \(P\); but the conic section \(A_{r}^{2}\) on which these lie remains fixed.}

\Sp{If the polar \(J^{2}\) is to pass through a given point \(a\) on the base, then the locus of the corresponding pole \(P\) is likewise a curve of the third degree, \(P_{a}^{3}\), which touches the base at \(a\), is similar and similarly situated to it, and thus has parallel asymptotes or, equivalently, the three points \(a_{\infty}\) in common with it. And if \(J^{2}\) is to pass through two given points \(a\) and \(b\) on the base, there are still 6 distinct poles \(P\) corresponding to it, namely the points at which the locus curves \(P_{a}^{3}\) and \(P_{b}^{3}\) intersect one another apart from the \(3a_{\infty}\), and which therefore lie on a conic section. In particular, the midpoint of the segment \(ab\) is one of these 6 poles.} From this we can infer the following special proposition:

``\Sp{On a given base \(ab\) whose endpoints} \NFolio{S2}{558}\Sp{lie on a given curve of the third degree \(C^{3}\), we can in general inscribe five distinct parallelograms in the curve. The five points where the diagonals of the individual parallelograms cross lie on a conic section together with the midpoint of the common base.}'' Put another way: ``\Sp{For any chord \(ab\) in a given curve of the third degree there are in general five other chords equal and parallel to it. The midpoints of six such chords always lie on a conic section.}'' If we let the chord \(ab\) become infinitely small, or pass into a tangent, this proposition also includes the well-known theorem: ``\Sp{The tangents to a curve \(C^{3}\) are parallel in groups of 6, and the points of contact of any 6 such tangents lie on a conic section, namely the first polar \(A_{0}^{2}\) of the point at infinity in the direction of the tangents.}'' --- There are still many questions to settle here, such as the following. \Sp{Each chord \(ab\) has 6 poles \(P\), and to these correspond 6 straight lines \(R\): what property do these 6 \(R\) have?} Let \(P^{2}\) be the conic section through the \(6P\), and let \(A_{1}^{2}\) be the conic section through the midpoint of \(ab\) and the midpoints of the 5 chords that go with it. These two conic sections touch at the midpoint of \(ab\), are similar and similarly situated, and their corresponding dimensions are in the ratio \(1:2\). If we now move the chord \(ab\) parallel to itself, we get a family of conic sections \(P^{2}\), \(S(P^{2})\), and likewise a family \(S(A_{1}^{2})\): what property do these families of conic sections have? And if we give the chord \(ab\) every direction in turn, what relation do all the \(S(P^{2})\) or all the \(S(A_{1}^{2})\) have to one another? Each \(S(A_{1}^{2})\) includes the polar \(A_{0}^{2}\) mentioned above, and all the \(A_{0}^{2}\) form a pencil, \(B(A_{0}^{2})\). Etc.

II. If the base is of the fourth degree, \(C^{4}\), then in general 6 chords \(S\) pass through every pole \(P\). Their 12 endpoints \(a\) lie on the polar \(J^{3}\), which passes through the pole and has it as its center and as a point of inflection. Besides the \(2a\), each chord \(S\) meets the base at two other points \(\alpha\), so that there are 12 points \(\alpha\) in all. Each chord \(S\) also meets the curve \(J^{3}\) at a third point, say \(p\), but all 6 points \(p\) coincide at the pole \(P\).

``\Sp{The 12 points \(\alpha\) always lie on a curve of the third degree, say \(R^{3}\), which also passes through the pole \(P\), has it as a point of inflection, and shares there the inflectional tangent \(\mathfrak{W}\) with the polar \(J^{3}\), so that the two curves touch there in three points, and} \NFolio{S2}{559}\Sp{their remaining 6 common points, say \(6q\), therefore lie on a conic section \(Q^{2}\).}'' --- The two polars \(A^{3}\) and \(J^{3}\) of the same pole \(P\) have the same three points in common with the line \(G_{\infty}\), say \(3q_{\infty}\), and so their remaining 6 common points, \(q_{1}\), likewise lie on a conic section \(Q_{1}^{2}\) (\Go{en-II38-s13}{§ 13}, II.). Those three points \(q_{\infty}\) are also the points of contact of the curve \(J^{3}\) with its three asymptotes, and the line \(G_{\infty}\) is the harmonic of its point of inflection \(P\) (\Go{en-II38-s11}{§ 11}). For the curve \(R^{3}\), let \(H\) denote the harmonic of its point of inflection \(P\). It likewise passes through the three points of contact, say \(3h\), of the three tangents drawn from \(P\) to \(R^{3}\) (\Go{en-II38-s11}{§ 11}); ``\Sp{and the polar \(A^{3}\) also passes through these 3 points, so that the remaining 6 common points, \(q_{2}\), of the two curves \(R^{3}\) and \(A^{3}\) likewise lie on a conic section \(Q_{2}^{2}\).}'' This makes it clear: ``\Sp{From a projective point of view the two curves \(J^{3}\) and \(R^{3}\) stand in exactly the same relation to the polar \(A^{3}\) (and to the base \(C^{4}\) as well), so that by projection (which takes \(H\) to infinity) they can exchange their apparently different roles, or lose them altogether and take up exactly the same position relative to \(A^{3}\) and \(C^{4}\).}'' [This raises the question: \Sp{Might not the three curves that depend on each pole \(P\), namely the two polars \(A^{3}\), \(J^{3}\) and the curve \(R^{3}\), all pass through the same 6 points \(q\), lying on a conic section \(Q^{2}\)?} Or, if not: \Sp{What relation do the 3 conic sections \(Q^{2}\), \(Q_{1}^{2}\) and \(Q_{2}^{2}\) then have to one another? And what relation does the second polar \(A^{2}\) of the same pole with respect to the base (that is, the first polar with respect to \(A^{3}\)) have to them?}] The following also holds: ``\Sp{The harmonic \(H\) of the point of inflection \(P\) of the curve \(R^{3}\) is always parallel to the third polar \(A^{1}\) of the same point with respect to the base.}'' \Sp{Thus the first polar \(A_{h}^{3}\) with respect to the base corresponding to the point \(h_{\infty}\) at infinity in the direction of \(H\) always passes through the pole \(P\); conversely, for all poles \(P\) lying on this polar \(A_{h}^{3}\), the harmonics \(H\) for their corresponding curves \(R^{3}\) are all parallel, all directed toward the point \(h_{\infty}\). Or, any system of parallel lines in the plane can be taken as such harmonics \(H\), whose corresponding poles \(P\) lie on the first polar of the point taken at infinity in the direction of the lines.} [\Sp{Question: Is not the \NFolio{S2}{560}inflectional tangent \(\mathfrak{W}\) that the curves \(J^{3}\) and \(R^{3}\) share at the pole \(P\) parallel to the lines \(H\) and \(A^{1}\) given above for that pole?} And if so: \Sp{How are the distances between the three lines \(H\), \(A^{1}\) and \(\mathfrak{W}\) related? Does \(\mathfrak{W}\) perhaps lie halfway between the other two, so that the four lines \(H\mathfrak{W}A^{1}G_{\infty}\) are then harmonic?}]

``\Sp{If the pole \(P\) lies on the base \(C^{4}\) itself, then \(R^{3}\) breaks up into \(R^{2}+R\). The line \(R\) is the tangent to the base at the pole \(P\), and is thus also the inflectional tangent to the polar \(J^{3}\) there} (\Go{en-II38-s14}{§ 14}, I, 1); \Sp{and the conic section \(R^{2}\) touches the base in three points at \(P\).}'' For 5 of the 12 points \(\alpha\) above now coincide at \(P\): 2 of them count toward the contact of \(R\) with \(C^{4}\), and the other 3 toward the contact of \(R^{2}\) with \(C^{4}\). ``\Sp{If the pole \(P\) is in particular a point of inflection of the base, the conic section \(R^{2}\) also breaks up into two lines, \(\mathfrak{W}+\mathfrak{R}\), namely the corresponding inflectional tangent \(\mathfrak{W}\) to the base and some other line \(\mathfrak{R}\). Since \(R\) already lies on the tangent, in this case \(R^{3}\) must consist of the inflectional tangent \(\mathfrak{W}\) taken twice and a line \(\mathfrak{R}\) (not passing through \(P\)).}'' ``\Sp{If, further, the pole is in particular one of those 32 intersections \(P^{0}\) of the base with the curve \(P^{10}\) above} (\Go{en-II38-s17}{§ 17}), \Sp{then \(R^{3}\) again consists of the corresponding tangent \(S_{2}^{0}\) taken twice} (\Go{en-II38-s17}{§ 17}) \Sp{and of some line \(\mathfrak{R}\).}'' For 6 of the 12 points \(\alpha\) now coincide at \(P\), two others are the outer endpoints of \(S_{2}^{0}\), and the remaining four lie on the line \(\mathfrak{R}\). ``\Sp{In these two special cases the line \(\mathfrak{R}\) is parallel to the corresponding tangent \(\mathfrak{W}\) or \(S_{2}^{0}\) to the base, which is also the third polar of the pole with respect to the base.}''

``\Sp{If the pole \(P\) lies on the curve \(P^{10}\), so that the polar \(J^{3}\) consists of \(J^{2}+S_{2}\)} (\Go{en-II38-s17}{§ 17}), \Sp{then the curve \(R^{3}\) likewise breaks up into \(R^{2}+S_{2}\), so that in this case \(J^{3}\) and \(R^{3}\) have the double chord \(S_{2}\) as a common component. Further, the polar of the pole \(P\) with respect to the conic section \(R^{2}\), say \(R^{1}\), is parallel to the third polar \(A^{1}\) of the same pole with respect to the base; indeed, both \(R^{1}\) and \(A^{1}\) are parallel to the double chord \(S_{2}\).}''

III. For the base \(C^{5}\), 10 chords \(S\) pass through each pole \(P\). Their 20 endpoints \(a\) lie on the polar \(J^{4}\), which has the pole as its center. The 10 \(S\) also meet the base at \(10\cdot 3 = 30\) other points \(\alpha\) and the polar \(J^{4}\) at \(10\cdot 2 = 20\) new points \(a_{1}\); the latter are opposite points in pairs with respect to the center \(P\), just like the 20 points \(a\).

\NFolio{S2}{561}``\Sp{Infinitely many curves of the sixth degree, \(R^{6}\), can pass through the 30 points \(\alpha\).}'' Besides the \(30\alpha\), each such curve meets the \(10S\) at \(10\cdot 3 = 30\) new points \(\alpha_{1}\).

``\Sp{Each such set of 30 points \(\alpha_{1}\) lies, together with the 20 fixed points \(a_{1}\), on a curve of the fifth degree, say \(C_{1}^{5}\).}'' Thus just as many curves \(C_{1}^{5}\) pass through the 20 points \(a_{1}\) as there are curves \(R^{6}\) that can pass through the 30 points \(\alpha\). By means of the 30 points \(\alpha_{1}\) the curves determine one another, so that to each curve \(R^{6}\) through the \(30\alpha\) there corresponds a definite curve \(C_{1}^{5}\) through the \(20a_{1}\), and conversely. \Sp{The curve \(R^{6}\) stands in exactly the same relation to its corresponding curve \(C_{1}^{5}\) as to the base \(C^{5}\). The inner polars of the pole \(P\) with respect to the curves \(C^{5}\) and \(C_{1}^{5}\) are one and the same curve \(J^{4}\).} From an earlier proposition (\Go{en-II38-s14}{§ 14}. II, 2) we can infer: \Sp{A third curve of the same degree, say \(C_{0}^{5}\), always passes through the 25 common points of the two curves \(C^{5}\) and \(C_{1}^{5}\) and has the pole \(P\) as its center and thus also as a point of inflection. Moreover, if we consider the 25 alternate chords \(bb_{1}\) that pass through the pole \(P\) between the same two curves \(C^{5}\) and \(C_{1}^{5}\), each with one endpoint on one curve, the other on the other curve, and its midpoint at \(P\), then the 50 endpoints of these chords likewise lie on a curve of the fifth degree, say \(B^{5}\), that has \(P\) as its center.}

IV. For the base \(C^{6}\), 15 chords \(S\) pass through any pole \(P\). Their 30 endpoints \(a\) lie on the polar \(J^{5}\), which has the pole as its center and also as a point of inflection. The 15 \(S\) also meet the base at another \(15\cdot 4 = 60\) points \(\alpha\), and they meet the polar \(J^{5}\), apart from \(P\) itself, at \(15\cdot 2 = 30\) new points \(a_{1}\), which are opposite points in pairs with respect to the center \(P\).

``\Sp{Curves of the tenth degree \(R^{10}\) can pass through the 60 points \(\alpha\).}'' Each of these curves meets the 15 \(S\) at \(15\cdot 6 = 90\) new points \(\alpha_{1}\).

``\Sp{Each such set of 90 points \(\alpha_{1}\) lies, together with the 30 fixed points \(a_{1}\), on a curve of the ninth degree \(R_{1}^{9}\), which shares with the polar \(J^{5}\) the point of inflection \(P\) and its inflectional tangent.}'' --- [Do the curves \(R_{1}^{9}\) and \(J^{5}\) touch each other at the pole \(P\) in no more than three points? Might not the curve \(R_{1}^{9}\) break up into \(C_{1}^{6}+C^{3}\)? Or might not curves of the sixth degree, \(C_{1}^{6}\), also pass through the 30 points \(a_{1}\)? Each such \(C_{1}^{6}\) would then intersect \NFolio{S2}{562}the 15 \(S\) at 60 new points \(\alpha'\), and these \(60\alpha'\) would lie with the fixed \(60\alpha\) on a curve \(R^{10}\) that would meet the 15 \(S\) at another \(15\cdot 2 = 30\) points \(\alpha''\). These \(30\alpha''\) would then have to lie on a curve \(C^{3}\) that shares with \(J^{5}\) the point of inflection \(P\) and its inflectional tangent, or has still higher contact with it.]

V. For the base \(C^{7}\), 21 chords \(S\) pass through each pole \(P\). Their 42 endpoints \(a\) lie on the polar \(J^{6}\), which has the pole as its center. The 21 \(S\) also meet the base at \(21\cdot 5 = 105\) points \(\alpha\) and the polar at another \(21\cdot 4 = 84\) points \(a_{1}\). On each chord \(S\) the 4 points \(a_{1}\) form two pairs of opposite points with respect to the polar \(J^{6}\) and its center \(P\).

``\Sp{Curves of the fifteenth degree, \(R^{15}\), can pass through the 105 points \(\alpha\).}'' Each of these curves meets the 21 \(S\) at \(21\cdot 10 = 210\) new points \(\alpha_{1}\), and

``\Sp{Each such set of 210 points \(\alpha_{1}\) lies, together with the 84 fixed points \(a_{1}\), on a curve of the fourteenth degree \(R_{1}^{14}\).}'' These curves and the pole have this peculiar property: ``\Sp{The inner polar, \(J_{1}^{13}\), of the pole \(P\) with respect to each curve \(R_{1}^{14}\) breaks up into two parts, one always the polar \(J^{6}\) given above, and the other a curve \(J^{7}\) that likewise has the pole as its center (and also as a point of inflection).}'' --- [Might not two curves of the seventh degree, say \(C_{1}^{7}+C_{2}^{7}\), take the place of the curve \(R_{1}^{14}\), with one of them passing through one of the two pairs of opposite points \(a_{1}\) on each chord \(S\) and the other through the other pair each time? Across all 21 chords, which pairs go together, or how many arrangements are possible? Etc.]

Properties analogous to those in the last two examples (IV) and (V) hold for the general bases \(C^{2\mu}\) and \(C^{2\nu-1}\) as well.

\Head{\SecKey{II38-s21}\HeadMark{II38-h5576}{Inner Panpolars. § 21}Inner Panpolars.\NL § 21.}
I. If a pencil of curves of degree \(m\), \(B(C^{m})\), with \(m^{2}\) base points \(p\) is given in a plane (cf. the preceding paper), then through any pole \(P\) chosen in the plane there passes, for each individual curve \(C^{m}\), a definite system of \(\frac{1}{2}m(m-1)\) chords \(S\), whose \(m(m-1)\) endpoints \(a\) lie on the corresponding inner polar \(J^{m-1}\).

``\Sp{All the inner polars that correspond to the same pole \(P\) with respect to the individual curves of the given pencil of curves \(B(C^{m})\) likewise form a pencil of curves \(B(J^{m-1})\) with \((m-1)^{2}\) base points \(q\), and have the pole as their common \NFolio{S2}{563}center; moreover, their base points \(q\) are opposite points in pairs, say \(q\) and \(q_{1}\), relative to the center \(P\), so that all the polars have \(\frac{1}{2}(m-1)^{2}\) chords \(qq_{1}\) in common.}'' When \(m-1\), and hence also \((m-1)^{2}\), is odd, the unpaired or single point \(q\), which we may call \(q_{0}\), lies at the pole \(P\) itself, and the number of chords \(qq_{1}\) is then given by the whole-number part of the expression \(\frac{1}{2}(m-1)^{2}\).

``\Sp{All the asymptotes \(A_{s}\) of all the given curves \(B(C^{m})\) together envelop a curve of class \((2m-1)\), \(A_{s}^{2m-1}\), and degree \(4(m-1)\), which has the line \(G_{\infty}\) as a \(2(m-1)\)-fold tangent; thus in general \(2m-1\) asymptotes \(A_{s}\) pass through any given pole \(P\), whereas only one asymptote \(A_{s}\) goes toward each point \(Q\) on \(G_{\infty}\), or in each given direction, so that no two can be parallel.}''\Fn{``\Sp{If the given curves \(B(C^{m})\) are cut by any straight line \(G\), and we imagine tangents \(A\) drawn to them at the points of intersection, these tangents likewise envelop a curve of class \((2m-1)\), \(A^{2m-1}\), and degree \(4(m-1)\), which has the line \(G\) as a \(2(m-1)\)-fold tangent.}'' This proposition is taken from a paper read at the Academy of Sciences in Berlin. (Cf. the preceding paper, p. 495.)}

If we bring together the endpoints of all the systems of chords that correspond to the same pole with respect to all the given curves, we arrive at the following proposition:

``\Sp{The endpoints \(a\) of all the systems of chords \(S\) belonging to one and the same pole \(P\) with respect to all the individual curves of the given pencil of curves \(B(C^{m})\) lie together on a curve of degree \((2m-1)\), \(J^{2m-1}\). This curve has the pole \(P\) as its center, and has as its own asymptotes the \(2m-1\) asymptotes \(A_{s}\) of certain of the given curves that pass through the pole, so that it touches those curves at the infinitely distant points \(a_{\infty}\) of the respective asymptotes. It also passes through both the \(m^{2}\) base points \(p\) of the given pencil of curves and the \((m-1)^{2}\) base points \(q\) of the pencil of inner polars, \(B(J^{m-1})\), of that same pole with respect to the given pencil of curves.}'' This curve \(J^{2m-1}\) is to be called the ``\Sp{inner panpolar}'' of the pole \(P\) with respect to the given pencil of curves \(B(C^{m})\). Since it is always of \Sp{odd} degree, \(2m-1\), it always passes through its own center \(P\) and has it at the same time as a point of inflection.

Among the infinitely many chords \(S\) of all the given curves that pass through the pole \(P\) in each case, there are always \NFolio{S2}{564}some special chords that touch the corresponding curve at one of their endpoints instead of cutting it there. Let each such tangent chord be denoted by \(S_{0}\) and its endpoints by \(a\) and \(a_{0}\), with \(a_{0}\) denoting the point of contact just mentioned. (In a special case both endpoints can be points of contact.) If \(S_{0}\) is in particular an asymptote \(A_{s}\) of the corresponding curve \(C^{m}\), then \(a_{0}\) can no longer be regarded as the point of contact by itself: in this case we must also think of \(a\) as lying at the infinitely distant point of contact \(a_{\infty}\) of \(A_{s}\), with \(a_{0}\) in one direction and \(a\) in the opposite direction, so that the two together make up the point of contact \(a_{\infty}\) and yet are equally far from the pole \(P\). \Sp{Thus every asymptote \(A_{s}\) of a curve \(C^{m}\) is always to be treated, for any pole \(P\) chosen on it, as a tangent chord \(S_{0}\) whose two endpoints \(a\) and \(a_{0}\) are to be thought of as united at its point of contact \(a_{\infty}\), but as lying in opposite directions.}

``\Sp{Through each pole \(P\) there pass in general \(3m(m-2)+2m-1\) tangent chords \(S_{0}\), but they are of two kinds: 1) \(2m-1\) of them are the asymptotes \(A_{s}\) already mentioned that pass through the pole \(P\) and belong to certain of the given curves (the asymptotes of the panpolar), so that their endpoints are united at the respective points of contact \(a_{\infty}\); 2) the remaining \(3m(m-2)\), on the other hand, are proper tangent chords \(S_{0}\) whose endpoints \(a\) and \(a_{0}\) are distinct and do not lie at infinity. The \(3m(m-2)\) points of contact \(a_{0}\) of the latter always lie, together with the \(m^{2}\) base points \(p\) of the given pencil of curves, on a curve of degree \(2(m-1)\), \(A_{0}^{2m-2}\), which touches the corresponding panpolar \(J^{2m-1}\) at its center \(P\).}'' \Sp{The curves \(A_{0}^{2m-2}\) and \(J^{2m-1}\) cut each other at the \(3m(m-2)\) points \(a_{0}\) and at the \(m^{2}\) points \(p\), and have two-point contact at \(P\). This accounts for exactly the full number of their common points, \(2(m-1)(2m-1)\).}

Let a tangent \(S_{0}\) touch a given curve \(C^{m}\) at the point \(a_{0}\) and also cut it at \(m-2\) points \(a\); if we denote the midpoint of each segment \(aa_{0}\) by \(\mathfrak{M}\), each tangent has \(m-2\) points \(\mathfrak{M}\), and the locus of all these points will be a curve of some degree \(x\), \(\mathfrak{M}^{x}\). It consists, however, of the \(m\) asymptotes \(A_{s}\) of the given curve \(C^{m}\) and a curve proper of degree \((x-m)\), \(\mathfrak{M}^{x-m}\), so that, if we put \(x-m = y\), we have
\[\mathfrak{M}^{x} = \mathfrak{M}^{y}+m\cdot A_{s}.\]
Thus to each curve \(C^{m}\) there corresponds a locus curve \(\mathfrak{M}^{y}\).

\NFolio{S2}{565}``\Sp{The family of locus curves \(S(\mathfrak{M}^{y})\) belonging to all the curves of a given pencil of curves \(B(C^{m})\) covers the whole plane in such a way that in general \(3m(m-2)\) of them pass through each pole \(P\).}'' For just as many tangent chords pass through each pole, apart from the \(2m-1\) asymptotes. In the special case where \(m = 3\), we have \(y = 15\), and: \Sp{For a given pencil of curves of degree three, \(B(C^{3})\), 9 of the associated family of locus curves \(S(\mathfrak{M}^{15})\) pass through each pole \(P\)}, as do 5 asymptotes \(A_{s}\) of certain of the given curves. [1. Determine the degree, \(y\), of the locus curve \(\mathfrak{M}^{y}\) in general. 2. Find the envelope of the \(S(\mathfrak{M}^{y})\).]

Among the infinitely many chords \(S\) of the given curves \(B(C^{m})\) that pass through any pole \(P\), there are also special chords, to be called \(\mathfrak{S}\) instead of \(S\), at whose endpoints \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\) the tangents \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\) to the corresponding curve \(\mathfrak{C}^{m}\) (instead of \(C^{m}\)) are parallel. Thus at the endpoints of the chord this curve is touched both by its inner polar \(\mathfrak{J}^{m-1}\) (instead of \(J^{m-1}\)) and by the panpolar \(J^{2m-1}\). For each pole \(P\) there are in general \((3m-1)(m-2)+\frac{1}{2}\) such special chords \(\mathfrak{S}\), or in the stricter sense only \((3m-1)(m-2)\), since the fraction \(\frac{1}{2}\) indicates the tangent to the curve \(C^{m}\) passing through \(P\), for which \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\) have come together at \(P\) and the three curves mentioned touch each other only at this \Sp{one} point \(P\). The \(2m-1\) asymptotes \(A_{s}\) passing through \(P\) likewise count as improper chords \(\mathfrak{S}\) of this kind: at their points \(a_{\infty}\) the two corresponding curves \(C^{m}\) and \(J^{m-1}\) likewise touch each other and are at the same time touched by the panpolar. In addition, at each of the \(m^{2}\) base points \(p\) the panpolar \(J^{2m-1}\) touches a curve \(C^{m}\), but not also its polar \(J^{m-1}\); and likewise at each of the \((m-1)^{2}\) points \(q\) it touches one of the polars \(B(J^{m-1})\), but not also its base \(C^{m}\). Thus:

``\Sp{Through each pole \(P\) there pass in general \((3m-1)(m-2)\) proper chords \(\mathfrak{S}\), at whose endpoints \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\) the tangents \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\) are parallel and the corresponding curve \(\mathfrak{C}^{m}\) is touched both by its inner polar \(\mathfrak{J}^{m-1}\) and by the panpolar \(J^{2m-1}\).}'' Or: ``\Sp{Among the inner polars \(B(J^{m-1})\) corresponding to each pole \(P\), there are \((3m-1)(m-2)\) polars \(\mathfrak{J}^{m-1}\) that touch their base, \(\mathfrak{C}^{m}\), at two points.}'' Or: ``\Sp{The panpolar \(J^{2m-1}\) of each pole \(P\) touches \((3m-1)(m-2)\) of the given curves \(B(C^{m})\) at two points each, \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\), which are always opposite points relative to the pole. Whenever it touches one of the given curves at a point \(\mathfrak{a}\) that neither lies on the line \(G_{\infty}\) nor is one of the \(m^{2}\)} \NFolio{S2}{566}\Sp{points \(p\), it necessarily touches that curve at another point \(\mathfrak{a}_{1}\) as well, namely at the point opposite the first relative to the pole \(P\).}'' For an individual given curve we may also note: ``\Sp{If the pole \(P\) lies on an asymptote \(A_{s}\) of a curve \(C^{m}\), its inner polar \(J^{m-1}\) touches the curve at the infinitely distant point \(a_{\infty}\) of \(A_{s}\).}''

For each individual curve \(C^{m}\), all chords \(\mathfrak{S}\) at whose endpoints \(\mathfrak{a}\) and \(\mathfrak{a}_{1}\) the tangents \(\mathfrak{A}\) and \(\mathfrak{A}_{1}\) are parallel must envelop a curve of some class \(y\), \(\mathfrak{S}^{y}\). Likewise, if we denote the midpoint of each chord \(\mathfrak{S}\) by \(\mathfrak{N}\), the locus of all the \(\mathfrak{N}\) must be a curve of some degree \(x\), \(\mathfrak{N}^{x}\). In this respect, then, the curves of the given pencil \(B(C^{m})\) have two associated families of locus curves, \(S(\mathfrak{S}^{y})\) and \(S(\mathfrak{N}^{x})\).

``\Sp{The family of locus curves \(S(\mathfrak{N}^{x})\) belonging to the given pencil of curves \(B(C^{m})\) covers the whole plane in such a way that in general \((3m-1)(m-2)\) of them pass through any pole \(P\).}'' In the special case where \(m = 3\), we have, by what was found above (\Go{en-II38-s15}{§ 15}), \(\mathfrak{S}^{y}\) and \(\mathfrak{N}^{x} = \mathfrak{S}^{9}\) and \(\mathfrak{N}^{12}\) respectively, and for the pencil of curves \(B(C^{3})\) there are 8 locus curves \(\mathfrak{N}^{12}\) through each point \(P\) of the plane. [1. Determine in general the class \(y\) and the degree \(x\) of the two locus curves. 2. Find the envelopes of \(S(\mathfrak{S}^{y})\) and \(S(\mathfrak{N}^{x})\).]

If, together with the inner panpolar, we also consider the outer panpolar \(A^{2m-1}\) (cf. the preceding paper) of the same pole with respect to the same given pencil of curves, we find the following relation between them (cf. \Go{en-II38-s13}{§ 13}, II.):

``\Sp{The two panpolars \(A^{2m-1}\) and \(J^{2m-1}\) of each pole \(P\) with respect to the given pencil of curves \(B(C^{m})\) have the same \(2m-1\) points \(a_{\infty}\) in common with the line \(G_{\infty}\), so that their asymptotes are parallel in pairs. Further, they touch each other at the pole \(P\), and their remaining common points consist of the \(m^{2}\) base points \(p\) and the \(3m(m-2)\) points of contact \(a_{0}\) of the so-called tangent chords \(S_{0}\) mentioned above. This gives exactly the full number of their common points, \((2m-1)(2m-1)\).}'' \Sp{If the pole \(P\) is taken at one of the base points \(p\) in particular, it becomes a triple point of each of the two panpolars, and the three branches of each curve that pass through it touch those of the other there in pairs.}''

II. As for the pencil of inner polars \(B(J^{m-1})\), the following points, among others, are worth noting.

\NFolio{S2}{567}Since the curves of any pencil of degree \(x\), \(B(C^{x})\), have \(3(x-1)^{2}\) double points in all, and since for any given straight line \(G\) there are \(2(x-1)\) curves among them that touch it (cf. the preceding paper), \Sp{the polars \(B(J^{m-1})\) of each pole \(P\) with respect to the given pencil of curves \(B(C^{m})\) must likewise always contain \(3(m-2)^{2}\) double points in all, and \(2(m-2)\) of these polars must touch any given straight line, in particular the line \(G_{\infty}\).}

The first thing to draw from this is that for each individual curve \(C^{m}\) there must also be poles \(P\) whose inner polars \(J^{m-1}\) have double points. In general these double points must occur in pairs, namely as opposite points relative to the pole or center \(P\) of the polar \(J^{m-1}\) in each case (\Go{en-II38-s9}{§ 9}, II.); a double point stands alone only when it lies at the center \(P\) itself or on the line \(G_{\infty}\). Any curve, say \(J_{1}^{m-1}\), that has a double point \(\mathfrak{p}_{\infty}\) on the line \(G_{\infty}\) may be said to touch that line at the point; and if the curve has a center \(P_{1}\), we may say conversely that in general it can touch the line \(G_{\infty}\) only in the sense that it has a double point on it. But since the outer polar \(A_{1}^{m-1}\) of the same pole \(P_{1}\) touches the line \(G_{\infty}\) at the very same point as the inner polar \(J_{1}^{m-1}\), it follows:

``\Sp{That the locus of a pole \(P_{1}\) whose inner polar \(J_{1}^{m-1}\) with respect to the given base \(C^{m}\) touches the line \(G_{\infty}\) and thus has an unpaired double point \(\mathfrak{p}_{\infty}\) on it is a definite curve of degree \(2(m-2)\), \(P_{1}^{2m-4}\), and class \((m-1)\), \(D^{m-1}\); namely, this curve is the \((m-1)\)st polar of the line \(G_{\infty}\) with respect to the base \(C^{m}\), or the envelope of all the diameters \(D\) of that base.}''

It is chiefly when \(m\) is odd, equal to \(2\nu-1\), and \(P\) lies on the base \(C^{m} = C^{2\nu-1}\) itself that an unpaired double point of the polar comes to lie at the center or pole \(P\), so that in this case the base is the main component of its locus. The intersections of the two curves \(P_{1}^{2m-4}\) and \(C^{m}\) are then special poles \(P\) whose polars have two unpaired double points, \(\mathfrak{p}_{\infty}\) and \(P\). The center \(P\) can also, in particular, become a point of multiplicity greater than two on the polar \(J^{m-1}\), but only as permitted by the two forms of \(m\), and only as already stated above (\Go{en-II38-s1}{§ 1}).

Besides these special cases, in which the polar has an unpaired double point, there must now also be, for the given base \(C^{m}\), \NFolio{S2}{568}poles, to be called \(P_{2}\), whose inner polars \(J_{2}^{m-1}\) have a pair (or, in special cases, several pairs) of double points, \(\mathfrak{p}_{2}\) and \(\mathfrak{p}_{2}'\), which are then always opposite points relative to the pole \(P_{2}\). The locus of all such poles must be a curve of some degree \(x\), \(P_{2}^{x}\).

Thus in general two such locus curves \(P_{1}^{2m-4}\) and \(P_{2}^{x}\) belong to the given curve \(C^{m}\). The first contains all poles \(P_{1}\) whose polars \(J_{1}^{m-1}\) have an unpaired double point on the line \(G_{\infty}\), while the other, unknown curve contains all poles \(P_{2}\) whose polars \(J_{2}^{m-1}\) have pairs of double points. The \(2(m-2)\times x\) points common to the two locus curves are special poles that have both properties at once. In the case where \(m=2\nu-1\), every inner polar whose pole lies on the base \(C^{2\nu-1}\) itself also has an unpaired double point at that pole.

In this respect, then, all the curves of a given pencil of curves \(B(C^{m})\) have in general two associated families of locus curves: a family of curves \(P_{1}^{2m-4}\), or \(S(P_{1}^{2m-4})\), and a family of curves \(P_{2}^{x}\), or \(S(P_{2}^{x})\).

Now among the pencil of polars \(B(J^{m-1})\) of each pole \(P\) with respect to the given pencil of curves \(B(C^{m})\), there are \(2(m-2)\) polars that touch the line \(G_{\infty}\), that is, \(2(m-2)\) polars \(J_{1}^{m-1}\) with unpaired double points \(\mathfrak{p}_{\infty}\) on \(G_{\infty}\). And since the pencil \(B(J^{m-1})\) contains \(3(m-2)^{2}\) double points in all, there remain
\[3(m-2)^{2}-2(m-2)=(m-2)(3m-8)\]
double points that do not lie at infinity and must therefore belong in pairs to individual polars \(J_{2}^{m-1}\). The number of these polars \(J_{2}^{m-1}\) is therefore
\[=\frac{1}{2}(m-2)(3m-8)\]
provided, that is, that any of them having several pairs of double points is counted once for each pair it contains. In the case where \(m=2\nu-1\), the number of polars \(J_{2}^{m-1}\) is
\[=2(\nu-2)(3\nu-4)+\frac{1}{2},\]
where the fraction \(\frac{1}{2}\) indicates the special polar, say \(J_{0}^{m-1}\), that has an unpaired double point at the pole \(P\) itself and belongs to the curve \(C^{2\nu-1}(=C^{m})\) passing through \(P\).

These figures also tell us how many of the locus curves just mentioned pass through the pole in each case, namely:

``\Sp{The two families of locus curves, \(S(P_{1}^{2m-4})\) and \(S(P_{2}^{x})\), belonging to the given pencil of curves \(B(C^{m})\) cover the whole plane in such a way that through any point \(P\) there pass in general}
\[2(m-2)\text{ curves }P_{1}^{2m-4}\text{ and }\frac{1}{2}(m-2)(3m-8)\text{ curves }P_{2}^{x}.\]
'' \NFolio{S2}{569}When \(m=2\nu-1\) and the last number is accordingly equal to \(2(\nu-2)(3\nu-4)+\frac{1}{2}\), there are \(2(\nu-2)(3\nu-4)\) curves \(P_{2}^{x}\) passing through \(P\), and the fraction \(\frac{1}{2}\) indicates the one among the given curves that passes through \(P\).

It will help to make things clear, and will not be without interest in its own right, to look a little more closely at the general properties we have stated in the simplest examples, where the given pencil of curves is only of degree three, four, or five.

\emph{A.} For a given pencil of curves of degree three, \(B(C^{3})\), there are no locus curves \(P_{2}^{x}\), as the expression \(2(\nu-2)(3\nu-4)\) correctly shows, since it is equal to 0 when \(\nu=2\); the fraction \(\frac{1}{2}\), on the other hand, remains and indicates the curve \(C^{3}\) passing through the pole \(P\). Each of the other locus curves \(P_{1}^{2m-4}\) is here a conic section \(P_{1}^{2}\), namely the same one already considered above (\Go{en-II38-s15}{§ 15}) and denoted by \(E^{2}\). The inner polars of each pole \(P\) with respect to the given pencil of curves \(B(C^{3})\) form a pencil of conic sections \(B(J^{2})\) with 4 base points \(q\). They have \(3(3-2)^{2}=3\) double points in all, of which \(2(3-2)=2\) lie on the line \(G_{\infty}\) and are unpaired double points of two special polars \(J_{1}^{2}\); the third, on the other hand, lies at the pole \(P\) itself and is the double point of the special polar \(J_{0}^{2}\) that corresponds to the curve \(C^{3}\) passing through \(P\). Each of the two polars \(J_{1}^{2}\) consists of two parallel lines \(J\) and \(J_{1}\), equally far from the pole \(P\), and the polar \(J_{0}^{2}\) consists of two lines (chords) \(S\) and \(S_{1}\) that meet at \(P\) (\Go{en-II38-s15}{§ 15}). \Sp{Thus the 4 base points \(q\) of the pencil of polars \(B(J^{2})\) are always the vertices of a parallelogram with the lines \(S\) and \(S_{1}\) as its diagonals and the two pairs of lines \(J\) and \(J_{1}\) as its opposite sides. The family of conic sections \(S(P_{1}^{2})\) belonging to the given pencil of curves \(B(C^{3})\) fills the whole plane twice over, so that two conic sections \(P_{1}^{2}\) pass through each point \(P\).}

\emph{B.} For a given pencil of curves \(B(C^{4})\), the associated locus curves \(P_{2}^{x}\) are of degree ten and class thirty-six (\Go{en-II38-s17}{§ 17}), so that \(P_{2}^{x}=P_{2}^{10}\); the other locus curves \(P_{1}^{2m-4}=D^{m-1}\) are of degree four, \(P_{1}^{4}\), and class three, \(D^{3}\). The inner polars corresponding to any pole \(P\) form a pencil \(B(J^{3})\) with 9 base points \(q\) and have \(3(4-2)^{2}=12\) double points in all. Of the 9 points \(q\), one, say \(q_{0}\), lies at the pole \(P\) itself, and the other 8 form 4 pairs of opposite points \(q\) and \(q_{1}\) relative to the pole, so that they are the endpoints of 4 common chords \(S\) of the polars \(B(J^{3})\). Of the 12 double points, 4 lie on the line \(G_{\infty}\) and are unpaired double points of 4 special polars \(J_{1}^{3}\); the other 8, on the other hand, are double points \(\mathfrak{p}_{2}\) and \(\mathfrak{p}_{2}'\) belonging in pairs to four special polars \NFolio{S2}{570}\(J_{2}^{3}\), and are at the same time opposite points relative to the pole \(P\). Each of the latter 4 polars \(J_{2}^{3}\) must consist of \(J^{2}+S_{2}\) (\Go{en-II38-s17}{§ 17}). The conic section \(J^{2}\) must pass through three pairs of base points \(q\) and \(q_{1}\) in each case, and the double chord \(S_{2}\) must pass through the fourth pair and so coincide with one of the 4 chords \(S\). Now since the corresponding pair of double points consists of the intersections of \(J^{2}\) and \(S_{2}\), each of the 4 double chords \(S_{2}\) (or the \(4S\)) contains both a pair of double points \(\mathfrak{p}_{2}\) and \(\mathfrak{p}_{2}'\) and a pair of base points \(q\) and \(q_{1}\) of \(B(J^{3})\), and each also passes through the ninth base point \(q_{0}\) (or pole \(P\)). \Sp{Of the two families of locus curves, \(S(P_{1}^{4})\) and \(S(P_{2}^{10})\), belonging to the given pencil of curves \(B(C^{4})\), each covers the whole plane four times over; that is, through each point \(P\) of the plane there pass both 4 curves \(P_{1}^{4}\) and 4 curves \(P_{2}^{10}\).} Each locus curve \(P_{2}^{10}\) has 9 triple points \(P_{3}\) (\Go{en-II38-s17}{§ 17}); \Sp{the locus of these points for all the locus curves \(S(P_{2}^{10})\) is a curve of degree six, \(P_{3}^{6}\), which in particular also passes through the 27 double points belonging to the given pencil of curves \(B(C^{4})\).}

\emph{C.} For the given pencil of curves \(B(C^{5})\), the polars of each pole \(P\) form a pencil \(B(J^{4})\) with 16 base points \(q\) and \(3(5-2)^{2}=27\) double points in all. Among them there are \(2(5-2)=6\) polars \(J_{1}^{4}\) that have an unpaired double point \(\mathfrak{p}_{\infty}\) on the line \(G_{\infty}\), and a further \(2(3-2)(3\cdot 3-4)=10\) polars \(J_{2}^{4}\) that have a pair of double points \(\mathfrak{p}_{2}\) and \(\mathfrak{p}_{2}'\), which are opposite points relative to the pole \(P\). Finally there is one more polar, \(J_{0}^{4}\), that has an unpaired double point at the pole \(P\) itself. Together these account for the 27 double points. Accordingly, of the locus curves \(S(P_{1}^{6})\) and \(S(P_{2}^{x})\) belonging to the given pencil of curves \(B(C^{5})\), 6 curves \(P_{1}^{6}(=D^{4})\) and 10 curves \(P_{2}^{x}\) pass through each pole \(P\).

The 16 base points \(q\) of the pencil \(B(J^{4})\) form 8 pairs of opposite points \(q\) and \(q_{1}\), or are the endpoints of 8 common chords \(S\) of this pencil. The special polar \(J_{0}^{4}\) may consist of \(J^{3}+S_{2}\) (\Go{en-II38-s19}{§ 19}), in which case it has three double points, the intersections of \(J^{3}\) and \(S_{2}\): one lies unpaired at \(P\), and the other two are a pair of opposite points. In that case the curve \(J^{3}\) also passes through 6 of the 8 pairs of base points \(q\) and \(q_{1}\), and the other two pairs lie on the double chord \(S_{2}\), so that this is also a common double chord of all the polars \(B(J^{4})\). This special polar \(J^{3}+S_{2}\) also counts as one of the 10 polars \(J_{2}^{4}\). It is also possible for one of the 10 polars \(J_{2}^{4}\) to consist of \(J^{2}\) and \(J_{1}^{2}\) (\Go{en-II38-s19}{§ 19}). In that case one of these two conic sections passes through some 4 of the pairs of base points \(q\) and \(q_{1}\) and the other through the \NFolio{S2}{571}remaining 4 pairs, and the 4 intersections of \(J^{2}\) and \(J_{1}^{2}\) are two pairs of double points \(\mathfrak{p}_{2}\) and \(\mathfrak{p}_{2}'\). Thus this special polar counts as two polars \(J_{2}^{4}\), and its corresponding locus curve \(P_{2}^{x}\) must have the pole \(P\) as a double point. --- We may ask here: \emph{a.} For the given pencil of curves \(B(C^{5})\), what is the locus of the pole for which the special polar \(J_{0}^{4}\) consists of \(J^{3}+S_{2}\)? (Of degree at most fifty.) \emph{b.} What is the locus of the pole for which one of the 10 polars \(J_{2}^{4}\) consists of \(J^{2}+J_{1}^{2}\)? Or what is the locus of the double points of all the locus curves \(S(P_{2}^{x})\)?

Among the problems raised by the general considerations above are the following:

1. \Sp{Determine the degree \(x\) of the locus curve \(P_{2}^{x}\) in general,} that is, \Sp{for every base \(C^{m}\).}

2. \Sp{Find the envelope of the family of locus curves \(S(P_{2}^{x})\) belonging to a given pencil of curves \(B(C^{m})\); and}

3. \Sp{Find the envelope of the family of locus curves \(S(P_{1}^{2m-4})=S(D^{m-1})\) belonging to the same pencil of curves \(B(C^{m})\).} Here I would note that this family of curves, in being of class \((m-1)\) and having \(2(m-2)\) of its curves pass through each point \(P\) of the plane, agrees strikingly with a pencil of curves \(B(K^{m-1})\) of the same class and with \((m-1)^{2}\) common tangents: here too, \(2(m-2)\) curves \(K^{m-1}\) pass through each point of the plane. These curves \(K^{m-1}\), however, are of degree \((m-1)(m-2)\), whereas the curves \(D^{m-1}\), which are the same as \(P_{1}^{2m-4}\), are only of degree \(2(m-2)\). The pencil \(B(K^{m-1})\) is determined by \(\frac{1}{2}m(m+1)-2\) given tangents.

\Head{\SecKey{II38-s22}§ 22.}
I. Under suitable conditions the inner panpolar can also split into parts, as the following will show.

If, in particular, the curves of the given pencil \(B(C^{m})\) include a curve, say \(C_{0}^{m}\), that has a center \(C_{0}\), and this center is taken as pole, the inner panpolar necessarily splits into the curve \(C_{0}^{m}\) and a definite curve \(J_{0}^{m-1}\), so that \(J^{2m-1}\) consists of \(C_{0}^{m}+J_{0}^{m-1}\). The curve \(J_{0}^{m-1}\) is then a common inner polar of all the given curves \(B(C^{m})\) except the curve \(C_{0}^{m}\), with which it is concentric. But such a pole \(C_{0}(=P)\) also gives rise to a special property of its corresponding outer polars, \(B(A^{m-1})\), namely: \Sp{That all these polars have parallel asymptotes, parallel in fact to the asymptotes of the common inner polar \(J_{0}^{m-1}\), because they have the same \(m-1\) points \(a_{\infty}\)} \NFolio{S2}{572}\Sp{of intersection with the line \(G_{\infty}\) as that polar.} The remaining \((m-1)(m-2)\) common points (base points) \(p\) of the pencil \(B(A^{m-1})\) must therefore lie on a curve \(A^{m-2}\) which, together with \(G_{\infty}\), makes up a curve \(A_{0}^{m-1}\) of this pencil, namely the outer polar of the special curve \(C_{0}^{m}\). If there is also another curve, say \(C_{00}^{m}\), among the given curves \(B(C^{m})\) with a center \(C_{00}\), the same properties hold for it and its center. If the pole \(P\) now moves along the line \(C_{0}C_{00}\) through both centers, at each moment it has a corresponding pencil of outer polars \(B(A^{m-1})\) with \((m-1)^{2}\) base points \(p\), \Sp{and the locus of all these points \(p\) is a curve of degree \(2(m-1)\), \(A^{2m-2}\), whose asymptotes are parallel to the asymptotes of the two common inner polars \(J_{0}^{m-1}\) and \(J_{00}^{m-1}\), or which cuts the line \(G_{\infty}\) at the same two sets of \(m-1\) points \(a_{\infty}\) as those two curves.}

On taking the converse we have the following propositions:

\emph{a.} \Sp{If there is a pole \(C_{0}(=P)\) in the plane of two given curves of degree \(m\), \(C_{1}^{m}\) and \(C_{2}^{m}\), whose inner polars with respect to these curves coincide in a single polar, \(J_{0}^{m-1}\), then all the curves of the pencil \(B(C^{m})\) determined by the two given curves have the same inner polar in common for that pole, and this pencil always contains a special curve \(C_{0}^{m}\) that has the pole \(C_{0}\) as its center.}

\emph{b.} \Sp{If a given curve of degree \(m\), \(C_{0}^{m}\), has a center \(C_{0}\), and we choose any \(\frac{1}{2}m(m+3)-1\) points \(p\) on it, then infinitely many curves of the same degree, \(B(C^{m})\), pass through these points, and one and the same inner polar \(J_{0}^{m-1}\) corresponds to all of them when that center is taken as pole.}

\emph{c.} \Sp{If two curves of degree \(m\), \(C_{0}^{m}\) and \(C_{00}^{m}\), with centers \(C_{0}\) and \(C_{00}\) are given in a plane, infinitely many other curves of the same degree pass through their \(m^{2}\) common points \(p\), forming a pencil \(B(C_{1}^{m})\). For the two centers these curves have in common the inner polars \(J_{0}^{m-1}\) and \(J_{00}^{m-1}\), respectively, but none of these curves can also have a center. If, however, the given curves are concentric, then each of the other curves also has a center, and all are concentric with the given curves.} Only for \(m=2\), or for the pencil of conic sections \(B(C^{2})\), is there an exception here.

II. For the general pencil of curves \(B(C^{m})\), there passes through each pole \(P\), for each individual curve, a definite system of \(\frac{1}{2}m(m-1)\) chords \(S\), which we may denote by \(\Sigma(S)\), so there are as many such systems as the pencil \NFolio{S2}{573}contains curves. Now since the inner panpolar of that same pole is of degree \((2m-1)\), each straight line \(G\) drawn through \(P\) contains \(m-1\) chords \(S\), which in general will belong to as many different curves or systems \(\Sigma(S)\). If we denote any curve of the pencil by \(C_{1}^{m}\), its chords by \(\Sigma(S_{1})\), and each of the \(\frac{1}{2}m(m-1)\) lines containing these chords by \(G_{1}\), then each \(G_{1}\) contains a further \(m-2\) chords \(S\), belonging to as many other curves \(C^{m}\), and the question arises: \Sp{Across all \(\frac{1}{2}m(m-1)\) lines \(G_{1}\), do the \(m-2\) other chords \(S\) on each line belong to the same \(m-2\) other curves \(C^{m}\), or do they belong in all to \(\frac{1}{2}m(m-1)\times(m-2)\) different curves \(C^{m}\)?} For example, for a given \(B(C^{3})\), each of the 3 lines \(G_{1}\) containing the 3 chords \(S_{1}\) of the curve \(C_{1}^{3}\) contains one other chord \(S'\), and the question is whether these \(3S'\) belong to one and the same curve, say \(C_{2}^{3}\), or to three different other curves \(C^{3}\). If they belonged to the same curve \(C_{2}^{3}\), then all the curves of the pencil \(B(C^{3})\) would be associated with one another in pairs. We may also ask: What relation holds among the \(\frac{1}{2}m(m-1)\) chords of each system \(\Sigma(S)\)? Or, given one of them, how are the others to be found? What relation holds between different systems of chords?

If, in particular, one of the given curves \(B(C^{m})\), say \(C_{0}^{m}\), has a center \(C_{0}\) and that center is taken as the pole \(P\), so that the panpolar becomes \(J^{2m-1}=C_{0}^{m}+J_{0}^{m-1}\), then each line \(G\) contains \(\frac{1}{2}m\) chords \(S_{0}\) of the curve \(C_{0}^{m}\), as well as \(\frac{1}{2}(m-1)\) chords \(S\) that belong individually to other curves \(C^{m}\). Here only the whole-number parts of \(\frac{1}{2}m\) and \(\frac{1}{2}(m-1)\) are to be counted. What results do we get if we apply the questions just posed to this special case?

\Head{\SecKey{II38-s23}\HeadMark{II38-h5621}{§ 23. General Remark}§ 23.\NL General Remark.}
By projection we can transform the results of the preceding investigation into other, apparently more general ones. In a few places above this has already been done in passing, and in others it has merely been mentioned. Almost throughout, we can likewise develop a counterpart series of propositions and properties by the principle of duality of figures in space, or derive it from the above by polarization with an auxiliary conic section; all of which is well enough known. I intend to report later on a further development of the subject itself, if my poor health leaves me the strength to make the effort needed to work it out.

\NFolio{S2}{574}\Head{\SecKey{II38-s24}\HeadMark{II38-h5623}{Some Remarks on Straight-Line Transversals of Algebraic Curves. § 24}Some Remarks on Straight-Line Transversals of Algebraic Curves.\NL § 24.}
The considerations above already include many propositions about straight lines that cut a given curve under specified conditions of one kind or another. In most cases we considered either the locus of the lines themselves or that of a point fixed on each line, or both loci together, and also observed other properties that depend on them. Some of the earlier cases will be treated here a little more generally, and a few more examples of the same kind will be added. I am reserving for another occasion a more comprehensive investigation of transversals of algebraic curves, from which I have drawn not only all these examples but also a large part of the considerations above.

\Head{\SecKey{II38-s25}§ 25.}
Every straight line or transversal \(S\) in the plane of a given curve of degree \(m\), \(C^{m}\), cuts it at \(m\) points \(a\) (real or imaginary). Let \(A\) be the common center of gravity of these \(m\) intersections, all taken to have equal weight. To begin with, we have the following propositions about this center of gravity (the first of which, I. \emph{a.}, is well known):

I. \emph{a.} ``\Sp{If the transversal \(S\) is moved parallel to itself, its center of gravity \(A\)} (that is, \Sp{the center of gravity of its \(m\) varying intersections \(a\)) describes a definite straight line \(D\), namely the diameter of the base \(C^{m}\) conjugate to the direction of \(S\).}''

\emph{b.} ``\Sp{If we give the transversal \(S\) all directions in succession, we get all the diameters \(D\) of the base. These include, in particular, its \(m\) asymptotes \(A_{s}\), as those special diameters that are conjugate to their own directions. Hence the center of gravity \(A\) of any transversal \(S\) parallel to an \(A_{s}\) lies at the infinitely distant point \(a_{\infty}\) of that asymptote; the center of gravity of the line \(G_{\infty}\), on the other hand, considered as a transversal, is indeterminate: it lies on every diameter, and hence in every direction. All the diameters together touch a definite curve of class \((m-1)\), \(D^{m-1}\), and degree \(2(m-2)\), \(\mathfrak{D}^{2m-4}\). In particular each \(A_{s}\) touches it at the point, say \(a_{0}\), that is the center of gravity of its \(m-1\) intersections} \NFolio{S2}{575}\Sp{with the \(m-1\) other asymptotes. This curve has in general \(\frac{1}{2}(m-2)(m-3)\) bitangents, namely diameters of the base, \(D_{2}\), to which two different conjugate directions correspond.}'' \Sp{Thus through each point \(P\) of the plane there pass in general \(m-1\) diameters \(D\) of the base, or each point \(P\) is the center of gravity \(A\) of \(m-1\) transversals \(S\) passing through it, namely those conjugate to the diameters respectively. If the point \(P\) lies on an \(A_{s}\) in particular, the asymptote is itself one of the \(m-1\) diameters, and the transversal \(S\) conjugate to it coincides with it. Since this transversal, like the others, must still have its center of gravity at \(P\), any point \(P\) on the asymptote \(A_{s}\) can be taken as the center of gravity of a transversal \(S\) lying on it. If \(P\) is moved to the infinitely distant point \(a_{\infty}\) of \(A_{s}\), the other \(m-2\) diameters \(D\) are all parallel to \(A_{s}\), their \(m-2\) conjugate transversals all coincide with \(G_{\infty}\), and the one conjugate to \(A_{s}\) lies on the asymptote, as before. Finally, if \(P\) lies in any direction on the line \(G_{\infty}\), all \(m-1\) diameters are likewise parallel in that direction and their conjugate transversals all coincide with \(G_{\infty}\).}

\emph{c.} Since the base \(C^{m}\) is of class \(m(m-1)\), it has altogether \(m(m-1)\times(m-1)\) tangents in common with the curve \(D^{m-1}\), that is, ``\Sp{The base is in general touched by \(m(m-1)(m-1)\) of its diameters;}'' these special diameters include, in particular, the \(m\) asymptotes \(A_{s}\) whose points of contact \(a_{\infty}\) lie on \(G_{\infty}\). The other \(m^{2}(m-2)\) are to be denoted by \(D_{0}\) and their points of contact with the base by \(d_{0}\).

II. \emph{a.} ``\Sp{If any transversal \(S\) is turned about a pole \(P\) lying on it, its center of gravity \(A\) describes a curve of degree \(m\), \(A^{m}\), and class \(2(m-1)\), which has the pole as an \((m-1)\)-fold point and has as its tangents there the \(m-1\) transversals of which it is the center of gravity} (I. \emph{b.}), \Sp{and whose \(m\) asymptotes \(\mathfrak{A}_{s}\) are parallel respectively to the \(m\) \(A_{s}\) of the base \(C^{m}\). Indeed, the two complete \(m\)-sides, \(m\mathfrak{A}_{s}\) and \(mA_{s}\), are similar and similarly situated, have the pole \(P\) as their center of similitude, and have homologous dimensions in the ratio \(1:m\).}'' \Sp{Thus all such curves \(A^{m}\), whatever poles \(P\) they correspond to, have congruent \(m\)-sides of asymptotes, \(m\mathfrak{A}_{s}\). If, besides the given base \(C^{m}\), we imagine any} \NFolio{S2}{576}\Sp{other curves \(C_{1}^{m}\), \(C_{2}^{m}\), \(\ldots\), that have the \(m\) \(A_{s}\) in common with it, then for each pole \(P\) one and the same curve \(A^{m}\) must correspond to all these curves, and they likewise have all their diameters \(D\) and the envelope \(D^{m-1}\) in common. Among the curves \(C_{1}^{m}\), \(\ldots\), that have the \(m\) asymptotes \(A_{s}\) in common with \(C^{m}\), there is in particular one, say \(C_{p}^{m}\), that has the pole \(P\) as an \((m-1)\)-fold point. At this point it has the \(m-1\) tangents mentioned in common with the curve \(A^{m}\), so that their respective branches touch each other there. In a word, the curves \(C_{p}^{m}\) and \(A^{m}\) are similar and similarly situated, have \(P\) as their center of similitude, and have corresponding dimensions in the ratio \(m:1\).} --- If we imagine the pole \(P\) moved to infinity in any direction, the curve \(A^{m}\) splits into the diameter \(D\) conjugate to that direction and another part that lies entirely at infinity.

\emph{b.} Since the locus curve \(A^{m}\) passes through the \(m\) points \(a_{\infty}\) of the base \(C^{m}\) at infinity, on \(G_{\infty}\) (because the asymptotes are parallel), the remaining \(m(m-1)\) common points of the two curves, say \(A_{1}\), must lie on a curve of degree \((m-1)\), \(A_{1}^{m-1}\). Or: ``\Sp{Through each pole \(P\) there pass \(m(m-1)\) special transversals \(S_{1}(=S)\) whose centers of gravity \(A_{1}\) lie on the base itself and are precisely its intersections with a curve of degree \((m-1)\), \(A_{1}^{m-1}\).}'' \Sp{If the pole \(P\) lies on the base itself, the curve \(A_{1}^{m-1}\) has \((m-1)\)-point contact with the base there. The contact becomes \(m\)-point contact if one of the \(m-1\) transversals that have \(P\) as their center of gravity coincides with the tangent to the base at \(P\), which can occur, however, only for a definite number of poles (namely \(m(m-1)^{2}\)). If we move the pole \(P\) to infinity in any direction, only \(m\) of the \(m(m-1)\) transversals \(S_{1}\) remain visible; they run parallel in that direction, and their \(m\) centers of gravity \(A_{1}\) lie on the diameter \(D\) conjugate to that direction and are its intersections with the base. The remaining \(m(m-2)\) transversals \(S_{1}\) coincide with the line \(G_{\infty}\), and their centers of gravity lie at the \(m\) points \(a_{\infty}\) of the base, \(m-2\) at each, so that in this case the curve \(A_{1}^{m-1}\) consists of \(D+(m-2)G_{\infty}\).} --- In the special case of the two curves \(C_{p}^{m}\) and \(A^{m}\) mentioned above (\emph{a.}), their \(m(m-1)\) common points \(A_{1}\) all lie at the pole \(P\), and the curve \(A_{1}^{m-1}\) splits into their \(m-1\) common tangents there.

\Sp{If, in particular, the curve \(A^{m}\) touches the base \(C^{m}\) at any} \NFolio{S2}{577}\Sp{point, the corresponding curve \(A_{1}^{m-1}\) also touches it at that same point.}

\emph{c.} If the pole \(P\) moves along any fixed straight line \(G\), the curves \(A^{m}\) that correspond to it with respect to the given base \(C^{m}\) in the sense above (\emph{a.}) form a family of curves \(S(A^{m})\) that have in common not only the \(m\) points \(a_{\infty}\) of the base but also the center of gravity, say \(A_{g}\), of the line \(G\). In addition, they range over the whole plane in such a way that in general \(m-1\) of them pass through any point \(\mathfrak{P}\), and the base has two-point contact at each of its \(m\) points \(a_{\infty}\) with one of them, \((m-1)\)-point contact at each of its \(m\) intersections with the line \(G\) with one of them, \Sp{and is touched by a further \(m(m^{2}-3)\) of them, each at one other point.} ``\Sp{Moreover, the \(S(A^{m})\) have the curve \(D^{m-1}\) above} (I. \emph{b.}) \Sp{as their common envelope, and this envelope is touched by each curve \(A^{m}\) in general at \(2m-3\) distinct points. In particular, there are \(4(m-2)\) curves among them that have four-point contact with the curve \(D^{m-1}\) at some point (and hence touch it at only \(2m-5\) other points).}'' ``\Sp{Further, this family of curves \(S(A^{m})\) is such that any given curve of degree \(q\) is touched by \(q(q+1)(m-1)\) of them;}'' thus in particular any given straight line is touched by \(2(m-1)\) of them.\Fn{\Sp{If the pole \(P\) moves along any curve of degree \(n\), \(G^{n}\), instead of along the line \(G\), its corresponding family of curves \(S(A^{m})\) has the following properties: \(1^{0}\). They have the \(m\) points \(a_{\infty}\) of the base in common. \(2^{0}\). Through each point \(P\) of the plane there pass in general \(n(m-1)\) curves \(A^{m}\). \(3^{0}\). The base \(C^{m}\) is touched simply at each of its \(m\) points \(a_{\infty}\) by \(n\) of them, has \((m-1)\)-point contact at each of its \(mn\) intersections with the curve \(G^{n}\) with one of them, and moreover is touched simply by \(nm(m^{2}-3)\) of them at other definite points. \(4^{0}\). Any given curve of degree \(q\), \(Q^{q}\), is in general touched by \(nq(q+1)(m-1)\) curves \(A^{m}\). \(5^{0}\). The envelope of the \(S(A^{m})\) consists in all: \(\alpha\)) of the \(m\) points \(a_{\infty}\); \(\beta\)) of the curve \(D^{m-1}\), which as above is touched by each \(A^{m}\) at \(2m-3\) points, with \(4n(m-2)\) such curves \(A^{m}\) in particular having four-point contact with it at some point; \(\gamma\)) of the given curve \(G^{n}\) taken \((m-1)(m-2)\) times; and finally \(\delta\)) of a definite curve of degree \(mn\), which in general, however, is touched by each curve \(A^{m}\) at just one point.} \NPar \Sp{If the pole \(P\) moves along the base \(C^{m}\) itself, the base} (apart from its already having \((m-1)\)-point contact at each pole with the corresponding curves \(A^{m}\) and \(A_{1}^{m-1}\) (\emph{b.})) \Sp{is also touched by \(m(m^{3}-m^{2}-m-1)\) curves \(A^{m}\) (and corresponding \(A_{1}^{m-1}\)). It is touched by \(m(m-1)^{2}\) of them at the pole itself in each case} (thus with \(m\)-point contact), \Sp{whereas it is touched by \(m(m-2)(m^{2}+1)\) of them at other definite points.}}

\NFolio{S2}{578}If, as the pole \(P\) moves along the line \(G\), we follow the \(m-1\) transversals of which it is the center of gravity (I. \emph{b.}), these together make up all the transversals whose centers of gravity lie on \(G\). If we denote each of them by \(S_{g}\), we have the following proposition:

``\Sp{The locus of all the transversals \(S_{g}\) whose centers of gravity \(A\) lie on any given straight line \(G\) is a curve of class \(m\), \(S_{g}^{m}\), and degree \(2(m-1)\), which has the line \(G_{\infty}\) as an \((m-1)\)-fold tangent and in particular touches the asymptotes \(A_{s}\) of the base and the line \(G\), the latter at its center of gravity \(A_{g}\).}''

This proposition and the first one above (\emph{a.}) are in a sense counterparts. All the following propositions follow readily from them.

III. \emph{a.} ``\Sp{If the transversal \(S\) drawn through the fixed base \(C^{m}\) is to touch any other given curve of class \(n\), \(K^{n}\), then the locus of its center of gravity \(A\) is a curve of degree \(mn\), \(A^{mn}\), which has the \(m\) points \(a_{\infty}\) of the base as \(n\)-fold points and hence has \(n\) asymptotes \(\mathfrak{A}_{s}\) parallel to each \(A_{s}\) of the base. These correspond to the \(n\) tangents \(T\) of the given curve running in the same direction in such a way that the distances of each corresponding \(\mathfrak{A}_{s}\) and \(T\) from \(A_{s}\) are in the ratio \(m-1:m\).}''

\emph{b.} ``\Sp{If the center of gravity \(A\) of the transversal \(S\) is to lie on any given curve of degree \(n\), \(G^{n}\), then its locus is a curve of class \(mn\), \(S^{mn}\), and degree \(n(n-1)(m-1)+2n(m-1)=(m-1)n(n+1)\), which has the \(m\) asymptotes \(A_{s}\) of the base as \(n\)-fold tangents and the line \(G_{\infty}\) as an \(n(m-1)\)-fold tangent. Its \(n(m-1)\) points of contact with the latter are determined by the conjugate directions of the \(n\) times \(m-1\) diameters \(D\) of the base that are parallel, respectively, to the \(n\) asymptotes of the given curve \(G^{n}\). Its \(n(n-1)(m-1)\) straight-line asymptotes \(\mathfrak{A}_{s}\), on the other hand, have the conjugate directions of those diameters of the base that touch the curve \(G^{n}\), and they pass respectively through the points of contact of those diameters, so that they are completely determined.}''

IV. ``\Sp{The locus of the transversal \(S_{1}\) whose center of gravity \(A_{1}\) lies on the base \(C^{m}\) itself} (II. \emph{b.}), \Sp{and hence coincides with one of its \(m\) intersections \(a\), to be called \(a_{1}\), is a curve of class \(m(m-1)\), \(S_{1}^{m(m-1)}\), and degree \(m(m^{2}-3)\). It has the line \(G_{\infty}\) as an \(m(m-2)\)-fold tangent and the \(m\) asymptotes \(A_{s}\) of the base in common with it, though it also has them as \((m-1)\)-fold tangents; and in addition it} \NFolio{S2}{579}\Sp{touches the base at \(m^{2}(m-2)\) other definite points.}'' Further: ``\Sp{The \(m(m-2)\) points of contact of the curve \(S_{1}^{m(m-1)}\) with the line \(G_{\infty}\) are given by the conjugate directions of those diameters of the base of which \(m-2\) are parallel to each of its \(m\) asymptotes \(A_{s}\)} (I. \emph{b.}); \Sp{the \(m(m-1)^{2}\) straight-line asymptotes of the former curve (including the \(m\) \(A_{s}\) just mentioned) pass through those points \(d_{0}\) of the base at which it is touched by certain of its diameters \(D_{0}\)} (I. \emph{c.}), \Sp{and each asymptote has the direction conjugate to the corresponding diameter, so that it is determined.}''

The curve \(S_{1}^{m(m-1)}\) has altogether
\[m(m-1)\times m(m-1)\]
tangents in common with the base \(C^{m}\). We might conclude from this that the base has just as many tangents, say \(S_{1}^{0}\), whose centers of gravity \(A_{1}\) lie on the base itself; but this is not quite so. If we first set aside the \(m\) asymptotes \(A_{s}\) of the base, each of which counts for \(m\) common tangents, and all of them therefore for \(m^{2}\), there remain
\[(m-2)m^{3}\]
common tangents \(S_{1}^{0}\) whose points of contact, say \(a_{2}\), with the base do not lie at infinity. For these the question now arises: ``\Sp{For how many of them does the center of gravity \(A_{1}\) coincide with the point of contact \(a_{2}\), and for how many does it coincide with one of the \(m-2\) intersections \(a\), with \(a_{1}\)?}'' Since two of the \(m\) intersections \(a\) are united at the point of contact \(a_{2}\), I have assumed that the probabilities of the two cases are in the ratio
\[2:m-2,\]\Fn{I leave it to others to prove rigorously whether this assumption is right or wrong. For \(m=3\) and \(m=4\), that is, for the bases \(C^{3}\) and \(C^{4}\), the assumption agrees with the facts.} from which it follows \Sp{that for the \((m-2)m^{3}\) tangents \(S_{1}^{0}\) the center of gravity \(A_{1}\)} \Sp{must lie}
\[(1)\quad 2(m-2)m^{2}\text{ times at }a_{2};\text{ and }(2)\quad (m-2)^{2}m^{2}\text{ times at an }a_{1}.\]
But if the center of gravity \(A_{1}\) lies at the point of contact \(a_{2}\), \Sp{the curve \(S_{1}^{m(m-1)}\) must necessarily touch \(S_{1}^{0}\) and hence also the base \(C^{m}\) there,} so that in this case \(S_{1}^{0}\) (as a tangent at a shared point of contact) counts for two common tangents and is an \(S_{2}^{0}\) in the sense of \Go{en-II38-s17}{§ 17}, \Sp{and consequently the center of gravity \(A_{1}\) falls there only half as often as just stated (1), that is, only}
\[(m-2)m^{2}\text{ times at }a_{2}.\tag{1*}\]
\NFolio{S2}{580}Thus the \((m-2)m^{3}\) tangents \(S_{1}^{0}\) reduce to
\[(m-2)(m-1)m^{2},\]
and these break down as follows:

``\Sp{The given base \(C^{m}\) has in general, apart from its asymptotes,}

\emph{a}) \Sp{\((m-2)m^{2}\) tangents whose center of gravity \(A_{1}\) coincides with the point of contact \(a_{2}\); and}

\emph{b}) \Sp{\((m-2)^{2}m^{2}\) tangents whose center of gravity \(A_{1}\) lies at one of their \(m-2\) intersections \(a\), at \(a_{1}\).}''\Fn{Curves of degree \(m(m-2)\) can probably pass through the \(m^{2}(m-2)\) points \(a_{2}\); in that case curves of degree \((m-2)^{2}m\) can also pass through the \((m-2)^{2}m^{2}\) points \(a_{1}\). This is the case for bases of degrees three and four.}

\noindent The same is true, incidentally, of the \(m\) asymptotes \(A_{s}\). Since each \(A_{s}\) counts for \(m\) common tangents, there must also be \(m\) centers of gravity \(A_{1}\) lying on it and at the same time on the base \(C^{m}\). They are divided in the ratio \(2:m-2\): namely, 2 are united at the point of contact \(a_{2}(=a_{\infty})\), where the two curves also touch, and the other \(m-2\) fall at the \(m-2\) intersections \(a\) of \(A_{s}\) and \(C^{m}\).

\Sp{Thus the same reduction and division apply to all \(m(m-1)\cdot m(m-1)\) common tangents \(S_{1}^{0}\): they reduce to}
\[m(m-1)^{3},\]
\Sp{and for these the center of gravity \(A_{1}\) lies}
\[(\alpha.)\quad m(m-1)^{2}\text{ times at }a_{2};\text{ and }(\beta.)\quad m(m-2)(m-1)^{2}\text{ times at }a_{1}.\]

A curious feature of an asymptote \(A_{s}\) shows up here, and still more in I. \emph{b.} above: its center of gravity, that is, the center of gravity of its \(m\) points \(a\) in common with the base \(C^{m}\), is \Sp{indeterminate} and can lie anywhere on it, whereas for any transversal \(S\) parallel to \(A_{s}\) the center of gravity is \Sp{determinate}, lying at infinity, at \(a_{\infty}\). This is easily explained by the fact that we can think of the two points united at the point of contact \(a_{2}\) of \(A_{s}\), say \(a_{\infty}\) and \(a_{\infty}'\), as lying at infinity in opposite directions. Then any point on \(A_{s}\) can be thought of as lying midway between them and hence as their center of gravity, which thus also makes the center of gravity of all \(m\) points \(a\) indeterminate. Likewise, the center of gravity of the asymptote \(A_{s}\) is \Sp{determinate} or \Sp{indeterminate} according as it touches the base in \Sp{three points} or \Sp{four points} at \(a_{\infty}\).

V. ``\Sp{The locus of the centers of gravity \(A_{0}\) of all tangents \(S_{0}\) of the base \(C^{m}\), considered as transversals \(S\), is a curve of degree \(m(m^{2}-m-1)\), \(A_{0}^{m(m^{2}-m-1)}\), which has the \(m\) points} \NFolio{S2}{581}\Sp{\(a_{\infty}\) of the base as \((m^{2}-m-1)\)-fold points. There one branch touches the base, whereas the other \(m^{2}-m-2\) cut it. The curve further touches the base at the same \((m-2)m^{2}\) points \(a_{2}\) mentioned above and cuts it at the \((m-2)^{2}m^{2}\) points \(a_{1}\)} (IV.). \Sp{Thus the locus curve has the \(m\) asymptotes \(A_{s}\) of the base in common with it, but also has \(m^{2}-m-2\) other asymptotes \(\mathfrak{A}_{s}\) parallel to each \(A_{s}\). These correspond to the \(m^{2}-m-2\) tangents \(T\) of the base parallel to the same \(A_{s}\) in such a way that the distances of the corresponding \(\mathfrak{A}_{s}\) and \(T\) from \(A_{s}\) are in the ratio \(m-1:m\).}''

VI. ``\Sp{The locus of the centers of gravity \(A_{d}\) of all diameters \(D\) of the given base \(C^{m}\), considered as \(S\), is (apart from the asymptotes of the base) a curve of degree \(m(m-2)\), \(A_{d}^{m(m-2)}\). It has the \(m\) points \(a_{\infty}\) of the base as \((m-2)\)-fold points and hence has \(m-2\) asymptotes \(\mathfrak{A}_{s}\) parallel to each \(A_{s}\) of the base. These correspond to the \(m-2\) diameters \(D\) parallel to the same \(A_{s}\)} (I. \emph{b.}) \Sp{in such a way that the distances of the corresponding \(\mathfrak{A}_{s}\) and \(D\) from \(A_{s}\) are in the ratio \(m-1:m\). Further, the locus touches the envelope of all the diameters, the curve \(D^{m-1}\), at the same points \(a_{0}\) at which that envelope is touched by the \(m\) asymptotes \(A_{s}\) of the base} (I. \emph{b.}).'' The \(m(m-2)\times m\) common points of the curves \(A_{d}^{m(m-2)}\) and \(C^{m}\) are the centers of gravity \(A_{d}\) of as many diameters of the latter. Since \(m(m-2)\) of them fall at the \(m\) points \(a_{\infty}\), the remaining \(m(m-1)(m-2)\) give the number of diameters whose centers of gravity lie on the base but not at infinity. We get the same result if we consider the \(m(m-1)^{2}\) common tangents of the curves \(S_{1}^{m(m-1)}\) (IV.) and \(D^{m-1}\): for if we omit the asymptotes \(A_{s}\), each counted \((m-1)\) times, the remaining \(m(m-1)(m-2)\) are exactly the diameters just mentioned. Thus:

``\Sp{In general the given base \(C^{m}\) has \(m(m-1)(m-2)\) diameters whose centers of gravity lie on the base itself but not at infinity, and curves of degree \((m-1)(m-2)\) can pass through these centers of gravity.}''

As for the diameters \(D\) and their envelope \(D^{m-1}\), the following proposition is still to be added:

``\Sp{If for each diameter \(D\) of the base \(C^{m}\) we draw the conjugate transversal \(\mathfrak{S}(=S)\) through the point \(a_{0}\) where that diameter touches the envelope \(D^{m-1}\), its locus is a curve of class \((2m-3)\), \(\mathfrak{S}^{2m-3}\), and degree \(4(m-2)\),} \NFolio{S2}{582}\Sp{which has the line \(G_{\infty}\) as a \(2(m-2)\)-fold tangent and in particular also touches the \(m\) asymptotes of the base.}''

VII. If we apply the preceding propositions to the simplest bases, \(C^{3}\) and \(C^{4}\), many further consequences follow, including the following examples.

\emph{a.} For the base \(C^{3}\) most of the propositions have already been considered above (\Go{en-II38-s15}{§ 15}) from another point of view; here I will note just a few more things. By (IV.) the locus curve \(S_{1}^{6}\) is to touch the base \(C^{3}\) at \((3-2)3^{2}=9\) points \(a_{2}\), which are also the centers of gravity \(A_{1}\) of the corresponding tangents \(S_{1}^{0}\); and the centers of gravity \(A_{1}\) of \((3-2)^{2}\cdot 3^{2}=9\) other tangents \(S_{1}^{0}\) are each to lie at their (only) point of intersection \(a_{1}\). But these 2 times 9 tangents \(S_{1}^{0}\) reduce to the 9 inflectional tangents \(\mathfrak{W}\) of \(C^{3}\), so that at each point of inflection \(\mathfrak{w}\) there lie both an \(a_{2}\) and an \(a_{1}\) (cf. \Go{en-II38-s15}{§ 15}, II. 2). --- By (V.) the locus of the centers of gravity \(A_{0}\) of all the tangents \(S_{0}\) is a curve of degree fifteen, \(A_{0}^{15}\), which has the three points \(a_{\infty}\) of the base \(C^{3}\) as fivefold points and touches the base there with one branch at each, so that it has 18 points in common with the base there. It also touches the base in three points at each of its \(9\mathfrak{w}\), and thus has the \(9\mathfrak{W}\) in common with it. The center of gravity \(A_{0}\) of each tangent \(S_{0}\) lies at the first trisection point measured from the point of contact. Let \(M\) be the midpoint of each tangent \(S_{0}\). \Sp{The locus of all the \(M\) is likewise a curve of degree fifteen, \(M^{15}\), which has the 3 points \(a_{\infty}\) as fivefold points, touches \(C^{3}\) there with one branch, and also has the \(9\mathfrak{w}\) and their corresponding \(9\mathfrak{W}\) in common with it.} Hence: ``\Sp{In the plane of a curve of degree three, \(C^{3}\), there are in general 120 points \(P\) (apart from the \(3a_{\infty}\) and \(9\mathfrak{w}\)), each of which is both \(A_{0}\) and \(M\),} that is, \Sp{the trisection point, or center of gravity, of one tangent and the midpoint of another.}'' --- By (VI.) the locus of the centers of gravity \(A_{d}\) of all diameters \(D\) is a curve of degree three, \(A_{d}^{3}\), whose asymptotes are parallel to those of \(C^{3}\). Hence the triangles of asymptotes, \(3\mathfrak{A}_{s}\) and \(3A_{s}\), of the two curves are similar and similarly situated, \Sp{and have the same center of gravity, which is thus also their center of similitude, and their corresponding sides are in the ratio \(1:3\). Further, the curve \(A_{d}^{3}\) touches the sides of the base's triangle of asymptotes at their midpoints \(a_{0}\) and has its own asymptotes as inflectional tangents.} Etc.

\emph{b.} For the base \(C^{4}\) the following, among other things, may be singled out. By (IV.) the locus of all the \(S_{1}\) whose centers of gravity \(A_{1}\) lie on \(C^{4}\) itself is a curve of class twelve, \(S_{1}^{12}\), and degree fifty-two, \NFolio{S2}{583}which has in common with the base, besides its asymptotes, \((4-2)4^{3}=128\) tangents \(S_{1}^{0}\). But 32 pairs of these coincide to form just 32 tangents \(S_{2}^{0}\) whose center of gravity \(A_{1}\) lies at the point of contact \(a_{2}\), and further details about them have already been given above (\Go{en-II38-s17}{§ 17}). For the remaining \((4-2)^{2}\cdot 4^{2}=64\) tangents \(S_{1}^{0}\), on the other hand, the center of gravity \(A_{1}\) lies at one of the two intersections, \(a\) or \(a_{1}\). If we denote the point of contact of each of the latter tangents by \(\alpha\) and the two intersections by \(\beta\) and \(\gamma\), and assume that the center of gravity \(A_{1}\) lies at \(\beta\), then \(\beta\) must lie between \(\alpha\) and \(\gamma\), and the segment must satisfy \(\beta\gamma=2\beta\alpha\). Thus: ``\Sp{An arbitrary curve of degree four, \(C^{4}\), has in general 64 tangents for which both intersections \(\beta\) and \(\gamma\) lie on the same side of the point of contact \(\alpha\), with one intersection exactly three times as far from the point of contact as the other, \(\alpha\gamma=3\alpha\beta\).}'' \Sp{Curves of degree sixteen can pass through the 64 points \(a_{1}\) (or \(\beta\)).} --- The centers of gravity \(A_{0}\) of all the tangents \(S_{0}\) of \(C^{4}\) lie on a curve of degree forty-four (V.). The locus of the centers of gravity \(A_{d}\) of all diameters \(D\) is a curve of degree eight, \(A_{d}^{8}\), which has as double points the 4 points \(a_{\infty}\) and the three intersections of the three pairs of conjugate diameters of the base (\Go{en-II38-s17}{§ 17}). There are (apart from the \(4A_{s}\)) 24 diameters \(D\) whose centers of gravity \(A_{d}\) lie on \(C^{4}\) itself, and curves of degree six can pass through the 24 \(A_{d}\) (VI.).

\Sp{Remark.} Projection gives the preceding propositions a more general appearance: in place of the center of gravity we have been considering, there is a ``\Sp{harmonic mean point},'' which, incidentally, is to be determined in the way \Name{Poncelet} already showed in his interesting paper ``\emph{sur les centres de moyennes harmoniques}''\Qm{67}\Qt{67}{``On the Centers of Harmonic Means''} (vol. 3, p. 213 of \Name{Crelle}'s Journal).

\Head{\SecKey{II38-s26}§ 26.}
I. The \(m\) intersections \(a\), \(b\), \(c\), \(d\), \(\ldots\) of the base \(C^{m}\) with any transversal \(S\) bound \(\frac{1}{2}m(m-1)\) segments \(ab\), \(ac\), \(ad\), \(\ldots\), \(bc\), \(bd\), \(\ldots\), \(cd\), \(\ldots\) on the transversal; let the midpoint of each segment be called \(Q\). Each segment, with respect to its midpoint, is a simple chord, say \(s\) (instead of \(S\)) (\Go{en-II38-s13}{§ 13}), so in general every transversal \(S\) contains \(\frac{1}{2}m(m-1)\) simple chords \(s\) and as many midpoints \(Q\). In particular, if \(S\) touches the base, one midpoint \(Q\) lies at the point of contact, say \((ab)\), and \(m-2\) pairs coincide. If, further, \(S\) is parallel to an asymptote \(A_{s}\) of the base, we must think of \(m-1\) points \(Q\) as lying at \(a_{\infty}\); and if \(S\) coincides with \(A_{s}\), then \(2(m-2)\) points \(Q\) lie at \(a_{\infty}\), but another point \(Q\), namely the midpoint of the two points \(a\) and \(b\) that come together at the point of contact \NFolio{S2}{584}\(a_{\infty}\), remains indeterminate: it can be any point on \(A_{s}\) (cf. \Go{en-II38-s25}{§ 25}, IV.); the remaining \(\frac{1}{2}(m-2)(m-3)\) points \(Q\) are determined as before. If \(S\) is moved to infinity, so that \(S=G_{\infty}\), the points \(Q\) are indeterminate because the direction of \(G_{\infty}\) is indeterminate; but as soon as the direction of \(G_{\infty}\) is fixed, all \(\frac{1}{2}m(m-1)\) points \(Q\) are determined as well, by means of the \(m\) asymptotes \(A_{s}\) of the base. This indeterminacy in the direction of \(G_{\infty}\) means that any point \(Q_{\infty}\) lying on \(G_{\infty}\) in a given direction can, as we please, be taken as the midpoint of any of the \(\frac{1}{2}m(m-1)\) segments bounded by the points \(a_{\infty}\), \(b_{\infty}\), \(c_{\infty}\), \(d_{\infty}\), \(\ldots\). --- Taking all these circumstances into account, we have the following propositions:

II. \emph{a.} ``\Sp{If an arbitrary transversal \(S\) is moved parallel to itself, its \(\frac{1}{2}m(m-1)\) midpoints \(Q\) together describe a curve of degree \(\frac{1}{2}m(m-1)\), \(Q^{\frac{1}{2}m(m-1)}\), and of class \(m(m-1)(m-2)\). It has \(\frac{1}{8}m(m-1)(m-2)(m-3)\) double points \(Q_{2}\) and \(m(m-1)\) tangents that are \((m-2)\)-fold and also touch the base. Its asymptotes \(\mathfrak{A}_{s}\) pass respectively through the \(\frac{1}{2}m(m-1)\) pairwise intersections of the \(m\) asymptotes \(A_{s}\) of the base and are harmonically associated with them relative to the direction of \(S\). Thus if, for instance, \(A_{s}\) and \(B_{s}\) are two asymptotes of the base that touch it at \(a_{\infty}\) and \(b_{\infty}\) and cut any one of the parallel transversals \(S\) at \(a_{1}\) and \(b_{1}\), then the straight line \(\mathfrak{A}_{s}\) drawn from the intersection \(A_{s}B_{s}\) through the midpoint \(Q_{1}\) of the segment \(a_{1}b_{1}\) is an asymptote of the locus curve and touches it at the midpoint \(Q_{\infty}\) of the segment \(a_{\infty}b_{\infty}\).}'' All the other tangents to the locus curve, incidentally, are found by the same construction. \Sp{If we draw the tangents \(A\) and \(B\) to \(C^{m}\) at any two of its intersections with \(S\), say \(a\) and \(b\), then the straight line \(\mathfrak{A}\) from the intersection \(AB\) through the midpoint \(Q\) of the segment \(ab\) touches the locus curve at \(Q\).}

``\Sp{If, in particular, the transversal \(S\) moves parallel to an asymptote \(A_{s}\) of the base, the locus curve drops by one degree, or rather, it consists of the asymptote \(A_{s}\) and a curve of degree \(\frac{1}{2}m(m-1)-1=\frac{1}{2}(m+1)(m-2)\) that has \(A_{s}\) as an \((m-2)\)-fold asymptote. More precisely, it touches that asymptote at the point \(a_{\infty}\) with \(m-2\) branches, which therefore also touch one another there.}''

\emph{b.} ``\Sp{If the transversal \(S\) is given every direction in turn, a family of curves \(S(Q^{\frac{1}{2}m(m-1)})\) is formed; these cover the whole plane in such a way that through each point \(P\) there pass in general \NFolio{S2}{585}\(\frac{1}{2}m(m-1)\) of them.}''\Fn{The points \(P\) through which one fewer curve passes lie on the envelope \(E^{z}\) of the family, which each curve of the family touches at \(\frac{1}{4}m^{2}(m-1)^{2}\) points. \Sp{What does this envelope \(E^{z}\) consist of, or what properties does it have?} --- Does it not consist of two separate parts, namely 1) the locus of all the double points \(Q_{2}\) of the family of curves, say a curve \(Q_{2}^{x}\) of degree \(x\), taken twice; and 2) the locus of the midpoints \(Q_{0}\) of all the simple chords \(\mathfrak{S}\) of the base that join the points of contact of parallel tangents to it (cf. \Go{en-II38-s15}{§ 15}, IV. and \Go{en-II38-s21}{§ 21}, I.), [which locus I have found to be of degree \(m(m+1)(m-2)\), namely \(Q_{0}^{m(m+1)(m-2)}\)]? The envelope \(E^{z}\) would then consist of \(2Q_{2}^{x}+Q_{0}^{m(m+1)(m-2)}\), and each curve \(Q^{\frac{1}{2}m(m-1)}\) of the above family would have \(\frac{1}{8}m(m-1)(m-2)(m-3)\) double points \(Q_{2}\) on \(Q_{2}^{x}\), which would count for
\[\frac{1}{4}m(m-1)(m-2)(m-3)\]
contacts; thus the other part, \(Q_{0}^{m(m+1)(m-2)}\), would have to be touched by each curve \(Q^{\frac{1}{2}m(m-1)}\) at \(\frac{1}{2}m(m-1)(2m-3)\) points. \NPar For the base \(C^{3}\), \(E^{z}\) would consist of \(Q_{0}^{12}\) alone (\Go{en-II38-s15}{§ 15}, IV.), and each \(Q^{3}\) would touch it at 9 points \(Q_{0}\). \NPar For the base \(C^{4}\), where \(Q_{2}^{x}=Q_{2}^{10}\) (\Go{en-II38-s17}{§ 17}), we would have \(E^{z}=2Q_{2}^{10}+Q_{0}^{40}\), and each curve \(Q^{6}\) would have 3 double points \(Q_{2}\) on \(Q_{2}^{10}\) and would touch the curve \(Q_{0}^{40}\) at 30 points \(Q_{0}\).} As the transversal \(S\) changes direction, the \(\frac{1}{2}m(m-1)\) asymptotes \(\mathfrak{A}_{s}\) of the varying curve \(Q^{\frac{1}{2}m(m-1)}\) turn about the fixed points of intersection of the \(m\) asymptotes \(A_{s}\) of the base and form as many pencils of rays, projective to one another. These are partly in perspective and partly oblique, so that some have perspective intersections \(G\) and some generate conic sections \(K^{2}\): each pencil of rays is in perspective with \(2(m-2)\) others and in oblique position with \(\frac{1}{2}(m-2)(m-3)\) others. The \(G\) and \(K^{2}\) just mentioned likewise have various relations to one another, which, however, we leave aside here.

III. \emph{a.} ``\Sp{If the transversal \(S\) is turned about an arbitrary pole \(P\) chosen on it, the \(\frac{1}{2}m(m-1)\) midpoints \(Q\) describe a curve \(Q^{m(m-1)}\) of degree \(m(m-1)\) and class \((m-1)^{2}m\). It has the pole \(P\) as a \(\frac{1}{2}m(m-1)\)-fold point and has, in addition, \(\frac{3}{8}m(m-1)(m-2)(m-3)\) double points \(Q_{2}\). Further, it touches itself \((m-1)\) times at each of the \(m\) points \(a_{\infty}\) of the base \(C^{m}\), so that it has only \(m\) asymptotes \(\mathfrak{A}_{s}\), but each must be counted \((m-1)\) times. These asymptotes are respectively parallel to the asymptotes \(A_{s}\) of the base and lie half as far from the pole as they do. Thus the two \(m\)-sides of asymptotes, \(m\mathfrak{A}_{s}\) and \(mA_{s}\), are similar, have the pole \(P\) as their center of similitude, and have corresponding dimensions in the ratio \(1:2\).}'' ``\Sp{If, in particular, the pole \(P\) lies on the base itself, the locus curve splits into two parts \(Q^{m}+Q^{m(m-2)}\). The curve} \NFolio{S2}{586}\Sp{\(Q^{m}\) is similar to the base and similarly situated. The two touch at the pole \(P\), which is their center of similitude, and their corresponding dimensions are in the ratio \(1:2\), so that their asymptotes are parallel and their distances from the pole are in this ratio. The other curve \(Q^{m(m-2)}\) has the pole as a \(\frac{1}{2}(m+1)(m-2)\)-fold point and has the \(m\) asymptotes \(\mathfrak{A}_{s}\) of the first curve \(Q^{m}\) as \((m-2)\)-fold asymptotes. It also has}
\[\frac{1}{8}(3m+1)(m-2)(m-3)(m-4)\]
\Sp{double points \(Q_{2}\).}''

\emph{b.} \Sp{If the locus curve \(Q^{m(m-1)}\) is to pass through any given point \(\mathfrak{P}\) and have its pole \(P\) on a given straight line \(G\), there are \(\frac{1}{2}m(m-1)\) solutions.} Or: \Sp{If the pole \(P\) moves along a fixed straight line \(G\), the corresponding family of curves \(S(Q^{m(m-1)})\) is such that in general \(\frac{1}{2}m(m-1)\) of its curves pass through each point \(\mathfrak{P}\) of the plane, and \(m(m^{2}-3)\) of them touch any given straight line \(G\).} The envelope of this family of curves contains the same parts as the preceding one (II. \emph{b.}, note), but it also contains various other parts.

IV. The double points \(Q_{2}\) mentioned in the foregoing propositions (II. \emph{a.} and III. \emph{a.}) indicate those transversals \(S\) on which two of the \(\frac{1}{2}m(m-1)\) segments, say \(ad\) and \(bc\), have the same midpoint \(Q_{2}\) and thus, by the earlier definition and notation, form a double chord \(S_{2}\) passing through the pole \(P\) in each case. Hence:

\emph{a.} ``\Sp{The locus of all the double chords \(S_{2}\) of a given curve \(C^{m}\) of degree \(m\) is a curve of class \(\frac{3}{8}m(m-1)(m-2)(m-3)\),}
\[S_{2}^{\frac{3}{8}m(m-1)(m-2)(m-3)},\]
\Sp{which has the straight line \(G_{\infty}\) as a \(\frac{1}{4}m(m-1)(m-2)(m-3)\)-fold tangent and also has each asymptote of the base as a multiple tangent,}\Fn{What is the multiplicity of each asymptote \(A_{s}\) of the base as a tangent? Is it perhaps \((m-2)(m-3)\)-fold? And does the curve touch each asymptote \(\frac{1}{2}(m-2)(m-3)\) times at the point \(a_{\infty}\), so that it has it at the same time as a \(\frac{1}{2}(m-2)(m-3)\)-fold asymptote, and touch it besides at as many points not at infinity?} \Sp{and in particular also touches the \(\frac{1}{2}m(m-2)(m^{2}-9)\) bitangents of the base.}'' The directions in which the \(\frac{1}{4}m(m-1)(m-2)(m-3)\) points of contact of the locus curve with the straight line \(G_{\infty}\) lie are found by constructing, for every 4 of the \(m\) asymptotes \(A_{s}\) of the base \(C^{m}\), three pairs of harmonic rays \(X\) and \(X_{1}\), \(Y\) and \(Y_{1}\), \(Z\) and \(Z_{1}\), in the same way as above for the \(4A_{s}\) of the base \(C^{4}\) (\Go{en-II38-s17}{§ 17}, p. 48). Through any pole \(P\) there pass in general \NFolio{S2}{587}\(\frac{3}{8}m(m-1)(m-2)(m-3)\) double chords \(S_{2}\); if the pole lies on \(G_{\infty}\), only one third of them can still be seen, since the others fall on \(G_{\infty}\). \Sp{If the pole \(P\) lies anywhere on the base, it is itself an endpoint, say \(a\), of \(\frac{1}{2}(2m+1)(m-2)(m-3)\) double chords whose midpoints \(Q_{2}\) lie on the locus curve \(Q^{m}\) above} (III, \emph{a.}), \Sp{as well as on another curve of degree \((m-1)(m-3)\) that touches \(Q^{m}\) in \(\frac{1}{2}(m+2)(m-3)\) points at the pole.}

\emph{b.} ``\Sp{The locus of the midpoints \(Q_{2}\) of all the double chords \(S_{2}\) of the given base \(C^{m}\) is a curve of degree \(\frac{1}{4}m(m+1)(m-2)(m-3)\),}
\[Q_{2}^{\frac{1}{4}m(m+1)(m-2)(m-3)},\]
\Sp{which has the asymptotes \(A_{s}\) of the base as multiple}
\[[\frac{1}{2}(m-2)(m-3)\text{-fold?}]\]
\Sp{asymptotes, and also cuts the straight line \(G_{\infty}\) at the same points at which it is touched by the locus curve of the \(S_{2}\). In particular, it also passes through the midpoints of the bitangents of the base.}''

If any one of the \(\frac{1}{2}m(m-1)\) midpoints \(Q\) of a transversal \(S\), which we will call \(Q_{1}\), lies on the base itself (without the corresponding segment being equal to 0), if, for example, the midpoint \(Q_{1}\) of the segment \(ac\) lies at the intersection \(b\), and if we denote the transversal, or the simple chord \(ac\), by \(S_{1}\), as before (\Go{en-II38-s15}{§ 15}, II.), then the foregoing propositions also readily give the following:

\emph{c.} ``\Sp{The locus of all the simple chords \(S_{1}\) of the given base \(C^{m}\) whose midpoints \(Q_{1}\) lie on the base itself is a curve of class \(m(m-1)(m-2)\),}
\[S_{1}^{m(m-1)(m-2)},\]
\Sp{which has the straight line \(G_{\infty}\) as a \(\frac{1}{2}m(m-1)(m-2)\)-fold tangent and the \(m\) asymptotes \(A_{s}\) of the base as \(2(m-2)\)-fold tangents and \((m-2)\)-fold asymptotes, and which touches the base at its \(3m(m-2)\) points of inflection.}'' The directions in which the points of contact of this curve with the straight line \(G_{\infty}\) lie are determined by the asymptotes of the base in the same way as before for the base \(C^{3}\) (\Go{en-II38-s15}{§ 15}, II. 5). Namely, in each triangle formed by any three asymptotes of the base \(C^{m}\), the three rays drawn from the vertices through the midpoints of the opposite sides are directed toward three of those points of contact. Likewise, the point of contact, \(s\), of each chord \(S_{1}\) with the locus curve can be found here by the same simple construction as there (\Go{en-II38-s15}{§ 15}, II. 7). --- Through any pole \(P\) there pass \(m(m-1)(m-2)\) chords \(S_{1}\); \Sp{their \(m(m-1)(m-2)\) midpoints \(Q_{1}\) always lie on a curve of degree \((m-1)(m-2)\),} \NFolio{S2}{588}\Sp{\(Q_{1}^{(m-1)(m-2)}\).} If the pole \(P\) lies on the base itself, it is \Sp{on the one hand the midpoint \(b=Q_{1}\) of \(\frac{1}{2}(m+1)(m-2)\) chords \(ac=S_{1}\) and on the other hand an endpoint \(a\) of \((m+1)(m-2)\) other chords \(S_{1}\). The \((m+1)(m-2)\) midpoints of the latter lie on the curve \(Q^{m}\) above} (III. \emph{a.}), which touches the base at \(P\). If, further, the pole \(P\) lies at infinity, on \(G_{\infty}\), only \(\frac{1}{2}m(m-1)(m-2)\) chords \(S_{1}\) can still be seen (since as many fall on \(G_{\infty}\)), \Sp{and curves \(Q_{1}^{\frac{1}{2}(m-1)(m-2)}\) can pass through their midpoints \(Q_{1}\).} As \(P\) moves along the straight line \(G_{\infty}\), a family of curves \(S(Q_{1}^{\frac{1}{2}(m-1)(m-2)})\) is formed. \Sp{Whenever one of these curves touches the base, so that two of the chords \(S_{1}\) just mentioned coincide in a single chord, \(S_{1}^{0}\), that chord is an asymptote of the curve \(S_{1}^{m(m-1)(m-2)}\) and touches it at the corresponding pole \(P\). Moreover, every such chord \(S_{1}^{0}\) has the property that the tangents \(A\), \(C\), and \(B\) drawn to the base at its endpoints \(a\), \(c\) and its midpoint \(b\) meet at a point \(\mathfrak{P}\).} --- 1) \Sp{What is the envelope of the family of curves \(S(Q_{1}^{\frac{1}{2}(m-1)(m-2)})\)?} 2) \Sp{What is the degree of the curve \(S_{1}^{m(m-1)(m-2)}\)?}

V. It follows further:

\emph{a.} ``\Sp{The locus of all transversals \(S\) to the given base \(C^{m}\) that have one of their midpoints \(Q\) on a given straight line \(G\), or simply the locus of all simple chords \(ab=S\) whose midpoints lie on the given straight line \(G\), is a curve of class \(m(m-1)\),}
\[S^{m(m-1)},\]
\Sp{and degree \(m(m^{2}-3)\). It has the straight lines \(G\) and \(G_{\infty}\) as \(\frac{1}{2}m(m-1)\)-fold tangents, as well as}
\[\frac{1}{4}m(m+1)(m-2)(m-3)\]
\Sp{bitangents. In particular, it also touches the \(m\) asymptotes of the base, together with the \(m\) tangents to the base at its intersections with \(G\), and further touches the base itself at \(m(m+2)(m-2)\) definite points.}'' \Sp{Namely, the bitangents just mentioned are the double chords \(S_{2}\) of the base whose midpoints \(Q_{2}\) lie on \(G\), and the locus curve touches the base at the points of contact \(a_{0}\) of all the tangent chords \(ba_{0}\)} (\Go{en-II38-s21}{§ 21}, I.) \Sp{that likewise have their midpoint on \(G\). The locus curve touches the straight line \(G\) at \(\frac{1}{2}m(m-1)\) points and thus cuts it at \(m(m+1)(m-2)\) further points \(Q_{0}\). Its tangents at these points \(Q_{0}\) are those particular chords \(ab=\mathfrak{S}(=S)\) at whose endpoints \(a\), \(b\) the tangents \(A\), \(B\) to the base are parallel and meet at a point on \(G_{\infty}\). Likewise, \NFolio{S2}{589}the tangents to the locus curve at its}
\[m(m+1)(m-2)\]
\Sp{intersections with the straight line \(G_{\infty}\), that is, its straight-line asymptotes, are chords \(ab\) at whose endpoints the tangents to the base meet on the straight line \(G\). Thus in this respect there is reciprocity between \(G\) and \(G_{\infty}\).}

\emph{b.} ``\Sp{The locus of all transversals \(S\) to the given base \(C^{m}\) that have one of their midpoints \(Q\) on a given curve \(G^{n}\) of degree \(n\) is a curve of class \(nm(m-1)\), which has the straight line \(G_{\infty}\) as a \(\frac{1}{2}nm(m-1)\)-fold tangent, and for which one can further say how many bitangents it has, how often it touches the curves \(C^{m}\) and \(G^{n}\),} etc.''

\emph{c.} ``\Sp{The locus of the \(\frac{1}{2}m(m-1)\) midpoints \(Q\) of a transversal \(S\) to the base \(C^{m}\) that touches a given curve \(K^{n}\) of class \(n\) is a curve of degree \(nm(m-1)\). It has \(n\) asymptotes parallel to each of the \(m\) asymptotes of the base, each of them at the same time \((m-1)\)-fold,} etc.''

\emph{d.} ``\Sp{The locus of the midpoints \(Q_{0}\) of all simple chords \(ab=\mathfrak{S}\) of the base \(C^{m}\) at whose endpoints \(a\), \(b\) the tangents \(A\), \(B\) are parallel, or the locus of the pole \(Q_{0}\) whose inner polar \(J^{m-1}\) touches the base at any two points \(a\), \(b\)} (\Go{en-II38-s21}{§ 21}, I.), \Sp{is a curve of degree \(m(m+1)(m-2)\),}
\[Q_{0}^{m(m+1)(m-2)},\]
\Sp{which touches the base at its \(3m(m-2)\) points of inflection and has its \(m\) points \(a_{\infty}\) as \((m+1)(m-2)\)-fold points. It thus has as many asymptotes parallel to each \(A_{s}\) of the base, lying respectively halfway between \(A_{s}\) and the tangents to the base parallel to it.}'' Accordingly, there are in general \(m(m-2)(m^{2}-7)\) chords \(\mathfrak{S}\) that have their midpoint \(Q_{0}\) on the base itself, but neither at one of its points \(a_{\infty}\) nor at one of its points of inflection. (For \(m=3\) this gives \(6\mathfrak{S}\) or \(6Q_{0}\), as in \Go{en-II38-s15}{§ 15}, IV.) Here the question arises: \Sp{What is the locus, \(\mathfrak{S}^{x}\), of all the chords \(\mathfrak{S}\)?}\Fn{In an attempt to determine this locus I found \(x=\frac{1}{2}m(m-1)(2m-3)\).} The point of contact of each chord \(\mathfrak{S}\) with the locus curve \(\mathfrak{S}^{x}\), incidentally, is determined by the same simple condition as above (\Go{en-II38-s15}{§ 15}, IV.) for the base \(C^{3}\).

VI. The locus of the midpoints \(Q\) of all transversals \(S\) that touch the base \(C^{m}\), that is, of all its tangents, splits into three parts. One of these is the base itself and contains only the single midpoint lying at the point of contact, say \(a_{0}\); another part, on the other hand, contains \NFolio{S2}{590}the midpoints, say \(T_{0}\) (instead of \(Q\)), of the \(m-2\) segments between the point of contact \(a_{0}\) and the \(m-2\) intersections \(b\), \(c\), \(d\), \(\ldots\) [strictly speaking, a pair of \(Q\) come together in each \(T_{0}\) (I.)]; and the third part contains the midpoints \(T(=Q)\) of the segments bounded by these \(m-2\) intersections. Thus each tangent contains \(m-2\) midpoints \(T_{0}\) and \(\frac{1}{2}(m-2)(m-3)\) midpoints \(T\); their respective loci are as follows:

\(\alpha\). ``\Sp{The locus of the midpoints \(T_{0}\) for all tangents to the given base \(C^{m}\) is a curve of degree \(m(m+2)(m-2)\),}
\[T_{0}^{m(m^{2}-4)},\]
\Sp{which has the \(m\) points \(a_{\infty}\) of the base as \(m(m-1)\)-fold points and each of its \(A_{s}\) as an \((m-2)\)-fold asymptote,} that is, \Sp{it touches each \(A_{s}\) of the base at its point \(a_{\infty}\) with \(m-2\) branches and cuts it with \((m+1)(m-2)\) other branches. It also has in common with the base its \(3m(m-2)\) points of inflection and inflectional tangents, and touches each bitangent of the base at its midpoint.}'' Hence: ``\Sp{An arbitrary curve \(C^{m}\) has in general \(m(m+4)(m-2)(m-3)\) tangents for which an intersection \(b\) lies midway between the point of contact \(a_{0}\) and another intersection \(c\).}''

\(\beta\). ``\Sp{The locus of the midpoints \(T\) of all tangents to the base \(C^{m}\) is a curve of degree \(m(m+1)(m-2)(m-3)\),}
\[T^{m(m+1)(m-2)(m-3)},\]
\Sp{which has the \(m\) points \(a_{\infty}\) of the base as \((m+1)(m-2)(m-3)\)-fold points, passes through the points of contact of its \(\frac{1}{2}m(m-2)(m^{2}-9)\) bitangents, and also touches each of these bitangents at \(2(m-4)\) points.}'' Consequence: ``\Sp{An arbitrary curve \(C^{m}\) has in general \(m(m-2)(m-3)(m^{2}-m-4)\) tangents for which two of the \(m-2\) intersections, \(c\) and \(d\), lie equally far from a third, \(b\), or from the point of contact, \(a_{0}\); the latter case, however, is to be counted twice.}''

For the base \(C^{3}\), the locus of the midpoints \(T_{0}\) of all tangents is a curve \(T_{0}^{12}\), as above (\Go{en-II38-s15}{§ 15}, IV.).

For the base \(C^{4}\), the locus curves are \(T_{0}^{48}\) and \(T^{40}\), and it follows:

(\(\alpha^{0}\).) ``\Sp{An arbitrary curve of the fourth degree \(C^{4}\) has in general 64 tangents for which one of the two intersections, say \(b\), lies midway between the other, \(c\), and the point of contact \(a_{0}\).}'' And

(\(\beta^{0}\).) ``\Sp{The same curve must have \(64:2=32\) tangents for which the two intersections \(b\) and \(c\) lie equally far from the \NFolio{S2}{591}point of contact \(a_{0}\) (as in \Go{en-II38-s17}{§ 17}).}'' Thus: \Sp{The locus curve \(T^{40}\) has the 4 points \(a_{\infty}\) of the base \(C^{4}\) as tenfold points, passes through the 56 points of contact of its 28 bitangents, and touches the base at the 32 points \(P^{0}\) described in more detail above} (\Go{en-II38-s17}{§ 17}).

If \(m>4\), then the locus curve of the \(T\), apart from the points named in proposition (\(\beta\).), touches the base \(C^{m}\) at \(x\) points and cuts it at \(y\) points, where we must have
\[2x+y=m(m-2)(m-3)(m^{2}-m-4).\]
\Sp{How are these two numbers \(x\) and \(y\) to be found?} [Is not \(y=(m-4)x\), as a certain argument from probability would require? Then we would have
\[x=m(m-3)(m^{2}-m-4)\text{ and }y=m(m-3)(m-4)(m^{2}-m-4),\]
\Sp{and the base \(C^{m}\) would have \(m(m-3)(m^{2}-m-4)\) tangents for which two intersections \(c\) and \(d\) lie equally far from the point of contact \(a_{0}\), and further \(m(m-3)(m-4)(m^{2}-m-4)\) tangents for which an intersection \(b\) lies midway between two others \(c\) and \(d\).}]

VII. For the given base \(C^{m}\) there are also particular transversals for which the center of gravity \(A\) of their \(m\) intersections (\Go{en-II38-s25}{§ 25}) coincides with one of their \(\frac{1}{2}m(m-1)\) midpoints \(Q\). Let each such transversal be called \(S_{a}\) and its center of gravity \(Q_{a}\); their respective loci are then
\[S_{a}^{\frac{1}{2}m(m-1)^{2}}\text{ and }Q_{a}^{\frac{1}{2}m(m+1)(m-2)},\]
that is: ``\Sp{For an arbitrary curve \(C^{m}\), the locus of the transversals \(S_{a}\) whose center of gravity \(Q_{a}\) lies midway between two of their intersections is a curve of class \(\frac{1}{2}m(m-1)(m-1)\), and the locus of the center of gravity is a curve of} \Sp{degree}
\[\frac{1}{2}m(m+1)(m-2)^{\text{ten}}.\]
''

For the base \(C^{3}\) the locus curves are accordingly \(S_{a}^{6}\) and \(Q_{a}^{6}\); the first is the curve \(S_{1}^{6}\) above (\Go{en-II38-s15}{§ 15}, II.), and the other is the base \(C^{3}\) taken twice, since in fact every point on \(C^{3}\) is the midpoint \((=Q_{a})\) of two chords \(S_{1}\) (\Go{en-II38-s15}{§ 15}).

For the base \(C^{4}\) the locus curves are \(S_{a}^{18}\) and \(Q_{a}^{20}\); but each is a curve taken twice, since here each transversal \(S_{a}\) is a double chord \(S_{2}\), and hence two midpoints \(Q\) lie at the center of gravity \(Q_{a}\). The simple loci are thus only \(S_{a}^{9}\) and \(Q_{a}^{10}\), as we already know them from \Go{en-II38-s17}{§ 17}. --- For \(m>4\) these reductions of the locus curves cease.

For the base \(C^{5}\) we have \(S_{a}^{40}\) and \(Q_{a}^{45}\). The base has 800 tangents \(S_{a}^{0}(=S_{a})\) in common with the former and 225 points \(Q_{a}^{0}\) \NFolio{S2}{592}\((=Q_{a})\) in common with the latter. If we assume that \(Q_{a}\) lies midway between the intersections \(a\) and \(b\), it is also the center of gravity of the three remaining intersections \(c\), \(d\), and \(e\). If, further, the point of contact of each \(S_{a}^{0}\) with \(C^{5}\) is denoted by \(B_{0}\), the following cases may occur.

\emph{A.} For the 800 \(S_{a}^{0}\) there are three possible cases:

\(\alpha\)) say \(c\) and \(d\) (or \(ce\) or \(de\)) lie at \(B_{0}\), or

\(\beta\)) say \(a\) and \(e\) (or \(ac\), \(ad\), \(bc\), \(bd\), \(be\)) lie at \(B_{0}\), or

\(\gamma\)) \(a\) and \(b\) lie at \(B_{0}\), and hence \(Q_{a}^{0}\) also lies at \(B_{0}\); and

\emph{B.} For the 225 \(Q_{a}^{0}\) there are 2 possible cases:

\(\delta\)) \(Q_{a}^{0}\) lies at \(e\) (or \(c\), \(d\)) and is the midpoint not only of \(ab\) but also of \(cd\), so that for the corresponding transversal we have \(S_{a}=S_{2}\), or

\(\varepsilon\)) \(Q_{a}^{0}\) lies where \(a\) and \(b\) come together, hence at \(B_{0}\), as in case (\(\gamma\).), so that for the corresponding transversal we have \(S_{a}=S_{a}^{0}\), that is, it touches \(C^{5}\) at \((ab)=Q_{a}^{0}\).

\noindent Here the question arises: \Sp{How often does each of these cases occur?} And in particular: \Sp{How many of the 225 points \(Q_{a}^{0}\) belong to case (\(\delta\)), and how many to case (\(\varepsilon\))?} Case (\(\delta\)) includes the points sought above (\Go{en-II38-s19}{§ 19}) and confirms the number given there. --- Similar questions are to be asked for the general base \(C^{m}\).

\Head{\SecKey{II38-s27}§ 27.}
By projection, the preceding propositions (\Go{en-II38-s26}{§ 26}) become propositions in which certain harmonic points \(N\) take the place of the midpoints \(Q\) under consideration. Namely, along with the base \(C^{m}\) an arbitrary straight line \(G\) is given (there it was \(G_{\infty}\)), and for the intersection \(R\) of the transversal \(S\) with this straight line \(G\) we take the fourth harmonic point \(N\) with respect to any two of the \(m\) intersections \(a\), \(b\), \(c\), \(d\), \(\ldots\) of \(S\) and \(C^{m}\).

But harmonic points can also be determined on the transversal in other ways, for example by taking, for any three of its \(m\) intersections \(a\), \(b\), \(c\), \(d\), \(\ldots\) with \(C^{m}\), the three fourth harmonic points \(N\) (\Go{en-II38-s11}{§ 11}, III.). This gives a total of \(\frac{1}{2}m(m-1)(m-2)\) points \(N\) on each transversal. If the transversal is then made to satisfy suitable conditions, we arrive at new curves, as well as at new properties of the base \(C^{m}\). I must, however, confine myself here to reporting briefly only a few of the easier results.

I. We may require that four of the \(m\) intersections \(a\), \(b\), \(c\), \(d\), \(\ldots\) be harmonic with one another. This leads to the following proposition:

\NFolio{S2}{593}``\Sp{The locus of the transversals \(S\) that cut a given curve \(C^{m}\) of degree \(m\) at 4 harmonic points is a curve of class \(\frac{1}{4}m(m-1)(m-2)(m-3)\),}
\[S^{\frac{1}{4}m(m-1)(m-2)(m-3)},\]
\Sp{which touches the base at each of its points of inflection with \(m-3\) branches, and also (if \(m>4\)) at many other points.}'' The point of contact of each \(S\) with the locus curve is easy to construct by means of the four tangents drawn to the base at the four harmonic intersections. Problem: \Sp{Determine the degree of the locus curve.}

\Sp{For the base \(C^{4}\), the locus of the straight lines \(S\) that cut it at 4 harmonic points \(abcd\) is accordingly a curve \(S^{6}\) of the sixth class that touches the base at its 24 points of inflection.} The \(12\cdot 6=72\) common tangents of the two curves are therefore just the 24 inflectional tangents of the base, since each counts for 3. \Sp{The curve \(S^{6}\) is of the thirtieth degree. Besides those 24 points of contact, it therefore has another 72 points (intersections) \(a_{0}(=a)\) in common with the base, and its tangent \(S\) at each of these \(a_{0}\) cuts the base not only there but also at three points \(b\), \(c\), \(d\) (which are harmonic with \(a_{0}\) and) whose corresponding tangents \(B\), \(C\), \(D\) meet at a point \(p\). Curves of the eighteenth degree can pass through the 72 points \(a_{0}\).} ``\Sp{How are the 72 points \(p\) situated?}'' --- If, in particular, the base \(C^{4}\) consists of 4 straight lines \(A\), \(B\), \(C\), and \(D\), the locus curve \(S^{6}\) splits into the three harmonic conic sections inscribed in the quadrilateral \(ABCD\). (Entwickelung der Abhängigkeit geometrischer Gestalten von einander. § 43) In the same way we get special results if the base \(C^{4}\) consists of \(C^{2}+2C^{1}\) or \(C^{2}+C_{1}^{2}\) or \(C^{3}+C^{1}\).

\Sp{For the base \(C^{5}\) the locus curve is \(=S^{30}\). It touches the base with two branches at each of its 45 points of inflection, and also touches it at 165 other points \(a\).} Hence:

``\Sp{An arbitrary curve of the fifth degree has in general 165 harmonic tangents for which the point of contact \(a\) and the three intersections \(b\), \(c\), \(d\) are harmonic.}''

For the base \(C^{m}\) we find in this way, apart from the inflectional tangents,
\[\frac{1}{4}m(m-2)(m-3)[m(m-1)^{2}-36]\]
tangents for which 4 of the \(m-1\) points, namely the point of contact \(a\) and the \(m-2\) intersections \(b\), \(c\), \(d\), \(\ldots\), are \NFolio{S2}{594}harmonic. Each case in which \(a\) is one of the harmonic points must, however, be counted twice, so that if the number of cases that include \(a\) is denoted by \(x\) and the number without \(a\) by \(y\), then \(2x+y\) is equal to the number just given. The locus curve touches the base at the \(x\) points \(a\). --- \Sp{Determine these numbers \(x\) and \(y\).}

II. If a tangent \(S\) touches the given base \(C^{4}\) at \(a\) and cuts it at \(b\), \(c\), and if we take the 3 fourth harmonic points \(\alpha\), \(\beta\), \(\gamma\) for these 3 points in such a way that
\[ab\alpha c;\quad abc\beta;\quad a\gamma bc\]
are harmonic:

``\Sp{Then the locus of the point \(\alpha\) is a curve of the thirty-second degree that touches the base in three points at its points of inflection and passes through the points of contact of its bitangents} (see p. 541, note).'' And

``\Sp{Then the common locus of the two points \(\beta\) and \(\gamma\) is a curve of the sixty-fourth degree that touches the base in three points with two branches at each of its 24 points of inflection, and also touches it (in two points) at each of the 56 points of contact of its 28 bitangents.}'' It follows further:

``\Sp{The curve of the fourth degree \(C^{4}\) has in general 64 tangents for which one intersection, \(b\), lies midway between the other, \(c\), and the point of contact, \(a\) (as in \Go{en-II38-s26}{§ 26}, VI. \(\alpha^{0}\)), and these particular tangents are parallel to the asymptotes of the curve of the sixty-fourth degree just mentioned.}''

If a tangent \(S\) touches the given base \(C^{5}\) at \(a\) and cuts it at \(b\), \(c\), \(d\), and if we determine the three points \(\delta\), \(\gamma\), \(\beta\) in such a way that
\[ab\delta c;\quad ab\gamma d;\quad ac\beta d\]
are harmonic:

``\Sp{Then the common locus of the 3 points \(\beta\), \(\gamma\), \(\delta\) is a curve of degree \(x\) that touches the base in three points with two branches at each of its 45 points of inflection and cuts it at the \(165\cdot 3=495\) intersections (\(b\), \(c\), \(d\)) of the 165 harmonic tangents mentioned above} (I.), \Sp{as well as at the 240 points of contact of its 120 bitangents, and also touches these bitangents doubly. Every tangent to the base for which two of the three intersections \(b\), \(c\), and \(d\) lie equally far from the point of contact \(a\) is parallel to an asymptote of that locus curve.}'' --- \Sp{Determine the degree \(x\).}

III. Any 4 points lying on a straight line, taken in their \NFolio{S2}{595}order \(a\), \(b\), \(c\), and \(d\), determine three different systems of points (systems in involution), as I call them, since there are three ways to regard the points as two pairs of conjugate points, namely
\[1.\quad ab\text{ and }cd;\quad 2.\quad ad\text{ and }bc;\quad 3.\quad ac\text{ and }bd.\]
The harmonic points belonging to both pairs of each system, respectively \(x\) and \(x_{1}\), \(y\) and \(y_{1}\), \(z\) and \(z_{1}\), where \(axbx_{1}\) and \(cxdx_{1}\), \(aydy_{1}\) and \(bycy_{1}\), \(azcz_{1}\) and \(bzdz_{1}\) are harmonic (\Go{en-II38-s17}{§ 17}), I have called ``\Sp{asymptotic points}.'' The first two systems, in which the asymptotic points are real, I have called ``\Sp{hyperbolic},'' and the third (3.), in which they are imaginary, ``\Sp{elliptic}.''

If we take, for every 4 of the \(m\) points \(a\), \(b\), \(c\), \(d\), \(\ldots\) that the given base \(C^{m}\) has in common with any transversal \(S\), the three pairs of asymptotic points \(x\) and \(x_{1}\), \(y\) and \(y_{1}\), \(z\) and \(z_{1}\), we have in all
\[\frac{1}{8}m(m-1)(m-2)(m-3)=\mu\text{ pairs, or }\frac{1}{4}m(m-1)(m-2)(m-3)=2\mu\]
individual asymptotic points, each of which is to be denoted by \(X\).

``\Sp{If the transversal \(S\) is turned about an arbitrary pole \(P\) chosen on it, the \(2\mu\) points \(X\) together describe a curve of degree \(3\mu\),}
\[X^{\frac{3}{8}m(m-1)(m-2)(m-3)},\]
\Sp{which has the pole \(P\) as a \(\mu\)-fold point,} etc.''

There may be particular transversals \(S_{x}(=S)\) for which an asymptotic point coincides with one of their \(m\) intersections. For example, the intersection \(e\) may be \(x\), so that \(aebx_{1}\) and \(cedx_{1}\) are harmonic. The system of points determined by the pairs \(a\) and \(b\), \(c\) and \(d\) then has the intersection \(e\) as an asymptotic point, or, in other words, these 5 intersections form an involution.

``\Sp{The locus of the transversals \(S_{x}\) for which an asymptotic point \(X\) lies on the base \(C^{m}\) itself, or for which 5 of their \(m\) intersections form an involution, is a curve}
\[S_{x}^{\frac{3}{8}m(m-1)(m-2)(m-3)(m-4)}.\text{“}.\]
''

For all these transversals \(S_{x}\) that have an asymptotic point \(x\) at an intersection \(e\) with the base (but not at a point of contact), we may ask: ``\Sp{What is the locus of the other asymptotic point \(x_{1}\) corresponding to \(x(=e)\)?}'' This locus will be a curve \(X_{1}^{n}\) of some degree \(n\); its intersections with the base \(C^{m}\) determine the \Sp{individual} transversals \(S_{xx_{1}}\) that have a pair of conjugate asymptotic points \(x\) and \(x_{1}\) on the base. The problem will be easier to answer if we first solve the following: \NFolio{S2}{596}\Sp{If on every tangent \(S\) to the base \(C^{m}\) we take the fourth harmonic point \(\alpha\) to the point of contact \(a\) with respect to any two of the \(m-2\) intersections \(b\), \(c\), \(d\), \(\ldots\), find the common locus of all these points \(\alpha\).}

\Sp{Remark.} I should add here that I have not adequately proved some of the propositions put forward in this paper, so they could possibly be wrong. Should that be so, the novelty and difficulty of the subject, especially in view of the synthetic approach I have followed, may excuse me to some extent. In the last three sections in particular I have allowed myself a few bold inferences, as, for example, in arriving at proposition (V. \emph{d.}) in \Go{en-II38-s26}{§ 26}. If this proposition is not true in general, then several of the propositions that precede it are not right in every part either.

\selectlanguage{english}\frenchspacing
\UnitStart{II39}{No. 39}{39. Problems on the Preceding Paper (1854)}
\Source{\emph{J.~reine angew. Math.} 47 (1854), pp.~106--108}
\PaperTitle{\NFolio{S2}{599}Problems and Propositions Relating to the Preceding Paper.}
To the many questions already raised here and there in the paper, the following may be added.

\SecKey{II39-s1}1. If a curve of the fourth degree is to have a center \(\mathfrak{M}\) and pass through 9 given points \(p\), what then is the locus of \(\mathfrak{M}\)? And: How many curves of the fourth degree that have centers pass through 10 given points \(p\)? (\Go{en-II39-s5}{§ 5} and cf. \Go{en-II39-s7}{§ 7}). --- The analogous questions for curves of higher degree.

\SecKey{II39-s2}2. How many diameters \(D\) of a curve of the fourth degree make any given angle \(\alpha\) with their conjugate direction? How many when \(\alpha=90^{0}\)? For \(\alpha=0\) they are the 4 asymptotes (\Go{en-II38-s17}{§ 17}).

\SecKey{II39-s3}3. How many pairs of conjugate diameters does the curve \(C^{m}\) of degree \(m\) have? The conic section \(C^{2}\) has infinitely many; \(C^{3}\) has one pair; \(C^{4}\) has 3 pairs (\Go{en-II38-s17}{§ 17}); what comes next?

\SecKey{II39-s4}4. For a given base \(C^{3}\) of the third degree, what is the locus of the pole \(P\) whose two polars \(A^{2}\) and \(J^{2}\) touch each other (\Go{en-II38-s15}{§ 15})? --- The corresponding question for bases of higher degree.

\SecKey{II39-s5}5. If arbitrary transversals \(S\) are drawn from a fixed point \(P\) through a given curve \(C^{m}\) of degree \(m\), and the tangents \(A\), \(B\), \(C\), \(\ldots\) are drawn to the curve at the \(m\) intersections \(a\), \(b\), \(c\), \(\ldots\), the tangents intersect one another at \(\frac{1}{2}m(m-1)\) points \(Q\), and the locus of these points is a curve \(Q^{x}\) of some degree \(x\). And if from each point \(P\) of a fixed straight line \(G\) we draw the \(m(m-1)\) tangents to the same given curve \(C^{m}\), whose points of contact determine a total of \(\frac{1}{2}m(m-1)[m(m-1)-1]\) chords of contact \(\mathfrak{S}\), the locus of these chords is a curve \(\mathfrak{S}^{x}\) of class \(x\). In both cases \(x\) has the same value. Find the number \(x\). --- For \(m=3\) we have \(x=9\) (\Go{en-II38-s15}{§ 15}).

\SecKey{II39-s6}\NFolio{S2}{600}6. Find the locus of the transversals \(S\) that cut a given curve of degree \(m\) at three pairs of points belonging to a system of points (forming an involution).

\SecKey{II39-s7}7. In \Go{en-II38-s15}{§ 15}, II, p. 532, note, it was pointed out that the two polars \(A^{2}\) and \(J^{2}\) of the same pole \(P\) with respect to the given base \(C^{3}\) can be conic sections of any kind, depending on the position of the pole relative to the conic section \(E^{2}\) described in more detail there. Indeed, not only can they be ellipses, hyperbolas, or parabolas, but as such they can also have any shape at all. More precisely, this is how matters stand.

\emph{a.} \Sp{If the polars \(A^{2}\) and \(J^{2}\) are to be parabolas, the locus of the pole \(P\) is the curve \(E^{2}\).} \emph{b.} \Sp{If they are to be equilateral hyperbolas, the locus of the pole is a definite straight line \(H\).} \emph{c.} \Sp{If they are to be circles, only a single pole \(P_{0}(=P)\) satisfies the condition; it is also the pole of the straight line \(H\) with respect to the conic section \(E^{2}\).} \emph{d.} \Sp{If \(A^{2}\) and \(J^{2}\) are to be similar to any given conic section \(C^{2}\), then the locus of the pole \(P\) is always a conic section \(P^{2}\) that touches the conic section \(E^{2}\) doubly (at imaginary points) and has that straight line \(H\) as its (ideal) chord of contact with it. --- Thus, if we give the conic section \(C^{2}\) all its different shapes in turn, we get a family of locus curves \(P^{2}\) for the pole \(P\), or rather a pencil \(B(P^{2})\). These curves all touch one another at the same two points, have the straight line \(H\) as their chord of contact, and share that line and the pole \(P_{0}\) as a polar and pole. In particular, they include the curve \(E^{2}\), as well as the straight line \(H\) and the pole \(P_{0}\) itself, as transitional and limiting members: \(E^{2}\) as the transition of the polars \(A^{2}\) and \(J^{2}\) from hyperbolas to ellipses, \(H\) as the limit of the hyperbolas, and \(P_{0}\) as the limit of the ellipses.}

If the given curve \(C^{3}\) has three real asymptotes \(A\), \(B\), and \(C\), the straight line \(H\) and the pole \(P_{0}\) can be found as follows. If \(\alpha\), \(\beta\), \(\gamma\) are the feet of the perpendiculars dropped from the vertices \(a\), \(b\), \(c\) of the trilateral \(ABC\) to the opposite sides \(A\), \(B\), \(C\), then the intersections of the 3 pairs of straight lines \(\alpha\beta\) and \(C\), \(\alpha\gamma\) and \(B\), \(\beta\gamma\) and \(A\) lie on the required straight line \(H\). Or, this straight line is also the line of equal powers of the circles circumscribed about the triangles \(abc\) and \(\alpha\beta\gamma\). If we draw the tangents to the circumscribed circle at the vertices of the triangle \(abc\), these form a new triangle \(a_{1}b_{1}c_{1}\), and the three straight lines \(aa_{1}\), \(bb_{1}\), \(cc_{1}\) meet at the required pole \(P_{0}\). --- If, in particular, the triangle of asymptotes \(ABC=abc\) is \Sp{equilateral}, so that \(E^{2}\) is its inscribed circle, then \NFolio{S2}{601}all the locus curves, \(B(P^{2})\), are circles concentric with it, \(P_{0}\) is their common center, and the straight line \(H\) is \(=G_{\infty}\). Hence: \Sp{For a curve of the third degree whose asymptotes form an equilateral triangle \(abc\), the points of contact of each set of 6 parallel tangents lie on an equilateral hyperbola. If 6 tangents are drawn to the curve from a point on the circle circumscribed about the triangle \(abc\), their points of contact lie on a hyperbola whose angle between the asymptotes is \(=60^{0}\); and if the 6 tangents are drawn to the curve from the center \(P_{0}\) of this circle, their points of contact lie on a circle.}

What must the triangle of asymptotes \(abc\) be like for the pole \(P_{0}\) to be a focus of the conic section \(E^{2}\) (and hence also of all the conic sections \(P^{2}\))?

For all curves of the third degree that share the asymptotes of the given curve (whether they are real or imaginary), the locus curves \(B(P^{2})\) remain the same (\Go{en-II38-s22}{§ 22}). This leads to further consequences if we take the special curves of the third degree into account.

\SecKey{II39-s8}8. ``\Sp{All curves of the third degree that pass through the following 7 points of a given triangle, namely 1) its center of gravity, 2) its vertices, and 3) the points at infinity of its sides, have congruent triangles of asymptotes. These triangles are similar to the given triangle and similarly situated, and their sides are to the corresponding sides of the given triangle as \(2:3\).}'' --- There is an analogous proposition for the complete \(m\)-side and curves of degree \(m\). For example, in the case of the complete quadrilateral, the curves of the fourth degree must pass not only through the 6 vertices and the points at infinity of the 4 sides, but also through the 3 points \(p\) described above (\Go{en-II38-s18}{§ 18}, II (p. 553)), and thus through 13 given points in all.

\selectlanguage{english}\frenchspacing
\UnitStart{II40}{No. 40}{40. Bitangents of Quartics (1855)}
\Source{\emph{J.~reine angew. Math.} 49 (1855), pp.~265--272}
\PaperTitle{\NFolio{S2}{605}Properties of Curves of the Fourth Degree Concerning Their Bitangents.\Fn{I already presented a brief abstract of this paper to the Academy of Sciences in Paris on July 25, 1853; see the Comptes rendus hebdomadaires of that date.}}
Since \Name{Poncelet} first drew attention to the existence of bitangents of algebraic curves\Fn{\Name{Crelle}'s Journal f. d. Mathem. vol. VIII, pp. 401--406.}, little has yet been done to investigate their most essential properties. It was easy to deduce their number from the number of points of inflection with the aid of the theory of reciprocal polars, which we owe to that same great geometer. In this connection I set up the three equations that hold between the degree, the class, the numbers of double points and cusps, and the numbers of bitangents and inflectional tangents of every algebraic curve\Fn{Monatsbericht der Akademie der Wissenschaften zu Berlin, August 1848; and \Name{Crelle}'s Journal vol. XLVII, p. 1. (Cf. vol. II, \Go{en-f-S2-495}{p. 495} of this edition.)}. It was not without effort that \Name{Jacobi} managed to prove the number of bitangents \Sp{directly} and analytically\Fn{\Name{Crelle}'s Journal vol. XL, p. 237.}. It may be harder still to investigate their general properties, as the mathematicians who have already worked on the subject will know best. Several years ago I tried to find, by a synthetic method, how the 28 bitangents of the general curve of the fourth degree are related to one another. I arrived at results that both uncover the source of the difficulty inherent in the subject and make it easy to see the right points of attack for treating it effectively. The results rest on peculiarly interwoven combinations of the given elements, some of them unusual. The few attempts on the same subject that others have already published have little in common with my work. The statements that follow \NFolio{S2}{606}may give a rough idea of my results, as well as opening up the way and the means that lead to their proof. By the usual analytical treatment that proof was no doubt difficult, but it can now be given easily with the aid of the main theorems on polar envelopes of algebraic curves in the paper of mine already cited.

I. Let us take a general curve of the fourth degree, \(C^{4}\). Taken two at a time, its 28 bitangents \(t\) give 378 pairs. Let each pair be called \(\pi\) and the point of intersection of each pair be called \(p\); there are then likewise 378 points \(p\). Let \(m\) and \(n\), \(m_{1}\) and \(n_{1}\) be the points of contact of a pair of tangents \(\pi\) with the curve. Join the points on each tangent to those on the other by two pairs of straight lines \(mm_{1}\) and \(nn_{1}\), \(mn_{1}\) and \(nm_{1}\), and call the intersections of the two pairs \(q\), \(r\). Then to every pair of tangents \(\pi\) there belong three points \(p\), \(q\), \(r\).

II. The 378 points \(p\), and with them the 378 pairs \(\pi\), fall by a definite law into groups \(G\) of 6, giving 63 groups \(G\), no two of which have a point \(p\) or a pair \(\pi\) in common.

``\Sp{The 6 points \(p\) of each group \(G\) lie on a conic section, \(G^{2}\), giving 63 conic sections \(G^{2}\) in all.}''

The \(6p\) belonging to a group depend on 12 different tangents \(t\), that is, on 6 pairs \(\pi\) with no tangent in common, so that no two of the \(6p\) in each group lie on the same tangent.

III. The 8 points of contact of any two pairs of tangents \(\pi\) belonging to the same group always lie on a conic section, \(B^{2}\), so that \(\frac{1}{2}6\cdot 5=15\) conic sections \(B^{2}\) belong to each group. The 63 groups should accordingly give \(63\cdot 15=945\) conic sections \(B^{2}\); but each is counted three times in this way, and so there are only 315 distinct conic sections \(B^{2}\) in all. That is:

``\Sp{Among the 28 bitangents \(t\) of a curve of the fourth degree \(C^{4}\), there are in general 315 sets of 4 whose 8 points of contact all lie on a conic section \(B^{2}\).}''

IV. ``\Sp{The 18 points belonging to each group \(G\), namely the \(6p\), \(6q\), and \(6r\)} (I.), \Sp{all lie on a curve of the third degree \(G^{3}\), so that there are 63 curves \(G^{3}\).}''

Each curve \(G^{3}\) cuts the given curve \(C^{4}\) at 12 points \(a\), giving \(63\cdot 12=756\) definite points \(a\) in all. Each point \(a\) has the property \Sp{that a conic section \(A^{2}\) can touch the given curve \(C^{4}\) there in four points and also touch it simply} (that is, \Sp{in two points}) \Sp{at two other definite points \(b\) and \(c\).} Thus:

\NFolio{S2}{607}``\Sp{If a conic section \(A^{2}\) is to touch a given curve of the fourth degree \(C^{4}\) in four points at a point, \(a\), and also touch it simply at two other points, \(b\) and \(c\), there are in general 756 solutions.}''

If we draw the straight lines \(ab\), \(ac\), and \(bc\) between the three points \(a\), \(b\), and \(c\) of each such set, and draw the tangents \(A\) and \(A_{1}\) to the curves \(C^{4}\) and \(G^{3}\) at the point \(a\), \Sp{then the four straight lines \(ab\), \(A\), \(ac\), \(A_{1}\) are harmonic, so \(A_{1}\) is determined by the other three; and the point of intersection, \(d\), of the straight lines \(A\) and \(bc\) lies on the curve \(G^{3}\), so that we get 12 new points \(d\) on that curve.}

``\Sp{The 84 straight lines belonging to each group \(G\), namely the 6 pairs of tangents \(\pi\) (\(=12\) straight lines \(t\)), the 6 sets of 4 straight lines \(mm_{1}\), \(nn_{1}\), \(mn_{1}\), and \(nm_{1}\), the 12 tangents \(A\), and finally the 12 sets of 3 straight lines \(ab\), \(ac\), and \(bc\), are all touched by a curve of the third class \(K^{3}\) (and of the sixth degree). More precisely, it touches the straight lines \(ab\) and \(ac\) at the points \(b\) and \(c\) themselves, so that the \(12b\) and \(12c\) are also its 24 points of intersection with the given curve \(C^{4}\).}'' ``\Sp{There are 63 curves \(K^{3}\) in all.}''

The two curves \(G^{3}\) and \(K^{3}\) belonging to each group have an interesting close relation to one another, of which I will give only a few brief indications here. Let each of the 9 points of inflection of the curve \(G^{3}\) be denoted by \(w\) and its inflectional tangent by \(W\). Through each \(w\) pass three tangents \(Q\), \(Q_{1}\), \(Q_{2}\) to the curve, whose points of contact \(q\), \(q_{1}\), \(q_{2}\) lie on a straight line \(R_{1}\); let the intersection of \(W\) and \(R_{1}\) be called \(p\). For the curves \(K^{3}\), let each of the 9 cuspidal tangents be denoted by \(R\) and its cusp by \(r\). Each \(R\) cuts the curve at three points \(q\), \(q'\), \(q''\), whose corresponding tangents \(Q\), \(Q'\), \(Q''\) meet at a point \(w_{1}\); let the straight line \(rw_{1}\) be called \(P\). \Sp{Now the curves \(G^{3}\) and \(K^{3}\) are so related that they touch each other at the 9 points \(q\), and so have the \(9Q\) as their tangents at the points of contact. Further, both the 9 pairs of points \(w\) and \(w_{1}\) and the 9 pairs of straight lines \(R\) and \(R_{1}\) coincide; and both the 4 straight lines \(WQ'QQ''\) and the 4 points \(rq_{1}qq_{2}\) are harmonic, so that the 4 points \(pq'qq''\) and the 4 straight lines \(PQ_{1}QQ_{2}\) are harmonic as well.} --- I leave the further relations of the two curves for a fuller discussion on a more suitable occasion.

V. The 63 groups \(G\) (II.) fall by a certain law into systems, \(S\), of 3, in such a way that with any two groups there goes \Sp{always a third group, but only one definite third group,} \NFolio{S2}{608}that forms a system \(S\) with them. The number of systems is therefore \(=651\), and each group occurs in 31 systems.

For a certain reason we can put the systems into two divisions and distinguish them accordingly by \(S_{1}\) and \(S_{2}\). The first division then contains 315 systems \(S_{1}\) and the second 336 systems \(S_{2}\), and each group occurs in 15 systems \(S_{1}\) and 16 systems \(S_{2}\). The systems in the two divisions differ, among other things, as follows:

\SecKey{II40-s1}1. The three groups of each system \(S_{1}\) always have four bitangents \(t\) in common, and these are four that form two pairs \(\pi\) in each group. For example, if \(u\), \(x\), \(y\), and \(z\) are the four common tangents \(t\), then, say, \(ux\) and \(yz\) must be pairs of the first group, \(uy\) and \(xz\) of the second, and \(uz\) and \(xy\) of the third. A conic section \(B^{2}\) thus always passes through the 8 points of contact of four such tangents \(u\), \(x\), \(y\), \(z\) (III.). Together the three groups include all 28 bitangents \(t\) and use four of them, \(u\), \(x\), \(y\), and \(z\), three times.

\SecKey{II40-s2}2. By contrast, the three groups of each system \(S_{2}\) contain only 18 bitangents \(t\) between them, since each of these belongs to two groups, so that any two groups have six tangents in common. Or, if we denote the 18 tangents by \(a\), \(a_{1}\), \(a_{2}\), \(a_{3}\), \(a_{4}\), \(a_{5}\); \(b\), \(b_{1}\), \(\ldots\) \(b_{5}\); \(c\), \(c_{1}\), \(\ldots\) \(c_{5}\), then, for example,
\[\begin{aligned}&ab, a_{1}b_{1}, a_{2}b_{2}, a_{3}b_{3}, a_{4}b_{4}, a_{5}b_{5}\text{ are pairs of the first,}\\&ac, a_{1}c_{1}, a_{2}c_{2}, a_{3}c_{3}, a_{4}c_{4}, a_{5}c_{5}\text{ are pairs of the second,}\\&bc, b_{1}c_{1}, b_{2}c_{2}, b_{3}c_{3}, b_{4}c_{4}, b_{5}c_{5}\text{ are pairs of the third}\end{aligned}\]
group.

Apart from this difference, all the systems have the following property in common:

``\Sp{If we choose an arbitrary pair of tangents \(\pi\) from each of the three groups of a system \(S\), their 12 points of contact always lie on a curve of the third degree, \(B^{3}\).}''

By combination alone, then, each system \(S\) should have
\[6\cdot 6\cdot 6=216\]
curves \(B^{3}\) associated with it, and there ought to be
\[651\cdot 216=140616\]
curves \(B^{3}\) in all. But one and the same curve is counted more or less often, so the number of distinct curves \(B^{3}\) is considerably smaller. Moreover, \(B^{3}\) is not always a curve of general form; in most cases it consists of a conic section and a straight line, or of three straight lines. \NFolio{S2}{609}These conic sections are none other than the 315 conic sections \(B^{2}\) above (III.), and the straight lines are only the 28 bitangents \(t\) themselves. The details are as follows.

For each system \(S_{1}\), where we may denote each of the four common tangents \(u\), \(x\), \(y\), \(z\) by \(t_{0}\) and the conic section \(B^{2}\) through their 8 points of contact by \(B_{0}^{2}\), the 216 curves \(B^{3}\) are made up as follows:

\emph{a}) 4 consist of three straight lines, namely \(uxy\), \(uxz\), \(uyz\), and \(xyz\);

\emph{b}) 4 consist of \(B_{0}^{2}+t_{0}\), that is, each consists of \(B_{0}^{2}\) and one of the straight lines \(u\), \(x\), \(y\), or \(z\);

\emph{c}) 48 consist of \(B^{2}+t_{0}\), each made up of one of the straight lines \(u\), \(x\), \(y\), \(z\) and one conic section \(B^{2}\); and

\emph{d}) 160 are proper curves \(B^{3}\).

\noindent In each system \(S_{2}\), by contrast, the 216 \(B^{3}\) are made up as follows:

\emph{e}) 6 consist of three straight lines each, namely \(abc\), \(a_{1}b_{1}c_{1}\), \(\ldots\), \(a_{5}b_{5}c_{5}\);

\emph{f}) 90 consist of \(B^{2}+t\), each made up of a \(B^{2}\) and one of the 18 straight lines \(a\), \(a_{1}\), \(\ldots\), \(a_{5}\); \(b\), \(b_{1}\), \(\ldots\), \(b_{5}\); \(c\), \(c_{1}\), \(\ldots\), \(c_{5}\); and

\emph{g}) 120 are proper curves \(B^{3}\).

\noindent This would give in all:

\(\alpha\). Curves \(B^{3}\) that consist of three straight lines (\emph{a} and \emph{e}):
\[315\times 4+336\times 6=3276,\]
which is just the number of combinations of the 28 bitangents \(t\) taken three at a time, \(=28\cdot 27\cdot 26:6=3276\).

\(\beta\). Curves \(B^{3}\) that consist of \(B_{0}^{2}+t_{0}\), where the conic section \(B_{0}^{2}\) passes through the points of contact of the tangent \(t_{0}\) (\emph{b}):
\[315\times 4=1260.\]

\(\gamma\). Curves \(B^{3}\) that consist of \(B^{2}+t\), where \(B^{2}\) does not pass through the points of contact of \(t\) (\emph{c} and \emph{f}):
\[315\times 48+336\times 90=45360.\]

\(\delta\). Proper curves \(B^{3}\) that do not split into parts (\emph{d} and \emph{g}):
\[315\times 160+336\times 120=90720,\]
bringing the total to the number 140616 given above.

\(\gamma^{0}\). Now since there are only 315 conic sections \(B^{2}\) (III.), but 45360 occur in (\(\gamma\).), each of them must be used 144 times. And since it is combined each time with one of the 24 tangents \(t\) through whose points of contact it does \Sp{not} pass, it must occur \(144:24=6\) times with each of these tangents. Thus (\(\gamma\).) contains only
\[45360:6=7560\]
distinct \(B^{2}+t\), of which each set of 24 still has the same conic section \(B^{2}\) and differs only in the tangent \(t\).

\NFolio{S2}{610}\(\delta^{0}\). Since, further, in (\(\delta\).) each curve \(B^{3}\) passes through the points of contact of 6 tangents \(t\), which occur 15 times as 3 pairs \(\pi\), each such curve is counted 15 times, so there are only
\[90720:15=6048\]
distinct proper curves \(B^{3}\).

Thus the numbers of distinct curves \(B^{3}\) are
\[\begin{array}{ll}{}[\alpha.]&3276,\text{ each consisting of }3t;\\{}[\beta.]&1260,\text{ consisting of }B_{0}^{2}+t_{0};\\{}[\gamma^{0}.]&7560,\text{ consisting of }B^{2}+t,\text{ and }\\{}[\delta^{0}.]&6048\text{ proper curves }B^{3};\end{array}\]
for a total \(=18144\).

The main result is contained in (\(\delta^{0}\).), namely:

``\Sp{Among the 28 bitangents \(t\) of a curve of the fourth degree there are in general 6048 sets of 6 whose 12 points of contact lie together on a proper curve of the third degree \(B^{3}\) that does not split into parts.}''

VI. The 63 groups \(G\) (II.) also fall into systems, \(S[4]\), of 4, in such a way that with any three groups that do not already form a system \(S\) as above (V.) there always goes \Sp{one, and only one,} definite fourth group that forms a system \(S[4]\) with them. Thus the fourth group must not form a system \(S\) with any two of the first three groups either. There are 9765 systems \(S[4]\) in all. Among other things, they have the following property in common:

``\Sp{If we choose an arbitrary pair of tangents \(\pi\) from each of the four groups of a system \(S[4]\), their 16 points of contact always lie on a curve of the fourth degree \(B^{4}\).}''

VII. In the same way the 63 groups fall into systems, \(S[5]\), of 5, in such a way that with any four groups that do not form among themselves either a system \(S\) (V.) or a system \(S[4]\) (VI.) there goes \Sp{always one, and only one, definite} fifth group that forms a system \(S[5]\) with them. This fifth group does not form one of the preceding systems with either two or three of those four groups. There are 109368 systems \(S[5]\). They have the following property:

``\Sp{If we choose an arbitrary pair of tangents \(\pi\) from each of the five groups of such a system \(S[5]\), their 20 points of contact always lie on a curve of the fifth degree \(B^{5}\).}''

\NFolio{S2}{611}VIII. Likewise, the 63 groups fall further into systems \(S[6]\) of 6, so that with any five groups that form none of the preceding systems among themselves there goes \Sp{always one, and only one,} definite sixth group, which likewise does not form one of the preceding systems with 2, 3, or 4 of those 5 groups. The number of systems \(S[6]\) is \(= 874944\).

``\Sp{If, in such a system \(S[6]\), we choose six pairs of tangents \(\pi\) arbitrarily, but one from each group, their 24 points of contact always lie on a curve of the sixth degree \(B^{6}\).}''

IX. Finally, the 63 groups also fall into systems \(S[7]\) of 7 groups, so that with any six groups that form none of the preceding systems among themselves there always goes \Sp{one definite} seventh group, which likewise does not form one of the earlier systems with any 2, 3, 4, or 5 of those 6 groups. The number of systems \(S[7]\) is \(= 3999744\).

``\Sp{If we choose seven pairs of tangents arbitrarily from the seven groups of such a system \(S[7]\), one from each group, their 28 points of contact always lie on a curve of the seventh degree \(B^{7}\).}''

There are no further systems of 8, 9, \(\ldots\) groups.

\Sp{Remark.} When it is said above (VI, VII, VIII, and IX.) that the 16, 20, 24, 28 points of contact lie on a curve \(B^{4}\), \(B^{5}\), \(B^{6}\), \(B^{7}\), this does not mean that these curves are determined by those points (as was the case in (V.))---in fact, infinitely many curves of the same degree pass through the same points---but only that the points have the particular property that such curves can pass through them. For if the same number of points are chosen arbitrarily on the given curve \(C^{4}\), no curves of the respective degrees indicated will pass through them. As is well known, of the \(4n\) points of intersection that a curve \(B^{n}\) of degree \(n\) can have with the given curve \(C^{4}\), only \(4n-3\) may be chosen arbitrarily, since those already determine the other 3.

X. The foregoing gives rise, among other things, to the following questions or problems.

1. \Sp{What results do we get if the systems in} (VI.), (VII.), (VIII.) \Sp{and} (IX.) \Sp{are discussed as fully as was done above in} (V.) \Sp{with the systems \(S\)?} Or, in particular, we may ask: ``\Sp{How often can we find, among the 28 bitangents \(t\), 8, 10, 12, or 14 whose 16, 20, \NFolio{S2}{612}24, or 28 points of contact lie respectively on a proper curve \(B^{4}\), \(B^{5}\), \(B^{6}\), or \(B^{7}\)?}''

2. \Sp{How are the 63 conic sections \(G^{2}\)} (II.) \Sp{situated relative to one another?}

\SecKey{II40-s3}3. \Sp{How are the 63 curves of the third degree \(G^{3}\)} (IV.) \Sp{related to one another?} And

\SecKey{II40-s4}4. \Sp{What relation do the 63 curves of the third class \(K^{3}\)} (IV.) \Sp{have to one another in their positions?}

Berlin, October 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II41}{No. 41}{41. Problems and Theorems (1855) (1855)}
\Source{\emph{J.~reine angew. Math.} 49 (1855), pp.~273--278}
\PaperTitle{\NFolio{S2}{615}Problems and Theorems.}
\SecKey{II41-s1}1. ``\Sp{If a conic section is to be drawn through three given points so as to osculate (touch in three points) a given curve of degree \(n\) at some point, then in general there are}
\[3n(n-1)\]
\Sp{solutions.}'' --- If, in particular, the three given points come to lie on the given curve itself, the number of solutions decreases by 2 for each point that comes onto the curve, so that if all three lie on it, the number of solutions is only \(= 3n(n-1)-6 = 3(n+1)(n-2)\).

\SecKey{II41-s2}2. \Sp{How many conic sections are there that osculate a given curve of degree \(n\) at some point and in addition either}

\(a\). \Sp{pass through two given points and touch a given line; or}

\(b\). \Sp{pass through one given point and touch two given lines; or}

\(c\). \Sp{touch three given lines?}

\SecKey{II41-s3}3. ``\Sp{If a conic section is to be drawn through three given points so as to touch a given curve of degree \(n\) at two points, then in general there are}
\[\frac{1}{2}(n-1)n(n+1)(n+2)-4(n-1)n = \frac{1}{2}(n^{4}+2n^{3}-9n^{2}+6n)\]
\Sp{solutions.}'' --- If one or two or all three of the given points, which we may call \(a\), \(b\), \(c\), come to lie on the given curve, the number of solutions decreases in steps; for \NFolio{S2}{616}some of the conic sections that solve the problem then touch the curve at the given points themselves, and with each such contact two of the conic sections in the count coalesce into one. If, for example, the first point \(a\) lies on the curve, \(n^{2}+n-4\) of these conic sections touch it at \(a\) itself, and so the number of solutions likewise decreases by \(n^{2}+n-4\). Or, if we count only those conic sections that do not touch at \(a\), their number is less than the total above by
\[2(n^{2}+n-4).\]
And if the second point \(b\) now also comes onto the given curve, the number of conic sections that touch at neither \(a\) nor \(b\) decreases again by
\[2(n^{2}+n-6);\]
and if the third point \(c\) comes onto the curve as well, the number of conic sections that do not touch at \(a\), \(b\), or \(c\) decreases once more by
\[2(n^{2}+n-8),\]
so that only
\[\frac{1}{2}(n^{4}+2n^{3}-21n^{2}-6n+72) = \frac{1}{2}(n-3)(n-2)(n+3)(n+4)-2(n-3)n\]
such conic sections are left, since the reductions add up to
\[6(n^{2}+n-6).\]
The other conic sections reduce to \(n^{2}+n-8\) each that touch at \(a\), \(b\), or \(c\), respectively, and a further three that touch at \(a\) and \(b\), \(a\) and \(c\), and \(b\) and \(c\), respectively; counting the former twice and the latter four times gives, as it should,
\[3(n^{2}+n-8)\times 2+3\times 4 = 6(n^{2}+n-6).\]
But if these conic sections (the ones touching at \(a\), \(b\), or \(c\)) are also counted only once, which comes to \(= 3(n^{2}+n-7)\), then the total number of conic sections is only
\[\frac{1}{2}(n^{4}+2n^{3}-15n^{2}+30) = \frac{1}{2}nn(n-3)(n+5)+15,\]
and
\[3(n^{2}+n-5)\]
conic sections must then be counted as having disappeared.

The reader will notice that the proposition above includes, among others, the familiar special theorem ``\Sp{that in general four conic sections pass through three given points and touch a given conic section doubly (or touch two given lines).}''

\SecKey{II41-s4}\NFolio{S2}{617}4. The preceding account (3.) gives the following special propositions:

I. ``\Sp{If a conic section is to osculate a given curve of degree \(n\) at a given point \(a\) (on the curve) and also touch it at two other points, then in general there are}
\[\frac{1}{2}(n^{4}+2n^{3}-21n^{2}-6n+72)\]
\Sp{solutions.}'' And

II. ``\Sp{If the conic section is to touch the given curve in four points at a given point \(a\) and also touch it (simply) at some other point, then in general there are}
\[n(n+1)-8\]
\Sp{solutions.}''

\SecKey{II41-s5}5. Similarly, proposition (1.) gives the following special proposition:

``\Sp{If a conic section is to osculate a given curve of degree \(n\) at a given point \(a\) and also at some other point, there are}
\[3n(n-1)-9\]
\Sp{solutions.}''

\SecKey{II41-s6}6. \Sp{How many conic sections are there that touch a given curve of degree \(n\) doubly and in addition either}

\(a\). \Sp{pass through two given points and touch a given line; or}

\(b\). \Sp{pass through one given point and touch two given lines; or}

\(c\). \Sp{touch three given lines?}

\SecKey{II41-s7}7. In connection with propositions (1.) and (3.) above, let us also single out the following special cases:

I. ``\Sp{If a curve of degree \(2n\) has three \(n\)-fold points but no other multiple points, and a conic section is to pass through those three points and also either}

\(a\)) \Sp{osculate the curve at some other point, then the number of solutions is \(= 3n(n-2)\); or}

\(b\)) \Sp{touch the curve at two other points, then the number of solutions is \(= \frac{1}{2}n(n-2)(n-3)(n+3)\).}''

II. ``\Sp{If a curve of degree \(2n\) has two \(n\)-fold points and one \((n-1)\)-fold point but no other multiple points, and} \NFolio{S2}{618}\Sp{a conic section is to pass through those points and also either}

a) \Sp{osculate the curve at some other point, then the number of solutions is \(= 3(n+1)(n-1)\); or}

b) \Sp{touch the curve at two other points, then the number of solutions is \(= \frac{1}{2}(n+1)(n-1)(n-2)(n+4)\).}''

III. ``\Sp{If a curve of degree \((2n-1)\) has three \((n-1)\)-fold points but no other multiple point, and a conic section is to pass through those points and also either}

a) \Sp{osculate the curve at some other point, then the number of solutions is \(= 3(n+1)(n-1)\); or}

b) \Sp{touch the curve at two other points, then the number of solutions is \(= \frac{1}{2}(n+1)(n-1)(n-2)(n+4)\).}''

IV. ``\Sp{If a curve of degree \((2n-1)\) has one \(n\)-fold point and two \((n-1)\)-fold points but no other multiple point, and a conic section passing through those points is to either}

a) \Sp{osculate the curve at some other point, then the number of solutions is \(= 3n(n-2)\); or}

b) \Sp{touch the curve at two other points, then the number of solutions is \(= \frac{1}{2}n(n-2)(n-3)(n+3)\).}''

\SecKey{II41-s8}8. \Sp{Given any two circles of curvature of a conic section in size and position, find the locus of its center.} --- ``\Sp{The locus of the line joining each pair of points at which the conic section osculates the circles is a curve of the sixth class.}''

\SecKey{II41-s9}9. ``\Sp{The \(n\)-gons of greatest perimeter inscribed in an ellipse have the same perimeter} (see vol. 37, pp. 189--191 of \Name{Crelle}'s Journal)\Fn{Cf. vol. II, \Go{en-f-S2-418}{p. 418} of this edition.}. \Sp{Find this perimeter when the ellipse is given.}''

\SecKey{II41-s10}10. I. \Sp{Of all the triangles of greatest area inscribed in a given ellipse, determine the one whose perimeter is a maximum or a minimum.}

II. \Sp{Of all the triangles of greatest perimeter inscribed in a given ellipse, find the one whose area is a maximum or a minimum.} Or, more generally:

\SecKey{II41-s11}\NFolio{S2}{619}11. I. \Sp{Of all the \(n\)-gons of greatest area inscribed in a given ellipse, find the one whose perimeter is a maximum or a minimum.} And

II. \Sp{Of all the \(n\)-gons of greatest perimeter inscribed in a given ellipse, find the one whose area is a maximum or a minimum.}

For the quadrilateral, the latter question (II.) has already been answered in my paper cited above (see vol. 37, p. 184 of \Name{Crelle}'s Journal)\Fn{Cf. vol. II, \Go{en-f-S2-413}{p. 413} of this edition.}: ``\Sp{The area of the quadrilateral is a maximum or a minimum according as its sides are parallel to the equal conjugate diameters or to the axes of the ellipse.}'' But the first question (I.) is also easy to answer for the quadrilateral, and in almost the same words:

``\Sp{Of all the quadrilaterals of greatest area inscribed in an ellipse, the one whose perimeter is a maximum, say \(= u\), has the axes of the ellipse as its diagonals (or has its sides parallel to the equal conjugate diameters); the one whose perimeter is a minimum, \(= u_{1}\), on the other hand, has the equal conjugate diameters of the ellipse as its diagonals (or has its sides parallel to the axes).}'' Here, if \(a\) and \(b\) are the semi-axes of the ellipse,
\[u = 4\sqrt{a^{2}+b^{2}}; \quad u_{1} = 2(a+b)\sqrt{2},\]
and hence
\[u^{2}-u_{1}^{2} = 8(a-b)^{2}.\]

\SecKey{II41-s12}12. ``\Sp{If \(a\) and \(b\), and \(a_{1}\) and \(b_{1}\), are the axes of two confocal conic sections, say two ellipses \(E^{2}\) and \(E_{1}^{2}\), and the axes are such that}
\[\frac{a_{1}}{a}+\frac{b_{1}}{b} = 1, \tag*{I.}\]
\Sp{then there are infinitely many triangles inscribed in the curve \(E^{2}\) and at the same time circumscribed about the curve \(E_{1}^{2}\).}'' ``\Sp{And if the axes are such that}
\[a^{2}:b^{2} = a_{1}:b_{1}, \tag*{II.}\]
\Sp{then there are infinitely many quadrilaterals inscribed in \(E^{2}\) and at the same time circumscribed about \(E_{1}^{2}\).}''

\SecKey{II41-s13}13. ``\Sp{What relation must hold between the axes of two confocal conic sections \(E^{2}\) and \(E_{1}^{2}\) for an \(n\)-gon to be inscribed in one and at the same time circumscribed about the other?} --- For as soon as a single \(n\)-gon can be drawn in the \NFolio{S2}{620}required way, a fine theorem of \Name{Poncelet} tells us that infinitely many other \(n\)-gons can be drawn in the same way. And then all these \(n\)-gons have the same perimeter, and indeed they have the \Sp{greatest} perimeter among all \(n\)-gons inscribed in the curve \(E^{2}\) and the \Sp{least} among all \(n\)-gons circumscribed about the curve \(E_{1}^{2}\) (\Name{Crelle}'s Journal, vol. 37, p. 189. Cf. vol. II, \Go{en-f-S2-418}{p. 418} of this edition).

Berlin, November 1852.

\selectlanguage{english}\frenchspacing
\UnitStart{II42}{No. 42}{42. Algebraic Curves and Surfaces (1855)}
\Source{\emph{J.~reine angew. Math.} 49 (1855), pp.~333--348}
\PaperTitle{\NFolio{S2}{623}On Algebraic Curves and Surfaces.}
\Head{\HeadMark{II42-h5823}{The Number of Normals from a Point to an Algebraic Curve, and Properties of Its Evolute}The Number of Normals from a Point to an Algebraic Curve, and Properties of Its Evolute.}
I. The question ``\Sp{How many normals to a given general algebraic curve of degree \(n\), \(C^{n}\), pass through any given point \(P\) in its plane?}'' amounts to the question ``\Sp{What is the class of the evolute of the given curve?}'' It can easily be answered, among other ways, in the following three.

\(1^{0}\). If the given curve \(C^{n}\) is turned through an arbitrary angle in its plane about the given point \(P\) and is denoted by \(C_{1}^{n}\) in its new position, the two curves intersect at \(n^{2}\) points \(Q\). If we now turn the curve \(C_{1}^{n}\) back until it is about to coincide with the original curve \(C^{n}\), the \(n^{2}\) points of intersection \(Q\) change, and at the last instant they are precisely the feet of the normals to the curve \(C^{n}\) from the pole \(P\). Their number is thus equal to \(n^{2}\), and since their feet can be seen as the intersections of \(C^{n}\) and \(C_{1}^{n}\), infinitely many other curves of degree \(n\), a pencil of curves of degree \(n\), pass through them. Thus \(\frac{1}{2}n(n+3)-1\) of the \(n^{2}\) feet \(Q\) determine the remaining \(\frac{1}{2}(n-1)(n-2)\).

\(2^{0}\). Consider any pencil of conic sections \(B(C^{2})\) in the plane of the given curve \(C^{n}\), that is, all the conic sections that have any 4 real or imaginary points in common. Of these, \(n(n+2\cdot 2-3) = n(n+1)\) touch the curve \(C^{n}\)\Fn{See the Monatsbericht of the Berlin Academy of Sciences for August 1848; or \Name{Crelle}'s Journal, vol. 47, p. 6. (Cf. vol. II, \Go{en-f-S2-500}{p. 500} of this edition.)}. If the 4 base points of this pencil are allowed to coalesce in pairs, so that the conic sections touch one another at two points (real or imaginary), the chord of contact taken twice counts as a conic section belonging to the pencil \NFolio{S2}{624}\(B(C^{2})\), and each of the \(n\) points at which it meets the curve \(C^{n}\) counts as one of those \(n(n+1)\) points of contact, so that the curve \(C^{n}\) is now touched by only \(n^{2}\) of the other, proper conic sections. Now, as \Name{Poncelet} first showed, a system of concentric circles can be seen as a pencil of conic sections touching one another at two points and having the line at infinity \(G_{\infty}\) as their ideal chord of contact. It follows that \Sp{among all the circles drawn about the given point \(P\) there are in general \(n^{2}\) that touch the given curve \(C^{n}\). The radii drawn to the points of contact are the normals to the curve \(C^{n}\) through the point \(P\).}

\(3^{0}\). The investigations to which the cited Monatsbericht refers, and in particular the property already mentioned there (p. 496 of this volume), ``\Sp{that algebraic curves are generated by projective pencils of curves of lower degree,}'' give a third way to answer the question posed. It also brings out a few further points of interest, which I will sketch briefly.

Let any conic section \(P^{2}\) be given in the same plane as the curve \(C^{n}\). For an arbitrary pole \(R\), let the first polar with respect to \(C^{n}\) and the polar with respect to \(P^{2}\) be \(C^{n-1}\) and \(P^{1}\), respectively. These polars intersect at \(n-1\) points \(Q\), and the reciprocal polars of each of these points \(Q\) pass through that pole \(R\); that is, the \((n-1)\)st polar with respect to \(C^{n}\) and the polar with respect to \(P^{2}\), respectively \(C^{1}\) and \(P_{1}^{1}\), of each of the \(n-1\) points \(Q\) pass through \(R\). If the pole \(R\) moves along a line \(G\), its polars \(C^{n-1}\) and \(P^{1}\) form two pencils \(B(C^{n-1})\) and \(B(P^{1})\), with \((n-1)^{2}\) base points \(C\) and 1 base point \(P\), respectively. These points are also the poles of the line \(G\) with respect to the given curves \(C^{n}\) and \(P^{2}\): \(G\) is the \((n-1)\)st polar of each of the \((n-1)^{2}\) points \(C\) with respect to \(C^{n}\), as well as the polar of \(P\) with respect to \(P^{2}\). If we take the members \(C^{n-1}\) and \(P^{1}\) that correspond to the same pole \(R\) as corresponding to each other, the pencils \(B(C^{n-1})\) and \(B(P^{1})\) are projective and generate a curve of degree \(n\); that is, the locus of the \(n-1\) intersections \(Q\) of each pair of corresponding members \(C^{n-1}\) and \(P^{1}\) is a curve of degree \(n\), \(Q^{n}\), which in particular also passes through the base points just named, \((n-1)^{2}C\) and \(1P\). Let each of the \(n\) intersections of the curve \(Q^{n}\) with the line \(G\) be called \(Q_{1}\) (one way to determine them is by a metric relation between them and the points in which the line \(G\) meets the two bases \(C^{n}\) and \(P^{2}\)). Now, by the reciprocity already mentioned, the polar lines \(C^{1}\) and \(P_{1}^{1}\) of each point \(Q\) on the curve \(Q^{n}\) with respect to the bases \(C^{n}\) and \(P^{2}\) in turn pass through \NFolio{S2}{625}the corresponding pole \(R\) on the line \(G\). Hence each pair of polars \(C^{1}\) and \(P_{1}^{1}\) consists of two parallel lines if the line \(G\) is moved to infinity, becoming \(G_{\infty}\). And if the conic section \(P^{2}\) is also taken to be a circle, then \(C^{1}\) and \(P_{1}^{1}\) are perpendicular to the line \(QP\), since \(P\), as the pole of \(G_{\infty}\), is now the center of \(P^{2}\). Under these assumptions, then, the locus curve \(Q^{n}\), or \(Q_{0}^{n}\) to distinguish it, is, as we see, determined by the base \(C^{n}\) and the center \(P\) of the circle \(P^{2}\) alone, as follows:

``\Sp{The locus of the pole \(Q\) whose \((n-1)\)st polar \(C^{1}\) with respect to the given base \(C^{n}\) is perpendicular to the line \(QP\) drawn from the pole to a given fixed point \(P\) is a curve of degree \(n\), \(Q_{0}^{n}\), which in particular passes through that fixed point \(P\) as well as through the \((n-1)^{2}\) poles \(C\) of the line \(G_{\infty}\) with respect to the base \(C^{n}\).}'' ``\Sp{If the point \(P\) changes its position while the base \(C^{n}\) stays fixed, the curve \(Q_{0}^{n}\) changes too, but it always passes through the fixed \((n-1)^{2}\) poles \(C\), and its \(n\) intersections \(Q_{1}\) with the line \(G_{\infty}\) are also fixed, so that its \(n\) asymptotes keep their directions, remaining parallel to themselves.}'' (The \(n\) points \(Q_{1}\) on the line \(G_{\infty}\) stay fixed because, by a theorem of \Name{Poncelet}, ``\Sp{all circles \(P^{2}\) in the plane have this line \(G_{\infty}\) as their common ideal secant.}'') The curve \(Q_{0}^{n}\) so determined meets the base \(C^{n}\) at \(n^{2}\) points \(Q_{0}\) (\(= Q\)). The polar \(C^{1}\) of each of these points is also the tangent to the base \(C^{n}\) there, and so the line \(Q_{0}P\) is the corresponding normal. It follows once again \Sp{that from every point \(P\) there are \(n^{2}\) normals \(PQ_{0}\) to the base \(C^{n}\).} Taken together, these facts give the following proposition:

``\Sp{From every point \(P\) in the plane of a given curve of degree \(n\), \(C^{n}\), there are \(n^{2}\) normals \(PQ_{0}\) to that curve. Their \(n^{2}\) feet \(Q_{0}\), together with the pole \(P\), always lie on a certain other curve of degree \(n\), \(Q_{0}^{n}\), so that there are as many such curves as there are points in the plane, each pole \(P\) having its own corresponding curve \(Q_{0}^{n}\). All these curves have \(n^{2}-n+1\) fixed points in common, namely the \((n-1)^{2}\) poles \(C\) of the line \(G_{\infty}\) with respect to the base \(C^{n}\) and \(n\) fixed points \(Q_{1}\) on that line itself. Owing to these latter points \(Q_{1}\), the asymptotes of all the curves \(Q_{0}^{n}\) have the same fixed directions.}'' And conversely: ``\Sp{Every curve of degree \(n\) through the said \(n^{2}-n+1\) points \(C\) and \(Q_{1}\) is one of the curves \(Q_{0}^{n}\) and meets the given} \NFolio{S2}{626}\Sp{base \(C^{n}\) at \(n^{2}\) points \(Q_{0}\) whose corresponding normals meet at a point \(P\) on that curve, its corresponding pole.}'' ``\Sp{Of all these curves \(Q_{0}^{n}\), those through a given point \(Q\) form a pencil of curves \(B(Q_{0}^{n})\) with \(n^{2}\) base points: besides the \(n^{2}-n+1\) points \(C\) and \(Q_{1}\) already named and the given point \(Q\), they have another \(n-2\) fixed points \([Q]\) in common, which lie with the given \(Q\) on the line, say \(L\), drawn from it perpendicular to its polar line \(C^{1}\). Each of these new \(n-2\) points \(Q\) determines the very same pencil of curves \(B(Q_{0}^{n})\), and the polar \(C^{1}\) of each is perpendicular to the line \(L\). This line \(L\) also contains the poles \(P\) corresponding to all these curves, \(B(Q_{0}^{n})\), so that the \(n\)th intersection of each of these curves with \(L\) (apart from the \(n-1\) intersections \(Q\)) is precisely its pole \(P\). The \(n-1\) curves \(Q_{0}^{n}\) whose poles \(P\) fall at the \(n-1\) points \(Q\), respectively, touch the line \(L\) there. If the tangent \(T\) to the corresponding curve \(Q_{0}^{n}\) is drawn at each pole \(P\), the locus of all these tangents is a curve of class \(n\), \(T^{n}\), which has the line \(L\) as an \((n-1)\)-fold tangent. Further, the \(n-1\) points \(Q\) always lie, together with the \((n-1)^{2}\) fixed poles \(C\), on a curve of degree \((n-1)\), \(C^{n-1}\), which is the first polar of the point at infinity on the said polar \(C^{1}\) with respect to the base \(C^{n}\).}'' Conversely: ``\Sp{If several poles \(P\) lie on any given line \(L\), the corresponding curves \(Q_{0}^{n}\) meet at \(n-1\) fixed points \(Q\) on that line, etc.}'' ``\Sp{If one of the curves \(Q_{0}^{n}\) is to pass through any two given points \(Q\), it is in general uniquely determined: the lines \(L\) drawn from the two points \(Q\) perpendicular to their respective polar lines \(C^{1}\) meet at the pole \(P\) of the required curve \(Q_{0}^{n}\).}''

This proposition can be supplemented in one further respect. The line at infinity \(G_{\infty}\) meets the given base \(C^{n}\) at \(n\) points \(A\). Consider all curves of degree \(n\) that have \(n\)-point contact with the given curve at each of the \(n\) points \(A\). They form a special pencil of curves \(B(C^{n})\) whose \(n^{2}\) base points lie only at the \(n\) points \(A\) (so that, in particular, the line \(G_{\infty}\) taken \(n\) times counts as a member of the pencil). Now all these curves have the same \(n^{2}-n+1\) points \(C\) and \(Q_{1}\) just mentioned in common in the sense explained above, and the polars \(C^{1}\) corresponding to any pole \(Q\) with respect to all the curves \NFolio{S2}{627}are parallel to one another in each case. It follows ``\Sp{that if normals are drawn from any pole \(P\) to all the curves \(B(C^{n})\), namely \(n^{2}\) normals to each curve, all the feet \(Q_{0}\) lie on one and the same curve \(Q_{0}^{n}\), and in fact fill it completely;}'' \Sp{or in other words:} ``\Sp{any line \(N\) is in general normal to \(n-1\) of the given curves \(B(C^{n})\), and so has \(n-1\) feet \(Q_{0}\). If it turns about any pole \(P\) chosen on it, those \(n-1\) points \(Q_{0}\) trace the curve \(Q_{0}^{n}\) corresponding to that pole \(P\). Conversely, every curve of degree \(n\), \(Q_{0}^{n}\), through the \(n^{2}-n+1\) fixed points \(C\) and \(Q_{1}\) meets the given curves \(B(C^{n})\) so that their normals at the respective points of intersection all meet at one and the same point \(P\), which always lies on that curve \(Q_{0}^{n}\).}'' ``\Sp{If the tangent \(T\) to one of the given curves \(B(C^{n})\) is drawn at each point \(Q_{0}\) where the transversal curve \(Q_{0}^{n}\) meets it, all these tangents envelop a curve of class \((2n-1)\), \(T^{2n-1}\), which has the line \(G_{\infty}\) as an \(n\)-fold tangent.}''

It will not be uninteresting to repeat the preceding propositions briefly for the simplest case, where \(n = 2\), so that the given base \(C^{n}\) is just a conic section \(C^{2}\), and all the curves \(Q_{0}^{n}\) are likewise just conic sections \(Q_{0}^{2}\). In this case the \((n-1)^{2}\) poles \(C\) reduce to a single one, the center \(C\) of \(C^{2}\). The 2 (\(= n\)) points \(Q_{1}\) on the line \(G_{\infty}\) are the points at infinity on the axes \(X\) and \(Y\) of the base \(C^{2}\); and since every curve \(Q_{0}^{2}\) passes through these 2 points \(Q_{1}\), it follows \Sp{that they are all equilateral hyperbolas whose asymptotes run parallel to the axes \(X\), \(Y\) of the base \(C^{2}\).} We thus have the following special proposition, part of which is already known:

``\Sp{From every point \(P\) in the plane of a given conic section \(C^{2}\) there are 4 normals \(PQ_{0}\) to it (real or imaginary). The 4 feet \(Q_{0}\) of these normals and the pole \(P\) always lie, together with the center \(C\) of the conic section and the infinitely distant points, \(2Q_{1}\), of its axes \(X\), \(Y\), on an equilateral hyperbola \(Q_{0}^{2}\). Thus all the equilateral hyperbolas so determined have the three points \(C\) and \(2Q_{1}\) in common, and owing to the \(2Q_{1}\) their asymptotes are parallel to the axes \(X\), \(Y\).}'' And conversely: ``\Sp{Every equilateral hyperbola \(Q_{0}^{2}\) that passes through the center \(C\)} \NFolio{S2}{628}\Sp{and the points at infinity, \(2Q_{1}\), of the axes of the given conic section \(C^{2}\) meets it at 4 points \(Q_{0}\) whose corresponding normals meet at a point \(P\) on the hyperbola. If the pole \(P\) moves along any given line \(L\), the corresponding equilateral hyperbola \(Q_{0}^{2}\) always passes through a fixed point \(Q\) on that line. Conversely, all the equilateral hyperbolas \(Q_{0}^{2}\) that pass not only through those three fixed points \(C\) and \(2Q_{1}\) but also through any given fourth point \(Q\), and thus form a pencil \(B(Q_{0}^{2})\), have their poles \(P\) on the line \(L\) that passes through the point \(Q\) and is perpendicular to its polar \(C^{1}\) (with respect to the base \(C^{2}\)).}'' ``\Sp{If the equilateral hyperbola \(Q_{0}^{2}\) is to pass through any two given points \(Q\), it is determined, and the perpendiculars \(L\) dropped from these points to their respective polars \(C^{1}\) meet at its pole \(P\).}'' --- Further: ``\Sp{If instead of the single base \(C^{2}\) we consider a pencil of conic sections \(B(C^{2})\) that touch one another at two (real or imaginary) points \(A\) on the line \(G_{\infty}\), or, what comes to the same thing, all the conic sections similar and similarly situated to the given \(C^{2}\) and concentric with it, and if we drop normals from any pole \(P\) to them, all the feet \(Q_{0}\) of these normals lie on one of the said equilateral hyperbolas \(Q_{0}^{2}\) and fill it completely. Conversely, every equilateral hyperbola \(Q_{0}^{2}\) through the three points \(C\) and \(2Q_{1}\) meets all the given conic sections \(B(C^{2})\) at points \(Q_{0}\) whose corresponding normals pass through one and the same point \(P\) on that very hyperbola.}'' ``\Sp{If, in particular, the pole \(P\) from which the normals are dropped to the given curves \(B(C^{2})\) lies on one of the two axes \(X\) or \(Y\), the corresponding equilateral hyperbola \(Q_{0}^{2}\) splits into two lines, one of which is that axis itself and the other is perpendicular to it. Likewise, \(Q_{0}^{2}\) splits into two lines if the pole \(P\) lies on the line \(G_{\infty}\): one is that line itself, and the other passes through the center \(C\).}'' --- A substantial part of these properties of conic sections was first given by \Name{Poncelet} (Traité des propriétés projectives des figures\Qm{68}\Qt{68}{``Treatise on the Projective Properties of Figures''}, p. 288, art. 492), and \Name{Joachimsthal} also treated that same part (\Name{Crelle}'s Journal of Mathematics, vol. 26, part II). The following proposition, too, is directly connected with the preceding ones:

\NFolio{S2}{629}``\Sp{If tangents \(T\) to the given base \(C^{2}\) are drawn at the 4 feet \(Q_{0}\) of the perpendiculars dropped to it from any point \(P\), the 4 tangents \(T\), together with the two axes \(X\) and \(Y\), always touch a parabola whose directrix passes through the center \(C\) of the base. Conversely, every parabola that touches the axes of the base \(C^{2}\) has in common with it 4 tangents \(T\) that touch the base at 4 points \(Q_{0}\) whose corresponding normals always meet at a point \(P\). Thus each point \(P\) in the plane corresponds to a definite parabola that touches both axes \(X\) and \(Y\) of the base \(C^{2}\), and conversely. If the point \(P\) moves along a given line \(L\), its corresponding parabola always touches another fixed line, and conversely. If, in particular, the point \(P\) lies on the evolute of the base \(C^{2}\), the parabola touches the base, and conversely.}''

II. All the normals to any curve \(C_{0}\) are tangents to another curve \(E_{0}\), which is called the \Sp{evolute} of \(C_{0}\). The preceding consideration has already given us the class of the evolute \(E_{0}\): it is of class \((n^{2})\) if the given base \(C_{0}\) is of degree \(n\), that is, \(= C^{n}\). The particular relation between the two curves makes their properties, and especially their singular elements (points and tangents), depend on one another as follows.

\(a\). To each point of inflection of the base \(C^{n}\) there corresponds a point at infinity of the evolute \(E_{0}\); in other words, the normal at a point of inflection of the former is an asymptote of the latter, and conversely. Thus \(E_{0}\) has as many straight-line asymptotes, and meets the line \(G_{\infty}\) in as many points \(B\), as the base \(C^{n}\) has points of inflection, that is, in general \(3n(n-2)\).

\(b\). To each of the \(n\) points \(A\) at infinity of the base \(C^{n}\) there corresponds a cusp \(R_{1}\) of the evolute \(E_{0}\), also at infinity on the line \(G_{\infty}\), which is the corresponding cuspidal tangent. Thus the line \(G_{\infty}\) is an \(n\)-fold cuspidal tangent to the evolute \(E_{0}\). The tangents to the base at the \(n\) points \(A\) are its asymptotes. The \(n\) cusps \(R_{1}\) lie in the directions perpendicular to these asymptotes; that is, the perpendiculars dropped from any point to the asymptotes pass through the corresponding cusps \(R_{1}\) on the line \(G_{\infty}\). --- Since the line \(G_{\infty}\) has three points in common with the curve \(E_{0}\) at each of the \(n\) points \(R_{1}\), which together with the \(3n(n-2)\) points \(B\) mentioned above (\(a\)) makes
\[3n+3n(n-2) = 3n(n-1)\]
\NFolio{S2}{630}points common to \(G_{\infty}\) and \(E_{0}\), it follows \Sp{that the evolute \(E_{0}\) is of degree \(3n(n-1)\).}

\(c\). To each vertex \(S\), that is, each point of the base \(C^{n}\) at which a circle touches it in four points, there again corresponds a cusp \(R\) of the evolute \(E_{0}\), and conversely. It follows that the preceding \(n\) points \(A\) also count as such vertices \(S\), though they differ from the others in that the corresponding circle with four-point contact is infinitely large and consists, specifically, of the corresponding asymptote taken twice.

\(d\). If a line is normal to the base \(C^{n}\) at two distinct points, so that it is a double normal, it is also a bitangent to the evolute \(E_{0}\), and conversely. Since the line \(G_{\infty}\) is an \(n\)-fold tangent to \(E_{0}\) (\(b\).), it can, when circumstances call for it, also be counted as an \(n\)-fold normal to \(C^{n}\).

\(e\). To a cusp of the base \(C^{n}\) there corresponds a point of inflection of the evolute \(E_{0}\), and conversely. But if the base is a general unrestricted curve of degree \(n\), it has no cusp, and in that case the evolute \(E_{0}\) has no \Sp{proper} point of inflection either.

From this, with the help of the formulas given in the Monatsbericht cited above, we get the following proposition:

``\Sp{The evolute \(E_{0}\) of a general curve of degree \(n\), \(C^{n}\), is a curve of the}
\[(n^{2})^{\text{ter}} \text{ class and } 3n(n-1)^{\text{ten}} \text{ degree}; \tag*{\(1^{0}\).}\]
\Sp{in general it has no proper point of inflection and only}
\[3n(n-2) \tag*{\(2^{0}\).}\]
\Sp{straight-line asymptotes, which are also the normals to the curve \(C^{n}\) at its points of inflection. The other \(3n\) asymptotes fall on the line at infinity \(G_{\infty}\), which is an \(n\)-fold cuspidal tangent to the curve \(E_{0}\), and the \(n\) cusps \(R_{1}\) lie in the directions perpendicular to the asymptotes of the base \(C^{n}\). In all, the evolute \(E_{0}\) has}
\[3n(2n-3) \tag*{\(3^{0}\).}\]
\Sp{cusps \(R_{1}\) and \(R\): besides the \(n\) points \(R_{1}\) already mentioned, there are \(2n(3n-5)\) cusps \(R\) that are the centers of the circles that touch the base in four points at the corresponding points \(S\). Thus the given base \(C^{n}\) has}
\[2n(3n-5) \tag*{\(4^{0}\).}\]
\NFolio{S2}{631}\Sp{such vertices \(S\) at which it is touched in four points by a circle that is not infinitely large. Further, the evolute \(E_{0}\) has in all}
\[\frac{1}{2}n(n-1)(n^{2}+n-3) \tag*{\(5^{0}\).}\]
\Sp{bitangents, or the curve \(C^{n}\) has that many double normals. In this count, however, the line \(G_{\infty}\) accounts for \(\frac{1}{2}n(n-1)\) bitangents, so that without it, and in the narrower sense, there are only}
\[\frac{1}{2}n(n-1)(n^{2}+n-4) \tag*{\(6^{0}\).}\]
\Sp{bitangents to \(E_{0}\) or double normals to \(C^{n}\).}''

If, in particular, the given base is only of the second or third degree, this proposition gives the following properties.

\(A\). The evolute \(E_{0}\) of a general conic section \(C^{2}\) is a curve of the fourth class and sixth degree (\(1^{0}\).), as is well known. It has no proper point of inflection and no asymptote either (\(2^{0}\).); on the other hand, it has the line \(G_{\infty}\) as a double cuspidal tangent, and it has 6 cusps in all (\(3^{0}\).), namely \(2R_{1}\) (on \(G_{\infty}\)) and \(4R\). The latter are the centers of the 4 circles that are not infinitely large and touch the conic section \(C^{2}\) in four points at the corresponding 4 vertices \(S\) (\(4^{0}\).). Further, \(E_{0}\) has in all 3 bitangents (\(5^{0}\).), which are also double normals to \(C^{2}\): they are the line \(G_{\infty}\) and the two axes \(X\) and \(Y\) (\(6^{0}\).) of \(C^{2}\), that is, the 3 axes of \(C^{2}\), for \(G_{\infty}\) too counts as an axis.\Fn{The line \(G_{\infty}\) likewise appears as a third axis in the general study of the foci of the conic section \(C^{2}\): we find that \(C^{2}\) has 3 pairs of foci in its plane, on the 3 axes \(X\), \(Y\), and \(G_{\infty}\), respectively, but they are imaginary on two axes and real on only one.} Here, however, \(X\) and \(Y\) are not ordinary bitangents to \(E_{0}\); rather, like \(G_{\infty}\), they are double cuspidal tangents, each at 2 of the \(4R\) already mentioned, so that the vertices on these axes \(X\) and \(Y\) are the said 4 vertices \(S\) of the curve \(C^{2}\). Or, to put it briefly: the three axes \(X\), \(Y\), and \(G_{\infty}\) of the conic section \(C^{2}\) are also axes of its evolute \(E_{0}\). They are double normals to \(C^{2}\) and double cuspidal tangents to \(E_{0}\). Their 3 pairs of vertices are the 6 points (\(4S\) and \(2A\)) at which \(C^{2}\) is touched in four points by a circle, and the 3 pairs of cusps (\(4R\) and \(2R_{1}\)) of \(E_{0}\) on these axes are the centers of those circles. In each case, on one axis (\(Y\) or \(G_{\infty}\)) the pair of cusps and the pair of vertices are imaginary, and on the other two they are real. The points \(2R_{1}\) on \(G_{\infty}\) lie in the directions perpendicular to the asymptotes of \(C^{2}\).

\NFolio{S2}{632}\(B\). The evolute \(E_{0}\) of a general curve of the third degree \(C^{3}\) is a curve of the ninth class and eighteenth degree (\(1^{0}\).). It has only 9 asymptotes, 3 real and 6 imaginary, but it also has the line \(G_{\infty}\) as a triple cuspidal tangent, which takes the place of the missing 9 asymptotes. Further, besides the 3 cusps \(R_{1}\) on \(G_{\infty}\) it has 24 cusps \(R\), and corresponding to these the base \(C^{3}\) has 24 vertices \(S\) (\(4^{0}\).) at which it is touched in four points by circles with the respective points \(R\) as their centers. Further, apart from the line \(G_{\infty}\), \(E_{0}\) has 24 bitangents, which are also all the double normals to \(C^{3}\) (\(6^{0}\).); etc. --- Since the base \(C^{3}\) is of the \(3\cdot 2 =\) sixth class, it has in all \(6\times 9 = 54\) tangents \(T\) in common with its evolute \(E_{0}\). Thus:

``\Sp{The general curve of the third degree \(C^{3}\) has in all 54 normals \(T\) that are also tangents to it;}'' that is, such a line \(T\) is normal to the curve at a point \(Q\) and touches it at another point \(A\). Let \(U\) be the tangent to the curve at \(Q\). The right angle (\(TU\)) is then circumscribed about the curve, and its vertex \(Q\) lies on the curve and is also the point of contact of one of the sides. ``\Sp{There are 54 other fixed points \(Q_{1}\) on the curve \(C^{3}\) at which the vertex of a right angle circumscribed about it can lie, but with the sides of the angle touching the curve at other points.}'' Namely: ``\Sp{The locus of the vertices of all right angles (\(TU\)) circumscribed about the given curve \(C^{3}\) is a curve of the thirty-sixth degree}\Fn{The general proposition reads: ``\Sp{The locus of the vertices of all right angles circumscribed about a given curve of class \(k\) is a curve of degree \((k^{2})\).}'' --- The contradiction between this proposition and the familiar proposition for the conic section is \Sp{only apparent}.}, \Sp{and the \(3\times 36 = 108\) points of intersection of the two curves consist of the said \(54Q\) and \(54Q_{1}\).}''

Another theorem is this:

``\Sp{If the vertex of a right angle (\(TU\)) moves along the given curve \(C^{3}\) while one side \(U\) always touches it, the other side \(T\) traces (as a tangent) a curve of the eighteenth class \(T^{18}\) and thirty-third degree that has the 9 asymptotes in common with the evolute \(E_{0}\). Its other 24 asymptotes fall on the line \(G_{\infty}\), which it touches with 4 branches at each of the 3 cusps \(R_{1}\) of the evolute \(E_{0}\), so that \(G_{\infty}\) is a twelvefold tangent to it; etc.}''

Taking into account the properties of the curve denoted by \(\mathfrak{S}^{9}\) in my earlier paper \NFolio{S2}{633}(vol. 47, p. 43 of \Name{Crelle}'s Journal, cf. vol. II, \Go{en-f-S2-537}{p. 537} of this edition), we conclude:

``\Sp{That the general curve of the third degree \(C^{3}\) has in all 33 normals that cut it not only at the foot \(Q\) but at two other points \(A\) and \(B\) whose corresponding tangents are parallel.}''

\Head{\HeadMark{II42-h5851}{On the Normals from a Point to an Algebraic Surface}On the Normals from a Point to an Algebraic Surface.}
III. The number of normals from any point to a given surface of degree \(n\) can be found by a procedure analogous to the one used above for curves (I.). Here too it is the third procedure in particular (corresponding to I. \(3^{0}\).) that gives more extensive and interesting results, and I will confine myself here to a brief account of the details.

\Sp{Lemma 1. Any two curves of degrees \(n\) and \(p\), \(C^{n}\) and \(D^{p}\), lying in the same plane have in general}
\[(n+p-2)^{2}-(n-1)(p-1)\]
\Sp{pairs of poles \(Q_{1}\) and polar lines \(L^{1}\) in common. That is, the plane contains this number of poles \(Q_{1}\) whose \((n-1)\)st and \((p-1)\)st polars with respect to the bases \(C^{n}\) and \(D^{p}\), respectively \(C^{1}\) and \(D^{1}\), coincide and form a single line \((C^{1}D^{1}) = L^{1}\). If, in particular, \(p = 2\), so that \(D^{p} = D^{2}\) is only a conic section, the number of poles \(Q_{1}\) reduces to}
\[n^{2}-n+1,\]
\Sp{and this number stays the same if the conic section is a circle in particular, or even an imaginary circle.}

\Sp{Lemma 2. With respect to a given surface of degree \(n\), \(F^{n}\), there are \((n-1)^{3}\) distinct poles \(F\) corresponding to every plane \(E\). That is, for each of these poles the plane is the \((n-1)\)st polar with respect to the surface \(F^{n}\), or, in short, it is the \emph{polar plane} of each of these poles \(F\). Indeed, to any pole \(Q\) there corresponds only one definite polar plane \(F^{1}\), but to this plane, in turn, there correspond \((n-1)^{3}\) distinct poles \(Q\). The \((n-1)^{3}\) poles corresponding to the plane at infinity \(E_{\infty}\) with respect to the given surface \(F^{n}\) are to be denoted by \(F_{0}\).}

With these lemmas and explanations in hand, we can state the results just mentioned as follows:

\NFolio{S2}{634}``\Sp{Given a general surface of degree \(n\), \(F^{n}\), and any fixed point \(P\) chosen at will, the locus of the pole \(Q\) whose polar plane \(F^{1}\) with respect to the surface is perpendicular to the line joining it to the fixed point, that is, to the line \(QP\) in each case, is a space curve (curve of double curvature) of degree \((n^{2}-n+1)\),}
\[Q^{n^{2}-n+1},\]
\Sp{which also passes through the point \(P\) and has as its tangent there the perpendicular dropped from it to its polar plane. At those poles \(Q_{0}\) (\(= Q\)) where this curve meets the surface, the corresponding polar plane \(F_{0}^{1}\) is also the tangent plane to the surface at that point, and the line \(PQ_{0}\) is thus the corresponding normal. Consequently, from any point \(P\) there are in general}
\[n\times (n^{2}-n+1)\]
\Sp{normals \(PQ_{0}\) to the given surface \(F^{n}\), and their \(n(n^{2}-n+1)\) feet \(Q_{0}\), together with the point \(P\), lie on the said space curve \(Q^{n^{2}-n+1}\).}'' More than that: ``\Sp{This curve also always passes through the \((n-1)^{3}\) poles \(F_{0}\) of the plane at infinity \(E_{\infty}\) (2.), and through \(n^{2}-n+1\) fixed points \(Q_{1}\) in that plane. In the sense of the first lemma (1.), these points \(Q_{1}\) are the common poles of the two curves \(C_{\infty}^{n}\) and \(D_{\infty}^{2}\) in which the plane \(E_{\infty}\) meets the given surface \(F^{n}\) and any sphere \(F_{0}^{2}\), respectively,}\Fn{By \Name{Poncelet}'s theorem all spheres have the same imaginary circle in common with the plane \(E_{\infty}\).} \Sp{so that \(D_{\infty}^{2}\) is an imaginary circle (1.). Thus the curves \(Q^{n^{2}-n+1}\) corresponding in this way to all points \(P\) of space all pass through the said fixed}
\[(n-1)^{3} \text{ poles } F_{0} \text{ and } (n^{2}-n+1) \text{ points } Q_{1},\]
\Sp{and owing to these latter points, \(Q_{1}\), the asymptotes of all the curves have the same fixed directions. That is, they are directed toward these points, so that the asymptotes of any one of the curves are parallel to those of every other.}'' Since the lines drawn from any point \(Q\) on the curve \(Q^{n^{2}-n+1}\) to all its other points lie on a conical surface of degree \(n(n-1)\) with that point \(Q\) as its apex (center), we can also say:

\NFolio{S2}{635}``\Sp{The \(n(n^{2}-n+1)\) normals \(PQ_{0}\) dropped from any point \(P\) to the given surface \(F^{n}\), together with the \((n-1)^{3}\) lines \(PF_{0}\) and the \(n^{2}-n+1\) lines \(PQ_{1}\) drawn from \(P\) to the fixed points \(F_{0}\) and \(Q_{1}\), respectively, all these lines, \(= n(2n^{2}-3n+3)\) in all, together with the perpendicular dropped from \(P\) to its polar plane, always lie on a conical surface of degree \(n(n-1)\). Likewise, the lines drawn from any of the points named (\(Q_{0}\), \(F_{0}\), and \(Q_{1}\)) to all the others (and to \(P\)) lie on a conical surface of the same degree, which becomes a cylinder in the particular case of the points \(Q_{1}\).}''

Here too we can make an addition like the one above (I. \(3^{0}\).). Consider all the surfaces of degree \(n\) that have \(n\)-point contact with the given surface \(F^{n}\) everywhere along its curve of intersection \(C_{\infty}^{n}\) with the plane \(E_{\infty}\). That is, consider the special pencil of surfaces \(B(F^{n})\) whose base curve (the common curve of intersection, which in general is a space curve of degree \((n^{2})\)) consists of the curve \(C_{\infty}^{n}\) taken \(n\) times, so that the plane \(E_{\infty}\) taken \(n\) times counts as a member of this pencil. Then all these surfaces, \(B(F^{n})\), have in common the \((n-1)^{3}\) poles \(F_{0}\) of the plane \(E_{\infty}\) already named, as well as the \(n^{2}-n+1\) points \(Q_{1}\) in that plane, and the polar planes, \(F^{1}\), corresponding to any pole \(Q\) with respect to all the surfaces are parallel to one another in each case. It follows:

``\Sp{If normals are dropped from any point \(P\) to all the surfaces of the special pencil of surfaces \(B(F^{n})\) just described, \(n(n^{2}-n+1)\) normals \(PQ_{0}\) to each surface, then all these normals lie on one and the same conical surface of degree \(n(n-1)\), and all their feet \(Q_{0}\) lie on a space curve of degree \((n^{2}-n+1)\), \(Q^{n^{2}-n+1}\), which they fill completely and which (like the cone just mentioned) always passes through the \(n(n^{2}-2n+2)\) fixed points \(F_{0}\) and \(Q_{1}\) already named.}'' ``\Sp{If the point \(P\) is moved to infinity, into the plane \(E_{\infty}\), both the conical surface and the space curve \(Q^{n^{2}-n+1}\) split into definite parts.}''

As for the proposition above, note that for the case where the given surface \(F^{n}\) is only of degree \(2\), that is, \(= F^{2}\), Mr. \Name{Terquem} was the first to prove, somewhere, ``\Sp{that in general 6 normals go from each point to the surface, and that these 6 normals always lie on a conical surface of the second degree.}'' In light of the preceding discussion, his proposition can now be extended as follows. In this case only a single pole \(F_{0}\) corresponds to the plane \(E_{\infty}\), since \((2-1)^{3} = 1\), and it is the center of the \NFolio{S2}{636}given surface \(F^{2}\). The \(n^{2}-n+1\) points \(Q_{1}\) in \(E_{\infty}\) reduce to \(3Q_{1}\), namely the points at infinity of the 3 axes \(X\), \(Y\), and \(Z\) of the surface \(F^{2}\). The full proposition therefore reads as follows:

``\Sp{From any point \(P\) there are 6 normals \(PQ_{0}\) (real or imaginary) to a given general surface of degree \(2\), \(F^{2}\). The 6 feet \(Q_{0}\) of these normals and the point \(P\) always lie, together with the center \(F_{0}\) of the surface and the 3 points at infinity \(Q_{1}\) of its 3 axes \(X\), \(Y\), and \(Z\), on a space curve of degree \(3\), \(Q^{3}\)}\Fn{A space curve of the third degree is determined by six points.}; \Sp{all the curves \(Q^{3}\) so determined thus have the 4 fixed points \(F_{0}\) and \(3Q_{1}\) in common, and owing to these \(3Q_{1}\) their asymptotes have the same constant directions, namely, they are all parallel to the three axes of the surface. Further, the 6 normals \(PQ_{0}\) from any point \(P\), together with the 4 lines drawn from it to the center \(F_{0}\) and to the 3 points \(Q_{1}\), the latter lines being parallel to the three axes, and with the perpendicular dropped from \(P\) to its polar plane, make 11 lines through \(P\) in all, and always lie together on a conical surface of degree \(2\). Likewise, the 10 lines drawn from the center \(F_{0}\) or from one of the 6 feet \(Q_{0}\) to the other 10 points in each case lie on a conical surface of degree \(2\). In particular, the lines drawn from one of the 3 points \(Q_{1}\) to the other 10 points, or the 8 lines drawn through the points \(6Q_{0}\), \(F_{0}\), and \(P\) parallel to one of the 3 axes \(X\), \(Y\), \(Z\), lie together on an equilateral hyperbolic cylinder. That is, if the 8 points, \(6Q_{0}\), \(F_{0}\), and \(P\), are projected in the direction of one of the three axes (say \(X\)) onto a plane perpendicular to that axis (say the plane \(YZ\)), the 8 new points lie on an equilateral hyperbola whose asymptotes are parallel to the other two axes in each case (\(Y\) and \(Z\)).}'' --- ``\Sp{Through any given point \(Q\) pass infinitely many of these space curves \(Q^{3}\), and their corresponding poles \(P\) all lie on the perpendicular dropped from that point \(Q\) to its polar plane \(F^{1}\).}'' --- It follows further:

``\Sp{Consider a special pencil of surfaces of degree \(2\), \(B(F^{2})\), that touch one another along a (real or imaginary) conic section \(C_{\infty}^{2}\) in the plane \(E_{\infty}\), \NFolio{S2}{637}or, to use the language of} \Name{Poncelet}\Sp{, consider a system of similar, similarly situated, and concentric surfaces of the second degree. If normals are dropped from any point \(P\) to them, 6 normals \(PQ_{0}\) to each surface, all their feet \(Q_{0}\) lie on one and the same space curve of degree \(3\), \(Q^{3}\), which always passes through the center \(F_{0}\) of the surfaces and the 3 points at infinity \(Q_{1}\) of their common axes \(X\), \(Y\), and \(Z\), so that the 3 asymptotes of the curve are always parallel to these axes. Further, all the normals \(PQ\), which in particular include the four lines drawn from \(P\) to the center \(F_{0}\) and to the 3 points \(Q_{1}\) (the latter three being parallel to the axes), always lie on a conical surface of degree \(2\), \(F_{0}^{2}\).}'' If, in particular, the pole \(P\) lies in one of the three axial planes \(XY\), \(XZ\), and \(YZ\), the space curve \(Q^{3}\) splits into a conic section \(Q^{2}\) lying in that plane and a line \(Q^{1}\) perpendicular to it. Accordingly, the conical surface \(F_{0}^{2}\) splits into two planes, one of which is the axial plane itself, while the other is perpendicular to it and passes through \(P\) and the line \(Q^{1}\). If, further, the pole \(P\) lies on one of the three axes \(X\), \(Y\), and \(Z\), then \(Q^{3}\) consists of three lines, one of which is the axis itself, while the other two are perpendicular to it and parallel to the other two axes, respectively, so that the conical surface \(F_{0}^{2}\) then consists of two axial planes. Much the same holds if the pole \(P\) lies in the plane \(E_{\infty}\) or, more particularly, on one of the three lines \(X_{1}\), \(Y_{1}\), \(Z_{1}\) in which the axial planes \(ZY\), \(ZX\), \(YX\) meet it, respectively. For in this respect (as in various others) the plane \(E_{\infty}\) counts as a fourth axial plane, so that there is a tetrahedron of axes whose 6 edges \(X\), \(Y\), \(Z\), \(X_{1}\), \(Y_{1}\), and \(Z_{1}\) count as axes of the given surfaces, \(B(F^{2})\).

Berlin, April 1854.

\selectlanguage{english}\frenchspacing
\UnitStart{II43}{No. 43}{43. A Curve of the Third Class (1857)}
\Source{\emph{J.~reine angew. Math.} 53 (1857), pp.~231--237}
\PaperTitle{\NFolio{S2}{641}On a Particular Curve of the Third Class (and Fourth Degree).}
The curve already makes its appearance in the straight-sided triangle. \Sp{If perpendiculars are dropped from each point on the circle circumscribed about the triangle to its sides, the three feet always lie on a straight line \(G\), and the envelope of all these lines is a curve of the third class, \(G^{3}\), and fourth degree, which has the line at infinity, \(G_{\infty}\), for an ideal bitangent; it also has three cusps, and the three cuspidal tangents meet at one and the same point.} In particular, the curve also touches the sides of the triangle and its three altitudes, that is, the perpendiculars dropped from the vertices to the opposite sides.

Let \(abc\) be the given triangle; let \(\delta\) be the center of its circumscribed circle \(\delta^{2}\); let \(a\mathfrak{a}\), \(b\mathfrak{b}\), \(c\mathfrak{c}\) be its three altitudes and \(d\) their common point of intersection; let \(\alpha\), \(\beta\), \(\gamma\) be the midpoints of the sides and \(m\) the center of the circle \(m^{2}\) passing through these midpoints and also through the feet \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) of the altitudes; finally, let \(r\) be the radius of this circle, which is half the radius of the circle \(\delta^{2}\). Since the point \(m\) is midway between \(\delta\) and \(d\), the point \(d\) is the external center of similitude of the two circles. \Sp{If the points \(u\), \(v\), \(w\) cut off a third of each of the arcs \(\alpha\mathfrak{a}\), \(\beta\mathfrak{b}\), \(\gamma\mathfrak{c}\) of the circle \(m^{2}\) lying beyond the sides of the triangle, starting from the midpoints of the sides, so that for the arcs \(\alpha u = \frac{1}{3}\alpha\mathfrak{a}\), \(\beta v = \frac{1}{3}\beta\mathfrak{b}\), \(\gamma w = \frac{1}{3}\gamma\mathfrak{c}\), then these points divide the whole circle into three equal parts and so are the vertices of an equilateral triangle \(uvw\).}

If \(p\) is any point on the circle \(\delta^{2}\) and \(G\) its pedal line, \Sp{then the ray drawn from the orthocenter \(d\) to \(p\),} \NFolio{S2}{642}\Sp{\(dp\), always has its midpoint, say \(\mu\), on \(G\) and also on the circle \(m^{2}\);} let \(G\) cut this circle a second time at \(s\); the point \(\mu\) is called the \Sp{center} and \(s\) the \Sp{vertex} of the pedal line \(G\). Let \(p_{1}\) be the point opposite \(p\) on the circle \(\delta^{2}\); \Sp{its pedal line \(G_{1}\) is always perpendicular to \(G\),} and the two have the vertex \(s\) in common; their centers \(\mu\) and \(\mu_{1}\) are likewise opposite points on the circle \(m^{2}\), and the diameters \(pp_{1}\) and \(\mu\mu_{1}\) are parallel. \Sp{The pedal lines, or tangents to the curve \(G^{3}\), are thus perpendicular in pairs: for each there is one---but only one---other perpendicular to it, and the locus of the vertices \(s\) of all these right angles is the circle \(m^{2}\).} The curve thus has this property in common with conic sections. The sides and corresponding altitudes of the given triangle are in particular such pairs of perpendicular tangents. Any two perpendicular pedal lines are called simply a \Sp{pair}.

\Sp{Any pedal line \(G_{2}\) (\(= G\)) is cut by each pair at two points equally far from its center \(\mu_{2}\). It follows that the curve \(G^{3}\) touches \(G_{2}\) at the point \(t_{2}\) that is as far from its center as its vertex \(s_{2}\) is, so that \(\mu_{2}t_{2} = \mu_{2}s_{2}\).} The following interesting properties also follow. \Sp{The line through the points of contact \(t\), \(t_{1}\) of any pair \(GG_{1}\) is always itself a pedal line \(G_{2}\), and the line that forms a pair with it always passes through the vertex of that pair; moreover, the chord of contact \(tt_{1}\) has constant length, namely four times the radius of the circle \(m^{2}\), \(tt_{1} = 4r\).} Or conversely: \Sp{The curve \(G^{3}\) cuts each of its tangents \(G_{2}\) at two points \(t\) and \(t_{1}\) whose distance apart is constant, namely equal to the diameter of the circle \(\delta^{2}\), or twice the diameter of the circle \(m^{2}\); and the tangents at these two points of intersection form a pair \(GG_{1}\). The three normals to the curve \(G^{3}\) drawn at the intersections \(t\), \(t_{1}\) and the point of contact \(t_{2}\) of any tangent \(G_{2}\) always meet at a point \(q\), and the locus of this point is a circle \([m]^{2}\) concentric with the circle \(m^{2}\) and of three times its radius. The curve \(G^{3}\) touches the circle \(m^{2}\) at the three points \(u\), \(v\), \(w\) named above and has them for its vertices. At these points the corresponding tangents, say \(U\), \(V\), \(W\), and the diameters of the circle} \NFolio{S2}{643}\Sp{\(U_{1}\), \(V_{1}\), \(W_{1}\) form pairs with one another; the former are the only three pedal lines whose vertex (\(s\)), center (\(\mu\)), and point of contact (\(t\)) coincide; the latter have the points \(u\), \(v\), \(w\) for their vertices, the opposite points \(u_{1}\), \(v_{1}\), \(w_{1}\) (on the circle \(m^{2}\)) for their centers, and their points of contact \(u_{2}\), \(v_{2}\), \(w_{2}\) a diameter's length beyond those centers. These last points are the three cusps of the curve \(G^{3}\), and \(U_{1}\), \(V_{1}\), \(W_{1}\) are the cuspidal tangents, which therefore all pass through the center \(m\) of the circle, are equal in length, namely \(mu_{2} = mv_{2} = mw_{2} = 3r\), and make equal angles (\(= 120^{0}\)) with one another. The three cusps \(u_{2}\), \(v_{2}\), \(w_{2}\) thus lie on the circle \([m]^{2}\) mentioned above and are the vertices of an equilateral triangle with center of gravity \(m\); the three cuspidal tangents are also normals to the curve at its vertices \(u\), \(v\), \(w\), and \(uu_{2} = vv_{2} = ww_{2} = 4r\).} The real part of the curve \(G^{3}\) consists only of a regular curvilinear triangle \(u_{2}v_{2}w_{2}\), which lies inside the straight-sided triangle \(u_{2}v_{2}w_{2}\) but encloses the circle \(m^{2}\); its three equal sides \(u_{2}wv_{2}\), \(v_{2}uw_{2}\), \(w_{2}vu_{2}\) are convex toward the inside and \Sp{touch the circle at their midpoints (vertices) \(u\), \(v\), \(w\); the length of each side is \(5\frac{1}{3}r\), so the whole perimeter is \(16r\); the area of the curvilinear triangle is \(2\pi r^{2}\), exactly twice the area of the circle \(m^{2}\), so that each of the three equal arbeloi between the circle and the curve has area \(\frac{1}{3}\pi r^{2}\). Every tangent to the curve \(G^{3}\) touches one of its three branches and cuts the other two; a pair \(GG_{1}\), that is, the sides of a right angle circumscribed about the curve, always touch different branches.}

If \(GG_{1}\) and \(HH_{1}\) are any two pairs, and \(G\) is cut by \(H\) and \(H_{1}\) respectively at \(a_{1}\) and \(d_{1}\), and \(G_{1}\) by the same lines at \(b_{1}\) and \(c_{1}\), then the lines \(a_{1}c_{1}\), \(b_{1}d_{1}\) always form a third pair, say \(JJ_{1}\); that is, they too are perpendicular pedal lines or tangents to the curve \(G^{3}\). Just such a triple of three pairs \(GG_{1}\), \(HH_{1}\), \(JJ_{1}\), with a quadruple of four points of intersection \(a\), \(b\), \(c\), \(d\), is formed by the sides and corresponding altitudes of the given triangle. In both cases we have a complete quadrangle (\(a_{1}b_{1}c_{1}d_{1}\) or \(abcd\)) whose three pairs of opposite sides are perpendicular to one another, or four points each of which is the orthocenter of the triangle determined by the other three. \Sp{In all these quadrangles the sum of the squares of opposite sides is constant, namely equal to \(16r^{2}\); thus \(ad^{2}+bc^{2} = ac^{2}+bd^{2} = ab^{2}+cd^{2} = 16r^{2}\). All quadruples \(abcd\) whose four points are all real lie inside the curvilinear triangle \NFolio{S2}{644}\(G^{3}\);} and conversely, \Sp{every point \(d\) inside this triangle determines a real quadruple,} for three real tangents \(G_{1}\), \(H_{1}\), \(J_{1}\) always pass through it, and the tangents \(G\), \(H\), \(J\) perpendicular to them are their opposite sides in a complete quadrangle \(abcd\). \Sp{If, on the other hand, the given point \(d\) lies outside the curvilinear triangle \(G^{3}\), only one real tangent, say \(G\), passes through it, and then only one of the other three points, say \(a\), is real; it too lies on \(G\), outside the curve on the other side. The conjugate tangent \(G_{1}\) is also real and contains the two imaginary points \(b\) and \(c\); the other two pairs \(HH_{1}\) and \(JJ_{1}\) are imaginary. The circles circumscribed about the four triangles \(abc\), \(abd\), \(acd\), \(bcd\), whose centers are to be called \(\delta\), \(\gamma\), \(\beta\), \(\alpha\) respectively, are equal and have the same size for all quadruples: the radius of each is equal to the diameter of the circle \(m^{2}\), and thus to \(2r\). The quadrangle \(\alpha\beta\gamma\delta\) is congruent to the quadrangle \(abcd\) and lies so that the four segments \(a\alpha\), \(b\beta\), \(c\gamma\), \(d\delta\) all pass through the center \(m\) and are bisected by it; hence, conversely, the circles circumscribed about the four triangles \(\alpha\beta\gamma\), \(\alpha\beta\delta\), \(\alpha\gamma\delta\), \(\beta\gamma\delta\) have their centers at \(d\), \(c\), \(b\), \(a\), and their radii are likewise equal to \(2r\). Further, the opposite sides \(\alpha\delta\) and \(\beta\gamma\), \(\alpha\gamma\) and \(\beta\delta\), \(\alpha\beta\) and \(\gamma\delta\) are perpendicular to one another, or form three pairs \(\mathfrak{GG}_{1}\), \(\mathfrak{HH}_{1}\), \(\mathfrak{JJ}_{1}\), whose vertices lie on the same circle \(m^{2}\) and whose envelope is a curve \(\mathfrak{G}^{3}\) congruent to the previous one, \(G^{3}\), but turned through \(180^{0}\) about the center \(m\), so that it touches the circle at the points \(u_{1}\), \(v_{1}\), \(w_{1}\) mentioned above. All real quadruples \(\alpha\beta\gamma\delta\) lie inside the curvilinear triangle \(\mathfrak{G}^{3}\). If the quadruple \(abcd\) contains two imaginary points \(b\) and \(c\), then the circles \(\beta^{2}\) and \(\gamma^{2}\) circumscribed about the triangles \(adc\) and \(adb\), as well as their centers \(\beta\) and \(\gamma\), are imaginary, whereas the circles \(\delta^{2}\) and \(\alpha^{2}\) circumscribed about the triangles \(abc\) and \(bcd\), together with their centers \(\delta\) and \(\alpha\), remain real, though these last two points now lie outside the curvilinear triangle \(\mathfrak{G}^{3}\).}

Through every quadruple \(abcd\) passes a pencil of equilateral hyperbolas, \(B(H^{2})\); \Sp{their various pairs of asymptotes comprise all the pairs \(GG_{1}\) mentioned above and are thus tangents to the same curve \(G^{3}\).} Or in terms of the triangle \(abc\) we can say: \Sp{each pedal line \(G\) is an asymptote of an equilateral hyperbola \(H^{2}\) circumscribed about the triangle, which necessarily also passes through the orthocenter \(d\) and} \NFolio{S2}{645}\Sp{has the vertex \(s\) of \(G\) for its center.} Taking all the quadruples \(abcd\) into account, we thus have a family of families of equilateral hyperbolas, \(SS(H^{2})\). If for each pair \(GG_{1}\) we consider all the hyperbolas having it for their asymptotes, we have the same \(SS(H^{2})\). \Sp{Any two of these hyperbolas meet in a quadruple, and thus only inside the curvilinear triangle \(G^{3}\) if all four of their points of intersection are real; if the hyperbolas touch, with, say, \(a\) and \(d\) coming together, then they also touch the line \(ad = G\) at its center \(\mu\), and the other two intersections \(b\) and \(c\) lie on the curve \(G^{3}\) itself and are the points of contact of a pair \(HH_{1}\) whose vertex is at that point \(\mu\). Any two quadruples lie on one and the same hyperbola \(H^{2}\) or, in particular, on one and the same pair \(GG_{1}\).} The rectangles formed by the two perpendiculars dropped from each of the points of any quadruple to an arbitrary pair \(GG_{1}\) always have equal areas. \Sp{If two right angles \(GG_{1}\) and \(HH_{1}\) are given in a plane, and two hyperbolas are to have the sides of the respective angles as their asymptotes and to touch one another, then the locus of their point of contact \(\mu\) is a definite circle \(m^{2}\) that passes through the vertices of the angles and the midpoints of the segments bounded on the sides of each angle by the sides of the other.}

The system of pairs \(GG_{1}\) can in particular also be specified as follows. Choose any point \(p\) on the circle \(m^{2}\) and any line \(\mathfrak{Q}\), and then draw from each point \(s\) of the circle two lines \(P\) and \(Q\), extending without limit, respectively through \(p\) and parallel to \(\mathfrak{Q}\); if two lines \(G\) and \(G_{1}\) bisect the adjacent supplementary angles so formed, \Sp{then all these pairs of lines \(GG_{1}\) form a system congruent to the one above and thus envelop a congruent curve \(G^{3}\).}

In the circle \(m^{2}\) draw a succession of chords under the following condition. From the starting point \(s\) draw the first chord \(ss_{1}\) at will; then from \(s_{1}\) draw the second chord \(s_{1}s_{2}\) perpendicular to the diameter through \(s\); then from \(s_{2}\) draw the third chord \(s_{2}s_{3}\) perpendicular to the diameter through \(s_{1}\), and so through each new point draw the chord perpendicular to the diameter through the preceding point. Unless the arc over the first chord happens to be commensurable with the circumference, this gives an endless succession of chords, all touching a curve \(G^{3}\) congruent to the one above. If a perpendicular is erected on each chord at its \NFolio{S2}{646}second endpoint, these perpendiculars too all touch the same curve and form the pairs \(GG_{1}\) above with their respective chords. If, on the other hand, the arc over the first chord is commensurable with the circumference and is to it as \(n:m\), where \(n\) and \(m\) are relatively prime integers, \Sp{then the succession of chords always closes, forming a closed polygon;} it does not, however, always return to the starting point \(s\), but may instead return to \(s_{1}\), \(s_{2}\), \(\ldots\), depending on the number \(m\). Moreover, in this case the endpoints \(s\), \(s_{1}\), \(s_{2}\), \(\ldots\) of the chords are always vertices of a regular \(m\)-gon, and the chords themselves are sides of different orders of that polygon (or sides and diagonals). \Sp{The chord polygon uses all the vertices of the \(m\)-gon and is itself an \(m\)-gon only when \(m\) is a power of 3; its sides are then equal in threes, and they are sides of the regular complete \(m\)-gon of all the orders not divisible by 3.} For in a regular complete \((2\mu+1)\)-gon, the sides are distinguished (by length) as sides of the first, second, third, \(\ldots\) up to the \(\mu\)th order. --- \Sp{Here too all the chords touch a curve \(G^{3}\), so that the chord polygon is circumscribed about this curve and at the same time inscribed in the circle.} Several further special propositions follow, which we pass over here.

In connection with the foregoing, the curve \(G^{3}\) can also be specified, among other ways, as follows. For any of the quadruples \(abcd\) described above, consider the family of conic sections that pass through one of the four points, say \(d\), and are inscribed in the triangle \(abc\) determined by the other three; then in each conic section take the diameter through the point \(d\), namely \(dd_{1}\), and at its other endpoint \(d_{1}\) take the tangent \(G\) to the conic section. \Sp{The envelope of all these tangents is the curve \(G^{3}\) considered above, and it is always the same curve for all the infinitely many quadruples.} The author's attention was drawn to this property by his friend, Professor \Name{Schläfli} in Bern. --- The curve \(G^{3}\) is also generated by a rolling motion.

By analogy we arrive at somewhat more general propositions, in which the circle \(m^{2}\) above is replaced by an arbitrary conic section and the opposite sides of the complete quadrangles \(abcd\) are no longer perpendicular to one another. Let the following example suffice.

\Sp{If \(ms\) and \(m\mu\) are any two radii of a given ellipse \(m^{2}\) and move at the same time about the center \(m\) in opposite directions so that the} \NFolio{S2}{647}\Sp{sector swept out by the radius \(ms\) is at every instant twice as large as the sector swept out by the other, \(m\mu\), then the envelope of the line through the endpoints of the radii, \(s\mu = G\), is a curve of the third class \(G^{3}\) and fourth degree, which has the line \(G_{\infty}\) for an ideal bitangent and whose real part consists only of a curvilinear triangle \(u_{2}v_{2}w_{2}\). This triangle encloses the ellipse and touches it with its three sides (arcs) at three points \(u\), \(v\), \(w\) that are the vertices of a triangle of greatest area inscribed in the ellipse. The vertices of the former triangle \(u_{2}v_{2}w_{2}\) are cusps of the curve \(G^{3}\); the three cuspidal tangents all pass through the center of the ellipse and respectively through the points of contact \(u\), \(v\), \(w\) just named; measured as far as these points, they are exactly twice as long as the diameters of the ellipse that lie on them. The area of the curvilinear triangle is twice the area of the ellipse, and each of the three arbeloi between the two curves is equal to a third of the area of the ellipse.}

\selectlanguage{english}\frenchspacing
\UnitStart{II44}{No. 44}{44. Surfaces of the Third Degree (1857)}
\Source{\emph{J.~reine angew. Math.} 53 (1857), pp.~133--141}
\PaperTitle{\NFolio{S2}{651}On Surfaces of the Third Degree.}
The higher algebraic surfaces have as yet been little explored for their characteristic geometric properties. Of the results of many years of investigation into this subject, some of those concerning surfaces of the third degree are given here. From them we can see that these surfaces can now be treated almost as easily and as thoroughly as surfaces of the second degree have been until now. Of the beautiful properties of the former, let the following be given here in brief.

First, we show several different ways of generating surfaces of the third degree, from which the most essential properties of these surfaces emerge at once. The following are the most noteworthy.

I. \Sp{The 9 lines, \(g\), in which the faces of any two given trihedra intersect one another, together with any given point, \(P\), determine a surface of the third degree, \(f^{3}\).} For every plane drawn through the point cuts the 9 lines at 9 points which, together with that point, determine a curve of the third degree, and the locus of all these curves is the surface just named. --- Among the 9 lines \(g\) there are six sets of three that do not meet one another and so determine a hyperboloid; each of these 6 hyperboloids cuts the surface \(f^{3}\) in three further lines, so \Sp{that the surface contains 27 lines.} Of the two families of lines that each hyperboloid contains, the three determining lines in each case belong to one and the three new ones to the other, so the latter three meet the former but do not meet one another.

II. \Sp{If a given pencil of surfaces of the second degree, \(B(f^{2})\), and a given pencil of planes \(B(E)\) are related projectively to each other, they generate a surface} \NFolio{S2}{652}\Sp{of the third degree, \(f^{3}\), which passes through the base curve, \(R^{4}\),}\Fn{That is, the space curve of the fourth degree that is the common intersection of all the surfaces of \(B(f^{2})\).} \Sp{of the former pencil as well as through the axis, \(g\), of the latter;} that is, all the conic sections, \(C^{2}\), in which the individual surfaces of the second degree, \(f^{2}\), are cut by their corresponding planes, \(E\),\Fn{One way to relate the given pencils projectively is to draw at any point \(P\) on the curve \(R^{4}\) the tangent planes \(E_{1}\) to all the members of the pencil of surfaces \(B(f^{2})\); these planes form a pencil of planes \(B(E_{1})\). Relate this pencil projectively to the given pencil of planes \(B(E)\) by choosing three arbitrary pairs of corresponding planes, \(E\) and \(E_{1}\), and then replace each plane \(E_{1}\) with the surface \(f^{2}\) that it touches.} lie on a surface of the third degree. \Sp{There are five planes \(E\) that touch their corresponding surfaces \(f^{2}\), so that the corresponding conic section \(C^{2}\) splits into two lines, \(g\),} etc.

III. \Sp{If a pencil of surfaces of the second degree, \(B(f^{2})\), is given, then the panpolar of any pole, \(P\), with respect to it is a surface of the third degree \(f^{3}\) that always passes through the base curve \(R^{4}\) of the pencil and also through the pole \(P\).} That is, the cone circumscribed from the pole \(P\) about each surface, \(f^{2}\), of the given pencil touches it along a conic section \(C^{2}\), and all these conic sections lie on a surface of the third degree \(f^{3}\); their planes, which are the polar planes of the pole with respect to the corresponding surfaces of the pencil, all pass through a definite line, \(g\), which also lies on the surface \(f^{3}\). The given pencil of surfaces contains in particular four cones, as \Name{Poncelet} first showed; for each of them the conic section \(C^{2}\) just mentioned splits into two lines, \(g_{1}\), that cross at the vertex of the cone and form a triangle with the line \(g\); likewise, for the surface of the pencil that passes through the pole \(P\) and is therefore touched there by its polar plane, the conic section \(C^{2}\) splits into two lines, \(g_{2}\), that cross at the pole and likewise form a triangle with the line \(g\); this already makes 11 lines lying on the surface \(f^{3}\). Through each of the last two lines \(g_{2}\) four planes can be drawn that touch the base curve \(R^{4}\) of the pencil, and each of these planes cuts the surface \(f^{3}\) in two new lines that cross at the point of contact (of the plane with the curve), which together with the others makes 27 lines lying on the surface \(f^{3}\).

IV. \Sp{If any three surfaces of the second degree are given, the three polar planes of each pole \(P\) with respect to them in general meet at another point} \NFolio{S2}{653}\Sp{\(P_{1}\), different for each pole; if the pole \(P\) moves in any given plane, the point \(P_{1}\) describes a surface of the third degree.} Or: \Sp{If we consider all the surfaces of the second degree that pass through any seven given points, the poles corresponding to any given plane with respect to these surfaces all lie on a surface of the third degree.} The many other interesting features that arise here must be passed over.

From these ways of generating the surfaces---and with the further aid of a few theorems on polarity---we find the following remarkable main properties of surfaces of the third degree:

``\Sp{A general surface of the third degree \(f^{3}\) contains 27 straight lines \(g\) (real or imaginary); each is met by 10 of the others, namely by five pairs that themselves meet one another and so form five triangles with that line. All 27 lines \(g\) thus meet in pairs at 135 points \(\delta\) and form 45 triangles \(\triangle\) in all. The five pairs of points of intersection, \(\delta\), on each line, \(g\), belong to a system of points in involution; if it is hyperbolic, it contains two asymptotic points (double points) \(\pi\). Of the sides of each triangle \(\triangle\), either \(1^{0}\) all three contain a hyperbolic system of points or \(2^{0}\) only one contains a hyperbolic system and two contain an elliptic one.}'' Or more generally:

``\Sp{There are 27 different systems of planes, \(E\), that cut the surface \(f^{3}\) in conic sections, \(C^{2}\); they consist of 27 pencils of planes, \(B(E)\), which have the 27 lines \(g\) respectively for their axes;} and conversely, \Sp{every plane that cuts the surface \(f^{3}\) in a conic section necessarily also cuts it in one of the 27 lines and belongs to one of the pencils of planes. The family of conic sections, \(C^{2}\), belonging to the planes of one and the same pencil of planes cuts its axis, \(g\), in the system of points just mentioned; each plane may be taken to touch the surface \(f^{3}\) doubly, with the intersections of its conic section and the axis as its points of contact. In particular, there are two conic sections, \(C_{0}^{2}\), that touch the axis, namely at the asymptotic points \(\pi\) just mentioned. There are also five conic sections that split into two lines \(g\) each, so that the corresponding plane touches the surface \(f^{3}\) at three points, namely the vertices of the triangle \(\triangle\) lying in it.} The planes of the 45 triangles \(\triangle\) are the only ones that touch the surface \(f^{3}\) at three points.''

\NFolio{S2}{654}\Sp{There are also 45 systems of surfaces of the second degree, \(f^{2}\), which cut the surface of the third degree \(f^{3}\) in three conic sections \(C^{2}\) each. One such system corresponds to each triangle \(\triangle\): any three planes passing respectively through its three sides contain three conic sections \(C^{2}\) through which a surface of the second degree always passes;} and conversely: \Sp{if a surface of the second degree \(f^{2}\) has any three conic sections in common with the surface of the third degree \(f^{3}\), their planes always pass through the three sides of one of the 45 triangles \(\triangle\);} or \Sp{if a surface \(f^{2}\) passes through two conic sections lying on the surface \(f^{3}\), the two surfaces always also meet in a third conic section, and the planes of the three conic sections pass through the three sides of one and the same triangle \(\triangle\).} The sides of each triangle \(\triangle\) are touched by the special conic sections \(C_{0}^{2}\) just mentioned at their asymptotic points \(\pi\); \Sp{the three pairs, or six asymptotic points, lie three at a time on four lines, \(l\), and through each three corresponding conic sections \(C_{0}^{2}\) passes a cone of the second degree, \(f_{0}^{2}\), which touches the plane of the triangle along the corresponding line \(l\); the vertices of all four cones lie on one line.} Besides these, the system of surfaces of the second degree, \(f^{2}\), corresponding to the triangle contains infinitely many other cones; \Sp{their vertices all lie on a surface of the fourth degree.}

The three conic sections \(C^{2}\) through which a surface of the second degree \(f^{2}\) passes can in particular consist of three pairs of lines \(g\), in which case the surface is a simple hyperboloid, \(h^{2}\). \Sp{If we take any three of the 27 lines \(g\) that do not meet one another, they determine such a hyperboloid, for it always cuts the surface \(f^{3}\) in three other lines \(g\) that meet those three but not one another.} ``\Sp{There are 360 such hyperboloids \(h^{2}\) in all; each of the 45 systems of surfaces of the second degree contains 48 of them, and each hyperboloid occurs in 6 different systems.}''

If we choose two of the 45 triangles \(\triangle\) that have no line \(g\) in common, so that their planes meet in a different line, say \(k\), called their \Sp{edge}, then the sides of the two triangles meet in pairs on this edge at three points \(\delta\). Call the triangles \(A\) and \(B\) and their sides (which are lines \(g\)) \(a\), \(a_{1}\), \(a_{2}\) and \(b\), \(b_{1}\), \(b_{2}\) respectively. Suppose the pairs \(a\) and \(b\), \(a_{1}\) and \(b_{1}\), \(a_{2}\) and \(b_{2}\) meet on the edge \(k\). These pairs are then sides of three other triangles \(\triangle\): \(abc\), \(a_{1}b_{1}c_{1}\), \(a_{2}b_{2}c_{2}\), or \(A_{1}\), \(B_{1}\), \(C_{1}\), \NFolio{S2}{655}whose third sides \(c\), \(c_{1}\), \(c_{2}\) are themselves the sides of a sixth triangle \(\triangle\), or \(C\). The planes of the triangles \(A\), \(B\), \(C\) form a trihedron, \(T\), on whose three edges \(k\) their sides meet in pairs; likewise the planes of the triangles \(A_{1}\), \(B_{1}\), \(C_{1}\) form a trihedron, \(T_{1}\), on whose edges their sides meet. Both sets of triangles have the same 9 lines \(g\), or \(aa_{1}a_{2}bb_{1}b_{2}cc_{1}c_{2}\), for their sides, and the faces of the two trihedra intersect one another in those lines (as in I above). Two such trihedra are called \Sp{conjugate trihedra}.

``\Sp{The planes of the 45 triangles \(\triangle\) thus form 240 trihedra in all, or 120 pairs of conjugate trihedra \(T\) and \(T_{1}\).}'' These pairs fall into 40 groups of three, each group containing all 27 lines \(g\).

``\Sp{Each triangle \(\triangle\) occurs in 16 different trihedra, so that 16 vertices of trihedra lie in its plane. These 16 vertices always lie on a curve of the fourth degree that has the sides of the triangle for bitangents and touches them at their asymptotic points \(\pi\).}''

The 240 trihedra have 720 distinct edges \(k\) in all; \Sp{thus the 135 points of intersection \(\delta\) of the 27 lines \(g\) lie three at a time on 720 lines \(k\), which meet three at a time at 240 new points \(T\) (the vertices of the trihedra).} Through each point of intersection \(\delta\) pass 16 lines \(k\), each of which passes through two further points of intersection, say \(\delta_{1}\) and \(\delta_{2}\) (instead of \(\delta\)). If on each of these lines we take a fourth point, \(\lambda\), so that \(\delta\delta_{1}\lambda\delta_{2}\) are harmonic, \Sp{then the 16 points \(\lambda\) lie four to a line in two sets of four lines, and these 8 lines, together with the two lines \(g\) whose intersection is the first point \(\delta\), lie on a hyperboloid.}

If through any conic section \(C^{2}\) lying on the surface \(f^{3}\) we draw an arbitrary surface of the second degree, \(f^{2}\), \Sp{then in general it also cuts that surface in a space curve of the fourth degree, \(R^{4}\), through which there always pass infinitely many other surfaces of the second degree, forming a pencil of surfaces of the second degree. Among these surfaces are 5 that touch the given surface \(f^{3}\) at one point each, and the tangent planes at these five points, together with the plane of the conic section \(C^{2}\) just mentioned, pass through one and the same line \(g\); moreover, each of the 5 tangent planes contains two other lines \(g\) that cross at the point of contact, so that each of these planes contains a triangle \(\triangle\).} --- If through any two lines \(g\) that do not meet we draw an arbitrary hyperboloid, \Sp{then it also cuts the surface \(f^{3}\) in a space curve of the fourth degree, \(R_{1}^{4}\), through which no other surface} \NFolio{S2}{656}\Sp{of the second degree passes;} this curve is thus essentially different from the previous one, \(R^{4}\), which can be viewed as the intersection of two arbitrary surfaces of the second degree and \Sp{which until now was thought to be the only space curve of the fourth degree.} The two curves differ in particular in the following properties. ``\Sp{The tangent surface of the curve \(R_{1}^{4}\) (that is, the surface on which all its tangents lie) is of the sixth degree and sixth class, whereas the tangent surface of the curve \(R^{4}\) is of the eighth degree and twelfth class.}'' Further: ``\Sp{Of the two families of lines on the only hyperboloid that passes through the curve \(R_{1}^{4}\), every line of one family cuts the curve at three points and every line of the other at only one point, whereas on every hyperboloid that passes through the curve \(R^{4}\), every line of either family meets the curve at two points.}

``\Sp{Thus there are two essentially different kinds of space curves of the fourth degree, \(R^{4}\) and \(R_{1}^{4}\).}''

If a cone is circumscribed about the given surface of the third degree, \(f^{3}\), from any point or pole \(P\), it is of the sixth degree and touches the surface along a space curve of the sixth degree, through which there always passes a surface of the second degree, \(f^{2}\), called the \Sp{first polar} of the pole \(P\) with respect to the given surface \(f^{3}\). There are infinitely many special poles whose first polar is a cone of the second degree, \(f_{0}^{2}\), and the following law holds: ``\Sp{If \(P_{1}\) is the vertex of this cone, then its first polar is likewise a cone, and the vertex of that cone lies at the first pole.}'' Two such points \(P\) and \(P_{1}\) are called \Sp{reciprocal poles} with respect to the surface \(f^{3}\).

``\Sp{The common locus of all reciprocal poles is a definite surface of the fourth degree, \(P^{4}\),}'' which is called the \Sp{kernel surface} of the given surface of the third degree \(f^{3}\).

``\Sp{The kernel surface \(P^{4}\) passes in particular through the vertices of the 240 trihedra above, and the vertices of each of the 120 pairs of conjugate trihedra \(T\) and \(T_{1}\) also form a pair of reciprocal poles.}'' There is this further detail: \Sp{the polar cone \(f_{0}^{2}\) of the vertex \(T\) is circumscribed about the conjugate trihedron \(T_{1}\), that is, it passes through its three edges \(k\), and the same holds conversely.}

``\Sp{Further, the two asymptotic points \(\pi\) on each of the 27 lines \(g\) also form a pair of reciprocal poles \(P\) and \(P_{1}\), and the kernel surface \(P^{4}\) touches the line at these points.}''~---

\NFolio{S2}{657}``\Sp{There are in all 10 special poles \(P\), or \(P_0\), whose polar cone \(f_0^2\) splits into two planes, \(F\) and \(F_1\) (so that the cone circumscribed from the pole about the surface \(f^3\) also splits into two cones of the third degree, and likewise the curve of contact into two \emph{plane} curves of the third degree); in this case the reciprocal pole, \(P_1\), is no longer uniquely determined, but can lie anywhere along the line of intersection or edge, \(p_1\), of the two planes, so that for every point \(P_1\) on this edge the first polar is a cone \(f_0^2\), and the vertices of all these cones coincide at the pole \(P_0\).}'' ``\Sp{The 10 poles \(P_0\) thus correspond to 10 reciprocal lines \(p_1\).}'' ``\Sp{The 10 poles are nodes of the kernel surface \(P^4\), and the 10 lines lie entirely on it.}'' The poles and lines are so placed in relation to one another \Sp{that each edge \(p_1\) contains three of the 10 poles and three of the 10 edges pass through each pole \(P_0\).} Or more precisely: ``\Sp{The 10 poles \(P_0\) and the 10 lines \(p_1\) are the vertices and edges of a complete pentahedron, that is, there are 5 definite planes, \(E_0\), which meet in pairs in the 10 lines and in threes at the 10 poles, the line of intersection of any two planes and the point of intersection of the other three being reciprocal.}'' \Sp{Accordingly, each of the 5 planes \(E_0\) cuts the kernel surface \(P^4\) in four lines \(p_1\). The two planes \(F\) and \(F_1\) just mentioned, passing through each edge \(p_1\), are harmonically associated with the two corresponding planes \(E_0\).} The \Sp{ten pairs of planes} \(F\) and \(F_1\) also have interesting relations to one another.

There are also poles \(P\) whose polar cones \(f_0^2\) are in particular cylinders. ``\Sp{The locus of these poles is a space curve of the sixth degree, \(R^6\), lying on the kernel surface and passing through its 10 nodes \(P_0\)}'' (since their polars, \(F\) and \(F_1\), can also be taken as cylinders). ``\Sp{The axis, \(a\), of each cylinder cuts the curve \(R^6\) at three points, and through each point of the curve pass three axes.}'' \Sp{The common locus of all the cylinder axes \(a\) is a surface (made of straight lines) of the eighth degree, \(a^8\), which has the curve \(R^6\) for a triple line and on which lie in particular the 10 edges \(p_1\) of the pentahedron just mentioned.}'' Several remarkable properties of this surface cannot be developed here.

The kernel surface \(P^4\) cuts the given surface \(f^3\) along a space curve of the twelfth degree, \(R^{12}\), which is very characteristic of the latter surface. \Sp{To begin with, this curve passes through the} \NFolio{S2}{658}\Sp{54 asymptotic points \(\pi\) of the 27 lines \(g\) and touches the lines at those points, so that it has each line for a bitangent.}

``\Sp{Next, the curve \(R^{12}\) separates the regions on the surface \(f^3\) where the measure of curvature is positive from those where it is negative; along the curve itself it is zero.}''

``\Sp{Further, the curve \(R^{12}\) is the locus of all points on the surface \(f^3\) at which the corresponding tangent plane cuts the surface with a cusp, that is, cuts it in a curve of the third degree \(C^3\) having a cusp at that point, so that the cuspidal tangent, \(t\), of the curve \(C^3\) osculates the surface \(f^3\) at that point, or touches it in three points.}''

``\Sp{The locus of all these cuspidal tangents \(t\) is a developable surface of the thirtieth degree, \(t^{30}\), which osculates the surface \(f^3\) along the curve \(R^{12}\) and has the 27 lines \(g\) for double lines, so that the curve of intersection of the two surfaces, \(t^{30}\) and \(f^3\), which must be of the ninetieth degree, consists of the curve \(R^{12}\) counted three times and the 27 lines \(g\) counted twice.}'' Etc.

An arbitrary plane, \(E\), cuts the given surface \(f^3\) in a curve of the third degree; \Sp{the developable surface, \(\Phi\), circumscribed about the surface along this curve is of the twelfth degree and sixth class, and its edge of regression (arête de rebroussement\Qm{69}\Qt{69}{``edge of regression''}) is of the eighteenth degree.} The second polar of any pole \(P\) with respect to the given surface \(f^3\) is a plane, say \(e\). ``\Sp{If the pole \(P\) moves in that fixed plane \(E\), the envelope of its polar plane \(e\) is a surface of the third degree \(e^3\) and only of the fourth class}\Fn{A general surface of the third degree is of the twelfth class; in the present case each node lowers the class by 2, just as by \Name{Poncelet}'s theorem for plane curves each double point lowers the class by 2.}\Sp{, which has four nodes, \(Q_0\), and is inscribed in that developable surface \(\Phi\); the surface \(e^3\) is also always inscribed in the kernel surface \(P^4\) and touches it along a space curve of the sixth degree \(R^6\), on which in particular the 4 nodes \(Q_0\) lie, so that the latter always lie on the kernel surface \(P^4\).}'' The surface \(e^3\) is called the \Sp{second polar} of the plane \(E\) with respect to the given surface \(f^3\). It has the following remarkable property (which sets it apart from other surfaces of the same degree): \Sp{the cone circumscribed about it from} \NFolio{S2}{659}\Sp{any point on it (for other points this cone is of the sixth degree) splits into two cones of the second degree and the corresponding tangent plane; the latter touches both cones, and both cones always pass through the four nodes \(Q_0\). If we move the plane \(E\) to infinity, its second polar \(e^3\) is the envelope of all the diametral planes of the given surface \(f^3\); it retains all the stated properties, it is inscribed in the surfaces \(P^4\) and \(\Phi\), etc.}; the latter, \(\Phi\), is in this case a kind of asymptotic surface of the given surface \(f^3\).

If the pole \(P\) moves along any fixed line \(D\), \Sp{the envelope of its polar plane \(e\) is a cone of the second degree, say \(d^2\),} which is called the \Sp{second polar} of the line \(D\) with respect to the given surface \(f^3\).

``\Sp{There are in all 100 special lines \(D\) whose second polar reduces to a line \(d\), that is, for which the cone \(d^2\) reduces to its axis \(d\), so that all the polar planes \(e\) form a pencil about it.}'' Altogether, however, only 25 lines \(d\) correspond to the 100 lines \(D\), since each of those 25 corresponds to four of the 100. \Sp{The 25 lines \(d\) consist of the 10 edges \(p_1\) of the pentahedron above and its 15 diagonals.}

\selectlanguage{english}\frenchspacing
\UnitStart{II45}{No. 45}{45. Miscellaneous Theorems and Problems (1858)}
\Source{\emph{J.~reine angew. Math.} 55 (1858), pp.~356--378}
\PaperTitle{\NFolio{S2}{663}Miscellaneous Propositions and Problems.}
\Head{I.}
\SecKey{II45-s1}1. Draw arbitrary lines \(A\), \(B\), \(C\), \(\ldots\) through any point, \(p\), in the plane of a general curve of degree \(n\), \(C^n\), and denote their points of intersection with the curve by \(a\), \(a_1\), \(\ldots\) \(a_{n-1}\); \(b\), \(b_1\), \(\ldots\) \(b_{n-1}\); \(c\), \(c_1\), \(\ldots\) \(c_{n-1}\); etc. Form on each line the product of the segments taken from these intersections to the point \(p\), that is, the products of \(pa\), \(pa_1\), \(\ldots\) \(pa_{n-1}\); \(pb\), \(pb_1\), \(\ldots\) \(pb_{n-1}\); etc. As is well known, the ratio of these products remains constant if the lines, together with their common point \(p\), are moved arbitrarily in the plane of the fixed curve without changing direction, that is, with each remaining parallel to itself.

\Sp{If we consider all possible lines through the point \(p\), the pencil of rays, then in general there are sets of \(2n\) lines whose segments give equal products. In particular, there are \(n\) lines whose products are relative minima. For every pair of imaginary asymptotes of the curve, a maximum takes the place of one of these minima. --- If the pencil of rays is moved parallel to itself, the same lines retain the stated property.}

\SecKey{II45-s2}2. If on each line \(A\) through the same point \(p\) we take the point \(q\) whose distance from the point \(p\) is the geometric mean of the \(n\) segments of the line mentioned above, so that
\[pq^{n} = pa\cdot pa_1\cdot pa_2 \ldots pa_{n-1},\]
\Sp{then the locus of this point \(q\) is a curve of degree \(2n\), \(Q^{2n}\), with \(n\) double asymptotes passing through the point \(p\). This curve cuts the given curve at \(2n(n-1)\) finite points \(r\), at each of which the point \(q\) coincides with one of the} \NFolio{S2}{664}\Sp{\(n\) points of intersection \(a\), \(a_1\), \(\ldots\) \(a_{n-1}\), say with \(a\), so that in general there are \(2n(n-1)\) lines \(A\) through the arbitrary point \(p\) on which one of the \(n\) segments is the geometric mean of the other \(n-1\) segments, that is,}
\[pr^{n-1} = pa^{n-1} = pa_1\cdot pa_2 \ldots pa_{n-1}.\]
\Sp{Curves of degree \((2n-2)\) can pass through the \(2n(n-1)\) points \(r\).}

On the \(n\) special lines mentioned above for which the product of the \(n\) segments is a minimum (1.), \Sp{the distance from the point \(q\) to the point \(p\) is also a minimum, so that the line at \(q\) is normal to the locus curve \(Q^{2n}\) of that point.} Such a line is in fact a \Sp{double normal} to the curve, because the point \(q\) always occurs twice on each line \(A\), on either side of the point \(p\) at equal distances, so that the curve \(Q^{2n}\) has the point \(p\) for its center and also for a multiple singular point.

\SecKey{II45-s3}3. The properties stated in (1.) and (2.) hold just as well if the given curve \(C^n\) is replaced by any \(n\) lines. Suppose, for example, that three lines are given. Then the lines or transversals through any point \(p\) have equal products in sets of 6, and in particular there are three transversals whose products are relative minima. What further relation do these three transversals have to one another and to the three given lines? And what relation holds among the first-mentioned transversals in each set of six?

\SecKey{II45-s4}4. If the given curve is only a conic section, \Sp{the products (here rectangles) of the segments of transversals through any one and the same point \(p\) are in the ratio of the squares of the diameters of the conic section parallel to the transversals. It follows that the tangents drawn from the point \(p\) to the conic section are in the ratio of the diameters parallel to them. In general the transversals have equal products in sets of four; in particular, the two transversals parallel to the axes of the conic section give the minima of the product.} These properties take different forms, however, depending on the kind of conic section, as follows.

a. If the conic section is an \Sp{ellipse}, the transversals have equal products only in pairs. The transversal parallel to the minor axis gives the \Sp{minimum}, while the one parallel to the major axis gives the \Sp{maximum} of the product. Any two transversals with equal products make equal angles with each axis, or the transversals parallel to the axes bisect the angles between the lines of each such \NFolio{S2}{665}pair, so that all these pairs are easy to find. Each pair forms two chords (real or ideal) in the ellipse; \Sp{the line through the midpoints of these chords has a constant direction, that is, all such lines are parallel.} The four points of intersection of each pair with the ellipse lie on a circle; \Sp{what is the locus of the centers of all these circles? And what envelope do the circles have?}

b. If, on the other hand, the conic section is a \Sp{hyperbola}, the transversals have equal products in sets of four. Indeed, the diameters of the hyperbola are also equal in sets of four, provided we count the imaginary diameters as real too, or take the conjugate hyperbola into account. A circle concentric with the conjugate hyperbolas cuts them at the endpoints of four equal diameters at a time. Accordingly, any four transversals with equal products form two pairs, one parallel to the two real diameters and the other to the two imaginary ones. The pairs also differ in that for one the points of intersection with the hyperbola lie on the same side of the point \(p\), and for the other on opposite sides of it; the pairs exchange this property, however, according as the point \(p\) lies inside or outside the given hyperbola. Each pair makes equal angles with each axis of the hyperbola, or the transversals parallel to the axes bisect the angles in each pair and give the two \Sp{minima} of the product. \Sp{The lines through the midpoints of the two chords in each of the respective pairs are all parallel.} The four points of intersection of each pair with the hyperbola lie on a circle. \Sp{What is the locus of the centers of these circles? And what envelope do the circles have?} --- If the hyperbola is \Sp{equilateral}, then of two corresponding pairs with equal products, each transversal of one pair is perpendicular to one of the other; or any two perpendicular diameters of an equilateral hyperbola are equal. Hence the following familiar theorem: ``\Sp{If two mutually perpendicular transversals are drawn from any point \(p\) through an equilateral hyperbola, they always give equal products.}'' The points of intersection of two such transversals are differently situated with respect to the point \(p\) and do not lie on a circle; instead, each is the orthocenter of the triangle determined by the other three, etc.

Taking the converse gives, among other things, the following:

If an arbitrary conic section is cut by a circle at four points \(a\), \(b\), \(c\), \(d\) that determine a complete quadrangle, \Sp{then of the three pairs of rays that bisect the angles between the} \NFolio{S2}{666}\Sp{three pairs of opposite sides} (\(ab\) and \(cd\), \(ac\) and \(bd\), \(ad\) and \(bc\)) \Sp{of the quadrangle, three at a time are parallel, namely parallel to the axes of the conic section.} If the conic section and one side of the quadrangle, say \(ab\), stay fixed while the circle changes, then the opposite side, \(cd\), moves parallel to itself; etc.

If a circle is circumscribed about a complete quadrangle, the rays that bisect the angles between its three pairs of opposite sides are parallel in threes, and the axes of all conic sections circumscribed about the quadrangle are parallel to these rays as well.

\SecKey{II45-s5}5. \Sp{If transversals are drawn from any point \(p\) through a given conic section and circles are drawn on the chords as diameters, these circles have equal powers with respect to a certain other point \(q\), so that each of them cuts a certain other circle, centered at this point \(q\), either at right angles or at the ends of a diameter.}

The point \(q\) can be found from any three of these circles; its position can also be determined as follows. Take the polar of the point \(p\) with respect to the conic section and erect a perpendicular to the polar at its midpoint, that is, at the point where its conjugate diameter meets it. This perpendicular passes through the point \(q\). And if we choose two of the chords mentioned that make equal angles with an axis of the conic section, draw a line through their midpoints, and drop a perpendicular to it from the point \(p\), this too passes through the point \(q\). --- If the conic section is a hyperbola, take the transversals parallel to the asymptotes, say \(pa\) and \(pb\), and erect perpendiculars to them at their points of intersection \(a\), \(b\) with the hyperbola; these perpendiculars meet at the point \(q\). Thus: \Sp{If from any point \(p\) we draw two lines \(pa\), \(pb\) parallel to the asymptotes of the hyperbola and erect perpendiculars to them at their points of intersection \(a\), \(b\) with the hyperbola, these meet the perpendicular erected at the midpoint of the polar of the point \(p\) at a point \(q\).} If the conic section is a parabola and we erect a perpendicular to the transversal \(pa\) parallel to the axis at its point of intersection, \(a\), with the parabola, it passes through the point \(q\). --- If the conic section consists of two lines \(S\) and \(T\) that meet at a point \(r\), take the transversals \(pt\) and \(ps\) parallel to them, namely \(pt \# S\) and \(ps \# T\), and erect perpendiculars to them at their points of intersection \(t\) and \(s\) with the lines to which they are not parallel. These perpendiculars meet at the point \(q\) in question. In this case, then, the point \(q\) is also the orthocenter of the triangle \(rst\).

\NFolio{S2}{667}Thus to every point \(p\) in the plane of a given conic section there corresponds, in the way described, a definite other point \(q\); \Sp{but the latter corresponds in the same sense to four distinct points \(p\) that are the vertices of a parallelogram whose sides are parallel to the asymptotes of the conic section.}

If the point \(p\) moves along a line while the conic section stays fixed, what curve does the corresponding point \(q\) trace? In the special case where the conic section consists of two lines, \Sp{the point \(q\) traces a hyperbola whose asymptotes are respectively perpendicular to those lines.}

\Head{II.}
1. \Sp{If any two curves, one of degree \(p\) and the other of degree \(q\), are given in fixed positions in the same plane, and the endpoints of a segment \(ab\) of constant length on a line \(S\) move respectively on the two curves, then the line envelops a curve of class \(4pq\), which has the line at infinity \(G_{\infty}\) for a \(2pq\)-fold tangent.}

2. \Sp{If both endpoints of the segment \(ab\) of constant length move on a fixed curve of degree \(n\), \(C^n\), the line \(S\) envelops a curve of class \(2n(n-1)\), which touches the given curve in four points at each of its \(n\) points at infinity and has the line \(G_{\infty}\) for an \(n(n-1)\)-fold tangent.} Accordingly, in any fixed direction the given curve has only \(n(n-1)\) chords of any given length \(ab\). \Sp{The midpoints of such \(n(n-1)\) equal and parallel chords always lie on a curve of degree \((n-1)\),} and on curves congruent to it lie the endpoints of the chords on each side.

3. If the given curve is of the fourth degree, \(C^4\), then the chord \(ab\) of constant length, or its line \(S\), envelops a curve of the twenty-fourth class. The two curves have \(12 \times 24 = 288\) common tangents, of which 16 fall on the four asymptotes of the given curve, that is, each asymptote counts as four common tangents; let each of the remaining 272 be denoted by \(S_1\). If one of the latter touches the given curve at a point, say \(\alpha\), and cuts it at the points \(\beta\) and \(\gamma\), then the chord of constant length lies either between these points of intersection or between one of them and the point of contact, so that either \(\beta\gamma = ab\), or we have \(\alpha\beta\) or \(\alpha\gamma = ab\). In the latter case the curves touch at the point \(\alpha\), and then \(S_1\) counts as two common tangents. If the number of cases \NFolio{S2}{668}where \(\alpha\beta\) or \(\alpha\gamma = ab\) is denoted by \(x\), and the number of cases where \(\beta\gamma = ab\) by \(y\), then
\[2x+y = 272.\]
Find the numbers \(x\) and \(y\).

4. If the chord \(ab\) of constant length moves in a fixed curve of the third degree, \(C^3\), it envelops a curve of the twelfth class, which has \(6 \times 12 = 72\) common tangents with the given curve. Of these, 12 fall on the three asymptotes of the curve \(C^3\), leaving another 60 common tangents \(S_1\). Each of these touches the given curve at a point \(\alpha\) and cuts it at another point \(\beta\), and \(\alpha\beta = ab\); but in this case the two curves touch at the point \(\alpha\), so that \(S_1\) counts as two common tangents, and consequently there are only 30 such \(S_1\), that is,

\Sp{Any curve of the third degree has, in general, 30 tangents that, measured from the point of contact \(\alpha\) to the point of intersection \(\beta\), have any given length \(ab\).}

If for the same given curve of the third degree we consider together two locus curves corresponding to two different chords \(ab\) and \(a_1b_1\), we get the following proposition:

\Sp{For any curve of the third degree, 60 transversals \(S\) are possible that cut it at three points \(\alpha\), \(\beta\), \(\gamma\) such that the segments \(\alpha\beta\), \(\alpha\gamma\) have the given lengths \(ab\), \(a_1b_1\) respectively.}

On how many of these 60 transversals do the points \(\beta\) and \(\gamma\) lie on the same side of the point \(\alpha\), and on how many on opposite sides?

5. If a chord \(ab\) of constant length moves in a fixed conic section, it envelops a curve of the fourth class. Through every point \(p\) in the plane of the conic section, then, there are in general four chords of any given length.

\Sp{The midpoints of four such equal chords always lie on a circle, and if the chord changes length while the point \(p\) stays fixed, all the corresponding circles have the same center \(q\).}

If the endpoints of the chord \(ab\) of constant length slide respectively along two fixed intersecting lines \(S\) and \(T\), it envelops a curve of the fourth class, \Sp{which is parallel to a certain hypocycloid.} This includes the once-famous problem:

``If two intersecting lines \(S\), \(T\) and a point \(p\) are given in a plane, draw through the point a transversal that has a segment of given length \(ab\) between the lines.''

\NFolio{S2}{669}For each length of the segment there are in general four solutions, \Sp{and the midpoints of the four segments lie on a circle, and all the circles that arise when the length changes while the point \(p\) stays fixed have one and the same center \(q\).}

The point \(q\) considered here, incidentally, is the same as the point of that name above (I. 5.), and so is found in the various ways given there.

\Head{III.}
1. Every point \(p\) in the plane of an arbitrary given triangle \(ABC\) is at once the center of a conic section \(P^2\) \Sp{circumscribed} about the triangle and of a conic section \(P_1^2\) \Sp{inscribed} in it. The conic sections are always of the same kind: either both ellipses, both hyperbolas, or both parabolas.

``\Sp{If the two conic sections are to have equal areas, or if the products of their semi-axes are to be equal, the locus of their common center \(p\) consists of two distinct curves of the third degree, \(P^3\) and \(P_1^3\).}''

``\Sp{One of these curves, \(P^3\), is special in that its three asymptotes meet at one point, the center of gravity of the triangle, and are at the same time inflectional tangents (inflectional asymptotes) and, moreover, parallel to the sides of the triangle. The three hyperbola-like branches of the curve lie in the three regions beyond the sides of the triangle and touch the respective sides at their midpoints. For every point \(p\) on this curve, the corresponding conic sections are hyperbolas.}''

``\Sp{The other curve, \(P_1^3\), consists of two separate parts, one a so-called oval and the other having three hyperbola-like branches. The oval lies inside the triangle and touches its sides at their midpoints. The other part has as its asymptotes the sides of the triangle circumscribed about the given triangle with parallel sides, and its three branches lie in the angles vertically opposite the interior angles of this triangle. For every point \(p\) on this three-branched part the conic sections are ellipses, whereas for every point on the oval they are hyperbolas.}''

The oval lies entirely within the ellipse that, like the oval, touches the sides of the given triangle \(ABC\) at their midpoints \(A_1\), \(B_1\), \(C_1\). The three segments of the oval over the chords \(A_1B_1\), \(A_1C_1\), \(B_1C_1\) are equal in area, as are the segments of the ellipse; but \NFolio{S2}{670}what is the ratio of the former segments to the latter? Or what is the area of the whole oval?

What is the locus of the point \(p\) if the two conic sections \(P^2\), \(P_1^2\) are to be similar to each other? (Does the locus consist of four straight lines and a curve of the fourth degree?)

How many points \(p\) are there if both conic sections are to be similar to an arbitrary given conic section? Are there in general fewer than 16 solutions?

2. If two conic sections \(P^2\) and \(P_1^2\) have the same center \(p\), a triangle can be inscribed in one and at the same time circumscribed about the other (1.) only if they are of the same kind. Thus, in particular, if one of them is a circle, the other must be an ellipse (or it too may be a circle). But as soon as any triangle \(ABC\) is, say, inscribed in the conic section \(P^2\) and at the same time circumscribed about the conic section \(P_1^2\), then by \Name{Poncelet}'s theorem there is always a family of such triangles, all inscribed in \(P^2\) and at the same time circumscribed about \(P_1^2\). Suppose the conic sections are in this case, and let us denote their semi-axes by \(a\) and \(b\), \(a_1\) and \(b_1\), respectively, and each circle circumscribed about one of the triangles by \(K^2\), its center by \(m\), and its radius by \(r\). Then we have, among others, the following propositions:

a. \Sp{If perpendiculars \(\alpha\), \(\beta\), \(\gamma\) are dropped from the center \(p\) to the sides of each of these triangles \(ABC\), then although the four quantities \(\alpha\), \(\beta\), \(\gamma\), and \(r\) vary from one triangle to the next, their product remains constant. It is always equal to half the product of the semi-axes of the two conic sections, so}
\[r\alpha\beta\gamma = \frac{1}{2}aba_1b_1.\]

\Sp{And if perpendiculars \(\alpha_1\), \(\beta_1\), \(\gamma_1\) are dropped from the point \(p\) to the sides of the triangles \(A_1B_1C_1\) whose vertices are the midpoints of the sides of the triangles \(ABC\), these perpendiculars too give a constant product with the corresponding radius \(r\); namely,}
\[r\alpha_1\beta_1\gamma_1 = \frac{1}{4}a_1^2b_1^2;\]
\Sp{and so the products of the perpendiculars from \(p\) to the sides of corresponding triangles \(ABC\) and \(A_1B_1C_1\) are in a constant ratio, namely}
\[\frac{\alpha\beta\gamma}{\alpha_1\beta_1\gamma_1} = \frac{2ab}{a_1b_1}.\]

b. If, in particular, the conic section \(P^2\) circumscribed about the triangles \(ABC\) is a circle and hence the other, \(P_1^2\), is an ellipse, then the \NFolio{S2}{671}radius of the former equals the sum or the difference of the semi-axes of the latter, so
\[a = b = r = a_1 \pm b_1,\]
and thus the product of the perpendiculars dropped from the center \(p\) to the sides of each triangle \(ABC\) is constant, namely
\[\alpha\beta\gamma = \frac{1}{2}ra_1b_1 = \frac{1}{2}(a_1 \pm b_1)a_1b_1.\]
Thus: \Sp{If about the center \(p\) of a given ellipse \(P_1^2\) we describe a circle \(P^2\) with radius equal to the sum or the difference of its semi-axes, there is a family of triangles inscribed in the circle and at the same time circumscribed about the ellipse. The product of the three perpendiculars dropped from the center to the sides of each triangle then equals half the product of the semi-axes of the ellipse times their sum or difference.} If the radius is taken to be \(a = a_1-b_1\), the triangles become imaginary unless \(a > b_1\) or \(a_1 > 2b_1\). \Sp{Furthermore, the product of the perpendiculars \(\alpha_1\), \(\beta_1\), \(\gamma_1\) dropped from the point \(p\) to the sides of the triangles \(A_1B_1C_1\) mentioned above is also constant, namely}
\[\alpha_1\beta_1\gamma_1 = \frac{a_1^2b_1^2}{4(a_1 \pm b_1)};\]
\Sp{and for each corresponding pair of triangles \(ABC\) and \(A_1B_1C_1\) we accordingly have}
\[\alpha\beta\gamma\alpha_1\beta_1\gamma_1 = \frac{1}{8}a_1^3b_1^3\]
\Sp{and}
\[\frac{\alpha\beta\gamma}{\alpha_1\beta_1\gamma_1} = \frac{2(a_1 \pm b_1)^2}{a_1b_1}.\]

\Sp{The circles circumscribed about the triangles \(ABC\) are equal, and their centers are equidistant from the point \(p\). The orthocenter of each triangle \(ABC\) is likewise at a constant distance from the point \(p\), and so is its center of gravity;} etc.

c. If, on the other hand, the conic section \(P_1^2\) inscribed in the triangles \(ABC\) is a circle, and so the other, \(P^2\), is an ellipse, \Sp{then the radius of the former is the first proportional to the two semi-axes of the latter and their sum or difference, so}
\[a_1 = b_1 = \frac{ab}{a \pm b},\]
\Sp{and thus the circles \(K^2\) circumscribed about the triangles are all equal, so \(r\) is constant, and in fact}
\[r = \frac{ab}{2a_1} = \frac{1}{2}(a \pm b);\]
\Sp{the distance from the centers \(m\) of these circles to the} \NFolio{S2}{672}\Sp{center \(p\) is also constant: if we set \(mp = d\), then}
\[d^2 = r^2 \pm 2ra_1 = r^2 \pm ab;\]
\Sp{finally, the product of the three perpendiculars \(\alpha_1\), \(\beta_1\), \(\gamma_1\) dropped from the center \(p\) to the sides of the triangles \(A_1B_1C_1\) inscribed in the triangles \(ABC\) with parallel sides is also constant, namely}
\[\alpha_1\beta_1\gamma_1 = \frac{a_1^5}{2ab} = \frac{a^4b^4}{2(a \pm b)^5},\]
\Sp{and the centers of the circles circumscribed about the triangles \(A_1B_1C_1\) are equidistant from the point \(p\). The orthocenters of the triangles \(ABC\) are likewise equidistant from the point \(p\), and so are their centers of gravity.}

The power of the point \(p\) with respect to each of the circles \(K^2\) is given by \(d^2-r^2\) or \(r^2-d^2\), according as \(p\) lies outside or inside \(K^2\). If \(t\) denotes, respectively, the tangent drawn from \(p\) to the circle or half the shortest chord of the circle through \(p\), then \(t^2\) also gives the same power. Now since, from what precedes,
\[ab = \pm(d^2-r^2),\]
the rectangle formed by the semi-axes of the ellipse \(P^2\) is also equal to that same power; moreover, the semi-axes individually are
\[a = d+r, \text{ and } b = \pm(d-r).\]

If the areas of the ellipse \(P^2\) and the circle \(P_1^2\) are to be in a given ratio, the shape of the ellipse is specified more closely, as is the ratio of the circles \(P_1^2\) and \(K^2\) to each other, and conversely. If, for example, the ellipse \(P^2\) is to have the same area as the circle \(P_1^2\), then
\[a:b = 3+\sqrt{5}:2, \text{ and } a_1 = 2r,\]
and all the circles \(K^2\) cut the circle \(P_1^2\) at right angles. If the ellipse \(P^2\) is to have twice the area of the circle \(P_1^2\), then
\[a = b(2+\sqrt{3}), \text{ and } a_1 = r,\]
so all the circles \(K^2\) are equal to the circle \(P_1^2\). These cases will come up again later.

d. \Sp{If not only the family of triangles \(ABC\) just mentioned is to be inscribed in the ellipse \(P^2\) and circumscribed about the concentric circle \(P_1^2\), respectively, but there is also to be another family of triangles, conversely inscribed in the circle \(P_1^2\) and circumscribed about the ellipse \(P^2\), then the axes of the ellipse must be in the ratio \(3+\sqrt{5}\) to 2, \NFolio{S2}{673}and its area must equal that of the circle, or the radius of the latter must be the mean proportional between the semi-axes of the former, so we must have}
\[a:b = 3+\sqrt{5}:2, \text{ and } a_1^2 = ab,\]
or
\[a_1 = \frac{1}{2}a(-1+\sqrt{5}) = \frac{1}{2}b(1+\sqrt{5}) = a-b,\]
\Sp{and then \(a_1 = 2r\), and all the circles \(K^2\) cut the circle \(P_1^2\) at right angles.}

e. If, in the consideration above (c.), we take the circle \(P_1^2\) and one of the circles \(K^2\) as given, then not only is the \Sp{one} triangle \(ABC\) considered there circumscribed about the first and inscribed in the other, but there is a new family of such triangles, likewise circumscribed about the circle \(P_1^2\) and inscribed in the circle \(K^2\). Or, in general:

\Sp{If two given circles \(K^2\) and \(P_1^2\) are so situated that their radii, \(r\) and \(a_1\), and the distance, \(d\), between their centers, \(m\) and \(p\), satisfy the equation}
\[d^2 = r^2 \pm 2ra_1,\]
\Sp{then there is a family of triangles \(ABC\) inscribed in the circle \(K^2\) and at the same time circumscribed about the circle \(P_1^2\).} And then we have further:

\Sp{The ellipses \(P^2\) of the family, circumscribed about the respective triangles \(ABC\) and sharing the center \(p\) of the circle \(P_1^2\), are all equal (congruent). Their semi-axes are \(d+r\) and \(\pm(d-r)\), so that the rectangle formed by them equals the power \(t^2\) of the point \(p\) with respect to the circle \(K^2\), or the circle about the point \(p\) that the circle \(K^2\) cuts either at right angles or along a diameter has the same area as the ellipses.}

If we draw rays from the center \(p\) of the inscribed circle \(P_1^2\) to the vertices of each triangle \(ABC\) and erect perpendiculars to them at the point \(p\), these meet the sides opposite the vertices at three points that lie on a straight line \(H\): \Sp{this line is one and the same for all the triangles. It is perpendicular to the axis \(pm\), its distance from the point \(p\) is \((r^2-a_1^2-d^2):2d\), and its distance from the line of equal powers of the circles \(K^2\) and \(P_1^2\) is \(a_1^2:2d\). --- If a ray through \(p\) cuts the circle \(K^2\) at two points, then} \NFolio{S2}{674}\Sp{they are vertices of two different triangles \(ABC\), and the sides opposite them always meet on that same line \(H\).} For every point of the circle \(K^2\) is a vertex of a triangle \(ABC\); but if it lies inside the circle \(P_1^2\) (if the latter intersects the former), the adjacent sides and the two other vertices are imaginary, and only the side opposite it is real as well.

\Sp{The locus of the orthocenters of the family of triangles \(ABC\) is a circle whose center, \(q\), lies on the axis \(mp\). Likewise, the locus of their centers of gravity is a circle whose center, \(s\), lies on the axis. The four points \(m\), \(s\), \(p\), \(q\) are harmonic, in the definite ratio}
\[ms:sp:mq:qp = 2:1:6:3.\]

The sides of each triangle \(ABC\) touch the circle \(P_1^2\) at three points \(A_0\), \(B_0\), \(C_0\); \Sp{the triangles \(A_0B_0C_0\) of the family have a common orthocenter, and it lies on the axis \(mp\).}

\Sp{If the given circles cut each other at right angles, then we must have \(a_1 = 2r\), and the ellipses just mentioned have the same area as the circle \(P_1^2\).}

\Sp{If, in particular, the circles are equal, then the distance \(d\) between their centers equals the side of the equilateral triangle inscribed in one of them, and the ellipses have exactly twice the area of either circle.} --- This case is further distinguished by the fact \Sp{that it is the only possible one in which two different families of triangles correspond to the two given circles;} for here there is a second family of triangles circumscribed about the circle \(K^2\) and inscribed in the circle \(P_1^2\).

f. If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are the sides and \(\Delta\) is the area of an arbitrary triangle \(ABC\), if \(r\) is the radius of its circumscribed circle \(K^2\), if \(p\), \(p_1\), \(p_2\), \(p_3\) are the centers and \(\mathfrak{r}\), \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) the radii of its inscribed circles, if \(a\) and \(b\), \(a_1\) and \(b_1\), \(a_2\) and \(b_2\), \(a_3\) and \(b_3\) are further the semi-axes of the four ellipses concentric with these circles and circumscribed about the triangle, and if, finally, \(t^2\), \(t_1^2\), \(t_2^2\), \(t_3^2\) are the powers of the points \(p\), \(p_1\), \(p_2\), \(p_3\) with respect to the circle \(K^2\), then
\[aba_1b_1a_2b_2a_3b_3 = t^2t_1^2t_2^2t_3^2 = 16r^4\mathfrak{r}\mathfrak{r}_1\mathfrak{r}_2\mathfrak{r}_3 = r^2\mathfrak{a}^2\mathfrak{b}^2\mathfrak{c}^2 = 16r^4\Delta^2.\]

g. If a convex quadrilateral is inscribed in a circle and at the same time circumscribed about a circle, \Sp{each side is divided by its point of contact with the latter circle so that its segments are in the ratio} \NFolio{S2}{675}\Sp{of the sides adjacent to them.} If \(\alpha\) and \(\alpha_1\), \(\beta\) and \(\beta_1\), \(\gamma\) and \(\gamma_1\), \(\delta\) and \(\delta_1\) are the segments of the sides \(a\), \(b\), \(c\), \(d\) in order, then \(\alpha\gamma = \alpha_1\gamma_1 = \beta\delta = \beta_1\delta_1 = r^2\), where \(r\) is the radius of the inscribed circle. --- If the sides of the quadrilateral stay constant and one of them is fixed in position while the quadrilateral moves, then the inscribed circle changes \Sp{and its center traces a new circle whose center lies on the fixed side and whose radius is \(\frac{\sqrt{abcd}}{a+c}\).} This new circle thus stays the same size, whichever of the four sides is kept fixed.

h. What property must two conic sections have in general for it to be possible to circumscribe about each of them triangles that are at the same time inscribed in the other? --- Can the problem also be solved for quadrilaterals, pentagons, etc.?

Can two conic sections be such that there are triangles circumscribed about one and inscribed in the other, and at the same time quadrilaterals circumscribed about the latter and inscribed in the former?

3. Among all the conic sections circumscribed about a given triangle, there is in each case one family of conic sections that are similar to one another, or that are similar to an arbitrary given conic section.

\Sp{The centers of each family of mutually similar conic sections circumscribed about the given triangle lie on a curve of the fourth degree that has the midpoints of the sides of the triangle as double points. The family of conic sections envelops another curve of the fourth degree, which has the vertices of the triangle as double points and has only four bitangents.} --- No two conic sections of such a family are \Sp{similarly situated}.

What is the locus of the foci of such a family of conic sections, and what curve is enveloped by their axes?

If the given conic section to which the family is to be similar is of a very special kind, such as a circle, an equilateral hyperbola, or a parabola, the two curves of the fourth degree mentioned above change substantially.

4. \Sp{Every family of mutually similar conic sections inscribed in a given triangle \(ABC\) has its centers on a curve of the fourth degree. If the conic sections are similar ellipses, the locus curve of their centers consists of four separate parts, namely four ovals. If they are parabolas, the locus curve consists of four lines, namely \(G_{\infty}\) and the three sides of the} \NFolio{S2}{676}\Sp{trilateral \(A_1B_1C_1\) inscribed in the given triangle with parallel sides.}

What curve does such a family of conic sections envelop? On what curve do their foci lie, and what curve is enveloped by their axes?

\Sp{The members of such a family of conic sections are similarly situated in groups of four, that is, in general, for any given conic section there are four conic sections inscribed in the given triangle that are similar to it and similarly situated with it.}

\Sp{If the four conic sections are ellipses, their centers are always the vertices of a complete quadrangle whose three pairs of opposite sides intersect at the vertices of the given triangle.} And conversely: \Sp{if the opposite sides of a complete quadrangle intersect at the vertices of the given triangle, and one vertex of the quadrangle lies inside the triangle inscribed in the given one with parallel sides, then the vertices of the quadrangle are the centers of four ellipses of the kind described.} --- If one vertex of the quadrangle is given, the other three are determined and easy to find, for the opposite sides are harmonically associated with the sides of the triangle that meet at their point of intersection.

\Sp{The product of the semi-axes of four such ellipses, inscribed in the given triangle and similar and similarly situated, is constant and, in fact, equal to the fourth power of the area of the triangle. Or, if \(\mathfrak{r}\), \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) are the radii of the four circles having the same areas as the ellipses, then \(\mathfrak{r}\mathfrak{r}_1\mathfrak{r}_2\mathfrak{r}_3 = \triangle^2\).}

Each side of the triangle, say \(AB\), is touched by the ellipses at four points \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{D}\), of which two, say \(\mathfrak{B}\) and \(\mathfrak{C}\), lie between \(A\) and \(B\), while the other two \(\mathfrak{A}\) and \(\mathfrak{D}\) lie beyond \(A\) and \(B\), respectively. Their distances from the vertices \(A\) and \(B\), taken in a certain order, are equal in pairs, namely
\[A\mathfrak{A} = B\mathfrak{D} \text{ and } A\mathfrak{D} = B\mathfrak{A}, \quad A\mathfrak{B} = B\mathfrak{C} \text{ and } A\mathfrak{C} = B\mathfrak{B}.\]

If we denote these distances by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) and the perpendiculars dropped from the centers of the ellipses to the side \(AB\) by \(c\), \(c_1\), \(c_2\), \(c_3\), \Sp{then the product of these eight quantities is constant and, in fact, equal to the fourth power of the area of the triangle,} so
\[\mathfrak{abcd}cc_1c_2c_3 = \triangle^4.\]

\Sp{Consider the four ellipses that, like the preceding ones, have the vertices of the same quadrangle as their centers,} \NFolio{S2}{677}\Sp{but are circumscribed about the triangle, and also the ellipse that passes through the midpoints of the six sides of the quadrangle (and through the vertices of the triangle). The product of the semi-axes of the first four ellipses, divided by the product of the squares of the semi-axes of the last, is constant and equal to \(16\triangle^2\).}

The foregoing propositions, which for simplicity are stated only for ellipses, hold analogously for hyperbolas as well.

\Sp{Let \(A_1\), \(B_1\), \(C_1\) be the midpoints of the sides of the given triangle \(ABC\). If from the vertices of any complete quadrangle whose opposite sides intersect at the vertices of the triangle \(ABC\) we drop to the sides of that triangle the perpendiculars \(a\), \(a_1\), \(a_2\), \(a_3\); \(b\), \(b_1\), \(b_2\), \(b_3\); \(c\), \(c_1\), \(c_2\), \(c_3\), and likewise to the sides of the triangle \(A_1B_1C_1\) the perpendiculars \(\alpha\), \(\alpha_1\), \(\alpha_2\), \(\alpha_3\); \(\beta\), \(\beta_1\), \(\beta_2\), \(\beta_3\); \(\gamma\), \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), then we always have}
\[\begin{gathered} \frac{(aa_1a_2a_3bb_1b_2b_3cc_1c_2c_3)^2}{\alpha\alpha_1\alpha_2\alpha_3\beta\beta_1\beta_2\beta_3\gamma\gamma_1\gamma_2\gamma_3} \\ = 4^4\frac{\triangle^4}{r^2} \cdot \frac{(a+a_1+a_2+a_3)^4(b+b_1+b_2+b_3)^4(c+c_1+c_2+c_3)^4}{(\alpha+\alpha_1+\alpha_2+\alpha_3)^2(\beta+\beta_1+\beta_2+\beta_3)^2(\gamma+\gamma_1+\gamma_2+\gamma_3)^2} \\ = \frac{a_0^4b_0^4c_0^4}{\alpha_0^2\beta_0^2\gamma_0^2} \cdot \frac{\mathfrak{a}^4\mathfrak{b}^4\mathfrak{c}^4}{r^6}, \end{gathered}\]
\Sp{where \(a_0\), \(b_0\), \(c_0\) and \(\alpha_0\), \(\beta_0\), \(\gamma_0\) are the perpendiculars from the center of gravity of the four vertices of the quadrangle to the sides of the two triangles, \(r\) is the radius of the circle circumscribed about the triangle \(ABC\), and \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are its sides.} The signs in the parentheses are determined according to the circumstances.

5. \Sp{The centers of all equilateral hyperbolas inscribed in a given triangle \(ABC\) lie on a circle whose center is the orthocenter of the triangle and which is the external power circle of the two circles \(ABC\) and \(A_1B_1C_1\).}

As far as I know, this proposition is new, only I found it myself as long as twelve years ago. It is striking that it could remain hidden for so long, even though the analogous proposition about the equilateral hyperbolas \Sp{circumscribed} about the triangle has long been generally known.

\Sp{No (real) equilateral hyperbola can be inscribed in an acute triangle.}

\SecKey{II45-s6}6. \Sp{The axes of all parabolas inscribed in a given triangle envelop a special curve of the third class} \NFolio{S2}{678}\Sp{and fourth degree, which has the line \(G_{\infty}\) as an ideal bitangent and has three cusps. Namely, the curve is a particular three-cusped or three-arc hypocycloid. Its three cuspidal tangents meet at the center of the circle circumscribed about the triangle at equal angles, \(= 120^{0}\), and are equal in length, namely to three times the radius of the circle. The three cusps therefore lie on a circle concentric with the latter. This is the base of the hypocycloid, and the rolling circle that generates it is just equal to the first circle mentioned.} --- The further remarkable properties of this cycloid have already been given in an earlier paper (\Name{Borchardt}'s Journal, vol. 53)\Fn{Cf. vol. II, p. 639 of this edition.}.

\SecKey{II45-s7}7. If any two triangles \(ABC\) and \(\mathfrak{ABC}\) are given in a plane, then every point \(p\) of the plane is at once the center of two conic sections \(P^2\) and \(P_1^2\) circumscribed about and inscribed in the first triangle, respectively, and of two conic sections \(\mathfrak{P}^2\) and \(\mathfrak{P}_1^2\) circumscribed about and inscribed in the other triangle, respectively.

\Sp{If the two conic sections in any one of the pairs}
\[P^2 \text{ and } \mathfrak{P}^2, \text{ or } P_1^2 \text{ and } \mathfrak{P}_1^2, \text{ or } P^2 \text{ and } \mathfrak{P}_1^2\]
\Sp{are to have equal areas or equal products of their axes, then the locus of the point \(p\) is a curve of the ninth, third, or sixth degree, respectively.}

\Sp{If both conic sections in one of those same three pairs are to have a given product of their axes, then the numbers of solutions are 36, 9, and 18, respectively.}

\Sp{What is the locus of the point \(p\) if the conic sections of one of the same three pairs are to be similar?}

\Sp{And how many solutions are there if the conic sections of one of the three pairs are to be similar and similarly situated?}

\SecKey{II45-s8}8. A singly infinite family, or pencil, of conic sections, \(B(P^2)\), is circumscribed about an arbitrary quadrilateral \(ABCD\). Their centers lie on a certain other conic section \(M^2\). The shape of the quadrilateral determines in part the kind of the conic sections \(P^2\), as well as that of the conic section \(M^2\), as follows.

\(1^{0}\). If the quadrilateral is convex, with two pairs of its opposite sides meeting on their extensions, then the conic section \(M^2\) is \Sp{a hyperbola}, and the conic sections \(B(P^2)\) consist of a group of hyperbolas, a group of ellipses, and two parabolas. \Sp{The centers of the hyperbolas lie on one branch of the hyperbola \(M^2\), and the centers of the ellipses on the other.} The three \NFolio{S2}{679}points of intersection of the three pairs of opposite sides of the quadrilateral therefore always lie on the same branch of the hyperbola \(M^2\), namely the first. Among the hyperbolas there is always one, but \Sp{only one}, that is equilateral.

\(2^{0}\). If the quadrilateral is such that the point of intersection of each pair of opposite sides lies on the extension of only one side, or that one of the four points \(A\), \(B\), \(C\), \(D\) lies inside the triangle determined by the other three, then the curve of centers \(M^2\) is \Sp{an ellipse}. The conic sections \(B(P^2)\) are then all hyperbolas, of which again in general only one is equilateral. If, in particular, two of them are equilateral, then so are all the rest, and in that case all pairs of opposite sides of the quadrilateral are at right angles to each other, and conversely.

\(3^{0}\). If, in particular, one of the four vertices of the quadrilateral lies at infinity, then \(M^2\) is \Sp{a parabola} and \(B(P^2)\) consists of hyperbolas and a single parabola; of the former, again only \Sp{one} is equilateral. --- If two of the four points lie at infinity, then \(B(P^2)\) consists of similar and similarly situated hyperbolas whose centers lie on a straight line. --- If two of the four points are imaginary, say \(C\) and \(D\), then \(M^2\) is either an ellipse or a hyperbola, according as the ideal secant \(CD\) passes between the points \(A\) and \(B\) or not, and accordingly \(B(P^2)\) consists either only of hyperbolas or of a group of hyperbolas, a group of ellipses, and two parabolas. If all four points are imaginary, then \(M^2\) is a hyperbola and \(B(P^2)\) contains a group of hyperbolas, a group of ellipses, and two parabolas. --- The first shape of quadrilateral above (\(1^{0}\).) also includes the two special cases in which one pair or two pairs of sides are parallel and in which \(M^2\) breaks up into two straight lines.

If for brevity we consider only the first two shapes (\(1^{0}\). and \(2^{0}\).), we can say the following.

a. \Sp{The conic sections circumscribed about the quadrilateral are similar to one another in pairs} (but no two are similar and similarly situated). \Sp{Two stand alone, each similar to no other. One of them is the equilateral hyperbola, and the other is, for the quadrilateral (\(1^{0}\).), the ellipse that comes closest to a circle, and for the quadrilateral (\(2^{0}\).), the hyperbola that departs most from the equilateral hyperbola. The lines drawn through the centers of the similar pairs are all parallel, and the tangents to the curve of centers \(M^2\) at the centers of the two unpaired conic sections are parallel to them as well. Thus the centers of the two unpaired conic sections are the endpoints of a diameter \NFolio{S2}{680}of the conic section \(M^2\).} Now since the center of the conic section \(M^2\), as well as the center of the equilateral hyperbola just mentioned, is easy to find, it is also easy to find the center of the hyperbola that departs most from the equilateral hyperbola or of the ellipse that comes closest to a circle. This ellipse was already the subject of a question posed by \Name{Gergonne}, which I answered in the second volume of \Name{Crelle}'s Journal, p. 64\Fn{Cf. vol. I, p. 121 of this edition.}. What is given there and here completely determines the position of this ellipse.

b. \Sp{In general, the conic sections circumscribed about the quadrilateral have equal areas or equal products of their axes in groups of six. Among all of these conic sections there are three whose products of their axes are relative maxima or minima. For the quadrilateral (\(1^{0}\).) there is one ellipse whose area is a minimum and two hyperbolas whose products of their axes are relative maxima; for the quadrilateral (\(2^{0}\).) there are three hyperbolas whose products of their axes are maxima.} --- Find the centers of these three distinguished conic sections. What is their center of gravity? And what is their center of gravity if they are assigned weights in the ratios of the corresponding products of their axes?

\Sp{Among the family of equilateral hyperbolas circumscribed about an arbitrary triangle there are three whose axes are maxima.} How are their centers situated?

\SecKey{II45-s9}9. A singly infinite family of conic sections, \(B(\mathfrak{P}^2)\), is inscribed in an arbitrary complete quadrilateral \(\mathfrak{ABCD}\). Their centers lie on a straight line \(\mathfrak{M}\) that passes through the midpoints \(\alpha\), \(\beta\), \(\gamma\) of the three diagonals of the quadrilateral. Let \(\delta\) be the point at infinity of the line \(\mathfrak{M}\). The conic sections fall, according to the positions of their centers, into two groups of ellipses and two groups of hyperbolas. The segments \(\alpha\beta\) and \(\gamma\delta\) of the line \(\mathfrak{M}\) contain the centers of the two groups of ellipses, respectively, and the segments \(\beta\gamma\) and \(\delta\alpha\) contain the centers of the two groups of hyperbolas. The boundary points \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) are to be taken as the centers of four parabolas.

a. \Sp{The conic sections inscribed in the quadrilateral are in general similar to one another in groups of four, and each set of four similar conic sections belongs in pairs to the two groups of its kind, so that we can also say that the conic sections of each group, taken on its own, are similar in pairs. In each group there is a single conic section that is not similar to any} \NFolio{S2}{681}\Sp{other in the same group. Its center lies between the centers of each pair, and its axis ratio, \(b:a\), is a maximum. In each group of ellipses there is thus one that comes closest of all to a circle} (or in a special case is itself a circle), \Sp{and in each group of hyperbolas there is one whose axis ratio is a maximum or a minimum.} --- Find these four special conic sections, or give the positions of their centers.

\Sp{Among all the conic sections \(B(\mathfrak{P}^2)\) there are in general no two that are similar and similarly situated; but if there is such a pair in a special case, then all the others are also similar and similarly situated in pairs. That is, of each set of four similar conic sections just mentioned, which belong in pairs to two groups of the same kind, each conic section from one group is then similarly situated to one from the other. This special case occurs when two diagonals of the quadrilateral are parallel.}

\Sp{Every pair of conjugate diameters of one of the conic sections \(B(\mathfrak{P}^2)\) is in general parallel to a pair of conjugate diameters of one of the others; hence the conic sections also have parallel axes in pairs. Each conic section, however, has a special pair of conjugate diameters that is not parallel to any pair of conjugate diameters of any of the others, and there are in general two conic sections for which this special pair consists of their axes. --- In the case just mentioned, where two diagonals of the quadrilateral are parallel, each conic section has a pair of conjugate diameters, one parallel to those diagonals and the other parallel to the third diagonal.}

b. \Sp{The conic sections inscribed in the quadrilateral have equal areas or equal products of their axes in groups of three. Among all of these conic sections there are two, an ellipse and a hyperbola, whose products of their axes are maxima.} I gave a way to find the centers of these two conic sections as early as 1844, in a paper that was translated into Italian (see vol. 30 of \Name{Crelle}'s Journal, p. 97)\Fn{Cf. vol. II, p. 327 of this edition.}.

\Sp{Among the family of parabolas inscribed in a given trilateral there are three whose parameters are \NFolio{S2}{682}maxima.} How are these three parabolas situated, or how are their axes or their foci situated?

\SecKey{II45-s10}10. a. \Sp{If two arbitrary quadrilaterals \(ABCD\) and \(A_1B_1C_1D_1\) are given in the same plane, then in general there is only one pair, \(P^2\) and \(P_1^2\), in the pencils of conic sections \(B(P^2)\) and \(B(P_1^2)\) circumscribed about them, whose members are similar and similarly situated. If in a special case there are two such pairs, then all the remaining members of the two pencils are also similar and similarly situated in pairs, and the two curves of centers \(M^2\) and \(M_1^2\)} (8.) \Sp{are then also similar and similarly situated. Conversely, as soon as the latter are similar and similarly situated, each member of one pencil is similar and similarly situated to a member of the other, but the quadrilaterals themselves need not be similar to each other.}

b. \Sp{If two arbitrary complete quadrilaterals \(\mathfrak{ABCD}\) and \(\mathfrak{A}_1\mathfrak{B}_1\mathfrak{C}_1\mathfrak{D}_1\) are given in a plane, then in general there are four pairs \(\mathfrak{P}^2\) and \(\mathfrak{P}_1^2\) in the families of conic sections \(B(\mathfrak{P}^2)\) and \(B(\mathfrak{P}_1^2)\) inscribed in them, respectively, whose members are similar and similarly situated. If in a special case five pairs are similar and similarly situated, then each member of one family is similar and similarly situated to a member of the other family, and the three diagonals and the line \(\mathfrak{M}\)} (9.) \Sp{through their midpoints in one quadrilateral are then parallel to the corresponding lines in the other. Conversely, if the diagonals and the lines \(\mathfrak{M}\) and \(\mathfrak{M}_1\) of the two quadrilaterals are respectively parallel, then the conic sections \(B(\mathfrak{P}^2)\) and \(B(\mathfrak{P}_1^2)\) are similar and similarly situated in pairs.} In this special case, must the quadrilaterals be similar to each other?

c. \Sp{If a quadrilateral \(ABCD\) and a complete quadrilateral \(\mathfrak{ABCD}\) are given in the same plane, there are two pairs of conic sections, \(P^2\) and \(\mathfrak{P}^2\), similar and similarly situated to each other, with one circumscribed about the former figure and the other inscribed in the latter, respectively.}

\Head{IV.}
1. In general five given elements, or five conditions, determine a conic section, either uniquely or with more or less ambiguity. If the five elements consist only of points and tangents of the conic section, the solutions, as is well known, are not numerous and can be constructed geometrically. But if we also include \NFolio{S2}{683}normals of the conic section among the given elements, the solutions become more difficult and their number increases with the number of normals, rising as high as 102. If we put the numbers of given points, tangents, and normals under the letters \(P\), \(T\), \(N\), respectively, and the number of solutions under \(L\), we have the following table for the 21 cases possible with these three kinds of elements:
\[\begin{array}{rcccr} & P & T & N & L \\ \hline 1. & 5 & \cdot & \cdot & 1 \\ 2. & \cdot & 5 & \cdot & 1 \\ 3. & 4 & 1 & \cdot & 2 \\ 4. & 1 & 4 & \cdot & 2 \\ 5. & 3 & 2 & \cdot & 4 \\ 6. & 2 & 3 & \cdot & 4 \\ 7. & 4 & \cdot & 1 & 3 \\ 8. & \cdot & 4 & 1 & 3 \\ 9. & 3 & 1 & 1 & 6 \\ 10. & 1 & 3 & 1 & 6 \\ 11. & 2 & 2 & 1 & 8 \\ 12. & 3 & \cdot & 2 & 9 \\ 13. & \cdot & 3 & 2 & 9 \\ 14. & 2 & 1 & 2 & 14 \\ 15. & 1 & 2 & 2 & 14 \\ 16. & 2 & \cdot & 3 & 23 \\ 17. & \cdot & 2 & 3 & 23 \\ 18. & 1 & 1 & 3 & 28 \\ 19. & 1 & \cdot & 4 & 51 \\ 20. & \cdot & 1 & 4 & 51 \\ 21. & \cdot & \cdot & 5 & 102. \end{array}\]

2. If the vertices \(A\), \(B\), \(C\), \(D\) of an equilateral triangular pyramid, right-angled at the apex, are projected in any direction onto an arbitrary plane, the question is: what relation holds between the mutual distances of the projections \(A_1\), \(B_1\), \(C_1\), \(D_1\)?

3. Construct the quadrilateral whose four sides, together with the line segment joining the midpoints of one pair of opposite sides, are given in length. --- Likewise, when the four sides and the line segment joining the midpoints of the diagonals are given.

4. If three lines \(A\), \(B\), \(C\) are given in fixed positions in a plane, draw a fourth \(D\) so that the two \NFolio{S2}{684}trilaterals \(ACD\) and \(BCD\) have the same given area. --- This problem can be solved geometrically. The number of real solutions is greater or smaller according to the ratio of the given area to the area of the given trilateral \(ABC\). Are there six real solutions in the most favorable case?

5. If four arbitrary lines \(A\), \(B\), \(C\), \(D\) are given in fixed positions in a plane, find a fifth \(E\) such that the three trilaterals \(EDC\), \(EDB\), \(EDA\) have equal areas. --- If the given lines are interchanged, the problem occurs in four forms, but each time there is only one solution.

\selectlanguage{english}\frenchspacing
\Center{From the papers he left}
\UnitStart{II46}{No. 46}{46. Considerations and Theorems (1866) (1866)}
\Source{\emph{J.~reine angew. Math.} 66 (1866), pp.~237--266}
\PaperTitle{\NFolio{S2}{689}Geometric Considerations and Theorems.}
If three arbitrary line segments \(a\alpha\), \(b\beta\), \(c\gamma\) in a plane pass through the same point \(m\) and this is their midpoint, then the four circles \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) meet at a point \(d\), and the four circles \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\) meet at a point \(\delta\). The line \(d\delta\) passes through the point \(m\) and is bisected there. Further, the eight endpoints of the four lines lie on a conic section \(m^2\) that has the lines as diameters and \(m\) as its center. Conversely, if we draw three arbitrary diameters \(a\alpha\), \(b\beta\), \(c\gamma\) in a conic section \(m^2\) and draw circles through sets of three endpoints belonging to different diameters, then on the one hand the circles \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) meet at a point \(d\), and on the other the four circles \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\) meet at a point \(\delta\). Both points lie on the conic section and are endpoints of one of its diameters. Thus any three given diameters not only determine the conic section but always determine in this way a fourth diameter corresponding to them, and each of four diameters so related depends on the other three in the way described. The following consequences can be drawn from this theorem:

If we choose any point \(c\) and two arbitrary diameters \(a\alpha\) and \(b\beta\) on a given conic section, then the two circles \(abc\) and \(\alpha\beta c\) always meet at another point \(d\) of the conic section. If we now let the diameters coincide, we have the further consequence: If we describe two circles that pass through the same point \(c\) of the conic section and also touch it at the respective endpoints \(a\) and \(\alpha\) of any diameter, then the second point of intersection \(d\) of the circles also lies on the conic section. Conversely, if we draw any pair of parallel tangents to two given circles, one to each, there is always a conic section that touches the circles \NFolio{S2}{690}at the same points \(a\) and \(\alpha\) as the tangents do, and also passes through the two points of intersection \(c\) and \(d\) of the circles; \(a\alpha\) is one of its diameters. Reversing the preceding theorem, we easily get:

If two equal parallel line segments \(ab\) and \(\alpha\beta\) are given, and we draw any two circles through their respective endpoints, then the two points of intersection \(c\) and \(d\) of the circles lie on one and the same conic section with the endpoints of the segments. Or: If we draw two equal parallel chords in two given circles, one in each, their endpoints, together with the two common points of the circles, lie on a conic section.

If, for the three lines or diameters \(a\alpha\), \(b\beta\), \(c\gamma\), we consider, say, the two circles \(abc\) and \(a\beta\gamma\) and let the diameters \(b\beta\) and \(c\gamma\) come so close to the fixed diameter \(a\alpha\) that the endpoints \(b\) and \(c\) can be taken to coincide with \(a\), and likewise \(\beta\) and \(\gamma\) with \(\alpha\), then the first circle osculates the conic section at \(a\), the other touches it at \(\alpha\), and apart from their intersection at \(a\) the two circles must always meet at another point \(d\) of the conic section. Since the second circle is determined by the condition that it pass through \(a\) and touch the conic section at \(\alpha\), we have the following simple construction of the circle of curvature of the conic section \(m^2\) at a given point \(a\): Draw the diameter \(a\alpha\) through the point \(a\), draw through its endpoints a circle that touches the given conic section \(m^2\) at \(\alpha\) and intersects it at another point \(d\), then draw through this point the circle that touches \(m^2\) at \(a\). This is the required circle of curvature. Conversely, we have further: If two given circles meet at two points \(a\), \(d\), and we draw the tangent to one circle at \(a\) and a parallel tangent to the other circle, whose point of contact we call \(\alpha\), then there is always a conic section that osculates the first circle at \(a\), touches the second circle at \(\alpha\), and also passes through the second point of intersection of the circles. It also has the line \(a\alpha\) as a diameter. Since there are two possible tangents to the second circle parallel to the stated tangent to the first circle, there are two corresponding conic sections that osculate each other at \(a\) and also intersect at \(d\).

\Head{II.}
If, in particular, the three diameters \(a\alpha\), \(b\beta\), \(c\gamma\) are chosen so that their common midpoint \(m\) is also the center of gravity of the triangle \(abc\), then the conic section \(m^2\) is necessarily an ellipse, and the triangle is one of the triangles of greatest area inscribed in it, so \NFolio{S2}{691}the tangents to the ellipse at the vertices of the triangle are parallel to the respective opposite sides. Thus the tangents to the ellipse at the other endpoints \(\alpha\), \(\beta\), \(\gamma\) of the diameters are also parallel to the sides \(bc\), \(ca\), \(ab\), respectively. The circle \(abc\) also meets the ellipse at a fourth point \(d\). By a theorem of \Name{Poncelet}, every circle through the endpoints of the chord \(ad\) has in common with the ellipse a chord parallel to the chord \(bc\); hence, conversely, the endpoints of every chord of the ellipse parallel to \(bc\) lie on a circle with the two fixed points \(a\) and \(d\). Now since the tangent at the point \(\alpha\) is parallel to the chord \(bc\), the circle drawn through \(a\), \(d\), and \(\alpha\) touches the ellipse at \(\alpha\), and consequently the circle osculating the ellipse at \(a\) passes through the point \(d\). It follows in the same way that the circles of curvature of the ellipse at \(b\) and \(c\) also pass through that same point. Thus:

The three circles of curvature of the ellipse at the vertices of a largest inscribed triangle \(abc\) meet the ellipse at one and the same point \(d\), which always lies on a circle with the three vertices. And conversely, through every point \(d\) of the ellipse there pass three of its circles of curvature, which osculate it at the vertices of a largest inscribed triangle, and these vertices always lie on a circle with that point. To this proposition we can add the following: For each point of the ellipse there are three diameters \(a\alpha\), \(b\beta\), \(c\gamma\) that subtend at that point angles equal, respectively, to the angles the diameters make with their conjugate diameters. The same three diameters also correspond in the same sense to the point \(\delta\), the other endpoint of the diameter of the ellipse through \(d\), and their endpoints, taken in the proper order, are always the vertices of two largest triangles \(abc\), \(\alpha\beta\gamma\) in the ellipse, whose circumscribed circles pass through the points \(d\), \(\delta\), respectively. For the triangle \(\alpha\beta\gamma\) shares with the first, \(abc\), the point \(m\) as its center of gravity, and everything said of the triangle \(abc\) and the corresponding point \(d\) holds likewise for the triangle \(\alpha\beta\gamma\) and the point \(\delta\).

\Head{III.}
Since the tangents to the ellipse \(m^2\) at the vertices of each largest inscribed triangle \(abc\) are parallel to the respective opposite sides, the normals at the vertices are also the altitudes of the triangle and therefore meet at a point \(p\). The fourth normal to the ellipse through this point has precisely the point \(\delta\) mentioned above as its foot, as \Name{Joachimsthal} had already observed. As is also known, \NFolio{S2}{692}the feet of all four normals \(abc\delta\), together with the point \(p\) and the center \(m\) of the ellipse, lie on an equilateral hyperbola, say \(h^2\), whose asymptotes are parallel to the axes \(X\), \(Y\) of the ellipse. In addition, the hyperbola has the radius \(m\delta\) of the ellipse as a diameter, so that its center \(h\) lies at the midpoint of that radius. Putting all this together, we have the following:

The three normals to the ellipse \(m^2\) at the vertices of each largest inscribed triangle \(abc\) meet at a point \(p\), and the fourth normal through this point has as its foot the point \(\delta\) that lies on a circle with the vertices of the opposite triangle \(\alpha\beta\gamma\), or whose opposite point \(d\) lies on a circle with \(abc\). Through the five points \(abc\delta p\) and the center \(m\) of the ellipse there passes an equilateral hyperbola \(h^2\) whose asymptotes are always parallel to the axes \(X\), \(Y\) of the ellipse. It has the radius \(m\delta\) of the ellipse as a diameter and hence the midpoint of that radius as its center \(h\). Thus the centers of the equilateral hyperbolas corresponding in this way to all the largest triangles have as their locus a second ellipse, say \(m_1^2\), which is similar to, similarly situated with, and concentric with the given ellipse \(m^2\), and has half its dimensions. All the largest triangles \(abc\) are also circumscribed about this second ellipse. They are the smallest triangles circumscribed about it, since it touches their sides at their midpoints, so that \(m_1^2\) is at the same time the locus of the midpoints of the sides of all the largest triangles in \(m^2\); and conversely:

If through the midpoint \(h\) of any radius \(m\delta\) of the given ellipse \(m^2\) we draw two lines parallel to its axes and consider the equilateral hyperbola \(h^2\) that has these lines as asymptotes and that radius as a diameter, then it always meets the ellipse not only at the point \(\delta\) but also at the vertices \(abc\) of a largest inscribed triangle. This shows how, for each given point \(\delta\) or \(d\), the triangle \(abc\) corresponding to it in the above sense is determined and can be found.

Each point \(x\) on the given ellipse \(m^2\) is, on the one hand, a vertex of a single largest triangle and, on the other, serves once as \(\delta\) and once as \(d\) in the above sense: it is the fourth foot \(\delta\) corresponding to the vertices \(abc\) of a particular largest triangle, and it lies (as \(d\)) on a circle with the vertices of a particular other largest triangle. Indeed, the normal to the ellipse at the point \(x\) meets the locus of the orthocenters of the triangles \(abc\), which is an ellipse (\(m_2\)), at two points \(p\), which correspond respectively to the two different cases \(x = \delta\) and \(x = a\).

The largest triangles inscribed in the ellipse \(m^2\) are congruent in groups of four. The centers of the equilateral hyperbolas corresponding to four such triangles \NFolio{S2}{693}are the vertices of a rectangle inscribed in the ellipse \(m_1^2\), whose sides lie on the asymptotes of the four hyperbolas. If, in particular, a vertex of the triangle \(abc\) falls at an endpoint of an axis of the ellipse \(m^2\), the four triangles coincide in pairs, so that there are only two equal opposite triangles, and the equilateral hyperbola corresponding to either of them becomes two straight lines, its asymptotes.

\Sp{Note.} Compare the propositions of this and the preceding section with \Name{Crelle}'s Journal, vol. 30, ``Lehrsätze und Aufgaben'' No. 6 (vol. II of this edition, p. 343); vol. 32, ``Sätze über Curven zweiter und dritter Ordnung'' No. 1 (vol. II of this edition, p. 375); and vol. 49, ``Ueber algebraische Curven und Flächen'' I, 3 (vol. II of this edition, p. 624).

\Head{IV.}
From those of the propositions above that concern the equilateral hyperbola, we can draw the following, somewhat more general propositions:

The conic section determined by the endpoints of any radius, say \(me\), of the given ellipse \(m^2\) and by the vertices of any largest inscribed triangle \(abc\) is always a hyperbola whose asymptotes are parallel to a pair of conjugate diameters of the ellipse. It always has that radius as a diameter and thus its midpoint \(h\) as its center. If in this sense we combine all the largest triangles in turn with the same radius \(me\), we get a family of concentric hyperbolas with \(me\) as a common diameter and with asymptotes parallel, respectively, to all the pairs of conjugate diameters of the ellipse. And if all the radii are combined with the same triangle \(abc\), we get a pencil of hyperbolas that have the four points \(abcm\) in common and whose centers lie on the ellipse \(m_1^2\), to whose conjugate diameters their asymptotes are respectively parallel. Conversely: If through the midpoint \(h\) of an arbitrary radius \(me\) of the given ellipse we draw two lines parallel to any pair of its conjugate diameters and take them as the asymptotes of a hyperbola through the endpoints of the radius, then besides the point \(e\) the hyperbola always meets the ellipse at the vertices of a largest inscribed triangle \(abc\). If we take the asymptotes parallel in turn to all pairs of conjugate diameters, we get all the largest triangles, each once, but only once.

All conic sections through the vertices and the center of gravity \(m\) of an arbitrary given triangle are hyperbolas. Their centers lie on the ellipse \(m_1^2\) that passes through the midpoints of the three \NFolio{S2}{694}sides and has the center of gravity as its center, and their asymptotes are parallel, pair by pair, to the different pairs of conjugate diameters of this ellipse.

\Head{V.}
In the special case where the given ellipse \(m^2\) becomes a circle, so that all the largest triangles are equilateral and congruent, some of the foregoing propositions change.

A given circle \(m^2\) is always cut at the vertices of an equilateral triangle \(abc\) by every equilateral hyperbola \(h^2\) that has any radius \(me\) of the circle as a diameter. Or: The vertices of every equilateral triangle inscribed in the circle lie with the endpoints \(me\) of any radius of the circle on an equilateral hyperbola having the radius as a diameter. And conversely, if in a given equilateral hyperbola we draw any diameter \(me\) and use it to describe a circle \(m^2\) about one of its endpoints \(m\), then besides the point \(e\) this circle always meets the hyperbola at the vertices of an equilateral triangle whose center of gravity is the point \(m\).

Of the three vertices of every equilateral triangle inscribed in the equilateral hyperbola, two always lie on the same branch of the hyperbola as the center of gravity \(m\), while the third vertex and the point \(e\) lie on the other branch.

Each point \(x\) chosen arbitrarily on the given hyperbola is:

1) The center of gravity of only one inscribed equilateral triangle;

2) The point \(e\) only once, that is, it lies on a circle with the vertices of only one such triangle.

On the other hand, it is

3) A vertex of three different such triangles, and in one of them the center of gravity \(m\) (and another vertex) lies on the same branch as the chosen point, whereas in the other two triangles the point \(e\) lies on the same branch of the hyperbola as the chosen point.

The three triangles in the last case can be found by elementary means: their centers of gravity \(m\) lie on a circle with the other endpoint \(x_1\) of the diameter of the hyperbola through \(x\). Its center \(\mu\) lies on this diameter \(xx_1\) so that \(x_1\mu = \frac{1}{3}x_1x\). It is easy to see from this that the last two triangles become imaginary when the point \(x\) lies on a certain bounded arc of one branch or the other of the hyperbola. These arcs are bisected by the vertices, and when the point is at one of their endpoints, the auxiliary circle \(\mu^2\) just mentioned touches the corresponding branch of the hyperbola.

\NFolio{S2}{695}\Head{VI.}
If, for the lines or diameters \(a\alpha\), \(b\beta\), \(c\gamma\) considered at the outset, we keep, say, the three endpoints \(abc\) fixed while the center \(m\) recedes farther and farther and finally goes to infinity, then the other three endpoints \(\alpha\beta\gamma\) of the diameters also go to infinity, the diameters become parallel, and the conic section \(m^2\) becomes a parabola. Of the four circles \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) considered there, only the first remains a proper circle, while each of the other three breaks up into two straight lines, one lying entirely at infinity and the other passing through the corresponding one of the points \(abc\). These three lines and the circle \(abc\) meet at a point \(d\) of the parabola. The three lines \(ad\), \(bd\), \(cd\), as representatives of the three circles, have the property (and are determined by it) that they meet the diameters at the same angles as the respective opposite sides of the triangle \(abc\). That is, the line \(ad\) and the side \(bc\) form with each diameter an isosceles triangle whose base lies on the diameter, and likewise for \(bd\) and \(ac\), \(cd\) and \(ab\). Thus of the two rays bisecting the angles between each line and its opposite side, one is perpendicular to the diameters and the other is parallel to them. This gives the following propositions:

If we take any triangle \(abc\) on a given parabola and draw through its vertices three lines \(ad\), \(bd\), \(cd\) so that these lines and the respective opposite sides \(bc\), \(ac\), \(ab\) make equal angles on opposite sides of the diameters of the parabola, then the three lines always meet at a point \(d\) of the parabola, through which the circle circumscribed about the triangle \(abc\) also passes. Reversing the argument gives:

If the vertices of a complete quadrangle \(abcd\) lie on a circle, then of the three fixed pairs of rays bisecting the angles between the three pairs of opposite sides, three rays are parallel to one another and the other three are parallel to one another. The two sets are parallel, respectively, to the axes (or diameters) of the two parabolas circumscribed about the quadrangle, so that these axes are perpendicular to each other, as are the rays of each pair. There is a further remarkable circumstance: the two axes of the parabolas meet at the center of gravity of the four vertices of the quadrangle. Or: The center of gravity of the four points that a given parabola has in common with any circle always lies on the axis of the parabola. Even if two or all four of the points are imaginary, the proposition still holds: the center of gravity remains real and can be found geometrically. In particular, it follows:

If a circle osculates the parabola at the point \(a\) and also intersects it \NFolio{S2}{696}at the point \(b\), then the axis of the parabola always cuts the chord \(ab\) at the first quarter point \(e\) measured from \(a\), so that \(ae = \frac{1}{3}eb\); or:

If from an arbitrary point \(a\) of the parabola we draw the chord \(ab\) that meets the axis at the same angle as the corresponding tangent, then the chord is always four times as long as the tangent taken as far as the axis; or, the axis cuts the chord at the first quarter point. It follows further:

If there is a circle among the members of a pencil of conic sections, whether all four base points of the pencil are real, or only two, or none at all, then the axes of all the conic sections fall into two sets of parallel lines, parallel respectively to the axes of the two parabolas belonging to the pencil. The centers of all the conic sections lie on an equilateral hyperbola whose asymptotes are the axes of the two parabolas. If all four base points are real, the three pairs of opposite sides of the quadrangle they determine are to be taken as special members of the pencil, and the rays that bisect their angles as their axes, in agreement with what precedes. The opposite sides are called conjugate common chords of the conic sections. If two or four of the base points are imaginary, one pair of conjugate chords always remains real.

If \(ab\) and \(cd\) are a pair of conjugate common chords of a circle and any other conic section, then with each axis of the latter they form an isosceles triangle whose base lies on the axis. And if we consider the whole pencil of circles having the first chord \(ab\) in common with the conic section, then all the second chords \(cd\) must accordingly be parallel to one another. This is the theorem of \Name{Poncelet} cited above. If, in particular, \(ab\) is a tangent to the conic section, touching it at, say, \(a\), it is then easy to pick out from the circles the one that osculates the conic section at \(a\): draw from \(a\) the chord \(ad\) that meets one axis or the other of the conic section at the same angle as the tangent, and its other endpoint \(d\) lies on the required circle.

\Head{VII.}
The foregoing consideration is only an interesting special case of a general point of view, which we may briefly indicate here. To begin with, all the theorems remain unchanged if the circles are replaced by any similar and similarly situated conic sections. This in turn is only a special case of the following consideration:

Draw any three lines \(a\alpha\), \(b\beta\), \(c\gamma\) through a point \(\mathfrak{m}\) in a plane, cut them by a fourth line \(M\) at \NFolio{S2}{697}the points \(\mathfrak{abc}\), respectively, and then choose their endpoints \(a\) and \(\alpha\), \(b\) and \(\beta\), \(c\) and \(\gamma\) so that \(a\mathfrak{m}\alpha\mathfrak{a}\), \(b\mathfrak{m}\beta\mathfrak{b}\), \(c\mathfrak{m}\gamma\mathfrak{c}\) are each four harmonic points (it makes no difference whether \(\mathfrak{m}\) or \(\mathfrak{a}\) lies between \(a\) and \(\alpha\), etc.). The six endpoints then always lie on a conic section \(abc\alpha\beta\gamma = m^2\), for which the point \(\mathfrak{m}\) and the line \(M\) correspond as pole and polar. Further, if we choose any pair of points \(r\) and \(s\) on the line \(M\), but both real or both imaginary, then the four conic sections \(rsabc\), \(rsa\beta\gamma\), \(rsb\gamma\alpha\), \(rsc\alpha\beta\) meet at a point \(d\), and the four conic sections \(rs\alpha\beta\gamma\), \(rs\alpha bc\), \(rs\beta ca\), \(rs\gamma ab\) meet at a point \(\delta\). Both points lie on the conic section \(m^2\) just mentioned, and the line \(d\delta\) through them passes through the point \(\mathfrak{m}\) and is cut by the line \(M\) at a point \(\mathfrak{d}\) so that \(d\mathfrak{m}\delta\mathfrak{d}\) are four harmonic points. And conversely:

If a conic section \(m^2\) and any two points \(r\) and \(s\) are given in a plane, draw any three chords \(a\alpha\), \(b\beta\), \(c\gamma\) of the conic section through the pole \(\mathfrak{m}\) of the line \(rs\) through the points. Then draw a conic section through three endpoints, one from each chord, and through the two given points, giving eight conic sections in all. These meet in two groups of four at two points \(d\) and \(\delta\), which lie on the given conic section and are the endpoints of a fourth chord through the same pole \(\mathfrak{m}\). Each of four such chords is determined in the same way by the other three.

This theorem can be reversed and restated in several more ways and, like the more restricted one in I, yields numerous consequences.

If, for example, of the eight conic sections we consider only the two \(rsabc = A^2\) and \(rsc\alpha\beta = B^2\), and let the endpoint \(c\) vary while the chords \(a\alpha\), \(b\beta\) and the given elements remain fixed, we can say: If two conic sections \(A^2\), \(B^2\) pass through \(rsab\), \(rs\alpha\beta\), respectively, and both pass through a further arbitrary point \(c\) of the given conic section \(m^2\), then their fourth point of intersection \(d\) also always lies on this conic section. Or: Every conic section \(A^2\) through \(rsab\) cuts the given conic section \(m^2\) at two points \(c\) and \(d\) that lie on a conic section \(B^2\) with the four points \(rs\alpha\beta\). But by the harmonic property mentioned above, the chords \(ab\) and \(\alpha\beta\), as well as \(a\beta\) and \(b\alpha\), meet on the line \(M\) (\(= rs\)), say at the points \(p\) and \(q\), respectively. So we can also say:

If \(a\) and \(\alpha\), \(b\) and \(\beta\), \(p\) and \(q\) are the three pairs of opposite vertices of any given complete quadrilateral, and we take two arbitrary points \(rs\) on one of its three diagonals, say on \(pq\), then the three quadrilaterals \(rsab\), \(rs\alpha\beta\), \(ab\alpha\beta\), as well as the three quadrilaterals \(rsa\beta\), \(rsb\alpha\), \(ab\alpha\beta\), have the following property: any two conic sections circumscribed about two of them, one about each, intersect at two new points \(c\) and \(d\) \NFolio{S2}{698}through which a conic section circumscribed about the third quadrilateral always passes; or any three conic sections circumscribed about the respective quadrilaterals and passing through any given point \(c\) always have a certain other point \(d\) in common. Or, what comes to the same thing: Given any triangle \(\mathfrak{amb}\), choose on each of two of its sides, say \(\mathfrak{ma}\) and \(\mathfrak{mb}\), any pair of harmonic points associated with the endpoints of that side, namely \(a\), \(\alpha\) and \(b\), \(\beta\), respectively, and take any pair of points \(rs\) on the third side \(\mathfrak{ab}\). Then the two sets of three quadrilaterals \(rsab\), \(rs\alpha\beta\), \(ab\alpha\beta\) and \(rsa\beta\), \(rsb\alpha\), \(ab\alpha\beta\) have the same property just stated.

If, in the preceding case where the conic section \(m^2\) is given, the chord \(b\beta\) comes infinitely close to the chord \(a\alpha\), it follows:

If two conic sections \(A^2\) and \(B^2\) pass through the given points \(r\) and \(s\) and through any point \(c\) on the given conic section \(m^2\), and touch it, respectively, at the endpoints \(a\), \(\alpha\) of any chord \(a\alpha\) through the pole \(\mathfrak{m}\) of the line \(rs\), then their fourth point of intersection \(d\) always lies on the given conic section. Since the tangents at the points of contact \(a\), \(\alpha\) meet at a point \(p\) on the given line \(rs\), it follows conversely:

If any two conic sections \(A^2\), \(B^2\) are given, and from any point \(p\) of one of their common chords, say \(rs\), we draw a tangent to each, touching them at the points \(a\) and \(\alpha\), respectively, there is always a third conic section \(m^2\) that touches them at the same points and also passes through their other two common points \(c\) and \(d\).

If, in the case above, the three chords \(a\alpha\), \(b\beta\), \(c\gamma\) of the given conic section \(m^2\) through the pole \(\mathfrak{m}\) come infinitely close to one another, so that the endpoints \(b\) and \(c\) may be taken to coincide with \(a\), and \(\beta\) and \(\gamma\) with \(\alpha\), then the conic section \(m^2\) is osculated by the conic section \(A^2\), and is touched at \(\alpha\) and cut at \(a\) by the conic section \(B^2\). Besides, all the conic sections also pass through one and the same further point \(d\). This gives the solution of the problem: Given a conic section \(m^2\), any point \(a\) on it, and two further arbitrary points \(r\), \(s\), find the conic section \(A^2\) that passes through the three points and osculates the given conic section at the first point. First construct the pole \(\mathfrak{m}\) corresponding to the line \(rs\) for the conic section, and from the given point \(a\) draw the chord \(a\alpha\) through this pole. Then draw through \(rsa\alpha\) the conic section \(B^2\) that touches the given one at \(\alpha\); it will also meet it at another point \(d\). Finally, draw through \(d\) and \(rsa\) the conic section that touches the given one at \(a\); it osculates it there and is the required conic section \(A^2\). (The point \NFolio{S2}{699}\(d\) can be found more simply still: draw the lines \(ra\), \(sa\), which meet the conic section \(m^2\) a second time, say at \(e\), \(f\), and then the line \(ef\), which meets the line \(rs\), say at \(q\); the line \(qa\) then meets the conic section \(m^2\) at the point \(d\).)

Any three points \(a\), \(b\), \(c\) on the given conic section \(m^2\) and the tangents \(A\), \(B\), \(C\) at them determine a pair of associated triangles, one inscribed and one circumscribed, \(abc\) and \(a_1b_1c_1\) (\(=\) the trilateral \(ABC\)). Their sides opposite one another, \(ab\) and \(C\) (\(= a_1b_1\)), \(ac\) and \(B\), \(bc\) and \(A\), meet at three points \(u\), \(v\), \(w\) on a line \(M\), and through their corresponding vertices \(c\) and \(c_1\), \(b\) and \(b_1\), \(a\) and \(a_1\) pass three lines \(U\), \(V\), \(W\) meeting at a point \(\mathfrak{m}\). These lines are the polars of those points, respectively, just as \(\mathfrak{m}\) is the pole of the line \(M\). The three lines meet the conic section a second time at three points \(\gamma\), \(\beta\), \(\alpha\), which together with their tangents likewise determine a pair of associated triangles \(\alpha\beta\gamma\), \(\alpha_1\beta_1\gamma_1\). Their corresponding sides meet at the same points \(u\), \(v\), \(w\) on the line \(M\), and their corresponding vertices lie on the same three lines \(U\), \(V\), \(W\) through the point \(\mathfrak{m}\).

Thus every triangle \(abc\) inscribed in the conic section \(m^2\) has a definite pole \(\mathfrak{m}\) with its polar \(M\), but not conversely: if \(\mathfrak{m}\) and \(M\) are given, they belong in this sense not only to the one triangle \(abc\) and its opposite triangle \(\alpha\beta\gamma\) (together with the associated circumscribed triangles \(a_1b_1c_1\), \(\alpha_1\beta_1\gamma_1\)), but also to infinitely many such pairs of triangles, which all have the following properties:

To every pole \(\mathfrak{m}\) and its polar \(M\) for the given conic section \(m^2\) there belongs, in the sense just described, a family of triangles \(abc\) inscribed in the conic section. Every point of the conic section is a vertex of such a triangle, but of only one. All these triangles are at the same time circumscribed about a certain other conic section \(m_1^2\), which touches the given one at two points on the line \(M\), so that this line is the (real or ideal) chord of contact of the two conic sections. If the pole \(\mathfrak{m}\) lies inside the given conic section, the points of contact are imaginary, so \(M\) is the ideal chord of contact of the conic sections, but in this case all parts of every triangle are real. If, on the other hand, the pole \(\mathfrak{m}\) lies outside the conic sections, they touch at real points, and \(M\) cuts them at both points of contact, but then only one vertex of each triangle and its opposite side are real, while the other vertices and sides are imaginary. (It also follows for the hyperbola that, in the triangles of greatest area inscribed in it, likewise only one vertex and its opposite side are real in each case, while the other two vertices and sides are imaginary. The \NFolio{S2}{700}real sides all touch a second hyperbola that encloses the given one and has the same asymptotes, but whose axes are only half as large.) The sides \(ab\), \(ac\), \(bc\) of each triangle are touched by the second conic section \(m_1^2\) at the points \(u_1\), \(v_1\), \(w_1\) where they are cut by the corresponding lines \(U\), \(V\), \(W\). Thus the point of contact of each side and its intersection with the line \(M\) are associated harmonic points for its endpoints; that is, \(uau_1b\), \(vav_1c\), \(wbw_1c\) are each four harmonic points. Or the points of contact can also be determined harmonically on the lines \(U\), \(V\), \(W\): if the line \(M\) cuts these at \(\mathfrak{c}\), \(\mathfrak{b}\), \(\mathfrak{a}\), then \(\mathfrak{cm}u_1\gamma\), \(\mathfrak{bm}v_1\beta\), \(\mathfrak{am}w_1\alpha\) are each four harmonic points. The circumscribed triangles \(a_1b_1c_1\) belonging to the triangles \(abc\) are all inscribed in a third conic section \(m_2^2\), which touches both of the first two at the same two points on the line \(M\).

From these facts it is now easy to find the triangle \(abc\) that has a given point, say \(a\), as a vertex. At \(a\) draw the tangent \(A\) to the given conic section \(m^2\), and construct the polar \(W\) of its point of intersection \(w\) with the given line \(M\). This polar passes through the pole \(\mathfrak{m}\), meets the conic section a second time at \(\alpha\), and meets the line \(M\) at \(\mathfrak{a}\). Then find the fourth harmonic point for the three points \(\mathfrak{am}\alpha\), the point \(w_1\) associated with \(\mathfrak{a}\). The line \(ww_1\) then meets the conic section at the other two vertices \(bc\) of the required triangle.

\Head{\HeadMark{II46-h6062}{VIII}VIII.}
If we choose any two points \(r\), \(s\) on the given line \(M\), then together with the vertices of each of the triangles \(abc\) just mentioned they determine a conic section (\(D^2\)), which meets the given conic section \(m^2\) at a fourth point \(d\). There are then always three conic sections \(A^2\), \(B^2\), \(C^2\), which all pass through the three points \(rsd\) and osculate the given conic section, one at each vertex of the triangle \(abc\). Or: Fix one of the triangles \(abc\) just mentioned and any fourth point \(d\) on the given conic section \(m^2\). Then the three pencils of conic sections \(B(A^2)\), \(B(B^2)\), \(B(C^2)\), which pass through \(d\) and osculate the given conic section at \(a\), \(b\), \(c\), respectively, cut the given line \(M\) in the same system of points (involution); that is, through the points \(r\) and \(s\) at which any member of one pencil cuts the line \(M\) there also passes a member of each of the other two pencils. The line \(M\) is also cut in the same system of points by the fourth pencil of conic sections \(B(D^2)\), which passes through all four points \(abcd\).

And conversely:

If any conic section \(m^2\), any point \(d\) on it, \NFolio{S2}{701}and two further arbitrary points \(r\), \(s\) are given, there are in general three real conic sections \(A^{2}\), \(B^{2}\), \(C^{2}\) that pass through the three points and osculate the given conic section, one each at three points \(a\), \(b\), \(c\). These three points always lie with the given points on a conic section \(D^{2}\). Further, the three points of osculation are the vertices of a triangle \(abc\) of the kind inscribed in the given conic section with the line \(M\) through the points \(rs\) as its associated polar, so that its sides and the tangents at the opposite vertices meet on this line. If the points \(rs\) remain fixed while the point \(d\) runs through the given conic section \(m^{2}\), we get a family of triangles \(abc\), all of which have the line \(M\) as their polar and are circumscribed about a new conic section \(m_{1}^{2}\) that touches the given conic section at two points on the line \(M\). Thus a definite triangle \(abc\) corresponds to every point \(d\), and conversely. But if the points \(r\), \(s\) change their position on the fixed line \(M\) (the family of triangles remaining unchanged), then in general a different triangle \(abc\) corresponds to each point \(d\) than before. If in particular the same triangle still corresponds to one point \(d\), the same holds for all, and this happens when the new pair of points belongs with the first to the system of points in which the line \(M\) is cut by the pencil of conic sections \(B(D^{2})\) through any point \(d\) and the vertices of the triangle \(abc\) that previously corresponded to it.

If the points \(r\), \(s\), and \(d\) are given, the corresponding triangle \(abc\), at whose vertices the given conic section \(m^{2}\) is osculated by the three conic sections \(A^{2}\), \(B^{2}\), \(C^{2}\) mentioned, is found as follows. Through the pole \(\mathfrak{m}\) of the line \(M(=rs)\) draw the line \(d\mathfrak{m}\), which meets the given conic section \(m^{2}\) a second time at \(\delta\) and the line \(M\) at \(\mathfrak{d}\), and take the point \(h\) on it so that \(\mathfrak{dm}h\delta\) are four harmonic points (this point \(h\) always lies on the conic section \(m_{1}^{2}\) mentioned above). Next find on the line \(M\) the pair of points \(x\) and \(y\) that are, on the one hand, associated harmonic points for \(r\), \(s\) (so that \(rxsy\) is harmonic) and, on the other hand, conjugate poles for the given conic section (so that the polar \(X\) of \(x\) passes through \(y\), and the polar \(Y\) of \(y\) through \(x\)). Then draw the lines \(hx\) and \(hy\); there is a conic section \(h^{2}\) that touches these lines at the points \(x\) and \(y\), also passes through the points \(\mathfrak{m}\) and \(\delta\), and meets the given conic section, apart from \(\delta\), at the vertices of the required triangle \(abc\). --- If on the line \(M\) we consider all pairs of conjugate poles \(x\) and \(y\) for the given conic section \(m^{2}\), and draw from the same point \(h\) through each such pair the lines \(hx\) and \(hy\), with a conic section \(h^{2}\) corresponding to each pair of lines, \NFolio{S2}{702}we get a family of conic sections \(h^{2}\) that have the points \(\mathfrak{m}\), \(\delta\) in common and each meet the given conic section at the vertices of one of the triangles mentioned above. Etc.

\Head{IX.}
Finally, note that the preceding consideration is itself only a special case of a general one in which a curve of the third degree with a double point takes the place of the conic section and the line as the basis.

Infinitely many complete quadrilaterals are inscribed in a curve of the third degree \(m^{3}\) with a double point \(d\); any line is a side of one such quadrilateral, but of only one. Let us denote each such quadrilateral by \(S^{4}\) and its three pairs of opposite vertices by \(a\) and \(\alpha\), \(b\) and \(\beta\), \(c\) and \(\gamma\), and suppose that each of the triples of vertices \(abc\), \(a\beta\gamma\), \(b\alpha\gamma\), \(c\alpha\beta\) lies on a side. The quadrilateral then contains the four triangles \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\). At the three vertices of each such triangle the curve is touched by a conic section; and conversely, every conic section inscribed in the curve touches it at the vertices of such a triangle and so determines the corresponding quadrilateral \(S^{4}\). The two tangents to the curve at a pair of opposite vertices of any of these quadrilaterals meet at a third point of the curve. Conversely, through each point of the curve there pass just two tangents that touch it elsewhere, but their two points of contact are opposite vertices of infinitely many quadrilaterals \(S^{4}\).

If we choose any two points \(r\), \(s\) on the given curve \(m^{3}\) and draw four conic sections through them and, respectively, through the vertices of the four triangles \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ac\), \(\gamma ab\) of any inscribed complete quadrilateral \(S^{4}\), they always meet at a point \(\delta\) on the given curve, and this point is the same for all the quadrilaterals. If further we draw the three conic sections \(drsa\alpha\), \(drsb\beta\), \(drsc\gamma\) through the points \(r\), \(s\) and the double point \(d\) of the curve and, respectively, through the three pairs of opposite vertices \(a\) and \(\alpha\), \(b\) and \(\beta\), \(c\) and \(\gamma\) of any inscribed quadrilateral \(S^{4}\), then they meet at a point \(m\) (not on the curve), which likewise remains the same for all the quadrilaterals. Or, if through the three fixed points \(r\), \(s\), and \(d\) and through each pair of points on the curve whose tangents meet at a third point of the same curve we draw a conic section, all these conic sections meet at a fourth point \(m\). The two points \(\delta\) and \(m\) corresponding in this way to the chosen points \(r\) and \(s\) always lie with the double point \(d\) on one line, which the line \(rs\) cuts at the fourth harmonic point \(\mu\), that is, so that \NFolio{S2}{703}\(dm\delta\mu\) lie harmonically. Draw from the point \(r\) the two tangents, say \(r\mathfrak{r}\) and \(r\mathfrak{r}_{1}\), to the curve, and from the same point the rays \(rd\) and \(rm\); then \(rd\), \(r\mathfrak{r}\), \(rm\), \(r\mathfrak{r}_{1}\) are four harmonic rays. Likewise the tangents \(s\sigma\) and \(s\sigma_{1}\) and the rays \(sd\), \(sm\) from the point \(s\) are associated harmonically. Thus the rays \(rm\) and \(sm\) can each be found from the other three, and from these two rays we find the point \(m\). Then from the three points \(d\), \(\mu\), and \(m\) we also find the point \(\delta\), as the fourth harmonic point associated with \(d\); or \(\delta\) is the only point of intersection of the line \(dm\) with the curve apart from \(d\). The point \(\delta\) is also determined by the fact that a conic section touches the curve at \(r\), \(s\), and \(\delta\), or, if \(t\) is the third intersection of the line \(rs\) with the curve, by the fact that the tangents at \(t\) and \(\delta\) meet the curve at the same point. If \(\mathfrak{r}\), \(\mathfrak{r}_{1}\) and \(\sigma\), \(\sigma_{1}\) are the points of contact of the tangents drawn from \(r\) and \(s\) to the curve, then the conic sections \(drs\mathfrak{rr}_{1}\) and \(drs\sigma\sigma_{1}\) have the point \(m\) as their fourth point of intersection. Once we have found in one way or the other the point \(m\) belonging to the given points \(r\), \(s\), we can say conversely: Every conic section through the four points \(d\), \(r\), \(s\), \(m\) cuts the curve \(m^{3}\) at two further points whose tangents meet at a third point of the curve.

If, besides the points \(r\), \(s\), any third point \(t\) is taken on the given curve \(m^{3}\), there are in general three real conic sections that pass through the three points and osculate the curve, respectively, at three other points, say \(a\), \(b\), \(c\); these three points always lie on a conic section together with \(r\), \(s\), \(t\). Draw through the double point \(d\) and through two of the three chosen points \(r\), \(s\), and \(t\), say through \(r\) and \(s\), the pair of conic sections \(A^{2}\) and \(A_{0}^{2}\), the first passing through \(bc\) and the other touching the curve \(m^{3}\) at \(a\); they then touch each other at the point \(d\). Likewise, if through the three fixed points \(drs\) we draw the two pairs of conic sections \(B^{2}\) and \(B_{0}^{2}\), \(C^{2}\) and \(C_{0}^{2}\), with \(B^{2}\) and \(C^{2}\) passing through the points \(a\) and \(c\), \(a\) and \(b\), respectively, and \(B_{0}^{2}\), \(C_{0}^{2}\) touching the curve at \(b\), \(c\), respectively, then the conic sections in each pair likewise touch at the point \(d\). If the points \(r\), \(s\) remain fixed while the point \(t\) runs through the curve \(m^{3}\), the three points of osculation \(a\), \(b\), \(c\) and the three conic sections \(A^{2}\), \(B^{2}\), \(C^{2}\) just mentioned vary together, but all these conic sections envelop a single new curve of the third degree \(m_{1}^{3}\), which has in common with the given curve the points \(r\) and \(s\), as well as the double point \(d\) and the two tangents at that point. The point of contact of each of these enveloping conic sections with the curve \(m_{1}^{3}\) is determined by harmonic properties and can be found from them.

\Sp{Note.} The paper already cited, in vol. 32 of \NFolio{S2}{704}\Name{Crelle}'s Journal\Fn{vol. II of this edition, p. 375.}, gives some indications of what form the theorems stated here take for completely arbitrary curves of the third degree. The following theorem also belongs here, as is easily seen: If a complete quadrilateral \(S^{4}\) and any two points \(r\), \(s\) are given in a plane, the four conic sections \(rs\alpha\beta\gamma\), \(rs\alpha bc\), \(rs\beta ca\), \(rs\gamma ab\) always meet at a point \(\delta\), and every curve of the third degree through the eight points \(rsabc\alpha\beta\gamma\) also passes through the point \(\delta\). A special case of this is found in \Name{Gergonne}'s Annales, vol. 19 (vol. I of this edition, p. 221, \(1^{0}\)): The circles circumscribed about the four triangles \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ac\), \(\gamma ab\) meet at a point \(\delta\).

\Head{X.}
Although the elementary theorems at the beginning of the preceding consideration cannot be transformed by taking polars into others in which circles again correspond to the eight circles there, there are nevertheless certain counterpart theorems. In these the circles occur in much greater numbers, to be sure, but from them we can draw consequences for the underlying conic section analogous to those we drew there. The elementary theorem to put first here is as follows:

If three pairs of parallel lines \(A\) and \(\mathfrak{A}\), \(B\) and \(\mathfrak{B}\), \(C\) and \(\mathfrak{C}\) are given in a plane, with the lines of each pair equally distant from one and the same point \(m\), then all six lines touch a conic section \(m^{2}\) with the point \(m\) as its center. Consider first the four trilaterals \(ABC\), \(A\mathfrak{BC}\), \(B\mathfrak{CA}\), \(C\mathfrak{AB}\), and denote each of the four circles inscribed in the first by \(K^{2}\), and likewise each of the four circles inscribed in the remaining trilaterals by \(K_{1}^{2}\), \(K_{2}^{2}\), \(K_{3}^{2}\), respectively. Then each of the four circles \(K^{2}\) has in common with the conic section \(m^{2}\), besides \(A\), \(B\), \(C\), a fourth tangent \(D\), and this tangent always also touches one of the four circles from each of the three remaining groups \(K_{1}^{2}\), \(K_{2}^{2}\), \(K_{3}^{2}\). Thus the circles in the four groups, in four sets of four with one from each group, have a common tangent \(D\) that also touches the conic section \(m^{2}\). Likewise the groups of four circles inscribed in the four trilaterals \(\mathfrak{ABC}\), \(\mathfrak{A}BC\), \(\mathfrak{B}CA\), \(\mathfrak{C}AB\) have, four at a time, one from each group, a common tangent \(\mathfrak{D}\) that also touches the conic section \(m^{2}\). To each of the four tangents \(D\) there corresponds one of the four tangents \(\mathfrak{D}\), the two being parallel and equally distant from the point \(m\).

The circles that correspond in having a tangent \(D\) (or \(\mathfrak{D}\)) in common can be recognized as follows:

\NFolio{S2}{705}The four circles inscribed in a trilateral consist of one incircle and three excircles, and each of the latter is distinguished by lying beneath a particular side.

Now fix any two of the first four trilaterals, say \(ABC\) and \(A\mathfrak{BC}\), which have the line \(A\) in common. In each of them the circle beneath side \(A\) corresponds to the incircle of the other trilateral, and the remaining circles correspond crosswise: the circle beneath \(B\) corresponds to the circle beneath \(\mathfrak{C}\), and the one beneath \(C\) to the one beneath \(\mathfrak{B}\). The same rule holds for any two trilaterals that belong together.

Or: If for the moment we denote only the incircle of the trilateral \(ABC\) by \(K^{2}\) and the circles beneath the sides \(A\), \(B\), \(C\) by \(A^{2}\), \(B^{2}\), \(C^{2}\), respectively, and likewise denote the incircle of the trilateral \(A\mathfrak{BC}\) by \(K_{1}^{2}\) and the circles beneath the sides \(A\), \(\mathfrak{B}\), \(\mathfrak{C}\) by \(A_{1}^{2}\), \(\mathfrak{B}_{1}^{2}\), \(\mathfrak{C}_{1}^{2}\), then the pairs of circles \(A^{2}\) and \(K_{1}^{2}\), \(K^{2}\) and \(A_{1}^{2}\), \(B^{2}\) and \(\mathfrak{C}_{1}^{2}\), \(C^{2}\) and \(\mathfrak{B}_{1}^{2}\) each have a new tangent \(D\) in common with the conic section \(m^{2}\). And if we likewise denote the circles in the two trilaterals \(B\mathfrak{AC}\) and \(C\mathfrak{AB}\) by \(K_{2}^{2}\), \(B_{2}^{2}\), \(\mathfrak{C}_{2}^{2}\), \(\mathfrak{A}_{2}^{2}\) and \(K_{3}^{2}\), \(C_{3}^{2}\), \(\mathfrak{A}_{3}^{2}\), \(\mathfrak{B}_{3}^{2}\), then the four circles in each of the sets \(K^{2}A_{1}^{2}B_{2}^{2}C_{3}^{2}\), \(K_{1}^{2}A^{2}\mathfrak{B}_{3}^{2}\mathfrak{C}_{2}^{2}\), \(K_{2}^{2}\mathfrak{A}_{3}^{2}B^{2}\mathfrak{C}_{1}^{2}\), \(K_{3}^{2}\mathfrak{A}_{2}^{2}\mathfrak{B}_{1}^{2}C^{2}\) have a tangent \(D\) in common with the conic section \(m^{2}\).

Now any two corresponding circles have one of the six given lines \(ABC\mathfrak{ABC}\) as a common tangent, and \(D\) is then always the common tangent of the circles conjugate to it; that is, the two are either the two external or the two internal common tangents of the circles. So we can also say more specifically:

If two trilaterals \(ABC\) and \(A\mathfrak{BC}\) have the line \(A\) in common and their other sides are respectively parallel, so that the trilaterals are similar, draw for each of the four pairs of circles \(K^{2}\) and \(A_{1}^{2}\), \(A^{2}\) and \(K_{1}^{2}\), \(B^{2}\) and \(\mathfrak{C}_{1}^{2}\), \(C^{2}\) and \(\mathfrak{B}_{1}^{2}\), each of which has \(A\) as a common tangent, the common tangent \(D\) conjugate to that tangent. This gives four distinct lines \(D\). These four lines and the sides of both trilaterals all touch a conic section \(m^{2}\) whose center \(m\) lies on the line joining the vertices opposite side \(A\) in the two trilaterals.

\Head{XI.}
The consequences of this theorem are even more numerous than those of the theorem in I, but we will give only a few of them here.

If we take the conic section \(m^{2}\) as given, denote the points of contact \NFolio{S2}{706}of the six tangents \(A\mathfrak{A}B\mathfrak{B}C\mathfrak{C}\) by \(a\alpha b\beta c\gamma\), and look at, say, the two trilaterals \(ABC\) and \(B\mathfrak{AC}\), whose vertices are to be called \(a_{1}b_{1}c_{1}\) and \(b_{2}\alpha_{1}\gamma_{1}\), respectively, we have first to consider the following two limiting cases:

1) If the tangents \(A\), \(B\), and thus also their parallels \(\mathfrak{A}\), \(\mathfrak{B}\), stay fixed while the tangent \(C\) approaches \(A\) until it coincides with it, and at the same time \(\mathfrak{C}\) coincides with \(\mathfrak{A}\), then the circles \(K^{2}\), \(B^{2}\) both reduce to the vertex \(c_{1}\), and likewise \(K_{2}^{2}\), \(B_{2}^{2}\) to the vertex \(\gamma_{1}\). The circles \(A^{2}\), \(C^{2}\) both touch the tangent \(A\) and the conic section \(m^{2}\) at the point \(a\), and likewise the circles \(\mathfrak{A}_{2}^{2}\), \(\mathfrak{C}_{2}^{2}\) touch the tangent \(\mathfrak{A}\) and the conic section at the point \(\alpha\). In this case, however, the coincident sides \(A\) and \(C\), \(\mathfrak{A}\) and \(\mathfrak{C}\) can no longer be distinguished, nor, therefore, can the circles \(A^{2}\) and \(C^{2}\), \(\mathfrak{A}_{2}^{2}\) and \(\mathfrak{C}_{2}^{2}\) beneath them. The latter can nevertheless be recognized as follows: according as the two points of contact \(a\), \(\alpha\) lie on the same side or on opposite sides of the tangent \(B\), the corresponding circles \(A^{2}\) and \(\mathfrak{C}_{2}^{2}\), \(C^{2}\) and \(\mathfrak{A}_{2}^{2}\) also lie on the same or on opposite sides of their respective parallel tangents \(A\), \(\mathfrak{A}\). The one or the other occurs according as the conic section is an ellipse or a hyperbola.

2) If, on the other hand, the tangents \(A\), \(C\), and thus also \(\mathfrak{A}\), \(\mathfrak{C}\), stay fixed while the tangent \(B\) approaches \(A\) until it coincides with it, then each of the circles \(K^{2}\), \(C^{2}\) reduces to the vertex \(b_{1}\), and the circles \(A^{2}\), \(B^{2}\) both touch the tangent \(A\) and the conic section at the point \(a\). At the same time, on the other hand, the circles \(B_{2}^{2}\), \(\mathfrak{A}_{2}^{2}\) become infinitely large, and the circles \(K_{2}^{2}\), \(\mathfrak{C}_{2}^{2}\) become equal. Here too we can distinguish neither the circles \(A^{2}\) and \(B^{2}\) nor the circles \(K_{2}^{2}\) and \(\mathfrak{C}_{2}^{2}\), but the corresponding circles \(B^{2}\) and \(K_{2}^{2}\), \(A^{2}\) and \(\mathfrak{C}_{2}^{2}\) are identified as follows: for the intersecting lines \(A\) and \(C\), \(\mathfrak{A}\) and \(\mathfrak{C}\), they lie in corresponding or noncorresponding angles (\(AC\)) and (\(\mathfrak{AC}\)), or, if the angles are not right angles, in equal or unequal angles, according as the point of contact \(a\) lies on the actual side \(A\) of the parallelogram \(AC\mathfrak{AC}\) or on its extension, or according as the conic section \(m^{2}\) is an ellipse or a hyperbola.

So, conversely, we also have:

\(1^{\mathrm{a}}\)) Draw any two parallel tangents \(A\), \(\mathfrak{A}\) and any third tangent \(B\) to a given conic section \(m^{2}\), with the first two touching it at the points \(a\) and \(\alpha\), and construct the four circles \(A^{2}\) and \(C^{2}\), \(\mathfrak{A}_{2}^{2}\) and \(\mathfrak{C}_{2}^{2}\), of which the first two touch \(A\) at the point \(a\), the other two touch \(\mathfrak{A}\) at the point \(\alpha\), and all four also touch \(B\). Then, when properly chosen, each of the two pairs of circles \(A^{2}\) and \(\mathfrak{C}_{2}^{2}\), \(C^{2}\) and \(\mathfrak{A}_{2}^{2}\) has a new tangent \(D\) in common with the \NFolio{S2}{707}conic section, provided that the circles in each pair are in like or unlike position relative to the parallel tangents \(A\) and \(\mathfrak{A}\), according as the points \(a\) and \(\alpha\) lie on the same side or on different sides of the tangent \(B\). --- Or: Given two parallel lines \(A\) and \(\mathfrak{A}\), an arbitrary point on each, \(a\) and \(\alpha\), and any third line \(B\) crossing them, construct the four circles of which two touch \(A\) at the point \(a\), the other two touch \(\mathfrak{A}\) at the point \(\alpha\), and all four also touch the line \(B\). Then, according as the points \(a\), \(\alpha\) lie on the same side or on different sides of \(B\), take the pairs of circles belonging to different parallels and lying, respectively, on the same or on different sides of their parallels \(A\), \(\mathfrak{A}\), and draw to each pair the common tangent \(D\) conjugate to \(B\). This gives two lines \(D\), and there is always a conic section \(m^{2}\) that touches \(A\) and \(\mathfrak{A}\) at the given points \(a\) and \(\alpha\), and also touches \(B\) and both lines \(D\). --- Or: If to two given circles (say \(A^{2}\), \(\mathfrak{C}_{2}^{2}\)) we draw a pair of conjugate common tangents \(B\) and \(D\), and any pair of parallel tangents \(A\) and \(\mathfrak{A}\), one to each circle, touching them at the points \(a\) and \(\alpha\), then there is always a conic section that touches the circles at these points \(a\), \(\alpha\), and also touches the two common tangents.

\(2^{a}\)) If any parallelogram \(AC\mathfrak{AC}\) is circumscribed about a given conic section, and \(a\) is the point of contact of side \(A\), construct the two circles \(A^{2}\) and \(B^{2}\) that touch \(A\) at the point \(a\) and also touch \(C\), and then the two circles \(K_{2}^{2}\) and \(\mathfrak{C}_{2}^{2}\) that touch the three sides \(A\mathfrak{AC}\). Then each of the two pairs of circles \(A^{2}\) and \(\mathfrak{C}_{2}^{2}\), \(B^{2}\) and \(K_{2}^{2}\) has a new tangent \(D\) in common with the conic section, provided that the pairs lie in corresponding or noncorresponding angles of the intersecting lines \(A\) and \(C\), \(\mathfrak{A}\) and \(\mathfrak{C}\), according as the conic section is an ellipse or a hyperbola. --- This theorem too can be reversed in two further ways, like the preceding one.

\Head{XII.}
If we now go further in the first case (1 or \(1^{a}\)) and let the tangent \(B\) approach the fixed tangent \(A\) until it coincides with it, then one of the circles \(A^{2}\) or \(C^{2}\), say \(C^{2}\), also reduces to the point \(a\), while the other, \(A^{2}\), osculates the conic section at this point. At the same time the circle \(\mathfrak{A}^{2}\) corresponding to the circle \(C^{2}\) becomes infinitely large, that is, it splits into the lines \(\mathfrak{A}\) and \(G_{\infty}\), while the circle \(\mathfrak{C}^{2}\) still touches, as before, the tangent \(\mathfrak{A}\) and the conic section at the point \(\alpha\). The circles \(A^{2}\) and \(\mathfrak{C}^{2}\) still have in common with the conic section \NFolio{S2}{708}the tangent \(D\) mentioned above. This gives a procedure like the one above for finding the circle of curvature of the conic section at any given point \(a\) on it. At the given point \(a\) and at the other endpoint \(\alpha\) of the diameter through it, draw tangents \(A\), \(\mathfrak{A}\) to the conic section. Then construct the circle that touches the tangent \(\mathfrak{A}\) at the point \(\alpha\) and also touches the tangent \(A\); it has a fourth tangent \(D\) in common with the conic section. Now construct the circle that touches the tangent \(D\) and also the line \(A\) at the point \(a\); it osculates the conic section there and is the required circle of curvature.

And conversely: If \(A\) and \(D\) are two conjugate common tangents of two given circles \(A^{2}\) and \(\mathfrak{A}^{2}\), with \(A\) touching the first circle at \(a\), draw the tangent to the second circle parallel to \(A\), touching it at \(\alpha\), and then construct the conic section that touches the circles at the points \(a\), \(\alpha\) just mentioned and also touches the line \(D\). This conic section osculates the circle \(A^{2}\) at the point \(a\). The conic section is an ellipse or a hyperbola according as \(A\) and \(D\) are external or internal common tangents of the circles.

\Head{\HeadMark{II46-h6093}{XIII}XIII.}
In particular, about any conic section we can circumscribe triangles whose sides are touched by it at the same points as by three circles inscribed in the triangle. Conversely, given any trilateral, there are four conic sections inscribed in it that touch its sides at the same points as three of its four inscribed circles in each case. Let us keep the previous notation for the four circles inscribed in any trilateral \(ABC\), with the same meaning as to their positions. If
\[\begin{array}{rclcccl} & & \text{the sides} & A & B & C & \\ \text{meet the circle} & K^{2} & \text{at the points} & k & k_{1} & k_{2}, & \\ \text{- -} & A^{2} & \text{- - -} & a & a_{1} & a_{2}, & \\ \text{- -} & B^{2} & \text{- - -} & b & b_{1} & b_{2}, & \\ \text{- -} & C^{2} & \text{- - -} & c & c_{1} & c_{2} & \text{tangentially,} \\ \text{then they are touched by a conic section} & E^{2} & \text{at the points} & a & b_{1} & c_{2}, & \\ \text{- -} & H^{2} & \text{- - -} & k & c_{1} & b_{2}, & \\ \text{- -} & H_{1}^{2} & \text{- - -} & c & k_{1} & a_{2}, & \\ \text{- -} & H_{2}^{2} & \text{- - -} & b & a_{1} & k_{2}, & \end{array}.\]
Of these four conic sections, as their notation already suggests, the first is an ellipse and the other three are hyperbolas. \NFolio{S2}{709}The ellipse lies inside the trilateral. One branch of each hyperbola lies in an angle vertically opposite an interior angle of the trilateral and touches the sides of that angle, hence the extensions of the two sides in question; the other branch lies beneath the third side in each case and touches it. The following rule makes it easy to recognize, without mistake, the three points at which one of the four conic sections touches the sides:

The four points at which each side is touched are, in pairs, equally distant from its midpoint. If \(\alpha\), \(\beta\), \(\gamma\) are the midpoints of the sides \(A\), \(B\), \(C\), then
\[\begin{gathered} \alpha k = \alpha a \text{ and } \alpha b = \alpha c; \quad \beta k_{1} = \beta b_{1} \text{ and } \beta a_{1} = \beta c_{1}; \\ \gamma k_{2} = \gamma c_{2} \text{ and } \gamma a_{2} = \gamma b_{2}. \end{gathered}\]

Now start with the three points of contact of one of the circles and take the points that lie at the same distances from the midpoints as they do. These are the three points of contact of one of the four conic sections. Thus in this respect a definite conic section corresponds to each circle, and the corresponding pairs are
\[K^{2} \text{ and } E^{2}, \quad A^{2} \text{ and } H^{2}, \quad B^{2} \text{ and } H_{1}^{2}, \quad C^{2} \text{ and } H_{2}^{2}.\]

From these relative positions of the points of contact, and from the fact that the perpendiculars to the sides at their midpoints \(\alpha\), \(\beta\), \(\gamma\) meet at the center \(N\) of the circle \(N^{2}\) circumscribed about the trilateral, it follows also that the normals to each conic section at its three points of contact must meet at a point that always lies on a line with the center of the corresponding circle and the point \(N\), the first two points being equally distant from the last. If the centers of the circles \(K^{2}\), \(A^{2}\), \(B^{2}\), \(C^{2}\) are denoted by \(K_{0}\), \(A_{0}\), \(B_{0}\), \(C_{0}\), and the points where the three normals of each of the conic sections \(E^{2}\), \(H^{2}\), \(H_{1}^{2}\), \(H_{2}^{2}\) meet are denoted by \(\mathfrak{K}_{0}\), \(\mathfrak{A}_{0}\), \(\mathfrak{B}_{0}\), \(\mathfrak{C}_{0}\), then the four lines \(K_{0}\mathfrak{K}_{0}\), \(A_{0}\mathfrak{A}_{0}\), \(B_{0}\mathfrak{B}_{0}\), \(C_{0}\mathfrak{C}_{0}\) pass through the point \(N\), and each is bisected by it. Thus the quadrilaterals \(K_{0}A_{0}B_{0}C_{0}\) and \(\mathfrak{K}_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\) are congruent and have \(N\) as their center of symmetry. Since each of the 12 normals is also normal to one of the circles, they pass three at a time through the centers of the circles; in a word, the normals lie on the 12 lines that join the noncorresponding vertices of the two quadrilaterals in pairs. These 12 lines all have the same length between the vertices, so each vertex of one quadrilateral is the center of the circle that passes through the three noncorresponding vertices of the other quadrilateral, and the 8 circles determined in this way are congruent, their radius being equal to the diameter of the circle \(N^{2}\).

Let the vertices of the given trilateral \(ABC\) be denoted by \(\mathfrak{abc}\), \NFolio{S2}{710}with sides and vertices bearing the same letter opposite each other. The three pairs of rays that bisect the interior and exterior angles of the triangle, the rays in each pair meeting at right angles, are the three pairs of opposite sides of the complete quadrangle \(A_{0}B_{0}C_{0}K_{0}\), whose vertices are the centers of the four circles inscribed in the triangle. Taken three at a time, the rays form four triangles \(A_{0}B_{0}C_{0}\), \(A_{0}B_{0}K_{0}\), \(C_{0}A_{0}K_{0}\), \(B_{0}C_{0}K_{0}\), all circumscribed about the triangle \(\mathfrak{abc}\). Each has the vertices of the latter as the feet of its altitudes and the remaining vertex of the quadrangle, respectively \(K_{0}\), \(C_{0}\), \(B_{0}\), \(A_{0}\), as its orthocenter. Thus a conic section can be inscribed in each of the four triangles, touching its sides at the points \(\mathfrak{abc}\) and having as its normals at these points the altitudes of that triangle. Let us denote these conic sections, all also circumscribed about the triangle \(\mathfrak{abc}\), by \(\mathfrak{E}^{2}\), \(\mathfrak{H}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}_{2}^{2}\), respectively. As their notation indicates, they are one ellipse and three hyperbolas, and they correspond in order to the conic sections \(E^{2}\), \(H^{2}\), \(H_{1}^{2}\), \(H_{2}^{2}\) above, first of all in that the points where the three normals of the respective conic sections meet are corresponding vertices of the congruent quadrilaterals \(K_{0}A_{0}B_{0}C_{0}\) and \(\mathfrak{K}_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\). For example, the normals of \(\mathfrak{E}^{2}\) meet at \(K_{0}\) and those of \(E^{2}\) at \(\mathfrak{K}_{0}\).

\Head{XIV.}
From all these facts it follows that the triangle \(\mathfrak{abc}\) (\(=\) the trilateral \(ABC\)) has the following property for its inscribed ellipse \(E^{2}\): the normal to the ellipse at the point of contact of each side meets the two rays bisecting the exterior angles of the triangle adjacent to that side at a single point (respectively at \(A_{0}\), \(B_{0}\), \(C_{0}\)). Thus, by a theorem published earlier, the triangle belongs, among all triangles circumscribed about the ellipse, to those whose perimeter is a minimum. For its circumscribed ellipse \(\mathfrak{E}^{2}\), the triangle has the property that the normals to the ellipse at its vertices bisect its angles, so that among all triangles inscribed in this ellipse it belongs to those whose perimeter is a maximum. For similar reasons it follows that the triangle \(\mathfrak{abc}\) belongs, among all triangles circumscribed about the hyperbola, to those for which the difference between the sum of two sides \(B+C\) and the third side \(A\) is a maximum, and that among all triangles inscribed in the hyperbola \(\mathfrak{H}^{2}\) it belongs to those for which the same difference is a minimum. The triangle has the same relation to the hyperbolas \(H_{1}^{2}\) and \(\mathfrak{H}_{1}^{2}\) and to the hyperbolas \(H_{2}^{2}\) and \(\mathfrak{H}_{2}^{2}\), for which the differences \(A+C-B\) and \(A+B-C\), respectively, come into consideration. Here is how the difference is determined: Each of the three inscribed hyperbolas \(H^{2}\), \(H_{1}^{2}\), \NFolio{S2}{711}\(H_{2}^{2}\) touches two sides of the triangle on their extensions and the third between its endpoints; the sum of the former less the latter is the difference in question. And for each of the three circumscribed hyperbolas \(\mathfrak{H}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}_{2}^{2}\), one branch passes through two vertices of the triangle and the other branch through the third vertex; subtracting the side between the first two vertices from the sum of the other two sides gives the difference in question.

Now if the triangle \(\mathfrak{abc}\) has least perimeter as a triangle circumscribed about the ellipse \(E^{2}\) and greatest perimeter as a triangle inscribed in the ellipse \(\mathfrak{E}^{2}\), then the ellipses must be confocal, and there is a family of triangles likewise circumscribed about the one and inscribed in the other, with the same perimeter as the given triangle, a minimum for the first ellipse and a maximum for the second. For the same reasons, each of the three pairs of hyperbolas \(H^{2}\) and \(\mathfrak{H}^{2}\), \(H_{1}^{2}\) and \(\mathfrak{H}_{1}^{2}\), \(H_{2}^{2}\) and \(\mathfrak{H}_{2}^{2}\) must be confocal, and for each pair there is a family of triangles circumscribed about the one and inscribed in the other in the same way as the given triangle. Their sides, combined in the corresponding order, give the same difference as the sides of the given triangle, and this difference is a maximum for the first hyperbola and a minimum for the second.

\Sp{Note.} Compare the paper: Elementare Lösung einer geometrischen Aufgabe, und über einige damit in Beziehung stehende Eigenschaften der Kegelschnitte. (Monatsbericht of the Berlin Academy for April 1847, \Name{Crelle}'s Journal, vol. 37, vol. II of this edition, p. 389.)

\Head{XV.}
The most important results of this consideration, in a slightly different order, are as follows:

1) If any triangle \(\mathfrak{abc}\) or trilateral \(ABC\) is given, there are always four pairs of confocal conic sections, one inscribed in the triangle and the other circumscribed about it. One pair consists of ellipses, \(E^{2}\) and \(\mathfrak{E}^{2}\), and the other three pairs of hyperbolas, \(H^{2}\) and \(\mathfrak{H}^{2}\), \(H_{1}^{2}\) and \(\mathfrak{H}_{1}^{2}\), \(H_{2}^{2}\) and \(\mathfrak{H}_{2}^{2}\). For each pair there is a family of triangles, always including the given triangle, that are at once circumscribed about one conic section of the pair and inscribed in the other. For the pair of ellipses all the triangles have the same perimeter, which is a minimum for the inscribed ellipse \(E^{2}\) and a maximum for the circumscribed ellipse \(\mathfrak{E}^{2}\). For each pair of hyperbolas all the triangles have the same difference between the sum of two sides and the third side, and this difference is a maximum for the inscribed hyperbola and a minimum for the circumscribed one.

\NFolio{S2}{712}2) The four inscribed conic sections \(E^{2}\), \(H^{2}\), \(H_{1}^{2}\), \(H_{2}^{2}\) touch the sides of the triangle \(\mathfrak{abc}\) at the same twelve points as the four circles \(K^{2}\), \(A^{2}\), \(B^{2}\), \(C^{2}\) inscribed in it. The three normals to each of the four conic sections at its three points of contact meet at a point, respectively at \(\mathfrak{K}_{0}\), \(\mathfrak{A}_{0}\), \(\mathfrak{B}_{0}\), \(\mathfrak{C}_{0}\). The same twelve normals, grouped differently, also meet three at a time at the centers \(K_{0}\), \(A_{0}\), \(B_{0}\), \(C_{0}\) of the four circles, and all twelve have equal lengths between the points where they meet in the two groupings. Hence each of the latter four points is the center of a new circle through three of the former four points, just as each of the former is the center of a circle through three of the latter, and these eight circles are congruent. Moreover, the quadrilaterals \(K_{0}A_{0}B_{0}C_{0}\) and \(\mathfrak{K}_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\) are congruent and have the center \(N\) of the circle \(N^{2}\) circumscribed about the given triangle as their center of symmetry, so that the four lines \(K_{0}\mathfrak{K}_{0}\), \(A_{0}\mathfrak{A}_{0}\), \(B_{0}\mathfrak{B}_{0}\), \(C_{0}\mathfrak{C}_{0}\) joining their corresponding vertices pass through this point \(N\) and are bisected by it. The three pairs of opposite sides of each of the two quadrilaterals meet at right angles, those of the first meeting at the vertices of the given triangle \(\mathfrak{abc}\), and those of the other at the vertices of a congruent triangle \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\), which is symmetric to the first about the point \(N\). Further, each of the six sides of one quadrilateral meets one side of the other at right angles, and the point of intersection \(\mathfrak{d}\) and the six vertices of the two triangles \(\mathfrak{abc}\) and \(\mathfrak{a}_{1}\mathfrak{b}_{1}\mathfrak{c}_{1}\) all lie on the circle \(N^{2}\), whose diameter equals the radius of the eight congruent circles just mentioned.

3) At the vertices of the triangle \(\mathfrak{abc}\) the four circumscribed conic sections \(\mathfrak{E}^{2}\), \(\mathfrak{H}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}_{2}^{2}\) have as their tangents and normals the three pairs of rays that bisect its angles, so that any two of these conic sections touch at one vertex and meet at right angles at the other two. The three normals to each of the four conic sections meet at a point, respectively at the centers \(K_{0}\), \(A_{0}\), \(B_{0}\), \(C_{0}\) of the four circles inscribed in the triangle. Or, the three normals to each conic section meet at one of these four points, and each normal meets the tangents at the other two vertices at one of the remaining three points.

4) If for each of the four pairs of confocal conic sections in 1) the semi-axes of the conic section inscribed in the triangle are denoted by \(\alpha\), \(\beta\), those of the circumscribed one by \(a\), \(b\), and the eccentricity by \(e\), then for the ellipses \(E^{2}\) and \(\mathfrak{E}^{2}\) we have the following two equations:
\[a^{2}-b^{2} = \alpha^{2}-\beta^{2} = e^{2} \text{ and } \frac{\alpha}{a}+\frac{\beta}{b} = 1,\]
which determine either ellipse when the other is given. For the constant perimeter \(u\) of the family of triangles that \NFolio{S2}{713}belong to the ellipses we find
\[u = 2\frac{b+\beta}{a-\alpha}\sqrt{a^{2}-\alpha^{2}} = 2\frac{a+\alpha}{b-\beta}\sqrt{b^{2}-\beta^{2}}.\]
Among these triangles the one with a vertex at an endpoint of the major axis of the ellipse \(\mathfrak{E}^{2}\) has the greatest area, while the one with a vertex at an endpoint of the minor axis has the least, and the values are
\[\text{Maximum } = \frac{b}{a}(a+\alpha)\sqrt{a^{2}-\alpha^{2}} = \frac{a+\alpha}{a-\alpha}\beta\sqrt{a^{2}-\alpha^{2}}\]
and
\[\text{Minimum } = \frac{a}{b}(b+\beta)\sqrt{b^{2}-\beta^{2}} = \frac{b+\beta}{b-\beta}\alpha\sqrt{b^{2}-\beta^{2}}.\]
For each of the three pairs of confocal hyperbolas we have the two equations
\[a^{2}+b^{2} = \alpha^{2}+\beta^{2} = e^{2} \text{ and } \frac{\alpha}{a}-\frac{\beta}{b} = 1,\]
and for the constant difference \(d\) for the sides of the corresponding family of triangles we have
\[d = 2\frac{b-\beta}{\alpha-a}\sqrt{\alpha^{2}-a^{2}} = 2\frac{\alpha+a}{\beta+b}\sqrt{b^{2}-\beta^{2}}.\]

5) Let us mention one more property of the two congruent quadrilaterals \(K_{0}A_{0}B_{0}C_{0}\) and \(\mathfrak{K}_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\) (in 2):

Each pair of corresponding vertices of the two quadrilaterals are the foci of a conic section inscribed in both triangles determined by the other three vertices of each quadrilateral. The principal axis of the conic section is always a diameter of the circle \(N^{2}\), so that all four conic sections are concentric with this circle, and the circle touches each at the vertices of its principal axis. Namely, the vertices \(K_{0}\) and \(\mathfrak{K}_{0}\) are the foci of an ellipse inscribed in the triangles \(A_{0}B_{0}C_{0}\) and \(\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{C}_{0}\), while the pairs of vertices \(A_{0}\) and \(\mathfrak{A}_{0}\), \(B_{0}\) and \(\mathfrak{B}_{0}\), \(C_{0}\) and \(\mathfrak{C}_{0}\) are the foci of three hyperbolas, each inscribed in its respective two triangles.

If we let one vertex of the triangle \(\mathfrak{abc}\) given at the outset, say \(\mathfrak{a}\), recede to infinity while the side \(A\) and its endpoints \(\mathfrak{b}\) and \(\mathfrak{c}\) remain fixed, then the sides \(B\) and \(C\) become parallel. Of the four inscribed circles only two, \(K^{2}\) and \(A^{2}\), remain, and likewise of the four pairs of confocal conic sections only two pairs are left, namely \(E^{2}\) and \(\mathfrak{E}^{2}\), \(H^{2}\) and \(\mathfrak{H}^{2}\), and both pairs have become parabolas. More than that: the inscribed parabolas \(E^{2}\), \(H^{2}\) have reduced to their axes. The two circumscribed parabolas \(\mathfrak{E}^{2}\), \(\mathfrak{H}^{2}\) meet at right angles at the vertices \(\mathfrak{b}\) and \(\mathfrak{c}\); they are congruent, and their \NFolio{S2}{714}axes are parallel, in fact parallel to the sides \(B\) and \(C\), but the parabolas are reversed, extending in opposite directions. Their foci lie respectively at the points of contact \(a\), \(k\) of side \(A\) with the circles \(A^{2}\) and \(K^{2}\), and their directrices pass through the centers of these circles.

Thus: In every triangle of greatest perimeter inscribed in a given parabola, one side \(A\) passes through the focus of the parabola, and the other two sides \(B\) and \(C\) are parallel to the axis. --- No triangle of minimum perimeter can be circumscribed about a proper parabola, one not reduced to its axis.

\Sp{Remark.} If two conic sections of unlike kinds are confocal, a triangle can never be circumscribed about one and at the same time inscribed in the other. Quadrilaterals, on the other hand, are possible in this way.

If an ellipse \(E^{2}\) and a hyperbola \(\mathfrak{H}^{2}\) are confocal, if \(a\) and \(b\), \(\alpha\) and \(\beta\) are their respective semi-axes and \(e\) their eccentricity, so that
\[a^{2}-b^{2} = \alpha^{2}+\beta^{2} = e^{2},\]
and if it is to be possible to circumscribe quadrilaterals about the ellipse that are at the same time inscribed in the hyperbola, then the following further relation must hold between the axes:
\[\frac{a}{b} = \frac{\alpha^{2}}{\beta^{2}} \text{ and } \frac{a^{2}}{\alpha^{2}}-\frac{b^{2}}{\beta^{2}} = 1,\]
or
\[\alpha^{2} = a(a-b), \quad \beta^{2} = b(a-b)\]
and
\[a^{2} = \frac{\alpha^{4}}{\alpha^{2}-\beta^{2}}, \quad b^{2} = \frac{\beta^{4}}{\alpha^{2}-\beta^{2}}.\]
If, on the other hand, the quadrilaterals are to be inscribed in the ellipse and circumscribed about the hyperbola, we must have
\[a^{2} = e(e+\beta); \quad b^{2} = e\beta,\]
or
\[\alpha^{2} = \frac{a^{2}}{e^{2}}(e^{2}-b^{2}), \quad \beta = \frac{b^{2}}{e}.\]

In both cases there is a family of quadrilaterals; in the first case they are convex, in the other crossed. In the first case the difference \(d\) between the sums of opposite sides of each quadrilateral is constant, and it is a maximum for one conic section and a minimum for the other. In the other case the perimeter of the quadrilaterals is constant, and again it is a maximum for one conic section and a minimum for the other. For the former difference and the latter perimeter we have
\[d = 4(a-b)\]
and
\[u = 4(e+\beta).\]

\NFolio{S2}{715}\Head{XVI.}
Just as in the first part of these developments the initial consideration was later taken in a more general sense, so too the theorems in X--XIII can be generalized here. We can also derive many new theorems from the two sets by taking polars. From the many theorems we can reach in this way, let us single out only the following.

If any three angles \(A\mathfrak{A}\), \(B\mathfrak{B}\), \(C\mathfrak{C}\) with their vertices on a given line \(M\) are circumscribed about a given conic section \(m^{2}\), and if any two points \(r\), \(s\) are chosen on that line, then there are four groups of four conic sections inscribed, respectively, in the four trilaterals \(ABC\), \(A\mathfrak{BC}\), \(B\mathfrak{CA}\), \(C\mathfrak{AB}\) and all passing through the two points \(r\) and \(s\). Of these conic sections, four sets of four, one from each group, have a tangent \(D\) in common with the given conic section \(m^{2}\). Likewise there are four groups of four conic sections inscribed in the four trilaterals \(\mathfrak{ABC}\), \(\mathfrak{A}BC\), \(\mathfrak{B}AC\), \(\mathfrak{C}AB\) and all passing through the two points \(r\), \(s\); of these, four sets of four have a tangent \(\mathfrak{d}\) in common with the conic section \(m^{2}\). The four tangents \(\mathfrak{d}\) correspond in a definite order to the four tangents \(D\), and corresponding tangents meet on the line \(M\). Further, for each of the eight groups of four conic sections inscribed in the respective eight trilaterals just named there is always a fifth conic section that touches all four members of the group and likewise passes through the points \(r\), \(s\).

If \(\mathfrak{m}\) is the pole of the line \(M\) for the given conic section \(m^{2}\), and we draw any two lines \(R\) and \(S\) through it, then the four conic sections that touch both lines and are inscribed, respectively, in the four trilaterals \(ABC\), \(A\mathfrak{BC}\), \(B\mathfrak{CA}\), \(C\mathfrak{AB}\) have a tangent \(D\) in common with the given conic section. Likewise the four conic sections that touch the same lines and are inscribed, respectively, in the other four trilaterals named above have a tangent \(\mathfrak{d}\) in common with the given conic section, and the two tangents \(D\) and \(\mathfrak{d}\) meet on the line \(M\).

If three chords, \(a\alpha\), \(b\beta\), \(c\gamma\), of the given conic section \(m^{2}\) pass through any point \(\mathfrak{m}\), and we draw any two lines \(R\) and \(S\) through that point, then there are four groups of four conic sections circumscribed, respectively, about the four triangles \(abc\), \(a\beta\gamma\), \(b\gamma\alpha\), \(c\alpha\beta\) and all inscribed in the angle \(RS\). Of these conic sections, four sets of four, one from each group, have a point \(d\) in common with the given conic section. Likewise there are \NFolio{S2}{716}four groups of four conic sections circumscribed about the four triangles \(\alpha\beta\gamma\), \(\alpha bc\), \(\beta ca\), \(\gamma ab\) and all inscribed in the angle \(RS\); of these, four sets of four have a point \(\delta\) in common with the conic section \(m^{2}\). Each of the last four points \(\delta\) corresponds to one of the first four points \(d\) in such a way that the line joining them passes through the point \(\mathfrak{m}\). For each of the eight groups of four conic sections circumscribed about the same triangle there is also a fifth conic section that touches all four members of the group and is likewise inscribed in the angle \(RS\).

\selectlanguage{english}\frenchspacing
\UnitStart{II47}{No. 47}{47. The Surface through Nine Points (1868)}
\Source{\emph{J.~reine angew. Math.} 68 (1868), pp.~191--192}
\PaperTitle{\NFolio{S2}{719}Construction of the Surface of the Second Degree Passing Through Nine Given Points.}
The problem of passing a surface of the second degree through nine points given arbitrarily in space was solved, as is well known, by Messrs. \Name{Hesse} (vol. 24 of \Name{Crelle}'s Journal), \Name{Seydewitz} (vol. 9 of \Name{Grunert}'s Archiv), and \Name{Schröter} (vol. 62 of \Name{Borchardt}'s Journal). Among the manuscripts \Name{Steiner} left is a quarto sheet with brief notes, which shows that as early as 1836 \Name{Steiner} had found two different constructions of this surface. He did not publish them, however, because the proofs that went with them were not complete and simple enough, and the constructions were not linear. The construction that \Name{Steiner} calls the second of these solutions cannot, it seems, be made simple enough and is therefore not suitable for publication. But with a few changes and additions it has been possible to put the first into a form that, though the construction of the surface sought is \Sp{not linear}, reaches the goal with as little apparatus as one can expect in so complicated a problem. The following brief note is devoted to describing it.

Assign the numbers (1) to (9) to the nine given points in any order, and first draw the planes (123), (456), (789), denoting them by I, II, III, respectively. Let their common point of intersection be called \(S\). The lines of intersection of II and III, III and I, I and II, which we will call \(A\), \(B\), \(C\), now stand in the following relation to the surface \(f_{2}\) sought: Each of the planes I, II, III has a conic section in common with \(f_{2}\), and for these conic sections, taken two at a time, the lines \(A\), \(B\), \(C\) are common (real or ideal) chords. Conversely, if three conic sections can be drawn through the points 123, \NFolio{S2}{720}456, 789, respectively, for which \(A\), \(B\), \(C\) are common chords, then these three conic sections lie on \(f_{2}\).

Consider only the points (1) to (8) at first. The line (23) meets \(B\) and \(C\) at points \(b\) and \(c\), respectively, and \(c\) together with (4), (5), and (6) determines a pencil of conic sections. An arbitrary conic section of this pencil cuts out on \(C\) a point \(c'\) besides \(c\). This conic section (\(456cc'\)) also gives two points \(a\) and \(a'\) on \(A\), which together with (7), (8), and \(b\) determine a new conic section in plane III. This meets the line \(B\), besides at \(b\), at another point \(b'\). The point \(b'\) is determined by the point \(c'\); as \(c'\) moves along the line \(C\), \(b'\) runs through the line \(B\). Since to each \(c'\) there always corresponds one and only one \(b'\), and conversely, \(B\) and \(C\) are projective with respect to the points \(b'\) and \(c'\). But \(b'\) and \(c'\) pass through \(S\) at the same time, that is, \(B\) and \(C\) are also in perspective, and all the lines joining corresponding \(b'\) and \(c'\) pass through one and the same point \(M\) in plane I. If we now take the lines (23) and (\(M1\)) as a conic section \(K_{1}\) lying wholly in plane I and giving a definite point \(c'\) on \(C\), then from this point we find, in the way described, a conic section \(K_{2}\) in plane II and a conic section \(K_{3}\) in plane III. These three conic sections have the lines \(A\), \(B\), \(C\) as common chords, and consequently belong to a surface of the second degree \(F_{2}\) that passes through the points (1) to (8).

Repeat the whole procedure, starting from the line (31) instead of the line (23). This gives three new conic sections \(K_{1}'\), \(K_{2}'\), \(K_{3}'\) in the planes I, II, III, again lying on a surface \(F_{2}'\) that contains the points (1) to (8). The surfaces \(F_{2}\) and \(F_{2}'\) meet in a space curve passing through the points (1) to (8). Infinitely many surfaces of the second degree pass through this curve, among them \(f_{2}\), which contains the points (1) to (9). This curve of intersection has four points in common with each of the planes I, II, III; they are the intersections of \(K_{1}\) and \(K_{1}'\), \(K_{2}\) and \(K_{2}'\), \(K_{3}\) and \(K_{3}'\), respectively. Now if \(K_{3}\) and \(K_{3}'\) meet not only at (7) and (8) but also at \(\gamma\) and \(\gamma'\), then the conic section (\(78\gamma\gamma'9\)) belongs to the surface \(f_{2}\) sought, on which of course two other conic sections can be found at once. The problem may now be considered solved, and it remains only to add that this solution also gives the construction of the space curve of the fourth degree that is the intersection of two surfaces of the second degree and passes through eight given points in space.

\selectlanguage{english}\frenchspacing
\UnitStart{II48}{No. 48}{48. Two Surfaces of the Fourth Order (1882)}
\Source{After what he told Weierstrass, 1882}
\PaperTitle{\NFolio{S2}{723}Two Special Surfaces of the Fourth Order.}
\Head{I.}
``\Sp{If through a fixed point (\(A\)) of a given surface of the second order (\(F_{0}^{2}\)) we draw any three lines parallel to three conjugate diameters of another surface (\(F^{2}\)) of the second order, and pass a plane through the three points where these lines meet the first surface apart from the point \(A\), then the plane always passes through a point \(P\). Its position is completely determined by the two surfaces and the point chosen on the first, and it may be called the pole of \(F^{2}\) with respect to the surface \(F_{0}^{2}\) and the point \(A\).}''

This theorem, which is easy to prove synthetically, leads to the geometric generation of a remarkable surface of the fourth order.

Choose an arbitrary surface \(F_{0}^{2}\) and a point \(A\) on it, then consider all the surfaces \(F^{2}\) that pass through \Sp{seven} fixed points, and imagine constructing for each of them the pole \(P\) with respect to \(F_{0}^{2}\) and \(A\). \Sp{The locus of the point \(P\) is then a surface of the fourth order with the characteristic property that each of its tangent planes cuts it in a pair of conic sections.}

For if we first examine a family of such surfaces \(F^{2}\) that have a common curve of intersection, we find \Sp{that the locus of their poles is a conic section.}

Now the surfaces \(F^{2}\) through seven given points can be made to correspond to the points of a plane \(\mathfrak{E}_{0}\) in such a way that to any three points of the plane lying on a straight line there correspond three surfaces with a common curve of intersection. Then to each point of the plane \(\mathfrak{E}_{0}\) there also corresponds a point \(P\), to each of its lines \NFolio{S2}{724}a conic section, and to each pencil of rays in it the surface just defined, \Sp{which thus contains infinitely many families of conic sections or---which amounts to the same thing---can be generated in infinitely many ways by the motion of a variable conic section.}

If we now consider the points that this surface has in common with any plane \(\mathfrak{E}\), it can be shown that the corresponding points in \(\mathfrak{E}_{0}\) form a curve of the second order. It follows that every line cuts the surface in four points, \Sp{so it is of the fourth order.}

When \(\mathfrak{E}\) contains one of the conic sections described above that generate the surface, the curve of the second order in \(\mathfrak{E}_{0}\) is a system of two straight lines, \Sp{and accordingly the intersection of \(\mathfrak{E}\) and the surface consists of two conic sections.} These conic sections have four points in common. \Sp{At one of them \(\mathfrak{E}\) touches the surface, and the other three lie on three fixed lines, which are double lines of the surface and meet at a triple point on it.}

Finally, it is also easy to see \Sp{that the surface in question is of the third} class.

\Head{\HeadMark{II48-h6134}{II. Problem}II.\NL Problem.}
Among the tangent cones of a surface of the second order there are always cones of revolution; the locus of their vertices is known to be a \Sp{curve.}

The cone of revolution is cut in circles by all planes parallel to one of its principal diametral planes. Its counterpart, much as the equilateral hyperbola is the counterpart of the circle, is a special cone of the second order that is cut in equilateral hyperbolas by all planes parallel to one of its principal diametral planes. Among the tangent cones of a surface of the second order there are always cones of this kind as well; but the locus of their vertices is a \Sp{surface}, and in general a surface of the fourth order. \Sp{How is it constructed geometrically?}

\selectlanguage{english}\frenchspacing
\UnitStart{II49}{No. 49}{49. Notes to Volume II (1882)}
\Source{Weierstrass and his helpers, 1882}
\PaperTitle{\NFolio{S2}{727}Notes and Additions to the Papers in the Second Volume.}
\Head{\HeadMark{II49-h6137}{A New Theorem on Prime Numbers}A New Theorem on Prime Numbers.}
\textbf{1)} \Go{en-f-S2-12}{p. 12}, line 7. Here ``apart from the sign'' has been inserted.

\textbf{2)} \Go{en-f-S2-16}{p. 16}, line 24. In the original we find
\[\sum \frac{(2+x)^{-(2+y)}}{(2+x)^{-(2+y)}-1} \text{ instead of } \sum \frac{(2+x)^{-(2+y)}}{(2+x)^{2+y}-1}.\]

\Head{\HeadMark{II49-h6140}{Simple Construction of the Tangent to the General Lemniscate}Simple Construction of the Tangent to the General Lemniscate.}
It should read

\textbf{3)} \Go{en-f-S2-21}{p. 21}, line 23, \(ME\) instead of \(MC\),

\textbf{4)} \Go{en-f-S2-21}{p. 21}, last line, \(d+c\) instead of \(d+b\),

\textbf{5)} \Go{en-f-S2-22}{p. 22}, line 13, \(h^{2}<c^{2}\) instead of \(h^{2}>c^{2}\).

\Head{\HeadMark{II49-h6145}{Problems and Theorems. (p. 27.)}Problems and Theorems. (p. 27.)}
\textbf{6)} Problems (2, 3) are solved in paper No. 12, and problems (4, 5, 6, 7) in paper No. 16 of this volume.

\Head{\HeadMark{II49-h6147}{Problems and Theorems. (p. 35.)}Problems and Theorems. (p. 35.)}
\textbf{7)} The proof of theorems (6, 7, 8) is found in the later papers on maximum and minimum (Nos. 16 and 17 of this volume).

\Head{\HeadMark{II49-h6149}{Problems and Theorems. (p. 43.)}Problems and Theorems. (p. 43.)}
\textbf{8)} For these theorems and problems too, see the papers named in (7).

To the table for the triangle on \Go{en-f-S2-44}{p. 44}, \Name{Steiner} added a similar table for the plane quadrilateral, which survives in manuscript and which Mr. \Name{Geiser} passed on to me:

\NFolio{S2}{728}``In the plane quadrilateral \(ABCD\) (Plate XXIII \Go{en-fig-II49.1}{Fig. 1}), let 1, 2, 3, 4 be the side lengths and (12), (23), (34), (41) the angles between the sides. We ask under what conditions the area is a maximum when the following are given:
\[\begin{array}{rlcl} 1) & 1, 2, 3, 4. & \text{Solution:} & (12)+(34) = (23)+(41) \\ 2) & 1+2+3+4 & \text{„} & (12) = (23) = (34) = (41); 1 = 2 = 3 = 4 \\ 3) & \left.\begin{aligned} & (12), (23), (34); [(41)] \\ & \text{and } 1+2+3+4 \end{aligned}\right\} & \text{„} & 1+3 = 2+4 \\ 4) & 1, 2+3+4 & \text{„} & (12) = (41), (23) = (34); 2 = 3 = 4 \\ 5) & (12), 1+2+3+4 & \text{„} & 1 = 2, 3 = 4; (23) = (34) = (41) \\ 6) & 1, (41), 2+3+4 & \text{„} & 2 = 3, (23) = (34) \\ 7) & 1, 2, (34), 3+4 & \text{„} & (12)+\frac{1}{2}(34) = \frac{\pi}{2} \\ 8) & 1, 3, (12), 2+4 & \text{„} & (23) = (34) \\ 9) & 1, 4, (12), 2+3 & \text{„} & (34) = \angle ACB+\angle CAD\text{\FnM{en32}} \\ 10) & 1, (12)+(41), 2+3+4 & \text{„} & (12) = (41), 2 = 4 \\ 11) & (14), 2+3+4 & \text{„} & (34) = (23) = 2(12), 2 = 3.\text{“} \end{array}.\]
''\FnT{en32}{Imagine the diagonal \(AC\) drawn in the figure.}

\Figs{\OneFig{II49.1}{1}}
For problem (7) in the preceding table there is also the following supplementary sheet:

``Calculation, properly applied, gives the following solution. For a quadrilateral (Plate XXIII, \Go{en-fig-II49.2}{Fig. 2}) with \(a\), \(b\), \(s = x+y\), \(\alpha\), \(\varphi\) to be possible, \(\varphi\) must lie between two bounds \(\varphi_{1}\) and \(\varphi_{2}\), that is, we must have \(\varphi_{1}<\varphi<\varphi_{2}\). As for these bounds \(\varphi_{1}\) and \(\varphi_{2}\), which depend on \(a\), \(b\), \(s\), \(\alpha\), they can be found just as easily by calculation as by considering the construction, so I will not stop to work them out.

\Figs{\OneFig{II49.2}{2}}
With that understood, the whole question of the maximum turns on whether \(\frac{\pi}{2}-\frac{\alpha}{2}\) lies below \(\varphi_{1}\), between \(\varphi_{1}\) and \(\varphi_{2}\), or above \(\varphi_{2}\).
\[\begin{array}{ccccccccl} \text{In the} & \text{first} & \text{case} & \text{we find} & \text{the} & \text{maximum} & \text{attained} & \text{for} & \varphi = \varphi_{1}, \\ \text{„} & \text{second} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \varphi = \frac{\pi}{2}-\frac{\alpha}{2}, \\ \text{„} & \text{third} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \varphi = \varphi_{2}. \end{array}\]

If, for example, we take \(s = 2a\), \(a = b\), \(\alpha = \frac{\pi}{2}\), then \(\varphi_{1} = \frac{\pi}{2}\), \(\varphi_{2} = \pi\), and since \(\frac{\pi}{2}-\frac{\alpha}{2} = \frac{\pi}{4}\) lies below \(\varphi_{1}\), the maximum occurs for \(\varphi = \varphi_{1} = \frac{\pi}{2}\).''

For the theorem concerning the plane triangle that is cited as known in parentheses on \Go{en-f-S2-45}{p. 45}, No. 7, \Name{Steiner} once gave the following direct proof:

``Fold the triangle \(ABC\) over the side \(BC\), so that it becomes \(A_{1}BC\), then fold \(A_{1}BC\) over \(CA_{1}\), so that it becomes \(A_{1}B_{1}C\), and go on folding in cyclic order until the triangles \(A_{1}B_{1}C_{1}\), \(A_{2}B_{1}C_{1}\), \(A_{2}B_{2}C_{1}\), \(A_{2}B_{2}C_{2}\) have also appeared. Any two consecutive triangles have a side in common and lie symmetrically with respect to it. In these folds the triangle \(\alpha\beta\gamma\) of the feet of the altitudes moves successively into the positions \(\alpha\beta_{1}\gamma_{1}\), \(\alpha_{1}\beta_{1}\gamma_{2}\), \(\alpha_{2}\beta_{2}\gamma_{2}\), \(\alpha_{2}\beta_{3}\gamma_{3}\), \(\alpha_{3}\beta_{3}\gamma_{4}\), \(\alpha_{4}\beta_{4}\gamma_{4}\), and the points \(\alpha\beta_{1}\gamma_{2}\alpha_{2}\beta_{3}\gamma_{4}\alpha_{4}\) lie on a straight line, so that the segment \(\alpha \ldots \alpha_{4}\) is equal to twice the \NFolio{S2}{729}perimeter of triangle \(\alpha\beta\gamma\). Now if \(abc\) is any other triangle inscribed in triangle \(ABC\) and takes the successive positions \(ab_{1}c_{1}\), \(a_{1}b_{1}c_{2}\), \(a_{2}b_{2}c_{2}\), \(a_{2}b_{3}c_{3}\), \(a_{3}b_{3}c_{4}\), \(a_{4}b_{4}c_{4}\) in the successive folds, then the broken line \(ab_{1}c_{2}a_{2}b_{3}c_{4}a_{4}\), made up of straight segments, is equal to twice the perimeter of \(abc\). But since \(BC\) and \(B_{2}C_{2}\) are parallel and the segments \(a\alpha\) and \(a_{4}\alpha_{4}\) are equal to each other, twice the perimeter of \(\alpha\beta\gamma\) is equal to the straight line \(aa_{4}\) and consequently is shorter than the path \(ab_{1}c_{2}a_{2}b_{3}c_{4}a_{4}\), or less than twice the perimeter of \(abc\).''

\Head{\HeadMark{II49-h6159}{Maximum and Minimum of the Arc of an Arbitrary Curve in Relation to the Abscissa or Ordinate}Maximum and Minimum of the Arc of an Arbitrary Curve in Relation to the Abscissa or Ordinate.}
\textbf{9)} Here it should read:

\Go{en-f-S2-55}{p. 55}, line 10, \Sp{acute} instead of obtuse,

\Go{en-f-S2-57}{p. 57}, line 9 from the bottom, \(s_{1}\) instead of \(s\),

\Go{en-f-S2-57}{p. 57}, line 2 from the bottom, \(s_{2}\) instead of \(s_{1}\),

\Go{en-f-S2-57}{p. 57}, line 1 from the bottom, \(C\mathfrak{C}_{1}:s_{2}\) instead of \(C\mathfrak{C}:s_{1}\).

\Head{\HeadMark{II49-h6165}{Problems and Theorems. (p. 65.)}Problems and Theorems. (p. 65.)}
\textbf{10)} For these problems and theorems see paper No. 12 of this volume, where most of them are dealt with.

\Go{en-f-S2-71}{p. 71}. The theorems given under No. 13 contain substantial errors. Cf. the concluding remark.

On \Go{en-f-S2-73}{p. 73}, line 18, in the expression for \(T\), the text now reads
\[+x(2a-x)(\pi-2\alpha) \text{ instead of } -x(2a-x)(\pi-2\alpha).\]

\Head{\HeadMark{II49-h6169}{Simple Proofs of the Main Isoperimetric Theorems}Simple Proofs of the Main Isoperimetric Theorems.}
On \Go{en-f-S2-80}{p. 80}, line 2, \Sp{area} instead of \Sp{perimeter},

and on \Go{en-f-S2-80}{p. 80}, line 3, \(\triangle BAD = \triangle BCD\) instead of \(BA+AD = BC+CD\),

\noindent have been put in. These changes come from \Name{Steiner} himself.

\Head{\HeadMark{II49-h6173}{On the Point of Least Distance}On the Point of Least Distance.}
\textbf{11)} Among the papers \Name{Steiner} left is the following note on this article:

``To investigate the properties of the point \(M\) whose distances \(a\), \(b\), \(c\) from three given points \(A\), \(B\), \(C\) together are a minimum, we must consider the equilateral triangle.

Let \(\mathfrak{ABC}\) be an equilateral triangle (Plate XXIII \Go{en-fig-II49.3}{Fig. 3}). From any point \(M\) inside it drop perpendiculars \(MA = a\), \(MB = b\), \(MC = c\) to the sides. As is well known, the sum of these perpendiculars is constant, wherever the point \(M\) may be, so that if perpendiculars \(\alpha\), \(\beta\), \(\gamma\) are dropped from any other point \(N\), we always have
\[a+b+c = \alpha+\beta+\gamma.\]
Now draw the rays \(a_{1}\), \(b_{1}\), \(c_{1}\) from \(N\) to the feet \(A\), \(B\), \(C\) of the first perpendiculars. These are respectively longer than the perpendiculars \(\alpha\), \(\beta\), \(\gamma\), so we also always have
\[a+b+c<a_{1}+b_{1}+c_{1}.\]

\Figs{\OneFig{II49.3}{3}}
We conclude that if we take the points \(A\), \(B\), \(C\) as given, \NFolio{S2}{730}then \(M\) is their point of least distance. That is, the sum of the distances of the point \(M\) from those three fixed points is smaller than the sum of the distances of any other point \(N\) from them.

Since the rays \(abc\) are perpendicular to the sides of the equilateral triangle \(\mathfrak{ABC}\), they make equal angles with one another, so that
\[\angle (ab) = (bc) = (ca) = \frac{4}{3}R = \frac{2}{3}\pi.\]
And since the point \(M\) lies inside triangle \(ABC\), each angle of that triangle is therefore less than \(\frac{4}{3}R\). All this gives the following theorem:

\Sp{The point of least distance \(M\) from three given points \(A\), \(B\), \(C\), the vertices of a triangle each of whose angles is less than \(\frac{4}{3}R\), has the property that the rays \(a\), \(b\), \(c\) drawn from it to the three points make equal angles with one another, each of them \(\frac{4}{3}R\).} And conversely:

\Sp{If three rays \(a\), \(b\), \(c\) go out from a point \(M\), making equal angles with one another, each \(\frac{4}{3}R\), and if three arbitrary points \(A\), \(B\), \(C\) are taken on these rays, then the point \(M\) is always the point of least distance from these three points.}

The proof follows indirectly from the preceding consideration by constructing the equilateral triangle \(\mathfrak{ABC}\). For the first part of the theorem, too, the point \(M\) is easy to construct. If we draw on the sides of the given triangle \(ABC\) circular arcs with inscribed angles over the respective sides \(= \frac{4}{3}R\), the arcs meet at the point \(M\).

If in particular an angle of the given triangle \(ABC\), say angle \(A\), is \(= \frac{4}{3}R\), then the point \(M\) coincides with its vertex \(A\). This also follows from the preceding consideration if we take the point \(M\) on the side \(\mathfrak{BC}\) of the equilateral triangle \(\mathfrak{ABC}\). --- But what becomes of the theorem if an angle of the triangle determined by the three given points \(A\), \(B\), \(C\) is greater than \(\frac{4}{3}R\)? In this case too the vertex of the obtuse angle is the point of least distance. It no longer has the character of a minimum in the strict sense, however. Since to my knowledge this case is nowhere properly discussed, I will add a few remarks to help explain it.

If, in the preceding consideration, we take the point \(M\) outside the equilateral triangle \(\mathfrak{ABC}\), say beyond the side \(\mathfrak{AB}\), and denote the point in this case by \(M_{2}\), the perpendiculars dropped from it to the sides of the triangle by \(a_{2}\), \(b_{2}\), \(c_{2}\), and their feet by \(A_{2}\), \(B_{2}\), \(C_{2}\), we have
\[a_{2}+b_{2}-c_{2} = a+b+c.\]

It is obvious that under these circumstances \(M_{2}\) cannot be the point of least distance from the three feet \(A_{2}\), \(B_{2}\), \(C_{2}\). Nor is the difference \(a_{2}+b_{2}-c_{2}\) of its distances from those points a minimum, as one might readily suppose by analogy. In this case, though, the triangle \(A_{2}B_{2}C_{2}\) has an angle \(C_{2}\) greater than \(\frac{4}{3}R\).

If, further, the point \(M_{2}\) is taken in one of the three angular regions outside the equilateral triangle \(\mathfrak{ABC}\), say in the region \(\mathfrak{C}_{1}\), then
\[c_{2}-a_{2}-b_{2} = a+b+c,\]
and the point \(M_{2}\) has the property that the difference \(c_{2}-a_{2}-b_{2}\) is a minimum when the feet \(A_{2}B_{2}C_{2}\) are taken as given. Here too the rays \(a_{2}\), \(b_{2}\), \(c_{2}\) meet one another at equal angles of \(\frac{4}{3}R\) or \(\frac{2}{3}R\); but the triangle \(A_{2}B_{2}C_{2}\) is acute-angled, and in particular its angle \(C_{2}<\frac{2}{3}R\).

\NFolio{S2}{731}To generalize the result we have found, we use the following

\Sp{Lemma.} If from any point \(P\) in the interior of an arbitrary but equilateral polygon we drop perpendiculars to its sides, their sum is constant wherever the point is taken; it is equal to twice the area of the polygon divided by one of its sides.

From it we draw the following

\Sp{Consequences:} 1) The point \(P\) is the point of least distance from the feet of the perpendiculars dropped from it. For with any other point \(P_{1}\) the sum of the perpendiculars is just as large, so the sum of the oblique segments from \(P_{1}\) to the original feet is greater, because each oblique segment, as a hypotenuse, is longer than the corresponding perpendicular from \(P_{1}\).

2) Moreover, the angles that the sides of the polygon make with any line \(G\) are such that the sums of their sines and of their cosines are both 0, so the same holds for the angles that the line \(G\) makes with the perpendiculars from \(P\). Hence the theorem:

\Sp{If \(n\) points in a plane are given, the point of least distance from them has this property: for the angles that the rays joining it to those \(n\) points make with any line, the sum of the sines and the sum of the cosines are both \(= 0\).}

The theorem can be extended to space (where polyhedra with faces of equal area come in), and likewise to the surface of a sphere. It can also be freed from an apparent restriction on its validity.''

\Head{\HeadMark{II49-h6193}{On the Center of Gravity of Curvature of Plane Curves}On the Center of Gravity of Curvature of Plane Curves.}
\textbf{12)} \Go{en-f-S2-127}{p. 127}, formula (61.) should read
\[\frac{1}{4}(U_{1}+U_{2}+\cdots+U_{n}) \text{ instead of } U_{1}+U_{2}+\cdots+U_{n}.\]

On \Go{en-f-S2-137}{p. 137}, line 2, the text now reads
\[+s^{2} \text{ instead of } -s^{2}.\]

\Head{\HeadMark{II49-h6196}{On Maximum and Minimum, etc. First Paper}On Maximum and Minimum, etc.\NL First Paper.}
\textbf{13)} \Go{en-f-S2-187}{p. 187}, note.

This note is also found in the French translation of \Name{Steiner}'s paper published in \Name{Liouville}'s Journal, but is missing from the later reprinting of the paper in \Name{Crelle}'s Journal. In its place the reprinting gives the following note, which sets the history of lemma (9.) of § 8 straight:

``Voyez le Tome II, \Go{en-f-S2-45}{p. 45} du Journal de Mr. \Name{Crelle}\Fn{Vol. I, \Go{en-f-S2-101}{p. 101} of this edition.}. --- L'histoire de ce théorème présente une singularité assez remarquable. Dû à \Name{Lexell}, ce théorème n'a été généralement connu que par les \Sp{Eléments de géométrie} de \Name{Legendre} qui, tout en l'attribuant à \Name{Lexell} ne le donne que d'une manière incomplète et paraît avoir été suivi par tous les auteurs qui en ont parlé après lui. Ayant été conduit dans le mémoire cité à reconnaître, \Sp{que le petit cercle, lieu des sommets de tous les triangles équivalents construits sur la même base, passe toujours par les deux points diamétralement opposés aux extrémités} \NFolio{S2}{732}\Sp{de la base}, je devais donc croire que ce complément indispensable pour les applications que j'avais en vue, n'était pas connu, et je fus confirmé dans cette erreur par tous ceux qui s'occupèrent plus tard du même sujet. Ce n'est que récemment que Mr. \Name{Liouville}, qui avait rendu compte du présent mémoire à l'académie des sciences de Paris, ayant eu l'idée de recourir au mémoire original de \Name{Lexell} (Acta Petropolitana, 1781, I, \Go{en-f-S2-112}{p. 112}) a reconnu que la proposition dont il s'agit y est énoncée d'une manière complète, et démontrée de deux manières différentes. On ne saurait deviner ce qui a pu porter \Name{Legendre} à mutiler le théorème donné par \Name{Lexell} et l'on doit être d'autant plus surpris que cette circonstance soit restée si longtemps inapperçue, que la même proposition a fait le sujet d'un mémoire d'\Name{Euler} (Nova acta Tom. X.) où elle se trouve démontrée d'une manière très élégante et purement géométrique. J'ajouterai que la démonstration donnée par cet illustre géomètre a beaucoup d'analogie avec celle que j'ai indiquée lors de la première publication du présent mémoire dans le Journal de Mr. \Name{Liouville} et qui est fondée sur des considérations qui appartiennent à la géométrie à trois dimensions.''\Qm{70}\Qt{70}{``See vol. II, \Go{en-f-S2-45}{p. 45} of Mr. Crelle's Journal. (Vol. I, \Go{en-f-S2-101}{p. 101} of this edition.) --- The history of this theorem presents a rather remarkable peculiarity. The theorem is due to Lexell, but became generally known only through the Eléments de géométrie of Legendre, who, though he attributes it to Lexell, gives it only in incomplete form and appears to have been followed by all the authors who have written about it since him. Having been led in the paper cited to recognize that the small circle that is the locus of the vertices of all triangles of equal area constructed on the same base always passes through the two points diametrically opposite the ends of the base, I was bound to believe that this addition, indispensable for the applications I had in view, was unknown, and I was confirmed in this error by everyone who later took up the same subject. Only recently did Mr. Liouville, who had reported on the present paper to the Academy of Sciences in Paris, think to consult Lexell's original paper (Acta Petropolitana, 1781, I, \Go{en-f-S2-112}{p. 112}) and recognize that the proposition in question is stated there in full and proved in two different ways. One cannot guess what could have led Legendre to mutilate the theorem given by Lexell, and there is all the more reason to be surprised that this went unnoticed for so long, since the same proposition was the subject of a paper by Euler (Nova acta Tom. X.) in which it is proved in a very elegant and purely geometric way. I will add that the proof given by that illustrious geometer has much in common with the one I outlined when the present paper was first published in Mr. Liouville's Journal, which is based on considerations belonging to geometry in three dimensions.''}

\textbf{14)} \Go{en-f-S2-203}{p. 203}, line 18 from the bottom. If the area becomes smaller than the area of the circle whose circumference equals the given arc, there is only one acute-angled segment left, so remark (I) needs some modification.

\Head{\HeadMark{II49-h6201}{On Maximum and Minimum, etc. Second Paper}On Maximum and Minimum, etc.\NL Second Paper.}
\textbf{15)} \Go{en-f-S2-249}{p. 249}, IV, 2. Both \Name{Steiner}'s manuscript and the French translation have ``greatest area'' instead of ``smallest area.'' But this is a mistake, since a triangle can have an arbitrarily large area under the conditions specified in the theorem.

Let \(a\), \(b\), \(c\) be the sides of the triangle, \(\gamma\) its given angle opposite the side \(c\), and \(d\) the given value of the difference \((a+b)-c\). Then we have
\[\begin{gathered} c^{2} = a^{2}+b^{2}-2ab\cos\gamma = (a+b)^{2}-4ab\cos^{2}\frac{\gamma}{2} = (c+d)^{2}-4ab\cos^{2}\frac{\gamma}{2}, \\ 4ab = \frac{(c+d)^{2}-c^{2}}{\cos^{2}\frac{\gamma}{2}} = \frac{(2c+d)d}{\cos^{2}\frac{\gamma}{2}}, \\ a+b = c+d, \quad (a-b)^{2} = \frac{c^{2}-(c+d)^{2}\sin^{2}\frac{\gamma}{2}}{\cos^{2}\frac{\gamma}{2}}. \end{gathered}\]

It follows that we must have
\[\begin{gathered} c \geqq (c+d)\sin\frac{\gamma}{2}, \text{ hence } \\ c \geqq \frac{d\sin\frac{\gamma}{2}}{1-\sin\frac{\gamma}{2}} \end{gathered}.\]
The smallest value that \(c\) can take is therefore the one for which \(a\), \(b\) become equal; and since the area of the triangle is \(\frac{1}{2}ab\sin\gamma\), we see from the expression for \(ab\) that the smallest \NFolio{S2}{733}area of the triangle corresponds to this smallest value of \(c\) as well, and that there is no maximum area at all.

If we set
\[c = a+b-d\]
in the expression for \(c^{2}\), we find
\[4ab\cos^{2}\frac{\gamma}{2}-2d(a+b)+d^{2} = 0\]
or, on setting
\[k = \frac{1}{2}\frac{d}{\cos^{2}\frac{\gamma}{2}}, \quad l = \frac{1}{2}\frac{d\sin\frac{\gamma}{2}}{\cos^{2}\frac{\gamma}{2}},\]
\[(a-k)(b-k) = l^{2}.\]

Among the pairs of values \(a\), \(b\) satisfying this relation, there are two in which \(a = b\), namely
\[a = k+l, \quad b = k+l\]
and
\[a = k-l, \quad b = k-l,\]
with \(k>l\). Now once we have found that among the triangles in question the isosceles one gives the smallest value of \(c\) and hence also the smallest value of \(a+b\), we might be led to conclude that the sides of that triangle containing the angle \(\gamma\) are equal to \((k-l)\). But
\[ab = a\left(k+\frac{l^{2}}{a-k}\right) = l^{2}+ka+\frac{l^{2}k}{a-k};\]
the first derivative of this expression for \(ab\) vanishes for \(a = k-l\), and the second is negative for the same value of \(a\), so the value of \(ab\) for \(a = k-l\), \(b = k-l\) is a \Sp{maximum.} It would follow that for the triangle in which \(a = k-l\), \(b = k-l\), not only is the third side a minimum, but the area is also a maximum, as stated in \Name{Steiner}'s text. The contradiction between this result and the one established above is cleared up by the fact that the two equations
\[\begin{gathered} a+b-c = d, \\ c^{2} = a^{2}+b^{2}-2ab\cos\gamma, \end{gathered}\]
if we take \(a = k-l\), \(b = k-l\), can be reconciled only by giving the quantity \(c\) a negative value. For we have
\[2(k-l) = \frac{d\left(1-\sin\frac{\gamma}{2}\right)}{\cos^{2}\frac{\gamma}{2}},\]
and hence
\[c = a+b-d = -\frac{d\left(1-\sin\frac{\gamma}{2}\right)\sin\frac{\gamma}{2}}{\cos^{2}\frac{\gamma}{2}};\]
\NFolio{S2}{734}this value of \(c\) also satisfies the second of the preceding equations. The triangle in which \(a = k-l\), \(b = k-l\) therefore does not satisfy the condition that the difference between the sum of the sides \(a\), \(b\) and the third side of the triangle is to be \(d\).

It may be that \Name{Steiner} was led by this or some similar faulty inference to the incorrect statement of his theorem.

The statement is already found, moreover, at an earlier place, in the table on \Go{en-f-S2-44}{p. 44} of this volume, under No. 19, so it does indeed seem to have been a real oversight.

\textbf{16)} \Go{en-f-S2-253}{p. 253}, line 20 from the top. Here \Name{Steiner} had a theorem (III.) in the manuscript that reads as follows.

``III. If, further, we take the particular case \(C = 2\pi\), the sides \(CA\) and \(CT\) coincide and the theorem reads:

If all the sides \(a\), \(b\), \(c \ldots\) of a polygon are given, its area is a maximum when all its vertices are equally far from a point \(C\), that is, when it is inscribed in a circle.''

Later \Name{Steiner} struck out this theorem, even though it is true, with the remark: ``Strictly speaking, this does not follow, for \(A\) and \(T\) need not coincide.'' It seems to me all the same that \Name{Steiner}'s reasoning is sound.

\textbf{17)} \Go{en-f-S2-253}{p. 253}, line 6 from the bottom. Here Steiner's manuscript still contains the theorem he struck out for the same reason as the previous one:

III. \Sp{If the perimeter \(s\) of an \(m\)-gon is given, the area is a maximum when it is equilateral and inscribed in a circle, that is, when it is regular.}'' By contrast,

\textbf{18)} on \Go{en-f-S2-254}{p. 254}, line 16 from the top, the theorem (8, III.) derived from it has been left in, and \Name{Steiner} makes the following marginal remark on it:

``Since the preceding theorems have been struck out, this one has no basis. But we can use theorem (I.) to get around this, by showing that no line \(L = s\) can join the sides of \(C\) and enclose as large an area as the circular arc. Or, if a point \(P\) is taken on \(L\), we must always have
\[CP = CA=CT.\]
Then theorem (II.) follows, and after it theorem (III.).''

\textbf{19)} \Go{en-f-S2-254}{p. 254}, line 8 from the bottom. At this place \Name{Steiner}'s manuscript has the following marginal remark, added later:

``In this way it seems possible to derive the main theorem from the fundamental theorem of the right triangle alone, provided one first derives from it the theorem on the quadrilateral whose sides are given.'' (For the proof of the latter theorem he refers to \Name{R. Simson}.)

\textbf{20)} \Go{en-f-S2-277}{p. 277}, line 2 from the top. Here \Name{Steiner} added the following remark, dated July 16, 1847, to his manuscript:

``Today this presentation strikes me as poor. The theorem that the lateral area \(S\) of every oblique prism equals \(\alpha\beta\cdot P\) is important and must be brought out and underlined. The proof, I now see, should go as follows:

Let the column be perpendicular to \(A\). From the midpoints of the sides (\(b\)) of \(B\), drop perpendiculars to \(A\), or to the sides (\(a\)) of \(A\). The lateral area is then
\[S = \Sigma(pa).\]
\NFolio{S2}{735}Now \(\alpha\) is the center of gravity of the midpoints of the sides \(a\) with weights \(a\). Hence the line \(\alpha\beta\) drawn from \(\alpha\) parallel to the lines \(p\), multiplied by the sum of all the \(a\), that is, by \(P\), equals \(\Sigma(pa)\), which equals \(S\), or
\[\alpha\beta\cdot \Sigma(a) = \Sigma(pa).\]
Thus however \(B\) may turn about the fixed point \(\beta\), \(S\) remains constant. And if we take \(B\) for a moment to be perpendicular to the column and turn \(A\) about \(\alpha\), \(S\) again remains constant, so it remains constant when \(A\) and \(B\) are both oblique as well.''

\textbf{21)} \Go{en-f-S2-305}{p. 305}. Among \Name{Steiner}'s surviving papers is the following further discussion of the note accompanying No. 72:

``These exceptions include, for example, the following two, as I have already pointed out elsewhere\Fn{Einfache Beweise der isoperimetrischen Lehrsätze (\Go{en-f-S2-91}{p. 91} of this volume).}: 1) when two of the three angles \(\alpha\), \(\beta\), \(\gamma\) are right angles, and 2) when one equals \(\frac{\pi}{2}\) and each of the others equals \(\frac{\pi}{3}\). Besides these two cases, Mr. \Name{Clausius}, a student, has now found two others and at the same time shown that no others are possible. His cases are: 3) when the angles are \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\), and 4) when they are \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\).

In these four cases the number of planes of symmetry and their relation to one another are as follows:

1) Let two of the three angles \(\alpha\), \(\beta\), \(\gamma\) be right angles, say \(\alpha = \beta = \frac{\pi}{2}\), and the third \(\gamma\) arbitrary. If, then, 1) \(\gamma\) is commensurable with \(\pi\), \(\gamma:\pi = 1:m\), there are \(m+1\) planes of symmetry in all, namely \(Z\) and \(m\) others that pass through the line \(z\). And if 2) \(\gamma\) is incommensurable with \(\pi\), every plane through \(z\) is a plane of symmetry, so that \(z\) is an axis of symmetry and \(Z\) a separate plane of symmetry besides. In case 1) the solid in its simplest shape is a regular \(m\)-sided prism or a regular symmetric \(m\)-sided double pyramid, and in case 2) a right cylinder or a right symmetric double cone.

2) When the angles \(\alpha\), \(\beta\), \(\gamma\) are \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{3}\), respectively, the solid has 6 planes of symmetry in all. They meet all together at a point \(C\), in pairs in 3 lines \(G_{2}\) at angles of \(\frac{\pi}{2}\), and in threes in 4 lines \(G_{3}\) at angles of \(\frac{\pi}{3}\). The simplest shape of the solid is a regular tetrahedron. If we describe a sphere about the common point \(C\) of the six planes of symmetry, the planes divide it into 24 equal triangles, each with the given angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{3}\). Around each of 6 points \(P_{2}\) lie 4 triangles, and around each of 8 points \(P_{3}\) lie 6 triangles; the points come from the 3 lines \(G_{2}\) and the 4 lines \(G_{3}\), respectively.

3) When the angles are \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\), the solid has 9 planes of symmetry in all, which meet in twos in 6 lines \(G_{2}\), in threes in 4 lines \(G_{3}\), and \NFolio{S2}{736}in fours in 3 lines \(G_{4}\). The simplest shapes of the solid are the cube and the regular octahedron. The sphere described about the point of intersection \(C\) of the planes is divided by them into 48 equal triangles with the given angles. They form a network of 26 points; 4 triangles lie around each of 12 of them, 6 around each of 8, and 8 around each of 6.

4) When the angles are \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{5}\), the solid has 15 planes of symmetry in all, which meet in twos in 15 lines \(G_{2}\), in threes in 10 lines \(G_{3}\), and in fives in 6 lines \(G_{5}\). In its simplest form the solid may be a regular dodecahedron or an icosahedron. The sphere \(C\) is cut by the 15 planes of symmetry into 120 equal triangles with the given angles, forming a network of 62 points that come from the lines \(G_{2}\), \(G_{3}\), \(G_{5}\). The triangles lie 4 to a point around 30 points \(P_{2}\), 6 to a point around 20 points \(P_{3}\), and 10 to a point around 12 points \(P_{5}\).

The three systems (2), (3), and (4) have the following further properties:

\Sp{System 2.} If any point \(a\) is taken here, then by virtue of the 6 planes of symmetry 6 points correspond to it at first, and by virtue of the same planes 18 points in turn correspond to these (including \(a\)). Thus there are 24 points \(a\) in all to consider, corresponding to one another with respect to the six planes. The 24 points are so situated:

\(\alpha\)) that they lie on a sphere \(C\) and are homologous points in the 24 triangles mentioned above;

\(\beta\)) that 8 sets of 6 each lie in a plane. The 8 planes form a regular octahedron and fall into two groups of 4 each. The 4 planes of each group together contain all 24 points and form a regular tetrahedron. Also the points lie four at a time in 6 planes, and these form a cube. The quadrilaterals determined by each set of 4 points are rectangles. These 6 planes and the earlier 8 bound a solid whose vertices are the 24 points and whose faces are 6 rectangles and 8 hexagons. The 8 planes of the hexagons are perpendicular in pairs to the 4 lines \(G_{3}\) and hence parallel in pairs, and the 6 planes of the rectangles are perpendicular in pairs to the 3 lines \(G_{2}\) and hence likewise parallel in pairs.

A plane cuts the whole system of symmetry in a complete quadrangle. Its vertices (\(P_{3}\)) come from the 4 axes \(G_{3}\), and the points of intersection of opposite sides (\(P_{2}\)) from the three axes \(G_{3}\). The sides of the quadrangle divide the plane into 18 parts, of which 6 are bounded. The 24 points \(a\) lie on 12 rays through \(C\), which meet the plane in 12 points \(\alpha\). One lies in each of the 6 bounded parts, and the others fall in 6 of the 12 unbounded parts. The 12 points \(\alpha\) have a definite harmonic dependence on one another with respect to the 6 sides of the quadrangle, so that given one of them, the other 11 are given. They can be constructed, for example, by means of the 6 points \(\beta\) at which the plane is cut by the 6 rays \(b\) that are perpendicular at \(C\) to the 6 planes of symmetry. These six rays are parallel to the edges of the regular tetrahedron determined by the system. Thus they lie three at a time in 4 planes (they are the intersections of those planes) and meet at angles of \(\frac{\pi}{3}\), and also in pairs at angles of \(\frac{\pi}{2}\). Further, the rays \(b\) are identical with the edge axes of the cube and octahedron, and are also the \NFolio{S2}{737}polar lines of the 6 planes of symmetry to which they are perpendicular. Likewise the 6 points \(\beta\) (or the complete quadrilateral of which they are the vertices) are the poles of the sides of the quadrangle just mentioned. The 4 planes in which the 6 rays \(b\) lie three at a time are perpendicular to the 4 axes or lines \(G_{3}\) above. These are the vertex axes of the cube and the face axes of the octahedron; for the 3 lines \(G_{2}\) the roles are reversed, respectively.

\Sp{System 3.} Here a sphere about \(C\) is divided into 48 equal triangles with the given angles \(\frac{\pi}{2}\), \(\frac{\pi}{3}\), \(\frac{\pi}{4}\). The triangles lie 8 to a point around 6 points \(P_{4}\), 6 to a point around 8 points \(P_{3}\), and 4 to a point around 12 points \(P_{2}\); these points come from the lines \(G_{2}\), \(G_{3}\), \(G_{4}\). Any point \(a\) we choose belongs to a system of 48 points that correspond to one another with respect to the 9 planes of symmetry, always lie on a sphere, and are homologous points in the 48 triangles. Corresponding to the 26 points \(P_{4}\), \(P_{3}\), \(P_{2}\), the 48 points \(a\) lie in planes as follows: \(\alpha\)) 6 sets of 8, \(\beta\)) 8 sets of 6, and \(\gamma\)) 12 sets of 4. The 6 planes (\(\alpha\)) form a cube, the 8 planes (\(\beta\)) an octahedron, and the 12 planes (\(\gamma\)) a rhombic dodecahedron. Further: the (\(\alpha\)) with the (\(\beta\)) form a 14-faced polyhedron bounded by 6 squares and 8 regular triangles, the (\(\alpha\)) with the (\(\gamma\)) an 18-faced polyhedron (6 squares and 12 hexagons), the (\(\beta\)) with the (\(\gamma\)) a 20-faced polyhedron (8 triangles and 12 hexagons), and finally the (\(\alpha\)), (\(\beta\)), (\(\gamma\)) taken together form a 26-faced polyhedron (6 octagons, 8 hexagons, and 12 quadrilaterals). This gives us 7 different polyhedra.

The planes (\(\beta\)) and (\(\gamma\)) may be taken alternately, only half of each set (hemihedry). 4 planes (\(\beta_{1}\)) form the tetrahedron, 6 planes (\(\gamma_{1}\)) the hexahedron. The 4 planes (\(\beta_{1}\)) with the 6 planes (\(\alpha\)) form a shape that occurs in crystals, as do (\(\gamma_{1}\)) with (\(\alpha\)); (\(\gamma_{1}\)) with (\(\beta_{1}\)); (\(\beta_{1}\)), (\(\gamma_{1}\)), and (\(\alpha\)); (\(\beta_{1}\)) with (\(\gamma\)); (\(\beta\)) with (\(\gamma_{1}\)); (\(\beta_{1}\)) with (\(\alpha\)) and (\(\gamma\)); (\(\gamma_{1}\)) with (\(\beta\)) and (\(\alpha\)).

The 9 planes of symmetry fall into 2 groups, one of 3 planes \(A\) and one of 6 planes \(B\). If in particular the point \(a\) is taken in a plane \(A\), only 24 points \(a\) arise. Corresponding to the points \(P_{4}\), \(P_{3}\), they lie 6 sets of 4 and 8 sets of 6 in a plane \(\alpha\) or \(\beta\). These planes form a solid bounded by 6 squares \(\alpha\) and 8 hexagons \(\beta\). If \(a\) is taken in a plane \(B\), this can be done in two ways: between \(P_{3}\) and \(P_{2}\) or between \(P_{3}\) and \(P_{4}\); in both cases there are 24 points \(a\). In the first case 6 sets of 8 lie in a plane \(\alpha\) and 8 sets of 3 in \(\beta\); the 12 planes \(\gamma\) disappear as before. In the second case 6 sets of 4 lie in \(\alpha\), 8 sets of 3 in \(\beta\), and 12 sets of 4 in \(\gamma\). If finally \(a\) falls at \(P_{2}\), there are only 12 points \(a\). They lie 6 sets of 4 in \(\alpha\) and 8 sets of 3 in \(\beta\); these \(6+8\) planes \(\alpha\), \(\beta\) form a solid that is a \Sp{corner-cut} cube or a corner-cut octahedron.

The plane triangles lying beneath the 48 spherical triangles form the 48-faced polyhedron (hexakisoctahedron). At each edge \(P_{3}P_{4}\) lie two triangles with two points \(P_{2}\) as their apices. If we raise the two \(P_{2}\) by equal amounts until the triangles lie in one plane, they form an isosceles quadrilateral \(P_{3}P_{2}P_{4}P_{2}\); the shorter legs meet at \(P_{3}\), the longer ones at \(P_{4}\). This gives a crystal with 6, 8, and 12 vertices \(P_{4}\), \(P_{3}\), and \(P_{2}\) and with 24 faces \(g\) that are isosceles quadrilaterals. It is no longer inscribed in a sphere, but is circumscribed about one. The system of the 24 bounding faces \(g\), combined with the earlier ones, gives various shapes that occur in crystals.

If, further, we let each pair of triangles meeting at an edge \(P_{2}P_{4}\) fall into one plane (become \Sp{one} triangle), then the vertices \(P_{2}\) come to lie on edges and \NFolio{S2}{738}disappear, so that the crystal has \(6+8\) vertices and 24 triangles as faces (tetrakishexahedron). If each pair of triangles at the edges \(P_{2}P_{3}\) falls into one plane (into \Sp{one} triangle), the vertices \(P_{2}\) again disappear, and the result is the triakisoctahedron, with 6 vertices where six edges meet, 8 where three meet, and 24 triangular faces. --- If we fix 4 alternating vertices of the 8 where three edges meet and keep their 12 faces fixed, these become isosceles quadrilaterals, and the crystal is the trapezoidal dodecahedron with 14 vertices (4 and 4 where three edges meet, and 6 where four meet).

\Sp{System 4.} In this system, among the 15 axes \(G_{2}\) there are 5 sets of 3 that are perpendicular to one another. The edges of the dodecahedron lie opposite one another in pairs and are parallel. Among these there are 5 sets of 3 pairs that are at right angles to one another, and the same holds for the associated 3 axes \(G_{2}\). Thus 5 octahedra can be inscribed in the dodecahedron, with their vertices at the midpoints of the edges.

There are 4 faces at each edge \(K\) of the dodecahedron; two have it as a side. In the 4 faces, the vertices or diagonals nearest the edge form a square; the 6 squares of the 3 associated pairs of edges form a cube. Consequently 5 cubes can be inscribed in the dodecahedron with their vertices at its vertices; and consequently the 10 diagonals of the dodecahedron form the 4 diagonals of a cube 5 times.

Each of the 6 axes \(G_{5}\) is perpendicular to two opposite parallel faces. The plane midway between these passes through the midpoints of 5 pairs of opposite edges, hence through 5 axes \(G_{2}\), to which the axis \(G_{5}\) is thus perpendicular. So the 15 \(G_{2}\) lie 5 at a time in 6 planes and are perpendicular to the 6 axes \(G_{5}\). (Since the regular pentagon has no proper center, the \(G_{5}\) are not proper axes either. --- Could this perhaps be why the dodecahedron and the icosahedron are not crystal forms?!). --- If we take the whole system of planes and axes as a pencil and cut it by a plane, the 6 planes just mentioned give 6 lines that meet in 15 points \(P_{2}\) corresponding to the 15 lines \(G_{2}\). In an elliptic involution net, the 15 points \(P_{2}\) are mutually associated by polarity in 5 sets of 3, just like the 15 rays \(G_{2}\). The 6 axes \(G_{5}\) give 6 points \(P_{5}\), which are the poles of those 6 lines. In every elliptic involution net, then, there must be infinitely many such closed systems of 5 sets of 3 associated points, each of which agrees with the dodecahedron or the icosahedron, or rather indicates its nature and gives the relative position of its axes. Thus any three associated points determine the other 4 sets of three, or there are only \Sp{two} different systems, as one can easily see from the dodecahedron, since the edges are parallel to the axes \(G_{2}\). The edge at the endpoint of an axis can therefore indeed have only two directions, and must be parallel to one or the other of the associated axes. (But how are the other 4 sets of three points to be found? ---)

\Head{\HeadMark{II49-h6242}{On Some Theorems in Solid Geometry}On Some Theorems in Solid Geometry.}
\textbf{22)} \Go{en-f-S2-316}{p. 316}, eq. (14) should read
\[H\gamma \text{ instead of } \frac{2}{3}H\gamma.\]

On \Go{en-f-S2-317}{p. 317}, line 3 from the top, the following must still be added to the formula for \(k\):
\[+\frac{2}{3}H\gamma.\]

\Head{\HeadMark{II49-h6245}{Geometric Theorems}Geometric Theorems.}
\textbf{23)} \Go{en-f-S2-371}{p. 371}, line 7 from the top. According to \Name{Hesse} (\Name{Crelle}'s Journal, XXVI, p. 175), of the 27 points \(P\), three lie on a straight line not in 108 cases but in only 81.

\NFolio{S2}{739}\Head{\HeadMark{II49-h6247}{Theorems on Curves of the Second and Third Orders}Theorems on Curves of the Second and Third Orders.}
\textbf{24)} \Go{en-f-S2-377}{p. 377}, line 12 from the top. The grouping of the 9 points of osculation, \(3R+6J\), is no different from that of the nine points of inflection of a curve of the third order. The four systems \(K_{1}\) correspond to the syzygetic triangles, and of these, as is well known, one has three real sides, one has only one, and the other two have none at all. On this account \Name{Steiner}'s assertions would need correcting. The same applies to the theorems under (III) on \Go{en-f-S2-380}{p. 380}, and to the assertion that the converse of the final theorem (2) also holds.

\Head{\HeadMark{II49-h6249}{Elementary Solution of a Geometric Problem, etc}Elementary Solution of a Geometric Problem, etc.}
\textbf{25)} \Go{en-f-S2-417}{p. 417}, line 8 from the bottom. The number (7776) given here for the conic sections that touch five given conic sections is incorrect, since improper solutions have been counted as well; it is instead 3264. (Cf. \Name{Clebsch-Lindemann}, Vorlesungen über analyt. Geometrie, vol. 1, \Go{en-f-S1-403}{p. 403}.)

Among \Name{Steiner}'s surviving papers is the following addition to this article:

``§ II, 7, \(\alpha\). The following problems are connected with this theorem.

1) The angle \(a\) at the apex of a triangle (Plate XXIII \Go{en-fig-II49.4}{Fig. 4}) is given in a fixed position, and so is a point \(\alpha\) on the base \(bc\). Determine the base so that the perimeter is a \Sp{minimum}.

\Figs{\OneFig{II49.4}{4}}
Solution: \Sp{The bisectors of angles \(b\) and \(c\) and the perpendicular to \(bc\) at \(\alpha\) must meet at a point \(A\).}

2) To circumscribe about a given triangle \(\alpha\beta\gamma\) another triangle \(abc\) of least perimeter.

3) If an arbitrary triangle \(abc\) is given, there is a definite other triangle \(\alpha\beta\gamma\) about which it is circumscribed in such a way that it has the least perimeter of all the triangles circumscribed about that triangle, and this triangle \(\alpha\beta\gamma\) is easy to find.

4) If the base \(bc\) of a triangle \(abc\) (Plate XXIII \Go{en-fig-II49.5}{Fig. 5}) is to lie on a fixed line \(G\), the apex on a fixed line \(H\), and the legs \(ab\) and \(ac\) are to pass through two fixed points \(\gamma\) and \(\beta\), respectively, under what conditions is the perimeter a minimum?

\Figs{\OneFig{II49.5}{5}}
Solution: The bisecting rays of the exterior angles at \(a\) and \(b\) must meet the perpendicular to \(ab\) at \(\gamma\) in one and the same point; the same holds for the other side \(ac\). For this also fixes a point \(\alpha\) on the base \(bc\) such that \(abc\), as a triangle circumscribed about \(\alpha\beta\gamma\), has the least perimeter of all. --- (Admittedly, the solution is not general, because choosing \(G\), \(H\), and \(\beta\) already determines the point \(\gamma\).)''

\Head{\HeadMark{II49-h6259}{Problems and Theorems}Problems and Theorems.}
\textbf{26)} \Go{en-f-S2-442}{p. 442}, line 3. Here \Name{Steiner}'s manuscript reads: ``If only 8 of the points in question fell at each point of inflection, 132 proper solutions would still remain; but if 9 or 10 fall at each, there are only 108 or 84 proper solutions.''

\Head{\HeadMark{II49-h6261}{New Ways of Determining Curves of the Second Order}New Ways of Determining Curves of the Second Order.}
\textbf{27)} \Go{en-f-S2-454}{p. 454}, line 3 from the top. Here too the two cases should have been distinguished. In the first case \(l\) is determined by the proportion
\[l:AB = \beta:\gamma,\]
\NFolio{S2}{740}whereas in the other we have
\[l:AB = \alpha:\gamma.\]

\Go{en-f-S2-461}{p. 461}, § 6. The formulas for \(\lambda\), \(\lambda_{1}\), \(\lambda_{2}\) are not correct; they should read:
\[\begin{aligned} \lambda^{2} &= \frac{\mathfrak{d}}{2\mathfrak{ab}}(2\mathfrak{abd}-\mathfrak{a}a^{2}+\mathfrak{b}b^{2}-\mathfrak{d}d^{2}), \\ \lambda_{1}^{2} &= \frac{\mathfrak{b}}{2\mathfrak{ad}}(2\mathfrak{abd}-\mathfrak{a}a^{2}+\mathfrak{b}b^{2}-\mathfrak{d}d^{2}), \\ \lambda_{2}^{2} &= \frac{\mathfrak{a}}{2\mathfrak{bd}}(2\mathfrak{abd}-\mathfrak{a}a^{2}+\mathfrak{b}b^{2}-\mathfrak{d}d^{2}). \end{aligned}\]

\Go{en-f-S2-464}{p. 464} (No. 3). This proportion should read
\[\alpha^{2}:\beta^{2} = yB:yA;\]
the others should be corrected accordingly.

\Go{en-f-S2-466}{p. 466}, line 6 from the bottom. The circle \(B_{y}^{2}\) is not real at all, since every line through \(A\) cuts it in imaginary (focal) points.

\Head{\HeadMark{II49-h6266}{General Considerations on Conic Sections That Touch Each Other Doubly}General Considerations on Conic Sections That Touch Each Other Doubly.}
\textbf{28)} \Go{en-f-S2-473}{p. 473}, line 5 from the bottom. Against what is said here, note that the point \(m\) lying outside \(X_{1}\) cannot be the pole of \(X_{1}\) with respect to \(X\), since \(X_{1}\) is a tangent to \(X^{2}\) (cf. \Go{en-f-S2-472}{p. 472}, II, 2). For similar reasons the theorem on

\Go{en-f-S2-475}{p. 475}, line 19 from the bottom, cannot be correct either.

\Go{en-f-S2-481}{p. 481}, No. (2). Here too, as in 3), there are only four solutions if we leave out the degenerate conic sections in both cases.

\Head{\HeadMark{II49-h6270}{General Properties of Algebraic Curves}General Properties of Algebraic Curves.}
\textbf{29)} \Go{en-f-S2-495}{p. 495}, formula (3). Here it should read
\[3g(g-2) \text{ instead of } 3g(g-1).\]

\Head{\HeadMark{II49-h6272}{On Algebraic Curves That Have a Center}On Algebraic Curves That Have a Center.}
\textbf{30)} On \Go{en-f-S2-504}{p. 504}, line 11 from the bottom, the text now reads
\[\nu(\nu+1)-1 \text{ instead of } \nu(\nu+1),\]
and likewise on

\Go{en-f-S2-505}{p. 505}, line 13 from the top,
\[\frac{1}{2}m(m+4) \text{ instead of } \frac{1}{2}m(m+2)\]
and
\[\frac{1}{2}[m(m+4)-1] \text{ instead of } \frac{1}{2}[m(m+2)+1].\]
(The incorrect formulas seem to be due to a mere slip of the pen; the expressions in lines 16 and 17 on \Go{en-f-S2-505}{p. 505} are correct again.)

On \Go{en-f-S2-521}{p. 521}, line 9 from the bottom, the text now reads
\[\mathfrak{R} \text{ instead of } R.\]

On \Go{en-f-S2-537}{p. 537}, line 15 from the top, the following change was needed:
\[J^{9} \text{ in } J^{6}.\]

\NFolio{S2}{741}\Go{en-f-S2-557}{p. 557}, line 10 from the bottom. Here the text now reads:

\Center{which touches the base at \(a\) (instead of at \(P\)).}
\Head{\HeadMark{II49-h6279}{On the Bitangents of the Curve of the Fourth Degree}On the Bitangents of the Curve of the Fourth Degree.}
\textbf{31)} \Go{en-f-S2-610}{p. 610}, VII. Since a curve of the fifth degree can always be drawn through 20 points, the proposition stated here says nothing. The same applies to propositions (VIII, IX) on \Go{en-f-S2-611}{p. 611}.

\Head{\HeadMark{II49-h6281}{Two Special Surfaces of the Fourth Order}Two Special Surfaces of the Fourth Order.}
\textbf{32)} The surface discussed under (I.) is the one now commonly called ``\Sp{\Name{Steiner}'s surface}.'' \Name{Steiner} had worked on it especially during his stay in Rome (1844), and so used to speak of it as his ``Roman surface,'' but he never published anything about it. For he still had doubts whether the surface really was, as he had found by considerations that did not satisfy him, of the fourth degree and not perhaps of the sixth. He thought it possible, that is, that the intersection of the surface with each of its tangent planes might consist of two real conic sections and one that always remained imaginary, so that the surface, as he put it, would be accompanied by a ``ghost.'' He was so vexed that he could not clear up this point by his usual way of reasoning that for a long time he could not bring himself to put the matter to an analyst to check. It was only about a year before his death that he spoke to me about his surface and asked me to verify analytically what he had found about it. This was not difficult. If
\[\varphi_{1} = 0, \quad \varphi_{2} = 0, \quad \varphi_{3} = 0\]
are the equations in ordinary coordinates of three surfaces of the second order that pass through seven given points, every other surface of the same order through the same points has the equation
\[\lambda\varphi_{1}+\mu\varphi_{2}+\nu\varphi_{3} = 0,\]
where \(\lambda\), \(\mu\), \(\nu\) are variable parameters. Now, according to the theorem that \Name{Steiner} starts from---which, incidentally, had already been found and proved analytically by \Name{O. Hesse} (\Name{Crelle}'s Journal, vol. 18, p. 110)---each such surface has a pole with respect to a given surface \(F_{0}^{2}\) and a fixed point \(A\) taken on it. For the coordinates (\(x\), \(y\), \(z\)) of this pole we find expressions of the form
\[x = \frac{F_{1}(\lambda, \mu, \nu)}{F(\lambda, \mu, \nu)}, \quad y = \frac{F_{2}(\lambda, \mu, \nu)}{F(\lambda, \mu, \nu)}, \quad z = \frac{F_{3}(\lambda, \mu, \nu)}{F(\lambda, \mu, \nu)},\]
where \(F\), \(F_{1}\), \(F_{2}\), \(F_{3}\) are integral and homogeneous functions of the second degree in \(\lambda\), \(\mu\), \(\nu\). From these expressions the properties of \Name{Steiner}'s surface stated in the text can then easily be deduced.

\Name{Steiner} made no use of what I wrote out for him then. But not long afterward, when my friend \Name{Kummer}, in an investigation ``über Flächen vierten Grades, auf welchen Schaaren von Kegelschnitten liegen,''\Qm{71}\Qt{71}{``On surfaces of the fourth degree on which families of conic sections lie.''} had likewise discovered the remarkable surface in question, I told him what I had learned about it from \Name{Steiner}. Referring to this when he read the paper mentioned at the Academy (on July 16, 1863), Mr. \Name{Kummer} described the surface as one discovered by \Name{Steiner}. This led me \NFolio{S2}{742}to give a full account at the same session of the Academy of what I knew of \Name{Steiner}'s investigations of the surface. Since then geometers have often worked on \Name{Steiner}'s surface: besides \Name{Kummer}, notably \Name{Schröter}, \Name{Cremona}, and \Name{Clebsch}. The brief note about it that I thought I ought to include in this edition of \Name{Steiner}'s works agrees in essentials with the one I gave in the Berlin Academy's Monatsbericht for 1863 (\Go{en-f-S2-337}{p. 337}). The minor differences come from the fact that at the time I reported from memory, whereas now I was able to follow closely the written account I have mentioned, which I made for \Name{Steiner}.

\Name{Steiner} put the problem given under (II.) to me in the course of an investigation he had undertaken on confocal surfaces of the second degree (1860). In deriving the equation of the surface so defined, I found that when it really is of the fourth degree, namely, when the given surface of the second degree has a center without being a conical surface, it can be constructed geometrically with the help of a second surface of the same degree, closely related to the given one, just as \Name{Fresnel}'s wave surface can be constructed by means of an ellipsoid. If the given surface of the second degree has no center, or if it is a conical surface, the surface defined by \Name{Steiner} is of lower than the fourth degree.

To cover all cases, take the equation of the given surface, referred to an orthogonal system of axes, in the form
\[F = Ax^{2}+By^{2}+Cz^{2}+2A_{1}x+2B_{1}y+2C_{1}z+D = 0.\]
If we then set
\[\begin{aligned} G &= (B+C)(Ax^{2}+2A_{1}x)+(C+A)(By^{2}+2B_{1}y)+(A+B)(Cz^{2}+2C_{1}z) \\ &\quad +(A+B+C)D-A_{1}^{2}-B_{1}^{2}-C_{1}^{2}, \\ H &= BC(Ax^{2}+2A_{1}x)+CA(By^{2}+2B_{1}y)+AB(Cz^{2}+2C_{1}z) \\ &\quad +(BC+CA+AB)D-(B+C)A_{1}^{2}-(C+A)B_{1}^{2}-(A+B)C_{1}^{2}, \\ K &= ABCD-BCA_{1}^{2}-CAB_{1}^{2}-ABC_{1}^{2}, \end{aligned}\]
the equation of the surface sought is
\[GH-KF = 0.\]

In the general case described we can take
\[A_{1} = B_{1} = C_{1} = 0, \quad D = -1;\]
if we then set
\[\alpha = \frac{1}{B}+\frac{1}{C}, \quad \beta = \frac{1}{C}+\frac{1}{A}, \quad \gamma = \frac{1}{A}+\frac{1}{B},\]
the equation of the surface takes the form
\[(x^{2}+y^{2}+z^{2})(\alpha x^{2}+\beta y^{2}+\gamma z^{2})-\alpha(\beta+\gamma)x^{2}-\beta(\gamma+\alpha)y^{2}-\gamma(\alpha+\beta)z^{2}+\alpha\beta\gamma = 0.\]
Thus if \(A\), \(B\), \(C\) are all three positive, the surface is a \Name{Fresnel} wave surface, and in the other cases too it can be constructed in much the same way as that surface.

\ShortRule
\Head{\HeadMark{II49-h6288}{Concluding Remark}Concluding Remark.}
In the papers of this second volume, theorems are stated without proof in such profusion that, if the revision was not to take an inordinate amount of time, I had to forgo from the outset any thorough check of their correctness. This is true in particular \NFolio{S2}{743}of the investigations relating to the general theory of algebraic curves and surfaces, whose results, \Name{O. Hesse} said, are like \Name{Fermat}'s theorems in being riddles for contemporaries and posterity alike. But even in the most carefully worked-out papers, among which I single out the one on the center of gravity of curvature of plane curves and those on maximum and minimum, doubts arose in many places about individual propositions. Not all of these could be discussed in the foregoing notes unless the notes were to grow into a full commentary. The reader may see, for example, from note (15) how much discussion a mistake in a very simple theorem required if it was to be cleared up completely. Likewise, the propositions given on \Go{en-f-S2-71}{p. 71} under No. 13, which contain the most substantial errors, prompted me to write a note that I have set aside because it had turned into a short paper on pedal curves. But how much work went into revising the papers in this volume, despite the limitation mentioned, may be judged from the fact that the notes that Mr. \Name{Kiepert} sent me run to 34 folio pages by themselves. Most of the inaccuracies I noticed were, to be sure, mere oversights or matters of style, and the changes made have therefore not been listed in the notes. As in the first volume, I have recorded changes only where a comparison of the original text with the reprint would not immediately show the reason for the change. When an error I noticed could be corrected by referring to a later work by another geometer---as, for example, in the case of the one indicated in note 23)---I have done so.

\Right{W.}
\ShortRule
\Head{\HeadMark{II49-h6292}{Further Corrections to the First Volume}Further Corrections to the First Volume.}
\Go{en-f-S2-11}{p. 11}, VIII. Here it should read:

\noindent ``consists of three curves of the second degree'' instead of ``is a plane curve of the second degree.'' \Name{Magnus} (Sammlung von Aufgaben und Lehrsätzen aus der analytischen Geometrie des Raumes, \Go{en-f-S2-332}{p. 332} had already called attention to this.

p. 14, line 5. Read

\Center{\Go{en-f-S2-271}{p. 271} instead of 270.}
On \Go{en-f-S2-103}{p. 103}, line 6, Nova acta Petropolitana is wrongly cited (following \Name{Legendre}) instead of Acta Petropol. 1781, I, \Go{en-f-S2-112}{p. 112}, as \Name{Baltzer} (Elemente der Mathematik, II, fifth book, Sphärik) has already noted.

\Go{en-f-S2-128}{p. 128}, theorem 10. There should have been a reference here to \Go{en-f-S2-454}{p. 454}, on account of the correction to the theorem given there by \Name{Steiner} under (78).

\Go{en-f-S2-527}{p. 527}, note 25) should read

\Center{had to instead of must.}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Steiner wrote in German, in four papers in French and in one in Italian. An entry gives his German words first, then the French and the Italian ones, and beside them the English of the translation. It leads to a page of the print on which one of the words stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term; where that work has another word, it stands in parentheses. Where no work is named, the word is ordinary mathematical English or our own rendering. Several of his words were new when he used them, and some have been replaced since; the remark then gives today's word.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{The elements and the fundamental forms}
\TermRow{1}{Gerade, gerade Linie; droite, ligne droite; retta}{straight line; line}{S1-22}{I, p.~22. \Go{ref-7}{[7] Reye}, p.~23; \Go{ref-4}{[4] Cremona}, p.~13. A line without end in both directions.}
\TermRow{2}{Strahl}{ray}{S1-233}{I, p.~233. \Go{ref-7}{[7] Reye}, p.~22; \Go{ref-4}{[4] Cremona}, p.~13. A whole straight line, without end in both directions, seen as belonging to a pencil.}
\TermRow{3}{Strahlbüschel}{pencil of rays; pencil}{S1-235}{I, p.~235. \Go{ref-6}{[6] Lachlan}, p.~48}
\TermRow{4}{ebener Strahlbüschel, Strahlbüschel in der Ebene}{plane pencil of rays; pencil of rays in the plane}{S1-235}{I, p.~235. \Go{ref-4}{[4] Cremona}, p.~23 (\emph{flat pencil}); \Go{ref-7}{[7] Reye}, p.~22 (\emph{sheaf of rays}). All straight lines of a plane through one point: flat pencil in Cremona's English, sheaf of rays in Reye's.}
\TermRow{5}{Strahlbüschel im Raume}{pencil of rays in space}{S1-235}{I, p.~235. \Go{ref-7}{[7] Reye}, p.~23 (\emph{bundle of rays}). All straight lines of space through one point; often he says only „Strahlbüschel“. Today a bundle.}
\TermRow{6}{Ebenenbüschel}{pencil of planes}{S1-235}{I, p.~235. \Go{ref-4}{[4] Cremona}, p.~23 (\emph{axial pencil}); \Go{ref-7}{[7] Reye}, p.~22 (\emph{sheaf of planes}); \Go{ref-11}{[11] Veblen and Young}, p.~54. All planes through one straight line, its axis.}
\TermRow{7}{Gebilde; Grundgebilde; Raumgebilde}{form; fundamental form; form in space}{S1-237}{I, p.~237. \Go{ref-4}{[4] Cremona}, p.~23 (\emph{geometric forms}); \Go{ref-7}{[7] Reye}, p.~22 (\emph{primitive forms}). The line, the plane pencil, the pencil of planes, the plane and the pencil in space, each seen as made up of its elements.}
\TermRow{8}{Gestalt}{figure; shape}{S1-150}{I, p.~150. In the title of the book of 1832: the figures of geometry, as they depend on one another.}
\TermRow{9}{Element; Elementenpaar}{element; pair of elements}{S1-99}{I, p.~99. \Go{ref-4}{[4] Cremona}, p.~23; \Go{ref-7}{[7] Reye}, p.~26}
\TermRow{10}{beziehen (auf einander); Beziehung; Beziehungssystem}{relate (to each other); relation; system of relation}{S1-11}{I, p.~11. \Go{ref-7}{[7] Reye}, p.~22 (\emph{correlated}). Two forms are related when every element of the one has its element in the other.}
\TermRow{11}{entsprechend; entsprechende Elemente; correspondant}{corresponding; corresponding elements}{S1-3}{I, p.~3. \Go{ref-4}{[4] Cremona}, p.~14 (\emph{corresponding points}); \Go{ref-7}{[7] Reye}, p.~54 (\emph{corresponding points})}
\TermRow{12}{projectivisch}{projective; projectively}{S1-235}{I, p.~235. \Go{ref-7}{[7] Reye}, p.~53; \Go{ref-4}{[4] Cremona}, p.~34. His word for forms that arise from one another by projections and sections.}
\TermRow{13}{perspectivisch; perspectivische Lage; perspectivischer Durchschnitt}{perspective, in perspective; perspective position; perspective intersection}{S1-19}{I, p.~19. \Go{ref-7}{[7] Reye}, p.~53; \Go{ref-4}{[4] Cremona}, p.~23. Projective forms that lie so that corresponding elements lie in one another, or meet on one line, or pass through one point.}
\TermRow{14}{schief; schiefe Lage; schiefliegend}{oblique; oblique position; lying obliquely}{S1-VII}{I, p.~VII. Of projective forms that are not in perspective.}
\TermRow{15}{schiefe Projection}{skew projection}{S1-401}{I, p.~401. \Go{ref-5}{[5] Emch}, p.~475. The images of a plane on another by the lines that meet two fixed lines; the first general quadratic transformation.}
\TermRow{16}{Projection; Projectionspunct; Projectionsstrahl; projection}{projection; point of projection; projecting ray}{S1-10}{I, p.~10. \Go{ref-4}{[4] Cremona}, p.~34; \Go{ref-7}{[7] Reye}, p.~22 (\emph{projector})}
\TermRow{17}{Parallelstrahl; Durchschnitte der Parallelstrahlen}{parallel ray; intersections of the parallel rays}{S1-241}{I, p.~241. \Go{ref-4}{[4] Cremona}, p.~310 (\emph{vanishing points}). The points that answer to the infinitely distant ones; vanishing points in Cremona's English.}
\TermRow{18}{gleichliegend; ungleichliegend}{in like position; in unlike position}{S1-271}{I, p.~271. Of two projective forms whose corresponding elements follow each other in the same or in the opposite direction.}
\TermRow{19}{projectivisch gleich, congruent; projectivisch ähnlich}{projectively equal, congruent; projectively similar}{S1-269}{I, p.~269. \Go{ref-4}{[4] Cremona}, p.~87 (\emph{similar ranges}); \Go{ref-7}{[7] Reye}, p.~26}
\TermRow{20}{Doppelverhältniss}{double ratio}{S1-244}{I, p.~244. \Go{ref-7}{[7] Reye}, p.~65 (\emph{double-ratio}); \Go{ref-4}{[4] Cremona}, p.~51 (\emph{anharmonic ratio}); \Go{ref-8}{[8] Salmon, conics}, p.~55 (\emph{anharmonic ratio}). The quotient of two ratios, today the cross ratio.}
\TermRow{21}{harmonisch; vier harmonische Puncte, Strahlen, Ebenen; harmonique; armonico}{harmonic; four harmonic points, rays, planes}{S1-7}{I, p.~7. \Go{ref-4}{[4] Cremona}, p.~40; \Go{ref-7}{[7] Reye}, p.~37}
\TermRow{22}{zugeordnet; zugeordnete harmonische Puncte}{associated; associated harmonic points}{S1-245}{I, p.~245. \Go{ref-4}{[4] Cremona}, p.~46 (\emph{conjugate}); \Go{ref-6}{[6] Lachlan}, p.~26 (\emph{conjugate}). Of the pairs among four harmonic elements and the like; today conjugate.}
\TermRow{23}{conjugirt; conjugué}{conjugate}{S1-123}{I, p.~123. \Go{ref-8}{[8] Salmon, conics}, p.~92; \Go{ref-4}{[4] Cremona}, p.~46}
\TermRow{24}{unendlich entfernt; im Unendlichen; à l'infini; all'infinito}{infinitely distant; at infinity}{S1-6}{I, p.~6. \Go{ref-7}{[7] Reye}, p.~22; \Go{ref-4}{[4] Cremona}, p.~13}
\TermRow{25}{Dualität; Reciprocität}{duality; reciprocity}{S1-229}{I, p.~229. \Go{ref-4}{[4] Cremona}, p.~28; \Go{ref-7}{[7] Reye}, p.~27}
\TermRow{26}{Porisma}{porism}{S1-19}{I, p.~19. \Go{ref-4}{[4] Cremona}, p.~306. He says of what kind they are on p. 294: something moves according to a law, and something else then keeps a law too.}
\TermRow{27}{Involution}{involution}{S1-233}{I, p.~233. \Go{ref-4}{[4] Cremona}, p.~101; \Go{ref-7}{[7] Reye}, p.~150. The name comes from Desargues.}
\TermRow{28}{Spielraum}{range of positions, room}{S1-278}{I, p.~278. The positions that are possible under the conditions.}
\Subhead{Points, lines, polygons, solids}
\TermRow{29}{Durchschnitt; Durchschnittspunct, Schnittpunct, Schneidepunct; Durchschnittslinie; intersection; intersezione}{intersection; point of intersection; line of intersection}{S1-4}{I, p.~4. \Go{ref-4}{[4] Cremona}, p.~14}
\TermRow{30}{vollständiges Vierseit; quadrilatero completo}{complete quadrilateral}{S1-287}{I, p.~287. \Go{ref-4}{[4] Cremona}, p.~29; \Go{ref-7}{[7] Reye}, p.~43. Four lines and the six points in which they meet.}
\TermRow{31}{vollständiges Viereck}{complete quadrangle}{S1-288}{I, p.~288. \Go{ref-4}{[4] Cremona}, p.~29; \Go{ref-7}{[7] Reye}, p.~37. Four points and the six lines that join them.}
\TermRow{32}{Viereck; Vieleck, Polygon; n-Eck; quadrilatère; polygone; quadrilatero}{quadrilateral; polygon; n-gon}{S1-8}{I, p.~8. \Go{ref-2}{[2] Casey}, p.~20; \Go{ref-8}{[8] Salmon, conics}, p.~31}
\TermRow{33}{vollständiges n-Seit, vollständiges n-Eck; einfaches n-Eck}{complete n-side; complete n-gon; simple n-gon}{S1-288}{I, p.~288. \Go{ref-4}{[4] Cremona}, p.~30}
\TermRow{34}{Dreiseit; Hauptdreiseit}{trilateral; principal trilateral}{S1-297}{I, p.~297. \Go{ref-4}{[4] Cremona}, p.~31; \Go{ref-7}{[7] Reye}, p.~216. A triangle seen as three lines.}
\TermRow{35}{n-Flach; n-Kant; Dreiflach}{n-face; n-edge; three-face}{S1-396}{I, p.~396. \Go{ref-4}{[4] Cremona}, p.~31 (\emph{complete n-edge}). Figures in space or in a pencil, seen as n planes or as n lines.}
\TermRow{36}{Hauptpunct; Hauptgerade; Hauptstrahl; Hauptebene; Hauptdreieck}{principal point; principal line; principal ray; principal plane; principal triangle}{S1-411}{I, p.~411. \Go{ref-5}{[5] Emch}, p.~475 (\emph{fundamental points}). Of the skew projection; today the fundamental points and lines of a quadratic transformation.}
\TermRow{37}{Körperwinkel; Trieder; Tetraëder}{solid angle; trihedron; tetrahedron}{S1-39}{I, p.~39. \Go{ref-10}{[10] Salmon, space}, p.~37; \Go{ref-4}{[4] Cremona}, p.~28 (\emph{trihedral})}
\TermRow{38}{Kante; Ecke; Seitenfläche; Grundfläche}{edge; vertex; face; base}{S1-3}{I, p.~3. \Go{ref-10}{[10] Salmon, space}, p.~35}
\TermRow{39}{Flächenwinkel}{dihedral angle}{S1-7}{I, p.~7. \Go{ref-7}{[7] Reye}, p.~145; \Go{ref-3}{[3] Coolidge}, p.~227. The angle between two planes.}
\TermRow{40}{Säule; prismatische Säule; Prisma}{column; prismatic column; prism}{S2-46}{II, p.~46. A prism without ends.}
\TermRow{41}{Pyramide; Doppelpyramide; Spitze}{pyramid; double pyramid; apex}{S1-5}{I, p.~5}
\TermRow{42}{Grundlinie; Schenkel; Scheitel; Höhe; Perpendikel, Loth; base; sommet; perpendiculaire; vertice; perpendicolare}{base; side (of an angle), leg (of a triangle); vertex; altitude; perpendicular}{S1-103}{I, p.~103. \Go{ref-2}{[2] Casey}, p.~33; \Go{ref-6}{[6] Lachlan}, p.~44}
\TermRow{43}{gleichseitig; gleichschenklig; rechtwinklig}{equilateral; isosceles; right-angled}{S1-13}{I, p.~13. \Go{ref-2}{[2] Casey}, p.~20}
\TermRow{44}{eingeschrieben; umschrieben; inscrit; circonscrit; inscritto; circoscritto}{inscribed; circumscribed}{S1-15}{I, p.~15. \Go{ref-8}{[8] Salmon, conics}, p.~43; \Go{ref-4}{[4] Cremona}, p.~94}
\TermRow{45}{Transversale}{transversal}{S1-19}{I, p.~19. \Go{ref-4}{[4] Cremona}, p.~23; \Go{ref-6}{[6] Lachlan}, p.~58}
\TermRow{46}{Hauptkreis; kleiner Kreis; Gegenpunct (auf der Kugel)}{great circle; small circle; opposite point}{S1-103}{I, p.~103. \Go{ref-3}{[3] Coolidge}, p.~151; \Go{ref-10}{[10] Salmon, space}, p.~216. On the sphere the opposite point is the other end of the diameter.}
\TermRow{47}{Zweieck; sphärisches Dreieck}{lune; spherical triangle}{S1-103}{I, p.~103. \Go{ref-3}{[3] Coolidge}, p.~183. The part of the sphere between two great semicircles.}
\TermRow{48}{Polarfigur; Polar-Körperwinkel}{polar figure; polar solid angle}{S1-116}{I, p.~116}
\Subhead{Circles, power and similitude}
\TermRow{49}{Potenz}{power}{S1-22}{I, p.~22. \Go{ref-3}{[3] Coolidge}, p.~13 (\emph{power of}); \Go{ref-6}{[6] Lachlan}, p.~190 (\emph{power of}); \Go{ref-4}{[4] Cremona}, p.~58 (\emph{power of the point}). The product of the segments of the lines through a point, for a circle. The word in this sense is his, from this paper of 1826; he takes it from the ancients' power of a hyperbola.}
\TermRow{50}{Linie der gleichen Potenzen; Punct der gleichen Potenzen; Linie der gleichen Tangenten}{line of equal powers; point of equal powers; line of equal tangents}{S1-23}{I, p.~23. \Go{ref-6}{[6] Lachlan}, p.~191 (\emph{radical axis}); \Go{ref-8}{[8] Salmon, conics}, p.~99 (\emph{radical axis}); \Go{ref-3}{[3] Coolidge}, p.~96 (\emph{radical axis}). Radical axis and radical center in the English books.}
\TermRow{51}{gemeinschaftliche Potenz; äussere, innere}{common power; external, internal}{S1-33}{I, p.~33}
\TermRow{52}{potenzhaltend; potenzhaltende Puncte}{power-holding; power-holding points}{S1-33}{I, p.~33. \Go{ref-3}{[3] Coolidge}, p.~23 (\emph{inverse points}); \Go{ref-6}{[6] Lachlan}, p.~219 (\emph{inverse points}). Two points in line with a center of similitude whose distances from it have the common power as their product: inverse to each other in the power circle.}
\TermRow{53}{Potenzkreis}{power circle}{S1-33}{I, p.~33. \Go{ref-3}{[3] Coolidge}, p.~28 (\emph{circles of antisimilitude})}
\TermRow{54}{Aehnlichkeitspunct; centre de similitude}{center of similitude}{S1-28}{I, p.~28. \Go{ref-6}{[6] Lachlan}, p.~130 (\emph{centre of similitude}); \Go{ref-8}{[8] Salmon, conics}, p.~106 (\emph{centre of similitude}); \Go{ref-3}{[3] Coolidge}, p.~27 (\emph{centre of similitude})}
\TermRow{55}{Aehnlichkeitslinie}{line of similitude}{S1-29}{I, p.~29. \Go{ref-6}{[6] Lachlan}, p.~134 (\emph{axis of similitude}); \Go{ref-8}{[8] Salmon, conics}, p.~112 (\emph{axis of similitude})}
\TermRow{56}{ähnlich; ähnlich liegend, ähnlichliegend; Aehnlichkeit; semblable; semblablement situé}{similar; similarly situated; similarity}{S1-7}{I, p.~7. \Go{ref-6}{[6] Lachlan}, p.~130 (\emph{homothetic}); \Go{ref-3}{[3] Coolidge}, p.~163 (\emph{homothetic})}
\TermRow{57}{berühren; Berührung; gleichartig, ungleichartig; toucher; contact; toccare; contatto}{touch; contact; in like manner, in unlike manner}{S1-7}{I, p.~7. \Go{ref-8}{[8] Salmon, conics}, p.~78. Two circles touch a third in like manner when both touch it from outside or both from inside.}
\TermRow{58}{Berührungspunct; Berührungsebene; point de contact; plan tangent; punto di contatto}{point of contact; tangent plane}{S1-10}{I, p.~10. \Go{ref-8}{[8] Salmon, conics}, p.~79; \Go{ref-10}{[10] Salmon, space}, p.~47}
\TermRow{59}{Kreisstück; Segment; Sector; Bogen; Kreislinie; Peripherie}{piece of a circle; segment; sector; arc; circle, line of the circle; circumference}{S2-196}{II, p.~196. \Go{ref-2}{[2] Casey}, p.~33}
\TermRow{60}{Axe der Kreise; Mittelpunct; axe; centre; asse; centro}{axis of the circles; center}{S1-28}{I, p.~28. \Go{ref-3}{[3] Coolidge}, p.~30 (\emph{line of centres}). The axis of two circles is the line through their centers.}
\TermRow{61}{Lineal; Zirkel; Hülfskreis}{ruler; compasses; auxiliary circle}{S1-463}{I, p.~463}
\TermRow{62}{Malfatti'sche Aufgabe}{Malfatti's problem}{S1-35}{I, p.~35. \Go{ref-3}{[3] Coolidge}, p.~174. To put three circles into a triangle so that each touches the two others and two sides.}
\Subhead{Conic sections and surfaces of the second degree}
\TermRow{63}{Kegelschnitt; section conique; conica}{conic section; (Italian) conic}{S1-10}{I, p.~10. \Go{ref-8}{[8] Salmon, conics}, p.~131; \Go{ref-4}{[4] Cremona}, p.~15}
\TermRow{64}{Kegel; Kegelfläche; Cylinder; cône; cono}{cone; conical surface; cylinder}{S1-5}{I, p.~5. \Go{ref-10}{[10] Salmon, space}, p.~48; \Go{ref-4}{[4] Cremona}, p.~14}
\TermRow{65}{Linie, Curve zweiter Ordnung; zweiter Classe; zweiten Grades; ligne, surface du second ordre}{line, curve of the second order; of the second class; of the second degree}{S1-3}{I, p.~3. \Go{ref-8}{[8] Salmon, conics}, p.~142; \Go{ref-9}{[9] Salmon, curves}, p.~25}
\TermRow{66}{Hyperboloïd; einfaches Hyperboloïd}{hyperboloid; simple hyperboloid}{S1-149}{I, p.~149. \Go{ref-10}{[10] Salmon, space}, p.~69 (\emph{hyperboloid of one sheet}); \Go{ref-7}{[7] Reye}, p.~244 (\emph{hyperboloid of one sheet}). The hyperboloid of one sheet.}
\TermRow{67}{hyperbolisches Paraboloïd; Ellipsoïd; ellipsoïde}{hyperbolic paraboloid; ellipsoid}{S1-150}{I, p.~150. \Go{ref-10}{[10] Salmon, space}, p.~72; \Go{ref-7}{[7] Reye}, p.~244}
\TermRow{68}{windschief; windschiefes Viereck}{skew; skew quadrilateral}{S1-370}{I, p.~370. \Go{ref-10}{[10] Salmon, space}, p.~86 (\emph{skew surface}); \Go{ref-7}{[7] Reye}, p.~26 (\emph{gauche})}
\TermRow{69}{Schaar; Schaar Gerader}{family; family of straight lines}{S1-26}{I, p.~26. \Go{ref-7}{[7] Reye}, p.~127 (\emph{regulus}). On the simple hyperboloid the two families of lines, each today a regulus.}
\TermRow{70}{geradlinige Fläche; erzeugen; Erzeugniss}{surface made of straight lines; generate; what is generated}{S1-325}{I, p.~325. \Go{ref-10}{[10] Salmon, space}, p.~89 (\emph{ruled surface}); \Go{ref-7}{[7] Reye}, p.~127 (\emph{ruled surface})}
\TermRow{71}{Durchmesser; Halbmesser, Radius; Halbaxe; diamètre; rayon; demi-axe; diametro; raggio}{diameter; radius; semi-axis}{S1-13}{I, p.~13. \Go{ref-4}{[4] Cremona}, p.~58; \Go{ref-8}{[8] Salmon, conics}, p.~169}
\TermRow{72}{Haupt-Axe, Hauptaxe; Nebenaxe; Axe eines Kegelschnitts}{principal axis; secondary axis; axis of a conic section}{S1-425}{I, p.~425. \Go{ref-7}{[7] Reye}, p.~198 (\emph{principal axes})}
\TermRow{73}{Brennpunct; Leitstrahl; Leitlinie; Excentricität; foyer; directrice}{focus; focal radius; directrix; eccentricity}{S1-12}{I, p.~12. \Go{ref-8}{[8] Salmon, conics}, p.~172 (\emph{focal radii}); \Go{ref-4}{[4] Cremona}, p.~253 (\emph{focal radii}); \Go{ref-7}{[7] Reye}, p.~171}
\TermRow{74}{Pol; Polare; pôle; polaire; polo; polare}{pole; polar}{S1-15}{I, p.~15. \Go{ref-4}{[4] Cremona}, p.~202; \Go{ref-8}{[8] Salmon, conics}, p.~36}
\TermRow{75}{Harmonische (des Punctes); harmonischer Pol}{harmonic (of the point); harmonic pole}{S1-349}{I, p.~349. \Go{ref-4}{[4] Cremona}, p.~202 (\emph{polar}). His words of 1832 for the polar and the pole.}
\TermRow{76}{Sehne; Secante; Berührungssehne; Wechselsehne; corde; sécante; corde de contact}{chord; secant; chord of contact; alternate chord}{S1-11}{I, p.~11. \Go{ref-8}{[8] Salmon, conics}, p.~117; \Go{ref-4}{[4] Cremona}, p.~153}
\TermRow{77}{Tangente; Tangentenpaar; tangente; tangente}{tangent; pair of tangents}{S1-10}{I, p.~10. \Go{ref-8}{[8] Salmon, conics}, p.~85}
\TermRow{78}{Asymptote; Asymptotenebene; Asymptoten-Punct}{asymptote; asymptotic plane; asymptotic point}{S1-12}{I, p.~12. \Go{ref-8}{[8] Salmon, conics}, p.~150; \Go{ref-10}{[10] Salmon, space}, p.~69 (\emph{asymptotic cone})}
\TermRow{79}{gleichseitige Hyperbel}{equilateral hyperbola}{S1-13}{I, p.~13. \Go{ref-8}{[8] Salmon, conics}, p.~163; \Go{ref-4}{[4] Cremona}, p.~271}
\TermRow{80}{doppelt berühren; einander doppelt berührende Kegelschnitte}{touch doubly; conic sections that touch each other doubly}{S1-415}{I, p.~415. \Go{ref-8}{[8] Salmon, conics}, p.~215 (\emph{double contact})}
\TermRow{81}{Büschel; Kegelschnitt-Schaar, Kegelschnittschaar; Netz}{pencil; family of conic sections; net}{S1-268}{I, p.~268. \Go{ref-7}{[7] Reye}, p.~220 (\emph{net of}); \Go{ref-10}{[10] Salmon, space}, p.~420 (\emph{pencil of}). The conic sections through four points are a pencil, those that touch four lines a family.}
\TermRow{82}{Ort, geometrischer Ort; Ortscurve; Ortskreis; lieu; luogo geometrico}{locus; locus curve; locus circle}{S1-4}{I, p.~4. \Go{ref-8}{[8] Salmon, conics}, p.~13; \Go{ref-4}{[4] Cremona}, p.~72}
\TermRow{83}{Enveloppe; umhüllen; enveloppe}{envelope; envelop}{S2-314}{II, p.~314. \Go{ref-8}{[8] Salmon, conics}, p.~194; \Go{ref-9}{[9] Salmon, curves}, p.~33}
\TermRow{84}{Schnitt; section; sezione}{section; intersection}{S1-7}{I, p.~7. \Go{ref-10}{[10] Salmon, space}, p.~24}
\TermRow{85}{Kreisschnitt; Umdrehung}{circular section; revolution}{S1-99}{I, p.~99. \Go{ref-10}{[10] Salmon, space}, p.~82}
\TermRow{86}{imaginär; reell}{imaginary; real}{S1-404}{I, p.~404. \Go{ref-8}{[8] Salmon, conics}, p.~68; \Go{ref-7}{[7] Reye}, p.~189}
\Subhead{Maximum and minimum, curvature, centers of gravity}
\TermRow{87}{Maximum; Minimum; Maximum Maximorum}{maximum; minimum; maximum maximorum}{S1-45}{I, p.~45. The greatest of all the maxima.}
\TermRow{88}{Inhalt, Flächeninhalt; Körperinhalt; Oberfläche; aire; volume; area; volume}{area; volume; surface}{S1-15}{I, p.~15. \Go{ref-2}{[2] Casey}, p.~27; \Go{ref-10}{[10] Salmon, space}, p.~19}
\TermRow{89}{Umfang}{perimeter; circumference}{S1-280}{I, p.~280. \Go{ref-2}{[2] Casey}, p.~160}
\TermRow{90}{isoperimetrisch}{isoperimetric}{S2-39}{II, p.~39}
\TermRow{91}{Grenze; Grenzlinie; Grenzfall}{limit, boundary; boundary line; limiting case}{S1-98}{I, p.~98. \Go{ref-8}{[8] Salmon, conics}, p.~133}
\TermRow{92}{Symmetral-Axe; Symmetral-Ebene}{axis of symmetry; plane of symmetry}{S2-80}{II, p.~80}
\TermRow{93}{Schwerpunct; Punct der mittleren Entfernung; centre de gravité}{center of gravity; point of mean distance}{S1-15}{I, p.~15. \Go{ref-9}{[9] Salmon, curves}, p.~112 (\emph{centre of mean distances}); \Go{ref-2}{[2] Casey}, p.~13 (\emph{mean centre})}
\TermRow{94}{Krümmungs-Schwerpunct}{center of gravity of curvature}{S2-99}{II, p.~99. The center of gravity of the curve when every point carries its curvature as a weight; today the Steiner point.}
\TermRow{95}{Coefficient}{coefficient}{S1-140}{I, p.~140. \Go{ref-8}{[8] Salmon, conics}, p.~19. Of a point: the weight that it carries.}
\TermRow{96}{Fusspunct; Fusspuncten-Curve; Fusspuncten-Vieleck}{foot of the perpendicular; pedal curve; pedal polygon}{S1-15}{I, p.~15. \Go{ref-10}{[10] Salmon, space}, p.~478; \Go{ref-6}{[6] Lachlan}, p.~69}
\TermRow{97}{rollen; rollende Curve; Umlauf; Cykloide}{roll; rolling curve; revolution; cycloid}{S2-28}{II, p.~28. \Go{ref-9}{[9] Salmon, curves}, p.~276}
\TermRow{98}{barycentrische Axe; barycentrische Curve}{barycentric axis; barycentric curve}{S2-46}{II, p.~46}
\TermRow{99}{Krümmung; Krümmungskreis; Krümmungsradius, Krümmungshalbmesser; Krümmungsmittelpunct}{curvature; circle of curvature; radius of curvature; center of curvature}{S2-17}{II, p.~17. \Go{ref-8}{[8] Salmon, conics}, p.~216; \Go{ref-9}{[9] Salmon, curves}, p.~84}
\TermRow{100}{osculiren; vierpunctig, dreipunctig berühren}{osculate; touch in four points, in three points}{S2-377}{II, p.~377. \Go{ref-8}{[8] Salmon, conics}, p.~216 (\emph{osculating circle}). Contact of the third and of the second order.}
\TermRow{101}{Normale; Evolute; Evolvente; Evolutfläche}{normal; evolute; involute; evolute surface}{S1-116}{I, p.~116. \Go{ref-9}{[9] Salmon, curves}, p.~84; \Go{ref-8}{[8] Salmon, conics}, p.~220}
\TermRow{102}{parallele Curven; parallele Flächen}{parallel curves; parallel surfaces}{S1-484}{I, p.~484. \Go{ref-9}{[9] Salmon, curves}, p.~101; \Go{ref-10}{[10] Salmon, space}, p.~475}
\TermRow{103}{Curve doppelter Krümmung; Raumcurve}{curve of double curvature; space curve}{S2-30}{II, p.~30. \Go{ref-10}{[10] Salmon, space}, p.~114}
\TermRow{104}{abwickelbare Fläche; abwickeln}{developable surface; develop}{S2-163}{II, p.~163. \Go{ref-10}{[10] Salmon, space}, p.~89}
\TermRow{105}{Totalkrümmung; Kanten-Krümmung; Ecken-Krümmung}{total curvature; curvature of the edges; curvature of the vertices}{S2-173}{II, p.~173. For the limit of a polyhedron: the integrals of the mean and of the Gaussian curvature.}
\TermRow{106}{Punct der kleinsten Entfernung}{point of least distance}{S2-17}{II, p.~17. The point with the smallest sum of distances from given points.}
\TermRow{107}{convex; concav}{convex; concave}{S1-177}{I, p.~177}
\TermRow{108}{attraction; couche}{attraction; shell}{S2-3}{II, p.~3. \Go{ref-10}{[10] Salmon, space}, p.~164}
\Subhead{Algebraic curves and surfaces}
\TermRow{109}{algebraische Curve; Grad; Ordnung; Classe, Klasse}{algebraic curve; degree; order; class}{S2-53}{II, p.~53. \Go{ref-9}{[9] Salmon, curves}, p.~25}
\TermRow{110}{Basis; Grundcurve; Grundpunct}{base; base curve; base point}{S2-496}{II, p.~496. The curve to which the polars belong.}
\TermRow{111}{erste Polare; innere Polare; äussere Polare; Panpolare}{first polar; inner polar; outer polar; panpolar}{S2-497}{II, p.~497. \Go{ref-9}{[9] Salmon, curves}, p.~50}
\TermRow{112}{Kerncurve, Kern-Curve; Kernfläche}{kernel curve; kernel surface}{S2-498}{II, p.~498. \Go{ref-9}{[9] Salmon, curves}, p.~150 (\emph{Steinerian}); \Go{ref-10}{[10] Salmon, space}, p.~250 (\emph{Hessian}). The two conjugate kernel curves of p. 498 are today the Steinerian \(P_0\) and the Hessian \(Q_0\); the kernel surface of p. 656 is the Hessian of the cubic surface.}
\TermRow{113}{Doppelpunct; vielfacher Punct; Rückkehrpunct; isolirter Punct}{double point; multiple point; cusp; isolated point}{S1-415}{I, p.~415. \Go{ref-9}{[9] Salmon, curves}, p.~24}
\TermRow{114}{Wendepunct, Wendungspunct; Wendetangente, Wendungstangente}{point of inflection; inflectional tangent}{S2-488}{II, p.~488. \Go{ref-9}{[9] Salmon, curves}, p.~33 (\emph{point of inflexion}); \Go{ref-10}{[10] Salmon, space}, p.~234 (\emph{inflexional tangent})}
\TermRow{115}{Doppeltangente; Rückkehrtangente}{bitangent; cuspidal tangent}{S2-438}{II, p.~438. \Go{ref-9}{[9] Salmon, curves}, p.~220; \Go{ref-1}{[1] Baker}, p.~386}
\TermRow{116}{Curven-Büschel, Curvenbüschel; Curvenschaar}{pencil of curves; family of curves}{S2-467}{II, p.~467}
\TermRow{117}{Doppelsehne; Gegenpunct (einer Curve); Mittelpunctscurve}{double chord; opposite point; curve of centers}{S2-503}{II, p.~503. In a curve with a center the opposite point lies on the other side of it at the same distance.}
\TermRow{118}{Durchmesser einer Curve; Pol (einer Curve); Harmonische (eines Wendepunctes)}{diameter of a curve; pole; harmonic (of a point of inflection)}{S2-518}{II, p.~518. \Go{ref-9}{[9] Salmon, curves}, p.~147 (\emph{harmonic polar})}
\TermRow{119}{conjugirte Trieder; Knotenpunct; Pentaëder}{conjugate trihedra; node; pentahedron}{S2-654}{II, p.~654. \Go{ref-10}{[10] Salmon, space}, p.~494}
\TermRow{120}{Gruppe; System; Quadrupel; Combination}{group; system; quadruple; combination}{S1-26}{I, p.~26. A set of things that belong together.}
\Subhead{Numbers and combinations}
\TermRow{121}{Unionen; Amben; Ternen}{unions; ambs; terns}{S1-81}{I, p.~81. The sum of given numbers, the sum of their products two at a time, and three at a time: today the elementary symmetric functions.}
\TermRow{122}{Primzahl; Rest}{prime number; remainder}{S2-9}{II, p.~9}
\TermRow{123}{Dreier; Vierer; Fünfer}{triples; quadruples; quintuples}{S1-3}{I, p.~3. Of the combinatorial problem of 1853, today the Steiner triple systems.}
\Subhead{How the text is built}
\TermRow{124}{Lehrsatz; Satz; Aufgabe; Auflösung, Lösung; Beweis; théorème; problème; solution; démonstration; teorema; problema; soluzione}{theorem; theorem, proposition; problem; solution; proof}{S1-16}{I, p.~16}
\TermRow{125}{Zusatz; Folgerung; Anmerkung; Bemerkung; Hülfssatz; Hauptsatz; Fundamentalsatz; corollaire; remarque}{addition; consequence; note; remark; lemma; main theorem; fundamental theorem}{S1-97}{I, p.~97}
\TermRow{126}{Umkehrung; umgekehrt; gegenseitig, wechselseitig}{converse; conversely; mutual, reciprocal}{S1-25}{I, p.~25}
\TermRow{127}{beziehlich, respective; jedesmalig; beliebig; irgend ein; im Allgemeinen; respectivement; quelconque; rispettivamente; qualunque}{respectively; in each case; arbitrary; any; in general}{S1-294}{I, p.~294}
\TermRow{128}{Entwickelung; Abhängigkeit; Verwandlung; Theilung}{development; dependence; transformation; division}{S1-VII}{I, p.~VII}
\TermRow{129}{Betrachtung; Untersuchung; Zusammenstellung}{consideration; investigation; combination}{S1-6}{I, p.~6}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in Steiner's works or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right; the print has them on either side. The notes at the foot of the page are numbered through each piece; in the print they have stars that begin again on every page. Words and theorems that the print spaces out are in italics here, and names of persons that it sets apart are in small capitals. Where the print sets two theorems, proofs or problems side by side in two columns, so does this reader. The figures of the 66 plates stand in the text, behind the paragraph that names them first. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Letters}
\KSym{S1-241}{I, p.~241}{\(\mathfrak{a},\mathfrak{b},\ldots\quad\mathrm{a},\mathrm{b},\ldots\quad\mathrm{A}\quad\mathfrak{B}\)}{In the book of 1832 four alphabets stand side by side. A small German letter is a point on a line, the same small upright Latin letter the ray that corresponds to it, a large upright Latin letter a line, and a large German letter the center of a pencil. An index tells the second or third form from the first.}
\KSym{S1-306}{I, p.~306}{\(\alpha,\ \beta,\ldots\quad\mathfrak{A}\)}{Greek letters are planes. A pencil of planes is named by its axis \(\mathfrak{A}\).}
\KSym{S1-242}{I, p.~242}{\((\mathrm{ad}),\quad\sin(\mathrm{ad})\)}{The angle between the rays \(\mathrm{a}\) and \(\mathrm{d}\), and its sine. He keeps the word sine for a ratio that measures the angle and asks nothing else of it, so that the method stays synthetic.}
\KSym{S1-241}{I, p.~241}{\(\mathfrak{q},\ \mathrm{q};\quad\mathfrak{r}_1\)}{\(\mathfrak{q}\) is the infinitely distant point of the line \(\mathrm{A}\) and \(\mathrm{q}\) the ray that goes to it, the parallel ray. On a second line \(\mathrm{A}_1\) the infinitely distant point is \(\mathfrak{r}_1\); the points \(\mathfrak{q}_1\) and \(\mathfrak{r}\) that correspond to these two are the intersections of the parallel rays (\Go{en-f-S1-260}{I, p.~260}).}
\KSym{S1-24}{I, p.~24}{\(l(12),\quad p(123)\)}{The line of equal powers of the circles \(M_1\) and \(M_2\), and the point of equal powers of \(M_1\), \(M_2\), \(M_3\). A circle is named by its center.}
\KSym{S1-28}{I, p.~28}{\(A,\ I\)}{The external and the internal center of similitude of two circles. The engraver of the plates set \(I\) with a letter that looks like a~\(J\).}
\Subhead{Curves and families of curves}
\KSym{S2-495}{II, p.~495}{\(A^n,\quad C^m,\quad K^2\)}{The raised number is the degree of the curve or surface and no power: \(C^2\) is a conic section, \(J^{m-1}\) a polar of degree \(m-1\).}
\KSym{S2-495}{II, p.~495}{\(B(A^n)\)}{A pencil (\emph{B\"uschel}) of curves of degree \(n\).}
\KSym{S2-472}{II, p.~472}{\(S(C_x^2)\)}{A family (\emph{Schaar}) of conic sections, for example of those that touch two given ones doubly. \(SS(H^2)\) is a family of families (\Go{en-f-S2-645}{II, p.~645}).}
\KSym{S2-498}{II, p.~498}{\(P_0,\quad Q_0\)}{The two conjugate kernel curves of a curve: \(P_0\) is today its Steinerian, \(Q_0\) its Hessian.}
\KSym{S2-507}{II, p.~507}{\(A\#B\)}{The lines \(A\) and \(B\) are parallel.}
\Subhead{Numbers}
\KSym{S1-81}{I, p.~81}{\(U,\ A,\ T;\quad\mathfrak{U},\ \mathfrak{A},\ \mathfrak{T}\)}{For given numbers \(a\), \(b\), \(c\), \(\ldots\) their sum, the sum of their products two at a time, and three at a time: \emph{Unionen}, \emph{Amben}, \emph{Ternen}, the words of the lottery. German letters stand for the same sums of a second set of numbers.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 69 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-S1-7}{I, p.~7}{Kegelflächen \(A\), \(a\) sich \Hl{scheiden}.}{Kegelflächen \(A\), \(a\) sich \Hl{schneiden}.}{the curve in which the two cones cut each other}
\Mis{2}{or-f-S1-31}{I, p.~31}{finden also den \Hl{folgen den} Satz:}{finden also den \Hl{folgenden} Satz:}{one word}
\MisW{3}{or-f-S1-38}{I, p.~38}{\(BM\), \(CM\) über, u. \Hl{s,} w., so dass in}{\(BM\), \(CM\) über, u. \Hl{s.} w., so dass in}{}
\MisW{4}{or-f-S1-40}{I, p.~40}{solcher \Hl{Durchschnittpuncte}, deren}{solcher \Hl{Durchschnittspuncte}, deren}{so everywhere else}
\Mis{5}{or-f-S1-41}{I, p.~41}{Aehnlichkeitspunct \Hl{\(J\)} (No. 7)}{Aehnlichkeitspunct \Hl{\(I\)} (No. 7)}{so in No. 7 and in Fig. 20}
\Mis{6}{or-f-S1-42}{I, p.~42}{Kreise \Hl{\(cdDC\) und \(feEF\)}) (Fig.}{Kreise \Hl{\(feEF\) und \(cdDC\)}) (Fig.}{in Fig. 22 and in No. 23 \(c, d, D, C\) lie on \(N\), the outer circle, and \(f, e, E, F\) on \(n\)}
\Mis{7}{or-f-S1-64}{I, p.~64}{Kreise \Hl{\(M_3\)}, \(M_2\) gemeinschaftlich}{Kreise \Hl{\(M_1\)}, \(M_2\) gemeinschaftlich}{the given circles are \(M_1\), \(M_2\)}
\Mis{8}{or-f-S1-66}{I, p.~66}{parallele \Hl{Tangente} \(BG\), \(AF\)}{parallele \Hl{Tangenten} \(BG\), \(AF\)}{plural}
\Mis{9}{or-f-S1-70}{I, p.~70}{\(\displaystyle \Hl{\frac{R_1}{R_2}}(R_2-R_1)\)}{\(\displaystyle \Hl{\frac{R_2}{R_1}}(R_2-R_1)\)}{so in (c) on p.~\Go{en-f-S1-69}{69} and in the formula further down on this page}
\MisW{10}{or-f-S1-72}{I, p.~72}{willkürlichen dritten \Hl{Tangenten} \(GE_1\) eine}{willkürlichen dritten \Hl{Tangente} \(GE_1\) eine}{only one tangent, \(GE_1\)}
\Mis{11}{or-f-S1-90}{I, p.~90}{mit \Hl{\(n\)} beliebigen Kugelflächen,}{mit \Hl{\(\mathfrak{n}\)} beliebigen Kugelflächen,}{the number of the spheres is \(\mathfrak{n}\), as in (41)}
\Mis{12}{or-f-S1-92}{I, p.~92}{\(\mathfrak{U}_2A_2+2\mathfrak{A}_2U_2+2\mathfrak{U}_2+\Hl{\mathfrak{T}_2}\)}{\(\mathfrak{U}_2A_2+2\mathfrak{A}_2U_2+2\mathfrak{U}_2+\Hl{2\mathfrak{T}_2}\)}{as in (47); (49) is (47) less (48)}
\Mis{13}{or-f-S1-107}{I, p.~107}{\(B_1\), ihre \Hl{Ebene} bilden mit der}{\(B_1\), ihre \Hl{Ebenen} bilden mit der}{the planes of the two circles}
\Mis{14}{or-f-S1-115}{I, p.~115}{durch die Puncte \Hl{\(B\)} und \(C\) irgend}{durch die Puncte \Hl{\(B_1\)} und \(C\) irgend}{the secant is \(AB_1C\) (p.~\Go{en-f-S1-116}{116}); so also in No. 11, I}
\Mis{15}{or-f-S1-129}{I, p.~129}{\(\displaystyle \frac{1}{R_4-R}=\frac{1}{R_1\Hl{+}R_7}+\frac{1}{R_2+R_6}\)}{\(\displaystyle \frac{1}{R_4-R}=\frac{1}{R_1\Hl{\pm}R_7}+\frac{1}{R_2+R_6}\)}{the same sign as in (I); for perpendicular edges 1, 1, 5 it is minus}
\Mis{16}{or-f-S1-129}{I, p.~129}{\(\displaystyle \frac{1}{RR_4}=\frac{1}{R_1R_7}+\frac{1}{R_2R_6}\)}{\(\displaystyle \frac{1}{RR_4}=\Hl{\pm}\frac{1}{R_1R_7}+\frac{1}{R_2R_6}\)}{The sign is that of \(\frac{1}{R_7}\) in (I). Perpendicular edges 1, 1, 5 need the lower one: the left side is 2.8, the right side as printed 5.2, with the lower sign 2.8.}
\Mis{17}{or-f-S1-129}{I, p.~129}{\(\sin(s-a)\sin(s-b)\Hl{(s-c)}\)}{\(\sin(s-a)\sin(s-b)\Hl{\sin(s-c)}\)}{the sine is missing; the root is the tangent of the inscribed cone's half angle}
\Mis{18}{or-f-S1-129}{I, p.~129}{\(\sin(s-a)\Hl{(s-b)(s-c)}\)}{\(\sin(s-a)\Hl{\sin(s-b)\sin(s-c)}\)}{two sines are missing; the same quantity as under the first root}
\Mis{19}{or-f-S1-130}{I, p.~130}{\(\cos(S-A)\cos(S-B)\Hl{(S-C)}\)}{\(\cos(S-A)\cos(S-B)\Hl{\cos(S-C)}\)}{as under the second root}
\Mis{20}{or-f-S1-161}{I, p.~161}{eine Kugel \Hl{\(\mu\)}, welche die Kugeln}{eine Kugel \Hl{\(\mu_1\)}, welche die Kugeln}{the same sphere is called \(\mu_1\) further on in the sentence}
\MisW{21}{or-f-S1-167}{I, p.~167}{\(\sqrt{\triangle+\beta}-\sqrt{\triangle}) = c(\sqrt{\triangle+\gamma}-\sqrt{\triangle}\)}{\(\sqrt{\triangle+\beta}-\sqrt{\triangle}) = c(\sqrt{\triangle+\gamma}-\sqrt{\triangle}\Hl{)}\)}{closing bracket missing}
\Mis{22}{or-f-S1-168}{I, p.~168}{Pyramide in \Hl{14} Theile getheilt}{Pyramide in \Hl{15} Theile getheilt}{the list that follows has \(1+4+4+6=15\) parts, and their volumes add up to the whole pyramid; 14 only when \(p=0\)}
\Mis{23}{or-f-S1-186}{I, p.~186}{point; donc (\Hl{2}) les droites qui}{point; donc (\Hl{3}) les droites qui}{\emph{Uncertain.} No. 2 proves this only for the circle, No. 3 for every curve of the second order; the reference to No. 2 may be intended.}
\Mis{24}{or-f-S1-188}{I, p.~188}{sont circonscrites \Hl{dans} un même}{sont circonscrites \Hl{à} un même}{the word was taken over from the theorem beside it (inscrites dans)}
\Mis{25}{or-f-S1-192}{I, p.~192}{quantité \(OP'\) \Hl{égal} à \(OP\). Parce}{quantité \(OP'\) \Hl{égale} à \(OP\). Parce}{agrees with quantité}
\MisW{26}{or-f-S1-192}{I, p.~192}{directions des côtés \Hl{\(BA\)}, \(CA\), \(AB\) de}{directions des côtés \Hl{\(BC\)}, \(CA\), \(AB\) de}{\(BA\) and \(AB\) are the same side; \(PA'\) is perpendicular to \(BC\)}
\Mis{27}{or-f-S1-192}{I, p.~192}{même de \Hl{leur} complémens \(PAB'\)}{même de \Hl{leurs} complémens \(PAB'\)}{plural}
\Mis{28}{or-f-S1-196}{I, p.~196}{et \Hl{réciproquemment}, toutes les}{et \Hl{réciproquement}, toutes les}{}
\MisW{29}{or-f-S1-198}{I, p.~198}{sommet de l'un des \Hl{angles} triangle}{sommet de l'un des \Hl{angles du} triangle}{word missing}
\MisW{30}{or-f-S1-198}{I, p.~198}{situé dans \Hl{l'opposé} au sommet de}{situé dans \Hl{l'espace opposé} au sommet de}{\emph{Uncertain.} A noun is missing after l'; p.~\Go{en-f-S1-200}{200} has l'espace opposé au sommet, but p.~\Go{en-f-S1-198}{198} also has la région opposée.}
\Mis{31}{or-f-S1-201}{I, p.~201}{ce quadrilatère \Hl{un} infinité de}{ce quadrilatère \Hl{une} infinité de}{}
\Mis{32}{or-f-S1-202}{I, p.~202}{opposés en trois \Hl{point} \(\alpha\), \(\beta\), \(\gamma\)}{opposés en trois \Hl{points} \(\alpha\), \(\beta\), \(\gamma\)}{}
\Mis{33}{or-f-S1-202}{I, p.~202}{\(\gamma\) restant \Hl{fixe}, la conique passant}{\(\gamma\) restant \Hl{fixes}, la conique passant}{plural: triangle, point and conic}
\Mis{34}{or-f-S1-203}{I, p.~203}{temps ces \Hl{coniqes} sont touchées}{temps ces \Hl{coniques} sont touchées}{}
\Mis{35}{or-f-S1-205}{I, p.~205}{\(\gamma'\), il aura alors une infinité}{\(\gamma'\), il \Hl{y }aura alors une infinité}{word missing}
\Mis{36}{or-f-S1-206}{I, p.~206}{par un \Hl{points} quelconque \(D\) du}{par un \Hl{point} quelconque \(D\) du}{}
\Mis{37}{or-f-S1-210}{I, p.~210}{\Sp{polaires réciproques}; \Hl{tels} est,}{\Sp{polaires réciproques}; \Hl{tel} est,}{so on p.~\Go{en-f-S1-206}{206}}
\Mis{38}{or-f-S1-213}{I, p.~213}{\Hl{1}. Soient \(a\), \(b\), \(c\) les trois}{\Hl{I}. Soient \(a\), \(b\), \(c\) les trois}{the next sections are numbered II, III, IV}
\Mis{39}{or-f-S1-213}{I, p.~213}{sur lesquels \Hl{il} s'appuyeront. On}{sur lesquels \Hl{ils} s'appuyeront. On}{}
\Mis{40}{or-f-S1-213}{I, p.~213}{triangles \Hl{qui ayant} pour bases}{triangles \Hl{ayant} pour bases}{\emph{Uncertain.} One word too many or a wrong one: ayant, or qui ont.}
\Mis{41}{or-f-S1-214}{I, p.~214}{construits sur \Hl{ses} mêmes rayons,}{construits sur \Hl{ces} mêmes rayons,}{}
\Mis{42}{or-f-S1-214}{I, p.~214}{d'un triangle est \Hl{égal} à la racine}{d'un triangle est \Hl{égale} à la racine}{agrees with aire}
\MisW{43}{or-f-S1-219}{I, p.~219}{équations (11) à \Hl{l'équations} (10), et en}{équations (11) à \Hl{l'équation} (10), et en}{}
\MisW{44}{or-f-S1-219}{I, p.~219}{d'un tétraèdre, est \Hl{égal} à la somme}{d'un tétraèdre, est \Hl{égale} à la somme}{agrees with "la somme"}
\Mis{45}{or-f-S1-226}{I, p.~226}{la situation \Hl{arbritraire} de la}{la situation \Hl{arbitraire} de la}{}
\Mis{46}{or-f-S1-227}{I, p.~227}{\(\displaystyle \pm r)^{2}\mp \Hl{16r}\sin^{2}\frac{n}{m}\pi = d^{2}\)}{\(\displaystyle \pm r)^{2}\mp \Hl{16rR}\sin^{2}\frac{n}{m}\pi = d^{2}\)}{The factor \(R\) is missing: for concentric spheres (\(d = 0\)) one finds \((R+r)^{2} = 16rR\sin^{2}\frac{n}{m}\pi\).}
\Mis{47}{or-f-S1-240}{I, p.~240}{der Seite über \Hl{\(\mathfrak{h}\)} hinaus, und der}{der Seite über \Hl{\(\mathfrak{f}\)} hinaus, und der}{In the order just given (d, a, f, q, h) and in Fig. 1, f comes immediately before the parallel ray q.}
\Mis{48}{or-f-S1-241}{I, p.~241}{Seite über \Hl{\(\mathfrak{f}\)} hinaus liegt, so}{Seite über \Hl{\(\mathfrak{h}\)} hinaus liegt, so}{In the order given on p.~\Go{en-f-S1-240}{240} (f, q, h) and in Fig. 1, h comes immediately after the parallel ray q.}
\Mis{49}{or-f-S1-255}{I, p.~255}{jenen \Hl{Stralen} eingeschlossenen}{jenen \Hl{Strahlen} eingeschlossenen}{}
\MisW{50}{or-f-S1-263}{I, p.~263}{\Sp{abwechselnd auf einander} (§ 4, \Hl{6}), und in den}{\Sp{abwechselnd auf einander} (§ 4, \Hl{b}), und in den}{The alternating order is case b) of § 4 (p.~\Go{en-f-S1-245}{245}); beside it stands (§ 4, a).}
\MisW{51}{or-f-S1-264}{I, p.~264}{sind die \Hl{Geraden} in Beziehung auf}{sind die \Hl{Strahlbüschel} in Beziehung auf}{The right column speaks of pencils of rays; "Geraden" belongs to the left column.}
\Mis{52}{or-f-S1-271}{I, p.~271}{\((\mathrm{bc}) = \mathrm{b}_{1}\mathrm{c}_{1})\)}{\((\mathrm{bc}) = \Hl{(}\mathrm{b}_{1}\mathrm{c}_{1})\)}{}
\MisW{53}{or-f-S1-276}{I, p.~276}{Durchschnitte (\Hl{\(\mathfrak{q}_{1}\mathfrak{r}\)}) der Parallelstrahlen,}{Durchschnitte (\Hl{\(\mathfrak{q}_{1},\mathfrak{r}\)}) der Parallelstrahlen,}{Two points are meant, not the segment between them; so on p.~\Go{en-f-S1-277}{277}.}
\Mis{54}{or-f-S1-281}{I, p.~281}{z. B. in Fig. \Hl{18} der Fall ist, so ist}{z. B. in Fig. \Hl{19} der Fall ist, so ist}{This is case (a), lines in like position: Fig. 19 by p.~\Go{en-f-S1-280}{280}; Fig. 18 shows case (b).}
\Mis{55}{or-f-S1-288}{I, p.~288}{\(\mathfrak{\Hl{acdba}}\)}{\(\mathfrak{\Hl{acbda}}\)}{The same quadrangle is printed twice; the third order of the four points is missing.}
\Mis{56}{or-f-S1-299}{I, p.~299}{\(\mathfrak{e}_{2}\), \Hl{\(\mathfrak{d}_{1}\)} der entsprechenden}{\(\mathfrak{e}_{2}\), \Hl{\(\mathfrak{d}_{2}\)} der entsprechenden}{The rays \(\mathrm{d}_{1}\), \(\mathrm{d}_{2}\) meet in \(\mathfrak{d}_{2}\) (Fig. 33, and the next sentence); \(\mathfrak{d}_{1}\) lies in the intersection of \(\mathrm{A}\) and \(\mathrm{A}_{1}\).}
\MisW{57}{or-f-S1-300}{I, p.~300}{Mittelpuncten \Hl{\(\mathfrak{B}\), \(\mathfrak{B}_{1}\)} der gegebenen}{Mittelpuncten \Hl{\(\mathfrak{B}_{1}\), \(\mathfrak{B}\)} der gegebenen}{\(\mathfrak{e}_{1}\) lies on \(\mathrm{A}_{1} = \mathrm{b}_{1}\), so at \(\mathfrak{B}_{1}\); \(\mathfrak{d}_{2}\) on \(\mathrm{A}_{2} = \mathrm{b}\), so at \(\mathfrak{B}\) (Fig. 34).}
\Mis{58}{or-f-S1-305}{I, p.~305}{\(3.4.5\ldots\Hl{\mathrm{n}-1} \times 1.2.3\)}{\(3.4.5\ldots\Hl{(\mathrm{n}-1)} \times 1.2.3\)}{the last factor is \(\mathrm{n}-1\); with brackets three times before in the same note}
\MisW{59}{or-f-S1-307}{I, p.~307}{gemeinschaftlichen \Hl{Dnrchschnitt} haben,}{gemeinschaftlichen \Hl{Durchschnitt} haben,}{}
\Mis{60}{or-f-S1-311}{I, p.~311}{§ \Hl{10)} gleiche Doppelverhältnisse}{§ \Hl{10))} gleiche Doppelverhältnisse}{the bracket opened before "bei gleicher Aufeinanderfolge" is not closed}
\MisW{61}{or-f-S1-313}{I, p.~313}{harmonische Strahlen \Hl{gegegeben}, so sind}{harmonische Strahlen \Hl{gegeben}, so sind}{"ge-" at the end of the line and again on the next}
\Mis{62}{or-f-S1-316}{I, p.~316}{in der Ebene \Hl{\(\mathfrak{B}\)} liegen), so sind}{in der Ebene \Hl{\(\mathrm{B}\)} liegen), so sind}{the plane is \(\mathrm{B}\) (so in the next paragraph and in § 27); \(\mathfrak{B}\) is the pencil and its centre}
\Mis{63}{or-f-S1-321}{I, p.~321}{(§ 30, \Hl{IV}), und auch umgekehrt;}{(§ 30, \Hl{V}), und auch umgekehrt;}{that forms projective to the same form are projective to each other is § 30, V (p.~\Go{en-f-S1-315}{315}); IV treats harmonic planes}
\MisW{64}{or-f-S1-324}{I, p.~324}{\Sp{oder wie bei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\)} (§ 30, \Hl{V)“}. Ferner ist bei}{\Sp{oder wie bei projectivischen Ebenenbüscheln \(\mathfrak{A}\), \(\mathfrak{A}_{1}\)} (§ 30, \Hl{VI)“}. Ferner ist bei}{the law of the corresponding right angles of two pencils of planes is § 30, VI (p.~\Go{en-f-S1-315}{315}, \Go{en-f-S1-316}{316})}
\Mis{65}{or-f-S1-325}{I, p.~325}{Flächen zweiten \Hl{Gerades}, d. h.}{Flächen zweiten \Hl{Grades}, d. h.}{}
\MisW{66}{or-f-S1-325}{I, p.~325}{Flächen zweiten \Hl{Gerades}, in welchen}{Flächen zweiten \Hl{Grades}, in welchen}{}
\Mis{67}{or-f-S1-333}{I, p.~333}{Kegelschnitt, der sie \Hl{beberührt},}{Kegelschnitt, der sie \Hl{berührt},}{"be-" at the end of the line and again on the next}
\Mis{68}{or-f-S1-347}{I, p.~347}{Geraden \Hl{\(\mathfrak{ez}\), \(\mathfrak{dz}\)} gefunden. ---}{Geraden \Hl{\(\mathfrak{ex}\), \(\mathfrak{dx}\)} gefunden. ---}{\(\mathfrak{z}\) lies on the diagonal \(\mathfrak{de}\); the chords of contact in case (c) go through \(\mathfrak{x}\) (Fig. 42)}
\Mis{69}{or-f-S1-356}{I, p.~356}{\(\Hl{\mathrm{d}_{1}}\)}{\(\Hl{\mathrm{d}_{2}}\)}{on \(\mathrm{A}_{1}\) the points \(\mathfrak{d}_{1}\), \(\mathfrak{d}_{2}\) coincide, so the rays \(\mathrm{d}\), \(\mathrm{d}_{2}\) do; so in Fig. 46}
\Mis{70}{or-f-S1-356}{I, p.~356}{\(\Hl{\mathrm{e}_{1}}\)}{\(\Hl{\mathrm{e}_{2}}\)}{on \(\mathrm{A}_{1}\) the points \(\mathfrak{e}_{1}\), \(\mathfrak{e}_{2}\) coincide, so the rays \(\mathrm{e}\), \(\mathrm{e}_{2}\) do; so in Fig. 46}
\Mis{71}{or-f-S1-359}{I, p.~359}{\(\Hl{\mathrm{aa}_{3}}\)}{\(\Hl{\mathrm{aa}_{2}}\)}{its vertex is \((\mathfrak{BB}_{2})\); \((\mathrm{aa}_{3})\) is one of the three other corners below; so in Fig. 50}
\Mis{72}{or-f-S1-361}{I, p.~361}{feste Gerade \(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\)}{feste Gerade \Hl{\(\mathrm{A}\),}\(\mathrm{A}_{1}\), \(\mathrm{A}_{2}\), \(\ldots\)}{there are \(\mathrm{n}\) lines, the first is \(\mathrm{A}\)}
\Mis{73}{or-f-S1-361}{I, p.~361}{\(\Hl{\mathfrak{B}_{\mathrm{n}-1}}\)}{\(\Hl{\mathfrak{B}_{\mathrm{n}-2}}\)}{there are \(\mathrm{n}-1\) points, one for each side; so on the right}
\Mis{74}{or-f-S1-361}{I, p.~361}{\(\Hl{\mathfrak{aa}_{2}}\)}{\(\Hl{\mathfrak{a}_{1}\mathfrak{a}_{2}}\)}{the sides named before; so on the right}
\Mis{75}{or-f-S1-362}{I, p.~362}{einem \Hl{Kegeschnitte}, welches im}{einem \Hl{Kegelschnitte}, welches im}{}
\Mis{76}{or-f-S1-378}{I, p.~378}{durch \Hl{die andere} Schaar gehen,}{durch \Hl{dieselbe} Schaar gehen,}{The lines \(\mathrm{A}\), \(\mathrm{A}_{1}\), \(\ldots\) are parallel to the planes \(\varepsilon\), \(\varepsilon_{1}\), \(\ldots\) through themselves (pp.~\Go{en-f-S1-374}{374}, \Go{en-f-S1-375}{375}); the planes through the other family cut them.}
\Mis{77}{or-f-S1-384}{I, p.~384}{wie etwa (\Hl{\(\mathrm{ab}\)}) und (\(\alpha\beta\)), d.}{wie etwa (\Hl{\(\mathrm{a}_{1}\mathrm{b}_{1}\)}) und (\(\alpha\beta\)), d.}{The rays of the pencil \(\mathfrak{B}_{1}\), the perpendiculars to \(\alpha\), \(\beta\), are called \(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\) in the same sentence.}
\Mis{78}{or-f-S1-384}{I, p.~384}{zweier Strahlen \Hl{\(\mathrm{a}\), \(\mathrm{b}\)} und der}{zweier Strahlen \Hl{\(\mathrm{a}_{1}\), \(\mathrm{b}_{1}\)} und der}{The rays of the pencil \(\mathfrak{B}_{1}\) are meant, as just before.}
\Mis{79}{or-f-S1-385}{I, p.~385}{in einer \Hl{Ebenen} liegen, sie ein}{in einer \Hl{Ebene} liegen, sie ein}{}
\Mis{80}{or-f-S1-385}{I, p.~385}{Satz zum \Hl{beweisen} vorlegte, sind}{Satz zum \Hl{Beweisen} vorlegte, sind}{so on p.~\Go{en-f-S1-457}{457}}
\Mis{81}{or-f-S1-392}{I, p.~392}{die \Hl{Strahlbüschel} \(\mathrm{A}\), \(\mathrm{A}_{1}\)}{die \Hl{Ebenenbüschel} \(\mathrm{A}\), \(\mathrm{A}_{1}\)}{\(\mathrm{A}\), \(\mathrm{A}_{1}\) are pencils of planes, as in the next sentence.}
\Mis{82}{or-f-S1-401}{I, p.~401}{obigen Sätze (\Hl{I}) andere Sätze,}{obigen Sätze (\Hl{1}) andere Sätze,}{The theorems numbered 1) on p.~\Go{en-f-S1-398}{398} are meant; § 56 has no division I.}
\Mis{83}{or-f-S1-403}{I, p.~403}{\Hl{Bobilier}}{\Hl{Bobillier}}{so on pp.~\Go{en-f-S1-172}{172} and \Go{en-f-S1-340}{340}}
\MisW{84}{or-f-S1-413}{I, p.~413}{andere \Hl{Asymptotenebene} derjenigen}{andere \Hl{Asymptote} derjenigen}{The other asymptote of the conic \([\mathrm{Q}_{1}]\) is meant; it is parallel to the line in which \(\varepsilon_{1}\) cuts the other asymptotic plane.}
\Mis{85}{or-f-S1-415}{I, p.~415}{der drei \Hl{Puncten} \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\)}{der drei \Hl{Puncte} \(\mathfrak{x}_{1}\), \(\mathfrak{y}_{1}\), \(\mathfrak{z}_{1}\)}{}
\Mis{86}{or-f-S1-418}{I, p.~418}{jede Gerade \Hl{\(\mathrm{T}\)}, die durch ihren}{jede Gerade \Hl{\(\mathrm{T}_{1}\)}, die durch ihren}{The line in \(\varepsilon_{1}\) that corresponds to the conic \([\mathrm{T}]\) is \(\mathrm{T}_{1}\), as on p.~\Go{en-f-S1-417}{417}, A, 6.}
\MisW{87}{or-f-S1-418}{I, p.~418}{eine Gerade \Hl{\(\mathrm{T}\)} berühren, im Allgemeinen}{eine Gerade \Hl{\(\mathrm{T}_{1}\)} berühren, im Allgemeinen}{the line \(\mathrm{T}_{1}\) of B, 1}
\MisW{88}{or-f-S1-418}{I, p.~418}{harmonische Puncte der Geraden \Hl{\(\mathrm{T}\)}}{harmonische Puncte der Geraden \Hl{\(\mathrm{T}_{1}\)}}{the line \(\mathrm{T}_{1}\) of B, 1}
\Mis{89}{or-f-S1-419}{I, p.~419}{gegebene Gerade \Hl{\(\mathrm{M}\), \(\mathrm{N}\)} berührt.}{gegebene Gerade \Hl{\(\mathrm{M}_{1}\), \(\mathrm{N}_{1}\)} berührt.}{The lines in \(\varepsilon_{1}\) that correspond to the conics \([\mathrm{M}]\), \([\mathrm{N}]\) carry the index 1.}
\Mis{90}{or-f-S1-419}{I, p.~419}{auf die Gerade \Hl{\(\mathrm{T}\)} und auf die sie}{auf die Gerade \Hl{\(\mathrm{T}_{1}\)} und auf die sie}{The line that corresponds to the conic \([\mathrm{T}]\) is \(\mathrm{T}_{1}\), as on p.~\Go{en-f-S1-418}{418}, B, 1.}
\MisW{91}{or-f-S1-419}{I, p.~419}{die ihn \Hl{beberühren}, und ihren Berührungspuncten:}{die ihn \Hl{berühren}, und ihren Berührungspuncten:}{The first syllable is printed twice, at the end of one line and at the beginning of the next.}
\Mis{92}{or-f-S1-423}{I, p.~423}{gegebenen Kegelfläche \Hl{in }\(\mathrm{K}\) im}{gegebenen Kegelfläche \(\mathrm{K}\) im}{\(\mathrm{K}\) is the given cone itself.}
\Mis{93}{or-f-S1-426}{I, p.~426}{die besondere Gerade \Hl{\(\mathfrak{R}\)} fallen:}{die besondere Gerade \Hl{\(\mathrm{R}\)} fallen:}{The special line is called \(\mathrm{R}\) on p.~\Go{en-f-S1-425}{425} (3 and 9) and p.~\Go{en-f-S1-427}{427} (C, 2).}
\Mis{94}{or-f-S1-428}{I, p.~428}{Beziehung der \Hl{neuen }Ebenen \(\varepsilon\),}{Beziehung der Ebenen \(\varepsilon\),}{\emph{Uncertain.} The planes of II are the earlier ones. The word "neuen" probably belongs before the first "Ebenen" of the sentence; "früheren" would also fit here.}
\Mis{95}{or-f-S1-431}{I, p.~431}{Hauptgeraden \Hl{\(\mathrm{z}_{1}\), \(\mathrm{y}_{1}\), \(\mathrm{x}_{1}\)}.}{Hauptgeraden \Hl{\(\mathrm{y}_{1}\), \(\mathrm{z}_{1}\), \(\mathrm{x}_{1}\)}.}{\emph{Uncertain.} With the letters of p.~\Go{en-f-S1-429}{429} a line through \(\mathfrak{r}\) gives a point of \(\mathrm{y}_{1}\), one through \(\mathfrak{s}\) a point of \(\mathrm{z}_{1}\); uncertain whether the order is meant.}
\Mis{96}{or-f-S1-437}{I, p.~437}{\(\varepsilon_{2}\), \Hl{\(E_{2}\)} liegen aufeinander).}{\(\varepsilon_{2}\), \Hl{\(\mathrm{E}_{2}\)} liegen aufeinander).}{upright, as on p.~\Go{en-f-S1-436}{436}}
\Mis{97}{or-f-S1-438}{I, p.~438}{dort in \Hl{\(\varepsilon_{2}\)}, so findet zwischen}{dort in \Hl{\(\mathrm{E}_{2}\)}, so findet zwischen}{The pencils \(\mathfrak{B}\), \(\mathfrak{B}_{1}\) lie in the plane \(\mathrm{E}_{2}\).}
\Mis{98}{or-f-S1-446}{I, p.~446}{\(\mathrm{n}^{\text{ten}}\) \Hl{Gerade} geschnitten werden}{\(\mathrm{n}^{\text{ten}}\) \Hl{Grade} geschnitten werden}{}
\Mis{99}{or-f-S1-447}{I, p.~447}{einem \Hl{gegebenem} Dreiseit \(\mathrm{xyz}\)}{einem \Hl{gegebenen} Dreiseit \(\mathrm{xyz}\)}{so in the left column}
\Mis{100}{or-f-S1-448}{I, p.~448}{berührt jede \Hl{Grade} \(\mathrm{g}\), deren}{berührt jede \Hl{Gerade} \(\mathrm{g}\), deren}{}
\Mis{101}{or-f-S1-451}{I, p.~451}{Geraden \(\mathrm{g}\) weiter zu \Hl{einander?}}{Geraden \(\mathrm{g}\) weiter zu \Hl{einander?)}}{closing bracket, as in the right column}
\Mis{102}{or-f-S1-455}{I, p.~455}{\(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) \Hl{gegebenen}, wovon man}{\(\mathrm{M}_{1}\), \(\mathrm{M}_{2}\) \Hl{gegeben}, wovon man}{}
\Mis{103}{or-f-S1-475}{I, p.~475}{Anleitung von § 6, \Hl{II} erledigt.}{Anleitung von § 6, \Hl{IV} erledigt.}{§ 6, II only halves a segment; multiplying and dividing in a given ratio is § 6, IV}
\MisW{104}{or-f-S1-483}{I, p.~483}{\Hl{1.} „\Sp{Jeder Geraden in der einen Ebene entspricht eine bestimmte Gerade in der anderen Ebene; d. h. allen Puncten in der ersten Geraden entsprechen die sämmtlichen Puncte in der zweiten Geraden; je zwei solche entsprechende Gerade sind unter sich parallel, und je zwei entsprechende Strecken (in zwei solchen Geraden) verhalten sich ebenso, wie die Abstände irgend zweier entsprechenden Puncte vom Puncte \(A\), also wie \(n:n_{1}\).}“}{\Hl{I.} „\Sp{Jeder Geraden in der einen Ebene entspricht eine bestimmte Gerade in der anderen Ebene; d. h. allen Puncten in der ersten Geraden entsprechen die sämmtlichen Puncte in der zweiten Geraden; je zwei solche entsprechende Gerade sind unter sich parallel, und je zwei entsprechende Strecken (in zwei solchen Geraden) verhalten sich ebenso, wie die Abstände irgend zweier entsprechenden Puncte vom Puncte \(A\), also wie \(n:n_{1}\).}“}{the next ones are II to VII, and this one is cited as § 11, I}
\Mis{105}{or-f-S1-484}{I, p.~484}{(die durch \Hl{\(\mathrm{A}\)} gehen) und ihre}{(die durch \Hl{\(A\)} gehen) und ihre}{italic everywhere else: the centre of similitude}
\Mis{106}{or-f-S1-487}{I, p.~487}{Mittelpunct entfernt \Hl{sein}; d. h.,}{Mittelpunct entfernt \Hl{sind}; d. h.,}{"sein" and "sind" have changed places in this sentence}
\MisW{107}{or-f-S1-487}{I, p.~487}{und \(\mathfrak{q}_{1}M_{1} = M_{1}\mathfrak{p}_{1}\) \Hl{sind}. Denn da \(M\)}{und \(\mathfrak{q}_{1}M_{1} = M_{1}\mathfrak{p}_{1}\) \Hl{sein}. Denn da \(M\)}{"sein" and "sind" have changed places in this sentence}
\Mis{108}{or-f-S1-503}{I, p.~503}{statt \(ce\), \Hl{un\(\mathfrak{d}\)} durch \(c\) mit}{statt \(ce\), \Hl{un\(\mathrm{d}\)} durch \(c\) mit}{a German letter among the roman ones}
\Mis{109}{or-f-S1-505}{I, p.~505}{Geraden \Hl{\(ef\), \(e_{1}f_{1}\)} oder \(G\),}{Geraden \Hl{\(cf\), \(c_{1}f_{1}\)} oder \(G\),}{\(G\) and \(G_{1}\) go through \(c\), \(f\) and \(c_{1}\), \(f_{1}\); \(ef\) is the diameter \(de\)}
\Mis{110}{or-f-S1-508}{I, p.~508}{und \Hl{\(g_{2}\)} potenzhaltende Puncte}{und \Hl{\(d_{2}\)} potenzhaltende Puncte}{the counterpart of \(d_{1}\) and \(h_{2}\); \(g_{2}\) belongs to \(c_{1}\)}
\Mis{111}{or-f-S1-510}{I, p.~510}{\Hl{gegewöhnlichen} Schulunterrichte}{\Hl{gewöhnlichen} Schulunterrichte}{syllable printed twice at the line break}
\Mis{112}{or-f-S1-520}{I, p.~520}{Puncte des \Hl{Keises} \(M_{1}\), etwa \(\mathfrak{d}_{1}\),}{Puncte des \Hl{Kreises} \(M_{1}\), etwa \(\mathfrak{d}_{1}\),}{}
\Mis{113}{or-f-S1-524}{I, p.~524}{\(= (\sqrt{q_{1}} + \sqrt{q_{2}} + \sqrt{q_{3}})(\sqrt{q_{2}}\)}{\(= \Hl{-}(\sqrt{q_{1}} + \sqrt{q_{2}} + \sqrt{q_{3}})(\sqrt{q_{2}}\)}{for \(q_{1}=q_{2}=q_{3}=1\) the first line gives \(-3\), the product \(+3\)}
\Mis{114}{or-f-S1-525}{I, p.~525}{\(\triangle CKH = \Hl{\triangle} FIKG\)}{\(\triangle CKH =  FIKG\)}{\(FIKG\) is a quadrilateral; without the sign in the lines before}
\Mis{115}{or-f-S1-525}{I, p.~525}{Z. 10 v. u. sommets statt \Hl{cotés},}{Z. 10 v. u. sommets statt \Hl{côtés},}{}
\Mis{116}{or-f-S1-526}{I, p.~526}{respectifs des \Hl{vingt} droites \(D\).}{respectifs des \Hl{soixante} droites \(D\).}{there are sixty lines \(D\) (p.~\Go{en-f-S1-224}{224})}
\MisW{117}{or-f-S2-VII}{II, p.~VII}{es mit \Hl{Ausahme} sehr weniger Stellen}{es mit \Hl{Ausnahme} sehr weniger Stellen}{}
\MisW{118}{or-f-S2-5}{II, p.~5}{étant applicable \Hl{a} tous les éléments}{étant applicable \Hl{à} tous les éléments}{}
\Mis{119}{or-f-S2-15}{II, p.~15}{\(x\) nicht \(6\), \(7\), \(14\), \(23\),}{\(x\) nicht \Hl{\(2\),}\(6\), \(7\), \(14\), \(23\),}{\(x=2\) gives \(2+x=4\), a square}
\Mis{120}{or-f-S2-35}{II, p.~35}{Grenzen \Hl{\(Q\) und \(R\)} den vorigen}{Grenzen \Hl{\(Q_{1}\) und \(R_{1}\)} den vorigen}{so in the next formula}
\MisW{121}{or-f-S2-127}{II, p.~127}{\(+\cdots+v_{n}+\Hl{U_{1}+U_{2}+\cdots+U_{n}}\)}{\(\displaystyle +\cdots+v_{n}+\Hl{\frac{1}{4}(U_{1}+U_{2}+\cdots+U_{n})}\)}{from (34), \(V=v+\frac{1}{4}U\); (62) gives the areas \(U\) as in § 17}
\Mis{122}{or-f-S2-133}{II, p.~133}{übertrifft, \Hl{weche} den Abstand}{übertrifft, \Hl{welche} den Abstand}{}
\Mis{123}{or-f-S2-139}{II, p.~139}{verlangte Schwerpunct \Hl{\(S\)}. --- Sind}{verlangte Schwerpunct \Hl{\(\mathfrak{S}\)}. --- Sind}{the point \(\mathfrak{S}\) of (95); \(S\) is another point}
\Mis{124}{or-f-S2-140}{II, p.~140}{alle \Hl{Vorausssetzungen} über die}{alle \Hl{Voraussetzungen} über die}{}
\Mis{125}{or-f-S2-146}{II, p.~146}{\(\mathfrak{\Hl{ABC}}\)}{\(\mathfrak{\Hl{ACB}}\)}{the arc is called \(\mathfrak{ACB}\) on p.~\Go{en-f-S2-145}{145}}
\Mis{126}{or-f-S2-151}{II, p.~151}{\(\displaystyle = \frac{\mathfrak{q}^{2}-3}{24}\mathfrak{q}\Hl{a^{2}}+\frac{1}{2}\mathfrak{q}r^{2}\)}{\(\displaystyle = \frac{\mathfrak{q}^{2}-3}{24}\mathfrak{q}\Hl{\alpha^{2}}+\frac{1}{2}\mathfrak{q}r^{2}\)}{the radius of the base is \(\alpha\), as in (141)}
\Mis{127}{or-f-S2-153}{II, p.~153}{Mittelpuncte \Hl{\(P\)} des letzteren}{Mittelpuncte \Hl{\(Q\)} des letzteren}{the centre is \(Q\), as in (151) and in the next paragraph}
\Mis{128}{or-f-S2-154}{II, p.~154}{\(AB\) gerade \Hl{\(m\)-mal} um die Basis}{\(AB\) gerade \Hl{\(\mathfrak{m}\)-mal} um die Basis}{\(\mathfrak{q}=2\mathfrak{m}\pi\) is the angle round the base; \(m\) counts how often the circle rolls off its own circumference}
\Mis{129}{or-f-S2-155}{II, p.~155}{dem \Hl{Mitelpuncte} der rollenden}{dem \Hl{Mittelpuncte} der rollenden}{}
\Mis{130}{or-f-S2-163}{II, p.~163}{sie ist \Hl{eine} kürzeste Linie für}{sie ist \Hl{keine} kürzeste Linie für}{on p.~\Go{en-f-S2-164}{164} \(M\) unrolls into the curve \(M_1\) of the feet of perpendiculars; a shortest line would become straight}
\Mis{131}{or-f-S2-176}{II, p.~176}{\(k:e = s:\Hl{h}\)}{\(k:e = s:\Hl{1}\)}{\emph{Uncertain.} By (8) and (9) \(k=se\). Uncertain whether \(k:e=s:1\) or \(K:E=s:h\) was meant; as printed it holds only for \(h=1\).}
\Mis{132}{or-f-S2-180}{II, p.~180}{vielen \Hl{Schwiekeiten} unterworfen}{vielen \Hl{Schwierigkeiten} unterworfen}{}
\Mis{133}{or-f-S2-186}{II, p.~186}{ebenso \Hl{angenfällig} als streng}{ebenso \Hl{augenfällig} als streng}{}
\Mis{134}{or-f-S2-198}{II, p.~198}{kleinste Summe \(L\) der \Hl{Linie} \(l\), \(l_{1}\).}{kleinste Summe \(L\) der \Hl{Linien} \(l\), \(l_{1}\).}{}
\Mis{135}{or-f-S2-199}{II, p.~199}{\(l_{2}\), \(\ldots\) \Hl{\(l_{n}\)} besteht, hat das}{\(l_{2}\), \(\ldots\) \Hl{\(l_{n-1}\)} besteht, hat das}{there are at most \(n\) lines, and the first is \(l\)}
\Mis{136}{or-f-S2-203}{II, p.~203}{\(\displaystyle \frac{\Hl{0}}{2\pi}\)}{\(\displaystyle \frac{\Hl{O}}{2\pi}\)}{the letter for the surface (Oberfläche), \(O=4\pi r^2\); printed as a nought}
\Mis{137}{or-f-S2-203}{II, p.~203}{\(\frac{0}{2\pi}\), wo \Hl{\(0\)} die Oberfläche der}{\(\frac{0}{2\pi}\), wo \Hl{\(O\)} die Oberfläche der}{the letter for the surface, printed as a nought}
\Mis{138}{or-f-S2-208}{II, p.~208}{und dessen \Hl{Mittelpuncte} in der}{und dessen \Hl{Mittelpunct} in der}{}
\MisW{139}{or-f-S2-223}{II, p.~223}{Kreises (von dem \Hl{\(\beta\)} ein Bogen ist),}{Kreises (von dem \Hl{\(\alpha\)} ein Bogen ist),}{\(\alpha>\beta\), so \(\alpha\) belongs to the smaller circle. Chord 2, \(\alpha\) a semicircle, \(\beta\) of 120 degrees: difference 0.752, sector 0.723 in the circle of \(\alpha\), 0.835 in that of \(\beta\).}
\Mis{140}{or-f-S2-223}{II, p.~223}{kleiner die \Hl{Diffferenz} zwischen \(a\)}{kleiner die \Hl{Differenz} zwischen \(a\)}{}
\Mis{141}{or-f-S2-248}{II, p.~248}{dass die \Hl{Grundlinie} je zweier in}{dass die \Hl{Grundlinien} je zweier in}{the verb is plural: two base lines cut each other}
\Mis{142}{or-f-S2-261}{II, p.~261}{\(\Hl{ADB}\)}{\(\Hl{ADB_1}\)}{the space between \(a\) and \(b_1\); so named three lines above}
\Mis{143}{or-f-S2-265}{II, p.~265}{Perpendikel \(Aa\), \Hl{\(Bb\)}, \(Cc\), trage}{Perpendikel \(Aa\), \Hl{\(Be\)}, \(Cc\), trage}{the foot on \(X\) is \(e\), see Fig. 11; further on ``das Perpendikel \(BDe\)''}
\Mis{144}{or-f-S2-266}{II, p.~266}{wenn \(X_2\) \Hl{und} \(X_1\) senkrecht ist,}{wenn \(X_2\) \Hl{zu} \(X_1\) senkrecht ist,}{an axis perpendicular to the one before it}
\MisW{145}{or-f-S2-271}{II, p.~271}{dem Radius des eingeschriebenen}{dem \Hl{halben }Radius des eingeschriebenen}{area divided by perimeter is \(\frac{1}{2}r\); so also in the next paragraph (half the product)}
\Mis{146}{or-f-S2-276}{II, p.~276}{auf sie \Hl{gefällten} Perpendikel.}{auf sie \Hl{gefällte} Perpendikel.}{so on p.~\Go{en-f-S2-275}{275}}
\Mis{147}{or-f-S2-279}{II, p.~279}{sind im \Hl{Allgeneinen} alle kleiner}{sind im \Hl{Allgemeinen} alle kleiner}{}
\Mis{148}{or-f-S2-282}{II, p.~282}{haben \Hl{gleiche} grosse Seitenflächen.}{haben \Hl{gleich} grosse Seitenflächen.}{as in the sentence before}
\MisW{149}{or-f-S2-286}{II, p.~286}{47, wie der Satz No. 33 aus No. \Hl{31}.}{47, wie der Satz No. 33 aus No. \Hl{30}.}{No. 33 is proved from the cube, No. 30; No. 31 holds only definitions}
\Mis{150}{or-f-S2-293}{II, p.~293}{\(b_2\sqrt{3} = 2\sqrt{3}\Hl{r^{2}}m = \varrho_2^{2}3m\)}{\(b_2\sqrt{3} = 2\sqrt{3}\Hl{r_2^{2}}m = \varrho_2^{2}3m\)}{the radius belonging to \(b_2\)}
\Mis{151}{or-f-S2-301}{II, p.~301}{\(\Hl{aed}\ldots\)}{\(\Hl{aeg}\ldots\)}{the edges are \(ab\), \(ef\), \(gh\); so in III}
\Mis{152}{or-f-S2-301}{II, p.~301}{diese \Hl{Ebenen} symmetrisch ist.}{diese \Hl{Ebene} symmetrisch ist.}{only the plane \(X\) is meant}
\MisW{153}{or-f-S2-308}{II, p.~308}{Bedingungsgleichung No. 64, V, \Hl{2}?)}{Bedingungsgleichung No. 64, V, \Hl{1}?)}{\emph{Uncertain.} The equation is given for the polygon, V, 1; perhaps he cites the place, as it stands after V, 2}
\MisW{154}{or-f-S2-311}{II, p.~311}{der \Hl{Grundflächen} geht, geschnitten,}{der \Hl{Grundfläche} geht, geschnitten,}{the pyramid has one base}
\Mis{155}{or-f-S2-313}{II, p.~313}{als positiv \Hl{nnd} diese letztere}{als positiv \Hl{und} diese letztere}{}
\Mis{156}{or-f-S2-316}{II, p.~316}{ist gleich \Hl{\(\frac{2}{3}H\gamma\)}, d. h. gleich}{ist gleich \Hl{\(H\gamma\)}, d. h. gleich}{so the words that follow; the prism is \(HC\) and \(C = 2\gamma\)}
\Mis{157}{or-f-S2-317}{II, p.~317}{\(\displaystyle k = k_1 = \frac{1}{12}H(\Hl{A+B})\)}{\(\displaystyle k = k_1 = \frac{1}{12}H(\Hl{A+B+4C})\)}{half of the body by (1), p.~\Go{en-f-S2-312}{312}; \(C\) is the middle section of the whole body}
\Mis{158}{or-f-S2-331}{II, p.~331}{\(\displaystyle \Hl{\frac{4}{3\sqrt{2}}}\pi\)}{\(\displaystyle \Hl{\frac{1}{3\sqrt{3}}}\pi\)}{from I for the centre of gravity: \(\frac{\pi}{3\sqrt{3}}ABC\), which is \(\frac{4\pi}{3\sqrt{3}}A'B'C'\)}
\Mis{159}{or-f-S2-332}{II, p.~332}{Ciò posto, \Hl{designamo} per \(L\), \(M\),}{Ciò posto, \Hl{designiamo} per \(L\), \(M\),}{}
\Mis{160}{or-f-S2-333}{II, p.~333}{triangoli. Da \Hl{ció} la proposizione}{triangoli. Da \Hl{ciò} la proposizione}{so elsewhere, for example p.~\Go{en-f-S2-332}{332}}
\Mis{161}{or-f-S2-335}{II, p.~335}{questa \Hl{asservazione}, le varie}{questa \Hl{osservazione}, le varie}{}
\Mis{162}{or-f-S2-335}{II, p.~335}{di sopra \Hl{eposte}, si cangiano in}{di sopra \Hl{esposte}, si cangiano in}{}
\Mis{163}{or-f-S2-335}{II, p.~335}{data direzione: \Hl{cosi}, per ciascun}{data direzione: \Hl{così}, per ciascun}{}
\Mis{164}{or-f-S2-396}{II, p.~396}{\(b\) aus \Hl{\(C_{1}\)}, also \(\alpha_{1} = \sqrt{ab}\) und}{\(b\) aus \Hl{\(C\)}, also \(\alpha_{1} = \sqrt{ab}\) und}{\(a\) and \(b\) are drawn from \(C\); no point \(C_1\) occurs here}
\Mis{165}{or-f-S2-397}{II, p.~397}{\(\displaystyle \frac{a}{a_{2}} = \frac{\alpha}{\gamma} = \text{ etc. (6)}, \text{(\Hl{11})}\)}{\(\displaystyle \frac{a}{a_{2}} = \frac{\alpha}{\gamma} = \text{ etc. (6)}, \text{(\Hl{12})}\)}{the number (11) stands already at the formula before; (12) is missing}
\Mis{166}{or-f-S2-398}{II, p.~398}{\(\delta^{2} \Hl{>} a_{2}b_{2}\)}{\(\delta^{2} \Hl{<} a_{2}b_{2}\)}{from (1), p.~\Go{en-f-S2-397}{397}: \(\delta^{2} = qa_{2}b_{2}\) and \(q < 1\)}
\Mis{167}{or-f-S2-415}{II, p.~415}{Axen \Hl{\(X\) und \(Y\)} des Kegelschnitts}{Axen \Hl{\(Y\) und \(X\)} des Kegelschnitts}{\emph{Uncertain.} By p.~\Go{en-f-S2-404}{404} the circles \(P\) have centres on \(X\), hence chords parallel to \(Y\); perhaps only the names are used differently.}
\Mis{168}{or-f-S2-416}{II, p.~416}{Kegelschnitten \Hl{\(M\), \(N\), \(O\)}; auch}{Kegelschnitten \Hl{\(O\), \(N\), \(M\)}; auch}{The chord of contact with \(M\) joins \(a\) and \(b\), so it is \(C_{1}\); that with \(O\) joins \(b\) and \(c\), so it is \(A_{1}\).}
\Mis{169}{or-f-S2-428}{II, p.~428}{haben, so haben \Hl{sie;} zu zwei und}{haben, so haben \Hl{sie,} zu zwei und}{}
\Mis{170}{or-f-S2-428}{II, p.~428}{insbesondere \Hl{anch} das Product}{insbesondere \Hl{auch} das Product}{}
\Mis{171}{or-f-S2-432}{II, p.~432}{\(\Hl{\mathrm{C}^{2}}\)}{\(\Hl{C^{2}}\)}{the given conic, italic everywhere else}
\Mis{172}{or-f-S2-450}{II, p.~450}{der (dritten \Hl{Diagnole} \(\mathfrak{xx}_1\) oder}{der (dritten \Hl{Diagonale} \(\mathfrak{xx}_1\) oder}{}
\MisW{173}{or-f-S2-451}{II, p.~451}{Axe \Hl{zusammmengefallen} sind) und}{Axe \Hl{zusammengefallen} sind) und}{}
\Mis{174}{or-f-S2-452}{II, p.~452}{\(\mathfrak{b}\Hl{V}\mathfrak{b}_1\)}{\(\mathfrak{b}\Hl{V_1}\mathfrak{b}_1\)}{The ellipses touch \(B^{2}\) on the outer arc, up to \(V_1\), as the sentence before says; \(V\) lies on the arc of the first group.}
\Mis{175}{or-f-S2-454}{II, p.~454}{vier \Hl{Berührungspunte} \(p\), \(p_1\),}{vier \Hl{Berührungspuncte} \(p\), \(p_1\),}{}
\Mis{176}{or-f-S2-459}{II, p.~459}{\(Gr(\Hl{H_2^{2}})\)}{\(Gr(\Hl{H_3^{2}})\)}{the third group, see p.~\Go{en-f-S2-451}{451}}
\Mis{177}{or-f-S2-460}{II, p.~460}{\(u_1 \Hl{<} AB\)}{\(u_1 \Hl{>} AB\)}{These ellipses belong to \(l = AB\) up to \(l = u_1\); so also further down and on p.~\Go{en-f-S2-461}{461}.}
\Mis{178}{or-f-S2-460}{II, p.~460}{\(l\) wächst, \Hl{berüht} \(E^{2}\) den Kreis}{\(l\) wächst, \Hl{berührt} \(E^{2}\) den Kreis}{}
\Mis{179}{or-f-S2-461}{II, p.~461}{\(\displaystyle \frac{\mathfrak{a}}{\mathfrak{bd}}(\mathfrak{a}a^{2}-\Hl{b\mathfrak{b}^{2}}+\mathfrak{d}d^{2}+\mathfrak{abd}\)}{\(\displaystyle \frac{\mathfrak{a}}{\mathfrak{bd}}(\mathfrak{a}a^{2}-\Hl{\mathfrak{b}b^{2}}+\mathfrak{d}d^{2}+\mathfrak{abd}\)}{as in the first two formulas}
\MisW{180}{or-f-S2-462}{II, p.~462}{\(A^{2}\), wie in Fig. \Hl{2} auf Taf. XXII, so}{\(A^{2}\), wie in Fig. \Hl{3} auf Taf. XXII, so}{so on p.~\Go{en-f-S2-459}{459}; Fig. 2 shows the circles that cut each other}
\Mis{181}{or-f-S2-474}{II, p.~474}{die gegebenen \Hl{Curen} \(A^{2}\) und \(B^{2}\)}{die gegebenen \Hl{Curven} \(A^{2}\) und \(B^{2}\)}{}
\Mis{182}{or-f-S2-474}{II, p.~474}{je zweier \Hl{Curen} \(C_x^{2}\) liegen allemal}{je zweier \Hl{Curven} \(C_x^{2}\) liegen allemal}{}
\Mis{183}{or-f-S2-474}{II, p.~474}{\(PP_1 = \Hl{p}\)}{\(PP_1 = \Hl{\mathfrak{p}}\)}{so on p.~\Go{en-f-S2-455}{455} and p.~\Go{en-f-S2-465}{465}; \(p\) is a point of contact}
\Mis{184}{or-f-S2-474}{II, p.~474}{\(QQ_1 = \Hl{p_1}\)}{\(QQ_1 = \Hl{\mathfrak{p}_1}\)}{so on p.~\Go{en-f-S2-455}{455} and p.~\Go{en-f-S2-465}{465}; \(p_1\) is a point of contact}
\Mis{185}{or-f-S2-475}{II, p.~475}{\(\Hl{M_1^{2}}\)}{\(\Hl{\mathfrak{M}_1^{2}}\)}{German letter, as everywhere else in this number; \(M_1^{2}\) belongs to II, 4.}
\Mis{186}{or-f-S2-475}{II, p.~475}{\(B(\Hl{M_1^{2}})\)}{\(B(\Hl{\mathfrak{M}_1^{2}})\)}{as before}
\MisW{187}{or-f-S2-480}{II, p.~480}{deren \Hl{Wechselsehen} dagegen paarweise}{deren \Hl{Wechselsehnen} dagegen paarweise}{}
\Mis{188}{or-f-S2-491}{II, p.~491}{Curve dritten \Hl{Gerades} giebt es}{Curve dritten \Hl{Grades} giebt es}{}
\Mis{189}{or-f-S2-517}{II, p.~517}{\(m(m-\Hl{1})\)}{\(m(m-\Hl{2})\)}{two on each of the \(\frac{1}{2}m(m-2)\) double tangents; so on p.~\Go{en-f-S2-513}{513}}
\Mis{190}{or-f-S2-519}{II, p.~519}{\(\mathfrak{w}\), \(p_{1}\), in \Hl{welchem} \(S\) von der}{\(\mathfrak{w}\), \(p_{1}\), in \Hl{welchen} \(S\) von der}{the three points}
\MisW{191}{or-f-S2-522}{II, p.~522}{gelegten Tangenten \Hl{\(H\)} gezogen) sind}{gelegten Tangenten \Hl{\(\mathfrak{H}\)} gezogen) sind}{the tangent is \(\mathfrak{H}\), as before and after; \(H\) is the harmonic line}
\Mis{192}{or-f-S2-523}{II, p.~523}{zwei \Hl{wesentliche} verschiedene}{zwei \Hl{wesentlich} verschiedene}{}
\Mis{193}{or-f-S2-523}{II, p.~523}{\(\Hl{H_{0}}=\mathfrak{w}_{0}b_{0}\)}{\(\Hl{\mathfrak{H}_{0}}=\mathfrak{w}_{0}b_{0}\)}{the tangent \(\mathfrak{w}b\) is \(\mathfrak{H}\); \(H_{0}\) is the harmonic line, parallel to \(\mathfrak{S}_{0}\)}
\Mis{194}{or-f-S2-525}{II, p.~525}{bloss die \Hl{genanten} \(5C_{0}^{3}\), wovon}{bloss die \Hl{genannten} \(5C_{0}^{3}\), wovon}{}
\MisW{195}{or-f-S2-531}{II, p.~531}{Polare jedes \Hl{Pol\emph{q}s} \(P\) ein Kegelschnitt}{Polare jedes \Hl{Poles} \(P\) ein Kegelschnitt}{}
\Mis{196}{or-f-S2-535}{II, p.~535}{8. Aus (\Hl{2.}) folgt unter anderen}{8. Aus (\Hl{3.}) folgt unter anderen}{the 24 positions and the curves of degree 8 come from the 24 chords \(\mathfrak{S}_{0}\) of II, 3.; so also on p.~\Go{en-f-S2-537}{537}}
\Mis{197}{or-f-S2-537}{II, p.~537}{oft \Hl{genannnten} Kegelschnitte}{oft \Hl{genannten} Kegelschnitte}{}
\Mis{198}{or-f-S2-539}{II, p.~539}{obige Curve \Hl{zwöften} Grades \(\mathfrak{M}^{12}\);}{obige Curve \Hl{zwölften} Grades \(\mathfrak{M}^{12}\);}{}
\Mis{199}{or-f-S2-540}{II, p.~540}{kann dieses \Hl{Zerfällen} nur dadurch}{kann dieses \Hl{Zerfallen} nur dadurch}{so on p.~\Go{en-f-S2-531}{531}}
\Mis{200}{or-f-S2-541}{II, p.~541}{\(\Hl{\mathrm{G}_{\infty}}\)}{\(\Hl{G_{\infty}}\)}{the line is italic everywhere else}
\Mis{201}{or-f-S2-542}{II, p.~542}{Basis \(C^{4}\) \Hl{ein} bestimmte Curve}{Basis \(C^{4}\) \Hl{eine} bestimmte Curve}{}
\MisW{202}{or-f-S2-542}{II, p.~542}{jedes Paar der \Hl{letzeren} immer zu den}{jedes Paar der \Hl{letzteren} immer zu den}{}
\MisW{203}{or-f-S2-544}{II, p.~544}{Worten: durch jeden \Hl{Pnnct} \(Q\) in der}{Worten: durch jeden \Hl{Punct} \(Q\) in der}{}
\Mis{204}{or-f-S2-555}{II, p.~555}{Curve \Hl{fündundvierzigster} Classe,}{Curve \Hl{fünfundvierzigster} Classe,}{}
\Mis{205}{or-f-S2-559}{II, p.~559}{Polare \Hl{\(A_{1}\)} desselben Punctes}{Polare \Hl{\(A^{1}\)} desselben Punctes}{the raised number is the degree; so on p.~\Go{en-f-S2-557}{557} and \Go{en-f-S2-560}{560}}
\Mis{206}{or-f-S2-560}{II, p.~560}{Basis \(C^{4}\) \Hl{selbt}, so zerfällt \(R^{3}\)}{Basis \(C^{4}\) \Hl{selbst}, so zerfällt \(R^{3}\)}{}
\Mis{207}{or-f-S2-567}{II, p.~567}{\(B(\Hl{C_{x}})\)}{\(B(\Hl{C^{x}})\)}{the degree is always the raised number}
\MisW{208}{or-f-S2-573}{II, p.~573}{und es \Hl{entsieht} die Frage: \Sp{Ob in Rücksicht aller \(\frac{1}{2}m(m-1)\) Geraden \(G_{1}\) die je \(m-2\) anderen Sehnen \(S\) zu den nämlichen \(m-2\) anderen Curven \(C^{m}\), oder ob dieselben im Ganzen zu \(\frac{1}{2}m(m-1)\times(m-2)\) verschiedenen Curven \(C^{m}\) gehören.}}{und es \Hl{entsteht} die Frage: \Sp{Ob in Rücksicht aller \(\frac{1}{2}m(m-1)\) Geraden \(G_{1}\) die je \(m-2\) anderen Sehnen \(S\) zu den nämlichen \(m-2\) anderen Curven \(C^{m}\), oder ob dieselben im Ganzen zu \(\frac{1}{2}m(m-1)\times(m-2)\) verschiedenen Curven \(C^{m}\) gehören.}}{}
\Mis{209}{or-f-S2-575}{II, p.~575}{\(\displaystyle \frac{1}{2}\Hl{(m-1)(m-2)}\)}{\(\displaystyle \frac{1}{2}\Hl{(m-2)(m-3)}\)}{the curve is rational of class \(m-1\); \(m=3\) gives a conic, \(m=4\) one double tangent (p.~\Go{en-f-S2-545}{545})}
\MisW{210}{or-f-S2-578}{II, p.~578}{Tangenten \(T\) der \Hl{Basis} in der Art}{Tangenten \(T\) der \Hl{gegebenen Curve} in der Art}{the curve \(K^{n}\) is meant: only it is of class \(n\); the base has \(m(m-1)\) tangents in each direction}
\Mis{211}{or-f-S2-578}{II, p.~578}{soll, \Hl{zusammmenfällt}, ist eine}{soll, \Hl{zusammenfällt}, ist eine}{}
\Mis{212}{or-f-S2-579}{II, p.~579}{die \Hl{Wahrscheinlickkeit} beider}{die \Hl{Wahrscheinlichkeit} beider}{}
\Mis{213}{or-f-S2-582}{II, p.~582}{\(\Hl{\mathrm{S}_{1}^{6}}\)}{\(\Hl{S_{1}^{6}}\)}{the curve is italic everywhere else}
\Mis{214}{or-f-S2-583}{II, p.~583}{anderer Punct \Hl{\(\mathrm{Q}\)} aber, nämlich}{anderer Punct \Hl{\(Q\)} aber, nämlich}{the midpoints are italic everywhere else}
\MisW{215}{or-f-S2-584}{II, p.~584}{einander \Hl{daselbt} ebenfalls berühren.}{einander \Hl{daselbst} ebenfalls berühren.}{}
\Mis{216}{or-f-S2-585}{II, p.~585}{\(Q_{2}^{\Hl{z}}=Q_{2}^{10}\)}{\(Q_{2}^{\Hl{x}}=Q_{2}^{10}\)}{the locus of the double points is \(Q_{2}^{x}\) in the same note; \(z\) belongs to the envelope \(E^{z}\)}
\MisW{217}{or-f-S2-588}{II, p.~588}{denjenigen Doppelsehnen \Hl{\(S^{2}\)} der Basis,}{denjenigen Doppelsehnen \Hl{\(S_{2}\)} der Basis,}{the double chords are \(S_{2}\) on pp.~\Go{en-f-S2-586}{586} and \Go{en-f-S2-587}{587}}
\Mis{218}{or-f-S2-588}{II, p.~588}{deren Mitten \Hl{\(Q^{2}\)} in \(G\) liegen,}{deren Mitten \Hl{\(Q_{2}\)} in \(G\) liegen,}{the midpoints of the double chords are \(Q_{2}\) on pp.~\Go{en-f-S2-586}{586} and \Go{en-f-S2-587}{587}}
\Mis{219}{or-f-S2-590}{II, p.~590}{\(\Hl{\mathrm{C}^{m}}\)}{\(\Hl{C^{m}}\)}{upright letter; the curve is italic everywhere else}
\Mis{220}{or-f-S2-592}{II, p.~592}{\(B_{0}\), wie Fall (\Hl{\(\alpha\)}.), so dass die}{\(B_{0}\), wie Fall (\Hl{\(\gamma\)}.), so dass die}{\(a\) and \(b\) united in \(B_{0}\) is case \(\gamma\); in case \(\alpha\) it is \(c\) and \(d\)}
\Mis{221}{or-f-S2-594}{II, p.~594}{dem \Hl{Berühungspunct}, \(a\), liegt}{dem \Hl{Berührungspunct}, \(a\), liegt}{}
\Mis{222}{or-f-S2-608}{II, p.~608}{\(B^{3}\) gehören, \Hl{uud} im Ganzen sollte}{\(B^{3}\) gehören, \Hl{und} im Ganzen sollte}{}
\Mis{223}{or-f-S2-611}{II, p.~611}{\(\Hl{\mathrm{S}}[6]\)}{\(\Hl{S}[6]\)}{upright letter; italic in all other places}
\MisW{224}{or-f-S2-619}{II, p.~619}{\Hl{1.} \Sp{Unter allen einer gegebenen Ellipse eingeschriebenen \(n\)-Ecken von grösstem Inhalte dasjenige zu finden, dessen Umfang ein Maximum oder ein Minimum ist.}}{\Hl{I.} \Sp{Unter allen einer gegebenen Ellipse eingeschriebenen \(n\)-Ecken von grösstem Inhalte dasjenige zu finden, dessen Umfang ein Maximum oder ein Minimum ist.}}{the second part is II., and the text below says "Frage (I.)"}
\Mis{225}{or-f-S2-632}{II, p.~632}{fehlenden \Hl{6} Asymptoten vertritt;}{fehlenden \Hl{9} Asymptoten vertritt;}{\(18-9=9\); three for each cusp on \(G_{\infty}\), and \(3n\) on p.~\Go{en-f-S2-630}{630}}
\Mis{226}{or-f-S2-635}{II, p.~635}{\Hl{Kegelschnittfläche} desselben}{\Hl{Kegelfläche} desselben}{a cone of degree \(n(n-1)\), as in the line before}
\Mis{227}{or-f-S2-644}{II, p.~644}{immer drei \Hl{relle} Tangenten \(G_{1}\),}{immer drei \Hl{reelle} Tangenten \(G_{1}\),}{}
\Mis{228}{or-f-S2-645}{II, p.~645}{\Hl{und }den Scheitel \(s\) von \(G\) zum}{den Scheitel \(s\) von \(G\) zum}{the word stands already at the end of p.~\Go{en-f-S2-644}{644}}
\Mis{229}{or-f-S2-646}{II, p.~646}{\(\Hl{(\mu-1)^{\text{ter}}}\)}{\(\Hl{\mu^{\text{ter}}}\)}{a regular \((2\mu+1)\)-gon has sides and diagonals of \(\mu\) lengths; for \(m=9\) the order \(4=\mu\) is needed}
\Mis{230}{or-f-S2-657}{II, p.~657}{Grades, \(R^{12}\), \Hl{welches} für die}{Grades, \(R^{12}\), \Hl{welche} für die}{refers to "Raumcurve"}
\Mis{231}{or-f-S2-668}{II, p.~668}{\Hl{wo }\(\alpha\beta\) oder \(\alpha\gamma = ab\), durch \(x\)}{\(\alpha\beta\) oder \(\alpha\gamma = ab\), durch \(x\)}{"wo" already stands at the end of p.~\Go{en-f-S2-667}{667}}
\Mis{232}{or-f-S2-671}{II, p.~671}{\(\Hl{\alpha} = a_1-b_1\)}{\(\Hl{a} = a_1-b_1\)}{the radius is \(a = b = r\); \(\alpha\) is a perpendicular}
\Mis{233}{or-f-S2-671}{II, p.~671}{\(\Hl{\alpha} > b_1\)}{\(\Hl{a} > b_1\)}{the radius \(a = a_1-b_1\), as just before}
\Mis{234}{or-f-S2-672}{II, p.~672}{Kreis \Hl{\(P^2\)} rechtwinklig. Soll}{Kreis \Hl{\(P_1^2\)} rechtwinklig. Soll}{\(P^2\) is the ellipse; so on p.~\Go{en-f-S2-673}{673}}
\Mis{235}{or-f-S2-673}{II, p.~673}{\(\displaystyle = \frac{1}{2}b(1+\sqrt{5}) = a-\Hl{\mathrm{b}}\)}{\(\displaystyle = \frac{1}{2}b(1+\sqrt{5}) = a-\Hl{b}\)}{upright letter for the half axis \(b\)}
\Mis{236}{or-f-S2-682}{II, p.~682}{ihre Mitten gehende Gerade \Hl{\(M\)}}{ihre Mitten gehende Gerade \Hl{\(\mathfrak{M}\)}}{so named in 9. on p.~\Go{en-f-S2-680}{680}}
\MisW{237}{or-f-S2-682}{II, p.~682}{Geraden \Hl{\(M\) und \(M_1\)} beider Vierseite}{Geraden \Hl{\(\mathfrak{M}\) und \(\mathfrak{M}_1\)} beider Vierseite}{as in 9. on p.~\Go{en-f-S2-680}{680}}
\Mis{238}{or-f-S2-690}{II, p.~690}{\(\Hl{\alpha}\beta\gamma\)}{\(\Hl{a}\beta\gamma\)}{only \(a\beta\gamma\) meets \(abc\) in \(a\) and \(d\) and in the limit touches the conic in \(\alpha\); see the four circles on p.~\Go{en-f-S2-689}{689}}
\Mis{239}{or-f-S2-690}{II, p.~690}{immer, ausser in \Hl{\(\alpha\)} noch in irgend}{immer, ausser in \Hl{\(a\)} noch in irgend}{the first circle does not go through \(\alpha\); both go through \(a\)}
\Mis{240}{or-f-S2-692}{II, p.~692}{\(x = \Hl{d}\)}{\(x = \Hl{a}\)}{\emph{Uncertain.} The second \(p\) belongs to the triangle with vertex \(x\); the normal at \(d\) misses the \(p\) of its triangle. Perhaps the author's slip.}
\MisW{241}{or-f-S2-694}{II, p.~694}{beiden anderen \Hl{Dreicken} der Punct}{beiden anderen \Hl{Dreiecken} der Punct}{}
\Mis{242}{or-f-S2-698}{II, p.~698}{\(p\) \Hl{eine} ihrer gemeinschaftlichen}{\(p\) \Hl{einer} ihrer gemeinschaftlichen}{\(p\) lies on the chord \(rs\)}
\Mis{243}{or-f-S2-701}{II, p.~701}{\(\mathfrak{dm}h\Hl{d}\)}{\(\mathfrak{dm}h\Hl{\delta}\)}{\(h\) is the pole of \(M\) for the conic \(h^2\), which goes through \(\mathfrak{m}\) and \(\delta\); on p.~\Go{en-f-S2-692}{692} \(h\) is the middle of \(m\delta\)}
\Mis{244}{or-f-S2-702}{II, p.~702}{von \Hl{unendlichen} vielen Vierseiten}{von \Hl{unendlich} vielen Vierseiten}{}
\MisW{245}{or-f-S2-704}{II, p.~704}{und jede \Hl{durchdie} acht Puncte \(rsabc\alpha\beta\gamma\)}{und jede \Hl{durch die} acht Puncte \(rsabc\alpha\beta\gamma\)}{}
\Mis{246}{or-f-S2-706}{II, p.~706}{\(\Hl{\mathfrak{B}_{2}^{2}}\)}{\(\Hl{B_{2}^{2}}\)}{the side is \(B\) in the trilateral \(B\mathfrak{AC}\); so on p.~\Go{en-f-S2-705}{705} and in 1)}
\Mis{247}{or-f-S2-710}{II, p.~710}{\Hl{\(\mathfrak{E}^{2}\), \(\mathfrak{H}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}_{2}^{2}\)} bezeichnen;}{\Hl{\(\mathfrak{E}^{2}\), \(\mathfrak{H}_{2}^{2}\), \(\mathfrak{H}_{1}^{2}\), \(\mathfrak{H}^{2}\)} bezeichnen;}{\emph{Uncertain.} The normals of \(\mathfrak{H}^{2}\) meet in \(A_{0}\) (p.~\Go{en-f-S2-712}{712}). Or the order of the triangles and of \(C_{0}\), \(B_{0}\), \(A_{0}\) before it is to be reversed.}
\Mis{248}{or-f-S2-710}{II, p.~710}{\(\Hl{K_{0}}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{E}_{0}\)}{\(\Hl{\mathfrak{K}_{0}}\mathfrak{A}_{0}\mathfrak{B}_{0}\mathfrak{E}_{0}\)}{so on p.~\Go{en-f-S2-709}{709} and p.~\Go{en-f-S2-712}{712}}
\Mis{249}{or-f-S2-710}{II, p.~710}{\(K_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\Hl{\mathfrak{E}_{0}}\)}{\(K_{0}\mathfrak{A}_{0}\mathfrak{B}_{0}\Hl{\mathfrak{C}_{0}}\)}{so on p.~\Go{en-f-S2-709}{709} and p.~\Go{en-f-S2-712}{712}}
\Mis{250}{or-f-S2-711}{II, p.~711}{gegeben, so \Hl{gieb} es allemal vier}{gegeben, so \Hl{giebt} es allemal vier}{}
\Mis{251}{or-f-S2-729}{II, p.~729}{\(a\alpha\Hl{+}a_{4}\alpha_{4}\)}{\(a\alpha\Hl{\text{ und }}a_{4}\alpha_{4}\)}{two segments that are equal, no sum}
\MisW{252}{or-f-S2-731}{II, p.~731}{gleich dem \Hl{Inhalte} des Vielecks,}{gleich dem \Hl{doppelten Inhalte} des Vielecks,}{the triangles from \(P\) to the sides \(s\) have together the area \(\frac{1}{2}s\) times the sum of the perpendiculars}
\Mis{253}{or-f-S2-731}{II, p.~731}{assez remarquable. \Hl{Du} à \emph{Lexell},}{assez remarquable. \Hl{Dû} à \emph{Lexell},}{participle of devoir}
\MisW{254}{or-f-S2-733}{II, p.~733}{für \Hl{\(a = l-k\), \(b = l-k\)} ein \Sp{Maximum.}}{für \Hl{\(a = k-l\), \(b = k-l\)} ein \Sp{Maximum.}}{so just before and after; \(k>l\)}
\Mis{255}{or-f-S2-734}{II, p.~734}{\(CP = CA\Hl{-}CT\)}{\(CP = CA\Hl{=}CT\)}{all points of the arc are equally distant from \(C\)}
\Mis{256}{or-f-S2-735}{II, p.~735}{wird diese von \Hl{jener} in 24 gleiche}{wird diese von \Hl{jenen} in 24 gleiche}{the six planes of symmetry}
\MisW{257}{or-f-S2-736}{II, p.~736}{\Hl{\(A_{2}\), zu 3 in 10 Geraden \(A_{3}\) und zu 5 in 6 Geraden \(A_{5}\)}}{\Hl{\(G_{2}\), zu 3 in 10 Geraden \(G_{3}\) und zu 5 in 6 Geraden \(G_{5}\)}}{the same lines are called \(G_{2}\), \(G_{3}\), \(G_{5}\) further on in the paragraph}
\MisW{258}{or-f-S2-736}{II, p.~736}{4 Axen \Hl{\(A_{3}\)}, und die Durchschnittspuncte}{4 Axen \Hl{\(G_{3}\)}, und die Durchschnittspuncte}{so named on p.~\Go{en-f-S2-735}{735} and further up on this page}
\Mis{259}{or-f-S2-736}{II, p.~736}{den drei Axen \Hl{\(G_{3}\)} her. Die Ebene}{den drei Axen \Hl{\(G_{2}\)} her. Die Ebene}{the three lines \(G_{2}\), to which the points \(P_{2}\) belong}
\Mis{260}{or-f-S2-736}{II, p.~736}{6 der \Hl{18} unbegrenzten Theile. Die}{6 der \Hl{12} unbegrenzten Theile. Die}{18 parts in all, 6 of them bounded}
\Mis{261}{or-f-S2-737}{II, p.~737}{beim \Hl{Tetraeder} die Flächenaxen;}{beim \Hl{Oktaeder} die Flächenaxen;}{\(G_{2}\) goes through faces of the cube and corners of the octahedron, but through middles of edges of the tetrahedron}
\MisW{262}{or-f-S2-737}{II, p.~737}{Sechsecken \(\beta\). Wird \Hl{\(\alpha\)} in einer Ebene}{Sechsecken \(\beta\). Wird \Hl{\(a\)} in einer Ebene}{the point is \(a\); \(\alpha\) is a plane}
\MisW{263}{or-f-S2-738}{II, p.~738}{mit 6 \Hl{sechskantigen} und 8 dreikantigen}{mit 6 \Hl{achtkantigen} und 8 dreikantigen}{8 triangles meet at each point \(P_{4}\); 24 triangles have 36 edges, and \(6\cdot 8+8\cdot 3 = 2\cdot 36\)}
\Mis{264}{or-f-S2-740}{II, p.~740}{\(l:AB = \Hl{\gamma:\alpha}\)}{\(l:AB = \Hl{\alpha:\gamma}\)}{So Steiner has it on p.~\Go{en-f-S2-454}{454}, and in the first case the half axis also stands first. Ellipse with the half axes 3 and \(\sqrt{5}\), \(\gamma = 2\), centres at the distance 0,8: \(l = 1,2\).}
\MisW{265}{or-f-S2-741}{II, p.~741}{Satze, von \Hl{welchen} \emph{Steiner} ausgeht}{Satze, von \Hl{welchem} \emph{Steiner} ausgeht}{}
\Mis{266}{or-f-S2-741}{II, p.~741}{auf eine \Hl{gegebenen} Fläche \(F_{0}^{2}\)}{auf eine \Hl{gegebene} Fläche \(F_{0}^{2}\)}{}
\MisW{267}{or-f-S2-743}{II, p.~743}{Raumes, S. \Hl{332} aufmerksam gemacht.}{Raumes, S. \Hl{332)} aufmerksam gemacht.}{closing bracket missing}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{Circles and lines}
\KSym{S1-22}{I, p.~22}{The power of a point}{The word is Steiner's: he introduces \emph{power} (\emph{Potenz}) here, in his second paper, and with it the line and the point of equal powers. Within a few years they stood in the textbooks.}
\KSym{S1-35}{I, p.~35}{Malfatti's problem}{To describe three circles in a triangle, each touching the other two and two of the sides. Steiner gives his construction without proof, for three circles in place of the sides as well. G.~Malfatti had been looking in 1803 for the three circles that cover the greatest part of a triangle and took it for granted that they touch each other in this way. They do not (H.~Lob and H.~W.~Richmond, \href{https://doi.org/10.1112/plms/s2-30.1.287}{\emph{Proc.\ London Math.\ Soc.} 30 (1930), 287--304}).}
\KSym{S1-223}{I, p.~223}{The four lines}{Ten statements on the complete quadrilateral, without proof. The point~\(P\) of the first one is now named after A.~Miquel, who wrote on it in 1838. J.-P.~Ehrmann translated the note and proved all ten statements (\href{https://web.archive.org/web/2018/http://forumgeom.fau.edu/FG2004volume4/FG200405.pdf}{\emph{Forum Geom.}~4 (2004), 35--52}).}
\KSym{S1-224}{I, p.~224}{Pascal's sixty lines}{The twenty points in which the sixty lines meet by threes are called Steiner's points. That they lie by fours on \emph{fifteen} lines was seen by J.~Pl\"ucker; Steiner has the right number in the book of 1832 (\Go{en-f-S1-451}{I, p.~451}).}
\KSym{S1-461}{I, p.~461}{The ruler and one circle}{J.~V.~Poncelet had stated in 1822 that every construction with ruler and compass can be carried out with the ruler alone as soon as one circle and its center are drawn. Steiner carries it out. The center can't be dispensed with: D.~Cauer proved after D.~Hilbert that it cannot be found with the ruler alone (\href{https://doi.org/10.1007/bf01456662}{\emph{Math.\ Ann.}~73 (1912), 90--94}).}
\KSym{S2-323}{II, p.~323}{The theorem of Steiner and Lehmus}{A triangle with two equal bisectors is isosceles. C.~L.~Lehmus had asked Steiner in 1840 for a purely geometrical proof; here it is.}
\Subhead{Counting}
\KSym{S1-79}{I, p.~79}{Into how many parts?}{The numbers of the parts into which lines divide the plane, and planes space, were extended to every dimension by L.~Schl\"afli. T.~Zaslavsky found in 1975 a formula for lines and planes in any position (\href{https://doi.org/10.1090/memo/0154}{\emph{Mem.\ Amer.\ Math.\ Soc.} 154}).}
\KSym{S2-417}{II, p.~417}{7776 or 3264?}{Steiner counts how many conic sections touch five given ones and finds \(6^{5}\). Among these are the double lines, which touch every conic section. Without them there are 3264, as M.~Chasles found in 1864 and the editors say in their note. The number has given its name to a textbook of the theory of intersections (D.~Eisenbud and J.~Harris, \href{https://doi.org/10.1017/cbo9781139062046}{\emph{3264 and All That}}, 2016).}
\KSym{S2-437}{II, p.~437}{Steiner's triple systems}{The first question asks for \(N\) elements to be arranged in triples so that every two occur together once. T.~P.~Kirkman had already shown in 1847 that this is possible for all \(N\) of the forms \(6n+1\) and \(6n+3\); M.~Reiss showed it again for Steiner's question (\href{https://doi.org/10.1515/crll.1859.56.326}{\emph{J.~reine angew.\ Math.}~56 (1859), 326--344}). Such arrangements, also with larger groups, are now called Steiner systems.}
\Subhead{The greatest and the least}
\KSym{S2-77}{II, p.~77}{The isoperimetric theorem}{Steiner shows in several ways that every figure other than the circle can be made larger without making its boundary longer. This proves that the circle is the greatest figure if there is a greatest figure at all. K.~Weierstrass insisted on this gap and closed it in his lectures with the calculus of variations. C.~Carath\'eodory and E.~Study closed it in Steiner's own way (\href{https://doi.org/10.1007/bf01455728}{\emph{Math.\ Ann.}~68 (1909), 133--140}).}
\KSym{S2-87}{II, p.~87}{Symmetrization}{To push all chords of a body that are perpendicular to a plane until the plane bisects them: the volume stays, the surface does not grow. The procedure bears Steiner's name and is used far beyond geometry (G.~P\'olya and G.~Szeg\H{o}, \emph{Isoperimetric Inequalities in Mathematical Physics}, 1951).}
\KSym{S2-174}{II, p.~174}{Parallel surfaces}{The volume between a convex surface and the parallel one at the distance \(h\) is a polynomial of the third degree in \(h\). H.~Minkowski made of it the theory of mixed volumes (1901, 1903); H.~Weyl extended the formula to curved spaces in every dimension (\href{https://doi.org/10.2307/2371513}{\emph{Amer.\ J.~Math.}~61 (1939), 461--472}).}
\KSym{S2-295}{II, p.~295}{Polyhedra}{Steiner asks for which kinds of polyhedra the largest one with a given surface touches a sphere with every face at its center of gravity. L.~Lindel\"of, the father of Ernst Lindel\"of, proved in 1869 that every largest one does (\href{https://doi.org/10.1007/bf01443919}{\emph{Math.\ Ann.}~2, 150--159}). E.~Steinitz showed that there are kinds of polyhedra none of which can be described about a sphere, so that it cannot hold for all (\href{https://doi.org/10.1515/crll.1927.158.129}{\emph{J.~reine angew.\ Math.}~158 (1927), 129--153}, and 159, 133--143). For the dodecahedron L.~Fejes T\'oth proved what Steiner says (\href{https://doi.org/10.2307/2371944}{\emph{Amer.\ J.~Math.}~70 (1948), 174--180}). For the icosahedron, of which ``there can be no doubt'', we know of no proof.}
\Subhead{Algebraic curves and surfaces}
\KSym{S2-498}{II, p.~498}{Kernel curves}{The locus of the double points of the first polars, \(Q_0\), is now called the Hessian, and the locus of their poles, \(P_0\), the Steinerian.}
\KSym{S2-559}{II, p.~559}{An answer to some questions}{Put the pole \(P\) at the origin and let \(f_0+f_1+f_2+f_3+f_4=0\) be the equation of the base \(C^4\), \(f_k\) being homogeneous of degree~\(k\). Then \(A^3\), \(J^3\) and \(R^3\) have the equations \(4f_0+3f_1+2f_2+f_3=0\), \(f_1+f_3=0\) and \(f_0f_3-f_1f_2-f_1^2-f_0f_1=0\). With \(q=2f_0+f_1+f_2\) one has \(A^3=J^3+2q\) and \(R^3=f_0J^3-f_1q\). So the three curves do pass through the same six points, and the three conic sections are one and the same, \(q=0\). The second polar \(A^2\) is \(q+2h=0\) with \(h=2f_0+f_1\): it is similar to this conic section, similarly placed, and meets it on the line \(h=0\), which is Steiner's \(H\). The inflectional tangent \(\mathfrak{W}\), \(f_1=0\), is parallel to \(H\) and to \(A^1\), \(4f_0+f_1=0\); but it is \(H\) that lies halfway between the other two. This was calculated for this edition; whether it stands in print elsewhere we have not found out.}
\KSym{S2-641}{II, p.~641}{The curve with three cusps}{It is the envelope of the lines that join the feet of the perpendiculars from a point of the circle about a triangle to its three sides. It is now called Steiner's curve or the deltoid.}
\KSym{S2-653}{II, p.~653}{The twenty-seven lines}{A.~Cayley and G.~Salmon had found them in 1849. Steiner states a great many theorems on surfaces of the third degree in these few pages, without proofs. The Berlin Academy set a prize for the proofs; it went to L.~Cremona and R.~Sturm in 1866.}
\KSym{S2-723}{II, p.~723}{The Roman surface}{The first of the two surfaces is a picture of the projective plane in space, with three double lines that meet in one point. D.~Hilbert set W.~Boy the task of finding such a picture without the singular points, and in 1901 he found one (\href{https://doi.org/10.1007/bf01444342}{\emph{Math.\ Ann.}~57 (1903), 151--184}).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-115}{115}}
\GRef{2}{John Casey, \emph{A Sequel to the First Six Books of the Elements of Euclid}, fifth edition (Dublin: Hodges, Figgis, 1888).\enspace\href{https://archive.org/details/asequeltofirsts00casegoog}{\sffamily\footnotesize [Online]}}{\Go{g-32}{32}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-59}{59}, \Go{g-88}{88}, \Go{g-89}{89}, \Go{g-93}{93}}
\GRef{3}{Julian Lowell Coolidge, \emph{A Treatise on the Circle and the Sphere} (Oxford: Clarendon Press, 1916).\enspace\href{https://archive.org/details/treatiseoncircle00cooluoft}{\sffamily\footnotesize [Online]}}{\Go{g-39}{39}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-56}{56}, \Go{g-60}{60}, \Go{g-62}{62}}
\GRef{4}{Luigi Cremona, \emph{Elements of Projective Geometry}, translated by Charles Leudesdorf (Oxford: Clarendon Press, 1885).\enspace\href{https://archive.org/details/elementsofprojec00cremuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-37}{37}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-49}{49}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-71}{71}, \Go{g-73}{73}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-79}{79}, \Go{g-82}{82}}
\GRef{5}{Arnold Emch's introduction to a footnote of Steiner's, in D.~E.~Smith, \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~475--476.\enspace\href{https://archive.org/details/sourcebookinmath1929smit}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15}, \Go{g-36}{36}}
\GRef{6}{R.~Lachlan, \emph{An Elementary Treatise on Modern Pure Geometry} (London: Macmillan, 1893). Circles, similitude, power, inversion.\enspace\href{https://archive.org/details/elementarytreati00lachuoft}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-22}{22}, \Go{g-42}{42}, \Go{g-45}{45}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-52}{52}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-96}{96}}
\GRef{7}{Theodor Reye, \emph{Lectures on the Geometry of Position}, part~I, translated by Thomas F.~Holgate (New York: Macmillan, 1898). The projective geometry of von~Staudt, taught to engineers; its words are those of the generation after Steiner.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-16}{16}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-34}{34}, \Go{g-39}{39}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-81}{81}, \Go{g-86}{86}}
\GRef{8}{George Salmon, \emph{A Treatise on Conic Sections}, fifth edition (London: Longmans, 1869).\enspace\href{https://archive.org/details/treatiseonconics00salm}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}, \Go{g-23}{23}, \Go{g-32}{32}, \Go{g-44}{44}, \Go{g-50}{50}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-63}{63}, \Go{g-65}{65}, \Go{g-71}{71}, \Go{g-73}{73}, \Go{g-74}{74}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-80}{80}, \Go{g-82}{82}, \Go{g-83}{83}, \Go{g-86}{86}, \Go{g-91}{91}, \Go{g-95}{95}, \Go{g-99}{99}, \Go{g-100}{100}, \Go{g-101}{101}}
\GRef{9}{George Salmon, \emph{A Treatise on the Higher Plane Curves}, third edition (Dublin: Hodges, Foster, and Figgis, 1879).\enspace\href{https://archive.org/details/treatisehigherpl00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-65}{65}, \Go{g-83}{83}, \Go{g-93}{93}, \Go{g-97}{97}, \Go{g-99}{99}, \Go{g-101}{101}, \Go{g-102}{102}, \Go{g-109}{109}, \Go{g-111}{111}, \Go{g-112}{112}, \Go{g-113}{113}, \Go{g-114}{114}, \Go{g-115}{115}, \Go{g-118}{118}}
\GRef{10}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-37}{37}, \Go{g-38}{38}, \Go{g-46}{46}, \Go{g-58}{58}, \Go{g-64}{64}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-70}{70}, \Go{g-78}{78}, \Go{g-81}{81}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-88}{88}, \Go{g-96}{96}, \Go{g-102}{102}, \Go{g-103}{103}, \Go{g-104}{104}, \Go{g-108}{108}, \Go{g-112}{112}, \Go{g-114}{114}, \Go{g-119}{119}}
\GRef{11}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-6}{6}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent These two volumes hold all that Jacob Steiner published: sixty-three papers in journals, the \emph{Systematic Development} of 1832 and the \emph{Geometrical Constructions} of 1833. Three pieces were added after his death, from his papers and from what he had told others. Karl Weierstrass edited them for the Prussian Academy of Sciences in 1881 and 1882. Steiner works without coordinates and almost without calculation. He seeks the few relations from which the many theorems of geometry follow, and he states far more than he proves; much of the geometry of the following fifty years consists of proofs of his statements.\par
\Subhead{The author}
\noindent Jacob Steiner was born on a farm in Utzenstorf in the canton of Bern on 18~March 1796. He learned to write at fourteen, and at eighteen he left home against his parents' will for Pestalozzi's school in Yverdon, where he was soon teaching. He studied in Heidelberg, living on private lessons, and came to Berlin in 1821. August Leopold Crelle founded his journal in 1826 with Steiner and Niels Henrik Abel among its first authors. In 1834 the university gave him an extraordinary professorship, which he kept to the end of his life, and the Academy made him a member. He died in Bern on 1~April 1863.\par
\Subhead{Earlier translations}
\noindent The \emph{Geometrical Constructions} were translated by Marion Elizabeth Stark, edited by Raymond Clare Archibald (\emph{Scripta Mathematica} 14, 1948, and as a book in 1950); we have not seen this version. Arnold Emch translated a footnote of the book of 1832 for D.~E.~Smith's \emph{Source Book in Mathematics} (1929, pp.~475--476), and Jean-Pierre Ehrmann the note on the complete quadrilateral (\Go{en-f-S1-223}{I, p.~223}) in \emph{Forum Geometricorum}~4 (2004), 35--52. Of the other pieces we have found no English version.\par
\Subhead{Reading the text}
\noindent The papers and books are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same piece in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent When Steiner refers to a formula or a section of the same piece, the reference is a link.\par
\Subhead{The original text}
\noindent The text follows \emph{Jacob Steiner's Gesammelte Werke, herausgegeben auf Veranlassung der K\"oniglich Preussischen Akademie der Wissenschaften} (ed.~K.~Weierstrass), two volumes, Berlin: Reimer, 1881 and 1882. Weierstrass says in both prefaces that mistakes of the first printings were removed without a note; in the first volume Heinrich Schr\"oter did this for the two books and Ludwig Kiepert for the papers, in the second Kiepert and Friedrich Schur. So this text is not in every sign that of the first printings. The two papers on maximum and minimum appeared here for the first time in Steiner's German; before 1882 they were known in French only. The papers that Steiner published in French and Italian stand here in those languages.\par
\noindent The text is an AI transcription of 1,200 printed pages. Two AI models read each page independently of each other. On 882 pages the two readings were the same, apart from different ways of writing the same print; the 599 differences on the other 318 were decided on the photographs. The book of 1832 was printed with German and Latin letters, upright and slanted, large and small, each kind with its own meaning; the 247 rare letters that can be taken for one another were looked up once more. At the end four runs of Claude Opus 5.6 at effort high read 48~pages, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them, and besides a spaced word and a letter that the print sets upright on one page. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 257 in all, and besides them 10 uncertain places.
\par
\noindent The 66 plates at the end of the volumes hold 275 figures. All of them were drawn anew and stand where the text first needs them; a number in the text leads to its figure. The letters are set in the alphabet of the text. Circles that are a little flattened on the paper of the plates are drawn round.\par
\noindent \emph{What was not checked.} The text was not compared with the first printings. The misprints in the list are those that came to light; nobody went through all proofs, and Steiner often gives none.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Steiner, who speaks in long chains of theorems, plainly and with great assurance, and calls to the reader to see it for himself. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 207 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29~December 2026. Claude Opus 5.6 at effort low, in 30 runs, made the first reading, Claude Sonnet 5.6 at effort low, in 30 runs, the second. Claude Opus 5.6 at effort medium decided the differences, in ten runs. Claude Sonnet 5.6 at effort medium drew the figures in TikZ, in 22~runs; a program fitted the lines to the ink of the plates and measured the distance. Claude Opus 5.6 at effort medium, in three runs, looked up the letters that can be taken for one another. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in 52 runs, read the English beside the original; besides the words changed on purpose these readers had 263 suggestions, of which 246 were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in 23 runs. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from the \href{https://www.digitale-sammlungen.de}{Bavarian State Library} in Munich and, for the plates of the second volume, from the library of the ETH Zurich (\href{https://www.e-rara.ch}{e-rara}). The text was newly transcribed and typeset from them and the figures were drawn anew. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/steiner-werke}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}